\documentclass[11pt,oneside,openany]{book}
\usepackage[paperwidth=7in,paperheight=10in,margin=.75in,headheight=20pt]{geometry}
\usepackage[LGR,T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[latin,german,ngerman,english]{babel}
\usepackage{textalpha}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\makeatletter\@ifpackageloaded{microtype}{\microtypesetup{expansion=false}}{}\makeatother
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=-1,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage]{zref}
\makeatletter\newcommand{\DepositEntry}[3]{\par\begingroup\parindent=0pt\rightskip=2.6em plus 1fil\parfillskip=-\rightskip\hangindent=1.6em\hangafter=1\ifnum#1<0 \medskip\leftskip=0pt\textbf{\hyperlink{#3}{#2}}\else\leftskip=1.6em\hyperlink{#3}{#2}\fi\nobreak\leaders\hbox{$\m@th\mkern4.5mu\hbox{.}\mkern4.5mu$}\hfill\nobreak\hb@xt@2.6em{\hss\zref[abspage]{#3}}\par\endgroup}\makeatother
\hypersetup{pdftitle={Carl Friedrich Gauss, Collected Works (Werke), Volume V (1867): Mathematical Physics, original Latin and German text with English and modern German AI translations},pdfauthor={Carl Friedrich Gauss}}
\newcommand{\EdPrefix}{}
\makeatletter\NewCommandCopy\Gauss@pdfbookmark*{\pdfbookmark}[3][0]{\begingroup\def\ {-}\def~{-}\let\protect\@empty\edef\x{\endgroup\noexpand\Gauss@pdfbookmark[#1]{\unexpanded{#2}}{#3}}\x}\makeatother
\makeatletter\newcommand{\GaussNewcommand}{\@ifstar{\Gauss@nc{*}}{\Gauss@nc{}}}\def\Gauss@nc#1#2{\let#2\@undefined\newcommand#1{#2}}\makeatother

\makeatletter\@ifpackageloaded{graphicx}{}{\usepackage{graphicx}}\@ifpackageloaded{microtype}{}{\usepackage{microtype}}\@ifpackageloaded{adjustbox}{}{\usepackage{adjustbox}}\@ifpackageloaded{environ}{}{\usepackage{environ}}\makeatother
\providecommand{\addfontfeatures}[1]{\lsstyle}\providecommand{\addfontfeature}[1]{\lsstyle}
\providecommand{\OtherRightsOmittedText}[1]{[\textit{A passage by #1 is left out of this deposit: its rights belong to its author or heirs. It is in our edition on GitHub.}]}
\newif\ifOmitOtherRights\OmitOtherRightstrue
\NewEnviron{OtherRights}[1]{\ifOmitOtherRights\par\noindent\OtherRightsOmittedText{#1}\par\else\par\BODY\par\fi}

\begin{document}
\frontmatter
\pdfbookmark[-1]{About this deposit}{deposit-about}
\begin{titlepage}
\centering
\vspace*{2.2cm}
{\Large Carl Friedrich Gauss\par}
\vspace{1.2em}
{\Huge Collected Works\par}
\vspace{0.4em}
{\large (Werke)\par}
\vspace{1.4em}
{\LARGE Volume V\par}
\vspace{0.6em}
{\large G\"ottingen, 1867\par}
\vspace{2em}
{\large Mathematical physics: the attraction of elliptic spheroids, mechanics,\\ the equilibrium of fluids, terrestrial magnetism, the general theorems\\ on attracting and repelling forces, dioptrics, magnetic instruments\\ and observations, electrodynamics\par}
\vspace{2.5em}
{\large \hyperlink{part-orig}{Part I. Original text (Latin and German)}\par\medskip \hyperlink{part-en}{Part II. English translation}\par\medskip \hyperlink{part-de}{Part III. Modern German translation}\par}
\vfill
{\small \textbf{AI-transcribed original; AI-translated English and modern German, under the coordination of Floris Alderliefste.}\par\medskip
Original transcription, editable drawings and their checking: OpenAI GPT-6 Astra, reasoning effort max; source comparison and typesetting of parts of it: OpenAI GPT-6.1 Sol, reasoning effort ultra. Translations: OpenAI GPT-6.1 Sol, reasoning effort max; scan pages 292--350: Claude Opus~5.5 (Anthropic), effort high, 15~December 2026. This one-document form: Claude Opus~5.5 (Anthropic), effort max, 15~December 2026.\par\medskip
Gauss's text and the editor's remarks are in the public domain. Where any rights exist in the AI-produced transcription, translations, corrections and typesetting, they are dedicated to the public domain under CC0~1.0.\par}
\end{titlepage}

\chapter*{Contents}
\markboth{Contents}{Contents}
\noindent\emph{Page numbers here count the pages of this PDF; each part keeps its own page numbers inside.}\par\medskip
\DepositEntry{0}{About this deposit}{deposit-about}
\DepositEntry{-1}{Part I. Original text}{part-orig}
\DepositEntry{0}{Carl Friedrich Gauss Werke. Band V}{orig-volume-title}
\DepositEntry{0}{Theoria attractionis. Titulus}{orig-attractionis-title}
\DepositEntry{0}{Theoria attractionis corporum sphaeroidicorum}{orig-attractionis}
\DepositEntry{0}{Über ein neues allgemeines Grundgesetz der Mechanik. Titel}{orig-mechanik-title}
\DepositEntry{0}{Über ein neues allgemeines Grundgesetz der Mechanik}{orig-mechanik}
\DepositEntry{0}{Principia generalia theoriae figurae fluidorum in statu aequilibrii. Titel}{orig-fluidorum-title}
\DepositEntry{0}{Principia generalia theoriae figurae fluidorum in statu aequilibrii}{orig-fluidorum-body}
\DepositEntry{0}{Intensitas vis magneticae terrestris ad mensuram ACSOLUTAM revocata. Titel}{orig-magnetism-title}
\DepositEntry{0}{Intensitas vis magneticae terrestris ad mensuram absolutam revocata}{orig-magnetism-body}
\DepositEntry{0}{Allgemeine Theorie des Erdmagnetismus. Titel}{orig-erdmagnetismus-title}
\DepositEntry{0}{Allgemeine Theorie des Erdmagnetismus}{orig-erdmagnetismus-body}
\DepositEntry{0}{Allgemeine Lehrsätze in Beziehung auf die im verkehrten Verhältnisse des Quadrats der Entfernung wirkenden Anziehungs- und Abstossungs-Kräfte}{orig-allgemeine-lehrsaetze-title}
\DepositEntry{0}{Allgemeine Lehrsätze über Anziehungs- und Abstossungs-Kräfte}{orig-lehrsaetze-body}
\DepositEntry{0}{Dioptrische Untersuchungen}{orig-dioptrische-title}
\DepositEntry{0}{Dioptrische Untersuchungen}{orig-dioptrische-body}
\DepositEntry{0}{Anzeigen eigner Abhandlungen}{orig-anzeigen-title}
\DepositEntry{0}{Verschiedene Aufsätze über Magnetismus}{orig-verschiedene-aufsaetze-magnetismus}
\DepositEntry{0}{Göttingische gelehrte Anzeigen. 1837 October 30.}{orig-anzeige-1837-10-30}
\DepositEntry{0}{Über ein neues Instrument. 1837}{orig-instrument-1837}
\DepositEntry{0}{Anleitung zur Bestimmung der Schwingungsdauer einer Magnetnadel. 1837}{orig-schwingungsdauer-1837}
\DepositEntry{0}{Über ein Mittel die Beobachtung von Ablenkungen zu erleichtern. 1839}{orig-ablenkungen-1839}
\DepositEntry{0}{Zur Bestimmung der Constanten des Bifilarmagnetometers.}{orig-bifilarconstanten-title}
\DepositEntry{0}{Vorschriften zur Bestimmung der magnetischen Wirkung welche ein Magnetstab in der Ferne ausübt.}{orig-fernwirkung-title}
\DepositEntry{0}{Über die Anwendung des Magnetometers zur Bestimmung der absoluten Declination.}{orig-absolute-declination-title}
\DepositEntry{0}{Beobachtungen der magnetischen Inclination in Göttingen.}{orig-inclination-observations-title}
\DepositEntry{0}{Aufsätze über verschiedene Gegenstände der mathematischen Physik.}{orig-various-physics-title}
\DepositEntry{0}{Fundamentalgleichungen für die Bewegung schwerer Körper auf der rotirenden Erde.}{orig-rotating-earth-title}
\DepositEntry{0}{Über die achromatischen Doppelobjective}{orig-achromatische_doppelobjective}
\DepositEntry{0}{Brief von Gauss an Brandes}{orig-brief_brandes}
\DepositEntry{0}{Berichtigung der Schneiden einer Waage}{orig-schneiden_waage}
\DepositEntry{0}{Physikalische Beobachtungen}{orig-physikalische_beobachtungen}
\DepositEntry{0}{Nordlicht vom 7. Januar 1831}{orig-nordlicht_1831_januar}
\DepositEntry{0}{Magnetisches Observatorium. 1834}{orig-magnetisches_observatorium_1834}
\DepositEntry{0}{Beobachtungen der magnetischen Variation. 1834}{orig-variation_1834_october}
\DepositEntry{0}{Magnetische Beobachtungen. 1835}{orig-magnetische_beobachtungen_1835}
\DepositEntry{0}{Magnetnadel in Copenhagen und Mailand. 1834}{orig-copenhagen_mailand_1834}
\DepositEntry{0}{Anzeigen nicht eigner Schriften.}{orig-anzeigen-nicht-eigner}
\DepositEntry{0}{Handschriftlicher Nachlass.}{orig-handschriftlicher-nachlass}
\DepositEntry{0}{Zur vorliegenden Ausgabe}{orig-edition-notice}
\DepositEntry{-1}{Part II. English translation}{part-en}
\DepositEntry{0}{Title page}{en-edition-title}
\DepositEntry{0}{Carl Friedrich Gauss, Works. Volume V}{en-volume-title}
\DepositEntry{0}{Theory of attraction. Title}{en-attractionis-title}
\DepositEntry{0}{Theory of the Attraction of Homogeneous Elliptic Spheroidal Bodies}{en-attractionis}
\DepositEntry{0}{On a New General Fundamental Law of Mechanics. Title}{en-mechanik-title}
\DepositEntry{0}{On a New General Fundamental Law of Mechanics}{en-mechanik}
\DepositEntry{0}{General Principles of the Theory of the Shape of Fluids in Equilibrium. Title}{en-fluidorum-title}
\DepositEntry{0}{General Principles of the Theory of the Shape of Fluids in Equilibrium}{en-fluidorum-body}
\DepositEntry{0}{The intensity of the Earth's magnetic force expressed in absolute units}{en-magnetism-title}
\DepositEntry{0}{The intensity of the Earth's magnetic force expressed in absolute units}{en-magnetism-body}
\DepositEntry{0}{General Theory of Terrestrial Magnetism. Title}{en-erdmagnetismus-title}
\DepositEntry{0}{General Theory of Terrestrial Magnetism}{en-erdmagnetismus-body}
\DepositEntry{0}{General Theorems on Forces of Attraction and Repulsion That Vary Inversely with the Square of the Distance}{en-allgemeine-lehrsaetze-title}
\DepositEntry{0}{General Theorems on Forces of Attraction and Repulsion}{en-lehrsaetze-body}
\DepositEntry{0}{Dioptrical Investigations}{en-dioptrische-title}
\DepositEntry{0}{Dioptrical Investigations}{en-dioptrische-body}
\DepositEntry{0}{Notices of the Author's Own Papers}{en-anzeigen-title}
\DepositEntry{0}{Various Papers on Magnetism}{en-verschiedene-aufsaetze-magnetismus}
\DepositEntry{0}{Introduction to the Magnetic Association's 1836 Observations}{en-einleitung-magnetic-association-1836}
\DepositEntry{0}{Göttingische gelehrte Anzeigen. October 30, 1837.}{en-anzeige-1837-10-30}
\DepositEntry{0}{On a new instrument. 1837}{en-instrument-1837}
\DepositEntry{0}{Instructions for determining the duration of a magnetic needle’s swing. 1837}{en-schwingungsdauer-1837}
\DepositEntry{0}{On a way to make deflections easier to observe. 1839}{en-ablenkungen-1839}
\DepositEntry{0}{On determining the constants of the bifilar magnetometer.}{en-bifilarconstanten-title}
\DepositEntry{0}{Instructions for determining the magnetic effect exerted by a bar magnet at a distance.}{en-fernwirkung-title}
\DepositEntry{0}{On using the magnetometer to determine absolute declination.}{en-absolute-declination-title}
\DepositEntry{0}{Observations of magnetic inclination in Göttingen.}{en-inclination-observations-title}
\DepositEntry{0}{Papers on Various Topics in Mathematical Physics.}{en-various-physics-title}
\DepositEntry{0}{Fundamental Equations for the Motion of Heavy Bodies on the Rotating Earth.}{en-rotating-earth-title}
\DepositEntry{0}{On Achromatic Doublet Objectives}{en-achromatische_doppelobjective}
\DepositEntry{0}{Letter from Gauss to Brandes}{en-brief_brandes}
\DepositEntry{0}{Adjusting the Knife Edges of a Balance}{en-schneiden_waage}
\DepositEntry{0}{Physical Observations}{en-physikalische_beobachtungen}
\DepositEntry{0}{Northern Lights on 7 January 1831}{en-nordlicht_1831_januar}
\DepositEntry{0}{Magnetic Observatory. 1834}{en-magnetisches_observatorium_1834}
\DepositEntry{0}{Observations of Magnetic Variation. 1834}{en-variation_1834_october}
\DepositEntry{0}{Magnetic Observations. 1835}{en-magnetische_beobachtungen_1835}
\DepositEntry{0}{Magnetic Needle in Copenhagen and Milan. 1834}{en-copenhagen_mailand_1834}
\DepositEntry{0}{Reviews of Works by Other Authors.}{en-anzeigen-nicht-eigner}
\DepositEntry{0}{Manuscript Papers.}{en-handschriftlicher-nachlass}
\DepositEntry{0}{Copperplate from the 1835 first printing. Copenhagen and Milan}{en-copenhagen-milan-copperplate}
\DepositEntry{0}{Edition and sources}{en-edition-notes}
\DepositEntry{0}{Terrestrial magnetism}{en-magnetism-source-notice}
\DepositEntry{0}{General Theory of Terrestrial Magnetism: Edition and sources}{en-erdmagnetismus-source-notice}
\DepositEntry{0}{General Theorems on Forces of Attraction and Repulsion. Edition and sources}{en-lehrsaetze-source-notice}
\DepositEntry{0}{Dioptrical Investigations. Edition and sources}{en-dioptrische-source-notice}
\DepositEntry{0}{Notices of the Author’s Own Papers. Edition and sources}{en-anzeigen-source-notice}
\DepositEntry{0}{Magnetic Association, 1836. Edition and sources}{en-einleitung-1836-sources}
\DepositEntry{0}{A New Aid for Magnetic Observations. Edition and sources}{en-anzeige-1837-10-30-sources}
\DepositEntry{0}{A New Instrument for Measuring Changes in Magnetic Intensity. Edition and sources}{en-instrument-1837-sources}
\DepositEntry{0}{Instructions for Determining the Duration of a Magnetic Needle’s Swing. Edition and sources}{en-magnetic-needle-swing-sources}
\DepositEntry{0}{On a Way to Make Deflections Easier to Observe. Edition and sources}{en-deflection-1839-sources}
\DepositEntry{0}{On Determining the Constants of the Bifilar Magnetometer. Edition and sources}{en-bifilar-constants-1840-sources}
\DepositEntry{0}{Instructions for Determining the Magnetic Effect Exerted by a Bar Magnet at a Distance. Edition and sources}{en-magnetic-effect-at-distance-1840-sources}
\DepositEntry{0}{On Using the Magnetometer to Determine Absolute Declination. Edition and sources}{en-absolute-declination-1841-sources}
\DepositEntry{0}{Observations of Magnetic Inclination in Göttingen. Edition and sources}{en-inclination1841-edition}
\DepositEntry{0}{Fundamental Equations for the Motion of Heavy Bodies on the Rotating Earth. Edition and sources}{en-rotating-earth-edition}
\DepositEntry{0}{On Achromatic Doublet Objectives. Edition and sources}{en-doublet-edition}
\DepositEntry{0}{Letter from Gauss to Brandes. Edition and sources}{en-brandes-edition}
\DepositEntry{0}{Adjusting the Knife Edges of a Balance. Edition and sources}{en-balance-edition}
\DepositEntry{0}{Northern Lights on 7 January 1831. Edition and sources}{en-aurora-1831-edition}
\DepositEntry{0}{Magnetic Observatory in Göttingen. August 1834. Edition and sources}{en-observatory-1834-edition}
\DepositEntry{0}{Observations of Magnetic Variation in Göttingen and Leipzig. Edition and sources}{en-oct1834-edition}
\DepositEntry{0}{Magnetic Observations. March 1835. Edition and sources}{en-march1835-edition}
\DepositEntry{0}{Magnetic Needle in Copenhagen and Milan. Edition and sources}{en-copenhagen-milan-edition}
\DepositEntry{0}{Letter from Gauss to Schumacher. Edition and sources}{en-schumacher1836-edition}
\DepositEntry{0}{Procedure for scheduled observations. Edition and sources}{en-verfahren-edition}
\DepositEntry{0}{Three years of daily declination observations. Edition and sources}{en-daily-declination-edition}
\DepositEntry{0}{Scheduled Observations of 1836. Edition and sources}{en-explanations1836-edition}
\DepositEntry{0}{Scheduled Observations of 1837. Edition and sources}{en-explanations1837-edition}
\DepositEntry{0}{The Magnetic South Pole. Edition and sources}{en-wilkes1841-edition}
\DepositEntry{0}{On Dalton’s Theory. Edition and sources}{en-dalton1830-edition}
\DepositEntry{-1}{Part III. Modern German translation}{part-de}
\DepositEntry{0}{Titelblatt}{de-edition-title}
\DepositEntry{0}{Carl Friedrich Gauss, Werke. Band V}{de-volume-title}
\DepositEntry{0}{Theorie der Anziehung. Titel}{de-attractionis-title}
\DepositEntry{0}{Theorie der Anziehung homogener elliptischer sphäroidischer Körper}{de-attractionis}
\DepositEntry{0}{Über ein neues allgemeines Grundgesetz der Mechanik. Titel}{de-mechanik-title}
\DepositEntry{0}{Über ein neues allgemeines Grundgesetz der Mechanik}{de-mechanik}
\DepositEntry{0}{Allgemeine Grundsätze der Theorie der Gestalt von Flüssigkeiten im Gleichgewicht. Titel}{de-fluidorum-title}
\DepositEntry{0}{Allgemeine Grundsätze der Theorie der Gestalt von Flüssigkeiten im Gleichgewicht}{de-fluidorum-body}
\DepositEntry{0}{Die Intensität der erdmagnetischen Kraft in absoluten Einheiten}{de-magnetism-title}
\DepositEntry{0}{Die Intensität der erdmagnetischen Kraft in absoluten Einheiten}{de-magnetism-body}
\DepositEntry{0}{Allgemeine Theorie des Erdmagnetismus. Titel}{de-erdmagnetismus-title}
\DepositEntry{0}{Allgemeine Theorie des Erdmagnetismus}{de-erdmagnetismus-body}
\DepositEntry{0}{Allgemeine Lehrsätze über Anziehungs- und Abstoßungskräfte, die umgekehrt proportional zum Quadrat der Entfernung wirken}{de-allgemeine-lehrsaetze-title}
\DepositEntry{0}{Allgemeine Lehrsätze über Anziehungs- und Abstoßungskräfte}{de-lehrsaetze-body}
\DepositEntry{0}{Dioptrische Untersuchungen}{de-dioptrische-title}
\DepositEntry{0}{Dioptrische Untersuchungen}{de-dioptrische-body}
\DepositEntry{0}{Anzeigen eigener Abhandlungen}{de-anzeigen-title}
\DepositEntry{0}{Verschiedene Aufsätze über Magnetismus}{de-verschiedene-aufsaetze-magnetismus}
\DepositEntry{0}{Einleitung zu den Beobachtungen des Magnetischen Vereins von 1836}{de-einleitung-magnetic-association-1836}
\DepositEntry{0}{Göttingische gelehrte Anzeigen. 30. Oktober 1837.}{de-anzeige-1837-10-30}
\DepositEntry{0}{Über ein neues Instrument. 1837}{de-instrument-1837}
\DepositEntry{0}{Anleitung zur Bestimmung der Schwingungsdauer einer Magnetnadel. 1837}{de-schwingungsdauer-1837}
\DepositEntry{0}{Über ein Mittel, die Beobachtung von Ablenkungen zu erleichtern. 1839}{de-ablenkungen-1839}
\DepositEntry{0}{Zur Bestimmung der Konstanten des Bifilarmagnetometers.}{de-bifilarconstanten-title}
\DepositEntry{0}{Vorschriften zur Bestimmung der magnetischen Wirkung, die ein Magnetstab in der Ferne ausübt.}{de-fernwirkung-title}
\DepositEntry{0}{Über die Anwendung des Magnetometers zur Bestimmung der absoluten Deklination.}{de-absolute-declination-title}
\DepositEntry{0}{Beobachtungen der magnetischen Inklination in Göttingen.}{de-inclination-observations-title}
\DepositEntry{0}{Aufsätze über verschiedene Gegenstände der mathematischen Physik.}{de-various-physics-title}
\DepositEntry{0}{Fundamentalgleichungen für die Bewegung schwerer Körper auf der rotierenden Erde.}{de-rotating-earth-title}
\DepositEntry{0}{Über achromatische Doppelobjektive}{de-achromatische_doppelobjective}
\DepositEntry{0}{Brief von Gauss an Brandes}{de-brief_brandes}
\DepositEntry{0}{Berichtigung der Schneiden einer Waage}{de-schneiden_waage}
\DepositEntry{0}{Physikalische Beobachtungen}{de-physikalische_beobachtungen}
\DepositEntry{0}{Nordlicht vom 7. Januar 1831}{de-nordlicht_1831_januar}
\DepositEntry{0}{Magnetisches Observatorium. 1834}{de-magnetisches_observatorium_1834}
\DepositEntry{0}{Beobachtungen der magnetischen Variation. 1834}{de-variation_1834_october}
\DepositEntry{0}{Magnetische Beobachtungen. 1835}{de-magnetische_beobachtungen_1835}
\DepositEntry{0}{Magnetnadel in Kopenhagen und Mailand. 1834}{de-copenhagen_mailand_1834}
\DepositEntry{0}{Besprechungen fremder Schriften.}{de-anzeigen-nicht-eigner}
\DepositEntry{0}{Handschriftlicher Nachlass.}{de-handschriftlicher-nachlass}
\DepositEntry{0}{Kupfertafel des Erstdrucks von 1835. Kopenhagen und Mailand}{de-copenhagen-milan-copperplate}
\DepositEntry{0}{Ausgabe und Quellen}{de-edition-notes}
\DepositEntry{0}{Erdmagnetismus}{de-magnetism-source-notice}
\DepositEntry{0}{Allgemeine Theorie des Erdmagnetismus: Ausgabe und Quellen}{de-erdmagnetismus-source-notice}
\DepositEntry{0}{Allgemeine Lehrsätze. Ausgabe und Quellen}{de-lehrsaetze-source-notice}
\DepositEntry{0}{Dioptrische Untersuchungen. Ausgabe und Quellen}{de-dioptrische-source-notice}
\DepositEntry{0}{Anzeigen eigener Abhandlungen. Ausgabe und Quellen}{de-anzeigen-source-notice}
\DepositEntry{0}{Magnetischer Verein, 1836. Ausgabe und Quellen}{de-einleitung-1836-sources}
\DepositEntry{0}{Ein neues Hilfsmittel für die magnetischen Beobachtungen. Ausgabe und Quellen}{de-anzeige-1837-10-30-sources}
\DepositEntry{0}{Ein neues Instrument zur Messung von Intensitätsänderungen. Ausgabe und Quellen}{de-instrument-1837-sources}
\DepositEntry{0}{Anleitung zur Bestimmung der Schwingungsdauer einer Magnetnadel. Ausgabe und Quellen}{de-magnetic-needle-swing-sources}
\DepositEntry{0}{Über ein Mittel, die Beobachtung von Ablenkungen zu erleichtern. Ausgabe und Quellen}{de-deflection-1839-sources}
\DepositEntry{0}{Zur Bestimmung der Konstanten des Bifilarmagnetometers. Ausgabe und Quellen}{de-bifilar-constants-1840-sources}
\DepositEntry{0}{Vorschriften zur Bestimmung der magnetischen Wirkung, die ein Magnetstab in der Ferne ausübt. Ausgabe und Quellen}{de-magnetic-effect-at-distance-1840-sources}
\DepositEntry{0}{Über die Anwendung des Magnetometers zur Bestimmung der absoluten Deklination. Ausgabe und Quellen}{de-absolute-declination-1841-sources}
\DepositEntry{0}{Beobachtungen der magnetischen Inklination in Göttingen. Ausgabe und Quellen}{de-inclination1841-edition}
\DepositEntry{0}{Fundamentalgleichungen für die Bewegung schwerer Körper auf der rotierenden Erde. Ausgabe und Quellen}{de-rotating-earth-edition}
\DepositEntry{0}{Über achromatische Doppelobjektive. Ausgabe und Quellen}{de-doublet-edition}
\DepositEntry{0}{Brief von Gauss an Brandes. Ausgabe und Quellen}{de-brandes-edition}
\DepositEntry{0}{Berichtigung der Schneiden einer Waage. Ausgabe und Quellen}{de-balance-edition}
\DepositEntry{0}{Nordlicht am 7. Januar 1831. Ausgabe und Quellen}{de-aurora-1831-edition}
\DepositEntry{0}{Magnetisches Observatorium in Göttingen. August 1834. Ausgabe und Quellen}{de-observatory-1834-edition}
\DepositEntry{0}{Beobachtungen der magnetischen Variation in Göttingen und Leipzig. Ausgabe und Quellen}{de-oct1834-edition}
\DepositEntry{0}{Magnetische Beobachtungen. März 1835. Ausgabe und Quellen}{de-march1835-edition}
\DepositEntry{0}{Magnetnadel in Kopenhagen und Mailand. Ausgabe und Quellen}{de-copenhagen-milan-edition}
\DepositEntry{0}{Brief von Gauss an Schumacher. Ausgabe und Quellen}{de-schumacher1836-edition}
\DepositEntry{0}{Verfahren bei den Beobachtungsterminen. Ausgabe und Quellen}{de-verfahren-edition}
\DepositEntry{0}{Dreijährige tägliche Deklinationsbeobachtungen. Ausgabe und Quellen}{de-daily-declination-edition}
\DepositEntry{0}{Beobachtungstermine von 1836. Ausgabe und Quellen}{de-explanations1836-edition}
\DepositEntry{0}{Beobachtungstermine von 1837. Ausgabe und Quellen}{de-explanations1837-edition}
\DepositEntry{0}{Der magnetische Südpol. Ausgabe und Quellen}{de-wilkes1841-edition}
\DepositEntry{0}{Über die Daltonsche Theorie. Ausgabe und Quellen}{de-dalton1830-edition}

\chapter*{About this deposit}\hypertarget{deposit-about}{}\zlabel{deposit-about}
\markboth{About this deposit}{About this deposit}

\section*{This volume}
Volume~V of Gauss's collected works (\emph{Carl Friedrich Gauss Werke, Band~V}, K\"onigliche Gesellschaft der Wissenschaften zu G\"ottingen, 1867), headed \emph{Mathematische Physik} in its contents, holds Gauss's papers on mathematical physics: the theory of the attraction of homogeneous elliptic spheroids (1813); the new general fundamental law of mechanics (1829); the general principles of the theory of fluids in equilibrium (1830); the intensity of the earth's magnetic force in absolute units; the general theory of terrestrial magnetism; the general theorems on attracting and repelling forces that act inversely as the square of the distance; the dioptrical investigations; Gauss's notices of his own papers; his papers on magnetic instruments and observations and on other subjects of mathematical physics; his reviews; the papers on electrodynamics and other pieces from his Nachlass; and Ernst Schering's remarks and the historical contents. This deposit gives the volume three times, in this order:
\begin{itemize}
\item Part I, the original text, Latin and German, transcribed from the scan;
\item Part II, an English translation;
\item Part III, a modern German translation.
\end{itemize}
Each part keeps its own title pages and page numbers. The contents page links to each part and its sections, and the PDF opens with its bookmarks, which lead to the same places. Marks of the form \emph{native-NNN} in the source files record where a page of the scan begins.

\section*{Source}
The text follows the copy of the 1867 volume at the G\"ottinger Digitalisierungszentrum, PPN236006339 (\url{https://gdz.sub.uni-goettingen.de/id/PPN236006339}), leaves 2--648. As the original-language edition's notice says, the geographical maps of the general theory of terrestrial magnetism are not included; the historical contents pages describe the whole volume.

\section*{Who made it}
The transcription, the translations, the corrections and the typesetting are AI-produced:
\begin{itemize}
\item the original-language transcription, its editable drawings and their checking: OpenAI GPT-6 Astra at reasoning effort max; the source comparison and typesetting of the report on Copenhagen and Milan, the two \emph{Erl\"auterungen} excerpts and the historical page apparatus on leaves 351--561: OpenAI GPT-6.1 Sol at reasoning effort ultra (October--November 2026);
\item the blank leaf~3, which the edition lacked until then: transcribed on 8~December 2026 by Claude Opus~5.5 (Anthropic) at effort xhigh over the Message Batches API, checked and inserted on 9~December 2026 by Claude Opus~5.5 at effort max;
\item the English and modern German translations: OpenAI GPT-6.1 Sol at reasoning effort max (published on 11~November 2026), 137 of the 147 part files of each translation; the other ten, scan pages 292--350 (Gauss's manuscript note and his notices of four of his papers, and \emph{Erdmagnetismus und Magnetometer} with the title of the papers on magnetism), translated on 15~December 2026 by Claude Opus~5.5 (Anthropic) at effort high over the Message Batches API;
\item this one-document form for Hexagon, which accepts pdfLaTeX sources only: Claude Opus~5.5 (Anthropic) at effort max, 15~December 2026. The three editions were typeset as separate books with XeLaTeX; here they are set with pdfLaTeX in Latin Modern, on one page size, with the editions' words unchanged. The Greek \emph{tau} of the paper on fluids, which the editions take from a system font, comes from the Greek fonts of the TeX distribution.
\end{itemize}

\section*{How the editions were made}
\emph{Transcription.} The original-language edition is editable LaTeX throughout: prose, formulas, tables, historical notes and the mathematical drawings, which are TikZ code; the engraved portrait is the one image. Original spellings, punctuation and mathematical irregularities are kept.

\emph{Translations.} They were made from Gauss's original-language text, which remains the mathematical source. The pages translated on 15~December 2026 follow the original-language edition of 9~December 2026 line for line, with its formulas, tables and page marks. Passages that Gauss or his editor wrote in German appear in modern German in the German translation, with the historical originals in Part~I.

\section*{Check state}
The original-language edition's records name the checking of the transcription by GPT-6 Astra; the blank leaf added on 9~December 2026 was checked against its scan. This deposit follows the edition as it stood on 9~December 2026. The pages translated on 15~December 2026 were checked by script: every source line has its translation, each line keeps the LaTeX commands, formulas, numbers and footnote marks of its source line, and nothing is withheld. No second model has read the translations against the source for meaning. Corrections are welcome.

\section*{Human work used}
Ernst Schering, who edited the volume and signed its closing remarks, and the other authors and editors named in the text keep their attributions. The translations' notes on each piece (``Edition and sources'' at the end of Parts~II and~III) name the earlier printings and translations consulted, among them Elizabeth Juliana Sabine's English translation of the general theory of terrestrial magnetism, revised by Sir John Herschel (Richard Taylor's \emph{Scientific Memoirs}, vol.~2, 1841); the English translations edited by Andr\'e Koch Torres Assis; D.~H. Delphenich's English translation of the paper on the fundamental law of mechanics; and Rudolf Heinrich Weber's German translation of the principles of fluids in equilibrium (Ostwald's series, no.~135, 1903). Our translations are not attributed to them.

\section*{Rights}
Gauss's text and the editor's remarks are in the public domain. The AI-produced transcription, translations, corrections and typesetting are dedicated to the public domain under CC0~1.0 (\url{https://creativecommons.org/publicdomain/zero/1.0/}).

\section*{The XeLaTeX editions}
The three editions as separate books with their PDFs, together with the other volumes, are at \url{https://github.com/KokunoYumeto/gauss-collected-works}.

\clearpage
\markboth{}{}
\pagenumbering{arabic}
\renewcommand{\EdPrefix}{orig-}
\pdfbookmark[-1]{Part I. Original text}{orig-edition}
\hypertarget{part-orig}{}\zlabel{part-orig}
\begingroup
\selectlanguage{english}
\setlength{\parindent}{1.2em}\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small THEORIA ATTRACTIONIS CORPORUM}
\fancyfoot[C]{\thepage}\GaussNewcommand{\headrulewidth}{.25pt}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}\label{\EdPrefix native-#1}}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{\EdPrefix attractionis-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\thefootnote}{*)}
\GaussNewcommand{\HistoricalNote}[1]{\footnote{\csname HistoricalNoteText#1\endcsname}}
\GaussNewcommand{\BareRoot}[2][]{\mathord{{}^{#1}\!\surd}#2}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\raggedbottom
\ifdefined\GaussVSourceHeadBox\else\newsavebox{\GaussVSourceHeadBox}\fi
\GaussNewcommand{\GaussVSourceFitHead}[1]{%
  \sbox{\GaussVSourceHeadBox}{\small #1}%
  \ifdim\wd\GaussVSourceHeadBox>.80\headwidth
    \resizebox{.80\headwidth}{!}{\usebox{\GaussVSourceHeadBox}}%
  \else
    \usebox{\GaussVSourceHeadBox}%
  \fi
}
\GaussNewcommand{\GaussVSourceGathering}[1]{\gdef\GaussVSourceGatheringText{#1}}
\GaussNewcommand{\GaussVSourceFoot}{%
  \fancyfoot[R]{\small \GaussVSourceGatheringText\hspace{.10\headwidth}}%
  \GaussNewcommand{\headrulewidth}{0pt}%
}
\GaussNewcommand{\GaussVSourceFolio}[3]{%
  \GaussVSourceGathering{}%
  \fancypagestyle{GaussVSource#1}{%
    \fancyhead{}%
    \fancyhead[C]{\GaussVSourceFitHead{#3}}%
    \fancyhead[#2]{\small #1}%
    \GaussVSourceFoot
  }%
  \thispagestyle{GaussVSource#1}%
}
\fancypagestyle{GaussVSourceTitle}{\fancyhead{}\GaussVSourceFoot}
\GaussNewcommand{\GaussVSourceUnnumbered}{%
  \GaussVSourceGathering{}\thispagestyle{GaussVSourceTitle}%
}
\GaussNewcommand{\GaussVTheoryTableFrame}[1]{%
  \begingroup
  \setlength{\fboxrule}{.85pt}%
  \setlength{\fboxsep}{1.5pt}%
  \fbox{%
    \setlength{\fboxrule}{.35pt}%
    \setlength{\fboxsep}{5pt}%
    \fbox{#1}}%
  \endgroup
}
\GaussNewcommand{\GaussVEditionScope}{2--648}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}
\OmitOtherRightstrue


\frontmatter
\thispagestyle{empty}\SourceLeaf{2}
\pdfbookmark[0]{Carl Friedrich Gauss Werke. Band V}{orig-volume-title}\hypertarget{orig-volume-title}{}\zlabel{orig-volume-title}
\vspace*{1.8in}
\begin{center}
{\fontsize{18}{23}\selectfont CARL FRIEDRICH GAUSS WERKE\par}
\vspace{.5in}
{\Large BAND V.\par}
\end{center}
\clearpage
\thispagestyle{empty}\SourceLeaf{3}\null
\clearpage
\thispagestyle{empty}\SourceLeaf{4}
\begin{center}
{\Large CARL FRIEDRICH GAUSS\par}
\vspace{.3in}
{\Huge WERKE\par}
\vspace{.3in}
{\large FÜNFTER BAND\par}
\vspace{.35in}
\includegraphics[height=2.2in]{orig_gauss_portrait_native004.png}\par
\vspace{.35in}
{\normalsize HERAUSGEGEBEN\par}
\medskip
{\small VON DER\par}
\medskip
{\normalsize KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN\par}
\medskip
{\small ZU\par}
\medskip
{\Large GÖTTINGEN\par}
\medskip
{\large 1867.\par}
\end{center}
\clearpage
\thispagestyle{empty}\SourceLeaf{5}
\pdfbookmark[0]{Theoria attractionis. Titulus}{orig-attractionis-title}\hypertarget{orig-attractionis-title}{}\zlabel{orig-attractionis-title}
\begin{center}
\vspace*{.45in}
{\large THEORIA ATTRACTIONIS\par}
\bigskip
{\Large CORPORUM SPHAEROIDICORUM\par}
\bigskip
{\large ELLIPTICORUM HOMOGENEORUM\par}
\bigskip
{\normalsize METHODO NOVA TRACTATA\par}
\vspace{.5in}
{\small AUCTORE\par}
\vspace{.5in}
{\large CAROLO FRIDERICO GAUSS\par}
\vspace{.55in}
{\small SOCIETATI REGIAE SCIENTIARUM TRADITA XVIII. MART. MDCCCXIII.\par}
\vfill
\rule{.8\textwidth}{.3pt}\par
\medskip
{\small Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol.~\textsc{ii}\par}
\smallskip
Gottingae \textsc{mdcccxiii}.\par
\medskip
\rule{.8\textwidth}{.3pt}\par
\end{center}
\clearpage
\mainmatter
\pdfbookmark[0]{Theoria attractionis corporum sphaeroidicorum}{orig-attractionis}\hypertarget{orig-attractionis}{}\zlabel{orig-attractionis}
\SourceLeaf{7}
\begin{center}
THEORIA ATTRACTIONIS CORPORUM\par
\bigskip
SPHAEROIDICORUM ELLIPTICORUM HOMOGENEORUM\par
\bigskip
METHODO NOVA TRACTATA.\par
\medskip
\rule{.16\textwidth}{.3pt}
\end{center}
\Article{1}
\par
Satis quidem constat, problema de attractione corporis sphaeroidici elliptici homogenei in punctum quodvis exacte determinanda ad quaestiones difficillimas astronomiae physicae referri, pluresque geometras, inde a \textsc{Newtoni} temporibus, acriter iteratisque vicibus illi incubuisse. Primo quidem, investigatione ad sphaeroidem per revolutionem semiellipsis circa alterutrum axem ortam restricta, ipse summus \textsc{Newton} attractionem quam patitur punctum in axi situm invenire docuit, simulque nexum inter attractiones, quas patiuntur puncta intra sphaeroidem in eadem diametro sita, assignavit (\textit{Princip. Lib.} I. \textit{Prop.} XCI). Dein sagax \textsc{Mac Laurin}, synthesi perelegante usus, attractionem punctorum in sphaeroidis superficie vel in prolongatione plani aequatoris positorum determinavit, quo pacto simul theoria attractionis punctorum intra sphaeroidem sitorum, quae per \textsc{Newtoni} theorema ad attractionem punctorum in superficie facile referebatur, complete absoluta erat (De caussa physica fluxus et refluxus maris, in \textit{Recueil des pièces qui ont remporté les prix de l’acad. roi. des sc. T.} IV; \textit{Treatise of fluxions B.} I. \textit{Ch.} 14). Quae \textsc{Mac Laurin} per synthesin enucleaverat, postea per analysin (cui antea huiusmodi quaestiones inaccessibiles visae erant) haud minus eleganter eruere docuit ill. \textsc{Lagrange}, atque sic viam ad ulteriores progressus patefecit (\textit{Nouv. Mém. de l’Acad. de Berlin} 1773). Scilicet adhuc desiderabatur attractio punctorum extra sphaeroidem neque vero in axis nec in aequatoris prolongatione sitorum enodanda,
%
\SourceLeaf{8}
quam difficillimam problematis partem absolvere contigit ill. \textsc{Legendre} (\textit{Recherches sur l’attraction des sphéroïdes homogènes, Mémoires présentés à l’acad. roi. des sc. T.} X.)

Disquisitionem generalissimam de attractione sphaeroidum non per revolutionem ortarum, sed quarum sectiones cum quolibet plano sunt ellipses, iamiam inchoaverat \textsc{Mac Laurin}, sed substiterat in attractione punctorum in aliquo trium axium positorum. Theorema principale, cui solutio problematis generalissima praesertim innititur, per inductionem quidem iam coniectaverat ill. \textsc{Legendre} in commentatione modo laudata, sed ill. \textsc{Laplace} primo successit, omnia rigorose demonstrare atque sic solutionem ab omni parte perfectam reddere (\textit{Hist. de l’acad. roi. des sc. de Paris} 1782; eadem solutio repetita in operibus \textit{Théorie du mouvement et de la figure elliptique des planètes}, atque \textit{Mécanique céleste} Vol. 2).

\expandafter\def\csname HistoricalNoteText008\endcsname{De his duabus solutionibus e. g. ita iudicat ill. \textsc{Lagrange}: \textit{On ne peut regarder leurs solutions que comme des chefs-d’œuvres d’analyse, mais on peut désirer encore une solution plus directe et plus simple; et les progrès continuels de l’analyse donnent lieu de l’espérer.} Nouv. Mém. de l’acad. de Berlin 1793. p. 263.}
Elegantiam ingeniique subtilitatem in hac ill. \textsc{Laplace} solutione eminentem nemo quidem non mirabitur: nihilominus tamen ipsa subtilitas arsque admiranda, per quam arduas difficultates superavit, geometris desiderium liquit solutionis simplicioris, minus intricatae magisque directae. Nec plane satisfecit huic desiderio ill. \textsc{Legendre} per novam theorematis principalis demonstrationem (\textit{Hist. de l’acad. roi. des sc.} 1788, \textit{Sur les intégrales doubles}), etiamsi exquisita ars analytica omnium geometrarum suffragia merito tulerit\HistoricalNote{008}. Postea clar. \textsc{Biot} solutionem alteram, alteram clar. \textsc{Plana} simpliciorem reddere conati sunt (\textit{Mém. de l’institut T.} VI, \textit{Memorie di matematica e di fisica della società italiana T.} XV): sed sic quoque utramque solutionem ad intricatissimas analyseos applicationes referendam esse, quisque facile concedet.

Gratam itaque analystis atque astronomis fore speramus solutionem novam problematis celebratissimi per viam plane diversam procedentem, et ni fallimur ea simplicitate gaudentem, ut nihil amplius desiderandum linquat.

Ipsa quidem solutio nostra paucissimis pagellis continebitur. Operae tamen pretium esse censemus, antequam ad ipsum problema, cui haec commentatio dicata est, descendamus, quasdam disquisitiones praeliminares, quae in aliis quoque occasionibus opportune applicari poterunt, aliquanto generalius exsequi, fusiusque explicare, quam instituti nostri ratio per se spectata postularet.
%
\SourceLeaf{9}
\Article{2}
\par
Considerabimus generalissime corpus finitum figurae cuiuscunque, a reliquo spatio infinito per superficiem unam continuam vel plures continuas interque se discretas separatum (si forte corpus cavitatem unam pluresve includat), quarum complexum simpliciter superficiem corporis dicemus. Concipiatur haec superficies in infinita elementa $\mathrm{d}s$ divisa; sit $P$ punctum elementi $\mathrm{d}s$, cuius coordinatae ad tria plana inter se perpendicularia relatae denotentur per $x,y,z$. Sint $PX,PY,PZ$ rectae axibus coordinatarum resp. parallelae, atque in plagas eas directae, versus quas coordinatae incrementa positiva capere supponuntur, porro sit $PQ$ superficiei normalis extrorsumque directa. Sit $M$ punctum attractum ubicunque libet situm, ipsius coordinatae $a,b,c$, atque distantia $PM$ (semper positive accipienda) $=r$. Angulos quos facit recta $PM$ cum $PX,PY,PZ$ denotabimus per $MX,MY,MZ$, angulosque inter $PQ$ atque $PX,PY,PZ,PM$ per $QX,QY,QZ,QM$. Haec omnia ad puncta superficiei indefinite referuntur: quoties de pluribus punctis superficiei determinatis agendum erit, iisdem characteribus accentibus distinctis utemur.

\Article{3}
\par
Concipiatur planum axi coordinatarum $x$ normale, ita tamen, ut si ipsius aequatio exhibeatur per $x=\alpha$, $\alpha$ sit minor quam valor minimus coordinatae $x$ in superficie corporis. Corpus in hoc planum proiectum figuram finitam ibi designabit, quam in elementa infinita $\mathrm{d}\Sigma$ dispertitam supponemus. In elementi $\mathrm{d}\Sigma$ puncto $\Pi$ erigatur perpendiculum (sive axi coordinatarum $x$ parallelum), quod secet corpus in punctis $P',P'',P'''$ etc.: horum punctorum multitudo manifesto erit par. Erigantur etiam perpendicula ad planum in singulis punctis circumferentiae elementi $\mathrm{d}\Sigma$, quae formabunt superficiem cylindricam sensu latiori, atque e superficie corporis elementa $\mathrm{d}s',\mathrm{d}s'',\mathrm{d}s'''$ etc. rescindent. Elementum $\mathrm{d}\Sigma$ erit proiectio singulorum elementorum $\mathrm{d}s',\mathrm{d}s'',\mathrm{d}s'''$ etc., unde patet esse $\mathrm{d}\Sigma=\pm\mathrm{d}s'.\cos QX'=\pm\mathrm{d}s''.\cos QX''=\pm\mathrm{d}s'''.\cos QX'''$ etc., signo superiori vel inferiori valente, prout cosinus anguli acuti vel obtusi adest. Quoniam vero manifesto perpendiculum in $P'$ corpus ingreditur, in $P''$ e corpore exit, in $P'''$ rursus intrat etc., facile perspicitur, $QX'$ obtusum esse, $QX''$ acutum, $QX'''$ obtusum etc., ita ut habeatur
%
\SourceLeaf{10}
\[
\mathrm{d}\Sigma=-\mathrm{d}s'.\cos QX'=+\mathrm{d}s''.\cos QX''=-\mathrm{d}s'''.\cos QX'''\text{ etc.}
\]
adeoque propter partium multitudinem parem
\[
\mathrm{d}s'.\cos QX'+\mathrm{d}s''.\cos QX''+\mathrm{d}s'''.\cos QX'''+\text{ etc.}=0
\]
\par
Tractando eodem modo omnia reliqua elementa $\mathrm{d}\Sigma$, atque summando, nanciscimur
\par\medskip\Needspace{4\baselineskip}
\begin{center}THEOREMA PRIMUM.\end{center}
\par
\textit{Integrale $\int\mathrm{d}s\cos QX$ per totam corporis superficiem extensum fit $=0$.}
\par
Generalius eodem modo invenitur, integrale
\[
\int(T\cos QX+U\cos QY+V\cos QZ)\mathrm{d}s
\]
evanescere, si $T,U,V$ resp. designent functiones rationales solarum $y,z$ solarum $x,z$ solarumque $x,y$.

\Article{4}
\par
Quum volumina partium cylindri a plano nostro usque ad puncta $P',P'',P'''$ etc resp. sint $=\mathrm{d}\Sigma.(x'-\alpha)$, $\mathrm{d}\Sigma.(x''-\alpha)$, $\mathrm{d}\Sigma.(x'''-\alpha)$ etc., pars voluminis corporis ea, quae intra cylindrum sita est, erit
\[
\begin{aligned}
&=-x'\mathrm{d}\Sigma+x''\mathrm{d}\Sigma-x'''\mathrm{d}\Sigma+\text{ etc.}\\
&=\mathrm{d}s'.x'\cos QX'+\mathrm{d}s''.x''\cos QX''+\mathrm{d}s'''.x'''\cos QX'''+\text{ etc.}
\end{aligned}
\]
unde summando pro omnibus $\mathrm{d}\Sigma$ obtinemus
\par\medskip\Needspace{4\baselineskip}
\begin{center}THEOREMA SECUNDUM.\end{center}
\par
\textit{Volumen integrum corporis exprimitur per integrale $\int\mathrm{d}s.x\cos QX$ per totam superficiem extensum.}
\par
Manifesto idem volumen etiam per $\int\mathrm{d}s.y\cos QY$ vel per $\int\mathrm{d}s.z\cos QZ$ exprimere licebit.

\Article{5}
\par
Concipiatur iam primo cylinder totus materia uniformiter densa repletus, videamusque quantam singula eius elementa attractionem in punctum $M$ exer\SourceLeaf{11}ceant. Dividatur cylinder per plana infinite sibi proxima basique parallela in cylindros elementares, qualium unus, ad punctum cuius coordinatae sunt $\xi,\eta,\zeta$, per $\mathrm{d}\Sigma.\mathrm{d}\xi$ exprimi poterit. Huius distantia a puncto $M$ erit
\[
=\BareRoot{((a-\xi)^2+(b-\eta)^2+(c-\zeta)^2)}=\rho
\]
unde ipsius attractio in punctum $M$ exhiberi poterit per $\mathrm{d}\Sigma.\mathrm{d}\xi.f\rho$, denotante functione $f\rho$ legem attractionis. Quare quum per totum cylindrum sola $\xi$ tamquam variabilis spectanda sit, erit $\rho\mathrm{d}\rho=-(a-\xi)\mathrm{d}\xi$, et proin attractio elementi $=-\frac{\rho f\rho.\mathrm{d}\rho.\mathrm{d}\Sigma}{(a-\xi)}$. Qua resoluta in tres attractiones partiales axibus coordinatarum $x,y,z$ parallelas atque oppositas, prima erit $=-f\rho.\mathrm{d}\rho.\mathrm{d}\Sigma$. Hinc designando integrale $\int f\rho.\mathrm{d}\rho$ per $F\rho$, attractio cylindri a basi $\mathrm{d}\Sigma$ usque ad punctum cuius coordinata prima $=\xi$ in punctum $M$ secundum axem coordinatarum $x$ erit $=-(F\rho-\mathrm{Const.})\mathrm{d}\Sigma=-(F\rho-FR)\mathrm{d}\Sigma$, si $R$ supponitur designare distantiam basis $\mathrm{d}\Sigma$ a puncto $M$. Hinc sequitur, eandem attractionem partialem omnium partium corporis, quae intra cylindrum iacent, fieri
\[
\begin{aligned}
&=(Fr'-Fr''+Fr'''-\text{ etc.})\mathrm{d}\Sigma\\
&=-Fr'.\mathrm{d}s'.\cos QX'-Fr''.\mathrm{d}s''.\cos QX''-Fr'''.\mathrm{d}s'''.\cos QX'''-\text{ etc.}
\end{aligned}
\]
\par
Extendendo haec ratiocinia ad omnia elementa $\mathrm{d}\Sigma$, colligimus
\par\medskip\Needspace{4\baselineskip}
\begin{center}THEOREMA TERTIUM.\end{center}
\par
\textit{Attractio corporis in punctum $M$, axi coordinatarum $x$ parallela atque opposita, exhibetur per integrale $-\int Fr.\mathrm{d}s.\cos QX$ per totam superficiem extensum.}
\par
{\rightskip=0pt plus 3em Prorsus simili modo manifesto attractio secundum duas reliquas directiones principales exprimetur per integralia $-\int Fr.\mathrm{d}s.\cos QY$, $-\int Fr.\mathrm{d}s.\cos QZ$.\par}

\Article{6}
\par
Iam rem alia via aggrediemur. Concipiatur superficies sphaerica radio $=1$ circa centrum $M$ descripta, atque in elementa infinite parva dispertita. Sit $\Pi$ punctum huius superficiei ad spatiolum $\mathrm{d}\Sigma$ in eadem pertinens; ducatur radius $M\Pi$, atque si opus est ultra sphaerae superficiem indefinite producatur. Sint $P',P'',P''$ etc. puncta, in quibus hic radius superficiem corporis nostri deinceps secat, excluso tamen ipso puncto $M$, si forte in ipsa superficie iacet. Horum
%
\SourceLeaf{12}
itaque punctorum multitudo par erit vel impar, prout $M$ situm est extra soliditatem corporis vel intra, patetque casum ubi $M$ in ipsa corporis superficie iacet, annumerari debere vel casui priori vel posteriori, prout radius $M\Pi$ ab initio vel a corporis soliditate recedit, vel eam intrat. Concipiantur porro rectae a $M$ ad peripheriam spatioli $\mathrm{d}\Sigma$ ductae, quae formabunt superficiem conicam (sensu latiori), atque in superficie corporis nostri ad puncta $P',P'',P'''$ etc. resp. spatiola $\mathrm{d}s',\mathrm{d}s'',\mathrm{d}s'''$ etc. definient. Denique describantur per puncta $P',P'',P'''$ etc. portiunculae superficierum sphaericarum e centro $M$ radiis
\[
MP'=r',\quad MP''=r'',\quad MP'''=r'''\text{ etc.}
\]
sintque spatiola, quae conus ex illis exsecat, $\mathrm{d}\sigma',\mathrm{d}\sigma'',\mathrm{d}\sigma'''$ etc. Omnia haec spatiola $\mathrm{d}\Sigma,\mathrm{d}s',\mathrm{d}\sigma'$ etc. tamquam positiva spectabimus. His praemissis habemus
\[
\mathrm{d}\Sigma=\frac{\mathrm{d}\sigma'}{r'r'}=\frac{\mathrm{d}\sigma''}{r''r''}=\frac{\mathrm{d}\sigma'''}{r'''r'''}\text{ etc.}
\]
Spatiolum $\mathrm{d}\sigma'$ considerari potest tamquam proiectio spatioli $\mathrm{d}s'$ in planum, cui recta $P'M$ est normalis. Hinc erit $\mathrm{d}\sigma'=\pm\mathrm{d}s'.\cos MQ'$, signo superiori vel inferiori accepto, prout $MQ'$ acutus est vel obtusus: casus prior locum habet, quoties recta a $P'$ ad $M$ ducta a corpore recedit, i. e. quoties $M$ iacet extra corpus, casus posterior vero, quoties recta $P'M$ in $P'$ corpus intrat, i. e. quoties $M$ iacet intra corpus. Perinde erit $\mathrm{d}\sigma''=\mp\mathrm{d}s''\cos MQ''$, $\mathrm{d}\sigma'''=\pm\mathrm{d}s'''.\cos MQ'''$ etc. unde patet,
\par
I.\quad Si $M$ iaceat extra corpus, haberi
\[
\begin{aligned}
\mathrm{d}s'.\cos MQ'&=+r'r'\mathrm{d}\Sigma\\
\mathrm{d}s''.\cos MQ''&=-r''r''\mathrm{d}\Sigma\\
\mathrm{d}s'''.\cos MQ'''&=+r'''r'''\mathrm{d}\Sigma\\
&\text{etc.}
\end{aligned}
\]
\par
II.\quad Si vero $M$ iaceat intra corpus, fieri
\[
\begin{aligned}
\mathrm{d}s'.\cos MQ'&=-r'r'\mathrm{d}\Sigma\\
\mathrm{d}s''.\cos MQ''&=+r''r''\mathrm{d}\Sigma\\
\mathrm{d}s'''.\cos MQ'''&=-r'''r'''\mathrm{d}\Sigma\\
&\text{etc.}
\end{aligned}
\]
\par
In casu I itaque erit (propter aequationum multitudinem parem)
%
\SourceLeaf{13}
\[
\frac{\mathrm{d}s'.\cos MQ'}{r'r'}+\frac{\mathrm{d}s''.\cos MQ''}{r''r''}+\frac{\mathrm{d}s'''.\cos MQ'''}{r'''r'''}+\text{ etc.}=0
\]
in casu II vero (propter aequationum multitudinem imparem)
\[
\frac{\mathrm{d}s'.\cos MQ'}{r'r'}+\frac{\mathrm{d}s''.\cos MQ''}{r''r''}+\frac{\mathrm{d}s'''.\cos MQ'''}{r'''r'''}+\text{ etc.}=-\mathrm{d}\Sigma
\]
\par
Tractando eodem modo omnia elementa $\mathrm{d}\Sigma$, et summando, ad laevam manifesto habebimus integrale $\int\frac{\mathrm{d}s.\cos MQ}{rr}$ per totam corporis superficiem extensum, ad dextram vero in casu priori $0$, in posteriori aream integram superficiei sphaericae radio $=1$ descriptae negative sumtam, i. e. $-4\pi$, denotante $\pi$ semicircumferentiam circuli, cuius radius $=1$.

De casu, ubi $M$ in ipsa corporis superficie collocatur, seorsim dicendum est. Concipiatur planum tangens superficiem corporis in puncto $M$, quod superficiem sphaericam in duo hemisphaeria aequalia dirimet, alterum ab eadem parte plani, a qua est soliditas corporis in $M$, alterum a parte opposita. Respectu omnium elementorum $\mathrm{d}\Sigma$, quae sunt in hemisphaerio priori, punctum $M$ considerandum erit tamquam punctum internum, pro reliquis tamquam externum. Hinc patet, e summatione omnium
\[
\frac{\mathrm{d}s'.\cos MQ'}{r'r'}+\frac{\mathrm{d}s''.\cos MQ''}{r''r''}+\frac{\mathrm{d}s'''.\cos MQ'''}{r'''r'''}+\text{ etc.}
\]
prodire tantummodo aream dimidiam sphaerae negative sumendam. Ita stabilimus
\par\medskip\Needspace{4\baselineskip}
\begin{center}THEOREMA QUARTUM.\end{center}
\par
\textit{Integrale $\int\frac{\mathrm{d}s.\cos MQ}{rr}$ per totam corporis superficiem extensum fit vel $=0$, vel $=-2\pi$, vel $=-4\pi$, prout $M$ iacet extra corpus, vel in eius superficie, vel intra corpus.}
\par
{\rightskip=0pt plus 1em\noindent\hspace*{\parindent}Ceterum per eadem ratiocinia demonstratur, generaliter integrale $\int\frac{P\mathrm{d}s.\cos MQ}{rr}$ in casu primo evanescere, si $P$ denotet functionem quamcunque rationalem quantitatum $\cos MX$, $\cos MY$, $\cos MZ$.\par}

\Article{7}
\par
Volumen spatii conici a vertice usque ad punctum $P',P'',P'''$ etc. resp. est
\[
=\tfrac13r'\mathrm{d}\sigma',\quad\tfrac13r''\mathrm{d}\sigma'',\quad\tfrac13r'''\mathrm{d}\sigma'''\text{ etc.}
\]
sive
\[
=\pm\tfrac13r'\mathrm{d}s'.\cos MQ',\quad\mp\tfrac13r''\mathrm{d}s''.\cos MQ'',\quad\pm\tfrac13r'''\mathrm{d}s'''.\cos MQ'''\text{ etc.}
\]
%
\SourceLeaf{14}
signis superioribus vel inferioribus valentibus, prout $M$ iacet extra vel intra corpus. In casu priori autem partem soliditatis corporis constituunt partes coni a $P'$ usque ad $P''$, a $P'''$ usque ad $P''''$ etc., in posteriori vero partes coni a $M$ usque ad $P'$, a $P''$ usque ad $P'''$ etc. In utroque igitur casu pars corporis ea, quae iacet intra conum basi $\mathrm{d}\Sigma$ insistentem, fit
\[
=-\tfrac13(r'\mathrm{d}s'.\cos MQ'+r''\mathrm{d}s''.\cos MQ''+r'''\mathrm{d}s'''.\cos MQ'''+\text{ etc.})
\]
Tractando eodem modo cuncta elementa $\mathrm{d}\Sigma$, et summando, obtinemus
\par\medskip\Needspace{4\baselineskip}
\begin{center}THEOREMA QUINTUM.\end{center}
\par
\textit{Volumen corporis integri aequale est integrali $-\tfrac13\int r\mathrm{d}s.\cos MQ$ per totam corporis superficiem extenso.}

\Article{8}
\par
Iam supponamus, corpus esse uniformiter densum, singulaque eius elementa exercere attractionem in punctum $M$ alicui functioni distantiae proportionalem, ita ut denotante $\rho$ distantiam elementi a puncto attracto, attractio exprimatur per elementi volumen multiplicatum in $f\rho$. Concipiatur primo conus noster basi $\mathrm{d}\Sigma$ insistens totus materia plenus, atque per superficies sphaericas infinite sibi proximas e centro $M$ descriptas in elementa infinita dispertitus. Tale elementum, ad sphaeram cuius radius $=\rho$, exprimetur per $\rho\rho\mathrm{d}\rho.\mathrm{d}\Sigma$, adeoque vis, qua agit in $M$, per $\mathrm{d}\Sigma.\rho\rho f\rho.\mathrm{d}\rho$. Denotando itaque integrale $\int\rho\rho f\rho.\mathrm{d}\rho$ per $\Phi\rho$, patet $\mathrm{d}\Sigma.(\Phi\rho-\Phi0)$ exprimere attractionem partis coni a vertice usque ad distantiam $\rho$ in punctum $M$, sive generaliter $\mathrm{d}\Sigma.(\Phi\rho'-\Phi\rho)$ attractionem coni inter distantias a vertice $\rho$ et $\rho'$. Ab omnibus itaque partibus corporis nostri intra conum iacentibus attrahetur punctum $M$ in directione $M\Pi$ vi, quae exprimitur per
\[
\mathrm{d}\Sigma.(-\Phi r'+\Phi r''-\Phi r'''+\text{ etc.})
\]
quoties $M$ iacet extra corpus, vel per
\[
\mathrm{d}\Sigma.(-\Phi0+\Phi r'-\Phi r''+\Phi r'''-\text{ etc.})
\]
quoties $M$ iacet intra corpus, sive
\par
in casu priori per
%
\SourceLeaf{15}
\[
-\frac{\mathrm{d}s'.\Phi r'.\cos MQ'}{r'r'}-\frac{\mathrm{d}s''.\Phi r''.\cos MQ''}{r''r''}-\frac{\mathrm{d}s'''.\Phi r'''.\cos MQ'''}{r'''r'''}-\text{ etc.}
\]
\par
in casu posteriori vero per eandem formulam adiecta parte
\[
-\mathrm{d}\Sigma.\Phi0
\]
\par
Multiplicando hanc expressionem per $\cos MX$, habebimus vim, qua partes corporis intra conum sitae attrahunt punctum in directione axi coordinatarum $x$ parallela atque opposita. Hinc vis, qua corpus integrum agit in eadem directione, exprimetur per integrale $-\int\frac{\mathrm{d}s.\Phi r.\cos MQ.\cos MX}{rr}$, per totam corporis superficiem extensum, siquidem punctum attractum iacet extra corpus, sed adiicere adhuc oportet integrale $-\Phi0.\int\mathrm{d}\Sigma.\cos MX$ per totam superficiem sphaericam extensum, quoties $M$ iacet intra corpus. Nullo porro negotio perspicitur, in casu eo, ubi $M$ iaceat in corporis superficie, adiiciendum quidem esse idem integrale $-\Phi0.\int\mathrm{d}\Sigma.\cos MX$, sed per dimidiam tantummodo sphaerae superficiem extensum, et quidem per hemisphaerium id, quod definitur plano corporis superficiem in $M$ tangente atque ab eadem plani parte iacet, a qua est soliditas corporis in puncto $M$. Ut valorem huius integralis determinemus, concipiamus solidum intra hemisphaerium istud atque planum inclusum. Denotet $\theta$ indefinite angulum inter rectam superficiei huius solidi normalem extrorsumque directam atque rectam axi coordinatarum $x$ parallelam. Hinc per Theorema Primum integrale $\int\mathrm{d}s.\cos\theta$ per \textit{totam} solidi superficiem extensum evanescit, unde si integrale per solam partem planam superficiei extensum supponitur $=J$, integrale per superficiei partem curvam debebit esse $=-J$. Sed in parte curva $\mathrm{d}s$ convenit cum nostro $\mathrm{d}\Sigma$, $\theta$ vero fit $=180^0-MX$. Hinc patet, integrale $-\int\mathrm{d}\Sigma.\cos MX$, per hemisphaerium extensum fieri $=-J$. In parte plana autem superficiei manifesto $\theta$ est constans, atque aequalis valori ipsius $QX$ in puncto $M$, unde $J$ aequalis erit producto cosinus huiusce anguli in aream plani, quae fit $=\pi$. Hinc colligitur, integrale $-\Phi0.\int\mathrm{d}\Sigma.\cos MX$, per hemisphaerium quod supra definivimus extensum, fieri $=-\pi\Phi0.\cos QX$, sumto pro $QX$ valore in puncto $M$. Prorsus eodem modo valor integralis $-\Phi0.\int\mathrm{d}\Sigma.\cos MX$ per hemisphaerium alterum extensum invenitur $=+\pi\Phi0.\cos QX$, unde integrale per totam sphaeram fit $=0$. Ex his omnibus colligimus
%
\SourceLeaf{16}
\par\medskip\Needspace{4\baselineskip}
\centerline{THEOREMA SEXTUM.}\medskip
\par
{\itshape Attractio corporis in punctum $M$, axi coordinatarum $x$ parallela et opposita, exhibetur per integrale
\[
-\int\frac{\mathrm{d}s.\Phi r.\cos MQ.\cos MX}{rr}
\]
per totam superficiem extensum, sive $M$ iaceat extra corpus, sive intra, sed adiecta parte $-\pi\Phi0.\cos QX$, quoties $M$ iacet in ipsa superficie, ubi pro $QX$ accipiendus est valor definitus, quem habet in $M$.}\par
Manifesto vires secundum directiones axibus coordinatarum $y,z$ parallelas atque oppositas perinde exprimentur per integralia
\[
-\int\frac{\mathrm{d}s.\Phi r.\cos MQ.\cos MY}{rr},\quad-\int\frac{\mathrm{d}s.\Phi r.\cos MQ.\cos MZ}{rr}
\]
quibus adiicere oportet $-\pi\Phi0.\cos QY$, $-\pi\Phi0.\cos QZ$ (sumtis pro angulis valoribus definitis in $M$), quoties $M$ iacet in corporis superficie.

Ceterum facile perspicitur, tres vires
\[
-\pi\Phi0.\cos QX,\quad-\pi\Phi0.\cos QY,\quad-\pi\Phi0.\cos QZ
\]
aequivalere unicae $=-\pi\Phi0$ ipsi superficiei normali introrsumque directae.

Manifesto evolutione integralis $-\Phi0.\int\mathrm{d}\Sigma.\cos MX$ supersedere potuissemus, si functio $f$ ita comparata est. ut liceat statuere $\Phi0=0$; sed maluimus disquisitionem omni generalitate persequi. Quoties autem attractio cubo altiorive potestati distantiae inverse proportionalis supponitur, patet, illud non licere, sed necessario fieri $\Phi0=-\infty$, unde sequitur, in tali suppositione punctum in corporis superficie positum vi infinita versus solidum premi.

\Article{9}
\par
Per methodos hactenus explicatas integralia, quae per totum corporis volumen extendi debuissent (integralia tripla). ad talia reduximus, quae tantummodo per corporis superficiem sunt extendenda, et quidem duplici modo. Indoles superficiei exprimitur per aequationem inter coordinatas $x,y,z$, i. e. per aequationem $W=0$, denotante $W$ functionem variabilium $x,y,z$, quam ab omni irrationalitate liberam supponere licet. Prodeat e differentiatione functionis $W$
\[
\mathrm{d}W=T\mathrm{d}x+U\mathrm{d}y+V\mathrm{d}z
\]
%
\SourceLeaf{17}
constatque, $T,U,V$ resp: proportionales esse cosinibus angulorum rectae, quae superficiei normalis est, cum rectis axibus coordinatarum $x,y,z$ parallelis, i. e. angulorum $QX,QY,QZ$. Hinc quidem colligitur, esse
\[
\begin{aligned}
\cos QX&=\frac{\pm T}{\BareRoot{(TT+UU+VV)}}\\
\cos QY&=\frac{\pm U}{\BareRoot{(TT+UU+VV)}}\\
\cos QZ&=\frac{\pm V}{\BareRoot{(TT+UU+VV)}}
\end{aligned}
\]
sed ambiguum manet, utrum signa superiora, an inferiora adoptare oporteat. Quod ut decidamus, capiamus in recta $PQ$ superficiei in $P$ normali \textit{extrorsumque} directa punctum $P'$ ipsi $P$ infinite proximum, sitque distantia $PP'=\mathrm{d}w$. Erunt itaque coordinatae puncti $P'$ resp.
\[
\begin{aligned}
x+\mathrm{d}w.\cos QX&=x+\mathrm{d}x\\
y+\mathrm{d}w.\cos QY&=y+\mathrm{d}y\\
z+\mathrm{d}w.\cos QZ&=z+\mathrm{d}z
\end{aligned}
\]
adeoque incrementum valoris functionis $W$ inde a puncto $P$ (ubi est $=0$) usque ad punctum $P'$
\[
\begin{aligned}
&=\mathrm{d}w.(T\cos QX+U\cos QY+V\cos QZ)\\
&=\pm\mathrm{d}w.\BareRoot{(TT+UU+VV)}
\end{aligned}
\]
Hinc patet, signa superiora valere, si recedendo a corporis soliditate functio $W$ nanciscitur valorem positivum, et proin negativum ingrediendo corporis soliditatem, contra signa inferiora valere in casu opposito. Revera quum superficies nostra tum corporis soliditatem a reliquo spatio vacuo separet, tum spatii partes eas, ubi $W$ positivum valorem obtinet, ab iis, ubi valor functionis $W$ fit negativus, generaliter loquendo \textit{vel} extra corpus valor functionis $W$ positivus erit, intra negativus, in quo casu signa superiora accipienda erunt, \textit{vel} functio $W$ negativa erit extra, positiva intra corpus, in quo casu signa inferiora valebunt.

Cosinus angulorum reliquorum, quibus in formulis nostris opus est, adhuc facilius evolvuntur. Habemus scilicet
\[
\begin{aligned}
a&=x+r\cos MX\\
b&=y+r\sin MY\\
c&=z+r\sin MZ
\end{aligned}
\]
%
\SourceLeaf{18}
unde $r=\BareRoot{((a-x)^2+(b-y)^2+(c-z)^2)}$
\[
\begin{aligned}
\cos MX&=\frac{a-x}{r}\\
\cos MY&=\frac{b-y}{r}\\
\cos MZ&=\frac{c-z}{r}
\end{aligned}
\]
denique per theorema satis notum fit
\[
\cos MQ=\cos MX.\cos QX+\cos MY.\cos QY+\cos MZ.\cos QZ
\]
sive
\[
\cos MQ=\pm\frac{T(a-x)+U(b-y)+V(c-z)}{r\BareRoot{(TT+UU+VV)}}
\]

\Article{10}
\par
Iam ut integratio expressionum differentialium per totam superficiem absolvi possit, has expressiones ita transmutare oportet, ut duas tantummodo variabiles contineant. Hoc fieri quidem potest eliminando unam e variabilibus $x,y,z$ adiumento aequationis $W=0$: sed plerumque hoc modo formulae minus tractabiles prodeunt. Praestat itaque, duas novas indeterminatas $p,q$ introducere, ita ut tum $x$, tum $y$, tum $z$ tamquam functiones harum indeterminatarum considerare oporteat.

\begingroup\rightskip=0pt plus 1em
Simulac igitur ipsis $p,q$ valores determinati tribuuntur, etiam $x,y,z$ determinatae erunt, i. e. illis punctum determinatum in corporis superficie respondebit. Haec mutua correlatio clarius ob oculos ponetur, si planum indefinitum concipiamus, cuius singula puncta per coordinatas rectangulares $p,q$ exhibeantur. Cuivis itaque puncto plani respondebit punctum in superficie corporis et quidem unicum tantum, si res ita instructa est, ut $x,y,z$ sint functiones uniformes indeterminatarum $p,q$. Quodsi vice versa etiam per $x,y,z$ plene et absque ambiguitate determinantur $p$ et $q$, manifesto cuivis puncto superficiei corporis unicum tantum plani punctum respondebit, planumque in hoc casu undique in infinitum porrigi debet, quo integram corporis superficiem exhauriat. Alioquin autem plani partem tantummodo considerare oportebit, limitibus finitis vel infinitis descriptam, quae corporis superficiem quasi repraesentabit. Concipiatur planum per infinitas rectas tum lineae abscissarum parallelas tum ipsi normales
%
\SourceLeaf{19}
in elementa rectangula divisum: huiusmodi elementum, inter puncta quorum coordinatae sunt
\[
\begin{array}{ll}
p,&q\\
p+\mathrm{d}p,&q\\
p,&q+\mathrm{d}q\\
p+\mathrm{d}p,&q+\mathrm{d}q
\end{array}
\]
contentum, erit $=\mathrm{d}p.\mathrm{d}q$, respondebitque elemento parallelogrammatico in superficie corporis contento inter quatuor puncta, quorum coordinatae resp. erunt
\[
\begin{array}{rlll}
\mathrm{I.}&x,&y,&z\\
\mathrm{II.}&x+\lambda\mathrm{d}p,&y+\mu\mathrm{d}p,&z+\nu\mathrm{d}p\\
\mathrm{III.}&x+\lambda'\mathrm{d}q,&y+\mu'\mathrm{d}q,&z+\nu'\mathrm{d}q\\
\mathrm{IV.}&x+\lambda\mathrm{d}p+\lambda'\mathrm{d}q,&y+\mu\mathrm{d}p+\mu'\mathrm{d}q,&z+\nu\mathrm{d}p+\nu'\mathrm{d}q
\end{array}
\]
si supponimus, esse
\[
\begin{aligned}
\mathrm{d}x&=\lambda\mathrm{d}p+\lambda'\mathrm{d}q\\
\mathrm{d}y&=\mu\mathrm{d}p+\mu'\mathrm{d}q\\
\mathrm{d}z&=\nu\mathrm{d}p+\nu'\mathrm{d}q
\end{aligned}
\]
Proiectiones huius areae, quam statuimus $=\mathrm{d}s$, in tria plana axibus coordinatarum $x,y,z$ normalia, facile inveniuntur resp. $=$
\[
\begin{aligned}
&\pm(\mu\nu'-\nu\mu')\mathrm{d}p.\mathrm{d}q\\
&\pm(\nu\lambda'-\lambda\nu')\mathrm{d}p.\mathrm{d}q\\
&\pm(\lambda\mu'-\mu\lambda')\mathrm{d}p.\mathrm{d}q
\end{aligned}
\]
unde per theorema satis notum ipsa elementi area erit
\[
=\mathrm{d}p.\mathrm{d}q.\BareRoot{((\mu\nu'-\nu\mu')^2+(\nu\lambda'-\lambda\nu')^2+(\lambda\mu'-\mu\lambda')^2)}
\]
\par\endgroup
\par
Hinc patet, singula integralia in sex nostris theorematibus prolata, ad formam talem reduci $\int S\mathrm{d}p.\mathrm{d}q$, ubi $S$ vel explicite vel implicite sit functio duarum indeterminatarum $p,q$, integrationemque vel per totum planum infinitum extendendam esse, vel per eam plani partem, quae superficiem integram corporis nostri quasi repraesentat. Integratio ipsa autem modo his modo illis artificiis absolvetur, de quibus regulae generales dari nequeunt.
%
\SourceLeaf{20}
\par
Ceterum adhuc observamus, quum substitutis pro $x,y,z$ valoribus per $p,q$ expressis, functio $W$ necessario fieri debeat identice $=0$, etiam identice i. e. independenter a valoribus ipsarum $\mathrm{d}p,\mathrm{d}q$ fieri debere
\[
0=(\lambda T+\mu U+\nu V)\mathrm{d}p+(\lambda'T+\mu'U+\nu'V)\mathrm{d}q
\]
sive haberi
\[
\begin{aligned}
\lambda T+\mu U+\nu V&=0\\
\lambda'T+\mu'U+\nu'V&=0
\end{aligned}
\]
Hinc sequitur, quantitates $\mu\nu'-\nu\mu'$, $\nu\lambda'-\lambda\nu'$, $\lambda\mu'-\mu\lambda'$ resp. ipsis $T,U,V$, sive cosinibus angulorum $QX,QY,QZ$ proportionales evadere, quod iam e supra dictis, sed remanente signorum ambiguitate, colligere licuerat.

\Article{11}
\par
Ab his disquisitionibus generalibus ad corpora sphaeroidica elliptica descendimus, quorum caussa illae fuerant susceptae. Initio abscissarum in corporis centro sumto, semiaxibusque per $A,B,C$ designatis, aequatio superficiei erit
\[
\frac{xx}{AA}+\frac{yy}{BB}+\frac{zz}{CC}=1
\]
\par
Statuemus itaque $W=\frac{xx}{AA}+\frac{yy}{BB}+\frac{zz}{CC}-1$, unde patet, pro omnibus punctis intra corpus $W$ obtinere valores negativos, positivos autem pro omnibus punctis extra corpus. Porro erit $T=\frac{2x}{AA}$, $U=\frac{2y}{BB}$, $V=\frac{2z}{CC}$; statuendo itaque
\[
\BareRoot{(\frac{xx}{A^4}+\frac{yy}{B^4}+\frac{zz}{C^4})}=\psi
\]
erit
\[
\cos QX=\frac{x}{\psi AA},\quad\cos QY=\frac{y}{\psi BB},\quad\cos QZ=\frac{z}{\psi CC}
\]
\[
\cos QM=\frac{1}{\psi r}(\frac{(a-x)x}{AA}+\frac{(b-y)y}{BB}+\frac{(c-z)z}{CC})
\]

\Article{12}
\par
Iam introducamus duas indeterminatas $p,q$ tales ut fiat
\[
\begin{aligned}
x&=A\cos p\\
y&=B\sin p.\cos q\\
z&=C\sin p.\sin q
\end{aligned}
\]
%
\SourceLeaf{21}
\par
Facile perspicietur, totam sphaeroidis superficiem sic exhauriri, si $p$ extendatur a $0$ usque ad $180^0$, $q$ vero a $0$ usque ad $360^0$. Porro habebimus
\[
\begin{aligned}
\lambda&=-A\sin p, &\quad\lambda'&=0\\
\mu&=B\cos p.\cos q, &\quad\mu'&=-B\sin p.\sin q\\
\nu&=C\cos p.\sin q, &\quad\nu'&=C\sin p.\cos q
\end{aligned}
\]
\[
\begin{aligned}
\mu\nu'-\nu\mu'&=BC\cos p.\sin p=ABC\sin p.\frac{x}{AA}\\
\nu\lambda'-\lambda\nu'&=AC\sin p^2.\cos q=ABC\sin p.\frac{y}{BB}\\
\lambda\mu'-\mu\lambda'&=AB\sin p^2.\sin q=ABC\sin p.\frac{z}{CC}
\end{aligned}
\]
\par
Hinc quoniam $\sin p$ intra limites, quos hic consideramus, ubique fit quantitas positiva, statuere oportet
\[
\mathrm{d}s=\mathrm{d}p.\mathrm{d}q.ABC.\psi.\sin p
\]
\par
Applicando has formulas ad theorema secundum, fit corporis volumen seu (statuendo densitatem $=1$) massa
\[
=\int\!\int\mathrm{d}p.\mathrm{d}q.ABC.\cos p^2.\sin p
\]
sive integrando primo secundum $q$
\[
=2\pi\int\mathrm{d}p.ABC.\cos p^2.\sin p=\tfrac12\pi ABC\int\mathrm{d}p.(\sin p+\sin3p)
\]
quod integrale a $p=0$ usque ad $p=180^0$ est extendendum. Hinc provenit $\tfrac43\pi ABC$, uti aliunde constat.

\Article{13}
\par
Ad determinandam attractionem, quam sphaerois exercet in punctum quodcunque, si attractio cuiusvis elementi quadrato distantiae a puncto attracto reciproce proportionalis supponitur, habemus $fr=\frac{1}{rr}$, $Fr=-\frac{1}{r}$, $\Phi r=r$. Sit attractio sphaeroidis integri secundum directionem axi coordinatarum $x$ parallelam atque oppositam $=X$, statuaturque $X=ABC\xi$. Erit itaque, per theorema tertium,
\[
X=\int\!\int\mathrm{d}p.\mathrm{d}q\frac{BCx\sin p}{rA}=\int\!\int\mathrm{d}p.\mathrm{d}q\frac{BC\cos p.\sin p}{r}
\]
adeoque
%
\SourceLeaf{22}
\[
[1]\qquad \xi=\int\!\int\frac{\mathrm{d}p.\mathrm{d}q.\cos p.\sin p}{Ar}
\]
\par
Perinde obtinemus, per theorema sextum
\[
\begin{aligned}
[2]\qquad \xi&=-\int\!\int\frac{\mathrm{d}p.\mathrm{d}q.\sin p}{r^3}.(a-x)\bigl(\frac{(a-x)x}{AA}+\frac{(b-y)y}{BB}+\frac{(c-z)z}{CC}\bigr)
\end{aligned}
\]
\par
Denique theorema quartum nobis suppeditat
\[
\begin{aligned}
[3]\qquad &\int\!\int\frac{\mathrm{d}p.\mathrm{d}q.\sin p}{r^3}\bigl(\frac{(a-x)x}{AA}+\frac{(b-y)y}{BB}+\frac{(c-z)z}{CC}\bigr)=0\\
&\hspace{6em}\text{vel }=-\frac{4\pi}{ABC}
\end{aligned}
\]
prout punctum $M$ iacet vel extra corpus, vel intra corpus.

Iam quantitates $A,B,C$ tamquam valores particulares trium variabilium $\alpha,\beta,\gamma$ consideramus, ita comparatarum. ut $\alpha\alpha-\beta\beta$, $\alpha\alpha-\gamma\gamma$ sint constantes. Ita $\xi$ spectari poterit tamquam functio variabilium $\alpha,\beta,\gamma$ seu potius unius ex ipsis: variationes simultaneas quantitatum $\xi,\alpha,\beta,\gamma$ per characteristicam $\delta$ distinguemus. Facile concluditur ex aequatione $[1]$, crescentibus $\alpha,\beta,\gamma$ in infinitum, $\xi$ ultra omnes limites decrescere, quum manifesto vel valor minimus ipsius $r$ ultra omnes limites crescat. Statuere itaque oportet $\xi=0$ pro $\alpha=\infty$. Differentiando aequationem $[1]$ ita exhibitam
\[
\alpha\xi=\int\!\int\frac{\mathrm{d}p.\mathrm{d}q.\cos p.\sin p}{r}
\]
secundum characteristicam $\delta$, prodit
\[
\alpha\delta\xi+\xi\delta\alpha=-\int\!\int\frac{\mathrm{d}p.\mathrm{d}q.\cos p.\sin p.\delta r}{rr}
\]
Sed habemus
\[
\begin{aligned}
r\delta r&=-(a-x)\delta x-(b-y)\delta y-(c-z)\delta z\\
&=-(a-x)\cos p.\delta\alpha-(b-y)\sin p.\cos q.\delta\beta-(c-z)\sin p\sin q.\delta\gamma\\
&=-(a-x)x.\frac{\delta\alpha}{\alpha}-(b-y)y.\frac{\delta\beta}{\beta}-(c-z)z.\frac{\delta\gamma}{\gamma}\\
&=-\alpha\delta\alpha.\bigl(\frac{(a-x)x}{\alpha\alpha}+\frac{(b-y)y}{\beta\beta}+\frac{(c-z)z}{\gamma\gamma}\bigr)
\end{aligned}
\]
(propter $\alpha\delta\alpha-\beta\delta\beta=0$, $\alpha\delta\alpha-\gamma\delta\gamma=0$): hinc fit
\[
\alpha\delta\xi+\xi\delta\alpha=\delta\alpha.\int\!\int\frac{\mathrm{d}p.\mathrm{d}q.x\sin p}{r^3}\bigl(\frac{(a-x)x}{\alpha\alpha}+\frac{(b-y)y}{\beta\beta}+\frac{(c-z)z}{\gamma\gamma}\bigr)
\]
\par
Hinc subtrahendo aequationem $[2]$, in $\delta\alpha$ multiplicatam, postquam $A,B,C$ in $\alpha,\beta,\gamma$ mutatae sunt, fit
%
\SourceLeaf{23}
\[
\alpha\delta\xi=\delta\alpha.\int\!\int\frac{\mathrm{d}p.\mathrm{d}q.a\sin p}{r^3}\bigl(\frac{(a-x)x}{\alpha\alpha}+\frac{(b-y)y}{\beta\beta}+\frac{(c-z)z}{\gamma\gamma}\bigr)
\]
Huius aequationis pars ad dextram per aequ. $[3]$ fit vel $=0$ vel $=-\frac{4\pi a\delta\alpha}{\alpha\beta\gamma}$, prout $M$ iacet extra vel intra corpus, ita ut fiat in casu priori
\[
[4]\qquad\delta\xi=0
\]
in posteriori autem
\[
[5]\qquad\delta\xi=-\frac{4\pi a\delta\alpha}{\alpha\alpha\beta\gamma}
\]
\par
Aequatio $[4]$ protinus ostendit, $\xi$ esse constantem, sive attractionem $X$ massae proportionalem pro omnibus ellipsoidibus, in quibus $\alpha\alpha-\beta\beta$, $\alpha\alpha-\gamma\gamma$ sint quantitates constantes, i. e., quarum tres sectiones principales sint ellipses ex iisdem focis descriptae, quamdiu punctum attractum extra sphaeroidem iaceat. Quam conclusionem, quum omni rigore vera sit, quantumvis proxime sphaeroidis superficies ad punctum attractum accedat, necessario etiam ad sphaeroidem ipsam extendere licebit, cuius superficies per ipsum punctum attractum transit.

Problema itaque de attractione sphaeroidis in punctum quodcunque externum determinanda, reducitur ad duo alia problemata, scilicet primo ad determinationem dimensionum alius sphaeroidis ex iisdem quibus sphaerois proposita focis descriptae punctumque attractum transeuntis, secundo ad problema de attractione sphaeroidis in punctum in ipsius superficie positum. Problema prius pendet a solutione aequationis cubicae, quam semper radicem realem unicam involvere facile demonstratur, cuique hic immorari superfluum videtur. Ut vero problema alterum solvamus, consideremus casum alterum, ubi punctum attractum iacet intra corpus. Quum sit $\beta\beta=\alpha\alpha+BB-AA$, $\gamma\gamma=\alpha\alpha+CC-AA$, substituemus hos valores in aequatione $5$, simulque faciemus $\frac{A}{\alpha}=t$. Hinc emergit
\[
\delta\xi=\frac{4a\pi tt\delta t}{A^3\BareRoot{((1-(1-\frac{BB}{AA})tt)(1-(1-\frac{CC}{AA})tt)}}
\]
sive restituendo characteristicam $\mathrm{d}$, et integrando
\[
\xi=\frac{4a\pi}{A^3}\int\frac{tt\mathrm{d}t}{\BareRoot{((1-(1-\frac{BB}{AA})tt)(1-(1-\frac{CC}{AA})tt)}}
\]
quod integrale ita sumendum est, ut evanescat pro $t=0$, ac dein, pro sphaeroide determinata, cuius semiaxes sunt $A,B,C$, extendendum usque ad $t=1$. Habemus itaque
%
\SourceLeaf{24}
\[
[6]\qquad X=\frac{4a\pi BC}{AA}\int\frac{tt\mathrm{d}t}{\BareRoot{((1-(1-\frac{BB}{AA})tt)(1-(1-\frac{CC}{AA})tt)}}
\]
integratione a $t=0$ usque ad $t=1$ extensa. Manifesto attractiones axibus coordinatarum $y,z$ parallelae hinc sponte derivantur, si $a,A$ cum $b,B$ vel cum $c,C$ permutantur.

Haec itaque formula suppeditat attractionem omnium punctorum intra sphaeroidem, et quum rigorose sit vera, quantumvis proximum sit punctum attractum ipsi sphaeroidis superficiei, etiam usque ad puncta in superficie posita valebit. Ad quam quum attractio punctorum externorum iam reducta sit, problema iam complete est solutum.

Aequatio $[6]$ praeterea docet, pro puncto interno attractionem omnium sphaeroidum similium similiterque positarum prorsus identicam esse. Quodsi itaque huiusmodi sphaerois in plura strata divisa concipiatur, quorum superficies internae et externae superficiei sphaeroidis sint similes similiterque positae, manifesto singula strata punctum attractum circumvolventia ad attractionem in hoc punctum nihil conferent, ita ut tantummodo restet attractio nuclei interioris. cuius superficies per ipsum punctum transit.

\Article{14}
\par
De ipsa integratione formulae $[6]$ non opus est prolixe disserere. Constat scilicet, eam a transcendentibus pendere, circulo logarithmisque altioribus, si omnes $A,B,C$ sint inaequales: in hoc itaque casu ad series confugiemus, quae tanto citius convergent, quo minus sphaerois a sphaera discrepat. Si vero duae quantitatum $A,B,C$ sunt aequales,, e. g. $A=B$, in quo casu sphaerois orta erit per revolutionem circa axem $=2C$, erit
\[
\begin{aligned}
X&=\frac{4\pi aC}{A}\int\frac{tt\mathrm{d}t}{\BareRoot{(1-(1-\frac{CC}{AA})tt)}}\\
&=\frac{2\pi a\cos\varphi}{\sin\varphi^3}(\varphi-\tfrac12\sin2\varphi)
\end{aligned}
\]
statuendo $\frac{C}{A}=\cos\varphi$, vel $\BareRoot{(1-\frac{CC}{AA})}=\sin\varphi$, si $C<A$, aut
\[
X=\frac{2\pi aCC}{CC-AA}-\frac{2\pi aAAC}{(CC-AA)^{\frac32}}\log\frac{C+\BareRoot{(CC-AA)}}{A}
\]
si $C>A$.
%
\SourceLeaf{25}
\par
Attractio in directione coordinatis $y$ parallela et opposita, prodit mutando in his formulis $a$ in $b$, unde patet, has duas vires aequivalere unicae, cuius directio axi $2C$ normalis est, cuiusque intensitas invenitur, si in formula modo tradita $a$ in distantiam puncti attracti ab hoc axe mutatur.

Attractio denique in directione coordinatis $z$ parallela et opposita i. e. ad aequatorem normali, fit in casu, ubi $B=A$,
\[
=\frac{4\pi cAA}{CC}\int\frac{tt\mathrm{d}t}{1-(1-\frac{AA}{CC})tt}
\]
unde eruitur, si $C<A$, ponendo ut supra $\frac{C}{A}=\cos\varphi$,
\[
=\frac{4\pi c\cos\varphi}{\sin\varphi^3}(\operatorname{tang}\varphi-\varphi)
\]
si vero $C>A$, prodit
\[
\frac{4\pi cAAC}{(CC-AA)^{\frac32}}\log\frac{C+\BareRoot{(CC-AA)}}{A}-\frac{4\pi cAA}{CC-AA}
\]
Tandem, si omnes tres $A,B,C$ sunt aequales, i. e. si corpus est sphaera, attractiones secundum tres directiones principales fiunt
\[
\tfrac43\pi a,\quad\tfrac43\pi b,\quad\tfrac43\pi c
\]
i. e. identicae cum iis, quas nucleus sphaericus, in cuius superficie punctum attractum iacet, exerceret, si ipsius massa in centro esset concentrata. Hinc etiam sponte sequitur, puncta \textit{externa} a sphaera perinde attrahi, ac si eius massa tota esset in centro, uti \textsc{Newton} primus docuerat.

\par\bigskip\Needspace{6\baselineskip}
\pdfbookmark[1]{Additamentum}{orig-attractionis-additamentum}
\centerline{ADDITAMENTUM.}\medskip
\par
Postquam haecce iam perscripta essent, innotuit, indicante ill. \textsc{Laplace}, commentatio egregia cl. \textsc{Ivory} in \textit{Philosophical Transactions} ad A.~1809; ubi idem argumentum per methodum ab iis, quibus usi erant ill. \textsc{Laplace} et \textsc{Legendre}, prorsus diversam tractatur. Summa elegantia ille geometra attractionem puncti externi ad attractionem puncti interni reducere docuit, i. e. problematis partem, quae semper pro difficiliori habita est, ad faciliorem. Methodus autem, per quam
%
\SourceLeaf{26}
hanc alteram partem tractavit, longe magis complicata est, partimque perinde ut methodus, qua ill. \textsc{Laplace} pro punctis externis usus erat, considerationi serierum infinitarum non semper convergentium innititur, quam utique evitare licuisset. Ceterum haec solutio clar. \textsc{Ivory}, quae obiter spectata quandam similitudinis speciem cum nostra prae se ferre videri posset, propius examinata principiis \textit{omnino diversis} inniti invenietur, nec fere quidquam utrique solutioni commune est, nisi usus indeterminatarum a nobis per $p,q$ denotatarum.
%
\clearpage
\thispagestyle{empty}\SourceLeaf{27}
\pdfbookmark[0]{Über ein neues allgemeines Grundgesetz der Mechanik. Titel}{orig-mechanik-title}\hypertarget{orig-mechanik-title}{}\zlabel{orig-mechanik-title}
\begin{center}
\vspace*{1.2in}
{\large ÜBER EIN NEUES\par}
\bigskip
{\Large ALLGEMEINES GRUNDGESETZ\par}
\bigskip
{\Large DER MECHANIK.\par}
\vfill
\rule{.8\textwidth}{.3pt}\par
\medskip
{\small Journal für die reine und angew. Mathematik herausg. v. \textsc{Crelle}. Band \textsc{iv}.\par}
\smallskip
1829.\par
\medskip
\rule{.8\textwidth}{.3pt}\par
\end{center}
\clearpage
%
\SourceLeaf{29}
\fancyhead[L]{\small ALLGEMEINES GRUNDGESETZ DER MECHANIK.}
\pdfbookmark[0]{Über ein neues allgemeines Grundgesetz der Mechanik}{orig-mechanik}\hypertarget{orig-mechanik}{}\zlabel{orig-mechanik}
\begin{center}
ÜBER EIN NEUES\par
\bigskip
ALLGEMEINES GRUNDGESETZ DER MECHANIK.\par
\medskip
\rule{.16\textwidth}{.3pt}
\end{center}
\expandafter\def\csname HistoricalNoteText2\endcsname{Es sei mir jedoch hier die Bemerkung erlaubt, dass ich die Art, wie ein anderer grosser Geometer versucht hat, \textsc{Huyghens} Gesetz für die ausserordentliche Brechung des Lichts in Krystallen von doppelter Brechung, vermittelst des Grundsatzes der kleinsten Wirkung zu beweisen, nicht befriedigend finde. In der That ist die Zulässigkeit dieses Grundsatzes wesentlich von dem der Erhaltung der lebendigen Kräfte abhängig, nach welchem die Geschwindigkeiten der bewegten materiellen Punkte bloss durch ihre Plätze bedingt werden, ohne dass die Richtung der Bewegung Einfluss darauf haben kann, was doch in dem erwähnten Versuch vorausgesetzt wird. Es scheint mir, dass im Emanationssystem alle Bemühungen, die Erscheinungen der doppelten Brechung an die allgemeinen dynamischen Gesetze anzuknüpfen, so lange erfolglos bleiben müssen, als man die Lichttheilchen bloss wie Punkte betrachtet.}
\par
Bekanntlich verwandelt das Princip der virtuellen Geschwindigkeiten die ganze Statik in eine mathematische Aufgabe, und durch \textsc{Dalembert}’s Princip für die Dynamik ist diese wiederum auf die Statik zurückgeführt. Es liegt daher in der Natur der Sache, dass es kein neues Grundprincip für die Bewegungs- und Gleichgewichts-Lehre geben \textit{kann}, welches der Materie nach nicht in jenen beiden schon enthalten und aus ihnen abzuleiten wäre. Inzwischen scheint doch wegen dieses Umstandes noch nicht jedes neue Princip werthlos zu werden. Es wird allezeit interessant und lehrreich bleiben, den Naturgesetzen einen neuen vortheilhaften Gesichtspunkt abzugewinnen, sei es, dass man aus demselben diese oder jene einzelne Aufgabe leichter auflösen könne, oder dass sich aus ihm eine besondere Angemessenheit offenbare. Der grosse Geometer, der das Gebäude der Mechanik auf dem Grunde des Princips der virtuellen Geschwindigkeiten auf eine so glänzende Art aufgeführt hat, hat es nicht verschmäht, \textsc{Maupertuis} Princip der kleinsten Wirkung zu grösserer Bestimmtheit und Allgemeinheit zu erheben, ein Princip, dessen man sich zuweilen mit vielem Vortheil bedienen kann\HistoricalNote{2}.
%
\par\SourceLeaf{30}
{\rightskip=0pt plus 1em Der eigenthümliche Charakter des Princips der virtuellen Geschwin\-digkeiten besteht darin, dass es eine allgemeine Formel zur Auflösung aller statischen Aufgaben, und so der Stellvertreter aller andern Principe ist, ohne jedoch das Creditiv dazu so unmittelbar aufzuweisen, dass es sich, so wie es nur ausgesprochen wird, schon von selbst als plausibel empföhle.\par}

In \textit{dieser} Beziehung scheint das Princip, welches ich hier aufstellen werde, den Vorzug zu haben: es hat aber auch noch den zweiten, dass es das Gesetz der Bewegung und der Ruhe auf ganz gleiche Art in grösster Allgemeinheit umfasst. So sehr es in der Ordnung ist, dass bei der allmäligen Ausbildung der Wissenschaft und bei der Belehrung des Individuum das Leichtere dem Schwereren, das Einfachere dem Verwickeltern, das Besondere dem Allgemeinen vorangeht, so fordert doch der Geist, einmal auf dem höhern Standpunkte angelangt, den umgekehrten Gang, wobei die ganze Statik nur als ein ganz specieller Fall der Mechanik erscheine. Selbst der oben erwähnte Geometer scheint darauf Werth zu legen, indem er als einen Vorzug des Princips der kleinsten Wirkung ansieht, dass es das Gleichgewicht und die Bewegung zugleich umfasse, wenn man jenes so ausdrücke, dass die lebendigen Kräfte bei beiden Kleinste seien, eine Bemerkung, die doch mehr witzig als wahr zu sein scheint, da das Minimum in beiden Fällen in ganz verschiedener Beziehung Statt findet.

Das neue Princip ist nun folgendes:

\textit{Die Bewegung eines Systems materieller, auf was immer für eine Art unter sich verknüpfter Punkte, deren Bewegungen zugleich an was immer für äussere Beschränkungen gebunden sind, geschieht in jedem Augenblick in möglich grösster Übereinstimmung mit der freien Bewegung, oder unter möglich kleinstem Zwange, indem man als Maass des Zwanges, den das ganze System in jedem Zeittheilchen erleidet, die Summe der Producte aus dem Quadrate der Ablenkung jedes Punkts von seiner freien Bewegung in seine Masse betrachtet.}

Es seien $m,m',m''$ u. s. w. die Massen der Punkte; $a,a',a''$ u. s. w. ihre Plätze zur Zeit $t$; $b,b',b''$ u. s. w. die Plätze, welche sie, nach dem unendlich
%
\SourceLeaf{31}kleinen Zeittheilchen $\mathrm{d}t$, in Folge der während dieser Zeit auf sie wirkenden Kräfte und der zur Zeit $t$ erlangten Geschwindigkeiten und Richtungen, einnehmen würden, falls sie alle vollkommen frei wären. Die wirklichen Plätze $c,c',c''$ u. s. w. werden dann diejenigen sein, für welche, unter allen mit den Bedingungen des Systems vereinbaren, $m(bc)^2+m'(b'c')^2+m''(b''c'')^2$ u. s. w. ein Minimum wird.

Das Gleichgewicht ist offenbar nur ein einzelner Fall des allgemeinen Gesetzes, und die Bedingung dafür, dass
\[
m(ab)^2+m'(a'b')^2+m''(a''b'')^2\ \text{u. s. w.}
\]
selbst ein Minimum sei, oder dass das Beharren des Systems im Zustande der Ruhe, der freien Bewegung der einzelnen Punkte näher liege, als jedes mögliche Heraustreten aus demselben.

Die Ableitung unsers Princips aus dem oben angeführten geschieht leicht auf folgende Art.

Die auf den materiellen Punkt $m$ wirkende Kraft ist offenbar zusammengesetzt, erstens aus einer, die, in Verbindung mit der zur Zeit $t$ Statt habenden Geschwindigkeit und Richtung, ihn in der Zeit $\mathrm{d}t$ von $a$ nach $c$ führt, und in einer zweiten, die ihn in derselben Zeit aus der Ruhe in $c$, durch $cb$ führen würde, wenn man den Punkt als frei betrachtet. Dasselbe gilt von den andern Punkten. Nach \textsc{Dalembert}’s Princip müssen demnach die Punkte $m,m',m''$ u. s. w., unter alleiniger Wirkung der zweiten Kräfte, nach $cb,c'b',c''b''$ u. s. w., in den Plätzen $c,c',c''$ u. s. w. vermöge der Bedingungen des Systems, im Gleichgewicht sein.

\expandafter\def\csname HistoricalNoteText3\endcsname{Der gewöhnliche Ausdruck setzt stillschweigend solche Bedingungen voraus, dass die jeder möglichen Bewegung entgegengesetzte gleichfalls möglich sei, wie z. B. dass ein Punkt auf einer bestimmten Fläche zu bleiben genöthigt, dass die Entfernung zweier Punkte von einander unveränderlich sei u. dgl. Allein dies ist eine unnöthige und der Natur nicht immer angemessene Beschränkung. Die Oberfläche eines undurchdringlichen Körpers zwingt einen auf ihr befindlichen materiellen Punkt nicht, auf ihr zu bleiben, sondern verwehrt ihr bloss das Austreten auf die Eine Seite; ein gespannter, nicht ausdehnbarer aber biegsamer Faden zwischen zwei Punkten macht nur die Zunahme, nicht die Abnahme der Entfernung unmöglich u. s. w. Warum wollten wir also das Gesetz der virtuellen Geschwindigkeiten nicht lieber gleich anfangs so ausdrücken, dass es \textit{alle} Fälle umfasst?}
Nach dem Princip der virtuellen Geschwindigkeiten erfordert dies Gleichgewicht, dass die Summe der Producte aus je drei Factoren, nemlich jeder der Massen $m,m',m''$ u. s. w., den Linien $cb,c'b'\ c''b''$ u. s. w., und irgend welchen auf letztere resp. projicirten, vermöge der Bedingungen des Systems möglichen Bewegungen jener Punkte, immer $=0$ sei, wie man es gewöhnlich ausspricht\HistoricalNote{3}
%
\SourceLeaf{32}oder richtiger, dass jene Summe niemals positiv werden könne. Sind daher $\gamma,\gamma',\gamma''$ u. s. w. von $c,c',c''$ u. s. w. verschiedene, aber mit den Bedingungen des Systems verträgliche Plätze; und $\theta,\theta';\theta''$ u. s. w. die Winkel, welche $c\gamma,c'\gamma',c''\gamma''$ u. s. w. mit $cb,c'b',c''b''$ u. s. w. machen, so ist allemal $\Sigma m.cb.c\gamma.\cos\theta$ entweder $0$ oder negativ. Da nun
\[
\gamma b^2=cb^2+c\gamma^2-2cb.c\gamma.\cos\theta
\]
so ist klar, dass
\[
\Sigma m.\gamma b^2-\Sigma m.cb^2=\Sigma m.c\gamma^2-2\Sigma m.cb.c\gamma.\cos\theta
\]
folglich immer positiv sein wird, also $\Sigma m.\gamma b^2$ immer grösser als $\Sigma m.cb^2$, d. i. dass $\Sigma m.cb^2$ ein Minimum sein wird. W. Z. B. W.

Es ist sehr merkwürdig, dass die freien Bewegungen, wenn sie mit den nothwendigen Bedingungen nicht bestehen können, von der Natur gerade auf dieselbe Art modificirt werden, wie der rechnende Mathematiker, nach der Methode der kleinsten Quadrate, Erfahrungen ausgleicht, die sich auf unter einander durch nothwendige Abhängigkeit verknüpfte Grössen beziehen. Diese Analogie liesse sich noch weiter verfolgen, was jedoch gegenwärtig nicht zu meiner Absicht gehört.
\par\medskip\centerline{\rule{.3\textwidth}{.3pt}}
%
\clearpage
\thispagestyle{empty}\SourceLeaf{33}
\pdfbookmark[0]{Principia generalia theoriae figurae fluidorum in statu aequilibrii. Titel}{orig-fluidorum-title}\hypertarget{orig-fluidorum-title}{}\zlabel{orig-fluidorum-title}
\begin{center}
\vspace*{.7in}
{\large PRINCIPIA GENERALIA\par}
\bigskip
{\Large THEORIAE FIGURAE FLUIDORUM\par}
\bigskip
{\Large IN STATU AEQUILIBRII\par}
\vspace{.6in}
{\small AUCTORE\par}
\bigskip
CAROLO FRIDERICO GAUSS\par
\bigskip
{\small SOCIETATI REGIAE SCIENTIARUM TRADITA XXVIII. SEPT. MDCCCXXIX.\par}
\vfill
\rule{.8\textwidth}{.3pt}\par
\medskip
{\small Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol. \textsc{vii}.\par}
Gottingae \textsc{mdcccxxx}.\par
\medskip
\rule{.8\textwidth}{.3pt}\par
\end{center}
\clearpage
%
\SourceLeaf{35}
\fancyhead[L]{\small Principia generalia theoriae figurae fluidorum}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{orig-fluidorum-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\pdfbookmark[0]{Principia generalia theoriae figurae fluidorum in statu aequilibrii}{orig-fluidorum-body}\hypertarget{orig-fluidorum-body}{}\zlabel{orig-fluidorum-body}
\par\medskip
\centerline{PRINCIPIA GENERALIA}
\centerline{THEORIAE FIGURAE FLUIDORUM}
\centerline{IN STATU AEQUILIBRII.}
\medskip
\expandafter\def\csname HistoricalNoteText4\endcsname{Constat, maximam attractionem, quam massa homogenea data in punctum datum secundum illam legem exercere potest, esse ad attractionem, quam eadem massa in figuram sphaericam redacta exercet in punctum in superficie positum, ut $3$ ad $\BareRoot[3]{25}$: posterior vero attractio cum gravitate facile comparatur.}
\expandafter\def\csname HistoricalNoteText5\endcsname{Ita iudicandum de plerisque obloquutionibus in ephemeridibus Ticinensibus (Giornale di fisica etc. T. 9) prolatis, quibus scite respondit clar. \textsc{Petit} in Annales de chimie et de physique T. 4.}
Vires ascensionem vel depressionem fluidorum in tubis capillaribus gubernantes primus acute et accurate enumeravit sagax \textsc{Clairaut}, sed quum legem virium omnino intactam liquerit, nihil fructus ad explicationem mathematicam phaenomenorum ex illa enumeratione nasci potuit. Attractio vulgaris quadrato distantiae reciproce proportionalis, quae omnes motus coelestes tam felici successu explicat, nullius usus est nec in phaenomenis capillaribus, nec in phaenomenis adhaesionis et cohaesionis explicandis; calculus enim recte institutus facile docet, ad normam illius legis attractionem cuiusvis corporis, quocum experimenta instituere licet, i. e. cuius moles respectu totius terrae pro nihilo haberi potest, in punctum ubicunque vel adeo in contactu positum, evanescere respectu gravitatis\HistoricalNote{4}. Recte hinc concluditur, illam attractionis legem in distantiis minimis naturae haud amplius consentaneam esse, sed modificationem quandam postulare, sive quod eodem redit, corporum particulas praeter illam vim attractivam exercere aliam in distantiis minimis tantum conspicuam. Phaenomena omnia conspirant ad arguendum, hancce alteram vis attractivae partem (\textit{attractionem mole\SourceLeaf{36}cularem}), in distantiis vel minimis quas mensurare licet insensibilem esse, dum in distantiis insensibilibus partem priorem (quadrato distantiae reciproce proportionalem) longe superare possit.

Ill. \textsc{Laplace} ab hac unica suppositione circa indolem virium molecularium proficiscens, ceteroqui autem legem diminutionis pro distantiis crescentibus prorsus indeterminatam linquens, primus effectum earum in figuram superficiei fluidorum calculo accurato subiecit, et, stabilita aequatione generali pro figura aequilibrii, non modo phaenomena capillaria proprie sic dicta, sed multa alia his affinia inde explicare conatus est. Hae investigationes, per mirum cum experimentis accuratis consensum ubique confirmatae. inter pulcherrima philosophiae naturalis incrementa, quae illi magno geometrae debemus, referendae, obiectiones autem a quibusdam auctoribus contra illas directae ad maximam partem vel levis vel nullius momenti sunt\HistoricalNote{5}.

In calculis ill. \textsc{Laplace} utique occurrunt quaedam stricto argumentandi modo haud prorsus consentanea. In commentatione priori, \textit{théorie de l’action capillaire}, denotata per $\varphi f$ intensitate attractionis in distantia $f$, integrale $\int\varphi f.\mathrm{d}f$ ab $f=x$ usque ad $f=\infty$ extensum statuitur $=\Pi x$; dein integrale $\int\Pi f.f\mathrm{d}f$ ab $f=x$ usque ad $f=\infty$ extensum, $=\Psi x$; denique valores integralium $2\pi\int\Psi f.\mathrm{d}f$, $2\pi\int\Psi f.f\mathrm{d}f$ ab $f=0$ usque ad $f=\infty$ extensorum statuuntur resp. $=K$, et $=H$, denotante $\pi$ semicircumferentiam circuli pro radio $=1$. Indoles functionis $\varphi f$ prorsus intacta linquitur, dummodo insensibilis sit pro omnibus valoribus sensibilibus ipsius $f$. At ex hac \textit{sola} suppositione neutiquam sequeretur, etiam $\Pi f,\Psi f$ pro valoribus sensibilibus ipsius $f$ necessario insensibiles fieri, neque maiori iure, valores integralium $2\pi\int\Psi f.\mathrm{d}f$, $2\pi\int\Psi f.f\mathrm{d}f$ ab $f=0$ usque ad valorem sensibilem \textit{finitum} ipsius $f$ extensorum insensibiliter differre a $K,H$, uti in commentatione illa legitur; infinite multas enim formas functionis $\varphi f$ imaginari liceret, suppositioni fundamentali satisfacientes, pro quibus hae conclusiones erroneae forent. Quinadeo, si $\varphi f$ attractionem completam exprimere supponitur, revera etiam continebit partem formae $\frac{a}{ff}$, a qua attractio vulgaris pendet; sed etiamsi hic terminus pro insensibili habendus sit, dum di\SourceLeaf{37}mensiones corporum attrahentium, quales in experimentis occurrere possunt, insensibiles sunt prae tota terra, tamen iam secunda integratio, si in infinitum extenderetur, inferret functioni $\Psi f$ terminum infinitum.

At si his hisque similibus quaedam levis incuriae species subesse videtur, certe ad formam disserendi potius quam ad rem ipsam attinet. Apparet enim ex dissertatione secunda, \textit{Supplément à la théorie de l’action capillaire}, ill. \textsc{Laplace} per $\varphi f$ non attractionem completam, sed partem eam tantum, quae attractioni vulgari accedit, tacite subintellexisse; posteriorem autem nullam experimentis nostris modificationem sensibilem afferre posse, facile elucet. Quinadeo addigitat, se functionem $\varphi f$ ad instar exponentialis $e^{-if}$ considerare, denotante $i$ quantitatem permagnam, aut potius $\frac{1}{i}$ lineam perparvam. Sed ne opus quidem est, generalitatem tantopere limitare, quum is, qui rem potius quam verba intuetur, facillime videat, sufficere, si integrationes illae non in infinitum, sed tantummodo usque ad distantiam sensibilem arbitrariam, aut si mavis ad distantiam finitam dimensionibus in experimentis occurrentibus maiorem extendantur.

Alio vero defectu laborat ista theoria longe graviori, et quem quantum scimus eius cavillatores ne animadverterunt quidem. Duabus illa partibus constat. Altera stabilit aequationem generalem pro fluidi superficie libera inter differentialia partialia coordinatarum: pendet haec aequatio a vi attractiva moleculari, quam fluidi particulae in se mutuo exercent, atque haec quidem theoriae pars ita absoluta est, ut nihil essentiale desiderandum restet. Sed talis aequatio inter differentialia partialia (cuius integratio, si in analysis potestate esset, functiones arbitrarias adduceret) non sufficit ad figuram superficiei \textit{ex asse} determinandam, quod fieri nequit, nisi conditio \textit{nova} accedat indolem figurae in limitibus definiens Talem conditionem sistit pars altera theoriae, eam scilicet, ut angulus plani superficiem fluidi liberam in confiniis vasis tangentis (sive exactius, in limite vis sensibilis attractivae parietis vasis) cum plano parietem vasis ibidem tangente \textit{constans} sit, puta per relationem inter intensitates virium molecularium vasis et fluidi determinatus, siquidem continuitas figurae vasis apud confinia superficiei liberae fluidi non interrumpitur. At hancce propositionem cardinalem totius theoriae per calculum demonstrare ne suscepit quidem ill. \textsc{Laplace}; quae enim in dissertatione priori p. 5 huc spectantia afferuntur, argumentationem vagam tantummodo exhi\SourceLeaf{38}bent et quod demonstrandum erat iam supponunt: calculi autem p. 44 sq. suscepti effectu carent. In altera quidem dissertatione ascensus fluidi in tubis capillaribus per methodum aliam tractatur, cuius summa cum methodo priori collata formulam (veram utique) suppeditat pro angulo illo inter plana tangentia. Sed notare oportet, proprie hic iam \textit{supponi} quod angulus sit constans, praetereaque methodum, per se parum satisfacientem, restringi ad casum maxime specialem, ubi vas prismaticum est, parietesque verticales. His perpensis fateri oportet, theoriam ab ill. \textsc{Laplace} propositam etiamnum essentialiter mancam et incompletam esse.

Resumemus itaque ab integro theoriam figurae aequilibrii fluidorum sub actione gravitatis et virium molecularium propriarum et vasis, in quo negotio methodum prorsus diversam e primis dynamicae principiis petitam sequemur, maximamque generalitatem statim ab initio amplectemur. Haec disquisitio perducet ad insigne theorema novum, theoriam completam in unicam formulam simplicissimam contrahens, e quo utraque pars theoriae ill. \textsc{Laplace} sponte demanabit.
\par\medskip\centerline{\rule{.3\textwidth}{.3pt}}

\SourceLeaf{39}\Article{1}
Ad stabiliendam aequationem aequilibrii systematis punctorum physicorum quotcunque, quorum motus conditionibus qualibuscunque adstringuntur, maxime idoneum est principium motuum virtualium, quod sic enunciamus.

Constet systema e punctis physicis $m,m',m''$ etc., in quibus massae per easdem literas denotandae concentratae concipiantur. Sit $P$ una e viribus acceleratricibus in punctum $m$ agentibus, et dum systemati motus qualiscunque infinite parvus cum conditionibus systematis sociabilis (motus virtualis) tribui fingitur, sit $\mathrm{d}p$ motus puncti $m$ in directionem vis $P$ proiectus, i. e. per cosinum anguli, quem facit cum directione vis $P$, multiplicatus; denique sit $\Sigma P\mathrm{d}p$ aggregatum omnium similium productorum respectu omnium virium punctum $m$ sollicitantium. Perinde repraesentet $P'$ indefinite vires punctum $m'$ sollicitantes, atque $\mathrm{d}p'$ motus puncti $m'$ ad singularum directiones proiectos, similiterque de reliquis punctis. Quibus ita intellectis, conditio aequilibrii systematis consistit in eo, ut aggregatum
\[
m\Sigma P\mathrm{d}p+m'\Sigma P'\mathrm{d}p'+m''\Sigma P''\mathrm{d}p''+\ \text{etc.}
\]
pro quocunque motu virtuali fiat $=0$, uti principium motuum virtualium vulgo exprimitur, vel accuratius, in eo, ut illud aggregatum pro nullo motu virtuali adipisci possit valorem positivum.

\Article{2}
Vires hic considerandae ad tria capita reducuntur.

I. Gravitas, cuius intensitatem pro singulis punctis eandem, directiones parallelas supponere licet: illam denotabimus per $g$.

\SourceLeaf{40}II. Vires attractivae, quas puncta $m,m',m''$ etc. a se mutuo experiuntur. Intensitas attractionis functioni distantiae proportionalis sive producto huius functionis per characteristicam $f$ denotandae in massam in puncto attrahente concentratam aequalis supponitur.

III. Vires, quibus puncta $m,m',m''$ etc. ad puncta quotcunque fixa attrahuntur. Pro his viribus simili modo characteristica $F$ distantiae praefigenda utemur, et per $M,M',M''$ etc. tum puncta fixa, tum massas, quae in ipsis concentratae supponuntur, designabimus.

Quodsi iam distantiam inter bina puncta $m,m'$ per hoc signum denotamus $(m,m')$, et perinde per $(m,M)$ distantiam inter puncta $m,M$ etc., nec non per $z,z',z''$ etc. altitudines punctorum $m,m',m''$ etc. supra planum horizontale arbitrarium $H$, has partes complexus $\Sigma P\mathrm{d}p$ habebimus:
\par\begingroup\small
\[
\begin{aligned}
&-g\mathrm{d}z\\
&-m'f(m,m')\mathrm{d}(m,m')-m''f(m,m'')\mathrm{d}(m,m'')-m'''f(m,m''')\mathrm{d}(m,m''')-\ \text{etc.}\\
&-MF(m,M)\mathrm{d}(m,M)-M'F(m,M')\mathrm{d}(m,M')-M''F(m,M'')\mathrm{d}(m,M'')-\ \text{etc.}
\end{aligned}
\]
\endgroup
ubi differentialia $\mathrm{d}(m,m'),\mathrm{d}(m,m'')$ etc. sunt partialia, utpote ad solum motum virtualem puncti $m$ relatae.

Iam introducamus loco functionis $f$ eam, per cuius differentiationem oritur, puta statuatur $-fx.\mathrm{d}x=\mathrm{d}\varphi x$, sive $\int fx.\mathrm{d}x=-\varphi x$. Constans integrationis ad lubitum eligi potest; si placet (et si res fert), ita determinetur, ut fiat $\varphi\infty=0$, in quo casu $\varphi t$ exhibebit integrale $\int fx.\mathrm{d}x$ ab $x=t$ usque ad $x=\infty$ extensum. Prorsus simili modo loco functionis $F$ introducatur alia $\Phi$ talis, ut habeatur $-Fx.\mathrm{d}x=\mathrm{d}\Phi x$. Ita complexus $\Sigma P\mathrm{d}p$ fit $=$
\[
\begin{aligned}
&-g\mathrm{d}z\\
&+m'\mathrm{d}\varphi(m,m')+m''\mathrm{d}\varphi(m,m'')+m'''\mathrm{d}\varphi(m,m''')+\ \text{etc.}\\
&+M\mathrm{d}\Phi(m,M)+M'\mathrm{d}\Phi(m,M')+M''\mathrm{d}\Phi(m,M'')+\ \text{etc.}
\end{aligned}
\]
ubi notandum, differentialia in linea secunda esse partialia ad solum motum puncti $m$ relata.

At manifesto quodvis harum differentialium partialium habet supplementum suum in alio complexu. Ita tum complexus $m\Sigma P\mathrm{d}p$ tum complexus $m'\Sigma P'\mathrm{d}p'$ continet differentiale partiale $mm'\mathrm{d}\varphi(m,m')$, sed quod in priori refertur ad solum motum ipsius $m$, in posteriori ad solum motum ipsius $m'$. Hinc patet, aggre\SourceLeaf{41}gatum in art. 1 prolatum revera esse differentiale completum, et quidem $=\mathrm{d}\Omega$, si statuatur $\Omega=$
\[
\begin{aligned}
&-gmz-gm'z'-gm''z''-\ \text{etc.}\\
&+mm'\varphi(m,m')+mm''\varphi(m,m'')+mm'''\varphi(m,m''')+\ \text{etc.}\\
&\phantom{+mm'\varphi(m,m')}+m'm''\varphi(m',m'')+m'm'''\varphi(m',m''')+\ \text{etc.}\\
&\phantom{+mm'\varphi(m,m')+mm''\varphi(m,m'')}+m''m'''\varphi(m'',m''')+\ \text{etc.}\\
&\phantom{+mm'\varphi(m,m')+mm''\varphi(m,m'')+mm'''\varphi(m,m''')}+\ \text{etc.}\\
&+mM\Phi(m,M)+mM'\Phi(m,M')+mM''\Phi(m,M'')+\ \text{etc.}\\
&+m'M\Phi(m',M)+m'M'\Phi(m',M')+m'M''\Phi(m',M'')+\ \text{etc.}\\
&+m''M\Phi(m'',M)+m''M'\Phi(m'',M')+m''M''\Phi(m'',M'')+\ \text{etc.}\\
&+\ \text{etc.}
\end{aligned}
\]
Conditio aequilibrii itaque in eo consistit, ut valor functionis $\Omega$ per nullum motum virtualem accipere possit incrementum positivum, sive quod idem est, \textit{ut $\Omega$ sit maximum}.

Functionem $\Omega$ etiam sequenti modo exhibere licet:
\[
\begin{aligned}
\Omega=\Sigma m\{&-gz+\tfrac12m'\varphi(m,m')+\tfrac12m''\varphi(m,m'')+\tfrac12m'''\varphi(m,m''')+\ \text{etc.}\\
&+M\varphi(m,M)+M'\Phi(m,M')+M''\Phi(m,M'')+\ \text{etc.}\}
\end{aligned}
\]
ubi characteristica $\Sigma$ repraesentat aggregatum expressionis adscriptae cum omnibus, in quas transit, dum deinceps $m$ cum $m',m'',m'''$ etc. permutatur.

\Article{3}
Si loco punctorum discretorum $M,M',M''$ etc. assumimus corpus continuum explens spatium $S$ densitate uniformi $=C$, aggregatum
\[
M\Phi(m,M)+M'\Phi(m,M')+M''\Phi(m,M'')+\ \text{etc.}
\]
transibit in integrale $C\int\mathrm{d}S.\Phi(m,\mathrm{d}S)$ per totum spatium $S$ extendendum, denotando secundum analogiam per $(m,\mathrm{d}S)$ distantiam puncti $m$ a quovis spatii $S$ elemento $\mathrm{d}S$.

At si insuper loco punctorum discretorum $m,m',m''$ etc. corpus continuum, spatium $s$ densitate uniformi $=c$ explens, considerandum est, computus ipsius $\Omega$ integrationem duplicem requiret, atque ita perficiendus erit, ut primo pro puncto indefinito $\mu$ eruatur valor expressionis
%
\SourceLeaf{42}
\[
-gz+\tfrac12c\int\mathrm{d}s.\varphi(\mu,\mathrm{d}s)+C\int\mathrm{d}S.\Phi(\mu,\mathrm{d}S)
\]
ubi $z$ est altitudo puncti $\mu$ supra planum $H$, atque integrale primum per totum spatium $s$, secundum per totum spatium $S$ extendendum est. Qui valor, a solo loco puncti $\mu$ pendens, si per $[\mu]$ denotatur. erit
\[
\Omega=c\int\mathrm{d}s.[\mathrm{d}s]
\]
integratione per totum spatium $s$ extensa.

Brevius hoc ita exprimitur:
\[
\Omega=-gc\int z\mathrm{d}s+\tfrac12cc\int\int\mathrm{d}s.\mathrm{d}s'.\varphi(\mathrm{d}s,\mathrm{d}s')+cC\int\int\mathrm{d}s.\mathrm{d}S.\Phi(\mathrm{d}s,\mathrm{d}S)
\]
ubi $s,s'$ proprie denotant unum idemque spatium (a corpore mobili expletum), sed bis in elementa sua pro duplici integratione resolvendum.

\Article{4}
Corporum fluidorum indoles characteristica consistit in perfecta mobilitate vel minimarum partium, ita ut figuram quamlibet induere possint, et vel minimae potentiae, figuram mutare nitenti, cedant. In fluidis inexpansibilibus (liquidis), quibus nostra disquisitio dicata est, volumen cuiusvis particulae constans manere debet pro omnibus figurae mutationibus. Considerando itaque corpus fluidum, cuius motus per corpus immobile solidum (vas) limitatur, et in cuius particulas praeter gravitatem agere supponimus tum attractionem partium mutuam, tum attractionem partium vasis, status aequilibrii poscet, ut valor ipsius $\Omega$ sit maximum, i. e. ut nulla transpositio infinite parva partium fluidi ipsi $\Omega$ incrementum positivum inducere possit. Quapropter quum manifesto valor ipsius $\Omega$ eatenus tantum mutari possit, quatenus figura spatii, quod totum fluidum implet, mutatur (neque vero per solum motum fluidi internum), aequilibrium aderit, quoties $\Omega$ pro nulla illius figurae mutatione infinite parva cum figura vasis conciliabili, manente volumine constante, augmentum capere potest. Sponte hinc sequitur, si figura omnino nullam mutationem assumere possit (vase fluidum undique cingente et tangente), vires illas in fluidum agentes motum internum fluidi producere non posse, sed sibi aequilibrium facere.

\Article{5}
Progredimur ad accuratiorem investigationem expressionis $\Omega$, quae tamquam fundamentum theoriae aequilibrii fluidorum considerari debet. Incipiendo \SourceLeaf{43}a termino primo, sponte patet, $\int z\mathrm{d}s$ exhibere productum e volumine spatii $s$ in altitudinem centri gravitatis eius supra planum $H$, adeoque $c\int z\mathrm{d}s$ productum massae, $gc\int z\mathrm{d}s$ productum ponderis fluidi in eandem altitudinem. Quodsi itaque partes fluidi praeter gravitatem alii vi non essent obnoxiae, altitudo centri gravitatis in statu aequilibrii esse deberet quam minima, unde facile colligitur, superficiei partem liberam, seu partes liberas, in uno eodemque plano horizontali esse debere, fluidum superne limitante.

\Article{6}
Evolutio termini secundi et tertii refertur ad duos casus particulares problematis generalis, ubi, propositis duobus spatiis quibuscunque, singula elementa primi spatii cum singulis elementis secundi combinari, et producta e ternis factoribus, puta e volumine elementi spatii primi, volumine elementi spatii secundi, et functione data distantiae mutuae, in summam colligi debent. Terminus secundus refertur ad casum eum, ubi ambo spatia identica sunt, tertius ad eum, ubi alterum spatium totum est extra alterum: problema completum duos alios casus complectitur, scilicet ubi vel alterum spatium est pars alterius, vel alterum cum altero partem communem habet. Quamquam vero tum duo priores casus ad institutum nostrum sufficere, tum duo reliqui ad illos facile reduci possent, tamen operae pretium erit, problema per se satis insigne generalitate completa amplecti. Spatia in hac disquisitione generali per $s,S$, functionem distantiae per characteristicam $\varphi$ denotabimus, ita ut in applicatione ad terminum secundum loco ipsius $S$ ipsum spatium $s$, in applicatione ad terminum tertium loco functionis $\varphi$ ipsam $\Phi$ substituere oporteat. Agitur itaque de integrali
\[
\int\int\mathrm{d}s.\mathrm{d}S.\varphi(\mathrm{d}s,\mathrm{d}S)
\]
quod speciem quidem prae se fert integrationis duplicis, sed revera, quum utriusque spatii elementa a ternis variabilibus pendeant, integrationem sextuplicem implicat, quam iam ad integrationem quadruplicem reducere docebimus.

\Article{7}
Initium facimus ab evolutione integralis $\int\mathrm{d}s.\varphi(\mu,\mathrm{d}s)$ per omnes partes spatii $s$ extendendi, denotante $\mu$ punctum determinatum vel extra vel intra spatium $s$ situm. Concipiatur superficies sphaerica radio $=1$ circa centrum $\mu$ de\SourceLeaf{44}scripta, atque in elementa infinite parva divisa; sit $\mathrm{d}\Pi$ tale elementum, secetque recta a $\mu$ versus punctum huius elementi ducta superficiem spatii $s$ deinceps in punctis $p',p'',p'''$ etc., quorum multitudo par erit vel impar, prout $\mu$ extra vel intra spatium $s$ iacet; distantias $\mu p',\mu p'',\mu p'''$ etc. denotabimus per $r',r'',r'''$ etc. Ducantur porro rectae a $\mu$ versus singula puncta peripheriae elementi $\mathrm{d}\Pi$, quo pacto formabitur spatium pyramidale, atque exsecabuntur e superficie spatii $s$, apud puncta $p',p'',p'''$ etc., elementa resp. per $\mathrm{d}t',\mathrm{d}t'',\mathrm{d}t'''$ etc. denotanda. Denique sit $q'$ angulus inter rectam $p'\mu$ atque normalem in elementum $\mathrm{d}t'$ extrorsum ductam; et perinde sint $q'',q'''$ etc. inclinationes similium normalium apud puncta $p'',p'''$ etc. ad rectam versus $\mu$ ductam. Ita manifesto erit
\[
\mathrm{d}\Pi=\pm\frac{\mathrm{d}t'.\cos q'}{r'r'}=\mp\frac{\mathrm{d}t''.\cos q''}{r''r''}=\pm\frac{\mathrm{d}t'''.\cos q'''}{r'''r'''}\ \text{etc.}
\]
valentibus signis superioribus vel inferioribus, prout $\mu$ est extra vel intra spatium $s$.

Porro patet, integrale $\int\mathrm{d}s.\varphi(\mu,\mathrm{d}s)$ pro spatii $s$ partibus intra spatium illud pyramidale contentis haberi per integrale $\mathrm{d}\Pi.\int rr\varphi r.\mathrm{d}r$ extensum ab $r=r'$ usque ad $r=r''$, dein ab $r=r'''$ usque ad $r=r''''$ etc., si $\mu$ iaceat extra spatium $s$, vel extensum ab $r=0$ usque ad $r=r'$, dein ab $r=r''$ usque ad $r=r'''$ etc., si $\mu$ iaceat intra spatium $s$. Quodsi itaque statuimus indefinite
\[
\int rr\varphi r.\mathrm{d}r=-\psi r
\]
constante integrationis ad lubitum accepta, integrale $\int\mathrm{d}s.\varphi(\mu,\mathrm{d}s)$, quatenus extenditur ad partes spatii $s$ intra spatium illud pyramidale sitas, erit
\[
\begin{aligned}
&=\mathrm{d}\Pi.(\psi r'-\psi r''+\psi r'''-\ \text{etc.})\\
&=\frac{\mathrm{d}t'.\cos q'.\psi r'}{r'r'}+\frac{\mathrm{d}t''.\cos q''.\psi r''}{r''r''}+\frac{\mathrm{d}t'''.\cos q'''.\psi r'''}{r'''r'''}+\ \text{etc.}
\end{aligned}
\]
quoties $\mu$ iacet extra spatium $s$; sed
\[
\begin{aligned}
&=\mathrm{d}\Pi.(\psi0-\psi r'+\psi r''-\psi r'''+\ \text{etc.})\\
&=\mathrm{d}\Pi.\psi0+\frac{\mathrm{d}t'.\cos q'.\psi r'}{r'r'}+\frac{\mathrm{d}t''.\cos q''.\psi r''}{r''r''}+\frac{\mathrm{d}t'''.\cos q'''.\psi r'''}{r'''r'''}+\ \text{etc.}
\end{aligned}
\]
quoties $\mu$ iacet intra spatium $s$.

Iam si haec summatio per omnes superficiei sphaericae partes colligitur, integrale $\int\mathrm{d}s.\varphi(\mu,\mathrm{d}s)$ completum fit
\SourceLeaf{45}
\[
\begin{aligned}
\text{in casu priori}\qquad&=\int\frac{\mathrm{d}t.\cos q.\psi r}{rr}\\
\text{in casu posteriori}\qquad&=4\pi\psi0+\int\frac{\mathrm{d}t.\cos q.\psi r}{rr}
\end{aligned}
\]
denotando per $\mathrm{d}t$ indefinite omnia elementa superficiei spatii $s$, atque per $q,r$ eorum respectu eadem, quae antea per literas accentuatas respectu elementorum determinatorum expressa sunt, denique per $\pi$ semicircumferentiam circuli pro radio $=1$.

Ceterum facile perspicitur, si punctum $\mu$ esset neque extra spatium $s$ neque intra, sed in ipsa eius superficie, valere formulam secundam, mutato factore $4\pi$ in $2\pi$, siquidem superficies in puncto $\mu$ neque cuspidem neque aciem offerat; sed ad propositum nostrum haud necessarium est, ad hunc casum attendere.

\Article{8}
Per disquisitionem art. praec. evolutio integralis $\int\int\mathrm{d}s.\mathrm{d}S.\varphi(\mathrm{d}s,\mathrm{d}S)$ reducitur ad
\[
4\pi\sigma\psi0+\int\int\mathrm{d}t.\mathrm{d}S.\frac{\cos q.\psi(\mathrm{d}t,\mathrm{d}S)}{(\mathrm{d}t,\mathrm{d}S)^2}
\]
si per $\sigma$ denotamus volumen eius spatii, quod utrique spatio $s,S$ commune est, ita ut prior pars $4\pi\sigma\psi0$ excidat. si spatia $s,S$ se invicem excludunt. Restat integrale novum, specie etiamnum duplex, revera quintuplex. Quod ut ad quadruplex reducamus, considerabimus integrale
\[
\int\mathrm{d}S.\frac{\cos q.\psi(\mu,\mathrm{d}S)}{(\mu,\mathrm{d}S)^2}
\]
per omnia elementa spatii $S$ extendendum, denotante iterum $\mu$ punctum determinatum, atque $q$ angulum inter duas rectas ab hoc puncto proficiscentes, alteram versus elementum $\mathrm{d}S$, alteram fixam. Hoc integrale, specie simplex, revera triplex, iam ad aliud integrale revera duplex reducere docebimus, et quidem duobus modis prorsus diversis.

Planum per punctum $\mu$ illi rectae fixae normale, per $\Pi$ denotandum, quatenus per proiectionem spatii $S$ attingitur, in elementa infinite parva $\mathrm{d}\Pi$ divisum esse concipiatur. Per punctum talis elementi $\mathrm{d}\Pi$ ducatur recta plano $\Pi$ normalis, quae deinceps, i. e. progrediendo in directione rectae fixae parallela, secet superficiem spatii $S$ in punctis $P',P'',P'''$ etc., quorum distantiae a puncto $\mu$ sint resp. $R',R'',R'''$ etc. Similes rectae per omnia puncta peripheriae ele\SourceLeaf{46}menti $\mathrm{d}\Pi$, plano ad angulos rectos, ductae, spatium prismaticum formabunt, et apud puncta $P',P'',P'''$ etc. e superficie spatii $S$ elementa exsecabunt, quae per $\mathrm{d}T',\mathrm{d}T'',\mathrm{d}T'''$ etc. denotamus. Denique sit $\chi'$ angulus inter duas rectas a puncto $P'$ proficiscentes, alteram extrorsum elemento $\mathrm{d}T'$ normalem, alteram rectae fixae parallelam, similesque angulos apud puncta $P'',P'''$ etc. exprimant characteres $\chi'',\chi'''$ etc. Ita manifesto erit
\[
\mathrm{d}\Pi=-\mathrm{d}T'.\cos\chi'=+\mathrm{d}T''.\cos\chi''=-\mathrm{d}T'''.\cos\chi'''\ \text{etc.}
\]
Spatium prismaticum in elementa infinite parva $\mathrm{d}\Pi.\mathrm{d}z$ dividatur, denotante $z$ distantiam puncti indefiniti a plano $\Pi$ (positive acceptam ab ea parte, a qua est recta fixa); si itaque eiusdem puncti distantiam a puncto $\mu$ per $r$ designamus, erit $z=r\cos q$, nec non (quoniam $rr-zz$ constans est) $z\mathrm{d}z=r\mathrm{d}r$, sive $\mathrm{d}\Pi.\mathrm{d}z.\cos q=\mathrm{d}\Pi.\mathrm{d}r$. Hinc colligitur, integrale nostrum $\int\mathrm{d}S.\frac{\cos q.\psi(\mu,\mathrm{d}S)}{(\mu,\mathrm{d}S)^2}$, extensum per eas spatii $S$ partes, quae in spatio isto prismatico continentur, obtineri per integrale $\mathrm{d}\Pi.\int\frac{\mathrm{d}r.\psi r}{rr}$, si extendatur ab $r=R'$ usque ad $r=R''$, dein ab $r=R'''$ usque ad $r=R''''$ etc. Quodsi itaque indefinite statuimus
\[
\int\frac{\mathrm{d}r.\psi r}{rr}=-\vartheta r
\]
constante integrationis ad lubitum accepta, integrale nostrum pro partibus spatii $S$ intra spatium prismaticum sitis erit
\[
\begin{aligned}
&=\mathrm{d}\Pi.(\vartheta R'-\vartheta R''+\vartheta R'''-\ \text{etc.})\\
&=-\mathrm{d}T'.\cos\chi'.\vartheta R'-\mathrm{d}T''.\cos\chi''.\vartheta R''-\mathrm{d}T'''.\cos\chi'''.\vartheta R'''-\ \text{etc.}
\end{aligned}
\]
Collectis his summationibus per prismata omnibus elementis $\mathrm{d}\Pi$ respondentia, manifesto omnia elementa superficiei spatii $S$ exhausta erunt, habebimusque completum integrale
\[
\int\mathrm{d}S.\frac{\cos q.\psi(\mu,\mathrm{d}S)}{(\mu,\mathrm{d}S)^2}=-\int\mathrm{d}T.\cos\chi.\vartheta R
\]
denotante $\mathrm{d}T$ indefinite quodvis elementum superficiei spatii $S$, $R$ eius distantiam a puncto $\mu$, atque $\chi$ angulum inter normalem ad elementum $\mathrm{d}T$ extrorsum directam atque rectam rectae fixae parallelam.

Hoc itaque modo integrale $\int\int\mathrm{d}s.\mathrm{d}S.\varphi(\mathrm{d}s,\mathrm{d}S)$ reductum est ad formam
\[
4\pi\sigma\psi0-\int\int\mathrm{d}t.\mathrm{d}T.\cos\chi.\vartheta(\mathrm{d}t,\mathrm{d}T)
\]
%
\SourceLeaf{47}ubi manifesto $\chi$ indicat inclinationem mutuam elementorum $\mathrm{d}t,\mathrm{d}T$, mensuratam per inclinationem normalium utrinque extrorsum respectu spatiorum $s,S$ ductarum, integrationesque per superficies completas utriusque spatii extendi debent.

\Article{9}
Sicuti methodus praecedens divisioni spatii $S$ in elementa prismatica innixa est, ita methodus secunda a divisione eiusdem spatii in elementa pyramidalia petetur. Concipiatur superficies sphaerica radio $=1$ circa centrum $\mu$ descripta atque in elementa infinite parva divisa. Versus punctum talis elementi $\mathrm{d}\Pi$ ducatur a puncto $\mu$ recta, quae superficiem spatii $S$ secet deinceps in punctis $P',P'',P'''$ etc.; distantiae horum punctorum a $\mu$ denotentur per $R',R'',R'''$ etc. Rectae a $\mu$ versus omnia puncta peripheriae elementi $\mathrm{d}\Pi$ ductae formabunt spatium pyramidale, et apud puncta $P',P'',P'''$ etc. e superficie spatii $S$ elementa exsecabunt, quae per $\mathrm{d}T',\mathrm{d}T'',\mathrm{d}T'''$ etc. designamus. Denique sit $Q'$ angulus inter rectam $P'\mu$ atque normalem in elementum $\mathrm{d}T'$ extrorsum ductam, et perinde sint $Q'',Q'''$ etc. inclinationes similium normalium apud puncta $P'',P'''$ etc. ad rectam versus $\mu$ ductam. Ita erit
\[
\mathrm{d}\Pi=\pm\frac{\mathrm{d}T'.\cos Q'}{R'R'}=\mp\frac{\mathrm{d}T''.\cos Q''}{R''R''}=\pm\frac{\mathrm{d}T'''.\cos Q'''}{R'''R'''}\ \text{etc.}
\]
valentibus signis superioribus vel inferioribus, prout $\mu$ est extra vel intra spatium $S$: casus, ubi $\mu$ est in ipsa superficie spatii $S$, adnumerandus est casui priori vel posteriori, prout linea $\mu P'$ extra vel intra spatium $S$ cadit.

Porro patet, pro omnibus partibus spatii $S$ intra illud spatium pyramidale sitis angulum $q$ constantem esse, similique proin modo ut in art. 7 deducimus, si statuatur indefinite
\[
\int\psi r.\mathrm{d}r=-\theta r
\]
constante integrationis ad lubitum accepta, integrale
\[
\int\frac{\mathrm{d}S.\cos q.\psi(\mu,\mathrm{d}S)}{(\mu,\mathrm{d}S)^2}
\]
extensum per omnes partes spatii $S$ intra illud spatium pyramidale sitas, fore in casu priori
\SourceLeaf{48}
\[
=\cos q.\left(\frac{\mathrm{d}T'.\cos Q'.\theta R'}{R'R'}+\frac{\mathrm{d}T''.\cos Q''.\theta R''}{R''R''}+\frac{\mathrm{d}T'''.\cos Q'''.\theta R'''}{R'''R'''}+\ \text{etc.}\right)
\]
in posteriori vero eidem formulae adiiciendum esse terminum $\mathrm{d}\Pi.\cos q.\theta0$.

Iam si haec summatio per omnia superficiei sphaericae elementa colligitur, integrale completum
\[
\int\frac{\mathrm{d}S.\cos q.\psi(\mu,\mathrm{d}S)}{(\mu,\mathrm{d}S)^2}
\]
fiet

I. in casu eo, ubi punctum $\mu$ est extra spatium $S$,
\[
=\int\frac{\mathrm{d}T.\cos q.\cos Q.\theta R}{RR}
\]
denotante $\mathrm{d}T$ indefinite omnia elementa superficiei spatii $S$, atque $Q,R$ illorum respectu eadem, quae antea per literas accentuatas respectu elementorum determinatorum expressa sunt, denique $q$ inclinationem rectae a puncto $\mu$ versus elementum $\mathrm{d}T$ ductae ad rectam nostram fixam.

II. In casu eo, ubi punctum $\mu$ est intra spatium $S$, adiici debet terminus
\[
\theta0.\int\mathrm{d}\Pi.\cos q
\]
ubi $q$ est inclinatio rectae a $\mu$ versus $\mathrm{d}\Pi$ ductae ad rectam fixam, integratioque per totam superficiem sphaericam extendi debet. Sed facile perspicitur, integrale istud, extensum per hemisphaerium id, pro quo $q$ acutus est, fieri $=+\pi$, per hemisphaerium alterum autem $=-\pi$; quapropter integrale completum evanescit, valetque pro hoc casu secundo pure eadem formula, quam pro primo tradidimus. Sed aliter se habet res in casu tertio

III. quoties punctum $\mu$ est in superficie ipsa spatii $S$. Scilicet hic quoque adiiciendus est terminus
\[
\theta0.\int\mathrm{d}\Pi.\cos q
\]
sed integratione per eas tantummodo superficiei sphaericae partes extensa, pro quibus pars initialis rectae a $\mu$ versus $\mathrm{d}\Pi$ ductae cadit intra spatium $S$, sive (siquidem superficies spatii $S$ in puncto $\mu$ neque cuspidem neque aciem offert) pro quibus haec recta facit angulum obtusum cum recta superficiei spatii $S$ in puncto $\mu$ normali extrorsumque ducta. Superest itaque, ut integrale hoc sensu acceptum eruamus.

\SourceLeaf{49}Secent haec normalis atque recta fixa superficiem sphaericam resp. in punctis $G,H$, statuatur arcus $GH=k$, arcus autem inter $G$ et punctum indefinitum superficiei sphaericae $=v$; denique sit $w$ angulus sphaericus inter arcus $k,v$. Ita erit $\cos q=\cos k.\cos v+\sin k.\sin v.\cos w$, et pro $\mathrm{d}\Pi$ accipiendum erit elementum $\sin v.\mathrm{d}v.\mathrm{d}w$. Integrale autem $\int\mathrm{d}\Pi.\cos q$
\[
=\int\int(\cos k.\cos v+\sin k.\sin v.\cos w)\sin v.\mathrm{d}v.\mathrm{d}w
\]
extendi debet a $w=0$ usque ad $w=360^0$, atque a $v=90^0$ usque ad $v=180^0$. Hoc pacto integratio prior suppeditat
\[
\int2\pi\cos k.\cos v.\sin v.\mathrm{d}v
\]
ac dein posterior $-\pi\cos k$.

Ad propositum nostrum hic casus tertius eatenus tantum in considerationem venit, quatenus superficies spatiorum $s,S$ partem quandam finitam communem habent, in qua si punctum $\mu$ reperitur, erit vel $k=0$ vel $=180^0$, adeoque integrale $\int\mathrm{d}\Pi.\cos q$ vel $=-\pi$ vel $=+\pi$, prout scilicet apud punctum $\mu$ spatia $s,S$ sunt vel in eadem plaga vel in plagis oppositis respectu plani utramque superficiem tangentis.

Applicando haec ad integrale nostrum primarium $\int\int\mathrm{d}s.\mathrm{d}S.\varphi(\mathrm{d}s,\mathrm{d}S)$, huius valor fit

I. quoties superficies spatiorum $s,S$ nullam partem finitam communem habent,
\[
=4\pi\sigma\psi0+\int\int\frac{\mathrm{d}t.\mathrm{d}T.\cos q.\cos Q.\theta(\mathrm{d}t,\mathrm{d}T)}{(\mathrm{d}t,\mathrm{d}T)^2}
\]

II. quoties superficies spatiorum $s,S$ partem finitam $=\tau$ communem habent,
\[
=4\pi\sigma\psi0\mp\pi\tau\theta0+\int\int\frac{\mathrm{d}t.\mathrm{d}T.\cos q.\cos Q.\theta(\mathrm{d}t,\mathrm{d}T)}{(\mathrm{d}t,\mathrm{d}T)^2}
\]
ubi signum superius vel inferius valet, prout spatia $s,S$ sunt ab eadem plaga vel a plagis oppositis respectu superficiei communis $\tau$.

III. Quoties superficies spatiorum $s,S$ plures partes finitas discretas communes habent, sit $\tau$ summa earum, quibus spatia $s,S$ ab eadem plaga adiacent, $\tau'$ summa earum, quibus haec spatia a plagis oppositis contigua sunt, eritque integrale nostrum
\SourceLeaf{50}
\[
=4\pi\sigma\psi0+\pi(\tau'-\tau)\theta0+\int\int\frac{\mathrm{d}t.\mathrm{d}T.\cos q.\cos Q.\theta(\mathrm{d}t,\mathrm{d}T)}{(\mathrm{d}t,\mathrm{d}T)^2}
\]
Haec tertia formula omnes casus complecti censeri potest. Integrale duplex per omnia elementa utriusque superficiei extendi debet, denotantque $q,Q$ angulos, quos facit recta bina elementa $\mathrm{d}t,\mathrm{d}T$ iungens cum normalibus in haec elementa extrorsum ductis, directione illius rectae illinc a $\mathrm{d}t$ versus $\mathrm{d}T$, hinc a $\mathrm{d}T$ versus $\mathrm{d}t$ accepta.

\Article{10}
Duae transformationes integralis $\int\mathrm{d}s.\mathrm{d}S.\varphi(\mathrm{d}s,\mathrm{d}S)$ in artt. 8 et 9 evolutae aequali fere concinnitate se commendant, proposito autem nostro posterior magis accommodata est. Problema generale ulterius reduci nequit, nisi ad suppositiones determinatas vel circa spatia $s,S$, vel circa functionem $\varphi$ descendamus. Et quum functio $\varphi$ originem trahat a functione $f$, disquisitionem ulteriorem iam superstruemus eidem hypothesi, a qua ill. \textsc{Laplace} profectus est, puta vires attractivas moleculares in distantiis insensibilibus tantum sensibiles esse. Cui phrasi quum aliquid vagi inhaereat, quamdiu non assignatur unitas, ante omnia observamus, vim attractivam $fr$, per functionem distantiae $r$ expressam, ut cum gravitate $g$ homogenea evadat, antea per massam aliquam multiplicari debere; iam mens illius suppositionis ea est, ut denotante $M$ massam aliquam, qualis in experimentis occurrere potest, puta quam respectu totius terrae pro nihilo habere licet, $Mfr$ semper maneat insensibilis respectu gravitatis, quamdiu $r$ valorem mensuris nostris sensibilem quantumvis parvum habet, dum nihil impediat, quominus valor ipsius $Mfr$ in distantiis insensibilibus non solum sensibilis fieri, sed adeo, decrescente ipsa $r$, omnes limites superare possit. Haud sane sine admiratione deprehendimus, quam gravia ex hac sola hypothesi, dum ceteroquin lex functionis $fr$ tamquam omnino incognita spectatur, eruere liceat, characterem mathematicum prorsus peculiarem prae se ferentia: dum scilicet rebus sic stantibus praecisionem mathematicam absolutam sibi vindicare nequeunt, tamen tantam certissime praecisionem tuentur, ut per nullum experimentum ulla aberratio a veritate absoluta reperiri possit; quamprimum enim successisset, talem aberrationem ulli mensurationi subiicere, suppositio ipsa cessaret.

\SourceLeaf{51}\Article{11}
Supponere licebit, functionem $fr$ (et perinde functionem $Fr$) attractionem denotare, omissa ea parte, quae ipsi $rr$ reciproce proportionalis phaenomenis astronomicis explicandis inservit; haec enim pars, quaecunque sit figura fluidi et vasis, in quovis puncto insensibilem tantummodo modificationem gravitati afferre valet. Crescente itaque $r$ a valore sensibili in infinitum, $fr$ non modo per se insensibilis erit, sed etiam citius decrescet quam $\frac{1}{rr}$. Hinc facile colligitur, etiam integrale $\int fr.\mathrm{d}r$ a valore quocunque sensibili in infinitum extensum insensibile esse, quapropter constantem integrationis $\int fr.\mathrm{d}r=-\varphi r$ ita acceptam supponemus, ut habeatur $\varphi\infty=0$, sive ut sit $\varphi r$ ipse valor integralis $\int fx.\mathrm{d}x$ ab $x=r$ usque ad $x=\infty$ extensus. Hoc pacto $\varphi r$ pro qualibet distantia $r$ denotat quantitatem positivam, sed insensibilem, quamdiu $r$ sensibilis est; contra pro valore insensibili ipsius $r$ non solum sensibilis esse, sed adeo, continuo decrescente distantia $r$, omnes limites superare poterit, sive secundum vulgarem loquendi modum nihil obstat, quominus sit $\varphi0=\infty$.

\Article{12}
Inde quod functio $\varphi r$ pro quovis valore sensibili ipsius $r$ insensibilis est et crescente $r$ continuo decrescit, statim quidem sequitur, integrale $\int rr\varphi r.\mathrm{d}r$ a valore aliquo sensibili usque ad alium maiorem extensum etiamnum insensibile manere, dummodo posterior sit intra ambitum eorum, circa quos experimenta instituere licet: sed neutiquam ex illa proprietate sola concludere fas esset, integrale insensibile manere, ad quantumvis magnum intervallum integratio extendatur. Calculi ill. \textsc{Laplace} ita quidem pronunciati sunt, ut talem suppositionem involvant; at dum natura functionis $\varphi r$ incognita est, consultius videtur, ab omnibus suppositionibus hypotheticis, quibus supersedere possumus, abstinere. Quum itaque constans integrationis $\int rr\varphi r.\mathrm{d}r=-\psi r$ arbitrio relicta sit, sufficiat nobis, eam ita electam supponere, ut fiat $\psi r=0$ pro valore aliquo sensibili ipsius $r$ arbitrario, sed intra ambitum dimensionum corporum, circa quae experimenta instituere licet. Hoc pacto $\psi r$ pro quovis alio eiusmodi valore semper insensibilis erit (positiva pro minori, negativa pro maiori), sed nihil hinc obstat, quominus pro valore insensibili ipsius $r$ sensibilis evadere possit: addere tamen oportet, phaenomenorum explicationem postulare ut decrescente distantia $r$ in infinitum, valor ipsius $\psi r$ semper maneat finitus, sive ut $\psi0$ sit quantitas finita. Ce%
%
\GaussNewcommand{\NearTau}{\mathord{\text{τ}}}%
\expandafter\def\csname HistoricalNoteText6\endcsname{Concessa explicatione phaenomenorum lucis in systemate emanationis, refractio pendet ab attractione particularum corporis pellucidi in particulas lucis moleculari, ratioque refractionis a valore ipsius $\psi0$, ita quidem ut habeatur
\[
\frac{c\psi0}{g}=\frac{(nn-1)kk}{8\pi^3l}
\]
denotante $l$ longitudinem penduli per minutum secundum vibrantis, $k$ motum luminis in vacuo intra minutum secundum, $n$ rationem sinus anguli incidentiae ad sinum anguli refracti: hoc pacto pro aqua fit $\frac{c\psi0}{g}$ bis millies maior quam distantia media solis a terra.}%
\SourceLeaf{52}terum manifesto $\frac{c\psi r}{r}$ est quantitas cum gravitate $g$ homogenea, sive $\frac{c\psi r}{g}$ linea, adeoque $\frac{c\psi0}{g}$ linea determinata (pro natura corporum, ad quorum vires attractivas functio $fr$ refertur), cuius magnitudinem ingentem suspicari quidem licet, sed quam in casibus determinatis vix approximative assignare valemus, saltem non absque suppositionibus hypotheticis\HistoricalNote{6}.

\Article{13}
Prorsus simili modo in integratione $\int\psi r.\mathrm{d}r=-\theta r$ constantem ita electam supponimus, ut fiat $\theta r=0$ pro valore arbitrario ipsius $r$ intra ambitum eorum, pro quibus experimenta instituere licet, quo pacto $\theta r$ insensibilis erit pro quovis eiusmodi valore sensibili ipsius $r$, etiamsi sensibilis evadere possit pro valore insensibili. Manifesto $\frac{c\theta r}{g}$ exprimit aream figurae duarum dimensionum, adeoque $\frac{\theta r}{\psi r}$ lineam. Necessario autem $\frac{\theta0}{\psi0}$ est linea magnitudinis insensibilis, quod ita demonstramus. Quum $\psi r$ inde a $r=0$ continuo decrescat, et quidem tam cito, ut iam insensibilis evaserit, quamprimum $r$ valorem sensibilem acquisivit, valor ipsius $r$, pro quo fit $\psi r=\frac12\psi0$, insensibilis esse debet: denotetur ille per $\rho$. Consideremus integrale $\int(\psi0-\psi r)\mathrm{d}r$, quod ab $r=0$ usque ad $r=R$ extensum fit $=R\psi0-\theta0+\theta R$. Manifesto hoc integrale maius erit, quam idem integrale ab $r=\rho$ usque ad $r=R$ extensum, atque hoc iterum maius, quam integrale $\int(\psi0-\psi\rho)\mathrm{d}r$ inter eosdem limites. Quare quum integrale postremum fiat $=(\psi0-\psi\rho)(R-\rho)=\frac12\psi0.(R-\rho)$, erit generaliter pro quovis valore ipsius $R$ (maiori quam $\rho$)
\[
R\psi0-\theta0+\theta R>\frac12\psi0.(R-\rho)
\]
Iam si $R$ denotare supponitur valorem fractionis $\frac{\theta0}{\psi0}$, haec relatio suppeditat
\[
\theta R>\frac12\psi0.(R-\rho)
\]
quod foret absurdum, si $R$ esset quantitas sensibilis.

\SourceLeaf{53}Non obstante itaque ingente magnitudine ipsius $\psi0$, nihil impedit, quominus $\theta0$ esse possit quantitas satis modica et cum dimensionibus corporum experimentis subiectorum comparabilis.

\Article{14}
Superest, ut quae ex hac indole functionis $\theta$ respectu integralis (I)
\[
\int\int\frac{\mathrm{d}t.\mathrm{d}T.\cos q.\cos Q.\theta(\mathrm{d}t,\mathrm{d}T)}{(\mathrm{d}t,\mathrm{d}T)^2}
\]
sequuntur, perscrutemur. Haec investigatio inchoare debet a simpliciori, dum in alterutra superficie punctum determinatum $\mu$ consideramus atque integrale (II)
\[
\int\frac{\mathrm{d}t.\cos q.\cos Q.\theta(\mu,\mathrm{d}t)}{(\mu,\mathrm{d}t)^2}
\]
per totam superficiem $t$ extendendum evolvimus. Denotant hic $Q$ angulum inter duas rectas a puncto $\mu$ proficiscentes, alteram versus elementum $\mathrm{d}t$, alteram fixam; $q$ vero angulum inter duas rectas a puncto elementi $\mathrm{d}t$ proficiscentes, alteram versus punctum $\mu$, alteram elemento normalem extrorsumque directam.

Primo loco observamus, si punctum $\mu$ sit in distantia sensibili a superficie $t$, valores omnium $\theta(\mu,\mathrm{d}t)$ insensibiles fore: in hoc itaque casu totum integrale (II) insensibile erit. Hoc itaque integrale eatenus tantum valorem sensibilem acquirere potest, quatenus superficies $t$ offert partes in distantia insensibili a puncto $\mu$ positas, manifestoque sufficit, integrale (II) per tales partes extendere, neglectis omnibus, quae sunt in distantiis sensibilibus.

Porro pro $\frac{\mathrm{d}t.\cos q}{(\mu,\mathrm{d}t)^2}$ restituemus $\pm\mathrm{d}\Pi$, denotante $\mathrm{d}\Pi$ in superficie sphaerica radio $=1$ circa centrum $\mu$ descripta elementum id, in quod elementum $\mathrm{d}t$ inde a puncto $\mu$ visum proiicitur, et valente signo superiori vel inferiori, prout elementum $\mathrm{d}t$ plagam exteriorem vel interiorem puncto $\mu$ advertit. Hoc pacto integrale (II) ita exhibetur
\[
\int\pm\mathrm{d}\Pi.\cos Q.\theta(\mu,\mathrm{d}t)
\]
patetque, huius integralis valorem eatenus tantum sensibilem fieri posse, quatenus elementa $\mathrm{d}\Pi$ talia, quae ad distantias insensibiles $(\mu,\mathrm{d}t)$ referuntur, spatium magnitudinis sensibilis in superficie sphaerica explent.

Hinc facile colligitur, integrale nostrum, generaliter loquendo, etiam insensibile manere, quoties punctum $\mu$ iaceat in ipsa superficie $t$: patet enim, pro\SourceLeaf{54}iectiones omnium elementorum $\mathrm{d}t$ a puncto $\mu$ insensibiliter remotorum esse in distantia insensibili a circulo maximo, quem format in superficie sphaerica planum superficiem $t$ in puncto $\mu$ tangens. Excipere oportet tres casus, puta

1) eum, ubi radii curvaturae superficiei $t$ in puncto $\mu$ sunt magnitudinis insensibilis.

2) eum, ubi continuitas curvaturae in puncto $\mu$, vel intra distantiam insensibilem ab eo interrumpitur (Conf.\ \textit{Disquiss. gen. circa superficies curvas} art.\ 3).

3) eum, ubi superficies $t$ offert partem aliam a puncto $\mu$ insensibiliter distantem, puta si apud hoc punctum crassities spatii $s$ est insensibilis. Ceterum huncce casum ei, quem in art.\ seq.\ tractabimus, adnumerare licet.

\Article{15}
Superest scilicet casus, ubi punctum $\mu$ non est in superficie ipsa $t$, attamen in distantia insensibili ab ea: in hoc casu integrale nostrum utique valorem sensibilem habere potest, quem iam accuratius examinabimus.

Secent superficiem sphaericam recta a puncto $\mu$ normaliter in superficiem $t$ ducta, atque recta fixa ibinde proficiscens resp.\ in punctis $G$, $H$; statuatur arcus $GH=k$, arcus autem inter $G$ atque punctum indefinitum superficiei sphaericae $=v$; denique sit $w$ angulus sphaericus inter arcus $k$, $v$. Hoc pacto pro elemento $\mathrm{d}\Pi$ accipere licet productum $\sin v.\mathrm{d}v.\mathrm{d}w$, unde scribendo brevitatis caussa $r$ pro $(\mu,\mathrm{d}t)$, integrale (II) fit
\[
=\int\int\pm(\cos k.\cos v+\sin k.\sin v.\cos w)\theta r.\sin v.\mathrm{d}v.\mathrm{d}w
\]
quam integrationem extendere tantummodo oportet per eas partes superficiei sphaericae, in quas distantiae insensibiles $r$ proiiciuntur. Referuntur hae ad partem insensibilem superficiei $t$, quam si pro \textit{plana} habemus, distantiamque minimam (puncto $G$ seu valori $v=0$ respondentem) per $\rho$ denotamus, fit $r=\frac{\rho}{\cos v}$, sive a $w$ independens; perfecta itaque integratione respectu variabilis $w$, puta a $w=0$ usque ad $w=360^0$, integrale fit
\[
=\pm\int2\pi\theta r.\cos k.\cos v.\sin v.\mathrm{d}v=\pm\int\frac{2\pi\cos k.\rho\rho\theta r.\mathrm{d}r}{r^3}
\]
quae integratio extendenda est ab $r=\rho$ usque ad valorem sensibilem arbitrarium quantumvis parvum. Statuendo itaque generaliter
\[
2rr\int\frac{\theta r.\mathrm{d}r}{r^3}=-\theta'r
\]
\SourceLeaf{55}accepta constante integrationis, ita ut fiat $\int\frac{\theta r.\mathrm{d}r}{r^3}=0$, pro valore arbitrario sensibili intra ambitum eorum, circa quos experimenta instituere licet, erit integrale (II), neglectis insensibilibus,
\[
=\pm\pi\cos k.\theta'\rho
\]

Si dubium videretur, utrum fas sit, partem superficiei $t$ intra distantiam insensibilem a puncto $\mu$ positam pro plana habere, consideremus eius loco sphaericam, et quidem sit $R$ distantia centri sphaerae a puncto $\mu$ positive vel negative sumenda, prout centrum est in directione versus $G$ vel in opposita. Ita erit
\[
\begin{gathered}
\cos v=\frac{\rho}{r}(1-\frac{\rho}{2R})+\frac{r}{2R}\\
\sin v.\mathrm{d}v=[\frac{\rho}{rr}(1-\frac{\rho}{2R})-\frac{1}{2R}]\mathrm{d}r
\end{gathered}
\]
unde facile colligitur, integrale pro hoc casu non differre quantitate sensibili a valore prius invento $\pm\pi\cos k.\theta'\rho$, si modo $R$ sit quantitas sensibilis. Quaecunque autem sit curvatura superficiei $t$ in ea parte, de qua agitur, dummodo radii curvaturae non sint insensibiles. semper duae superficies sphaericae assignari poterunt, superficiem $t$ in puncto ipsi $\mu$ proximo tangentes, intra quas $t$ sita sit, et quarum radii sint magnitudinis sensibilis, manifestoque tunc integrale nostrum intra integralia ad illas superficies relata cadet, et proin absque errore sensibili per eandem formulam exprimetur, quae tunc tantummodo exceptionem patitur, ubi superficies $t$ in distantia insensibili a puncto $\mu$ vel curvaturam radii insensibilis, vel aciem vel cuspidem offert.

\Article{16}
Quodsi iam ab integratione (II) ad integrale (I) progredimur, manifestum est, hoc insensibile fieri, non solum in eo casu, ubi illa pro \textit{nullo} puncto superficiei $T$ valorem sensibilem produxit, sed in eo quoque, ubi complexus elementorum superficiei $T$, pro quorum punctis integrale (II) sensibile evaserat, aream tantummodo insensibilis magnitudinis sistit. Quae si rite perpenduntur, apparebit, integrale (I) eatenus tantum valorem sensibilem acquirere posse, quatenus superficies $T$ partem vel partes sensibilis magnitudinis contineat in distantia insensibili a superficie $t$ positas. Quales partes quum a parallelismo cum superficie $t$ sensibiliter deviare nequeant, pro quovis earum puncto $\cos k$ non sensibi\SourceLeaf{56}liter differet vel a $+1$ vel a $-1$, prout plaga superficiei $T$ exterior vel interior superficiei $t$ advertitur. Quodsi itaque per $\NearTau$, $\NearTau'$ eas partes superficiei $T$ denotamus, quae sunt in distantia insensibili a superficie $t$, et quidem per $\NearTau$ eas, ubi plaga exterior alterius superficiei plagae interiori alterius advertitur, per $\NearTau'$ autem eas, ubi plagae homonymae sibi mutuo obvertuntur, denique per $\rho$ distantiam minimam cuiusvis elementi $\mathrm{d}\NearTau$ vel $\mathrm{d}\NearTau'$ a superficie $t$, integrale nostrum (I) neglectis insensibilibus fit
\[
=-\int\pi\theta'\rho.\mathrm{d}\NearTau+\int\pi\theta'\rho.\mathrm{d}\NearTau'
\]
Manifesto hic nihil interest. utrum partes $\NearTau$, $\NearTau'$ ad superficiem $T$ an ad $t$ referantur.

Hoc itaque modo iam nacti sumus solutionem completam problematis, quod in art.\ 6 nobis proposueramus, pro ea functionis $\varphi$ indole, cui tamquam basi disquisitio principalis de figura aequilibrii fluidorum innititur, scilicet habemus
\[
\int\int\mathrm{d}s.\mathrm{d}S.\varphi(\mathrm{d}s,\mathrm{d}S)=4\pi\sigma\psi0-\pi\tau\theta0+\pi\tau'\theta0-\pi\int\mathrm{d}\NearTau.\theta'\rho+\pi\int\mathrm{d}\NearTau'.\theta'\rho
\]

\Article{17}
Origo functionis $\theta'$ ita enunciari potest, ut sit
\[
\frac{\theta'r}{rr}=\int\frac{2\theta x.\mathrm{d}x}{x^3}
\]
sumto integrali ab $x=r$ usque ad valorem constantem sensibilem arbitrarium, quem hic per $R$ denotamus. Manifesto hoc integrale minus erit quam hoc $\int\frac{2\theta r.\mathrm{d}x}{x^3}$ inter eosdem limites, quod est $=\frac{\theta r}{rr}-\frac{\theta r}{RR}$, adeoque a potiori minus quam $\frac{\theta r}{rr}$. Quum autem indefinite habeatur
\[
\int\frac{2\theta x.\mathrm{d}x}{x^3}=-\frac{\theta x}{xx}+\int\frac{\mathrm{d}\theta x}{xx}=-\frac{\theta x}{xx}-\int\frac{\psi x.\mathrm{d}x}{xx}
\]
erit
\[
\frac{\theta'r}{rr}=\frac{\theta r}{rr}-\frac{\theta R}{RR}-\int\frac{\psi x.\mathrm{d}x}{xx}
\]
sumto integrali inter eosdem limites, quod minus erit quam integrale $\int\frac{\psi r\mathrm{d}x}{xx}$, adeoque etiam minus quam $\frac{\psi r}{r}$; quocirca valor ipsius $\frac{\theta'r}{rr}$ maior erit quam
\[
\frac{\theta r}{rr}-\frac{\theta R}{RR}-\frac{\psi r}{r}
\]
\SourceLeaf{57}Cadit itaque $\theta'r$ inter limites
\[
\theta r\quad\text{atque}\quad\theta r-rr.\frac{\theta R}{RR}-r\psi r
\]
quorum differentia, decrescente $r$ in infinitum, manifesto quavis quantitate assignabili minor evadere potest, quum supponamus esse vel $\psi0$ quantitatem finitam. Colligimus hinc, statui debere $\theta'0=\theta0$. Patet itaque, in formula, ad quam in art.\ praec.\ pervenimus, terminum $-\pi\tau\theta0$ tamquam sub termino $-\pi\int\mathrm{d}\NearTau.\theta'\rho$, atque terminum $\pi\tau'\theta0$ tamquam sub termino $\pi\int\mathrm{d}\NearTau'.\theta'\rho$ comprehensum considerari posse, si distinctionem, quam inter distantiam insensibilem et distantiam nullam fecimus, tolleremus, atque partes $\tau$, $\tau'$ resp.\ partibus $\NearTau$, $\NearTau'$ adnumeraremus. Sed quamquam hoc modo solutionis elegantia sensu mathematico augeretur, tamen ad propositum nostrum praestat, distinctionem illam conservare.

\Article{18}
In applicatione disquisitionis praecedentis ad evolutionem termini secundi expressionis $\Omega$ art.\ 3, spatium secundum inde ab art.\ 6 per $S$ denotatum cum primo identicum est; quae itaque in art.\ 16 erant $\sigma$, $\tau$, $\tau'$, hic erunt $s$, $t$, $0$, si $t$ denotat totam superficiem spatii $s$ a fluido impleti. Quapropter quoties hoc spatium neque partes sensibilis extensionis sed insensibilis crassitiei continet, neque eiusmodi interstitia (fissuras), pars secunda expressionis $\Omega$ fit
\[
=\frac12\pi cc(s\psi0-t\theta0)
\]

Exceptiones itaque adsunt duae:

1) Si spatium $s$ continet partem insensibilis crassitiei, huius superficies duas partes sensibiliter aequales offert, quarum alterutra per $t'$ denotata, crassitieque spatii apud quodvis elementum $\mathrm{d}t'$ indefinite per $\rho$, accedet expressioni praecedenti terminus
\[
\pi cc\int\theta'\rho.\mathrm{d}t'
\]

2) Si spatium $s$ continet cavitatem insensibilis crassitiei, accedet similis terminus, puta $\pi cc\int\theta'\rho.\mathrm{d}t''$, denotante $t''$ alterutram partem superficiei $t$ fissurae contiguam, atque $\rho$ indefinite crassitiem fissurae in quovis puncto.

In evolutione termini tertii expressionis $\Omega$ signum $S$ retinendum erit, ut denotet spatium a vase repletum, sed loco characteristicae $f$ characteristicam $F$ \SourceLeaf{58}ad vim attractivam molecularum vasis relatam substituere oportebit, et perinde loco functionum per characteristicas $\varphi$, $\psi$, $\theta$, $\theta'$ denotatum alias per characteristicas $\Phi$, $\Psi$, $\Theta$, $\Theta'$ denotandas adhibere, quas perinde ab $F$ pendere supponimus ut illas ab $f$. Quae in disquisitione generali erant $\sigma$, $\tau'$, hic manifesto erunt $0$: pro $\tau$ vero hic simpliciter literam $T$ adoptabimus, ut indicet non superficiem totam spatii $S$, sed eam partem, quae fluido contigua est. Hoc pacto pars tertia expressionis $\Omega$ fit, generaliter loquendo,
\[
=\pi cCT\Theta0
\]
exceptis etiam hic duobus casibus, puta

3) Si apud partem sensibilem $T'$ superficiei $T$ fluidum crassitiem insensibilem habet, indefinite per $\rho$ exprimendam, accedet terminus
\[
-\pi cC\int\Theta'\rho.\mathrm{d}T'
\]

4) Si superficies vasis praeter partem $T$ fluido contiguam, offert aliam $T''$ in distantia quidem sed insensibili a fluido positam, accedet, denotante $\rho$ indefinite hac distantiam pro quolibet puncto, terminus
\[
+\pi cC\int\Theta'\rho.\mathrm{d}T''
\]
Superfluum foret, exceptioni primae, quatenus sub tertia non continetur, nec non secundae vel quartae immorari: etiamsi enim aequilibrium fluidi in casibus quibusdam huc referendis, attamen maxime specialibus, locum habere queat, tale aequilibrium nec stabile neque experimentis accessibile esse posset. Contra casus exceptus primus, quatenus sub tertio continetur, utique theoriae essentialis est, verumtamen aliquantisper hic seponetur, ut conditiones aequilibrii, quatenus absque cute fluidi insensibili, vasi adhaerente, consistere potest, explorentur.

Dum itaque omnes has exceptiones seponimus, expressio, cuius valor in statu aequilibrii maximum esse debet, haec erit
\[
-gc\int z\mathrm{d}s+\frac12ccs\psi0-\frac12\pi cct\theta0+\pi cCT\Theta0
\]
et quum in omnibus mutationibus, quas figura fluidi subire potest, spatium $s$ invariatum maneat, expressio sequens
\[
\int z\mathrm{d}s+\frac{\pi c\theta0}{2g}.t-\frac{\pi C\Theta0}{g}.T
\]
in statu aequilibrii \textit{minimum} esse debebit.

\SourceLeaf{59}Iam supra monuimus, $\frac{c\theta0}{g}$ exhibere spatium duarum dimensionum, idemque de $\frac{C\Theta0}{g}$ valet. Statuendo itaque
\[
\frac{\pi c\theta0}{2g}=\alpha\alpha,\qquad\frac{\pi C\Theta0}{2g}=\beta\beta
\]
erunt $\alpha$, $\beta$ lineae constantes a relatione gravitatis ad intensitatem virium, quas partes fluidi a se mutuo et a moleculis vasis patiuntur, pendentes; et si porro partem liberam superficiei fluidi, i.\ e.\ eam, quae vasi non est contigua, per $U$ denotamus. ut habeatur $t=T+U$, minimum esse debet in statu aequilibrii expressio sequens. abhinc per $W$ denotanda:
\[
\int z\mathrm{d}s+(\alpha\alpha-2\beta\beta)T+\alpha\alpha U
\]

\Article{19}
Antequam quae ex hoc theoremate gravissimo sequuntur generaliter et complete evolvamus, operae pretium erit ostendere, quanta facilitate phaenomenon principale tuborum capillarium inde demanet.

Consideremus fluidum in aequilibrio in vase bicrurali, ita ut pars superficiei liberae fluidi sit in primo crure, pars alia in secundo: parietes vasis in confiniis harum partium verticales supponimus. Sit $a$ area sectionis horizontalis internae primi cruris (vel exactius proiectionis horizontalis superficiei liberae fluidi in primo crure), $b$ eiusdem peripheria, denique $ah$ volumen fluidi in hoc crure, pariete verticali deorsum usque ad planum, a quo numerantur distantiae $z$, continuato, sive, quod eodem redit, $h$ altitudo media fluidi supra hoc planum: similia denotentur pro secundo crure per literas $a'$, $b'$, $h'$. Si statum fluidi mutationem infinite parvam subire concipimus, et quidem talem, ut utraque superficiei liberae pars figuram suam servet, variatio partis primae expressionis $W$, puta integralis $\int z\mathrm{d}s$, manifesto erit
\[
=ah\mathrm{d}h+a'h'\mathrm{d}h
\]
variatio ipsius $T$ autem
\[
=b\mathrm{d}h+b'\mathrm{d}h'
\]
denique per hyp $\mathrm{d}U=0$. Hinc colligitur
\[
\mathrm{d}W=ah\mathrm{d}h+a'h'\mathrm{d}h'-(2\beta\beta-\alpha\alpha)(b\mathrm{d}h+b'\mathrm{d}h')
\]
\SourceLeaf{60}Porro quum volumen integrum fluidi invariatum maneat, erit
\[
a\mathrm{d}h+a'\mathrm{d}h'=0
\]
et proin
\[
\mathrm{d}W=\mathrm{d}h[a(h-h')-(2\beta\beta-\alpha\alpha)(b-\frac{ab'}{a'})]
\]
Conditio itaque, ut $W$ in statu aequilibrii sit minimum, perducit ad aequationem, phaenomenon principale tuborum capillarium implicantem
\[
h-h'=(2\beta\beta-\alpha\alpha)(\frac{b}{a}-\frac{b'}{a'})
\]
sponteque patet, huic aequationi revera respondere valorem \textit{minimum} ipsius $W$, quum valor ipsius $\frac{\mathrm{d}\mathrm{d}W}{\mathrm{d}h^2}$ fiat $=a+\frac{aa}{a'}$, i.\ e.\ natura sua positivus

Crus secundum priori largius pronunciatur, si quotiens $\frac{a'}{b'}$ est maior quam $\frac{a}{b}$; fluidum itaque in crure arctiori magis depressum vel magis elevatum erit quam in largiori, prout quadratum $\beta\beta$ minus vel maius est quam $\frac12\alpha\alpha$; et si forte haberetur $\beta\beta=\frac12\alpha\alpha$, altitudo in utroque crure eadem foret. Si crus secundum tam largum est, ut $\frac{b'}{a'}$ negligi possit prae $\frac{b}{a}$, erit proxime
\[
h-h'=(2\beta\beta-\alpha\alpha)\frac{b}{a}
\]
In tubis itaque capillaribus cylindricis fluidi depressio vel elevatio diametro tubo reciproce proportionalis est. Haec omnia tum cum experientia tum cum iis, quae ill.\ \textsc{Laplace} per theoriam stabilire conatus est, conveniunt.

Si vas pluribus cruribus verticalibus inter se communicantibus instructum est, designent $a''$, $b''$, $h''$ pro tertio, $a'''$, $b'''$, $h'''$ pro quarto etc.\ eadem, quae $a$, $b$, $h$ pro primo, eritque etiam
\[
\begin{gathered}
h-h''=(2\beta\beta-\alpha\alpha)(\frac{b}{a}-\frac{b''}{a'})\\
h-h'''=(2\beta\beta-\alpha\alpha)(\frac{b}{a}-\frac{b'''}{a'''})
\end{gathered}
\]
Concinnius hae aequationes ita exhibentur:
\[
\begin{aligned}
h-(2\beta\beta-\alpha\alpha)\frac{b}{a}&=h'-(2\beta\beta-\alpha\alpha)\frac{b'}{a'}\\
&=h''-(2\beta\beta-\alpha\alpha)\frac{b''}{a''}=h'''-(2\beta\beta-\alpha\alpha)\frac{b'''}{a'''}\text{etc.}
\end{aligned}
\]
Quum planum horizontale, a quo altitudines numerantur, arbitrarium sit, patet, si illud ita assumatur, ut sit
\[
h=(2\beta\beta-\alpha\alpha)\frac{b}{a}
\]
\SourceLeaf{61}etiam in reliquis cruribus fore
\[
\begin{gathered}
h'=(2\beta\beta-\alpha\alpha)\frac{b'}{a'},\qquad h''=(2\beta\beta-\alpha\alpha)\frac{b''}{a''},\\
h'''=(2\beta\beta-\alpha\alpha)\frac{b'''}{a'''}\quad\text{etc.}
\end{gathered}
\]
Hocce planum, cuius conceptum infra generalius stabiliemus, vocari potest planum horizontale normale (plan de niveau). Supponendo (si opus est) parietes verticales singulorum crurium usque ad hoc planum productos, $ah$, $a'h'$, $a''h''$ etc.\ expriment, pro $2\beta\beta>\alpha\alpha$, quantitates fluidi in singulis cruribus supra hoc planum elevati, vel pro $2\beta\beta<\alpha\alpha$, quantitates fluidi infra hoc planum in singulis cruribus deficientis: hae itaque quantitates aequales sunt productis ex area constante $2\beta\beta-\alpha\alpha$ in circumferentias $b$, $b'$, $b''$, $b'''$ etc.

\Article{20}
Superest iam, ut e theoremate art.\ 18 indolem figurae aequilibrii determinemus, cuius negotii cardo vertitur in evolutione generali variationis, quam expressio $W$ patitur, dum figura spatii a fluido impleti mutationem quamcunque infinite parvam subit. Sed quum calculus variationum integralium duplicium pro casu, ubi etiam limites tamquam variabiles spectari debent, hactenus parum excultus sit, hanc disquisitionem subtilem paullo profundius petere oportet.

Considerabimus superficiei, quae spatium $s$ a reliquo spatio separat, partem $U$, atque quodvis illius punctum per tres coordinatas $x$, $y$, $z$ determinari supponemus, quarum tertia sit distantia a plano horizontali arbitrario. Spectari itaque poterit $z$ tamquam functio indeterminatarum $x$, $y$, cuius differentialia partialia secundum morem suetum, sed omissis vinculis, per
\[
\frac{\mathrm{d}z}{\mathrm{d}x}.\mathrm{d}x,\qquad\frac{\mathrm{d}z}{\mathrm{d}y}.\mathrm{d}y
\]
denotabimus. In quovis superficiei puncto rectam superficiei normalem et respectu spatii $s$ extrorsum directam concipimus, cosinusque angulorum inter hanc normalem atque rectas axibus coordinatarum $x$, $y$. $z$ parallelas per $\xi$, $\eta$. $\zeta$ denotamus. Hoc pacto erit
\[
\begin{gathered}
\xi\xi+\eta\eta+\zeta\zeta=1\\
\frac{\mathrm{d}z}{\mathrm{d}x}=-\frac{\xi}{\zeta},\qquad\frac{\mathrm{d}z}{\mathrm{d}y}=-\frac{\eta}{\zeta}
\end{gathered}
\]
Limes superficiei $U$ erit linea in se rediens, quam per $P$ denotamus, et dum
%
\SourceLeaf{62}motu continuo descripta supponitur, eius elementa $\mathrm{d}P$ (perinde ut elementa superficiei $\mathrm{d}U$) semper positive accipiemus. Cosinus angulorum, quos directio elementi $\mathrm{d}P$ facit cum axibus coordinatarum $x,y,z$, per $X,Y,Z$ denotamus: ne vero sensus directionis ambiguus maneat, hanc ita decernimus, ut ipsa primo loco, directio normalis in elementum $\mathrm{d}P$ superficiem $U$ tangentis et huius respectu introrsum ductae secundo loco, denique normalis in superficiem respectuque spatii $s$ extrorsum ducta tertio loco, constituant systema trium rectarum similiter deinceps sitarum, ut axes coordinatarum $x,y,z$. Ita facile perspicietur (cf. \textit{Disquiss. gen. circa superficies curvas} art. 2), cosinus angulorum inter directionem illam secundam atque axes coordinatarum $x,y,z$ esse resp.
\[
\eta^0Z-\zeta^0Y,\qquad \zeta^0X-\xi^0Z,\qquad \xi^0Y-\eta^0X
\]
si $\xi^0,\eta^0,\zeta^0$ sint valores ipsarum $\xi,\eta,\zeta$ pro puncto elementi $\mathrm{d}P$.

\Article{21}
His ita praeparatis supponamus, superficiem $U$ pati mutationem qualemcunque infinite parvam. Si sufficeret, tales tantummodo mutationes considerare, pro quibus limes $P$ semper invariatus. vel saltem in eadem superficie verticali maneret, manifesto soli coordinatae tertiae $z$ variationem inducere oporteret, quo pacto problema longe facilius evaderet; sed quum problema maxima generalitate nobis ventilandum sit, in tali investigationis modo consideratio variabilitatis limitum in ambages incommodas concinnitatemque turbantes perduceret; quamobrem praestabit, statim ab initio omnes tres coordinatas variationi subiicere. Rem itaque sic imaginabimur, ut cuivis puncto superficiei, cuius coordinatae sunt $x,y,z$, substituamus aliud, cuius coordinatae sint $x+\delta x$, $y+\delta y$, $z+\delta z$, ubi $\delta x,\delta y,\delta z$ spectari possunt tamquam functiones indeterminatae ipsarum $x,y$, sed quarum valores manent infinite parvae. Inquiramus nunc in variationes singulorum elementorum expressionis $W$, et quidem initium faciamus a variatione ipsius elementi $\mathrm{d}U$.

Concipiamus elementum superficiei $U$ triangulare $\mathrm{d}U$ inter puncta, quorum coordinatae sint
\[
\begin{array}{lll}
x,&y,&z\\
x+\mathrm{d}x,&y+\mathrm{d}y.&z+\frac{\mathrm{d}z}{\mathrm{d}x}.\mathrm{d}x+\frac{\mathrm{d}z}{\mathrm{d}y}.\mathrm{d}y\\
x+\mathrm{d}'x,&y+\mathrm{d}'y,&z+\frac{\mathrm{d}z}{\mathrm{d}x}.\mathrm{d}'x+\frac{\mathrm{d}z}{\mathrm{d}y}.\mathrm{d}'y
\end{array}
\]
\SourceLeaf{63}Area duplex huius trianguli per principia nota invenitur
\[
=(\mathrm{d}x.\mathrm{d}'y-\mathrm{d}y.\mathrm{d}'x)\BareRoot{[1+(\frac{\mathrm{d}z}{\mathrm{d}x})^2+(\frac{\mathrm{d}z}{\mathrm{d}y})^2]}
\]
si, quod licet, supponimus, $\mathrm{d}x.\mathrm{d}'y-\mathrm{d}y.\mathrm{d}'x$ esse quantitatem positivam.

In superficie variata loco illorum punctorum tria alia habebimus, quorum coordinatae erunt
\[
\begin{array}{ll}
\text{puncti primi}&x+\delta x,\quad y+\delta y,\quad z+\delta z
\end{array}
\]
puncti secundi
\[
\begin{gathered}
x+\mathrm{d}x+\delta x+\frac{\mathrm{d}\delta x}{\mathrm{d}x}.\mathrm{d}x+\frac{\mathrm{d}\delta x}{\mathrm{d}y}.\mathrm{d}y\\
y+\mathrm{d}y+\delta y+\frac{\mathrm{d}\delta y}{\mathrm{d}x}.\mathrm{d}x+\frac{\mathrm{d}\delta y}{\mathrm{d}y}.\mathrm{d}y\\
z+\frac{\mathrm{d}z}{\mathrm{d}x}.\mathrm{d}x+\frac{\mathrm{d}z}{\mathrm{d}y}.\mathrm{d}y+\delta z+\frac{\mathrm{d}\delta z}{\mathrm{d}x}.\mathrm{d}x+\frac{\mathrm{d}\delta z}{\mathrm{d}y}.\mathrm{d}y
\end{gathered}
\]
puncti tertii
\[
\begin{gathered}
x+\mathrm{d}'x+\delta x+\frac{\mathrm{d}\delta x}{\mathrm{d}x}.\mathrm{d}'x+\frac{\mathrm{d}\delta x}{\mathrm{d}y}.\mathrm{d}'y\\
y+\mathrm{d}'y+\delta y+\frac{\mathrm{d}\delta y}{\mathrm{d}x}.\mathrm{d}'x+\frac{\mathrm{d}\delta y}{\mathrm{d}y}.\mathrm{d}'y\\
z+\frac{\mathrm{d}z}{\mathrm{d}x}.\mathrm{d}'x+\frac{\mathrm{d}z}{\mathrm{d}y}.\mathrm{d}'y+\delta z+\frac{\mathrm{d}\delta z}{\mathrm{d}x}.\mathrm{d}'x+\frac{\mathrm{d}\delta z}{\mathrm{d}y}.\mathrm{d}'y
\end{gathered}
\]
Area duplex trianguli inter haec puncta invenitur per eandem methodum
\[
=(\mathrm{d}x.\mathrm{d}'y-\mathrm{d}y.\mathrm{d}'x)\BareRoot{N}
\]
si brevitatis caussa per $N$ denotatur aggregatum
\[
\begin{aligned}
&[(1+\frac{\mathrm{d}\delta x}{\mathrm{d}x})(1+\frac{\mathrm{d}\delta y}{\mathrm{d}y})-\frac{\mathrm{d}\delta x}{\mathrm{d}y}.\frac{\mathrm{d}\delta y}{\mathrm{d}x}]^2\\
+&[(1+\frac{\mathrm{d}\delta x}{\mathrm{d}x})(\frac{\mathrm{d}z}{\mathrm{d}y}+\frac{\mathrm{d}\delta z}{\mathrm{d}y})-\frac{\mathrm{d}\delta x}{\mathrm{d}y}(\frac{\mathrm{d}z}{\mathrm{d}x}+\frac{\mathrm{d}\delta z}{\mathrm{d}x})]^2\\
+&[(1+\frac{\mathrm{d}\delta y}{\mathrm{d}y})(\frac{\mathrm{d}z}{\mathrm{d}x}+\frac{\mathrm{d}\delta z}{\mathrm{d}x})-\frac{\mathrm{d}\delta y}{\mathrm{d}x}(\frac{\mathrm{d}x}{\mathrm{d}y}+\frac{\mathrm{d}\delta z}{\mathrm{d}y})]^2
\end{aligned}
\]
Facta evolutione et reiectis quantitatibus secundi ordinis, invenitur
\[
\BareRoot{N}=\BareRoot{[1+(\frac{\mathrm{d}z}{\mathrm{d}x})^2+(\frac{\mathrm{d}z}{\mathrm{d}y})^2]}.\left[1+\frac{L}{1+(\frac{\mathrm{d}z}{\mathrm{d}x})^2+(\frac{\mathrm{d}z}{\mathrm{d}y})^2}\right]
\]
si brevitatis gratia per $L$ denotatur aggregatum
\SourceLeaf{64}\[
\begin{aligned}
&\frac{\mathrm{d}\delta x}{\mathrm{d}x}[1+(\frac{\mathrm{d}z}{\mathrm{d}y})^2]-\frac{\mathrm{d}\delta x}{\mathrm{d}y}.\frac{\mathrm{d}z}{\mathrm{d}x}.\frac{\mathrm{d}z}{\mathrm{d}y}-\frac{\mathrm{d}\delta y}{\mathrm{d}x}.\frac{\mathrm{d}z}{\mathrm{d}x}.\frac{\mathrm{d}z}{\mathrm{d}y}\\
&+\frac{\mathrm{d}\delta y}{\mathrm{d}y}[1+(\frac{\mathrm{d}z}{\mathrm{d}x})^2]+\frac{\mathrm{d}\delta z}{\mathrm{d}x}.\frac{\mathrm{d}z}{\mathrm{d}x}+\frac{\mathrm{d}\delta z}{\mathrm{d}y}.\frac{\mathrm{d}z}{\mathrm{d}y}
\end{aligned}
\]
Est itaque ratio trianguli primi ad secundum ut $1$ ad
\[
1+\frac{L}{1+(\frac{\mathrm{d}z}{\mathrm{d}x})^2+(\frac{\mathrm{d}z}{\mathrm{d}y})^2}
\]
adeoque independens a figura trianguli $\mathrm{d}U$, resultatque
\[
\delta\mathrm{d}U=\frac{L\mathrm{d}U}{1+(\frac{\mathrm{d}z}{\mathrm{d}x})^2+(\frac{\mathrm{d}z}{\mathrm{d}y})^2}
\]
sive in terminis explicitis
\[
\begin{aligned}
\delta\mathrm{d}U=\mathrm{d}U\big(&\frac{\mathrm{d}\delta x}{\mathrm{d}x}(\eta\eta+\zeta\zeta)-\frac{\mathrm{d}\delta x}{\mathrm{d}y}.\xi\eta-\frac{\mathrm{d}\delta y}{\mathrm{d}x}.\xi\eta\\
&+\frac{\mathrm{d}\delta y}{\mathrm{d}y}(\xi\xi+\zeta\zeta)-\frac{\mathrm{d}\delta z}{\mathrm{d}x}.\xi\zeta-\frac{\mathrm{d}\delta z}{\mathrm{d}y}.\eta\zeta\big)
\end{aligned}
\]

\Article{22}
Variationem totius superficiei $U$ obtinebimus per integrationem huius expressionis per omnia elementa $\mathrm{d}U$ extendendam. Ad hunc finem duas huius integralis partes, puta
\[
\int\mathrm{d}U.((\eta\eta+\zeta\zeta)\frac{\mathrm{d}\delta x}{\mathrm{d}x}-\xi\eta\frac{\mathrm{d}\delta y}{\mathrm{d}x}-\xi\zeta\frac{\mathrm{d}\delta z}{\mathrm{d}x})=A
\]
atque
\[
\int\mathrm{d}U(-\xi\eta\frac{\mathrm{d}\delta x}{\mathrm{d}y}+(\xi\xi+\zeta\zeta)\frac{\mathrm{d}\delta y}{\mathrm{d}y}-\eta\zeta\frac{\mathrm{d}\delta z}{\mathrm{d}y})=B
\]
seorsim tractabimus.

Concipiatur planum axi coordinatarum $y$ normale, et quidem tale, ut valor determinatus ipsius $y$, ei competens, sit intra ambitum valorum extremorum, quos habet $y$ in superficie $U$. Hoc planum peripheriam $P$ secabit vel in duobus, vel in quatuor, vel in sex etc. punctis, quorum coordinatae primae sint deinceps $x^0,x',x''$ etc.; perinde reliquae quantitates ad haec puncta pertinentes per indices distinguantur. Eodem modo secetur superficies per aliud planum illi infinite propinquum et parallelum, cui competat coordinata secunda $y+\mathrm{d}y$; inter haec plana reperientur elementa peripheriae $\mathrm{d}P^0$, $\mathrm{d}P'$, $\mathrm{d}P''$ etc., perspicieturque facile, haberi
\[
\mathrm{d}y=-Y^0\mathrm{d}P^0=+Y'\mathrm{d}P'=-Y''\mathrm{d}P''=+Y'''\mathrm{d}P'''\quad\text{etc.}
\]
\SourceLeaf{65}Si insuper concipimus infinite multa plana axi coordinatarum $x$ normalia, cuivis elemento $\mathrm{d}x$ inter $x^0$ et $x'$, vel inter $x''$ et $x'''$ etc. sito respondebit elementum $\mathrm{d}U=\frac{\mathrm{d}x.\mathrm{d}y}{\zeta}$, unde patet, eam partem integralis $A$, quae respondet parti superficiei inter plana $y,y+\mathrm{d}y$ sitae, haberi ex integratione
\[
\mathrm{d}y\int\mathrm{d}x.(\frac{\eta\eta+\zeta\zeta}{\zeta}.\frac{\mathrm{d}\delta x}{\mathrm{d}x}-\frac{\xi\eta}{\zeta}.\frac{\mathrm{d}\delta y}{\mathrm{d}x}-\xi\frac{\mathrm{d}\delta z}{\mathrm{d}x})
\]
extensa ab $x=x^0$ usque ad $x=x'$, dein ab $x=x''$ usque ad $x=x'''$ etc. Indefinite vero hoc integrale exhibetur per
\[
\begin{aligned}
&(\frac{\eta\eta+\zeta\zeta}{\zeta}.\delta x-\frac{\xi\eta}{\zeta}.\delta y-\xi\delta z)\mathrm{d}y\\
&-\mathrm{d}y\int(\delta x.\frac{\mathrm{d}\frac{\eta\eta+\zeta\zeta}{\zeta}}{\mathrm{d}x}-\delta y.\frac{\mathrm{d}\frac{\xi\eta}{\zeta}}{\mathrm{d}x}-\delta z.\frac{\mathrm{d}\xi}{\mathrm{d}x})\mathrm{d}x
\end{aligned}
\]
unde colligitur, prodire pro casu nostro
\[
\begin{aligned}
&(\frac{\eta^0\eta^0+\zeta^0\zeta^0}{\zeta^0}.\delta x^0-\frac{\xi^0\eta^0}{\zeta^0}.\delta y^0-\xi^0\delta z^0)Y^0\mathrm{d}P^0\\
+&(\frac{\eta'\eta'+\zeta'\zeta'}{\zeta'}.\delta x'-\frac{\xi'\eta'}{\zeta'}.\delta y'-\xi'\delta z')Y'\mathrm{d}P'\\
+&(\frac{\eta''\eta''+\zeta''\zeta''}{\zeta''}.\delta x''-\frac{\xi''\eta''}{\zeta''}.\delta y''-\xi''\delta z'')Y''\mathrm{d}P''\\
+&\text{etc.}\\
-&\int\zeta\mathrm{d}U.(\delta x.\frac{\mathrm{d}\frac{\eta\eta+\zeta\zeta}{\zeta}}{\mathrm{d}x}-\delta y.\frac{\mathrm{d}\frac{\xi\eta}{\zeta}}{\mathrm{d}x}-\delta z.\frac{\mathrm{d}\xi}{\mathrm{d}x})
\end{aligned}
\]
sive, quod idem est,
\[
\begin{aligned}
&\Sigma(\frac{\eta\eta+\zeta\zeta}{\zeta}.\delta x-\frac{\xi\eta}{\zeta}.\delta y-\xi\delta z)Y\mathrm{d}P\\
&-\int\zeta\mathrm{d}U.(\delta x.\frac{\mathrm{d}\frac{\eta\eta+\zeta\zeta}{\zeta}}{\mathrm{d}x}-\delta y.\frac{\mathrm{d}\frac{\xi\eta}{\zeta}}{\mathrm{d}x}-\delta z.\frac{\mathrm{d}\xi}{\mathrm{d}x})
\end{aligned}
\]
ubi tum summatio per omnia elementa $\mathrm{d}P$, tum integratio per omnia elementa $\mathrm{d}U$, intra plana $y$ et $y+\mathrm{d}y$ sita, extendenda est.

Tota itaque quantitas $A$ exprimetur per
\[
\begin{aligned}
&\int(\frac{\eta\eta+\zeta\zeta}{\zeta}.\delta x-\frac{\xi\eta}{\zeta}.\delta y-\xi\delta z)Y\mathrm{d}P\\
&-\int\zeta\mathrm{d}U(\delta x.\frac{\mathrm{d}\frac{\eta\eta+\zeta\zeta}{\zeta}}{\mathrm{d}x}-\delta y.\frac{\mathrm{d}\frac{\xi\eta}{\zeta}}{\mathrm{d}x}-\delta z.\frac{\mathrm{d}\xi}{\mathrm{d}x})
\end{aligned}
\]
ubi integrationem priorem per totam peripheriam $P$, posteriorem per totam superficiem $U$ extendere oportet.

\SourceLeaf{66}\Article{23}
Per ratiocinia prorsus similia invenimus
\[
\begin{aligned}
B={}&\int(\frac{\xi\eta}{\zeta}.\delta x-\frac{\xi\xi+\zeta\zeta}{\zeta}.\delta y+\eta\delta z)X\mathrm{d}P\\
&+\int\zeta\mathrm{d}U(\delta x.\frac{\mathrm{d}\frac{\xi\eta}{\zeta}}{\mathrm{d}y}-\delta y.\frac{\mathrm{d}\frac{\xi\xi+\zeta\zeta}{\zeta}}{\mathrm{d}y}+\delta z.\frac{\mathrm{d}\eta}{\mathrm{d}y})
\end{aligned}
\]
Statuendo itaque, pro quovis puncto peripheriae $P$,
\[
\begin{aligned}
&[X\xi\eta+Y(\eta\eta+\zeta\zeta)]\delta x-[X(\xi\xi+\zeta\zeta)+Y\xi\eta]\delta y\\
&+(X\eta\zeta-Y\xi\zeta)\delta z=\zeta Q
\end{aligned}
\]
nec non, pro quovis puncto superficiei $U$,
\[
\begin{aligned}
&(\frac{\mathrm{d}\frac{\xi\eta}{\zeta}}{\mathrm{d}y}-\frac{\mathrm{d}\frac{\eta\eta+\zeta\zeta}{\zeta}}{\mathrm{d}x})\zeta\delta x+(\frac{\mathrm{d}\frac{\xi\eta}{\zeta}}{\mathrm{d}x}-\frac{\mathrm{d}\frac{\xi\xi+\zeta\zeta}{\zeta}}{\mathrm{d}y})\zeta\delta y\\
&+(\frac{\mathrm{d}\xi}{\mathrm{d}x}+\frac{\mathrm{d}\eta}{\mathrm{d}y})\zeta\delta z=V
\end{aligned}
\]
erit tandem
\[
\delta U=\int Q\mathrm{d}P+\int V\mathrm{d}U
\]
ubi integratio prima per totam peripheriam $P$, secunda per totam superficiem $U$ extendi debet.

\Article{24}
Formulas pro $Q$ et $V$ modo allatas notabiliter contrahere licet. Et quidem, adiumento aequationis $X\xi+Y\eta+Z\zeta=0$, $Q$ statim induit formam symmetricam sequentem:
\[
Q=(Y\zeta-Z\eta)\delta x+(Z\xi-X\zeta)\delta y+(X\eta-Y\xi)\delta z
\]

Quo etiam expressio pro $V$ eruta in formam concinniorem reducatur, observamus, e formulis
\[
\frac{\mathrm{d}z}{\mathrm{d}x}=-\frac{\xi}{\zeta},\qquad \frac{\mathrm{d}z}{\mathrm{d}y}=-\frac{\eta}{\zeta}
\]
sequi
\[
\frac{\mathrm{d}\frac{\xi}{\zeta}}{\mathrm{d}y}=\frac{\mathrm{d}\frac{\eta}{\zeta}}{\mathrm{d}x}
\]
Hinc fit
\[
\frac{\mathrm{d}\frac{\xi\eta}{\zeta}}{\mathrm{d}y}=\frac{\xi}{\zeta}.\frac{\mathrm{d}\eta}{\mathrm{d}y}+\eta\frac{\mathrm{d}\frac{\xi}{\zeta}}{\mathrm{d}y}=\frac{\xi}{\zeta}.\frac{\mathrm{d}\eta}{\mathrm{d}y}+\eta\frac{\mathrm{d}\frac{\eta}{\zeta}}{\mathrm{d}x}
\]
%
\SourceLeaf{67}Porro ex $\xi\xi+\eta\eta+\zeta\zeta=1$ deducimus
\[
\xi\frac{\mathrm{d}\xi}{\mathrm{d}x}+\eta\frac{\mathrm{d}\eta}{\mathrm{d}x}+\zeta\frac{\mathrm{d}\zeta}{\mathrm{d}x}=0
\]
atque hinc
\[
\frac{\mathrm{d}\frac{\eta\eta+\zeta\zeta}{\zeta}}{\mathrm{d}x}=\eta\frac{\mathrm{d}\frac{\eta}{\zeta}}{\mathrm{d}x}+\frac{\eta}{\zeta}.\frac{\mathrm{d}\eta}{\mathrm{d}x}+\frac{\mathrm{d}\zeta}{\mathrm{d}x}=\eta\frac{\mathrm{d}\frac{\eta}{\zeta}}{\mathrm{d}x}-\frac{\xi}{\zeta}.\frac{\mathrm{d}\xi}{\mathrm{d}x}
\]
Substitutis his valoribus in coëfficiente ipsius $\delta x$ in expressione pro $V$, ille fit
\[
=\xi(\frac{\mathrm{d}\xi}{\mathrm{d}x}+\frac{\mathrm{d}\eta}{\mathrm{d}y})
\]
Prorsus simili modo coëfficiens ipsius $\delta y$ in eadem expressione transit in
\[
\eta(\frac{\mathrm{d}\xi}{\mathrm{d}x}+\frac{\mathrm{d}\eta}{\mathrm{d}y})
\]
Hoc itaque pacto nanciscimur
\[
V=(\xi\delta x+\eta\delta y+\zeta\delta z)(\frac{\mathrm{d}\xi}{\mathrm{d}x}+\frac{\mathrm{d}\eta}{\mathrm{d}y})
\]

\Article{25}
Antequam ulterius progrediamur, significationem geometricam expressionum erutarum illustrare conveniet. Ad hunc finem directiones varias hic occurrentes intuitioni faciliori subiiciemus sequendo eum modum, quem in Disquiss. gen. circa superficies curvas introduximus, puta referendo illas ad puncta superficiei sphaericae radio $=1$ circa centrum arbitrarium descriptae. Primo itaque directiones axium coordinatarum $x,y,z$ denotabimus per puncta $(1)$, $(2)$, $(3)$; dein directionem normalis in superficiem et respectu spatii $s$ extrorsum ductae per punctum $(4)$; denique directionem rectae a quolibet superficiei puncto versus ipsius locum variatum ductae, per punctum $(5)$. Variationem loci ipsam, seu quantitatem $\BareRoot{(\delta x^2+\delta y^2+\delta z^2)}$, semper positive sumendam, brevitatis caussa per $\delta e$ denotabimus, arcumque inter duo sphaerae puncta, ut e. g. $(1)$ et $(5)$, sive angulum, qui illum arcum mensurat, ita $(1,5)$ scribemus. Erit itaque
\[
\delta x=\delta e.\cos(1,5),\quad \delta y=\delta e.\cos(2,5),\quad \delta z=\delta e.\cos(3,5)
\]

Haec pro quovis superficiei puncto valent. In eius limite, seu peripheria $P$, duae aliae directiones accedunt. Primo directio elementi $\mathrm{d}P$, cui respondeat
\SourceLeaf{68}punctum $(6)$; dein directio rectae huic normalis superficiem tangentis eiusque respectu introrsum ductae, cui respondeat punctum $(7)$. Per hypothesin nostram puncta $(6)$, $(7)$, $(4)$ eodem ordine iacent, ut $(1)$, $(2)$, $(3)$, observetur praeterea, $(4,6)$, $(4,7)$, $(6,7)$ exhibere quadrantes seu angulos rectos. Ita prodeunt aequationes iam supra (art. 20) traditae
\[
\begin{gathered}
\eta Z-\zeta Y=\cos(1,7),\qquad \zeta X-\xi Z=\cos(2,7),\\
\xi Y-\eta X=\cos(3,7)
\end{gathered}
\]
formulaeque art. praec. has formas induunt:
\[
\begin{aligned}
Q&=-\delta e.\cos(5,7)\\
V&=\delta e.\cos(4,5).(\frac{\mathrm{d}\xi}{\mathrm{d}x}+\frac{\mathrm{d}\eta}{\mathrm{d}y})
\end{aligned}
\]
Exprimit itaque $Q$ translationem cuiusvis puncti peripheriae $P$ a plano hanc tangente superficiei $U$ normali, in plaga ab hac aversa positive sumendam; factor ipsius $V$ autem $\delta e.\cos(4,5)$ manifesto indicat translationem cuiusvis puncti superficiei $U$ a plano hanc tangente, positive sumendam in plaga a spatio $s$ aversa.

Sed etiam factorem alterum ipsius $V$ per significationem geometricam explicare licet. Habemus enim
\[
\begin{gathered}
\xi=-\zeta.\frac{\mathrm{d}z}{\mathrm{d}x},\qquad \eta=-\zeta.\frac{\mathrm{d}z}{\mathrm{d}y}\\
\frac{1}{\zeta\zeta}=1+(\frac{\mathrm{d}z}{\mathrm{d}x})^2+(\frac{\mathrm{d}z}{\mathrm{d}y})^2
\end{gathered}
\]
Hinc prodit
\[
\begin{aligned}
\mathrm{d}\zeta&=\xi\zeta\zeta\mathrm{d}\frac{\mathrm{d}z}{\mathrm{d}x}+\eta\zeta\zeta\mathrm{d}\frac{\mathrm{d}z}{\mathrm{d}y}\\
\frac{\mathrm{d}\xi}{\mathrm{d}x}&=-\zeta\frac{\mathrm{dd}z}{\mathrm{d}x^2}-\frac{\mathrm{d}z}{\mathrm{d}x}.\frac{\mathrm{d}\zeta}{\mathrm{d}x}\\
&=-\zeta\frac{\mathrm{dd}z}{\mathrm{d}x^2}+\xi\xi\zeta\frac{\mathrm{dd}z}{\mathrm{d}x^2}+\xi\eta\zeta\frac{\mathrm{dd}z}{\mathrm{d}x.\mathrm{d}y}\\
&=-\zeta(\eta\eta+\zeta\zeta)\frac{\mathrm{dd}z}{\mathrm{d}x^2}+\xi\eta\zeta\frac{\mathrm{dd}z}{\mathrm{d}x.\mathrm{d}y}\\
\frac{\mathrm{d}\eta}{\mathrm{d}y}&=-\zeta\frac{\mathrm{dd}z}{\mathrm{d}y^2}+\eta\eta\zeta\frac{\mathrm{dd}z}{\mathrm{d}y^2}+\xi\eta\zeta\frac{\mathrm{dd}z}{\mathrm{d}x.\mathrm{d}y}\\
&=-\zeta(\xi\xi+\zeta\zeta)\frac{\mathrm{dd}z}{\mathrm{d}y^2}+\xi\eta\zeta\frac{\mathrm{dd}z}{\mathrm{d}x.\mathrm{d}y}
\end{aligned}
\]
et proin
\[
\begin{aligned}
\frac{\mathrm{d}\xi}{\mathrm{d}x}+\frac{\mathrm{d}\eta}{\mathrm{d}y}=-\zeta^3\big\{&\frac{\mathrm{dd}z}{\mathrm{d}x^2}[1+(\frac{\mathrm{d}z}{\mathrm{d}y})^2]-\frac{2\mathrm{dd}z}{\mathrm{d}x.\mathrm{d}y}.\frac{\mathrm{d}z}{\mathrm{d}x}.\frac{\mathrm{d}z}{\mathrm{d}y}\\
&+\frac{\mathrm{dd}z}{\mathrm{d}y^2}[1+(\frac{\mathrm{d}z}{\mathrm{d}x})^2]\big\}
\end{aligned}
\]
\SourceLeaf{69}cuius expressionis valorem constat esse
\[
=\frac{1}{R}+\frac{1}{R'}
\]
denotantibus $R,R'$ radios curvaturae extremos in puncto de quo agitur, et quidem positive accipiendos, quoties convexitas superficiei extrorsum vertitur.

\Article{26}
Examen attentum analysis nostrae inde ab art. 22 patefaciet suppositionem tacitam illi adhaerentem, scilicet quibusvis valoribus coordinatarum $x,y$ unicum tantummodo valorem ipsius $z$ respondere, atque valorem ipsius $\zeta$ ubique per totam superficiem $U$ esse positivum. Nihilominus veritas theorematis finalis, ad quod analysis ista perduxit, puta (I)
\[
\delta U=-\int\delta e.\cos(5,7).\mathrm{d}P+\int\delta e.\cos(4,5).(\frac{1}{R}+\frac{1}{R'})\mathrm{d}U
\]
ad hanc suppositionem non restringitur, sed generaliter valet. Quam generalitatem si statim ab initio amplecti voluissemus, vel quasdam ambages incurrere, vel methodum aliquantum diversam sequi oportuisset: sed ad eundem finem etiam per considerationes sequentes facile pervenire licet.

Analysis nostra manifesto independens est a suppositione, quod axis coordinatarum $z$ est verticalis, quin potius in illa situs axium prorsus arbitrarius manet, veritasque theorematis stabilita est pro omnibus superficiebus, pro quibus complexus omnium punctorum $(4)$ unico hemisphaerio includi potest; sufficit enim, talis hemisphaerii centrum (polum) pro $(3)$ adoptare.

Si vero proponitur superficies huic conditioni non satisfaciens, certe in duas pluresve partes dispesci poterit, quae singulae tali conditioni satisfaciant. Iam facile perspicietur, si superficies quaedam in duas partes divisa fuerit, veritatem theorematis pro figura tota statim sequi e veritate pro singulis partibus. Constet enim figura $U$ e partibus $U',U''$, sitque $P'$ peripheria figurae $U'$, atque $P''$ peripheria figurae $U''$; porro habeant $P',P''$ partem communem $P'''$, ita ut $P'$ constet ex $P'''$ et $P''''$, $P''$ vero ex $P'''$ et $P'''''$, unde manifesto peripheria figurae $U$ integra $P$ constabit ex $P''''$ et $P'''''$ Ita erit quidem
\[
\begin{aligned}
\int\delta e.\cos(5,7)\mathrm{d}P'&=\int\delta e.\cos(5,7)\mathrm{d}P'''+\int\delta e.\cos(5,7)\mathrm{d}P''''\\
\int\delta e.\cos(5,7)\mathrm{d}P''&=\int\delta e.\cos(5,7)\mathrm{d}P'''+\int\delta e.\cos(5,7)\mathrm{d}P'''''
\end{aligned}
\]
\SourceLeaf{70}sed probe notandum, valorem integralis $\int\delta e.\cos(5,7)\mathrm{d}P'''$, quatenus est pars prioris integralis, exacte oppositum esse valori eiusdem integralis, quatenus est pars posterioris integralis, quum cuivis puncto lineae $P'''$, in his duobus casibus directionibus oppositis describendae, loca puncti $(7)$ opposita adeoque valores oppositi factoris $\cos(5,7)$ respondeant. In additione itaque hae partes sese destruunt, fitque
\[
\int\delta e.\cos(5,7)\mathrm{d}P'+\int\delta e.\cos(5,7)\mathrm{d}P''=\int\delta e.\cos(5,7)\mathrm{d}P
\]
unde, quum habeatur $\delta U=\delta U'+\delta U''$, valor ipsius $\delta U$ cum formula allata (I) conspirans sponte demanat, dum haec formula cum valoribus variationum $\delta U',\delta U''$ quadrare supponitur.

Denique observamus, veritatem theorematis (I) etiam e considerationibus geometricis hauriri potuisse, et quidem facilius quam per methodum analyticam, quam tamen hic ideo praetulimus, ut occasionem, calculo variationum, pro integralibus duplicibus limitibus variabilibus inclusis parum hactenus exculto, aliquid lucis effundendi arriperemus, methodum alteram geometricam satis obviam lectori perito relinquentes.

\Article{27}
Superest, ut variationes evolvamus, quas elementa reliqua expressionis $W$ per variationem figurae spatii $s$ patiuntur, et primo de variatione voluminis spatii $s$ agemus.

Resumamus duo triangula in art. 21 considerata. iungamusque laterum puncta respondentia per rectas, ut oriatur solidum, cuius loco accipere licet prisma basis $\mathrm{d}U$, altitudinis $\xi\delta x+\eta\delta y+\zeta\delta z=\delta e.\cos(4,5)$, et quidem haec forma dabit altitudinem in forma positiva seu negativa, prout triangulum transpositum et proin totum solidum iacet extra vel intra spatium $s$. Hinc habemus (II)
\[
\delta s=\int\mathrm{d}U.\delta e.\cos(4,5)
\]
Porro hinc sequitur, variationem integralis $\int z\mathrm{d}s$ esse (III)
\[
\delta\int z\mathrm{d}s=\int z\mathrm{d}U.\delta e.\cos(4,5)
\]

Quod vero attinet ad variationem quantitatis $T$, ante omnia observamus, quum $P$ denotet limitem communem superficierum $T,U$, transpositiones puncto\SourceLeaf{71}rum peripheriae $P$ satisfacere debere huic conditioni, ut loca nova in superficie spatii $S$ maneant. Manifesto itaque per transpositionem elementi $\mathrm{d}P$, superficies $T$ patitur mutationem $\pm\mathrm{d}P.\delta e.\sin(5,6)$, perspicieturque facile, generaliter loquendo signum positivum vel negativum a signo quantitatis $\cos(4,5)$ pendere. Sed concinnius haec variatio exprimitur introducendo directionem novam, quae sit in plano superficiem spatii $S$ tangente, lineae $P$ normalis, et respectu spatii $s$ extrorsum ducta. Denotando per $(8)$ punctum huic directioni respondens, variatio superficiei $T$ a transpositione elementi $\mathrm{d}P$ oriunda erit $\mathrm{d}P.\delta e.\cos(5,8)$, sive (IV)
\[
\delta T=\int\mathrm{d}P.\delta e.\cos(5,8)
\]
ubi signum factoris $\cos(5,8)$ sponte decidet, utrum mutatio sit incrementum an decrementum.

Quum punctum $(6)$ sit polus circuli maximi per puncta $(7)$, $(8)$ ducti, punctumque $(5)$ iaceat in circulo maximo per puncta $(6)$, $(8)$ ducto, puncta $(5)$, $(7)$, $(8)$ formabunt triangulum in $(8)$ rectangulum, eritque adeo $\cos(5,7)=\cos(5,8).\cos(7,8)$: arcus $(7,8)$ autem est mensura anguli inter duo plana superficies spatiorum $s,S$ in eorum intersectione $P$ tangentia, et quidem inter eas horum planorum plagas, quae spatium vacuum includunt. Hunc angulum per $i$ denotabimus, unde $180^0-i$ erit angulus inter planorum plagas eas, quae spatium $s$ continent, formulaque nostra (V)
\[
\cos(5,7)=\cos(5,8).\cos i.
\]

\Article{28}
E combinatione formularum I....IV prodit variatio expressionis $W$
\[
\begin{aligned}
\delta W={}&\int\mathrm{d}U.\delta e.\cos(4,5).[z+\alpha\alpha(\frac{1}{R}+\frac{1}{R'})]\\
&-\int\mathrm{d}P.\delta e.\cos(5,8).(\alpha\alpha\cos i-\alpha\alpha+2\beta\beta)
\end{aligned}
\]
ubi integrale prius extendi debet per omnia elementa $\mathrm{d}U$ partis liberae superficiei spatii $s$, vel partium liberarum (si forte plures separatae adsint), integrale posterius autem per omnia elementa $\mathrm{d}P$ lineae vel linearum, quae illam partem liberam, vel illas partes liberas a reliquis spatio $S$ contiguis separant.

Iam quum in statu aequilibrii valor ipsius $W$ debeat esse minimum, adeoque admittere nequeat mutationem negativam pro ulla mutatione infi%
%
\SourceLeaf{72}nite parva figurae fluidi, pro qua volumen $s$ invariatum manet, i. e. pro qua
\[
\delta s=\int\mathrm{d}U.\delta e.\cos(4,5)
\]
evanescit, facile perspicitur, figuram superficiei $U$ in statu aequilibrii talem esse debere, ut in omnibus eius punctis elementum variationis $\delta W$ hoc
\[
\mathrm{d}U.\delta e.\cos(4,5).\bigl[z+\alpha\alpha(\tfrac1R+\tfrac1{R'})\bigr]
\]
proportionale sit elemento variationis $\delta s$, puta quantitati $\mathrm{d}U.\delta e.\cos(4,5)$, sive quod idem est, ut fiat
\[
z+\alpha\alpha(\tfrac1R+\tfrac1{R'})=\mathrm{Const.}
\]
Manifesto enim, si haec proportionalitas locum non haberet, valor ipsius $W$ decrementi capax foret per idoneam mutationem figurae superficiei $U$, limite $P$ adeo invariato manente. Ceterum aequatio illa pro \textit{tota} superficie $U$ valet, etiamsi haec e pluribus partibus separatis constet, dummodo fluidum ipsum cohaereat.

Aequatio ista constituit theorema fundamentale primum in theoria aequilibrii fluidorum, quod iam ab ill. \textsc{Laplace} erutum est, sed per methodum a nostra plane diversam.

Si planum, pro quo $z$ quantitati aequationis constanti aequalis est. et quod planum horizontale normale (plan de niveau) vocare possumus, loco eius, a quo coordinatae $z$ numeratae erant, adoptamus, erit
\[
z=-\alpha\alpha(\tfrac1R+\tfrac1{R'})
\]
unde protinus demanant corollaria sequentia.

I. Si planum normale superficiem liberam $U$ ullibi secat, in quovis sectionis puncto superficies necessario concavo-convexa erit, atque radius maximus convexitatis radio maximo concavitatis aequalis.

II. Supra planum normale superficies vel concavo-concava erit, vel, sicubi fuerit concavo-convexa, curvatura concava convexam superabit.

III. Infra planum normale superficies vel erit convexo-convexa, vel sicubi fuerit concavo-convexa, curvatura convexa concavam superabit.

IV. Superficies libera $U$ nequit habere partem finitam planam nisi horizontalem et cum plano normali coincidentem.

\SourceLeaf{73}\Article{29}
Aequatione, quam modo stabilivimus, subsistente, variatio valoris ipsius $W$ reducitur ad
\[
\delta W=-\int\mathrm{d}P.\delta e.\cos(5,8)(\alpha\alpha\cos i-\alpha\alpha+2\beta\beta)
\]
unde introducendo angulum $A$ talem ut sit
\[
\cos A=\frac{\alpha\alpha-2\beta\beta}{\alpha\alpha}\qquad\text{sive}\qquad\sin\tfrac12 A=\frac\beta\alpha
\]
habemus
\[
\delta W=\alpha\alpha\int\mathrm{d}P.\delta e.\cos(5,8).(\cos A-\cos i)
\]
integratione per totam lineam $P$ extensa. Memores esse debemus, factorem $\cos(5,8)$ aequalem esse ipsi $\sin(5,6)$, signo positivo vel negativo affecto, prout fluidum in motu suo virtuali apud elementum $\mathrm{d}P$ vel ultra limitem $P$ redundare, vel citra recedere concipitur. Hinc facile concludimus, in statu aequilibrii, generaliter loquendo, ubique esse debere $i=A$. Si enim in aliqua parte lineae $P$ esset $i<A$, motus virtualis primi generis in hac parte, manente parte reliqua limitis $P$ invariata, manifesto ipsi $W$ variationem negativam induceret, et perinde negativa variatio ipsius $W$ prodiret per motum virtualem fluidi secundi generis, si in ulla parte lineae $P$ esset $i>A$: utraque igitur suppositio conditioni minimi in aequilibrio adversatur.

Hoc est theorema fundamentale secundum, quod etiam investigationibus ill. \textsc{Laplace} intertextum, sed e principio virium molecularium haud demonstratum videmus.

\Article{30}
Theorema art. praec. modificatione quadam eget in casu singulari, quem silentio praeterire non licet. Tacite scilicet supposuimus, superficiem vasis iuxta totum limitem $P$ curvatura continua gaudere, ita ut in quovis huius limitis puncto \textit{unicum} planum superficiem vasis tangens exstet. Si continuitas curvaturae in aliquo puncto singulari lineae $P$ interrumpitur, sive cuspis ibi adsit, sive acies lineam $P$ traiiciens, facile perspicietur, conclusionem nostram hinc non immutari; sed aliter res se habet. si continuitas curvaturae interrupta est in parte finita lineae $P$. i. e. si superficies vasis per partem finitam lineae $P$ (vel adeo per totam hanc lineam) aciem offert. Tunc scilicet in quovis talis partis puncto bina plana
\SourceLeaf{74}superficiem vasis tangentia aderunt, quorum alterum refertur ad partem liberam superficiei vasis, alterum ad partem $T$. Retinendo itaque characterem $i$ pro angulo inter planum prius atque planum tangens superficiem $U$, denotandoque per $k$ angulum inter hoc planum et planum posterius, haud amplius erit $i+k=180^0$, sed maior minorve, prout acies est convexa vel concava. Et dum elementum variationis $\delta W$, pro motu virtuali fluidi ultra limitem $P$ redundantis, etiamnum exprimitur per
\[
\alpha\alpha\mathrm{d}P.\delta e.\sin(5,6).(\cos A-\cos i)
\]
elementum illius variationis pro motu virtuali fluidi citra limitem $P$ recedentis iam erit
\[
-\alpha\alpha\mathrm{d}P.\delta e.\sin(5,6).(\cos A+\cos k)
\]
Ne igitur valor ipsius $W$ capax sit variationis negativae, requiritur, ut neque valor ipsius $\cos A-\cos i$ sit negativus, neque valor ipsius $\cos A+\cos k$ positivus, i. e. esse debet
\[
\begin{aligned}
&\text{vel}\quad i=A,\qquad\text{vel}\quad i>A\\
&\text{atque vel}\quad k=180^0-A,\qquad\text{vel}\quad k>180^0-A
\end{aligned}
\]
In statu aequilibrii itaque esse nequit $i+k<180^0$, sive, quod idem est, \textit{in statu aequilibrii limes superficiei fluidi liberae $U$ esse nequit, per extensionem finitam, in acie concava superficiei vasis.} Contra, quoties pars illius limitis coincidit cum acie convexa, ad aequilibrium requiritur et sufficit, ut angulus inter plana fluidum et vas tangentia sit inter limites $A$ et $A+a$ (incl.), extra fluidum, sive inter $180^0-A$ et $180^0-A+a$, intra fluidum mensuratus, si angulum inter duo plana superficiem vasis utrimque ab acie tangentia in quovis puncto indefinite per $180^0-a$ denotamus, quatenus hic angulus a plaga vasis mensuratur.

\Article{31}
Constantes $\alpha\alpha$, $\beta\beta$, quarum ratio angulum $A$ determinat, a functionibus $f,F$ pendent, et quodammodo tamquam mensurae intensitatis virium molecularium, quas particulae fluidi et vasis exercent, considerari possunt. Si functiones istae ita comparatae sunt, ut $fx,Fx$ sint in ratione determinata a distantia $x$ independente, puta ut $n$ ad $N$, manifesto statuere possumus
\SourceLeaf{75}$\alpha\alpha:\beta\beta=cn:CN$, i. e. constantes $\alpha\alpha$, $\beta\beta$ erunt proportionales attractionibus, quas in eadem distantia exercent duae moleculae quoad volumen aequales, altera fluidi altera vasis. Iam quum angulus $A$ fiat acutus, recto aequalis, obtusus, duobus rectis aequalis, prout $\beta\beta<\frac12\alpha\alpha$, $\beta\beta=\frac12\alpha\alpha$, $\beta\beta>\frac12\alpha\alpha$ sed $<\alpha\alpha$, $\beta\beta=\alpha\alpha$: in sensu istius suppositionis (quae si gratuita est, tamen verisimilitudini non repugnat) dicere oportet, casum primum locum habere, quoties attractio partium fluidi mutua maior sit quam duplum attractionis partium vasis in fluidum; secundum, quoties prior attractio sit duplum posterioris; tertium, quoties prior maior quidem sit posteriori, sed minor eius duplo; denique quartum, quoties ambae attractiones sint aequales. Exemplum casus primi exhibet argentum vivum in vasibus vitreis.

\Article{32}
At quantus est valor anguli $A$ in casu eo, ubi attractio vasis maior est quam attractio partium fluidi mutua? Valor imaginarius, quem pro $\beta\beta>\alpha\alpha$ formula $\sin\frac12 A=\frac\beta\alpha$ angulo $A$ assignat, iam testatur, suppositionem aliquam in tali casu non admissibilem subesse. Revera quoties $\beta\beta>\alpha\alpha$, suppositio \textit{limitationis} superficiei $T$ cum conditione minimi respectu functionis $W$ consistere nequit. Ubicunque enim limitem posueris, patet, si ultra hunc limitem cutem fluidi tenuissimam expansam concipias, ita ut $T$ capiat augmentum $T'$, et proin $U$ augmentum huic proxime aequale, valorem functionis $W$ assumere mutationem sensibiliter aequalem quantitati negativae $-(2\beta\beta-2\alpha\alpha)T'$; quinadeo valorem ipsius $W$ tamdiu ulterioris diminutionis capacem manere, donec $T'$ totam superficiem vasis reliquam occupaverit. Valor mutationis $-(2\beta\beta-2\alpha\alpha)T'$ eo magis exactus erit, quo minor crassities accipiatur, et quatenus tantummodo de valore expressionis $W$ agitur, nihil impedit, quominus crassities usque ad evanescendum diminui concipiatur. Attamen cutis crassitiei evanescentis (probe distinguendae ab insensibili) nihil esset nisi fictio mathematica, figuraque spatii $s$ tali fictioni accommodata revera non differret ab ea, pro qua $W$ in casu $\beta\beta=\alpha\alpha$ valorem minimum acquirit.

Sed paullo aliter res se habet in problemate nostro physico, ubi talis cutis accessoria necessario gaudere debet certa crassitie, utut insensibili, quo aequilibrium consistere possit. Quoties talis pars adest, expressio $W$, uti in art. 18 docuimus, incompleta est, et denotata ea parte vasis, quam cutis tegit, per $T'$,
\SourceLeaf{76}huiusque crassitie in quovis puncto indefinite per $\rho$, expressioni $\Omega$ adhuc adiiciendi erunt termini
\[
\pi cc\int\theta'\rho.\mathrm{d}T'-\pi cC\int\Theta'\rho.\mathrm{d}T'
\]
adeoque valori ipsius $W$ hi
\[
\begin{gathered}
\frac{\pi C}g\int\Theta'\rho.\mathrm{d}T'-\frac{\pi c}g\int\theta'\rho.\mathrm{d}T'\\
=\int\mathrm{d}T'.\left(\frac{2\beta\beta}{\Theta0}.\Theta'\rho-\frac{2\alpha\alpha}{\theta0}.\theta'\rho\right)
\end{gathered}
\]
Quocirca quum valor ipsius $W$, per accessionem istius cutis, iam acceperit mutationem $(2\beta\beta-2\alpha\alpha)T'$, mutatio tota, ei valori ipsius $W$, qui omittendo cutem locum habet, adiicienda, erit
\[
-2\int\mathrm{d}T'.\left[\beta\beta\left(1-\frac{\Theta'\rho}{\Theta0}\right)-\alpha\alpha\left(1-\frac{\theta'\rho}{\theta0}\right)\right]
\]
Haec mutatio propter $\theta'0=\theta0$, $\Theta'0=\Theta0$, nulla esset pro crassitie evanescente; at quum $\theta'\rho$, $\Theta'\rho$, crescente crassitie $\rho$, citissime decrescant, et iam pro valore insensibili ipsius $\rho$ insensibiles evadant, mutatio ista citissime versus valorem $-(2\beta\beta-2\alpha\alpha)T'$ converget, atque pro statu aequilibrii fluidi, ne valor expressionis $W$ correctae capax sit ulterioris diminutionis sensibilis, sensibiliter eidem aequalis esse debebit. Ceterum investigatio completa legis, quam crassities $\rho$ sequi debet, profundiores evolutiones requireret, quibus tamen hic non immoramur, quum absque cognitione functionum $f,F$, a quibus functiones $\theta',\Theta'$ pendent, nec non propter rationes in art. 34 indicandas, nimis otiosae videri possent. Ad investigationem partis substantialis fluidi, i. e. eius, cuius dimensiones omnes sensibiles sunt, sufficit, pro casu nostro, ubi $\beta\beta>\alpha\alpha$, vas in vicinia limitis partis substantialis \textit{madefactum} concipere, i. e. cute fluida obductam, cuius crassities insensibilis quidem sit, attamen tanta, ut $\theta'\rho$, $\Theta'\rho$ negligi possint. Hoc pacto functio, quae in statu aequilibrii minimum esse debet, erit
\[
\int z\mathrm{d}s-2(\beta\beta-\alpha\alpha)(T+T')-\alpha\alpha T+\alpha\alpha U
\]
ubi $T,U$ ad solam partem substantialem fluidi referri supponuntur. Patet itaque, variationem huius functionis e mutatione virtuali figurae partis substantialis fluidi oriundam (qualis mutatio aggregatum $T+T'$ non afficit) convenire cum variatione expressionis
%
\SourceLeaf{77}%
\[
\int z\mathrm{d}s-\alpha\alpha T+\alpha\alpha U
\]
i. e. eiusdem expressionis, quae minimum esse debet pro casu $\beta\beta=\alpha\alpha$. Hinc colligimus, figuram aequilibrii fluidi in vase, pro quo $\beta\beta>\alpha\alpha$, convenire cum figura aequilibrii eiusdem fluidi in vase, pro quo $\beta\beta=\alpha\alpha$, ea tamen differentia, ut illa in aequilibrio stricto desinere debeat in cutem crassitiei insensibilis. Ceterum ill. \textsc{Laplace} iam monuit, pro illo casu vas cute fluidi insensibilis crassitie obductum aequipollere vasi tali, cuius particulae vim attractivam in fluidum exerceant vi attractivae partium fluidi mutuae aequalem.

Sponte hinc sequitur modificatio, propositionibus art. 18 circa ascensum fluidorum in tubis capillaribus verticalibus adiicienda: quoties scilicet $\beta\beta>\alpha\alpha$, in formulis illic allatis $\alpha\alpha$ loco ipsius $\beta\beta$ substituere oportet.

\Article{33}
In casu eo, ubi $\beta\beta<\alpha\alpha$, madefactio vasis per cutem fluidi insensibilis crassitiei locum habere nequit, siquidem lex functionum $\theta',\Theta'$ ea est, ut valor functionis
\[
\alpha\alpha\left(1-\frac{\theta'\rho}{\theta'0}\right)-\beta\beta\left(1-\frac{\Theta'\rho}{\Theta'0}\right)
\]
pro qua brevitatis caussa scribemus $Q\rho$, continuo crescat, dum $\rho$ a valore $0$ versus valorem sensibilem progreditur: manifesto enim pro tali functionis $Q\rho$ indole existentia talis cutis conditioni minimi repugnaret. Sponte illam indolem affert hypothesis, de qua in art. 31 loquuti sumus, puta ubi $fx,Fx$ sunt in ratione determinata ab $x$ independente, quoniam hinc etiam sequitur $\frac{\theta'\rho}{\theta'0}=\frac{\Theta'\rho}{\Theta'0}$, et proin $Q\rho=(\alpha\alpha-\beta\beta)(1-\frac{\theta'\rho}{\theta'0})$. At si functiones $f,F$ legem diversam sequerentur, haud impossibile esset, ut valore ipsius $\frac{\theta'\rho}{\theta'0}$ rapidius decrescente, quam valore ipsius $\frac{\Theta'\rho}{\Theta'0}$, functio $Q\rho$. intra ambitum valorum insensibilium ipsius $\rho$, primo fieret negativa, et postquam attigisset valorem suum minimum (i. e. extremum negativum) rursus ascenderet per valorem $0$ versus limitem suum positivum $\alpha\alpha-\beta\beta$. In tali casu aequilibrium utique postularet cutem insensibilem, cuius crassities generaliter loquendo tanta esse deberet, ut $Q\rho$ haud sensibiliter discrepet a valore suo minimo. Qui si per $-\beta'\beta'$ denotatur, erit $\beta'\beta'<\beta\beta$; figura autem partis substantialis fluidi perinde determinabitur, ac si esset in vase, cuius respectu loco quantitatis $\beta\beta$ substituere oportet $\beta'\beta'$, i. e. angulus inter planum
\SourceLeaf{78}superficiem fluidi liberam in confiniis partis substantialis tangens atque parietem vasis erit $=2\operatorname{arc.}\sin\frac{\beta'}{\alpha'}$. Sed quum valde dubium sit, an talis casus in rerum natura exstet, superfluum videtur, diutius ei immorari.

\Article{34}
Alienum foret ab instituto nostro praesente, a principiis generalibus hic stabilitis ad phaenomena specialia descendere, praesertim quod illorum principiorum essentia quadrat cum theoria ea, per quam ill. \textsc{Laplace} aequali arte et successu permulta phaenomena in aequilibrio fluidorum conspicua iam explicavit. Vastus utique superest campus, largam messem novam pollicens: sed haec curis futuris reservata maneat. Contra e re erit, quasdam annotationes adiicere, quae vel novam lucem huic argumento affundere, vel interpretationem erroneam arcere poterunt.

I. Theoria nostra non arrogat sibi determinationem figurae aequilibrii mathematice exactam, sed acquiescit in determinatione figurae talis, a qua figura aequilibrii vera differre nequit quantitate sensibili. Errares, si hoc alicui imperfectioni theoriae tribueres, quae ex asse praestitit, quantum praestare possibile est, quamdiu lex attractionis molecularis ignoratur. In statu aequilibrii functio $\Omega$ exacte maximum esse debet, adeoque functio
\[
\frac{2\pi cs\psi0}g-\frac\Omega{gc}
\]
minimum; haec autem, pro indole attractionis molecularis, non quidem exacte aequalis est functioni $W$, attamen insensibiliter tantum ab ea differt. Figura igitur, pro qua $W$ fit minimum, non est exacta figura aequilibrii, sed differentia esse debet insensibilis, quatenus quidem quaelibet mutatio sensibilis istius figurae valorem sensibiliter maiorem functionis $W$ produceret. Manifesto hinc non excluditur differentia sensibilis in curvatura superficiei, dummodo limitetur ad partem superficiei insensibilem: quapropter in figura aequilibrii exacta angulum constantem supra per $A$ denotatum haud amplius considerare licet tamquam inclinationem superficiei fluidi ad parietem vasis in ipso contactu, sed tantummodo in distantia immensurabili a vase, sive, ut ill. \textsc{Laplace} recte iam monuit, inclinatio in limite sphaerae sensibilis attractionis vasis cum valore ipsius $A$ sensibiliter coincidet.

\SourceLeaf{79}II. Probe distinguere oportet figuram aequilibrii a figura quietis. Quoties fluidum est in statu aequilibrii, certo in eo perseverare debebit. At quoties figura fluidi aliquantum a figura aequilibrii differt, nihilominus accidere potest, ut fluidum vel in quiete permaneat, vel, si moveatur, motum iam amittat, antequam statum aequilibrii attigerit, perinde ut e. g. cubus plano horizontali tantum impositus in aequilibrio versatur, sed etiam supra planum inclinatum quiescere potest, frictione motum impediente. Ita fluidum talem statum occupans, pro quo $W$ habet valorem minimum, certo quiescet: sed quoties est in statu ab illo diverso, puta ubi $W$ diminutionis capax est, ex hoc statu in statum aequilibrii eatenus tantum transibit, quatenus frictio non impediverit. Hocce autem respectu duae conditiones aequilibrii essentialiter diversae sunt. Scilicet aequatio fundamentalis prior (art. 28) independens est a mutabilitate limitis $P$, i. e. ad conditionem minimi tunc quoque necessaria, ubi hic limes invariabilis supponitur: quapropter, quatenus quidem fluidum perfecta fluiditate gaudet, ut pars una supra alteram libere gliscere possit, dum vel minima vis motum postulat, fluidum necessario illi conditioni se accommodabit. Longe vero alia est ratio principii secundi (art. 29), quod essentialiter pendet a perfecta limitis $P$ mobilitate in superficie vasis. Conditio minimi in valore ipsius $W$ utique postulat aequationem $i=A$: si vero, postquam superficies fluidi priori quidem principio se accommodavit, angulus $i$ nondum assequutus est valorem normalem, neque adeo $W$ valorem absolute minimum, transitus in statum aequilibrii perfecti fieri nequit absque translocatione limitis $P$, sive absque motu fluidi in contactu cum vase, quali motui utique obstare potest frictio. Hinc manifestum est, cur in experimentis circa eadem corpora institutis tantas differentias in valore anguli $i$ offendamus. Perinde in casu eo, ubi $\beta\beta>\alpha\alpha$, fluidum in vase, cuius parietes iam sunt madefacti, utique se componet ad legem aequilibrii, secundum quam pro parte substantiali fluidi esse debet $i=180^0$: sed in vase, cuius parietes extra fluidum etiamnum sunt sicci, fluidum a statu non aequilibrato proficiscens parietesque vasis siccas invadens iam ad quietem pervenire poterit, antequam angulus $i$ valorem $180^0$ attigit. Hinc simul elucet ratio, cur phaenomena capillaria fluidorum talium, quae madefactioni non adversantur, in tubis siccis tantas irregularitates offerant, ascensumque saepissime longe minorem, quam in tubis iam humectatis, ubi consensum pulcherrimum cum theoria semper aspicimus.

\expandafter\def\csname HistoricalNoteText7\endcsname{Observare convenit, quantitatem ab ill. \textsc{Laplace} per $H$ denotatam convenire cum nostro $\pi c\theta0$, adeoque $a$ apud illum auctorem idem denotare, quod in signis nostris est $\frac{g}{\pi c\theta0}$ sive $\frac1{2\alpha\alpha}$.}%
\SourceLeaf{80}III. Ratio constantium $\alpha,\beta$ e phaenomenis derivari nequit, quoties $\beta$ est maior quam $\alpha$: figura enim eiusdem fluidi in vasibus forma aequalibus materia diversis pro isto casu non differt nisi respectu cutis immensurabilis vas madefacientis. Quoties autem $\beta$ minor est quam $\alpha$, determinatio rationis inter has constantes possibilis quidem est adiumento anguli $i$, sed propter rationes modo allatas magnam praecisionem vix feret. Pro mercurio in vasibus vitreis ill. \textsc{Laplace} statuit angulum $i=43^0\,12'$.

Longe maioris praecisionis capax est determinatio constantis $\alpha$, praesertim si vasibus madefactionem admittentibus uti licet. Pro aqua sub temperatura $8{,}5$ graduum thermometri centesimalis statuere oportet secundum experimenta ab ill. \textsc{Laplace} citata\HistoricalNote{7}
\[
\begin{aligned}
\alpha\alpha&=7{,}5675\ \text{millim. quadr., sive}\\
\alpha&=2{,}7509\ \text{millim.}
\end{aligned}
\]
Pro spiritu vini, cuius pondus specificum $=0{,}81961$, sub eadem temperatura
\[
\begin{aligned}
\alpha\alpha&=3{,}0441\ \text{millim. quadr., sive}\\
\alpha&=1{,}7447\ \text{millim.}
\end{aligned}
\]
Pro oleo terebinthino sub temperatura $8$ graduum
\[
\begin{aligned}
\alpha\alpha&=3{,}305\ \text{millim. quadr., sive}\\
\alpha&=1{,}818\ \text{millim.}
\end{aligned}
\]
Pro mercurio, sub temperatura $10$ graduum, statuere licet, donec experimenta nova maiorem praecisionem suppeditaverint,
\[
\begin{aligned}
\alpha\alpha&=3{,}25\ \text{millim. quadr., sive}\\
\alpha&=1{,}803\ \text{millim.}
\end{aligned}
\]
Ceterum verisimile est, temperaturam eatenus tantum valorem constantis $\alpha\alpha$ afficere, quatenus densitas inde pendet, cui itaque in hac hypothesi valor ipsius $\alpha\alpha$ proportionalis erit.

\SourceLeaf{81}Valores isti conclusi sunt ex ascensione vel depressione fluidorum in tubis capillaribus: attamen valde difficile est, horum diametros exacte mensurare, difficilius, de forma circulari sectionis transversalis certitudinem acquirere. Longe maiorem praecisionem pollicentur experimenta circa diametros et volumina magnarum guttarum mercurii tabulae horizontali vel curvaturae perparvae notae insidentium, qualia iam instituerunt physici \textsc{Segner} et \textsc{Gay-Lussac}: nec non, pro liquidis vasa vitrea madefacientibus, experimenta circa dimensiones bullarum magnarum aeris in vasibus superne operculo madefacto plano horizontali vel parum et secundum radium notum curvato clausis, ad quae instituenda physicos invitamus.

IV. Ne limites huic commentationi praescriptos excederemus, applicationem principiorum nostrorum generalium hocce quidem loco ad casum simplicissimum restringere oportuit, ubi liquidum unicum in vase firmo consideratur. Nihil vero obstat, quominus theoriae summa generalitas concilietur, ita ut etiam problema plurium liquidorum in eodem vase, nec non casum eum amplectatur, ubi insuper corpora rigida, vel omnino vel ex parte libera, fluido immersa sunt. Sed harum quaestionum uberiorem expositionem ad aliam occasionem nobis reservare debemus.
%
\clearpage
\thispagestyle{empty}\SourceLeaf{83}
\pdfbookmark[0]{Intensitas vis magneticae terrestris ad mensuram ACSOLUTAM revocata. Titel}{orig-magnetism-title}\hypertarget{orig-magnetism-title}{}\zlabel{orig-magnetism-title}
\begin{center}
\vspace*{.6in}
{\large INTENSITAS\par}
\bigskip
{\Large VIS MAGNETICAE TERRESTRIS\par}
\bigskip
{\large AD MENSURAM ACSOLUTAM REVOCATA.\par}
\vspace{.4in}
COMMENTATIO\par
\vspace{.4in}
{\small AUCTORE\par}
\bigskip
CAROLO FRIDERICO GAUSS\par
\bigskip
{\small IN CONSESSU SOCIETATIS MDCCCXXXII. DEC. XV. RECITATA.\par}
\vfill
\rule{.8\textwidth}{.3pt}\par
\medskip
{\small Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol. \textsc{viii}.\par}
Gottingae \textsc{mdcccxli}.\par
\medskip
\rule{.8\textwidth}{.3pt}\par
\end{center}
\clearpage
%
\SourceLeaf{85}
\fancyhead[L]{\small Intensitas vis magneticae terrestris}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{orig-magnetism-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\pdfbookmark[0]{Intensitas vis magneticae terrestris ad mensuram absolutam revocata}{orig-magnetism-body}\hypertarget{orig-magnetism-body}{}\zlabel{orig-magnetism-body}
\par\medskip
\centerline{INTENSITAS}
\centerline{VIS MAGNETICAE TERRESTRIS}
\centerline{AD MENSURAM ABSOLUTAM REVOCATA.}
\medskip
Ad determinationem completam vis magneticae telluris in loco dato tria elementa requiruntur: declinatio seu angulus inter planum in quo agit atque planum meridianum; inclinatio directionis ad planum horizontale; denique tertio loco intensitas. Declinatio, quae respectu omnium applicationum ad usus nauticos atque geodaeticos tamquam elementum primarium consideranda est, statim ab initio observatores atque physicos exercuit, qui etiam inclinationi curas assiduas iam per saeculum dicaverunt. Contra elementum tertium, intensitas, licet aeque dignum scientiae obiectum, usque ad tempora recentiora penitus neglectum mansit. Illustri \textsc{Humboldt} inter tot alias ea quoque laus debetur, quod primus fere huic argumento animum advertit, inque itineribus suis magnam copiam observationum circa intensitatem relativam magnetismi terrestris congessit, e quibus continuum incrementum huius intensitatis, dum ab aequatore magnetico versus polum progredimur, innotuit. Permulti physici, vestigiis huius naturae scrutatoris insistentes, iam tantam determinationum copiam contulerunt, ut clarissimus et de magnetismo terrestri meritissimus vir, \textsc{Hansteen}, specimen mappae universalis lineas isodynamicas exhibentis nuper iam edere potuerit.

Methodus, qua in hoc negotio utuntur, consistit in observatione temporis, per quod eadem acus magnetica in locis diversis numerum oscillationum eundem perficit, seu numeri oscillationum in temporis intervallo eodem, intensitasque quadrato numeri oscillationum in tempore dato proportionalis ponitur: hoc modo inter se comparantur intensitates totales, dum acus inclinatoria in centro gravitatis suspensa circa axem horizontalem ad meridianum magneticum normalem oscillat, seu intensitates vis horizontalis, dum acus horizontalis circa axem ver\SourceLeaf{86}ticalem vibratur: posterior observandi modus maiorem praecisionem fert, et quae inde resultant, cognitis inclinationibus, facile ad intensitates totales reducuntur.

Manifesto nervus huius methodi pendet a suppositione, distributionem magnetismi liberi in particulis acus ad talem comparationem adhibitae in singulis experimentis invariatam mansisse: si enim vis magnetica acus lapsu temporis aliquantam debilitationem passa esset, ob id ipsum postea tardius oscillaret, observatorque talis mutationis inscius intensitati magnetismi terrestris pro loco posteriori valorem nimis parvum tribueret. Quodsi experimenta temporis intervallum mediocre complectuntur, acusque ex chalybe bene durato confecta et magnetismo caute imbuta in usum vocatur, considerabilis vigoris debilitatio parum utique metuenda erit; praeterea incertitudo minuetur, si plures acus ad comparationes adhibentur; denique isti suppositioni maior fides accrescet, si peracto itinere acus in loco primo tempus vibrationis non mutasse invenitur. Sed quaecunque cautelae adhibeantur, lenta aliqua debilitatio vis acus vix evitari, adeoque talis consensus post longiorem absentiam raro exspectari poterit; quapropter in comparatione intensitatum pro locis terrae valde dissitis plerumque tantam praecisionem et certitudinem, quantam desiderare debemus, attingere haud licebit.

Ceterum hoc methodi incommodum minus grave est, quamdiu tantum de comparatione intensitatum simultanearum vel temporibus non longe inter se distantibus respondentium agitur. At quum experientia docuerit, tum declinationem tum inclinationem in loco dato mutationes continuas pati, quae post multos annos pergrandes evadant, dubium esse nequit, quin intensitas quoque magnetismi terrestris similibus mutationibus quasi saecularibus obnoxia sit; manifesto autem, quatenus de \textit{hac} quaestione agitur, methodus ista prorsus inefficax evadit. Et tamen, ad scientiae naturalis incrementum summopere desiderandum foret, ut haec ipsa quaestio gravissima in plenissimam lucem promoveatur, quod certo fieri nequit, nisi methodo pure comparativa abrogata alia substituitur, quae a fortuitis acuum inaequalitatibus prorsus independens intensitatem magnetismi terrestris ad unitates stabiles mensurasque absolutas revocat.

Haud difficile est, principia theoretica stabilire, quibus talis methodus, diu iam in votis habita, inniti debet. Multitudo oscillationum, quas acus in tempore dato perficit, pendet tum ab intensitate magnetismi terrestris, tum a constitutione acus, puta a momento statico elementorum magnetismi liberi in illa contentorum, atque ab eius momento inertiae. Quum hoc momentum inertiae absque difficul\SourceLeaf{87}tate assignari possit, patet, observationem oscillationum nobis suppeditare productum ex intensitate magnetismi terrestris in momentum staticum magnetismi acus: sed hae duae quantitates separari nequeunt, nisi observationibus alius generis accitis, quae diversam earum combinationem implicant. Ad hunc finem accedat acus secunda, quae exponatur actioni et magnetismi terrestris et magnetismi acus primae, ut, quam rationem inter se teneant hae duae actiones, explorari possit. Utraque quidem actio pendebit a distributione magnetismi liberi in secunda acu: sed posterior insuper a constitutione acus primae, distantia centrorum, positione rectae centra iungentis respectu axium magneticorum utriusque acus, denique a lege, quam attractiones et repulsiones magneticae sequuntur. Immortalis \textsc{Tobias Mayer} primus iam coniectaverat, hanc legem cum lege gravitationis eatenus convenire, quod illae quoque actiones decrescant in ratione duplicata distantiarum: experimenta clarissimorum virorum \textsc{Coulomb} et \textsc{Hansteen} magnam huic coniecturae plausibilitatem conciliaverunt, experimentaque novissima eam ultra omne dubium evehunt. Sed probe attendendum est, hanc legem referri ad singula elementa magnetismi liberi: effectus totalis corporis magnetismo imbuti longe aliter se habebit, atque in distantiis permagnis, uti ex illa ipsa lege deducere licet, proxime ad rationem inversam triplicatam distantiarum accedet, ita ut actio acus per cubum distantiae multiplicata, distantia ceteris paribus continuo crescente, ad valorem constantem asymptotice convergat, qui, dum distantiae, linea arbitraria pro unitate accepta, per numeros exprimuntur, cum actione vis terrestris homogeneus atque comparabilis erit. Per idoneam experimentorum adornationem et tractationem limes huius rationis eruendus est; qui quum tantummodo momentum staticum magnetismi primae acus involvat, iam habebitur quotiens e divisione huius momenti per intensitatem vis terrestris ortus, qui comparatus cum producto harum quantitatum antea eruto eliminationi istius momenti statici inserviet, atque valorem intensitatis magnetismi terrestris suppeditabit.

Quod attinet ad modum, actiones magnetismi terrestris et acus primae in acum secundam ad experimenta revocandi, duplex via patet, quum acum secundam vel in statu motus vel in statu aequilibrii observare possimus. Prior modus eo redit, ut oscillationes huius acus observentur, dum actio magnetismi terrestris coniungitur cum actione acus primae in distantia idonea ita collocatae, ut ipsius axis sit in meridiano magnetico per centrum acus oscillantis ducto: hoc pacto oscillationes vel accelerabuntur vel retardabuntur, prout poli amici vel inimici sibi \SourceLeaf{88}mutuo obversi sunt, comparatioque vel temporum vibrationum pro utraque acus primae positione inter se, vel temporis alterutrius cum tempore vibrationum sub sola magnetismi terrestris actione (remota acu prima) locum habentium, rationem huius vis ad actionem primae acus docebit. Alter modus acum primam ita collocat, ut directio vis quam in regione acus secundae libere suspensae exercet, faciat angulum (e. g. rectum) cum meridiano magnetico, quo pacto haec ipsa a meridiano magnetico deflectetur, et e magnitudine deflexus ratio inter vim magneticam terrestrem atque actionem acus primae concludetur.

Ceterum modus prior essentialiter convenit cum eo, quem ill. \textsc{Poisson} iam ante aliquot annos proposuit. Sed experimenta ad ipsius normam a nonnullis physicis tentata, quae quidem mihi innotuerunt, vel successu omnino caruerunt, vel rudem tantummodo approximationem praebuerunt.

Difficultas rei inde potissimum pendet. quod ex actionibus acus in distantiis mediocribus observatis computari debet limes aliquis, qui ad distantiam quasi infinite magnam refertur, et quod eliminationes ad hunc finem necessariae tanto magis a levissimis observationum erroribus turbantur, imo pervertuntur, quo plures incognitae a statu acuum individuali pendentes eliminandae sunt: ad multitudinem perparvam incognitarum autem res tunc tantummodo deduci potest, ubi actiones in distantiis satis magnis (respectu longitudinis acuum) observatae sunt, adeoque ipsae iam perparvae evaserunt. Sed ad actiones tam parvas accurate mensurandas subsidia practica hactenus usitata non sufficiunt.

Ante omnia itaque in id mihi incumbendum esse vidi, ut subsidia nova parem, per quae tum tempora oscillationum, tum directiones acuum longe maiori praecisione, quam hactenus licuit, observare ac metiri possem. Labores ad hunc finem suscepti et per plures menses continuati, in quibus a praestantissimo \textsc{Weber} multifariam adiutus sum, ad scopum exoptatum ita perduxerunt, ut exspectationem non modo non fefellerint, sed longe superaverint, nec iam quidquam desiderandum restet, ad praecisionem experimentorum subtilitati observationum astronomicarum aequiparandam, nisi locus ab influxu ferri propinqui atque agitationum aëris plene securus. Adsunt duo apparatus simplicitate non minus quam praecisione quam praebent insignes, quorum descriptionem quidem ad aliam occasionem mihi reservare debeo, dum experimenta ad determinandam intensitatem magnetismi terrestris hactenus in observatorio nostro instituta physicis in hac commentatione trado.
%
\SourceLeaf{89}
\Article{1}
Ad explicationem phaenomenorum magneticorum duo fluida magnetica postulamus; alterum cum physicis vocamus boreale, alterum australe. Elementa fluidi alterius attrahere alterius elementa, contra bina elementa eiusdem fluidi mutuo se repellere supponimus, et quidem utramque actionem variari in ratione inversa quadrati distantiae. Veritatem huius legis per ipsas nostras observationes plenissime confirmari infra apparebit.

Fluida ista non per se apparent, sed tantummodo iuncta cum particulis ponderabilibus corporum talium, quae magnetismi capaces sunt, illorumque actiones in eo se manifestant, quod has vel ad motum sollicitant, vel motum, quem aliae vires in ipsas agentes, e. g. gravitas, producerent, impediunt vel mutant.

Actio itaque quantitatis datae fluidi magnetici in quantitatem datam vel eiusdem fluidi vel alterius in distantia data comparabilis erit cum vi motrice data, i. e. cum actione vis acceleratricis datae in massam datam, et quum fluida magnetica ipsa non nisi per effectus quos producunt cognoscere liceat, hi ipsi illorum mensurae inservire debent.

Quo igitur hanc mensuram ad notiones distinctas revocare possimus, ante omnia circa tria quantitatum genera unitates stabilire oportet, puta unitatem distantiarum, unitatem massarum ponderabilium, unitatem virium acceleratricium. Pro tertia accipi potest gravitas in loco observationis: quod si minus arridet, insuper accedere debet unitas temporis, eritque nobis vis acceleratrix ea $=1$, quae in unitate temporis mutationem velocitatis corporis in ipsius directione moti unitati aequalem gignit.

\SourceLeaf{90}
His ita intellectis, unitas quantitatis fluidi borealis ea erit, cuius vis repulsiva in aliam ipsi aequalem in distantia $=1$ positam aequivalet vi motrici $=1$, i. e. actioni vis acceleratricis $=1$ in massam $=1$, idemque de unitate quantitatis fluidi australis valebit: in hac determinatione manifesto tum fluidum agens, tum fluidum in quod agitur, in punctis physicis concentrata concipi debent. Insuper autem supponere oportet, attractionem inter quantitates datas fluidorum heteronymorum in distantia data aequalem esse repulsioni inter quantitates resp. aequales fluidorum homonymorum. Actio itaque quantitatis $m$ fluidi magnetici borealis in quantitatem $m'$ eiusdem fluidi in distantia $r$ (dum utrumque in puncto physico concentratum supponitur), exprimitur per $\frac{mm'}{rr}$, sive vi motrici $=\frac{mm'}{rr}$ in directione a priori versus posterius agenti aequivalet, manifestoque haec formula generaliter valet, si, quod semper abhinc subintelligemus, quantitas fluidi australis tamquam negativa spectatur, ubi valor negativus vis $\frac{mm'}{rr}$ pro repulsione attractionem indicabit.

Si itaque in puncto physico aequales quantitates fluidi borealis et australis simul adsunt, nulla omnino actio hinc orietur, si vero inaequales, excessus alterius tantum, quem magnetismum \textit{liberum} (positivum seu negativum) vocabimus, in considerationem veniet.

\Article{2}
Hisce suppositionibus fundamentalibus adhuc aliam, quam experientia undique confirmat, adiicere oportet, scilicet, quodvis corpus, in quo fluida magnetica adsint, semper aequalem utriusque quantitatem continere. Quinadeo experientia docet, hancce suppositionem etiam ad singulas talis corporis partes quantumvis parvas, dummodo sensibus nostris discerni possint, extendendam esse. Sed quum per ea, quae in fine art. praec. monuimus, actio eatenus tantum existere possit, quatenus aliqua separatio fluidorum locum habet, necessario hanc per intervalla tam parva fieri supponere debemus, ut mensuris nostris non sint accessibilia.

Corpus itaque magnetismi capax concipi debet tamquam compages innumerarum particularum, quarum quaevis certam quantitatem fluidi magnetici borealis et aequalem australis contineat, ita quidem, ut vel uniformiter inter se mixtae sint (magnetismus lateat), vel separationem minorem maioremve iniverint (magnetismus evolutus sit), quae tamen separatio numquam in transfusionem fluidi ab \SourceLeaf{91}una particula in aliam abire potest. Nihil refert, utrum separatio maior a maiori quantitate fluidorum quae libera evaserunt, an a maiori intervallo interposito orta supponatur: manifesto autem propter magnitudinem separationis simul eius directio in considerationem venire debet, quae prout in diversis corporis particulis vel conspirat vel refragatur, maior minorve energia totalis respectu punctorum extra corpus oriri poterit.

Quomodocunque autem distributio magnetismi liberi intra corpus se habeat, semper eius loco, per theorema generalius, substituere licet secundum certam legem aliam distributionem in sola corporis superficie, quae respectu virium extrorsum agentium illi exacte aequivaleat, ita ut elementum fluidi magnetici extra corpus ubicunque positum prorsus eandem attractionem vel repulsionem experiatur a distributione magnetismi vera intra corpus atque a fictitia in eius superficie. Eandem fictionem ad \textit{bina} corpora, quae ratione magnetismi liberi in ipsis evoluti in se invicem agunt, extendere licet, ita ut pro utroque distributio fictitia in superficie distributionis verae internae vice fungi possit. Hocce demum modo vulgari loquendi mori, qui e. g. alteri acus magneticae extremitati solum magnetismum borealem, alteri australem tribuit, sensum verum conciliare possumus, quum manifesto haec phrasis cum principio fundamentali supra enunciato, quod alia phaenomena imperiose postulant, non quadret. Sed haec obiter hic annotavisse sufficiat; de theoremate ipso, quum ad institutum praesens non sit necessarium, alia occasione copiosius agemus.

\Article{3}
\textit{Status magneticus} corporis consistit in ratione distributionis magnetismi liberi in singulis eius particulis. Respectu mutabilitatis huius status discrimen essentiale inter corpora diversa magnetismi capacia animadvertimus. In aliis, e. g. in ferro molli, ille status per levissimam vim protinus mutatur, hacque cessante status anterior redit: contra in aliis, praesertim in chalybe durato, vis certam intensitatem attigisse debet, antequam sensibilem status magnetici mutationem producere possit, vique cessante corpus vel in statu quem acquisivit permanet, vel saltem ad priorem non ex asse revenit. In corporibus itaque prioribus moleculae fluidi magnetici semper ad aequilibrium perfectum virium, quae tum inter ipsa mutuo, tum a caussis externis emanant, se componunt, vel saltem a tali aequilibrio sensibiliter vix differunt: contra in corporibus posterioris generis sta%
%
\SourceLeaf{92}tus magneticus etiam absque perfecto aequilibrio inter illas vires durabilis esse potest, si modo vires fortiores extraneae inde arceantur. Etiamsi caussa huius phaenomeni ignota sit, tamen eam ita imaginari licet, ac si partes ponderabiles corporis secundi generis motui fluidorum magneticorum cum ipsis iunctorum aliquod obstaculum frictioni simile opponant, quae resistentia in ferro molli vel nulla est, vel saltem perparva.

In disquisitione theoretica hi duo casus tractationem prorsus diversam requirunt, sed in commentatione praesente de solis corporibus secundi generis sermo erit: in experimentis, de quibus agemus, stabilitas status magnetici in singulis corporibus ad illa adhibitis erit suppositio fundamentalis, probeque proin cavendum est, ne inter experimenta alia corpora, quae hunc statum mutare possent, nimis prope accedant.

Attamen exstat quaedam caussa mutationis, cui etiam corpora secundi generis obnoxia sunt, puta calor. Nimirum experientia docet, statum magneticum corporis variari cum eius temperatura, caloremque auctum intensitatem magnetismi debilitare, ita tamen, ut nisi corpus ultra modum calefactum fuerit, cum priori temperatura prior quoque status magneticus redeat. Haec dependentia per experimenta idonea determinanda est, et si operationes ad idem experimentum pertinentes sub temperaturis inaequalibus institutae sunt, ante omnia ad eandem temperaturam revocandae erunt.

\Article{4}
Independenter a viribus magneticis, quas corpora singularia satis sibi vicina in se mutuo exercere videmus, alia vis in fluida magnetica agit, quam quum ubique terrarum se manifestet, ipsi globo terrestri tribuimus, atque magnetismum terrestrem vocamus. Duplici modo haec vis se exserit: corpora secundi generis, in quibus magnetismus evolutus est, si in centro gravitatis sustinentur, ad directionem determinatam sollicitantur: contra in corporibus primi generis fluida magnetica per istam vim sponte separantur, quae separatio, si corpora figurae idoneae eliguntur atque in positione idonea collocantur, persensibilis reddi potest. Utrumque phaenomenon explicatur, vim illam ita concipiendo, ut fluidum magneticum boreale in quovis loco versus certam directionem propellat, australe vero aequali intensitate versus oppositam. Directio prior semper intelligitur, dum de directione magnetismi terrestris loquimur, quae proin per inclinationem ad pla\SourceLeaf{93}num horizontale atque declinationem plani verticalis, in quo agit, a plano meridiano determinatur: illud \textit{planum meridianum magneticum} vocatur. Intensitas autem magnetismi terrestris per vim motricem, quam in unitatem fluidi magnetici liberi exserit, aestimanda est.

Haec vis non modo in diversis terrae locis diversa est, sed etiam in eodem loco variabilis, tum per saecula et annos. tum per anni aestates dieique horas. Respectu directionis haec variabilitas dudum quidem nota fuit: sed respectu intensitatis hactenus tantummodo per horas diei animadverti potuit, quum subsidiis ad longiora temporis intervalla aptis caruissemus. Huic defectui in posterum reductio intensitatis ad mensuram absolutam remedium afferet.

\Article{5}
Ut actio magnetismi terrestris in corpora magnetica secundi generis (qualia semper abhinc subintelligenda sunt) calculo subiiciatur, concipiatur tale corpus in partes infinite parvas divisum, sitque $\mathrm{d}m$ elementum magnetismi liberi in particula, cuius coordinatae respectu trium planorum inter se normalium et respectu corporis fixorum denotentur per $x,y,z$: elementa fluidi australis negative accipi supponimus. Ita primo patet, integrale $\int\mathrm{d}m$ per totum corpus collectum (imo per quamlibet corporis partem mensurabilem) esse $=0$. Statuamus $\int x\mathrm{d}m=X$, $\int y\mathrm{d}m=Y$, $\int z\mathrm{d}m=Z$, quae quantitates vocari poterunt momenta magnetismi liberi respectu trium planorum fundamentalium, sive respectu axium in ipsa normalium. Quum denotante $a$ quantitatem constantem arbitrariam, fiat $\int(x-a)\mathrm{d}m=X$, patet, momentum respectu axis dati pendere tantummodo ab eius directione, non autem ab eius initio. Si per initium coordinatarum axem quartum ducimus, qui cum primariis faciat angulos $A,B,C$, momentum elementi $\mathrm{d}m$ respectu huius axis erit $=(x\cos A+y\cos B+z\cos C)\mathrm{d}m$, adeoque momentum magnetismi liberi in toto corpore
\[
=X\cos A+Y\cos B+Z\cos C=V
\]
Statuatur
\[
\BareRoot{(XX+YY+ZZ)}=M,\enspace\text{atque }X=M\cos\alpha,\enspace Y=M\cos\beta,\quad Z=M\cos\gamma
\]
ducaturque axis quintus, qui cum tribus primariis faciat angulos $\alpha,\beta,\gamma$, et cum axi quarto angulum $\omega$; unde quum constet esse
\SourceLeaf{94}
\[
\cos\omega=\cos A\cos\alpha+\cos B\cos\beta+\cos C\cos\gamma,\quad\text{fiet }V=M\cos\omega
\]
Hunc axem quintum simpliciter vocamus corporis \textit{axem magneticum}, eiusque \textit{directionem} ad valorem positivum radicalis $\BareRoot{(XX+YY+ZZ)}$ referri supponimus. Si axis quartus cum hoc axe magnetico coincidit, momentum $V$ fit $=M$, quod manifesto inter omnia est maximum: momentum respectu cuiuslibet alius axis invenitur, multiplicando hoc momentum maximum (quod quoties ambiguitas non metuenda est, simpliciter momentum magnetismi vocari potest) per cosinum anguli inter hunc axem atque axem magneticum. Momentum respectu cuiusvis axis in axem magneticum normalis fit $=0$, negativum vero respectu cuiusvis axis, qui cum axe magnetico angulum obtusum facit.

Axis itaque magneticus non est recta determinata, quum per punctum quodlibet duci possit, sed tantummodo directio determinata, sive adsunt infinite multi axes magnetici inter se paralleli. E quibus si aliquem ad lubitum eligimus, longitudinemque determinatam ipsi tribuimus, eius termini vocantur poli, alter australis, a quo, alter borealis, versus quem directio axis procedit.

\Article{6}
Si in singulas fluidorum magneticorum particulas vis agit intensitate et directione constans, vis totalis in corpus inde resultans facile e principiis staticis derivatur, quum in corporibus, quae hic consideramus, particulae illae fluiditatem quasi amiserint, et cum corpore ponderabili massam unam rigidam sistant. Agat in quamvis moleculam magneticam $\mathrm{d}m$ vis motrix $=P\mathrm{d}m$ secundum directionem $D$ (ubi pro moleculis fluidi australis signum negativum iam per se directionem oppositam implicat); sint $A,B$ duo corporis puncta in directione axis magnetici iacentia, eorumque distantia $=r$, positive accepta, dum axis magneticus tendit ab $A$ versus $B$: ita facile intelligitur, si viribus istis duae novae adiungantur, utraque $=\frac{PM}{r}$, et quarum altera agat in $A$ secundum directionem $D$, altera in $B$ secundum directionem oppositam, inter omnes has vires aequilibrium fore. Quapropter vires priores aequivalebunt duabus viribus $=\frac{PM}{r}$, quarum altera in $B$ secundum directionem $D$, altera in $A$ secundum directionem oppositam agit, manifestoque hae duae vires in unam conflari nequeunt.

Si praeter vim $P$ alia similis $P'$ secundum directionem $D'$ in corporis fluida magnetica agit, eius loco iterum duae aliae vel in eadem puncta $A,B$, vel ge\SourceLeaf{95}neralius in puncta alia $A',B'$ agentia substitui possunt, dummodo $A'B'$ quoque sit axis magneticus, et quidem faciendo distantiam $A'B'=r'$, hae vires debent esse $=\frac{P'M}{r'}$, atque in $B'$ agetur secundum directionem $D'$, in $A'$ secundum oppositam, et perinde de pluribus.

Vi magneticae terrestri intra tam parvum spatium, quantum corpus experimentis subiiciendum explet, tuto intensitatem atque directionem ubique constantem (etiamsi respectu temporis variabilem) tribuere, adeoque ea, quae modo diximus, ad eam applicare licet. Sed commodum esse potest, statim ab initio in duas vires eam resolvere, alteram horizontalem $=T$, alteram verticalem, nostris regionibus deorsum tendentem, $=T'$. Quum, si pro posteriori duas alias in puncta $A',B'$ agentia substituere placet, tum punctum $A'$ tum distantiam $A'B'=r'$ pro lubitu assumere liceat, pro $A'$ adoptabimus centrum gravitatis, et denotato pondere corporis, i. e. vi motrice, quam gravitas massae corporis inducit, per $p$, statuemus $\frac{T'M}{p}=r'$. Hoc pacto effectus vis $T'$ resolvitur in vim $=p$ in $A'$ sursum, atque in aliam aequalem in $B'$ deorsum tendentem, adeoque quum prior manifesto per ipsam gravitatem destruatur, effectus vis magneticae terrestris verticalis simpliciter reducitur ad transpositionem centri gravitatis ex $A'$ in $B'$. Ceterum manifestum est, pro iis regionibus, ubi vis magnetica terrestris facit angulum acutum cum linea verticali, sive ubi eius pars verticalis fluidum magneticum boreale sursum propellit, similem transpositionem centri gravitatis in axi magnetico versus polum australem locum habere.

Ex hoc rem concipiendi modo sponte elucet, quaecunque experimenta instituantur cum acu magnetica in \textit{unico} statu magnetico, ex his solis inclinationem derivari non posse, sed opus esse ut situs centri gravitatis \textit{veri} aliunde iam innotuerit. Hic situs stabiliri solet, antequam acus magnetismo imbuatur: sed hic modus parum tutus est, quum plerumque acus chalybea iam inter ipsam fabricationem magnetismum utut debilem assumat. Necessarium itaque est pro determinatione inclinationis, ut per mutationem idoneam status magnetici acus, \textit{alia} transpositio centri gravitatis eliciatur, quae quo a priori quam maxime diversa evadat, polos invertere oportebit, quo pacto transpositio duplex obtineri potest. Ceterum transpositio centri gravitatis vel in acubus dimensionum aptissimarum magnetismoque usque ad saturationem imbutis certum limitem transcendere nequit, qui (pro transpositione simplice) in nostris regionibus est circiter $0{,}4$ millimetri, et in regionibus, ubi vis verticalis maxima est, infra $0{,}6$ millimetri ma\SourceLeaf{96}net: unde simul intelligitur, quanta subtilitas mechanica in acubus ad inclinationem determinandam destinatis requiratur.

\Article{7}
Si corporis magnetici punctum aliquod $C$ fixum supponitur, ad aequilibrium requiritur et sufficit, ut planum per $C$, centrum gravitatis atque axem magneticum ductum cum plano meridiano magnetico coincidat, praetereaque momenta, quibus vis magnetica terrestris atque gravitas illud planum circa punctum $C$ vertere nituntur, se destruant: posterior conditio eo redit, ut denotante $T$ partem horizontalem vis magneticae terrestris, $i$ inclinationem axis magnetici ad planum horizontale, esse debeat $TM\sin i$ aequalis producto e pondere corporis in distantiam centri gravitatis transpositi $B'$ a recta verticali per $C$ ducta: manifesto haec distantia esse debet a parte australi vel boreali, prout $i$ est elevatio vel depressio, et pro $i=0$, $B'$ in ipsa ista recta verticali. Quodsi iam corpus circa hanc verticalem ita motum fuerit, ut axis magneticus pervenerit in planum verticale, cuius azimuthum magneticum, i. e. angulus cum parte boreali meridiani magnetici, (ad lubitum vel versus orientem vel occasum pro positivo acceptum) sit $=u$, magnetismus terrestris exseret vim ad corpus circa axem verticalem vertendum, i. e. ad angulum $u$ minuendum, cuius momentum erit $=TM\cos i\sin u$, corpusque circa hunc axem oscillationes faciet, quarum duratio per methodos notas calculari potest. Scilicet denotando per $K$ momentum inertiae corporis respectu axis oscillationis (i. e. aggregatum molecularum ponderabilium multiplicatarum per quadrata distantiarum ab axe), et pro more per $\pi$ semicircumferentiam circuli pro radio $=1$, erit tempus unius oscillationis infinite parvae $=\pi\BareRoot{\frac{K}{TM\cos i}}$. siquidem quantitatibus $T,M$ subest unitas virium acceleratricium ea, quae in unitate temporis gignit velocitatem $=1$: reductio oscillationum finitarum ad infinite parvas simili modo ut pro oscillationibus penduli calculari poterit. Quodsi igitur tempus unius oscillationis infinite parvae ex observationibus erutum est $=t$, habebimus $TM=\frac{\pi\pi K}{tt\cos i}$, adeoque, si quod semper abhinc subintelligimus, corpus ita suspensum est, ut axis magneticus sit horizontalis
\[
TM=\frac{\pi\pi K}{tt}
\]
Si magis placet, gravitatem pro unitate virium acceleratricium adoptare, illum
%
\SourceLeaf{97}valorem per $\pi\pi l$ dividere oporteret, denotante $l$ longitudinem penduli simplicis per unitatem temporis vibrantis, ita ut generaliter habeatur $TM=\frac{K}{ttl\cos i}$, vel pro casu nostro $TM=\frac{K}{ttl}$.

\Article{8}
Si experimenta huius generis in acubus magneticis instituuntur ad filum verticale suspensis, reactio, quam torsio exserit, in experimentis subtilioribus haud negligenda erit. Distinguamus in tali filo duos diametros horizontales, alterum $D$ in termino inferiori, ubi acus adnexa est, axi magnetico acus parallelum, alterum $E$ in termino superiori, ubi filum fixum est, ipsi $D$ parallelum in statu detorsionis. Supponamus, $E$ facere cum meridiano magnetico angulum $v$, contra axem magneticum vel $D$ angulum $u$, eritque experientia duce vis torsionis, proxime saltem, angulo $v-u$ proportionalis: statuemus itaque momentum, quo haec vis angulum $u$ ipsi $v$ aequalem reddere nititur. $=(v-u)\theta$. Iam quum momentum vis magneticae terrestris ad angulum $u$ minuendum sit $=TM\sin u$, conditio aequilibrii continetur in aequatione $(v-u)\theta=TM\sin u$, quae eo plures solutiones reales admittet, quo minor est $\theta$ respectu ipsius $TM$: quatenus autem hic tantummodo de valoribus parvis ipsius $u$ agitur, tuto eius loco hanc adoptare licet $(v-u)\theta=TMu$ sive $\frac vu=\frac{TM}{\theta}+1$. In apparatibus nostris terminus fili superior brachio horizontali mobili adnexus est, quod portat indicem in peripheria circuli in gradus divisi incedentem. Etiamsi itaque error collimationis (i. e. divisio cui respondet valor $v=0$) nondum satis exacte cognitus sit, tamen iste index differentiam binorum valorum ipsius $v$ monstrat: perinde alia apparatus pars differentiam inter valores ipsius $u$ statui aequilibrii respondentes summa praecisione subministrat, patetque, valorem ipsius $\frac{TM}{\theta}+1$ e divisione differentiae inter duos valores ipsius $v$ per differentiam inter valores respondentes ipsius $u$ obtineri Quatenus inter experimenta ad hunc finem instituenda temporis intervallum aliquanto longius praeterlabitur, necesse erit, si summa praecisio desideratur, ut variationis diurnae declinationis magneticae ratio habeatur, quod facile fit adiumento observationum simultanearum in secundo apparatu, in quo fili terminus superior intactus conservatur: vix opus est monere, distantiam inter ambos apparatus tantam esse debere, ut sensibiliter se mutuo turbare nequeant.

\expandafter\def\csname HistoricalNoteText9\endcsname{Proprie haec fila partialia non sunt vere simplicia, sed tantummodo talia, qualia a mercatoribus non neta venduntur.}
\SourceLeaf{98}
\expandafter\def\csname HistoricalNoteText8\endcsname{Utraeque divisiones a laeva versus dextram crescunt.}
Ut quantam subtilitatem huiusmodi observationes admittant eluceat, exemplum e diario adscribimus. Observatae sunt $1832$ Sept $22$, salvis erroribus collimationis, declinationes $u$ atque anguli $v$ sequentes\HistoricalNote{8}:
\begin{center}
\begin{tabular}{c|c||c|c||c}
&&\multicolumn{2}{c||}{Acus prima}&Acus secunda\\
Exp.&tempus&$u$&$v$&$u$\\\hline
I&$9^h33'$ matut.&$+0^0\ 4'19''5$&$300^0$&$+0^0\ 2'12''1$\\
II&$9\ 57$&$-0\ 0\ 19{,}6$&$240$&$+0\ 1\ 37{,}7$\\
III&$10\ 16$&$-0\ 4\ 40{,}5$&$180$&$+0\ 1\ 18{,}8$
\end{tabular}
\end{center}
Sunt itaque declinationes acus primae ad statum primae observationis reductae hae
\begin{center}
\begin{tabular}{crr}
I.&$u=+0^0\ 4'19''5$&$v=300^0$\\
II&$+0\ 0\ 14{,}8$&$240$\\
III&$-0\ 3\ 47{,}2$&$180$
\end{tabular}
\end{center}
Hinc prodit valor fractionis $\frac{TM}{\theta}$ e combinatione observationum
\begin{center}
\begin{tabular}{cr}
I et II $.\ .\ .\ .\ .$&$881{,}7$\\
II et III $.\ .\ .\ .\ .$&$891{,}5$\\
I et III $.\ .\ .\ .\ .$&$886{,}6$
\end{tabular}
\end{center}

Variationes declinationis magneticae diurnae per torsionem in ratione unitatis ad $\frac{n}{n+1}$ minuuntur, statuendo $\frac{TM}{\theta}=n$, quae mutatio, si filis tam parvae torsionis, qualem exemplum praecedens exhibet, utimur, pro insensibili haberi potest. Quod vero attinet ad tempus oscillationum (infinite parvarum), e principiis dynamicis facile concluditur, hoc in ratione unitatis ad $\BareRoot{\frac{n}{n+1}}$ per torsionem minui. Proprie haec referuntur ad casum eum, ubi $v=0$: formulae vero generaliter valerent, si statueremus $\frac{TM\cos u^0}{\theta}=n$, denotando per $u^0$ valorem ipsius $u$ aequilibrio respondentem: sed differentia prorsus insensibilis erit.

\Article{9}
Coëfficiens $\theta$ principaliter pendet a longitudine, crassitie et materia fili; insuper in filis metallicis aliquantulum a temperatura, in bombycinis a statu hygrometrico: contra in illis (forsanque etiam in his, \textit{dum sunt simplicia}) haud qua\SourceLeaf{99}quam a pondere, quo onerantur, pendere videtur. Aliter vero se habet res in filis bombycis compositis, quales ad acus graviores ferendas adhibere oportet: in his $\theta$ cum pondere appenso augetur, multo tamen minor manet valore ipsius $\theta$ pro filo metallico eiusdem longitudinis eidemque ponderi ferendo apto. Ita e. g. per methodum prorsus similem ei, quam in art. praec. tradidimus (sed in alio filo aliaque acu), inventus est valor ipsius $n=597{,}4$, dum filum portabat acum cum sola supellectile ordinaria, ubi pondus integrum erat $496{,}2$ grammatum; contra $=424{,}8$, quum pondus usque ad $710{,}8$ grammata auctum esset, sive erat in casu primo $\theta=0{,}0016740\,TM$, in casu secundo $\theta=0{,}0023542\,TM$. Filum, cuius longitudo est $800$ millimetrorum, compositum est e $32$ filis simplicibus\HistoricalNote{9}, quae singula $30$ fere grammata tuto portant, atque ita ordinata sunt, ut aequalem tensionem patiantur. Ceterum verisimile est, valorem ipsius $\theta$ constare e parte constante et parte ponderi proportionali, atque partem constantem aequalem fieri aggregato valorum ipsius $\theta$ pro singulis filis simplicibus. In hac hypothesi (per experimenta hactenus nondum satis confirmata) pars constans pro exemplo allato invenitur $=0{,}0001012\,TM$, adeoque valor ipsius $\theta$ filo simplici respondens $=0{,}00000316\,TM$. Adiumento valoris ipsius $TM$ mox eruendi ex hac hypothesi colligitur, reactionem fili simplicis per arcum radio aequalem $(57^0\ 18')$ torsi aequivalere gravitati milligrammatis in vectem longitudinis circiter $\frac1{17}$ millimetri prementis.

\Article{10}
Si corpus oscillans est acus simplex figurae regularis massaeque homogeneae, momentum inertiae $K$ per methodos notas calculari potest. E. g. si corpus est parallelepipedum rectangulum, cuius latera sunt $a,b,c$, densitas $=d$, et proin massa $q=abcd$, momentum inertiae respectu axis per centrum transeuntis laterique $c$ paralleli erit $=\frac1{12}(aa+bb)q$: et quum in acubus magneticis talis formae latus, cui axis magneticus parallelus est, $a$, longe maior esse soleat latitudine $b$, pro experimentis crassioribus adeo sufficiet, statuere $K=\frac1{12}aaq$. At in experimentis subtilioribus, etiam ubi acus simplex adhibetur, suppositionem gratuitam massae perfecte homogeneae formaeque perfecte regularis aegre admit\SourceLeaf{100}teremus, et pro experimentis nostris, ubi non acus simplex, sed acus cum supellectile complicatiore iuncta oscillat, rem per talem calculum expedire omnino impossibile est, adeoque de alio modo, momentum $K$ maxima praecisione determinandi, cogitare oportuit.

Cum acu coniungebatur virga lignea transversalis, a qua pendebant duo pondera aequalia, per cuspides acutissimas in puncta virgae $A,B$ prementia: haec puncta erant in recta horizontali, in eodem plano verticali cum axe suspensionis, et utrimque inde aeque distantia. Denotando massam utriusque ponderis per $p$, distantiam $AB$ per $2r$, per accessionem huius apparatus momentum $K$ augebitur quantitate $C+2prr$, ubi $C$ est aggregatum momenti inertiae virgae respectu lineae suspensionis atque momentorum ponderum respectu axium verticalium per cuspides et centra gravitatis transeuntium. Si itaque oscillationes tum acus non oneratae, tum acus in duabus distantiis diversis oneratae, puta pro $r=r'$ atque $r=r''$ observatae, temporaque oscillationum (ad infinite parvas reductarum et ab effectu torsionis purgatarum) resp. $=t,t',t''$ inventa sunt, e combinatione aequationum
\[
\begin{aligned}
TMtt&=\pi\pi K\\
TMt't'&=\pi\pi(K+C+2pr'r')\\
TMt''t''&=\pi\pi(K+C+2pr''r'')
\end{aligned}
\]
tres incognitae $TM,K$ et $C$ erui poterunt. Praecisionem adhuc maiorem assequemur, si observatis oscillationibus pro pluribus valoribus ipsius $r$, puta pro $r=r',r'',r'''$ etc. respondentibus temporibus $t',t'',t'''$ etc., per methodum quadratorum minimorum duas incognitas $x,y$ ita determinamus, ut satisfiat quam proxime aequationibus
\[
\begin{aligned}
t'&=\BareRoot{\frac{r'r'+y}{x}}\\
t''&=\BareRoot{\frac{r''r''+y}{x}}\\
t'''&=\BareRoot{\frac{r'''r'''+y}{x}}\ \text{etc.}
\end{aligned}
\]
quo facto habebimus
\[
\begin{aligned}
TM&=2\pi\pi px\\
K+C&=2py
\end{aligned}
\]

\SourceLeaf{101}
Circa hanc methodum sequentia adhuc monere convenit.

I. Quoties acus non nimis laevigata adhibetur, sufficit, virgam ligneam simpliciter illi imponere. Quoties autem superficies acus perlaevis est, ut frictio impedire nequeat, quominus virga super illa gliscere possit, necesse est, quo totus apparatus ad instar unius corporis rigidi moveatur, virgam apparatui reliquo firmius adstringere. In utroque vero casu prospiciendum est, ut puncta $A,B$ sint satis exacte in recta horizontali.

II. Quum complexus talium experimentorum aliquot horas postulet, variabilitas intensitatis magnetismi terrestris intra hoc temporis spatium, siquidem summa praecisio desideratur, haud negligenda est. Quocirca antequam eliminatio suscipiatur, tempora observata ad valorem constantem ipsius $T$, e. g. ad valorem medium experimento primo respondentem, reducere oportet. Ad hunc finem observationibus simultaneis in alia acu (perinde ut in art.\,8.) opus est, quae si tempus unius oscillationis pro temporibus mediis singulorum experimentorum resp. prodiderunt $=u,u',u'',u'''$ etc., ad calculum loco valorum observatorum $t',t'',t'''$ etc. resp. adhibendi sunt hi
\[
\frac{ut'}{u'},\qquad\frac{ut''}{u''},\qquad\frac{ut'''}{u'''}\quad\text{etc.}
\]

III. Simile monitum valet circa variabilitatem ipsius $M$, a variatione temperaturae, si quae inter experimenta locum habuit, oriundam. Sed patet, reductionem modo adscriptam iam per se hanc correctionem implicare, si utraque acus aequali temperaturae mutationi subiecta fuerit, et perinde a tali mutatione afficiatur.

IV. Quoties tantummodo de valore ipsius $TM$ eruendo agitur, manifesto experimentum primum superfluum est. Attamen utile erit, experimentis acu onerata factis statim adiungere aliud acu non onerata, ut simul valor ipsius $K$ prodeat, qui experimentis alio tempore eadem acu instituendis substrui possit, quum manifesto hic valor invariatus maneat, etiamsi $T$ et $M$ lapsu temporis mutationem subire possint.

\Article{11}
Ad maiorem illustrationem huius methodi e magna copia applicationum exemplum unum hic adscribimus. Ecce conspectum numerorum, quos experimenta $1832$ Sept. $11$ instituta prodiderunt.
%
\SourceLeaf{102}
\expandafter\def\csname HistoricalNoteText10\endcsname{E. g. amplitudo oscillationum acus primae in experimento primo fuit initio $0^0\ 37'26''$, in fine $0^0\ 28'34''$; in experimento quinto initio $1^0\ 10'21''$, post $177$ oscillationes $0^0\ 45'35''$, post $677$ oscillationes $0^0\ 6'44''$.}
\begin{center}
\begin{tabular}{c||c|c||c}
&\multicolumn{3}{c}{Oscillationes simultaneae}\\
Exp.&\multicolumn{2}{c||}{acus primae}&acus secundae\\\cline{1-4}
&Oneratio&una oscillatio&una oscillatio\\
I&$r=180^{\mathrm{mm}}$&$24''63956$&$17''32191$\\
II&$r=130$&$20{,}77576$&$17{,}32051$\\
III&$r=80$&$17{,}66798$&$17{,}31653$\\
IV&$r=30$&$15{,}80310$&$17{,}30529$\\
V&sine oneratione&$15{,}22990$&$17{,}31107$
\end{tabular}
\end{center}

Tempora observata sunt ad chronometrum, cuius retardatio intra diem temporis medii erat $14''24$; utrumque pondus $p$ erat $103{,}2572$ grammatum; distantiae $r$ in millimetris microscopica praecisione determinatae; duratio unius oscillationis ad minimum ex $100$ oscillationibus (in experimento quinto adeo ex $677$ pro acu prima) conclusa reductionem ad infinite parvam iam accepit: ceterum hae reductiones propter perparvam oscillationum amplitudinem\HistoricalNote{10}, quam in apparatibus nostris salva summa praecisione adhibere licet, insensibiles sunt. Haec tempora oscillationum reducemus, primo ad valorem medium ipsius $TM$, qui inter experimentum quintum locum habuit, adiumento praeceptorum art. praec II.; dein ad valores, qui absque torsione proventuri fuissent, multiplicatione per $\BareRoot{\frac{n+1}{n}}$, ubi $n$ in quatuor primis experimentis $=424{,}8$, in quinto $=597{,}4$ (conf. art. $9$); denique ad tempus solare medium multiplicatione per $\frac{86400}{86385{,}76}$: hoc pacto nanciscimur
\begin{center}
\begin{tabular}{crl}
I.&$24''65717=t'$&pro $r'=180^{\mathrm{mm}}$\\
II.&$20{,}79228=t''$&pro $r''=130^{\mathrm{mm}}$\\
III.&$17{,}68610=t'''$&pro $r'''=80^{\mathrm{mm}}$\\
IV.&$15{,}82958=t''''$&pro $r''''=30^{\mathrm{mm}}$\\
V.&$15.24515=t$&pro acu non onerata.
\end{tabular}
\end{center}

Accipiendo pro unitatibus temporis, distantiae et massae minutum secundum, millimetrum et milligramma, ut sit $p=103257.2$, e combinatione experimenti primi cum quarto deducimus:
\SourceLeaf{103}
\[
TM=179641070,\qquad K+C=4374976000
\]
ac dein ex experimento quinto
\[
K=4230282000,\quad \text{nec non}\quad C=144694000
\]
Si vero cuncta experimenta ad calculum revocare placet, methodus quadratorum minimorum commodissime sequenti modo applicatur. Proficiscimur a valoribus approximatis incognitarum $x,y$ e combinatione experimenti primi et quarti prodeuntibus, denotatisque correctionibus adhuc adiiciendis per $\xi,\eta$, statuimus
\[
\begin{aligned}
x&=88{,}13646+\xi\\
y&=21184{,}85+\eta
\end{aligned}
\]
Hoc pacto valores calculati temporum $t'.\ t'',t''',t''''$ prodeunt per methodos obvias
\[
\begin{aligned}
t'&=24{,}65717-0{,}13988\xi+0{,}00023008\eta\\
t''&=20{,}78731-0{,}11793\xi+0{,}00027291\eta\\
t'''&=17{,}69121-0{,}10036\xi+0{,}00032067\eta\\
t''''&=15{,}82958-0{,}08980\xi+0{,}00035838\eta
\end{aligned}
\]
quorum comparatio cum valoribus observatis secundum methodum quadratorum minimorum tractata suppeditat
\[
\begin{aligned}
\xi&=-0{,}03230,&\quad\eta&=-12{,}38\\
x&=88{,}10416,&y&=21172{,}47
\end{aligned}
\]

Hinc denique prodit
\[
TM=179575250,\qquad K+C=4372419000
\]
ac dein per experimentum primum
\[
K=4228732400,\qquad C=143686600
\]

Ecce comparationem temporum e valoribus correctis quantitatum $x,y$ calculatorum cum observatis:
\begin{center}
\begin{tabular}{c|r|r|r}
Exper.&Tempus calculatum&Tempus observatum&Differentia\\\hline
I&$24''65884$&$24''65717$&$+0''00167$\\
II&$20{,}78774$&$20{,}79228$&$-0{,}00454$\\
III&$17{,}69046$&$17{,}68610$&$+0{,}00436$\\
IV&$15{,}82805$&$15{,}82958$&$-0{,}00153$
\end{tabular}
\end{center}

\SourceLeaf{104}
Longitudinem penduli simplicis Gottingae statuimus $=994^{\mathrm{mm}}126$, unde fit gravitas, per eam unitatem virium acceleratricium, quae calculis praecedentibus subest, mensurata, $=9811{,}63$: quodsi itaque gravitatem ipsam pro unitate accipere malumus, fit $TM=18302{,}29$: hic numerus exprimit multitudinem milligrammatum, quorum pressio, sub actione gravitatis, in vectem, cuius longitudo est millimetrum, aequivalet vi, qua magnetismus terrestris acum illam circa axem verticalem vertere nititur.

\Article{12}
Postquam determinationem producti vis magneticae terrestris horizontalis $T$ in momentum magnetismi acus datae $M$ absolvimus, iam ad alteram disquisitionis partem progredimur, puta ad determinationem quotientis $\frac MT$. Quam assequemur per comparationem actionis istius acus in aliam acum cum actione magnetismi terrestris in eandem, et quidem, uti iam in introductione expositum est, haec vel in statu motus vel in statu aequilibrii observari poterit: utramque methodum frequenter experti sumus; sed quum posterior pluribus rationibus priori longe praeferenda sit, hocce quidem loco disquisitionem ad illam restringemus. praesertim quum prior prorsus simili modo absque difficultate tractari possit.

\Article{13}
Conditiones aequilibrii corporis mobilis, in quod vires quaecunque agunt, per principium motuum virtualium perfacile in formulam unicam contrahuntur, scilicet aggregatum productorum singularum virium per motum infinite parvum puncti, in quod quaelibet agit, in huius directionem proiectum, esse debet tale, ut pro nullo motu virtuali, i. e. cum conditionibus generalibus, quibus motus corporis subiectus est, conciliabili, valorem positivum obtinere possit, adeoque, quatenus motus virtuales in partes oppositas ubique possibiles sunt, ut illud aggregatum, quod per $\mathrm{d}\Omega$ denotabimus, fiat $=0$ pro quolibet motu virtuali.

Corpus mobile, quod hic consideramus, est acus magnetica, cuius punctum $G$ filo torsili superne fixo annexum est. Hoc filum tantummodo impedit, quominus distantia puncti $G$ a termino fili fixo fieri possit maior longitudine fili, ita ut hic quoque, ut in casu corporis perfecte liberi, positio corporis in spatio a sex variabilibus, adeoque eius aequilibrium a sex conditionibus pendeat: sed quum hoc loco problematis solutio tantummodo determinationi quotientis $\frac MT$ inservire \SourceLeaf{105}debeat, sufficit consideratio motus virtualis eius, qui in rotatione circa axem verticalem per $G$ transeuntem consistit, manifestoque talem axem tamquam fixum et solum angulum inter planum verticale, in quo est acus axis magneticus, atque planum meridianum magneticum tamquam variabilem considerare licebit. Hunc angulum a parte meridiani boreali versus orientem numerabimus et per $u$ denotabimus.

\Article{14}
Concipiamus volumen acus mobilis in elementa infinite parva divisum, sintque $x,y,z$ coordinatae elementi indefiniti, atque $e$ elementum magnetismi liberi in ipso contentum. Initium coordinatarum collocamus in rectae verticalis per $G$ transeuntis puncto arbitrario $h$ intra acum; axes coordinatarum $x,y$ sunto horizontales, ille in meridiano magnetico boream versus, hic versus orientem; coordinatam $z$ sursum numeramus. Ita actio magnetismi terrestris in elementum $e$ producit partem ipsius $\mathrm{d}\Omega$ hancce $Te\mathrm{d}x$.

Simili modo dividatur volumen acus secundae fixae in elementa infinite parva, respondeantque elemento indefinito coordinatae $X,Y,Z$, atque quantitas magnetismi liberi $E$; denique sit $r=\BareRoot{((X-x)^2+(Y-y)^2+(Z-z)^2)}$. Hoc pacto actio elementi $E$ in elementum $e$ sistit partem aggregati $\mathrm{d}\Omega$ hanc $\frac{eE\mathrm{d}r}{r^n}$, si potestati $r^n$ distantiae $r$ reciproce proportionalis supponitur.

Denotando per $N$ eum valorem ipsius $u$, qui detorsioni fili respondet, momentum vis torsionis fili per $\theta(N-u)$ exprimi poterit: haec vis ita concipi potest, ac si in diametri horizontalis fili ad punctum $G$ terminum utrumque ageret vis tangentialis $=\frac{\theta(N-u)}{D}$, denotante $D$ hunc diametrum, unde facile perspicitur, hinc prodire partem aggregati $\mathrm{d}\Omega$ hanc $\theta(N-u)\mathrm{d}u$.

Gravitas particularum acus manifesto nihil confert ad aggregatum $\mathrm{d}\Omega$, quum $u$ sit unica variabilis, quapropter habemus
\[
\mathrm{d}\Omega=\Sigma Te\mathrm{d}x+\Sigma\frac{eE\mathrm{d}r}{r^n}+\theta(N-u)\mathrm{d}u
\]
ubi summatio in termino primo refertur ad cuncta elementa $e$, in secundo ad cunctas combinationes singulorum $e$ cum singulis $E$. Patet itaque, conditionem aequilibrii stabilis consistere in eo, ut
\[
\Omega=\Sigma Tex-\Sigma\frac{eE}{(n-1)r^{n-1}}-\tfrac12\theta(N-u)^2
\]
fiat maximum.

\SourceLeaf{106}
\Article{15}
Ad propositum nostrum convenit, experimenta ita semper adornare, ut axis magneticus utriusque acus sit horizontalis, atque utraque acus in eadem fere altitudine: his itaque suppositionibus calculos ulteriores adstringemus.

Referamus coordinatas punctorum primae acus ad axes in hac fixos in puncto $h$ etiamnum se secantes, et quidem sit axis primus in directione axis magnetici, secundus horizontalis primoque ad dextram, tertius verticalis sursum directus: coordinatae elementi $e$ respectu horum axium sint $a,b,c$. Perinde sint $A,B,C$ coordinatae elementi $E$ respectu similium axium in acu secunda fixorum et in puncto $H$ huius acus se secantium: hoc punctum prope medium acus atque in eadem altitudine cum puncto $h$ electum supponimus.

Situs puncti $H$ commodissime quidem per distantiam a puncto $h$ atque directionem rectae iungentis determinaretur, si de uno tantum experimento ageretur: sed quum ad institutum nostrum semper plura experimenta requirantur ad diversas puncti $H$ positiones spectantia, quae quidem omnes sunt in eadem recta, attamen haud necessario in recta per punctum $h$ exacte transeunte, praestat, signa statim ab initio ita adornare, ut systema talium experimentorum ab unica variabili pendeat. Referemus itaque punctum $H$ ad punctum arbitrarium $h'$ in eodem plano horizontali ipsi $h$ propinquum, cuius coordinatae sint $\alpha,\beta,0$, statuemusque distantiam $h'H=R$. angulumque rectae $h'H$ cum meridiano magnetico $=\psi$. Quodsi iam angulum axis magnetici secundae acus cum meridiano magnetico per $U$ denotamus, habebimus
\[
\begin{aligned}
x&=a\cos u-b\sin u\\
y&=a\sin u+b\cos u\\
z&=c\\
X&=\alpha+R\cos\psi+A\cos U-B\sin U\\
Y&=\beta+R\sin\psi+A\sin U+B\cos U\\
Z&=C
\end{aligned}
\]

Ita omnia ad evolutionem aggregati $\Omega$, atque quotientis $\frac{\mathrm{d}\Omega}{\mathrm{d}u}$, qui pro statu aequilibrii evanescere debet, praeparata sunt.

\Article{16}
Primo fit $\Sigma Tex=T\cos u\, .\, \Sigma ae-T\sin u\, .\, \Sigma be=mT\cos u$, si momen%
%
\SourceLeaf{107}tum magnetismi liberi primae acus $\Sigma ae$ per $m$ denotamus, quum constet esse $\Sigma be=0$: pars ipsius $\frac{\mathrm{d}\Omega}{\mathrm{d}u}$ e termino primo ipsius $\Omega$ redundans erit $=-mT\sin u$.

Statuendo brevitatis caussa:
\[
\begin{aligned}
k={}&\alpha\cos\psi+\beta\sin\psi+A\cos(\psi-U)+B\sin(\psi-U)\\
&-a\cos(\psi-u)-b\sin(\psi-u)\\
l={}&(\alpha\sin\psi-\beta\cos\psi+A\sin(\psi-U)-B\cos(\psi-U)\\
&-a\sin(\psi-u)+b\cos(\psi-u))^2+(C-c)^2
\end{aligned}
\]
erit $rr=(R+k)^2+l$.

Quum in experimentis utilibus $R$ dimensionibus utriusque acus multo maior esse debeat, quantitas $\frac1{r^{n-1}}$ in seriem valde convergentem
\[
\begin{aligned}
&R^{-(n-1)}-(n-1)kR^{-n}+\left(\frac{nn-n}{2}kk-\frac{n-1}{2}l\right)R^{-(n+1)}\\
&\qquad-\left(\tfrac16(n^3-n)k^3-\tfrac12(nn-1)kl\right)R^{-(n+2)}+\text{etc.}
\end{aligned}
\]
evolvitur, cuius lex, si operae pretium esset, facile assignaretur. Singuli termini aggregati $\Sigma\frac{eE}{r^{n-1}}$, post substitutionem valorum quantitatum $k,l$ prodeuntes implicabunt factorem talem
\[
\Sigma eEa^\lambda b^\mu c^\nu A^{\lambda'}B^{\mu'}C^{\nu'}
\]
qui aequivalet producto e factoribus $\Sigma ea^\lambda b^\mu c^\nu$, $\Sigma EA^{\lambda'}B^{\mu'}C^{\nu'}$ a statu magnetico primae et secundae acus resp. pendentibus. Quae hoc respectu generaliter stabilire licet, restringuntur ad aequationes
\[
\begin{gathered}
\Sigma e=0,\ \Sigma ea=m,\ \Sigma eb=0,\ \Sigma ec=0,\\
\Sigma E=0,\ \Sigma EA=M,\ \Sigma EB=0,\ \Sigma EC=0
\end{gathered}
\]
ubi per $M$ denotamus momentum magnetismi liberi secundae acus. In casu speciali, ubi acus prioris figura magnetismique distributio est symmetrica iuxta longitudinem, puta ut bina semper elementa sibi respondeant, pro quibus $a$ et $e$ habeant valores oppositos, $b$ et $c$ aequales, centro cum puncto $h$ coincidente, semper erit $\Sigma ea^\lambda b^\mu c^\nu=0$ pro valore pari numeri $\lambda+\mu+\nu$, et similia valent de secunda acu, si figura magnetismique distributio respectu puncti $H$ symmetrica est. Generaliter itaque evanescent in aggregato $\Sigma\frac{eE}{r^{(n-1)}}$ coëfficientes potestatum $R^{-(n-1)}$ et $R^{-n}$; in casu speciali, ubi utraque acus symmetrica magnetismoque symmetrice imbuta est, simulque centrum prioris, $h$ et $h'$, nec non centrum posterioris et $H$ coincidant, evanescent etiam coëfficientes potestatum $R^{-(n+2)},R^{-(n+4)},R^{-(n+6)}$ etc., qui, quoties conditiones illae proxime locum ha\SourceLeaf{108}bent, saltem perparvi evadere debent. Terminus principalis, qui ex evolutione partis secundae ipsius $\Omega$, puta huius $-\Sigma\frac{eE}{(n-1)r^{(n-1)}}$, prodit, erit
\[
\begin{aligned}
&=-\tfrac12 R^{-(n+1)}(n\Sigma eEkk-\Sigma eEl)\\
&=mMR^{-(n+1)}(n\cos(\psi-U)\cos(\psi-u)-\sin(\psi-U)\sin(\psi-u))
\end{aligned}
\]

Hinc colligitur, partem ipsius $\frac{\mathrm{d}\Omega}{\mathrm{d}u}$ actioni acus secundae respondentem exprimi per seriem talem
\[
fR^{-(n+1)}+f'R^{-(n+2)}+f''R^{-(n+3)}+\text{etc.}
\]
ubi coëfficientes sunt functiones rationales cosinuum et sinuum angulorum $\psi,u,U$ atque quantitatum $\alpha,\beta$, insuperque implicant quantitates constantes a statu magnetico acuum pendentes; et quidem erit
\[
f=mM(n\cos(\psi-U)\sin(\psi-u)+\sin(\psi-U)\cos(\psi-u))
\]
Evolutio completa coëfficientium sequentium $f',f''$ etc. ad institutum nostrum non est necessaria: sufficit observare

1) in casu symmetriae perfectae modo addigitatae coëfficientes $f',f'''$ etc. evanescere,

2) si manentibus quantitatibus reliquis invariatis $\psi$ augeatur duobus rectis (sive quod idem est, si distantia $R$ capiatur in eadem recta retrorsum producta ab altera parte puncti $h'$), coëfficientes $f,f'',f''''$ etc. valores suos retinere, contra $f',f''',f^{\mathrm{v}}$ etc. valores oppositos nancisci, sive seriem in
\[
fR^{-(n+1)}-f'R^{-(n+2)}+f''R^{-(n+3)}-\text{etc.}
\]
mutari: facile hoc inde concluditur, quod per illam mutationem ipsius $\psi$, $k$ transit in $-k$, $l$ vero non mutatur.

\Article{17}
Conditio itaque, ut acus mobilis per complexum virium non vertatur circa axem verticalem, comprehenditur in aequatione sequente
\[
0=-mT\sin u+fR^{-(n+1)}+f'R^{-(n+2)}+f''R^{-(n+3)}+\text{etc.}-\theta(u-N)
\]

Quum facile effici possit, ut valor ipsius $N$, si non exacte $=0$, saltem perparvus sit, atque etiam $u$ pro experimentis, de quibus hic agitur, intra arctos \SourceLeaf{109}limites maneat, pro termino $\theta(u-N)$ absque erroris sensibilis metu substituere licebit $\theta\sin(u-N)$, eo magis, quod $\frac{\theta}{mT}$ est fractio perparva. Sit $u^0$ valor ipsius $u$, aequilibrio acus primae absente secunda respondens, sive
\[
mT\sin u^0+\theta\sin(u^0-N)=0
\]
unde facile colligitur
\[
mT\sin u+\theta\sin(u-N)=(mT\cos u^0+\theta\cos(u^0-N))\sin(u-u^0)
\]
ubi loco factoris primi tuto adoptare licet $mT+\theta$. Ita aequatio nostra fit
\[
(mT+\theta)\sin(u-u^0)=fR^{-(n+1)}+f'R^{-(n+2)}+f''R^{-(n+3)}+\text{etc.}
\]
Quodsi hic terminum primum $fR^{-(n+1)}$ solum retinemus, solutio in promptu est, scilicet habemus
\[
\begin{aligned}
&\operatorname{tang}(u-u^0)\\
&=\frac{\begin{gathered}mM(n\cos(\psi-U)\sin(\psi-u^0)\\+\sin(\psi-U)\cos(\psi-u^0))R^{-(n+1)}\end{gathered}}{\begin{gathered}mT+\theta+mM(n\cos(\psi-U)\cos(\psi-u^0)\\-\sin(\psi-U)\sin(\psi-u^0))R^{-(n+1)}\end{gathered}}
\end{aligned}
\]
ubi in denominatore partem, quae implicat factorem $R^{-(n+1)}$, eodem iure supprimere poterimus, sive statuere
\[
\begin{aligned}
\operatorname{tang}(u-u^0)&=\frac{mM}{mT+\theta}(n\cos(\psi-U)\sin(\psi-u^0)\\
&\qquad+\sin(\psi-U)\cos(\psi-u^0))R^{-(n+1)}\\
&=FR^{-(n+1)}
\end{aligned}
\]

Si vero terminos ulteriores respicere volumus, patet, $\operatorname{tang}(u-u^0)$ in seriem talem evolvi
\[
\operatorname{tang}(u-u^0)=FR^{-(n+1)}+F'R^{-(n+2)}+F''R^{-(n+3)}+\text{etc.}
\]
ubi levis attentio docet, coëfficientes $F,F',F''$ etc. usque ad coëfficientem potestatis $R^{-(2n+1)}$ incl. oriri resp. ex
\[
\frac{f}{mT+\theta},\quad\frac{f'}{mT+\theta},\quad\frac{f''}{mT+\theta}\quad\text{etc.}
\]
mutato $u$ in $u^0$, inde a termino sequente autem partes novae accedent, quibus tamen accuratius persequendis ad institutum nostrum non opus est. Ceterum manifesto $u-u^0$ in seriem similis formae explicabitur, quae adeo usque ad potestatem $R^{-(3n+2}$ cum serie pro $\operatorname{tang}(u-u^0)$ coincidet.

\SourceLeaf{110}
\Article{18}
Patet iam, si acu secunda in diversis punctis eiusdem rectae collocata, ut manentibus $\psi$ et $U$ sola distantia $R$ mutetur, deflexiones acus mobilis a statu aequilibrii, acu secunda absente, puta anguli $u-u^0$ observentur, hinc valores coëfficientium $F,F',F''$ etc., quotquot adhuc sensibiles sunt, per eliminationem erui posse, quo facto habebimus
\[
\frac MT=\left(1+\frac{\theta}{Tm}\right)\frac{F}{n\cos(\psi-U)\sin(\psi-u^0)+\sin(\psi-U)\cos(\psi-u^0)}
\]
ubi valor quantitatis $\frac{\theta}{Tm}$ per methodum, quam in art. $8$ docuimus, inveniri poterit. Sed ad praxin magis commodam sequentia observare e re erit.

I. Loco comparationis ipsius $u$ cum $u^0$ praestat, binas deflexiones oppositas inter se comparare, situ acus secundae inverso, puta, ut manentibus $R$ et $\psi$ angulus $U$ duobus rectis augeatur. Designatis valoribus ipsius $u$ his positionibus respondentibus per $u',u''$, \textit{exacte} foret $u''=-u'$ pro casu symmetriae perfectae, si simul $u^0=0$; sed superfluum est, has conditiones anxie servare, quum pateat, $u'$ et $u''$ per series similes determinari, in quibus termini primi \textit{exacte} oppositos valores habeant, adeoque etiam $\tfrac12(u'-u'')$ nec non $\operatorname{tang}\tfrac12(u'-u'')$ per seriem similem, in qua termini primi coëfficiens sit \textit{exacte} $=F$.

II. Adhuc melius erit, quaterna semper experimenta copulare, etiam angulo $\psi$ duobus rectis mutato, sive distantia $R$ ab altera parte sumta. Si duobus posterioribus experimentis respondent valores ipsius $u$ hi $u''',u''''$, etiam differentia $\tfrac12(u'''-u'''')$ per similem seriem exprimetur, cuius terminus primus quoque habebit coëfficientem $=F$. Observare convenit (quod e praecedentibus facile colligitur), si $n$ esset numerus impar, coëfficientes $F,F'',F''''$ etc. in infinitum in utraque serie pro $u'-u^0$, atque $u'''-u^0$ exacte aequales, coëfficientesque $F',F''',F^{\mathrm{v}}$ etc. in infinitum exacte oppositos fore, et perinde pro $u''-u^0$ et $u''''-u^0$, ita ut in serie pro $u'-u''+u'''-u''''$ termini alternantes exciderent. Sed in casu naturae, ubi $n=2$, generaliter loquendo ista relatio inter series pro $u'-u^0$ atque $u'''-u^0$ stricte non valet, quum iam pro potestate $R^{-6}$ coëfficientes non exacte oppositi prodeant: attamen ostendi potest, pro hoc quoque termino compensationem completam in combinatione $u'-u''+u'''-u''''$ intercedere, ita ut $\operatorname{tang}\tfrac14(u'-u''+u'''-u'''')$ habeat formam
\[
LR^{-3}+L'R^{-5}+L''R^{-7}+\text{etc.}
\]
\SourceLeaf{111}sive generalius, dum valorem ipsius $n$ tantisper indeterminatum linquimus, hancce
\[
LR^{-(n+1)}+L'R^{-(n+3)}+L''R^{-(n+5)}+\text{etc.}
\]
existente $L=F$.

III. Angulos $\psi,U$ ita eligere expedit, ut leves errores in ipsorum mensura commissi valorem ipsius $F$ sensibiliter non mutent. Ad hunc finem valor ipsius $U$, pro valore \textit{dato} ipsius $\psi$, ita accipi debet, ut $F$ fiat maximum, puta esse debet
\[
\operatorname{cotang}(\psi-U)=n\operatorname{tang}(\psi-u^0)
\]
unde fit
\[
F=\pm\frac{mM}{mT+\theta}\BareRoot{(nn\sin(\psi-u^0)^2+\cos(\psi-u^0)^2)}
\]

Angulus vero $\psi$ ita eligendus est, ut hic valor ipsius $F$ fiat vel maximum vel minimum: illud evenit pro $\psi-u^0=90^0$ vel $270^0$, ubi
\[
F=\pm\frac{nmT}{mT+\theta}
\]
hoc pro $\psi-u^0=0$ vel $180^0$, ubi
\[
F=\pm\frac{mM}{mT+\theta}
\]

\Needspace{18\baselineskip}
\Article{19}
Duae itaque methodi praesto sunt ad praxin maxime idoneae, quarum elementa sequens schema exhibet.

\expandafter\def\csname HistoricalNoteText11\endcsname{Accuratius, ad planum verticale, cui respondet valor $u=u^0$, i. e. in quo axis magneticus in aequilibrio est, acu secunda absente. Ceterum in praxi, differentia tum propter parvitatem, tum propter ipsam rationem, a qua in art. praec. III. profecti sumus, tuto semper negligi potest.}
\begin{center}
\textit{Modus primus.}

Acus secundae tum centrum tum axis in recta ad meridianum magneticum\HistoricalNote{11} normali.

\begin{tabular}{c|c|c|l|l}
& & &centrum&polus borealis\\
Deflexio&\multicolumn{2}{c|}{Situs acus}&versus&versus\\\hline
$u=u'$&$\psi=90^0$&$U=90^0$&orientem&orientem\\
$u=u''$&$\psi=90^0$&$U=270^0$&orientem&occidentem\\
$u=u'''$&$\psi=270^0$&$U=90^0$&occidentem&orientem\\
$u=u''''$&$\psi=270^0$&$U=270^0$&occidentem&occidentem
\end{tabular}
\end{center}
%
\SourceLeaf{112}
\expandafter\def\csname HistoricalNoteText12\endcsname{Longitudo acuum in his experimentis adhibitarum est circiter $0^{\mathrm m}3$; si terminum $R^{-7}$ in calculis respicere periclitati essemus, certitudo minuta potius quam aucta fuisset.}
\Needspace{13\baselineskip}
\begin{center}
\textit{Modus secundus.}\par
Acus secundae centrum in meridiano magnetico, axis huic normalis.
\begin{tabular}{c|cc|cc}
Deflexio&\multicolumn{4}{c}{Situs acus}\\
&&&centrum versus&polus borealis versus\\\hline
$u=u'$&$\psi=0$&$U=270^0$&boream&occidentem\\
$u=u''$&$\psi=0$&$U=270^0$&boream&orientem\\
$u=u'''$&$\psi=180^0$&$U=90^0$&austrum&occidentem\\
$u=u''''$&$\psi=180^0$&$U=90^0$&austrum&orientem
\end{tabular}
\end{center}

Statuendo dein $\frac14(u'-u''+u'''-u'''')=v$, atque
\[
\operatorname{tang}v=LR^{-(n+1)}+L'R^{-(n+3)}+L''R^{-(n+5)}+\text{etc.}
\]
erit
\[
\begin{aligned}
\text{pro modo priori}\qquad L&=\frac{nmM}{mT+\theta}\\
\text{pro modo posteriori}\qquad L&=\frac{mM}{mT+\theta}
\end{aligned}
\]
\Article{20}
E theoria eliminationis facile colligitur, calculum, propter inevitabiles observationum errores, eo magis incertum fieri. quo plures coëfficientes per eliminationem determinare oporteat. Hanc ob caussam modus in art. $18$, II. praescriptus magni aestimandus est, quod coëfficientes potestatum $R^{-(n+2)},R^{-(n+4)}$ supprimit. In casu perfectae symmetriae quidem hi termini iam per se exciderent, sed parum tutum esset, illi fidem habere. Ceterum parvula a symmetria aberratio longe minoris momenti esset in modo primo quam in secundo, et si in illo saltem cavetur, ut punctum $h'$. a quo distantiae numerantur, sit satis exacte in meridiano magnetico per $h$ transeunte, vix differentia sensibilis inter $u'-u''$ atque $u'''-u''''$ se manifestabit. Sed hoc secus se habet in modo secundo, praesertim si apparatus suspensionem excentricam postulat. Per hunc modum, quoties spatium non permittit observationes ab utraque parte, semper praecisionem multo minorem assequeris. Praeterea modus primus eo quoque nomine praeferendus est, quod, quum in casu naturae sit $n=2$, duplo maiorem valorem ipsius $L$ producit, quam secundus. Ceterum si in modo secundo terminum a $R^{-(n+2)}$ pendentem, in casu suspensionis excentricae, quantum licet exterminare studemus,
\SourceLeaf{113}
punctum $h'$ ita eligendum est, ut centrum acus (pro $u=u^0$) sit medium inter $h$ et $h'$: calculum tamen, qui hoc docuit, brevitatis caussa hic supprimere oportet.

\Article{21}
In calculis praecedentibus exponentem $n$ indeterminatum liquimus: diebus Iunii $24$—$28$, $1832$ duas series experimentorum exsequuti sumus, ad tantas distantias, quantas spatium permisit, extensas, per quas, quemnam valorem natura postulet, evidentissime apparebit. In prima serie acus secunda (ad modum primum art. $19$) in recta ad meridianum magneticum normali, in secunda centrum acus in ipso meridiano collocabatur. Ecce conspectum summae horum experimentorum, ubi distantiae $R$ in partibus metri expressae, valoresque anguli $\frac14(u-u'+u''-u''')$ pro prima serie per $v$, pro secunda per $v'$ denotati sunt.
\begin{center}
\begin{tabular}{c|rrr|rrr}
$R$&\multicolumn{3}{c|}{$v$}&\multicolumn{3}{c}{$v'$}\\\hline
$1^{\mathrm m}1$&&&&$1^0$&$57'$&$24''8$\\
$1{,}2$&&&&$1$&$29$&$40{,}5$\\
$1{,}3$&$2^0$&$13'$&$51''2$&$1$&$10$&$19{,}3$\\
$1{,}4$&$1$&$47$&$28{,}6$&$0$&$55$&$58{,}9$\\
$1{,}5$&$1$&$27$&$19{,}1$&$0$&$45$&$14{,}3$\\
$1{,}6$&$1$&$12$&$7{,}6$&$0$&$37$&$12{,}2$\\
$1{,}7$&$1$&$0$&$9{,}9$&$0$&$30$&$57{,}9$\\
$1{,}8$&$0$&$50$&$52{,}5$&$0$&$25$&$59{,}5$\\
$1{,}9$&$0$&$43$&$21{,}8$&$0$&$22$&$9{,}2$\\
$2{,}0$&$0$&$37$&$16{,}2$&$0$&$19$&$1{,}6$\\
$2{,}1$&$0$&$32$&$4{,}6$&$0$&$16$&$24{,}7$\\
$2{,}5$&$0$&$18$&$51{,}9$&$0$&$9$&$36{,}1$\\
$3{,}0$&$0$&$11$&$0{,}7$&$0$&$5$&$33{,}7$\\
$3{,}5$&$0$&$6$&$56{,}9$&$0$&$3$&$28{,}9$\\
$4{,}0$&$0$&$4$&$35{,}9$&$0$&$2$&$22{,}2$
\end{tabular}
\end{center}

Hi numeri vel obiter inspecti monstrant, pro valoribus maioribus tum numeros secundae columnae proxime duplo maiores esse numeris tertiae, tum numeros utriusque columnae proxime in ratione inversa cubi distantiarum; ita ut de veritate valoris $n=2$ nullum dubium remanere possit. Quo magis adhuc haec
\SourceLeaf{114}
lex in singulis experimentis confirmaretur, omnes numeros per methodum quadratorum minimorum tractavimus, unde valores coëfficientium sequentes prodierunt:
\[
\begin{aligned}
\operatorname{tang}v&=0{,}086870R^{-3}-0{,}002185R^{-5}\\
\operatorname{tang}v'&=0{,}043435R^{-3}+0{,}002449R^{-5}
\end{aligned}
\]

Ecce conspectum comparationis valorum per has formulas computatorum cum observatis:
\begin{center}
\textit{Valores computati.}\par
\setlength{\tabcolsep}{4pt}
\begin{tabular}{c||rrr|r||rrr|r}
$R$&\multicolumn{3}{c|}{$v$}&differentia&\multicolumn{3}{c|}{$v'$}&differentia\\\hline
$1^{\mathrm m}1$&&&&&$1^0$&$57'$&$22''0$&$+2''8$\\
$1{,}2$&&&&&$1$&$29$&$46{,}5$&$-6{,}0$\\
$1{,}3$&$2^0$&$13'$&$50''4$&$+0''8$&$1$&$10$&$13{,}3$&$+6{,}0$\\
$1{,}4$&$1$&$47$&$24{,}1$&$+4{,}5$&$0$&$55$&$58{,}7$&$+0{,}2$\\
$1{,}5$&$1$&$27$&$28{,}7$&$-9{,}6$&$0$&$45$&$20{,}9$&$-6{,}6$\\
$1{,}6$&$1$&$12$&$10{,}9$&$-3{,}3$&$0$&$37$&$15{,}4$&$-3{,}2$\\
$1{,}7$&$1$&$0$&$14{,}9$&$-5.0$&$0$&$30$&$59{,}1$&$-1{,}2$\\
$1{,}8$&$0$&$50$&$48{,}3$&$+4{,}2$&$0$&$26$&$2{,}9$&$-3{,}4$\\
$1{,}9$&$0$&$43$&$14{,}0$&$+7{,}8$&$0$&$22$&$6{,}6$&$+2{,}6$\\
$2{,}0$&$0$&$37$&$5{,}6$&$+10{,}6$&$0$&$18$&$55{,}7$&$+5{,}9$\\
$2{,}1$&$0$&$32$&$3{,}7$&$+0{,}9$&$0$&$16$&$19{,}8$&$+4{,}9$\\
$2{,}5$&$0$&$19$&$2{,}1$&$-10{,}2$&$0$&$9$&$38{,}6$&$-2{,}5$\\
$3{,}0$&$0$&$11$&$1{,}8$&$-1{,}1$&$0$&$5$&$33{,}9$&$-0{,}2$\\
$3{,}5$&$0$&$6$&$57{,}1$&$-0{,}2$&$0$&$3$&$29{,}8$&$-1{,}0$\\
$4{,}0$&$0$&$4$&$39.6$&$-3{,}7$&$0$&$2$&$20{,}5$&$+1{,}7$
\end{tabular}
\end{center}

\Article{22}
Experimenta praecedentia eum potissimum in finem suscepta fuerunt, ut lex actionis magneticae ultra omne dubium eveheretur, porro, ut quot terminos seriei respicere conveniat, quantamque praecisionem ferant experimenta, appareret. Docuerunt, si ad distantias minores quadruplo longitudinis acuum non de\SourceLeaf{115}scendamus, duos seriei terminos sufficere\HistoricalNote{12}. Ceterum differentiae, quas calculus prodidit, neutiquam pure pro erroribus observationum haberi debent: plures enim cautelae, a quarum usu harmoniam adhuc maiorem sperare licet, tunc temporis nondum praeparatae erant. Huc referendae sunt correctiones propter variabilitatem horariam intensitatis magnetismi terrestris, cuius rationem habere oportet adiumento alius acus comparativae ad instar methodi, de qua in art. $10$, II. loquuti sumus. Quo tamen valor magnetismi terrestris, quatenus ex \textit{his} experimentis derivari potest, cognoscatur, summam reliquorum experimentorum huc spectantium adiicimus.

Valor fractionis $\frac{\theta}{Tm}$ pro acu prima et filo, a quo pendebat, erutus est per methodum in art. $8$ traditam $=\frac{1}{251{,}96}$. Hinc itaque fit
\[
\frac MT=0{,}0436074
\]
Huic numero subest metrum tamquam unitas distantiarum. Si pro unitate millimetrum adoptare malumus, iste numerus per cubum millenarii multiplicandus est, ita ut habeatur
\[
\frac MT=43607400
\]

Pro acu secunda per experimenta d. $28$. Junii instituta iisque prorsus similia, quae pro alia acu in art. $11$ tractavimus, prodiit, dum millimetrum, milligramma et minutum secundum temporis solaris medii pro unitatibus accipiebantur,
\[
TM=135457900
\]
atque hinc, eliminata quantitate $M$
\[
T=1{,}7625
\]
\Article{23}
Quoties experimenta eum in finem instituuntur, ut valor absolutus magnetismi terrestris $T$ determinetur, magni momenti est, curare, ut ipsorum complexus intra modicum tempus absolvatur, ne mutatio sensibilis status magnetici acuum ad illa adhibitarum metuenda sit. Conveniet itaque in observandis deflexionibus acus mobilis solum modum primum art. $20$ sequi, adhibitis tantummodo
\SourceLeaf{116}
duabus distantiis diversis apte electis, siquidem duo seriei termini sufficiunt. E pluribus applicationibus huius methodi hic unam tamquam exemplum eligimus, et quidem eam, cui cura maxime scrupulosa impensa est, distantiis microscopica praecisione mensuratis.

Experimenta instituta sunt $1832$ Sept. $18$, in duobus apparatibus, quos per literas $A,B$, tribus acubus, quas per numeros $1,2,3$ distinguemus. Acus $1,2$ sunt eaedem, quae in art. $11$ prima et secunda vocabantur. Experimenta ad duo capita discedunt.

Primo observatae sunt oscillationes simultaneae acus $1$ in apparatu $A$, acusque $2$ in apparatu $B$. Tempus unius oscillationis, ad amplitudinem infinite parvam reductum prodiit
\begin{center}
\begin{tabular}{lcl}
pro acu $1$&.\ .\ .\ .\ .\ .&$15''22450$\\
pro acu $2$&.\ .\ .\ .\ .\ .&$17{,}29995$
\end{tabular}
\end{center}
illud ex $305$, hoc ex $264$ oscillationibus conclusum.

Dein acus $3$ in apparatu $A$ suspensa, acus $1$ autem in recta ad meridianum magneticum normali tum versus orientem tum versus occidentem, et utrimque duplici modo collocata, deflexioque acus $3$ pro singulis positionibus acus $1$ observata est. Haec experimenta, pro duabus distantiis diversis $R$ repetita prodiderunt valores sequentes anguli $v$ perinde intelligendi ut in artt. $19$, $21$
\[
\begin{aligned}
R&=1^{\mathrm m}2,&\qquad v&=3^0\ 42'\ 19''4\\
R'&=1{,}6.&v'&=1\ 34\ 19{,}3
\end{aligned}
\]
Inter haec quoque experimenta oscillationes acus $2$ in apparatu $B$ observatae sunt: tempori medio respondet valor unius oscillationis infinite parvae ex $414$ oscillationibus conclusus $=17''29484$.

Tempora observabantur ad chronometrum, cuius retardatio diurna $=14''24$.

Denotantibus $M,m$ momenta magnetismi liberi pro acu $1$ et $3$, $\theta$ constantem torsionis fili in apparatu $A$, dum acum $1$ vel $3$ (quarum pondus fere idem est) ferebat, habemus
\[
\frac{\theta}{TM}=\frac1{597{,}4}
\]
uti in art. $11$
\[
\frac{\theta}{Tm}=\frac1{721{,}6}
\]
quippe acus $3$ fortiori magnetismo imbuta erat, quam acus $1$.
%
\par
\SourceLeaf{117}
Momentum inertiae acus $1$ per experimenta anteriora iam cognitum erat (vid. art. $11$), quae prodiderant $K=4228732400$, millimetro et milligrammate pro unitatibus acceptis.

Variatio thermometri in utroque atrio, ubi apparatus stabiliti sunt, per totum experimentorum tempus tam parva erat, ut superfluum sit eius rationem habere.

Aggrediamur iam calculum horum experimentorum, ut intensitas magnetismi terrestris $T$ inde eruatur. Inaequalitas oscillationum acus $2$ levem istius intensitatis variationem manifestat: quo itaque de valore determinato sermo esse possit, reducemus tempus observatum oscillationis acus $1$ ad statum medium magnetismi terrestris intra secundam observationum partem. Reductionem aliam requirit hoc tempus propter retardationem chronometri, tertiamque propter torsionem fili. Hoc modo prodit tempus unius oscillationis acus $1$ reductum
\[
\begin{aligned}
&=15{,}22450\times\frac{17{,}29484}{17{,}29995}\mathpunct{.}\frac{86400}{86385{,}76}\mathpunct{.}\BareRoot{\frac{598{,}4}{597{,}4}}\\
&=15''23530=t
\end{aligned}
\]

Hinc deducitur valor producti $TM=\frac{\pi\pi K}{tt}=179770600$. Parvula differentia inter hunc valorem atque eum, quem supra art. $11$ pro die $11$. Sept. invenimus, variationi tum magnetismi terrestris tum status magnetici acus tribuenda est.

E deflexionibus observatis obtinemus
\[
F=\frac{R'^5\operatorname{tang}v'-R^5\operatorname{tang}v}{R'R'-RR}=113056200
\]
si millimetrum pro unitate accipimus, atque hinc
\[
\frac MT=\frac12F\left(1+\frac{\theta}{Tm}\right)=56606437
\]
Comparatio huius numeri cum valore ipsius $TM$ tandem producit
\[
T=1{,}782088
\]
tamquam valorem intensitatis vis magneticae terrestris horizontalis die $18$. Septembris hora $5$.

\SourceLeaf{118}
\Article{24}
Experimenta praecedentia facta sunt in observatorio, loco apparatuum ita electo, ut ferrum a vicinia quantum licuit arceretur. Nihilominus dubitari nequit, quin ferri moles, in parietibus, fenestris et ianuis aedificii copiose sparsae, imo etiam partes ferreae instrumentorum astronomicorum maiorum, in quibus per ipsam vim magneticam terrestrem magnetismus elicitur, effectum neutiquam insensibilem in acus suspensas exerceant. Vires hinc oriundae magnetismi terrestris tum directionem tum intensitatem aliquantulum mutant, experimentaque nostra non valorem purum intensitatis magnetismi terrestris, sed valorem pro loco apparatus $A$ modificatum exhibent. Haec modificatio, quamdiu moles ferreae locum non mutant, ipsaque elementa magnetismi terrestris (puta intensitas et directio) non magnopere mutantur, sensibiliter constans manere debet, quae vero ipsius sit quantitas, hactenus quidem ignotum est, attamen vix crediderim, eam ultra unam duasve partes centesimas valoris totalis ascendere. Ceterum haud difficile foret, quantitatem, proxime saltem, per experimenta determinare, observatis oscillationibus simultaneis duarum acuum, quarum altera in observatorio loco sueto, altera subdiu in distantia satis magna ab aedificio aliisve ferri molibus turbantibus suspendenda esset, et quae dein vices suas commutare deberent. Sed hactenus haec experimenta exsequi non vacavit: tutissimum vero remedium afferet aedificium peculiare, observationibus magneticis destinatum, munificentia regia mox exstruendum, a cuius fabrica ferrum omnino excludetur.

\Article{25}
Praeter experimenta allata permulta alia similia exsequuti sumus, etsi, tempore anteriori cura multo laxiori. Iuvabit tamen, quae e singulis prodierunt, hic in unum conspectum producere, omissis iis, quae ante apparatus subtiliores stabilitos, per alia rudiora subsidia in acubus diversissimarum dimensionum prodierunt, etiamsi \textit{omnia} approximationem saltem ad veritatem praebuerunt. Ecce valores ipsius $T$ per repetita experimenta subinde erutos:
\SourceLeaf{119}
\begin{center}
\begin{tabular}{c|l|l}
Numerus&Tempus, $1832$&$T$\\
I&Maii $21$&$1{,}7820$\\
II&Maii $24$&$1{,}7694$\\
III&Iun. $4$&$1{,}7713$\\
IV&Iun. $24$—$28$&$1{,}7625$\\
V&Iul. $23$, $24$&$1{,}7826$\\
VI&Iul. $25$, $26$&$1{,}7845$\\
VII&Sept. $9$&$1{,}7764$\\
VIII&Sept. $18$&$1{,}7821$\\
IX&Sept. $27$&$1{,}7965$\\
X&Octobr. $15$&$1{,}7860$
\end{tabular}
\end{center}
Experimenta V—IX omnia in eodem loco facta sunt, contra I—IV in locis aliis; experimentum X proprie est mixtum, quum deflexiones loco quidem sueto observatae sint, oscillationes vero alio. Experimentis VII et VIII aequalis fere cura impensa est; contra experimentis IV, V, VI, X paullo minor, experimentisque I—III cura multo laxior. In experimentis I—VIII adhibitae sunt acus diversae quidem, sed eiusdem fere ponderis et longitudinis (pondus erat inter $400$ et $440$ grammata); contra experimento X inserviit acus, cuius pondus $1062$ grammatum, longitudo $485$ millimetrorum. Experimentum IX eum tantummodo in finem susceptum est, ut appareret, quemnam praecisionis gradum per acum minusculam attingere liceat: pondus acus adhibitae erat tantummodo $58$ grammatum, ceterum cura haud minor, quam in experimentis VII et VIII. Nullum est dubium, subtilitatem observationum notabiliter auctum iri, si acus adhuc graviores, e. g. quarum pondus ad $2000$ vel $3000$ grammata surgat, in usum vocentur.

\Article{26}
Dum intensitas magnetismi terrestris $T$ per \textit{numerum} $k$ exprimitur, huic subest unitas certa $V$, puta vis cum illa homogenea, cuius nexus cum aliis unitatibus immediate datis in praecedentibus quidem continetur, attamen modo aliquantulum complicatiori: operae itaque pretium erit, hunc nexum hic denuo producere, ut, quam mutationem patiatur numerus $k$, si loco unitatum fundamentalium ab aliis proficiscamur, elementari claritate ob oculos ponatur.

\SourceLeaf{120}
\expandafter\def\csname HistoricalNoteText13\endcsname{Vix necesse erit monere, significationes literis antea tributas hic cessare.}
Ad stabiliendam unitatem $V$ proficisci oportuit ab unitate magnetismi liberi $M$\HistoricalNote{13} atque unitate distantiae $R$, statuimusque $V$ aequalem vi ipsius $M$ in distantia $R$.

Pro unitate $M$ adoptavimus eam quantitatem fluidi magnetici, quae in quantitatem aequalem $M$ in distantia $R$ collocatam agens producit vim motricem (aut si mavis pressionem) aequalem ei $W$, quae pro unitate accipitur, i. e. aequalem vi, quam exercet vis acceleratrix $A$ pro unitate accepta in massam $P$ pro unitate acceptam.

Ad stabiliendam unitatem $A$ duplex via patet: scilicet vel depromi potest a vi simili immediate data, e. g. a gravitate in loco observationis, vel ab ipsius effectu in corporibus movendis. In modo posteriori, quem in calculis nostris sequuti sumus, duae novae unitates requiruntur, puta unitas temporis $S$ atque unitas celeritatis $C$, ut pro unitate $A$ accipiatur vis acceleratrix ea, quae per tempus $S$ agens producit velocitatem $C$: denique pro hac ipsa accipitur ea, quae motui uniformi per spatium $R$ intra tempus $S$ respondet.

Ita patet, unitatem $V$ a tribus unitatibus vel $R,P,A$ vel $R,P,S$ pendere.

Supponamus iam, loco unitatum $V,R,M,W,A,P,C,S$ alias accipi $V',\allowbreak R',\allowbreak M',\allowbreak W',\allowbreak A',\allowbreak P'.\allowbreak\ C',\allowbreak S'$ simili quo priores modo inter se nexas, atque utendo mensura $V'$ magnetismum terrestrem per numerum $k'$ exprimi, qui quomodo se habeat ad $k$ inquirendum est.

Statuendo
\[
\begin{aligned}
V&=vV'\\
R&=rR'\\
M&=mM'\\
W&=wW'\\
A&=aA'\\
P&=pP'\\
C&=cC'\\
S&=sS'
\end{aligned}
\]
erunt $v,r,m,w,a,p,c,s$ numeri abstracti, atque
\SourceLeaf{121}
\[
\begin{aligned}
kV&=k'V'\quad\text{sive}\quad kv=k'\\
v&=\frac m{rr}\\
\frac{mm}{rr}&=w=pa\\
a&=\frac cs\\
c&=\frac rs
\end{aligned}
\]
e quarum aequationum combinatione obtinemus
\[
\begin{aligned}
\text{I.}\qquad k'&=k\BareRoot{\frac p{rss}}\\
\text{II.}\qquad k'&=k\BareRoot{\frac{pa}{rr}}
\end{aligned}
\]
Quamdiu modum, quem in calculis nostris sequuti sumus, retinemus, formula priori uti oportet; e. g. si loco millimetri et milligrammatis metrum et gramma pro unitatibus accipimus, erit $r=\frac1{1000}$, $p=\frac1{1000}$, adeoque $k'=k$; si lineam Parisiensem et libram Berolinensem, habebimus $r=\frac1{2{,}255829}$, $p=\frac1{467711{,}4}$, adeoque $k'=0{,}002196161k$, unde e. g. experimenta VIII producunt valorem $T=0{,}0039131$.

Si modum alterum sequi, atque gravitatem pro unitate virium acceleratricium adoptare malumus, statuemus pro observatorio Gottingensi $a=\frac1{9811{,}63}$, unde, quamdiu millimetrum et milligramma retinemus, numeri $k$ per $0{,}01009554$ multiplicandi, mutationesque illarum unitatum secundum formulam II tractandae erunt.

\Article{27}
Intensitas vis magneticae terrestris horizontalis $T$, ut ad absolutam reducatur, per secantem inclinationis multiplicanda est. Hanc Gottingae variabilem esse, nostrisque temporibus diminutionem pati, docuerunt observationes ill. \textsc{Humboldt}, qui mense Decembri $1805$ invenit $69^0\ 29'$, mense Septembri $1826$ autem $68^0\ 29'\ 26''$. Equidem d. $23$. Iunii $1832$ adiumento eiusdem inclinatori, quo olim usus erat b. \textsc{Mayer}, inveni $68^0\ 22'\ 52''$, quod retardationem diminutionis indicare videtur, attamen huic observationi minorem fidem haberem, tum propter instrumentum minus perfectum, tum quod observatio in observatorio facta a turbatione molium ferrearum non satis tuta est. Ceterum huic quoque elemento plenior cura in posterum dicabitur.
%
\SourceLeaf{122}
\Article{28}
Sequuti sumus in hac commentatione modum vulgo receptum, phaenomena magnetica explicandi, tum quod his complete satisfacit, tum quod per calculos longe simpliciores procedit, quam modus is, ubi magnetismus gyris galvano-electricis circa particulas corporis magnetici adscribitur: talem modum, qui utique pluribus nominibus se commendat, nec affirmare nec reiicere in animo fuit, quod inopportunum fuisset, quum lex actionis mutuae inter elementa talium gyrorum nondum satis explorata videatur. Quicunque vero modus phaenomena tum pure magnetica tum electromagnetica concipiendi in posterum adoptetur, certe respectu illorum cum modo vulgari ubique ad eundem finem perducere debet, et quae hoc ducente in hac commentatione evoluta sunt, forma tantum, non essentia, mutari poterunt.
\clearpage
\begingroup
\fancyhf{}
\fancyhead[L]{\small THEORIA ATTRACTIONIS CORPORUM}
\fancyfoot[C]{\thepage}
\GaussNewcommand{\headrulewidth}{.25pt}
\clearpage
\thispagestyle{empty}\SourceLeaf{123}
\pdfbookmark[0]{Allgemeine Theorie des Erdmagnetismus. Titel}{orig-erdmagnetismus-title}\hypertarget{orig-erdmagnetismus-title}{}\zlabel{orig-erdmagnetismus-title}
\begin{center}
\vspace*{1in}
{\Large ALLGEMEINE THEORIE\par}
\bigskip
DES\par
\bigskip
{\LARGE\addfontfeatures{LetterSpace=17}ERDMAGNETISMUS\par}
\vspace{.5in}
{\small VON\par}
\bigskip
{\large\addfontfeatures{LetterSpace=4}CARL FRIEDRICH GAUSS.\par}
\vspace{1.0in}
\rule{.75\textwidth}{.3pt}\par
\medskip
{\small Resultate aus den Beobachtungen des magnetischen Vereins im Jahre 1838.\par
Herausg. v. \textsc{Gauss} u. \textsc{Weber}. Leipzig 1839.\par}
\medskip
\rule{.75\textwidth}{.3pt}\par
\end{center}
\clearpage
\thispagestyle{empty}\SourceLeaf{124}\null
\clearpage
%
\GaussNewcommand{\GaussVTheoryGathering}[1]{\gdef\GaussVTheoryGatheringText{#1}}
\GaussNewcommand{\GaussVTheoryEarlyFolio}[1]{%
  \GaussVTheoryGathering{}%
  \fancypagestyle{GaussVTheory#1}{%
    \fancyhead{}%
    \ifodd#1\relax
      \fancyhead[C]{\small DES ERDMAGNETISMUS\ifnum#1=135\relax\else\ifnum#1=165\relax\else.\fi\fi}%
      \fancyhead[R]{\small #1}%
    \else
      \fancyhead[L]{\small #1}%
      \fancyhead[C]{\small ALLGEMEINE THEORIE}%
    \fi
    \ifnum#1=123\relax
      \fancyfoot[R]{\small 16\textsuperscript{*}\hspace{.18\headwidth}}%
    \else
      \fancyfoot[R]{\small \GaussVTheoryGatheringText\hspace{.10\headwidth}}%
    \fi
    \GaussNewcommand{\headrulewidth}{0pt}%
  }%
  \thispagestyle{GaussVTheory#1}%
}
\fancypagestyle{GaussVTheoryOpening}{%
  \fancyhead{}%
  \fancyfoot[R]{\small 16\hspace{.18\headwidth}}%
  \GaussNewcommand{\headrulewidth}{0pt}%
}
\SourceLeaf{125}\thispagestyle{GaussVTheoryOpening}
\fancyhead[L]{\small Allgemeine Theorie des Erdmagnetismus}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{orig-erdmagnetismus-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\pdfbookmark[0]{Allgemeine Theorie des Erdmagnetismus}{orig-erdmagnetismus-body}\hypertarget{orig-erdmagnetismus-body}{}\zlabel{orig-erdmagnetismus-body}
\vspace*{1.38in}
\begin{center}
ALLGEMEINE THEORIE\par\medskip
{\small DES\par}\medskip
{\Large\addfontfeatures{LetterSpace=16}ERDMAGNETISMUS.\par}
\medskip
\rule{.09\linewidth}{.35pt}\par
\end{center}
Der rastlose Eifer, womit man in neuerer Zeit in allen Theilen der Erdoberfläche die Richtung und Stärke der magnetischen Kraft der Erde zu erforschen strebt, ist eine um so erfreulichere Erscheinung, je sichtbarer dabei das rein wissenschaftliche Interesse hervortritt. Denn in der That, wie wichtig auch für die Schifffahrt die möglichst vollständige Kenntniss der Abweichungslinie ist, so erstreckt sich doch ihr Bedürfniss eben nicht weiter, und was darüber hinausliegt, bleibt für jene beinahe gleichgültig. Aber die Wissenschaft, wenn gleich gern auch dem materiellen Interesse förderlich, lässt sich nicht auf dieses beschränken, sondern fordert für Alle Elemente ihrer Forschung gleiche Anstrengung.

Die Ausbeute der magnetischen Beobachtungen pflegt man auf den Erdkarten durch drei Systeme von Linien darzustellen, die man wohl die isogonischen, isoklinischen und isodynamischen Linien genannt hat. Diese Linien ändern ihre Gestalt und Lage im Laufe der Zeit sehr bedeutend, so dass Eine Zeichnung nur den Zustand der Erscheinung für einen bestimmten Zeitpunkt angibt. \textsc{Halley}'s Declinationskarte ist sehr verschieden von \textsc{Barlow}'s Darstellung im Jahr 1833; und \textsc{Hansteen}'s Inclinationskarte für 1780 weicht schon sehr stark von der jetzigen Lage der isoklinischen Linien ab: die Versuche, die Intensität darzustellen, sind noch zu neu, als dass sich bei derselben schon jetzt ähnliche Änderungen \par
\clearpage
\SourceLeaf{126}\GaussVTheoryEarlyFolio{122}
\noindent nachweisen liessen, die ohne Zweifel im Laufe der Zeit nicht ausbleiben werden. Alle diese Karten sind jetzt noch mehr oder weniger lückenhaft, oder theilweise unzuverlässig: es steht aber zu hoffen, dass, wenn sie auch die Vollständigkeit, wegen der Unzugänglichkeit einiger Theile der Erdfläche, nicht ganz erreichen können, sie doch mit raschen Schritten sich ihr mehr nähern werden.

Vom höhern Standpunkt der Wissenschaft aus betrachtet ist aber diese möglichst vollständige Zusammenstellung der Erscheinungen auf dem Wege der Beobachtung noch nicht das eigentliche Ziel selbst: man hat damit nur ähnliches gethan, wie der Astronom, wenn er z. B. die scheinbare Bahn eines Kometen auf der Himmelskugel beobachtet hat. Man hat nur Bausteine, kein Gebäude, so lange man nicht die verwickelten Erscheinungen Einem Princip unterwürfig gemacht hat. Und wie der Astronom, nachdem das Gestirn sich seinen Augen entzogen hat, sein Hauptgeschäft erst anfängt, gestützt auf das Gravitationsgesetz aus den Beobachtungen die Elemente der wahren Bahn berechnet, und dadurch sogar sich in den Stand setzt, den weitern Lauf mit Sicherheit anzugeben: so soll auch der Physiker sich die Aufgabe stellen, wenigstens in so weit die ungleichartigen und zum Theil weniger günstigen Umstände es verstatten, die die Erscheinungen des Erdmagnetismus hervorbringenden Grundkräfte nach ihrer Wirkungsart und nach ihren Grössenwerthen zu erforschen, die Beobachtungen, so weit sie reichen, diesen Elementen zu unterwerfen, und dadurch selbst wenigstens mit einem gewissen Grade von sicherer Annäherung die Erscheinungen für die Gegenden, wohin die Beobachtung nicht hat dringen können, zu anticipiren. Es ist jedenfalls gut, dies höchste Ziel vor Augen zu haben, und die Gangbarmachung der dazu führenden Wege zu versuchen, wenn auch gegenwärtig, bei der grossen Unvollkommenheit des Gegebenen, mehr als eine entfernte Annäherung zu dem Ziele selbst noch nicht möglich ist.

Es ist nicht meine Absicht, hier diejenigen frühern erfolglosen Versuche zu erwähnen, wobei man ohne alle physikalische Grundlage das grosse Räthsel errathen zu können meinte. Eine physikalische Grundlage kann man nur solchen Versuchen zugestehen, welche die Erde wie einen wirklichen Magnet betrachten, und die erwiesene Wirkungsart eines Magneten in die Ferne allein der Rechnung unterstellen. Aber alle bisherigen Versuche dieser Art haben das gemein, dass man, anstatt zuerst zu untersuchen, \textit{wie} dieser grosse Magnet beschaffen sein müsse, um den Erscheinungen Genüge zu leisten, gleich gefasst darauf, eine \par
\clearpage
\SourceLeaf{127}\GaussVTheoryEarlyFolio{123}
\noindent einfache oder eine sehr zusammengesetzte Beschaffenheit hervorgehen zu sehen, vielmehr von vorne her von einer bestimmten einfachen Beschaffenheit ausging, und probirte, ob die Erscheinungen sich mit solcher Hypothese vertrügen. Indessen wiederholt sich hierin nur, was die Geschichte der Astronomie und der Naturwissenschaften von den Anfängen so vieler unserer Kenntnisse berichtet.

Die einfachste Hypothese dieser Art ist die, nur einen einzigen sehr kleinen Magnet im Mittelpunkt der Erde anzunehmen, oder vielmehr (da schwerlich jemand im Ernste an das wirkliche Vorhandensein eines solchen Magnets geglaubt hat) vorauszusetzen, der Magnetismus sei in der Erde so vertheilt, dass die Gesammtwirkung nach aussen der Wirkung eines fingirten unendlich kleinen Magnets äquivalire, ungefähr eben so, wie die Gravitation gegen eine homogene Kugel der Anziehung einer gleich grossen, im Mittelpunkt concentrirten Masse gleichkommt. In dieser Voraussetzung sind die beiden Punkte, wo die Fortsetzung der magnetischen Axe jenes Centralmagnets die Erdfläche schneidet, die magnetischen Pole der Erde, in denen die Magnetnadel vertical steht, und zugleich die Intensität am grössten ist; in dem grössten Kreise mitten zwischen beiden Polen (dem magnetischen Aequator) wird die Inclination $=0$ und die Intensität halb so gross als in den Polen; zwischen dem magnetischen Aequator und einem Pole hängt sowohl Inclination als Intensität nur von dem Abstande von jenem Aequator (der magnetischen Breite) ab, und zwar so, dass die Tangente der Inclination der doppelten Tangente dieser Breite gleich ist; endlich fällt die Richtung der horizontalen Nadel überall mit der Richtung eines nach dem nordlichen magnetischen Pole gezogenen grössten Kreises zusammen. Mit allen diesen nothwendigen Folgen jener Hypothese stimmt aber die Natur nur in roher Annäherung überein; in der Wirklichkeit ist die Linie verschwindender Inclination kein grösster Kreis, sondern eine Linie von doppelter Krümmung; bei gleichen Neigungen findet man nicht gleiche Intensitäten; die Richtungen der horizontalen Nadel sind weit davon entfernt, alle nach Einem Punkte zu convergiren u. s. f. Es reicht also schon die oberflächliche Betrachtung hin, die Verwerflichkeit dieser Hypothese zu zeigen: gleichwohl wendet man den Einen der obigen Sätze noch jetzt als eine Näherung an, um die Lage der Linie verschwindender Inclinationen aus solchen Beobachtungen abzuleiten, die in einiger Entfernung von ihr, bei mässigen Inclinationen, gemacht sind.

Von einer ähnlichen Hypothese war bereits vor 80 Jahren \textsc{Tobias Mayer} \par
\clearpage
\SourceLeaf{128}\GaussVTheoryEarlyFolio{124}
\noindent ausgegangen, nur mit der Modification, dass er den unendlich kleinen Magnet nicht in den Mittelpunkt der Erde, sondern etwa um den siebenten Theil des Erdhalbmessers davon entfernt setzte: doch behielt er, vermuthlich um grössere Verwicklung der Rechnung zu vermeiden, die an sich ganz willkürliche Beschränkung bei, dass die gegen die Axe des Magnets senkrechte Ebene durch den Mittelpunkt der Erde gehe. Auf diese Art fand er, bei einer freilich nur sehr kleinen Anzahl von Oertern, die beobachteten Abweichungen und Neigungen mit seiner Rechnung ganz gut übereinstimmend. Eine ausgedehntere Prüfung würde aber bald gezeigt haben, dass man mit jener Hypothese das Ganze der Erscheinungen dieser beiden Elemente nicht viel besser darstellen kann, als mit der zuerst erwähnten. Intensitätsbestimmungen gab es bekanntlich damals noch gar nicht.

\expandafter\def\csname HistoricalNoteText14\endcsname{Bei der Declination kommt sogar einmal ein Unterschied von mehr als 29 Grad vor: allein es ist billig, den Fehler der Rechnung nicht nach der Zahl der Declinationsgrade, sondern nach der wirklichen Ungleichheit zwischen der berechneten und beobachteten ganzen Richtung zu schätzen, wo er bei dem in Rede stehenden Orte $11\frac{1}{2}$ Grad beträgt.}
\textsc{Hansteen} ist einen Schritt weiter gegangen, indem er die Hypothese \textit{zweier} unendlich kleiner Magnete von ungleicher Lage und Stärke den Erscheinungen anzupassen versucht hat. Die entscheidende Prüfung der Zulässigkeit oder Unzulässigkeit einer Hypothese bleibt immer die Vergleichung der in ihr erhaltenen Resultate mit den Erfahrungen. \textsc{Hansteen} hat die seinige mit den Beobachtungen an 48 verschiedenen Oertern verglichen, unter denen sich jedoch nur 12 befinden, wo die Intensität mit bestimmt ist, und überhaupt nur 6, wo alle drei Elemente vorkommen. Wir treffen hier noch Differenzen zwischen der Rechnung und Beobachtung an, die bei der Inclination fast auf 13 Grad steigen\HistoricalNote{14}.

Wenn man nun so grosse Abweichungen den Forderungen nicht ent\-sprechend findet, die an eine genügende Theorie gemacht werden müssen, so kann man nicht umhin, den Schluss zu ziehen, dass die magnetische Beschaffenheit des Erdkörpers keine solche ist, für welche eine Concentrirung in Einen oder ein Paar einzelne unendlich kleine Magnete als Stellvertreterin gelten könnte. Es wird damit nicht geleugnet, dass mit einer \textit{grössern} Anzahl solcher fingirten Magnete zuletzt eine genügende Uebereinstimmung erreichbar werden könnte: allein eine ganz andere Frage ist, ob eine solche Form der Auflösung der Aufgabe gerathen sein würde; es scheint in der That, dass die schon bei zwei Magneten so
%
\par
\clearpage
\SourceLeaf{129}\GaussVTheoryEarlyFolio{125}
\noindent überaus beschwerlichen Rechnungen für eine bedeutend grössere Zahl der Ausführbarkeit unübersteigliche Schwierigkeiten entgegensetzen würden. Das Beste wird sein, diesen Weg ganz zu verlassen, der unwillkürlich an die Versuche erinnert. die Planetenbewegungen durch immer mehr gehäufte Epicykeln zu erklären.

In der gegenwärtigen Abhandlung werde ich die allgemeine Theorie des Erdmagnetismus, unabhängig von allen besondern Hypothesen über die Vertheilung der magnetischen Flüssigkeit im Erdkörper, entwickeln, und zugleich die Resultate mittheilen, welche ich aus der ersten Anwendung der Methode erhalten habe. So unvollkommen diese Resultate auch sein müssen, so werden sie doch einen Begriff davon geben können, was man hoffen darf in Zukunft zu erreichen, wenn einer feinern und wiederholten Ausfeilung derselben erst zuverlässige und vollständige Beobachtungen aus allen Gegenden der Erde werden untergelegt werden können.

\begin{center}\rule{.22\linewidth}{.35pt}\end{center}
\Article{1}
Die Kraft, welche einer in ihrem Schwerpunkte aufgehängten Magnetnadel an jedem Orte der Erde eine bestimmte Richtung ertheilt, indem jede fremde äussere Ursache, die auf die Nadel wirken könnte (wie die Nähe eines andern künstlichen Magnets, oder die Nähe des Leiters eines galvanischen Stroms) als beseitigt vorausgesetzt wird, nennt man die erdmagnetische Kraft, insofern man den Sitz ihrer Ursache nur in dem Erdkörper selbst suchen kann. Zweifelhaft ist allerdings, ob die regelmässigen und unregelmässigen stündlichen Aenderungen in jener Kraft nicht ihre nächsten Ursachen ausserhalb des Erdkörpers haben mögen, und es steht zu hoffen, dass die jetzt auf diese Erscheinungen allgemein gerichtete Aufmerksamkeit der Naturforscher uns darüber in Zukunft bedeutende Aufschlüsse geben werde. Allein man darf nicht vergessen, dass diese Änderungen vergleichungsweise nur sehr klein sind, und dass also eine viel stärkere beharrlich wirkende Hauptkraft da sein muss, deren Sitz wir in der Erde selbst annehmen. Es knüpft sich hieran sofort die Folgerung, dass die zur Untersuchung dieser Hauptkraft dienenden thatsächlichen Grundlagen eigentlich von den erwähnten anomalischen Aenderungen befreiet sein sollten, was nur durch Mit-\par
\clearpage
\SourceLeaf{130}\GaussVTheoryEarlyFolio{126}
\noindent telwerthe aus zahlreichen fortgesetzten Beobachtungen möglich ist, und dass so lange solche reine Resultate nicht von einer grossen Anzahl von Punkten auf der ganzen Erdoberfläche vorhanden sind, das Höchste, was man wird erreichen können, eine Annäherung ist, wobei Differenzen von der Ordnung solcher Anomalien zurückbleiben können.

\Article{2}
Die Grundlage unserer Untersuchungen ist die Voraussetzung, dass die erdmagnetische Kraft die Gesammtwirkung der magnetisirten Theile des Erdkörpers ist. Das Magnetisirtsein stellen wir uns als eine Scheidung der magnetischen Flüssigkeit vor: diese Vorstellungsweise einmal angenommen, gehört die Wirkungsart dieser Flüssigkeiten (Abstossung oder Anziehung des Gleichnamigen oder Ungleichnamigen im verkehrten Verhältniss des Quadrats der Entfernung) zu den erwiesenen physikalischen Wahrheiten. Eine Vertauschung dieser Vorstellungsart mit der \textsc{Ampère}schen, wonach, mit Beseitigung der magnetischen Flüssigkeiten, der Magnetismus nur in beharrlichen galvanischen Strömungen in den kleinsten Theilen der Körper besteht, würde in den Resultaten gar nichts abändern; dasselbe würde auch gelten, wenn man den Erdmagnetismus einer gemischten Ursache zuschreiben wollte, so dass derselbe theils aus Scheidung der magnetischen Flüssigkeiten in der Erde, theils aus galvanischen Strömungen in derselben herrührte, indem bekanntlich anstatt eines jeden galvanischen Stromes eine solche bestimmte Vertheilung von magnetischen Flüssigkeiten an einer von der Stromlinie begrenzten Fläche substituirt werden kann, dass dadurch in jedem Punkte des äussern Raumes genau dieselbe magnetische Wirkung ausgeübt wird, wie durch den galvanischen Strom.

\Article{3}
Zur Abmessung der magnetischen Flüssigkeiten legen wir, wie in der Schrift \textit{Intensitas vis magneticae} etc., diejenige Quantität nordlichen Fluidums als positive Einheit zum Grunde, welche auf eine eben so grosse Quantität desselben Fluidums in der zur Einheit angenommenen Entfernung eine bewegende Kraft ausübt, die der zur Einheit angenommenen gleich ist. Wenn wir von der magnetischen Kraft, welche in irgend einem Punkte des Raumes, als Wirkung von anderswo befindlichem magnetischen Fluidum, schlechthin sprechen, so ist darunter immer \par
\clearpage
\SourceLeaf{131}\GaussVTheoryEarlyFolio{127}
\noindent die bewegende Kraft verstanden, welche daselbst auf die Einheit des positiven magnetischen Fluidums ausgeübt wird. In diesem Sinne übt folglich die in Einem Punkt concentrirt gedachte magnetische Flüssigkeit $\mu$ in der Entfernung $\rho$ die magnetische Kraft $\frac{\mu}{\rho\rho}$ aus, und zwar abstossend oder anziehend in der Richtung der geraden Linie $\rho$, je nachdem $\mu$ positiv oder negativ ist. Bezeichnet man durch $a,b,c$ die Coordinaten von $\mu$ in Beziehung auf drei unter rechten Winkeln einander schneidende Axen; durch $x,y,z$ die Coordinaten des Punkts, wo die Kraft ausgeübt wird, so dass $\rho=\BareRoot{((x-a)^2+(y-b)^2+(z-c)^2)}$, und zerlegt die Kraft den Coordinatenaxen parallel, so sind die Componenten
\[
\frac{\mu(x-a)}{\rho^3},\qquad \frac{\mu(y-b)}{\rho^3},\qquad \frac{\mu(z-c)}{\rho^3}
\]
welche, wie man leicht sieht, den partiellen Differentialquotienten von $-\frac{\mu}{\rho}$ nach $x,y$ und $z$ gleich sind.

Wirken ausser $\mu$ noch andere Theile magnetischen Fluidums, $\mu',\mu'',\mu'''$ u. s. w., concentrirt in Punkten, deren Entfernung von dem Wirkungsorte bezugweise $\rho',\rho'',\rho'''$ u. s. w. ist, so sind die Componenten der ganzen daraus resultirenden magnetischen Kraft, parallel mit den Coordinatenaxen, gleich den partiellen Differentialquotienten von
\[
-\left(\frac{\mu}{\rho}+\frac{\mu'}{\rho'}+\frac{\mu''}{\rho''}+\frac{\mu'''}{\rho'''}+\text{u. s. w.}\right)
\]
nach $x,y$ und $z$.

\Article{4}
Man übersieht hienach leicht, welche magnetische Kraft in jedem Punkte des Raumes von der Erde ausgeübt werde, wie auch die magnetischen Flüssigkeiten in derselben vertheilt sein mögen. Man denke sich das ganze Volumen der Erde, so weit es freien Magnetismus, d. i. geschiedene magnetische Flüssigkeiten enthält, in unendlich kleine Elemente zerlegt, bezeichne unbestimmt die in jedem Elemente enthaltene Menge freien magnetischen Fluidums mit $\mathrm{d}\mu$, wobei südliches stets als negativ betrachtet wird; ferner mit $\rho$ die Entfernung des $\mathrm{d}\mu$ von einem unbestimmten Punkte des Raumes, dessen rechtwinklige Coordinaten $x,y,z$ sein mögen, endlich mit $V$ das Aggregat der $\frac{\mathrm{d}\mu}{\rho}$ mit verkehrtem Zeichen durch die Gesammtheit aller magnetischen Theilchen der Erde erstreckt. oder es sei
\par
\clearpage
%
\par\clearpage
\SourceLeaf{132}\GaussVTheoryEarlyFolio{128}
\[
V=-\int\frac{\mathrm{d}\mu}{\rho}
\]
Es hat also $V$ in jedem Punkte des Raumes einen bestimmten Werth, oder es ist eine Function von $x,y,z$, oder auch von je drei andern veränderlichen Grössen, wodurch man die Punkte des Raumes unterscheidet. Die magnetische Kraft $\psi$ in jedem Punkte des Raumes, und die Componenten $\xi,\eta,\zeta$, die aus der Zerlegung von $\psi$ parallel mit den Coordinatenaxen entstehen, finden sich dann durch die Formeln
\[
\xi=\frac{\mathrm{d}V}{\mathrm{d}x},\quad \eta=\frac{\mathrm{d}V}{\mathrm{d}y},\quad \zeta=\frac{\mathrm{d}V}{\mathrm{d}z},\quad \psi=\BareRoot{(\xi\xi+\eta\eta+\zeta\zeta)}
\]

\Article{5}
Es sollen nun zuvörderst einige allgemeine von der Form der Function $V$ unabhängige Sätze entwickelt werden, die wegen ihrer Einfachheit und Eleganz merkwürdig sind.

Das vollständige Differential von $V$ wird
\[
\begin{aligned}
\mathrm{d}V&=\frac{\mathrm{d}V}{\mathrm{d}x}\cdot\mathrm{d}x+\frac{\mathrm{d}V}{\mathrm{d}y}\cdot\mathrm{d}y+\frac{\mathrm{d}V}{\mathrm{d}z}\cdot\mathrm{d}z\\
&=\xi\,\mathrm{d}x+\eta\,\mathrm{d}y+\zeta\,\mathrm{d}z
\end{aligned}
\]

Bezeichnet man mit $\mathrm{d}s$ die Entfernung zwischen den beiden Punkten, auf welche sich $V$ und $V+\mathrm{d}V$ beziehen, und mit $\theta$ den Winkel, welchen die Richtung der magnetischen Kraft $\psi$ mit $\mathrm{d}s$ macht, so wird
\[
\mathrm{d}V=\psi\cos\theta\cdot\mathrm{d}s
\]
weil $\frac{\xi}{\psi},\frac{\eta}{\psi},\frac{\zeta}{\psi}$ die Cosinus der Winkel sind, welche die Richtung von $\psi$ mit den Coordinatenaxen macht, hingegen $\frac{\mathrm{d}x}{\mathrm{d}s},\frac{\mathrm{d}y}{\mathrm{d}s},\frac{\mathrm{d}z}{\mathrm{d}s}$ die Cosinus der Winkel zwischen $\mathrm{d}s$ und denselben Axen. Es ist also $\frac{\mathrm{d}V}{\mathrm{d}s}$ gleich der auf die Richtung von $\mathrm{d}s$ projicirten Kraft; dasselbe folgt auch schon aus der Gleichung $\frac{\mathrm{d}V}{\mathrm{d}x}=\xi$, wenn man sich erinnert, dass die Coordinatenaxen nach Willkür gewählt werden können.

\Article{6}
Werden zwei Punkte im Raume, $P^0,P'$ durch eine beliebige Linie verbunden, wovon $\mathrm{d}s$ ein unbestimmtes Element vorstellt, und bedeutet, wie vorhin $\theta$ den Winkel zwischen $\mathrm{d}s$ und der Richtung der daselbst Statt findenden
\par\clearpage
\SourceLeaf{133}\GaussVTheoryEarlyFolio{129}
\noindent magnetischen Kraft, und $\psi$ deren Intensität, so ist
\[
\int\psi\cos\theta\cdot\mathrm{d}s=V'-V^0
\]
wenn man die Integration durch die ganze Linie ausdehnt, und mit $V^0,V'$ die Werthe von $V$ an den Endpunkten bezeichnet.

Folgende Corollarien dieses fruchtbaren Satzes verdienen hier besonders angeführt zu werden:

I. Das Integral $\int\psi\cos\theta\cdot\mathrm{d}s$ behält einerlei Werth: auf welchem Wege man auch von $P^0$ nach $P'$ übergeht.

II. Das Integral $\int\psi\cos\theta\cdot\mathrm{d}s$ durch die ganze Länge irgend einer in sich zurückkehrenden Linie ausgedehnt, ist immer $=0$.

III. In einer geschlossenen Linie muss, wenn nicht durchgehends $\theta=90^0$ ist, ein Theil der Werthe von $\theta$ kleiner und ein Theil grösser als $90^0$ sein.

\Article{7}
\expandafter\def\csname HistoricalNoteText15\endcsname{Konnte die Function $V$ jede willkürlich aufgestellte Form haben, so konnte in besondern Fällen ein Maximum- oder Minimum-Werth von $V$ einem isolirten Punkte oder einer isolirten Linie entsprechen, um welchen oder um welche ringsum bloss kleinere oder bloss grössere Werthe Statt finden würden, oder auch einer Fläche, auf deren \textit{beiden} Seiten zugleich kleinere oder grössere Werthe gälten. Allein die Bedingungen, denen die Function $V$ unterworfen ist, lassen diese Ausnahmsfälle nicht zu. Eine ausführliche Entwickelung dieses Gegenstandes muss aber, da sie für unsern gegenwärtigen Zweck unnöthig ist, einer andern Gelegenheit vorbehalten bleiben.}
Die Fläche, in deren sämmtlichen Punkten $V$ einerlei bestimmten Werth $=V^0$ hat, scheidet die Punkte des Raumes, in welchen $V$ einen Werth grösser als $V^0$ hat, von denen, wo der Werth kleiner als $V^0$ ist\HistoricalNote{15}. Aus dem Satz des Art. 5. folgt leicht, dass die magnetische Kraft in jedem Punkte dieser Fläche eine gegen die Fläche senkrechte Richtung hat, und zwar nach der Seite zu, auf welcher die grössern Werthe von $V$ Statt finden. Ist $\mathrm{d}s$ eine unendlich kleine gegen die Fläche senkrechte Linie, und $V^0+\mathrm{d}V^0$ der Werth von $V$ an dem andern Endpunkte derselben, so wird die Intensität der magnetischen Kraft $=\frac{\mathrm{d}V^0}{\mathrm{d}s}$. Die Gesammtheit der Punkte, wofür $V=V^0+\mathrm{d}V^0$ ist, bildet eine zweite der ersten unendlich nahe Fläche, und an den verschiedenen Stellen des ganzen Zwischenraumes ist die Intensität der magnetischen Kraft der Entfernung beider Flächen von einander verkehrt proportional. Lässt man $V$ durch unendlich kleine aber gleiche Stufen sich ändern, so entsteht dadurch ein System
\par\GaussVTheoryGathering{17}
\par\clearpage
\SourceLeaf{134}\GaussVTheoryEarlyFolio{130}
\noindent von Flächen, die den Raum in unendlich dünne Schichten abtheilen, und die verkehrte Proportionalität der Dicke der Schichten zu der Intensität der magnetischen Kraft gilt dann nicht bloss für verschiedene Stellen einer und derselben Schicht, sondern auch für verschiedene Schichten.

\Article{8}
Wir wollen nun das Verhalten der Werthe von $V$ auf der Oberfläche der Erde betrachten.

Es sei in einem Punkte $P$ der Erdoberfläche $\psi$ die Intensität, $PM$ die Richtung der ganzen magnetischen Kraft; $\omega$ die Intensität, $PN$ die Richtung der auf die horizontale Ebene projicirten Kraft, oder $PN$ die Richtung des magnetischen Meridians, in dem Sinn vom Südpol der Magnetnadel zum Nordpol; $i$ der Winkel zwischen $PM$ und $PN$ oder die Inclination; $\theta,t$ die Winkel zwischen dem Elemente $\mathrm{d}s$ einer auf der Erdoberfläche liegenden Linie und den Richtungen $PM,PN$; endlich entsprechen $V$ und $V+\mathrm{d}V$ dem Anfangs- und Endpunkte von $\mathrm{d}s$. Wir haben folglich
\[
\cos\theta=\cos i\cos t,\qquad \omega=\psi\cos i
\]
und die Gleichung des Art. 5. verwandelt sich in
\[
\mathrm{d}V=\omega\cos t\cdot\mathrm{d}s
\]

Sind also zwei Punkte $P^0,P'$ auf der Erdoberfläche, in welchen $V$ die Werthe $V^0,V'$ hat, durch eine ganz auf der Erdoberfläche liegende Linie verbunden, von welcher $\mathrm{d}s$ ein unbestimmtes Element bedeutet, so ist
\[
\int\omega\cos t\cdot\mathrm{d}s=V'-V^0
\]
wenn die Integration durch die ganze Linie ausgedehnt wird, und offenbar gelten nun auch hier drei den im Art. 6. angeführten ganz ähnliche Corollarien, nemlich:

I. Das Integral $\int\omega\cos t\,\mathrm{d}s$ behält einerlei Werth, auf welchem Wege auf der Oberfläche der Erde man auch von $P^0$ nach $P'$ übergeht.

II. Das Integral $\int\omega\cos t\cdot\mathrm{d}s$ durch die ganze Länge einer auf der Oberfläche der Erde liegenden geschlossenen Linie ist immer $=0$.

III. In einer solchen geschlossenen Linie muss nothwendig, falls nicht
\par\clearpage
\SourceLeaf{135}\GaussVTheoryEarlyFolio{131}
\noindent durchgehends $t=90^0$ ist. ein Theil der Werthe von $t$ spitz und ein Theil stumpf sein.

\Article{9}
Die Sätze I. und II. des vorhergehenden Artikels (welche eigentlich nur zwei verschiedene Einkleidungen derselben Sache sind) lassen sich wenigstens näherungsweise an wirklichen Beobachtungen prüfen. Es sei $P^0P'P''....P^0$ ein Polygon auf der Erdoberfläche, dessen Seiten die kürzesten Linien zwischen ihren Endpunkten, also, wenn man die Erde hier nur als kugelförmig betrachtet, grösste Kreisbögen sind. Es seien $\omega^0,\omega',\omega''$ u. s. w. die Intensitäten der horizontalen magnetischen Kraft in den Punkten $P^0,P',P''$ u. s. w.; ferner $\delta^0,\delta',\delta''$ u. s. w. die Declinationen, die man nach üblicher Weise westlich vom Nordpunkte als positiv, östlich als negativ betrachten mag: endlich sei $(01)$ das Azimuth der Linie $P^0P'$ in $P^0$, und zwar nach üblicher Weise von Süden aus nach Westen herumgezählt; eben so $(10)$ das Azimuth derselben Linie rückwärts genommen in $P'$ u. s. w.

Man bemerke. dass $t$ zwar in jeder Polygonseite sich nach der Stetigkeit ändert, in den Eckpunkten hingegen sprungsweise, und also in diesen zwei verschiedene Werthe hat; z. B. in $P'$ hat $t$

den Werth $(10)+\delta'$, insofern $P'$ der Endpunkt von $P^0P'$ ist,

den Werth $180^0+(12)+\delta'$, insofern $P'$ der Anfangspunkt von $P'P''$ ist.

Von dem Integral $\int\omega\cos t\cdot\mathrm{d}s$, durch $P^0P'$ ausgedehnt, kann man als genäherten Werth betrachten
\[
\tfrac12(\omega^0\cos t^0+\omega'\cos t')\cdot P^0P'
\]
wenn $t^0,t'$ die Werthe von $t$ in $P^0$ als Anfangspunkt und in $P'$ als Endpunkt von $P^0P'$ bedeuten; diese Annäherung ist alles, was man erlangen kann, insofern man die Werthe von $\omega$ und $t$ eben nur in den Endpunkten $P^0,P'$ hat, und sie ist um so zulässiger, je kleiner die Linie ist. Der angegebene Ausdruck ist in unsern Bezeichnungen
\[
=\tfrac12\{\omega'\cos((10)+\delta')-\omega^0\cos((01)+\delta^0)\}\cdot P^0P'
\]
Auf ähnliche Art ist der genäherte Werth des Integrals, durch $P'P''$ ausgedehnt,
\par\GaussVTheoryGathering{17\textsuperscript{*}}
\par\clearpage
\SourceLeaf{136}\GaussVTheoryEarlyFolio{132}
\[
=\tfrac12\{\omega''\cos((21)+\delta'')-\omega'\cos((12)+\delta')\}\cdot P'P''
\]
u. s. f. durch das ganze Polygon.

Für ein Dreieck gibt also unser Satz die näherungsweise richtige Gleichung
\[
\begin{aligned}
&\omega^0\{P^0P'\cos((01)+\delta^0)-P^0P''\cos((02)+\delta^0)\}\\
{}+{}&\omega'\{P'P''\cos((12)+\delta')-P^0P'\cos((10)+\delta')\}\\
{}+{}&\omega''\{P^0P''\cos((20)+\delta'')-P'P''\cos((21)+\delta'')\}\\
={}&0
\end{aligned}
\]

Offenbar sind bei dieser Gleichung die Einheiten für die Intensitäten und Distanzen willkürlich.

\Article{10}
Als ein Beispiel wollen wir die Formel auf die magnetischen Elemente von
\begin{center}
\begin{tabular}{l|l|l|l}
Göttingen&$\delta^0=18^0\ 38'$&$i^0=67^0\ 56'$&$\psi^0=1{,}357$\\
Mailand&$\delta'=18\ 33$&$i'=63\ 49$&$\psi'=1{,}294$\\
Paris&$\delta''=22\ 4$&$i''=67\ 24$&$\psi''=1{,}348$
\end{tabular}
\end{center}
anwenden, woraus
\[
\begin{aligned}
\omega^0&=0{,}50980\\
\omega'&=0{,}57094\\
\omega''&=0{,}51804
\end{aligned}
\]
folgt. Legt man die geographische Lage
\begin{center}
\begin{tabular}{l|l|l}
Göttingen&$51^0\ 32'$ Breite&$9^0\ 58'$ Länge von Greenwich\\
Mailand&$45\ 28$&$9\ 9$\\
Paris&$48\ 52$&$2\ 21$
\end{tabular}
\end{center}
zum Grunde, und führt die Rechnung nur wie auf der Kugelfläche, so findet sich
\[
\begin{aligned}
\left.\begin{aligned}(01)&=5^0\ 11'\ 31''\\(10)&=184\ 35\ 35\end{aligned}\right\}&\quad P^0P'=6^0\ 5'\ 20''\\[4pt]
\left.\begin{aligned}(12)&=128\ 47\ 31\\(21)&=303\ 48\ 1\end{aligned}\right\}&\quad P'P''=5\ 44\ 6\\[4pt]
\left.\begin{aligned}(20)&=238\ 20\ 20\\(02)&=64\ 10\ 12\end{aligned}\right\}&\quad P^0P''=5\ 32\ 4
\end{aligned}
\]
%
\par\clearpage
\SourceLeaf{137}\GaussVTheoryEarlyFolio{133}
\noindent Substituirt man diese Werthe, und die obigen von $\delta^0,\delta',\delta''$ in unserer Gleichung indem man die Distanzen in Secunden ausdrückt, so wird sie
\[
0=17556\omega^0+2774\omega'-20377\omega''
\]
oder
\[
\omega''=0{,}86158\omega^0+0{,}13613\omega'
\]
Aus den beobachteten horizontalen Intensitäten in Göttingen und Mailand folgt hienach die für Paris $\omega''=0{,}51696$, fast genau mit dem beobachteten Werthe $0{,}51804$ übereinstimmend.

Uebrigens sieht man leicht, dass, wenn man sich erlauben will, anstatt der Distanzen $P^0P'$ u. s. w. ihre Sinus zu setzen, die obige Formel unmittelbar durch die geographischen Längen und Breiten der Örter ausgedrückt werden kann.

\Article{11}
Die Linie auf der Erdoberfläche, in deren sämmtlichen Punkten $V$ einerlei bestimmten Werth $=V^0$ hat, scheidet, allgemein zu reden, die Theile jener Fläche, in welchen $V$ einen Werth grösser als $V^0$ hat, von denen, wo er kleiner ist. Die horizontale magnetische Kraft in jedem Punkte dieser Linie ist offenbar senkrecht gegen dieselbe, und zwar nach der Seite zu gerichtet, wo die grössern Werthe von $V$ Statt finden. Ist $\mathrm{d}s$ eine unendlich kleine Linie in dieser Richtung, und $V^0+\mathrm{d}V^0$ der Werth von $V$ an deren anderm Endpunkte, so ist $\frac{\mathrm{d}V^0}{\mathrm{d}s}$ die Intensität der horizontalen magnetischen Kraft an dieser Stelle. So wie nun auch hier die Gesammtheit der Punkte, welchen der Werth $V=V^0+\mathrm{d}V^0$ entspricht, eine zweite der ersten unendlich nahe liegende Linie bildet, also aus der ganzen Erdfläche eine \textit{Zone} aussondert, innerhalb welcher die Werthe von $V$ zwischen $V^0$ und $V^0+\mathrm{d}V^0$ liegen, und wo die horizontale Intensität der Breite der Zone verkehrt proportional ist, so wird, wenn man $V$ durch unendlich kleine aber gleiche Stufen von dem kleinsten auf der Erdoberfläche Statt habenden Werthe bis zum grössten sich ändern lässt, die ganze Erdfläche in eine unendlich grosse Anzahl unendlich schmaler Zonen abgetheilt, gegen deren Scheidungslinien die horizontale magnetische Kraft überall normal, und in ihrer Intensität der Breite der Zonen an den betreffenden Stellen verkehrt proportional ist. Den beiden äussersten Werthen von $V$ entsprechen hiebei zwei von den Zonen eingeschlossene Punkte, in welchen die horizontale Kraft $=0$ wird, und
\par\clearpage
\SourceLeaf{138}\GaussVTheoryEarlyFolio{134}
\noindent wo also die ganze magnetische Kraft nur vertical sein kann: diese Punkte heissen die magnetischen Pole der Erde.

Die Scheidungslinien der Zonen sind nichts anderes, als die Schnitte der im 7. Art. betrachteten Flächen mit der Erdoberfläche, während in den Polen nur Berührung Statt findet.

\Article{12}
Die im vorhergehenden Artikel beschriebene Gestaltung des Liniensystems ist eigentlich nur der einfachste Typus, der mancherlei Ausnahmen erleiden könnte, wenn jede mögliche Vertheilung des Magnetismus in der Erde berücksichtigt werden sollte. Wir werden indess hier diesen Gegenstand nicht erschöpfen, sondern zur Erläuterung nur einige Bemerkungen über die Ausnahmsfälle beifügen. zumal da bei der \textit{wirklichen} magnetischen Beschaffenheit der Erde das Liniensystem auf ihrer Oberfläche allerdings jene Gestaltung hat, wenigstens gewiss keine ins Grosse gehende Ausnahmsfälle darbietet, sondern höchstens vielleicht hie und da einen bloss localen.

Von einigen Physikern ist die Meinung aufgestellt, dass die Erde zwei magnetische Nordpole und zwei Südpole habe: es scheint aber nicht, dass vorher der wesentlichsten Bedingung genügt, und eine \textit{präcise} Begriffsbestimmung gegeben sei, was man unter einem magnetischen Pole verstehen wolle. Wir werden mit dieser Benennung jeden Punkt der Erdoberfläche bezeichnen, wo die horizontale Intensität $=0$ ist: allgemein zu reden ist also daselbst die Inclination $=90^0$; es ist aber auch der singuläre Fall (wenn er vorkäme) mit eingeschlossen, wo die ganze Intensität $=0$ ist. Wollte man diejenigen Stellen magnetische Pole nennen, wo die ganze Intensität einen Maximumwerth hat (d. i. einen grössern, als ringsherum in der nächsten Umgebung): so darf man nicht vergessen, dass dies etwas von jener Begriffsbestimmung ganz verschiedenes ist, dass letztere Punkte mit jenen weder dem Orte noch der Anzahl nach einen nothwendigen Zusammenhang haben, und dass es zur Verwirrung führt, wenn ungleichartige Dinge mit einerlei Namen benannt werden.

Sehen wir von der wirklichen Beschaffenheit der Erde ab, und fassen die Frage allgemein auf, so können allerdings mehr als zwei magnetische Pole existiren; es scheint aber noch nicht bemerkt zu sein, dass sobald z. B. zwei Nordpole vorhanden sind, es nothwendig zwischen ihnen noch einen dritten Punkt
\par\clearpage
\SourceLeaf{139}\GaussVTheoryEarlyFolio{135}
\noindent geben muss, der gleichfalls ein magnetischer Pol, aber eigentlich weder ein Nordpol noch ein Südpol, oder, wenn man lieber will, beides zugleich ist.

Zur Aufklärung dieses Gegenstandes ist nichts dienlicher, als die Betrachtung unsers Liniensystems.

\expandafter\def\csname HistoricalNoteText16\endcsname{Diese Ringlinien sind, selbst als unendlich klein angenommen, nicht nothwendig kreisrund, sondern allgemein zu reden elliptisch, und daher die gegen sie normale Richtung der Magnetnadel nicht mit der Richtung nach $P^*$ zusammenfallend, ausser an vier Stellen jedes Ringes. Man kann daher bedeutende Fehler begehen, wenn man den Durchschnitt von zwei verlängerten Compassrichtungen, aus beträchtlichen Entfernungen, ohne Weiteres für $P^*$ annimmt.}
\expandafter\def\csname HistoricalNoteText17\endcsname{Wir conformiren uns hier dem gewöhnlichen Sprachgebrauche, wonach man den von Capitaine Ross festgelegten Punkt mit jenem Namen belegt, obgleich er eigentlich ein Südpol ist, insofern man die Erde selbst wie einen Magnet betrachtet.}
Wenn die Function $V$ in einem Punkte der Erdoberfläche $P^*$ einen Maximumwerth $V^*$ hat, also ringsum kleinere Werthe, so wird einer Reihe von stufenweise abnehmenden Werthen ein System von Ringlinien entsprechen, deren jede alle vorhergehenden und den Punkt $P^*$ einschliesst, und die Richtung der horizontalen magnetischen Kraft oder des Nordpols der Magnetnadel wird auf jeder dieser Ringlinien \textit{nach Innen} gehen\HistoricalNote{16}: dies ist das charakteristische Merkmal eines magnetischen Nordpols{\GaussNewcommand{\thefootnote}{**)}\HistoricalNote{17}}. Man kann offenbar die Ringe so klein, oder die entsprechenden Werthe der Function $V$ so wenig von $V^*$ verschieden annehmen, dass jeder andere gegebene Punkt noch ausserhalb bleibt.

Wir wollen mit $S$ den Inbegriff aller Punkte auf der Erdoberfläche bezeichnen, in welchen der Werth von $V$ grösser ist als eine gegebene Grösse $W$. Offenbar wird $S$ entweder Einen zusammenhängenden Flächenraum bilden, oder mehrere von einander getrennte, und \textit{in} der Begrenzungslinie oder den Begrenzungslinien, welche dieselbe von den übrigen Theilen, wo $V$ kleiner als $W$ ist, scheiden, wird $V=W$ sein. Lässt man $W$ ab- oder zunehmen, so erweitert oder verengt sich jener Flächenraum.

Nehmen wir nun an, $P^{**}$ sei ein zweiter Punkt von ähnlicher Beschaffenheit wie $P^*$, so dass auch in jenem $V$ einen Maximumwerth $=V^{**}$ habe. Da man, nach dem was vorhin bemerkt ist, der Grösse $W$ einen Werth kleiner als $V^*$ und so wenig davon verschieden beilegen kann, das $P^{**}$ ausserhalb desjenigen Stücks von $S$ fällt, in welchem $P^*$ liegt, so wird, wenn man voraussetzt, dass $V^{**}$ nicht kleiner ist als $V^*$ (was erlaubt ist), mithin auch grösser als $W$,
\par\clearpage
\SourceLeaf{140}\GaussVTheoryEarlyFolio{136}
\noindent nothwendig auch $P^{**}$ einem Stück von $S$ angehören: es liegen folglich $P^*$ und $P^{**}$ zwar beide in $S$, aber in getrennten Stücken von $S$.

Offenbar kann man dagegen auch $W$ so klein annehmen, dass $P^*$ und $P^{**}$ in Einem zusammenhängenden Stücke von $S$ liegen, da, wenn man nur $W$ klein genug nimmt, $S$ die ganze Erdfläche umfassen kann.

Lässt man nun $W$ alle Werthe vom ersten zum zweiten stufenweise durchlaufen, so muss einer darunter $V^{***}$ der letzte sein, für welchen $P^*,P^{**}$ noch in getrennten Stücken von $S$ liegen, welche, sobald $W$ von da noch weiter abnimmt, in Ein Stück zusammenfliessen.

Geschieht dieses Zusammenfliessen in Einem Punkte $P^{***}$. so hat die Begrenzungslinie, in welcher $V=V^{***}$ ist, die Gestalt einer Acht, die in jenem Punkte sich selbst kreuzt, und man überzeugt sich leicht, dass daselbst die horizontale Intensität $=0$ sein muss. In der That geschieht jene Kreuzung entweder unter einem messbaren Winkel, oder nicht. Im erstern Fall müsste die horizontale Kraft, wenn sie nicht $=0$ wäre, gegen zwei verschiedene Tangenten normal sein, was absurd ist; im zweiten Falle, wo die beiden Hälften der Acht in $P^{***}$ einander berühren, oder einerlei Tangente haben würden, könnte die gegen diese Tangente normale Kraft nur gegen das Innere der einen Flächenhälfte der Acht gerichtet sein, was einen Widerspruch enthält, da der Werth von $V$ nach beiden Seiten zu wächst; es ist also $P^{***}$ nach unserer Definition ein wahrer magnetischer Pol, aber ein Pol, welcher in Beziehung auf die zunächstliegenden Punkte innerhalb der beiden Öffnungen der Acht wie ein Südpol, in Beziehung auf die ausserhalb liegenden hingegen wie ein Nordpol betrachtet werden muss. Zur Erläuterung dieser Gestaltung des Liniensystems kann die Fig. 1. dienen.

Geschieht das Zusammenfliessen an zwei verschiedenen Stellen zugleich, so gilt von diesen dasselbe, was eben von Einem Punkte bewiesen ist, und man sieht leicht ein, dass sich dann innerhalb des $P^*$ und $P^{**}$ einschliessenden Raumes ein inselförmiger Raum bilden wird, der bei fortwährender Abnahme von $W$ sich immer mehr verengen, und zuletzt nothwendig in einen wahren Südpol auflösen muss.

Ähnliches gilt, wenn das Zusammenfliessen zugleich in drei oder mehrern einzelnen Punkten Statt findet. Geschieht es aber auf einmal in einer ganzen Linie, so muss auch in allen Punkten derselben die horizontale Kaft verschwinden.

\par\clearpage
\SourceLeaf{141}\GaussVTheoryEarlyFolio{137}
Übrigens ist von selbst klar, dass eben so die Annahme von zwei \textit{Südpolen} zugleich das Dasein eines dritten Polpunkts bedingt, welcher weder Südpol noch Nordpol, oder vielmehr beides zugleich ist.

\Article{13}
Aus dem, was im vorhergehenden Artikel entwickelt ist, übersieht man nun leicht. welche Bewandtniss es mit mehrern denkbaren Ausnahmen von dem einfachsten Typus unsers Liniensystems habe. Der Inbegriff aller Punkte, denen ein bestimmter Werth von $V$ entspricht, kann eine Linie sein, die aus mehrern Stücken besteht, wovon jedes in sich selbst zurückkehrt, die aber ganz von einander getrennt sind; es kann eine Linie sein, die sich selbst kreuzt; endlich kann es auch eine solche sein, der auf beiden Seiten Flächenräume anliegen, wo $V$ grösser ist als in der Linie, oder auf beiden Seiten kleiner.

Wir können behaupten, dass etwas ins Grosse gehende Abweichungen solcher Art vom einfachsten Typus auf der Erde nicht Statt finden. Aber locale Abweichungen sind sehr wohl denkbar, wo nahe unter der Erdoberfläche magnetische Massen sich befinden, die zwar in etwas beträchtlicher Entfernung keine merkliche Wirkung mehr ausüben, aber in der unmittelbaren Umgebung doch eine so starke, dass die in regelmässiger Fortschreitung wirkende erdmagnetische Kraft davon ganz überboten und unkenntlich gemacht wird. In der einfachsten Form könnte dann das Liniensystem in einer solchen Gegend eine Gestaltung haben, wie die $2^{\mathrm{te}}$ Figur versinnlicht.

\Article{14}
Nach dieser geometrischen Darstellung der Verhältnisse der horizontalen magnetischen Kraft schreiten wir zur Entwickelung der Art, wie sie dem Calcül unterworfen werden, fort. Auf der Oberfläche der Erde geht $V$ in eine blosse Function zweier veränderlichen Grössen über, wofür wir die geographische Länge von einem beliebigen ersten Meridian östlich gezählt und die Distanz vom Nordpol annehmen wollen: jene soll mit $\lambda$, diese, das Complement der geographischen Breite, mit $u$ bezeichnet werden. Betrachten wir die Erde als aus der Umdrehung einer Ellipse, deren halbe grosse Axe $=R$, die halbe kleine $=(1-\varepsilon)R$, um letztere entstanden, so ist die Grösse eines Elements des Meridians
\par\GaussVTheoryGathering{18}
%
\par\clearpage
\SourceLeaf{142}\GaussVTheoryEarlyFolio{138}
\[
=\frac{(1-\varepsilon)^2R\cdot\mathrm{d}u}{(1-(2\varepsilon-\varepsilon\varepsilon)\cos u^2)^{\frac32}}
\]
und die Grösse eines Elements des Parallelkreises
\[
=\frac{R\sin u\cdot\mathrm{d}\lambda}{\BareRoot{(1-(2\varepsilon-\varepsilon\varepsilon)\cos u^2)}}
\]

Zerlegt man die horizontale magnetische Kraft in zwei Theile, wovon der eine $X$ in der Richtung des Erdmeridians, der andere $Y$ senkrecht dagegen wirkt, und betrachtet man als positiv $X$, insofern diese Componente nach Norden, und $Y$, insofern diese nach Westen gerichtet ist, so wird
\[
\begin{aligned}
X&=-\frac{(1-(2\varepsilon-\varepsilon\varepsilon)\cos u^2)^{\frac32}}{(1-\varepsilon)^2}\cdot\frac{\mathrm{d}V}{R\mathrm{d}u}\\
Y&=-\BareRoot{(1-(2\varepsilon-\varepsilon\varepsilon)\cos u^2)}\cdot\frac{\mathrm{d}V}{R\sin u\cdot\mathrm{d}\lambda}
\end{aligned}
\]
Die ganze horizontale Kraft wird sodann
\[
=\BareRoot{(XX+YY)}
\]
und die Tangente der Declination
\[
=\frac YX
\]

Vernachlässigt man das Quadrat der Abplattung $\varepsilon$, so werden jene Ausdrücke
\[
\begin{aligned}
X&=-(1+(2-3\cos u^2)\varepsilon)\cdot\frac{\mathrm{d}V}{R\mathrm{d}u}\\
Y&=-(1-\varepsilon\cos u^2)\cdot\frac{\mathrm{d}V}{R\sin u\cdot\mathrm{d}\lambda}
\end{aligned}
\]
oder wenn man die Abplattung ganz bei Seite setzt
\[
X=-\frac{\mathrm{d}V}{R\mathrm{d}u}\qquad Y=-\frac{\mathrm{d}V}{R\sin u\cdot\mathrm{d}\lambda}
\]

Die bis jetzt zu Gebote stehenden Beobachtungsdata sind noch viel zu dürftig, und die meisten derselben viel zu roh, als dass es gegenwärtig schon rathsam sein könnte, die sphäroidische Gestalt der Erde zu berücksichtigen, was zwar an sich nicht schwer sein, aber die Einfachheit der Rechnungen ohne allen Nutzen\par\clearpage
\SourceLeaf{143}\GaussVTheoryEarlyFolio{139}
\noindent sehr beeinträchtigen würde. Wir werden daher hier bei den zuletzt angeführten Formeln stehen bleiben, indem wir die Erde wie eine Kugel betrachten, deren Halbmesser $=R$ ist.

\Article{15}
Ist $X$ durch eine gegebene Function von $u$ und $\lambda$ ausgedrückt, so lässt sich daraus $Y$ a priori ableiten. Man setze das Integral $\int_0^u X\mathrm{d}u=T$, indem man bei der Integration $\lambda$ wie constant betrachtet; offenbar wird dann, wenn man auf gleiche Weise nach $u$ differentiirt, $\frac{\mathrm{d}(V+RT)}{\mathrm{d}u}=0$, mithin $V+RT$ eine von $u$ unabhängige Grösse, oder was dasselbe ist, in allen Punkten Eines Meridians constant; sie muss daher auch absolut constant sein, weil alle Meridiane in den Polen zusammenlaufen. Setzt man den Werth von $V$ im Nordpole $=V^*$, so wird also
\[
T=\frac{V^*-V}{R}
\]
und daher
\[
Y=\frac{\mathrm{d}T}{\sin u\cdot\mathrm{d}\lambda}
\]
Man kann dieses Resultat auch so ausdrücken:
\[
Y=\frac{1}{\sin u}\int_0^u\frac{\mathrm{d}X}{\mathrm{d}\lambda}\cdot\mathrm{d}u
\]

\Article{16}
Dieser merkwürdige Satz, dass \textit{wenn die nach Norden gerichtete Componente der horizontalen magnetischen Kraft für die ganze Erdoberfläche gegeben ist, die nach Westen (oder Osten) gerichtete Componente von selbst daraus folgt}, gilt verkehrt nur mit einer Modification. Ist nemlich $Y$ durch eine gegebene Function von $u$ und $\lambda$ ausgedrückt, und bezeichnet man mit $U$ das unbestimmte Integral $\int\sin u\cdot Y\mathrm{d}\lambda$, bei der Integration $u$ als constant angenommen, so wird $\frac{\mathrm{d}(V+RU)}{\mathrm{d}\lambda}=0$. oder $V+RU$ eine von $\lambda$ unabhängige Grösse, mithin allgemein zu reden eine Function von $u$. Es ist also auch $\frac{\mathrm{d}(V+RU)}{R\mathrm{d}u}=\frac{\mathrm{d}U}{\mathrm{d}u}-X$ eine solche Function, d. i. die Formel $\frac{\mathrm{d}U}{\mathrm{d}u}$ gibt einen unvollständigen Ausdruck von $X$, indem ein bloss $u$ enthaltender Bestandtheil unbestimmt bleibt. Dieser Mangel wird sich aber ergänzen lassen, wenn man ausser dem Ausdrucke für $Y$ auch den für $X$ in irgend Einem bestimmten Meridian, oder noch allgemeiner in irgend einer vom\par\GaussVTheoryGathering{18\textsuperscript{*}}
\par\clearpage
\SourceLeaf{144}\GaussVTheoryEarlyFolio{140}
\noindent Nordpol zum Südpol reichenden Linie besitzt. Man sieht also, dass, \textit{wenn man die Componente der horizontalen magnetischen Kraft in der Richtung nach Westen für die ganze Erdoberfläche, und die Componente in der Richtung nach Norden für alle Punkte in irgend einer vom Nordpol zum Südpol gehenden Linie kennt, die letztere Componente für die ganze Erdfläche von selbst daraus folgt.}

\Article{17}
Die vorhergehenden Untersuchungen beziehen sich allein auf den horizontalen Theil der erdmagnetischen Kraft: um auch den verticalen zu umfassen, müssen wir die Aufgabe in ihrer ganzen Allgemeinheit, also $V$ wie eine Function von \textit{dreien} veränderlichen Grössen betrachten, die den Platz eines unbestimmten Punktes im Raume $O$ ausdrücken. Wir wählen dazu die Entfernung $r$ vom Mittelpunkte der Erde, den Winkel $u$, welchen $r$ mit dem nordlichen Theile der Erdaxe macht, und den Winkel $\lambda$ zwischen der durch $r$ und die Erdaxe gelegten Ebene und einem festen Meridian, nach Osten zu als positiv gezählt.

Es sei die Function $V$ in eine nach den Potenzen von $r$ fallende Reihe entwickelt, der wir folgende Form geben
\[
V=\frac{RRP^0}{r}+\frac{R^3P'}{rr}+\frac{R^4P''}{r^3}+\frac{R^5P'''}{r^4}+\text{u. s. w.}
\]
Die Coëfficienten $P^0,P',P''$ u. s. w. sind hier Functionen von $u$ und $\lambda$; um zu übersehen, wie sie mit der Vertheilung des magnetischen Fluidums im Innern der Erde zusammenhängen, sei $\mathrm{d}\mu$ ein Element desselben, $\rho$ seine Entfernung von $O$, und für $\mathrm{d}\mu$ bedeuten $r^0,u^0,\lambda^0$ dasselbe, was $r,u,\lambda$ für $O$ sind. Man hat also $V=-\int\frac{\mathrm{d}\mu}{\rho}$ durch alle $\mathrm{d}\mu$ ausgedehnt; ferner
\[
\rho=\BareRoot{\{rr-2rr^0(\cos u\cos u^0+\sin u\sin u^0\cos(\lambda-\lambda^0))+r^0r^0\}}
\]
und wenn man $\frac1\rho$ in die Reihe entwickelt
\[
\frac1\rho=\frac1r(T^0+T'\cdot\frac{r^0}{r}+T''\cdot\frac{r^0r^0}{rr}+\text{u. s. w.})
\]
so wird
\[
\begin{aligned}RRP^0&=-\int T^0\mathrm{d}\mu,\quad R^3P'=-\int T'r^0\mathrm{d}\mu,\\R^4P''&=-\int T''r^0r^0\mathrm{d}\mu\quad\text{u. s. w.}\end{aligned}
\]
Da $T^0=1$ ist, so wird vermöge der Fundamentalvoraussetzung, dass die Menge des positiven und negativen Fluidums in jedem messbaren Theilchen seines Trägers, mithin auch in der \textit{ganzen} Erde, gleich gross, oder dass $\int\mathrm{d}\mu=0$ ist,
\par\clearpage
\SourceLeaf{145}\GaussVTheoryEarlyFolio{141}
\[
P^0=0
\]
oder das erste Glied unsrer Reihe für $V$ fällt aus.

Man sieht ferner, dass $P'$ die Form hat
\[
R^3P'=\alpha\cos u+\beta\sin u\cos\lambda+\gamma\sin u\sin\lambda
\]
wo $\alpha=-\int r^0\cos u^0\cdot\mathrm{d}\mu$, $\beta=-\int r^0\sin u^0\cos\lambda^0\mathrm{d}\mu$, $\gamma=-\int r^0\sin u^0\sin\lambda^0\cdot\mathrm{d}\mu$. Es sind also $-\alpha,-\beta,-\gamma$ nach der in der \textit{Intensitas vis magneticae} Art. 5 festgesetzten Erklärung die Momente des Erdmagnetismus in Beziehung auf drei rechtwinklige Axen, wovon die erste die Erdaxe, die zweite und dritte die Aequatorsradien für die Länge $0$ und $90^0$ sind.

Die allgemeinen Formeln für alle Coëfficienten der Reihe für $\frac1\rho$ können wir als bekannt voraussetzen; für unsern Zweck ist aber bloss nöthig zu bemerken, dass in Beziehung auf $u$ und $\lambda$ die Coëfficienten rationale ganze Functionen von $\cos u$, $\sin u\cos\lambda$ und $\sin u\sin\lambda$ sind, und zwar $T''$ von der zweiten Ordnung, $T'''$ von der dritten u. s. w. Dasselbe gilt also auch für die Coëfficienten $P'',P'''$ u. s. w.

Die Reihen für $\frac1\rho$ und für $V$ convergiren, solange $r$ nicht kleiner als $R$ ist, oder vielmehr, nicht kleiner, als der Halbmesser einer Kugel, welche die sämmtlichen magnetischen Theile der Erde einschliesst.

\Article{18}
Die Function $V$ thut, in Folge ihrer Zusammensetzung aus $-\int\frac{\mathrm{d}\mu}{\rho}$, folgender partiellen Differentialgleichung Genüge:
\[
0=\frac{r\mathrm{d}\mathrm{d}rV}{\mathrm{d}r^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}u^2}+\operatorname{cotg}u\cdot\frac{\mathrm{d}V}{\mathrm{d}u}+\frac1{\sin u^2}\cdot\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}\lambda^2}
\]
welche nichts anderes ist, als eine Umformung der bekannten
\[
0=\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}y^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}z^2}
\]
wo $x,y,z$ die rechtwinkligen Coordinaten von $O$ bedeuten. Substituirt man in jener den Werth von $V$
\[
V=\frac{R^3P'}{rr}+\frac{R^4P''}{r^3}+\frac{R^5P'''}{r^4}+\text{u. s. w.}
\]
so erhellt, dass für die einzelnen Coëfficienten $P',P'',P'''$ u. s. w. gleichfalls\par\clearpage
\SourceLeaf{146}\GaussVTheoryEarlyFolio{142}
\noindent partielle Differentialgleichungen Statt finden, deren allgemeiner Ausdruck ist
\[
0=n(n+1)P^{\mathrm{n}}+\frac{\mathrm{d}\mathrm{d}P^{\mathrm{n}}}{\mathrm{d}u^2}+\operatorname{cotg}u\frac{\mathrm{d}P^{\mathrm{n}}}{\mathrm{d}u}+\frac1{\sin u^2}\cdot\frac{\mathrm{d}\mathrm{d}P^{\mathrm{n}}}{\mathrm{d}\lambda^2}
\]

Aus dieser Gleichung, verbunden mit der Bemerkung im vorhergehenden Artikel, ergibt sich die allgemeine Form von $P^{\mathrm{n}}$. Bezeichnet man nemlich mit $P^{\mathrm{n,m}}$ folgende Function von $u$
\[
\begin{aligned}
\{\cos u^{n-m}&-\frac{(n-m)(n-m-1)}{2(2n-1)}\cos u^{n-m-2}\\
&+\frac{(n-m)(n-m-1)(n-m-2)(n-m-3)}{2\cdot4(2n-1)(2n-3)}\cos u^{n-m-4}\\&-\text{u. s. w.}\}\sin u^m
\end{aligned}
\]
so hat $P^{\mathrm{n}}$ die Form eines Aggregats von $2n+1$ Theilen
\[
\begin{aligned}
P^{\mathrm{n}}&=g^{\mathrm{n,0}}P^{\mathrm{n,0}}+(g^{\mathrm{n,1}}\cos\lambda+h^{\mathrm{n,1}}\sin\lambda)P^{\mathrm{n,1}}\\
&\quad+(g^{\mathrm{n,2}}\cos2\lambda+h^{\mathrm{n,2}}\sin2\lambda)P^{\mathrm{n,2}}+\text{etc.}+(g^{\mathrm{n,n}}\cos n\lambda+h^{\mathrm{n,n}}\sin n\lambda)P^{\mathrm{n,n}}
\end{aligned}
\]
wo $g^{\mathrm{n,0}},g^{\mathrm{n,1}},h^{\mathrm{n,1}},g^{\mathrm{n,2}}$ u. s. w. bestimmte Zahlcoëfficienten sind.

\Article{19}
Zerlegt man die in dem Punkte $O$ Statt findende magnetische Kraft in drei auf einander senkrechte $X,Y,Z$, wovon die dritte gegen den Mittelpunkt der Erde gerichtet ist, $X$ und $Y$ also die durch $O$ gelegte mit der Erde concentrische Kugelfläche berühren, und zwar $X$ in der durch $O$ und die Erdaxe gelegten Ebene nach Norden, $Y$ parallel mit dem Erdäquator nach Westen, so wird
\[
X=-\frac{\mathrm{d}V}{r\mathrm{d}u},\quad Y=-\frac{\mathrm{d}V}{r\sin u\,\mathrm{d}\lambda},\quad Z=-\frac{\mathrm{d}V}{\mathrm{d}r}
\]
folglich
\[
\begin{aligned}
X&=-\frac{R^3}{r^3}\left(\frac{\mathrm{d}P'}{\mathrm{d}u}+\frac Rr\cdot\frac{\mathrm{d}P''}{\mathrm{d}u}+\frac{RR}{rr}\cdot\frac{\mathrm{d}P'''}{\mathrm{d}u}+\text{u. s. w.}\right)\\
Y&=-\frac{R^3}{r^3\sin u}\left(\frac{\mathrm{d}P'}{\mathrm{d}\lambda}+\frac Rr\cdot\frac{\mathrm{d}P''}{\mathrm{d}\lambda}+\frac{RR}{rr}\cdot\frac{\mathrm{d}P'''}{\mathrm{d}\lambda}+\text{u. s. w.}\right)\\
Z&=\frac{R^3}{r^3}\left(2P'+\frac{3RP''}{r}+\frac{4RRP'''}{rr}+\text{u. s. w.}\right)
\end{aligned}
\]

Auf der Oberfläche der Erde sind $X,Y$ dieselben horizontalen Componenten, welche oben mit diesen Buchstaben bezeichnet sind, und $Z$ ist die verticale, positiv, wenn nach unten gerichtet. Die Ausdrücke für diese Kräfte auf der Oberfläche der Erde sind also
%
\par\clearpage
\SourceLeaf{147}\GaussVTheoryEarlyFolio{143}
\[
\begin{aligned}
X&=-\left(\frac{\mathrm{d}P'}{\mathrm{d}u}+\frac{\mathrm{d}P''}{\mathrm{d}u}+\frac{\mathrm{d}P'''}{\mathrm{d}u}+\text{u. s. w.}\right)\\
Y&=-\frac1{\sin u}\left(\frac{\mathrm{d}P'}{\mathrm{d}\lambda}+\frac{\mathrm{d}P''}{\mathrm{d}\lambda}+\frac{\mathrm{d}P'''}{\mathrm{d}\lambda}+\text{u. s. w.}\right)\\
Z&=2P'+3P''+4P'''+\text{u. s. w.}
\end{aligned}
\]

\Article{20}
Verbinden wir nun mit diesen Sätzen das bekannte Theorem, dass jede Function von $\lambda$ und $u$, die für alle Werthe von $\lambda$ von $0$ bis $360^0$, und von $u$ von $0$ bis $180^0$ einen bestimmten endlichen Werth hat, in eine Reihe von der Gestalt
\[
P^0+P'+P''+P'''+\text{u. s. w.}
\]
entwickelt werden kann, deren allgemeines Glied $P^{\mathrm{n}}$ der obigen partiellen Differentialgleichung Genüge leistet, dass eine solche Entwicklung nur auf Eine bestimmte Art möglich ist, und dass diese Reihe immer convergirt, so erhalten wir folgende merkwürdige Sätze:

I. Die Kenntniss des Werths von $V$ in allen Punkten der Erdoberfläche reicht hin, um den allgemeinen Ausdruck von $V$ für den ganzen unendlichen Raum ausserhalb der Erdfläche daraus abzuleiten, und somit auch die Bestimmung der Kräfte $X,Y,Z$ nicht bloss auf der Erdoberfläche, sondern auch für den ganzen unendlichen Raum ausserhalb derselben. Offenbar ist dazu nur nöthig, $\frac VR$ nach dem erwähnten Theorem in eine Reihe zu entwickeln.

Es soll daher im Folgenden das Zeichen $V$ immer in der auf die Oberfläche der Erde beschränkten Bedeutung verstanden werden, wenn das Gegentheil nicht ausdrücklich gesagt ist, oder als diejenige Function von $\lambda$ und $u$, welche aus dem allgemeinen Ausdruck hervorgeht, wenn $r=R$ gesetzt wird, also
\[
V=R(P'+P''+P'''+\text{u. s. w.})
\]

II. Die Kenntniss des Werthes von $X$ in allen Punkten der Erdoberfläche reicht hin, um alles in I. angeführte zu erlangen. In der That ist nach Art. 15 das Integral $\int_0^u X\mathrm{d}u=\frac{V^0-V}{R}$, wenn $V^0$ den Werth von $V$ im Nordpole bedeutet, und die Entwicklung von $\int_0^u X\mathrm{d}u$ in eine Reihe der erwähnten Form muss nothwendig mit
\par\clearpage
\SourceLeaf{148}\GaussVTheoryEarlyFolio{144}
\[
V^0-P'-P''-P'''-\text{u. s. w.}
\]
identisch sein.

III. Auf gleiche Weise und unter Bezugnahme auf Art. 16 ist klar, dass die Kenntniss des Werthes von $Y$ auf der ganzen Erde verbunden mit der Kenntniss von $X$ in allen Punkten einer von einem Erdpole zum andern laufenden Linie zur Begründung der \textit{vollständigen} Theorie des Erdmagnetismus zureicht.

IV. Endlich ist klar, dass die vollständige Theorie auch aus der blossen Kenntniss des Werthes von $Z$ auf der ganzen Erdfläche abzuleiten ist. In der That, wenn $Z$ in eine Reihe entwickelt wird
\[
Z=Q^0+Q'+Q''+Q'''+\text{u. s. w.}
\]
so dass das allgemeine Glied der mehrerwähnten partiellen Differentialgleichung Genüge leistet, so wird nothwendig $Q^0=0$ und $P'=\frac12Q'$, $P''=\frac13Q''$, $P'''=\frac14Q'''$ u. s. w sein müssen.

\Article{21}
Wegen der einfachen Art der Abhängigkeit der einzelnen Kräfte $X,Y,Z$ von einer einzigen Function $V$, und des einfachen Zusammenhanges, in welchem jene unter sich stehen, sind dieselben weit mehr geeignet, zur Grundlage der Theorie zu dienen, als der gewöhnliche Ausdruck der magnetischen Kraft durch die drei Elemente ganze Intensität, Inclination und Declination, oder vielmehr, die letztere Art. so natürlich sie an sich scheint, wo es nur darauf ankommt die Thatsachen aufzufassen, kann unmittelbar gar nicht zur Begründung der Theorie, wenigstens nicht zur ersten Begründung, dienen, ehe sie nicht in die andere Form übersetzt ist. In dieser Beziehung wäre es daher sehr wünschenswerth, dass eine allgemeine graphische Darstellung der horizontalen Intensität veranstaltet würde, theils weil diese dem für die Theorie brauchbaren näher steht als die ganze Intensität, theils weil jene bei weitem in den meisten Fällen das ursprünglich wirklich beobachtete, die letztere hingegen nur durch Rechnung vermittelst der Inclination daraus abgeleitet ist. Die Elemente des horizontalen Magnetismus für sich rein zu erhalten, bleibt um so mehr zu empfehlen, da sie durch die gegenwärtigen Hülfsmittel sich mit überwiegender Schärfe bestimmen lassen, und man sollte wenigstens niemals mit Unterdrückung der beobachteten horizontalen
\par\clearpage
\SourceLeaf{149}\GaussVTheoryEarlyFolio{145}
\noindent Intensität die durch Rechnung daraus abgeleitete ganze Intensität bekannt machen, ohne die bei der Rechnung angewandte Inclination mit anzugeben, damit derjenige, welcher sie für die Theorie benutzen will, im Stande sei, die ursprünglichen Zahlen unverfälscht wieder herzustellen.

So interessant es übrigens auch sein würde, die ganze Theorie des Erdmagnetismus allein auf Beobachtungen der horizontalen Nadel zu gründen, und damit den verticalen Theil oder die Inclination zu anticipiren, so ist es doch dazu gegenwärtig noch viel zu früh: die Mangelhaftigkeit der jetzt zu Gebote stehenden Data verstattet nicht, auf den Mitgebrauch des verticalen Theils zu verzichten. Im Grunde empfängt auch die Theorie schon dadurch ihre Bestätigung, wenn die Vereinbarkeit sämmtlicher Elemente unter Ein Princip nachgewiesen werden kann.

\Article{22}
Wenn wir gleich \textit{a priori} gewiss sind, dass die Reihen für $V,X,Y,Z$ convergiren, so lässt sich doch im voraus nichts über den Grad der Convergenz bestimmen. Wären entweder die Sitze der magnetischen Kräfte auf einen mässigen Raum um den Mittelpunkt der Erde her beschränkt, oder fände eine solche Vertheilung der magnetischen Flüssigkeiten in der Erde Statt, die jenem Falle äquivalirte, so würden die Reihen sehr schnell convergiren müssen; je weiter hingegen jene Sitze bis gegen die Oberfläche hin sich erstrecken, und je unregelmässiger die Vertheilung ist, desto mehr wird man auf eine langsame Convergenz sich gefasst halten müssen.

Bei der praktischen Anwendung ist absolute Genauigkeit unerreichbar: man verlangt nur einen den Umständen angemessenen Grad von Annäherung. Je langsamer nun die Convergenz ist, eine desto grössere Anzahl von Gliedern wird berücksichtigt werden müssen, um einen bestimmten Grad von Genauigkeit zu erreichen.

Nun enthält $P'$ drei Glieder, und erfordert also die Kenntniss von drei Coëfficienten $g^{1,0},g^{1,1},h^{1,1}$; $P''$ erfordert fünf Coëfficienten, $P'''$ sieben, $P''''$ neun u. s. w. Indem wir also $P',P'',P'''$ u. s. w. als Grössen erster, zweiter, dritter Ordnung u. s. w. betrachten, erhellt, dass wenn die Rechnung bis zu den Grössen der Ordnung $n$ einschliesslich getrieben werden soll, die Werthe von $nn+2n$
\par\GaussVTheoryGathering{19}
\par\clearpage
\SourceLeaf{150}\GaussVTheoryEarlyFolio{146}
\noindent Coëfficienten ausgemittelt werden müssen, also z. B. 24, wenn man bis zur vierten Ordnung gehen will.

\expandafter\def\csname HistoricalNoteText18\endcsname{Am wenigsten nachtheilig würden bei einer solchen Bestimmungsweise diese Umstände einwirken, wenn die acht Punkte ganz symmetrisch auf der Erdoberfläche vertheilt waren, d. i. wenn sie mit den Ecken eines in der Erdkugel eingeschriebenen Würfels zusammenfielen, oder doch einer solchen Lage sehr nahe kämen.}
Jeder gegebene Werth von $X,Y$ oder $Z$, für gegebene Werthe von $u$ und $\lambda$ verschafft uns eine Gleichung zwischen den Coëfficienten, mithin geben die vollständig bekannten Elemente des Erdmagnetismus von jedem Orte drei Gleichungen. Dürfte man also annehmen, dass nur die Glieder bis zur vierten Ordnung merklich bleiben, so würden zur Bestimmung aller nöthigen Coëfficienten die vollständigen Beobachtungen von acht verschiedenen Punkten, theoretisch betrachtet, zureichen: allein jene Voraussetzung ist schwerlich zulässig, und so würden die allen Beobachtungen anhängenden zufälligen Fehler verbunden mit der Vernachlässigung der Glieder der höhern Ordnung die Eliminationsresultate sehr entstellen können\HistoricalNote{18}. Den schädlichen Einfluss dieser Umstände zu vermindern, müsste man eine viel grössere Anzahl von Beobachtungsstücken, als unbekannte Grössen sind, von weit auseinander liegenden Punkten aus allen Theilen der Erde, zum Grunde legen, und die unbekannten Grössen nach der Methode der kleinsten Quadrate daraus ableiten. So einförmig indessen, da alle Gleichungen nur linearisch sind, die Ausführung eines solchen Geschäfts auch sein würde, so möchte doch die ausserordentliche aus der grossen Menge der unbekannten Grössen und Gleichungen entspringende Weitläuftigkeit auch den muthigsten Rechner abschrecken, die Arbeit in dieser Form jetzt schon zu unternehmen, zumal da das Einschleichen von unzuverlässigen Beobachtungsstücken oder von Rechnungsfehlern den Erfolg ganz verderben könnte.

{\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{orig-erdmagnetismus-art-#1}\centerline{\textbf{#1}}\nobreak\smallskip}\Article{23}}
Es gibt aber ein anderes Verfahren, welches, von einem Theile dieser Schwierigkeiten frei, sich vorzugsweise für den ersten anzustellenden Versuch zu eignen scheint, und welches wir hier entwickeln wollen, ohne die Bedenklichkeiten zu verschweigen, denen die Anwendung desselben bei jetziger Lage der Sachen noch unterliegt. Dies Verfahren setzt die Kenntniss aller drei Elemente in Punkten voraus, die auf einer hinlänglichen Anzahl von Parallelkreisen so gruppirt sind,
\par\clearpage
\SourceLeaf{151}\GaussVTheoryEarlyFolio{147}
\noindent dass jeder Parallelkreis dadurch in eine hinlängliche Anzahl gleicher Stücke getheilt wird.

Aus den in gewöhnlicher Form gegebenen Elementen hat man zuvörderst die numerischen Werthe von $X,Y$ und $Z$ abzuleiten.

Man bringt sodann, nach bekannter Methode, die Werthe von $X,Y$ und $Z$ auf jedem Parallelkreise in die Form
\[
\begin{aligned}
X&=k+k'\cos\lambda+K'\sin\lambda+k''\cos2\lambda+K''\sin2\lambda\\&\quad+k'''\cos3\lambda+K'''\sin3\lambda+\text{u. s. w.}\\
Y&=l+l'\cos\lambda+L'\sin\lambda+l''\cos2\lambda+L''\sin2\lambda\\&\quad+l'''\cos3\lambda+L'''\sin3\lambda+\text{u. s. w.}\\
Z&=m+m'\cos\lambda+M'\sin\lambda+m''\cos2\lambda+M''\sin2\lambda\\&\quad+m'''\cos3\lambda+M'''\sin3\lambda+\text{u. s. w.}
\end{aligned}
\]
Man erhält also für jeden der Coëfficienten $k,l,m,k'$ u. s. w. so viele Werthe, als Parallelkreise behandelt sind.

Der Theorie zufolge sollte auf jedem Parallelkreise $l=0$ werden; die aus der Rechnung hervorgehenden Werthe von $l$ geben also schon eine Art von Maassstab für den Grad von Unzuverlässigkeit, welcher die zum Grunde gelegten Zahlen noch unterliegen.

Aus den Gleichungen
\[
\begin{aligned}
k&=-g^{1,0}\frac{\mathrm{d}P^{1,0}}{\mathrm{d}u}-g^{2,0}\frac{\mathrm{d}P^{2,0}}{\mathrm{d}u}-g^{3,0}\frac{\mathrm{d}P^{3,0}}{\mathrm{d}u}-\text{u. s. w.}\\
m&=2g^{1,0}P^{1,0}+3g^{2,0}P^{2,0}+4g^{3,0}P^{3,0}+\text{u. s. w.}
\end{aligned}
\]
deren Gesammtanzahl doppelt so gross ist, als die Anzahl der Parallelkreise, wird man, nachdem in $\frac{\mathrm{d}P^{1,0}}{\mathrm{d}u}$ u. s. w. und in $P^{1,0}$ u. s. w. die entsprechenden Zahlwerthe von $u$ substituirt sind, von den Coëfficienten $g^{1,0},g^{2,0},g^{3,0}$ u. s. w. so viele, als berücksichtigt werden sollen, nach der Methode der kleinsten Quadrate bestimmen.

Eben so dienen die Gleichungen
\[
\begin{aligned}
-k'&=g^{1,1}\frac{\mathrm{d}P^{1,1}}{\mathrm{d}u}+g^{2,1}\frac{\mathrm{d}P^{2,1}}{\mathrm{d}u}+g^{3,1}\frac{\mathrm{d}P^{3,1}}{\mathrm{d}u}+\text{u. s. w.}\\
L'&=g^{1,1}\frac{P^{1,1}}{\sin u}+g^{2,1}\frac{P^{2,1}}{\sin u}+g^{3,1}\frac{P^{3,1}}{\sin u}+\text{u. s. w.}\\
m'&=2g^{1,1}P^{1,1}+3g^{2,1}P^{2,1}+4g^{3,1}P^{3,1}+\text{u. s. w.}
\end{aligned}
\]
deren Anzahl zusammen dreimal so gross ist, als die Anzahl der Parallelkreise, zur Bestimmung der Coëfficienten $g^{1,1},g^{2,1},g^{3,1}$ u. s. w.; so wie folgende
\par\GaussVTheoryGathering{19\textsuperscript{*}}
%
\par\clearpage
\SourceLeaf{152}\GaussVTheoryEarlyFolio{148}
\[
\begin{aligned}
-K'&=h^{1,1}\frac{\mathrm{d}P^{1,1}}{\mathrm{d}u}+h^{2,1}\frac{\mathrm{d}P^{2,1}}{\mathrm{d}u}+h^{3,1}\frac{\mathrm{d}P^{3,1}}{\mathrm{d}u}+\text{u. s. w.}\\
-l'&=h^{1,1}\frac{P^{1,1}}{\sin u}+h^{2,1}\frac{P^{2,1}}{\sin u}+h^{3,1}\frac{P^{3,1}}{\sin u}+\text{u. s. w.}\\
M'&=2h^{1,1}P^{1,1}+3h^{2,1}P^{2,1}+4h^{3,1}P^{3,1}+\text{u. s. w.}
\end{aligned}
\]
zur Bestimmung der Coëfficienten $h^{1,1}$, $h^{2,1}$, $h^{3,1}$ u. s. w.

Ferner dienen zur Bestimmung der Coëfficienten $g^{2,2}$, $g^{3,2}$, $g^{4,2}$ u. s. w. die Gleichungen
\[
\begin{aligned}
-k''&=g^{2,2}\frac{\mathrm{d}P^{2,2}}{\mathrm{d}u}+g^{3,2}\frac{\mathrm{d}P^{3,2}}{\mathrm{d}u}+g^{4,2}\frac{\mathrm{d}P^{4,2}}{\mathrm{d}u}+\text{u. s. w.}\\
L''&=2g^{2,2}\frac{P^{2,2}}{\sin u}+2g^{3,2}\frac{P^{3,2}}{\sin u}+2g^{4,2}\frac{P^{4,2}}{\sin u}+\text{u. s. w.}\\
m''&=3g^{2,2}P^{2,2}+4g^{3,2}P^{3,2}+5g^{4,2}P^{4,2}+\text{u. s. w.}
\end{aligned}
\]
und auf ähnliche Weise ergeben sich die Coëfficienten der folgenden höhern Ordnungen.

\Article{24}
Der Vorzug dieses Verfahrens vor dem im 22. Art. angegebenen besteht hauptsächlich darin, dass die unbekannten Grössen in Gruppen zerfallen, die jede für sich bestimmt werden, wodurch die Rechnung eine ausserordentliche Erleichterung erhält, während bei dem andern Verfahren die Vermengung sämmtlicher Unbekannten unter einander die Scheidung überaus beschwerlich macht. Dagegen hat jenes Verfahren den Nachtheil, dass es seine Grundlagen gar nicht in unmittelbaren Beobachtungen findet, sondern sie aus graphischen Darstellungen entlehnen muss, welche in den Gegenden, wo Beobachtungen vorhanden sind, diese doch nur roh darstellen können, in solchen Gegenden aber, wo es weit und breit ganz an Beobachtungen fehlt, nur vermuthungsweise, gewissermaassen willkürlich ergänzt sind, und sich daher sehr weit von der Wahrheit entfernen können. Indessen bleibt keine Wahl, als entweder alle Versuche so lange auszusetzen, bis viel vollständigere und zuverlässigere Data bereit sein werden, oder mit den jetzt noch so höchst precären Mitteln einen ersten Versuch zu wagen, von dem man wenig mehr als eine rohe Annäherung erwarten darf. Einen sichern Maassstab für den Werth des Erfolges gibt jedenfalls hinterdrein die scharfe Vergleichung der Resultate mit wirklichen Beobachtungen aus allen Thei-
\par\clearpage
\SourceLeaf{153}\GaussVTheoryEarlyFolio{149}
\noindent len der Erde; und wenn solche Prüfung dahin ausfällt, dass der erste Versuch nicht ganz misslungen ist, so wird dieser eine kräftige Hülfe darbieten, um künftige neue Versuche, auf dem einen oder auf dem andern Wege, zweckmässig vorzubereiten.

\Article{25}
Schon vor vielen Jahren hatte ich zu wiederholten malen angefangen, mich solchen Versuchen zu unterziehen, von denen ich aber immer wieder abzustehen genöthigt war, weil die zu Gebote stehenden Data sich als gar zu dürftig auswiesen. Gleichwohl würde ich schon früher einen Versuch zu Ende zu führen geneigt gewesen sein, wenn der mehrmals von mir ausgesprochene Wunsch in Erfüllung gegangen wäre. dass die reinen horizontalen Intensitäten in einer allgemeinen Karte dargestellt werden möchten, für deren Mangel die Verbindung der vorhandenen unvollkommenen Generalkarten für die Inclination und ganze Intensität keinen Ersatz geben konnte.

Die Erscheinung der \textsc{Sabine}schen Karte für die ganze Intensität (im siebenten \textit{Report of the British association for the advancement of science}) hat mich jetzt zur Unternehmung und Vollendung eines neuen Versuchs angeregt, der übrigens nur aus dem im vorhergehenden Artikel angegebenen Gesichtspunkte angesehen werden soll.

Die der Rechnung unterzulegenden Data wurden aus der erwähnten Karte für die Intensität, der \textsc{Barlow}schen für die Declination (\textit{Philosophical Transactions} 1833), und der von \textsc{Horner} entworfenen für die Inclination (Physikalisches Wörterbuch Band 6.) entnommen, und zwar für je zwölf Punkte auf sieben Parallelkreisen. Die Lücken, welche jene Karten in weiten Strecken übrig lassen, konnten meistens nur auf höchst precäre Art ergänzt werden.

Im Laufe der Rechnung ergab sich bald, dass dieselbe wenigstens bis zu den Grössen der vierten Ordnung ausgedehnt werden müsse, wonach die Anzahl der zu bestimmenden Coëfficienten auf 24 steigt. Aller Wahrscheinlichkeit nach werden auch die Glieder der fünften Ordnung noch ansehnlich genug sein; allein bei einem ersten Versuche bleiben die Werthe von $k$, $m$, $k'$ u. s. w. noch viel zu sehr mit dem Einfluss der vielen unzuverlässigen Daten behaftet, die jener seiner Natur nach einschliessen muss, als dass es verstattet sein könnte, in das Eliminationsgeschäft eine noch grössere Anzahl von unbekannten Grössen aufzunehmen.

\par\clearpage
\SourceLeaf{154}\GaussVTheoryEarlyFolio{150}
Es muss noch bemerkt werden, dass die Intensitäten in \textsc{Sabine}'s Karte dieselbe willkürliche Einheit haben, in welcher sie gewöhnlich bisher ange\-geben zu werden pflegen, und wonach in London die ganze Intensität $=1{,}372$ gesetzt wird. Diese Einheit ist hier bei der Berechnung der Coëfficienten, eben so wie bei der weiter unten zu erklärenden Hülfstafel, dahin abgeändert, dass alle Zahlen tausendmal grösser werden, wobei also die Intensität für London $=1372$ zum Grunde liegt. Übrigens kann offenbar für die Intensität eine jede beliebige Einheit gebraucht werden, insofern man auch die Einheit für $\mu$ als willkürlich betrachten, und diese immer jener gemäss annehmen kann. Will man weitere Folgerungen daran knüpfen, für welche $\mu$ auf ein absolutes Maass gebracht sein muss, so brauchen nur sämmtliche Coëfficienten mit demselben Factor multiplicirt zu werden, welcher zur Reduction der nach jener Einheit ausgedrückten Intensitätszahlen auf absolutes Maass erforderlich ist.

\Article{26}
Die aus der ersten Rechnung, wobei die Längen $\lambda$ von Greenwich östlich gezählt sind, erhaltenen Zahlwerthe der 24 Coëfficienten sind folgende:
\[
\begin{array}{r|r}
g^{1,0}=+925{,}782&g^{2,2}=+0{,}493\\
g^{2,0}=-22{,}059&g^{3,2}=-73{,}193\\
g^{3,0}=-18{,}868&g^{4,2}=-45{,}791\\
g^{4,0}=-108{,}855&h^{2,2}=-39{,}010\\
g^{1,1}=+89{,}024&h^{3,2}=-22{,}766\\
g^{2,1}=-144{,}913&h^{4,2}=+42{,}573\\
g^{3,1}=+122{,}936&g^{3,3}=+1{,}396\\
g^{4,1}=-152{,}589&g^{4,3}=+19{,}774\\
h^{1,1}=-178{,}744&h^{3,3}=-18{,}750\\
h^{2,1}=-6{,}030&h^{4,3}=-0{,}178\\
h^{3,1}=+47{,}794&g^{4,4}=+4{,}127\\
h^{4,1}=+64{,}112&h^{4,4}=+3{,}175
\end{array}
\]
Diese Zahlen, welche man als die \textit{Elemente der Theorie des Erdmagnetismus} betrachten kann, sind hier genau so angesetzt, und als Grundlage der nachher zu beschreibenden Hülfstafel angewandt, wie die Rechnung sie gegeben hat, ohne die Decimalbrüche wegzulassen. Für jeden Rechnungskundigen ist die Be-
\par\clearpage
\SourceLeaf{155}\GaussVTheoryEarlyFolio{151}
\noindent merkung überflüssig, dass diese Bruchtheile an sich keinen Werth haben, da wir noch weit davon entfernt sind, nur die ganzen Einer mit Zuverlässigkeit ausmitteln zu können: allein es ist von Wichtigkeit, dass die Beobachtungen mit einem und demselben bestimmten System von Elementen scharf verglichen werden, und da war kein Grund vorhanden, an dem, was die Rechnung ergeben hatte, etwas zu verändern, weil durch Weglassung der Decimalbrüche für die Bequemlichkeit der Vergleichungsrechnungen gar nichts gewonnen worden sein würde.

\Article{27}
Der entwickelte Ausdruck für $V$ nach obigen Zahlen ist folgender, wobei der Abkürzung wegen $e$ für $\cos u$ und $f$ für $\sin u$ geschrieben ist.
\[
\begin{aligned}
\frac VR={}&-1{,}977+937{,}103e+71{,}245ee-18{,}868e^3-108{,}855e^4\\
&+(64{,}437-79{,}518e+122{,}936ee+152{,}589e^3)f\cos\lambda\\
&+(-188{,}303-33{,}507e+47{,}794ee+64{,}112e^3)f\sin\lambda\\
&+(7{,}035-73{,}193e-45{,}791ee)ff\cos2\lambda\\
&+(-45{,}092-22{,}766e-42{,}573ee)ff\sin2\lambda\\
&+(1{,}396+19{,}774e)f^3\cos3\lambda\\
&+(-18{,}750-0{,}178e)f^3\sin3\lambda\\
&+4{,}127f^4\cos4\lambda\\
&+3{,}175f^4\sin4\lambda
\end{aligned}
\]

Es mögen ferner die vollständig entwickelten Ausdrücke für die drei Componenten der magnetischen Kraft hier Platz finden.
\[
\begin{aligned}
X={}&(937{,}103+142{,}490e-56{,}603ee-435{,}420e^3)f\\
&+(-79{,}518+181{,}435e-298{,}732ee\\
&\qquad-368{,}808e^3+610{,}357e^4)\cos\lambda\\
&+(-33{,}507+283{,}892e+259{,}349ee\\
&\qquad-143{,}383e^3-256{,}448e^4)\sin\lambda\\
&+(-73{,}193-105{,}652e+219{,}579ee+183{,}164e^3)f\cos2\lambda\\
&+(-22{,}766+175{,}330e+68{,}098ee-170{,}292e^3)f\sin2\lambda\\
&+(19{,}774-4{,}188e-79{,}096ee)ff\cos3\lambda\\
&+(-0{,}178+56{,}250e+0{,}716ee)ff\sin3\lambda\\
&-16{,}508ef^3\cos4\lambda\\
&-12{,}701ef^3\sin4\lambda
\end{aligned}
\]
\par\clearpage
\SourceLeaf{156}\GaussVTheoryEarlyFolio{152}
\[
\begin{aligned}
Y={}&(188{,}303+33{,}507e-47{,}794ee-64{,}112e^3)\cos\lambda\\
&+(64{,}437-79{,}518e+122{,}936ee-152{,}589e^3)\sin\lambda\\
&+(90{,}184+45{,}532e-85{,}146ee)f\cos2\lambda\\
&+(14{,}070-146{,}386e-91{,}582ee)f\sin2\lambda\\
&+(56{,}250+0{,}534e)ff\cos3\lambda\\
&+(4{,}188+59{,}322e)ff\sin3\lambda\\
&-12{,}701f^3\cos4\lambda\\
&+16{,}508f^3\sin4\lambda
\end{aligned}
\]
\[
\begin{aligned}
Z={}&-24{,}593+1896{,}847e+400{,}343ee-75{,}471e^3-544{,}275e^4\\
&+(79{,}700-107{,}763e+491{,}744ee-762{,}946e^3)f\cos\lambda\\
&+(-395{,}724-155{,}473e+191{,}176ee+320{,}560e^3)f\sin\lambda\\
&+(34{,}187-292{,}772e-228{,}955ee)ff\cos2\lambda\\
&+(-147{,}439-91{,}064e+212{,}865ee)ff\sin2\lambda\\
&+(5{,}584+98{,}870e)f^3\cos3\lambda\\
&+(-75{,}000-0{,}890e)f^3\sin3\lambda\\
&+20{,}635f^4\cos4\lambda\\
&+15{,}876f^4\sin4\lambda
\end{aligned}
\]

Nachdem diese Componenten für einen gegebenen Ort berechnet sind, erhält man die Bestimmungsstücke der magnetischen Kraft in der gewöhnlichen Form auf folgende Art. Es sei $\delta$ die Declination, $i$ die Inclination, $\psi$ die ganze, $\omega$ die horizontale Intensität. Man bestimmt zuerst $\delta$ und $\omega$ vermittelst der Formeln
\[
X=\omega\cos\delta,\qquad Y=\omega\sin\delta
\]
und sodann $i$ und $\psi$ vermittelst der folgenden
\[
\omega=\psi\cos i,\qquad Z=\psi\sin i
\]

\Article{28}
Da die Formeln für $X$, $Y$, $Z$ zusammen 71 Glieder enthalten, so ist die unmittelbare Rechnung nach denselben eine ziemlich beschwerliche Arbeit, und die Wiederholung derselben für eine grosse Anzahl von Örtern würde allerdings desto mehr abschreckendes haben, da man ohne dieselbe Rechnung zweimal zu machen nicht wohl hoffen dürfte, gegen mögliche Rechnungsfehler geschützt zu
%
\expandafter\def\csname HistoricalNoteText19\endcsname{Die Berechnung eines Theils dieser Hülfstafel hat Hr. Doctor \textsc{Goldschmidt} ausgeführt.}
\par\clearpage
\SourceLeaf{157}\GaussVTheoryEarlyFolio{153}
\noindent sein. Auch würde man wenig gewinnen, wenn man sämmtliche Glieder, deren Coëfficienten weniger als eine Einheit, oder selbst weniger als 10 Einheiten betragen, unterdrücken wollte, da die Anzahl der übrigen sich doch noch auf 65 belaufen würde. Da nun aber der ganze Werth der Arbeit ungewiss bleiben würde, wenn man sie nicht an einer beträchtlichen Anzahl wirklicher Beobachtungen prüfte, so habe ich die Mühe nicht gescheut, eine Hülfstafel zu berechnen\HistoricalNote{19}, bei deren Gebrauch die Arbeit in hohem Grade abgekürzt und erleichtert, und eben dadurch die Sicherstellung gegen Rechnungsfehler wesentlich befördert wird. Ihre Einrichtung beruhet darauf, dass die Werthe der Componenten in folgende Form gebracht sind
\[
\begin{aligned}
X={}&a^0+a'\cos(\lambda+A')+a''\cos(2\lambda+A'')\\
&+a'''\cos(3\lambda+A''')+a''''\cos(4\lambda+A'''')\\
Y={}&b'\cos(\lambda+B')+b''\cos(2\lambda+B'')\\
&+b'''\cos(3\lambda+B''')+b''''\cos(4\lambda+B'''')\\
Z={}&c^0+c'\cos(\lambda+C')+c''\cos(2\lambda+C'')\\
&+c'''\cos(3\lambda+C''')+c''''\cos(4\lambda+C'''')
\end{aligned}
\]
Die erste Tafel enthält die von $\lambda$ unabhängigen Theile von $X$ und $Z$: in den vier folgenden findet man die Werthe der Hülfswinkel $A'$, $A''$ u. s. w., und der Logarithmen von $a'$, $a''$ u. s. w., alles für die einzelnen Grade der Breite $\varphi=90^0-u$. [Die Tafel ist bei dem vorliegenden Abdruck in einer wegen der Verschiedenheit des Formats etwas abgeänderten Anordnung dem Ende dieser Abhandlung angeschlossen.]

Als Beispiel mag die Rechnung für Göttingen hier Platz finden.

Mit der Breite $+51^0\,32'$ findet man aus den Tafeln
\[
\begin{array}{r|r|r}
a^0=+500{,}8&&c^0=+1465{,}2\\
\log a'=2{,}28980&\log b'=2{,}18900&\log c'=2{,}20204\\
\log a''=1{,}79403&\log b''=2{,}03220&\log c''=2{,}12777\\
\log a'''=1{,}32522&\log b'''=1{,}46845&\log c'''=1{,}43199\\
\log a''''=0{,}59391&\log b''''=0{,}70016&\log c''''=0{,}59091\\
A'=249^0\,30'&B'=358^0\,24'&C'=105^0\,44'\\
A''=311\quad45&B''=64\quad50&C''=165\quad15\\
A'''=234\quad10&B'''=318\quad13&C'''=42\quad22\\
A''''=142\quad26&B''''=232\quad26&C''''=322\quad26
\end{array}
\]
\GaussVTheoryGathering{20}
\par\clearpage
\SourceLeaf{158}\GaussVTheoryEarlyFolio{154}
\noindent und hienach mit der Länge $\lambda=9^0\,56\frac12'$ die Theile von
\[
\begin{array}{r|r|r}
X&Y&Z\\\hline
+500{,}8&&+1465{,}2\\
-35{,}71&+152{,}89&-68{,}99\\
+54{,}76&+9{,}92&-133{,}67\\
-2{,}21&+28{,}77&+8{,}27\\
-3{,}92&+0{,}19&+3{,}90\\\hline
X=+513{,}72&Y=+191{,}77&Z=+1274{,}71
\end{array}
\]
Die weitere Rechnung ergibt dann
\[
\begin{aligned}
\delta&=+20^0\,28'\quad\log\omega=2{,}73907\\
i&=+66\quad43\\
\psi&=1387{,}6\quad\text{oder in der gewöhnlichen Einheit}\\
\psi&=1{,}3876
\end{aligned}
\]

\Article{29}
Die folgende Tafel enthält nun die Vergleichung unsrer Formeln mit den Beobachtungen von 91 Punkten aus allen Theilen der Erde. Da die drei Karten, aus welchen die Data für unsre Rechnung entnommen waren, den Zustand für die neueste Zeit darzustellen bestimmt sind, so wurden auch nur Beobachtungen aus dieser in die Vergleichung aufgenommen, und vorzugsweise von solchen Orten, wo alle drei Elemente des Magnetismus beobachtet sind. Die Forderung einer genauen Gleichzeitigkeit kann jetzt noch nicht gemacht werden, ohne unsern Besitz auf eine äusserst kleine Anzahl herabzusetzen.

Über die hier [am Ende dieses Artikels] zur Vergleichung gebrachten Beobachtungen gebe ich noch folgende Nachweisungen:

Die Intensitätsbestimmungen sind grösstentheils entlehnt aus \textsc{Sabine}'s \textit{Report on the variation of magnetic intensity} (in dem schon oben erwähnten \textit{Seventh Report of the British Association for the advancement of Science}).

Die grosse Anzahl magnetischer Beobachtungen aus dem Russischen Reiche und dem angrenzenden Theile von China verdanken wir

\noindent\hspace*{1em}\textsc{Hansteen} (Poggendorffs Annalen).\par
\noindent\hspace*{1em}\textsc{Erman} (\textit{Reise um die Erde}, und handschriftliche Mittheilungen).\par
\noindent\hspace*{1em}von \textsc{Humboldt} (\textit{Voyage aux regions équinoxiales} T. 13).\par
\par\clearpage
\SourceLeaf{159}\GaussVTheoryEarlyFolio{155}
\noindent\hspace*{1em}\textsc{Fuss} (\textit{Mémoires de l'Académie des Sciences de St. Pétersbourg, Sixième série}).\par
\noindent\hspace*{1em}\textsc{Fedor} (Handschriftlich mitgetheilt durch v. \textsc{Struve}).\par
\noindent\hspace*{1em}\textsc{Reinke} (\textit{Observations météorologiques et magnétiques faites dans l'étendue de l'empire de Russie, rédigées par} A. T. \textsc{Kupffer}, Nr. II).\par
Bei folgenden Örtern wurde das Mittel aus den Bestimmungen mehrerer Beobachter genommen, die zum Theil unter einander grössere Verschiedenheit darbieten. als auf Rechnung der jährlichen Änderungen gesetzt werden kann:

\begin{center}
\begin{minipage}[t]{\linewidth}\centering
(12)\quad\textit{Tobolsk}\par\smallskip
\begin{tabular}{llrr}
Declination.&Hansteen 1828&.\quad.\quad.&$-9^0\,58'$\\
&Erman 1828&.\quad.\quad.\quad.&$-9\quad47$\\
&Fuss 1830&.\quad.\quad.\quad.\quad.&$-11\quad52$\\
&Fedor 1833&.\quad.\quad.\quad.&$-10\quad20$\\
Inclination.&Erman 1828&.\quad.\quad.\quad.\quad.&$71\quad7$\\
&Von Humboldt 1829&.\quad.&$70\quad56$\\
&Fuss 1830&.\quad.\quad.\quad.\quad.\quad.&$71\quad1$\\
&Fedor 1833&.\quad.\quad.\quad.\quad.&$71\quad2$
\end{tabular}
\end{minipage}\par\medskip
\begin{minipage}[t]{\linewidth}\centering
(16)\quad\textit{Catharinenburg}\par\smallskip
\begin{tabular}{llrr}
Declination.&Hansteen 1828&.\quad.\quad.&$-6^0\,27'$\\
&Erman 1828&.\quad.\quad.\quad.&$-7\quad23$\\
&Reinke 1836&.\quad.\quad.\quad.&$-5\quad5$\\
Inclination.&Erman 1828&.\quad.\quad.\quad.\quad.&$69\quad24$\\
&Von Humboldt 1829&.\quad.&$69\quad6$\\
&Fuss 1830&.\quad.\quad.\quad.\quad.&$69\quad19$\\
&Fedor 1832&.\quad.\quad.\quad.\quad.&$69\quad15$
\end{tabular}
\end{minipage}\par\medskip
\begin{minipage}[t]{\linewidth}\centering
(17)\quad\textit{Tomsk}\par\smallskip
\begin{tabular}{llrr}
Declination.&Hansteen 1828&.\quad.\quad.&$-8^0\,32'$\\
&Erman 1829&.\quad.\quad.\quad.&$-8\quad36$\\
Inclination.&Erman 1829&.\quad.\quad.\quad.\quad.&$70\quad59$\\
&Fuss 1830&.\quad.\quad.\quad.\quad.&$70\quad51$
\end{tabular}
\end{minipage}\par\medskip
\begin{minipage}[t]{\linewidth}\centering
(18)\quad\textit{Nishny Nowgorod}\par\smallskip
\begin{tabular}{llrr}
Declination.&Erman 1828&.\quad.\quad.\quad.&$-0^0\,46'$\\
&Fuss 1830&.\quad.\quad.\quad.\quad.&$-0\quad8$
\end{tabular}
\end{minipage}
\end{center}
\GaussVTheoryGathering{20\textsuperscript{*}}
\par\clearpage
\SourceLeaf{160}\GaussVTheoryEarlyFolio{156}
\begin{center}
\begin{minipage}[t]{\linewidth}\centering
(19)\quad\textit{Krasnojarsk}\par\smallskip
\begin{tabular}{llrr}
Declination.&Hansteen 1829&.\quad.\quad.&$-6^0\,43'$\\
&Erman 1829&.\quad.\quad.\quad.&$-6\quad37$\\
&Fedor 1835&.\quad.\quad.\quad.&$-7\quad26$\\
Inclination.&Erman 1829&.\quad.\quad.\quad.\quad.&$70\quad53$\\
&Fedor 1835&.\quad.\quad.\quad.\quad.&$71\quad8$
\end{tabular}
\end{minipage}\par\medskip
\begin{minipage}[t]{\linewidth}\centering
(20)\quad\textit{Kasan}\par\smallskip
\begin{tabular}{llrr}
Inclination.&Erman 1828&.\quad.\quad.\quad.\quad.&$68^0\,21'$\\
&Von Humboldt 1829&.\quad.&$68\quad27$\\
&Fuss 1830&.\quad.\quad.\quad.\quad.&$68\quad26$
\end{tabular}
\end{minipage}\par\medskip
\begin{minipage}[t]{\linewidth}\centering
(21)\quad\textit{Moskwa}\par\smallskip
\begin{tabular}{llrr}
Declination.&Hansteen 1828&.\quad.\quad.&$+3^0\,3'$\\
&Erman 1828&.\quad.\quad.\quad.&$+3\quad1$\\
Inclination.&Erman 1828&.\quad.\quad.\quad.\quad.&$68\quad58$\\
&Von Humboldt 1829&.\quad.&$68\quad57$
\end{tabular}
\end{minipage}\par\medskip
\begin{minipage}[t]{\linewidth}\centering
(30)\quad\textit{Irkuzk}\par\smallskip
\begin{tabular}{llrr}
Declination.&Hansteen 1829&.\quad.\quad.&$-1^0\,37'$\\
&Erman 1829&.\quad.\quad.\quad.&$-1\quad52$\\
&Fuss 1830&.\quad.\quad.\quad.&$-1\quad25$\\
Inclination.&Erman 1829&.\quad.\quad.\quad.\quad.&$68\quad7$\\
&Fuss 1830&.\quad.\quad.\quad.\quad.&$68\quad15$\\
&Fuss 1832&.\quad.\quad.\quad.\quad.&$68\quad20$
\end{tabular}
\end{minipage}\par\medskip
\begin{minipage}[t]{\linewidth}\centering
(36)\quad\textit{Orenburg}\par\smallskip
\begin{tabular}{llrr}
Inclination.&Von Humboldt 1829&.\quad.&$64^0\,41'$\\
&Fedor 1832&.\quad.\quad.\quad.\quad.&$64\quad47$
\end{tabular}
\end{minipage}\par\medskip
\begin{minipage}[t]{\linewidth}\centering
(44)\quad\textit{Troizkosawsk}\par\smallskip
\begin{tabular}{llrr}
Declination.&Hansteen 1829&.\quad.\quad.&$+0^0\,5'$\\
&Erman 1829&.\quad.\quad.&$+0\quad33$\\
&Fuss 1830&.\quad.\quad.\quad.&$-0\quad1$\\
Inclination.&Erman 1829&.\quad.\quad.\quad.\quad.&$66\quad14$\\
&Fuss 1830&.\quad.\quad.\quad.\quad.&$66\quad24$
\end{tabular}
\end{minipage}
\end{center}

\par\clearpage
\SourceLeaf{161}\GaussVTheoryEarlyFolio{157}
Die meisten Bestimmungen in der südlichen Hemisphäre rühren von den Capitaines \textsc{King} und \textsc{Fitz Roy} her, und sind aus einer kleinen Schrift von \textsc{Sabine} (\textit{Magnetic Observations made during the voyages of the ships Adventure and Beagle} 1826—1836) entlehnt.

Die Bestimmungen für die übrigen einzelnen Punkte sind zum Theil auch aus den angeführten Quellen entlehnt; von den andern erwähne ich noch folgende:

(1) Spitzbergen. Beobachter \textsc{Sabine} 1823 (Aus dessen \textit{Account of experiments to determine the figure of the earth}).

(2) Hammerfest. Declination und Inclination im Mittel nach den Bestimmungen von \textsc{Sabine} 1823 (aus angeführtem Werke) und von \textsc{Parry} 1827 (aus dessen \textit{Narrative of an attempt to reach the North Pole}).

(3) Magnetischer Pol, nach \textsc{Ross} 1831 (\textit{Philosophical Transactions} 1834).

(4) Reikiavik nach Beobachtungen von \textsc{Lottin} 1836 (\textit{Voyage en Islande}).

(28) Berlin nach \textsc{Encke} 1836 (\textit{Astronomisches Jahrbuch} 1839).

(38) Göttingen. Die Declination gilt für 1835 Oct. 1 (\textit{Resultate für} 1836 S. 59); die Inclination ist durch Interpolation zwischen von \textsc{Humboldt}s Beobachtung 1826 und \textsc{Forbes} 1837 auf dieselbe Epoche reducirt.

(39) London, nach handschriftlich mitgetheilten Beobachtungen für die Declination von Capitaine \textsc{Ross}; für die Inclination von \textsc{Philips}, \textsc{Fox}, \textsc{Ross}, \textsc{Johnson} und \textsc{Sabine}; die mittlere Epoche für die Declination April 1838, für die Inclination Mai 1838.

(48) Paris für 1835 aus dem \textit{Annuaire} für 1836:

(54) Mailand 1837, von \textsc{Kreil}, nach dessen handschriftlichen Mittheilungen.

(58) Neapel, 1835 nach Beobachtungen von \textsc{Sartorius} und \textsc{Listing}. Die in absolutem Maasse bestimmte Intensität wurde mit dem unten (Art. 31) gegebenen Factor auf die gewöhnliche Einheit reducirt.

(64) Madras 1837 nach \textsc{Taylor}s Beobachtungen, entlehnt aus dem \textit{Journal of the Asiatic Society of Bengal}, Mai 1837.
\par\clearpage
%
\SourceLeaf{162}\GaussVTheoryEarlyFolio{158}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{2.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
\GaussVTheoryTableFrame{%
\makebox[.92\linewidth]{%
\setlength{\tabcolsep}{5pt}
\begin{tabular}{r|l||r|r||r|r|r}
\multicolumn{2}{r||}{}&\multicolumn{1}{c|}{\raisebox{-5pt}[0pt][0pt]{Breite}}&\multicolumn{1}{c||}{\raisebox{-5pt}[0pt][0pt]{Länge}}&\multicolumn{3}{c}{Declination}\\
\multicolumn{2}{r||}{}&&&Berechn.&Beobacht.&Untersch.\\\cline{3-7}
$1$&Spitzbergen&$+79^0\;50'$&$11^0\;40'$&$+26^0\;31'$&$+25^0\;12'$&$+1^0\;19'$\\
$2$&Hammerfest&$70\;40$&$23\;46$&$+12\;23$&$+10\;50$&$+1\;33$\\
$3$&Magn. Pol. n. Ross&$70\;5$&$263\;14$&$-22\;23$&&\\
$4$&Reikiavik&$64\;8$&$338\;5$&$+40\;12$&$+43\;14$&$-3\;2$\\
$5$&Jakutsk&$62\;1$&$129\;45$&$+0\;5$&$+5\;50$&$-5\;45$\\
$6$&Porotowsk&$62\;1$&$131\;50$&$+0\;4$&$+4\;46$&$-4\;42$\\
$7$&Nochinsk&$61\;57$&$134\;57$&$-0\;3$&$+2\;11$&$-2\;14$\\
$8$&Tschernoljes&$61\;31$&$136\;23$&$0\;0$&$+3\;30$&$-3\;30$\\
$9$&Petersburg&$59\;56$&$30\;19$&$+6\;47$&$+6\;44$&$+0\;3$\\
$10$&Christiania&$59\;54$&$10\;44$&$+19\;55$&$+19\;50$&$+0\;5$\\[2pt]
$11$&Ochotsk&$59\;21$&$143\;11$&$-0\;18$&$+2\;18$&$-2\;36$\\
$12$&Tobolsk&$58\;11$&$68\;16$&$-7\;19$&$-10\;29$&$+3\;10$\\
$13$&Tigil Fluss&$58\;1$&$158\;15$&$-4\;20$&$-4\;6$&$-0\;14$\\
$14$&Sitka&$57\;3$&$224\;35$&$-28\;45$&$-28\;19$&$-0\;26$\\
$15$&Tara&$56\;54$&$74\;4$&$-7\;44$&$-9\;36$&$+1\;52$\\
$16$&Catharinenburg&$56\;51$&$60\;34$&$-5\;20$&$-6\;18$&$+0\;58$\\
$17$&Tomsk&$56\;30$&$85\;9$&$-7\;21$&$-8\;34$&$+1\;13$\\
$18$&Nishny Nowgorod&$56\;19$&$43\;57$&$+1\;10$&$-0\;27$&$+1\;37$\\
$19$&Krasnojarsk&$56\;1$&$92\;57$&$-5\;49$&$-6\;40$&$+0\;51$\\
$20$&Kasan&$55\;48$&$49\;7$&$-1\;7$&$-2\;22$&$+1\;15$\\[2pt]
$21$&Moskwa&$55\;46$&$37\;37$&$+4\;26$&$+3\;2$&$+1\;24$\\
$22$&Königsberg&$54\;43$&$20\;30$&$+14\;15$&$+13\;22$&$+0\;53$\\
$23$&Barnaul&$53\;20$&$83\;56$&$-7\;0$&$-7\;25$&$+0\;25$\\
$24$&Uststretensk&$53\;20$&$121\;51$&$+1\;29$&$+4\;21$&$-2\;52$\\
$25$&Gorbizkoi&$53\;6$&$119\;9$&$+1\;5$&$+2\;54$&$-1\;49$\\
$26$&Petropaulowsk&$53\;0$&$158\;40$&$-3\;34$&$-4\;6$&$+0\;32$\\
$27$&Uriupina&$52\;47$&$120\;4$&$+1\;16$&$+4\;4$&$-2\;48$\\
$28$&Berlin&$52\;30$&$13\;24$&$+18\;31$&$+17\;5$&$+1\;26$\\
$29$&Pogromnoi&$52\;30$&$111\;3$&$-0\;38$&$+0\;18$&$-0\;56$\\
$30$&Irkuzk&$52\;17$&$104\;17$&$-2\;27$&$-1\;38$&$-0\;49$\\[2pt]
$31$&Stretensk&$52\;15$&$117\;40$&$+0\;54$&$+2\;52$&$-1\;58$\\
$32$&Stepnoi&$52\;10$&$106\;21$&$-1\;52$&$-1\;8$&$-0\;44$\\
$33$&Tschitanskoi&$52\;1$&$113\;27$&$0\;0$&$+1\;13$&$-1\;13$\\
$34$&Nertschinsk Stadt&$51\;56$&$116\;31$&$+0\;42$&$+2\;53$&$-2\;11$\\
$35$&Werchneudinsk&$51\;50$&$107\;46$&$-1\;26$&$-0\;24$&$-1\;2$\\
$36$&Orenburg&$51\;45$&$55\;6$&$-2\;48$&$-3\;22$&$+0\;34$\\
$37$&Argunskoi&$51\;33$&$119\;56$&$+1\;22$&$+3\;44$&$-2\;22$\\
$38$&Göttingen&$51\;32$&$9\;56$&$+20\;28$&$+18\;38$&$+1\;50$\\
$39$&London&$51\;31$&$359\;50$&$+25\;37$&$+24\;0$&$+1\;37$\\
$40$&Nertschinsk Bergw.&$51\;19$&$119\;37$&$+1\;20$&$+4\;6$&$-2\;46$\\[2pt]
$41$&Tschindant&$50\;34$&$115\;32$&$+0\;34$&$+2\;14$&$-1\;40$\\
$42$&Charazaiska&$50\;29$&$104\;44$&$-2\;9$&$-2\;27$&$+0\;18$\\
$43$&Zuruchaitu&$50\;23$&$119\;3$&$+1\;18$&$+3\;11$&$-1\;53$\\
$44$&Troizkosawsk&$50\;21$&$106\;45$&$-1\;34$&$-0\;12$&$-1\;22$\\
$45$&Abagaitujewskoi&$49\;35$&$117\;50$&$+1\;8$&$+2\;54$&$-1\;46$\\
$46$&Altanskoi&$49\;28$&$111\;30$&$-0\;16$&$+0\;48$&$-1\;4$\\
$47$&Mendschinskoi&$49\;26$&$108\;55$&$-0\;56$&$+0\;12$&$-1\;8$\\
$48$&Paris&$48\;52$&$2\;21$&$+24\;6$&$+22\;4$&$+2\;2$\\
$49$&Chunzal&$48\;13$&$106\;27$&$-1\;30$&$-1\;6$&$-0\;24$\\
$50$&Urga&$47\;55$&$106\;42$&$-1\;26$&$-1\;16$&$-0\;10$\\
\end{tabular}
}
}
\end{center}
\endgroup

\par\clearpage
\SourceLeaf{163}\GaussVTheoryEarlyFolio{159}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{2.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
\GaussVTheoryTableFrame{%
\makebox[.92\linewidth]{%
\setlength{\tabcolsep}{7pt}
\begin{tabular}{r||r|r|r||r|r|r}
&\multicolumn{3}{c||}{Inclination}&\multicolumn{3}{c}{Intensität}\\
&Berechn.&Beobacht.&Untersch.&Berechn.&Beobacht.&Untersch.\\\cline{2-7}
$1$&$+82^0\;1'$&$+81^0\;11'$&$+0^0\;50'$&$1.599$&$1.562$&$+0.037$\\
$2$&$77\;19$&$77\;15$&$+0\;4$&$1.545$&$1.506$&$+0.039$\\
$3$&$88\;48$&$90\;0$&$-1\;12$&$1.717$&&\\
$4$&$80\;40$&$77\;0$&$+3\;40$&$1.527$&&\\
$5$&$74\;36$&$74\;18$&$+0\;18$&$1.661$&$1.697$&$-0.036$\\
$6$&$74\;27$&$74\;0$&$+0\;27$&$1.658$&$1.721$&$-0.063$\\
$7$&$74\;12$&$73\;37$&$+0\;35$&$1.653$&$1.713$&$-0.060$\\
$8$&$73\;48$&$73\;8$&$+0\;40$&$1.648$&$1.700$&$-0.052$\\
$9$&$70\;25$&$71\;3$&$-0\;38$&$1.469$&$1.410$&$+0.059$\\
$10$&$72\;4$&$72\;7$&$-0\;3$&$1.456$&$1.419$&$+0.037$\\[2pt]
$11$&$71\;36$&$70\;41$&$+0\;55$&$1.621$&$1.615$&$+0.006$\\
$12$&$70\;13$&$71\;1$&$-0\;48$&$1.575$&$1.557$&$+0.018$\\
$13$&$69\;55$&$68\;28$&$+1\;27$&$1.583$&$1.577$&$+0.006$\\
$14$&$76\;30$&$75\;51$&$+0\;39$&$1.697$&$1.731$&$-0.034$\\
$15$&$69\;46$&$70\;28$&$-0\;42$&$1.586$&$1.575$&$+0.011$\\
$16$&$68\;24$&$69\;16$&$-0\;52$&$1.535$&$1.523$&$+0.012$\\
$17$&$70\;33$&$70\;55$&$-0\;22$&$1.613$&$1.619$&$-0.006$\\
$18$&$67\;9$&$68\;41$&$-1\;32$&$1.469$&$1.442$&$+0.027$\\
$19$&$70\;24$&$71\;0$&$-0\;36$&$1.638$&$1.657$&$-0.019$\\
$20$&$67\;13$&$68\;25$&$-1\;12$&$1.477$&$1.433$&$+0.044$\\[2pt]
$21$&$66\;45$&$68\;57$&$-2\;12$&$1.446$&$1.404$&$+0.042$\\
$22$&$67\;19$&$69\;26$&$-2\;7$&$1.410$&$1.365$&$+0.045$\\
$23$&$67\;50$&$68\;10$&$-0\;20$&$1.591$&$1.605$&$-0.014$\\
$24$&$68\;32$&$68\;11$&$+0\;21$&$1.609$&$1.656$&$-0.047$\\
$25$&$68\;32$&$68\;22$&$+0\;10$&$1.611$&$1.660$&$-0.049$\\
$26$&$65\;31$&$63\;50$&$+1\;41$&$1.521$&$1.489$&$+0.032$\\
$27$&$68\;17$&$67\;53$&$+0\;24$&$1.612$&$1.667$&$-0.055$\\
$28$&$66\;45$&$68\;7$&$-1\;22$&$1.391$&$1.367$&$+0.024$\\
$29$&$68\;25$&$68\;8$&$+0\;17$&$1.616$&$1.640$&$-0.024$\\
$30$&$68\;17$&$68\;14$&$+0\;3$&$1.616$&$1.647$&$-0.031$\\[2pt]
$31$&$67\;55$&$67\;38$&$+0\;17$&$1.606$&$1.649$&$-0.043$\\
$32$&$68\;12$&$68\;10$&$+0\;2$&$1.615$&$1.663$&$-0.048$\\
$33$&$67\;56$&$67\;42$&$+0\;14$&$1.609$&$1.668$&$-0.059$\\
$34$&$67\;43$&$67\;11$&$+0\;32$&$1.604$&$1.635$&$-0.031$\\
$35$&$67\;55$&$68\;6$&$-0\;11$&$1.612$&$1.657$&$-0.045$\\
$36$&$63\;14$&$64\;44$&$-1\;30$&$1.461$&$1.432$&$+0.029$\\
$37$&$67\;10$&$66\;54$&$+0\;16$&$1.595$&$1.655$&$-0.060$\\
$38$&$66\;43$&$67\;56$&$-1\;13$&$1.388$&$1.357$&$+0.031$\\
$39$&$68\;54$&$69\;17$&$-0\;23$&$1.410$&$1.372$&$+0.038$\\
$40$&$66\;59$&$66\;33$&$+0\;26$&$1.593$&$1.617$&$-0.024$\\[2pt]
$41$&$66\;35$&$66\;32$&$+0\;3$&$1.592$&$1.650$&$-0.058$\\
$42$&$66\;45$&$66\;56$&$-0\;11$&$1.599$&$1.643$&$-0.044$\\
$43$&$66\;12$&$66\;13$&$-0\;1$&$1.584$&$1.626$&$-0.042$\\
$44$&$66\;38$&$66\;19$&$+0\;19$&$1.597$&$1.642$&$-0.045$\\
$45$&$65\;33$&$64\;48$&$+0\;45$&$1.577$&$1.583$&$-0.006$\\
$46$&$65\;46$&$65\;20$&$+0\;26$&$1.585$&$1.619$&$-0.034$\\
$47$&$65\;48$&$65\;31$&$+0\;17$&$1.587$&$1.630$&$-0.043$\\
$48$&$66\;45$&$67\;24$&$-0\;39$&$1.389$&$1.348$&$+0.041$\\
$49$&$64\;42$&$64\;29$&$+0\;13$&$1.574$&$1.612$&$-0.038$\\
$50$&$64\;25$&$64\;4$&$+0\;21$&$1.571$&$1.583$&$-0.012$\\
\end{tabular}
}
}
\end{center}
\endgroup

\par\clearpage
\SourceLeaf{164}\GaussVTheoryEarlyFolio{160}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{2.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
\GaussVTheoryTableFrame{%
\makebox[.92\linewidth]{%
\setlength{\tabcolsep}{5pt}
\begin{tabular}{r|l||r|r||r|r|r}
\multicolumn{2}{r||}{}&\multicolumn{1}{c|}{\raisebox{-5pt}[0pt][0pt]{Breite}}&\multicolumn{1}{c||}{\raisebox{-5pt}[0pt][0pt]{Länge}}&\multicolumn{3}{c}{Declination}\\
\multicolumn{2}{r||}{}&&&Berechn.&Beobacht.&Untersch.\\\cline{3-7}
$51$&Astrachan&$+46^0\;20'$&$48^0\;0'$&$+1^0\;40'$&$+1^0\;12'$&$+0^0\;28'$\\
$52$&Chologur&$46\;0$&$110\;34$&$-0\;20$&$+0\;49$&$-1\;9$\\
$53$&Ergi&$45\;32$&$111\;25$&$-0\;6$&$+1\;7$&$-1\;13$\\
$54$&Mailand&$45\;28$&$9\;9$&$+20\;56$&$+18\;33$&$+2\;23$\\
$55$&Sendschi&$44\;45$&$110\;26$&$-0\;20$&$+0\;30$&$-0\;50$\\
$56$&Batchay&$44\;21$&$112\;55$&$+0\;16$&$+0\;59$&$-0\;43$\\
$57$&Scharabudurguna&$43\;13$&$114\;6$&$+0\;32$&$+0\;46$&$-0\;14$\\
$58$&Neapel&$40\;52$&$14\;16$&$+18\;53$&$+15\;20$&$+3\;33$\\
$59$&Chalgan&$40\;49$&$114\;58$&$+0\;42$&$+1\;13$&$-0\;31$\\
$60$&Pekin&$39\;54$&$116\;26$&$+0\;58$&$+1\;48$&$-0\;50$\\[2pt]
$61$&Terceira&$38\;39$&$332\;47$&$+25\;17$&$+24\;18$&$+0\;59$\\
$62$&San Francisco&$37\;49$&$237\;35$&$-16\;22$&$-14\;55$&$-1\;27$\\
$63$&Port Praya&$14\;54$&$336\;30$&$+16\;17$&$+16\;30$&$-0\;13$\\
$64$&Madras&$+13\;4$&$80\;17$&$-4\;1$&&\\
$65$&Galapagos Insel&$-0\;50$&$270\;23$&$-8\;57$&$-9\;30$&$+0\;33$\\
$66$&Ascension&$7\;56$&$345\;36$&$+14\;37$&$+13\;30$&$+1\;7$\\
$67$&Pernambuco&$8\;4$&$325\;9$&$+5\;58$&$+5\;54$&$+0\;4$\\
$68$&Callao&$12\;4$&$282\;52$&$-9\;32$&$-10\;0$&$+0\;28$\\
$69$&Keeling Insel&$12\;5$&$96\;55$&$+0\;23$&$+1\;12$&$-0\;49$\\
$70$&Bahia&$12\;59$&$321\;30$&$+3\;12$&$+4\;18$&$-1\;6$\\[2pt]
$71$&St. Helena&$15\;55$&$354\;17$&$+19\;27$&$+18\;0$&$+1\;27$\\
$72$&Otaheite&$17\;29$&$210\;30$&$-5\;45$&$-7\;54$&$+2\;9$\\
$73$&Mauritius&$20\;9$&$57\;31$&$+11\;9$&$+11\;18$&$-0\;9$\\
$74$&Rio de Janeiro&$22\;55$&$316\;51$&$-1\;11$&$-2\;8$&$+0\;57$\\
$75$&Valparaiso&$33\;2$&$288\;19$&$-13\;45$&$-15\;18$&$+1\;33$\\
$76$&Sydney&$33\;51$&$151\;17$&$-7\;51$&$-10\;24$&$+2\;33$\\
$77$&Vorg. d. g. Hoffn.&$34\;11$&$18\;26$&$+27\;24$&$+28\;30$&$-1\;6$\\
$78$&Monte Video&$34\;53$&$303\;47$&$-11\;23$&$-12\;0$&$+0\;37$\\
$79$&K. Georgs Sund&$35\;2$&$117\;56$&$+5\;12$&$+5\;36$&$-0\;24$\\
$80$&Neu Seeland&$35\;16$&$174\;0$&$-11\;10$&$-14\;0$&$+2\;50$\\[2pt]
$81$&Concepcion&$36\;42$&$286\;50$&$-14\;43$&$-16\;48$&$+2\;5$\\
$82$&Blanco Bay&$38\;57$&$298\;1$&$-12\;57$&$-15\;0$&$+2\;3$\\
$83$&Valdivia&$39\;53$&$286\;31$&$-16\;13$&$-17\;30$&$+1\;17$\\
$84$&Chiloe&$41\;51$&$286\;4$&$-16\;56$&$-18\;0$&$+1\;4$\\
$85$&Hobarttown&$42\;53$&$147\;24$&$-5\;51$&$-11\;6$&$+5\;15$\\
$86$&Port Low&$43\;48$&$285\;58$&$-17\;32$&$-19\;48$&$+2\;16$\\
$87$&Port San Andres&$46\;35$&$284\;25$&$-19\;4$&$-20\;48$&$+1\;44$\\
$88$&Port Desire&$47\;45$&$294\;5$&$-16\;52$&$-20\;12$&$+3\;20$\\
$89$&R. Santa Cruz&$50\;7$&$291\;36$&$-18\;23$&$-20\;54$&$+2\;31$\\
$90$&Falkland Insel&$51\;32$&$301\;53$&$-15\;16$&$-19\;0$&$+3\;44$\\[2pt]
$91$&Port Famine&$-53\;38$&$289\;2$&$-20\;28$&$-23\;0$&$+2\;32$\\[2pt]
$8^{\ast}$&Port Etches&$+60\;21$&$213\;19$&$-28\;33$&$-31\;38$&$+3\;5$\\
$8^{\ast\ast}$&Lerwick&$+60\;9$&$358\;53$&$+27\;10$&$+27\;16$&$-0\;6$\\
$11^{\ast}$&Stockholm&$+59\;20$&$18\;4$&$+15\;22$&$+14\;57$&$+0\;25$\\
$34^{\ast}$&Valentia&$+51\;56$&$349\;43$&$+30\;2$&$+28\;43$&$+1\;19$\\
$40^{\ast}$&Brüssel&$+50\;52$&$4\;50$&$+23\;23$&$+22\;19$&$+1\;4$\\
$54^{\ast}$&Montreal&$+45\;27$&$286\;30$&$+5\;23$&$+7\;30$&$-2\;7$\\
$62^{\ast}$&Oahu&$+21\;17$&$202\;0$&$-12\;19$&$-10\;40$&$-1\;39$\\
$64^{\ast}$&Panama&$+8\;37$&$280\;31$&$-6\;44$&$-7\;37$&$+0\;53$\\
\end{tabular}
}
}
\end{center}
\endgroup

\par\clearpage
\SourceLeaf{165}\GaussVTheoryEarlyFolio{161}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{2.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
\GaussVTheoryTableFrame{%
\makebox[.92\linewidth]{%
\setlength{\tabcolsep}{7pt}
\begin{tabular}{r||r|r|r||r|r|r}
&\multicolumn{3}{c||}{Inclination}&\multicolumn{3}{c}{Intensität}\\
&Berechn.&Beobacht.&Untersch.&Berechn.&Beobacht.&Untersch.\\\cline{2-7}
$51$&$+56^0\;59'$&$+59^0\;58'$&$-2^0\;59'$&$1.358$&$1.334$&$+0.024$\\
$52$&$62\;31$&$61\;54$&$+0\;37$&$1.545$&$1.580$&$-0.035$\\
$53$&$61\;58$&$61\;22$&$+0\;36$&$1.539$&$1.559$&$-0.020$\\
$54$&$62\;13$&$63\;48$&$-1\;35$&$1.331$&$1.294$&$+0.037$\\
$55$&$61\;15$&$60\;42$&$+0\;33$&$1.529$&$1.530$&$-0.001$\\
$56$&$60\;46$&$60\;18$&$+0\;28$&$1.520$&$1.553$&$-0.033$\\
$57$&$59\;32$&$59\;3$&$+0\;29$&$1.502$&$1.538$&$-0.036$\\
$58$&$56\;26$&$58\;53$&$-2\;27$&$1.271$&$1.271$&$0.$\\
$59$&$56\;51$&$56\;17$&$+0\;34$&$1.465$&$1.459$&$+0.006$\\
$60$&$55\;43$&$54\;49$&$+0\;54$&$1.448$&$1.453$&$-0.005$\\[2pt]
$61$&$68\;34$&$68\;6$&$+0\;28$&$1.469$&$1.457$&$+0.012$\\
$62$&$64\;14$&$62\;38$&$+1\;36$&$1.592$&$1.591$&$+0.001$\\
$63$&$45\;51$&$46\;3$&$-0\;12$&$1.168$&$1.156$&$+0.012$\\
$64$&$4\;14$&$6\;52$&$-2\;38$&$1.038$&$1.031$&$+0.007$\\
$65$&$13\;24$&$9\;29$&$+3\;55$&$1.085$&$1.069$&$+0.016$\\
$66$&$5\;32$&$1\;39$&$+3\;53$&$0.813$&$0.873$&$-0.060$\\
$67$&$+13\;2$&$+13\;13$&$-0\;11$&$0.909$&$0.914$&$-0.005$\\
$68$&$-4\;39$&$-6\;14$&$+1\;35$&$1.003$&$0.97$&$+0.033$\\
$69$&$-39\;19$&$-38\;33$&$-0\;46$&$1.161$&&\\
$70$&$+3\;59$&$+5\;24$&$-1\;25$&$0.883$&$0.871$&$+0.012$\\[2pt]
$71$&$-14\;52$&$-18\;1$&$+3\;9$&$0.811$&$0.836$&$-0.025$\\
$72$&$-27\;26$&$-30\;26$&$+3\;0$&$1.113$&$1.094$&$+0.019$\\
$73$&$-54\;8$&$-54\;1$&$-0\;7$&$1.060$&$1.144$&$-0.084$\\
$74$&$-14\;49$&$-13\;30$&$-1\;19$&$0.879$&$0.878$&$+0.001$\\
$75$&$-37\;56$&$-39\;7$&$+1\;11$&$1.094$&$1.176$&$-0.082$\\
$76$&$-58\;11$&$-62\;49$&$+4\;38$&$1.667$&$1.685$&$-0.018$\\
$77$&$-51\;4$&$-52\;35$&$+1\;31$&$0.981$&$1.014$&$-0.033$\\
$78$&$-35\;34$&$-35\;40$&$+0\;6$&$1.022$&$1.060$&$-0.038$\\
$79$&$-62\;39$&$-64\;41$&$+2\;2$&$1.658$&$1.709$&$-0.051$\\
$80$&$-54\;46$&$-59\;32$&$+4\;46$&$1.616$&$1.591$&$+0.025$\\[2pt]
$81$&$-42\;49$&$-44\;13$&$+1\;24$&$1.147$&$1.218$&$-0.071$\\
$82$&$-42\;1$&$-41\;54$&$-0\;7$&$1.103$&$1.113$&$-0.010$\\
$83$&$-46\;13$&$-46\;47$&$+0\;34$&$1.145$&$1.238$&$-0.093$\\
$84$&$-48\;14$&$-49\;26$&$+1\;12$&$1.227$&$1.313$&$-0.086$\\
$85$&$-66\;57$&$-70\;35$&$+3\;38$&$1.894$&$1.817$&$+0.077$\\
$86$&$-50\;4$&$-51\;20$&$+1\;16$&$1.257$&$1.326$&$-0.069$\\
$87$&$-53\;0$&$-54\;14$&$+1\;14$&$1.310$&&\\
$88$&$-51\;22$&$-52\;43$&$+1\;21$&$1.263$&$1.359$&$-0.096$\\
$89$&$-53\;49$&$-55\;16$&$+1\;27$&$1.321$&$1.425$&$-0.104$\\
$90$&$-52\;46$&$-53\;25$&$+0\;39$&$1.276$&$1.367$&$-0.091$\\[2pt]
$91$&$-57\;38$&$-59\;53$&$+2\;15$&$1.424$&$1.532$&$-0.108$\\[2pt]
$8^{\ast}$&$+76\;25$&$+76\;3$&$+0\;22$&$1.678$&$1.75$&$-0.072$\\
$8^{\ast\ast}$&$+73\;46$&$+73\;45$&$+0\;1$&$1.469$&$1.421$&$+0.048$\\
$11^{\ast}$&$+70\;52$&$+71\;40$&$+0\;48$&$1.451$&$1.382$&$+0.069$\\
$34^{\ast}$&$+71\;25$&$+70\;52$&$+0\;33$&$1.448$&$1.409$&$+0.039$\\
$40^{\ast}$&$+67\;29$&$+68\;49$&$-1\;20$&$1.393$&$1.369$&$+0.024$\\
$54^{\ast}$&$+77\;24$&$+76\;19$&$+1\;5$&$1.713$&$1.805$&$-0.092$\\
$62^{\ast}$&$+37\;36$&$+41\;35$&$-3\;59$&$1.125$&$1.14$&$-0.015$\\
$64^{\ast}$&$+34\;40$&$+31\;55$&$+2\;45$&$1.238$&$1.19$&$+0.048$\\
\end{tabular}
}
}
\end{center}
\endgroup
\GaussVTheoryGathering{21}
\par\clearpage
%
\expandafter\def\csname HistoricalNoteText20\endcsname{Von der bedeutenden Discordanz zwischen verschiedenen Beobachtern bei einem und demselben Orte gibt schon das im vorhergehenden Artikel Mitgetheilte einige Proben; einige andere mögen hier noch angeführt werden, wo die Unterschiede viel grösser sind, als mit irgend einiger Wahrscheinlichkeit auf Rechnung regelmässiger jährlicher Änderung gesetzt werden kann. Die Inclination in Valparaiso war 1829 nach \textsc{King} $-40^0\,11'$, 1835 nach \textsc{Fitz Roy} $-38^0\,3'$. Auf der Insel Mauritius war die Intensität im Jahre 1818 nach \textsc{Freycinet} $1{,}096$, im Jahr 1836 nach \textsc{Fitz Roy} $1{,}192$. Noch grösser ist der Unterschied bei Otaheite, wo die Intensität 1830 von \textsc{Erman} $=1{,}172$ gefunden ist, hingegen 1835 von \textsc{Fitz Roy} $=1{,}017$. Diese letztere Verschiedenheit an einem für künftige Verbesserung der Elemente höchst wichtigen Platze ist bedeutend grösser, als die grösste, die unter allen unsern 86 Vergleichungen berechneter Intensitäten mit beobachteten vorkömmt.}
\SourceLeaf{166}\GaussVTheoryEarlyFolio{162}
\Article{30}
Wenn man bei der Beurtheilung der Unterschiede zwischen Rechnung und Beobachtung, welche die vorstehende tabellarische Vergleichung ergibt, in Erwägung zieht, dass einerseits fast sämmtliche Beobachtungen mit den Fehlern der Operation und den zufälligen Anomalien in der magnetischen Kraft selbst behaftet sind, und nicht für ein und dasselbe Jahr gelten\HistoricalNote{20}; andererseits, dass in unsern Formeln nur die Glieder bis zur vierten Ordnung enthalten sind, während die folgenden noch sehr merklich sein mögen: so scheint die Übereinstimmung zwischen Rechnung und Beobachtung allen billigen Erwartungen zu genügen, die man von einem ersten Versuche haben durfte. Unser Ausdruck für $\frac VR$ darf also wohl als der Wahrheit nahe kommend betrachtet werden, wenigstens in seinen beträchtlichern Gliedern, und es hat daher der Mühe werth geschienen, von dem Gange der numerischen Werthe von $\frac VR$ durch eine graphische Darstellung eine Versinnlichung zu geben. Es ist diess durch eine von Hrn. Dr. \textsc{Goldschmidt} gezeichnete Karte in drei Abtheilungen geschehen, deren erste nach \textsc{Mercator}’s Projection den ganzen Erdgürtel zwischen $70^0$ nordlicher und $70^0$ südlicher Breite, die beiden andern nach stereographischer Projection die Polargegenden bis zu $65^0$ Breite vorstellen. Die Correctionen und Vervollständigungen, welche in Zukunft eine wiederholte und auf vollkommenere Data gegründete Berechnung an dem Ausdruck für $\frac VR$ nöthig machen wird, werden zwar ohne Zweifel noch bedeutende Verschiebungen in diesem Liniensystem hervorbringen, besonders in den hohen südlichen Breiten: aber eine wesentliche Änderung in der ganzen Gestaltung selbst ist nicht denkbar ohne so grosse Änderungen in dem Ausdrucke für $\frac VR$, dass die Übereinstimmung mit den vorhandenen Beobachtungen verloren gehen müsste. Wir sind also hiedurch zu dem wichtigen Resultate geführt, dass das System der
\par\clearpage
\SourceLeaf{167}\GaussVTheoryEarlyFolio{163}
\noindent Linien gleicher Werthe von $V$ auf der Oberfläche der Erde wirklich unter dem einfachsten oben Art. 11 beschriebenen Typus begriffen ist, und dass also \textit{nur zwei magnetische Pole} auf der Erde vorhanden sind, wenn man von dem im 13. Artikel erwähnten Falle einer localen Ausnahme absieht, dessen Vorkommen oder Nichtvorkommen zur Zeit noch dahin gestellt bleiben muss. Die genaue Berechnung nach unsern Elementen gibt die Plätze dieser beiden Pole

1) in $73^0\,35'$ nordlicher Breite, $264^0\,21'$ Länge östlich von Greenwich, mit dem Werthe der ganzen Intensität $=1{,}701$ (nach gewöhnlicher Einheit).

2) in $72^0\,35'$ südlicher Breite, $152^0\,30'$ Länge mit der ganzen Intensität $=2{,}253$.

Im erstern Punkte hat $\frac VR$ seinen grössten Werth $=+895{,}86$, im zweiten den kleinsten $=-1030{,}24$.

Nach \textsc{Ross}’s Beobachtung fällt der nordliche magnetische Pol um $3^0\,30'$ südlicher als nach unserer Rechnung, und letztere gibt, wie aus unsrer Vergleichungstafel ersichtlich ist, eine um $1^0\,12'$ fehlerhafte Richtung der magnetischen Kraft an jenem Platze. Beim südlichen magnetischen Pole wird man eine bedeutend grössere Verschiebung zu erwarten haben. Da in Hobarttown, als dem demselben am nächsten liegenden Beobachtungsorte, die berechnete Inclination ohne Rücksicht auf das Zeichen, von der Rechnung um $3^0\,38'$ zu klein angegeben wird, insofern man sich auf die Beobachtung verlassen kann, so wird der wirkliche südliche magnetische Pol wahrscheinlich bedeutend nordlicher liegen als ihn unsere Rechnung angibt, und möchte derselbe etwa in der Gegend von $66^0$ Breite und $146^0$ Länge zu suchen sein.

\Article{31}
Wenngleich man den beiden Punkten auf der Erdoberfläche, wo die horizontale Kraft verschwindet, und die man die magnetischen Pole nennt, wegen ihrer Beziehung auf die Gestaltung der Erscheinungen der horizontalen Kraft auf der ganzen Erdfläche eine gewisse Bedeutsamkeit wohl beilegen mag, so muss man sich doch hüten, dieser Bedeutsamkeit eine weitere Ausdehnung zu geben: namentlich ist die Chorde, welche jene beiden Punkte verbindet, ohne alle Bedeutung, und es würde ein unpassender Missgriff sein, wenn man \textit{diese} gerade Linie durch die Benennung \textit{magnetische Axe} der Erde auszeichnen wollte. Die einzige Art, wie man dem Begriffe der magnetischen Axe eines Körpers eine all-
\GaussVTheoryGathering{21\textsuperscript{*}}
\par\clearpage
\SourceLeaf{168}\GaussVTheoryEarlyFolio{164}
\noindent gemein gültige Haltung geben kann, ist die im 5. Artikel der \textit{Intensitas vis magneticae} festgesetzte, wonach darunter eine gerade Linie verstanden wird, in Beziehung auf welche das Moment des in dem Körper enthaltenen freien Magnetismus ein Maximum ist. Zur Bestimmung der Lage der magnetischen Axe der Erde in diesem Sinn, und zugleich des Moments des Erdmagnetismus in Beziehung auf dieselbe, ist nun nach dem, was oben im 17. Art. bereits bemerkt ist, bloss die Kenntniss der Glieder erster Ordnung von $V$ erforderlich. Nach unsern Elementen Art. 26 ist
\[
P'=+925{,}782\cos u+89{,}024\sin u\cos\lambda-178{,}744\sin u\sin\lambda
\]
mithin sind $-925{,}782R^3$, $-89{,}024R^3$, $+178{,}744R^3$ die Momente des Erdmagnetismus in Beziehung auf die Erdaxe, und die beiden Erdradien für die Länge $0$ und $90^0$. Bei der Erdaxe ist die Richtung nach dem Nordpole zu verstanden, und das negative Zeichen des entsprechenden Moments zeigt an, dass die magnetische Axe einen stumpfen Winkel mit jener macht, d. i. dass ihr magnetischer Nordpol nach Süden gekehrt ist. Die Richtung der magnetischen Axe findet sich hieraus parallel dem Erddiameter von $77^0\,50'$ N. Breite $296^0\,29'$ Länge nach $77^0\,50'$ S. Breite $116^0\,29'$ Länge, und das magnetische Moment in Beziehung auf dieselbe $=947{,}08R^3$. Bei letzterm muss man sich erinnern, dass unsern Elementen eine Einheit für die Intensität zum Grunde liegt, die ein Tausendtheil der gewöhnlich gebrauchten ist. Um die Reduction auf die in der \textit{Intensitas vis magneticae} festgesetzte absolute Einheit zu erhalten, bemerken wir, dass in letzterer die horizontale Intensität in Göttingen, 1834 am 19. Julius $=1{,}7748$ gefunden war, woraus mit der Inclination $68^0\,1'$ die ganze Intensität $=4{,}7414$ folgt, während sie nach obiger Einheit $=1357$ angenommen wird. Der Reductionsfactor ist also $=0{,}0034941$, und sonach das magnetische Moment der Erde nach der absoluten Einheit
\[
=3{,}3092R^3
\]
Da bei dieser absoluten Einheit für die erdmagnetische Kraft das Millimeter als Längeneinheit angenommen ist, so muss auch $R$ in Millimetern angesetzt werden, wobei es, da ohnehin die Ellipticität der Erde hier nicht berücksichtigt wird, hinreichend ist, $R$ als Radius eines Kreises zu betrachten, dessen Umfang $40000$ Millionen Millimeter beträgt. Hienach wird obiges magnetische Moment durch
\expandafter\def\csname HistoricalNoteText21\endcsname{Insofern wir nemlich nicht befugt sind, bei allen magnetisirten Theilen der Erde durchaus parallele magnetische Axen vorauszusetzen. Je mehr an solchem Parallelismus fehlt, desto stärker muss die durchschnittliche Magnetisirung der Theile sein, um dasselbe magnetische Totalmoment hervorzubringen.}
\par\clearpage
\SourceLeaf{169}\GaussVTheoryEarlyFolio{165}
\noindent eine Zahl ausgedrückt, deren Logarithme $=29{,}93136$ oder durch $853800$ Quadrillionen. Nach derselben absoluten Einheit wurde das magnetische Moment eines einpfündigen Magnetstabes nach den im Jahre 1832 angestellten Versuchen $=100877000$ gefunden (\textit{Intensitas} Art. 21); das magnetische Moment der Erde ist also $8464$ Trillionen mal grösser. Es wären daher $8464$ Trillionen solcher Magnetstäbe, mit parallelen magnetischen Axen, erforderlich, um die magnetische Wirkung der Erde im äussern Raume zu ersetzen, was bei einer gleichförmigen Vertheilung durch den ganzen körperlichen Raum der Erde beinahe acht Stäbe (genauer $7{,}831$) auf jedes Kubikmeter beträgt. So ausgesprochen, behält dies Resultat seine Bedeutung, auch wenn man die Erde nicht als einen wirklichen Magnet betrachten, sondern den Erdmagnetismus blossen beharrlichen galvanischen Strömen in der Erde zuschreiben wollte. Betrachten wir aber die Erde als einen wirklichen Magnet, so sind wir genöthigt, \textit{durchschnittlich} wenigstens\HistoricalNote{21} jedem Theile derselben, der ein Achtel Kubikmeter gross ist, eine eben so starke Magnetisirung beizulegen, als jener Magnetstab enthält, ein Resultat, welches wohl den Physikern unerwartet sein wird.

\Article{32}
Die Art der wirklichen Vertheilung der magnetischen Flüssigkeiten in der Erde bleibt nothwendigerweise unbestimmt. In der That kann nach einem allgemeinen Theorem, welches bereits in der \textit{Intensitas} Art. 2 erwähnt ist, und bei einer andern Gelegenheit ausführlich behandelt werden soll, anstatt jeder beliebigen Vertheilung der magnetischen Flüssigkeiten innerhalb eines körperlichen Raumes allemal substituirt werden eine Vertheilung auf der Oberfläche dieses Raumes, so dass die Wirkung in jedem Punkte des äussern Raumes genau dieselbe bleibt, woraus man leicht schliesst, dass \textit{einerlei} Wirkung im ganzen äussern Raume aus unendlich vielen \textit{verschiedenen} Vertheilungen der magnetischen Flüssigkeiten im Innern abzuleiten ist.

Dagegen können wir diejenige fingirte Vertheilung auf der Oberfläche der Erde, welche der wirklichen im Innern, in Beziehung auf die daraus nach Aussen entstehenden Kräfte, vollkommen äquivalirt, angeben, und sogar, wegen der Ku-
\par\clearpage
\SourceLeaf{170}\GaussVTheoryEarlyFolio{166}
\noindent gelgestalt der Erde, auf eine höchst einfache Art. Es wird nemlich die Dichtigkeit des magnetischen Fluidums in jedem Punkte der Erdoberfläche. d. i. das Quantum des Fluidums, welches der Flächeneinheit entspricht, durch die Formel
\[
\frac1{4\pi}(\frac VR-2Z)
\]
ausgedrückt, oder durch
\[
-\frac1{4\pi}(3P'+5P''+7P'''+9P''''+\text{u. s. w.})
\]
Der Werth dieser Formel wird demnächst durch eine graphische Darstellung versinnlicht werden; hier mag nur bemerkt werden, dass er negativ an der nordlichen, positiv an der südlichen Hälfte der Erde ist, so jedoch, dass die Scheidungslinie den Äquator zweimal schneidet (in $6^0$ und $186^0$ Länge) und sich auf beiden Seiten bis zu etwa $15^0$ nordlicher und südlicher Breite von demselben entfernt; ferner dass auf der nordlichen Hälfte \textit{zwei} Minima Statt finden, auf der südlichen hingegen nur ein Maximum. Nach einer flüchtigen Rechnung finden sich diese Minima und das Maximum
\begin{center}
\begin{tabular}{rlrlrl}
$-209{,}1$&in&$55^0$&N. Breite&$263^0$&Länge\\
$-200{,}0$&in&$71^0$&N. Breite&$116^0$&Länge\\
$+277{,}7$&in&$70^0$&S. Breite&$154^0$&Länge
\end{tabular}
\end{center}
Bei den Werthen selbst liegt die Einheit unsrer Elemente zum Grunde, und sie müssen daher noch mit $0{,}0034941$ multiplicirt werden, wenn sie in absolutem Maass ausgedrückt werden sollen.

\Article{33}
Unsere Elemente sollen, wie schon oben bevorwortet ist, für nichts weiter gelten, als für eine erste Annäherung, und als solche stimmen sie nach Art. 29 mit den Beobachtungen befriedigend genug überein. Es leidet keinen Zweifel, dass eine Verbesserungsrechnung nach diesen Beobachtungen eine viel grössere Übereinstimmung verschaffen würde, und eine solche Rechnung würde an sich weiter keine Schwierigkeit haben als ihre Länge, die immer noch abschreckend gross bleibt, auch wenn man zur Abkürzung ähnliche Kunstgriffe anwenden wollte, wie von den Astronomen bei Verbesserung der Elemente der Planeten- und Kometenbahnen benutzt werden. Obgleich indessen diese Schwierigkeit leicht
\par\clearpage
\SourceLeaf{171}\GaussVTheoryEarlyFolio{167}
\noindent überwindlich sein würde, wenn die Arbeit unter eine Anzahl von Rechnern vertheilt werden könnte, so möchte es doch nicht gerathen sein, eine solche Verbesserung schon jetzt vorzunehmen, wo die Data von so vielen Plätzen, deren Mitbenutzung wesentlich sein würde, noch so geringe Zuverlässigkeit haben. Es wird am besten sein, vorerst die Vergleichung der Elemente mit Beobachtungen weiter fortzusetzen, wodurch man das Mittel finden wird, den allgemeinen Karten eine viel grössere Zuverlässigkeit zu geben, als bei dem bisher ausschliesslich empirischen Verfahren möglich war. Es sei uns aber erlaubt, einige Blicke auf die künftigen Fortschritte der Theorie zu werfen, deren völlige Realisirung freilich noch sehr entfernt sein mag.

\Article{34}
Zu einer befriedigenden Ausfeilung und Vervollständigung der Elemente müssen an die Beobachtungsdata viel höhere Forderungen gemacht werden, als bisher erfüllt sind. Jene sollten an allen zu benutzenden Punkten eine Schärfe haben, die bisjetzt nur an äusserst wenigen erreicht ist; sie sollten von den unregelmässigen Bewegungen gereinigt sein; sie sollten für Einerlei Zeitpunkt gelten. Es wird noch lange dauern, bis solchen Forderungen genügt werden kann: was aber zunächst am meisten Noth thut, ist die Herbeischaffung von \textit{vollständigen} (d. i. alle drei Elemente umfassenden) Beobachtungen an einem oder dem andern Punkte innerhalb derjenigen grossen Flächenräume, wo dergleichen bisher noch ganz fehlen; denn in der That hat ein neu hinzukommender Punkt allemal für die allgemeine Theorie desto grössere Wichtigkeit, je weiter er von den andern schon zu unserm Besitz gehörenden entfernt liegt.

Nach einer hinlänglichen Zwischenzeit wird man für einen zweiten Zeitpunkt die Elemente von neuem bestimmen, und so ihre Säcularänderungen erhalten. Aber offenbar wird dazu unumgänglich nöthig sein, das bisherige Maass der Intensitäten ganz fahren zu lassen, und ein absolutes an dessen Stelle zu setzen.

Im Laufe künftiger Jahrhunderte werden auch diese Änderungen nicht mehr als gleichförmig erscheinen, und die Erforschung des Ganges, in dem die Elemente fortschreiten, wird den Naturforschern unerschöpflichen Stoff zu Untersuchungen darbieten.
\par\clearpage
%
\SourceLeaf{172}\GaussVTheoryEarlyFolio{168}
\Article{35}
Aber auch Aufschlüsse über interessante Punkte der Theorie wird die Folgezeit bringen.

In unsrer Theorie ist angenommen, dass in jedem messbaren magnetisirten Theile des Erdkörpers genau eben so viel positives wie negatives Fluidum enthalten sei. Hätten die magnetischen Flüssigkeiten gar keine Realität, sondern wären sie nur ein fingirtes Substitut für galvanische Ströme in den kleinsten Theilen der Erde, so ist jene Gleichheit schon von selbst an die Befugniss zu dieser Substitution geknüpft: legt man hingegen den magnetischen Flüssigkeiten wirkliche Realität bei, so könnte man ohne Ungereimtheit die vollkommene Gleichheit der Quantitäten beider Flüssigkeiten in Zweifel ziehen. In Beziehung auf einzelne magnetische Körper (natürliche oder künstliche Magnete) liesse sich die Frage, ob in ihnen ein merklicher Überschuss der einen oder der andern Flüssigkeit enthalten sei, oder nicht, leicht durch sehr scharfe Versuche entscheiden, da im erstern Falle ein mit einem solchen Körper belasteter Lothfaden eine Abweichung von der verticalen Lage zeigen müsste (und zwar in der Richtung des magnetischen Meridians). Wenn dergleichen Versuche, mit vielen künstlichen Magneten in einem vom Eisen hinlänglich entfernten Locale angestellt, niemals die geringste Abweichung zeigen sollten (wie wohl zu vermuthen steht), so würde allerdings jene Gleichheit auch für die ganze Erde mit grösster Wahrscheinlichkeit anzunehmen sein, immer aber doch die Möglichkeit einiger Ungleichheit noch nicht ganz ausgeschlossen.

In unsrer Theorie würde durch das Vorhandensein einer solchen Ungleichheit weiter kein Unterschied entstehen, als dass $P^0$ (Art. 17) nicht mehr $=0$ sein würde Die Folge davon würde sein, dass im ganzen unendlichen äussern Raume dem Ausdrucke für $Z$ noch das Glied $\frac{RRP^0}{rr}$, und also auf der Oberfläche der Erde das (constante) Glied $P^0$ beigefügt werden müsste, während $X$ und $Y$ gar nicht dadurch geändert werden. Wenn die Zukunft einen viel umfassendern Reichthum an scharfen Beobachtungen geliefert haben wird, als jetzt zu Gebote steht, wird sich allerdings ausmitteln lassen, ob ihre genaue Darstellung einen nicht verschwindenden Werth für $P^0$ erfordert oder nicht. Bei gegenwärtiger Beschaffenheit der Daten würde aber ein solches Unternehmen noch gar keinen Erfolg haben können.

\par\clearpage
\SourceLeaf{173}\GaussVTheoryEarlyFolio{169}
\Article{36}
Ein anderer Theil unserer Theorie, über welchen ein Zweifel Statt finden kann, ist die Voraussetzung, dass die Agentien der erdmagnetischen Kraft ihren Sitz ausschliesslich im Innern der Erde haben.

Sollten die unmittelbaren Ursachen ganz oder zum Theil ausserhalb gesucht werden, so können wir. insofern wir bodenlose Phantasien ausschliessen und uns nur an wissenschaftlich bekanntes halten wollen, nur an galvanische Ströme denken. Die atmosphärische Luft ist kein Leiter solcher Ströme, der leere Raum auch nicht: unsre Kenntnisse verlassen uns also, wenn wir einen Träger für galvanische Ströme in den obern Regionen suchen. Allein die räthselhaften Erscheinungen des Nordlichts, bei welchem allem Anscheine nach Elektricität in Bewegung eine Hauptrolle spielt, verbieten uns, die Möglichkeit solcher Ströme bloss jener Unwissenheit wegen geradezu zu läugnen, und es bleibt jedenfalls interessant, zu untersuchen, wie die aus denselben hervorgehende magnetische Wirkung auf der Erdoberfläche sich gestalten würde.

\Article{37}
Nehmen wir also an, dass in einem die Erde gewölbartig oder schalenförmig einschliessenden Raume $S$ beharrliche galvanische Ströme Statt finden, und bezeichnen den ganzen von $S$ eingeschlossenen Raum mit $S'$, den ganzen äussern $S$ und $S'$ einschliessenden Raum mit $S''$. Wie nun auch jene galvanischen Ströme configurirt sein mögen, so lässt sich allemal anstatt derselben eine fingirte Vertheilung von magnetischen Flüssigkeiten und zwar innerhalb des Raumes $S$ substituiren, durch welche in dem ganzen übrigen Raume $S'$ und $S''$ genau dieselbe magnetische Wirkung ausgeübt wird, wie durch jene Ströme. Dieser wichtige schon im 3. Artikel erwähnte Satz gründet sich darauf, dass erstlich jene Ströme sich in eine unendliche Anzahl elementarer Ströme (d. i. solcher, die als linear betrachtet werden dürfen) zerlegen lassen; zweitens auf das bekannte, meines Wissens zuerst von \textsc{Ampère} nachgewiesene Theorem, dass an die Stelle eines jeden linearen eine beliebige Fläche begrenzenden Stromes eine Vertheilung der magnetischen Flüssigkeiten an beiden Seiten dieser Fläche in unmessbar kleinen Distanzen von derselben mit vorgedachter Wirkung substituirt werden kann; drittens auf die evidente Möglichkeit, für jede innerhalb $S$ liegende geschlossene Linie eine von ihr begrenzte Fläche anzugeben, die gleichfalls ganz innerhalb $S$ liegt.

\par\GaussVTheoryGathering{22}
\par\clearpage
\SourceLeaf{174}\GaussVTheoryEarlyFolio{170}
Bezeichnet man nun mit $-v$ das Aggregat aller Quotienten, die entstehen, wenn sämmtliche Elemente jenes fingirten magnetischen Fluidums mit der Entfernung von einem unbestimmten Punkte $O$ in $S'$ oder $S''$ dividirt werden, wobei, wie sich von selbst versteht, die Elemente des südlichen Fluidums als negativ betrachtet werden müssen, so drücken die partiellen Differentialquotienten von $v$ (ganz eben so wie in unsrer obigen Theorie die von $V$) die Componenten der in $O$ durch die galvanischen Ströme hervorgebrachten magnetischen Kraft aus.

\Article{38}
Obgleich die ausführliche Entwickelung der Theorie, aus welcher der im vorhergehenden Artikel gebrauchte Satz entlehnt ist, einer andern Gelegenheit vorbehalten bleiben muss, so verdient doch ein wichtiger dieselbe betreffender Punkt hier noch erwähnt zu werden. Wenn zwei \textit{verschiedene} Flächen $F$, $F'$ construirt werden, deren jede denselben linearischen Strom $G$ zur Begrenzung hat, und hier der Kürze wegen nur der einfachste Fall in Betrachtung gezogen wird, wo jene Flächen ausser der gemeinschaftlichen Begrenzungslinie keinen Punkt weiter gemein haben, so schliessen dieselben einen körperlichen Raum ein. Liegt nun $O$ ausserhalb dieses Raumes, so erhält man für denjenigen Bestandtheil von $v$, welcher sich auf $G$ bezieht, \textit{einerlei} Werth, man möge die magnetischen Fluida an $F$ oder an $F'$ vertheilen, und zwar ist derselbe äqual dem Producte aus der Intensität des galvanischen Stromes $G$ (mit schicklicher Einheit gemessen) in den körperlichen Winkel, dessen Spitze in $O$, und der von den aus $O$ nach den Punkten von $G$ gezogenen geraden Linien eingeschlossen ist, oder was dasselbe ist, in denjenigen Theil der mit dem Halbmesser 1 um $O$ beschriebenen Kugelfläche, der die gemeinschaftliche Projection sowohl von $F$ als von $F'$ ist. Liegt hingegen $O$ innerhalb des von $F$ und $F'$ eingeschlossenen Raumes, so sind zwar die beiden Werthe des in Rede stehenden Theils von $v$, je nachdem man die magnetischen Flüssigkeiten an $F$ oder an $F'$ austheilt, ungleich, weil ihnen verschiedene Theile der erwähnten Kugelfläche entsprechen, und zwar solche, die einander zur ganzen Kugelfläche ergänzen. Allein es müssen dann, weil die Richtung des galvanischen Stroms gegen $F$ und gegen $F'$ entgegengesetzte Lage hat, der Intensität des Stromes, bei der Multiplication in die Kugelflächenstücke, in den beiden Fällen entgegengesetzte Zeichen beigelegt werden. Die Folge davon ist, dass die algebraische Differenz zwischen beiden Werthen
\par\clearpage
\SourceLeaf{175}\GaussVTheoryEarlyFolio{171}
\noindent des fraglichen Theils von $v$ äqual wird dem Producte aus der Intensität des Stromes in die ganze Kugelfläche, oder in $4\pi$.

Man schliesst hieraus leicht, dass, wenn $O$ in $S''$ liegt, der Werth von $v$ von der Wahl der Verbindungsflächen ganz unabhängig bleibt, dass hingegen, wenn $O$ in $S'$ sich befindet, zwar der absolute Werth von $v$ von dieser Wahl abhängt, nicht aber die Differentiale von $v$.

Übrigens bedarf das hier berührte höchst fruchtbare Theorem, wonach in Beziehung auf die magnetische Wirkung eines linearen galvanischen Stromes das Product der Intensität desselben in das Stück der Kugelfläche, welches durch die Projection der Stromlinie, von $O$ aus, begrenzt wird, dieselbe Bedeutung hat, wie in Beziehung auf Anziehungs- oder Abstossungskräfte die durch den Abstand von $O$ dividirten Massentheile, in seiner Allgemeinheit noch mehrerer nähern Erläuterungen, die auf eine ausführliche Behandlung des Gegenstandes verspart werden müssen.

\Article{39}
Der Werth von $v$, welcher im Allgemeinen eine Function von $r$, $u$ und $\lambda$ ist, geht auf der Oberfläche der Erde in eine Function von $u$ und $\lambda$ allein über, und
\[
-\frac{\mathrm dv}{R\mathrm du},\qquad -\frac{\mathrm dv}{R\sin u\,\mathrm d\lambda}
\]
sind die horizontalen Componenten der aus den galvanischen Strömen daselbst hervorgehenden magnetischen Kraft, beziehungsweise nach Norden und Westen gerichtet. Es ist also offenbar, dass die merkwürdigen oben Art. 15 und 16 angeführten Sätze hier gleichfalls gelten. Allein mit der dritten Componente, der verticalen magnetischen Kraft, wird es, wenn die Agentien ihren Sitz oberhalb haben, eine etwas andere Bewandtniss haben, als wenn sie im Innern sich befinden. Um die aus jenen entspringende verticale Kraft zu ermitteln, muss zuerst $v$ als Function von $r$, $u$ und $\lambda$ zugleich betrachtet, nach $r$ differentiirt, und sodann $r=R$ substituirt werden. Allein für den innern Raum $S'$, welchem die Erdoberfläche angehört, kann $v$ nur in eine Reihe nach steigenden Potenzen von $r$ entwickelt werden. Setzen wir
\[
\frac vR=p^0+\frac rR\cdot p'+\frac{rr}{RR}\cdot p''+\frac{r^3}{R^3}\cdot p'''+\text{u. s. w.}
\]
so ist $p^0$ eine constante Grösse, nemlich der Werth von $\frac vR$ im Mittelpunkte der
\par\GaussVTheoryGathering{22\textsuperscript{*}}
\par\clearpage
\SourceLeaf{176}\GaussVTheoryEarlyFolio{172}
\noindent Erde; $p'$, $p''$, $p'''$ u. s. w. hingegen sind Functionen von $u$ und $\lambda$, die denselben partiellen Differentialgleichungen wie oben $P'$, $P''$, $P'''$ u. s. w. Genüge leisten. Hieraus folgt, auf ähnliche Art wie oben Art. 20, dass die Kenntniss des Werths von $v$ in jedem Punkt der Erdoberfläche hinreicht, um den allgemeinen für den ganzen Raum $S'$ gültigen Ausdruck daraus abzuleiten; dass man zur Kenntniss jenes Werths mit Ausnahme eines constanten Theils, oder was dasselbe ist, zur Kenntniss der Coëfficienten $p'$, $p''$, $p'''$ u. s. w. schon durch die Kenntniss der horizontalen Kräfte auf der Erdoberfläche gelangen kann; dass aber der Werth der verticalen Kraft auf derselben nicht
\[
=2p'+3p''+4p'''+\text{u. s. w.}
\]
ist (wie er sein würde, wenn die Kräfte vom Innern der Erde aus bewirkt werden), sondern
\[
=-p'-2p''-3p'''-\text{u. s. w.}
\]

Da nun unsere numerischen Elemente (Art. 26), unter Voraussetzung der erstern Formel bestimmt, eine schon sehr befriedigende Darstellung der Gesammtheit der Erscheinungen geben, während diese mit der zweiten Formel ganz und gar unverträglich sein würden, so ist die Unstatthaftigkeit der Hypothese, die die Ursachen des Erdmagnetismus in den Raum ausserhalb der Erde stellt, als erwiesen anzusehen.

\Article{40}
Indess darf hiemit die Möglichkeit, dass ein \textit{Theil} der erdmagnetischen Kraft, wenn auch nur ein vergleichungsweise sehr geringer, von oben her erzeugt werde, noch nicht als entschieden widerlegt betrachtet werden. Eine viel vollständigere und viel schärfere Kenntniss der Erscheinungen wird in Zukunft über diesen wichtigen Punkt der Theorie Belehrung geben. Wenn in der Voraussetzung gemischter Ursachen die Zeichen $V$, $P^0$, $P'$, $P''$ u. s. w., $v$, $p^0$, $p'$, $p''$ in derselben Bedeutung wie oben verstanden werden, so dass die erstern sich auf die aus dem Innern her, die letztern auf die von dem äussern Raume aus wirkenden Ursachen beziehen; wenn ferner
\[
V+v=W,\quad P^0+p^0=\Pi^0,\quad P'+p'=\Pi',\quad P''+p''=\Pi''\quad\text{u. s. w.}
\]
\par\clearpage
\SourceLeaf{177}\GaussVTheoryEarlyFolio{173}
\noindent gesetzt wird, so wird auf der Oberfläche der Erde
\[
\frac WR=\Pi^0+\Pi'+\Pi''\quad\text{u. s. w.}
\]
sein, wo $\Pi^{\mathrm n}$ derselben partiellen Differentialgleichung Genüge leistet, wie $P^{\mathrm n}$ (Art. 18), und die beiden Componenten der daselbst Statt findenden horizontalen magnetischen Kraft werden durch
\[
-\frac{\mathrm dW}{R\mathrm du},\qquad-\frac{\mathrm dW}{R\sin u\,\mathrm d\lambda}
\]
ausgedrückt werden. Es behalten also auch hier die Art. 15 und 16 angeführten Sätze ihre Gültigkeit, und man kann aus der blossen Kenntniss der horizontalen Kräfte die Grössen $\Pi'$, $\Pi''$, $\Pi'''$ u. s. w. bestimmen, aber daraus allein über das Vorhandensein gemischter Ursachen gar nichts schliessen. Wird aber die verticale Kraft für sich betrachtet, und in die Form
\[
Q^0+Q'+Q''+Q'''+\text{u. s. w.}
\]
gebracht, so dass $Q^{\mathrm n}$ der vorerwähnten partiellen Differentialgleichung Genüge leistet. so wird
\[
\begin{gathered}
Q^0=P^0,\quad Q'=2P'-p',\quad Q''=3P''-2p'',\quad Q'''=4P'''-3p'''
\end{gathered}
\]
u. s. w. sein, und folglich
\[
\begin{aligned}
3P'&=\Pi'+Q',&3p'&=2\Pi'-Q'\\
5P''&=2\Pi''+Q'',&5p''&=3\Pi''-Q''\\
7P'''&=3\Pi'''+Q''',&7p'''&=4\Pi'''-Q'''\quad\text{u. s. w.}
\end{aligned}
\]

Man erhält also durch die Combination der horizontalen Kräfte mit der verticalen das Mittel, $W$ in seine Bestandtheile $V$ und $v$ zu scheiden, und also zu erkennen, ob letzterm ein merklicher Werth beigelegt werden muss. Bloss den constanten Theil von $v$, nemlich $p^0$, lassen die Beobachtungen völlig unbestimmt, wovon der Grund aus dem 38. Art. von selbst klar ist.

Es erscheint daher, auch von diesem interessanten Gesichtspunkte aus, als wichtig, dass die horizontale magnetische Kraft für sich betrachtet werde, und wir sehen darin einen Grund mehr für die oben (Art. 21) empfohlenen Rücksichten.

\par\clearpage
\SourceLeaf{178}\GaussVTheoryEarlyFolio{174}
\Article{41}
Zu der im vorhergehenden Artikel angedeuteten Untersuchung wird es wahrscheinlich noch lange an zureichenden Daten fehlen. Es verdient aber bemerkt zu werden, dass die Variationen der magnetischen Kraft. wie sie sich gleichzeitig in den verschiedenen Punkten der Erdoberfläche manifestiren, eine ganz ähnliche Behandlung vertragen, wozu vielleicht schon weit früher nothdürftige Data zusammengebracht werden können: dies gilt sowohl von den regelmässigen nach Tages- und Jahreszeit wechselnden Änderungen, als von den unregelmässigen. Einigen allgemeinen Andeutungen, diese künftigen Untersuchungen betreffend, darf hier wohl noch ein Platz vergönnt sein.

Nachdem man die beobachteten gleichzeitigen Änderungen für jeden Ort in die Form von Änderungen der Componenten der magnetischen Kraft, $\Delta X$, $\Delta Y$, $\Delta Z$, gebracht hat, wird man zuvörderst zu untersuchen haben, ob die Änderungen der beiden horizontalen Componenten sich unserer Theorie gemäss verhalten, wonach $-\Delta X$ und $-\sin u.\Delta Y$ die Werthe der partiellen Differentialquotienten einer Function von $u$ und $\lambda$ nach diesen Veränderlichen sein müssen. Im bejahenden Fall wird man schliessen, dass die Ursachen entweder wirkliche galvanische Ströme sind, oder doch wenigstens auf gleiche Art wie diese, oder wie geschiedene magnetische Flüssigkeiten wirken. Im entgegengesetzten Falle würde erwiesen sein, dass die Ursachen keine galvanischen Ströme sein können. Man sieht, dass schon die Kenntniss solcher Veränderungen der horizontalen Kraft allein (in hinlänglicher Schärfe, Menge und Verbreitung) höchst wichtige Aufschlüsse geben kann. Ist man aber ausserdem noch im Besitz der gleichzeitigen Änderungen der verticalen Kraft, so wird, \textit{unter Voraussetzung jenes erstern Falles}, die Methode des vorhergehenden Artikels Auskunft darüber geben, ob die Ursachen oberhalb oder unterhalb der Erdoberfläche ihre Sitze haben; ja es wird dann, in sofern diese Sitze doch wahrscheinlich in einer vergleichungsweise gegen den ganzen Erdkörper wenig dicken Schicht enthalten sind, auch die Art ihrer Verbreitung wenigstens näherungsweise bestimmbar sein.

Was dagegen den zweiten, oben als möglich erwähnten Fall betrifft, so glaube ich zwar, denselben in Beziehung auf die regelmässigen von Tages- und Jahreszeit abhängenden Änderungen der erdmagnetischen Kraft für wenig wahrscheinlich halten zu dürfen, allein in Beziehung auf die unregelmässigen in kurzen Zeitfristen wechselnden Änderungen würde ich zur Zeit kaum wagen, in die-\par\clearpage
\SourceLeaf{179}\GaussVTheoryEarlyFolio{175}
\noindent ser Hinsicht eine Vermuthung auszusprechen. Sollten dieselben ihre Quelle in grossen Electricitätsbewegungen oberhalb der Atmosphäre haben, so würden diese schwerlich in die Kategorie galvanischer Ströme zu setzen sein. Denn wenn gleich alles dafür spricht, galvanischen Strom für Elektricität in Bewegung zu halten, so ist doch nicht jede Bewegung der Elektricität galvanischer Strom, sondern nur dann, wenn die Bewegung einen in sich selbst zurückkehrenden Kreislauf bildet. Da nun bloss unter dieser Bedingung die mehrmals erwähnte Substitution geschiedener magnetischer Flüssigkeiten anstatt des galvanischen Stromes verstattet ist, so würden in der erwähnten Hypothese unsre Relationen zwischen den Componenten nicht mehr zutreffen, d. i., der zweite Fall würde wirklich eintreten. Allein theils würde schon eine zur Gewissheit gebrachte Constatirung dieses wichtigen Umstandes an sich von grossem Interesse sein, theils würde es auch dann bei hinlänglich ausgebreiteten und zuverlässigen Beobachtungen nicht ausser unserm Bereich liegen, den Sitzen und dem Verhalten solcher Bewegungen auf die Spur zu kommen.

\begin{center}\large\bfseries NACHTRAG.\end{center}
In der Vergleichungstafel ist, nach dem Abdruck, bei zwei Örtern eine kleine Unrichtigkeit bemerkt, die bei Callao aus einer fehlerhaften Längenangabe in der angeführten Schrift, bei St. Helena durch einen Rechnungsfehler entstanden ist. Ich benutze diese Gelegenheit, um mit der Angabe der Resultate einer verbesserten Rechnung hier noch die Vergleichung der Theorie mit den Beobachtungen an acht andern Örtern zu verbinden, die seitdem zu meiner Kenntniss gekommen sind. [Die Berichtigungen sind bei dem Wiederabdruck berücksichtigt, auch ist zur leichtern Übersicht die Vergleichung der Beobachtungen an jenen acht Orten mit denen an den ursprünglich 91 Orten schon oben zusammengestellt.]
\par\clearpage
\SourceLeaf{180}\GaussVTheoryEarlyFolio{176}
Die Beobachtungen in Stockholm sind von \textsc{Rudberg}; Intensität und Inclination 1832, Declination 1833 (\textsc{Poggendorff}’s Annalen Band 37). In Brüssel sind die Beobachtungen vom Jahr 1832; für Declination und Inclination von \textsc{Quetelet} (Bulletins de l’Académie de Bruxelles T. VI), für Intensität von \textsc{Rudberg} (\textsc{Sabine}’s oben [S. 154] angeführte Schrift). Der gefälligen Mittheilung \textsc{Sabine}’s verdanke ich die Bestimmungen für die übrigen neuen Örter, so wie für Callao die Bestimmung der Intensität, und eine neuere Beobachtung der Inclination. Die Beobachtungen in Lerwick und Valentia sind 1838 vom Capitaine \textsc{James Ross} angestellt; die in Port Etches, Panama, und Oahu 1837 vom Capitaine \textsc{Belcher}. die in Callao 1838 von demselben; endlich in Montreal ist Inclination und Intensität 1838 vom Major \textsc{Estcourt} beobachtet, die Declination hingegen ist von 1834, und der Beobachter nicht genannt.

In Beziehung auf die Figurentafel, welche zur Versinnlichung der im 12. Artikel entwickelten Untersuchungen dient, ist hier noch zu bemerken, dass der geschickte Lithograph, Hr. \textsc{Rittmüller} daran einen Versuch gemacht hat, zugleich die ungleiche Intensität auszudrücken, und zwar auf eine doppelte Art, nemlich sowohl durch die verschiedene Stärke der Linien, als durch die ungleiche Schattirung der Zwischenräume.

Bei der verzögerten Vollendung des Drucks des gegenwärtigen Bandes ist es möglich geworden, demselben ausser der Karte für die Werthe von $V$ [s. Art. 30] noch zwei andere beizufügen. Die erste, welche die nach den Elementen oder aus den Tafeln, \textit{berechneten} Werthe der Declinationen darstellt, verdanken die Leser meinem verehrten Freunde, dem Mitherausgeber der \textit{Resultate}. Um die verwickelte Gestaltung des Systems der Linien gleicher Declinationen recht deutlich übersehen zu können, sind die Punkte, wo die Declination einen Maximumwerth hat, so wie diejenigen, wo zwei Linien gleicher Declination einander kreuzen (oder wo eine sich selbst kreuzt), mit besonderer Sorgfalt berechnet; Punkte der ersten Art finden sich zwei, Punkte der zweiten vier: der gemeinschaftliche Charakter solcher Punkte besteht darin, dass daselbst das erste Differential der Declination nach jeder Richtung verschwindet. Übrigens ist überflüssig zu bemerken, dass in solchen Gegenden, wo die Declinationen nach allen Seiten zu sich langsam ändern, wie im südlichen und südöstlichen Asien, geringe Abänderungen in den Werthen der Declinationen schon sehr grosse in der Gestaltung des Liniensystems hervorbringen können.

\clearpage
\SourceLeaf{181}\thispagestyle{empty}
\begin{center}
\textit{Fig 1}\par\medskip
\resizebox{.89\linewidth}{!}{

}
\end{center}
\noindent\textit{Gauss Werke Band V Seite 176}\par
\clearpage
\thispagestyle{empty}\SourceLeaf{182}\null
\clearpage
%
\clearpage
\GaussNewcommand{\GaussVTheoryFolio}[4][]{%
  \fancypagestyle{GaussVTheoryPrinted#2}{%
    \fancyhead{}%
    \fancyhead[C]{\parbox[c]{.8\headwidth}{\centering\small #4}}%
    \fancyhead[#3]{\small #2}%
    \fancyfoot[R]{\small #1\hspace*{.18\headwidth}}%
    \GaussNewcommand{\headrulewidth}{0pt}%
  }%
  \thispagestyle{GaussVTheoryPrinted#2}%
}
\SourceLeaf{183}
\GaussVTheoryFolio{177}{R}{DES ERDMAGNETISMUS.}
Ähnliches gilt in Beziehung auf die von Herrn Doctor \textsc{Goldschmidt} nach den Tafeln construirte Karte für die ganze Intensität, wobei sich zwei Maximumpunkte und ein Kreuzungspunkt in der nordlichen, und ein Maximumpunkt in der südlichen Hemisphäre, imgleichen zwei Minimumpunkte und zwei Kreuzungspunkte in der mittlern Zone ergeben haben.

An ähnlichen, auf die Theorie gegründeten, Karten für die Inclination, die horizontale Intensität, die drei Componenten der erdmagnetischen Kraft, und für diejenige Vertheilung der magnetischen Flüssigkeiten auf der Erdoberfläche. die als Stellvertreterin der wirklichen im Innern gelten kann [s. Art. 32], wird bereits egarbeitet, und wir hoffen, sie dem nächsten Bande der \textit{Resultate} beifügen zu können.

[Alle die hier genannten Karten so wie Tafeln für die von $5$ zu $5^0$ Breite und von $10$ zu $10^0$ Länge berechneten Werthe sowol der in Art. 27 mit $\dfrac VR$, $X$, $Y$, $Z$ bezeichneten Grössen, als auch der Declination, Inclination, der ganzen und der horizontalen Intensität sind unter dem Titel ‘\textit{Atlas des Erdmagnetismus nach den Elementen der Theorie entworfen}’ als Supplement zu den Resultaten aus den Beobachtungen des magnetischen Vereins. unter Mitwirkung von \textsc{C. W. B. Goldschmidt}, von \textsc{Carl Friedrich Gauss} und \textsc{Wilhelm Weber} in Leipzig 1840 herausgegeben. Da von diesem Atlas zur Zeit noch Exemplare in genügender Anzahl vorhanden sind, so ist dem gegenwärtigen Abdruck der allgemeinen Theorie des Erdmagnetismus nur die Karte für die Werthe von $\dfrac VR$ beigefügt.]

[Ausser den in der Abhandlung angegebenen Vergleichungen der Formeln mit den Beobachtungen an 99 Orten sind in den \textit{Resultaten} und in dem genannten \textit{Atlas} noch die hier zusammengestellten Vergleichungen für 44 andere Orte mitgetheilt.

Die Angaben für die Insel Zafarine, für Toulon und für den Ort unter $70^0\;53'$ N. Breite und $170^0$ Länge finden sich in dem Atlas.

Die übrigen Vergleichungen sind von \textsc{B. Goldschmidt} berechnet und von ihm in Bezug auf die Beobachtungen die weiter unten folgenden Nachweisungen in den \textit{Resultaten} für 1840 und 1841 angegeben:]
\clearpage
\SourceLeaf{184}
\GaussVTheoryFolio{178}{L}{ALLGEMEINE THEORIE}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
\GaussVTheoryTableFrame{%
\begin{tabular}{r|l||r|r||r|r|r}
\multicolumn{2}{r||}{}&\multicolumn{1}{c|}{\raisebox{-5pt}[0pt][0pt]{Breite}}&\multicolumn{1}{c||}{\raisebox{-5pt}[0pt][0pt]{Länge}}&\multicolumn{3}{c}{Declination}\\
\multicolumn{2}{r||}{}&&&Berechn.&Beobacht.&Untersch.\\\cline{3-7}
$1$&Auf dem Eise&$+70^0\;53'$&$170^0\;0'$&$-16^0\;47'$&$-18^0\;49'$&$+2^0\;2'$\\
$2$&Turuchansk&$65\;55$&$87\;33$&$-9\;19$&$-15\;0$&$+5\;41$\\
$3$&Drontheim&$63\;26$&$10\;24$&$+20\;17$&$+20\;0$&$+0\;17$\\
$4$&Viluisk&$62\;49$&$119\;27$&$+0\;37$&$+1\;52$&$-1\;15$\\
$5$&Bogoslowskoie&$59\;45$&$60\;7$&$-5\;38$&$-9\;9$&$+3\;31$\\
$6$&Fredriksvarn&$59\;0$&$10\;4$&$+20\;18$&&\\
$7$&Jeniseisk&$58\;27$&$92\;11$&$-6\;33$&$-6\;57$&$+0\;24$\\
$8$&Kodiack&$57\;20$&$207\;9$&$-24\;38$&$-26\;43$&$+2\;5$\\
$9$&Copenhagen&$55\;41$&$12\;34$&$+18\;37$&$+17\;40$&$+0\;57$\\
$10$&Altona&$53\;33$&$9\;56$&$+20\;28$&$+18\;43$&$+1\;45$\\[2pt]
$11$&Semipalatinsk&$50\;24$&$80\;21$&$-6\;50$&$-6\;43$&$-0\;7$\\
$12$&Kremsmünster&$48\;3$&$14\;8$&$+18\;26$&$+15\;46$&$+2\;40$\\
$13$&Baker’s Bay&$46\;17$&$235\;58$&$-20\;46$&$-19\;11$&$-1\;35$\\
$14$&Fort Vancouver&$45\;37$&$237\;24$&$-20\;8$&$-19\;22$&$-0\;46$\\
$15$&Toulon&$43\;6$&$5\;55$&$+22\;26$&$+19\;6$&$+3\;20$\\
$16$&Barcelona&$41\;25$&$2\;15$&$+23\;45$&&\\
$17$&Lissabon&$38\;43$&$350\;58$&$+26\;1$&&\\
$18$&Angra (Terceira)&$38\;39$&$332\;47$&$+25\;17$&$+24\;2$&$+1\;15$\\
$19$&Port Bodega&$38\;18$&$236\;58$&$-16\;41$&$-15\;20$&$-1\;21$\\
$20$&Messina&$38\;11$&$15\;34$&$+19\;16$&&\\[2pt]
$21$&Palermo&$38\;7$&$13\;21$&$+19\;29$&$+16\;3$&$+3\;26$\\
$22$&Algier&$36\;47$&$3\;4$&$+23\;18$&$+19\;25$&$+3\;53$\\
$23$&Monterey&$36\;36$&$238\;7$&$-15\;47$&$-14\;13$&$-1\;34$\\
$24$&Gibraltar&$36\;7$&$354\;41$&$+24\;54$&$+21\;40$&$+3\;14$\\
$25$&Zafarine (Ins.)&$35\;11$&$357\;34$&$+24\;35$&$+21\;7$&$+3.\;28$\\
$26$&Sta Barbara&$34\;24$&$240\;19$&$-14\;40$&$-13\;28$&$-1\;12$\\
$27$&San Pedro&$33\;43$&$241\;45$&$-14\;13$&$-13\;8$&$-1\;5$\\
$28$&San Diego&$32\;41$&$242\;47$&$-13\;42$&$-12\;21$&$-1\;21$\\
$29$&San Quentin&$30\;22$&$244\;2$&$-12\;53$&$-12\;6$&$-0\;47$\\
$30$&San Bartolomeo&$27\;40$&$245\;7$&$-12\;1$&$-10\;46$&$-1\;15$\\[2pt]
$31$&Magdalena Bay&$24\;38$&$247\;53$&$-11\;5$&$-9\;15$&$-1\;50$\\
$32$&Mazatlan&$23\;11$&$253\;36$&$-10\;15$&$-9\;24$&$-0\;51$\\
$33$&San Lucas Bay&$22\;52$&$250\;7$&$-10\;31$&$-8\;37$&$-1\;54$\\
$34$&San Blas&$21\;32$&$254\;44$&$-9\;55$&$-9\;0$&$-0\;55$\\
$35$&Socorro Insel&$18\;43$&$249\;6$&$-9\;55$&&\\
$36$&Clarion Insel&$18\;21$&$245\;19$&$-10\;0$&&\\
$37$&Acapulco&$16\;50$&$260\;5$&$-9\;3$&$-8\;23$&$-0\;40$\\
$38$&Trevandrum&$8\;31$&$77\;0$&$-3\;14$&$-0\;44$&$-2\;30$\\
$39$&Cocos Insel&$+5\;53$&$272\;58$&$-8\;11$&$-8\;24$&$+0\;13$\\
$40$&Puna Insel&$-2\;47$&$280\;5$&$-8\;23$&$-8\;56$&$+0\;33$\\[2pt]
$41$&Martins Insel&$-8\;56$&$220\;20$&$-5\;27$&&\\
$42$&Bow Insel&$-18\;5$&$219\;7$&$-5\;21$&&\\
$43$&Rio Grande&$-32\;2$&$307\;40$&$-7\;29$&&\\
$44$&&$-67\;4$&$147\;30$&$+6\;20$&$-12\;35$&$+18\;55$\\[2pt]
$14$&Sitka&$+57\;3$&$224\;35$&$-28\;45$&$-29\;32$&$+0\;47$\\
$62$&San Francisco&$+37\;49$&$237\;35$&$-16\;22$&$-15\;20$&$-1\;2$\\
$62^{*}$&Oahu&$+21\;17$&$202\;0$&$-12\;19$&$-10\;40$&$-1\;39$\\
$72$&Otaheite&$-17\;29$&$210\;30$&$-5\;45$&$-6\;30$&$+0\;45$\\
\end{tabular}
}
\end{center}
\endgroup
\clearpage
\SourceLeaf{185}
\GaussVTheoryFolio[23\textsuperscript{*}]{179}{R}{DES ERDMAGNETISMUS.}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
\GaussVTheoryTableFrame{%
\begin{tabular}{r||r|r|r||r|r|r}
&\multicolumn{3}{c||}{Inclination}&\multicolumn{3}{c}{Intensität}\\
&Berechn.&Beobacht.&Untersch.&Berechn.&Beobacht.&Untersch.\\\cline{2-7}
$1$&$+79^0\;27'$&$+81^0\;9'$&$-1^0\;42'$&$1.675$&&\\
$2$&$77\;20$&$77\;46$&$-0\;26$&$1.662$&$1.678$&$-0.016$\\
$3$&$74\;7$&$74\;12$&$-0\;5$&$1.483$&$1.415$&$+0.068$\\
$4$&$75\;44$&$76\;46$&$-1\;2$&$1.675$&$1.765$&$-0.090$\\
$5$&$70\;45$&$71\;36$&$-0\;51$&$1.556$&$1.524$&$+0.032$\\
$6$&$71\;37$&$72\;1$&$-0\;24$&$1.450$&$1.436$&$+0.014$\\
$7$&$72\;33$&$73\;24$&$-0\;51$&$1.647$&$1.674$&$-0.027$\\
$8$&$73\;22$&$72\;43$&$+0\;39$&$1.638$&$1.603$&$+0.035$\\
$9$&$68\;52$&$70\;0$&$-1\;8$&$1.419$&$1.372$&$+0.047$\\
$10$&$68\;9$&$69\;2$&$-0\;53$&$1.405$&$1.357$&$+0.048$\\[2pt]
$11$&$64\;44$&$65\;18$&$-0\;34$&$1.551$&$1.560$&$-0.009$\\
$12$&$63\;8$&$64\;34$&$-1\;26$&$1.348$&$1.339$&$+0.009$\\
$13$&$71\;12$&$69\;27$&$+1\;45$&$1.675$&$1.643$&$+0.032$\\
$14$&$70\;56$&$69\;22$&$+1\;34$&$1.676$&$1.657$&$+0.019$\\
$15$&$61\;15$&$62\;58$&$-1\;43$&$1.320$&&\\
$16$&$61\;12$&$62\;15$&$-1\;3$&$1.324$&$1.288$&$+0.036$\\
$17$&$63\;0$&$61\;58$&$+1\;2$&$1.352$&$1.299$&$+0.053$\\
$18$&$68\;34$&$66\;50$&$+1\;44$&$1.469$&$1.449$&$+0.020$\\
$19$&$64\;28$&$62\;53$&$+1\;35$&$1.588$&$1.563$&$+0.025$\\
$20$&$54\;12$&$56\;10$&$-1\;58$&$1.219$&$1.232$&$-0.013$\\[2pt]
$21$&$53\;54$&$57\;16$&$-3\;22$&$1.242$&$1.274$&$-0.032$\\
$22$&$56\;52$&$57\;43$&$-0\;51$&$1.267$&$1.272$&$-0.005$\\
$23$&$63\;10$&$61\;4$&$+2\;6$&$1.579$&$1.531$&$+0.048$\\
$24$&$59\;35$&$59\;40$&$-0\;5$&$1.307$&$1.297$&$+0.010$\\
$25$&$57\;32$&$58\;34$&$-1\;2$&$1.283$&&\\
$26$&$61\;23$&$58\;54$&$+2\;29$&$1.559$&$1.501$&$+0.058$\\
$27$&$60\;56$&$58\;21$&$+2\;35$&$1.556$&$1.480$&$+0.076$\\
$28$&$60\;7$&$57\;6$&$+3\;1$&$1.547$&$1.482$&$+0.065$\\
$29$&$57\;42$&$54\;30$&$+3\;12$&$1.514$&$1.461$&$+0.053$\\
$30$&$54\;43$&$51\;41$&$+3\;2$&$1.475$&$1.432$&$+0.043$\\[2pt]
$31$&$51\;24$&$46\;34$&$+4\;50$&$1.434$&$1.362$&$+0.072$\\
$32$&$50\;35$&$46\;38$&$+3\;57$&$1.429$&$1.370$&$+0.059$\\
$33$&$49\;26$&$45\;39$&$+3\;47$&$1.411$&$1.359$&$+0.052$\\
$34$&$48\;35$&$44\;33$&$+4\;2$&$1.405$&$1.362$&$+0.043$\\
$35$&$43\;11$&$40\;44$&$+2\;27$&$1.331$&$1.307$&$+0.024$\\
$36$&$41\;50$&$37\;3$&$+4\;47$&$1.310$&$1.222$&$+0.088$\\
$37$&$+42\;50$&$+37\;57$&$+4\;53$&$1.335$&$1.316$&$+0.019$\\
$38$&$-7\;15$&$-2\;50$&$-4\;25$&$1.014$&$1.012$&$+0.002$\\
$39$&$+27\;46$&$+22\;56$&$+4\;50$&$1.172$&$1.125$&$+0.047$\\
$40$&$+13\;23$&$+9\;8$&$+4\;15$&$1.062$&$1.024$&$+0.038$\\[2pt]
$41$&$-12\;44$&$-14\;6$&$+1\;22$&$1.026$&$1.024$&$+0.002$\\
$42$&$-28\;46$&$-30\;16$&$+1\;30$&$1.125$&$1.123$&$+0.002$\\
$43$&$-33\;14$&$-30\;4$&$-3\;10$&$0.997$&$0.967$&$+0.030$\\
$44$&$-85\;59$&$-87\;30$&$+1\;31$&$2.248$&&\\[2pt]
$14$&$+76\;30$&$+75\;49$&$+0\;41$&$1.697$&$1.704$&$-0.007$\\
$62$&$+64\;14$&$+62\;6$&$+2\;8$&$1.592$&$1.540$&$+0.052$\\
$62^{*}$&$+37\;36$&$+41\;17$&$-3\;41$&$1.125$&$1.134$&$-0.009$\\
$72$&$-27\;26$&$-30\;18$&$+2\;52$&$1.113$&$1.133$&$-0.020$\\
\end{tabular}
}
\end{center}
\endgroup
\clearpage
\SourceLeaf{186}
\GaussVTheoryFolio{180}{L}{ALLGEMEINE THEORIE DES ERDMAGNETISMUS.}
\{Die Beobachtungen in Palermo sind von Dr. \textsc{Sartorius von Waltershausen} und Prof. \textsc{Listing} zu Ende des Jahres 1835 angestellt.

Die Bestimmungen in Gibraltar wie die Inclination und Intensität in Algier sind 1840 auf einer Expedition der Norwegischen Corvette Ornen von den Capitains \textsc{Konow} und \textsc{Valeur} ausgeführt und uns von Herrn Professor \textsc{Hansteen} mitgetheilt. Die Declination in Algier ist im Jahre 1832 bestimmt und der Description nautique des côtes de l’Algérie par \textsc{Bérard} (Paris 1839) entlehnt.

Die Beobachtung in $67^0\;4'$ südlicher Breite ist 1840 vom amerikanischen Flottencapitain \textsc{Wilkes} angestellt und in den Blättern für literarische Unterhaltung 1841 Nr. 6 mitgetheilt.

Die Beobachtungen in Kodiack, Baker’s Bay, Fort Vancouver, Bodega, Monterey, Sta Barbara, San Pedro, San Diego, San Quentin, San Bartolomeo, Magdalena Bay, Mazatlan, San Lucas Bay, San Blas, Acapulco, Cocos Insel, Puna Insel, sind vom Capitaine \textsc{Belcher} in den Jahren 1837—1840 ausgeführt, und von \textsc{Sabine} in einer der königlichen Societät zu London vor\-gelegten Abhandlung \textit{Contributions to terrestical Magnetism} veröffentlicht. Auf Socorro, Clarion, Martins und Bow Island sind die Declinationen ebenfalls bestimmt, aber in der \textsc{Sabine}’schen Abhandlung noch nicht mitgetheilt. Um die Unsicherheit zu heben, welche noch rücksichtlich der Intensität auf Otaheite Statt fand, richtete \textsc{Belcher} seine Rückreise über Otaheite und bestimmte durch vielfache Beobachtungen die Elemente auf Point Venus. Ausser diesem Orte sind auch Sitka, San Francisco, Oahu, wo \textsc{Belcher} neue Beobachtungen angestellt, schon nach andern Beobachtungen in der ersten Vergleichungstafel aufgenommen.

Die Elemente von Kremsmünster sind von Herrn Professor \textsc{Koller} bestimmt. Die Beobachtungen in Trevandrum, vom Director des dortigen magnetischen Observatoriums Herrn \textsc{Caldecott} angestellt, sind in einer kleinen Brochüre von \textsc{Sabine} \textit{Observations made at the magnetic observatories of Toronto, Trevandrum and St. Helena during a remarkable magnetic disturbance on the 25th and 26th Sept.} 1841 angeführt.

Die Mittheilung der Beobachtungen in Turuchansk, Drontheim, Viluisk. Bogoslowskoie, Fredriksvarn, Jeniseisk, Copenhagen, Altona, Semipalatinsk, Barcelona, Lissabon, Angra, Messina, Rio Grande verdanke ich der Güte des Herrn Professor \textsc{Hansteen}.\}\par
\medskip
\noindent\makebox[\linewidth]{\rule{.255\linewidth}{.35pt}}\par
\clearpage
\thispagestyle{empty}\SourceLeaf{187}
\pdfbookmark[1]{Hülfstafeln zur Berechnung der Richtung und Stärke der magnetischen Kräfte}{orig-erdmagnetismus-huelfstafeln}
\begin{center}
\vspace*{1in}
{\Large\textls[170]{HÜLFSTAFELN}\par}
\bigskip
ZUR BERECHNUNG\par
\bigskip
{\large DER RICHTUNG UND STÄRKE\par}
\bigskip
{\LARGE\textls[120]{DER MAGNETISCHEN KRÄFTE}\par}
\bigskip
AUF DER OBERFLÄCHE DER ERDE\par
\bigskip
{\large AUS DEN ELEMENTEN DER THEORIE.\par}
\end{center}
\clearpage
\SourceLeaf{188}
\GaussVTheoryFolio{182}{L}{ALLGEMEINE THEORIE}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
\GaussVTheoryTableFrame{%
\begin{tabular}{@{}c@{}}
TAFEL ZUR BERECHNUNG DER WERTHE VON $X$.\\[4pt]
\begin{tabular}{r|r|r|r|r|r|r|r|r}
\hline
$\varphi$&$a^0$&$A'$&$\log a'$&$A''$&$\log a''$&$A'''$&$\log a'''$&\shortstack{$A''''=142^0\;26'$\\$\log a''''$}\\\hline
$+90^0$&$+0.0$&$292^0\;9'$&$2.07430$&$347^0\;16'$&$-\infty$&$221^0\;48'$&$-\infty$&$-\infty$\\
$89$&$10.3$&$292\;4$&$2.07444$&$347\;15$&$0.60246$&$221\;48$&$8.41399$&$6.04417$\\
$88$&$20.5$&$291\;50$&$2.07488$&$347\;13$&$0.90273$&$221\;50$&$9.01555$&$6.94686$\\
$87$&$30.8$&$291\;26$&$2.07563$&$347\;8$&$1.07753$&$221\;52$&$9.36689$&$7.47447$\\
$86$&$41.2$&$290\;52$&$2.07669$&$347\;2$&$1.20066$&$221\;54$&$9.61559$&$7.84836$\\[2pt]
$85$&$51.6$&$290\;10$&$2.07811$&$346\;54$&$1.29525$&$221\;58$&$9.80790$&$8.13790$\\
$84$&$62.1$&$289\;19$&$2.07990$&$346\;44$&$1.37159$&$222\;2$&$9.96441$&$8.37399$\\
$83$&$72.8$&$288\;20$&$2.08211$&$346\;32$&$1.43517$&$222\;8$&$0.09612$&$8.57310$\\
$82$&$83.5$&$287\;14$&$2.08477$&$346\;19$&$1.48927$&$222\;14$&$0.20957$&$8.74509$\\
$81$&$94.3$&$286\;0$&$2.08791$&$346\;3$&$1.53601$&$222\;21$&$0.30901$&$8.89629$\\[2pt]
$80$&$105.3$&$284\;41$&$2.09156$&$345\;45$&$1.57682$&$222\;29$&$0.39732$&$9.03103$\\
$79$&$116.5$&$283\;16$&$2.09573$&$345\;25$&$1.61273$&$222\;37$&$0.47655$&$9.15241$\\
$78$&$127.8$&$281\;46$&$2.10046$&$345\;3$&$1.64451$&$222\;47$&$0.54824$&$9.26271$\\
$77$&$139.3$&$280\;13$&$2.10574$&$344\;39$&$1.67272$&$222\;57$&$0.61353$&$9.36366$\\
$76$&$151.0$&$278\;37$&$2.11157$&$344\;13$&$1.69780$&$223\;9$&$0.67331$&$9.45660$\\[2pt]
$75$&$162.9$&$276\;59$&$2.11794$&$343\;43$&$1.72012$&$223\;21$&$0.72831$&$9.54260$\\
$74$&$175.0$&$275\;20$&$2.12481$&$343\;12$&$1.73995$&$223\;34$&$0.77908$&$9.62252$\\
$73$&$187.4$&$273\;41$&$2.13215$&$342\;38$&$1.75753$&$223\;49$&$0.82611$&$9.69707$\\
$72$&$199.9$&$272\;3$&$2.13991$&$342\;1$&$1.77302$&$224\;4$&$0.86977$&$9.76682$\\
$71$&$212.6$&$270\;25$&$2.14803$&$341\;20$&$1.78662$&$224\;20$&$0.91040$&$9.83226$\\[2pt]
$70$&$225.6$&$268\;50$&$2.15646$&$340\;37$&$1.79844$&$224\;38$&$0.94825$&$9.89381$\\
$69$&$238.9$&$267\;17$&$2.16512$&$339\;51$&$1.80866$&$224\;56$&$0.98357$&$9.95181$\\
$68$&$252.3$&$265\;46$&$2.17394$&$339\;1$&$1.81720$&$225\;16$&$1.01656$&$0.00656$\\
$67$&$266.0$&$264\;19$&$2.18288$&$338\;7$&$1.82433$&$225\;37$&$1.04739$&$0.05833$\\
$66$&$279.9$&$262\;56$&$2.19183$&$337\;9$&$1.83005$&$225\;59$&$1.07620$&$0.10734$\\[2pt]
$65$&$294.0$&$261\;36$&$2.20074$&$336\;6$&$1.83444$&$226\;22$&$1.10314$&$0.15379$\\
$64$&$308.3$&$260\;19$&$2.20954$&$334\;59$&$1.83756$&$226\;47$&$1.12831$&$0.19786$\\
$63$&$322.8$&$259\;7$&$2.21816$&$333\;48$&$1.83947$&$227\;13$&$1.15183$&$0.23969$\\
$62$&$337.6$&$257\;58$&$2.22656$&$332\;30$&$1.84022$&$227\;40$&$1.17377$&$0.27943$\\
$61$&$352.5$&$256\;53$&$2.23468$&$331\;7$&$1.83986$&$228\;9$&$1.19422$&$0.31720$\\[2pt]
$60$&$367.6$&$255\;52$&$2.24246$&$329\;38$&$1.83845$&$228\;39$&$1.21325$&$0.35311$\\
$59$&$382.9$&$254\;55$&$2.24986$&$328\;3$&$1.83604$&$229\;11$&$1.23093$&$0.38725$\\
$58$&$398.3$&$254\;1$&$2.25686$&$326\;20$&$1.83270$&$229\;45$&$1.24732$&$0.41972$\\
$57$&$413.9$&$253\;11$&$2.26339$&$324\;29$&$1.82850$&$230\;21$&$1.26246$&$0.45059$\\
$56$&$429.6$&$252\;24$&$2.26944$&$322\;30$&$1.82350$&$230\;58$&$1.27641$&$0.47993$\\[2pt]
$55$&$445.4$&$251\;40$&$2.27497$&$320\;23$&$1.81779$&$231\;37$&$1.28922$&$0.50781$\\
$54$&$461.3$&$250\;59$&$2.27996$&$318\;6$&$1.81148$&$232\;19$&$1.30091$&$0.53428$\\
$53$&$477.2$&$250\;21$&$2.28439$&$315\;39$&$1.80465$&$233\;2$&$1.31152$&$0.55941$\\
$52$&$493.3$&$249\;46$&$2.28822$&$313\;2$&$1.79747$&$233\;48$&$1.32110$&$0.58323$\\
$51$&$509.3$&$249\;13$&$2.29145$&$310\;14$&$1.79005$&$234\;36$&$1.32967$&$0.60579$\\[2pt]
$50$&$525.4$&$248\;43$&$2.29406$&$307\;14$&$1.78257$&$235\;26$&$1.33726$&$0.62713$\\
$49$&$541.4$&$248\;15$&$2.29603$&$304\;4$&$1.77522$&$236\;19$&$1.34390$&$0.64728$\\
$48$&$557.4$&$247\;49$&$2.29734$&$300\;42$&$1.76818$&$237\;15$&$1.34960$&$0.66628$\\
$47$&$573.4$&$247\;25$&$2.29799$&$297\;8$&$1.76168$&$238\;14$&$1.35441$&$0.68415$\\
$46$&$589.2$&$247\;3$&$2.29796$&$293\;25$&$1.75593$&$239\;16$&$1.35835$&$0.70092$\\[2pt]
$45$&$605.0$&$246\;43$&$2.29724$&$289\;31$&$1.75115$&$240\;21$&$1.36143$&$0.71661$\\
\end{tabular}
\end{tabular}%
}
\end{center}
\endgroup
\clearpage
\SourceLeaf{189}
\GaussVTheoryFolio{183}{R}{DES ERDMAGNETISMUS.}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
\GaussVTheoryTableFrame{%
\begin{tabular}{@{}c@{}}
TAFEL ZUR BERECHNUNG DER WERTHE VON $X$.\\[4pt]
\begin{tabular}{r|r|r|r|r|r|r|r|r}
\hline
$\varphi$&$a^0$&$A'$&$\log a'$&$A''$&$\log a''$&$A'''$&$\log a'''$&\shortstack{$A''''=142^0\;26'$\\$\log a''''$}\\\hline
$+45^0$&$+605.0$&$246^0\;43'$&$2.29724$&$289^0\;31'$&$1.75115$&$240^0\;21'$&$1.36143$&$0.71661$\\
$44$&$620.7$&$246\;24$&$2.29581$&$285\;30$&$1.74752$&$241\;30$&$1.36369$&$0.73124$\\
$43$&$636.2$&$246\;6$&$2.29367$&$281\;22$&$1.74521$&$242\;43$&$1.36514$&$0.74483$\\
$42$&$651.5$&$245\;49$&$2.29080$&$277\;9$&$1.74436$&$243\;59$&$1.36581$&$0.75740$\\
$41$&$666.6$&$245\;34$&$2.28719$&$272\;54$&$1.74504$&$245\;19$&$1.36574$&$0.76895$\\[2pt]
$40$&$681.5$&$245\;19$&$2.28282$&$268\;38$&$1.74726$&$246\;44$&$1.36494$&$0.77950$\\
$39$&$696.2$&$245\;5$&$2.27770$&$264\;24$&$1.75098$&$248\;13$&$1.36344$&$0.78905$\\
$38$&$710.6$&$244\;52$&$2.27179$&$260\;15$&$1.75611$&$249\;47$&$1.36129$&$0.79761$\\
$37$&$724.7$&$244\;39$&$2.26510$&$256\;10$&$1.76251$&$251\;26$&$1.35850$&$0.80518$\\
$36$&$738.5$&$244\;25$&$2.25760$&$252\;13$&$1.77000$&$253\;11$&$1.35513$&$0.81176$\\[2pt]
$35$&$752.0$&$244\;12$&$2.24928$&$248\;23$&$1.77838$&$255\;1$&$1.35122$&$0.81735$\\
$34$&$765.2$&$243\;58$&$2.24012$&$244\;43$&$1.78746$&$256\;57$&$1.34681$&$0.82195$\\
$33$&$777.9$&$243\;44$&$2.23010$&$241\;11$&$1.79704$&$258\;59$&$1.34196$&$0.82555$\\
$32$&$790.3$&$243\;28$&$2.21920$&$237\;49$&$1.80692$&$261\;8$&$1.33672$&$0.82814$\\
$31$&$802.3$&$243\;10$&$2.20742$&$234\;36$&$1.81694$&$263\;23$&$1.33116$&$0.82970$\\[2pt]
$30$&$813.9$&$242\;51$&$2.19471$&$231\;32$&$1.82693$&$265\;45$&$1.32535$&$0.83023$\\
$29$&$825.0$&$242\;30$&$2.18107$&$228\;35$&$1.83676$&$268\;13$&$1.31937$&$0.82970$\\
$28$&$835.7$&$242\;5$&$2.16647$&$225\;47$&$1.84632$&$270\;49$&$1.31330$&$0.82808$\\
$27$&$845.9$&$241\;37$&$2.15089$&$223\;6$&$1.85551$&$273\;31$&$1.30722$&$0.82536$\\
$26$&$855.7$&$241\;4$&$2.13431$&$220\;31$&$1.86425$&$276\;21$&$1.30123$&$0.82149$\\[2pt]
$25$&$864.9$&$240\;26$&$2.11671$&$218\;2$&$1.87248$&$279\;17$&$1.29542$&$0.81644$\\
$24$&$873.7$&$239\;41$&$2.09807$&$215\;38$&$1.88014$&$282\;19$&$1.28988$&$0.81017$\\
$23$&$882.0$&$238\;49$&$2.07839$&$213\;18$&$1.88721$&$285\;28$&$1.28470$&$0.80263$\\
$22$&$889.8$&$237\;49$&$2.05768$&$211\;3$&$1.89364$&$288\;42$&$1.27997$&$0.79374$\\
$21$&$897.0$&$236\;37$&$2.03595$&$208\;51$&$1.89942$&$292\;1$&$1.27576$&$0.78345$\\[2pt]
$20$&$903.8$&$235\;13$&$2.01326$&$206\;42$&$1.90455$&$295\;24$&$1.27214$&$0.77168$\\
$19$&$910.0$&$233\;35$&$1.98970$&$204\;35$&$1.90900$&$298\;50$&$1.26916$&$0.75832$\\
$18$&$915.8$&$231\;39$&$1.96540$&$202\;30$&$1.91277$&$302\;19$&$1.26686$&$0.74327$\\
$17$&$921.0$&$229\;23$&$1.94057$&$200\;26$&$1.91588$&$305\;50$&$1.26524$&$0.72639$\\
$16$&$925.7$&$226\;45$&$1.91553$&$198\;23$&$1.91832$&$309\;21$&$1.26430$&$0.70753$\\[2pt]
$15$&$929.8$&$223\;41$&$1.89072$&$196\;21$&$1.92011$&$312\;52$&$1.26403$&$0.68650$\\
$14$&$933.5$&$220\;9$&$1.86675$&$194\;18$&$1.92126$&$316\;22$&$1.26438$&$0.66306$\\
$13$&$936.7$&$216\;7$&$1.84438$&$192\;15$&$1.92179$&$319\;51$&$1.26530$&$0.63693$\\
$12$&$939.4$&$211\;35$&$1.82457$&$190\;12$&$1.92170$&$323\;17$&$1.26672$&$0.60776$\\
$11$&$941.6$&$206\;34$&$1.80835$&$188\;7$&$1.92104$&$326\;41$&$1.26859$&$0.57511$\\[2pt]
$10$&$943.3$&$201\;12$&$1.79678$&$186\;1$&$1.91982$&$330\;1$&$1.27080$&$0.53839$\\
$9$&$944.6$&$195\;33$&$1.79064$&$183\;53$&$1.91806$&$333\;19$&$1.27328$&$0.49686$\\
$8$&$945.4$&$189\;50$&$1.79046$&$181\;43$&$1.91581$&$336\;32$&$1.27595$&$0.44948$\\
$7$&$945.7$&$184\;15$&$1.79621$&$179\;31$&$1.91309$&$339\;43$&$1.27873$&$0.39482$\\
$6$&$945.7$&$178\;56$&$1.80737$&$177\;16$&$1.90995$&$342\;49$&$1.28156$&$0.33075$\\[2pt]
$5$&$945.2$&$174\;3$&$1.82310$&$174\;59$&$1.90641$&$345\;53$&$1.28435$&$0.25400$\\
$4$&$944.3$&$169\;39$&$1.84235$&$172\;38$&$1.90253$&$348\;54$&$1.28706$&$0.15908$\\
$3$&$943.0$&$165\;47$&$1.86409$&$170\;15$&$1.89835$&$351\;51$&$1.28963$&$0.03568$\\
$2$&$941.4$&$162\;26$&$1.88741$&$167\;48$&$1.89392$&$354\;47$&$1.29201$&$9.86069$\\
$1$&$939.4$&$159\;34$&$1.91156$&$165\;17$&$1.88929$&$357\;40$&$1.29418$&$9.56033$\\[2pt]
$0$&$937.1$&$157\;9$&$1.93596$&$162\;43$&$1.88452$&$0\;31$&$1.29611$&$-\infty$\\
\end{tabular}
\end{tabular}%
}
\end{center}
\endgroup
\clearpage
\SourceLeaf{190}
\GaussVTheoryFolio{184}{L}{ALLGEMEINE THEORIE}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
\GaussVTheoryTableFrame{%
\begin{tabular}{@{}c@{}}
TAFEL ZUR BERECHNUNG DER WERTHE VON $X$.\\[4pt]
\begin{tabular}{r|r|r|r|r|r|r|r|r}
\hline
$\varphi$&$a^0$&$A'$&$\log a'$&$A''$&$\log a''$&$A'''$&$\log a'''$&\shortstack{$A''''=322^0\;26'$\\$\log a''''$}\\\hline
$0^0$&$+937.1$&$157^0\;9'$&$1.93596$&$162^0\;43'$&$1.88452$&$0^0\;31'$&$1.29611$&$-\infty$\\
$-1$&$934.5$&$155\;7$&$1.96018$&$160\;6$&$1.87966$&$3\;21$&$1.29778$&$9.56033$\\
$2$&$931.5$&$153\;26$&$1.98393$&$157\;25$&$1.87476$&$6\;10$&$1.29918$&$9.86069$\\
$3$&$928.3$&$152\;3$&$2.00702$&$154\;41$&$1.86989$&$8\;58$&$1.30030$&$0.03568$\\
$4$&$924.8$&$150\;55$&$2.02930$&$151\;54$&$1.86509$&$11\;46$&$1.30115$&$0.15908$\\[2pt]
$5$&$921.0$&$150\;0$&$2.05070$&$149\;4$&$1.86042$&$14\;34$&$1.30175$&$0.25400$\\
$6$&$917,0$&$149\;16$&$2.07116$&$146\;11$&$1.85592$&$17\;22$&$1.30211$&$0.33075$\\
$7$&$912.8$&$148\;41$&$2.09068$&$143\;17$&$1.85164$&$20\;11$&$1.30226$&$0.39482$\\
$8$&$908.4$&$148\;14$&$2.10923$&$140\;20$&$1.84762$&$23\;0$&$1.30223$&$0.44948$\\
$9$&$903.8$&$147\;54$&$2.12683$&$137\;22$&$1.84388$&$25\;51$&$1.30205$&$0.49686$\\[2pt]
$10$&$899.1$&$147\;39$&$2.14348$&$134\;23$&$1.84045$&$28\;43$&$1.30176$&$0.53839$\\
$11$&$894.1$&$147\;28$&$2.15919$&$131\;23$&$1.83733$&$31\;36$&$1.30140$&$0.57511$\\
$12$&$889.1$&$147\;22$&$2.17398$&$128\;24$&$1.83452$&$34\;30$&$1.30103$&$0.60776$\\
$13$&$883.9$&$147\;18$&$2.18785$&$125\;25$&$1.83203$&$37\;26$&$1.30068$&$0.63693$\\
$14$&$878.6$&$147\;16$&$2.20083$&$122\;27$&$1.82983$&$40\;23$&$1.30041$&$0.66306$\\[2pt]
$15$&$873.2$&$147\;16$&$2.21292$&$119\;31$&$1.82790$&$43\;21$&$1.30025$&$0.68650$\\
$16$&$867.7$&$147\;18$&$2.22413$&$116\;36$&$1.82621$&$46\;20$&$1.30026$&$0.70753$\\
$17$&$862.1$&$147\;19$&$2.23446$&$113\;44$&$1.82470$&$49\;19$&$1.30047$&$0.72639$\\
$18$&$856.4$&$147\;22$&$2.24391$&$110\;54$&$1.82335$&$52\;19$&$1.30091$&$0.74327$\\
$19$&$850.7$&$147\;24$&$2.25250$&$108\;7$&$1.82211$&$55\;18$&$1.30160$&$0.75832$\\[2pt]
$20$&$844.9$&$147\;25$&$2.26022$&$105\;23$&$1.82091$&$58\;16$&$1.30258$&$0.77168$\\
$21$&$839.1$&$147\;26$&$2.26706$&$102\;43$&$1.81971$&$61\;14$&$1.30384$&$0.78345$\\
$22$&$833.2$&$147\;25$&$2.27302$&$100\;5$&$1.81846$&$64\;9$&$1.30539$&$0.79374$\\
$23$&$827.3$&$147\;23$&$2.27809$&$97\;30$&$1.81710$&$67\;3$&$1.30722$&$0.80263$\\
$24$&$821.4$&$147\;19$&$2.28227$&$94\;59$&$1.81560$&$69\;54$&$1.30931$&$0.81017$\\[2pt]
$25$&$815.4$&$147\;13$&$2.28554$&$92\;31$&$1.81388$&$72\;42$&$1.31164$&$0.81644$\\
$26$&$809.3$&$147\;4$&$2.28790$&$90\;5$&$1.81193$&$75\;27$&$1.31417$&$0.82149$\\
$27$&$803.2$&$146\;52$&$2.28932$&$87\;43$&$1.80968$&$78\;8$&$1.31685$&$0.82536$\\
$28$&$797.1$&$146\;37$&$2.28978$&$85\;23$&$1.80711$&$80\;45$&$1.31964$&$0.82808$\\
$29$&$790.9$&$146\;18$&$2,28928$&$83\;5$&$1.80419$&$83\;17$&$1.32249$&$0.82970$\\[2pt]
$30$&$784.7$&$145\;55$&$2.28780$&$80\;50$&$1.80087$&$85\;45$&$1.32535$&$0.83023$\\
$31$&$778.5$&$145\;27$&$2.28530$&$78\;36$&$1.79714$&$88\;7$&$1.32816$&$0.82970$\\
$32$&$772.1$&$144\;54$&$2.28177$&$76\;25$&$1.79296$&$90\;25$&$1.33087$&$0.82814$\\
$33$&$765.7$&$144\;15$&$2.27720$&$74\;14$&$1.78834$&$92\;38$&$1.33340$&$0.82555$\\
$34$&$759.3$&$143\;30$&$2.27156$&$72\;5$&$1.78323$&$94\;46$&$1.33572$&$0.82195$\\[2pt]
$35$&$752.7$&$142\;37$&$2.26483$&$69\;57$&$1.77765$&$96\;49$&$1.33776$&$0.81735$\\
$36$&$746.1$&$141\;36$&$2.25701$&$67\;49$&$1.77157$&$98\;46$&$1.33947$&$0.81176$\\
$37$&$739.3$&$140\;25$&$2.24809$&$65\;42$&$1.76499$&$100\;39$&$1.34081$&$0.80518$\\
$38$&$732.5$&$139\;4$&$2.23808$&$63\;35$&$1.75791$&$102\;27$&$1.34172$&$0.79761$\\
$39$&$725.5$&$137\;30$&$2.22701$&$61\;27$&$1.75034$&$104\;10$&$1.34215$&$0.78905$\\[2pt]
$40$&$718.4$&$135\;43$&$2.21492$&$59\;19$&$1.74228$&$105\;49$&$1.34208$&$0.77950$\\
$41$&$711.1$&$133\;40$&$2.20190$&$57\;10$&$1.73373$&$107\;24$&$1.34145$&$0.76895$\\
$42$&$703.7$&$131\;20$&$2.18809$&$55\;0$&$1.72472$&$108\;54$&$1.34022$&$0.75740$\\
$43$&$696.0$&$128\;39$&$2.17367$&$52\;49$&$1.71526$&$110\;20$&$1.33836$&$0.74483$\\
$44$&$688.2$&$125\;37$&$2\;15891$&$50\;37$&$1.70537$&$111\;42$&$1.33584$&$0.73124$\\[2pt]
$45$&$680.2$&$122\;10$&$2.14420$&$48\;23$&$1.69506$&$113\;0$&$1.33262$&$0.71661$\\
\end{tabular}
\end{tabular}%
}
\end{center}
\endgroup
\clearpage
\SourceLeaf{191}
\GaussVTheoryFolio[24]{185}{R}{DES ERDMAGNETISMUS.}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
\GaussVTheoryTableFrame{%
\begin{tabular}{@{}c@{}}
TAFEL ZUR BERECHNUNG DER WERTHE VON $X$.\\[4pt]
\begin{tabular}{r|r|r|r|r|r|r|r|r}
\hline
$\varphi$&$a^0$&$A'$&$\log a'$&$A''$&$\log a''$&$A'''$&$\log a'''$&\shortstack{$A''''=322^0\;26'$\\$\log a''''$}\\\hline
$-45^0$&$+680.2$&$122^0\;10'$&$2.14420$&$48^0\;23'$&$1.69506$&$113^0\;0'$&$1.33262$&$0.71661$\\
$46$&$672.0$&$118\;16$&$2.13005$&$46\;7$&$1.68438$&$114\;15$&$1.32867$&$0.70092$\\
$47$&$663.5$&$113\;56$&$2.11708$&$43\;49$&$1.67335$&$115\;26$&$1.32395$&$0.68415$\\
$48$&$654.8$&$109\;7$&$2.10605$&$41\;29$&$1.66199$&$116\;34$&$1.31844$&$0.66626$\\
$49$&$645.9$&$103\;53$&$2.09781$&$39\;7$&$1.65036$&$117\;39$&$1.31210$&$0.64728$\\[2pt]
$50$&$636.7$&$98\;16$&$2.09320$&$36\;42$&$1.63848$&$118\;40$&$1.30491$&$0.62713$\\
$51$&$627.2$&$92\;24$&$2.09289$&$34\;16$&$1.62640$&$119\;39$&$1.29681$&$0.60579$\\
$52$&$617.3$&$86\;25$&$2.09739$&$31\;47$&$1.61415$&$120\;35$&$1.28780$&$0.58323$\\
$53$&$607.2$&$80\;27$&$2.10679$&$29\;17$&$1.60177$&$121\;28$&$1.27783$&$0.55941$\\
$54$&$596.8$&$74\;40$&$2.12081$&$26\;45$&$1.58929$&$122\;19$&$1.26686$&$0.53428$\\[2pt]
$55$&$586.0$&$69\;11$&$2.13887$&$24\;11$&$1.57675$&$123\;7$&$1.25486$&$0.50781$\\
$56$&$574.9$&$64\;5$&$2.16018$&$21\;37$&$1.56417$&$123\;53$&$1.24178$&$0.47993$\\
$57$&$563.5$&$59\;25$&$2.18391$&$19\;2$&$1.55158$&$124\;37$&$1.22759$&$0.45059$\\
$58$&$551.7$&$55\;12$&$2.20923$&$16\;26$&$1.53898$&$125\;19$&$1.21223$&$0.41972$\\
$59$&$539.6$&$51\;25$&$2.23544$&$13\;51$&$1.52638$&$125\;59$&$1.19566$&$0.38725$\\[2pt]
$60$&$527.0$&$48\;4$&$2.26198$&$11\;17$&$1.51376$&$126\;36$&$1.17782$&$0.35311$\\
$61$&$514.1$&$45\;4$&$2.28840$&$8\;44$&$1.50111$&$127\;12$&$1.15865$&$0.31720$\\
$62$&$500.9$&$42\;26$&$2.31436$&$6\;13$&$1.48839$&$127\;46$&$1.13808$&$0.27943$\\
$63$&$487.2$&$40\;5$&$2.33963$&$3\;45$&$1.47556$&$128\;19$&$1.11603$&$0.23969$\\
$64$&$473.2$&$38\;1$&$2.36405$&$1\;20$&$1.46254$&$128\;49$&$1.09244$&$0.19786$\\[2pt]
$65$&$458.8$&$36\;10$&$2.38751$&$358\;58$&$1.44928$&$129\;18$&$1.06719$&$0.15379$\\
$66$&$444.0$&$34\;32$&$2.40996$&$356\;40$&$1.43567$&$129\;46$&$1.04019$&$0.10734$\\
$67$&$428.9$&$33\;5$&$2.43134$&$354\;27$&$1.42163$&$130\;12$&$1.01332$&$0.05833$\\
$68$&$413.3$&$31\;47$&$2.45165$&$352\;19$&$1.40704$&$130\;36$&$0.98045$&$0.00656$\\
$69$&$397.4$&$30\;37$&$2.47088$&$350\;15$&$1.39176$&$130\;59$&$0.94743$&$9.95181$\\[2pt]
$70$&$381.2$&$29\;35$&$2.48904$&$348\;18$&$1.37567$&$131\;21$&$0.91208$&$9.89381$\\
$71$&$364.6$&$28\;40$&$2.50615$&$346\;25$&$1.35860$&$131\;42$&$0.87421$&$9.83226$\\
$72$&$347.6$&$27\;50$&$2.52223$&$344\;39$&$1.34039$&$132\;1$&$0.83357$&$9.76682$\\
$73$&$330.3$&$27\;5$&$2.53729$&$342\;59$&$1.32084$&$132\;19$&$0.78990$&$9.69707$\\
$74$&$312.7$&$26\;25$&$2.55136$&$341\;25$&$1.29975$&$132\;36$&$0.74286$&$9.62252$\\[2pt]
$75$&$294.8$&$25\;49$&$2.56447$&$339\;56$&$1.27687$&$132\;52$&$0.69208$&$9.54260$\\
$76$&$276.6$&$25\;17$&$2.57662$&$338\;34$&$1.25192$&$133\;7$&$0.63709$&$9.45660$\\
$77$&$258.1$&$24\;48$&$2.58784$&$337\;18$&$1.22457$&$133\;20$&$0.57730$&$9.36366$\\
$78$&$239.3$&$24\;23$&$2.59816$&$336\;8$&$1.19443$&$133\;32$&$0.51202$&$9.26271$\\
$79$&$220.3$&$24\;0$&$2.60758$&$335\;4$&$1.16100$&$133\;44$&$0.44034$&$9.15241$\\[2pt]
$80$&$201.0$&$23\;40$&$2.61613$&$334\;5$&$1.12370$&$133\;54$&$0.36110$&$9.03103$\\
$81$&$181.6$&$23\;22$&$2.62382$&$333\;13$&$1.08172$&$134\;3$&$0.27280$&$8.89629$\\
$82$&$161.9$&$23\;7$&$2.63067$&$332\;26$&$1.03401$&$134\;11$&$0.17337$&$8.74509$\\
$83$&$142.1$&$22\;53$&$2.63668$&$331\;45$&$0.97911$&$134\;19$&$0.05992$&$8.57310$\\
$84$&$122.1$&$22\;42$&$2.64187$&$331\;10$&$0.91487$&$134\;25$&$9.92822$&$8.37399$\\[2pt]
$85$&$101.9$&$22\;32$&$2.64624$&$330\;40$&$0.83802$&$134\;30$&$9.77171$&$8.13790$\\
$86$&$81.7$&$22\;25$&$2.64981$&$330\;16$&$0.74302$&$134\;34$&$9.57941$&$7.84836$\\
$87$&$61.3$&$22\;19$&$2.65258$&$329\;57$&$0.61958$&$134\;38$&$9.33071$&$7.47447$\\
$88$&$40.9$&$22\;15$&$2.65456$&$329\;44$&$0.44456$&$134\;40$&$8.97937$&$6.94686$\\
$89$&$20.5$&$22\;12$&$2.65574$&$329\;35$&$0.14417$&$134\;41$&$8.37781$&$6.04417$\\[2pt]
$90$&$0$&$22\;11$&$2.65614$&$329\;33$&$-\infty$&$134\;42$&$-\infty$&$-\infty$\\
\end{tabular}
\end{tabular}%
}
\end{center}
\endgroup
%
\clearpage
\providecommand{\GaussVTheoryFolio}[4][]{%
  \fancypagestyle{GaussVTheoryPrinted#2}{%
    \fancyhead{}%
    \fancyhead[C]{\parbox[c]{.8\headwidth}{\centering\small #4}}%
    \fancyhead[#3]{\small #2}%
    \fancyfoot[R]{\small #1\hspace*{.18\headwidth}}%
    \GaussNewcommand{\headrulewidth}{0pt}%
  }%
  \thispagestyle{GaussVTheoryPrinted#2}%
}
\providecommand{\GaussVTheoryTableFrame}[1]{%
  \begingroup
  \setlength{\fboxrule}{.85pt}%
  \setlength{\fboxsep}{1.5pt}%
  \fbox{%
    \setlength{\fboxrule}{.35pt}%
    \setlength{\fboxsep}{5pt}%
    \fbox{#1}}%
  \endgroup
}
\SourceLeaf{192}
\GaussVTheoryFolio{186}{L}{ALLGEMEINE THEORIE}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
\GaussVTheoryTableFrame{%

\end{tabular}%
}
\end{center}
\endgroup
\clearpage
\thispagestyle{empty}\SourceLeaf{200}\null
\clearpage
\thispagestyle{empty}\SourceLeaf{201}
\pdfbookmark[0]{Allgemeine Lehrsätze in Beziehung auf die im verkehrten Verhältnisse des Quadrats der Entfernung wirkenden Anziehungs- und Abstossungs-Kräfte}{orig-allgemeine-lehrsaetze-title}\hypertarget{orig-allgemeine-lehrsaetze-title}{}\zlabel{orig-allgemeine-lehrsaetze-title}
\begin{center}
\vspace*{0.6in}
{\Large ALLGEMEINE LEHRSÄTZE\par}
\bigskip
IN BEZIEHUNG AUF DIE IM VERKEHRTEN VERHÄLTNISSE\par
\bigskip
{\Large DES QUADRATS DER ENTFERNUNG\par}
\bigskip
WIRKENDEN ANZIEHUNGS- UND ABSTOSSUNGS-KRÄFTE\par
\vspace{0.5in}
VON\par
\bigskip
{\large CARL FRIEDRICH GAUSS.\par}
\vfill
\rule{0.85\textwidth}{0.3pt}\par
Resultate aus den Beobachtungen des magnetischen Vereins im Jahre 1839.\par
Herausg. v. \textsc{Gauss} u. \textsc{Weber}. Leipzig 1840.\par
\rule{0.85\textwidth}{0.3pt}
\end{center}
\clearpage
\endgroup
\clearpage
\SourceLeaf{203}
\fancyhead[L]{\small Allgemeine Lehrsätze über Anziehungs- und Abstossungs-Kräfte}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{orig-lehrsaetze-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\pdfbookmark[0]{Allgemeine Lehrsätze über Anziehungs- und Abstossungs-Kräfte}{orig-lehrsaetze-body}\hypertarget{orig-lehrsaetze-body}{}\zlabel{orig-lehrsaetze-body}
\begin{center}
ALLGEMEINE LEHRSÄTZE\\
IN BEZIEHUNG AUF DIE IM VERKEHRTEN VERHÄLTNISSE\\
DES QUADRATS DER ENTFERNUNG WIRKENDEN\\
ANZIEHUNGS- UND ABSTOSSUNGS-KRÄFTE.
\end{center}
\Article{1}
Die Natur bietet uns mancherlei Erscheinungen dar, welche wir durch die Annahme von Kräften erklären, die von den kleinsten Theilen der Substanzen auf einander ausgeübt werden, und den Quadraten der gegenseitigen Entfernungen umgekehrt proportional sind.

Vor allen gehört hieher die allgemeine Gravitation Vermöge derselben übt jedes ponderable Molecül $\mu$ auf ein anderes $\mu'$ eine bewegende Kraft aus, welche, wenn man die Entfernung $=r$ setzt, durch $\frac{\mu\mu'}{rr}$ ausgedrückt wird, und eine Annäherung in der Richtung der verbindenden geraden Linie hervorzubringen strebt.

Wenn man zur Erklärung der magnetischen Erscheinungen zwei magnetische Flüssigkeiten annimmt, wovon die eine als positive Grösse, die andere als negative betrachtet wird, so üben zwei derartige Elemente $\mu$, $\mu'$ gleichfalls eine bewegende Kraft auf einander aus, welche durch $\frac{\mu\mu'}{rr}$ gemessen wird, und in der verbindenden geraden Linie wirkt, aber als Abstossung, wenn $\mu$, $\mu'$ gleichartig, als Anziehung, wenn sie ungleichartig sind.

Ganz ähnliches gilt von der gegenseitigen Wirkung der Theile der elektrischen Flüssigkeiten auf einander.

\SourceLeaf{204}
Das linearische Element $\mathrm{d}s$ eines galvanischen Stroms übt auf ein Element des magnetischen Fluidums $\mu$ (wenn wir letzteres zulassen) ebenfalls eine bewegende Kraft aus, die dem Quadrate der Entfernung $r$ umgekehrt proportional ist. aber hier tritt zugleich der ganz abweichende Umstand ein, dass die Richtung der Kraft nicht in der verbindenden geraden Linie, sondern senkrecht gegen die durch $\mu$ und die Richtung von $\mathrm{d}s$ gelegte Ebene ist, und dass ausserdem die Stärke der Kraft nicht von der Entfernung allein, sondern zugleich von dem Winkel abhängt, welchen $r$ mit der Richtung von $\mathrm{d}s$ macht. Nennt man diesen Winkel $\theta$, so ist $\frac{\sin\theta.\mu\mathrm{d}s}{rr}$ das Maass der bewegenden Kraft, welche $\mathrm{d}s$ auf $\mu$ ausübt, und eben so gross ist die von $\mu$ auf das Stromelement $\mathrm{d}s$ oder dessen ponderabeln Träger ausgeübte Kraft, deren Richtung der erstern entgegengesetzt parallel ist.

Wenn man mit \textsc{Ampère} annimmt, dass zwei Elemente von galvanischen Strömen $\mathrm{d}s$, $\mathrm{d}s'$ in der sie verbindenden geraden Linie anziehend oder abstossend auf einander wirken, so nöthigen uns die Erscheinungen, diese Kraft gleichfalls dem Quadrate der Entfernung umgekehrt proportional zu setzen, zugleich aber erfordern jene eine etwas verwickeltere Abhängigkeit von der Richtung der Stromelemente.

Wir werden uns in dieser Abhandlung auf die drei ersten Fälle oder auf solche Kräfte einschränken, die sich in der Richtung der geraden Linie zwischen dem Elemente, welches wirkt, und demjenigen, auf welches gewirkt wird, äussern, und schlechthin dem Quadrate der Entfernung umgekehrt proportional sind, obwohl mehrere Lehrsätze mit geringer Veränderung auch bei den andern Fällen ihre Anwendung finden, deren ausführliche Entwickelung einer andern Abhandlung vorbehalten bleiben muss.

\Article{2}
Wir bezeichnen mit $a$, $b$, $c$ die rechtwinkligen Coordinaten eines materiellen Punktes, von welchem aus eine abstossende oder anziehende Kraft wirkt; die beschleunigende Kraft selbst in einem unbestimmten Punkte $O$, dessen Coordinaten $x$, $y$, $z$ sind, mit
\[
\frac{\mu}{(a-x)^2+(b-y)^2+(c-z)^2}=\frac{\mu}{rr}
\]
wo also $\mu$ für den ersten Fall des vorhergehenden Artikels die im erstern Punkte
\SourceLeaf{205}
befindliche ponderable Materie, im zweiten und dritten das Quantum magnetischen oder elektrischen Fluidums ausdrückt. Wird diese Kraft parallel mit den drei Coordinatenaxen zerlegt, so entstehen daraus die Componenten
\[
\frac{\varepsilon\mu(a-x)}{r^3},\qquad \frac{\varepsilon\mu(b-y)}{r^3},\qquad \frac{\varepsilon\mu(c-z)}{r^3}
\]
wo $\varepsilon=+1$ oder $=-1$ sein soll, jenachdem die Kraft anziehend oder abstossend wirkt, was sich nach der Beschaffenheit des Wirkenden und des die Wirkung Empfangenden von selbst entscheidet. Diese Componenten stellen sich dar als die partiellen Differentialquotienten
\[
\frac{\mathrm{d}\frac{\varepsilon\mu}{r}}{\mathrm{d}x},\qquad \frac{\mathrm{d}\frac{\varepsilon\mu}{r}}{\mathrm{d}y},\qquad \frac{\mathrm{d}\frac{\varepsilon\mu}{r}}{\mathrm{d}z}
\]
Wirken also auf denselben Punkt $O$ mehrere Agentien $\mu^0$, $\mu'$, $\mu''$ u. s. f. aus den Entfernungen $r^0$, $r'$, $r''$ u. s. f., und setzt man
\[
\frac{\mu^0}{r^0}+\frac{\mu'}{r'}+\frac{\mu''}{r''}+\text{ u. s. f.}=\Sigma\frac{\mu}{r}=V
\]
so werden die Componenten der ganzen in $O$ wirkenden Kraft durch
\[
\frac{\varepsilon\mathrm{d}V}{\mathrm{d}x},\qquad \frac{\varepsilon\mathrm{d}V}{\mathrm{d}y},\qquad \frac{\varepsilon\mathrm{d}V}{\mathrm{d}z}
\]
dargestellt.

Wenn die Agentien nicht aus discreten Punkten wirken, sondern eine Linie, eine Fläche oder einen körperlichen Raum stetig erfüllen, so tritt an die Stelle der Summation $\Sigma$ eine einfache, doppelte oder dreifache Integration. Der letzte Fall ist an sich allein der Fall der Natur: allein da man oft dafür, unter gewissen Einschränkungen, fingirte in Punkte concentrirte, oder auf Linien oder Flächen stetig vertheilte Agentien substituiren kann, so werden wir jene Fälle mit in unsre Untersuchung ziehen, wobei es unanstössig sein wird, von \textit{Massen}, die auf eine Fläche oder Linie vertheilt, oder in einen Punkt concentrirt sind, zu reden, insofern der Ausdruck Masse hier nichts weiter bedeutet, als dasjenige, wovon Anziehungs- oder Abstossungs-Kräfte ausgehend gedacht werden.

\Article{3}
Indem wir also, für jeden Punkt im Raume, mit $x$, $y$, $z$ dessen rechtwinklige Coordinaten, und mit $V$ das Aggregat aller wirkenden Massentheilchen, je\SourceLeaf{206}des mit seiner Entfernung von jenem Punkte dividirt, bezeichnen, wobei nach den jedesmaligen Bedingungen der Untersuchung negative Massentheilchen entweder ausgeschlossen oder als zulässig betrachtet werden mögen, wird $V$ eine Function von $x$, $y$, $z$, und die Erforschung der Eigenthümlichkeiten dieser Function der Schlüssel zur Theorie der Anziehungs- oder Abstossungskräfte selbst sein. Zur bequemern Handhabung der dazu dienenden Untersuchungen werden wir uns erlauben, dieses $V$ mit einer besondern Benennung zu belegen, und die Grösse das \textit{Potential} der Massen, worauf sie sich bezieht, nennen. Für unsre gegenwärtige Untersuchung reicht diese beschränktere Begriffsbestimmung hin: im weitern Sinn könnte man sowohl für Betrachtung anderer Anziehungsgesetze, als im umgekehrten Verhältniss des Quadrates der Entfernung, als auch für den vierten im Art. 1 erwähnten Fall, unter Potential die Function von $x$, $y$, $z$ verstehen, deren partielle Differentialquotienten die Componenten der erzeugten Kraft vorstellen.

Bezeichnen wir die ganze in dem Punkte $x$, $y$, $z$ Statt findende Kraft mit $p$, und die Winkel, welche ihre Richtung mit den drei Coordinatenaxen macht, mit $\alpha$, $\beta$, $\gamma$, so sind die drei Componenten
\[
p\cos\alpha=\varepsilon\frac{\mathrm{d}V}{\mathrm{d}x},\qquad p\cos\beta=\varepsilon\frac{\mathrm{d}V}{\mathrm{d}y},\qquad p\cos\gamma=\varepsilon\frac{\mathrm{d}V}{\mathrm{d}z}
\]
und
\[
p=\BareRoot{((\frac{\mathrm{d}V}{\mathrm{d}x})^2+(\frac{\mathrm{d}V}{\mathrm{d}y})^2+(\frac{\mathrm{d}V}{\mathrm{d}z})^2)}
\]
\Article{4}
Ist $\mathrm{d}s$ das Element einer beliebigen geraden oder krummen Linie, so sind $\frac{\mathrm{d}x}{\mathrm{d}s}$, $\frac{\mathrm{d}y}{\mathrm{d}s}$, $\frac{\mathrm{d}z}{\mathrm{d}s}$ die Cosinus der Winkel, welche jenes Element mit den Coordinatenaxen macht; bezeichnet also $\theta$ den Winkel zwischen der Richtung des Elements und der Richtung, welche die resultirende Kraft daselbst hat, so ist
\[
\cos\theta=\frac{\mathrm{d}x}{\mathrm{d}s}.\cos\alpha+\frac{\mathrm{d}y}{\mathrm{d}s}.\cos\beta+\frac{\mathrm{d}z}{\mathrm{d}s}.\cos\gamma
\]
Die auf die Richtung von $\mathrm{d}s$ projicirte Kraft wird folglich
\[
p\cos\theta=\varepsilon(\frac{\mathrm{d}V}{\mathrm{d}x}.\frac{\mathrm{d}x}{\mathrm{d}s}+\frac{\mathrm{d}V}{\mathrm{d}y}.\frac{\mathrm{d}y}{\mathrm{d}s}+\frac{\mathrm{d}V}{\mathrm{d}z}.\frac{\mathrm{d}z}{\mathrm{d}s})=\frac{\varepsilon\mathrm{d}V}{\mathrm{d}s}
\]
Legen wir durch alle Punkte, in welchen das Potential $V$ einen constanten Werth hat, eine Fläche, so wird solche, allgemein zu reden, die Theile des
\SourceLeaf{207}
Raums, wo $V$ kleiner ist, von denen scheiden, wo $V$ grösser ist als jener Werth. Liegt die Linie $s$ in dieser Fläche, oder tangirt sie wenigstens dieselbe mit dem Element $\mathrm{d}s$, so ist $\frac{\mathrm{d}V}{\mathrm{d}s}=0$. Falls also nicht an diesem Platze die Bestandtheile der ganzen Kraft einander destruiren, oder $p=0$ wird, in welchem Falle von einer Richtung der Kraft nicht mehr die Rede sein kann, muss nothwendig $\cos\theta=0$ sein, woraus wir schliessen, dass die Richtung der resultirenden Kraft in jedem Punkte einer solchen Fläche gegen diese selbst normal ist, und zwar nach derjenigen Seite des Raumes zu, wo die grössern Werthe von $V$ angrenzen, wenn $\varepsilon=+1$ ist; nach der entgegengesetzten, wenn $\varepsilon=-1$ ist. Wir nennen eine solche Fläche eine \textit{Gleichgewichtsfläche}. Da durch jeden Punkt eine solche Fläche gelegt werden kann, so wird die Linie $s$, falls sie nicht ganz in Einer Gleichgewichtsfläche liegt, in jedem ihrer Punkte eine andere treffen. Durchschneidet $s$ alle Gleichgewichtsflächen unter rechten Winkeln, so stellt eine Tangente an jener Linie überall die Richtung der Kraft, und $\frac{\mathrm{d}V}{\mathrm{d}s}$ ihre Stärke dar.

Das Integral $\int p\cos\theta.\mathrm{d}s$, durch ein beliebiges Stück der Linie $s$ ausgedehnt, wird offenbar $=\varepsilon(V'-V^0)$, wenn $V^0$, $V'$ die Werthe des Potentials für den Anfangs- und Endpunkt bedeuten. Ist also $s$ eine geschlossene Linie, so wird jenes Integral, durch die ganze Linie erstreckt, $=0$ werden.

\Article{5}
Es ist von selbst klar, dass das Potential in jedem Punkte des Raumes, der \textit{ausserhalb} aller anziehenden oder abstossenden Theilchen liegt, einen assignabeln Werth erhalten muss; dasselbe gilt aber auch von dessen Differentialquotienten, sowohl erster als höherer Ordnung, da diese in jener Voraussetzung gleichfalls die Form von Summen assignabler Theile oder von Integralen solcher Differentiale annehmen, in denen die Coëfficienten durchaus assignable Werthe haben. So wird
\[
\begin{array}{ll}
\displaystyle\frac{\mathrm{d}V}{\mathrm{d}x}=\Sigma\frac{(a-x)\mu}{r^3},&\displaystyle\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}=\Sigma(\frac{3(a-x)^2}{r^5}-\frac{1}{r^3})\mu\\[6pt]
\displaystyle\frac{\mathrm{d}V}{\mathrm{d}y}=\Sigma\frac{(b-y)\mu}{r^3},&\displaystyle\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}y^2}=\Sigma(\frac{3(b-y)^2}{r^5}-\frac{1}{r^3})\mu\\[6pt]
\displaystyle\frac{\mathrm{d}V}{\mathrm{d}z}=\Sigma\frac{(c-z)\mu}{r^3},&\displaystyle\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}z^2}=\Sigma(\frac{3(c-z)^2}{r^5}-\frac{1}{r^3})\mu
\end{array}
\]
\SourceLeaf{208}
Die bekannte Gleichung
\[
\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}y^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}z^2}=0
\]
gilt also für alle Punkte des Raumes, die ausserhalb der wirkenden Massen liegen.

\Article{6}
Unter den verschiedenen Fällen, wo der Werth des Potentials $V$ oder seiner Differentialquotienten für einen nicht ausserhalb der wirkenden Massen liegenden Punkt in Frage kommt, wollen wir zuerst den Fall der Natur betrachten, wo die Massen einen bestimmten körperlichen Raum mit gleichförmiger oder ungleichförmiger, aber überall endlicher Dichtigkeit ausfüllen.

Es sei $t$ der ganze Raum, welcher Masse enthält; $\mathrm{d}t$ ein unendlich kleines Element desselben, welchem die Coordinaten $a$, $b$, $c$ und das Massenelement $k\mathrm{d}t$ entsprechen; ferner sei $V$ das Potential in dem Punkte $O$, dessen Coordinaten $x$, $y$, $z$, also die Entfernung von jenem Element
\[
\BareRoot{((a-x)^2+(b-y)^2+(c-z)^2)}=r
\]
Es wird folglich
\[
V=\int\frac{k\mathrm{d}t}{r}
\]
durch den ganzen Raum $t$ ausgedehnt, was eine dreifache Integration implicirt. Man sieht leicht, dass eine wahre Integration stattnehmig ist, auch wenn $O$ innerhalb des Raumes sich befindet, obgleich dann $\frac{1}{r}$ für die unendlich nahe bei $O$ liegenden Elemente unendlich gross wird. Denn wenn man anstatt $a$, $b$, $c$ Polarcoordinaten einführt, indem man
\[
a=x+r\cos u,\qquad b=y+r\sin u\cos\lambda,\qquad c=z+r\sin u\sin\lambda
\]
setzt, so wird $\mathrm{d}t=rr\sin u.\mathrm{d}u.\mathrm{d}\lambda.\mathrm{d}r$, mithin
\[
V=\int\!\int\!\int kr\sin u.\mathrm{d}u.\mathrm{d}\lambda.\mathrm{d}r
\]
wo die Integration in Beziehung auf $r$ von $r=0$ bis zu dem an der Grenze von $t$ Statt findenden Werthe, von $\lambda=0$ bis $\lambda=2\pi$, und von $u=0$ bis $u=\pi$ ausgedehnt werden muss. Es wird also nothwendig $V$ einen bestimmten endlichen Werth erhalten.

\SourceLeaf{209}
Man sieht ferner leicht ein, dass man auch hier
\[
\frac{\mathrm{d}V}{\mathrm{d}x}=\int k\mathrm{d}t.\frac{\mathrm{d}\frac{1}{r}}{\mathrm{d}x}=\int\frac{k(a-x)\mathrm{d}t}{r^3}=X
\]
setzen darf. Die Befugniss dazu beruhet darauf, dass auch dieser Ausdruck, welcher unter Anwendung von Polarcoordinaten in
\[
\int\!\int\!\int k\cos u.\sin u.\mathrm{d}u.\mathrm{d}\lambda.\mathrm{d}r
\]
übergeht, einer wahren Integration fähig ist, also $X$ einen bestimmten endlichen Werth erhält, der sich nach der Stetigkeit ändert, weil alle in unendlicher Nähe bei $O$ liegenden Elemente nur einen unendlich kleinen Beitrag dazu geben. Aus ähnlichen Gründen darf man auch
\[
\begin{array}{l}
\displaystyle\frac{\mathrm{d}V}{\mathrm{d}y}=\int\frac{k(b-y)\mathrm{d}t}{r^3}=Y\\[6pt]
\displaystyle\frac{\mathrm{d}V}{\mathrm{d}z}=\int\frac{k(c-z)\mathrm{d}t}{r^3}=Z
\end{array}
\]
setzen, und diese Grössen erhalten daher, eben so wie $V$, innerhalb $t$ bestimmte nach der Stetigkeit sich ändernde Werthe. Dasselbe wird auch noch auf der Grenze von $t$ gelten.

\Article{7}
Was nun aber die Differentialquotienten höherer Ordnungen betrifft, so muss für Punkte innerhalb $t$ ein anderes Verfahren eintreten, da es z. B. nicht verstattet ist, $\frac{\mathrm{d}X}{\mathrm{d}x}$ in
\[
\int k\mathrm{d}t.\frac{\mathrm{d}\frac{a-x}{r^3}}{\mathrm{d}x}
\]
d. i. in
\[
\int k(\frac{3(a-x)^2-rr}{r^5})\mathrm{d}t
\]
umzuformen, indem dieser Ausdruck genau betrachtet nur ein Zeichen ohne bestimmte klare Bedeutung sein würde. Denn in der That, da sich innerhalb jedes auch noch so kleinen Theils von $t$, welcher den Punkt einschliesst, Theile nachweisen lassen, über welche ausgedehnt dieses Integral jeden vorgegebenen Werth, er sei positiv oder negativ, überschreitet, so fehlt hier die wesentliche
\SourceLeaf{210}
Bedingung, unter welcher allein dem ganzen Integrale eine klare Bedeutung beigelegt werden kann, nemlich die Anwendbarkeit der Exhaustionsmethode.

\Article{8}
Ehe wir diese Untersuchung in ihrer Allgemeinheit vornehmen, wird es zur Fixirung der Vorstellungen nützlich sein, einen sehr einfachen speciellen Fall zu betrachten.

Es sei $t$ eine Kugel, deren Halbmesser $=R$ ist, und deren Mittelpunkt mit dem Anfangspunkte der Coordinaten zusammenfällt: die Dichtigkeit der die Kugel erfüllenden Masse sei constant $=k$, und den Abstand des Punktes $O$ vom Mittelpunkte bezeichnen wir mit $\rho=\BareRoot{(xx+yy+zz)}$. Bekanntlich hat das Potential zwei verschiedene Ausdrücke, je nachdem $O$ innerhalb der Kugel, oder ausserhalb liegt. Im erstern Fall ist nemlich
\[
V=2\pi kRR-\tfrac{2}{3}\pi k\rho\rho=2\pi kRR-\tfrac{2}{3}\pi k(xx+yy+zz)
\]
im zweiten hingegen
\[
V=\frac{4\pi kR^3}{3\rho}
\]
Auf der Oberfläche der Kugel geben beide Ausdrücke einerlei Werth $\tfrac{4}{3}\pi kRR$, und das Potential ändert sich daher im ganzen Raume nach der Stetigkeit.

Für die Differentialquotienten erhalten wir, im innern Raume
\[
\begin{array}{l}
\displaystyle\frac{\mathrm{d}V}{\mathrm{d}x}=X=-\tfrac{4}{3}\pi kx\\[6pt]
\displaystyle\frac{\mathrm{d}V}{\mathrm{d}y}=Y=-\tfrac{4}{3}\pi ky\\[6pt]
\displaystyle\frac{\mathrm{d}V}{\mathrm{d}z}=Z=-\tfrac{4}{3}\pi kz
\end{array}
\]
im äussern Raume hingegen
\[
\begin{array}{l}
\displaystyle X=-\frac{4\pi kR^3x}{3\rho^3}\\[6pt]
\displaystyle Y=-\frac{4\pi kR^3y}{3\rho^3}\\[6pt]
\displaystyle Z=-\frac{4\pi kR^3z}{3\rho^3}
\end{array}
\]
Auch hier geben auf der Oberfläche die letztern Formeln dieselben Werthe wie die erstern, daher auch $X$, $Y$, $Z$ im ganzen Raume nach der Stetigkeit sich ändern.

\SourceLeaf{211}
Anders verhält es sich aber mit den Differentialquotienten dieser Grössen. Im innern Raume haben wir
\[
\frac{\mathrm{d}X}{\mathrm{d}x}=-\tfrac{4}{3}\pi k,\qquad \frac{\mathrm{d}Y}{\mathrm{d}y}=-\tfrac{4}{3}\pi k,\qquad \frac{\mathrm{d}Z}{\mathrm{d}z}=-\tfrac{4}{3}\pi k
\]
im äussern Raume hingegen
\[
\begin{array}{l}
\displaystyle\frac{\mathrm{d}X}{\mathrm{d}x}=\frac{4\pi kR^3(3xx-\rho\rho)}{3\rho^5}\\[6pt]
\displaystyle\frac{\mathrm{d}Y}{\mathrm{d}y}=\frac{4\pi kR^3(3yy-\rho\rho)}{3\rho^5}\\[6pt]
\displaystyle\frac{\mathrm{d}Z}{\mathrm{d}z}=\frac{4\pi kR^3(3zz-\rho\rho)}{3\rho^5}
\end{array}
\]
Auf der Oberfläche fallen diese Werthe nicht mit jenen zusammen, sondern sind beziehungsweise
\[
\frac{4\pi kxx}{RR},\qquad \frac{4\pi kyy}{RR},\qquad \frac{4\pi kzz}{RR}
\]
grösser. Es ändern sich daher jene Differentialquotienten, nach der Stetigkeit zwar im ganzen innern und im ganzen äussern Raume, aber sprungsweise beim Übergange aus dem einen in den andern, und in der Scheidungsfläche selbst muss man ihnen doppelte Werthe beilegen, je nachdem $\mathrm{d}x$, $\mathrm{d}y$, $\mathrm{d}z$ als positiv oder als negativ betrachtet werden.

Ähnliches findet bei den sechs übrigen Differentialquotienten
\[
\frac{\mathrm{d}X}{\mathrm{d}y},\qquad \frac{\mathrm{d}X}{\mathrm{d}z},\qquad \frac{\mathrm{d}Y}{\mathrm{d}x},\qquad \frac{\mathrm{d}Y}{\mathrm{d}z},\qquad \frac{\mathrm{d}Z}{\mathrm{d}x},\qquad \frac{\mathrm{d}Z}{\mathrm{d}y}
\]
Statt, die im Innern der Kugel sämmtlich $=0$ werden, und beim Durchgange durch die Kugelfläche sprungsweise die Änderungen
\[
\frac{4\pi kxy}{RR},\qquad \frac{4\pi kxz}{RR}\text{ u. s. f.}
\]
erleiden.

Das Aggregat $\frac{\mathrm{d}X}{\mathrm{d}x}+\frac{\mathrm{d}Y}{\mathrm{d}y}+\frac{\mathrm{d}Z}{\mathrm{d}z}$ oder $\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}y^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}z^2}$ wird im Innern der Kugel $=-4\pi k$, im äussern Raume $=0$. Auf der Oberfläche selbst verliert es aber seine einfache Bedeutung: präcis zu reden, kann man nur sagen, dass es ein Aggregat von drei Theilen ist, deren jeder zwei verschiedene Werthe hat, und so gibt es eigentlich acht Combinationen, unter denen eine mit dem auf der innern Seite, eine andere mit dem auf der äussern Seite geltenden Werthe übereinstimmt, während die sechs übrigen ohne alle Bedeutung bleiben. Der Ana%
%
\SourceLeaf{212}lyse, durch welche einige Geometer auf der Oberfläche der Kugel den Werth $-2\pi k$, oder den Mittelwerth zwischen dem innen und aussen geltenden, herausgebracht haben, kann ich, insofern der Begriff von Differentialquotienten in seiner mathematischen Reinheit aufgefasst wird, eine Zulässigkeit nicht einräumen.

\Article{9}
Das im vorhergehenden Beispiel gefundene Resultat ist nur ein einzelner Fall des allgemeinen Theorems, nach welchem, wenn der Punkt $O$ sich im Innern der wirkenden Masse befindet, der Werth von $\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}y^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}z^2}$ äqual wird dem Producte aus $-4\pi$ in die in $O$ Statt findende Dichtigkeit. Die befriedigendste Art, diesen wichtigen Lehrsatz zu begründen, scheint folgende zu sein.

Wir nehmen an, dass die Dichtigkeit $k$ sich innerhalb $t$ nirgends sprungs\-weise ändere, oder dass sie eine mit $f(a,b,c)$ zu bezeichnende Function von $a$, $b$, $c$ sei, deren Werth sich innerhalb $t$ überall nach der Stetigkeit ändert, ausserhalb $t$ hingegen $=0$ wird.

Es sei $t'$ der Raum, in welchen $t$ übergeht, wenn die erste Coordinate jedes Punktes der Grenzfläche um die Grösse $e$ vermindert, oder was dasselbe ist, wenn die Grenzfläche parallel mit der ersten Coordinatenaxe um $e$ rückwärts bewegt wird; es bestehe $t$ aus den Räumen $t^0$ und $\theta$, $t'$ aus $t^0$ und $\theta'$, so dass $t^0$ der ganze Raum ist, welcher $t$ und $t'$ gemeinschaftlich bleibt. Wir betrachten die drei Integrale
\[
\begin{array}{ll}
\displaystyle\int\frac{f(a,b,c)(a-x)\mathrm{d}t}{((a-x)^2+(b-y)^2+(c-z)^2)^{\frac{3}{2}}}&.\ .\ .\ .\ .\ .\ .\ .\quad(1)\\[8pt]
\displaystyle\int\frac{f(a,b,c)(a-x-e)\mathrm{d}t}{((a-x-e)^2+(b-y)^2+(c-z)^2)^{\frac{3}{2}}}&.\ .\ .\ .\ .\ .\ .\quad(2)\\[8pt]
\displaystyle\int\frac{f(a+e,b,c)(a-x)\mathrm{d}t}{((a-x)^2+(b-y)^2+(c-z)^2)^{\frac{3}{2}}}&.\ .\ .\ .\ .\ .\ .\ .\quad(3)
\end{array}
\]
wo das Integral (1), über den ganzen Raum $t$ ausgedehnt, der Werth von $\frac{\mathrm{d}V}{\mathrm{d}x}$ oder $X$ in dem Punkte $O$ sein wird. Das Integral (2), gleichfalls über ganz $t$ ausgedehnt, wird der Werth von $\frac{\mathrm{d}V}{\mathrm{d}x}$ in demjenigen Punkte sein, dessen Coordinaten $x+e$, $y$, $z$ sind, welchen Werth wir mit $X+\xi$ bezeichnen wollen. Offenbar ist mit diesem Integrale ganz identisch das Integral (3), über den ganzen Raum $t'$ ausgedehnt. Ist also
\SourceLeaf{213}%
\[
\begin{array}{rlcl}
\text{das Integral (1), ausgedehnt über}&t^0&.\ .\ .\ .\ .\ .\ .\ .&l\\
\text{über}&\theta&.\ .\ .\ .\ .\ .\ .\ .&\lambda\\
\text{das Integral (3), ausgedehnt über}&t^0&.\ .\ .\ .\ .\ .\ .\ .&l'\\
\text{über}&\theta'&.\ .\ .\ .\ .\ .\ .\ .&\lambda'
\end{array}
\]
so wird $X=l+\lambda$, $X+\xi=l'+\lambda'$.

Setzen wir $f(a+e,b,c)-f(a,b,c)=\Delta k$, so ist das Integral
\[
\int\frac{\frac{\Delta k}{e}(a-x)\mathrm{d}t}{((a-x)^2+(b-y)^2+(c-z)^2)^{\frac{3}{2}}}\quad .\ .\ .\ .\ .\ .\ .\ .\quad(4)
\]
über $t^0$ ausgedehnt, $=\frac{l'-l}{e}$.

Die bisherigen Resultate gelten allgemein für jede Lage von $O$: bei der weitern Entwickelung soll der Fall, wo $O$ in der Oberfläche selbst liegt, ausgeschlossen sein, oder angenommen werden, dass $O$ in messbarer Entfernung von der Oberfläche, innerhalb oder ausserhalb $t$ liege.

Lassen wir nun $e$ unendlich klein werden, so sind die Räume $\theta$, $\theta'$ zwei unendlich schmale an der Oberfläche von $t$ anliegende Raumschichten; zerlegen wir diese Oberfläche in Elemente $\mathrm{d}s$, und bezeichnen mit $\alpha$ den Winkel, welchen eine in $\mathrm{d}s$ nach aussen errichtete Normale mit der ersten Coordinatenaxe macht, so wird $\alpha$ offenbar spitz sein überall, wo die Oberfläche von $t$ an $\theta$ grenzt, stumpf hingegen da, wo sie an $\theta'$ grenzt. Die Elemente von $\theta$ werden also ausgedrückt werden durch $e\cos\alpha\mathrm{d}s$, die Elemente von $\theta'$ hingegen durch $-e\cos\alpha\mathrm{d}s$, woraus man leicht schliesst, dass $\frac{\lambda-\lambda'}{e}$ übergeht in das Integral
\[
\int\frac{f(a,b,c)(a-x)\cos\alpha.\mathrm{d}s}{((a-x)^2+(b-y)^2+(c-z)^2)^{\frac{3}{2}}}
\]
oder was dasselbe ist, in dieses
\[
\int\frac{k(a-x)\cos\alpha.\mathrm{d}s}{r^3}
\]
durch die ganze Oberfläche ausgedehnt, wo unter $k$ die an dem Elemente $\mathrm{d}s$ Statt findende Dichtigkeit zu verstehen ist.

Unter Voraussetzung eines unendlich kleinen Werthes von $e$ wird ferner $\frac{\Delta k}{e}$ übergehen in den Werth des partiellen Differentialquotienten $\frac{\mathrm{d}f(a,b,c)}{\mathrm{d}a}$ oder $\frac{\mathrm{d}k}{\mathrm{d}a}$, und der Werth des Integrals (4) oder $\frac{(l'-l)}{e}$ in das Integral
\SourceLeaf{214}%
\[
\int\frac{\frac{\mathrm{d}k}{\mathrm{d}a}.(a-x)\mathrm{d}t}{r^3}
\]
durch den ganzen Raum $t$ ausgedehnt.

Endlich ist, für ein unendlich kleines $e$, $\frac{l'-l}{e}-\frac{\lambda-\lambda'}{e}$ oder $\frac{\xi}{e}$, nichts anderes, als der Werth des partiellen Differentialquotienten $\frac{\mathrm{d}X}{\mathrm{d}x}$ oder $\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}$. Wir haben folglich das einfache Resultat
\[
\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}=\frac{\mathrm{d}X}{\mathrm{d}x}=\int\frac{\frac{\mathrm{d}k}{\mathrm{d}a}.(a-x)\mathrm{d}t}{r^3}-\int\frac{k(a-x)\cos\alpha.\mathrm{d}s}{r^3}
\]
wo die erste Integration über den ganzen Raum $t$, die zweite über die ganze Oberfläche desselben auszudehnen ist.

Dieses Resultat ist gültig, wie nahe auch $O$ der Oberfläche auf der innern oder äussern Seite liegen mag, nur nicht in der Oberfläche selbst, wo vielmehr $\frac{\mathrm{d}X}{\mathrm{d}x}$ zwei verschiedene Werthe haben wird. Das erste Integral ändert sich zwar beim Durchgange durch die Oberfläche nach der Stetigkeit, hingegen ändert sich $-\int\frac{k(a-x)\cos\alpha\mathrm{d}s}{r^3}$ nach einem weiter unten zu beweisenden Theorem beim Übergange von einem innern der Oberfläche unendlich nahen Punkte nach einem äussern um die endliche Grösse $4\pi k\cos\alpha$, wo $k$ und $\alpha$ sich auf die Durchgangsstelle beziehen, und eben so gross wird der Unterschied der beiden daselbst Statt findenden Werthe von $\frac{\mathrm{d}X}{\mathrm{d}x}$ sein.

\Article{10}
Auf ähnliche Weise wird, wenn $\beta$ und $\gamma$ in Beziehung auf die zweite und dritte Coordinatenaxe dieselbe Bedeutung haben, wie $\alpha$ in Beziehung auf die erste, und für die Lage von $O$ dieselbe Beschränkung gilt, wie vorhin,
\[
\begin{aligned}
\frac{\mathrm{d}Y}{\mathrm{d}y}&=\int\frac{\frac{\mathrm{d}k}{\mathrm{d}b}(b-y)\mathrm{d}t}{r^3}-\int\frac{k(b-y)\cos\beta.\mathrm{d}s}{r^3}\\
\frac{\mathrm{d}Z}{\mathrm{d}z}&=\int\frac{\frac{\mathrm{d}k}{\mathrm{d}c}(c-z)\mathrm{d}t}{r^3}-\int\frac{k(c-z)\cos\gamma.\mathrm{d}s}{r^3}
\end{aligned}
\]
Erwägen wir nun, dass
\[
\frac{\mathrm{d}k}{\mathrm{d}a}.\frac{a-x}{r}+\frac{\mathrm{d}k}{\mathrm{d}b}.\frac{b-y}{r}+\frac{\mathrm{d}k}{\mathrm{d}c}.\frac{c-z}{r}
\]
\SourceLeaf{215}%
nichts anderes ist, als der Werth des Differentialquotienten $\frac{\mathrm{d}k}{\mathrm{d}r}$, insofern in dieser Differentiation nur die Länge von $r$ als veränderlich, die Richtung aber als constant betrachtet wird; ferner, dass
\[
\frac{a-x}{r}.\cos\alpha+\frac{b-y}{r}.\cos\beta+\frac{c-z}{r}.\cos\gamma=\cos\psi
\]
wird, wenn $\psi$ den Winkel bezeichnet, welchen die nach aussen gerichtete Normale in $\mathrm{d}s$ mit der verlängerten geraden Linie $r$ macht, so erhellt, dass, wenn das Integral
\[
\int\frac{\frac{\mathrm{d}k}{\mathrm{d}r}}{rr}.\mathrm{d}t
\]
über den ganzen Raum $t$ erstreckt mit $M$, das Integral
\[
\int\frac{k\cos\psi}{rr}.\mathrm{d}s
\]
durch die ganze Oberfläche von $t$ ausgedehnt mit $N$ bezeichnet wird,
\[
\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}y^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}z^2}=M-N
\]
sein wird.

Um die erstere Integration auszuführen, beschreiben wir um den Mittelpunkt $O$ mit dem Halbmesser $1$ eine Kugelfläche, und zerlegen dieselbe in Elemente $\mathrm{d}\sigma$. Die von $O$ durch alle Punkte der Peripherie von $\mathrm{d}\sigma$ geführten und unbestimmt verlängerten geraden Linien bilden eine Kegelfläche (im weitern Sinne des Worts), wodurch aus dem ganzen $t$ ein Raum (nach Umständen aus mehrern getrennten Stücken bestehend) ausgeschieden wird, und wovon $rr\mathrm{d}\sigma.\mathrm{d}r$ ein unbestimmtes Element ist. Derjenige Theil von $M$, welcher sich auf diesen Raum bezieht, wird folglich durch $\mathrm{d}\sigma.\int\frac{\mathrm{d}k}{\mathrm{d}r}.\mathrm{d}r$ ausgedrückt werden, wenn diese Integration durch alle in $t$ fallenden Theile einer durch $O$ und einen Punkt von $\mathrm{d}\sigma$ gehenden soweit als nöthig verlängerten geraden Linie $r$ erstreckt wird. Nehmen wir nun an, diese gerade Linie schneide die Oberfläche von $t$ der Reihe nach in $O'$, $O''$, $O'''$, $O''''$ u. s. f.; bezeichnen mit $r'$, $r''$, $r'''$, $r''''$ u. s. f. die Werthe von $r$ in diesen Punkten; mit $\mathrm{d}s'$, $\mathrm{d}s''$, $\mathrm{d}s'''$, $\mathrm{d}s''''$ u. s. f. die entsprechenden durch den Elementarkegel aus der Oberfläche von $t$ ausgeschiedenen Elemente; mit $k'$, $k''$, $k'''$, $k''''$ u. s. f. die Werthe von $k$, und mit $\psi'$, $\psi''$, $\psi'''$, $\psi''''$ u. s. f. die Werthe von $\psi$ an diesen Elementen: so übersieht man leicht, dass
\SourceLeaf{216}%

I. für den Fall, wo $O$ innerhalb $t$ liegt, die Anzahl jener Punkte ungerade, und die Integration $\int\frac{\mathrm{d}k}{\mathrm{d}r}.\mathrm{d}r$ von $r=0$ bis $r=r'$, dann von $r=r''$ bis $r=r'''$ u. s. f. auszuführen sein wird, woraus also, wenn die Dichtigkeit in $O$ mit $k^0$ bezeichnet wird, hervorgeht
\[
\int\frac{\mathrm{d}k}{\mathrm{d}r}.\mathrm{d}r=-k^0+k'-k''+k'''-k''''+\text{ u. s. f.}
\]
Da die Winkel $\psi'$, $\psi''$, $\psi'''$, $\psi''''$ u. s. f. offenbar abwechselnd spitz und stumpf sind, so wird
\[
\begin{aligned}
\mathrm{d}s'.\cos\psi'&=+r'r'\mathrm{d}\sigma\\
\mathrm{d}s''.\cos\psi''&=-r''r''\mathrm{d}\sigma\\
\mathrm{d}s'''.\cos\psi'''&=+r'''r'''\mathrm{d}\sigma\\
\mathrm{d}s''''.\cos\psi''''&=-r''''r''''\mathrm{d}\sigma
\end{aligned}
\]
u. s. f. und folglich
\[
\begin{aligned}
\mathrm{d}\sigma\int\frac{\mathrm{d}k}{\mathrm{d}r}.\mathrm{d}r&=-k^0\mathrm{d}\sigma+\frac{k'\cos\psi'}{r'r'}\mathrm{d}s'+\frac{k''\cos\psi''}{r''r''}\mathrm{d}s''+\frac{k'''\cos\psi'''}{r'''r'''}+\text{ u. s. f.}\\
&=-k^0\mathrm{d}\sigma+\sum\frac{k\cos\psi}{rr}\mathrm{d}s
\end{aligned}
\]
indem die Summation auf alle $\mathrm{d}s$ ausgedehnt wird, welche dem Element $\mathrm{d}\sigma$ entsprechen. Durch Integration über sämmtliche $\mathrm{d}\sigma$ erhält man also
\[
M=-4\pi k^0+\int\frac{k\cos\psi}{rr}\mathrm{d}s
\]
wo das Integral über die ganze Oberfläche erstreckt werden muss, oder $M=-4\pi k^0+N$. Es wird folglich
\[
\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}y^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}z^2}=-4\pi k^0
\]

II. Für den Fall, wo $O$ ausserhalb $t$ liegt, hat man nur diejenigen $\mathrm{d}\sigma$ in Betracht zu ziehen, für welche die durch $O$ und einen Punkt von $\mathrm{d}\sigma$ gelegte gerade Linie den Raum $t$ wirklich trifft; die Anzahl der Punkte $O'$, $O''$, $O'''$ u. s. f. wird hier immer gerade sein, und die Winkel $\psi'$, $\psi''$, $\psi'''$ u. s. f. abwechselnd stumpf und spitz, also
\[
\begin{aligned}
\mathrm{d}s'.\cos\psi'&=-r'r'\mathrm{d}\sigma,\\
\mathrm{d}s''.\cos\psi''&=+r''r''\mathrm{d}\sigma,\\
\mathrm{d}s'''\cos\psi'''&=-r'''r'''\mathrm{d}\sigma\text{ u. s. f.}
\end{aligned}
\]
Da nun hier die Integration $\int\frac{\mathrm{d}k}{\mathrm{d}r}.\mathrm{d}r$ von $r=r'$ bis $r=r''$, dann von $r=r'''$
\SourceLeaf{217}%
bis $r=r''''$ u. s. f. ausgeführt werden muss, so ergibt sich
\[
\begin{aligned}
\mathrm{d}\sigma.\int\frac{\mathrm{d}k}{\mathrm{d}r}.\mathrm{d}r&=\frac{k'\cos\psi'}{r'r'}.\mathrm{d}s'+\frac{k''\cos\psi''}{r''r''}.\mathrm{d}s''\\
&\quad{}+\frac{k'''\cos\psi'''}{r'''r'''}.\mathrm{d}s'''+\text{u. s. f.}\\
&=\sum\frac{k\cos\psi}{rr}\mathrm{d}s
\end{aligned}
\]
und nach der zweiten Integration durch alle in Betracht kommenden $\mathrm{d}\sigma$
\[
M=\int\frac{k\cos\psi}{rr}\mathrm{d}s=N
\]
folglich, wie ohnehin bekannt ist
\[
\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}y^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}z^2}=0
\]

\Article{11}
Obgleich in unsrer Beweisführung angenommen ist, dass die Dichtigkeit sich in dem \textit{ganzen} Raum $t$ nach der Stetigkeit ändere, so ist doch zur Gültigkeit unsers Resultats diese Bedingung nicht nothwendig, sondern es wird bloss erfordert, dass in dem Punkte $O$ die Dichtigkeit nach allen Seiten zu nach der Stetigkeit sich ändere, oder dass $O$ innerhalb eines wenn auch noch so kleinen dieser Bedingung Genüge leistenden Raumes liege. Setzen wir nemlich das Potential der in \textit{diesem} Raume enthaltenen Masse $=V'$, das Potential der übrigen ausserhalb desselben befindlichen Massen $=V''$, so wird das ganze Potential $V=V'+V''$, und da nach dem vorhergehenden Artikel
\[
\begin{aligned}
\frac{\mathrm{d}\mathrm{d}V'}{\mathrm{d}x^2}+\frac{\mathrm{d}\mathrm{d}V'}{\mathrm{d}y^2}+\frac{\mathrm{d}\mathrm{d}V'}{\mathrm{d}z^2}&=-4\pi k^0\\
\frac{\mathrm{d}\mathrm{d}V''}{\mathrm{d}x^2}+\frac{\mathrm{d}\mathrm{d}V''}{\mathrm{d}y^2}+\frac{\mathrm{d}\mathrm{d}V''}{\mathrm{d}z^2}&=0
\end{aligned}
\]
ist, so wird
\[
\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}y^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}z^2}=-4\pi k^0
\]
Fehlt hingegen diese Bedingung in dem Punkte $O$, und liegt also dieser in der Scheidungsfläche zwischen zweien solchen Räumen, in welchen, jeden für sich genommen, die Dichtigkeit nach der Stetigkeit, aber beim Übergange aus dem einen in den andern sprungsweise sich ändert, so haben daselbst, allgemein zu reden, $\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}$, $\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}y^2}$, $\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}z^2}$ jedes zwei verschiedene Werthe, und von dem Aggregate jener Grössen gilt dasselbe, was am Schlusse des 8. Artikels erinnert ist.
\SourceLeaf{218}%
\Article{12}
Wir ziehen, wie schon oben bemerkt ist, auch den idealen Fall mit in den Kreis unsrer Untersuchungen, wo Anziehungs- oder Abstossungskräfte von den Theilen einer \textit{Fläche} ausgehend angenommen werden, und erlauben uns dabei die Einkleidung, dass eine wirkende Masse in der Fläche vertheilt sei. Unter Dichtigkeit in irgend einem Punkte der Fläche verstehen wir in diesem Falle den Quotienten, wenn die in einem Elemente der Fläche, welchem der Punkt angehört, enthaltene Masse mit diesem Elemente dividirt wird. Diese Dichtigkeit kann gleichförmig (in allen Punkten dieselbe) oder ungleichförmig sein, und im letztern Falle entweder in der ganzen Fläche sich nach der Stetigkeit ändern (d. i. so, dass sie in je zwei einander unendlich nahen Punkten auch nur unendlich wenig verschieden ist) oder es kann die ganze Fläche in zwei oder mehrere Stücke zerfallen, in deren jedem eine stetige Änderung Statt findet, während beim Übergange aus einem in das andere die Änderung sprungsweise geschieht. Übrigens kann auch eine solche Vertheilung gedacht werden, wo unbeschadet der Endlichkeit der ganzen Masse, die Dichtigkeit in einzelnen Punkten oder Linien unendlich gross wird. Der Fläche selbst, insofern sie nicht eine Ebene ist, wird allgemein zu reden eine stetige Krümmung beigelegt werden, ohne darum eine Unterbrechung in einzelnen Punkten (Ecken) oder Linien (Kanten) auszuschliessen.

\expandafter\def\csname HistoricalNoteText22\endcsname{Von der Endlichkeit des Integrals, welches das Potential ausdrückt, überzeugt man sich leicht, indem man die Zerlegung der Fläche in Elemente auf ähnliche Weise ausführt, wie im 15. Artikel geschehen wird; und zugleich wird daraus ersichtlich, dass die den beiden in Rede stehenden Punkten unendlich nahen Theile der Fläche zu dem ganzen Integral nur unendlich wenig beitragen, woraus sich das oben gesagte leicht beweisen lässt.}%
Dies vorausgesetzt erhält das Potential auch in jedem Punkte der Fläche selbst, wo nur die Dichtigkeit nicht unendlich gross ist, einen bestimmten endlichen Werth, von welchem der Werth in einem zweiten Punkt, der, in der Fläche oder ausserhalb, jenem unendlich nahe liegt, nur unendlich wenig verschieden sein kann\HistoricalNote{22}, oder mit andern Worten, in jeder Linie, möge sie in der Fläche selbst liegen, oder dieselbe kreuzen, ändert sich das Potential nach der Stetigkeit.

\Article{13}
Bezeichnet man mit $k$ die Dichtigkeit in dem Flächenelement $\mathrm{d}s$; mit
\SourceLeaf{219}%
$a$, $b$, $c$ die Coordinaten eines demselben angehörenden Punkts; mit $r$ dessen Entfernung von einem Punkte $O$, dessen Coordinaten $x$, $y$, $z$ sind, und mit $V$ das Potential der in der Fläche enthaltenen Masse in dem Punkte $O$, so ist $V=\int\frac{k\mathrm{d}s}{r}$, durch die ganze Fläche ausgedehnt, endlich mit $X$, $Y$, $Z$ die eben so verstandenen Integrale
\[
\int\frac{k(a-x)\mathrm{d}s}{r^3},\quad\int\frac{k(b-y)\mathrm{d}s}{r^3},\quad\int\frac{k(c-z)\mathrm{d}s}{r^3}
\]
so sind zwar $X$, $Y$, $Z$ ganz gleichbedeutend mit $\frac{\mathrm{d}V}{\mathrm{d}x}$, $\frac{\mathrm{d}V}{\mathrm{d}y}$, $\frac{\mathrm{d}V}{\mathrm{d}z}$, solange $O$ ausserhalb der Fläche liegt, aber genau zu reden gilt dies nicht mehr, wenn $O$ ein Punkt der Fläche selbst ist, und die Ungleichheit gestaltet sich verschieden je nach der Beschaffenheit des Winkels, welchen die Normale auf die Fläche mit der betreffenden Coordinatenaxe macht. Es ist offenbar hinreichend, hier nur das Verhalten in Beziehung auf die erste Coordinatenaxe anzugeben.

I. Ist jener Winkel $=0$, so hat in $O$ das Integral $X$ einen bestimmten Werth, $\frac{\mathrm{d}V}{\mathrm{d}x}$ hingegen hat zwei verschiedene Werthe, je nachdem man $\mathrm{d}x$ als positiv oder als negativ betrachtet.

II. Ist der Winkel ein rechter, so lässt der Ausdruck für $X$ eine wahre Integration nicht zu (indem dann eine ähnliche Bemerkung gilt, wie im 7. Artikel), während $\frac{\mathrm{d}V}{\mathrm{d}x}$ nur Einen bestimmten Werth hat.

III. Ist der Winkel spitz, so verhält es sich mit $X$ eben so wie im zweiten, und mit $\frac{\mathrm{d}V}{\mathrm{d}x}$ eben so wie im ersten Falle.

Noch besondere Modificationen treten ein, wenn in $O$ eine Unterbrechung der Stetigkeit entweder in Beziehung auf die Dichtigkeit oder die Krümmung Statt findet. Für unsern Hauptzweck ist jedoch nicht nothwendig, solche Ausnahmsfälle, die nur in einzelnen Linien oder Punkten eintreten können, ausführlich abzuhandeln, und wir werden daher bei der nähern Erörterung des Gegenstandes annehmen, dass in dem fraglichen Punkte eine bestimmte endliche Dichtigkeit, und eine bestimmte Berührungsebene Statt findet.

\Article{14}
Ehe wir die Untersuchung in ihrer Allgemeinheit vornehmen, wird es nützlich sein, einen einfachen besondern Fall zu betrachten. Es sei die Fläche das Stück $A$ einer Kugelfläche, und die Dichtigkeit darin gleichförmig oder $k$ constant. Es sind also $V$, $X$ die Werthe der Integrale
\SourceLeaf{220}%
\[
\int\frac{k\mathrm{d}s}{r},\quad\int\frac{k(a-x)\mathrm{d}s}{r^3}
\]
durch $A$ ausgedehnt; bezeichnen wir mit $V'$, $X'$ dieselben Integrale, wenn sie durch den übrigen Theil der Kugelfläche $B$, und mit $V^0$, $X^0$, wenn sie durch die ganze Kugelfläche erstreckt werden, so wird $V=V^0-V'$, $X=X^0-X'$. Wir wollen noch den Halbmesser der Kugel mit $R$ bezeichnen, den Anfangspunkt der Coordinaten in den Mittelpunkt der Kugel legen, und $\BareRoot{(xx+yy+zz)}$ oder den Abstand des Punktes $O$ vom Mittelpunkte der Kugel $=\rho$ setzen.

Es ist nun bekannt, dass $V^0=4\pi kR$ wird, wenn $O$ innerhalb der Kugel, hingegen $V^0=\frac{4\pi kRR}{\rho}$, wenn $O$ ausserhalb liegt; in der Kugelfläche selbst fallen beide Werthe zusammen. Der Differentialquotient $\frac{\mathrm{d}V^0}{\mathrm{d}x}$ wird daher innerhalb der Kugel $=0$, ausserhalb $=-\frac{4\pi kRRx}{\rho^3}$; auf der Kugelfläche selbst aber werden beide Werthe zugleich gelten, je nach dem Zeichen von $\mathrm{d}x$: gleich sind diese beiden Werthe nur dann, wenn $x=0$ ist, was dem Falle II des vorhergehenden Artikels entspricht.

Der Ausdruck für $X^0$, innerhalb und ausserhalb der Kugel mit $\frac{\mathrm{d}V^0}{\mathrm{d}x}$ gleichbedeutend, wird auf der Oberfläche ein leeres Zeichen, insofern eine wahre Integration unstatthaft ist, den einzigen Fall ausgenommen, wenn für die unendlich nahe liegenden Elemente der Fläche $a-x$ ein unendlich kleines von einer höhern Ordnung wird als $r$, nemlich wenn $y=0$, $z=0$. $x=\pm R$, für welchen Fall die Integration $X^0=\mp2\pi k$ gibt, also mit keinem der Werthe von $\frac{\mathrm{d}V^0}{\mathrm{d}x}$ übereinstimmend, sondern vielmehr mit dem Mittel von beiden: offenbar gehört übrigens dieser Fall zu I im vorhergehenden Artikel.

Erwägt man nun, dass wenn $O$ ein auf der Oberfläche der Kugel innerhalb $A$ liegender Punkt ist, $X'$ und $\frac{\mathrm{d}V'}{\mathrm{d}x}$ gleichbedeutend sind und bestimmte nach der Stetigkeit sich ändernde Werthe haben, so erhellt, dass das gegenseitige Verhalten zwischen $X^0-X'$ und $\frac{\mathrm{d}V^0}{\mathrm{d}x}-\frac{\mathrm{d}V'}{\mathrm{d}x}$, d. i. zwischen $X$ und $\frac{\mathrm{d}V}{\mathrm{d}x}$ ganz dasselbe ist, wie zwischen $X^0$ und $\frac{\mathrm{d}V^0}{\mathrm{d}x}$, woraus also die im vorhergehenden Artikel aufgestellten Sätze von selbst folgen.

\Article{15}
Für die allgemeinere Untersuchung ist es vortheilhaft, den Anfangspunkt der Coordinaten in einen in der Fläche selbst liegenden Punkt $P$ zu setzen, und die erste Coordinatenaxe senkrecht gegen die Berührungsebene in $P$ zu legen.
\SourceLeaf{221}%

Bezeichnen wir mit $\psi$ den Winkel zwischen der Normale auf das unbestimmte Flächenelement $\mathrm{d}s$ und der ersten Coordinatenaxe, so ist $\cos\psi.\mathrm{d}s$ die Projection von $\mathrm{d}s$ auf die Ebene der $b$ und $c$; und setzen wir
\[
\BareRoot{(bb+cc)}=\rho,\quad b=\rho\cos\theta,\quad c=\rho\sin\theta
\]
so wird $\rho\mathrm{d}\rho.\mathrm{d}\theta$ ein unbestimmtes Element dieser Ebene vorstellen, und das entsprechende Flächenelement $\mathrm{d}s=\frac{\rho\mathrm{d}\rho.\mathrm{d}\theta}{\cos\psi}$ sein; das darin enthaltene Massenelement wird also $=h\rho\mathrm{d}\rho.\mathrm{d}\theta$ sein, wenn wir zur Abkürzung $h$ für $\frac{k}{\cos\psi}$ schreiben.

Wir wollen nun untersuchen, inwiefern der Werth von $X$ sich sprungsweise ändert, indem der Punkt $O$ in der ersten Coordinatenaxe von der einen Seite der Fläche auf die andere, oder $x$ aus einem negativen Werthe in einen positiven übergeht. Für diese Frage ist es offenbar einerlei, ob wir die ganze Fläche in Betracht ziehen, oder nur einen beliebig kleinen, den Punkt $P$ einschliessenden Theil, da der Beitrag des übrigen Theils der Fläche zu dem Werthe von $X$ sich nach der Stetigkeit ändert. Es ist daher erlaubt, $\rho$ nur von $0$ bis zu einem beliebig kleinen Grenzwerthe $\rho'$ auszudehnen, und vorauszusetzen, dass in der so begrenzten Fläche $h$ und $\frac{a}{\rho}$ sich überall nach der Stetigkeit ändern. Setzen wir, für jeden bestimmten Werth von $\theta$, den Werth des Integrals $\int\frac{h(a-x)\rho\mathrm{d}\rho}{r^3}$, von $\rho=0$ bis $\rho=\rho'$ ausgedehnt, $=Q$, so wird $X=\int Q\mathrm{d}\theta$, wo die Integration von $\theta=0$, bis $\theta=2\pi$ zu erstrecken ist.

Es kommt nun darauf an, die Werthe von $X$ für $x=0$, für ein unendlich kleines positives $x$, und für ein unendlich kleines negatives (die beiden andern Coordinaten $y$, $z$ allemal $=0$ angenommen) unter einander zu vergleichen; wir bezeichnen diese drei Werthe von $X$ mit $X^0$, $X'$, $X''$, und die entsprechenden Werthe von $Q$ mit $Q^0$, $Q'$, $Q''$.

Da $r=\BareRoot{((a-x)^2+\rho\rho)}$, so erhält man, indem man $\theta$ als constant betrachtet
\[
\mathrm{d}\frac{h(a-x)}{r}=-\frac{h(a-x)\rho\mathrm{d}\rho}{r^3}+\frac{\mathrm{d}h}{\mathrm{d}\rho}.\frac{a-x}{r}.\mathrm{d}\rho+\frac{\mathrm{d}a}{\mathrm{d}\rho}.\frac{h\rho\rho}{r^3}.\mathrm{d}\rho
\]
und folglich
\[
Q=\int\frac{\mathrm{d}h}{\mathrm{d}\rho}.\frac{a-x}{r}.\mathrm{d}\rho+\int\frac{\mathrm{d}a}{\mathrm{d}\rho}.\frac{h\rho\rho}{r^3}.\mathrm{d}\rho-\frac{h'(a'-x)}{r'}+\text{Const.}
\]
wo die beiden Integrationen von $\rho=0$ bis $\rho=\rho'$ auszudehnen, und die Werthe
%
\SourceLeaf{222}%
von $h,a,r$ für $\rho=\rho'$ mit $h',a',r'$ bezeichnet sind. Als Constante hat man den Werth von $\frac{h(a-x)}{r}$ für $\rho=0$ anzunehmen, welcher wenn man die Dichtigkeit in $P$ mit $k^0$ bezeichnet, $=-k^0$ wird für ein positives $x$, und $=+k^0$ für ein negatives, indem für $\rho=0$ offenbar $a=0$, $\psi=0$, $h=k^0$, $x=\pm r$ wird. Für den Fall $x=0$ hingegen hat man als Constante den Grenzwerth von $\frac{ha}{r}$ bei unendlich abnehmendem $\rho$ anzunehmen, welcher $=0$ ist, weil $a$ ein Unendlichkleines von einer höhern Ordnung wird als $r$.

Der Werth des Integrals $\int\frac{\mathrm dh}{\mathrm d\rho}.\frac{a-x}{r}.\mathrm d\rho$ bleibt bis auf einen unendlich kleinen Unterschied derselbe, man möge $x=0$, oder unendlich klein $=\pm\varepsilon$ setzen. Zerlegt man nemlich jenes Integral in
\[
\int_0^\delta\frac{\mathrm dh}{\mathrm d\rho}.\frac{a-x}{r}.\mathrm d\rho+\int_\delta^{\rho'}\frac{\mathrm dh}{\mathrm d\rho}.\frac{a-x}{r}.\mathrm d\rho
\]
so ist klar, dass das Behauptete für den ersten Theil gilt, wenn $\delta$ unendlich klein, und für den zweiten, wenn $\frac{\delta}{\varepsilon}$ unendlich gross ist, also für das Ganze, wenn $\delta$ ein Unendlichkleines von einer niedrigern Ordnung als $\varepsilon$.

Ein ähnlicher Schluss gilt auch in Beziehung auf das Integral $\int\frac{\mathrm da}{\mathrm d\rho}.\frac{h\rho\rho}{r^3}.\mathrm d\rho$, wenn die Punkte der Fläche, welche dem bestimmten Werthe von $\theta$ entsprechen, eine Curve bilden, die in $P$ eine messbare Krümmung hat, so dass $\frac{a}{\rho\rho}$ in dem hier betrachteten Raume einen endlichen nach der Stetigkeit sich ändernden Werth erhält. Bezeichnet man nemlich diesen Werth mit $A$, so wird
\[
\frac{\mathrm da}{\mathrm d\rho}=2A\rho+\frac{\mathrm dA}{\mathrm d\rho}.\rho\rho
\]
mithin zerlegt sich jenes Integral in folgende zwei
\[
\int\frac{2\rho^3Ah\mathrm d\rho}{r^3}+\int\frac{\mathrm dA}{\mathrm d\rho}.\frac{\rho^4}{r^3}h\mathrm d\rho
\]
bei welchen beiden die Gültigkeit obiger Schlussweise von selbst klar ist.

Endlich sind auch offenbar die Werthe von $\frac{h'(a'-x)}{r'}$ für alle drei Werthe von $x$ bis auf unendlich kleine Unterschiede gleich.

Hieraus folgt also, dass $Q'+k^0$, $Q^0$, $Q''-k^0$ bis auf unendlich kleine Unterschiede gleich sind, und dasselbe wird demnach auch von
\[
\int(Q'+k^0)\mathrm d\theta,\quad\int Q^0\mathrm d\theta,\quad\int(Q''-k^0)\mathrm d\theta
\]
gelten, oder von den Grössen
\[
X'+2\pi k^0,\quad X^0,\quad X''-2\pi k^0
\]

\SourceLeaf{223}%
Man kann diesen wichtigen Satz auch so ausdrücken: der Grenzwerth von $X$, bei unendlich abnehmendem positiven $x$ ist $X^0-2\pi k^0$, bei unendlich abnehmendem negativen $x$ hingegen $X^0+2\pi k^0$, oder $X$ ändert sich zweimal sprungsweise um $-2\pi k^0$, indem $x$ aus einem negativen Werthe in einen positiven übergeht, das erstemal, indem $x$ den Werth $0$ erreicht, und das zweitemal, indem es ihn überschreitet.

\Article{16}
In der Beweisführung des vorhergehenden Artikels ist zwar vorausgesetzt, dass die Schnitte der Fläche mit den durch die erste Coordinatenaxe gelegten Ebenen in $P$ eine messbare Krümmung haben: allein unser Resultat bleibt auch noch gültig, wenn die Krümmung in $P$ unendlich gross ist, einen einzigen Fall ausgenommen. Dass $\frac a\rho$ für ein unendlich kleines $\rho$ selbst unendlich klein werden müsse, bringt schon die Voraussetzung des Vorhandenseins einer bestimmten Berührungsebene an der Fläche in $P$ mit sich; allein von einerlei Ordnung sind beide Grössen nur dann, wenn ein endlicher Krümmungshalbmesser Statt findet; bei einem unendlich kleinen Krümmungshalbmesser hingegen wird $\frac a\rho$ von einer niedrigern Ordnung sein, als $\rho$. Wir werden nun zeigen, dass unsre Resultate auch im letztern Falle ihre Gültigkeit behalten, wenn nur die Ordnungen beider Grössen \textit{vergleichbar} sind.

Nehmen wir also an, $\frac a\rho$ sei von derselben Ordnung wie $\rho^\mu$, wo $\mu$ einen endlichen positiven Exponenten bedeutet, also $\frac{a}{\rho^{1+\mu}}$ eine endliche in dem in Rede stehenden Raume nach der Stetigkeit sich ändernde Grösse, die wir mit $B$ bezeichnen wollen. Es zerfällt also das Integral $\int\frac{\mathrm da}{\mathrm d\rho}.\frac{h\rho\rho}{r^3}\mathrm d\rho$ in die beiden folgenden
\[
\int\frac{(1+\mu)\rho^{2+\mu}hB\mathrm d\rho}{r^3}+\int\frac{\rho^{3+\mu}}{r^3}.\frac{\mathrm dB}{\mathrm d\rho}.h\mathrm d\rho
\]
Auf das zweite Integral lassen sich die Schlüsse des vorhergehenden Artikels unmittelbar anwenden, auf das erste hingegen nach einer leichten Umformung. Setzt man nemlich $\frac1\mu=m$, $\rho^\mu=\sigma$ oder $\rho=\sigma^m$, so wird jenes Integral
\[
=(m+1)\int\frac{Bh\sigma^{3m}\mathrm d\sigma}{(\sigma^{2m}+(a-x)^2)^{\frac32}}
\]
Auch dieses Integral hat nun offenbar so lange nur einen unendlich kleinen Werth, als die Integration nur von $0$ bis zu einem unendlich kleinen Werthe von $\sigma$ ausgedehnt wird; für jeden endlichen Werth von $\sigma$ hingegen erhält der Coëfficient
\SourceLeaf{224}%
von $\mathrm d\sigma$ bis auf einen unendlich kleinen Unterschied einerlei Werth, man möge $x=0$ oder unendlich klein annehmen. Dies gilt also auch von dem ganzen Integral, wenn es von $\sigma=0$ bis $\sigma=\BareRoot[m]{\rho'}$ ausgedehnt wird.

Nur in einem einzigen Falle verlieren unsre Schlüsse ihre Gültigkeit, wenn nemlich $\frac a\rho$ mit keiner Potenz von $\rho$ mehr zu einerlei Ordnung gehört, wie z. B. wenn $\frac a\rho$ von derselben Ordnung wäre, wie $\frac{1}{\log\frac1\rho}$. In diesem Falle würde $Q$ bei unendlicher Annäherung des Punktes $O$ zur Fläche über alle Grenzen wachsen, und dasselbe würde auch für $X$ gelten, wenn ein solches Verhalten nicht bloss für einen oder einige Werthe von $\theta$, sondern für alle Statt fände. Es ist jedoch unnöthig, dies hier weiter zu entwickeln, da wir diesen singulären Fall von unsrer Untersuchung ohne Nachtheil ganz ausschliessen können.

\Article{17}
Wir wollen nun unter denselben Voraussetzungen und Bezeichnungen, wie im 15. Artikel, die Grösse $Y$ betrachten, wovon $\frac{hb\mathrm db.\mathrm dc}{r^3}$ ein unbestimmtes Element ist. Da $r=\BareRoot{(bb+cc+(a-x)^2)}$, und folglich
\[
\frac{\mathrm d\frac hr}{\mathrm db}=-\frac{hb}{r^3}+\frac1r.\frac{\mathrm dh}{\mathrm db}-\frac{h(a-x)}{r^3}.\frac{\mathrm da}{\mathrm db}
\]
insofern $c$ als constant betrachtet wird, so gibt die erste Integration in diesem Sinne,
\[
\int\frac{hb\mathrm db}{r^3}=\frac{h^*}{r^*}-\frac{h^{**}}{r^{**}}+\int\frac1r.\frac{\mathrm dh}{\mathrm db}.\mathrm db-\int\frac{h(a-x)}{r^3}.\frac{\mathrm da}{\mathrm db}.\mathrm db
\]
wo die Integrationen sich vom kleinsten zum grössten Werthe von $b$, für jeden bestimmten Werth von $c$ erstrecken, und mit $h^*,r^*,h^{**},r^{**}$ die jenen Grenzwerthen entsprechenden Werthe von $h$ und $r$ bezeichnet sind, Schreiben wir zur Abkürzung
\[
\frac{h^*}{r^*}-\frac{h^{**}}{r^{**}}=T,\quad\frac\rho r.\frac{\mathrm dh}{\mathrm db}-\frac{h(a-x)\rho}{r^3}.\frac{\mathrm da}{\mathrm db}=U
\]
so wird
\[
Y=\int T\mathrm dc+\iint\frac U\rho.\mathrm db.\mathrm dc
\]
\SourceLeaf{225}%
wo die Integration in Beziehung auf $c$ vom kleinsten Werthe, welchen diese Coordinate in der Fläche hat, bis zum grössten ausgedehnt werden muss. In dem doppelten Integrale stellt $\mathrm db.\mathrm dc$ die Projection eines unbestimmten Elements der Fläche auf die Ebene der $b,c$ vor, und es kann mithin auch $\rho\mathrm d\rho.\mathrm d\theta$ dafür geschrieben werden; sonach wird
\[
Y=\int T\mathrm dc+\iint U\mathrm d\rho.\mathrm d\theta
\]
wo in dem Doppelintegral von $\rho=0$ bis $\rho=\rho'$ und von $\theta=0$ bis $\theta=2\pi$ integrirt werden muss. Durch ähnliche Schlüsse, wie im 15. Artikel, erkennt man nun leicht, dass dieser Ausdruck bis auf unendlich kleine Unterschiede gleiche Werthe erhält, man möge $x=0$ oder unendlich klein annehmen, oder mit andern Worten, der Werth von $Y$ hat bei positiven und bei negativen unendlich abnehmenden Werthen von $x$ eine und dieselbe Grenze, und diese Grenze ist nichts anderes, als der Werth obiger Formel, wenn man darin $x=0$ setzt. Wir wollen nach der Analogie diesen Werth mit $Y^0$ bezeichnen, wobei jedoch bemerkt werden muss, dass man nicht sagen darf, es sei dies \textit{der} Werth von $\int\frac{kb\mathrm ds}{r^3}$ für $x=0$ (insofern dieser Ausdruck für $x=0$ eine wahre Integration nicht zulässt), sondern nur, es sei \textit{ein} Werth jenes Integrals, nemlich derjenige, welcher hervorgeht, wenn man in der oben befolgten Ordnung integrirt.

Übrigens bedarf dieses Resultat (auf ähnliche Weise wie oben Art. 16) einer Einschränkung in dem singulären Falle, wo in dem Punkte $P$ unendlich kleine Krümmungshalbmesser Statt finden, imgleichen, wenn in diesem Punkte $\frac{\mathrm dh}{\mathrm db}$ unendlich gross wird: für unsern Zweck ist es jedoch unnöthig, solche Ausnahmsfälle, die nur in einzelnen Punkten oder Linien vorkommen können (also nicht in Theilen der Fläche, sondern nur an der Grenze von Theilen), besonders zu betrachten.

Endlich ist von selbst klar, dass es sich mit der Grösse $Z$ oder dem Integrale $\int\frac{kc\mathrm ds}{r^3}$ ganz eben so verhält, wie mit $Y$, nemlich dass dieses Integral, wenn der Punkt $O$ sich in der ersten Coordinatenaxe dem Punkte $P$ unendlich nähert, einerlei Grenzwerth $Z^0$ hat, die Annäherung mag auf der positiven oder auf der negativen Seite Statt finden, und dass dieser Grenzwerth zugleich der Werth von $\iint\frac{hc\mathrm dc.\mathrm db}{r^3}$ für $x=0$ ist, insofern man zuerst nach $c$ integrirt.

\SourceLeaf{226}%
\Article{18}
Erwägen wir nun, dass die Grössen $\frac{\mathrm dV}{\mathrm dx}$, $\frac{\mathrm dV}{\mathrm dy}$, $\frac{\mathrm dV}{\mathrm dz}$ in allen Punkten des Raums, die nicht in der Fläche selbst liegen, unbedingt einerlei sind mit $X,Y,Z$, und dass $V$ sich überall nach der Stetigkeit ändert, so lässt sich aus den in dem vorhergehenden Artikel gefundenen Resultaten leicht folgern, dass in unendlich kleiner Entfernung von $P$, oder für unendlich kleine Werthe von $x,y,z$ der Werth von $V$ bis auf unendlich kleine Grössen höherer Ordnung genau, ausgedrückt wird durch
\[
V^0+x(X^0-2\pi k^0)+yY^0+zZ^0
\]
wenn $x$ positiv ist, oder durch
\[
V^0+x(X^0+2\pi k^0)+yY^0+zZ^0
\]
wenn $x$ negativ ist, wo mit $V^0$ der Werth von $V$ in dem Punkte $P$ selbst, oder für $x=0$, $y=0$, $z=0$ bezeichnet ist. Betrachten wir also die Werthe von $V$ in einer durch $P$ gelegten geraden Linie, die mit den drei Coordinataxen die Winkel $A,B,C$ macht, bezeichnen mit $t$ ein unbestimmtes Stück dieser Linie und mit $t^0$ den Werth von $t$ in dem Punkte $P$, so wird, wenn $t-t^0$ unendlich klein ist, bis auf ein Unendlichkleines höherer Ordnung genau
\[
V=V^0+(t-t^0)(X^0\cos A+Y^0\cos B+Z^0\cos C\mp2\pi k^0\cos A)
\]
das obere Zeichen für positive, das untere für negative Werthe von $(t-t^0)\cos A$ geltend, oder es hat $\frac{\mathrm dV}{\mathrm dt}$ in dem Punkte $P$ für ein spitzes $A$ zwei verschiedene Werthe, nemlich
\[
\begin{gathered}
X^0\cos A+Y^0\cos B+Z^0\cos C-2\pi k^0\cos A\text{ und}\\
X^0\cos A+Y^0\cos B+Z^0\cos C+2\pi k^0\cos A
\end{gathered}
\]
je nachdem $\mathrm dt$ als positiv oder als negativ betrachtet wird. Für den Fall, wo $A$ ein rechter Winkel ist, also die gerade Linie die Fläche nur berührt, fallen beide Ausdrücke zusammen, und es wird
\[
\frac{\mathrm dV}{\mathrm dt}=Y^0\cos B+Z^0\cos C
\]
\begin{center}*\qquad\qquad*\\{}*\end{center}

\SourceLeaf{227}%
Die bisher vorgetragenen Sätze sind zwar ihrem wesentlichen Inhalte nach nicht neu, durften aber des Zusammenhanges wegen. als nothwendige Vorbereitungen zu den nachfolgenden Untersuchungen nicht übergangen werden, in. welchen eine Reihe neuer Lehrsätze entwickelt werden wird.

\Article{19}
Es sei $V$ das Potential eines Systems von Massen $M',M'',M'''\ldots$, die sich in den Punkten $P',P'',P'''\ldots$ befinden; $v$ das Potential eines zweiten Systems von Massen $m',m'',m'''\ldots$, die in den Punkten $p',p'',p'''\ldots$ angenommen werden; ferner seien $V',V'',V'''\ldots$ die Werthe von $V$ in den letztern Punkten, und $v',v'',v'''\ldots$ die Werthe von $v$ in den Punkten $P',P'',P'''\ldots$ Man hat dann die Gleichung
\[
M'v'+M''v''+M'''v'''+\text{u. s. f.}=m'V'+m''V''+m'''V'''+\text{u. s. f.}
\]
die auch durch $\sum Mv=\sum mV$ ausgedrückt wird, wenn unbestimmt $M$ jede Masse des ersten, $m$ jede Masse des zweiten Systems vorstellt. In der That ist sowohl $\sum Mv$ als $\sum mV$ nichts anderes, als das Aggregat aller Combinationen $\frac{Mm}{\rho}$, wenn $\rho$ die gegenseitige Entfernung der Punkte bezeichnet, in welchen sich die betreffenden Massen $M,m$ befinden.

Befinden sich die Massen des einen Systems, oder beider, nicht in discreten Punkten, sondern auf Linien, Flächen oder körperliche Räume nach der Stetigkeit vertheilt, so behält obige Gleichung ihre Gültigkeit, wenn man anstatt der Summe das entsprechende Integral substituirt.

Ist also z. B. das zweite Massensystem in einer Fläche so vertheilt, dass auf das Flächenelement $\mathrm ds$ die Masse $k\mathrm ds$ kommt, so wird $\sum Mv=\int kV\mathrm ds$, oder wenn ähnliches auch von dem ersten System gilt, so dass das Flächenelement $\mathrm dS$ die Masse $K\mathrm dS$ enthält, wird $\int Kv\mathrm dS=\int kV\mathrm ds$. Es ist von Wichtigkeit, in Beziehung auf letztern Fall zu bemerken, dass diese Gleichung noch gültig bleibt, wenn beide Flächen coincidiren; der Kürze wegen wollen wir aber die Art, wie diese Erweiterung des Satzes strenge gerechtfertigt werden kann, hier jetzt nur nach ihren Hauptmomenten andeuten. Es ist nemlich nicht schwer nachzuweisen, dass diese beiden Integrale, insofern sie sich auf Eine und dieselbe Fläche beziehen, die Grenzwerthe von denen sind, die sich auf zwei getrennte Flächen
\SourceLeaf{228}%
beziehen, indem man die Entfernung derselben von einander unendlich abnehmen lässt, zu welchem Zweck man nur diese beiden Flächen gleich und parallel anzunehmen braucht. Unmittelbar einleuchtend ist zwar diese Beweisart nur in sofern, als die vorgegebene Fläche so beschaffen ist, dass die Normalen in allen ihren Punkten mit Einer geraden Linie spitze Winkel machen. Eine Fläche, wo diese Bedingung fehlt (wie allemal, wenn von einer geschlossenen Fläche die Rede ist), wird zuvor in zwei oder mehrere Theile zu zerlegen sein, die einzeln jener Bedingung Genüge leisten, wodurch es leicht wird, diesen Fall auf den vorigen zurückzuführen.

\Article{20}
Wenden wir das Theorem des vorhergehenden Artikels auf den Fall an, wo das zweite Massensystem mit gleichförmiger Dichtigkeit $k=1$ auf eine Kugelfläche vertheilt ist, deren Halbmesser $=R$, so ist das daraus entspringende Potential $v$ im Innern der Kugel constant $=4\pi R$; in jedem Punkte ausserhalb der Kugel, dessen Entfernung vom Mittelpunkte $=r$, wird $v=\frac{4\pi RR}{r}$, oder eben so gross, wie im Mittelpunkte das Potential von einer in jenem Punkte angenommenen Masse $4\pi RR$; auf der Oberfläche der Kugel fallen beide Werthe von $v$ zusammen. Befindet sich also das erste Massensystem ganz im Innern der Kugel, so wird $\sum Mv$ äqual dem Producte der Gesammtmasse dieses Systems in $4\pi R$; ist aber jenes Massensystem ganz ausserhalb der Kugel, so wird $\sum Mv$ äqual dem Producte des Potentials dieser Masse im Mittelpunkte der Kugel in $4\pi RR$; ist endlich das erste Massensystem auf der Oberfläche der Kugel nach der Stetigkeit vertheilt, so sind für $\int Kv\mathrm dS$ beide Ausdrücke gleichgültig. Es folgt hieraus der

\textsc{Lehrsatz.} Bedeutet $V$ das Potential einer wie immer vertheilten Masse in dem Elemente einer mit dem Halbmesser $R$ beschriebenen Kugelfläche $\mathrm ds$, so wird, durch die ganze Kugelfläche integrirt,
\[
\int V\mathrm ds=4\pi(RM^0+RRV^0)
\]
wenn man mit $M^0$ die ganze im Innern der Kugel befindliche Masse, mit $V^0$ das Potential der ausserhalb befindlichen Masse im Mittelpunkt der Kugel bezeichnet, und dabei die Massen, die etwa auf der Oberfläche der Kugel stetig vertheilt sein mögen, nach Belieben den äussern oder innern Massen zuordnet.

\SourceLeaf{229}%
\Article{21}
\textsc{Lehrsatz.} Das Potential $V$ von Massen, die sämmtlich ausserhalb eines zusammenhängenden Raumes liegen, kann nicht in einem Theile dieses Raumes einen constanten Werth und zugleich in einem andern Theile desselben einen verschiedenen Werth haben.

\textit{Beweis.} Nehmen wir an, es sei in jedem Punkte des Raums $A$ das Potential constant $=a$, und in jedem Punkte eines andern an $A$ grenzenden keine Masse enthaltenden Raumes $B$ (algebraisch) grösser als $a$. Man construire eine Kugel, wovon ein Theil in $B$, der übrige Theil aber nebst dem Mittelpunkte in $A$ enthalten ist, welche Construction allemal möglich sein wird. Ist nun $R$ der Halbmesser dieser Kugel, und $\mathrm ds$ ein unbestimmtes Element ihrer Oberfläche, so ist nach dem Lehrsatze des vorigen Artikels $\int V\mathrm ds=4\pi RRa$, und $\int(V-a)\mathrm ds=0$, was unmöglich ist, da für den Theil der Oberfläche, welcher in $A$ liegt, $V-a=0$, und für den übrigen Theil der Voraussetzung zu Folge nicht $=0$, sondern positiv ist.

Auf ganz ähnliche Weise erhellt die Unmöglichkeit, dass in allen Punkten eines an $A$ grenzenden Raumes $V$ kleiner sei als $a$.

Offenbar müsste aber wenigstens einer dieser beiden Fälle Statt finden, wenn unser Theorem falsch wäre.

Dieser Lehrsatz enthält folgende zwei Sätze:

I. Wenn der die Massen enthaltende Raum schalenförmig einen massenleeren Raum umschliesst, und das Potential in einem Theile dieses Raumes einen constanten Werth hat, so gilt dieser für alle Punkte des ganzen eingeschlossenen Raumes.

II. Wenn das Potential der in einen endlichen Raum eingeschlossenen Massen in irgend einem Theile des äussern Raumes einen constanten Werth hat, so gilt dieser für den ganzen unendlichen äussern Raum.

Zugleich erhellt leicht, dass in diesem zweiten Fall der constante Werth des Potentials kein anderer als $0$ sein kann. Denn wenn man mit $M$ das Aggregat aller Massen, falls sie sämmtlich einerlei Zeichen haben, oder im entgegengesetzten Fall das Aggregat der positiven oder der negativen Massen allein, je nachdem jene oder diese überwiegen, bezeichnet, so ist das Potential in einem Punkte, dessen Entfernung von dem nächsten Massenelemente $=r$ ist, jedenfalls, abso%
\SourceLeaf{230}%
lut genommen, kleiner als $\frac Mr$, welcher Bruch offenbar im äussern Raume kleiner als jede angebliche Grösse werden kann.

\Article{22}
\textsc{Lehrsatz.} Ist $\mathrm ds$ das Element einer einen zusammenhängenden endlichen Raum begrenzenden Fläche, $P$ die Kraft, welche irgendwie vertheilte Massen in $\mathrm ds$ in der auf die Fläche normalen Richtung ausüben, wobei eine nach innen oder nach aussen gerichtete Kraft als positiv betrachtet wird, je nachdem anziehende oder abstossende Massen als positiv gelten: so wird das Integral $\int P\mathrm ds$ über die ganze Fläche ausgedehnt $=4\pi M+2\pi M'$, wenn $M$ das Aggregat der im Innern des Raumes befindlichen, $M'$ das der auf der Oberfläche nach der Stetigkeit vertheilten Massen bedeuten.

\textit{Beweis.} Bezeichnet man mit $U\mathrm d\mu$ denjenigen Theil von $P$, welcher von dem Massenelemente $\mathrm d\mu$ herrührt, mit $r$ die Entfernung des Elements $\mathrm d\mu$ von $\mathrm ds$, und mit $u$ den Winkel, welchen in $\mathrm ds$ die nach Innen gerichtete Normale mit $r$ macht, so ist $U=\frac{\cos u}{rr}$. Es ist aber in Beziehung auf jedes bestimmte $\mathrm d\mu$, vermöge eines in der \textit{Theoria Attractionis corporum sphaeroidicorum ellipticorum} Art. 6 bewiesenen Lehrsatzes $\int\frac{\cos u}{rr}.\mathrm ds=0$, $2\pi$ oder $4\pi$, je nachdem $\mathrm d\mu$ ausserhalb des durch die Fläche begrenzten Raumes, in der Fläche selbst, oder innerhalb jenes Raumes liegt. Da nun $\int P\mathrm ds$ dem Gesammtbetrage aller $\mathrm d\mu.\int U\mathrm ds$ gleichkommt, so ergibt sich hieraus unser Theorem von selbst.

In Beziehung auf den hier benutzten Hülfssatz muss noch bemerkt werden, dass derselbe, in der Gestalt wie er a. a. O. ausgesprochen ist, für einen speciellen Fall einer Modification bedarf. Es bedeutet nemlich $r$ die Entfernung eines \textit{gegebenen Punktes} von dem Elemente $\mathrm ds$, und für den Fall, wo dieser Punkt in der Fläche selbst liegt, ist die Formel $\int\frac{\cos u}{rr}.\mathrm ds=2\pi$ nur insofern richtig, als die Stetigkeit der Krümmung der Fläche in dem Punkte nicht verletzt wird. Eine solche Verletzung findet aber Statt, wenn der Punkt in einer Kante oder Ecke liegt, und dann muss anstatt $2\pi$ der Inhalt derjenigen Figur gesetzt werden, welche durch die sämmtlichen von da ausgehenden die Fläche tangirenden geraden Linien aus einer um den Punkt als Mittelpunkt mit dem Halbmesser $1$ beschriebenen Kugelfläche ausgeschieden wird. Da jedoch solche Ausnahmsfälle nur Linien oder Punkte, also nicht \textit{Theile} der Fläche, sondern nur Scheidungs%
\SourceLeaf{231}%
grenzen zwischen Theilen betreffen, so hat dies offenbar auf die von dem Hülfssatze hier gemachte Anwendung gar keinen Einfluss.

\Article{23}
Wir legen durch jeden Punkt der Fläche eine Normale, und bezeichnen mit $p$ die Entfernung eines unbestimmten Punktes derselben von dem in die Fläche selbst gesetzten Anfangspunkte, auf der innern Seite der Fläche als positiv betrachtet. Das Potential der Massen $V$ kann als Function von $p$ und zweien andern veränderlichen Grössen betrachtet werden, die auf irgendwelche Art die einzelnen Punkte der Fläche von einander unterscheiden, und eben so verhält es sich mit dem partiellen Differentialquotienten $\frac{\mathrm dV}{\mathrm dp}$, dessen Werth hier aber nur für die in die Fläche selbst fallenden Punkte, oder für $p=0$ in Betracht gezogen werden soll. Da dieser mit $P$ völlig gleichbedeutend ist, wenn Massen sich nur in dem innern Raume, oder in dem äussern, oder in beiden befinden, keine Masse aber auf die Fläche selbst vertheilt ist, so hat man in diesem Falle
\[
\int\frac{\mathrm dV}{\mathrm dp}.\mathrm ds=4\pi M
\]
In dem Falle hingegen, wo die ganze Masse bloss auf der Fläche selbst vertheilt ist, so dass das Element $\mathrm ds$ die Masse $k\mathrm ds$ enthält, bleiben $\frac{\mathrm dV}{\mathrm dp}$ und $P$ nicht mehr gleichbedeutend; letztere Grösse stellt hier offenbar in Beziehung auf $p$ dasselbe vor, was $X^0$ in Beziehung auf $x$ im 15. Artikel; $\frac{\mathrm dV}{\mathrm dp}$ hingegen hat zwei verschiedene Werthe, nemlich $P-2\pi k$ und $P+2\pi k$, jenachdem $\mathrm dp$ als positiv oder als negativ betrachtet wird. Da nun $\int k\mathrm ds$ offenbar der ganzen auf die Fläche vertheilten Masse $M'$ gleich, und gemäss dem Lehrsatze des vorhergehenden Artikels $\int P\mathrm ds=2\pi M'$ wird, so hat man
\[
\int\frac{\mathrm dV}{\mathrm dp}.\mathrm ds=0\quad\text{oder}\quad\int\frac{\mathrm dV}{\mathrm dp}.\mathrm ds=4\pi M'
\]
jenachdem für $\frac{\mathrm dV}{\mathrm dp}$ der auf der innern, oder der auf der äussern Seite der Fläche geltende Werth überall verstanden wird, und es verhält sich also mit dem Integrale $\int\frac{\mathrm dV}{\mathrm dp}.\mathrm ds$ im erstern Falle genau eben so, als wenn die Masse $M'$ zum äussern Raume, im zweiten, als ob sie zum innern Raume gehörte.

Es gilt daher, bei irgendwie vertheilten Massen, die Gleichung
\[
\int\frac{\mathrm dV}{\mathrm dp}.\mathrm ds=4\pi M
\]
%
\SourceLeaf{232}allgemein, in dem Sinne dass $M$ die im innern Raume enthaltene Masse bedeutet, wohlverstanden, dass, wenn auch auf der Oberfläche selbst stetig vertheilte Massen sich befinden, diese den innern zugerechnet, oder davon ausgeschlossen werden müssen, jenachdem man für $\frac{\mathrm dV}{\mathrm dp}$ den auf die Aussenseite oder auf die Innenseite sich beziehenden Werth gewählt hat.

Sind demnach im Innern des Raumes gar keine Massen enthalten, so ist, wenn jedenfalls unter $\frac{\mathrm dV}{\mathrm dp}$ der auf die Innenseite sich beziehende Werth verstanden wird,
\[
\int\frac{\mathrm dV}{\mathrm dp}.\mathrm ds=0
\]
\Article{24}
Unter denselben Voraussetzungen, wie am Schluss des vorhergehenden Artikels, und indem wir den in Rede stehenden Raum mit $T$, und die in dem Elemente desselben $\mathrm dT$ durch die ausserhalb des Raumes oder auch nach der Stetigkeit in der Oberfläche vertheilten Massen entspringende ganze Kraft mit $q$ bezeichnen, haben wir folgenden wichtigen

\textsc{Lehrsatz.} Es ist
\[
\int V\frac{\mathrm dV}{\mathrm dp}.\mathrm ds=-\int qq\,\mathrm dT
\]
wenn das erste Integral über die ganze Fläche, das zweite durch den ganzen Raum $T$ ausgedehnt wird.

\textit{Beweis.} Indem wir rechtwinklige Coordinaten $x,y,z$ einführen, betrachten wir zuvörderst eine der Axe der $x$ parallele den Raum $T$ schneidende gerade Linie, wo also $y,z$ constante Werthe haben. Aus der identischen Gleichung
\[
\frac{\mathrm d}{\mathrm dx}(V\frac{\mathrm dV}{\mathrm dx})=(\frac{\mathrm dV}{\mathrm dx})^2+V\frac{\mathrm d\mathrm dV}{\mathrm dx^2}
\]
folgt, dass das Integral
\[
\int((\frac{\mathrm dV}{\mathrm dx})^2+V\frac{\mathrm d\mathrm dV}{\mathrm dx^2})\,\mathrm dx
\]
durch dasjenige Stück jener geraden Linie ausgedehnt, welches innerhalb $T$ fällt, der Differenz der beiden Werthe von $V\frac{\mathrm dV}{\mathrm dx}$ am Anfangs- und Endpunkte gleich wird, insofern die gerade Linie die Grenzfläche nur zweimal schneidet, oder allgemein $=\sum\varepsilon V\frac{\mathrm dV}{\mathrm dx}$, indem für $V\frac{\mathrm dV}{\mathrm dx}$ die einzelnen Werthe in den ver\SourceLeaf{233}schiedenen Durchschnittspunkten gesetzt werden, und $\varepsilon$ in den ungeraden Durchschnittspunkten (dem ersten, dritten u.\,s.\,f.) $=-1$, in den geraden $=+1$. Betrachten wir ferner längs dieser geraden Linie den prismatischen Raum, wovon das Rechteck $\mathrm dy.\mathrm dz$ ein Querschnitt, also $\mathrm dx.\mathrm dy.\mathrm dz$ ein Element ist, so wird das Integral
\[
\int((\frac{\mathrm dV}{\mathrm dx})^2+V\frac{\mathrm d\mathrm dV}{\mathrm dx^2})\,\mathrm dT
\]
ausgedehnt durch denjenigen Theil von $T$, welcher in jenen prismatischen Raum fällt, $=\sum\varepsilon V\frac{\mathrm dV}{\mathrm dx}.\mathrm dy.\mathrm dz$. Dieses Prisma scheidet aus der Grenzfläche zwei, oder allgemein eine gerade Anzahl von Stücken aus, und wenn jedes derselben mit $\mathrm ds$ bezeichnet wird, mit $\xi$ hingegen der Winkel zwischen der Axe der $x$ und der nach innen gerichteten Normale auf $\mathrm ds$, so ist $\mathrm dy.\mathrm dz=\pm\cos\xi.\mathrm ds$, das obere Zeichen für die ungeraden, das untere für die geraden Durchschnittspunkte genommen. Es wird folglich das obige Integral
\[
=-\sum V\frac{\mathrm dV}{\mathrm dx}.\cos\xi.\mathrm ds
\]
wo die Summation sich auf sämmtliche betreffende Flächenelemente bezieht. Wird nun der ganze Raum $T$ in lauter solche prismatische Elemente zerlegt, so werden auch die sämmtlichen correspondirenden Theile der Fläche diese ganz erschöpfen, und mithin
\[
\int((\frac{\mathrm dV}{\mathrm dx})^2+V\frac{\mathrm d\mathrm dV}{\mathrm dx^2})\,\mathrm dT=-\int V\frac{\mathrm dV}{\mathrm dx}.\cos\xi.\mathrm ds
\]
sein, indem die erste Integration durch den ganzen Raum $T$, die zweite über die ganze Fläche erstreckt wird. Offenbar ist nun $\cos\xi$ gleich dem partiellen Differentialquotienten $\frac{\mathrm dx}{\mathrm dp}$, indem $p$ die im Art.\ 23 festgelegte Bedeutung hat, und $x$ als Function von $p$ und zwei andern veränderlichen die einzelnen Punkte der Fläche von einander unterscheidenden Grössen betrachtet werden kann, folglich
\[
\int((\frac{\mathrm dV}{\mathrm dx})^2+V\frac{\mathrm d\mathrm dV}{\mathrm dx^2}).\mathrm dT=-\int V\frac{\mathrm dV}{\mathrm dx}.\frac{\mathrm dx}{\mathrm dp}.\mathrm ds
\]
Es ist übrigens von selbst klar, dass in dem Falle, wo die Fläche selbst Massen enthält, und also $\frac{\mathrm dV}{\mathrm dx}$ zwei verschiedene Werthe hat, hier immer der auf den innern Raum sich beziehende zu verstehen ist.

Durch ganz ähnliche Schlüsse findet man
\SourceLeaf{234}\[
\begin{gathered}
\int((\frac{\mathrm dV}{\mathrm dy})^2+V\frac{\mathrm d\mathrm dV}{\mathrm dy^2})\,\mathrm dT=-\int V\frac{\mathrm dV}{\mathrm dy}.\frac{\mathrm dy}{\mathrm dp}.\mathrm ds\\
\int((\frac{\mathrm dV}{\mathrm dz})^2+V\frac{\mathrm d\mathrm dV}{\mathrm dz^2})\,\mathrm dT=-\int V\frac{\mathrm dV}{\mathrm dz}.\frac{\mathrm dz}{\mathrm dp}.\mathrm ds
\end{gathered}
\]

Addirt man nun diese drei Gleichungen zusammen, und erwägt, dass im Raume $T$
\[
\begin{gathered}
\frac{\mathrm d\mathrm dV}{\mathrm dx^2}+\frac{\mathrm d\mathrm dV}{\mathrm dy^2}+\frac{\mathrm d\mathrm dV}{\mathrm dz^2}=0\\
(\frac{\mathrm dV}{\mathrm dx})^2+(\frac{\mathrm dV}{\mathrm dy})^2+(\frac{\mathrm dV}{\mathrm dz})^2=qq
\end{gathered}
\]
und an der Grenzfläche
\[
\frac{\mathrm dV}{\mathrm dx}.\frac{\mathrm dx}{\mathrm dp}+\frac{\mathrm dV}{\mathrm dy}.\frac{\mathrm dy}{\mathrm dp}+\frac{\mathrm dV}{\mathrm dz}.\frac{\mathrm dz}{\mathrm dp}=\frac{\mathrm dV}{\mathrm dp}
\]
so erhält man $\int qq\,\mathrm dT=-\int V.\frac{\mathrm dV}{\mathrm dp}.\mathrm ds$, welches unser Lehrsatz selbst ist, der unter Zuziehung des letzten Satzes des vorhergehenden Artikels noch allgemeiner sich so ausdrücken lässt
\[
\int qq\,\mathrm dT=\int(A-V)\frac{\mathrm dV}{\mathrm dp}.\mathrm ds
\]
wenn $A$ eine beliebige constante Grösse bedeutet.
\Article{25}
\textsc{Lehrsatz.} Wenn unter denselben Voraussetzungen, wie im vorhergehenden Artikel, das Potential $V$ in allen Punkten der Grenzfläche des Raumes $T$ einerlei Werth hat, so gilt dieser Werth auch für sämmtliche. Punkte des Raumes selbst, und es findet in dem ganzen Raume eine vollständige Destruction der Kräfte Statt.

\textit{Beweis.} Wenn in dem erweiterten Lehrsatze des vorhergehenden Artikels für $A$ der constante Grenzwerth des Potentials angenommen wird, so erhellt, dass $\int qq\,\mathrm dT=0$ wird, also nothwendig $q=0$ in jedem Punkte des Raumes $T$, mithin auch $\frac{\mathrm dV}{\mathrm dx}=0$, $\frac{\mathrm dV}{\mathrm dy}=0$, $\frac{\mathrm dV}{\mathrm dz}=0$, und folglich $V$ im ganzen Raume $T$ constant.
\Article{26}
\textsc{Lehrsatz.} Wenn von Massen, welche sich bloss innerhalb des endlichen Raumes $T$, oder auch, ganz oder theilweise nach der Stetigkeit vertheilt auf des\SourceLeaf{235}sen Oberfläche $S$ befinden, das Potential in allen Punkten von $S$ einen constanten Werth $=A$ hat, so wird das Potential in jedem Punkte $O$ des äussern unendlichen Raumes $T'$

\noindent erstlich, wenn $A=0$ ist, gleichfalls $=0$,

\noindent zweitens, wenn $A$ nicht $=0$ ist, kleiner als $A$ und mit demselben Zeichen wie $A$ behaftet sein.

\textit{Beweis.} I. Zuvörderst soll bewiesen werden, dass das Potential in $O$ keinen ausserhalb der Grenzen $0$ und $A$ fallenden Werth haben kann. Nehmen wir an, es finde in $O$ ein solcher Werth $B$ für das Potential Statt, und bezeichnen mit $C$ eine beliebige zugleich zwischen $B$ und $0$ und zwischen $B$ und $A$ fallende Grösse. Indem man von $O$ nach allen Richtungen gerade Linien ausgehen lässt, wird es auf jeder derselben einen Punkt $O'$ geben, in welchem das Potential $=C$ wird, und zwar so, dass die ganze Linie $OO'$ dem Raume $T'$ angehört. Dies folgt unmittelbar aus der Stetigkeit der Änderung des Potentials, welches, wenn die gerade Linie hinlänglich fortgesetzt wird, entweder von $B$ in $A$ übergeht, oder unendlich abnimmt, jenachdem die gerade Linie die Fläche $S$ trifft, oder nicht (vergl.\ die Bemerkung am Schlusse des 21.\ Artikels). Der Inbegriff aller Punkte $O'$ bildet dann eine geschlossene Fläche, und da das Potential in derselben constant $=C$ ist, so muss es nach dem Lehrsatze des vorhergehenden Artikels denselben Werth in allen Punkten des von dieser Fläche eingeschlossenen Raumes haben, da es doch in $O$ den von $C$ verschiedenen Werth $B$ hat. Die Voraussetzung führt also nothwendig auf einen Widerspruch.

Für den Fall $A=0$ ist hiedurch unser Lehrsatz vollständig bewiesen; für den zweiten Fall, wo $A$ nicht $=0$ ist, soweit, dass erhellt, das Potential könne in keinem Punkte von $T'$ grösser als $A$, oder mit entgegengesetztem Zeichen behaftet sein.

II. Um für den zweiten Fall unsern Beweis vollständig zu machen, beschreiben wir um $O$ als Mittelpunkt mit einem Halbmesser $R$, der kleiner ist als die kleinste Entfernung des Punkts $O$ von $S$, eine Kugelfläche, zerlegen sie in Elemente $\mathrm ds$, und bezeichnen das Potential in jedem Elemente mit $V$; das Potential in $O$ soll wieder mit $B$ bezeichnet werden. Nach dem Lehrsatze des 20.\ Artikels wird dann das über die ganze Kugelfläche ausgedehnte Integral
\[
\int V\mathrm ds=4\pi RRB,\quad\text{und folglich}\quad\int(V-B)\mathrm ds=0
\]
\SourceLeaf{236}Diese Gleichheit kann aber nur bestehen, wenn $V$ entweder in allen Punkten der Kugelfläche constant $=B$, oder wenn $V$ in verschiedenen Theilen der Kugelfläche in entgegengesetztem Sinne von $B$ verschieden ist. In der ersten Voraussetzung würde nach Art.\ 25 das Potential im ganzen innern Raume der Kugel und daher nach Art 21 im ganzen unendlichen Raume $T'$ constant, und zwar $=0$ sein müssen, im Widerspruche mit der Voraussetzung, dass es an der Grenze dieses Raumes, auf der Fläche $S$, von $0$ verschieden ist, und der Unmöglichkeit, dass es sich von da ab sprungsweise ändere. Die zweite Voraussetzung hingegen würde mit dem unter I: bewiesenen im Widerspruch stehen, wenn $B$ entweder $=0$ oder $=A$ wäre. Es muss daher nothwendig $B$ \textit{zwischen} $0$ und $A$ fallen.
\Article{27}
\textsc{Lehrsatz.} In dem Lehrsatze des vorhergehenden Artikels kann der erste Fall, oder der Werth $0$ des constanten Potentials $A$, nur dann Statt finden, wenn die Summe aller Massen selbst $=0$ ist, und der zweite nur dann, wenn diese Summe nicht $=0$ ist.

\textit{Beweis.} Es sei $\mathrm ds$ das Element der Oberfläche irgend einer den Raum $T$ einschliessenden Kugel, $R$ ihr Halbmesser, $M$ die Summe aller Massen und $V$ deren Potential in $\mathrm ds$. Da nach dem Lehrsatze des 20.\ Artikels das Integral $\int V\mathrm ds=4\pi RM$ wird, im ersten Falle oder für $A=0$ aber nach dem vorhergehenden Lehrsatze das Potential $V$ in allen Punkten der Kugelfläche $=0$ wird, im zweiten hingegen kleiner als $A$ und mit demselben Zeichen behaftet, so wird im ersten Fall $4\pi RM=0$, also $M=0$, im zweiten hingegen $4\pi RM$ und also auch $M$ mit demselben Zeichen behaftet sein müssen wie $A$. Zugleich erhellt, dass in diesem zweiten Falle $4\pi RM$ kleiner sein wird als $\int A\mathrm ds$ oder $4\pi RRA$, mithin $M$ kleiner als $RA$, oder $A$ grösser als $\frac{M}{R}$.

Der zweite Theil dieses Lehrsatzes, in Verbindung mit dem Lehrsatze des vorhergehenden Artikels, kann offenbar auch auf folgende Art ausgesprochen werden:

Wenn von Massen, die in einem von einer geschlossenen Fläche begrenzten Raume enthalten, oder auch theilweise in der Fläche selbst stetig vertheilt sind, die algebraische Summe $=0$ ist, und ihr Potential in allen Punkten der Fläche einen constanten Werth hat, so wird dieser Werth nothwendig selbst $=0$
\SourceLeaf{237}sein, zugleich für den ganzen unendlichen äussern Raum gelten, und folglich in diesem ganzen äussern Raume die Wirkung der Kräfte aus jenen Massen sich vollständig destruiren.
\Article{28}
Man wird sich leicht überzeugen, dass sämmtliche Schlüsse der beiden vorhergehenden Artikel ihre Gültigkeit behalten, wenn $S$ eine nicht geschlossene Fläche ist, und die Massen bloss in derselben enthalten sind. Hier fällt der Raum $T$ ganz weg; alle Punkte, die nicht in der Fläche selbst liegen, gehören dem unendlichen äussern Raume an, und wenn das Potential in der Fläche überall den constanten von $0$ verschiedenen Werth $A$ hat, wird es ausserhalb derselben überall einen kleinern Werth haben, der dasselbe Zeichen hat.

Das auf den ersten Fall, $A=0$, bezügliche bleibt zwar auch hier wahr, aber inhaltleer, da in diesem Fall das Potential $V$ in allen Punkten des Raumes $=0$ wird, mithin auch überall $\frac{\mathrm dV}{\mathrm dt}=0$, wenn $t$ irgend eine gerade Linie bedeutet, woraus man leicht nach Art.\ 18 schliesst, dass die Dichtigkeit in der Fläche überall $=0$ sein muss, also die Fläche gar keine Masse enthalten kann.

Diese letztere Bemerkung gilt übrigens allgemein, wenn die Massen bloss in der Fläche selbst enthalten sein sollen, auch wenn sie eine geschlossene ist, da offenbar nach dem Lehrsatz des 25.\ Artikels der Werth des Potentials in diesem Fall auch in dem ganzen innern Raume $=0$ sein wird.
\Article{29}
Ehe wir zu den folgenden Untersuchungen fortschreiten, in denen Massen, nach der Stetigkeit in eine Fläche vertheilt, eine Hauptrolle spielen, muss eine wesentliche bei der Vertheilung Statt findende Verschiedenheit hervorgehoben werden, indem nemlich entweder nur Massen von einerlei Zeichen (die wir der Kürze wegen immer als positiv betrachten werden) zugelassen werden, oder auch Massen von entgegengesetzten Zeichen. Ist eine Masse $M$ auf einer Fläche so vertheilt, dass auf jedes Element der Fläche $\mathrm ds$ die Masse $m\mathrm ds$ kommt, wo also nach unserm bisherigen Gebrauche $m$ die Dichtigkeit genannt, und $\int m\mathrm ds$ über die ganze Fläche ausgedehnt $=M$ wird, so nennen wir dies eine \textit{gleichartige} Vertheilung, wenn $m$ überall positiv, oder wenigstens nirgends negativ ist; wenn hingegen in einigen Stellen $m$ positiv, in andern negativ ist, so soll die Verthei\SourceLeaf{238}lung eine \textit{ungleichartige} Vertheilung heissen, wobei also $M$ nur die algebraische Summe der Massentheile, oder der absolute Unterschied der positiven und der negativen Massen ist. Ein ganz specieller Fall ungleichartiger Vertheilung ist der, wo $M=0$ wird, und wo es freilich anstössig scheinen mag, sich des Ausdrucks, die Masse $0$ sei über die Fläche vertheilt, noch zu bedienen.
\Article{30}
Es ist von selbst klar, dass, wie auch immer eine Masse $M$ über eine Fläche \textit{gleichartig} vertheilt sein möge, das daraus entspringende überall positive Potential $V$ in jedem Punkte der Fläche grösser sein wird, als $\frac{M}{r}$, wenn $r$ die grösste Entfernung zweier Punkte der Fläche von einander bedeutet: diesen Werth selbst könnte das Potential nur in einem Endpunkte der Linie $r$ haben, wenn die ganze Masse in dem andern Endpunkte concentrirt wäre, ein Fall, der hier gar nicht in Frage kommt, indem nur von stetiger Vertheilung die Rede sein soll, wo jedem Elemente der Fläche $\mathrm ds$ nur eine unendlich kleine Masse $m\mathrm ds$ entspricht. Das Integral $\int Vm\mathrm ds$ über die ganze Fläche ausgedehnt, ist also jedenfalls grösser als $\int\frac{M}{r}m\mathrm ds$ oder $\frac{MM}{r}$, und so muss es nothwendig eine gleichartige Vertheilungsart geben, für welche jenes Integral einen Minimumwerth hat. Es mag nun hier im Voraus als eines der Ziele der folgenden Untersuchungen bezeichnet werden, zu beweisen, dass bei einer solchen Vertheilung, wo $\int Vm\mathrm ds$ seinen Minimumwerth erhält, das Potential $V$ in jedem Punkte der Fläche einerlei Werth haben wird, dass dabei keine Theile der Fläche leer bleiben können, und dass es nur eine einzige solche Vertheilung gibt. Der Kürze wegen wollen wir aber die Untersuchung schon von Anfang an in einer weiter umfassenden Gestalt ausführen.
\Article{31}
Es bedeute $U$ eine Grösse, die in jedem Punkte der Fläche einen bestimmten endlichen nach der Stetigkeit sich ändernden Werth hat. Es wird dann das Integral
\[
\Omega=\int(V-2U)m\mathrm ds
\]
über die ganze Fläche ausgedehnt, zwar nach Verschiedenheit der gleichartigen Vertheilung der Masse $M$, sehr ungleiche Werthe haben können; allein offenbar
\SourceLeaf{239}muss für Eine solche Vertheilungsart ein Minimumwerth dieses Integrals Statt finden. Es soll nun ein Beweis gegeben werden für den

\textsc{Lehrsatz,} dass bei solcher Vertheilungsart

1. die Differenz $V-U=W$ überall in der Fläche, wo sie wirklich mit Theilen von $M$ belegt ist, einen constanten Werth haben wird;

2. dass, falls Theile der Fläche dabei unbelegt bleiben, $W$ in denselben grösser sein muss, oder wenigstens nicht kleiner sein kann, als jener constante Werth.

I. Zuvörderst soll bewiesen werden, dass wenn anstatt einer Verthei\-lungsweise eine andere unendlich wenig davon verschiedene angenommen wird, indem $m+\mu$ an die Stelle von $m$ gesetzt wird, die daraus entspringende Variation von $\Omega$ durch $2\int W\mu\mathrm ds$ ausgedrückt werden wird.

In der That ist, wenn wir die Variationen von $\Omega$ und $V$ mit $\delta\Omega$ und $\delta V$ bezeichnen,
\[
\delta\Omega=\int\delta V.m\mathrm ds+\int(V-2U)\mu\mathrm ds
\]
Allein zugleich ist $\int\delta V.m\mathrm ds=\int V\mu\mathrm ds$, wie leicht aus dem Lehrsatze des 19.\ Artikels erhellt, indem $\delta V$ nichts anders ist, als das Potential derjenigen Massenvertheilung, wobei $\mu$ die Dichtigkeit in jedem Flächenelemente vorstellt, und also was hier $V,m,\delta V,\mu$ ist, dort für $V,K,v,k$ angenommen werden kann, so wie $\mathrm ds$ zugleich für $\mathrm dS$ und $\mathrm ds$. Es wird folglich
\[
\delta\Omega=\int(2V-2U)\mu\mathrm ds=2\int W\mu\mathrm ds
\]

II. Offenbar sind die Variationen $\mu$ allgemein an die Bedingung geknüpft, dass $\int\mu\mathrm ds=0$ werden muss; für die gegenwärtige Untersuchung aber auch noch an die zweite, dass $\mu$ in den unbelegten Theilen der Fläche, wenn solche vorhanden sind, nicht negativ sein darf, weil sonst die Vertheilung aufhören würde, eine gleichartige zu sein.

III. Nehmen wir nun an, dass bei einer bestimmten Vertheilung von $M$ ungleiche Werthe der Grösse $W$ in den verschiedenen Theilen der Fläche Statt finden. Es sei $A$ eine Grösse, die zwischen den ungleichen Werthen von $W$ liegt; $P$ das Stück der Fläche, wo die Werthe von $W$ grösser, $Q$ dasjenige, wo sie kleiner sind, als $A$; es seien ferner $p,q$ gleich grosse Stücke der Fläche, jenes zu $P$, dieses zu $Q$ gehörig. Dies vorausgesetzt, legen wir der Variation
\SourceLeaf{240}von $m$ überall in $p$ den constanten negativen Werth $\mu=-\nu$, in $q$ hingegen überall den positiven $\mu=\nu$, und in allen übrigen Theilen der Fläche den Werth $0$ bei. Offenbar wird hiedurch der ersten Bedingung in II Genüge geleistet; die zweite hingegen wird noch erfordern, dass $p$ keine unbelegte Theile enthalte, was immer bewirkt werden kann, wenn nur nicht das ganze Stück $P$ unbelegt ist.

Der Erfolg hievon wird aber sein, dass $\delta\Omega$ einen negativen Werth erhält, wie man leicht sieht, wenn man diese Variation in die Form $2\int(W-A)\mu\mathrm ds$ setzt.

Es erhellt hieraus, dass wenn bei einer gegebenen Vertheilung entweder in dem belegten Stücke der Fläche ungleiche Werthe von $W$ vorkommen, oder wenn, bei Statt findender Gleichheit der Werthe in dem belegten Stücke, kleinere in dem nichtbelegten Theile angetroffen werden, durch eine abgeänderte Vertheilung eine Verminderung von $\Omega$ erreicht werden kann, und dass folglich bei dem Minimumwerthe nothwendig die in obigem Lehrsatze ausgesprochenen Bedingungen erfüllt sein müssen.
\Article{32}
Wenn wir jetzt für unsern speciellen Fall (Art.\ 30), wo $U=0$ ist, also $W$ das blosse Potential der auf die Fläche vertheilten Masse, und $\Omega$ das Integral $\int Vm\mathrm ds$ bedeutet, mit dem Lehrsatze des vorhergehenden Artikels den im 28.\ Artikel angeführten verbinden, so folgt von selbst, dass bei dem Minimumwerth von $\int Vm\mathrm ds$ die Fläche gar keine unbelegte Theile haben kann; denn sonst würde, auch wenn die ganze Fläche eine geschlossene ist, der belegte Theil eine ungeschlossene und hinsichtlich derselben der unbelegte Theil als dem äussern Raume angehörig zu betrachten sein, mithin darin nach Art.\ 28 das Potential einen kleinern Werth haben müssen als in der belegten Fläche, während der Lehrsatz des vorhergehenden Artikels einen kleinern Werth ausschliesst.

Es ist also erwiesen, dass es eine gleichartige Vertheilung einer gegebenen Masse über die ganze Fläche gibt, wobei kein Theil leer bleibt, und woraus ein in allen Punkten der Fläche gleiches Potential hervorgeht. Was zum vollständigen Beweise des im 30.\ Artikel aufgestellten Lehrsatzes jetzt noch fehlt, nemlich die Nachweisung, dass es nur Eine dies leistende Vertheilungsart geben kann, wird weiter unten als Theil eines allgemeineren Lehrsatzes erscheinen.

Dass, wenn der Minimumwerth für $\int Vm\mathrm ds$ Statt finden soll, kein Theil der Fläche unbelegt bleiben darf, kann offenbar auch so ausgedrückt werden:
\SourceLeaf{241}Bei jeder Vertheilung, wobei ein endliches Stück der Fläche leer bleibt, erhält das Integral $\int Vm\mathrm ds$ einen Werth, der den Minimumwerth um eine endliche Differenz übertrifft.
\Article{33}
Der eigentliche Hauptnerv der im 31.\ Artikel entwickelten Beweisführung beruht auf der Evidenz, mit welcher die Existenz eines Minimumwerths für $\Omega$ unmittelbar erkannt wird, solange man sich auf die gleichartigen Vertheilungen einer gegebenen Masse beschränkt. Fände eine gleiche Evidenz auch ohne diese Beschränkung Statt, so würden die dortigen Schlüsse ohne weiteres zu dem Resultate führen, \textit{dass es allemal, wenn nicht eine gleichartige, doch eine ungleichartige Vertheilung der gegebenen Masse gibt, für welche $W=V-U$ in allen Punkten der Fläche einen constanten Werth erhält}, indem dann die zweite Bedingung (Art.\ 31.\ II) wegfällt. Allein da jene Evidenz verloren geht, sobald wir die Beschränkung auf gleichartige Vertheilungen fallen lassen, so sind wir genöthigt, den strengen Beweis jenes wichtigsten Satzes unserer ganzen Untersuchung auf einem etwas künstlichern Wege zu suchen. Der folgende scheint am einfachsten zum Ziele zu führen.

Wir betrachten zunächst drei verschiedene Massenvertheilungen, bei welchen wir anstatt der unbestimmten Zeichen für Dichtigkeit $m$ und Potential $V$ folgende besondere gebrauchen:
\[
\begin{array}{rll}
\mathrm{I.}&m=m^0,&V=V^0\\
\mathrm{II.}&m=m',&V=V'\\
\mathrm{III.}&m=\mu,&V=v
\end{array}
\]
Die Vertheilung I ist diejenige gleichartige der positiven Masse $M$, für welche $\int Vm\mathrm ds$ seinen Minimumwerth erhält.

II. ist die gleichartige Vertheilung derselben Masse $M$, für welche $\int(V-2\varepsilon U)m\mathrm ds$ seinen Minimumwerth erhält, wo $\varepsilon$ einen beliebigen constanten Coëfficienten bedeutet.

III. hängt so von I und II ab, dass $\mu=\frac{m'-m^0}{\varepsilon}$, und ist alo eine ungleichartige Vertheilung, in welcher die Gesammtmasse $=0$ wird.

Es ist nun nach dem im 31.\ Artikel bewiesenen constant $V^0$ in der ganzen
%
\SourceLeaf{242}Fläche; $V'-\varepsilon U$ in der Fläche, so weit sie bei der zweiten Vertheilung belegt ist, und daher in demselben Stücke der Fläche auch $v-U$, weil $v=\frac{V'-V^0}{\varepsilon}$.

Ob in der zweiten Vertheilung die ganze Fläche belegt ist, oder ob ein grösseres oder kleineres Stück unbelegt bleibt, wird von dem Coëfficienten $\varepsilon$ abhangen. Da die zweite Vertheilung in die erste übergeht, wenn $\varepsilon=0$ wird, so wird allgemein zu reden das für einen bestimmten Werth von $\varepsilon$ unbelegt gebliebene Stück der Fläche sich verengern, wenn $\varepsilon$ abnimmt, und sich schon ganz füllen, ehe $\varepsilon$ den Werth $0$ erreicht hat. In singulären Fällen aber kann es sich auch so verhalten, dass immer ein Stück unbelegt bleibt, so lange $\varepsilon$ von $0$ verschieden ist und nicht das entgegengesetzte Zeichen annimmt. Für unsern Zweck ist es zureichend, $\varepsilon$ unendlich klein anzunehmen, wo sich leicht nachweisen lässt, dass jedenfalls kein endliches Flächenstück unbelegt bleiben kann. Denn im entgegengesetzten Falle würde nach der Schlussbemerkung des Art.\ 32 das Integral $\int V'm'\mathrm ds$ um einen endlichen Unterschied grösser sein müssen als $\int V^0m^0\mathrm ds$: wird dieser Unterschied mit $e$ bezeichnet, so ist der Unterschied der beiden Integrale
\[
\int(V'-2\varepsilon U)m'\mathrm ds-\int(V^0-2\varepsilon U)m^0\mathrm ds=e-2\varepsilon\int U(m'-m^0)\mathrm ds
\]
welcher für ein unendlich kleines $\varepsilon$ einen positiven Werth behält, im Widerspruch mit der Voraussetzung, dass $\int(V-2\varepsilon U)m\mathrm ds$ in der zweiten Vertheilung seinen Minimumwerth hat.

Man schliesst hieraus, dass wenn man in der dritten Vertheilung für $\mu$ den Grenzwerth von $\frac{m'-m^0}{\varepsilon}$, bei unendlicher Abnahme von $\varepsilon$, annimmt, $v-U$ in der ganzen Fläche einen constanten Werth hat.

Bilden wir nun eine vierte Vertheilung, wobei $m=m^0+\mu$ gesetzt wird, die ganze Masse also $=M$ bleibt, so wird das daraus entspringende Potential $=V^0+v$ sein, mithin in der ganzen Fläche die Grösse $U$ um die constante Differenz $V^0+v-U$ übertreffen, wodurch also der oben ausgesprochene Lehrsatz erwiesen ist.

\Article{34}
Es bleibt noch übrig, zu beweisen, dass nur Eine Vertheilungsart einer gegebenen Masse $M$ möglich ist, bei welcher $V-U$ in der ganzen Fläche constant ist. In der That, gäbe es zwei verschiedene dies leistende Vertheilungsar\SourceLeaf{243}ten, so würde, wenn man $m$ und $V$ in der ersten mit $m'$, $V'$, in der zweiten mit $m''$, $V''$ bezeichnet, von einer dritten Massenvertheilung, in welcher $m=m'-m''$ angenommen wird, das Potential $=V'-V''$ und folglich constant sein, und die Gesammtmasse $=0$. Das constante Potential müsste daher nach Art.\ 27 nothwendig $=0$ sein, und folglich nach Art.\ 28 auch $m'-m''=0$, oder die beiden Vertheilungen identisch.

Endlich muss noch erwähnt werden, dass es immer eine Massenvertheilung gibt, wobei die Differenz $V-U$ einen \textit{gegebenen} constanten Werth erhält. Bedeutet nemlich $\alpha$ einen beliebigen constanten Coëfficienten, so wird, indem wir die Bezeichnungen für die erste und dritte Vertheilung im vorhergehenden Artikel beibehalten, das Potential derjenigen Vertheilung, wobei $m=\alpha m^0+\mu$ angenommen wird, $=\alpha V^0+v$ sein, und dem constanten Unterschiede $\alpha V^0+v-U$ durch gehörige Bestimmung des Coëfficienten $\alpha$ jeder beliebige Werth ertheilt werden können. Die Gesammtmasse dieser Vertheilung ist dann aber nicht mehr willkürlich, sondern $=\alpha M$. Übrigens erhellt auf dieselbe Art wie vorhin, dass auch diese Vertheilungsbedingung nur auf eine einzige Art erfüllt werden kann.

\Article{35}
Die wirkliche Bestimmung der Vertheilung der Masse auf einer gegebenen Fläche für jede vorgeschriebene Form von $U$ übersteigt in den meisten Fällen die Kräfte der Analyse in ihrem gegenwärtigen Zustande. Der einfachste Fall, wo sie in unsrer Gewalt ist, ist der einer ganzen Kugelfläche; wir wollen jedoch sofort den allgemeinern behandeln, wo die Fläche von der Kugelfläche sehr wenig abweicht, und Grössen von höherer Ordnung, als die Abweichung selbst, vernachlässigt werden dürfen.

Es sei $R$ der Halbmesser der Kugel, $r$ die Entfernung jedes Punktes im Raume von ihrem Mittelpunkte, $u$ der Winkel zwischen $r$ und einer festen geraden Linie, $\lambda$ der Winkel zwischen der durch diese gerade Linie und $r$ gelegten Ebene und einer festen Ebene. Der Abstand eines unbestimmten Punktes in der gegebenen geschlossenen Fläche vom Mittelpunkte der Kugel sei $=R(1+\gamma z)$, wo $\gamma$ ein constanter sehr kleiner Factor ist, dessen höhere Potenzen vernachlässigt werden, $z$ hingegen eben so wie $U$ Functionen von $u$ und $\lambda$.

\SourceLeaf{244}Das Potential $V$ der auf die Kugelfläche vertheilten Masse wird in jedem Punkte des äussern Raumes durch eine nach Potenzen von $r$ fallende Reihe ausgedrückt werden, welcher wir die Form geben
\[
A^0\frac Rr+A'\left(\frac Rr\right)^2+A''\left(\frac Rr\right)^3+\text{u.\,s.\,f.}
\]
in jedem Punkte des innern Raumes hingegen durch die steigende Reihe
\[
B^0+B'\frac rR+B''\left(\frac rR\right)^2+B'''\left(\frac rR\right)^3+\text{u.\,s.\,f.}
\]
Die Coëfficienten $A^0,A',A''$ u.\,s.\,f.\ sind Functionen von $u$ und $\lambda$, welche bekannten partiellen Differentialgleichungen Genüge leisten, \textit{Allg.\ Th.\ d.\ Erdm.}\ Art.\ 18, und eben so $B^0,B',B''$ u.\,s.\,f.\ Auf der vorgegebenen Fläche soll nun das Potential einer gegebenen Function von $u$ und $\lambda$ gleich werden, nemlich $V=U$, also
\[
\left(\frac rR\right)^{\frac12}V=(1+\gamma z)^{\frac12}U
\]
Nehmen wir also an, dass $(1+\gamma z)^{\frac12}U$ in eine Reihe
\[
P^0+P'+P''+P'''+\text{u.\,s.\,w.}
\]
entwickelt sei, dergestalt, dass die einzelnen Glieder $P^0$, $P'$, $P''$, $P'''$ u.\,s.\,f.\ gleichfalls den gedachten Differentialgleichungen Genüge leisten, und erwägen, dass die beiden obigen Reihen für das Potential bis zur Fläche selbst gültig bleiben müssen, so erhellt, dass
\[
\begin{aligned}
&P^0+P'+P''+P'''+\text{u.\,s.\,f.}\\
&\qquad=A^0(1+\gamma z)^{-\frac12}+A'(1+\gamma z)^{-\frac32}+A''(1+\gamma z)^{-\frac52}+\text{u.\,s.\,f.}\\
&\qquad=B^0(1+\gamma z)^{\frac12}+B'(1+\gamma z)^{\frac32}+B''(1+\gamma z)^{\frac52}+\text{u.\,s.\,f.}
\end{aligned}
\]
sein wird. Wir schliessen hieraus, dass, wenn man Grössen der Ordnung $\gamma$ vernachlässigt,
\[
P^0+P'+P''+\text{u.\,s.\,f.}=A^0+A'+A''+\text{u.\,s.\,f.}
\]
und also (da eine Function von $u$, $\lambda$ nur auf Eine Art in eine Reihe entwickelt werden kann, deren Glieder den erwähnten Differentialgleichungen Genüge leisten)
\[
P^0=A^0,\qquad P'=A',\qquad P''=A''\quad\text{u.\,s.\,f.}
\]
Eben so wird, Grössen der Ordnung $\gamma$ vernachlässigt,
\[
P^0=B^0,\qquad P'=B',\qquad P''=B''\quad\text{u.\,s.\,f.}
\]

\SourceLeaf{245}Setzt man also (I)
\[
\begin{aligned}
A^0&=P^0+\gamma a^0,& B^0&=P^0-\gamma b^0\\
A'&=P'+\gamma a',& B'&=P'-\gamma b'\\
A''&=P''+\gamma a'',& B''&=P''-\gamma b''\\
A'''&=P'''+\gamma a''',& B'''&=P'''-\gamma b'''\\
&\text{u.\,s.\,f.}
\end{aligned}
\]
wo offenbar auch $a^0,a',a'',a'''$ u.\,s.\,f., ingleichen $b^0,b',b'',b'''$ u.\,s.\,f.\ den erwähnten Differentialgleichungen Genüge leisten werden, und substituirt diese Werthe in den obigen Gleichungen, indem man dabei Grössen von der Ordnung $\gamma\gamma$ vernachlässigt, so wird, nachdem mit $\gamma$ dividirt ist, bis auf Fehler von der Ordnung $\gamma$ genau
\[
\begin{aligned}
a^0+a'+a''+a'''+\text{u.\,s.\,f.}&=\tfrac12 z(P^0+3P'+5P''+7P'''+\text{u.\,s.\,f.})\\
b^0+b'+b''+b'''+\text{u.\,s.\,f.}&=\tfrac12 z(P^0+3P'+5P''+7P'''+\text{u.\,s.\,f.})
\end{aligned}
\]
Es ist also, bis auf Fehler der Ordnung $\gamma$ genau,
\[
b^0=a^0,\qquad b'=a',\qquad b''=a''\quad\text{u.\,s.\,f.}
\]
und folglich, bis auf Fehler der Ordnung $\gamma\gamma$ genau, (II)
\[
B^0=P^0-\gamma a^0,\qquad B'=P'-\gamma a',\qquad B''=P''-\gamma a''\quad\text{u.\,s.\,f.}
\]

Der Differentialquotient $\frac{\mathrm dV}{\mathrm dr}$ hat in der Fläche selbst zwei verschiedene Werthe, und der auf ein negatives $\mathrm dr$ oder auf die innere Seite sich beziehende übertrifft den auf der äussern Seite geltenden um $4\pi m\cos\theta$, wenn $m$ die Dichtigkeit an der Durchschnittsstelle und $\theta$ den Winkel zwischen $r$ und der Normale bezeichnet (Art.\ 13, wo $t,A,k^0$ dasselbe bedeuten, was hier $r,\theta,m$ sind). Man findet diese beiden Werthe, wenn man die beiden im innern und äussern Raume geltenden Ausdrücke für $V$ nach $r$ differentiirt, und dann $r=R(1+\gamma z)$ setzt. Es ist also der erste
\[
=\frac1R\{B'+2B''(1+\gamma z)+3B'''(1+\gamma z)^2+\text{u.\,s.\,f.}\}
\]
und der zweite
\[
-\frac1R\{A^0(1+\gamma z)^{-2}+2A'(1+\gamma z)^{-3}+3A''(1+\gamma z)^{-4}+\text{u.\,s.\,f.}\}
\]

\SourceLeaf{246}Wir haben also, wenn wir die Differenz mit $R(1+\gamma z)^{\frac32}$ multipliciren,
\[
\begin{aligned}
&4\pi mR\cos\theta.(1+\gamma z)^{\frac32}\\
&\quad=\phantom{{}+{}}A^0(1+\gamma z)^{-\frac12}+2A'(1+\gamma z)^{-\frac32}+3A''(1+\gamma z)^{-\frac52}+\text{u.\,s.\,f.}\\
&\qquad+B'(1+\gamma z)^{\frac32}+2B''(1+\gamma z)^{\frac52}+3B'''(1+\gamma z)^{\frac72}+\text{u.\,s.\,f.}
\end{aligned}
\]
Substituiren wir hierin statt $A^0,A'$ u.\,s.\,f.\ die Werthe aus I, und statt $B^0,B'$ u.\,s.\,w.\ die Werthe aus II, und lassen weg, was von der Ordnung $\gamma\gamma$ ist, so erhalten wir
\[
\begin{aligned}
4\pi mR\cos\theta.(1+\gamma z)^{\frac32}&=P^0+3P'+5P''+7P'''+\text{u.\,s.\,f.}\\
&\quad+\gamma(a^0+a'+a''+a'''+\text{u.\,s.\,f.})\\
&\quad-\tfrac12\gamma z(P^0+3P'+5P''+\text{u.\,s.\,f.})
\end{aligned}
\]
folglich, da die beiden letzten Reihen bis auf Grössen der Ordnung $\gamma\gamma$ einander destruiren,
\[
m=\frac{(1+\gamma z)^{-\frac32}}{4\pi R\cos\theta}.(P^0+3P'+5P''+7P'''+\text{u.\,s.\,f.})
\]
womit die Aufgabe gelöst ist. Anstatt $(1+\gamma z)^{-\frac32}$ kann man auch schreiben $1-\frac32\gamma z$, und den Divisor $\cos\theta$ weglassen, insofern, wenigstens allgemein zu reden, $\theta$ von der Ordnung $\gamma$, und also $\cos\theta$ von $1$ nur um eine Grösse der Ordnung $\gamma\gamma$ verschieden ist.

Für den Fall einer Kugel, wo $\gamma=0$, hat man in aller Schärfe
\[
m=\tfrac1{4\pi R}(P^0+3P'+5P''+7P'''+\text{u.\,s.\,f.})
\]
indem $P^0+P'+P''+P'''+\text{u.\,s.\,f.}$ die Entwicklung von $U$ selbst vorstellt.

\Article{36}
Die Grösse $U$ ist in den bisherigen Untersuchungen unbestimmt gelassen: die Anwendung derselben auf den Fall, wo für $U$ das Potential eines gegebenen Massensystems angenommen wird, bahnt uns nun den Weg zu folgendem wichtigen

\textsc{Lehrsatz.} Anstatt einer beliebigen gegebenen Massenvertheilung $D$, welche entweder bloss auf den innern von einer geschlossenen Fläche $S$ begrenzten Raum beschränkt ist, oder bloss auf den äussern Raum, lässt sich eine Massenvertheilung $E$ bloss auf der Fläche selbst substituiren, mit dem Erfolge, dass die
\SourceLeaf{247}Wirkung von $E$ der Wirkung von $D$ gleich wird, in allen Punkten des äussern Raumes für den ersten Fall, oder in allen Punkten des innern Raumes für den zweiten.

Es wird dazu nur erfordert, dass, indem das Potential von $D$ in jedem Punkte von $S$ mit $U$, das Potential von $E$ hingegen mit $V$ bezeichnet wird, in der ganzen Fläche für den ersten Fall $V-U=0$, für den zweiten aber nur constant werde. Es wird nemlich $-U$ das Potential einer Vertheilung $D'$ sein, die der $D$ entgegengesetzt ist (so dass an die Stelle jedes Massentheils ein entgegengesetztes tritt), also $V-U$ das Potential der zugleich bestehenden Vertheilungen $D'$ und $E$; die Wirkungen daraus werden sich folglich im ersten Fall im ganzen äussern Raume, im zweiten im ganzen innern destruiren (Artt.\ 27 und 25), oder die Wirkungen von $D$ und $E$ werden in den betreffenden Räumen gleich sein. Übrigens wird die ganze Masse in $E$ für den ersten Fall der Masse in $D$ gleich sein, im zweiten aber willkürlich bleiben.

Der Lehrsatz, welcher in der \textit{Intensitas vis magneticae} Art.\ 2 angekündigt, und auch in der \textit{Allgemeinen Theorie des Erdmagnetismus} an verschiedenen Stellen angeführt ist, erscheint jetzt als ein specieller Fall des hier bewiesenen.

\Article{37}
Obgleich, wie schon im 35.\ Artikel bemerkt ist, die wirkliche vollständige Ausmittelung der Vertheilung $E$ in den meisten Fällen unüberwindliche Schwierigkeiten darbietet, so gibt es doch einen, wo sie mit grosser Leichtigkeit geschehen kann, und der hier noch besonders angeführt zu werden verdient. Dies ist nemlich der, wo $U$ constant, also $S$ eine Gleichgewichtsfläche für das gegebene Massensystem $D$ ist. Man sieht leicht, dass hier nur von dem Falle die Rede zu sein braucht, wo $D$ im innern Raume angenommen wird, und nicht die Gesammtmasse $=0$ ist, da sonst gar keine Wirkung da sein würde, die durch eine Massenvertheilung auf $S$ ersetzt zu werden brauchte.

Es sei $O$ ein Punkt der Fläche $S$, und $r$ eine gerade Linie, welche die Fläche daselbst unter rechten Winkeln schneidet, und in der Richtung von Innen nach Aussen als wachsend betrachtet wird; es sei ferner $-C$ der Werth des Differentialquotienten $\frac{\mathrm dU}{\mathrm dr}$ in $O$, und $m$ die Dichtigkeit, welche bei der Massenvertheilung $E$ in $O$ Statt hat. Der Differentialquotient $\frac{\mathrm dV}{\mathrm dr}$ wird in $O$ zwei verschiedene Werthe haben; der auf die äussere Seite sich beziehende wird,
\SourceLeaf{248}weil in der Fläche und im ganzen äussern Raume $V=U$ ist, dem Differentialquotienten $\frac{\mathrm dU}{\mathrm dr}$ gleich, also $=-C$ sein; der auf die innere Seite sich beziehende hingegen $=0$, weil $V$ in der Fläche und im ganzen innern Raume constant ist. Da nun aber der zweite Werth um $4\pi m$ grösser ist als der erste, so haben wir $4\pi m=C$ oder $m=\frac C{4\pi}$. Offenbar ist $C$ nichts anderes, als die aus der Massenvertheilung $D$ entspringende Kraft, und hat mit der Gesammtmasse einerlei Zeichen.

\clearpage
\thispagestyle{empty}\SourceLeaf{249}
\pdfbookmark[0]{Dioptrische Untersuchungen}{orig-dioptrische-title}\hypertarget{orig-dioptrische-title}{}\zlabel{orig-dioptrische-title}
\begin{center}
\vspace*{0.6in}
{\Large DIOPTRISCHE UNTERSUCHUNGEN\par}
\vspace{0.6in}
VON\par
\vspace{0.5in}
{\large CARL FRIEDRICH GAUSS\par}
\vspace{0.4in}
DER KÖNIGL. SOCIETÄT ÜBERGEBEN MDCCCXL DECEMBER X.\par
\vfill
\rule{0.85\textwidth}{0.3pt}\par
Abhandlungen der königlichen Gesellschaft der Wissenschaften zu Göttingen Band I.\par
Göttingen \textsc{mdcccxliii}.\par
\rule{0.85\textwidth}{0.3pt}
\end{center}
\clearpage
\SourceLeaf{251}
\fancyhead[L]{\small Dioptrische Untersuchungen}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{orig-dioptrische-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\pdfbookmark[0]{Dioptrische Untersuchungen}{orig-dioptrische-body}\hypertarget{orig-dioptrische-body}{}\zlabel{orig-dioptrische-body}
\begin{center}
DIOPTRISCHE UNTERSUCHUNGEN.
\end{center}
\medskip
Die Betrachtung des Weges, welchen durch Linsengläser solche Lichtstrahlen nehmen, die gegen die gemeinschaftliche Axe derselben sehr wenig geneigt sind, und der davon abhangenden Erscheinungen, bietet sehr elegante Resultate dar, welche durch die Arbeiten von \textsc{Cotes}, \textsc{Euler}, \textsc{Lagrange} und \textsc{Möbius} erschöpft scheinen könnten, aber doch noch mehreres zu wünschen übrig lassen. Ein wesentlicher Mangel der von jenen Mathematikern aufgestellten Sätze ist, dass dabei die Dicke der Linsen vernachlässigt wird, wodurch ihnen ein ihren Werth sehr verringernder Charakter von Ungenauigkeit und Naturwidrigkeit aufgeprägt wird. Ohne in Abrede zu stellen, dass für manche andere dioptrische Untersuchungen, namentlich für diejenigen, wobei die sogenannte Abweichung wegen der Kugelgestalt der Linsenflächen in Betracht gezogen wird, die anfängliche Vernachlässigung der Dicke der Linsen sehr nützlich, ja nothwendig wird, um einfachere und geschmeidigere Vorschriften für Überschläge und erste Annäherungen zu gewinnen, wird man sich doch gern einer solchen Aufopferung aller Schärfe da enthoben sehen, wo es ohne allen oder ohne erheblichen Verlust für die Einfachheit der Resultate geschehen kann. Auf einen den mathematischen Sinn unangenehm berührenden Mangel an Präcision stossen wir zum Theil schon bei den ersten Begriffsbestimmungen der Dioptrik. Die Begriffe von Axe und Brennpunkt einer Linse stehen zwar mit Schärfe fest; allein nicht so ist es mit
%
\SourceLeaf{252}der Brennweite, welche die meisten Schriftsteller als die Entfernung des Brennpunkts der Linse von ihrem Mittelpunkte erklären, indem sie von vorne her entweder stillschweigend voraussetzen, oder ausdrücklich bevorworten, dass die Dicke der Linse hiebei wie unendlich klein betrachtet werde, wodurch also für wirkliche Linsen die Brennweite eine Unbestimmtheit von der Ordnung der Dicke der Linsen behält. Wo es einmal genauer genommen wird, rechnet man jene Entfernung bald von der dem Brennpunkte nächsten Oberfläche der Linse, bald von dem sogenannten optischen Mittelpunkte derselben, bald von demjenigen Punkte, welcher zwischen der Vorderfläche und Hinterfläche mitten inne liegt, und von allen diesen Bestimmungen wieder verschieden ist derjenige Werth, welcher bei der Vergleichung der Grösse des Bildes eines unendlich entfernten Gegenstandes mit der scheinbaren Grösse des letztern zum Grunde gelegt werden muss, welche letztere Bestimmung in der That die einzige zweckmässige ist.

Ich habe daher für nicht überflüssig gehalten, diesen an sich ganz elementaren Untersuchungen einige Blätter zu widmen, vornehmlich um zu zeigen, dass bei den oben erwähnten eleganten Sätzen ohne Verlust für ihre Einfachheit die Dicke der Linsen mit berücksichtigt werden kann. Nur die Beschränkung auf solche Strahlen, die gegen die Axe unendlich wenig geneigt sind, soll hier beibehalten, oder die Abweichung wegen der Kugelgestalt bei Seite gesetzt werden.

\Article{1}
Die Bestimmung der Lage aller in dieser Untersuchung vorkommenden Punkte geschieht durch rechtwinklige Coordinaten $x,y,z$, wobei vorausgesetzt wird, dass die Mittelpunkte der verschiedenen Brechungsflächen in der Axe der $x$ liegen, und nur solche Lichtstrahlen betrachtet werden, die mit dieser Axe einen sehr kleinen Winkel machen: die Coordinaten $x$ werden, bei ganz willkürlichem Anfangspunkte, als wachsend angenommen in dem Sinne der Richtung der Lichtstrahlen.

Wir betrachten zuerst die Wirkung Einer Brechung auf den Weg eines Lichtstrahls. Es sei das Brechungsverhältniss beim Übergange aus dem ersten Mittel in das zweite wie $\frac1n$ zu $\frac1{n'}$, oder wie $n'$ zu $n$. Wir bezeichnen mit $M$ den Mittelpunkt der sphärischen Scheidungsfläche zwischen den beiden Mitteln, mit $N$ den Durchschnittspunkt dieser Fläche mit der ersten Coordinatenaxe; zugleich sollen mit denselben Buchstaben auch die diesen Punkten entsprechenden
\SourceLeaf{253}Werthe von $x$ bezeichnet werden, was in der Folge auch bei andern Punkten der ersten Coordinatenaxe eben so gehalten werden soll. Es sei ferner $r=M-N$, oder $r$ der Halbmesser der Scheidungsfläche, positiv oder negativ, je nachdem das erste Mittel an der convexen oder an der concaven Seite liegt; $P$ der Punkt, wo der Lichtstrahl die Scheidungsfläche trifft, und $\theta$ der (spitze) Winkel zwischen $MP$ und der Axe der $x$.

Die von einem Lichtstrahle vor der Brechung beschriebene gerade Linie wird durch zwei Gleichungen bestimmt, denen wir folgende Formel geben:
\[
\begin{aligned}
y&=\frac\beta n(x-N)+b\\
z&=\frac\gamma n(x-N)+c
\end{aligned}
\]
und eben so seien die Gleichungen für die von demselben Lichtstrahle nach der Brechung beschriebene gerade Linie
\[
\begin{aligned}
y&=\frac{\beta'}{n'}(x-N)+b'\\
z&=\frac{\gamma'}{n'}(x-N)+c'
\end{aligned}
\]
Es kommt also darauf an, die Abhängigkeit der vier Grössen $\beta',\gamma',b',c'$ von $\beta,\gamma,b,c$ zu entwickeln. Für den Punkt $P$ wird
\[
x=N+r(1-\cos\theta)
\]
also, weil für denselben sowohl die ersten als die zweiten Gleichungen gelten,
\[
\frac\beta n.r(1-\cos\theta)+b=\frac{\beta'}{n'}.r(1-\cos\theta)+b'
\]
und folglich, da $\beta,\beta',\theta$ als unendlich kleine Grössen erster Ordnung gelten, bis auf Grössen dritter Ordnung genau
\[
b'=b\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\qquad(1)
\]
und eben so
\[
c'=c\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\qquad(1)
\]

Eine durch $M$ senkrecht gegen die Axe der $x$ gelegte Ebene werde von dem ersten (nöthigenfalls verlängerten) Wege des Lichtstrahls in $Q$, von dem zweiten in $Q'$ geschnitten. Da $PQ'$ mit $PQ$ und $PM$ in Einer Ebene liegt, so sind $M,Q,Q'$ in Einer geraden Linie. Bezeichnet man mit $\lambda,\lambda'$ die Winkel, welche diese gerade Linie mit $PQ,PQ'$ macht, so werden offenbar
\SourceLeaf{254}$MQ.\sin\lambda,MQ'.\sin\lambda'$ den Producten aus dem positiv genommenen Halbmesser der Kugelfläche in die Sinus des Einfallswinkels und des gebrochenen Winkels gleich, also den Zahlen $n',n$ proportional sein, mithin
\[
MQ'=\frac{n.MQ.\sin\lambda}{n'\sin\lambda'}
\]
Da nun für den Punkt $Q$
\[
\begin{aligned}
y&=b+\frac{\beta r}n\\
z&=c+\frac{\gamma r}n
\end{aligned}
\]
für den Punkt $Q'$ hingegen
\[
\begin{aligned}
y&=b'+\frac{\beta'r}{n'}\\
z&=c'+\frac{\gamma'r}{n'}
\end{aligned}
\]
wird, und die beiden letztern Coordinaten sich zu den beiden erstern wie $MQ'$ zu $MQ$ verhalten, so hat man
\[
\begin{aligned}
b'+\frac{\beta'r}{n'}&=\frac{n\sin\lambda}{n'\sin\lambda'}.\left(b+\frac{\beta r}n\right)\\
c'+\frac{\gamma'r}{n'}&=\frac{n\sin\lambda}{n'\sin\lambda'}.\left(c+\frac{\gamma r}n\right)
\end{aligned}
\]
oder
\[
\begin{aligned}
\beta'&=\frac{nb+\beta r}{r}.\frac{\sin\lambda}{\sin\lambda'}-\frac{n'b'}r\\
\gamma'&=\frac{nc+\gamma r}{r}\raisebox{0.55em}{.}\frac{\sin\lambda}{\sin\lambda'}-\frac{n'c'}r
\end{aligned}
\]
Diese Ausdrücke sind strenge richtig; allein, da $\lambda,\lambda'$ vom rechten Winkel um Grössen erster Ordnung, also ihre Sinus von der Einheit um Grössen zweiter Ordnung verschieden sind, so wird, auf Grössen dritter Ordnung genau,
\[
\left.\begin{aligned}
\beta'&=\beta-\frac{n'-n}r.b=\beta+\frac{n'-n}{N-M}.b\\
\gamma'&=\gamma-\frac{n'-n}r.c=\gamma+\frac{n'-n}{N-M}.c
\end{aligned}\right\}\quad .\quad .\quad .\quad .\quad .\quad .\qquad(2)
\]
Diese Gleichungen (1), (2) enthalten die Auflösung unsrer Aufgabe.

Es verdient bemerkt zu werden, dass dieselben Formeln auch unmittelbar auf einen zurückgeworfenen Strahl angewandt werden können, wenn man nur $-n$ für $n'$ substituirt, und dass, mit Hülfe eines solchen Verfahrens, auch die sämmtlichen folgenden Untersuchungen sich sehr leicht auf den Fall erweitern lassen, wo anstatt der Refractionen eine oder mehrere Reflexionen eintreten.

\SourceLeaf{255}\Article{2}
Zur Auflösung der allgemeinen Aufgabe, den Weg des Lichtstrahls nach wiederholten $(\mu+1)$ Brechungen zu bestimmen, wollen wir folgende Bezeichnungen gebrauchen.

$N^0,N',N''\, .\, .\, .\, .\, .\, N^{(\mu)}$ die Punkte, wo die Axe der $x$ von den Brechungsflächen getroffen wird.

$M^0,M',M''\, .\, .\, .\, .\, M^{(\mu)}$ die in dieser Axe liegenden Mittelpunkte der Brechungsflächen

$n':n^0,\ n'':n',\ n''':n''\, .\, .\, .\, .\, .\, n^{(\mu+1)}:n^{(\mu)}$ die Brechungsverhältnisse beim Durchgange aus dem ersten Mittel (vor $N^0$) in das zweite (zwischen $N^0$ und $N'$), aus dem zweiten in das dritte u.\,s.\,f.\ In der Emanationstheorie sind also die Zahlen $n^0,n',n''$ u.\,s.\,w den Geschwindigkeiten der Fortpflanzung des Lichts in den einzelnen Mitteln direct, in der Undulationstheorie verkehrt proportional, und wenn das letzte Mittel dasselbe ist, wie das erste, wird $n^{(\mu+1)}=n^0$.

Die Gleichungen für den Weg des Lichtstrahls vor der ersten Brechung seien
\[
\begin{aligned}
y&=\frac{\beta^0}{n^0}(x-N^0)+b^0\\
z&=\frac{\gamma^0}{n^0}(x-N^0)+c^0
\end{aligned}
\]
die Gleichungen für den Weg nach der ersten Brechung folgende
\[
\begin{aligned}
y&=\frac{\beta'}{n'}(x-N^0)+b^0\\
z&=\frac{\gamma'}{n'}(x-N^0)+c^0
\end{aligned}
\]
oder, anstatt auf $N^0$, auf $N'$ bezogen
\[
\begin{aligned}
y&=\frac{\beta'}{n'}(x-N')+b'\\
z&=\frac{\gamma'}{n'}(x-N')+c'
\end{aligned}
\]
eben so die Gleichungen für den Weg nach der zweiten Brechung
\[
\begin{aligned}
y&=\frac{\beta''}{n''}(x-N')+b'\\
z&=\frac{\gamma''}{n''}(x-N')+c'
\end{aligned}
\]
oder
\[
\begin{aligned}
y&=\frac{\beta''}{n''}(x-N'')+b''\\
z&=\frac{\gamma''}{n''}(x-N'')+c''
\end{aligned}
\]
\SourceLeaf{256}u. s. f., also, wenn wir die letzten Glieder in den Reihen der $\beta,\gamma,n,N,b,c$, nemlich $\beta^{(\mu+1)},\gamma^{(\mu+1)},n^{(\mu+1)},N^{(\mu)},b^{(\mu)},c^{(\mu)}$, um sie als solche kenntlich zu machen, durch $\beta^*,\gamma^*,n^*,N^*,b^*,c^*$ bezeichnen, die Gleichungen für den letzten Weg des Lichtstrahls
\[
\begin{aligned}
y&=\frac{\beta^*}{n^*}(x-N^*)+b^*\\
z&=\frac{\gamma^*}{n^*}(x-N^*)+c^*
\end{aligned}
\]
Endlich setzen wir zur Abkürzung
\[
\left.\begin{aligned}
\frac{N'-N^0}{n'}&=t',&\frac{N''-N'}{n''}&=t'',&\frac{N'''-N''}{n'''}&=t'''\ \text{u. s. f.}\\
\frac{n'-n^0}{N^0-M^0}&=u^0,&\frac{n''-n'}{N'-M'}&=u',&\frac{n'''-n''}{N''-M''}&=u''\ \text{u. s. f.}
\end{aligned}\right\}\quad .\quad .\qquad (3)
\]
und der Analogie nach für die letzten Glieder in diesen Reihen
\[
t^{(\mu)}=t^*,\qquad u^{(\mu)}=u^*
\]
Es wird demnach, in Folge des vorhergehenden Artikels,
\[
\begin{aligned}
\beta'&=\beta^0+u^0b^0\\
b'&=b^0+t'\beta'\\
\beta''&=\beta'+u'b'\\
b''&=b'+t''\beta''\\
\beta'''&=\beta''+u''b''\\
b'''&=b''+t'''\beta'''
\end{aligned}
\]
u. s. f., woraus erhellt, dass $b^*,\beta^*$ linearisch durch $b^0$ und $\beta^0$ bestimmt werden, und dass, wenn man
\[
\left.\begin{aligned}
b^*&=gb^0+h\beta^0\\
\beta^*&=kb^0+l\beta^0
\end{aligned}\right\}\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\qquad (4)
\]
setzt, in der von \textsc{Euler} (\textit{Comment. Nov. Acad. Petropol.} T. IX) eingeführten Bezeichnung sein wird
\[
\left.\begin{aligned}
g&=(u^0,t',u',t'',u''\ .\ .\ .\ .\ .\ t^*)\\
h&=(t',u',t'',u''\ .\ .\ .\ .\ .\ t^*)\\
k&=(u^0,t',u',t'',u''\ .\ .\ .\ .\ .\ .\ u^*)\\
l&=(t',u',t'',u''\ .\ .\ .\ .\ .\ .\ u^*)
\end{aligned}\right\}\quad .\quad .\quad .\quad .\quad .\quad .\quad .\qquad (5)
\]
\SourceLeaf{257}Die Bedeutung dieser Bezeichnung besteht bekanntlich darin, dass, wenn aus einer gegebenen Reihe von Grössen $a,a',a'',a'''$ u. s. f. eine andere Reihe, $A,A',A'',A'''$ u. s. f. nach folgendem Algorithmus gebildet wird
\[
A=a,\quad A'=a'A+1,\quad A''=a''A'+A,\quad A'''=a'''A''+A'\quad\text{u. s. f.}
\]
man schreibt
\[
A=(a),\quad A'=(a,a'),\quad A''=(a,a',a''),\quad A'''=(a,a',a'',a''')\quad\text{u. s. f.}
\]
Übrigens ist von selbst klar, dass in den Gleichungen für die dritte Coordinate $z$ die Constanten für den letzten Weg aus denen für den ersten ganz eben so abgeleitet werden, wie in den Gleichungen für $y$, oder dass man haben wird
\[
\left.\begin{aligned}
c^*&=gc^0+h\gamma^0\\
\gamma^*&=kc^0+l\gamma^0
\end{aligned}\right\}\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\qquad (4)
\]
In den Gleichungen (3), (5), (4) ist die vollständige Auflösung unsrer Aufgabe enthalten.

\Article{3}
\textsc{Euler} hat a. a. O. die vornehmsten den erwähnten Algorithmus betreffenden Relationen entwickelt, von denen hier nur zwei in Erinnerung gebracht werden mögen.

Erstlich ist immer
\[
(a,a',a''\ldots a^{(\lambda)})(a',a''\ldots a^{(\lambda+1)})-(a,a',a''\ldots a^{(\lambda+1)})(a',a''\ldots a^{(\lambda)})=\pm1
\]
wo das obere oder das untere Zeichen gilt, je nachdem die Anzahl aller Elemente $a,a',a''\ldots a^{(\lambda+1)}$ d. i. die Zahl $\lambda+2$ ungerade oder gerade ist.

Zweitens ist erlaubt, die Ordnung der Elemente umzukehren; es wird nemlich
\[
(a,a',a''\ldots a^{(\lambda)})=(a^{(\lambda)},\ldots a'',a'\ a)
\]
Aus der Anwendung des ersten dieser Sätze auf die Grössen $g,h,k,l$ folgt
\[
gl-hk=1
\]
Die Gleichungen (4) können daher auch so dargestellt werden:
\SourceLeaf{258}
\[
\begin{aligned}
b^0&=lb^*-h\beta^*\\
\beta^0&=-kb^*+g\beta^*\\
c^0&=lc^*-h\gamma^*\\
\gamma^0&=-kc^*+g\gamma^*
\end{aligned}
\]

\Article{4}
Es sei $P$ ein gegebener Punkt auf der (nöthigenfalls verlängerten) geraden Linie, welche der erste Weg des Lichtstrahls darstellt, und $\xi,\eta,\zeta$ seine Coordinaten. Es ist also
\[
n^0\eta=\beta^0(\xi-N^0)+n^0b^0
\]
oder wenn man für $\beta^0,b^0$ die am Schluss des vorhergehenden Artikels gegebenen Ausdrücke substituirt
\[
n^0\eta=(g\beta^*-kb^*)(\xi-N^0)-n^0(h\beta^*-lb^*)
\]
folglich
\[
b^*=\frac{n^0\eta+(n^0h-g(\xi-N^0))\beta^*}{n^0l-k(\xi-N^0)}
\]
Substituirt man diesen Werth in der ersten Gleichung für den Weg des Lichtstrahls nach der letzten Brechung, nemlich in
\[
y=\frac{\beta^*}{n^*}(x-N^*)+b^*
\]
und schreibt um abzukürzen
\[
\begin{aligned}
N^*-\frac{n^0h-g(\xi-N^0)}{n^0l-k(\xi-N^0)}.n^*&=\xi^*\\
\frac{n^0\eta}{n^0l-k(\xi-N^0)}&=\eta^*
\end{aligned}
\]
so wird diese Gleichung
\[
y=\eta^*+\frac{\beta^*}{n^*}(x-\xi^*)
\]
und ganz auf dieselbe Art wird, wenn man noch
\[
\frac{n^0\zeta}{n^0l-k(\xi-N^0)}=\zeta^*
\]
schreibt, die zweite Gleichung für den Weg des Lichtstrahls nach der letzten Brechung
\SourceLeaf{259}
\[
z=\zeta^*+\frac{\gamma^*}{n^*}(x-\xi^*)
\]
Der Punkt $P^*$, dessen Coordinaten $\xi^*,\eta^*,\zeta^*$ sind, liegt also auf der (nöthigenfalls rückwärts verlängerten) geraden Linie, welche dieser letzte Weg darstellt, und zugleich ist klar, da seine Coordinaten von $\beta^0,b^0,\gamma^0,c^0$ unabhängig sind, dass er für \textit{alle} einfallenden Strahlen, die durch $P$ gehen, derselbe ist. Man kann den Punkt $P$ wie ein Object und $P^*$ als sein Bild betrachten; jenes kann aber nur dann ein reelles sein, wenn $P$ im ersten Mittel liegt, oder $\xi-N^0$ negativ ist, und eben so ist das Bild nur dann ein reelles, wenn $P^*$ in dem letzten Mittel liegt, oder $\xi^*-N^*$ positiv ist; in den entgegengesetzten Fällen sind Object oder Bild nur virtuell.

Die Punkte $P,P^*$ liegen mit der Axe der $x$ in Einer Ebene, in Entfernungen von derselben, die sich wie die Einheit und die Zahl $\frac{n^0}{n^0l-k(\xi-N^0)}$ verhalten, wobei das positive oder negative Zeichen dieser Zahl die Lage jener Punkte auf Einer Seite der Axe oder auf entgegengesetzten anzeigt. Ein System von Punkten in derselben gegen die Axe der $x$ senkrechten Ebene kann wie ein zusammengesetztes Object betrachtet werden, dessen zusammengesetztes Bild gleichfalls in Eine gegen die Axe der $x$ senkrechte Ebene fällt und dem Object ähnlich ist, so dass das Linearverhältniss der Theile durch die Zahl
\[
\frac{n^0}{n^0l-k(\xi-N^0)}=g+\frac{k}{n^*}(\xi^*-N^*)
\]
ausgedrückt wird, deren Zeichen die aufrechte oder verkehrte Lage unterscheidet.

\Article{5}
Das bisher entwickelte enthält die ganze Theorie der Veränderungen, welche der Weg der Lichtstrahlen durch Brechungen erleidet, und lässt sich leicht auch auf den Fall ausdehnen, wo mit Brechungen eine oder mehrere Reflexionen verbunden sind, was jedoch speciell hier nicht ausgeführt werden soll. Es ist aber nicht überflüssig, die Resultate in eine andere Form zu bringen, indem man sie, anstatt auf die erste und letzte Fläche oder auf die Punkte $N^0,N^*$, auf zwei andere Punkte $Q,Q^*$ bezieht. Es seien
\[
\begin{aligned}
y&=\frac{\beta^0}{n^0}(x-Q)+B\\
z&=\frac{\gamma^0}{n^0}(x-Q)+C
\end{aligned}
\]
\SourceLeaf{260}die Gleichungen für den ersten, und
\[
\begin{aligned}
y&=\frac{\beta^*}{n^*}(x-Q^*)+B^*\\
z&=\frac{\gamma^*}{n^*}(x-Q^*)+C^*
\end{aligned}
\]
die Gleichungen für den letzten Weg des Lichtstrahls, und man setze
\[
\frac{N^0-Q}{n^0}=\theta,\qquad \frac{Q^*-N^*}{n^*}=\theta^*
\]
Wir haben also
\[
\begin{aligned}
b^0&=B+\theta\beta^0,&c^0&=C+\theta\gamma^0\\
B^*&=b^*+\theta^*\beta^*,&C^*&=c^*+\theta^*\gamma^*
\end{aligned}
\]
Hieraus, verbunden mit den Gleichungen (4), folgt leicht, dass, wenn man
\[
\begin{aligned}
G&=g+\theta^*k\\
H&=h+\theta g+\theta\theta^*k+\theta^*l\\
K&=k\\
L&=l+\theta k
\end{aligned}
\]
setzt,
\[
\begin{aligned}
B^*&=GB+H\beta^0,&C^*&=GC+H\gamma^0\\
\beta^*&=KB+L\beta^0,&\gamma^*&=KC+L\gamma^0
\end{aligned}
\]
sein wird. Die Coëfficienten $G,H,K,L$, welche auf diese Weise an die Stelle von $g,h,k,l$ treten, geben auch die Gleichung
\[
GL-HK=1
\]

\Article{6}
Der Zweck der Einführung anderer Punkte, um die Lage des einfallenden und des ausfahrenden Strahls darauf zu beziehen, geht dahin, eine einfachere Abhängigkeit der letztern von der erstern darzubieten, und dazu sind vorzugsweise zwei Paare von Punkten geeignet, die mit $E,E^*$ und $F,F^*$ bezeichnet werden sollen. Die Werthe der dabei in Betracht kommenden Grössen werden sich bequem in einer tabellarischen Form übersehen lassen.
\SourceLeaf{261}
\[
\GaussNewcommand{\arraystretch}{1.8}
\begin{array}{l|l|l}
&\multicolumn{1}{c|}{\mathrm{I}}&\multicolumn{1}{c}{\mathrm{II}}\\\cline{2-3}
\theta&\dfrac{1-l}{k}&-\dfrac{l}{k}\\
\theta^*&\dfrac{1-g}{k}&-\dfrac{g}{k}\\
Q&E=N^0-\dfrac{n^0(1-l)}{k}&F=N^0+\dfrac{n^0l}{k}=E+\dfrac{n^0}{k}\\
Q^*&E^*=N^*+\dfrac{n^*(1-g)}{k}&F^*=N^*-\dfrac{n^*g}{k}=E^*-\dfrac{n^*}{k}\\
G&1&0\\
H&0&-\dfrac1k\\
K&k&k\\
L&1&0
\end{array}
\]
Das Resultat ist also, dass, wenn die Gleichungen für den einfallenden Strahl in die Form gebracht werden
\[
\begin{aligned}
y&=\frac{\beta^0}{n^0}(x-E)+B\\
z&=\frac{\gamma^0}{n^0}(x-E)+C
\end{aligned}
\]
oder in folgende (wo wir die constanten Theile zur Unterscheidung von der ersten Form mit Accenten bezeichnen)
\[
\begin{aligned}
y&=\frac{\beta^0}{n^0}(x-F)+B'\\
z&=\frac{\gamma^0}{n^0}(x-F)+C'
\end{aligned}
\]
die Gleichungen für den ausfahrenden Strahl sein werden
\[
\begin{aligned}
y&=\frac{\beta^0+kB}{n^*}.(x-E^*)+B\\
z&=\frac{\gamma^0+kC}{n^*}.(x-E^*)+C
\end{aligned}
\]
oder
\[
\begin{aligned}
y&=\frac{kB'}{n^*}.(x-F^*)-\frac{\beta^0}k\\
z&=\frac{kC'}{n^*}.(x-F^*)-\frac{\gamma^0}k
\end{aligned}
\]
%
\SourceLeaf{262}\Article{7}
Durch Benutzung der Punkte $E,E^*$ lässt sich die Abhängigkeit des letzten Weges des Lichtstrahls von dem ersten einfach so ausdrücken: der letzte Weg hat gegen den Punkt $E^*$ dieselbe Lage, welche der nur einmal gebrochene Lichtstrahl gegen $E$ haben würde, wenn in $E$ sich eine brechende Fläche mit dem Halbmesser $\frac{n^0-n^*}{k}$ befände, durch welche der Lichtstrahl aus dem ersten Mittel unmittelbar in das letzte Mittel überginge. Dies gilt für den Fall, wo das erste und das letzte Mittel ungleich sind. Sind sie hingegen gleich, oder $n^*=n^0$, wie bei Brechung durch ein oder mehrere Linsengläser, so hat der letzte Weg gegen $E^*$ dieselbe Lage, welche er gegen $E$ vermöge der Brechung durch eine in $E$ befindliche unendlich dünne Linse von der Brennweite $-\frac{n^0}k$ haben würde. Mit andern Worten: es ist verstattet, anstatt des Überganges aus dem ersten Mittel in das letzte vermöge mehrerer Brechungen, den Übergang entweder durch eine einzige Brechung, oder durch eine einzige Linse von unendlich kleiner Dicke zu substituiren, je nachdem das erste und das letzte Mittel ungleich oder gleich sind, indem man im ersten Fall der brechenden Fläche den Halbmesser $\frac{n^0-n^*}{k}$, im zweiten der Linse die Brennweite $-\frac{n^0}k$ gibt, die brechende Fläche oder die Linse in $E$ annimmt, und in beiden Fällen die Lage des ausfahrenden Strahls so viel verschiebt, als die Entfernung des Punktes $E^*$ von $E$ beträgt. Das Zeichen des Halbmessers der brechenden Fläche ist übrigens so zu verstehen, wie oben Art. 1, und das Zeichen der Brennweite so, wie weiter unten Art. 9 bemerkt werden wird.

Wegen dieser Bedeutsamkeit der Punkte $E,E^*$ scheinen diese eine besondere Benennung wohl zu verdienen: ich werde sie die \textit{Hauptpunkte} des Systems von Mitteln, oder der Linse, oder des Systems von Linsen, worauf sie sich beziehen, nennen; $E$ den ersten, $E^*$ den zweiten Hauptpunkt. Unter Ebenen der Hauptpunkte werden die durch dieselben normal gegen die Axe der $x$ gelegten Ebenen verstanden werden,

\Article{8}
Rücksichtlich der Punkte $F,F^*$ zeigen die Formeln des 6. Artikels, dass allen einfallenden Lichtstrahlen, die durch den Punkt $F$ gehen, ausfahrende entsprechen, die mit der Axe parallel sind; einfallenden hingegen, die mit der Axe parallel sind, solche ausfahrende, die sich in dem Punkte $F^*$ kreuzen; für
\SourceLeaf{263}Strahlen, die von der entgegengesetzten Seite herkommen, vertauschen diese Punkte ihre Functionen. Wenn wir also dem für einzelne Linsen bestehenden Sprachgebrauche eine erweiterte Ausdehnung geben, so können $F,F^*$ die Brennpunkte des Systems von Mitteln oder von Linsen, worauf sie sich beziehen, genannt werden, $F$ der erste, $F^*$ der zweite; die durch diese Punkte normal gegen die Axe der $x$ gelegten Ebenen mögen die Brennpunktsebenen heissen. Jene Formeln des 6. Art. zeigen zugleich, dass allen Strahlen, die sich in irgend einem andern Punkte der ersten Brennpunktsebene kreuzen, ausfahrende entsprechen, die gegen die Axe geneigt, aber unter sich parallel sind, und umgekehrt, dass allen unter sich aber nicht mit der Axe parallelen einfallenden Strahlen solche ausfahrende entsprechen, die sich in einem von $F^*$ verschiedenen Punkte der zweiten Brennpunktsebene kreuzen.

\Article{9}
Mit Hülfe dieser vier Ebenen gelangen wir zu einer sehr einfachen Construction für die Lage des ausfahrenden Strahls.

Es schneide der einfallende Strahl die erste Brennpunktsebene in dem Punkte $(1)$, die erste Hauptebene in dem Punkte $(2)$; eine Parallele mit $(1)(2)$ durch $F$ gezogen treffe die erste Hauptebene in $(3)$; eine Parallele mit der Axe durch $(2)$ treffe die zweite Hauptebene in $(4)$; endlich eine Parallele mit der Axe durch $(3)$ treffe die zweite Brennpunktsebene in $(5)$. Dann gibt $(4)(5)$ oder $(5)(4)$ die Lage des ausfahrenden Strahls. Es sind nemlich die Werthe der Coordinaten
\[
\GaussNewcommand{\arraystretch}{1.25}
\begin{array}{c||c|c|c}
\text{für}&x&y&z\\\hline
(1)&F&B'&C'\\
(2)&E&B&C\\
F&F&0&0\\
(3)&E&B-B'&C-C'\\
(4)&E^*&B&C\\
(5)&F^*&B-B'&C-C'
\end{array}
\]
Aus den Formeln des 6. Art. folgt also, dass der ausfahrende Strahl durch $(4)$ und $(5)$ geht; das erstere unmittelbar, das andere, weil
\SourceLeaf{264}
\[
\begin{aligned}
B-B'&=\frac{\beta^0}{n^0}(E-F)=-\frac{\beta^0}k\\
C-C'&=\frac{\gamma^0}{n^0}(E-F)=-\frac{\gamma^0}k
\end{aligned}
\]

In dem gewöhnlichsten Falle, wo $n^*=n^0$, also $F^*-E^*=E-F$, wird die Construction noch einfacher, weil der Punkt $(3)$ überflüssig wird; man braucht nur $(1),(2),(4)$ wie vorhin zu bestimmen, und $(4)(5)$ mit $(1)E$ parallel zu ziehen.

Geht die Richtung des einfallenden Strahls durch $E$, so geht allemal die Richtung des ausfahrenden durch $E^*$, und ist, in dem Falle, wo $n^*=n^0$ ist, zugleich jener parallel. Man pflegt (bei einfachen Linsen) einen solchen Strahl einen Hauptstrahl zu nennen.

Die Entfernungen der zweiten Brennpunktsebene von der zweiten Haupt\-ebene, und der ersten Hauptebene von der Ebene des ersten Brennpunkts, oder die Grössen $-\frac{n^*}k,-\frac{n^0}k$ könnte man die \textit{Brennweiten} des Systems der Mittel nennen, wenn es nicht angemessener schiene, den Gebrauch dieser Benennung auf den Fall zu beschränken, wo das letzte Mittel dasselbe ist, wie das erste, also jene Entfernungen unter sich gleich sind. Um dem gewöhnlichen Sprachgebrauche conform zu bleiben, sehen wir die Brennweite als positiv an, wenn dem ersten Hauptpunkte eine grössere Coordinate entspricht, als dem ersten Brennpunkte, so, dass die Brennweite immer durch $-\frac{n^0}k=-\frac{n^*}k$ ausgedrückt wird.

\Article{10}
In den oben Art. 4 für den Platz des Bildes gegebenen Formeln ist es, wie man leicht sieht, verstattet, anstatt $N^0,N^*$ andere Punkte zu setzen, wenn man nur zugleich anstatt $g,h,k,l$ die entsprechenden $G,H,K,L$ substituirt. Indem wir dazu die Hauptpunkte wählen, erhalten wir folgende Ausdrücke:
\[
\begin{aligned}
\xi^*&=E^*-\frac{n^*(E-\xi)}{n^0+k(E-\xi)}\\
\eta^*&=\frac{n^0\eta}{n^0+k(E-\xi)}\\
\zeta^*&=\frac{n^0\zeta}{n^0+k(E-\xi)}
\end{aligned}
\]
Der ersten Formel kann man auch folgende Gestalt geben
\[
\frac{n^*}{\xi^*-E^*}+\frac{n^0}{E-\xi}=-k
\]
\SourceLeaf{265}Wählen wir die Brennpunkte, so erhalten wir
\[
\begin{aligned}
\xi^*&=F^*+\frac{n^0n^*}{kk(F-\xi)}\\
\eta^*&=\frac{n^0\eta}{k(F-\xi)}\\
\zeta^*&=\frac{n^0\zeta}{k(F-\xi)}
\end{aligned}
\]

Wegen des häufigen Gebrauchs mögen die Formeln auch noch in der Gestalt hier stehen, die sie annehmen, wenn das erste und das letzte Mittel gleich sind, und die Brennweite mit $\varphi$ bezeichnet wird.
\[
\begin{gathered}
\frac1{\xi^*-E^*}+\frac1{E-\xi}=\frac1\varphi\\
(\xi^*-F^*)(F-\xi)=\varphi\varphi\\
\eta^*=-\frac{\varphi\eta}{F-\xi}=-\frac{\eta(\xi^*-F^*)}{\varphi}\\
\zeta^*=-\frac{\varphi\zeta}{F-\xi}=-\frac{\zeta(\xi^*-F^*)}{\varphi}
\end{gathered}
\]

\Article{11}
Die vier Hülfspunkte $E,E^*,F,F^*$ verlieren ihre Anwendbarkeit in dem besondern Falle, wo $k=0$ ist, also jene Punkte als unendlich entfernt von den brechenden Flächen betrachtet werden müssten. Man kann sich in diesem Falle unmittelbar an die allgemeinen zur Auflösung der Hauptaufgaben oben mitgetheilten Formeln halten, welche hier folgende Gestalt annehmen.

Wenn die Gleichungen für den einfallenden Strahl so ausgedrückt sind
\[
\begin{aligned}
y&=\frac{\beta^0}{n^0}(x-N^0)+b^0\\
z&=\frac{\gamma^0}{n^0}(x-N^0)+c^0
\end{aligned}
\]
so sind die für den ausfahrenden
\[
\begin{aligned}
y&=\frac{l\beta^0}{n^*}.(x-N^*)+gb^0+h\beta^0\\
z&=\frac{l\gamma^0}{n^*}.(x-N^*)+gc^0+h\gamma^0
\end{aligned}
\]
Setzt man zur Abkürzung
\[
N^*-\frac{hn^*}{l}=N^{**}
\]
oder, was dasselbe ist, weil $gl=1$,
\SourceLeaf{266}
\[
N^*-ghn^*=N^{**}
\]
so erscheinen diese Formeln noch einfacher, nemlich
\[
\begin{aligned}
y&=\frac{l\beta^0}{n^*}.(x-N^{**})+gb^0\\
z&=\frac{l\gamma^0}{n^*}.(x-N^{**})+gc^0
\end{aligned}
\]
Für den Platz des Bildes desjenigen Punktes, dessen Coordinaten $\xi,\eta,\zeta$ sind, erhalten wir die Coordinaten
\[
\begin{aligned}
\xi^*&=N^*-ghn^*-\frac{n^*}{n^0}gg(N^0-\xi)\\
&=N^{**}-\frac{n^*}{n^0}gg(N^0-\xi)\\
\eta^*&=g\eta\\
\zeta^*&=g\zeta
\end{aligned}
\]
Es erhellt hieraus, dass der Punkt der Axe der $x$, welcher in Gemässheit der von uns immer gebrauchten Bezeichnungsart mit $N^{**}$ zu bezeichnen ist, das Bild des Punktes $N^0$ vorstellt, und dass das Linearverhältniss der Theile eines zusammengesetzten Bildes zum Object constant, nemlich wie $g$ zu $1$ oder wie $1$ zu $l$ ist.

\Article{12}
Der im vorhergehenden Artikel betrachtete Fall kommt vor bei einem Fernrohre, dessen Gläser für ein weitsichtiges Auge und für das deutliche Sehen unendlich entfernter Gegenstände gestellt sind. Aus obigen Formeln erhellt, dass die Richtung des ausfahrenden Strahls bloss von der Richtung des einfallenden abhängt, dass also parallel unter sich einfallenden Strahlen auch parallel ausfahrende entsprechen, und dass die Tangente der Neigung der erstern gegen die Axe sich zu der Tangente der Neigung der letztern verhält, wie $1$ zu $l$. Die Zahl $l=\frac1g$ ist also das, was man die Vergrösserung des Fernrohrs nennt, und ihr positives oder negatives Zeichen bedeutet die aufrechte oder verkehrte Erscheinung. Lässt man die einfallenden und ausfahrenden Strahlen ihre Funktionen vertauschen, indem man den Gegenständen die Ocularseite zuwendet. so erscheinen sie in demselben Verhältnisse verkleinert, und hierauf gründet sich das eben so bequeme als scharfe Verfahren zur Bestimmung der Vergrösserung eines Fern\SourceLeaf{267}rohrs, welches ich 1823 im 2. Bande der \textit{Astronomischen Nachrichten} mitgetheilt habe.

Eine andere Methode, die Vergrösserung zu bestimmen, beruht auf der Vergleichung eines Gegenstandes mit seinem Bilde nach dem linearen Verhältnisse. \textsc{Ramsdens} Dynameter ist nichts anderes, als eine Vorrichtung, den Durchmesser des in $N^{**}$ fallenden Bildes von der kreisrunden Begrenzung des Objectivs zu messen, wobei man sich natürlich erst vergewissern muss, dass dieses Bild wirklich erscheint und nicht etwa durch eine innere Blendung verdeckt ist. Auch muss das Bild ein reelles sein, wozu erforderlich ist, dass $ghn^*$ negativ wird: bei einem \textsc{Galileis}chen Fernrohr, wo dieses Bild nur ein virtuelles ist, würde man ein genaues Resultat nur mit einem mikrometrischen Mikroskope erlangen können, welches auch in \textit{allen} Fällen. wo man eine grössere Schärfe wünscht, den Vorzug verdienen würde. Übrigens erhellt aus dem vorhergehenden Artikel, dass eben so gut ein schickliches vom Objectiv entferntes Object gebraucht werden kann, so lange nur die Entfernung nicht so gross wird, dass das Bild aufhört ein reelles oder mit dem Mikroskope erreichbares zu sein. Endlich mag noch bemerkt werden, dass der Punkt $N^{**}$ derjenige ist, welcher in der Theorie der Fernröhre mit der Benennung \textit{Ort des Auges} belegt wird.

\Article{13}
Um die allgemeinen Vorschriften des 2. Artikels auf den Fall einer einfachen Glaslinse anzuwenden, bezeichnen wir das Brechungsverhältniss beim Übergange aus Luft in Glas mit $n:1$; die Halbmesser der ersten und zweiten Fläche mit $(n-1)f$ und $(n-1)f'$; die Dicke der Linse mit $ne$. Wir haben also anstatt der dortigen Bezeichnungen
\[
\begin{array}{ccc}
n^0&\mathit{hier}&1\\
n'&.\,.\,.\,.&n\\
n''&.\,.\,.\,.&1\\
t'&.\,.\,.\,.&e\\
u^0&.\,.\,.\,.&-\dfrac1f\\
u'&.\,.\,.\,.&-\dfrac1{f'}
\end{array}
\]
und folglich
\SourceLeaf{268}
\[
\begin{aligned}
g&=1+u^0t'=\frac{f-e}{f}\\
h&=t'=e\\
k&=u^0+u'+t'u^0u'=-\frac{f+f'-e}{ff'}\\
l&=1+u't'=\frac{f'-e}{f'}
\end{aligned}
\]
Für die Brennweite $\varphi$ haben wir also nach Art. 9
\[
\varphi=\frac{ff'}{f+f'-e}
\]
für die beiden hier mit $E,E'$ zu bezeichnenden Hauptpunkte nach Art. 6
\[
\begin{aligned}
E&=N^0+\frac{ef}{f+f'-e}=N^0+\frac{e\varphi}{f'}\\
E'&=N'-\frac{ef'}{f+f'-e}=N'-\frac{e\varphi}{f}
\end{aligned}
\]
und für die beiden Brennpunkte $F,F'$
\[
\begin{aligned}
F&=E-\varphi=N^0-\frac{f(f'-e)}{f+f'-e}\\
F'&=E'+\varphi=N'+\frac{f'(f-e)}{f+f'-e}
\end{aligned}
\]
Für den Durchschnittspunkt der (nöthigenfalls vorwärts oder rückwärts verlängerten) geraden Linie, welche ein Hauptstrahl im Innern der Linse beschreibt, mit der Axe findet man leicht
\[
x=N^0+\frac{nef}{f+f'}=N'-\frac{nef'}{f+f'}
\]
Diesen Punkt, welcher also von der Neigung des Hauptstrahls unabhängig ist, nennen einige Schriftsteller den optischen Mittelpunkt der Linse, eine Auszeichnung, welche dieser sonst gar keine merkwürdigen Eigenschaften darbietende Punkt kaum verdient haben möchte, und die hie und da zu dem Irrthum verleitet zu haben scheint, als ob die einfachen Relationen zwischen Bild und Object, welche bei einer unendlich dünnen Linse Statt finden, sich auf eine Linse von endlicher Dicke bloss durch Beziehung auf jenen Mittelpunkt übertragen liessen, während diese Übertragung, wie oben gezeigt ist, nur dann gültig ist, wenn das Object auf den ersten, das Bild auf den zweiten Hauptpunkt bezogen wird. Bei einem Systeme von mehrern Linsen, also schon bei einem achromatischen Doppelobjective, kann ohnehin von einem Mittelpunkte in jenem Sinne gar nicht die Rede sein. Will man die Benennung beibehalten, so würde ich für angemessener halten, sie demjenigen Punkte beizulegen, welcher zwischen den beiden
\SourceLeaf{269}Hauptpunkten (mithin auch zwischen den beiden Brennpunkten) in der Mitte liegt, und der mit jenem Punkte nur dann zusammenfällt, wenn die Linse gleichseitig ist. Dieser Punkt hat die praktisch nützliche Eigenschaft, durch Umwenden der Linse leicht und mit Schärfe bestimmbar zu sein; denn offenbar ist es dieser Punkt, der beim Umwenden wieder den vorigen Platz einnehmen muss, wenn der Platz des Bildes von einem festen Objecte ungeändert bleiben soll.

Es mag hier noch bemerkt werden, dass die Entfernung der beiden Hauptpunkte von einander
\[
E'-E=ne-\frac{e(f+f')}{f+f'-e}=(n-1)e-\frac{ee}{f+f'-e}
\]
wird, also, insofern gewöhnlich $e$ gegen $f+f'-e$ sehr klein ist, von $(n-1)e$ oder von der durch $\frac{n-1}{n}$ multiplicirten Dicke der Linse kaum merklich verschieden ist.

\Article{14}
An die Stelle der allgemeinen Formeln des 2. Art., durch welche aus dem Wege des einfallenden Lichtstrahls der Weg des ausfahrenden bestimmt wird, lassen sich für den Fall eines Systems von Linsen auf einer gemeinschaftlichen Axe bequemere setzen, indem man, anstatt der Halbmesser der einzelnen brechenden Flächen und ihrer gegenseitigen Abstände, die Brennweiten der einzelnen Linsen und die Entfernungen ihrer zweiten Hauptpunkte von den ersten der folgenden Linsen einführt. Die neuen Formeln werden denen des 2. Art. ganz ähnlich, enthalten aber nur halb so viele Elemente. Da ihre Ableitung aus dem Vorhergehenden sehr leicht ist, so wird es hinreichend sein, sie in gebrauchfertiger Form hieher zu setzen.

Wir bezeichnen die Brennweiten der einzeln auf einander folgenden Linsen mit $\varphi^0,\varphi',\varphi''$ u. s. f.; ihre Hauptpunkte hier, abweichend von der bisherigen Bezeichnungsart, die ersten mit $E^0,E',E''$ u. s. f., die zweiten mit $I^0,I',I''$ u. s. f. Zur Abkürzung schreiben wir
\[
\begin{aligned}
-\frac1{\varphi^0}&=u^0,&-\frac1{\varphi'}&=u',&-\frac1{\varphi''}&=u''\quad\text{u. s. f.}\\
E'-I^0&=t',&E''-I'&=t'',&E'''-I''&=t'''\quad\text{u. s. f.}
\end{aligned}
\]
die letzten Glieder in diesen Reihen mögen als solche durch ein Sternchen ausgezeichnet werden.

\SourceLeaf{270}Setzt man nun die Gleichungen für den einfallenden Strahl in die Form
\[
\begin{aligned}
y&=\beta^0(x-E^0)+b^0\\
z&=\gamma^0(x-E^0)+c^0
\end{aligned}
\]
für den ausfahrenden hingegen in folgende
\[
\begin{aligned}
y&=\beta^*(x-I^*)+b^*\\
z&=\gamma^*(x-I^*)+c^*
\end{aligned}
\]
so wird, wenn die vier Grössen $g,h,k,l$ durch Formeln bestimmt werden, die mit den im 2. Art. als (5) bezeichneten ganz identisch sind,
\[
\begin{aligned}
b^*&=gb^0+h\beta^0,&c^*&=gc^0+h\gamma^0\\
\beta^*&=kb^0+l\beta^0,&\gamma^*&=kc^0+l\gamma^0
\end{aligned}
\]
Für die beiden Hauptpunkte des Linsensystems, als Ganzes betrachtet, wird
\[
\begin{aligned}
\text{für den ersten}\quad x&=E^0-\frac{1-l}{k}\\
\text{für den zweiten}\quad x&=I^*+\frac{1-g}{k}
\end{aligned}
\]
Ferner wird für die beiden Brennpunkte des Linsensystems
\[
\begin{aligned}
\text{für den ersten}\quad x&=E^0+\frac{l}{k}\\
\text{für den zweiten}\quad x&=I^*-\frac{g}{k}
\end{aligned}
\]
\[
\text{die Brennweite selbst ist}\quad=-\frac1k
\]

Die Formeln für den Fall, wo das System nur aus zwei Linsen besteht, verdienen noch besonders hergeschrieben zu werden. Man hat nemlich
\[
\begin{aligned}
g&=\frac{\varphi^0-t'}{\varphi^0}\\
h&=t'\\
k&=-\frac{\varphi^0+\varphi'-t'}{\varphi^0\varphi'}\\
l&=\frac{\varphi'-t'}{\varphi'}
\end{aligned}
\]
Die Werthe von $x$ für die beiden Hauptpunkte sind
\SourceLeaf{271}
\[
E^0+\frac{t'\varphi^0}{\varphi^0+\varphi'-t'}\quad\text{und}\quad I'-\frac{t'\varphi'}{\varphi^0+\varphi'-t'}
\]
und die Brennweite
\[
=\frac{\varphi^0\varphi'}{\varphi^0+\varphi'-t'}
\]
Man sieht, dass diese Formeln denen ganz analog sind, die im 13. Artikel für die Bestimmung der Hauptpunkte und der Brennweite einer einfachen Linse gegeben sind, indem an die Stelle der dortigen $f^0,f',e$ hier die Grössen $\varphi^0,\varphi',t'$ treten.

Die Entfernung der beiden Hauptpunkte von einander wird in dem Fall zweier Linsen
\[
\begin{aligned}
&=I'-E^0-\frac{t'(\varphi^0+\varphi')}{\varphi^0+\varphi'-t'}\\
&=I^0-E^0+I'-E'-\frac{t't'}{\varphi^0+\varphi'-t'}
\end{aligned}
\]
Ist $t'$ sehr klein, wie bei achromatischen Doppellinsen von der gewöhnlichen Einrichtung immer der Fall ist, so wird das letzte Glied unbedeutend, und daher die Entfernung der beiden Hauptpunkte von einander für eine solche Doppellinse als Ganzes betrachtet sehr nahe der Summe der beiden Werthe gleich, welche diese Entfernung in den Linsen, einzeln genommen, hat.

Übrigens ist von selbst klar, dass die sämmtlichen in dem gegenwärtigen Artikel aufgeführten Formeln ohne alle Veränderung auf den Fall übertragen werden können, wo anstatt einfacher Linsen partielle Systeme von Linsen zu Einem ganzen Systeme vereinigt werden sollen.

\Article{15}
Die optischen Erscheinungen sowohl durch eine einfache Linse, als durch ein System von mehreren auf gemeinschaftlicher Axe, hängen, wie wir gezeigt haben, von drei Elementen ab, welche durch das Brechungsverhältniss (oder durch die Brechungsverhältnisse, wenn sie für die verschiedenen Linsen verschieden sind), und die Lagen und Halbmesser der brechenden Flächen bestimmt sind: da jedoch diese Grössen gewöhnlich unmittelbar nicht bekannt sind, so bleibt noch übrig, einiges über die Methode zu sagen, durch welche umgekehrt aus beobachteten Erscheinungen jene drei Elemente abgeleitet werden können. Wir bezeichnen die verschiedenen hiebei in Frage kommenden Punkte der Axe auf folgende Weise:
%
\SourceLeaf{272}$\xi$ ein Object; $\xi'$ dessen Bild; $F$ der erste, $F'$ der zweite Brennpunkt; $E$ der erste, $E'$ der zweite Hauptpunkt; endlich $D$ ein mit der Linse (oder dem Linsensystem) in fester Verbindung stehender Punkt. Mit denselben Buchstaben werden, wie immer, die Coordinaten dieser Punkte in jedem Versuche bezeichnet. Wir setzen ferner die Brennweite $=f$, und die Entfernung des Punktes $D$ von den Brennpunkten, $D-F=p$, $F'-D=q$. Die drei Grössen $f,p,q$ können als die Elemente der Linse betrachtet werden, und zu ihrer Ausmittelung werden also immer drei Versuche erforderlich sein, indem in drei verschiedenen Lagen des Objects und seines Bildes gegen die Linse die Entfernungen derselben von dem Punkte $D$ gemessen werden müssen, welche Aufgabe wir zuvörderst ganz allgemein auflösen wollen.

Die Werthe von $D-\xi$ und $\xi'-D$ seien in einem Versuche $a,b$; in einem zweiten $a',b'$; in einem dritten $a'',b''$. Die allgemeine Gleichung
\[
(F-\xi)(\xi'-F')=ff
\]
gibt uns demnach
\[
\begin{aligned}
(a-p)(b-q)&=ff\\
(a'-p)(b'-q)&=ff\\
(a''-p)(b''-q)&=ff
\end{aligned}
\]
woraus durch Elimination leicht gefunden wird
\[
\begin{aligned}
p&=a-\frac{(a'-a)(a''-a)(b'-b'')}{R}\\
q&=b-\frac{(b-b')(b-b'')(a''-a')}{R}\\
ff&=\frac{(a'-a)(a''-a)(a''-a')(b-b')(b-b'')(b'-b'')}{RR}
\end{aligned}
\]
indem zur Abkürzung
\[
(a''-a)(b-b')-(a'-a)(b-b'')=R
\]
geschrieben wird. Man kann $R$ auch in folgende Form setzen
\[
\begin{aligned}
R&=(a''-a')(b-b')-(a'-a)(b'-b'')\\
&=(a''-a')(b-b'')-(a''-a)(b'-b'')
\end{aligned}
\]
so wie $p$ und $q$ in folgende
\SourceLeaf{273}
\[
\begin{aligned}
p&=a'-\frac{(a'-a)(a''-a')(b-b'')}{R}\\
&=a''-\frac{(a''-a)(a''-a')(b-b')}{R}\\
q&=b'-\frac{(b-b')(b'-b'')(a''-a)}{R}\\
&=b''-\frac{(b-b'')(b'-b'')(a'-a)}{R}
\end{aligned}
\]

\Article{16}
Der allgemeinen im vorhergehenden Artikel gegebenen Auflösung müssen noch einige Bemerkungen beigefügt werden.

I. Es ist vorausgesetzt, dass in den drei Versuchen das Object auf einer und derselben Seite der Linse liegt. Findet man zweckmässig, in einem der Versuche die Linse in verkehrter Lage anzuwenden, so kann man sich denselben so vorstellen, als ob das Bild der Gegenstand und der Gegenstand das Bild wäre, wodurch dieser Fall auf den vorigen zurückgeführt wird.

II. Für sich allein betrachtet, lässt die Formel für $ff$ noch unbestimmt, ob $f$ positiv oder negativ zu nehmen sei: dies entscheidet sich aber schon durch die aufrechte oder verkehrte Stellung des Bildes, indem $\xi'-F'$ und $f$ im ersten Fall entgegengesetzte, im zweiten gleiche Zeichen haben müssen. Auch darf nicht unbemerkt bleiben, dass bei aller Allgemeingültigkeit der analytischen Auflösung doch die praktische Anwendbarkeit auf den Fall wirklicher Bilder (also für einzelne Linsen auf positive Brennweiten) beschränkt bleibt, wenn nicht besondere Hülfsmittel zur Bestimmung des Platzes virtueller Bilder zugezogen werden.

III. Da die Ausführung der Versuche immer nur einen gewissen beschränkten Grad von Schärfe zulässt, so ist es für die Zuverlässigkeit der Resultate keinesweges gleichgültig, was für Combinationen gewählt werden. Im Allgemeinen kann als Regel gelten, dass durch drei Versuche, von denen zwei unter wenig verschiedenen Umständen gemacht sind, jedenfalls nicht alle drei Elemente mit Schärfe bestimmt werden können.

\Article{17}
An einer einfachen Linse sowohl, als an einer solchen, die aus zweien oder mehrern sehr nahe zusammenliegenden zusammengesetzt ist (wie an achromatischen Objectiven von der gewöhnlichen Einrichtung), stehen die beiden Haupt\SourceLeaf{274}punkte in geringer Entfernung von einander. Dürfte man diese Entfernung $E'-E=\lambda$ wie eine bekannte Grösse betrachten, so würden \textit{zwei} Versuche zureichend sein, indem die Gleichung
\[
p+q=2f+\lambda
\]
die Stelle des dritten Versuches vertritt. Verbindet man mit derselben die beiden andern
\[
\begin{aligned}
(a-p)(b-q)&=ff\\
(a'-p)(b'-q)&=ff
\end{aligned}
\]
so erhält man nach der Elimination von $p$ und $q$ zur Bestimmung von $f$ die Gleichung
\[
\begin{aligned}
\frac{(a'+b'-a-b)^2}{(a'-a)(b-b')}.ff+2(a+b+a'+b'-2\lambda)f\\
{}-(a+b'-\lambda)(a'+b-\lambda)=0
\end{aligned}
\]
Diese quadratische Gleichung geht in eine lineare über, wenn $a'+b'-a-b=0$ wird, d. i. wenn die beiden Versuche so angeordnet sind, dass die Entfernung des Bildes vom Objecte in beiden dieselbe bleibt, während die Linse darin zwei verschiedene Stellen einnimmt. Es sei diese Entfernung $=c$, also $a=c-b$, $a'=c-b'$; dadurch wird
\[
4(c-\lambda)f=(c-\lambda+b'-b)(c-\lambda-b'+b)
\]
oder
\[
f=\tfrac14(c-\lambda)-\frac{(b'-b)^2}{4(c-\lambda)}
\]
Für jeden vorgeschriebenen Werth von $c$ muss nemlich $F-\xi$ der Gleichung
\[
F-\xi+\frac{ff}{F-\xi}=F-\xi+\xi'-F'=c-2f-\lambda
\]
Genüge leisten. deren zwei Wurzeln
\[
\begin{aligned}
F-\xi&=\tfrac12(c-2f-\lambda)+\tfrac12\BareRoot{(c-4f-\lambda)(c-\lambda)}\\
F-\xi&=\tfrac12(c-2f-\lambda)-\tfrac12\BareRoot{(c-4f-\lambda)(c-\lambda)}
\end{aligned}
\]
reell und ungleich sind, wenn $c$ grösser ist als $4f+\lambda$, so dass es dann für ein festes Object $\xi$ immer zwei verschiedene Lagen der Linse gibt, bei welchen das Bild mit dem Punkte $\xi+c$ zusammenfällt. Das Product dieser beiden Werthe von $F-\xi$, d. i. $(a-p)(a'-p)$ wird $=ff$, woraus zugleich erhellt,
\SourceLeaf{275}dass $a'-p=b-q$ und $b'-q=a-p$ wird, folglich
\[
\begin{aligned}
p&=\tfrac12(2f+c+\lambda-b-b')\\
q&=\tfrac12(2f-c+\lambda+b+b')\\
E&=D+\tfrac12(b+b'-c)-\tfrac12\lambda\\
E'&=D+\tfrac12(b+b'-c)+\tfrac12\lambda
\end{aligned}
\]

\Article{18}
Bei derjenigen Stellung der Linse, wo $F-\xi=f$ wird, ist $\xi'-\xi=4f+\lambda$, oder das Bild in der kleinsten Entfernung vom Gegenstande; es entfernt sich von demselben, sobald man die Linse aus jener Stellung nach der einen oder nach der andern Seite wegrückt, aber offenbar anfangs sehr langsam. Es folgt daraus, dass wenn für $c$ ein die Grösse $4f+\lambda$ nur wenig überschreitender Werth gewählt ist, die Versuche zur Ausmittelung der beiden erforderlichen Stellungen der Linse oder der Werthe von $b$ und $b'$ nur eine vergleichungsweise geringe Schärfe zulassen. Diese Unsicherheit fällt in ihrer ganzen Stärke auf die Bestimmung von $E$ und $E'$, daher zu \textit{diesem} Zweck die Anwendung des Verfahrens unter solchen Umständen nicht wohl zu gebrauchen ist. Anders aber verhält es sich, wenn es nur darauf ankommt, die Brennweite zu bestimmen, wo die Schärfe durch jenen Umstand Nichts verliert, weil in den Ausdruck für $f$ nur das Quadrat von $b'-b$ eintritt. Die Ausübung des Verfahrens ist überdies in diesem Falle um so bequemer, weil ausser der Distanz $c$ nur die Grösse der Verschiebung der Linse $b'-b$ gemessen zu werden braucht, also die absoluten Werthe von $b$ und $b'$ unnöthig sind.

\Article{19}
Wenn man $\lambda$ ganz vernachlässigt, also
\[
f=\tfrac14c-\frac{(b'-b)^2}{4c}
\]
setzt, so kommt das beschriebene Verfahren mit demjenigen überein, welches \textsc{Bessel} im 17. Bande der Astronomischen Nachrichten vorgeschlagen, und auf die Bestimmung der Brennweite des Objectivs des Königsberger Heliometers angewandt hat. Die strenge Formel zeigt, dass bei der Vernachlässigung von $\lambda$ die Brennweite um
\SourceLeaf{276}
\[
\tfrac14\lambda+\frac{\lambda(b'-b)^2}{4c(c-\lambda)}
\]
zu gross gefunden wird, wo der zweite Theil unter den erwähnten Umständen als unmerklich betrachtet werden kann. Zur Gewinnung eines der Schärfe, welche das Verfahren an sich verstattet, angemessenen Resultats bleibt daher die Berücksichtigung von $\lambda$ wesentlich nothwendig: nur hat es einige Schwierigkeit, sich eine genaue Kenntniss dieser Grösse zu verschaffen. Für eine einfache Linse wird es hinlänglich sein, aus der gemessenen Dicke derselben und dem nothdürftig bekannten Brechungsverhältnisse für $\lambda$ den oben Art. 13 gegebenen Näherungswerth zu berechnen. Auch für eine achromatische Doppellinse mag man allenfalls, in sofern man sich eine genaue Kenntniss von der Dicke jedes einzelnen Bestandtheils verschaffen kann, sich des oben Art. 14 angeführten genäherten Werthes bedienen. Um wenigstens ungefähr eine Vorstellung von dem Einflusse, welchen die Vernachlässigung von $\lambda$ haben kann, zu erhalten, wollen wir, Beispiels halber, ein Objectiv betrachten, wo die Dicke der Kronglaslinse 7 Linien, die Dicke der Flintglaslinse 3 Linien beträgt, und das Brechungsverhältniss für die erstere zu 1,528, für die andere zu 1,618 annehmen. Dadurch wird die Entfernung der beiden Hauptpunkte von einander näherungsweise
\[
\begin{array}{lr}
\text{für die Kronglaslinse}&2{,}42\\
\text{für die Flintglaslinse}&1{,}15\\
\text{und für die zusammengesetzte Linse}&3{,}57\ \text{Linien}
\end{array}
\]
also die Brennweite um 0,89 Linien zu gross. An einem Objective von 8 Fuss Brennweite, dem die vorausgesetzten Dimensionen zukämen, würde also der Fehler etwa $\frac1{1300}$ des Ganzen betragen.

\Article{20}
Wenn man die im vorhergehenden Art. angegebene Bestimmungsart von $\lambda$ nicht anwenden kann, oder sich nicht damit begnügen will, so scheint folgender Weg am zweckmässigsten, um durch unmittelbare Versuche dazu zu gelangen.

Man bestimme den Platz des Bildes eines sehr entfernten Gegenstandes (so gut man kann in der Axe der Linse) relativ gegen den Punkt $D$. In sofern man die Entfernung des Objects als unendlich gross betrachten kann, fällt dieses Bild
\SourceLeaf{277}in $F'$, und der gemessene Abstand $F'-D$ gibt also unmittelbar $q$. Man wiederhole den Versuch, indem man die Linse umkehrt, wo also das Bild in $F$ fallen, und seine Entfernung von $D$ den Werth von $p$ geben wird. Für den dritten Versuch bringe man das Object (auf der Seite von $F$) der Linse möglichst nahe, bestimme die Entfernung des Bildes von diesem Object $=\xi'-\xi$, und zugleich die Entfernung $D-\xi=a''$, und setze $\xi'-D=\xi'-\xi-a''=b''$. Man hat folglich
\[
(p-a'')(q-b'')=ff
\]
oder
\[
\lambda=p+q-2\BareRoot{(p-a'')(q-b'')}
\]
Hat man die Messungen in allen drei Versuchen mit grösster Schärfe ausführen können, so sind dadurch allein schon alle drei Elemente $p,q,f$ hinlänglich genau bestimmt, und es bedarf keiner andern weiter. Wünscht man aber $f$ mit einer noch grössern Schärfe zu erhalten, so hat man jene Versuche nur als eine Vorbereitung zu dem Verfahren des 18. Artikels zu betrachten, die den Werth von $\lambda$ liefert. Um klarer zu übersehen, von welchen Momenten die Schärfe in der so erhaltenen Bestimmung von $\lambda$ hauptsächlich abhängt, setzen wir obige Formel für $\lambda$ in folgende Gestalt
\[
\lambda=a''+b''+\frac{(p-a''-\BareRoot{(p-a'')(q-b'')})^2}{p-a''}
\]
und erwägen, dass $p-a''-\BareRoot{(p-a'')(q-b'')}$ den Abstand des Objects im dritten Versuche vom ersten Hauptpunkte, $p-a''$ hingegen den Abstand jenes Objects vom ersten Brennpunkte vorstellt. Es erhellt daraus, dass unter den Statt habenden Umständen der letzte Theil der Formel für $\lambda$ nur sehr klein wird, und sein berechneter Werth von kleinen Ungenauigkeiten in den Werthen von $p,q,a'',b''$ nur wenig afficirt wird, also die Schärfe der Bestimmung von $\lambda$ hauptsächlich nur von der Schärfe der Messung von $\xi'-\xi=a''+b''$ abhängt.

\Article{21}
In Beziehung auf das im vorhergehenden Artikel angegebene Verfahren verdienen ein Paar Bemerkungen hier noch einen Platz.

I. Zur Ausführung des dritten Versuchs, wo das Bild nur ein virtuelles wird, reichen die sonst anwendbaren Mittel nicht aus: folgende Methode verei\SourceLeaf{278}nigt aber Bequemlichkeit und Schärfe. Auf einer ebenen Fläche wird eine Kreislinie beschrieben, so gross oder wenig grösser als der vorspringende Rand der Fassung des Glases, und der Mittelpunkt dieses Kreises durch zwei zarte Kreuzlinien bezeichnet. Das Glas wird mit der Fassung so auf die Fläche gelegt, dass jene mit der Kreislinie concentrisch ist; dann ein zusammengesetztes an einem festen Stative befindliches und mit einem Fadenkreuze versehenes Mikroskop senkrecht darüber gestellt, und in seiner Hülse so verschoben, bis das Bild der Kreuzlinie genau mit dem Fadenkreuze zusammenfällt; endlich wird das Glas weggenommen, und das Mikroskop durch Verschieben in der Hülse der Ebene genähert, bis das Bild der Kreuzlinie abermals mit dem Fadenkreuze des Mikroskops zusammenfällt. Die leicht auf irgend eine Weise scharf zu messende Grösse der letztern Verschiebung ist die Entfernung des Objects (der Kreuzlinie) von seinem durch die Glaslinie producirten Bilde $=\xi'-\xi$. Den Punkt der Axe der Linse, welcher in der den vorspringenden Rand der Fassung berührenden Ebene liegt, kann man als den festen Punkt $D$ selbst annehmen, in welchem Falle $a''=0$, $b''=\xi'-\xi$ wird, oder, wenn ein anderer Punkt $D$ gewählt war, diesen mit jenem durch leicht sich darbietende Mittel vergleichen, um $a''$ zu finden.

II. Wenn die Entfernung des für den ersten und zweiten Versuch benutzten Gegenstandes, zwar gross, aber doch nicht gross genug ist, um sein Bild als mit dem Brennpunkte ganz zusammenfallend betrachten zu können, so ist eine Reduction nöthig, welche man erhält, indem man das Quadrat der Brennweite mit der Entfernung des Gegenstandes dividirt, und diese Reduction ist von den Abständen des Bildes von dem Punkte $D$ abzuziehen, um die Grössen $q$ und $p$ genau zu erhalten: offenbar ist dazu nur eine grob genäherte Kenntniss der Brennweite und der Entfernung nöthig, insofern letztere sehr gross ist. Indessen kann man diese Reduction eben so leicht durch directe strenge richtige Formeln bestimmen. Es sei für den ersten Versuch $a$ der Werth von $D-\xi$, $b$ der Werth von $\xi'-D$; für den zweiten Versuch hingegen (wo die Linse in verkehrter Stellung angewandt wird) bezeichne man die Entfernung $D-\xi$ mit $b'$, und $\xi'-D$ mit $a'$. Auf diese Weise (die mit der Art. 16, I angegebenen auf Eins hinausläuft) erreichen wir den Vortheil, dass die für die drei Versuche Statt findenden Gleichungen
\SourceLeaf{279}
\[
\begin{aligned}
(a-p)(b-q)&=ff\\
(b'-q)(a'-p)&=ff\\
(a''-p)(b''-q)&=ff
\end{aligned}
\]
gleichlautend mit denen sind, von welchen wir im 15. Art. ausgingen, und also auch die durch Elimination daraus abgeleiteten Formeln ihre Gültigkeit behalten. Ist man bei der Ausführung des zweiten Versuchs so zu Werke gegangen, dass der Ort des Bildes im Raume derselbe ist wie im ersten Versuche (was leicht geschehen kann, obwohl der Erfolg bei der vorausgesetzten grossen Entfernung des Gegenstandes gar nicht merklich abgeändert wird, wenn man es damit nicht ängstlich genommen hat), so wird $a+b=b'+a'$, welche Grösse wir mit $c$ bezeichnen, und die Formeln des 15. Art. erhalten dadurch noch einige Vereinfachung. Es wird nemlich, aus der zweiten Formel für $p$ und der ersten für $q$,
\[
\begin{aligned}
p&=a'-\frac{(a'-a'')(b-b'')}{c-a''-b''}\\
q&=b-\frac{(a'-a'')(b-b'')}{c-a''-b''}
\end{aligned}
\]

III. Wenn man auch das Verfahren des 20. Art. nicht zur vollständigen Bestimmung der Elemente gebrauchen, sondern die schärfste Bestimmung der Brennweite der Methode des 17. Art. vorbehalten will, so bleibt doch jenes zugleich das geeignetste, um die Lage der beiden Hauptpunkte festzusetzen. Es wird nemlich
\[
\begin{aligned}
E&=D+\tfrac12(q-p)-\tfrac12\lambda=D+\tfrac12(b-a')-\tfrac12\lambda\\
E'&=D+\tfrac12(q-p)+\tfrac12\lambda=D+\tfrac12(b-a')+\tfrac12\lambda
\end{aligned}
\]

\Article{22}
Für eine einfache Linse und, allgemein zu reden, auch für ein System von Linsen kann man der Brennweite einen bestimmten Werth und den Haupt- und Brennpunkten bestimmte Plätze nur in sofern beilegen, als von Lichtstrahlen von bestimmter Brechbarkeit die Rede ist; für Strahlen von anderer Brechbarkeit erhalten diese Punkte andere Plätze und die Brennweite einen andern Werth, und das nicht homogene Licht von Gegenständen erleidet daher beim Durchgange durch Gläser eine Farbenzerstreuung. Durch eine Zusammensetzung zweier oder
\SourceLeaf{280}mehrerer Linsen aus verschiedenen Glasarten lässt sich diese Farbenzerstreuung aufheben: zur Vollkommenheit eines achromatischen Objectivs wird aber erforderlich sein, dass Parallelstrahlen sich unabhängig von der Farbe in Einem Punkte vereinigen, und zwar nicht bloss solche, die parallel mit der Axe, sondern auch solche, die geneigt gegen die Axe einfallen, oder mit andern Worten, die verschiedenfarbigen Bilder eines ausgedehnten als unendlich entfernt betrachteten Gegenstandes müssen nicht bloss in Eine Ebene fallen, sondern auch gleiche Grösse haben. Die erste Bedingung beruhet auf der Identität des zweiten Brennpunkts für verschiedenfarbige Strahlen, die zweite auf der Gleichheit der Brennweite, und da diese die Entfernung des zweiten Brennpunkts vom zweiten Hauptpunkte ist, so kann man auch die beiden Bedingungen dadurch ausdrücken, dass beide Punkte zugleich für rothe und violette Strahlen dieselben sein müssen. Ist die erste Bedingung allein erfüllt, so geben die gegen die Axe geneigten Strahlen kein reines Bild; allein eine \textit{sehr} geringe Ungleichheit der Brennweiten für verschiedenfarbige Strahlen wird immer als ganz unschädlich betrachtet werden dürfen.

In der Theorie der achromatischen Objective pflegt man nur die erste Bedingung zu berücksichtigen. Allein bei der gewöhnlichen Construction dieser Objective, wo die beiden Linsen entweder in Berührung oder in einem äusserst geringen Abstande von einander sich befinden, wird die Lage der Hauptpunkte von der ungleichen Brechbarkeit der Lichtstrahlen so wenig afficirt, dass die zweite Bedingung von selbst erfüllt ist, wenn nicht genau, doch so nahe, dass eine merkliche Unvollkommenheit nicht daraus entstehen kann: auch lässt sich, wenn man es der Mühe werth hält, die Dicke der Linsen so berechnen, dass eine genaue Identität des zweiten Hauptpunkts für ungleiche Strahlen Statt findet.

Anders verhält es sich hingegen, wenn die convexe Kronglaslinse von der concaven Flintglaslinse durch einen beträchtlichen Abstand getrennt ist. Es lässt sich leicht zeigen, dass bei solchen Bestimmungen für diesen Abstand und die Brennweiten der einzelnen Linsen, wo der zweite Brennpunkt dieses Linsensystems für verschiedenfarbige Strahlen derselbe bleibt, die Brennweite dieses Systems für die violetten Strahlen nothwendig grösser wird als für die rothen, und dass der Unterschied von derselben Ordnung ist wie derjenige, der (im umgekehrten Sinn) bei einfachen Linsen Statt findet. Dasselbe gilt auch noch, wenn (wie bei den sogenannten dialytischen Fernröhren geschieht) anstatt der zweiten Linse
\SourceLeaf{281}eine Zusammensetzung aus einer Flintglaslinse, und einer Kronglaslinse, in Berührung oder sehr geringem Abstande von einander, angenommen wird. Immer bleibt es unmöglich, auf diese Weise von einem ausgedehnten Objecte ein vollkommen farbenreines Bild hervorzubringen, indem das violette Bild, wenn es in demselben Abstande von dem Linsensysteme liegen soll wie das rothe, nothwendig grösser wird, als das letztere.

Man darf jedoch hieraus keinesweges folgern, dass \textit{Fernröhre} von dieser letztern Einrichtung in Beziehung auf Achromatismus unvollkommener bleiben müssen, als Fernröhre mit achromatischen nach der gewöhnlichen Art construirten und ein völlig farbenreines Bild hervorbringenden Objectiven. Man kann vielmehr gerade umgekehrt behaupten, dass jene bei einer wohlberechneten Anordnung der Oculare dem Auge das farbenreinere Bild zu geben fähig sind.

In der That kann ein vollkommen farbenreines vom Objectiv erzeugtes Bild (möge es ein wirkliches oder virtuelles sein) wegen der Farbenzerstreuung, welche durch die Oculargläser hervorgebracht wird, dem \textit{Auge} nicht vollkommen rein \textit{erscheinen}; man verhütet zwar durch besondere Anordnung der Oculare den sogenannten farbigen Rand, kann aber damit die Längenabweichung nicht aufheben, welche noch durch den Umstand vergrössert wird, dass das menschliche Auge selbst nicht achromatisch ist. Man bewirkt nur, dass die letzten Bilder, rothes und violettes, in einerlei scheinbarer Grösse, nicht aber, dass sie in gleichem Abstande oder \textit{zugleich} deutlich erscheinen.

Die ungleiche Grösse der ersten Bilder, des rothen und violetten, welche bei den dialytischen Objectiven unvermeidlich ist, lässt sich aber durch eine angemessene Einrichtung der Oculare sehr wohl compensiren, so dass der farbige Rand in der Erscheinung eben so gut gehoben wird, wie bei Fernröhren von gewöhnlicher Einrichtung, während die zweite eben berührte Unvollkommenheit auch hier bleibt, so lange das erste rothe und violette Bild in gleicher Entfernung von dem Objective liegen.

Es ist also klar, dass um \textit{im Auge} ein vollkommen farbenreines Bild hervorzubringen, das erste Bild eine gewisse von den Verhältnissen der Oculare und dem Nichtachromatismus des menschlichen Auges abhängende Längenabweichung haben \textit{muss}. Theoretisch betrachtet lässt sich nun allerdings auch ein Objectiv von gewöhnlicher Einrichtung so berechnen, dass eine vorgeschriebene Längenabweichung Statt findet; allein abgesehen von der Schwierigkeit, der ganzen
%
\SourceLeaf{282}Schärfe, welche zur Darstellung so sehr kleiner Unterschiede erfordert wird, in der technischen Ausführung nachzukommen, würde doch diese Längenabweichung immer nur für ein bestimmtes Ocular passen. Bei der dialytischen Einrichtung hingegen ist durch die Verschiebbarkeit der den zweiten Theil des Objectivs bildenden Doppellinse gegen den ersten das Mittel gegeben, diejenige Längenabweichung zu erhalten, welche für jedes Ocular erforderlich ist, während das Ocular so eingerichtet sein kann, dass der farbige Rand gehörig gehoben wird. Übrigens muss ich mich hier auf diese kurze Andeutung beschränken, und eine ausführlichere Entwickelung dieses interessanten Gegenstandes einer andern Gelegenheit vorbehalten.
%
\clearpage
\thispagestyle{empty}\SourceLeaf{283}
\pdfbookmark[0]{Anzeigen eigner Abhandlungen}{orig-anzeigen-title}\hypertarget{orig-anzeigen-title}{}\zlabel{orig-anzeigen-title}
\begin{center}
\vspace*{2in}
{\Large ANZEIGEN\par}
\vspace{0.5in}
EIGNER\par
\vspace{0.5in}
{\Large ABHANDLUNGEN.\par}
\end{center}
\clearpage
\SourceLeaf{285}
\fancyhead[L]{\small Anzeigen eigner Abhandlungen}
\pdfbookmark[1]{Göttingische gelehrte Anzeigen. 1813 April 5.}{orig-anzeige-1813-april5}
\begin{center}
\rule{0.85\textwidth}{0.3pt}\par
Göttingische gelehrte Anzeigen. 1813 April 5.\par
\rule{0.85\textwidth}{0.3pt}
\end{center}
\medskip
Am 18. März wurde der königl. Societät von dem Prof. \textsc{Gauss} eine Vorlesung übergeben, mit der Überschrift:
\begin{center}
\textit{Theoria attractionis corporum sphaeroidicorum ellipticorum homogeneorum, methodo nova tractata.}
\end{center}
Bekanntlich haben sich seit \textsc{Newton}'s Zeiten die ersten Geometer mit dieser berühmten Aufgabe gleichsam wetteifernd beschäftigt. \textsc{Newton} that den ersten Schritt, indem er die Anziehung eines Punktes in der Axe eines Umdrehungs-Sphäroids bestimmen lehrte, so wie ausserdem das einfache Verhältniss zwischen den Anziehungen aller Punkte, die im Innern des Sphäroids in einem und demselben Diameter liegen. \textsc{Maclaurin} glückte es hiernächst, in seiner berühmten Preisschrift über die Ebbe und Fluth die Anziehung aller Punkte auf der Oberfläche des Sphäroids zu bestimmen, auf welche sich auch, vermöge des \textsc{Newton}schen Lehrsatzes, die Anziehungen im Innern reduciren liessen, so dass also nur noch die Anziehung der äussern Punkte fehlte, deren Bestimmung freilich den schwierigsten Theil der Aufgabe ausmachte. Auch hierin that \textsc{Maclaurin} schon einen Schritt: er bestimmte die Anziehung der Punkte in der Verlängerung des Aequators und der Axe. \textsc{Maclaurin}'s Entdeckungen wurden als Meisterstücke der Synthesis allgemein bewundert, und eine Zeitlang als Beweise angesehen, dass es Fälle gebe, wo die synthetische Methode einen entschiedenen Vorzug vor
\SourceLeaf{286}der analytischen habe. \textsc{Lagrange} setzte letztere wieder in ihre Rechte ein, indem er ihr eine Aufgabe unterwürfig machte, welche nur der Synthesis zugänglich geschienen hatte, und mit der ihm eignen Gewandtheit alle Entdeckungen \textsc{Maclaurin}'s auf analytischem Wege zu finden lehrte. Obgleich dadurch in der Sache selbst kein neuer Fortschritt gemacht war, so musste dies doch als eine höchst wichtige Vorbereitung der spätern Arbeiten angesehen werden. \textsc{Legendre} war es, dem es gelang, die Theorie der Anziehung der Umdrehungs-Sphäroide zu vollenden, indem er den schönen Lehrsatz fand, und bewies, dass die Anziehung eines äussern Punktes von einem Sphäroide dieselbe Richtung hat, wie die Anziehung desselben Punktes von einem zweiten Sphäroide, dessen Oberfläche durch diesen Punkt geht, wenn die beiden erzeugenden Ellipsen einerlei Brennpunkt haben, und dass die erstere Anziehung sich zur andern verhält, wie die Masse des erstern Sphäroids zur Masse des andern.

Alles dieses bezieht sich auf die Sphäroide, welche durch Umdrehung einer halben Ellipse um die eine oder die andere Axe erzeugt sind. Allein jetzt blieb noch die weit schwerere Aufgabe zurück, die Anziehung eines Ellipsoids zu bestimmen, bei welchem auch der Aequator elliptisch ist, oder eines Körpers, von welchem jeder Schnitt mit einer Ebene eine Ellipse gibt. Die Bestimmung der Anziehung für Punkte in der Richtung der drei Hauptaxen hatte schon \textsc{Maclaurin} angedeutet, und \textsc{d'Alembert} und \textsc{Lagrange} hatten dafür analytische Beweise gegeben. \textsc{Legendre} hatte ferner aus Induction die allgemeine Gültigkeit seines vorhin angeführten schönen Theorems geahnt, ohne doch einen strengen Beweis finden zu können. \textsc{Laplace} war es vorbehalten, diese Lücke auszufüllen, und die Auflösung der Aufgabe in ihrer ganzen Allgemeinheit zu vollenden (1782). Hiermit, könnte man glauben, sei nun die Untersuchung als geschlossen anzusehen. Allein schon der Umstand, dass mehrere Geometer seit der Zeit sich wieder von neuem mit demselben Gegenstande beschäftigt haben, zeigt, dass noch viel zu wünschen übrig blieb. Das Erste und Wesentlichste bei einer Aufgabe ist immer, dass sie überhaupt nur aufgelöst werde. Allein zu einem und demselben Ziele führen oft mehrere Wege. Nicht selten kommt man zum ersten Male auf einem langen dornigen Umwege zum Ziele; der kürzeste, der wahre echte Weg wird erst viel später entdeckt. Die \textsc{Laplace}'sche Auflösung ist ein schönes Document der feinsten analytischen Kunst: allein der Weg, auf welchem er dazu gelangt. ist lang und beschwerlich, und gewiss ist die Anzahl der Geometer und
\SourceLeaf{287}Astronomen, die ihm darauf gefolgt sind, nur klein. Auch der Gebrauch der unendlichen Reihen, deren Convergenz nicht bewiesen ist, thut der Klarheit und Bündigkeit des Beweises einigen Eintrag. \textsc{Legendre} hat zwar 1788 eine andere Auflösung gegeben, von welcher indess fast dasselbe gilt, was wir gegen die von \textsc{Laplace} erinnert haben. Ein competenter Richter, \textsc{Lagrange}, fällt über die Auflösungen jener beiden grossen Analysten folgendes Urtheil (in den \textit{Nouv. Mém. de l'Acad. de Berlin} 1793): ‘\textit{On ne peut regarder leurs solutions que comme des chefs-d'oeuvre d'analyse, mais on peut désirer encore une solution plus directe et plus simple: et les progrès continuels de l'analyse donnent lieu de l'espérer.}’ Seitdem haben noch \textsc{Biot} und \textsc{Plana} jene beiden Beweise zu vervollkommnen und zu vereinfachen gesucht. Indessen obgleich diese Arbeiten schätzbar sind, muss man doch noch immer diese Auflösungen zu den verwickeltsten und subtilsten Anwendungen der Analyse rechnen.

Der Verfasser der gegenwärtigen Abhandlung, welcher seit lange schon die Überzeugung hatte, dass die \textit{echte} Auflösungsmethode jener berühmten Aufgabe erst noch gefunden werden müsse, wurde vor einem halben Jahre veranlasst, sich mit derselben näher zu beschäftigen, und indem er einen von den vorigen ganz abweichenden Weg nahm, hatte er das Vergnügen, auf eine so überraschend kurze und einfache Auflösung zu kommen, dass das Wesentliche davon sich auf zwei Seiten bringen liess. Freilich hat er sie hier nicht ganz so kurz vorgetragen. Theils wünschte er sie auch weniger geübten Lesern verständlich zu machen (denen diese für die Gestalt der Erde so interessanten Untersuchungen bisher ganz unzugänglich waren), und dass sich die neue Auflösung dazu vollkommen qualificire, davon hat er bereits mehrere Beweise. Theils schien es der Mühe werth, die Gründe, worauf sie beruht, und die auch bei andern Gelegenheiten oft mit Vortheil anzuwenden sein werden, etwas ausführlicher zu entwickeln, als für den nächsten Zweck erforderlich gewesen wäre.

Wir wollen jetzt hier noch die Hauptmomente der ganzen Auflösung in möglichster Kürze darstellen, doch für Kenner vollkommen hinlänglich. Wir müssen hier Verzicht darauf leisten, auch solchen Lesern ganz verständlich zu werden, die mit Untersuchungen dieser Art noch nicht vertraut sind; diese müssen wir auf die ausführliche Abhandlung selbst verweisen, welche schon gedruckt ist, und in kurzem in dem zweiten Bande der \textit{Commentationes recentiores} der Societät erscheinen wird.

\SourceLeaf{288}Der Verf. fängt damit an, sechs verschiedene allgemeine Lehrsätze zu begründen, vermittelst deren dreifache, durch einen körperlichen Raum auszudehnende, Integrale auf zweifache, nur über die Oberfläche des Körpers auszudehnende, Integrale reducirt werden. Wir geben hier von diesen Lehrsätzen nur drei, da die andern zur gegenwärtigen Untersuchung nicht nothwendig sind.

Es sei $\mathrm{d}s$ ein Element der Oberfläche eines Körpers von beliebiger Gestalt; $PQ,PM,PX,PY,PZ$, gerade Linien, von einem Punkte $P$ dieses Elements gezogen, senkrecht auf die Oberfläche und nach aussen zu, nach dem angezogenen Punkte $M$, parallel mit den drei Axen der Coordinaten. Es sei ferner $r$ der Abstand des Punktes $M$ von $P$; $MQ$ der Winkel zwischen $PM$ und $PQ$; $MX$ der Winkel zwischen $PM$ und $PX$; $QX$ der Winkel zwischen $PQ$ und $PX$. Endlich bezeichne $\pi$ das Verhältniss des Kreisumfanges zum Durchmesser, $X$ die Anziehung, welche der ganze Körper auf den Punkt $M$ parallel mit den Coordinaten $x$ ausübt. Man hat dann
\[
\text{I.}\qquad \int\frac{\mathrm{d}s.\cos MQ}{rr}=0\text{ oder }=-4\pi
\]
je nachdem $M$ ausserhalb oder innerhalb des Körpers fällt,
\[
\begin{aligned}
\text{II.}\qquad &\int\frac{\mathrm{d}s.\cos QX}{r}=X\\
\text{III.}\qquad &\int\frac{\mathrm{d}s.\cos MQ.\cos MX}{r}=-X
\end{aligned}
\]
wo die Integrale über die ganze Oberfläche des Körpers auszudehnen sind. Die Beweise dieser Lehrsätze unterdrücken wir hier, und bemerken nur, dass die zwei ersten sich auf Zerlegung des Körpers in Kegelelemente, die ihre Spitze in $M$ haben, gründen, der dritte hingegen auf Zerlegung des Körpers in prismatische Elemente, parallel mit der Axe der Coordinaten $x$.

Für die Oberfläche eines Ellipsoids, dessen drei halbe Axen $A,B,C$ sind, hat man zwischen den Coordinaten $x,y,z$ die Gleichung
\[
\frac{xx}{AA}+\frac{yy}{BB}+\frac{zz}{CC}=1
\]
Ferner wird $\cos QX=\frac{x}{AA\rho}$, wenn man Kürze halber setzt
\[
\BareRoot{(\frac{xx}{A^4}+\frac{yy}{B^4}+\frac{zz}{C^4})}=\rho
\]
Bedeuten $a,b,c$ die Coordinaten des Punkts $M$, so hat man
\SourceLeaf{289}
\[
\begin{aligned}
r&=\BareRoot{[(a-x)^2+(b-y)^2+(c-z)^2]}\\
\cos MX&=\frac{a-x}{r}\\
\cos MQ&=\frac{1}{\rho r}(\frac{(a-x)x}{AA}+\frac{(b-y)y}{BB}+\frac{(c-z)z}{CC})
\end{aligned}
\]
Es werden jetzt zwei neue veränderliche Grössen $p,q$ eingeführt, von denen $x,y,z$ so abhangen, dass
\[
\begin{aligned}
x&=A\cos p\\
y&=B\sin p\cos q\\
z&=C\sin p\sin q
\end{aligned}
\]
Um also die ganze Oberfläche des Ellipsoids zu umfassen, muss man $p$ von $0$ bis $180^0$, $q$ von $0$ bis $360^0$ ausdehnen. Man setze endlich noch $X=ABC\xi$. Aus bekannten Gründen ergibt sich $\mathrm{d}s=\mathrm{d}p.\mathrm{d}q.ABC\rho\sin p$. Obige drei Theoreme erhalten hiedurch folgende Gestalt, wenn man Kürze halber
\[
\frac{(a-x)x}{AA}+\frac{(b-y)y}{BB}+\frac{(c-z)z}{CC}=\psi
\]
setzt,
\[
\begin{aligned}
[1]\qquad &\int\int\frac{\mathrm{d}p.\mathrm{d}q.\sin p.\psi}{r^3}=0\text{ oder }=-\frac{4\pi}{ABC}\\
[2]\qquad &\int\int\frac{\mathrm{d}p.\mathrm{d}q.\cos p.\sin p}{r}=A\xi\\
[3]\qquad &\int\int\frac{\mathrm{d}p.\mathrm{d}q.\sin p.\psi(a-x)}{r^3}=-\xi
\end{aligned}
\]
Man betrachte nun $A,B,C$ als bestimmte besondere Werthe dreier veränderlicher Grössen $\alpha,\beta,\gamma$, die aber so verbunden sind, dass $\alpha\alpha-\beta\beta$, $\alpha\alpha-\gamma\gamma$ constant bleiben. Die Formel [1] führt leicht zu dem Schluss, dass, für ein unendlich wachsendes $\alpha$, $\xi$ unendlich abnimmt. Differentiirt man [2] in Beziehung auf die veränderlichen Grössen $\alpha,\beta,\gamma$, und bedient sich dabei des Variationszeichens $\delta$, so kommt
\[
\begin{aligned}
\alpha\delta\xi+\xi\delta\alpha&=-\int\int\frac{\mathrm{d}p.\mathrm{d}q.\cos p.\sin p.\delta r}{rr}\\
&=\delta\alpha.\int\int\frac{\mathrm{d}p.\mathrm{d}q.\sin p.x\psi}{r^3}
\end{aligned}
\]
\SourceLeaf{290}oder wenn man hier statt $\xi$ seinen Werth aus [3] setzt,
\[
\alpha\delta\xi=\delta\alpha.\int\int\frac{\mathrm{d}p.\mathrm{d}q.\sin p.a\psi}{r^3}
\]

Dies mit [1] verglichen, gibt
\[
[4]\qquad\delta\xi=0
\]
wenn der Punkt $M$ ausserhalb des Ellipsoids,
\[
[5]\qquad\delta\xi=-\frac{4\pi a\delta\alpha}{\alpha\alpha\beta\gamma}
\]
wenn $M$ innerhalb liegt.

Aus [4] folgt, dass $\xi$ constant, oder die Anziehung der Masse proportional ist, für alle Sphäroide, deren Hauptschnitte Ellipsen von einerlei Brennpunkten sind, so lange $M$ nicht innerhalb fällt. Die Bestimmung der Anziehung eines Sphäroids auf einen äussern Punkt reducirt sich also auf die Bestimmung der Anziehung eines andern Sphäroids, das aus denselben Brennpunkten beschrieben durch den angezogenen Punkt geht. Um diese zu bestimmen, werde der andere Fall betrachtet, wo der angezogene Punkt innerhalb liegt. Durch die Substitution von
\[
\begin{aligned}
\beta\beta&=\alpha\alpha-AA+BB\\
\gamma\gamma&=\alpha\alpha-AA+CC
\end{aligned}
\]
in der Gleichung [5] wird diese, wenn man zugleich $\frac{A}{\alpha}=t$ setzt, und statt des Zeichens $\delta$ wieder das gewöhnliche $d$ schreibt
\[
\xi=\frac{4\pi a}{A^3}\int\frac{tt\mathrm{d}t}{\BareRoot{[(1-(1-\frac{BB}{AA})tt)(1-(1-\frac{CC}{AA})tt)]}}
\]
wo das Integral so bestimmt werden muss, dass es für $t=0$ verschwindet, und dann, für das \textit{bestimmte} Sphäroid, bis $t=1$ auszudehnen ist. Man hat also, in demselben Sinne,
\[
[6]\qquad X=\frac{4\pi aBC}{AA}\int\frac{tt\mathrm{d}t}{\BareRoot{[(1-(1-\frac{BB}{AA})tt)(1-(1-\frac{CC}{AA})tt)]}}
\]
Diese Formel gibt die Anziehung für alle Punkte, die nicht ausserhalb liegen, und da sie bis zur Oberfläche selbst gültig sein muss, und die Anziehung äusse\SourceLeaf{291}rer Punkte bereits auf die Anziehung der Punkte auf der Oberfläche zurückgeführt war, so ist dadurch die Aufgabe vollständig aufgelöst. (Es braucht kaum erinnert zu werden, dass die Anziehungen parallel mit den beiden andern Hauptaxen sich schlechthin durch Umtauschung von $A,a$ gegen $B,b$ oder gegen $C,c$ ergibt.)

Die Gleichung [6] lehrt ferner, dass für einen innern Punkt die Anziehung aller Sphäroide, die einander ähnlich sind und ähnlich liegen, identisch ist. Denkt man sich also ein solches Sphäroid in Schichten getheilt, die durch ähnliche ellipsoidische Flächen begrenzt sind, so ist klar, dass alle ausserhalb des angezogenen Punkts liegenden Schichten gar nichts zur Anziehung beitragen, und bloss die Anziehung des sphäroidischen Kerns übrig bleibt, dessen Oberfläche durch den angezogenen Punkt geht.

Zum Schluss erwähnt der Verf. noch der neuesten Arbeit über denselben Gegenstand von Hrn. \textsc{Ivory} in den \textit{Philos. Transact.} 1809, welche er, aufmerksam gemacht durch den Hrn. Grafen \textsc{Laplace}, erst kennen lernte, als seine eigene Abhandlung schon ganz vollendet war. Durch eine sehr glückliche Idee hat Hr. \textsc{Ivory} die Anziehung eines äussern Punktes auf die Anziehung eines innern zurückgeführt. Allein die Art, wie er die Anziehung innerer Punkte selbst bestimmt, ist zwar voll Scharfsinn und Kunst, aber zum Theil, eben so wie \textsc{Laplace}'s Auflösung für äussere Punkte, auf die Betrachtung unendlicher, nicht überall convergirender, Reihen gegründet, und weit von der Einfachheit entfernt, die gewünscht werden konnte, so dass die \textsc{Ivory}'sche Auflösung des Problems, als ein Ganzes betrachtet, im Grunde nicht viel weniger künstlich und verwickelt ist, als die Auflösungen von \textsc{Laplace} und \textsc{Legendre}. Übrigens beruhet jene und diejenige, von welcher hier Bericht erstattet ist, auf ganz verschiedenen Gründen, und beide haben gar nichts gemein, als den Gebrauch der zwei veränderlichen Grössen, welche oben mit $p,q$ bezeichnet sind.

\bigskip
\begin{center}
[\textit{Handschriftliche Bemerkung.}]
\end{center}
\medskip
Durch eine der hier vorgetragenen ähnliche Methode bestimmt man auch die Function $V$, d. i. die Summe aller Theilchen eines Körpers, jedes mit seinem Abstande vom angezogenen Punkt dividirt.
\begingroup
\fancyhead{}
\clearpage
\SourceLeaf{292}
\GaussVSourceFolio{286}{L}{ANZEIGEN.}

Man findet nemlich allgemein
\[
V=-\tfrac12\int \mathrm{d}s\,.\cos QM
\]
also beim Ellipsoid $V=ABC.w$ gesetzt
\[
\begin{aligned}
w&=\int\frac{\mathrm{d}p.\mathrm{d}q.\sin p}{2r}
 \left(\frac{x(x-a)}{AA}+\frac{y(y-b)}{BB}+\frac{z(z-c)}{CC}\right)\\
 &=-\tfrac12a\xi-\tfrac12b\eta-\tfrac12c\zeta
   +\int\frac{\mathrm{d}p.\mathrm{d}q.\sin p}{2r}
\end{aligned}
\]
Folglich
\[
\begin{aligned}
\delta w&=0 &&\text{für äussere Punkte}\\
\delta w&=-\left(1-\frac{aa}{\alpha\alpha}
 -\frac{bb}{\beta\beta}-\frac{cc}{\gamma\gamma}\right)
 \frac{2\alpha\delta\alpha.\pi}{\alpha\beta\gamma}
 &&\text{für innere Punkte}
\end{aligned}
\]

Für \textit{innere} Punkte wird demnach (I)
\[
\begin{aligned}
W={}&\frac{2\pi}{A}\int
 \frac{\mathrm{d}t}{\BareRoot{[(1-(1-\frac{BB}{AA})tt)(1-(1-\frac{CC}{AA})tt)]}}\\
&-\frac{2\pi aa}{A^3}\int
 \frac{tt\mathrm{d}t}{\BareRoot{[(1-(1-\frac{BB}{AA})tt)(1-(1-\frac{CC}{AA})tt)]}}\\
&-\frac{2\pi bb}{B^3}\int
 \frac{tt\mathrm{d}t}{\BareRoot{[(1-(1-\frac{CC}{BB})tt)(1-(1-\frac{AA}{BB})tt)]}}\\
&-\frac{2\pi cc}{C^3}\int
 \frac{tt\mathrm{d}t}{\BareRoot{[(1-(1-\frac{AA}{CC})tt)(1-(1-\frac{BB}{CC})tt)]}}
\end{aligned}
\]
die Integrationen von $t=0$ bis $t=1$ ausgedehnt.

Für \textit{äussere} Punkte bestimmt man zuerst $A',B',C'$ vermittelst der Gleichungen
\[
\begin{gathered}
\frac{aa}{A'A'}+\frac{bb}{A'A'-AA+BB}+\frac{cc}{A'A'-AA+CC}=1,\\
B'B'=A'A'-AA+BB\\
C'C'=A'A'-AA+CC
\end{gathered}
\]
und substituirt diese Grössen anstatt $A,B,C$ in der Formel I.
%
\clearpage
\SourceLeaf{293}
\GaussVSourceUnnumbered
\pdfbookmark[1]{Göttingische gelehrte Anzeigen. 1829 October 12.}{orig-anzeigen-1829-october-12}
\begin{center}
\rule{.70\linewidth}{.4pt}\\[.7\baselineskip]
Göttingische gelehrte Anzeigen. 1829 October 12.\\[.7\baselineskip]
\rule{.70\linewidth}{.4pt}
\end{center}

Am 28. September übergab Hofr. \textsc{Gauss} der Königl. Societät eine Vorlesung:
\begin{center}
\textit{Principia generalia theoriae figurae fluidorum in statu aequilibrii,}
\end{center}
\noindent
von welcher wir hier Bericht abzustatten haben. Ihr Gegenstand gehört in dasjenige
Gebiet der mathematischen Physik, welches \textsc{Laplace} durch seine beiden in den
Jahren 1806 und 1807 erschienenen, in dieser Wissenschaft Epoche machenden
Abhandlungen, \textit{Théorie de l'action capillaire}, und \textit{Supplément à la théorie
de l'action capillaire} auf eine so glänzende Art eröffnet hat. Zur Erklärung der
Gesetze, nach welchen wir die Himmelskörper sich bewegen sehen, ist die Annahme
einer allgemeinen gegenseitigen Anziehung alles Materiellen, deren Stärke dem
Quadrate der Entfernung umgekehrt proportional ist, sowohl nothwendig, als
zureichend. Die Schwere der Körper auf der Oberfläche der Erde ist gleichfalls
nichts weiter, als eine Wirkung dieser allgemeinen Kraft. Allein die mannigfaltigen
Erscheinungen, welche Körper in der Berührung darbieten, das Aufsteigen einiger
Flüssigkeiten in sehr engen Röhren, das Sinken anderer, die Adhäsion der Flüssigkeiten
an einigen festen Körpern, ihre Tropfengestalt oberhalb anderer, die Cohäsion
u. s. w. lassen sich aus einer jenes Gesetz befolgenden Anziehung nicht erklären,
da eine richtig geführte Rechnung leicht zeigt, dass ein einzelner Körper, dessen
Dimensionen gegen die der ganzen Erde verschwinden, gegen einen wo immer
befindlichen Punkt vermöge jenes Gesetzes
\clearpage
\SourceLeaf{294}
\GaussVSourceFolio{288}{L}{ANZEIGEN.}
\noindent
nur eine gegen die Schwere unmerkliche Anziehung ausüben kann. Man ist daher
genöthigt, das Gesetz der allgemeinen Anziehung für sehr kleine Entfernungen zu
modificiren, oder, was dasselbe ist, neben jener dem Quadrate der Entfernung
umgekehrt proportionalen Anziehung noch eine andere anzunehmen, deren eigentliches
Gesetz genau auszudrücken uns zwar die Mittel fehlen, die aber, wie die Erscheinungen
lehren, in jeder für uns messbaren Entfernung unmessbar klein, in unmessbar
kleinen Entfernungen hingegen nicht bloss merklich, sondern sogar überaus gross
sein muss. Man nennt diese Kraft Molecularanziehung, eine Benennung, die freilich
eigentlich nichts Bezeichnendes hat, wogegen der von einigen deutschen Physikern
gebrauchte Ausdruck Flächenkraft etwas anderes bezeichnet, als was hier bezeichnet
werden soll.

\textsc{Laplace} hat zuerst diese Vorstellung von der bei jenen Phänomenen thätigen
Kraft in Beziehung auf die Gleichgewichtsfigur der liquiden Flüssigkeiten dem
Calcül unterworfen, durch eine schöne Analyse die in jedem Punkte der Oberfläche
der Flüssigkeit zum Gleichgewicht nothwendige Gleichung aufgefunden, und nicht
bloss die eigentlich sogenannten Capillar-Phänomene, sondern eine Menge anderer
damit verwandter Erscheinungen daraus erklärt. Diese Untersuchungen, durchgehends
durch eine überraschend genaue Übereinstimmung mit der Erfahrung bestätigt,
gehören zu den schönsten Arbeiten jenes grossen Geometers. Zwar hat es nicht an
Gegnern dieser Theorie gefehlt: man findet jedoch nicht, dass bisher etwas irgend
erhebliches dagegen vorgebracht wäre, und die Schwäche der bekannt gewordenen
Einwürfe, welche höchstens einige Nachlässigkeiten in der Darstellung, aber nicht
die Sache selbst treffen, ist leicht nachzuweisen, wie z. B. \textsc{Petit} die von
\textsc{Brunacci} gemachten Einwendungen siegreich wiederlegt hat.

Um so mehr muss man sich wundern, dass eine wirkliche und wesentliche
Mangelhaftigkeit an dieser Theorie bisher ganz übersehen ist. Das Wesen dieser
Theorie beruht nämlich, genau betrachtet, auf zwei Hauptsätzen. Der eine besteht
in der vorhin erwähnten Gleichung, welche in jedem Punkte der freien Oberfläche
der Flüssigkeit beim Gleichgewicht Statt haben muss, und deren Begründung, wie
\textsc{Laplace} sie gegeben hat, nichts wesentliches zu wünschen übrig lässt.
Diese Gleichung ist eine partielle Differentialgleichung, die für sich allein die
Gestalt der Oberfläche nicht vollständig bestimmen kann, da ihre Integration,
wenn sie allgemein möglich wäre, noch zwei arbiträre Functionen einführen würde,
\clearpage
\SourceLeaf{295}
\GaussVSourceFolio{289}{R}{PRINCIPIA GENERALIA THEORIAE FIGURAE FLUIDORUM IN STATU AEQUILIBRII.}
\GaussVSourceGathering{37}
\noindent
deren Bestimmung anderswoher entlehnt werden muss. Die Stelle dieses Erfordernisses
vertritt nun der zweite Hauptsatz, nach welchem im Zustande des Gleichgewichts
die freie Oberfläche der Flüssigkeit da, wo sie durch das Gefäss begrenzt wird,
mit der Wand des Gefässes einen bestimmten constanten Winkel machen muss, der
bloss von dem Verhältniss der Molecularanziehungen abhängt, welche die Theile der
Flüssigkeit einerseits von einander und andererseits von den Theilen des Gefässes
erleiden. Dieser höchst wichtige Satz, ohne welchen die Theorie nur zur Hälfte
vollendet sein würde, gehört gleichfalls \textsc{Laplace} an, und ist in dessen
Theorie von Anfang bis zu Ende verwebt: allein umsonst sucht man in beiden
angeführten Schriften eine befriedigende bloss auf die Natur der Molecularanziehung
gestützte Begründung desselben. Was in der ersten Abhandlung S. 5 oben vorkommt,
setzt, was bewiesen werden sollte, schon voraus, und die Rechnungen in derselben
Abhandlung S. 44 u. f. führen zu gar keinem Resultate. Was sonst noch hierüber zu
sagen ist, muss hier der Kürze wegen übergangen, und demnächst in der vorliegenden
Abhandlung selbst nachgesehen werden.

Dieser Umstand ist eine von den Veranlassungen gewesen, die den Hofr.
\textsc{Gauss} bewogen haben, diese Untersuchung von neuem aufzunehmen, und zwar
auf einem eigenthümlichen Wege, der von dem von \textsc{Laplace} benutzten gänzlich
verschieden ist, wenn gleich jener und diese von einerlei Grundvoraussetzung in
Beziehung auf die Natur der Molecularanziehung ausgehen, und am Ende zu einerlei
Ziele führen. \textsc{Laplace} hat die erwähnte Gleichung für das Gleichgewicht
auf eine doppelte Art begründet; in der ersten Abhandlung mit Hülfe des Princips
des Gleichgewichts in unendlich engen Canälen; in der zweiten vermittelst des
Satzes, dass die Gesammtkraft, welche auf irgend einen Punkt der freien Oberfläche
der Flüssigkeit wirkt, beim Gleichgewicht auf die Oberfläche senkrecht ist. Die
gegenwärtige neue Bearbeitung der Theorie der Gleichgewichtsgestalt der Flüssigkeiten
geht dagegen von dem Princip der virtuellen Bewegungen aus.

Wir würden die dieser Anzeige gesetzten Grenzen weit überschreiten müssen,
wenn wir hier dem Gange der Untersuchungen im Einzelnen folgen wollten. Aber
verweilen müssen wir bei einem neuen Theorem, welches einen Hauptabschnitt in
denselben macht, und in einer einzigen Formel die Auflösung der Aufgabe in
grösster Einfachheit und Klarheit darstellt. Es ist folgendes:

Wenn man durch $s$ das Volumen der Flüssigkeit, durch $h$ die Höhe ihres
Schwerpunkts über einer beliebigen horizontalen Ebene, durch $T$ den Inhalt
\clearpage
\SourceLeaf{296}
\GaussVSourceFolio{290}{L}{ANZEIGEN.}
\noindent
desjenigen Theils der Oberfläche der Flüssigkeit, welche das Gefäss berührt,
und durch $U$ den Inhalt des andern (freien) Theils dieser Oberfläche bezeichnet:
so ist im Zustande des Gleichgewichts das Aggregat
\[
sh+(\alpha\alpha-2\beta\beta)T+\alpha\alpha U
\]
ein Minimum, wo $\alpha\alpha$ und $\beta\beta$ gewisse Constanten bedeuten,
welche von dem Verhältniss der Schwere zu der Intensität der Molecularanziehung
der Theile der Flüssigkeit gegen einander und der Theile des Gefässes gegen
die Flüssigkeit abhangen.

Wir sehen hier also, als die Frucht einer schwierigen und subtilen Untersuchung
einen Ausdruck für das Gesetz des Gleichgewichts hervorgehen, der, selbst dem
gemeinen Verstande begreiflich, die Vermittlung des Conflicts zwischen den
verschiedenen hier ins Spiel tretenden Kräften klar vor Augen legt. Wäre die
Schwere die einzige wirkende Kraft, so würde beim Gleichgewicht der Schwerpunkt
der ganzen Flüssigkeit so tief wie möglich liegen, also $h$ ein Minimum sein
müssen. Setzt man hingegen die Schwere und die Anziehung des Gefässes ganz bei
Seite, so dass bloss die gegenseitige Anziehung der Theile der Flüssigkeit selbst
in Betracht kommt, so muss diese eine sphärische Gestalt annehmen, also $T+U$
ein Minimum sein. Wäre endlich weder Schwere noch gegenseitige Anziehung der
Flüssigkeitstheile vorhanden, so würde die Flüssigkeit sich über die ganze
Oberfläche des Gefässes verbreiten, also $T$ ein Maximum, oder $-T$ ein Minimum
sein müssen. Man findet es begreiflich, dass beim Zusammenwirken der drei Kräfte
ein aus jenen drei Grössen Zusammengesetztes ein Kleinstes werden soll, wiewohl
sich von selbst versteht, dass die eigentliche feste Begründung jenes Lehrsatzes
nur auf die vollständigen strengen mathematischen Schlussreihen gestützt werden
kann, die von der Natur der Molecularanziehung wesentlich abhängig sind.

Mit grosser Leichtigkeit leitet man aus dieser Formel die Erscheinungen des
Steigens oder Fallens der Flüssigkeit in Haarröhrchen mit verticalen innern
Seitenwänden ab: hier beschränken wir uns auf eine kurze Andeutung und auf den
Fall, wo die Weite des Haarröhrchens gegen die Weite des Gefässes an der Oberfläche
der Flüssigkeit, in welche jenes eingetaucht ist, als verschwindend betrachtet
werden kann, mithin das Fallen oder Steigen der Flüssigkeit im Gefässe, welches
mit dem Steigen oder Fallen im Haarröhrchen zusammenhängt,
\clearpage
\SourceLeaf{297}
\GaussVSourceFolio{291}{R}{PRINCIPIA GENERALIA THEORIAE FIGURAE FLUIDORUM IN STATU AEQUILIBRII.}
\GaussVSourceGathering{37*}
\noindent
vernachlässigt werden darf. Da dies obige Aggregat seinen kleinsten Werth für
die Gleichgewichtsgestalt der Flüssigkeit hat, unter \textit{allen} anderen Gestalten,
welche diese annehmen kann, so ist jener Werth auch der kleinste unter denen,
die bei bloss veränderter Höhe der Flüssigkeit im Haarröhrchen ohne Veränderung
der Figur der freien Oberfläche in derselben hervorgehen. Bezeichnet man nun
mit $h^0,T^0,U^0$ die Werthe von $h,T,U$, wenn die Flüssigkeit im Haarröhrchen
eben so hoch steht, wie im Gefässe (oder genau, wenn sie im Mittel eben so
hoch steht, insofern die freie Oberfläche in jenem keine horizontale Ebene
bildet); ferner mit $a$ und $b$ den Flächeninhalt und den Umfang eines innern
Querschnitts des Haarröhrchens, so wird man allgemein, der (mittlern) Höhe im
Haarröhrchen über dem Niveau im Gefässe $=z$ entsprechend, haben
\[
\begin{aligned}
sh&=sh^0+\tfrac12azz\\
T&=T^0+bz\\
U&=U^0
\end{aligned}
\]
also das obige Aggregat
\[
=sh^0+(\alpha\alpha-2\beta\beta)T^0+\alpha\alpha U^0
 +\tfrac12azz+(\alpha\alpha-2\beta\beta)bz
\]
welches offenbar ein Minimum wird für
\[
z=\frac{(2\beta\beta-\alpha\alpha)b}{a}
\]
Die Flüssigkeit wird also im Haarröhrchen höher oder tiefer stehen, als im
Gefässe, je nachdem $\beta\beta$ grösser oder kleiner ist als $\frac12\alpha\alpha$,
und der Unterschied des Standes, bei bestimmter Flüssigkeit und Haarröhrchen
von bestimmter Materie wird der Peripherie des innern Querschnitts direct und
dem Flächeninhalt desselben verkehrt proportional sein.

Von höherer Wichtigkeit, als die Erledigung dieser zwar vorzüglich in die
Augen fallenden, aber doch nur ganz speciellen Erscheinung, ist die
\textit{allgemeine} Entwickelung der Folgen des obigen Lehrsatzes. Es ist klar,
dass dieses Geschäft der Variationsrechnung angehört, aber einem Theil derselben,
der bisher noch wenig oder gar nicht bearbeitet ist, wo nemlich von der
Variation doppelter Integrale mit veränderlichen Grenzen die Rede ist.
In dieser Beziehung werden die hier geöffneten Wege auch ein rein mathematisches
Interesse darbieten: in dieser Anzeige können wir nur die Resultate bemerken.
Diese bestehen, erstlich,
\clearpage
\SourceLeaf{298}
\GaussVSourceFolio{292}{L}{ANZEIGEN.}
\noindent
in einer Gleichung für jeden Punkt der freien Oberfläche der Flüssigkeit,
welche gänzlich mit der oben erwähnten \textsc{Laplace}schen Gleichung übereinstimmt;
zweitens, für die Grenzen dieser Fläche, in der Gleichung
$\sin\frac12 i=\frac{\beta}{\alpha}$, wenn man durch $i$ den Neigungswinkel
zwischen den die freie Oberfläche der Flüssigkeit und die Oberfläche des
Gefässes berührenden Ebenen, und zwar ausserhalb der Flüssigkeit gemessen,
bezeichnet, welches gerade der zweite von \textsc{Laplace} ohne Begründung
gebrauchte, Hauptsatz ist.

In einer Anzeige, wie sie diese Blätter verstatten, konnten nur Hauptmomente
der vorliegenden Arbeit berührt werden; vieles andere, was diese umfasst,
übergehen wir hier ganz oder deuten es nur kurz an. Dahin gehören die
Modificationen, welche nothwendig werden, wenn ein Theil der Flüssigkeit als
ein Häutchen von unmessbar kleiner Dicke an der Gefässwand anliegt (diese
benetzt), welcher Fall eintritt, wenn $\beta$ grösser ist als $\alpha$, wo
die Gleichung $\sin\frac12 i=\frac{\beta}{\alpha}$ eine scheinbare Ungereimtheit
enthält; die Folgen des Umstandes, dass die Kenntniss des Gesetzes der
Molecularanziehung in unmessbar kleinen Distanzen (deren Begriff ganz verschieden
ist von verschwindenden oder von unendlich kleinen Distanzen) uns unzugänglich
bleibt; die Unterscheidung zwischen dem Zustand des wahren Gleichgewichts und
des wegen der Reibung an den Gefässwänden auch ausser demselben möglichen
Zustandes der Ruhe; die Betrachtung der Discontinuität der Gestalt der
Gefässwände (einwärts oder auswärts gehender Winkel) u. s. f.

Der eigentliche Zweck der vorliegenden Arbeit ging dahin, eine feste allgemeine
mathematische Begründung der Hauptprincipien dieser Lehre zu geben: es lag,
für jetzt, ausserhalb des Planes, specielle Phänomene zu erklären, worin
ohnehin \textsc{Laplace} schon so viel geleistet hat. Der hier gewählte Weg
ist nicht der einzige: der Verf. hat während der Ausarbeitung noch einen ganz
andern, nicht weniger merkwürdigen Weg zu demselben Ziele, und namentlich zu
dem schwer zugänglichen zweiten Hauptlehrsatz gefunden, dessen Darstellung,
so wie die weitere Ausdehnung der Principien auf die zusammengesetzten Fälle,
wo mehrere Flüssigkeiten in einem Gefässe, eingetauchte ganz oder zum Theil
freie feste Körper u. dergl. mit in Betracht kommen, er sich auf eine andere
Gelegenheit vorbehält.
%
\clearpage
\SourceLeaf{299}
\GaussVSourceUnnumbered
\pdfbookmark[1]{Göttingische gelehrte Anzeigen. 1832 December 24.}{orig-anzeigen-1832-december-24}
\begin{center}
\rule{.70\linewidth}{.4pt}\\[.7\baselineskip]
Göttingische gelehrte Anzeigen. 1832 December 24.\\[.7\baselineskip]
\rule{.70\linewidth}{.4pt}
\end{center}

In der Sitzung der Königlichen Societät am 15. December wurde von dem
Hrn. Hofr. \textsc{Gauss} eine Vorlesung gehalten:
\begin{center}
\textit{Intensitas vis magneticae terrestris ad mensuram absolutam revocata,}
\end{center}
\noindent
von deren Gegenstande hier ein Bericht zu geben ist.

Dass von den drei, die Äusserung des Erdmagnetismus an einem gegebenen Orte
bestimmenden Elementen, Declination, Inclination und Intensität, das erste am
frühesten, viel später das zweite, und das dritte erst in den neuesten Zeiten
Gegenstand der Beobachtungen und Forschungen geworden ist, erklärt sich
hauptsächlich aus dem Umstande, dass die Declination für Seefahrer und Geodäten
das unmittelbarste Interesse darbietet, und die Inclination ihr näher verwandt
geschienen haben mag, als die Intensität. Bei dem Naturforscher, als solchem,
ist das Interesse für alle drei Elemente ganz gleich: unsere Kenntniss von dem
Erdmagnetismus im Ganzen muss so lange unvollkommenes Stückwerk bleiben, als
nicht alle Zweige derselben mit gleicher Liebe gepflegt werden.

Die ersten Aufklärungen über die Intensität des Erdmagnetismus verdanken wir
Herrn \textsc{von Humboldt}, welcher auf allen seinem Reisen ein Hauptaugenmerk
darauf gerichtet, und eine sehr grosse Menge von Beobachtungen geliefert hat,
aus denen sich die allmähliche Abnahme dieser Intensität, von dem magnetischen
Aequator der Erde nach den magnetischen Polen zu, ergeben hat. Sehr
\clearpage
\SourceLeaf{300}
\GaussVSourceFolio{294}{L}{ANZEIGEN.}
\noindent
viele Beobachter sind seitdem in die Fussstapfen jenes grossen Naturforschers
getreten, und ein Schatz von Beobachtungen aus fast allen Theilen der
Erdoberfläche, wohin in neuester Zeit wissenschaftliche Reisende gekommen sind,
liegt vor, worauf der um die Kenntniss des Erdmagnetismus hochverdiente
\textsc{Hansteen} bereits den Versuch einer allgemeinen isodynamischen Karte
hat begründen können.

Die bei allen diesen Beobachtungen angewandte Methode besteht darin, dass
man an den Örtern, für welche man die Intensität des Erdmagnetismus unter sich
vergleichen will, eine und dieselbe Magnetnadel Schwingungen machen lässt,
und deren Dauer mit Schärfe abmisst. Diese Dauer ist zwar, bei sonst gleichen
Umständen, von der Grösse des Schwingungsbogens abhängig, jedoch so, dass sie,
wie klein auch der Bogen wird, nur einer bestimmten Grenze immer näher kommt,
die man schlechthin die Schwingungsdauer nennt, und auf welche die wirklich
beobachtete vermittelst der Kenntniss des Schwingungsbogens leicht reducirt
werden kann. Die Intensität des Erdmagnetismus ist so dem Quadrate der
Schwingungsdauer einer und derselben Nadel verkehrt, oder dem Quadrate der
Anzahl der Schwingungen in einer gegebenen Zeit direct proportional, und das
Resultat bezieht sich auf die ganze Kraft, oder auf den horizontalen Theil
derselben, je nachdem man die Nadel in der Ebene des magnetischen Meridians
um eine horizontale, oder in einer horizontalen Ebene um eine verticale Axe
hat schwingen lassen.

Offenbar ist die Zulässigkeit dieses Verfahrens gänzlich von der Voraussetzung
des unveränderten magnetischen Zustandes der gebrauchten Nadel abhängig.
Wenn eine zweckmässig magnetisirte und vorsichtig aufbewahrte Nadel aus gut
gehärtetem Stahl zu diesen Versuchen angewandt wird, und diese selbst keinen
zu langen Zeitraum umfassen, wird freilich die Gefahr einer bedeutenden
Veränderung im Zustande der Nadel selbst nicht sehr gross sein, und man
kann sich darüber um so mehr beruhigen, wenn man nach der Zurückkunft an
den ersten Ort daselbst dieselbe Schwingungsdauer wiederfindet: allein selbst
die Erfahrung lehrt, dass man auf einen solchen Erfolg nicht leicht rechnen
darf, und genau genommen, enthält selbst jene Beruhigung einen logischen
Zirkel. In der That ist längst bekannt, dass sowohl die Declination, als die
Inclination an einem bestimmten Orte keinesweges unveränderlich ist; beide
erleiden im Lauf der Zeit sehr grosse fortschreitende, so wie daneben nach
den Tages- und Jahreszeiten
\clearpage
\SourceLeaf{301}
\GaussVSourceFolio{295}{R}{INTENSITAS VIS MAGNETICAE TERRESTRIS AD MENSURAM ABSOLUTAM REVOCATA.}
\noindent
für feinere Beobachtungen sehr merkliche periodische Veränderungen; es lässt
sich daher nicht zweifeln, dass auch das dritte Element, die Intensität,
ähnlichen Änderungen unterworfen sein wird, ja, die periodischen Änderungen
in verschiedenen Tageszeiten lassen sich in feinern Beobachtungen bestimmt
nachweisen. Wenn man daher auch nach längerer Zeit an demselben Orte dieselbe
Schwingungszeit wiederfindet, so hat man doch durchaus keine Bürgschaft,
dass dies nicht einer zufälligen Compensation der Veränderungen, welche
die Intensität des Erdmagnetismus an diesem Orte und der magnetische Zustand
der Nadel selbst inzwischen erlitten haben, zuzuschreiben sei. Wenn man auch
zugibt, dass durch diesen Umstand die Sicherheit der comparativen Methode,
in sofern nur mässige Zwischenzeiten vorkommen, nur etwas vermindert, nicht
ganz aufgehoben wird, so ist doch klar, dass diese Methode alle Brauchbarkeit
verliert, wenn die Frage die ist, welche Veränderung die Intensität des
Erdmagnetismus an einem bestimmten Orte während eines sehr langen Zeitraums
erfahre, und dass diese doch in wissenschaftlicher Beziehung höchst
interessante Frage ganz unbeantwortet bleibt, wenn man nicht an die Stelle
jener bloss comparativen Methode eine andere setzen kann, welche die
Intensität des Erdmagnetismus auf ganz bestimmte, für sich feststehende,
jederzeit mit grösster Schärfe wieder nachzuweisende und von der Individualität
der angewandten Nadeln ganz unabhängige Einheiten zurückführt.

Es ist nicht schwer, die theoretischen Grundsätze, auf welchen eine solche
selbstständige Methode beruhen muss, anzugeben. Die Schwingungsdauer einer
bestimmten Nadel hängt von drei Grössen ab, der Intensität des Erdmagnetismus,
dem statischen Moment des freien Magnetismus in der Nadel und dem Moment
der Trägheit der Nadel: letzteres kann leicht durch schickliche Methoden
ausgemittelt werden, und so ergibt sich aus der beobachteten Schwingungsdauer
nicht die Grösse der Intensität des Erdmagnetismus, sondern das Product dieser
Grösse in das statische Moment des freien Magnetismus der Nadel. Allein es
ist unmöglich diese beiden Factoren von einander zu trennen, wenn nicht
Beobachtungen einer ganz andern Art hinzukommen, die eine verschiedene
Combination derselben involviren: diesen Zweck erreichen wir, wenn wir eine
zweite Nadel zuziehen und dieselbe sowohl der Einwirkung des Erdmagnetismus
als der der ersten Nadel unterwerfen, um das Verhältniss dieser Kräfte
ausfindig zu machen. Diese beiden Wirkungen hängen zwar mit von dem
magnetischen Zustande der
\clearpage
\SourceLeaf{302}
\GaussVSourceFolio{296}{L}{ANZEIGEN.}
\noindent
zweiten Nadel ab, allein eine schickliche Einrichtung der Versuche verschafft
uns die Möglichkeit, diesen zu eliminiren, indem das \textit{Verhältniss}
beider Wirkungen desto mehr davon abhängig wird, je grösser die Entfernung
der beiden Nadeln von einander angenommen wird. Offenbar wird aber dabei
zugleich die Lage der magnetischen Axen der beiden Nadeln und der ihre
Mittelpunkte verbindenden geraden Linien gegen den magnetischen Meridian,
und der magnetische Zustand der ersten Nadel zu berücksichtigen sein,
und alles dies wird dem Calcul nicht unterworfen werden können, ohne
das Gesetz der Kraft zu kennen, welches zwei Elemente freien Magnetismus
auf einander ausüben, d. i. womit sie, je nachdem sie gleichnamig oder
ungleichnamig sind, einander abstossen oder anziehen. Schon
\textsc{Tobias Mayer} hatte die Vermuthung aufgestellt, dass dieses Gesetz
dasselbe sei, wie das der allgemeinen Gravitation, d. i. dass jene Kraft
im umgekehrten Verhältniss des Quadrats der Entfernung stehe; \textsc{Coulomb}
und \textsc{Hansteen} haben diese Vermuthung durch Versuche zu bestätigen
gesucht: durch die in vorliegender Abhandlung enthaltenen Versuche ist
sie ausser allen Zweifel gesetzt. Dieses Gesetz bezieht sich aber nur
auf die Elementarwirkung; die Berechnung der Totalwirkung eines
magnetischen Körpers auf einen andern wird zu einer rein mathematischen
Aufgabe, so bald die Art der Vertheilung des freien Magnetismus in diesen
Körpern vollständig bekannt ist, und bleibt daher von deren zufälliger
Individualität abhängig; allein je grösser der Abstand wird, desto
geringer wird der Einfluss dieser Individualität, und bei sehr grossen
Entfernungen kann man (wie eben aus jenem Grundgesetz von selbst folgt)
die Gesammtwirkung unter sonst gleichen Umständen dem Cubus der Entfernung
umgekehrt proportional setzen. Das Product dieses Cubus in den Bruch,
welcher das Verhältniss der Wirkung der ersten Nadel und der Wirkung des
Erdmagnetismus, auf die zweite Nadel, ausdrückt, wird sich daher bei immer
wachsenden Entfernungen einer bestimmten Grenze nähern; eine zweckmässige
Combination von Beobachtungen in verschiedenen schicklich gewählten
Entfernungen wird, mathematisch behandelt, die Grenze kennen lehren,
aus welcher das \textit{Verhältniss} derjenigen beiden Grössen sich
herleiten lässt, deren Product aus den beobachteten Schwingungszeiten
abgeleitet war: die Verbindung beider Resultate gibt dann offenbar
diese beiden Grössen selbst.

Die Versuche zur Vergleichung der Wirkungen des Erdmagnetismus und der
ersten Nadel, auf die an einem Faden aufzuhängende zweite, können auf
\clearpage
\SourceLeaf{303}
\GaussVSourceFolio{297}{R}{INTENSITAS VIS MAGNETICAE TERRESTRIS AD MENSURAM ABSOLUTAM REVOCATA.}
\GaussVSourceGathering{38}
\noindent
zwiefache Art eingerichtet werden, indem letztere entweder im Zustande der
Bewegung oder der Ruhe beobachtet werden kann. Das erstere geschieht am
vortheilhaftesten, indem man die erste Nadel in den magnetischen Meridian
der zweiten legt, wodurch die Dauer einer Schwingung der letztern entweder
grösser oder kleiner wird, je nachdem gleichnamige oder ungleichnamige
Pole einander zugekehrt sied: die Vergleichung der so veränderten
Schwingungsdauer mit der durch den blossen Erdmagnetismus bestimmten,
oder besser, die Vergleichung einer verlängerten mit einer verkürzten
(bei entgegengesetzten Lagen der ersten Nadel) führt dann leicht zu dem
gesuchten Verhältniss. Die zweite Art besteht darin, dass man die erste
Nadel so legt, dass ihre Einwirkung auf die zweite mit dem Erdmeridian
einen Winkel macht; der Ablenkungswinkel von dem Meridian, im Zustande
des Gleichgewichts, führt dann gleichfalls zur Kenntniss des verlangten
Verhältnisses, und auch hier ist es vortheilhafter, zwei entgegengesetzte
Ablenkungen, bei entgegengesetzten Lagen der ersten Nadel, unter sich zu
vergleichen. Die vortheilhafteste Lage dieser Nadel ist in einer durch
die Mitte der zweiten senkrecht auf den magnetischen Meridian gezogenen
geraden Linie. Übrigens kommt die erstere Art im wesentlichen mit
derjenigen überein, welche vor einigen Jahren von \textsc{Poisson}
vorgeschlagen ist; allein die bisher bekannt gewordenen Versuche einiger
Physiker, sie zur Anwendung zu bringen, sind entweder ganz missglückt,
oder können höchstens wie unvollkommene Annäherungen betrachtet werden.

Der Verfasser hat beide Arten vielfältig angewandt, und gefunden, dass
aus mehreren Gründen die zweite der ersten bei weitem vorzuziehen ist.

Die eigentliche Schwierigkeit liegt darin, dass in die beobachteten
Einwirkungen sich ausser dem Grenzwerthe noch andere Theile einmischen,
die von der Individualität der Nadeln abhängen. Jene Wirkung wird durch
eine Reihe dargestellt, die nach den negativen Potenzen des Abstandes
fortläuft, von der dritten anfangend, wo aber die folgenden Glieder sich
desto merklicher machen, je kleiner der Abstand ist. Man soll also aus
mehreren Beobachtungen diese folgenden Glieder eliminiren; allein bei
einiger Bekanntschaft mit der Eliminationstheorie überzeugt man sich
leicht, dass die unvermeidlichen Beobachtungsfehler der Zuverlässigkeit
des Resultats desto gefährlicher werden, je mehr Coëfficienten zu
eliminiren sind, so dass die Zahl derselben nur sehr mässig zu sein
braucht, um, aus jenem Grunde, die Rechnungsresultate gänzlich unbrauchbar
\clearpage
\SourceLeaf{304}
\GaussVSourceFolio{298}{L}{ANZEIGEN.}
\noindent
zu machen. Man hat daher keine Genauigkeit in den Resultaten zu erwarten,
wenn man nicht so grosse Distanzen anwendet, dass die Reihe sehr schnell
convergirt, und ein paar Glieder derselben zureichen. Allein dann sind
wieder die Wirkungen selbst sehr klein, also durch die bisherigen
Beobachtungsmittel nicht mit Schärfe zu bestimmen, und so erklärt sich
leicht das Misslingen der bisher angestellten Versuche.

So leicht sich also auch die Methoden, die Intensität des Erdmagnetismus
auf absolute Einheiten zurückzuführen, in der Theorie darstellen, so
misslich ist ihre Anwendung, so lange nicht den magnetischen Beobachtungen
eine viel grössere Schärfe verschafft wird, als sie bisher besassen.
Der Verfasser ist dadurch veranlasst, mehrere auf die Vervollkommnung
der Beobachtungsmittel abzweckende, schon vor vielen Jahren gefasste
Ideen zur Ausführung zu bringen, in der sichern Erwartung, dass die
magnetischen Beobachtungen zu einer beinahe, wo nicht ganz, eben so
grossen Schärfe zu bringen sind, wie die feinsten astronomischen.
Der Erfolg hat diese Erwartung nicht getäuscht, und zwei in der
Sternwarte aufgestellte Apparate, welche zu den zum Theil in vorliegender
Abhandlung aufgeführten Versuchen gedient haben, lassen nichts zu
wünschen übrig, als ein angemessenes gegen die Einwirkung von nahem
Eisen und Luftzug völlig geschütztes Local.

Es ist hier nicht der Ort zu einer vollständigen Beschreibung dieser
Apparate und ihrer Leistungen: wir glauben jedoch, den Naturforschern
durch Mittheilung der wesentlichsten Momente einen Dienst zu erweisen.

Die von dem Verfasser gewöhnlich gebrauchten Nadeln (wenn man prismatische
Stäbe von solcher Stärke noch Nadeln nennen darf) sind fast einen Fuss
lang, und haben ein Gewicht von beinahe einem Pfund. Die Aufhängung
geschieht an einem $2\tfrac12$ Fuss langen ungedreheten Seidenfaden, der
aus 32 einfachen zusammengesetzt, selbst das doppelte Gewicht noch
sicher trägt; das obere Ende des Fadens ist drehbar, und die Drehung
wird an einem eingetheilten Kreise gemessen. Die Nadel trägt an ihrem
südlichen oder nördlichen Ende (je nachdem die Localität das eine oder
das andere bequemer macht) einen Planspiegel, dessen Ebene gegen die
magnetische Axe der Nadel durch zwei Correctionsschrauben, so genau
wie man will, senkrecht gestellt werden kann, obwohl unnöthig ist,
hierauf eine sehr ängstliche Sorgfalt zu wenden, da man, was daran
fehlt, durch die Beobachtungen selbst auf das schärfste messen,
und als Collimations-
\clearpage
\SourceLeaf{305}
\GaussVSourceFolio{299}{R}{INTENSITAS VIS MAGNETICAE TERRESTRIS AD MENSURAM ABSOLUTAM REVOCATA.}
\GaussVSourceGathering{38*}
\noindent
fehler in Rechnung bringen kann.
Die so frei schwebende Nadel befindet sich in einem hölzernen
cylindrischen Kasten, welcher ausser der kleinen Öffnung im Deckel,
durch welche der Faden geht, noch eine grössere an der Seite hat,
welche nur wenig höher und breiter ist, als der erwähnte Spiegel.

Dem Spiegel gegenüber ist ein Theodolith aufgestellt; die verticale Axe
desselben und der Aufhängungsfaden sind in demselben magnetischen Meridian,
und etwa 16 Pariser Fuss von einander entfernt. Die optische Axe des
Fernrohrs am Theodolith ist etwas höher als die Nadel, und in der
Verticalebene des magnetischen Meridians so abwärts geneigt, dass sie
gegen die Mitte des Spiegels an der Nadel gerichtet ist.

An dem Stativ des Theodolithen ist eine 4 Fuss lange in einzelne Millimeter
getheilte horizontale Scale befestigt, die mit dem magnetischen Meridian
einen rechten Winkel macht; derjenige Punkt der Skale, welcher mit der
optischen Axe des Fernrohrs in Einer Verticalebene liegt, und hier Kürze
wegen der Nullpunkt heissen mag, wird durch einen von der Mitte des
Objectivs herabhängenden, mit einem Gewicht beschwerten feinen Goldfaden
bezeichnet; die Skale ist in einer solchen Höhe, dass das Bild eines
Theils derselben im Spiegel durch das Fernrohr erscheint, dessen Ocular
zum deutlichen Sehen auf die Entfernung dieses Bildes gestellt ist.
Auf der entgegengesetzten Seite von der Nadel ist in derselben
Verticalebene und in einer Entfernung vom Fernrohre, welche der jenes
Bildes gleich ist, eine Marke befestigt, welche dazu dient, jeden
Augenblick die unverrückte Stellung des Theodolithen prüfen zu können.

Es erhellt nun leicht, dass wenn obige Bedingungen genau erfüllt sind,
das Bild des Nullpunktes der Skale genau auf der optischen Axe des
Fernrohrs erscheinen muss, und dass, in sofern an dem Platze des
Theodolithen ein Gegenstand von bekanntem Azimuth sichtbar ist, man
mit Hülfe dieses Instruments sogleich die absolute magnetische
Declination erhalten kann. Fehlt dagegen an jenen Bedingungen etwas,
so wird, allgemein zu reden, nicht das Bild des Nullpunkts, sondern
das eines andern Punktes der Skale auf der optischen Axe erscheinen,
und wenn die horizontale Entfernung der Skale vom Spiegel genau
gemessen ist, wird der Betrag der Skalentheile leicht auf den
entsprechenden Winkel reducirt, und jenes erhaltene Resultat
corrigirt werden können. Der Betrag des Collimationsfehlers des
Spiegels kann mit grösster Schärfe und Leichtigkeit durch Umlegen
der Nadel in ihrem Träger (dass die obere Seite zur untern
\clearpage
\SourceLeaf{306}
\GaussVSourceFolio{300}{L}{ANZEIGEN.}
\noindent
wird) ausgemittelt werden. Bei den aufgestellten Apparaten beträgt
Ein Skalentheil nahe 22 Secunden, und ein nur etwas geübtes Auge
theilt ein solches Intervall noch leicht in 10 Theile.

Mit diesen Vorrichtungen bestimmt man also die Richtung der Nadel
und ihre Veränderungen auf das schärfste. Man hat gar nicht nöthig,
stets zu warten, bis sie zur Ruhe gekommen ist, da die beiden
Elongationen rechts und links sich mit äusserster Schärfe beobachten
lassen, und ihre Combination, gehörig behandelt, den entsprechenden
Ruhepunkt mit derselben Schärfe gibt. In den Vormittagsstunden, wo
die tägliche Variation am schnellsten ist, kann man diese beinahe
von Einer Zeitminute zur andern verfolgen.

Nicht minder gross ist der Gewinn dieser Einrichtung für die
Beobachtung der Schwingungsdauer. Das Vorübergehen des Verticalfadens
im Fernrohr vor einem bestimmten Punkte der Skale (eigentlich ists
umgekehrt), lässt sich, selbst wenn die ganze Ausweichung nur wenige
Minuten beträgt, mit einer solchen Schärfe beobachten, dass man bei
gehöriger Aufmerksamkeit niemals um ein ganzes Zehntheil einer
Zeitsecunde ungewiss bleibt. Die beträchtliche Dauer einer Schwingung
(bei den am kräftigsten magnetisirten Nadeln etwa 14 Secunden) und
die grosse Langsamkeit, mit welcher der Schwingungsbogen abnimmt,
gewähren hiebei noch andere höchst schätzbare Vortheile. Man braucht
nur ein paar Schwingungen beobachtet zu haben, um die Dauer Einer
Schwingung schon so scharf zu kennen, dass man dann die Nadel sich
selbst überlassen darf, und doch wenn man nach einer oder selbst
mehreren Stunden wieder hinzukommt, über die Anzahl der Schwingungen,
welche die Nadel in der Zwischenzeit gemacht hat, durchaus nicht
ungewiss ist. Man kann mit so kleinen Schwingungen anfangen (etwa
mit so grossen, wie die sind, bei denen man sonst aufzuhören pflegt),
dass die (übrigens äusserst leicht zu berechnende) Reduction auf
unendlich kleine Schwingungen fast unmerklich wird, und doch sind
dann nach 6 und mehreren Stunden die Schwingungen noch immer gross
genug, um die Antritte mit aller nöthigen Schärfe beobachten zu können.

Zeigen sich in den Beobachtungen zuweilen noch Anomalien, welche
aber stets so klein sind, dass sie bei den frühern Einrichtungen
gar nicht erkennbar gewesen sein würden, so sind solche einzig
dem in dem jetzigen Locale nicht immer \textit{ganz} zu vermeidenden
Luftzuge zuzuschreiben. Sie würden fast ganz wegfallen, wenn die
Öffnung des Kastens mit einem Planglase verschlossen würde,
\clearpage
\SourceLeaf{307}
\GaussVSourceFolio{301}{R}{INTENSITAS VIS MAGNETICAE TERRESTRIS AD MENSURAM ABSOLUTAM REVOCATA.}
\noindent
welches aber eine sehr grosse Vollkommenheit haben müsste. Dem
Verfasser stand bisher ein solches nicht zu Gebote, und jedenfalls
würde damit immer ein unangenehmer Lichtverlust verbunden sein.

Zu den bisher bemerkten Vortheilen dieser Einrichtungen kann man
noch den hinzufügen, dass der Beobachter stets in einer grossen
Entfernung von der Nadel bleibt, während er derselben bei den
früheren Verfahrungsarten sehr nahe kommen muss, und so, auch wenn
sie ganz in einem Glaskasten eingeschlossen ist, durch seine eigene
Wärme, durch die Wärme einer Beleuchtungslampe, oder durch Eisen
oder selbst Messing, welches er vielleicht bei sich führt, auf
die Nadel störend einzuwirken Gefahr läuft.

Der Vortheil, welchen starke schwere Nadeln, deren sich der
Verfasser ausschliesslich bedient, darbieten, ist so einleuchtend,
dass man es unbegreiflich finden muss, dass man sich zu den meisten
magnetischen Beobachtungen, namentlich für die Schwingungsdauer,
bisher immer nur äusserst kleiner Nadeln bedient hat. Es würde
vielmehr vortheilhaft sein, die von dem Verfasser bisher angewandten
Dimensionen noch weit zu überschreiten, was auch schon eine
versuchsweise gebrauchte Nadel von mehr als zwei Pfund Gewicht
bestätigt hat. Der Verfasser ist überzeugt, dass bei Anwendung
von vier- oder sechspfündigen Nadeln, wobei kleine Luftbewegungen
keinen merklichen Einfluss mehr haben werden, die magnetischen
Beobachtungen eine Schärfe erhalten können, die der der feinsten
astronomischen Beobachtungen durchaus nicht nachsteht. Freilich
muss man dann noch viel stärkere Aufhängungsfäden anwenden, deren
Torsion eine grössere Reaction ausüben wird; allein dies ist ganz
und gar kein Grund dagegen, da, für feine Resultate, die Torsionskraft
des Fadens doch nie ignorirt werden darf, sondern vielmehr, was
auch gar keine Schwierigkeit hat, jederzeit genau mit in Rechnung
gebracht werden muss.

Die beschriebenen Apparate dienen ausser dem Hauptzweck noch zu
einem andern, der, obgleich er mit jenem nicht in unmittelbarer
Verbindung steht, hier doch mit einigen Worten erwähnt werden
mag. Sie sind nemlich die schärfsten und bequemsten Galvanometer,
sowohl für die stärksten als für die schwächsten Kräfte eines
galvanischen Stroms, und es wird gar keine Schwierigkeit haben,
auch diese Messungen auf \textit{absolute} Maasse zurückzuführen.
Um die stärksten Kräfte zu messen, braucht man nur den Leitungsdraht
in beträchtlicher Entfernung (wenigstens mehrere Fuss) unterhalb
oder oberhalb der
\clearpage
\SourceLeaf{308}
\GaussVSourceFolio{302}{L}{ANZEIGEN.}
\noindent
Nadel im magnetischen Meridian einfach hinzuführen; für sehr schwache
Kräfte verbindet man damit einen Multiplicator, welcher um den die
Nadel enthaltenden Kasten gewunden ist. Der Verfasser hat einige
Versuche mit einem Multiplicator von 68 Drahtwindungen, die eine
Drahtlänge von 300 Fuss geben, gemacht: hier bedarf es keiner grossen
Plattenpaare; ein Paar kleine Knöpfe, ja selbst die blossen Enden
von Drähten aus verschiedenem Metall in gesäuertes Wasser eingetaucht,
bringen einen Strom hervor, der sich in einer Bewegung des
Skalenbildes von vielen hundert Skalentheilen sichtbar macht;
bei Anwendung von ein Paar Platten von sehr mässiger Grösse
fliegt hingegen im Augenblick der Schliessung der Kette das ganze
Skalenbild pfeilschnell durch das Gesichtsfeld des Fernrohrs.
Man übersieht leicht, wie sich durch diese Mittel die Abmessungen
an galvanischen Strömungen mit einer Schärfe und Bequemlichkeit
machen lassen, wovon die bisherigen mühsamen Methoden vermittelst
beobachteter Schwingungszeiten weit entfernt bleiben; man kann hier,
mit buchstäblicher Wahrheit, die allmähliche und bekanntlich anfangs
schnelle Abnahme der Stärke eines Stroms von Secunde zu Secunde
verfolgen. Will man noch anstatt einer einfachen Nadel eine doppelte
(astatische) anwenden, so wird keine electro-magnetische Kraft zu
klein sein, um nicht noch mit äusserster Schärfe gemessen werden zu
können. Es eröffnet sich demnach hier dem Naturforscher ein weites
reiches Feld für die interessantesten Untersuchungen.

Was nun den eigentlichen Hauptinhalt der Abhandlung betrifft, nemlich
die Entwickelung der mathematischen Theorie; verschiedene dem
Verfasser eigenthümliche Verfahrungsarten, z. B. zur Ausmittelung
des Moments der Trägheit der schwingenden Nadel, unabhängig von
der Voraussetzung einer regelmässigen Gestalt; die zur Constatirung
des oben erwähnten Grundgesetzes für die magnetischen Wirkungen
angestellten Versuche; endlich die Versuche zur Bestimmung des
Werths der Intensität des Erdmagnetismus an hiesigem Orte: so
müssen wir deshalb auf die Abhandlung selbst verweisen. Nur
die letzten Resultate wollen wir hier noch summarisch anführen.

Schon vor der Einrichtung der beschriebenen Apparate hatte der
Verfasser eine grosse Menge von Versuchen an Nadeln von den
verschiedensten Dimensionen, bis zu dem Gewichte von einem
halben Loth herab, angestellt, deren Resultate zwar sämmtlich
den spätern ziemlich nahe kommen, aber, da sie auf viel
unvollkommnern Hülfsmitteln beruhen, und weil es überhaupt
unmöglich ist,
\clearpage
\SourceLeaf{309}
\GaussVSourceFolio{303}{R}{INTENSITAS VIS MAGNETICAE TERRESTRIS AD MENSURAM ABSOLUTAM REVOCATA.}
\noindent
mit kleinern Nadeln eine grosse Schärfe zu erhalten, nicht mehr
verdienen aufbewahrt zu werden. Dagegen mögen sämmtliche mit
Hülfe der beschriebenen Apparate bisher erhaltene Resultate
für die Intensität des horizontalen Theils des Erdmagnetismus
hier Platz finden.
\begin{center}
\begin{tabular}{c|l|l}
I    & Mai 21       & 1.7820\\
II   & Mai 24       & 1.7694\\
III  & Jun. 4       & 1.7713\\
IV   & Jun. 24---28 & 1.7625\\
V    & Jul. 23, 24  & 1.7826\\
VI   & Jul. 25, 26  & 1.7845\\
VII  & Sept. 9      & 1.7764\\
VIII & Sept. 18     & 1.7821\\
IX   & Sept. 27     & 1.7965\\
X    & Octob. 15    & 1.7860
\end{tabular}
\end{center}

Als Einheiten liegen hiebei das Millimeter, das Milligramm und die
Zeitsecunde zum Grunde: \textit{wie} aber das Maass jener Intensität
durch diese Einheiten bestimmt ist, kann hier nicht entwickelt
werden: übrigens bleiben die Zahlen dieselben, wenn die Raumeinheit
und die Gewichtseinheit (eigentlich Masseneinheit) in gleichem
Verhältnisse geändert werden. Diese Versuche unterscheiden sich
theils durch die dabei beobachtete geringere oder grössere Sorgfalt,
theils durch die angewandten Nadeln, theils durch die Plätze,
auf welche sie sich beziehen.

Die Versuche VII. VIII. IX sind in jeder Beziehung so sorgfältig
ausgeführt, wie es nur der Apparat in seiner jetzigen Gestalt
verstattet, namentlich sind auch die dabei vorkommenden Distanzen
mit mikroskopischer Schärfe gemessen. Bei den Versuchen IV. V. VI. X
sind einige Operationen mit etwas geringerer Sorgfalt ausgeführt,
und die drei ersten Versuche stehen in dieser Beziehung noch
weiter zurück.

Zu den acht ersten Versuchen haben zwar verschiedene, aber an
Grösse und Gewicht nicht sehr ungleiche Nadeln (Gewicht zwischen
400 und 440 Grammen) gedient; die Hauptnadel im Versuch X wiegt
1062 Gramme; der Versuch IX hingegen ist mit einer sehr viel
kleineren Nadel (Gewicht 55 Gramme) angestellt, bloss um zu sehen,
welche Genauigkeit, bei Beobachtung jeder sonstigen
\clearpage
\SourceLeaf{310}
\GaussVSourceFolio{304}{L}{ANZEIGEN.}
\noindent
Vorsichtsmassregel, sich mit einer so kleinen Nadel erreichen
lasse: die Zuverlässigkeit des Resultats aus diesem Versuche
ist demnach den übrigen weit nachzusetzen.

Die Versuche VII\kern.1em.\kern.1em.\kern.1em.\kern.1em X sind
an Einem und demselben Platze in der Sternwarte angestellt,
die frühern hingegen an andern Plätzen, theils in der Sternwarte,
theils in den Wohnzimmern des Verfassers. Von allen diesen
Versuchen konnte demnach kein eigentlich reines Resultat erhalten
werden, da das in Gebäuden, und vorzüglich in der Sternwarte selbst,
vorhandene Eisen, durch den Erdmagnetismus selbst magnetisch
geworden, auf die Nadel reagirt, und seinen Einfluss mit dem
des Erdmagnetismus vermischt. Die Plätze sind übrigens immer
so gewählt, dass weder feste noch bewegliche Eisenmassen in
der \textit{Nähe} waren: allein einflusslos sind auch die
entferntern gewiss nicht geblieben. Indessen darf man doch
nach der blossen Ansicht der verschiedenen Resultate vermuthen,
dass die aus fremdem Einfluss herrührende Modification des
Erdmagnetismus an keinem dieser Plätze den hundertsten Theil
des Ganzen übersteigt. Ein eigentlich reines, und der Schärfe,
welche die Methode an sich verträgt, angemessenes Resultat,
wird man aber nur in einem eigenen Local, wo alles Eisen
gänzlich entfernt ist, erhalten können.

Um die Intensität der \textit{ganzen} Kraft des Erdmagnetismus
zu erhalten, müssen die gefundenen Zahlen noch mit der
Secante der Inclination multiplicirt werden. Der Verfasser
beabsichtigt, auch dieses Element in Zukunft nach eigenthümlichen
Methoden zu behandeln: einstweilen hat er am 23. Junius mit
dem Inclinatorium des physicalischen Cabinets $68^0\,22'\,52''$
gefunden, welches Resultat indessen, da die Beobachtung in
der Sternwarte, also nicht frei von fremdem Einfluss,
angestellt ist, leicht um mehrere Minuten dadurch
verändert sein kann.
\begin{center}
\rule{.25\linewidth}{.4pt}
\end{center}
%
\clearpage
\SourceLeaf{311}
\GaussVSourceUnnumbered
\GaussVSourceGathering{39}
\pdfbookmark[1]{Göttingische gelehrte Anzeigen. 1840 März 26.}{orig-anzeigen-1840-maerz-26}
\begin{center}
\rule{.70\linewidth}{.4pt}\\[.7\baselineskip]
Göttingische gelehrte Anzeigen. 1840 März 26.\\[.7\baselineskip]
\rule{.70\linewidth}{.4pt}
\end{center}

Der Königl. Societät der Wissenschaften ist am 9. März von dem Hofrath
\textsc{Gauss} eine Vorlesung überreicht mit der Überschrift:
\begin{center}
\textit{Allgemeine Lehrsätze in Beziehung auf die im verkehrten Verhältnisse des Quadrats
der Entfernung wirkenden Anziehungs- und Abstossungskräfte,}
\end{center}
\noindent
deren Gegenstand hier, so weit die Bestimmung dieser Blätter es verstattet, näher
bezeichnet werden soll.

Wenn man zur Erklärung der magnetischen Erscheinungen zwei magnetische
Flüssigkeiten annimmt, deren gleichnamige Theile einander abstossen, die
ungleichnamigen einander anziehen, so besteht das Magnetisirtsein eines Körpers
in der \textit{Scheidung} der in ihm enthaltenen Flüssigkeiten. Nach dem ersten Eindrucke
des sinnlichen Scheines ist man geneigt, diese Scheidung an einem Magnetstabe
sich so vorzustellen, dass das eine Ende nur die nördliche Flüssigkeit, das andere
die südliche enthalte: allein genauere Überlegung zeigt bald die Unstatthaftigkeit
einer solchen Vorstellungsart, und die Nothwendigkeit, die Scheidung nur in den
kleinsten für uns unmessbaren Theilen des Trägers der Flüssigkeiten (Stahls oder
Eisens) anzunehmen, so dass jeder \textit{messbare} Theil des Trägers nach der Scheidung
wie vor derselben immer gleiche Quantität beider Flüssigkeiten enthält. Wenn
nun aber in physicalischen Schriften auf dem einen
\clearpage
\SourceLeaf{312}
\GaussVSourceFolio{306}{L}{ANZEIGEN.}
\noindent
Blatte die richtige Vorstellungsart gelehrt, und doch auf dem folgenden wieder
von dem freien nördlichen Magnetismus, der sich in dem einen Ende des Magnetstabes,
und dem südlichen, der sich in dem andern befinden soll, geredet wird,
so scheint eine solche schwankende Sprache die Begriffe zu verwirren, und
wissenschaftlicher Präcision abzusagen. In diese Unklarheit kann nur Licht
gebracht werden durch ein Theorem, welches in der \textit{Intensitas vis magneticae
terrestris} Art. 2 angekündigt ist, und darin besteht, dass anstatt irgend welcher
Vertheilung der magnetischen Flüssigkeiten innerhalb eines begrenzten körperlichen
Raumes substituirt werden kann eine ideale Vertheilung auf der Oberfläche
dieses Raumes mit dem Erfolge, dass von dieser idealen Vertheilung in jedem
Punkte des äussern Raumes genau dieselbe Wirkung ausgeübt wird, wie von jener
wirklichen. Auch in der \textit{Allgemeinen Theorie des Erdmagnetismus} (im dritten
Jahrgange der von dem Verf. gemeinschaftlich mit Hrn. Prof. \textsc{Weber} herausgegebenen
\textit{Resultate des magnetischen Vereins}) hat der Verf. sich auf dieses
Theorem bezogen, indem er bemerkt hat, dass es zwar unmöglich ist, die wirkliche
Vertheilung des Magnetismus im Innern der Erde zu erforschen, dass aber
die äquivalirende ideale Vertheilung auf der Erdoberfläche in unserm Bereiche
liegt; eine graphische Darstellung dieser idealen Vertheilung, nach der erwähnten
Theorie, ist bereits gezeichnet und lithographirt, und wird in dem magnetischen
Atlas mit enthalten sein, der in Kurzem mit dem vierten Theile der \textit{Resultate}
erscheinen wird.

Was nun die Begründung des in Rede stehenden Theorems betrifft, so
erfordert dieselbe eine ziemlich zusammengesetzte mathematische Zurüstung; das
Theorem selbst erscheint als ein specieller Fall eines allgemeinern, welches
seiner Seits das letzte Glied einer Kette genau zusammenhängender allgemeiner
Lehrsätze bildet. Die vollständige Entwickelung dieser Untersuchungen ist der
Gegenstand der vorliegenden Abhandlung. Es ist jedoch nicht die Meinung,
dass die Zwischensätze bloss wie Mittel zu dem angeführten Zwecke betrachtet
werden sollen, sondern sie nehmen als allgemeine Untersuchungen über die im
verkehrten Verhältnisse des Quadrats der Entfernung wirkenden Kräfte (wovon
die magnetischen nur ein einzelner Fall sind) ein selbstständiges Interesse in
Anspruch: allein in das Einzelne hier näher einzugehen, würde eine grössere
Ausführlichkeit erfordern, als der Raum dieser Blätter verstattet. Nur ein paar
der Lehrsätze, die ohne grosse Vorbereitung verständlich zu machen sind, und mit
\clearpage
\SourceLeaf{313}
\GaussVSourceFolio{307}{R}{ALLGEMEINE LEHRSÄTZE IN BEZIEHUNG AUF DIE IM VERKEHRTEN VERHÄLTNISSE ETC.}
\GaussVSourceGathering{39*}
\noindent
Untersuchungen anderer Mathematiker in einiger Berührung stehen, mögen hier
als Proben erwähnt werden.

I. Eine Gleichgewichtsfläche in Beziehung auf Massen, die anziehende oder
abstossende Kräfte ausüben, heisst bekanntlich jede Fläche, in deren sämmtlichen
Punkten die Resultante der Kräfte entweder gegen die Fläche normal ist, oder
selbst verschwindet. Eins der Theoreme ist nun folgendes: Wenn eine geschlossene
Fläche eine Gleichgewichtsfläche für die Anziehungs- oder Abstossungskräfte
von Massen ist, die sich sämmtlich im äusseren Raume befinden, so ist
die Resultante der Kräfte so wohl in jedem Punkte jener Fläche, als auch in
jedem Punkte des ganzen innern Raumes nothwendig \(=0\).

\textsc{Poisson} bemerkt in seiner berühmten Abhandlung über die Vertheilung der
Electricität an der Oberfläche leitender Körper, dass es zur Erhaltung eines
beharrlichen electrischen Zustandes eines electrisirten leitenden Körpers nicht
zureichend sei, dass die innere Grenzfläche der freien an der Oberfläche des
Leiters befindlichen Electricität eine Gleichgewichtsfläche sei, sondern noch
ausserdem erforderlich, dass diese Electricität auch in keinem Punkte des innern
Raumes Anziehung oder Abstossung ausübe.

Das oben erwähnte Theorem beweist dagegen, dass allerdings die erste
Bedingung allein hinreicht, in sofern sie die zweite als eine nothwendige Folge
schon in sich begreift.

II. Ein zweites Theorem bezieht sich auf den andern Fall, wo die anziehenden
oder abstossenden Massen sich innerhalb des von einer geschlossenen
Fläche begrenzten Raumes befinden. Hier wird in jedem Punkte der Fläche,
wenn sie eine Gleichgewichtsfläche ist, die resultirende Kraft nach Einerlei Seite
gerichtet sein, auch wenn anziehende und abstossende Massen zugleich vorhanden
sind; je nachdem nemlich das Aggregat der ersteren, oder das der anderen das
grössere ist, wird die Resultante in allen Punkten nach innen oder nach aussen
gerichtet sein: ist aber das Aggregat der anziehenden Massen dem der abstossenden
gleich, so wird, wenn es überhaupt eine geschlossene und einschliessende
Gleichgewichtsfläche gibt, die Resultante der Kräfte in jedem Punkte derselben,
und zugleich im ganzen unendlichen äussern Raume, \(=0\) sein.

III. In der Abhandlung ist ein strenger Beweis geführt, nicht bloss dafür,
dass auf jeder gegebenen geschlossenen Fläche eine gegebene Gesammtmasse so
nach der Stetigkeit vertheilt gedacht werden kann, dass in jedem
\clearpage
\SourceLeaf{314}
\GaussVSourceFolio{308}{L}{ANZEIGEN.}
\noindent
Punkte des innern Raumes die Resultante der Anziehungs- oder Abstossungskräfte
\(=0\) wird, sondern auch, dass dies allemal \textit{nur auf eine einzige Art} möglich ist.
Gerade das Gegentheil dieses Theorems war unlängst von einem geschickten
Geometer behauptet, in einer der Pariser Academie der Wissenschaften gemachten
Mittheilung (\textit{Comptes rendus} 1839. Nr. 6).
\begin{center}\rule{.26\linewidth}{.4pt}\end{center}
%
\clearpage
\SourceLeaf{315}
\GaussVSourceUnnumbered
\pdfbookmark[1]{Göttingische gelehrte Anzeigen. 1841 Januar 18.}{orig-anzeigen-1841-januar-18}
\begin{center}
\rule{.70\linewidth}{.4pt}\\[.7\baselineskip]
Göttingische gelehrte Anzeigen. 1841 Januar 18.\\[.7\baselineskip]
\rule{.70\linewidth}{.4pt}
\end{center}

Am 10. December v. J. ist der Königl. Societät von dem Hofrath \textsc{Gauss}
eine Vorlesung mit der Ueberschrift:
\begin{center}\textit{Dioptrische Untersuchungen}\end{center}
\noindent
überreicht, von welcher hier ein kurzer Bericht abzustatten ist.

Die Betrachtung des Weges, welchen durch eine beliebige Anzahl auf einer
gemeinschaftlichen Axe geordneter Linsengläser solche Lichtstrahlen nehmen, die
gegen die Axe sehr wenig geneigt sind, und der davon abhängenden Erscheinungen,
bietet viele durch Allgemeinheit und Eleganz merkwürdige Resultate
dar, mit deren Aufsuchung sich mehrere der ersten Mathematiker beschäftigt
haben. Der von \textsc{Cotes} aufgefundene Lehrsatz wurde seiner Zeit mit einer Art
von Bewunderung aufgenommen, und man hat sogar auf denselben (obwohl
vielleicht nur durch ein Missverständniss der darauf bezüglichen Stelle in \textsc{Smith}’s
Optik) den bekannten ehrenden Nachruf bezogen, mit welchem \textsc{Newton} den
frühen Tod jenes genialen Geometers beklagte. \textsc{Euler}’s Arbeiten umfassten alle
Theile der Dioptrik. Ganz besonders aber ist hierher zu rechnen die schöne
und prägnante Behandlungsart des in Rede stehenden Gegenstandes durch \textsc{Lagrange}
in den Schriften der Berliner Academie der Wissenschaften von 1778,
wozu später noch schätzbare Zusätze theils von ihm selbst, theils von \textsc{Piola}
und \textsc{Möbius} hinzu gekommen sind. Nach solchen Arbeiten könnte die Ernte
auf diesem Felde vollendet
\clearpage
\SourceLeaf{316}
\GaussVSourceFolio{310}{L}{ANZEIGEN.}
\noindent
scheinen: gleichwohl bleibt noch Mehreres zu wünschen übrig. Allen
jenen Lehrsätzen liegt die Voraussetzung zum Grunde, dass die Dicke der Linsen
als unendlich klein betrachtet werde, eine Voraussetzung, an welche man so
gewöhnt ist, dass sie meistens, als sich von selbst verstehend, gar nicht einmal
erwähnt wird, mit welcher aber bei der Anwendung auf wirkliche Fälle jene
Lehrsätze nur Annäherungen, zuweilen nur rohe Annäherungen bleiben. Diese
fast allgemeine Vernachlässigung der Dicke der Linsen erstreckt sich zum Theil
selbst auf die ersten Begriffsbestimmungen der Dioptrik, bei welchen der mathematische
Sinn von einer schwankenden Unbestimmtheit unangenehm berührt
wird. Wenn von der Brennweite einer Linse ohne nähere Bestimmung geredet
wird, so weiss man noch nicht, ob die Entfernung des Brennpunktes von der
nächsten Oberfläche der Linse, oder vom sogenannten optischen Mittelpunkte
derselben, oder von dem zwischen beiden Oberflächen in der Mitte liegenden
Punkte, oder die von allen diesen Bestimmungen wieder verschiedene Grösse
gemeint ist, welche bei der Vergleichung der scheinbaren Grösse eines unendlich
entfernten Gegenstandes mit seinem Bilde zum Grunde gelegt werden muss.

Es ist nun zwar nicht zu leugnen, dass in sehr vielen Fällen die Vernachlässigung
der Dicke der Linsen zulässig, oder nützlich, oder sogar nothwendig
sein kann, wo entweder an grösserer Schärfe nichts gelegen ist, oder, wo eine
die Dicke der Linsen mit berücksichtigende Schärfe in unerträgliche Weitläufigkeiten
führen würde, oder wo eine scharfe Rechnung durch vorgängige genäherte
Überschläge erst vorbereitet werden soll: allein eben so gewiss ist, dass die
Würde der Wissenschaft Präcision in ihren Begriffsbestimmungen erfordert, und
dass man sich der Aufopferung der Schärfe gern in allen Fällen enthoben sieht,
wo es ohne erheblichen oder ohne allen Nachtheil für die Einfachheit und
Geschmeidigkeit der Resultate möglich ist.

Indem die vorliegende Abhandlung zum Hauptzwecke haben sollte, zu zeigen,
dass den oben angedeuteten Lehrsätzen eine Erweiterung gegeben werden kann,
in der sie unter strenger Berücksichtigung der Dicke der Linsen gar nichts von
ihrer Einfachheit verlieren, war es nothwendig, auf die ersten Grundlehren der
Dioptrik in einer neuen Darstellungsart zurück zu kommen. Dieser, und dem
ganzen Inhalte der Abhandlung Schritt vor Schritt zu folgen, kann hier nicht
der Ort sein, wäre auch um so überflüssiger, da die Abhandlung selbst bereits
gedruckt ist. Wir beschränken uns daher hier auf den Versuch, anschaulich zu
\clearpage
\SourceLeaf{317}
\GaussVSourceFolio{311}{R}{DIOPTRISCHE UNTERSUCHUNGEN.}
\noindent
machen, wie der Fall eines Systems von Linsen mit endlicher Dicke auf den
Fall eines Systems unendlich dünner Linsen zurück geführt wird.

An dem Wege jedes Lichtstrahls, der durch eine Glaslinse geht, ohne mit
ihrer Axe zusammen zu fallen, sind drei Theile zu unterscheiden; der erste, vor
dem Eintritte in die Glaslinse; der zweite, innerhalb derselben; der dritte, nach
dem Austritte. In jedem Systeme von Lichtstrahlen, die unter sich parallel,
oder aus Einem Punkte divergirend, oder nach Einem Punkte zu convergirend,
auf eine Glaslinse fallen, ist Einer, von dessen Wege der dritte Theil dem
ersten parallel wird: ein solcher Strahl heisst ein Hauptstrahl. Sämmtliche
Hauptstrahlen haben die merkwürdige Eigenschaft, dass der zweite Theil ihres
Weges, nöthigenfalls vorwärts oder rückwärts geradlinig verlängert, die Axe der
Linse in einem und demselben Punkte trifft: diesen Punkt haben einige Schriftsteller
über Dioptrik den optischen Mittelpunkt der Linse genannt. Er liegt
innerhalb der Linse, wenn sie convex-convex oder concav-concav ist; in der
krummen Oberfläche, wenn sie plan-convex oder plan-concav ist; ausserhalb, und
zwar immer auf der Seite der stärkern Krümmung, wenn die Linse convex-concav
oder concav-convex ist. Diese Eigenschaft macht zwar den erwähnten Punkt
allerdings merkwürdig; allein da er sonst gar keine practisch nützliche Brauchbarkeit
hat, so ist die Belegung desselben mit einer besondern Benennung eine
kaum verdiente Auszeichnung, die vielleicht sogar dadurch nachtheilig geworden
ist, dass sie, wie es scheint, hie und da zu dem Irrthume verleitet hat, als ob
man die bekannten einfachen Relationen, welche zwischen einem Objecte und
seinem Bilde für eine Linse von unendlich kleiner Dicke Statt finden, auf eine
Linse von endlicher Dicke ohne weiteres bloss vermittelst der Beziehung auf
ihren optischen Mittelpunkt übertragen, oder mit anderen Worten, für eine Linse
von endlicher Dicke eine andere von unendlich kleiner Dicke in dem optischen
Mittelpunkte der erstern substituiren dürfte.

Eine ganz andere Wichtigkeit haben hingegen diejenigen zwei Punkte, wo
der erste und der dritte Theil des Weges eines Hauptstrahls, nöthigenfalls vorwärts
und rückwärts verlängert, die Axe der Linse schneiden. Auch sie haben
die Eigenschaft, für sämmtliche Hauptstrahlen dieselben zu sein, und verdienen
durch besondere Benennungen ausgezeichnet zu werden: der Verfasser nennt sie
den \textit{ersten} und den \textit{zweiten Hauptpunkt der Linse}. Sie haben aber zugleich die
wichtige und wie es scheint bisher nicht bemerkte Eigenschaft, dass alle ausfahrenden
\clearpage
\SourceLeaf{318}
\GaussVSourceFolio{312}{L}{ANZEIGEN.}
\noindent
Strahlen sich relativ gegen den zweiten Hauptpunkt genau so verhalten,
wie sie sich gegen den ersten verhalten würden, wenn die einfallenden Strahlen
anstatt der wirklichen Linse eine andere von unendlich kleiner Dicke und von
derselben Brennweite im ersten Hauptpunkte befindliche träfen. Als Brennweite
der wirklichen Linse gilt hier die Entfernung ihres Brennpunktes, d. i. des Vereinigungspunktes
der parallel mit der Axe einfallenden Strahlen, von dem zweiten
Hauptpunkte, und eben diese Grösse ist es auch, die bei der Vergleichung der
scheinbaren Grösse eines unendlich entfernten Gegenstandes mit der Grösse
seines Bildes zum Grunde gelegt werden muss. Hiedurch erhält also der Begriff
der Brennweite eine scharf bestimmte Haltung, und es mag zugleich bemerkt
werden, dass dann die Brennweite \textit{dieselbe} bleibt, die Strahlen mögen von der
einen oder von der andern Seite einfallen, nur dass natürlich im zweiten Falle
der vorige erste Hauptpunkt an die Stelle des zweiten tritt. Man darf also,
so lange man sich auf die gegen die Axe sehr wenig geneigten Strahlen
beschränkt (oder von der Abweichung wegen der Kugelgestalt abstrahirt), alle
Rechnungen über Linsen von endlicher Dicke ganz eben so führen, als wäre
die Dicke unendlich klein und der Zwischenraum zwischen den beiden Hauptpunkten,
in deren einem man sich die ideale Linse vorstellt, gleichsam vernichtet.
Übrigens ist dieser Zwischenraum nahe dem dritten Theile der Dicke der Linse
gleich, wenn sie von gewöhnlichem Glase, und etwas grösser (nahe \(\frac{5}{13}\) der
Dicke), wenn sie von Flintglas ist.

Die Begriffe von Hauptstrahlen und Hauptpunkten und deren Anwendungen
lassen sich auch auf ein System von mehreren Linsen auf gemeinschaftlicher
Axe ausdehnen, während von einem optischen Mittelpunkte in der obigen Bedeutung
dann gar nicht mehr die Rede sein kann. Für ein achromatisches Objectiv,
dessen beide Bestandtheile einander beinahe berühren, als ein Ganzes betrachtet,
wird der Abstand der beiden Hauptpunkte von einander sehr nahe der Summe
der beiden respectiven Abstände in den einzelnen Linsen gleich.

Über die Methoden, welche in der Abhandlung zur Bestimmung der Brennweiten
von Linsengläsern obigen Grundlagen gemäss entwickelt werden, können
wir uns hier nicht verbreiten. Am Schlusse der Abhandlung sind noch Bemerkungen
beigefügt, wodurch die eigenthümlichen Vorzüge, deren die sogenannten
dialytischen Fernröhre in Beziehung auf Farbenreinheit fähig sind, in ihr wahres
Licht gesetzt werden.
\begin{center}\rule{.26\linewidth}{.4pt}\end{center}
%
\clearpage
\SourceLeaf{319}
\GaussVSourceUnnumbered
\GaussVSourceGathering{40}
\pdfbookmark[0]{Verschiedene Aufsätze über Magnetismus}{orig-verschiedene-aufsaetze-magnetismus}\hypertarget{orig-verschiedene-aufsaetze-magnetismus}{}\zlabel{orig-verschiedene-aufsaetze-magnetismus}
\vspace*{.6in}
\begin{center}
{\Large VERSCHIEDENE AUFSÄTZE\par}
\vspace{.65in}
ÜBER\par
\vspace{.65in}
{\LARGE\textls[350]{MAGNETISMUS.}\par}
\end{center}
\clearpage
\SourceLeaf{320}
\GaussVSourceUnnumbered
\null
%
\clearpage
\SourceLeaf{321}
\GaussVSourceUnnumbered
\GaussVSourceGathering{40*}
\pdfbookmark[1]{Erdmagnetismus und Magnetometer}{orig-erdmagnetismus-und-magnetometer}
\begin{center}
{\large ERDMAGNETISMUS UND MAGNETOMETER.\par}
\bigskip
\rule{.70\linewidth}{.4pt}\\[.5\baselineskip]
{\small Jahrbuch für 1836 herausgegeben von \textsc{Schumacher}. Stuttgart und Tübingen 1836.}\\[.5\baselineskip]
\rule{.70\linewidth}{.4pt}
\end{center}

Zwei grosse Naturkräfte sind auf der Erde allerorten und in jedem Augenblick
gegenwärtig: die Schwere und die erdmagnetische Kraft.

Die Wirkungen der Schwerkraft sehen wir auf jedem unsrer Schritte uns
begegnen. Die Wirkungen der erdmagnetischen Kraft fallen nicht von selbst in
die Augen, sondern wollen gesucht sein: Jahrtausende vergingen, ohne dass man
nur die Existenz dieser Kraft wusste. Von der erstern Kraft werden alle Verhältnisse
des physischen Lebens durchdrungen, von der andern unmittelbar wenig
oder gar nicht berührt.

Beide Kräfte haben das gemein, dass sie Bewegungen in bestimmten Richtungen
hervorzubringen streben, und dass die Grösse dieser Bewegungen bestimmten
Gesetzen unterworfen ist: aber welche Verschiedenheit, wenn man die
Äusserungen beider Kräfte näher betrachtet!

Zuerst in Beziehung auf die Gegenstände der Kräfte. Der Schwere unterworfen
sind alle materiellen Dinge, vielleicht. und auch nur vielleicht, einige
wenige Stoffe ausgenommen, die man Imponderabilien nennt, und hypothetisch
annimmt, weil wir mit ihrer Annahme eine Unermesslichkeit von Erscheinungen
erklären, und ohne sie nicht erklären können: unter Erklären versteht aber
der Naturforscher nichts anderes, als das Zurückführen auf möglichst wenige und
möglichst einfache Grundgesetze, über die er nicht weiter hinaus kann, sondern
\clearpage
%
\SourceLeaf{322}\GaussVSourceFolio{316}{L}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent sie schlechthin fordern muss, aus ihnen aber die Erscheinungen erschöpfend vollständig als nothwendig ableitet.

Dagegen äussert die erdmagnetische Kraft uns. erkennbare Wirkungen nur auf einige Arten von Körpern, auf diejenigen nemlich, auf welche durch wirkliche Magnete, natürliche oder künstliche, gewirkt werden kann, also wenn wir die erst in der jüngsten Zeit entdeckte Wechselwirkung zwischen Magnetismus und galvanischen Strömen beiseite setzen, auf magnetische oder magnetisirbare Körper. Das weiche Eisen \textit{macht} die erdmagnetische Kraft magnetisch ohne Beharrlichkeit; hingegen einen schon mit beharrlichem Magnetismus versehenen Körper, sei es ein natürlicher Magnet, oder ein künstlicher aus gehärtetem Stahl, \textit{bewegt} die erdmagnetische Kraft nach bestimmten Gesetzen. Von der letztern Wirkung soll hier allein die Rede sein: die der Wirkung unterworfenen Träger eines beharrlichen Magnetismus, am besten von nadelförmiger oder länglich prismatischer Gestalt, sollen, welche Grösse sie auch haben mögen, Magnetnadeln heissen.

Durch die Richtung der Schwerkraft an jedem Orte wird die gerade Linie bestimmt, die wir eine Verticallinie nennen, und der Gegensatz des Oben und Unten. Die Astronomie lehrt uns, die Lage dieser Linie gegen den Erdäquator und gegen eine willkürlich gewählte Meridianebene bestimmen, und liefert dadurch die mathematischen Grundlagen der Geographie. Unsre feinsten Beobachtungen vermögen nicht, in der Richtung der Schwerkraft an einem gegebenen Orte auch nur die geringste Veränderung zu erkennen, obwohl wir aus theoretischen Gründen sehr wohl wissen, dass diese Richtung unaufhörlichen Veränderungen unterworfen sein muss. Denn die Schwerkraft ist nur die Gesammtwirkung aller Theile des Erdkörpers, etwas modificirt durch die Centrifugalkraft vermöge der Rotationsbewegung, und durch die fremden Weltkörper: allein die ganze letztere unmittelbare Wirkung auf die Schwerkraft, und die mittelbare, durch die beständigen Bewegungen vieler Kubikmeilen von Wassermassen vermöge der Ebbe und Fluth, bleibt viel zu klein für das Messungsvermögen unsrer feinsten Instrumente; noch mehr verschwindet also die Wirkung von sonstigen Versetzungen von Massen auf der Erdoberfläche durch andere Natur- oder Menschenkräfte.

Ganz anders verhält es sich in dieser Beziehung mit der Richtung der erdmagnetischen Kraft. Scharf in sich bestimmt ist auch sie an jedem Orte, aber,
\par\clearpage
\SourceLeaf{323}\GaussVSourceFolio{317}{R}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent genau zu reden, nur in jedem Augenblick. Wir beziehen diese Richtung an jedem Orte auf die Verticallinie (oder, was auf dasselbe hinausläuft, auf die gegen diese normale Horizontalebene) und auf die Meridianebene. Den Winkel, welchen die Richtung der erdmagnetischen Kraft mit der Horizontalebene macht, nennen wir die Neigung (Inclination) der Magnetnadel; der Winkel zwischen derjenigen Verticalebene, in welcher sich jene Richtung befindet, und der Meridianebene ist die Abweichung (Declination) der Nadel. Diese beiden Elemente bestimmen die Richtung der erdmagnetischen Kraft vollständig: sie sind an verschiedenen Orten verschieden, aber sie sind an einem und demselben Orte nicht beständig, sondern immerwährenden Veränderungen unterworfen, auf die wir nachher zurückkommen werden.

Zunächst müssen wir aber die ungleiche Art, \textit{wie} die beiden Kräfte nach ihren Richtungen wirken, näher betrachten. Die Schwerkraft treibt einen Körper, sobald keine Hindernisse im Wege stehen, in ihrer Richtung nach unten, und diese Bewegung wird immer schneller, so lange der Körper frei fallen kann. Die Schwerkraft bringt einen Körper, der sich frei bewegen kann, nur in eine fortschreitende (progressive) Bewegung, nicht in eine drehende (rotatorische).

Mit der erdmagnetischen Kraft verhält es sich gerade umgekehrt: diese kann den Körpern, welche sie in Bewegung setzt, nur eine drehende, nie eine fortschreitende Bewegung ertheilen. Wollen wir also die Wirkung der erdmagnetischen Kraft auf einen Körper rein beobachten, so müssen wir zuvörderst die progressiven Bewegungen, die die Schwere hervorbringen könnte, ausschliessen oder unmöglich machen. Eine Magnetnadel, die auf ihrer untern Seite eine kegelförmige Vertiefung (ein Hütchen) hat, und damit auf einer feinen Spitze hängt, befindet sich in diesem Falle. Trifft dieser Aufhängepunkt (die Spitze des Hütchens) genau mit dem Schwerpunkt der Nadel zusammen, so ist letztere gegen die Schwerkraft ganz indifferent, und zeigt sich nun einer Kraft unterwürfig, die sie in die Richtung des Erdmagnetismus zu bringen strebt. Ist die Nadel schon Anfangs in dieser Lage, so bleibt sie darin: trifft aber der Erdmagnetismus sie Anfangs in einer andern Lage, so setzt letzterer sie in eine Bewegung, vermöge welcher sie sich jener Lage nähert, und (weil die Schnelligkeit der Bewegung so lange zunimmt, als jene Lage noch nicht erreicht ist) sogar über dieselbe hinausgeht, wo dann aber die erdmagnetische Kraft, stets die Nadel der Normalrich-
\par\clearpage
\SourceLeaf{324}\GaussVSourceFolio{318}{L}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent tung näher zu bringen strebend, die Schnelligkeit der Bewegung fortwährend wieder vermindert, bis diese vernichtet ist, und rückwärts geht. Auf diese Weise macht die Nadel \textit{Schwingungen}, desto grössere, je mehr die ursprüngliche Lage von der Normalrichtung abwich, und die Normalrichtung liegt in oder nahe bei der Mitte der Schwingungen. Das erstere würde genau der Fall sein, wenn nicht äussere Hindernisse, der Widerstand der Luft und die Reibung im Hütchen die Bewegung nach und nach lähmten: diese Hindernisse vermindern nach und nach die Grösse des Schwingungsbogens, bis zuletzt die Nadel in der Richtung der erdmagnetischen Kraft zur Ruhe kommt.

Man pflegt jedoch die Spitze des Hütchens, oder den Aufhängepunkt, um welchen die Nadel sich frei bewegen kann, nicht im Schwerpunkt der Nadel, sondern etwas höher, anzubringen, wodurch sich die Erscheinung etwas anders gestaltet. Es entsteht dann ein Conflict der Schwerkraft mit der erdmagnetischen Kraft, und die Nadel stellt sich nicht mehr genau in die Richtung der letztern Kraft, aber ihr so nahe, wie es dieser Conflict verstattet. Die Schwerkraft strebt nemlich, den Schwerpunkt senkrecht unter den Aufhängungspunkt zu bringen; bei der Stellung der Nadel, genau nach der Richtung der erdmagnetischen Kraft, würde aber der Schwerpunkt einen etwas höhern Platz erhalten (wenn nicht zufällig die gegenseitige Lage beider Punkte in der Nadel schon die zu jener Richtung erforderliche ist): die Natur, stets die distributive Gerechtigkeit auf das strengste verwaltend, ertheilt daher der Nadel, nach Maassgabe der Stärke beider Kräfte, eine vermittelnde Zwischenlage, wobei von der genauen Inclination weniger oder mehr aufgeopfert werden muss, die aber nothwendig mit dem magnetischen Meridian, d. i. derjenigen Verticalebene, in der sich die eigentliche Richtung der erdmagnetischen Kraft befindet, übereinstimmt. Wie allen Geschäften eine verständige Theilung stets zum Vortheil gereicht, so trennt auch der Naturforscher die Ausmittelung der Declination von der Inclination, und hängt, wo es ihm zunächst um erstere zu thun ist, seine Nadel nicht im Schwerpunkt auf, sondern so, dass eben die Declination am besten hervortritt: er hängt sie so auf, dass sie horizontal schwebt. Der Seefahrer erreicht dieses, indem er, wenn er in den Bereich einer beträchtlich geänderten Inclination kommt, seine Nadel auf der einen Seite mit einem leichten, gegen den Magnetismus indifferenten Körperchen, z. B. einem Stückchen Wachs, belastet. Der Naturforscher, der für feinere Zwecke die Nadel gar nicht mit einem Hütchen, sondern an ei-
\par\clearpage
\SourceLeaf{325}\GaussVSourceFolio{319}{R}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent nem feinen Faden aufhängt, legt sie in ein an das untere Ende des Fadens geknüpftes Schiffchen, in welchem er sie, so viel zu obigem Zweck nöthig, verschiebt, oder auch sie mit einem leichten Laufgewicht belastet.

Die Wirkungsart unsrer beiden Naturkräfte stellt sich hienach wesentlich verschieden dar: es wird aber interessant sein, zu zeigen, wie die Schwerkraft unter geeigneten Umständen ganz analoge Wirkungen hervorbringen kann. Die Hydrostatik lehrt, dass ein in eine Flüssigkeit eingetauchter Körper so viel an seinem Gewicht verliert, als das Gewicht der verdrängten Flüssigkeit austrägt. Ein Körper, specifisch schwerer als Wasser, wird im Innern von Wasser auch noch in der Verticallinie nach unten getrieben, aber nur mit einer verhältnissmässig geringern Kraft; ein specifisch leichterer Körper hingegen nach oben, und steht also gleichsam unter dem Einfluss einer negativen Schwere; endlich ein fester Körper, genau von demselben specifischen Gewicht wie Wasser, wird weder nach unten, noch nach oben getrieben, sondern erhält sich in der Höhe, in welcher er in Ruhe sich einmal befindet. Sind diese Körper homogen, so erhalten sie in den beiden ersten Fällen auch nur progressive Bewegungen (insofern wir von dem Widerstande abstrahiren), und in dem letzten Fall verhält sich der Körper inmitten des Wassers völlig indifferent, als ob die Schwere für ihn gar nicht da wäre. Anders verhält es sich aber mit einem Körper, der aus Theilen von ungleichem specifischem Gewicht zusammengesetzt ist. Denken wir uns einen länglichen prismatischen Stab, dessen eine Hälfte von Elfenbein, die andere von Kork ist. Das specifische Gewicht des Elfenbeins übertrifft das des Wassers wenig mehr, als das specifische Gewicht des Korks gegen letzteres zurücksteht. Wir setzen diese kleine Ungleichheit des Unterschiedes hier bei Seite, oder denken uns, anstatt reinen Wassers, mit Salz soweit versetztes, dass das specifische Gewicht der Flüssigkeit genau mitten inne steht zwischen den specifischen Gewichten der beiden festen Theile des Stabs. Dieser Stab, im Innern einer Wassermasse, wird nun, da sein specifisches Gewicht im Ganzen dasselbe ist, wie das des Wassers, weder nach unten, noch nach oben, aber das Elfenbeinende wird nach unten, das Korkende nach oben getrieben: der Stab erhält keine progressive, wohl aber eine drehende Bewegung, wenn er sich nicht schon Anfangs in senkrechter Lage befand. Dasselbe wird auch noch gelten, wenn dieser Stab mit einer Holzart überlegt ist, die das specifische Gewicht des Wassers hat, oder auch, wenn in einem Stab aus solchem Holz an dem einen Ende ein Stück El-
\par\clearpage
\SourceLeaf{326}\GaussVSourceFolio{320}{L}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent fenbein, an dem andern ein eben so grosses Stück Kork eingelegt ist. Wir haben demnach hier ganz das Gegenstück von der Wirkungsart der erdmagnetischen Kraft, nur dass an die Stelle der dieser eigenthümlichen Richtung jetzt die Verticallinie getreten ist, und werden dadurch auf eine Vorstellungsart geführt, die zur Erklärung der Wirkung der erdmagnetischen Kraft auf die Magnetnadel dient. Wir nehmen nemlich zwei Stoffe an, auf welche diese Kraft unmittelbar auf ähnliche Art wirkt, wie die Schwerkraft auf alle ponderabeln Körper, indem sie dieselben, zwar in Einer bestimmten geraden Linie, aber in entgegengesetzten Richtungen, zu bewegen strebt. Diese beiden Stoffe müssen wir an die Magnetnadel fest gebunden voraussetzen (weil sonst die erdmagnetische Kraft nur die Stoffe \textit{in} der Nadel, nicht diese selbst, bewegen würde); den einen an das eine Ende, den andern an das andere, und die Quantität des einen Stoffs muss in jeder Nadel der Quantität des andern genau gleich sein (weil sonst auch eine progressive Bewegung erfolgen müsste). Man nennt diese Stoffe magnetische \textit{Fluida}, um ihre leichte Beweglichkeit in dem sich nicht zu beharrlicher Magnetisirung eignenden weichen Eisen zu bezeichnen, und unterscheidet sie durch die Zusätze nördliches und südliches Fluidum, indem dasjenige Ende der Nadel, welches das erstere trägt (der Nordpol), sich an den meisten Orten der Erde nach der Nordseite richtet. Das nördliche Fluidum pflegt man auch das positive, das südliche das negative zu nennen. Der Stahl ist dabei nur der Träger dieser Fluida, wie in dem vorhergehenden Gleichniss die Holzumgebung der Träger des Elfenbeins und Korks, und die erdmagnetische Kraft wirkt auf jenen nur mittelbar.

Diese Vorstellungsart bedarf aber noch einer Modification. Unser Elfenbein-Kork-Stab würde offenbar noch dieselbe Erscheinung (wenn auch in geringerer Stärke) darbieten, wenn er, anstatt Ein Stück Elfenbein und Ein eben so grosses Stück Kork zu enthalten, aus mehrern, immerhin auch sehr vielen, Paaren zusammengesetzt wäre, vorausgesetzt, dass diese Paare in gehöriger Ordnung liegen. Bei unserer ersten Voraussetzung würde der Stab seine Eigenschaft verlieren, wenn man ihn in der Mitte zerschnitte; bei der andern hingegen bleibt die Eigenschaft nach jeder Zerschneidung, wo nur kein zusammengehöriges Paar getrennt wird.

Die Erfahrung ergibt, dass, wenn ein Magnetstab in der Mitte, oder an irgend einer andern Stelle durchgebrochen wird, beide Stücke sich sogleich wieder als Magnete zeigen, die von der erdmagnetischen Kraft nur eine drehende, nie
\par\clearpage
\SourceLeaf{327}\GaussVSourceFolio{321}{R}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent eine progressive Bewegung erhalten. Wir sind daher genöthigt, anzunehmen, dass in der Magnetnadel die magnetischen Fluida zwar getrennt sind, aber nicht so, dass das eine Fluidum sich am einen, das andere am andern Ende befinde, sondern vielmehr so, dass wir die Nadel wie ein Aggregat von unzähligen für uns unmessbar kleinen Stahltheilchen betrachten müssen, deren jedes eben so viel nördliches wie südliches Fluidum im getrennten Zustande enthält.

Wir haben bisher den Magnet nur in Beziehung auf diejenige Wirkung betrachtet, welche die erdmagnetische Kraft auf ihn ausübt, weil diese zunächst den Gegenstand des gegenwärtigen Aufsatzes ausmacht: viel länger war schon diejenige Wirkung bekannt, welche zwei Magnete auf einander ausüben, und die in einer gegenseitigen Anziehung der ungleichnamigen Pole und einer Abstossung der gleichnamigen besteht. Nach Beschaffenheit der Umstände können dadurch drehende und fortschreitende Bewegungen erregt werden. Es bedarf zur Erklärung dieser Phänomene nichts weiter, als noch anzunehmen, dass die magnetischen Fluida auf einander wirken, die gleichnamigen abstossend, die ungleichnamigen anziehend, und wir wissen jetzt aus scharfen Versuchen, dass die Stärke dieser Abstossung oder Anziehung zwischen zweien Theilchen solcher Flüssigkeiten eben so im umgekehrten Verhältniss des Quadrats der Entfernung steht, wie die allgemeine gegenseitige Anziehung aller ponderabeln Körper.

Nur kurz erwähnen wir endlich (da es nicht unmittelbar zu unserm gegenwärtigen Zweck gehört) der Wirkung der Magnete auf nicht magnetisirten Stahl und weiches Eisen, welche Wirkung bekanntlich in einer Anziehung besteht. Sie ist eine Folge des eben angeführten Verhaltens der magnetischen Flüssigkeiten, die in allem Stahl und Eisen als schon vorhanden angesehen werden müssen, und bei der Annäherung eines Magnets eine Scheidung erleiden, so dass jene Körper dadurch selbst magnetisch werden. Nur ist das weiche Eisen für sich nicht fähig, die Trennung der magnetischen Fluida in seinem Innern dauernd zu erhalten. Ein Stück weiches Eisen, mit einem Ende an einem Magnet hängend (oder ihm auch nur nahe gebracht), verhält sich so lange selbst wie ein Magnet, verliert aber nach der Trennung oder Entfernung von jenem diese Eigenschaft nach wenigen Augenblicken fast ganz wieder, während ein Stück gehärteten, aber noch nicht magnetisirten Stahls (in welchem die Trennung der magnetischen Flüssigkeiten schwerer geschieht, aber, einmal erfolgt, viel bleibender ist), theils überhaupt von einem Magnet schwächer angezogen wird, als weiches Eisen, theils
\par\GaussVSourceGathering{41}
\par\clearpage
\SourceLeaf{328}\GaussVSourceFolio{322}{L}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent auch nach der Trennung den Grad von Magnetismus, welchen es in jener Verbindung erhalten hat, auf längere Zeit beibehält.

Wir kehren zu der erdmagnetischen Kraft zurück, deren Kenntniss erst vollständig wird, wenn man ausser ihrer Richtung auch ihre Stärke (Intensität) angeben kann. Um diese auszumessen, ist man auf folgende Art zu Werke gegangen.

Wir haben oben gesehen, unter welchen Umständen eine aufgehängte Magnetnadel in Schwingungen versetzt wird: erwägen wir jetzt näher, von welchen Umständen \textit{die Dauer} einer Schwingung abhängt.

Zuerst ist diese Dauer, alles übrige gleich gesetzt, von der Grösse des Schwingungsbogens abhängig; jene ist desto kleiner, je kleiner dieser ist, so jedoch, dass bei immer abnehmenden Bögen die Dauer sich nur immer mehr einem Grenzwerthe nähert, ohne in mathematischer Schärfe solchen erreichen zu können. Das Verhältniss der Schwingungsdauer für jede Grösse des Schwingungsbogens zu dem Grenzwerthe kann man durch bekannte Formeln berechnen. Für eine Nadel z. B., welche einen Schwingungsbogen von 180 Grad in 23.6068 Secunden beschreibt, ist der Grenzwerth der Schwingungsdauer 20 Secunden, und folgende Übersicht gibt eine Vorstellung von der successiven Annäherung zu demselben für immer kleinere Bögen:

\begin{center}
\GaussNewcommand{\GaussVSourceOscillationRow}[4]{%
  \makebox[2em][r]{#1}\hspace{.4em}\makebox[2.9em][c]{#2}&%
  \makebox[3.6em][l]{#3}\hspace{.4em}\makebox[4.7em][c]{#4}%
}
\begin{tabular}{@{}r@{\hspace{1.2em}}|@{\hspace{1.1em}}l@{}}
\textit{Schwingungsbogen.}&\textit{Schwingungsdauer.}\\
\GaussVSourceOscillationRow{180}{Grad.}{23.6068}{Secunden.}\\
\GaussVSourceOscillationRow{120}{„}{21.4636}{„}\\
\GaussVSourceOscillationRow{60}{„}{20.3482}{„}\\
\GaussVSourceOscillationRow{30}{„}{20.0860}{„}\\
\GaussVSourceOscillationRow{20}{„}{20.0381}{„}\\
\GaussVSourceOscillationRow{10}{„}{20.0095}{„}\\
\GaussVSourceOscillationRow{8}{„}{20.0061}{„}\\
\GaussVSourceOscillationRow{6}{„}{20.0034}{„}\\
\GaussVSourceOscillationRow{4}{„}{20.0015}{„}\\
\GaussVSourceOscillationRow{2}{„}{20.0004}{„}\\
\GaussVSourceOscillationRow{1}{„}{20.0001}{„}\\
\end{tabular}
\end{center}

Man sieht daraus, dass bei Schwingungsbögen von mässiger Grösse der Unterschied einer Schwingungsdauer von dem Grenzwerthe kaum merklich ist.
\par\clearpage
\SourceLeaf{329}\GaussVSourceFolio{323}{R}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent Dieser Grenzwerth wird immer verstanden, so oft man von Schwingungsdauer schlechthin spricht, und in der herkömmlichen mathematischen Sprache als Schwingungsdauer für einen unendlich kleinen Bogen bezeichnet.

Zweitens hängt die Schwingungsdauer einer Nadel ab von der Stärke ihrer Magnetisirung. Behandelt man eine Anfangs schwach magnetisirt gewesene Nadel mit kräftigern Streichmitteln, so werden ihre Schwingungen schneller. Es gibt jedoch für jede Nadel einen bestimmten höchsten Grad von Magnetismus, den sie annehmen oder festhalten kann, und den man wohl die Sättigung nennt. Allein es ist von Wichtigkeit, hier zu bemerken, dass die Bestimmung dieses Sättigungspunkts der Erfahrung zufolge einer sehr grossen Schärfe nicht fähig zu sein scheint. Wenn man eine und dieselbe Nadel in öftern Wiederholungen auch mit den kräftigsten Mitteln magnetisirt, nachdem man dazwischen ihr den Magnetismus zum Theil wieder entzogen hatte, so geben doch die jedesmaligen Schwingungszeiten keineswegs einen \textit{solchen} Grad von Übereinstimmung, als man für Normalbestimmungen fordern müsste.

Der dritte Umstand, welcher die Schwingungsdauer bestimmt, ist die Grösse der Nadel. Von zwei ungleich grossen Nadeln, die jede in ihrer Art gleich gut magnetisirt sind, wird die grössere langsamer schwingen. Grössere Dicke und Breite, so lange diese Dimensionen gegen die Länge noch sehr klein bleiben, hat dabei einen geringern Einfluss, als vergrösserte Länge. Eine grosse gut magnetisirte Nadel hat zwar einen stärkern Magnetismus, als eine kleinere, ja wenn beide ähnliche Gestalten haben, so wird man sie nur dann gleich gut in ihrer Art magnetisirt nennen können. wenn das Verhältniss des Magnetismus dasselbe ist, wie das der Grösse (dem Raume oder Gewichte nach): dass dann, dessen ungeachtet, die grössere langsamer schwingt, ist eine nothwendige Folge davon, dass der stärkere Magnetismus nicht bloss grössere Masse zu bewegen, sondern durch grössere Räume zu bewegen hat.

Viertens endlich ist die Schwingungsdauer abhängig von der Stärke der erdmagnetischen Kraft selbst. In der That muss eine gegebene Nadel, in bestimmter Stärke magnetisirt, schnellere oder langsamere Schwingungen machen, je nachdem die auf sie wirkende erdmagnetische Kraft stärker oder schwächer ist, und es bietet sich also ein Mittel dar, die Stärke dieser Kraft an verschiedenen Orten zu vergleichen, indem man \textit{eine und dieselbe} Nadel daselbst schwingen lässt. Man weiss, dass eine doppelt schnellere Schwingung einer vierfach grössern Kraft,
\par\GaussVSourceGathering{41\textsuperscript{*}}
\par\clearpage
\SourceLeaf{330}\GaussVSourceFolio{324}{L}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent eine dreifach schnellere Schwingung einer neunfach grössern Kraft entspricht u. s. w., so dass die Quadratzahl von der Anzahl der Schwingungen in einer beliebig gewählten Zeit, z. B. in einer Minute, als das Maass der Kraft angesehen werden kann. Übrigens ist hier immer die erdmagnetische Kraft zu verstehen, so weit sie in derjenigen Ebene wirkt, in welcher die Schwingung geschieht, mithin die ganze erdmagnetische Kraft, wenn die in ihrem Schwerpunkt aufgehängte Nadel in der Ebene des magnetischen Meridians schwingt, hingegen nur der horizontale Theil der erdmagnetischen Kraft, wenn die Nadel, oberhalb ihres Schwerpunkts aufgehängt, Schwingungen in horizontaler Ebene macht. Schwingungen der letztern Art lassen sich viel bequemer und schärfer beobachten, als die der erstern, und für die Anwendung sind jene eben so brauchbar, da das Verhältniss der ganzen erdmagnetischen Kraft zu ihrem horizontalen Theile auf bekannte Weise von der Inclination abhängt.

Man hat auf diese Weise die Intensitäten der erdmagnetischen Kraft an vielen Örtern der Erde unter einander verglichen, indem man auf Reisen, die zum Theil hauptsächlich zu diesem Zweck unternommen waren, eine oder mehrere Nadeln mit sich führte, und deren Schwingungsdauer beobachtete: als Einheit für die Resultate kann man die Stärke der erdmagnetischen Kraft an einem beliebig gewählten Orte annehmen.

Offenbar ist dies Verfahren ganz von der Voraussetzung abhängig, dass der magnetische Zustand der angewandten Nadeln ganz ungeändert bleibt. Allein es gibt mehrere Ursachen, die diesen Zustand verändern können. Zuvörderst hat die Temperatur einen sehr merklichen Einfluss auf diesen Zustand. Bei grösserer Wärme wird der Magnetismus einer Nadel schwächer, kommt jedoch mit dem frühern Temperaturzustande wieder auf seine vorige Stärke zurück, wenn die Wärme innerhalb mässiger Grenzen geblieben ist. \textit{Diese} Veränderlichkeit kann man daher durch Rechnung berücksichtigen und unschädlich machen; vor zu starker Erhitzung muss man aber die Nadel wohl in Acht nehmen, weil dadurch ihr Magnetismus bleibend geschwächt wird. Ferner darf man die Nadel nicht mit andern Magneten oder auch mit Eisen in Berührung bringen, weil man sonst nach der Abtrennung durchaus nicht darauf rechnen kann, den vorigen magnetischen Zustand der Nadel genau wieder zu finden. Allein auch bei aller solcher Vorsicht hat man doch für völlige Unwandelbarkeit dieses Zustandes keine Bürgschaft. Nadeln aus schwach gehärtetem Stahl verlieren schon in kurzer Zeit ei-
\par\clearpage
\SourceLeaf{331}\GaussVSourceFolio{325}{R}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent nen beträchtlichen Theil ihres Magnetismus; gut gehärtete halten ihn besser an sich; allein auch bei den bestgehärteten wird man immer im Laufe der Zeit einige Veränderung zu befürchten haben. Man könnte glauben, dass diese Veränderung sich an der veränderten Schwingungsdauer der Nadel an einem und demselben Orte erkennen lasse, und in Beziehung auf beträchtliche und schon nach mässigen Zeitintervallen eingetretene Veränderungen ist dies auch ganz richtig: allein dieser Schluss würde ganz illusorisch sein, wenn man ihn auf kleine Veränderungen oder auf sehr lange Zeiträume ausdehnen wollte: denn so wie der Erfahrung zufolge die Richtung der erdmagnetischen Kraft an einem Orte sehr grossen Veränderungen unterworfen ist, wird dies ohne Zweifel auch mit der Intensität dieser Kraft der Fall sein, daher man, wenn man nach einer Reihe von Jahren die Nadel an einem Orte andere Schwingungen machen sieht, als früher, völlig im Dunkeln bleibt, wieviel Antheil daran die Veränderung der Nadel, und wieviel die Veränderung der Stärke des Erdmagnetismus gehabt hat. Das Resultat dieser Betrachtungen ist also, dass die erwähnte comparative Methode sehr nützliche Dienste leistet, wenn man sie nur auf Bestimmungen innerhalb eines mässigen Zeitraumes anwendet, und es an der nöthigen Vorsicht nicht fehlen lässt; dass jedoch die Zuverlässigkeit und Genauigkeit dieses Verfahrens immer nur beschränkt bleibt, und dass die so hoch interessante Frage, welchen Veränderungen die Intensität der erdmagnetischen Kraft an einem Orte im Laufe langer Zeiträume unterworfen sein mag, auf diese Weise gar nicht zu beantworten ist.

Wir machen uns frei von jener Unsicherheit, und gewinnen das Mittel zur Beantwortung dieser Frage, indem wir an die Stelle der comparativen Methode eine andere setzen, die die Intensität des Erdmagnetismus auf ein von der Individualität der gebrauchten Magnetnadeln ganz unabhängiges absolutes Maass zurückführt, d. i. auf ein solches, welches nur auf den für sich feststehenden, jederzeit mit äusserster Schärfe wieder nachzuweisenden Raum-, Zeit- und Gewichtseinheiten beruhet.

Zu einer vollkommenen Einsicht in das Wesen dieser Methode würde eine viel ausführlichere Entwicklung nothwendig sein, als hier Platz finden kann, zumal unter Verzichtleistung auf eine mit Wenigem viel sagende mathematische Einkleidung. Indessen wird die folgende Darstellung wenigstens die Möglichkeit der Zurückführung der Stärke der erdmagnetischen Kraft auf absolutes Maass begreiflich machen. Da es nach der schon oben gemachten Bemerkung nur auf
%
\expandafter\def\csname HistoricalNoteText337\endcsname{Sie stehen zu den vorigen in demselben Verhältniss, wie die Quadratwurzel aus der Zahl, die die Schwerkraft misst, zu der Zahl Eins.}
\par\clearpage
\SourceLeaf{332}\GaussVSourceFolio{326}{L}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent den horizontalen Theil der erdmagnetischen Kraft ankommt, so werden wir Kürze halber jenen immer stillschweigend verstehen, wenn von der erdmagnetischen Kraft ohne den Zusatz \textit{ganze} Kraft die Rede sein wird.

Die Quadratzahl der Menge der Schwingungen einer Nadel in einer bestimmten nach Gefallen gewählten Zeit ist ein von der besondern Beschaffenheit der Nadel abhängiges Maass der Stärke des Erdmagnetismus. Das Besondere der Nadel kommt hier aber in zweierlei Rücksicht ins Spiel: einmal, insofern der Magnetismus, dessen Träger die Nadel ist, mehr oder weniger stark sein kann, zweitens, insofern die Nadel mehr oder weniger ponderable Masse, und in schwerer oder leichter zu bewegender Gestalt enthält. Die Absonderung des zweiten Theils, des Besondern der Nadel ist nun nicht schwer. Der Einfluss des Erdmagnetismus auf die in der Nadel getrennten magnetischen Flüssigkeiten bewirkt eine Drehungskraft oder ein Drehungsmoment, insofern die Nadel nicht im magnetischen Meridian ist; dies Drehungsmoment ist desto grösser, je mehr die Nadel vom magnetischen Meridian abweicht, und am grössten in der gegen den Meridian rechtwinkligen Stellung. Dies grösste Drehungsmoment wird immer stillschweigend verstanden, wenn vom Drehungsmoment schlechthin die Rede ist; es lässt sich angeben durch ein bestimmtes Gewicht, welches auf einen Hebelarm von bestimmter Länge wirkt, mithin durch eine Zahl, sobald man Gewichte und Längen, nach beliebig gewählten Einheiten, durch Zahlen ausdrückt. Nun hängt aber dieses Drehungsmoment auf eine einfache Art, welche die Dynamik lehrt, mit der Schwingungsdauer vermittelst einer durch Figur und Gewicht der Nadel bestimmten Zwischengrösse zusammen, die man ihr Trägheitsmoment nennt, und nach bekannten Regeln berechnen kann. Ist die Nadel nicht genau ein regelmässiger Körper, oder trägt sie während sie schwingt, noch sonstigen Zubehör, so bedarf es freilich zur Ausmittelung des Trägheitsmoments noch besonderer Vorkehrungen, welche hier anzugeben zu weitläufig sein würde: jedenfalls sind Mittel dazu in unsrer Gewalt. Ist nun dies Trägheitsmoment bekannt, so kann man aus der beobachteten Schwingungsdauer der Nadel auf das Drehungsmoment zurückschliessen, welches der Erdmagnetismus durch seine Einwirkung auf die magnetischen Flüssigkeiten in der Nadel hervorbringt. Übrigens ist es sehr wohl möglich, dies Drehungsmoment auch durch directe Versuche ohne beobachtete Schwingungsdauer zu bestimmen: ein eigenthümlicher dazu dienender, seit kurzem in der Göttinger Sternwarte aufgestellter Apparat zeigt sich aller nur zu
\par\clearpage
\SourceLeaf{333}\GaussVSourceFolio{327}{R}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent wünschenden Schärfe fähig; allein für den gegenwärtigen Zweck ist es unnöthig, dabei zu verweilen.

Dieses Drehungsmoment, welches der Erdmagnetismus an einer gegebenen Nadel erzeugt, bietet uns nun eine neue Abmessungsart der Stärke der erdmagnetischen Kraft dar, oder genauer zu reden, eine neue Form der vorigen Abmessungsart, vor welcher sie den Vorzug hat, dass der eine Theil der Individualität der Nadel nunmehr abgeschieden ist. Sie bleibt von dieser Individualität nur noch insofern abhängig, als in der Nadel ein stärkerer oder schwächerer Magnetismus entwickelt sein kann, und sobald wir \textit{diesen} auf ein absolutes Maass zurückführen können, wobei das Besondere seines Trägers gar nicht mehr in Frage kommt, wird auch die Stärke des Erdmagnetismus selbst auf ein absolutes Maass zurückgeführt sein, da nur die Zahl, welche das Drehungsmoment ausdrückt, mit der Zahl, welche den Magnetismus der Nadel misst, dividirt zu werden braucht. In der That ist dann der Abmessung des Erdmagnetismus als Einheit eine solche diesem ähnlich gedachte Kraft untergelegt, deren Wirkung auf eine Einheit des Nadel-Magnetismus in einem Drehungsmoment besteht, welches durch den Druck der Gewichtseinheit auf einen Hebelarm von der Länge der Raumeinheit gemessen wird.

Man könnte versucht sein zu glauben, dass die Last, welche eine Magnetnadel zu tragen vermag, als Maassstab für die Stärke des darin entwickelten Magnetismus dienen könne. Allein eine nähere Prüfung ergibt, dass dieses Mittel für unsern Zweck ganz unbrauchbar ist. Die Bestimmung des Tragvermögens ist überhaupt keiner Schärfe fähig, indem wiederholte Versuche sehr verschiedene Resultate dafür geben können: aber, was viel wichtiger ist, dieses Tragvermögen steht mit der Grösse der Entwicklung des Magnetismus in der Nadel, in dem Sinn, wie sie hier zu verstehen ist, nemlich insofern sie das Drehungsmoment bestimmt, in gar keinem nothwendigen Zusammenhange. Bei dem Drehungsmoment kommt der Magnetismus in allen Theilen der Nadel, auf welche der Erdmagnetismus gleichmässig und in parallelen Richtungen wirkt, in Betracht: bei dem Tragvermögen hingegen hauptsächlich der ohnehin durch die Wechselwirkung des Magnetstabs und des angehängten Eisens augenblicklich modificirt werdende Magnetismus in dem der Last zunächst liegenden Ende. Zu dem hier vorliegenden Zweck sind lediglich solche Kraftwirkungen brauchbar, welche der Magnetismus aller Theile der Nadel fast gleichmässig
\par\clearpage
\SourceLeaf{334}\GaussVSourceFolio{328}{L}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent und in fast parallelen Richtungen ausübt, also Wirkungen in beträchtlicher Entfernung.

Eine an einem bestimmten Platze befindliche Magnetnadel übt ihre magnetische Kraft in jedem Punkte des Raumes aus, in einer Stärke und Richtung, die durch die Entfernung und Lage bestimmt werden. In der Nähe ist diese Kraft stark, aber an verschiedenen Stellen sehr ungleich; in grossen Entfernungen zwar schwach, aber dann innerhalb eines mässigen Raumes an Stärke und Richtung fast gleich. Je grösser die Entfernung, desto mehr nähert sich das Gesetz der Kraft einer einfachen Regel, welche die Theorie vollständig angibt: hier dürfen wir uns auf die Betrachtung eines Falles beschränken, der für unsern Zweck hinreicht. In einer horizontalen Fläche sei N~S die festliegende Magnetnadel, deren Kraftäusserung auf eine zweite n~s an einem Faden aufgehängte hier in Frage steht: beide in solcher gegenseitigen Lage, die die Figur hinreichend erklärt.
\begin{center}
\resizebox{.50\textwidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (1000,385);
\begin{pgfinterruptboundingbox}
\draw[line width=2.5bp] (52,65) -- (52,329);
\draw[line width=2.5bp] (672,195) -- (941,192);
\draw[line width=2.3bp] (670,202) .. controls (670,229) and (677,252) .. (690,264);
\draw[line width=2.3bp] (676,255) -- (690,264) -- (685,249);
\draw[line width=2.3bp] (937,182) .. controls (938,158) and (931,139) .. (918,128);
\draw[line width=2.3bp] (923,143) -- (918,128) -- (934,135);
\node[inner sep=0pt,outer sep=0pt] at (52,42) {\scalebox{4.2}{\ensuremath{\mathbf{N}}}};
\node[inner sep=0pt,outer sep=0pt] at (52,352) {\scalebox{4.2}{\ensuremath{\mathbf{S}}}};
\node[inner sep=0pt,outer sep=0pt] at (654,188) {\scalebox{4.2}{\ensuremath{\mathbf{n}}}};
\node[inner sep=0pt,outer sep=0pt] at (954,190) {\scalebox{4.2}{\ensuremath{\mathbf{s}}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}
\end{center}
Die Wirkung der erstern Nadel auf die andere wird dann in einem Bestreben, diese zu drehen, bestehen, und zwar in dem Sinn, den die Pfeile bezeichnen, wenn die Buchstaben N~n gleichnamige Pole, z.~B. die Nordpole bedeuten, mithin S~s die Südpole. Das Drehungsmoment wird ganz auf gleiche Weise durch eine Zahl verständlich gemacht, wie oben bei der Einwirkung des Erdmagnetismus auf eine frei schwebende Nadel. Die Grösse dieses Drehungsmoments hängt aber ab von der Entfernung und von der Stärke des Magnetismus in \textit{beiden} Nadeln, so dass es z.~B. bei gleicher (hinlänglich gross vorausgesetzter) Entfernung sechsmal stärker ausfällt, wenn die eine Nadel einen doppelt, die andere einen dreifach stärkern Magnetismus trüge. Mit der Entfernung hängt aber die Wirkung so zusammen, dass bei doppelter Entfernung die Wirkung nur den achten, bei dreifacher nur den siebenundzwanzigsten Theil ihres Werths bei einfacher Entfernung behält, wobei jedoch zu bemerken ist, dass dieses Gesetz nur für sehr grosse Entfernungen hinlänglich scharf, und auf kleine nicht auszudehnen ist. Da nun alle Entfernungen, nachdem für sie einmal ein Maass als Einheit gewählt ist, durch Zahlen ausgedrückt werden, so wird jenes Gesetz auch so aus-
\par\clearpage
\SourceLeaf{335}\GaussVSourceFolio{329}{R}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent gesprochen werden können, dass das Drehungsmoment mit dem Würfel der Entfernung multiplicirt für sehr grosse Entfernungen immer gleiches Resultat gibt, welches Product man füglich das auf die Entfernungseinheit \textit{reducirte} Drehungsmoment nennen mag, ohne zu vergessen, dass nach der eben gemachten Bemerkung das in der Entfernungseinheit wirklich stattfindende Drehungsmoment, falls jene klein ist, von dem reducirten bedeutend verschieden sein kann. Dies hindert aber durchaus nicht, das reducirte Drehungsmoment zu einem Maassstabe für den Magnetismus der Nadeln zu benutzen, und \textit{den Magnetismus derjenigen Nadel als Einheit zu betrachten, welche einer andern einen eben so grossen Magnetismus tragenden in der bezeichneten Lage ein reducirtes Drehungsmoment ertheilt, welches dem Druck der Gewichtseinheit an einem Hebelarm von der Länge der Entfernungseinheit gleichkommt.} Auf diese Weise haben wir also einen völlig klaren präcisen Begriff für die Abmessung der magnetischen Kraft einer Magnetnadel gewonnen. Eine Nadel von der zweifachen Kraft wird dann einer ihr gleichmagnetisirten ein reducirtes Drehungsmoment $=4$ ertheilen u. s. w., und allgemein wird man, sobald man die Zahl für das reducirte Drehungsmoment kennt, welches eine Nadel einer ihr gleichen ertheilt, in der Quadratwurzel aus jener Zahl das absolute Maass für die Stärke des Magnetismus jeder der beiden Nadeln haben.

Es bleibt also, um die Stärke des Erdmagnetismus auf absolutes Maass zurückführen zu können, nur noch übrig, ein Verfahren anzugeben, wodurch das Drehungsmoment, welches eine Nadel einer ihr gleichen in beträchtlicher Entfernung und in der in der Figur dargestellten Lage ertheilt, mit Schärfe bestimmt werden kann. Bei einer oberflächlichen Erwägung des im Vorhergehenden absichtlich noch bei Seite gesetzten Umstandes, dass es unmöglich ist, diese so sehr schwache Wirkung der Nadel N~S auf die Nadel n~s (welche wir einstweilen genau eben so stark magnetisirt wie N~S voraussetzen wollen) für sich rein zu beobachten, da sich letztere der überall gegenwärtigen und viel stärker wirkenden erdmagnetischen Kraft nicht entziehen lässt, könnte man diese Aufgabe für sehr schwer halten: allein gerade umgekehrt wird durch diesen Umstand selbst eine leichte Lösung gegeben. Nehmen wir an, dass in unserer Figur die gerade Linie von der Mitte der Nadel N~S durch die Nadel n~s mit dem magnetischen Meridian (von Norden nach Süden zu) zusammenfalle, so wird in dieser Lage die erdmagnetische Kraft noch gar nicht auf die Nadel n~s wirken; so wie aber die
\GaussVSourceGathering{42}
\par\clearpage
\SourceLeaf{336}\GaussVSourceFolio{330}{L}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent Drehungskraft, welche N~S auf n~s ausübt, ihr Spiel anfängt, wird n~s von ihrer ersten Lage abgelenkt werden, und in Bewegung kommen; allein je mehr sie sich in Folge dieser Bewegung von der ersten Richtung entfernt, desto stärker strebt der Erdmagnetismus, sie dahin zurückzuführen. Die Nadel macht also Schwingungen, deren Mitte aber nicht mehr die Lage im magnetischen Meridian selbst, sondern eine dagegen mehr oder weniger geneigte ist. Diese Mitte ist zugleich die Gleichgewichtslage von der Nadel n~s, welche sie annimmt, wenn die Schwingungen zur Ruhe gekommen sind. Offenbar ist ihre Richtung nichts anderes, als das Resultat der Zusammensetzung der beiden Kräfte, welche an dem Platz der Nadel n~s der Erdmagnetismus und der Magnetismus der Nadel N~S ausüben, und die unsern Voraussetzungen zufolge um einen rechten Winkel verschiedene Richtungen haben. Nach bekannten Lehren der Statik ist also das Verhältniss der Stärke dieser Kräfte, welches zugleich das Verhältniss der durch sie erzeugten Drehungsmomente ist, aus dem Ablenkungswinkel bestimmbar, d. i. aus der Ungleichheit der beiden Ruhelagen von n~s, einmal wenn beide Kräfte wirken, zweitens wenn N~S ganz entfernt ist. Hier bietet sich nun aber noch eine wichtige Bemerkung dar. Nemlich der Ablenkungswinkel der Nadel n~s ist von der Stärke ihrer Magnetisirung ganz unabhängig, da bei verstärkter Magnetisirung offenbar \textit{beide} Drehungsmomente in gleichem Verhältniss wachsen. Wir werden dadurch der sonst allerdings schwer zu erfüllenden Bedingung, dass n~s einen eben so starken Magnetismus trage, wie N~S, ganz enthoben.

Es reducirt sich also die Bestimmung der Intensität des Erdmagnetismus auf zwei Hauptgeschäfte.

I.\quad Man beobachtet die Schwingungsdauer einer Nadel N~S, und berechnet daraus das Drehungsmoment, welches der Erdmagnetismus auf diese Nadel ausübt.

II.\quad Man hängt eine zweite Nadel n~s auf, beobachtet ihre Einstellung zuerst unter dem reinen Einfluss des Erdmagnetismus, und nachher, indem N~S in beträchtlicher Entfernung, so wie es die Figur zeigt, aufgelegt ist. Aus dem Unterschied beider Stellungen oder der Ablenkung, berechnet man, welch ein Bruchtheil die Kraft der Nadel N~S von der erdmagnetischen Kraft in der gewählten Entfernung ist; ein eben so grosser Bruchtheil von dem in I. gefundenen Drehungsmoment lehrt uns das Drehungsmoment kennen, welches in jener Entfernung die Nadel N~S einer ihr gleichen ertheilen würde; dies Resultat mit dem
\par\clearpage
\SourceLeaf{337}\GaussVSourceFolio{331}{R}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent Würfel der Entfernung multiplicirt, gibt das reducirte Drehungsmoment; die Quadratwurzel daraus die Kraft der Nadel N~S im absoluten Maasse; endlich die in I. gefundene Zahl mit dieser Quadratwurzel dividirt, gibt die Zahl für das absolute Maass des Erdmagnetismus.

Ohne mathematische Zeichen zu gebrauchen, schien diese Darstellung der Möglichkeit, die Stärke des Erdmagnetismus durch eine Zahl auszudrücken, die von der Individualität der benutzten Magnetnadeln völlig unabhängig ist, am leichtesten verständlich: bei der wirklichen Anwendung erscheint einiges in einer etwas verschiedenen Gestalt, die aber für das Wesen der Methode gleichgültig ist, auch sind dann noch manche Nebenumstände zu berücksichtigen. Nur über ein paar Umstände wollen wir hier noch einiges beifügen.

Man hat gesehen, dass die den Abmessungen untergelegten Einheiten nur in einer Entfernungseinheit und einer Gewichtseinheit bestanden. Man muss aber nicht übersehen, dass eine Gewichtsgrösse, z.~B. ein Gramm, hier nicht das Quantum ponderabler Materie bedeutete, welches diesen Namen führt, und welches überall dasselbe ist, sondern den Druck, welches dieses Quantum Materie unter dem Einfluss der Schwerkraft an dem Beobachtungsorte ausübt. Diese Schwerkraft ist aber bekanntlich an verschiedenen Orten nicht ganz gleich, und wenn wir daher den Druck eines Gramms als Gewichtseinheit wählen, so würde nach aller Strenge die Intensität des Erdmagnetismus an verschiedenen Orten nicht mit gleichem Maasse gemessen werden. Bei der grossen Schärfe, deren die Messungen gegenwärtig fähig sind, ist es billig, diesen Unterschied nicht zu vernachlässigen. Am natürlichsten ist es, ihn dadurch zu berücksichtigen, dass man die Schwerkraft selbst auf ein absolutes Maass zurückführt, indem man als ihr Maass die doppelte Fallhöhe in der gewählten Zeiteinheit, z.~B. in einer Secunde, annimmt, und den Druck durch das Produkt der Masse in die Zahl, die die Schwerkraft misst, ausdrückt. Man übersieht leicht, dass auf diese Weise andere Zahlen sowohl für die Kraft der angewandten Magnetnadel, als für die erdmagnetische Kraft hervorgehen\HistoricalNote{337}, deren Grundlagen anstatt der vorigen zwei Einheiten jetzt drei sein werden, eine Entfernungseinheit, eine Zeiteinheit und eine Masseneinheit.

\GaussVSourceGathering{42\textsuperscript{*}}
\par\clearpage
\SourceLeaf{338}\GaussVSourceFolio{332}{L}{ERDMAGNETISMUS UND MAGNETOMETER.}
Eine Hauptschwierigkeit bei Anwendung der Methode liegt noch darin, dass das obenangeführte Gesetz (die verkehrte Proportionalität der Wirkung einer Magnetnadel zu dem Würfel der Entfernung) in zulänglicher Schärfe nur für sehr grosse Entfernungen gültig ist, in welchen die Wirkungen zu klein sind, um unmittelbar mit Schärfe beobachtet werden zu können. In mässigen Entfernungen machen sich die Abweichungen von dem Gesetze schon sehr merklich: allein die Theorie lehrt, dass in diesen Abweichungen selbst wiederum Gesetzmässigkeit Statt findet, und die Mathematik gibt Mittel an die Hand, durch Combination \textit{mehrerer} in mässigen aber ungleichen Entfernungen gemachter Versuche diese Abweichungen zu erkennen, und so gut wie ganz zu eliminiren.

Immer aber dürfen, wenn diese Elimination zulässig sein soll, die Versuche nicht bei zu kleinen Entfernungen angestellt werden: die Wirkungen bleiben daher allemal vergleichungsweise nur kleine, zu deren scharfer Abmessung die früher gebräuchlichen Mittel bei weitem nicht zureichten. Gerade dieses Bedürfniss hat die Darstellung eines neuen Apparats veranlasst, der wohl am schicklichsten mit dem Namen \textit{Magnetometer} bezeichnet werden kann, da er dazu dient, alle Grössenbestimmungen sowohl in Beziehung auf die magnetische Kraft der Nadeln, als in Beziehung auf den Erdmagnetismus, wenigstens den horizontalen Theil desselben, mit einer Genauigkeit auszuführen, die der Schärfe der feinsten astronomischen Beobachtungen gleich kommt. Man bestimmt damit die Richtung des Erdmagnetismus auf eine oder ein paar Bogensecunden genau; man beobachtet Anfang und Ende einer Schwingung auf einige Hunderttheile einer Zeitsecunde sicher, also schärfer, als die Antritte der Sterne an den Fäden eines Passagen-Instruments.

Anstatt eine bereits anderwärts gegebene Beschreibung des ohnehin jetzt schon vielverbreiteten Magnetometers zu wiederholen, beschränken wir uns hier nur darauf, einige der Eigenthümlichkeiten dieses Apparats bemerklich zu machen.

Die Stellung der an einem Faden oder einem feinen Draht aufgehängten Magnetnadel und die Veränderung dieser Stellung werden nicht, wie sonst, an der Magnetnadel selbst beobachtet, sondern an dem Spiegelbilde einer in kleine Theile getheilten Scale. Der Spiegel ist an der Magnetnadel fest, also mit derselben beweglich; die Scale hingegen ist in einer beträchtlichen Entfernung davon (15 Fuss bei den Magnetometern in Göttingen) horizontal befestigt, und hinter der Scale und etwas höher befindet sich das gegen die Mitte des Spiegels ge-
\par\clearpage
\SourceLeaf{339}\GaussVSourceFolio{333}{R}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent richtete Fernrohr, durch welches man das 30 Fuss entfernte Spiegelbild der Scale oder eines Stücks derselben sieht. Offenbar ist nun jede Veränderung der Stellung der Magnetnadel mit einer verhältnissmässigen Veränderung des Orts des Spiegelbildes verbunden, und man übersieht leicht, wie sehr die Feinheit der Beobachtung auf diese Weise gewinnt: in der That sind, wenn die Nadel einen Fuss lang ist (und grössere hat man sonst fast niemals angewandt), die Bewegungen ihrer Enden nur ein sechzigstel so gross, wie die Bewegungen des Spiegelbildes. Der Vortheil, welchen ausserdem die grosse Entfernung des Beobachters von der Magnetnadel bei der neuen Methode gewährt, ist von selbst einleuchtend, da bei der ehemaligen Art die unmittelbare Nähe des Beobachters, so wie auch der zu nächtlichen Beobachtungen nothwendigen Beleuchtungslampe mancherlei Störungen der Nadel erregen konnte.

In dem Magnetometer werden als Magnetnadeln grosse schwere Stäbe angewandt, mit so offenbarem Gewinn für die Schärfe der Beobachtungen, dass man sich jetzt nur mit Verwunderung der äusserst kleinen Nadeln erinnert, die man vordem zu den meisten magnetischen Beobachtungen zu gebrauchen pflegte. Bei der ersten Ausführung des Magnetometers wurden Stäbe von einem Pfund Gewicht angewandt; in dem magnetischen Observatorium zu Göttingen ist ein vier Pfund schwerer Stab aufgehängt, und ähnliche Stärke haben die Nadeln der meisten für andere Örter seitdem ausgeführten Apparate; das Magnetometer in der Göttinger Sternwarte hat einen fünfundzwanzig Pfund schweren Magnetstab. Je schwerer ein Magnetstab ist, desto weniger wird er von zufälligen Störungen, kleinen Luftbewegungen u.~dergl. afficirt, desto reiner stellen also seine Bewegungen den Stand der auf ihn wirkenden magnetischen Kräfte dar. Allein man darf ja nicht vergessen, dass schwere Stäbe diesen hohen Vorrang vor leichten nur dann behaupten, wenn sie auch kräftig magnetisirt sind, und dass sie ohne diese unerlässliche Bedingung nur einem Kinde in schwerer Männerrüstung gleichen würden.

Bei der Beobachtung von Schwingungszeiten bieten die schweren Stäbe noch einige besondere ungemein schätzbare Vortheile dar, namentlich dass die Dauer einer Schwingung eine beträchtliche Zeit einnimmt, und dass die Grösse des Schwingungsbogens sich sehr langsam vermindert. Die kleinen Nadeln von weniger als einem halben Loth Gewicht, deren man sich ehedem zu solchen Zwecken bediente, haben in unsern Gegenden eine Schwingungsdauer von drei bis
\par\clearpage
\SourceLeaf{340}\GaussVSourceFolio{334}{L}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent vier Secunden; hatte man eine Beobachtung mit Schwingungsbögen von sechzig Grad angefangen, so waren diese nach einer Viertelstunde schon so klein geworden, dass man aufhören musste, und die Schwingungen selbst musste man einzeln zählen. Die vierpfündigen gut magnetisirten Stäbe machen eine Schwingung in zwanzig, der grosse fünfundzwanzigpfündige Stab eine in zweiundvierzig Secunden; fängt man auch mit Schwingungen an, die nur wenige Grade betragen, so bleiben diese doch nach vielen Stunden noch immer gross genug für die feinsten Beobachtungen. Die Beobachtung von einer oder von einigen wenigen Schwingungen gibt die Dauer immer schon mit so vieler Schärfe, dass man nachher sich entfernen kann, und nur von Zeit zu Zeit wieder einige Aufzeichnungen zu machen braucht, wobei man über die Anzahl der Schwingungen, welche die, wie eine astronomische Uhr die Zeit gleichmässig theilende, Nadel inzwischen vollendet hat, gar nicht ungewiss bleibt. Öfters hat man in der Beobachtung der Schwingungen der fünfundzwanzigpfündigen Nadel der Göttinger Sternwarte eine Unterbrechung von acht und mehrern Stunden eintreten lassen, ohne dass die Ausmittelung der Anzahl der inzwischen vollendeten Schwingungen einer Ungewissheit ausgesetzt geblieben wäre.

Eine Hauptbestimmung des Magnetometers ist die Verfolgung des Ganges der magnetischen Declination. Jedermann weiss, dass diese jetzt in ganz Europa westlich ist, und vor zweihundert Jahren östlich war. Sie ist also von Jahr zu Jahr sich anhäufenden Veränderungen unterworfen: aber sie ist auch während eines Jahres nach den Jahreszeiten ungleich; sie ist nicht einen Tag wie den andern, ja sie wechselt an einem Tage von einer Stunde zur andern. Diese sogenannten stündlichen Änderungen (die aber an feinen Apparaten schon von einer Minute zur andern, ja oft schon in kürzern Zeitfristen merklich werden) verdienen nun eine besondere Aufmerksamkeit, und eignen sich auch ganz vorzüglich zu einem eben so angenehmen als nützlichen Geschäft solcher Besitzer von Magnetometern, denen für absolute Messungen der Declination und Intensität ein angemessenes Local oder die sonstigen Zurüstungen fehlen. Bei diesen stündlichen Veränderungen der Declination hat man die regelmässigen Bewegungen von den unregelmässigen zu unterscheiden. Erstere richten sich nach der Tageszeit, und es leidet keinen Zweifel, dass der Einfluss der Sonne, wahrscheinlich insofern sie die Erde erwärmt, die Ursache davon ist. Im Allgemeinen besteht für Europa ihr Verlauf darin, dass die Nadel des Morgens, etwa um 7 oder 8 Uhr, am
\par\clearpage
\SourceLeaf{341}\GaussVSourceFolio{335}{R}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent meisten östlich steht, oder die westliche Abweichung am kleinsten ist, dann während der Vormittagsstunden beständig zunimmt, und Nachmittags etwa um 1 oder 2 Uhr ihren grössten Stand erreicht, von welchem sie dann allmählig wieder zurückgeht, und nach Einbruch der Nacht beinahe, oder am andern Morgen ganz, ihren vorigen Stand wieder erreicht. Im hohen Sommer beträgt diese Bewegung in unsern Gegenden etwa einen Viertelsgrad oder etwas darüber; um die Zeit des kürzesten Tages kaum halb so viel. Diese regelmässigen Bewegungen folgen mithin der Stunde jedes Orts, und treten also an dem östlicher liegenden Orte wirklich früher ein, als an dem westlichern. Allein in dieselben mischen sich unregelmässige Bewegungen so sehr oft, dass vielleicht niemals jene ganz rein erscheinen: gar nicht selten sind solche unregelmässige Bewegungen, die während einer Stunde oder in noch kleinern Zeiträumen die gewöhnlichen regelmässigen des ganzen Tages weit überflügeln. Schon vor beinahe hundert Jahren hatte \textsc{Hiorter} in Upsala die Bemerkung gemacht, dass mit Nordlichtern gleichzeitig beträchtliche Bewegungen der Magnetnadel einzutreten pflegen: seitdem ist diese Erfahrung vielfach bestätigt, und man kann nicht zweifeln, dass, wenn auch nicht die Nordlichter die Ursachen der Bewegungen der Magnetnadel selbst sind, doch diejenigen (unbekannten) Ursachen, welche die Nordlichter hervorbringen, zugleich auch auf die Magnetnadel wirken, oder den Erdmagnetismus modificiren. \textsc{Arago}, ein fleissiger Beobachter der Magnetnadel, fand fast immer in Paris starke Bewegungen derselben an solchen Tagen, wo in nördlichen Gegenden Nordlichter bemerkt wurden, woraus man schliessen konnte, dass die dabei thätigen Kräfte ihre Wirkungen in grosse Entfernungen verbreiten. Helleres Licht über diese interessante Erscheinung konnte nur von verabredeten gleichzeitigen Beobachtungen an vielen von einander entfernten Orten erwartet werden, und Hr. \textsc{von Humboldt} hat seinen vielen Verdiensten um die Lehre vom Erdmagnetismus auch das beigefügt, dass er zuerst schon vor mehrern Jahren eine solche Verabredung unter den Besitzern \textsc{Gambey}scher Nadeln eingeleitet hat, wodurch jene Bemerkung schon öfters auffallend bestätigt ist.

Die Einführung der Magnetometer gab nun Gelegenheit, diese Erscheinungen mit grösster Leichtigkeit und Schärfe zu verfolgen. Schon im Laufe des Jahrs 1834 sind an vielen Orten mit ähnlichen Apparaten eine Menge gleichzeitiger Beobachtungen an verabredeten Tagen gemacht, woraus sich ergeben hat, dass nicht bloss solche grosse Bewegungen, wie die vorhin erwähnten, sondern
\clearpage
\endgroup
\clearpage
\expandafter\def\csname HistoricalNoteText349\endcsname{Es wird hier stillschweigend der Fall vorausgesetzt, wo die passive Nadel anfangs in Ruhe oder sehr gelinder Bewegung ist; träfe aber der Anfang der Induction die passive Nadel schon schwingend an, so kann, nach Maassgabe der Stellen der Schwingungsperioden beider Nadeln zur Zeit des Anfangs, auch zuerst eine stetige Abnahme des Schwingungsbogens eintreten, und erst wenn dieser dadurch gleichsam absorbirt ist, wird dann die stetige Zunahme erfolgen.}
\par\clearpage
\SourceLeaf{342}\GaussVSourceFolio{336}{L}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent selbst ganz kleine mit allen ihren in den kürzesten Zeitfristen wechselnden Nuancen, selbst an weit von einander. entlegenen Orten, eine ganz bewundernswürdige. Harmonie zeigen. Es sind davon schon mehrere Proben in graphischen Darstellungen bekannt gemacht, von welchen wir hier nur die am 5. und 6. November in Copenhagen und Mailand während 44 Stunden ununterbrochen verfolgten Beobachtungen, und die in zwei Abendstunden des 1. April 1835 in Copenhagen, Altona, Göttingen, Leipzig und Rom angestellten erwähnen wollen. Diesem Vereine zu magnetischen Beobachtungen, an jährlich sechs im Voraus festgesetzten Terminen, schliessen sich schon immer mehr Theilnehmer an; binnen Jahresfrist wird er schon in den entferntesten Theilen des russischen Reichs Mitarbeiter haben. Es steht zu erwarten, dass solche vereinte Bestrebungen uns in Zukunft nähere Aufschlüsse über die räthselhaften Kräfte geben werden, deren Wirkungen sich in gleichem Augenblick über den halben Durchschnitt von Europa verbreiten.

Wir haben hier von dem reichen Stoff, welchen die an dem Magnetometer zu beobachtenden und zu messenden reinmagnetischen Erscheinungen darbieten, nur Einiges ausheben können; jener Apparat ist aber zugleich ein eben so nützliches Werkzeug für die electro-magnetischen Phänomene. Die glänzenden Entdeckungen \textsc{Oersted}'s und \textsc{Faraday}'s haben der Naturforschung eine neue Welt geöffnet, deren Zaubergärten uns mit Bewunderung erfüllen; unterwürfig machen können wir uns diese reichen Gebiete nur unter Führung der Messkunst.

Das erste Erforderniss ist ein Mittel, die Stärke eines galvanischen Stroms durch seine electro-magnetische Wirkung mit Leichtigkeit und Schärfe zu messen. Man bedient sich dazu einer Vorrichtung, die man einen Multiplicator nennt. Es ist dies ein Metalldraht, der in zahlreichen Umwindungen um einen vierseitigen Rahmen geführt, und in die galvanische Kette so gebracht ist, dass er selbst einen Theil des Leitungsdrahts ausmacht. Die einzelnen Windungen dürfen einander nicht metallisch berühren, was man gewöhnlich dadurch verhütet, dass man zu dem Multiplicatordraht solchen anwendet, der mit Seide übersponnen ist. Die einzelnen Umwindungen können hier als unter sich parallele Vierecke betrachtet werden; beim Gebrauch ist der Multiplicator so gestellt, dass die Ebene dieser Vierecke vertical, und nach der verschiedenen Anwendungsart entweder im magnetischen Meridian, oder rechtwinklig dagegen steht. Im innern offenen Raume des Multiplicators befindet sich eine an einem Faden frei
\par\clearpage
\SourceLeaf{343}\GaussVSourceFolio{337}{R}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent schwebende Magnetnadel, deren Stellung oder Bewegung bloss vom Erdmagnetismus geregelt wird, so lange den Multiplicatordraht noch kein galvanischer Strom durchläuft. Sobald aber die Kette geschlossen ist, übt der den Multiplicatordraht durchlaufende Strom auf die Nadel eine Kraft aus, deren Richtung immer rechtwinklig gegen die Fläche des Multiplicators ist; der Sinn dieser Richtung ist aber in Beziehung auf die beiden Pole der Nadel entgegengesetzt. In dem erstern der beiden vorhin unterschiedenen Fälle zeigt sich daher die Wirkung der Kraft in einer Ablenkung der Nadel vom magnetischen Meridian, deren Grösse als Maass der Stärke des Stroms betrachtet werden kann, wenigstens davon abhängt. Man hat bisher immer nur äusserst leichte Nadeln angewandt, wobei man zwar grosse Ablenkungen erhielt, die jedoch auf dem angebrachten eingetheilten Kreise sich nur gröblich messen liessen. Eine etwas grössere Genauigkeit kann man durch die zweite von \textsc{Fechner} angewandte Einrichtung erhalten, wo die Richtung der von dem galvanischen Strom ausgeübten Kraft in dem magnetischen Meridian selbst liegt, und folglich ihre Wirkung (je nach der Richtung des Stromes im Draht) entweder den Erdmagnetismus verstärkt, oder verringert, und wodurch also die Schwingungsdauer der Nadel entweder kürzer oder länger wird, als sie unter dem reinen Einfluss des Erdmagnetismus war. Dieses Verfahren hat indess, abgesehen davon, dass die Schärfe noch immer lange nicht so gross ist, als man wünschen muss, das Unangenehme, dass es, da man zur Bestimmung der Schwingungsdauer eine beträchtliche Anzahl von Schwingungen zu beobachten hat, sehr mühsam wird, und, insofern die Stromstärke während der Dauer eines Versuches veränderlich ist, nur eine Art Mittelwerth angibt; zur Messung der Stärke solcher Ströme, die, wie die durch die sogenannte Induction hervorgebrachten (von denen später noch die Rede sein wird), nur wenige Augenblicke dauern, ist diese Methode gar nicht anzuwenden.

Man kann nun aber leicht das Magnetometer zu einem eben so bequemen, als scharfen Galvanometer einrichten, wenn man es mit einem Multiplicator verbindet, dessen Ebene, wie bei der ersten vorhin erwähnten Einrichtung, im magnetischen Meridian ist. Da in dem Magnetometer immer grosse Stäbe angewandt werden, so ist sowohl die innere Weite des Multiplicators, als seine Drahtlänge viel grösser, als bei den sonst gebräuchlichen Multiplicatoren. Der erstere Umstand trägt dazu bei, die Einwirkung des galvanischen Stroms auf die Nadel, der andere hingegen, die Intensität des galvanischen Stroms selbst schwächer zu
\par\GaussVSourceGathering{43}
\par\clearpage
\SourceLeaf{344}\GaussVSourceFolio{338}{L}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent machen; aus beiden Ursachen finden daher im Allgemeinen keine so grosse Ablenkungen der Magnetnadel Statt, wie bei den andern Galvanometern. Dagegen aber kann man hier die Grösse der mässigen Ablenkung mit äusserster Schärfe messen. Das Magnetometer der Göttinger Sternwarte hat einen Multiplicator von 270, das des magnetischen Observatorium einen von 200 Umwindungen; die Drahtlänge des erstern ist 2700, die des andern 1100 Fuss; beide hängen durch eine 450 Fuss lange Drahtverbindung unter sich, und durch eine 6000 Fuss lange, noch mit einem Paar ähnlicher, obwohl etwas kleinerer Apparate, in dem eine Viertelstunde davon entfernten physikalischen Kabinet zusammen, so dass ein galvanischer durch diese ganze bisher in ihrer Art einzige Kette getriebener Strom eine Drahtlänge von fast einer halben Meile zu durchlaufen hat. Und doch bewegt ein solcher Strom, nur von einem kleinen Plattenpaar mit blossem Brunnenwasser erregt, in allen vier Apparaten die Magnetnadeln zu Ausschlägen von vielen hundert Scalentheilen; der Strom durchläuft diese Strecke in einer ganz unmessbar kleinen Zeit, so dass durch Beobachtung des Anfangs der Bewegung der Magnetnadeln die Uhren an den vier Plätzen schärfer als durch irgend ein anderes Mittel mit einander verglichen werden können. Durch eine Vorrichtung. die man einen Commutator oder Gyrotrop nennt, kann man die Richtung des Stroms augenblicklich in die entgegengesetzte verwandeln, oder auch den Strom selbst unterbrechen, was dann auf die Bewegung der Nadeln einen entsprechenden Einfluss hat. Man ist durch diese Vorrichtungen über die Bewegungen so sehr Herr, dass man sich ihrer zu telegraphischen Zeichen bedienen kann, die ganz unabhängig von Tageszeit und Witterung in verschlossenem Zimmer gegeben, und eben so empfangen werden. Öftere Versuche, ganze Wörter und kleine Phrasen auf diese Weise zu signalisiren, haben den vollkommensten Erfolg gehabt. Was hier nur ein interessanter physicalischer Versuch ist, liesse sich, wie man mit Zuversicht voraussagen kann, bei einer Ausführung in noch viel grösserem Maassstabe, und unter Anwendung starker galvanischer Säulen oder sonstiger electrometrischer Kräfte, starker Multiplicatoren und starker Leitungsdrähte zu telegraphischen Verbindungen auf zehn, zwanzig und mehrere Meilen in einem Schlage, benutzen. Es ist Hoffnung, dass schon in Kurzem ein ähnlicher Versuch auf mehrere Meilen Entfernung durch einen eifrigen und kenntnissvollen Freund der Naturwissenschaften ausgeführt werden wird. Könnte man, unbeschadet anderer zu nehmender Rücksichten, die einzelnen Schienen der Eisenbahnen sicher
\par\clearpage
\SourceLeaf{345}\GaussVSourceFolio{339}{R}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent und leicht metallisch verbinden, so würden diese mit Vortheil anstatt der Leitungsdrähte dienen können. Überhaupt scheint einer Erstreckung der electro-magnetischen Telegraphie, selbst auf ungeheure Entfernungen, nichts im Wege zu stehen, als der Anwachs der Kosten, da grössere von dem galvanischen Strom ohne Zwischenstation zu durchlaufende Strecken zugleich dickere Leitungsdrähte erfordern.

Wir haben oben \textsc{Faraday} neben \textsc{Oersted} genannt; beider Entdeckungen haben in der Naturwissenschaft Epoche gemacht; sie sind auf das engste mit einander verbunden, ja die eine ist, wie an einem andern Orte näher nachgewiesen werden soll, als das vollkommene Seitenstück der andern zu betrachten. \textsc{Oersted} entdeckte die Einwirkung eines schon bestehenden galvanischen Stromes auf die magnetischen Stoffe; \textsc{Faraday} fand, dass, indem die magnetischen Stoffe sich neben einem zur Leitung eines galvanischen Stromes fähigen Körper bewegen, in diesem ein solcher Strom hervorgebracht wird, der aber nur so lange dauert, wie eben jene Bewegung der magnetischen Stoffe. Ohne in die genauern Bedingungen hier einzugehen, wollen wir nur bemerken, dass gleiche Bewegungen der beiden entgegengesetzten magnetischen Flüssigkeiten entgegengesetzte galvanische Ströme erzeugen, also ihre Wirkungen sich selbst neutralisiren, wenn jene gleichzeitig sind. Daher bringt die Bewegung eines Trägers der magnetischen Flüssigkeiten, in welchem sie noch nicht geschieden sind, des Eisens oder des nicht magnetisirten Stahls, keinen galvanischen Strom im benachbarten Metall hervor, wohl aber der Act der Scheidung selbst, wenn z.~B. weiches Eisen durch plötzliches Anfügen an die Pole eines Hufeisenmagnets, oder durch irgend ein anderes Mittel plötzlich magnetisch gemacht wird; und eben so muss wieder das plötzliche Abreissen, nach welchem die im Eisen getrennt gewesenen magnetischen Flüssigkeiten sich wieder vereinigen, einen galvanischen Strom von der der vorigen entgegengesetzten Richtung hervorbringen. Die auf diese Weise erzeugten galvanischen Ströme sind (wie der Act der Scheidung oder Wiedervereinigung der magnetischen Flüssigkeiten selbst) von äusserst kurzer Dauer, aber, wenn man die übrigen Umstände zweckmässig anordnet, von grosser Intensität, so dass man dadurch Funken und andere mit starken galvanischen Strömen verbundene Erscheinungen hervorgebracht hat, welche das Erstaunen der Liebhaber der Physik erregen. Eine andere Art, den magnetischen Flüssigkeiten ungleiche Bewegungen zu ertheilen (was immer die Bedingung dieser Stromerregungsart bleibt),
\par\GaussVSourceGathering{43\textsuperscript{*}}
\par\clearpage
\SourceLeaf{346}\GaussVSourceFolio{340}{L}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent besteht aber darin, dass man solche Träger derselben, in welchem sie schon geschieden sind (einen Magnetstab, oder eine Verbindung mehrerer), entweder selbst auf eine zweckmässige Art relativ gegen einen nahen Leiter bewegt, oder auch, was in der Wirkung ganz einerlei ist, jene Träger ruhen lässt, und den Leiter, der den Strom empfangen soll, bewegt.

Wesentlich sind diese beiden Arten von Stromerregung (Induction) gar nicht verschieden; die zweite ist aber allein brauchbar für solche Versuche, bei welchen es um genaue Kenntniss der Grössenverhältnisse zu thun ist. Man kann sich dazu eines sehr einfachen Mittels bedienen.

Eben so wie man zur Verstärkung des von \textsc{Oersted} entdeckten Einflusses des galvanischen Stroms auf die Magnetnadel einen zu zahlreichen Windungen geformten Leitungsdraht (Multiplicator) anwendet, verstärkt man den Strom, welchen die relative Ortsveränderung des den Strom empfangenden Drahts gegen den Magnet erzeugt, dadurch, dass viele Theile des Drahts auf gleiche Weise afficirt werden. Eine dazu dienende Vorrichtung kann man einen Inductions-Multiplicator, oder schlechthin einen Inductor nennen. Ein solcher bei dem Apparat der Göttinger Sternwarte gebrauchter Inductor besteht in einer cylindrischen Rolle, im Lichten beinahe vier Zoll weit, um deren äussere Fläche ein mit Seide übersponnener Kupferdraht 3537 mal (in einer Länge von etwa 3600 Fuss) gewunden ist, dessen Enden mit der Kette in Verbindung gebracht sind. Zwei starke Magnetstäbe, jeder von 25 Pfund, sind zu Einem kräftigen Magnet verbunden. Das blosse Aufschieben der Rolle auf diesen Magnet bis zu dessen Mitte bewirkt in dem Draht und der ganzen damit verbundenen Kette, mithin auch in den verschiedenen Multiplicatoren, welche Theile davon ausmachen, einen kräftigen galvanischen Strom, welcher also entsprechende Bewegungen in denjenigen Magnetnadeln hervorbringt, welche sich in den betreffenden Multiplicatoren befinden, und dessen Stärke durch die Magnetometer scharf gemessen wird. Der Strom dauert immer nur so lange, wie die Bewegung der Inductionsrolle. Das Wiederabziehen, und eben so das Verkehrt-Wiederaufschieben, bewirkt einen dem vorigen entgegengesetzten Strom; vermittelst der in der Kette befindlichen Commutatoren hat man in seiner Gewalt, dem Strom in den Multiplicatoren jedesmal eine beliebige Richtung zu geben. Es ist hiebei ein höchst wichtiger Umstand, dass, obgleich die Stärke des Stroms von der Geschwindigkeit der Bewegung der Rolle abhängt, dennoch (weil die \textit{Dauer} desto kürzer ist, je schneller man mit
\par\clearpage
\SourceLeaf{347}\GaussVSourceFolio{341}{R}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent der Operation zu Ende kommt) die Gesammtwirkung auf die Bewegung der Magnetnadeln in den Multiplicatoren von der Schnelligkeit der Bewegung fast ganz unabhängig bleibt, insofern diese in einer oder ein paar Secunden vollendet wird. Beim Gebrauch lässt man gewöhnlich auf ein Abziehen der Inductionsrolle ein verkehrtes Wiederaufschieben unmittelbar folgen, was zusammen ein Wechsel heissen kann. Die Wirkung eines solchen Wechsels, auch wenn der Strom durch die ganze jetzt fast 15000 Fuss lange Kette getrieben wird, ist so stark, dass die betreffenden Magnetnadeln Bewegungen dadurch erhalten, die viele hundert Scalentheile betragen. Man kann aber in kurzer Zeit sehr viele solche Wechsel eintreten lassen, die vermöge entsprechenden Spiels des Commutators alle einander verstärken, und die Magnetnadeln der Magnetometer in so grosse Bewegungen wie man will, versetzen. Die Erfahrung zeigt bei solchen Versuchen eine Übereinstimmung in den quantitativen Verhältnissen, die nichts zu wünschen übrig lässt, und die Erforschung der Gesetze dieser so höchst interessanten Naturphänomene eben so sehr befestigt als erleichtert hat.

Diese Gesetze, zu deren Entwicklung hier nicht der Ort ist, bestätigen sich überall so vollkommen, dass man den Erfolg von Versuchen, sobald man die Umstände, von welchen sie abhängen, nach ihren Grössenverhältnissen kennt, so sicher im Voraus bestimmen kann, wie die Erscheinungen am Sternenhimmel. Einen solchen Versuch, der zu den auffallendsten im Gebiet des Electromagnetismus gehört, wollen wir hier noch anführen.

Eben so gut, wie durch die relative Bewegung der Inductionsrolle gegen den Hülfsmagnet. in dem Draht der erstern, wenn er eine wo immer geschlossene Kette bildet, ein galvanischer Strom hervorgerufen wird, ist auch, jenen Inductor ganz bei Seite gesetzt, die Schwingungsbewegung einer Magnetnadel in ihrem Multiplicator, sobald dieser eine geschlossene Kette darstellt, oder einen Theil davon ausmacht, von einem galvanischen Strome in dieser begleitet, nur ist dieser den Umständen nach viel schwächer als jener. Betrachten wir z. B. den fünfundzwanzigpfündigen Magnetstab des Magnetometers der Göttinger Sternwarte als schwingend, so ist der durch \textit{seine} Inductionswirkung erzeugte Strom schwächer, als der am Inductor hervorgebrachte, erstlich weil in jenem Fall nur Ein Magnetstab wirksam ist, im andern zwei von derselben Grösse; zweitens weil der jenen Strom empfangende Multiplicatordraht nur 270 Umwindungen bildet, der Inductordraht aber 3537; drittens weil die Windungen des letztern viel
\par\clearpage
\SourceLeaf{348}\GaussVSourceFolio{342}{L}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent enger sind, als die des erstern; viertens wegen der äusserst langsamen Schwingungsbewegung der Magnetometernadel, da theils der schmale, den Stab einschliessende Kasten nur Schwingungen von mässiger Grösse verstattet, theils jede Schwingung eine so lange Zeit erfordert. Wie schwach aber auch der erstere Strom, verglichen mit dem andern, ist, so tritt doch seine Existenz sehr bestimmt hervor. Er muss nemlich, gleich jedem andern, wie immer erzeugten, den Multiplicator durchlaufenden Strom, auf die im Multiplicator befindliche Nadel wirken, und diese Rückwirkung zeigt sich, ganz der Theorie gemäss, darin, dass der Schwingungsbogen viel rascher abnimmt, als bloss vermöge des Widerstandes der Luft, oder wenn gar kein Strom da ist, geschehen würde, gleichsam, als schwänge die Nadel in einer vielfach dichtern Flüssigkeit, als die Luft ist. Dies bestätigt die Erfahrung vollkommen. Ja diese allmählige Lähmung der Bewegung (wenn wir uns des Ausdrucks bedienen dürfen) ist am stärksten, wenn die Kette gleich hinter dem Multiplicator abgeschlossen, weniger stark, wenn eine grössere Drahtlänge noch mit in die Kette gebracht ist, am geringsten, wenn die ganze 15000 Fuss betragende Drahtlänge Eine Kette bildet, aber auch dann noch immer sehr beträchtlich; sobald aber die Kette wo immer geöffnet ist, fällt \textit{dieser} Einfluss ganz weg, und die Abnahme der Grösse des Schwingungsbogens reducirt sich sogleich auf den geringen Betrag, der hauptsächlich dem Widerstande der Luft zuzuschreiben ist, und auch dann noch bleibt, wenn man den Multiplicator ganz weggenommen hat. Übrigens ist diese Rückwirkung des galvanischen Stroms auf die Nadel, durch deren Schwingung er selbst erzeugt wird, auch schon bei kleinern Nadeln sehr bestimmt zu bemerken, wenn nur der sie eng umgebende Multiplicator viele Umwindungen, oder auch, wenn nur bei weniger Umwindungen der Draht eine beträchtliche Stärke hat, vorausgesetzt, dass in letzterm Fall die Kette gleich hinter dem Multiplicator abgesperrt ist, ja eigentlich beruhen die ähnlichen Erscheinungen, die, schon vor Entdeckung der Induction, \textsc{Arago} an Magnetnadeln, die über Metallplatten schwingen, bemerkt hat, auf demselben Grunde.

Allein noch viel klarer tritt das Dasein eines auf diese Art erzeugten galvanischen Stromes hervor, wenn, wie bei den Göttinger Einrichtungen, noch andere Magnetometer sich in der verlängerten Kette befinden. Wenn man den grossen Magnetstab des Magnetometers der Sternwarte in etwas beträchtliche Schwingungen versetzt, so nehmen diese, falls die Kette noch nicht geschlossen
\par\clearpage
\SourceLeaf{349}\GaussVSourceFolio{343}{R}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent ist, nur sehr langsam an Grösse ab, und die Nadeln der Magnetometer im physikalischen Kabinet und im magnetischen Observatorium bleiben in Ruhe, oder in derjenigen regelmässigen Schwingungsbewegung, die sie eben haben; allein von dem Augenblick an, wo die Kette geschlossen wird, fangen nicht bloss die Schwingungsbögen des grossen Stabs sogleich an, viel schneller abzunehmen, sondern wie durch eine magische Sympathie kommen die andern Nadeln mit in Bewegung, falls sie vorher ganz in Ruhe waren, oder, wenn sie sich schon selbst in Bewegung befanden, erhalten ihre Schwingungen einen andern Charakter, so dass zweierlei Schwingungen sich gleichsam vermengen, die ihnen natürlichen, mit der denselben zukommenden Schwingungsperiode, und die inducirten, ihnen gleichsam aufgedrungenen, die eine ganz andere Periode haben. Die Periode dieser inducirten Schwingungen ist an Dauer der Schwingungsperiode des grossen inducirenden Stabs genau gleich (42 Secunden), allein immer fällt ihr Anfang und Ende der Zeit nach nicht mit Anfang und Ende einer Schwingung oder Rückschwingung des grossen Stabes zusammen, sondern vielmehr mit der Mitte einer solchen. Was endlich die Grösse der vermengten Schwingungen betrifft, so ist die der natürlichen Schwingungen abhängig von dem Bewegungszustande der Nadel beim Anfang der Induction, hingegen die Grösse der inducirten Schwingungen von diesem Initialzustande ganz unabhängig, und bloss durch die Grösse der Schwingungen des inducirenden Stabs bestimmt.

Ein fast noch merkwürdigerer Erfolg findet aber Statt, wenn in einem der andern Apparate eine Nadel aufgehängt ist, deren natürliche Schwingungsdauer auch 42 Secunden beträgt, oder, um es allgemein auszudrücken, der Schwingungsdauer der inducirenden Nadel genau gleich ist. In diesem Fall behalten die sympathetisch inducirten Schwingungsbewegungen dieselbe Periode, aber sie werden immer grösser\HistoricalNote{349}. Schon sehr oft und mit immer gleichem Erfolg ist dieser interessante Versuch angestellt, und das wunderbar erscheinende Schauspiel beobachtet, dass ein Magnetstab lediglich durch einen andern in so grosser Entfernung schwingenden angeregt, aus seiner Ruhe gerissen und zu immer schnel-\par\clearpage
\SourceLeaf{350}\GaussVSourceFolio{344}{L}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent lerer Bewegung angespornt wird. Schon nach wenigen Minuten wurde bei diesen Versuchen die Bewegung so gross, dass die Scale des Magnetometers nicht mehr ausreichte, sie unmittelbar zu messen; aber mittelbarer Weise konnte man sich doch leicht, länger als eine Stunde, von der beständig fortdauernden Beschleunigung überzeugen, und in der That muss die Zunahme der Bewegung so lange fortdauern. bis die andern Ursachen, die zur Schwächung der Bewegung wirken, der Vergrösserungsursache das Gleichgewicht halten, von welchem Zeitpunkt an dann die Bögen allmählig wieder kleiner werden.

Wir finden hier im Kleinen eine Art von Spiegelung der gegenseitigen Einwirkung der Himmelskörper; der erste Versuch erinnert uns an die periodischen, der andere an die Säcularstörungen, welche ein Planet an einem andern ausübt. Aber wie diese Störungen in allen ihren Verwicklungen aus dem allgemeinen Gravitationsgesetze als nothwendige Folgen hervorgehen, so folgen auch die hier erzählten Erscheinungen von selbst aus einem allgemeinen sehr einfachen electro-magnetischen Grundgesetze; auch waren sie mit allen begleitenden hier nur in allgemeinen Umrissen angedeuteten Umständen aus diesem Grundgesetze durch die Theorie im Voraus abgeleitet, ehe die Versuche selbst angestellt wurden.

\par\vspace{4.5\baselineskip}\centerline{\rule{.255\linewidth}{.35pt}}\par
\clearpage
\SourceLeaf{351}\GaussVSourceUnnumbered
\vspace*{1.35in}
\begin{center}
{\Large\addfontfeatures{LetterSpace=12}EINLEITUNG}\par\medskip
\resizebox{.96\linewidth}{!}{\shortstack[c]{[FÜR DIE ZEITSCHRIFT: RESULTATE AUS DEN BEOBACHTUNGEN DES MAGNETISCHEN\\[.4ex]VEREINS IM JAHRE 1836. HERAUSGEGEBEN VON C. F. GAUSS UND W. WEBER.]}}
\par\medskip\rule{.09\linewidth}{.35pt}
\end{center}
\vspace{1.2\baselineskip}
Unter den mannigfaltigen Äusserungen der erdmagnetischen Kraft, deren Ergründung nur durch zahlreiche an den verschiedensten Punkten der Erdoberfläche fortgesetzt anzustellende genaue Beobachtungen zu erreichen ist, bedürfen die \textit{unregelmässigen Änderungen}, welchen wir jene Kraft unterworfen finden, am meisten eines streng geordneten Zusammenwirkens der Beobachter. Es ist bekannt genug, dass die Bestimmungsstücke der erdmagnetischen Kraft, die Abweichung, die Neigung und ohne Zweifel auch die Stärke (wenn gleich in Beziehung auf die letzte, die erst seit einigen Jahrzehnden in den Kreis der Forschungen aufgenommen ist, noch hinlängliche Erfahrungen fehlen) fortwährend Veränderungen erleiden, seculäre erst nach längerer Zwischenzeit in die Augen fallende, aber im Laufe der Zeit sehr beträchtlich werdende, und periodische nach den Jahres- und Tageszeiten wechselnde. Aber so weit diese Veränderungen mit Regelmässigkeit geschehen, ist ein streng geordnetes Zusammenwirken der Beobachter an verschiedenen Orten, wenn auch für die Beschleunigung der Erweiterung unserer Einsicht höchst wünschenswerth, doch nicht wesentlich nothwendig, und jeder Beobachter kann auch unabhängig von den andern nützliche Beiträge liefern.

Anders verhält es sich hingegen mit den unregelmässigen Veränderungen, welchen man erst in den letzten Jahren eine grössere Aufmerksamkeit zu widmen angefangen hat. Dass während der Sichtbarkeit eines Nordlichts die Magnetnadel unregelmässige und oft sehr grosse Bewegungen zeigt, haben schon vor bei-
\par\GaussVSourceGathering{44}

\par\clearpage
%
\SourceLeaf{352}\GaussVSourceFolio{346}{L}{EINLEITUNG FÜR DIE ZEITSCHRIFT:}
\noindent nahe hundert Jahren \textsc{Hiorter} und \textsc{Celsius} bemerkt, und nachher vielfache Beobachtungen bestätigt. Es liess sich hieraus schliessen, dass dieselben Kräfte, welche die Erscheinung eines Nordlichts hervorbringen, zugleich auch auf die Magnetnadel wirken, und dass diese Wirkungen sich auf sehr bedeutende Entfernungen erstrecken müssen, da die Nordlichter in einem weiten Umkreise sichtbar zu sein pflegen. Einen noch grössern Begriff von der weiten Ausdehnung der Wirksamkeit jener räthselhaften Kräfte erhalten wir durch die Bemerkung von Hrn. \textsc{Arago}, dass oft an denselben Tagen, wo er in Paris starke Störungen des regelmässigen Ganges der Magnetnadel beobachtet hatte, an entfernten Orten Nordlichter gesehen waren, deren Sichtbarkeit sich über den Horizont von Paris nicht erhoben hatte.

Die Unregelmässigkeiten in den Äusserungen des Erdmagnetismus, deren häufiges Vorkommen besonders auch Hr. \textsc{von Humboldt} bei seinen zahlreichen Beobachtungen der täglichen und stündlichen Bewegungen der Magnetnadel wahrgenommen hatte, erhielten hiedurch ein eigenthümliches Interesse. Wenn gleich jene Bemerkungen durchaus nicht dazu berechtigten, alle unregelmässigen Bewegungen, als gleichzeitig mit Nordlichtern zu betrachten, und die Möglichkeit noch nicht ausschlossen, dass viele, vielleicht die meisten, nur von localen Ursachen herrührten, so liess sich doch kaum verkennen, dass nicht selten grosse und fernhin wirkende Naturkräfte dabei im Spiel sind, deren Kenntniss, wenn auch noch nicht in Beziehung auf ihre Quelle, sondern zunächst nur in Beziehung auf die Verhältnisse ihrer Wirksamkeit und Verbreitung, einen würdigen Gegenstand der Naturforschung darbietet.

Obenhin und auf gut Glück gemachte Wahrnehmungen können uns diesem Ziele nicht näher bringen: um es zu erreichen, müssen viele solche Erscheinungen im genauen Detail an vielen Orten gleichzeitig verfolgt und nach Zeit und Grösse scharf gemessen werden. Dazu sind aber vorgängige bestimmte Verabredungen zwischen solchen Beobachtern, denen angemessene Hülfsmittel zu Gebote stehen, wesentlich nothwendig.

Der berühmte Naturforscher, dem unsere Kenntniss des Erdmagnetismus so viele Bereicherung verdankt, hat auch hier zuerst die Bahn gebrochen. Hr. \textsc{von Humboldt} errichtete in Berlin gegen Ende des Jahrs 1828 für die magnetischen Beobachtungen ein eignes eisenfreies Häuschen, stellte darin einen von \textsc{Gambey} verfertigten Variationscompass auf, und verband sich mit andern Be-
\par\clearpage
\SourceLeaf{353}\GaussVSourceFolio{347}{R}{RESULTATE AUS DEN BEOBACHTUNGEN DES MAGNETISCHEN VEREINS ETC.}
\noindent sitzern ähnlicher Apparate an mehrern zum Theil sehr entlegenen Orten zu regelmässigen an verabredeten Tagen auszuführenden Beobachtungen der magnetischen Variation. Es wurden acht Termine im Jahre, jeder zu 44 Stunden. festgesetzt, an denen die magnetische Abweichung von Stunde zu Stunde aufgezeichnet werden sollte: an einigen Orten beobachtete man in noch engern Zeitgrenzen, von halber zu halber Stunde, oder von zwanzig zu zwanzig Minuten. Die nähern Bestimmungen findet man im 19. Bande von \textsc{Poggendorff}'s Annalen der Physik S. 361, und ebendaselbst auch die Beobachtungen, welche dieser Verabredung gemäss an den Terminen im Jahr 1829 und 1830 in Berlin, Freiberg, Petersburg, Kasan, und Nicolajef angestellt sind, so wie graphische Darstellungen von dreien derselben.

In dem hiesigen magnetischen Observatorium, welches im Jahr 1833 erbaut wurde und dessen magnetischer Apparat eine von den früher angewandten gänzlich verschiedene Einrichtung hat, wurden diese Terminsbeobachtungen zum erstenmal am 20. und 21. März 1834 vollständig angestellt, wozu correspondirende bloss aus Berlin bekannt geworden sind: aber in Göttingen war von zehn zu zehn Minuten, in Berlin nur von Stunde zu Stunde beobachtet. Gleichwohl zeigten diese Berliner Aufzeichnungen mehrere ziemlich beträchtliche Bewegungen, die man in den Göttinger Beobachtungen wiederfand, während diese letztern in den Zwischenzeiten eine grosse Menge anderer Bewegungen zu erkennen gaben, welche natürlich in Berlin ganz ausfallen mussten. Die Frage, ob ein kleinerer oder grösserer Theil der in Göttingen wahrgenommenen Schwankungen bloss local gewesen sei, blieb daher noch ohne Entscheidung.

Allein schon der nächste Termin, am 4. und 5. Mai, führte eine solche Entscheidung herbei. Die Zwischenzeiten wurden noch enger genommen, nemlich von fünf zu fünf Minuten, wodurch die Resultate noch bedeutend schärfer ausgeprägt erschienen. Correspondirende Beobachtungen mit \textsc{Gambey}'schen Apparaten sind von diesem Termine, eben so wie von allen spätern, überall keine mehr bekannt geworden. Dagegen hatte Hr. \textsc{Sartorius}, der an den Beobachtungen vom Märztermine in Göttingen thätigen Antheil genommen, und sich für eine mehrjährige nach Italien zu unternehmende Reise mit einem dem Göttingischen ganz ähnlichen, nur in kleinern Dimensionen gearbeiteten Apparate versehen hatte, mit diesem den Maitermin in Waltershausen (einem Gute in Baiern, etwa 20 Meilen von Göttingen entfernt) sorgfältig und vollständig in engen Zeitintervallen beob-
\par\GaussVSourceGathering{44\textsuperscript{*}}
\par\clearpage
\SourceLeaf{354}\GaussVSourceFolio{348}{L}{EINLEITUNG FÜR DIE ZEITSCHRIFT:}
\noindent achtet. Hier zeigte sich nun eine wirklich überraschend grosse Uebereinstimmung nicht nur in der grössern, sondern auch fast in sämmtlichen kleinern in kurzen Zeitfristen wechselnden Schwankungen, so dass in der That gar nichts übrig blieb, was man localen Ursachen beizumessen befugt gewesen wäre.

Die drei folgenden Termine im Junius, August und September wurden in Göttingen ganz auf dieselbe Weise abgehalten, während die Anzahl der auswärtigen Theilnehmer mit ähnlichen oder gleichen Apparaten sich fortwährend vergrösserte. Hr. Prof. \textsc{Encke} hatte sich, nachdem er die hiesigen Einrichtungen durch eigne Ansicht kennen gelernt hatte, für Berlin provisorisch einen ähnlichen Apparat nach kleinern Dimensionen anfertigen lassen; Hr. \textsc{Sartorius} beobachtete mit dem seinigen in allen Terminen, wo die Umstände es verstatteten (im Junius in Frankfurt, im September in Bramberg im Salzburgschen); in Leipzig, Copenhagen und Braunschweig wurde mit Apparaten, die dem hiesigen ganz gleich sind, beobachtet. Das Resultat der correspondirenden Beobachtungen war dem vom Maitermin angeführten ganz ähnlich. Die zahlreichen in Göttingen beobachteten Schwankungen fanden sich fast alle in den Beobachtungen der andern Plätze wieder, wenn auch in abgeänderten Grössenverhältnissen, doch in unverkennbarer Zusammenstimmung.

Um über dieses merkwürdige Resultat noch ein unabweisbares Zeugniss zu erhalten, wurden bei der damaligen Anwesenheit des Hrn. Prof. \textsc{Weber} in Leipzig einige besondere correspondirende Beobachtungen zwischen Göttingen und Leipzig verabredet, und dazu bestimmte Stunden Vormittags, Mittags und Abends am 1. und 2. October festgesetzt. Diese von vorzüglich eingeübten Beobachtern und mit grösster Sorgfalt ausgeführten Beobachtungen sind in \textsc{Poggendorff}'s Annalen der Physik Bd. 33, S. 426 vollständig abgedruckt, und durch graphische Darstellungen versinnlicht.

Es war hiedurch die Nothwendigkeit, den Erscheinungen in viel engern Zeitintervallen, als Hr. \textsc{von Humboldt} gewählt hatte, zu folgen, auf das klarste vor Augen gelegt. Wir haben eine Zeitlang die Termine in Intervallen von drei zu drei Minuten abgewartet, und dasselbe ist auch von einigen andern Theilnehmern geschehen: da jedoch ein Theil der auswärtigen Theilnehmer sich an die Intervalle von fünf zu fünf Minuten hielt, die auch in den meisten gewöhnlichen Fällen zureichen, so haben wir später der Gleichförmigkeit wegen diese zur allgemeinen Regel angenommen. Da nun aber bei so kleinen Zeitintervallen die
\par\clearpage
\SourceLeaf{355}\GaussVSourceFolio{349}{R}{RESULTATE AUS DEN BEOBACHTUNGEN DES MAGNETISCHEN VEREINS ETC.}
\noindent Abhaltung der Termine, besonders da, wo nur eine kleine Anzahl von Personen sich in die Arbeit theilen muss, ohne Vergleich mühsamer wird, als beim Aufzeichnen von Stunde zu Stunde, so musste. um das Bestehen des Vereins zu sichern, sowohl die Anzahl als die Dauer der Termine vermindert werden. Die Anzahl ist seit jener Zeit auf sechs im Jahre, die Dauer eines jeden auf 24 Stunden festgesetzt; jedem solchen Haupttermine wurden noch zwei Nebentermine beigefügt. Das Nähere findet man weiter unten.

Nach dieser Einrichtung sind und werden die Beobachtungen ununterbrochen fortgesetzt, in Göttingen und einer fortwährend sich vergrössernden Anzahl anderer Oerter. Apparate, dem Göttingischen gleich oder ähnlich, befinden sich in Altona, Augsburg, Berlin, Bonn, Braunschweig, Breda, Breslau, Cassel, Copenhagen, Dublin, Freiberg, Göttingen, Greenwich, Halle, Kasan, Krakau, Leipzig, Mailand, Marburg, München, Neapel, Petersburg und Upsala. Von acht Oertern aus dieser Anzahl sind bisher noch keine Beobachtungen zu unsrer Kenntniss gekommen, und an einigen der übrigen ist die Theilnahme an den Beobachtungen wegen äusserer Umstände noch keine ununterbrochen regelmässige geworden.

Aus der ersten Zeit dieser Vereinigung sind einige Termine durch \textsc{Schumacher}'s astronomische Nachrichten und \textsc{Poggendorff}'s Annalen der Physik in graphischen Darstellungen veröffentlicht. Seitdem nun aber die Theilnahme sich bereits so sehr vergrössert hat, schien es an der Zeit, auf eine regelmässige Bekanntmachung Bedacht zu nehmen, um die reiche Summe von fruchtbaren Thatsachen zu einem Gemeingut desjenigen Theils des Publicums zu machen, welches sich für die Naturforschung interessirt. Was wir gegenwärtig geben, kann als der erste Jahrgang. seitdem der Verein zu einem gewissen Umfang gekommen ist, betrachtet werden. Vom Jahr 1837 an werden aber die Resultate jedes Termins regelmässig und so bald sie in hinreichender Vollständigkeit beisammen sind, zur Publication gebracht werden.

Die Beobachtungen und ihre graphischen Darstellungen sollen nicht bloss mit denjenigen Erläuterungen und Bemerkungen, welche in einer unmittelbaren Beziehung auf dieselben stehen, begleitet werden, sondern zugleich mit andern Aufsätzen, in welchen Gegenstände aus dem weiten Gebiete des Erdmagnetismus, die darauf bezüglichen Instrumente, ihre Berichtigung und Behandlung, und. die mannigfachen davon zu machenden Anwendungen Platz finden werden.

\par\clearpage
\SourceLeaf{356}\GaussVSourceFolio{350}{L}{EINLEITUNG FÜR DIE ZEITSCHRIFT:}
In Beziehung auf den nächsten Gegenstand der Arbeiten unsers Vereins, die Veränderungen in der magnetischen Declination, sei es erlaubt, noch eine Bemerkung hinzuzufügen. Wenn, wie nicht zu bezweifeln ist, die beiden andern Elemente der erdmagnetischen Kraft, die Inclination und die Intensität, ähnlichen Veränderungen unterworfen sind, so kann man fragen, warum vorzugsweise oder für jetzt ausschliesslich, jenem ersten Elemente so sorgfältige Bemühungen gewidmet werden?

Die Kenntniss der Veränderungen und Störungen der magnetischen Declination hat in der That ein sehr grosses praktisches Interesse. Dem Seefahrer, dem Geodäten und dem Markscheider muss ungemein viel daran gelegen sein, zu wissen, wie häufigen und wie grossen Störungen ein Haupthülfsmittel bei seinen Geschäften unvermeidlich unterworfen ist, wäre es auch nur, um das Maass des Vertrauens zu erhalten, welches er demselben schenken darf. Für die beiden letzten Anwendungen der Boussole, in der praktischen Geometrie auf und unter der Erde, kann sogar in Zukunft der Nutzen dieser Untersuchungen noch viel weiter gehen. Wird einmal festgestellt sein, dass die in der Zeit wechselnden unregelmässigen Störungen nie oder nur höchst selten bloss örtlich sind, sondern immer oder fast immer sich in weiten Strecken ganz gleichzeitig und in fast gleicher Grösse offenbaren, so ist das Mittel gegeben, sie fast vollkommen unschädlich zu machen. Der Geodät und der Markscheider braucht nur alle seine Operationen mit der Boussole genau nach der Uhr zu machen und gleichzeitige Beobachtungen an einem andern nicht gar zu entfernten Orte anstellen zu lassen, durch deren Vergleichung jene Störungen sich eben so werden eliminiren lassen, wie reisende Beobachter ihre barometrischen Höhenbestimmungen durch Vergleichung mit Barometerbeobachtungen an einem festen Orte von der unregelmässigen Veränderlichkeit des Barometerstandes unabhängig machen. Dass hier nicht von solchen Störungen die Rede ist, welche die Boussole in eisenhaltigen Gruben erleidet, versteht sich von selbst.

Gleichwohl hat man den Grund des der Declination vor den andern Elementen des Erdmagnetismus gegebenen Vorzuges nicht so wohl in diesen materiellen Rücksichten zu suchen, als vielmehr in dem gegenwärtigen Zustande der Hülfsmittel. Das Aufsuchen der Gesetze in den Naturerscheinungen hat für den Naturforscher seinen Zweck und seinen Werth schon in sich selbst, und ein eigenthümlicher Zauber umgibt das Erkennen von Maass und Harmonie in anschei-
\par\clearpage
\SourceLeaf{357}\GaussVSourceFolio{351}{R}{RESULTATE AUS DEN BEOBACHTUNGEN DES MAGNETISCHEN VEREINS ETC.}
\noindent nend ganz Regellosen. Bei der Verfolgung des wunderbaren Spiels in den stets wechselnden Veränderungen der Declination lassen die jetzt angewandten Apparate für Sicherheit, Schärfe und Leichtigkeit der Beobachtungen nichts zu wünschen übrig: allein von den bisherigen Beobachtungsmitteln für die beiden andern Elemente kann man nicht dasselbe sagen. Zur Zeit ist es daher noch zu früh, die letzteren in den Kreis ausgedehnter Untersuchungen aufzunehmen. Sobald aber die Beobachtungsmittel soweit vervollkommnet sein werden, dass wir die Veränderungen, und namentlich die schnell wechselnden Veränderungen, in den andern Elementen des Erdmagnetismus mit Sicherheit erkennen, mit Leichtigkeit verfolgen, und mit Schärfe messen können, werden diese Veränderungen dieselben Ansprüche auf die vereinte Thätigkeit der Naturforscher haben, wie die Veränderungen der Declination. Man darf hoffen, dass dieser Zeitpunkt nicht gar entfernt mehr sein wird.

\par\vspace{3.65\baselineskip}
\nointerlineskip
\centerline{\rule{.253\linewidth}{.6pt}}

\clearpage
\fancyhead[L]{\small EIN NEUES HÜLFSMITTEL.}
\SourceLeaf{358}\GaussVSourceUnnumbered
\vspace*{1.38in}
\pdfbookmark[0]{Göttingische gelehrte Anzeigen. 1837 October 30.}{orig-anzeige-1837-10-30}\hypertarget{orig-anzeige-1837-10-30}{}\zlabel{orig-anzeige-1837-10-30}
\begin{center}
\rule{.595\linewidth}{.35pt}\par
{\small Göttingische gelehrte Anzeigen.\quad 1837 October 30.}\par
\rule{.595\linewidth}{.35pt}
\end{center}

Die in der Sitzung der Königl. Societät am 19. September von dem Hofr. \textsc{Gauss} gehaltene Vorlesung hat zum Gegenstande
\begin{center}
\textit{ein neues Hülfsmittel für die magnetischen Beobachtungen.}
\end{center}

Die magnetische Declination, als eines der Elemente der Aeusserungen des Erdmagnetismus, hat nicht allein am frühesten die Beobachter beschäftigt, sondern sie ist, seitdem auch den andern Elementen die Aufmerksamkeit der Naturforscher zugewandt ist, doch in mehreren Beziehungen vor denselben bevorzugt geblieben; von einer der interessantesten Untersuchungen im Gebiete des Erdmagnetismus, über die wunderbaren unregelmässigen, aber über einen ganzen Welttheil gleichzeitig und gleichmässig wirkenden Störungen jener Kraft, wozu in den letzten Jahren ein eigener Verein von Beobachtern zusammen getreten ist, sind die beiden andern Elemente bisher noch ganz ausgeschlossen gewesen. Den Grund dieses der Declination vor den andern Elementen gegebenen Vorzugs hat man weniger in der vielfachen praktischen Wichtigkeit der Kenntniss der Declination für Seefahrer, Geodäten und Markscheider zu suchen, als in dem bisherigen Zustande der Beobachtungsmittel, die, während sie für die Declination Nichts zu wünschen übrig lassen, in Beziehung auf die andern Elemente noch viel weiter zurück sind. Zwar dient das seit einigen Jahren eingeführte Magnetometer, neben seiner Anwendung auf die Bestimmung der Declination, zugleich zur Aus-\par\clearpage
\SourceLeaf{359}\GaussVSourceFolio{353}{R}{EIN NEUES HÜLFSMITTEL FÜR DIE MAGNETISCHEN BEOBACHTUNGEN.}
\noindent mittlung der horizontalen Intensität, und gerade das Problem, diese auf absolutes Maass zurück zu führen, hat zuerst jenes Instrument veranlasst. Allein es löst das Problem noch nicht in \textit{jeder} Beziehung; es kann seiner Natur nach nur einen Mittelwerth der Intensität während eines gewissen Zeitraumes mit Schärfe angeben, und obgleich dieser Zeitraum. gewissermassen von unserer Willkühr abhängt, so darf er doch nicht zu klein genommen werden, weil sonst mit ihm auch die Schärfe und Zuverlässigkeit des Resultats verändert werden würde. Auf die Verfolgung der Veränderungen der Intensität während kurzer Zeitfristen ist daher das Magnetometer gar nicht anzuwenden. Der neue Apparat, welchen die Vorlesung zum Gegenstande hat, ist bestimmt, diese Lücke für die Intensität auszufüllen, und den Beobachtungen dieses Elements dieselbe Leichtigkeit und Sicherheit zu geben, die das Magnetometer für die Declination darbietet.

Der beschränkte Raum dieser Blätter verstattet nicht, hier eine Beschreibung dieses Apparats, den der Hofr. \textsc{Gauss} hat ausführen lassen, zu geben: auch ist dies um so weniger nöthig, da die Vorlesung selbst bald im Druck erscheinen wird. Das Instrument ist seit einigen Monaten in der hiesigen Sternwarte aufgehängt, und bereits in zwei magnetischen Terminen sind die Veränderungen der Intensität an demselben jedesmal 24 Stunden hindurch beobachtet. Verbindet man damit die im magnetischen Observatorium gleichzeitig beobachteten Veränderungen der Declination in Einer Zeichnung, so tritt das wunderbare Spiel der magnetischen Störungen auf eine eigenthümliche neue Art sehr anschaulich hervor, und es lässt sich mit Zuversicht erwarten, dass wenn erst auf ähnliche Weise an mehreren weit von einander entlegenen Orten gleichzeitig beobachtet werden wird, wir über die Sitze der Ursachen dieser räthselhaften Erscheinungen bald umfassendere Aufklärungen gewinnen werden. Während die Intensität sich eben so häufigen und eben so beträchtlichen regellosen Störungen unterworfen zeigt, wie die Declination, tritt doch auch bei jener wie bei dieser das Vorhandensein regelmässig wirkender und mit der Tageszeit zusammen hängender Aenderungen hervor, aber, so viel sich aus täglichen Aufzeichnungen zu bestimmten Stunden während eines Monats erkennen lässt, auf etwas andere Weise. Während nemlich die westliche Declination in unseren Gegenden von Vormittags 7 oder 8 Uhr bis eine oder zwei Stunden nach Mittag zunimmt, und dann wieder zurück geht, ist die Intensität in den ersten Vormittagsstunden abnehmend, erreicht aber ihr Minimum schon eine oder zwei Stunden vor dem Mittage, wo die Declination ge-\par\GaussVSourceGathering{45}
\par\clearpage
\SourceLeaf{360}\GaussVSourceFolio{354}{L}{EIN NEUES HÜLFSMITTEL}
\noindent rade im raschesten Zunehmen begriffen ist. Es bedarf jedoch kaum der Erinnerung, dass diese Regelmässigkeit an einzelnen Tagen durch die unregelmässigen Störungen oft ganz verdunkelt wird, und genauere Bestimmungen erst die Frucht von lange fortgesetzten Beobachtungen sein können.

Die Einrichtung des Apparats verstattet, denselben ausser seiner Hauptbestimmung noch zu vielen ganz verschiedenen Zwecken anzuwenden. Es ist durch ihn die Auflösung eines Problems gegeben, mit dem man sich früher wiederholt, obwohl ohne Erfolg, beschäftigt hat, nemlich die stündlichen und die unregelmässigen Aenderungen der Declination vergrössert darzustellen. So wie der Apparat gegenwärtig angeordnet ist, beträgt die Vergrösserung das Zehnfache, oder eine Veränderung der Declination, die sich am Magnetometer des magnetischen Observatoriums in 50 Scalentheilen zeigt, erscheint hier mit 500 Scalentheilen. Im letzten magnetischen Termine (30. Sept.) hat man dies durch 8 Stunden gleichzeitiger Beobachtungen an beiden Apparaten auf das befriedigendste bewährt gefunden.

Wie das Magnetometer in Verbindung mit einem Multiplicator bekanntlich ein sehr empfindliches Galvanometer abgibt, eben so der neue Apparat: aber die Empfindlichkeit des letztern in dieser Beziehung übertrifft die des Magnetometers gerade in demselben Verhältniss, wie wir in Beziehung auf Declinationsveränderungen angegeben haben. Der neue Apparat dient also zur scharfen Messung selbst der schwächsten galvanischen Ströme, und es pflegt Bewunderung zu erregen, wie diese den in jenem befindlichen 25 pfündigen Magnetstab in so bedeutende Bewegungen versetzen. In Beziehung auf thermogalvanisch erregte Ströme widerlegt sich dadurch auf das evidenteste die irrige Meinung vieler Physiker, als ob jene eine Kette von bedeutender Länge nicht durchdringen könnten. Durch eine noch so lange Kette werden solche Ströme nicht aufgehoben, sondern nur, und zwar genau, in demselben Verhältnisse geschwächt, wie bei andern Erregungsarten. Unter Anwendung eines thermogalvanischen Apparats von eigenthümlicher Construction bringt die blosse Berührung der Verbindungsstellen mit dem Finger einen galvanischen Strom hervor, der, selbst wenn er eine fast zwei Meilen lange Kette meistens sehr dünnen Drahts zu durchlaufen hat, doch noch in sehr bedeutenden Ablenkungen des Magnetstabes sich zu erkennen gibt.

Die electromagnetischen Wirkungen der gewöhnlichen Reibungselectricität, wenn man sie durch den Multiplicator gehen lässt, gehören zu den schwächsten, schwer zu erkennenden und noch schwerer zu messenden. Bekanntlich ist das
\par\clearpage
\SourceLeaf{361}\GaussVSourceFolio{355}{R}{FÜR DIE MAGNETISCHEN BEOBACHTUNGEN.}
\noindent Dasein solcher Wirkungen zuerst von \textsc{Colladon} entdeckt und später. von \textsc{Faraday} bestätigt. Anstatt wie diese Physiker gethan haben, eine starke electrische Batterie durch den Leitungsdraht zu entladen, beobachtete der Hofrath \textsc{Gauss} die Wirkung der Reibungselectricität bei fortgesetzter Drehung einer im physicalischen Cabinette aufgestellten Electrisirmaschine, deren Conductor und Reibzeug mit den Enden der grossen, nach der Sternwarte gehenden, Kette verbunden waren. In dieser Kette befand sich der Multiplicator, welcher den Magnetstab des neuen Apparats umgibt, und dieser Stab wurde dadurch in einer Ablenkung von 144 Scalentheilen oder 51 Minuten erhalten, positiver oder negativer, je nach der Richtung, in welcher die Electricität den Multiplicator durchlief. Die Drahtlänge der Kette betrug hierbei etwa 13000 Fuss; aber als besonders merkwürdig muss noch der Umstand hervorgehoben werden, dass eine Verlängerung der Kette bis fast zu einer ganzen Meile, durch Hineinbringen andern Drahts, gar keine Verminderung der electromagnetischen Wirkung hervorbrachte. In dieser Beziehung verhält sich also die strömende Maschinenelectricität anders, als die galvanischen Ströme, die hydrogalvanisch, thermogalvanisch, oder durch Induction erregt werden, und deren durch die magnetische Wirkung gemessene Intensität immer desto schwächer wird, je länger die schliessende Kette ist. Allein weit entfernt, einen wesentlichen inneren Unterschied zwischen jenen und diesen Strömen zu beweisen, dient jene Erscheinung vielmehr zu einer Bestätigung der Gleichheit, und derjenigen Theorie, welcher zufolge ungleiche Intensität zweier Ströme nichts weiter ist, als ungleiche Menge in gegebener Zeit jeden Querschnitt der Leitung durchströmender Electricität. Nur setzen gegebene electromotorische Kräfte der zuletzt genannten Arten desto weniger Electricität in Bewegung, je grösser der Widerstand ist, den die längere Kette entgegensetzt. Aber bei dem oben angeführten Versuche musste \textit{alle} von der Maschine auf den Conductor in Funkenform überspringende Electricität die ganze Kette durchlaufen, um sich mit der entgegengesetzten des Reibzeugs auszugleichen, die Kette mochte kurz oder lang sein (in so fern sie nur hinlänglich isolirt war). Die Menge der in bestimmter Zeit jeden Querschnitt des Leitungsdrahts durchströmenden Electricität hing also gar nicht von der Länge der Kette, sondern nur von dem Spiele der Maschine ab.

Bei den meisten der hier erwähnten Versuche hatte der galvanische oder electrische Strom die grosse zwischen der Sternwarte und dem physicalischen Ca-
\par\GaussVSourceGathering{45\textsuperscript{*}}
%
\par\clearpage
\SourceLeaf{362}\GaussVSourceFolio{356}{L}{EIN NEUES HÜLFSMITTEL FÜR DIE MAGNETISCHEN BEOBACHTUNGEN.}
\noindent binette im J. 1833 gezogene Kette zu durchlaufen, an welcher allein der in der Luft befindliche Draht eine Länge von fast 7000 Fuss hat. Der Hauptzweck dieser Anlage ist zwar, physikalische Untersuchungen über die Gesetze der galvanischen Ströme im grossen Maassstabe anzustellen; aber gleich von Anfang an war die Gelegenheit auch vielfältig zu Versuchen einer electromagnetischen Telegraphie benutzt, die auch mit ganzen Wörtern und kleinen Phrasen auf das befriedigendste gelangen, wie schon in diesen Blättern, bei Gelegenheit der ersten Nachricht von der Einrichtung des hiesigen magnetischen Observatoriums erwähnt ist (Gött. gel. Anz. 1834, Aug. 9). An die Stelle des dabei zuerst angewandten Verfahrens wurde 1835 ein anderes gesetzt, auf welches der Hofr. \textsc{Gauss} durch die Erwägung der Inductionsgesetze geführt war, und welches dem zuerst gebrauchten bei weitem vorzuziehen ist. Gerade bei dieser Art des Telegraphirens hat nun auch der neue in Rede stehende Apparat einen bedeutenden Vorzug vor dem gewöhnlichen Magnetometer, und von diesem Umstande nahm der Hofr. \textsc{Gauss} Veranlassung, dieses Verfahren, welches bisher noch nicht öffentlich erwähnt war, in der Vorlesung nach seinen Hauptzügen zu beschreiben, und was dasselbe leistet, anzugeben, was wir jedoch hier, des beschränkten Raumes wegen, mit Stillschweigen übergehen müssen. Aus demselben Grunde erwähnen wir hier auch nur kurz einer andern neuen Vorrichtung, die zum Zwecke hat, jede unzeitige, bei einem bestimmten Geschäft störende, Schwingungsbewegung einer Magnetnadel in kurzer Zeit von selbst zur Ruhe zu bringen, und die deshalb ein Dämpfer genannt ist. Diese Vorrichtung kann eben so gut bei dem neuen Apparate wie bei dem Magnetometer gebraucht werden, und ist so wohl bei der erwähnten Art des Telegraphirens, wie bei vielen anderen magnetischen Messungsgeschäften von wesentlichem Nutzen.

\par\vspace{2.85\baselineskip}
\nointerlineskip
\centerline{\rule{.253\linewidth}{.6pt}}

\expandafter\def\csname HistoricalNoteText363\endcsname{Dieser Aufsatz enthält den wesentlichen Inhalt der in der öffentlichen Sitzung der Königlichen Societät der Wissenschaften am 19. September 1837 von mir gehaltenen Vorlesung.}
\clearpage
\SourceLeaf{363}\GaussVSourceUnnumbered
\pdfbookmark[0]{Über ein neues Instrument. 1837}{orig-instrument-1837}\hypertarget{orig-instrument-1837}{}\zlabel{orig-instrument-1837}
\vspace*{.155\textheight}
{\centering\fontsize{9.25}{15.5}\selectfont
{\fontsize{7.9}{15.5}\selectfont ÜBER EIN NEUES, ZUNÄCHST ZUR UNMITTELBAREN BEOBACHTUNG}\\
DER VERÄNDERUNGEN IN DER INTENSITÄT DES HORIZONTALEN THEILS\\
DES ERDMAGNETISMUS BESTIMMTES INSTRUMENT\HistoricalNote{363}.\par}
\par\vspace{1.65\baselineskip}
\nointerlineskip
\centerline{\rule{.78\linewidth}{.45pt}}
{\centering\fontsize{8}{10.5}\selectfont
Resultate aus den Beobachtungen des magnetischen Vereins. 1837. I.\par}
\par\vspace{.33\baselineskip}
\nointerlineskip
\centerline{\rule{.78\linewidth}{.45pt}}
\par\vspace{.75\baselineskip}

Zur vollständigen Bestimmung des Erdmagnetismus an einem gegebenen Orte ist bekanntlich ein System von \textit{drei} Elementen erforderlich, und gewöhnlich wählt man dazu die Abweichung, die Neigung und die Stärke; indessen obgleich diese Wahl die für den Begriff einfachste ist, so ist es doch nicht nur verstattet, sondern es kann auch in manchen Beziehungen empfehlenswerther sein, eine andere Combination zum Grunde zu legen. Namentlich ist es sowohl in praktischer als in theoretischer Hinsicht weit vortheilhafter, den horizontalen Theil der erdmagnetischen Kraft für sich zu betrachten, und in zwei Elementen darzustellen, der Richtung (Declination) und der Stärke. Verbindet man dann damit als drittes Element entweder die Stärke der verticalen Kraft, oder die Neigung der Ganzen, so ergibt sich daraus die Stärke der ganzen Kraft, wenn man sie verlangt, von selbst.

Was nun die beiden Elemente des horizontalen Erdmagnetismus, von welchem allein hier die Rede sein wird, betrifft, so sind für die Declination durch das seit fünf Jahren eingeführte Magnetometer alle vorkommenden Aufgaben voll-
\par\clearpage
\SourceLeaf{364}\GaussVSourceFolio{358}{L}{ÜBER EIN NEUES ZUR BEOBACHTUNG DER VERÄNDERUNGEN}
\noindent kommen gelöst. Nicht allein zur Bestimmung ihres absoluten Werthes, sondern auch zur Verfolgung ihrer regelmässigen und zufälligen Aenderungen, von Jahr zu Jahr, von Monat zu Monat, von Stunde zu Stunde, ja selbst von einer Minute zur andern, dient dasselbe mit einer Sicherheit, Bequemlichkeit und Schärfe, die nichts zu wünschen übrig lassen.

Dasselbe Instrument dient nun zwar zugleich zur Bestimmung der Stärke des horizontalen Erdmagnetismus in absolutem Maass; ja, gerade diese Aufgabe hat, wie bekannt ist, zur Einrichtung des Magnetometers den ersten Anlass gegeben: gleichwohl löst dasselbe die Aufgabe noch keinesweges vollständig in \textit{allen} Beziehungen.

Um das, was dabei noch zu wünschen bleibt, gehörig ins Licht zu setzen, muss ich zuvörderst in Erinnerung bringen, dass die Anwendung des Magnetometers zur Bestimmung der magnetischen Intensität auf einer Verbindung \textit{mehrerer} Operationen beruht, deren Eine in der Beobachtung der Schwingungsdauer einer Nadel besteht. Diese erfordert aber ihrer Natur nach eine nicht unbeträchtliche Zeit, da die Anzahl der Schwingungen, aus denen man auf die Dauer Einer zurückschliessen muss, nicht zu klein sein darf. Ist nun während der Dauer einer solchen Operation die Intensität des Magnetismus constant, so entspricht allerdings die gefundene Schwingungsdauer \textit{diesem} Werthe der Intensität; hingegen wird jene nur \textit{dem Mittelwerthe} der Intensität während jenes Zeitraumes entsprechen, wenn dieselbe inzwischen veränderlich gewesen ist. Es bleibt uns aber auf diese Weise gänzlich verborgen, ob und was für Veränderungen in der magnetischen Intensität \textit{während} dieser Zeit vorgegangen sind. Man sieht also, dass dieses Instrument nur Durchschnittswerthe während gewisser Zeiträume geben kann, nicht aber den treuen vollständigen Hergang innerhalb derselben; wollte man, um sich diesem mehr zu nähern, die Zeiträume kürzer wählen, oder die Resultate immer nur auf eine kleine Anzahl von Schwingungen gründen, so würden jene dadurch zu sehr an Schärfe und Sicherheit verlieren, und man würde Gefahr laufen, für Anomalien in der Intensität zu halten, was nur Fehler der Beobachtungen wäre.

Je interessanter nun aber gerade die in kurzen Zeitfristen wechselnden Störungen der erdmagnetischen Kraft schon in ihrer einseitigen Erscheinung bei der Declination durch die Erfahrungen der letzten Jahre hervorgetreten sind, desto lebhafter musste man wünschen, ein Mittel zu besitzen, wodurch auch die nicht
\par\clearpage
\SourceLeaf{365}\GaussVSourceFolio{359}{R}{IN DER INTENSITÄT DES ERDMAGNETISMUS BESTIMMTES INSTRUMENT.}
\noindent zu bezweifelnden Wirkungen solcher Störungen auf die Intensität mit derselben Leichtigkeit, Sicherheit und Schärfe verfolgt und gemessen werden könnten.,

Die Untauglichkeit der bisherigen Beobachtungsmittel zu \textit{diesem} Zwecke beruht nach dem, was ich eben entwickelt habe, darauf, dass sie auf Beobachtungen von Schwingungszeiten basirt sind, die ihrer Natur nach jedesmal eine zu lange Zeit erfordern. Die Schwingungsdauer einer Nadel dient hier aber selbst nur dazu, mittelbarerweise das Drehungsmoment zu bestimmen, welches die erdmagnetische Kraft der Nadel ertheilt, wenn sie sich nicht im magnetischen Meridian befindet. Kann man also dieses Drehungsmoment auf directem Wege, ohne Schwingungsbeobachtungen, scharf bestimmen, und seine Veränderungen sicher, scharf und schnell messen, so wird unsere Aufgabe in der Hauptsache gelöst sein. Das von mir dazu angewandte Mittel beruht auf folgender Grundlage.

Die Bedingungen des Gleichgewichts eines an zwei Fäden aufgehängten Körpers von beliebiger Gestalt, dessen Theile einstweilen bloss der Schwerkraft unterworfen und in festem Zusammenhange vorausgesetzt werden, lassen sich kurz so zusammenfassen, dass die Vertikale durch den Schwerpunkt des Körpers und die durch die Fäden dargestellten geraden Linien sich in Einer Ebene befinden, und zugleich entweder unter sich parallel sein, oder sich in Einem Punkt schneiden müssen. Allemal sind also bei der Gleichgewichtsstellung die beiden Fäden und der Schwerpunkt in Einer Vertikalebene. Um die Vorstellungen zu fixiren, mag man annehmen, dass die beiden Fäden gleich lang, ihre obern Anknüpfungspunkte in gleicher Höhe sind und von einander eben so weit abstehen, wie die beiden untern, endlich dass die letztern mit dem Schwerpunkte ein gleichschenkliges Dreieck bilden. Unter diesen Voraussetzungen werden also im Gleichgewichtszustande die beiden Fäden vertikal hängen, und eine dritte Vertikallinie, mitten zwischen diesen Fäden gedacht, wird den Schwerpunkt des Körpers treffen. Bringt man den Körper aus dieser Lage vermittelst einer Drehung um letztere Linie, so werden die beiden Fäden nicht mehr vertikal und auch nicht mehr in Einer Ebene sein, und zugleich wird der Körper etwas gehoben. Es entsteht demnach ein Bestreben, zu der vorigen Lage zurückzukehren, mit einem Drehungsmomente, welches mit hinlänglicher Genauigkeit dem Sinus der Ablenkung von der Ruhestellung proportional gesetzt werden kann, also am grössten ist, wenn die Ablenkung 90 Grad beträgt: dieses grösste Drehungsmoment wird im-
\par\clearpage
\SourceLeaf{366}\GaussVSourceFolio{360}{L}{ÜBER EIN NEUES ZUR BEOBACHTUNG DER VERÄNDERUNGEN}
\noindent mer stillschweigends verstanden, wenn man von Drehungsmoment schlechthin spricht. Man kann dasselbe auch als das Maass einer Kraft ansehen, mit welcher der Körper vermöge der Aufhängungsart in seiner Gleichgewichtsstellung zurückgehalten wird, und die ich der Kürze wegen die aus der Aufhängungsart entspringende Directionskraft nennen will. Ihre Grösse hängt übrigens ab 1) von der Länge der Aufhängungsfäden, 2) deren Abstande, 3) dem Gewicht des Körpers, und zwar so, dass sie der Länge der Fäden verkehrt, dem Quadrate ihres Abstandes direct, und dem Gewicht des Körpers gleichfalls direct proportional ist. Wenn die obigen Voraussetzungen nicht genau zutreffen, so ist der Ausdruck für die Directionskraft complicirter, so wie auch die Reaction der Fäden gegen eine Torsion noch eine kleine Modification nöthig macht. Es fehlt jedoch nicht an Mitteln, die Grösse der Directionskraft in grösster Schärfe durch Versuche zu bestimmen. Ueberlässt man den Körper, nach einer kleineren oder grösseren Ablenkung von der Gleichgewichtsstellung, sich selbst, so wird er mit der grössten Regelmässigkeit Schwingungen machen, deren Mitte mit dieser Stellung zusammenfällt, und deren Dauer von der Grösse der Directionskraft und dem Trägheitsmoment des Körpers abhängt.

Gehen wir jetzt zu der Voraussetzung über, dass ein horizontaler Magnetstab einen Bestandtheil des aufgehängten Körpers ausmache, so tritt eine zweite Directionskraft mit ins Spiel, und die Erscheinungen hängen von der Zusammensetzung der beiden Directionskräfte, nach den bekannten Regeln der Statik ab. Es sind in dieser Beziehung drei Fälle zu unterscheiden, indem die beiden Stellungen des Körpers, in welchen er vermöge jeder der beiden Kräfte für sich allein im Gleichgewichtszustande sein würde, entweder zusammenfallen, oder entgegengesetzt sein, oder einen Winkel mit einander machen können. Man sieht leicht, dass der Unterschied dieser drei Fälle auf dem Verhältniss der beiden Winkel beruht, welche einerseits die gerade Linie durch die beiden untern Anknüpfungspunkte der Fäden mit dem Magnetstabe, und andererseits die gerade Linie durch die beiden obern Befestigungspunkte mit dem magnetischen Meridian macht. Denkt man sich den Körper in derjenigen Gleichgewichtslage, die durch die Aufhängungsart allein bedingt wird, so wird für den ersten unsrer drei Fälle der Magnetstab im magnetischen Meridian sein müssen, und zwar in seiner natürlichen Lage (Nordpol auf der Nordseite); für den zweiten Fall muss er in verkehrter Lage im Meridian sein, und für den dritten muss er mit dem magne-
\par\clearpage
\SourceLeaf{367}\GaussVSourceFolio{361}{R}{IN DER INTENSITÄT DES ERDMAGNETISMUS BESTIMMTES INSTRUMENT.}
\noindent tischen Meridian einen Winkel machen. Der Kürze wegen will ich diese drei möglichen Lagen des Magnetstabs in dem Apparate die natürliche, die verkehrte und die transversale nennen.

Bei der natürlichen Lage wird durch die Einwirkung des Erdmagnetismus auf den Magnetstab die der Aufhängungsart entsprechende Gleichgewichtsstellung des Apparats nicht abgeändert, aber dieser mit einer verstärkten Kraft darin zurückgehalten, welche die Summe der beiden Directionskräfte ist.

Im zweiten Falle, der verkehrten Lage, hört zwar das Gleichgewicht in jener Stellung auch nicht auf, allein es ist nur dann stabil, wenn die magnetische Directionskraft kleiner ist als die Directionskraft vermöge der Aufhängungsweise, und der Apparat wird dann in dieser Stellung nur mit einer Kraft zurückgehalten, die die Differenz jener beiden Directionskräfte ist. Wäre hingegen umgekehrt die magnetische Directionskraft die grössere, so würde jenes Gleichgewicht nur ein instabiles sein, und der Apparat, einmal davon abgelenkt, würde nicht dahin zurückkehren, sondern sich immer weiter davon entfernen, und nur in der entgegengesetzten Stellung zur Ruhe kommen, wo der Stab seine natürliche Lage im Raume hat, aber die Aufhängungsfäden einander kreuzen.

Im dritten Falle endlich, wo die beiden Directionskräfte einen Winkel mit einander machen, wird der Conflict dieser beiden Kräfte durch eine Zwischenstellung vermittelt, wobei weder der Stab im Meridian, noch eine gerade Linie durch die untern Anknüpfungspunkte der Fäden der durch die obern parallel ist, und diese Zwischenlage sowohl, als die Kraft, mit welcher der Apparat in derselben zurückgehalten wird, richten sich nach dem statischen Gesetze der Zusammensetzung zweier Kräfte. Man übersieht nun aber zugleich, dass wenn der Apparat Mittel darbietet, die Winkel zwischen den drei in Rede stehenden Stellungen zu messen, das Verhältniss der beiden componirenden Directionskräfte sich berechnen lässt, und dass man folglich auch die magnetische Directionskraft in absolutem Maasse angeben kann, wenn die Directionskraft vermöge der Aufhängungsweise in absolutem Maasse bekannt ist. Unsere Aufgabe ist dann also gelöst. Am vortheilhaftesten ist es übrigens, das Einliegen des Magnetstabes relativ gegen die andern Theile des Apparats so einzurichten, dass jener in der vermittelten Gleichgewichtsstellung nahe einen rechten Winkel mit dem magnetischen Meridian macht, welchem Fall also die Benennung der transversalen Lage vorzugsweise angemessen ist. Theils ist nemlich dann die Ablenkung der Fäden
\par\GaussVSourceGathering{46}
\par\clearpage
\SourceLeaf{368}\GaussVSourceFolio{362}{L}{ÜBER EIN NEUES ZUR BEOBACHTUNG DER VERÄNDERUNGEN}
\noindent von ihrer Lage in Einer Ebene am grössten, und damit die Berechnung des Resultats am schärfsten, theils hat dann auch die kleine Veränderung der magnetischen Declination vermöge der stündlichen oder zufälligen Variationen auf die Stellung keinen merklichen Einfluss. Dagegen aber afficirt eine jede Veränderung in der Stärke des Erdmagnetismus die Stellung unmittelbar, und lässt sich mit derselben Leichtigkeit, Schnelligkeit und Schärfe sogleich erkennen und messen, wie das Spiel der Veränderungen der Declination am gewöhnlichen Magnetometer.

Die praktische Anwendbarkeit dieser Idee hatte ich schon vor mehreren Jahren durch vorläufige Versuche an einer freilich nur ganz rohen Vorrichtung bestätigt gefunden, wovon auch eine Andeutung in meinem Aufsatze über Erdmagnetismus und Magnetometer [S. 327 d. B.] gegeben ist. Seit kurzem habe ich aber einen vollkommneren Apparat ausführen lassen, und in der Sternwarte an dem Platze, wo sich bisher das Magnetometer mit fünfundzwanzigpfündigem Stabe befand, aufgehängt. Nach den bereits gegebenen Entwickelungen wird sich dieser Apparat kurz beschreiben lassen.

Er ist aufgehängt an zwei 17 Fuss langen Stahldrähten, oder genau zu reden, an einem einzigen, dessen Enden unten an dem Apparat geknüpft sind, während seine Mitte oben über zwei Cylinder geht, die ihn in schicklicher Entfernung (etwa $1\frac{1}{2}$ Zoll) auseinander halten: diese Einrichtung hat zugleich den Vortheil, dass die beiden Stränge von selbst gleiche Spannung haben. Die Aufhängung befindet sich oberhalb der Decke des Saals, und die Drähte hängen frei durch eine kreisrunde $3\frac{1}{2}$ Zoll weite Oeffnung in der Decke. Die Entfernung der Drähte von einander kann sowohl oben als unten nach Bedürfniss weiter oder enger gestellt werden. Der an den Drähten hängende Apparat selbst besteht aus vier Haupttheilen. Der erste, an welchem die Drähte fest sind, ist eine horizontale in Viertelsgrade auf Silber eingetheilte Kreisscheibe, von vier Zoll Durchmesser. Der zweite Theil besteht aus einer auf dem Limbus des Kreises, concentrisch mit diesem drehbaren Alhidade mit zwei Verniers, die einzelne Minuten geben; einer damit fest verbundenen ziemlich starken gegen die Kreisebene senkrechten Stange, und einem daran befindlichen sehr vollkommen kreisrunden Spiegel von $1\frac{1}{2}$ Zoll Durchmesser, in welchem man durch ein 16 Fuss entferntes Fernrohr das Bild eines Stücks einer in einzelne Millimeter eingetheilten unterhalb des Fernrohrs befestigten horizontalen Scale sieht. Auf diese Weise ist
\par\clearpage
\SourceLeaf{369}\GaussVSourceFolio{363}{R}{IN DER INTENSITÄT DES ERDMAGNETISMUS BESTIMMTES INSTRUMENT.}
\noindent also jede Veränderung in der Lage des Kreises zu erkennen und zu messen; kleine Veränderungen unmittelbar mit äusserster Schärfe durch die im Fernrohr sich zeigenden Scalentheile, grössere, indem man damit eine Alhidadenbewegung verbindet und die Verniers abliest. Der dritte Theil ist das unter dem Kreise befindliche Schiffchen, ein doppelter Rahmen, durch welchen der vierte Bestandtheil, ein fünfundzwanzigpfündiger starker Magnetstab gesteckt wird. Dieses Schiffchen ist gleichfalls um das Centrum des Kreises drehbar, und mit zwei auf dem Kreislimbus aufliegenden Verniers versehen, wodurch man die Grösse der Drehung auf die Minute messen kann.

Stellt man nun zuvörderst das Schiffchen so, dass der Apparat einerlei Gleichgewichtslage behauptet, es möge der Magnetstab im Schiffchen liegen, oder ein nicht magnetischer Körper von gleichem Gewicht, so ist dies die erste oder die zweite der vorhin unterschiedenen Hauptlagen, jenachdem der Magnetstab sich dabei in seiner natürlichen, oder in der verkehrten Lage befindet. Die erstere bietet keine besonders wichtige praktische Anwendung dar, und die Brauchbarkeit der zweiten ist an die Bedingung geknüpft, dass die magnetische Directionskraft etwas kleiner sein soll, als die Directionskraft vermöge der Aufhängungsart. Bei dem hiesigen Apparat ist jetzt das Verhältniss dieser Directionskräfte nahe wie 10 zu 11; die resultirende Directionskraft ist also nur der zehnte Theil der magnetischen Directionskraft. Wir haben also hier ein Analogon einer astatischen Magnetnadel, und jede fremde Kraft, die die Richtung einer einfachen Nadel stört, äussert hier eine zehnmal grössere Wirkung, als bei einer Aufhängung an Einem Faden Statt haben würde, und zwar, wie man leicht einsieht, in entgegengesetztem Sinn. Es ist hiedurch also unter anderen die Auflösung einer Aufgabe gegeben, mit welcher man sich früher ohne Erfolg wiederholt beschäftigt hat, nemlich die täglichen und stündlichen Variationen der magnetischen Declination vergrössert darzustellen. Öftere gleichzeitige Beobachtungen dieser Art, an diesem Apparat und am Magnetometer des magnetischen Observatorium haben zwar immer die befriedigendsten Resultate gegeben: inzwischen verliert doch diese Anwendung jetzt von ihrer Wichtigkeit, weil die gewöhnlichen Magnetometer schon die kleinsten Veränderungen mit aller zu wünschenden Schärfe geben, mithin das Bedürfniss einer Vergrösserung jetzt nicht mehr Statt findet.

Diese und andere Anwendungen beim verkehrten Einliegen des Stabes, auf
\par\GaussVSourceGathering{46\textsuperscript{*}}
\par\clearpage
\SourceLeaf{370}\GaussVSourceFolio{364}{L}{ÜBER EIN NEUES ZUR BEOBACHTUNG DER VERÄNDERUNGEN}
\noindent welche ich nachher noch zurückkommen werde, sind jedoch nur als untergeordnete zu betrachten: bei weitem wichtiger ist der Gebrauch des Apparats bei der dritten oder \textit{transversalen} Lage für die Intensität. Wenn man, von der natürlichen Lage ausgehend, durch eine Drehung des Schiffchens den Magnetstab aus dem magnetischen Meridian bringt, so muss sich der ganze Apparat, um zum Gleichgewicht zu kommen, um einen gewissen dem Verhältniss der beiden Directionskräfte entsprechenden Winkel zurückdrehen; die Differenz dieser beiden Winkel wird die Abweichung des Magnetstabes vom magnetischen Meridian in der Gleichgewichtsstellung sein, und man kann es leicht so einrichten, dass diese Abweichung nahe 90 Grad beträgt, wodurch die vorhin bereits angeführten Vortheile erreicht werden. Ganz vorzüglich eignet sich dann aber der Apparat zur Beobachtung der \textit{Änderungen} der Intensität, die sich unmittelbar durch den veränderten Stand kund geben. Dass dabei in Beziehung auf solche Änderungen, die erst nach längerer Zeit erfolgen, mehrere Umstände nicht unberücksichtigt bleiben dürfen, liegt unvermeidlich in der Natur der Sache selbst: namentlich erfordern jene, dass von Zeit zu Zeit durch (bekannte) geeignete Mittel untersucht werde, ob und in welchem Maasse die Stärke des Magnetismus im Stabe sich verändert habe; auch die Temperaturveränderungen kommen in Betracht, einmal insofern sie diese Stärke, und dann auch, insofern sie die Distanz und Länge der Aufhängungsdrähte, und damit die der Aufhängungsart zukommende Directionskraft afficiren. Aber in Beziehung auf die unregelmässigen in kurzen Zeitfristen wechselnden Veränderungen der Intensität leistet nun der Apparat ganz dasselbe, wie das Magnetometer in Beziehung auf ähnliche Änderungen der Declination; auch ist die Beobachtungsart an beiden Apparaten ganz gleich. Die Veränderungen der Intensität erhält man zunächst in Scalentheilen ausgedrückt, die man jedoch leicht auf Bruchtheile der Intensität selbst zurückführen kann. Unter den gegenwärtigen Verhältnissen des Apparats entspricht einem Scalentheile der 22000\textsuperscript{ste} Theil der ganzen Intensität.

Die freilich nur erst eine kurze Zeit umfassenden und nicht sehr zahlreichen bisherigen Erfahrungen an dem Apparat lassen doch schon einige nicht unwichtige Resultate erkennen.

Erstlich deuten die bisherigen Beobachtungen auf regelmässige von der Tageszeit abhängige Änderungen hin, die sich freilich mit unregelmässigen eben so häufig vermengen mögen, wie bei der Declination, und deren sichere Scheidung
\par\clearpage
\SourceLeaf{371}\GaussVSourceFolio{365}{R}{IN DER INTENSITÄT DES ERDMAGNETISMUS BESTIMMTES INSTRUMENT.}
\noindent Jahrelang fortgesetzte Beobachtungen erfordern wird. Wenn ich, nach so wenigen Erfahrungen, wie bisher vorliegen, mehr eine Vermuthung als ein Resultat aussprechen darf, so scheint der regelmässige Gang darin zu bestehen, dass die Intensität in den Vormittagsstunden abnimmt, so jedoch, dass sie schon eine oder zwei Stunden vor dem Mittage ihr Minimum erreicht, und von da an wieder zunimmt. Um doch vorläufig für das quantitative Verhältniss einen Anhaltspunkt zu bekommen, habe ich im August 1837 an 30 Tagen die Stellung Morgens um 10 Uhr und Nachmittags um 3 Uhr aufgezeichnet: das Resultat war, dass an 26 Tagen die Intensität Nachmittags grösser war, und nur an 4 Tagen kleiner, als Vormittags; der mittlere Unterschied betrug 39 Scalentheile, oder etwas mehr als den 600\textsuperscript{sten} Theil der ganzen Intensität. An den meisten jener Tage wurde der Stand des Apparats auch Vormittags um 9 Uhr aufgezeichnet; unter 28 Tagen waren 23, wo die Intensität um diese Stunde noch grösser war, als eine Stunde später, und nur an 5 Tagen fand das Umgekehrte Statt: der mittlere Unterschied betrug hier aber nur $11\frac{1}{2}$ Scalentheile, oder etwas mehr als den 2000\textsuperscript{sten} Theil der ganzen Intensität.

\expandafter\def\csname HistoricalNoteText371\endcsname{Auf ähnliche Art und mit gleichem Erfolge ist später auch in dem Termine vom 13.---14. November an beiden Apparaten beobachtet.}
Zweitens bestätigen mehrere sehr durchgreifende Beobachtungsreihen, dass unregelmässige, zuweilen sehr beträchtliche und in kurzen Zeitintervallen wechselnde Störungen bei der Intensität nicht weniger häufig vorgehen, wie bei der Declination, woran freilich auch an sich nach der Analogie nicht gezweifelt werden konnte. Dreimal schon sind eine beträchtliche Zeit hindurch an diesem Intensitätsapparat und gleichzeitig am Magnetometer des magnetischen Observatorium ununterbrochen fortgesetzte Aufzeichnungen gemacht; am 15. Julius von Morgens 6 Uhr bis Nachmittags 6 Uhr; dann in dem ordentlichen magnetischen Termin vom 29.---30. Julius, endlich in dem ausserordentlichen Termin vom 31. August bis zum 1. September, beidemal 24 Stunden; die Aufzeichnungen geschahen immer von 5 zu 5 Minuten. Graphische Darstellungen der beiden Termine, wo die Curven für die Änderungen sowohl der Intensität als der Declination gezeichnet sind, setzen dies in ein helles Licht. Die beiderseitigen Bewegungen haben zwar, wie sich von selbst versteht, nicht die geringste Ähnlichkeit mit einander; aber sehr bemerklich ist doch, dass wo die Declination stark gestört wurde, meistens auch in der Intensität starke Störungen eintraten\HistoricalNote{371}.
%
\expandafter\def\csname HistoricalNoteText376\endcsname{Die erste öffentliche Erwähnung dieser Versuche findet man in den Gött. gel. Anz. 1834, Aug. 9. Vergl. \textsc{Schumachers} Jahrbuch für 1836, [S. 339 d. B.].}
\expandafter\def\csname HistoricalNoteText376b\endcsname{Gött. gel. Anz. 1835, März 7. \textsc{Schumachers} Jahrbuch für 1836, [S. 341 d. B.]}
\par\clearpage
\SourceLeaf{372}\GaussVSourceFolio{366}{L}{ÜBER EIN NEUES ZUR BEOBACHTUNG DER VERÄNDERUNGEN}
Durch die Darstellung der Änderungen der Declination und der Intensität in zwei besondern Curven erhält man übrigens von dem Hergange der Störungen ein lange nicht so anschauliches Bild, wie durch ihre Vereinigung in eine einzige. Auf was es dabei ankommt, übersieht man am klarsten auf folgende Art. Eine vollständige Vorstellung der erdmagnetischen Kraft (nemlich des horizontalen Theils, wie immer stillschweigend verstanden wird) in jedem Augenblick kann man durch Eine gerade Linie geben, deren Länge der Intensität proportional ist, und die mit einer festen geraden Linie einen der Declination gleichen Winkel macht. Zur Darstellung der Kraft in mehrern auf einander folgenden Zeitpunkten lässt man den Anfangspunkt der verschiedenen geraden Linien unverändert, so dass die Endpunkte allein in Betracht kommen, die dann mit den entsprechenden Zeiten bezeichnet, und durch eine Linie vereinigt werden können. Die geraden Radien selbst werden gar nicht mitgezeichnet, und selbst der gemeinschaftliche Anfangspunkt wird bei einem nur einigermassen schicklichen Maassstab für die Darstellung immer weit ausserhalb der Zeichnung liegen. Diese Behandlung führt uns zugleich auf einen neuen Gesichtspunkt, aus welchem wir solche Veränderungen der beiden magnetischen Elemente betrachten können. Sie sind in der That nur die beiden horizontalen Componenten derjenigen vergleichungsweise immer sehr kleinen störenden Kraft, welcher in jedem Augenblick die mittlere erdmagnetische Kraft unterworfen ist, indem nemlich jene in zwei Richtungen, die eine \textit{im} magnetischen Meridian, die andere senkrecht gegen denselben zerlegt wird. Die zweite Componente wird unmittelbar durch das Magnetometer, die erste durch den neuen Apparat gegeben, wobei nur beide vor der Zeichnung auf ein gemeinschaftliches Maass zurückgeführt werden müssen.

Nur ein Umstand bei der Anwendung dieser an sich so anschaulichen Darstellungsart muss hier noch berührt werden, nemlich dass es nicht gut angeht, den Verlauf für einen ganzen Tag in Einer Zeichnung ohne Verwirrung darzustellen, wenn häufige schnell wechselnde Störungen vorkommen, da in diesem Fall die Curve eine grosse Menge von Verschlingungen darbietet: es wird dann nothwendig, kürzere Zeitabschnitte jeden für sich besonders zu zeichnen.

Halten wir die Leistungen des neuen Apparats und des Magnetometers zusammen, so ergibt sich, dass beide in Beziehung auf \textit{einige} Zwecke einander wechselseitig ergänzen müssen, in Beziehung auf andere hingegen gleiche Anwendbarkeit haben. Zur Bestimmung der absoluten Declination kann nur das Magneto-
\par\clearpage
\SourceLeaf{373}\GaussVSourceFolio{367}{R}{IN DER INTENSITÄT DES ERDMAGNETISMUS BESTIMMTES INSTRUMENT.}
\noindent meter dienen, nicht aber der neue Apparat: die Veränderungen der Declination, und besonders die schnell wechselnden lassen sich mit beiden verfolgen. Zur Bestimmung der absoluten Intensität können beide Apparate dienen, obwohl die Anwendung des Magnetometers etwas weniger complicirt ist, als der alleinige Gebrauch des neuen Apparats sein würde; aber jenes für sich allein kann die Intensität nur in ihrem Mittelwerthe während eines gewissen Zeitraumes geben, und die schnell wechselnden Änderungen in demselben entgehen diesem Instrumente gänzlich, während der neue Apparat diese auf das befriedigendste nachweist. Für alle sonstigen Anwendungen, z. B. um Magnetstäbe rücksichtlich ihrer magnetischen Stärke unter einander zu vergleichen; ferner, in Verbindung mit einem Multiplicator, für galvanometrische und telegraphische Zwecke, sind beide gleich brauchbar; ja in den beiden letztern Beziehungen hat der neue Apparat noch einen bedeutenden Vorzug, da man, wie schon bemerkt ist, in seiner Gewalt hat, ihn so nahe man will astatisch zu machen.

Ein paar Proben von der Empfindlichkeit des Apparats als Galvanometer dürfen hier wohl angeführt werden. Der den Magnetstab umgebende Multiplicator enthält 610 Umwindungen mit Seide übersponnenen Kupferdrahts, und ein galvanischer Strom hat in diesem allein schon eine Drahtlänge von mehr als 6000 Fuss zu durchlaufen. Diese Drahtlänge vergrössert sich auf 13000 Fuss, wenn der Strom zugleich nach dem physikalischen Cabinet geht. Gewöhnlich aber werden noch andere Apparate mit in die Kette gebracht, so dass bei manchen Versuchen die ganze Drahtlänge 40000 Fuss oder fast zwei Meilen beträgt. Dabei muss aber noch bemerkt werden, dass bei weitem der grösste Theil dieses Drahts sehr dünner ist, und dass diese Länge, insofern die Stärke des Stroms dadurch bedingt wird, einem etwa 8 Meilen langen Draht von derjenigen Stärke äquivalirt, welche der Verbindungsdraht zwischen der Sternwarte und dem physikalischen Cabinet hat. Trotz der so langen Kette geben nun selbst die schwächsten galvanischen Kräfte dem schweren Magnetstabe eine nicht bloss merkliche, sondern zu scharfen Messungen hinreichende Ablenkung. Dies gilt z. B. vom Thermogalvanismus, in Beziehung auf welchen manche Physiker die irrige Vorstellung haben, als ob er eine sehr lange Kette nicht durchdringen könne. Bei den hiesigen Vorrichtungen, und unter Anwendung eines thermogalvanischen Apparats von eigenthümlicher Construction, reicht die Berührung der Verbindungsstelle mit dem Finger hin, jene Wirkung hervorzubringen.

\par\clearpage
\SourceLeaf{374}\GaussVSourceFolio{368}{L}{ÜBER EIN NEUES ZUR BEOBACHTUNG DER VERÄNDERUNGEN}
Zu einer andern interessanten Bemerkung gibt die Anwendung auf die gewöhnliche Reibungselektricität Veranlassung. Dass diese, durch einen Multiplicator geleitet, die Magnetnadel auf ganz ähnliche Art ablenkt, wie ein hydrogalvanisch erregter Strom, hat bekanntlich \textsc{Colladon} entdeckt, dessen Anfangs bezweifelte Versuche späterhin durch \textsc{Faraday} bestätigt sind. Der letztere Physiker hat zuerst ins Licht gesetzt, dass in einer sehr starken elektrischen Batterie nicht mehr Elektricität entwickelt ist, als schon sehr geringe hydrogalvanische Erregungsmittel in wenigen Secunden durch einen Leitungsdraht von mässiger Länge treiben. Mit den hiesigen Apparaten war zwar gleichfalls schon vor mehreren Jahren sowohl die Realität, als die geringe Grösse der elektromagnetischen Wirkung der Maschinenelektricität durch Versuche bestätigt gefunden: es schien jedoch der Mühe werth, diese Versuche mit Hülfe des neuen so viel empfindlichern Apparats zu wiederholen. Anstatt eine Leidner Flasche oder eine Batterie von Flaschen durch die Drahtkette zu entladen (wie \textsc{Colladon} und \textsc{Faraday} gethan hatten), wurde nur Conductor und Reibzeug einer im physikalischen Cabinet stehenden Elektrisirmaschine mit den Enden der zur Sternwarte gehenden und mit Inbegriff des Multiplicators 13000 Fuss langen Drahtkette verbunden, und die Elektrisirmaschine anhaltend mit gleichförmiger Geschwindigkeit gedreht; geschah dies mit einer Geschwindigkeit von Einer Umdrehung auf die Secunde, so wurde dadurch der fünfundzwanzigpfündige Magnetstab im neuen Apparat in der Sternwarte in einer Ablenkung von 144 Scalentheilen (etwas über 50 Minuten) erhalten, positiver oder negativer, je nach der Richtung, in welcher die Elektricität den Multiplicator durchströmte, und in den Versuchen zeigte sich alle nur zu wünschende Regelmässigkeit. Aber als besonders merkwürdig erscheint dabei der Umstand, dass die elektromagnetische Wirkung dieselbe blieb, wenn man auch der Kette durch Hineinbringen andrer Apparate eine Länge von einer ganzen Meile gab. Dies könnte ein wesentlicher Unterschied von andern, hydrogalvanisch, thermogalvanisch, oder durch Induction erzeugten Strömen scheinen, deren durch die Grösse der elektromagnetischen Wirkungen sich äussernde Intensität allemal desto kleiner wird, je mehr man die Leitung verlängert. Ich finde aber darin nur eine schlagende Bestätigung der Theorie, welcher zufolge die durch ungleiche elektromagnetische Wirkung sich äussernde ungleiche Intensität zweier galvanischen Ströme nichts weiter ist, als ungleiche Menge in bestimmter Zeit jedem Querschnitt der Leitung durchströmender Elektricität.
\par\clearpage
\SourceLeaf{375}\GaussVSourceFolio{369}{R}{IN DER INTENSITÄT DES ERDMAGNETISMUS BESTIMMTES INSTRUMENT.}
\noindent Bei den andern Erzeugungsarten entwickelt eine gegebene elektromotorische Kraft desto weniger Elektricität in gegebener Zeit, je grösser der Widerstand ist, welchen die längere Kette dem Strome entgegenstellt: bei unserm Versuch hingegen hängt die Menge der bewegten Elektricität bloss von dem Spiel der Maschine ab, und \textit{alle} in Funkenform auf den Conductor überspringende Elektricität muss die ganze Kette, sie mag kurz oder lang sein, durchlaufen, um sich mit der entgegengesetzten des Reibzeugs auszugleichen.

Um auch noch den Vorzug des neuen Apparats vor dem Magnetometer bei der elektromagnetischen Telegraphie nachweisen zu können, wird die Art, \textit{wie} durch galvanische Ströme telegraphische Zeichen hervorgebracht werden, erst etwas näher betrachtet werden müssen.

\expandafter\def\csname HistoricalNoteText375\endcsname{Nach einer mir von Hrn. von \textsc{Humboldt} mitgetheilten Notiz hatte schon zehn Jahre früher \textsc{Bétancourt} eine Drahtkette von Aranjuez nach Madrid gezogen, vermittelst welcher die Entladung einer Leidner Flasche zu einer telegraphischen Signalisirung dienen sollte. Obgleich nähere Umstände über den Erfolg nicht bekannt zu sein scheinen, so ist doch an dem Gelingen eines solchen Versuchs, wenn er zweckmässig ausgeführt wird, nicht zu zweifeln. Aber immer müsste wohl eine solche Methode auf die Signalisirung eines Ja oder Nein auf eine oder ein Paar im Voraus verabredete Fragen beschränkt bleiben.}
Sobald man wusste, dass die Wirkungen einer \textsc{Volta}ischen Säule sich durch eine sehr lange Kette fortpflanzen, lag der Gedanke sehr nahe, diese Naturkräfte zu telegraphischen Zwecken zu benutzen, und schon vor fast 30 Jahren\HistoricalNote{375}, also zu einer Zeit, wo man erst einen kleinen Theil der galvanischen Wirkungen kannte, schlug \textsc{Sömmering} die Gasentwicklung dazu vor: bei weitem mehr geeignet für zusammengesetzte Signalisirungen sind aber die erst später bekannt gewordenen magnetischen Wirkungen galvanischer Ströme; indessen ist es auffallend, dass seit \textsc{Oersted}'s Entdeckung eine ziemliche Anzahl Jahre verstrichen ist, ehe jemand an diesen Gebrauch gedacht zu haben scheint. Freilich ist ein gründliches Urtheil über die Anwendbarkeit im Grossen nicht möglich ohne eine genaue quantitative Kenntniss der Schwächung galvanischer Ströme in Folge der Länge und Beschaffenheit der Leitungsdrähte, wovon man vor \textsc{Ohm} und \textsc{Fechner} sehr unvollkommene und unrichtige Vorstellungen hatte. Nachdem im Jahr 1833, hauptsächlich um ähnliche Untersuchungen über das Gesetz der Stärke galvanischer Ströme nach Verschiedenheit der Umstände in grossem Maassstabe anstellen zu können, zwischen der hiesigen Sternwarte und dem physikalischen Cabinet eine Drahtverbindung gemacht war, von welcher grossartigen Anlage das Ver-
\GaussVSourceGathering{47}
\par\clearpage
\SourceLeaf{376}\GaussVSourceFolio{370}{L}{ÜBER EIN NEUES ZUR BEOBACHTUNG DER VERÄNDERUNGEN}
\noindent dienst der sehr schwierigen Ausführung allein dem Herrn Professor \textsc{Weber} gehört, wurde diese Kette gleich vom Anfang an oft zu telegraphischen Zeichen benutzt, nicht bloss zu einfachen, um täglich die Uhren zu vergleichen, sondern versuchsweise auch zu zusammengesetzten; und die Möglichkeit, Buchstaben, Wörter und ganze Phrasen zu signalisiren, wurde dadurch schon damals zu einer evidenten Thatsache\HistoricalNote{376}. Bei diesen Versuchen wurde ein hydrogalvanisch und nur mit schwachen Mitteln, nemlich einem einzigen oder einem doppelten Plattenpaar und ungesäuertem Wasser, erregter Strom angewandt; ich halte mich jedoch nicht dabei auf, das damals gebrauchte Verfahren hier umständlich zu beschreiben, da ich später ein davon ganz verschiedenes an dessen Stelle gesetzt habe. Bei jenem Verfahren blieb die Unbequemlichkeit, dass durch unsere einfache Kette und nach der Einrichtung der Apparate, bei welchen dergleichen Versuche nur eine Nebensache waren, in Einer Minute sich nicht mehr als zwei Buchstaben signalisiren liessen. Auch bei einer abgeänderten bloss für das Telegraphiren berechneten Einrichtung hätte diese Geschwindigkeit (mit welcher übrigens offenbar die Länge der Kette oder die Entfernung der Endpunkte gar nichts zu thun hat) sich nicht viel vergrössern lassen, so lange nur eine einfache Kette angewandt würde, wohl aber in hohem Grade mit einer vielfachen: allein eine solche einzurichten, war hier kein hinlänglicher Beweggrund vorhanden, da theils der Erfolg an sich gar nicht zweifelhaft sein konnte, theils der eigentlich wissenschaftliche Nutzen einer solchen vielfachen Kette mit den bedeutenden Kosten in keinem Verhältniss gestanden haben würde.

Dagegen hat mich die Theorie der Inductionsgesetze auf ein ganz verschiedenes Verfahren geführt, wonach schon seit mehr als zwei Jahren eine einfache Kette mit dem vollkommensten Erfolge zu einem viel schnelleren Telegraphiren dient; und es wird mir um so eher verstattet sein, bei demselben noch etwas zu verweilen, da ich bisher noch nichts Näheres darüber öffentlich bekannt gemacht habe.

Die Vorrichtung, welche ich einen Inductor nenne, habe ich schon vor mehreren Jahren anderwärts beschrieben{\GaussNewcommand{\thefootnote}{**)}\HistoricalNote{376b}}. Ich muss jedoch bemerken, dass anstatt des in der ersten Nachricht beschriebenen Inductors von 1050 Umwindun-
\par\clearpage
\SourceLeaf{377}\GaussVSourceFolio{371}{R}{IN DER INTENSITÄT DES ERDMAGNETISMUS BESTIMMTES INSTRUMENT.}
\noindent gen, und des nachher auf 3537 Umwindungen verstärkten, gegenwärtig einer von 7000 Umwindungen gebraucht wird, worin die Drahtlänge allein mehr als 7000 Fuss beträgt. Durch eine äusserst einfache Manipulation mit diesem Inductor (dadurch nemlich, dass man ihn von einem doppelten Magnetstab, über welchen er zu Anfang geschoben ist, schnell abzieht und sogleich wieder, ohne ihn umzukehren in die vorige Lage zurückbringt) wird bewirkt, dass schnell nach einander zwei starke entgegengesetzte galvanische Ströme durch den Leitungsdraht gehen, deren jeder nur eine äusserst kurze Zeit dauert. Die Wirkung dieser beiden Ströme auf eine wo immer in der Kette befindliche, von einem Multiplicator umgebene Magnetnadel besteht darin, dass dieser für einen Augenblick eine sehr lebhafte Geschwindigkeit ertheilt, aber dann sogleich vollkommen wieder aufgehoben wird. Die Nadel macht also eine sehr lebhafte, aber nur kleine Bewegung, nach Gefallen rechts oder links, und steht dann sogleich wieder ganz still.

Dass sich nun die Abwechslungen solcher zuckenden Bewegungen auf mancherlei Art combiniren und zur Signalisirung von Buchstaben benutzen lassen, ist von selbst klar. Die Zeichen möglichst schnell und präcis zu geben, so wie, von der andern Seite, sie mit Leichtigkeit und Schnelligkeit zu lesen, wird allerdings eine gewisse Einübung erforderlich sein: aber auch schon, ohne sich eine solche besonders angeeignet zu haben, kann man, wie öftere Erfahrungen gezeigt haben, in Einer Minute füglich etwa sieben Buchstaben signalisiren. Wollte man für die Manipulation eigne \textit{mechanische} Vorrichtungen treffen, so würde sich ohne Zweifel die Schnelligkeit und Präcision noch bedeutend erhöhen lassen.

Gerade bei dieser Art des Telegraphirens hat nun der neue Apparat einen bedeutenden Vorzug vor dem Magnetometer, und zwar wegen folgender Umstände. Obgleich die beiden entgegengesetzten Impulse, aus welchen Ein einfaches Zeichen besteht, ihrer \textit{Stärke} nach \textit{genau gleich} sind, und daher der zweite genau eben so viel Geschwindigkeit vernichtet, als der erste hervorgebracht hat, so kann dennoch die Nadel zwischen den Zeichen nicht in absoluter Ruhe sein, weil diese nur da möglich ist, wo jene sich in ihrer natürlichen Gleichgewichtsstellung befindet. Ist sie auch, \textit{vor} einem Zeichen, in dieser Stellung, so wird sie doch eben \textit{durch} das Zeichen etwas, wenn auch nur wenig, daraus verrückt, und die auf die Nadel wirkende Directionskraft strebt dann, sie nach derselben zurückzuführen. Wenn nun gleich so, in Folge Eines Zeichens, nur eine äusserst
\GaussVSourceGathering{47\textsuperscript{*}}
\par\clearpage
\SourceLeaf{378}\GaussVSourceFolio{372}{L}{ÜBER EIN NEUES ZUR BEOBACHTUNG DER VERÄNDERUNGEN}
\noindent schwache Bewegung entstehen kann, so wird doch nach einer grossen Menge von Zeichen durch Anhäufung eine beträchtliche Entfernung von der natürlichen Gleichgewichtsstellung eintreten können, mithin in Folge derselben auch zwischen den Zeichen so viel Bewegung, dass die Zeichen dadurch etwas von ihrer scharfen Ausprägung verlieren. Diese Störung tritt nun, wie man bei einiger Überlegung leicht einsieht, unter sonst gleichen Umständen nachtheiliger hervor, wenn die Nadel, an deren zuckenden Bewegungen die Zeichen beobachtet werden, eine kurze, als wenn sie eine lange Schwingungsdauer hat, daher mehr an dem Magnetometer des magnetischen Observatoriums, als an dem in der Sternwarte aufgehängt gewesenen mit fünfundzwanzigpfündiger Nadel; noch weniger hingegen, als bei letzterem, an dem neuen jetzt dessen Stelle einnehmenden Apparat, wenn dessen Magnetstab in der verkehrten Lage zu einer fast astatischen Nadel eingerichtet ist. In der That wird dann dieselbe, selbst nach einer beträchtlichen Entfernung von ihrer Gleichgewichtsstellung, von der sie dahin zurücktreibenden, vergleichungsweise schwachen, Directionskraft in keine die Zeichen erheblich störende Bewegungen versetzt, während der Strom im Multiplicator eben so stark auf sie wirkt, und also eben so grosse Zuckungen hervorbringt, als gehörte sie zu einem gewöhnlichen Magnetometer.

Gegen die Nachtheile und Unbequemlichkeiten unzeitiger Schwingungsbewegungen, sowohl bei dieser Art des Telegraphirens, als bei manchen andern Anwendungen der magnetischen Apparate, leistet übrigens eine eigne Vorrichtung, die ich vor kurzem habe ausführen lassen, ungemein nützliche Dienste. Ich nenne diese Vorrichtung einen \textit{Dämpfer}, da ihre Wirkung darin besteht, Schwingungsbewegungen, die sonst mit sehr langsamer Abnahme viele Stunden fortdauern würden, in sehr kurzer Zeit ganz zu vernichten. Diese Wirkung leistet der vorerst nur für das Magnetometer des magnetischen Observatoriums angefertigte Dämpfer in ganz eminentem Grade, so dass die grössten Schwingungsbewegungen in wenigen Minuten gänzlich erlöschen. Eine ähnliche Vorrichtung kann aber bei jeder schwingenden Nadel, bei einem Magnetometer oder bei dem neuen hier in Rede stehenden Apparate angebracht werden, und wird bei allen Apparaten, die zum Telegraphiren nach der hier beschriebenen Methode ernstlich angewandt werden sollen, einen wesentlichen Bestandtheil ausmachen müssen. Eine ausführlichere Erklärung dieser Vorrichtung würde aber von dem gegenwärtigen Gegenstande zu weit abführen.

\par\clearpage
\SourceLeaf{379}\GaussVSourceFolio{373}{R}{IN DER INTENSITÄT DES ERDMAGNETISMUS BESTIMMTES INSTRUMENT.}
In obigem ist dem neuen Apparate noch keine besondere Benennung beigelegt. Nach seiner wichtigsten Anwendung könnte man ihn einen Intensitätsmesser nennen. In so fern er aber zu eben so mannichfaltigen scharfen magnetischen Messungen dient, wie das Magnetometer, hätte er wohl eben so gut auf \textit{dieselbe} Benennung Anspruch. Der wesentlichste Unterschied ist der, dass der neue Apparat an \textit{zwei} Fäden aufgehängt ist, wodurch eben eine \textit{neue} Directionskraft gewonnen wird, mit welcher die magnetische commensurabel ist. Die übrigen Unterschiede, namentlich die Art, wie der Spiegel angebracht ist, ferner die Mittel zur Messung der Drehung der einzelnen Bestandtheile gegen einander, sind nothwendige sich von selbst ergebende Bedingungen für die zu erreichenden Zwecke. Man könnte daher dem neuen Apparat ein \textit{Bifilar-} oder \textit{Bipensil-Magnetometer} nennen, um es von dem ältern Instrumente, dem einfachen oder Unifilar-Magnetometer zu unterscheiden. Ich darf wohl meine Überzeugung aussprechen, dass einer allgemeinern Verbreitung desselben, und besonders einer Anwendung in den Terminsbeobachtungen neben dem einfachen Magnetometer an mehrern weit von einander entlegenen Orten, bedeutende Fortschritte unsrer Kenntniss der wunderbaren Störungen des Erdmagnetismus bald folgen werden.

\par\vspace{3\baselineskip}
\centerline{\rule{.253\linewidth}{.35pt}}
\par\clearpage
\fancyhead[L]{\small SCHWINGUNGSDAUER EINER MAGNETNADEL.}
\SourceLeaf{380}\GaussVSourceUnnumbered
\pdfbookmark[0]{Anleitung zur Bestimmung der Schwingungsdauer einer Magnetnadel. 1837}{orig-schwingungsdauer-1837}\hypertarget{orig-schwingungsdauer-1837}{}\zlabel{orig-schwingungsdauer-1837}
\vspace*{1.05in}
{\centering
\resizebox{.34\linewidth}{!}{ANLEITUNG ZUR BESTIMMUNG}\par
\vspace{.43\baselineskip}
\resizebox{.66\linewidth}{!}{DER SCHWINGUNGSDAUER EINER MAGNETNADEL.}\par
\vspace{1.35\baselineskip}
\begin{minipage}{.78\linewidth}
\hrule height .35pt\relax
\vspace{.23\baselineskip}
\centering
\resizebox{.855\linewidth}{!}{Resultate aus den Beobachtungen des magnetischen Vereins.\quad 1837.\quad IV.}\par
\vspace{.25\baselineskip}
\hrule height .35pt\relax
\end{minipage}\par
}
\vspace{.7\baselineskip}

Die Aufgabe, zu deren Auflösung hier eine Anleitung gegeben werden soll, hat ein mehrseitiges Interesse. Eine wenn auch noch nicht sehr genaue Kenntniss der Schwingungsdauer ist schon zur Ausübung der für die Bestimmung des Ruhestandes der Nadel gegebenen Vorschriften nothwendig (\textit{Res.} von 1836, II.): zur Ausmittelung der absoluten Intensität des Erdmagnetismus hingegen ist der auf das schärfste bestimmte Werth der Schwingungsdauer ein wesentliches Element. Aber auch an sich kann die Ausübung der zur Bestimmung der Schwingungsdauer gehörenden Operationen wie eine gute Vorübungsschule für astronomische Beobachtungen betrachtet werden, da jene namentlich mit den Beobachtungen der Sterndurchgänge am Mittagsfernrohr die grösste Ähnlichkeit, aber vor denselben den Vorzug haben, dass sie grösserer Schärfe fähig sind, und, durch ungünstigen Luftzustand ungestört, jede Stunde nach Gefallen vorgenommen werden können. Es scheinen daher auch solche Beobachtungen am Magnetometer besonders dazu geeignet zu sein, über einen bisher noch nicht genügend aufgeklärten Gegenstand Licht zu verbreiten, nemlich über die constanten Differenzen zwischen den Resultaten verschiedener Beobachter am Mittagsfernrohr, welche doch nur daher rühren können, dass die optischen oder die akustischen Eindrücke oder beide, bei verschiedenen Personen und nach Verschiedenheit der Umstände nicht gleichzeitig ins Bewusstsein kommen.

Die Schwingungsdauer einer Nadel ist die Zwischenzeit zwischen zwei auf einander folgenden äussersten Stellungen (Elongationen) derselben. Die Nadel
\par\clearpage
\SourceLeaf{381}\GaussVSourceFolio{375}{R}{ANLEITUNG ZUR BESTIMMUNG DER SCHWINGUNGSDAUER EINER MAGNETNADEL.}
\noindent befindet sich in jeder Elongation streng genommen ohne alles Verweilen; allein, da die Geschwindigkeit der Bewegung bis zum Verschwinden nach der Stetigkeit abnimmt, und eben so von da an wieder zunimmt, so erscheint sie für unsere Sinne um die Zeit der Elongation mit einer grössern oder geringern Dauer als ruhend, welche aber freilich als solche bei kurzen Schwingungszeiten und grossen Bögen kaum erkannt wird. In allen Fällen aber bleibt eine solche unmittelbare Auffassung des Zeitpunkts der Elongation an Schärfe weit zurück gegen eine mittelbare Bestimmung durch correspondirende Beobachtungen, indem man nemlich das Mittel aus den beiden Zeiten nimmt, wo ein und derselbe Theilstrich der Scale beim Hin- und Rückgange auf dem Vertikalfaden des Fernrohrs erscheint.

Im Allgemeinen ist es am vortheilhaftesten, dazu einen Theilstrich in oder nahe bei der Mitte des Schwingungsbogens zu wählen, theils weil da die Bewegung am schnellsten, mithin die Beobachtung der Zeit selbst am schärfsten ist, theils weil beim Beobachten mehrerer auf einander folgender Schwingungen die Zwischenzeiten zwischen den Aufzeichnungen nahe gleich werden. In einzelnen Fällen, namentlich bei sehr langer Schwingungsdauer, kann es übrigens allerdings zuweilen vortheilhaft sein, andere oder selbst mehrere verschiedene Scalenstellen anzuwenden, was jedoch hier bei Seite gesetzt bleiben kann.

Bei kleinen Schwingungen thut man wohl, den der Mitte nächsten Theilungspunkt selbst zu wählen, bei grössern ziehe man den bequemer zu beachtenden nächsten Theilstrich bei den Fünfern oder Zehnern der Scale vor; bei sehr grossen Schwingungen hingegen wird es wegen der grossen Schnelligkeit, mit welcher die Mitte der Scale durch das Gesichtsfeld geht, nothwendig, die gewählte Stelle der Scale, etwa durch einen nicht zu feinen über die Scale gehängten schwarzen Faden, gehörig augenfällig zu machen.

Wenn der Vorübergang am Faden nicht genau mit einem Secundenschlage zusammenfällt, so setzt man den Bruchtheil nach dem geschätzten Verhältniss der beiden Entfernungen an, in welchen die betreffende Scalenstelle vom Faden beim vorhergehenden und folgenden Sekundenschlage erscheint, eben so wie es die meisten Astronomen beim Beobachten am Mittagsfernrohr gewohnt sind. Man theilt also, unmittelbar, nicht die Zeit, sondern den Raum.

Die Bestimmung der Schwingungsdauer aus einer einzigen Schwingung ist natürlich nur einer sehr beschränkten Schärfe fähig; man gründet deshalb jene immer auf eine grössere Anzahl auf einander folgender Schwingungen. Zwar ist
%
\expandafter\def\csname HistoricalNoteText391\endcsname{Ein Mangel in der festen Verbindung der Theile des schwingenden Apparats unter einander hat immer eine schnelle unregelmässige Abnahme der Schwingungsbögen zur Folge.}
\expandafter\def\csname HistoricalNoteText382\endcsname{Dass zu einer Zeit, wo die Declination schnell wechselnde starke Änderungen erleidet, \textit{sehr kleine} Schwingungen (die aber schon an sich zur Bestimmung der Schwingungsdauer wenig tauglich sind) eine ganz entstellte Dauer zeigen können, braucht kaum bemerkt zu werden.}
\par\clearpage
\SourceLeaf{382}\GaussVSourceFolio{376}{L}{ANLEITUNG ZUR BESTIMMUNG}
\noindent allerdings die Schwingungsdauer von veränderlichen Elementen abhängig, und daher auch, selbst streng genommen, beständigen Veränderungen unterworfen: allein von ganz ungewöhnlichen Fällen abgesehen\HistoricalNote{382}, wird diese Veränderlichkeit während einer nicht ganz kleinen Zeit als ganz unmerklich zu betrachten sein, so wie jedenfalls der aus einer beträchtlichen Anzahl von Schwingungen abgeleitete Werth der Dauer Einer Schwingung, dem Mittelwerthe der einzelnen in Betracht kommenden Elemente während dieser Zeit entsprechen wird. Es ist aber offenbar gar nicht nöthig, den Bewegungen der Nadel während eines solchen Zeitraumes ununterbrochen zu folgen, sondern es reicht hin, die Zeiten der ersten und der letzten Elongation zu kennen, so bald man von der Schwingungsdauer einen so weit genäherten Werth besitzt, dass über die \textit{Anzahl} der Schwingungen während des verflossenen Zeitraums kein Zweifel übrig bleiben kann, was dadurch noch erleichtert wird, dass man allemal (nach der Gleichnamigkeit oder Ungleichnamigkeit der ersten und letzten Elongation) im Voraus weiss, ob diese Anzahl gerade oder ungerade ist.

Wenn die Schwingungsdauer nicht gar zu klein ist, so können zwischen den Vorübergängen auch die Elongationen selbst (nemlich die äussersten Scalentheile) mit aufgezeichnet werden, um daraus die zur schärfern Berechnung der Schwingungsdauer nöthigen Amplituden ableiten zu können, deren successive Abnahme überdies an sich zu merkwürdigen Betrachtungen Anlass gibt.

Die Behandlung der Beobachtungen selbst, um Resultate aus ihnen zu gewinnen, wird sich am besten an einem Beispiele zeigen lassen, wozu hier Beobachtungen am Magnetometer der Sternwarte mit fünfundzwanzigpfündigem Stabe, vom 29. November 1835 gewählt werden. Die folgende Tafel I. enthält zuerst die rohen Beobachtungen.

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{r|r||r|r||r|r||r|r}
& $1755.1$ && $497.8$ && $645.9$ && $1232.1$ \\[-4pt]
$21^{\mathrm{h}}55'26''9$ && $23^{\mathrm{h}}38'49''2$ && $1^{\mathrm{h}}10'12''6$ && $2^{\mathrm{h}}49'19''7$ & \\[-4pt]
& $266.0$ && $1502.2$ && $1341.5$ && $775.9$ \\[-4pt]
$56\quad8.4$ && $39\quad31.5$ && $54.2$ && $50\quad1.5$ & \\[-4pt]
& $1751.8$ && $500.1$ && $647.3$ && $1231.0$ \\[-4pt]
$51.2$ && $40\quad13.6$ && $11\quad37.0$ && $44.1$ & \\[-4pt]
& $268.5$ && $1499.1$ && $1339.4$ && $776.4$ \\[-4pt]
$57\quad33.0$ && $56.0$ && $12\quad18.4$ && $51\quad25.8$ & \\[-4pt]
& $1748.9$ && $502.6$ && $648.7$ && $1228.7$ \\[-4pt]
$58\quad15.5$ && $41\quad38.1$ && $13\quad1.3$ && $52\quad8.5$ & \\[-4pt]
& $271.6$ && $1496.5$ && $1337.0$ && $778.0$ \\[-4pt]
$57.4$ && $42\quad20.3$ && $43.0$ && $50.0$ & \\[-4pt]
& $1744.2$ && $506.0$ && $650.7$ && $1227.0$
\end{tabular}\endgroup
\end{center}

\par\clearpage
\SourceLeaf{383}\GaussVSourceFolio{377}{R}{DER SCHWINGUNGSDAUER EINER MAGNETNADEL.}
Diese Beobachtungen bestehen, wie man sieht, aus vier Sätzen; die erste Columne enthält die Zeiten der Vorübergänge des Scalenpunktes 1000, die zweite die Elongationspunkte, diesmal mit der Elongation anfangend, die dem ersten Vorübergange voranging, und mit derjenigen schliessend, die auf den letzten Vorübergang folgte. Wenn man die Elongationen nicht mit beobachtet, so thut man wohl, bei jedem Vorübergange anzumerken, ob wachsende oder abnehmende Zahlen durchgingen; nach der in Göttingen befolgten Art so:
\begin{center}
\begin{tabular}{l}
$21^{\mathrm{h}}55'26''9-$ \\
$\phantom{21^{\mathrm{h}}}56\quad8.4+$ \\
u. s. f. \\
$23^{\mathrm{h}}38'49''2+$ \\
u. s. w.
\end{tabular}
\end{center}

Dies ist deswegen nöthig, um unterscheiden zu können, welche der aus den Vorübergängen abgeleiteten Elongationszeiten sich auf Minima oder Maxima beziehen. Bei der Zählung der Elongationszeiten haben wir die Gewohnheit angenommen, die erstern durch gerade, die andern durch ungerade Zahlen zu bezeichnen. Es wird daher der aus den beiden ersten Vorübergängen abgeleiteten Elongationszeit $21^{\mathrm{h}}55'47''65$ die Zahl 0 vorgesetzt u. s. f.

Die folgende Tafel II. enthält nun die nächsten aus den unmittelbaren Beobachtungen berechneten Resultate.
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|r||r|r|r}
0 & $21^{\mathrm{h}}55'47''65$ & $21^{\mathrm{h}}55'47''65$ & 277 & $1^{\mathrm{h}}10'33''40$ & $21^{\mathrm{h}}55'49''54$ \\
1 & $56\quad29.80$ & $47.62$ & 278 & $11\quad15.60$ & $49.56$ \\
2 & $57\quad12.10$ & $47.74$ & 279 & $11\quad57.70$ & $49.48$ \\
3 & $57\quad54.25$ & $47.71$ & 280 & $12\quad39.85$ & $49.45$ \\
4 & $58\quad36.45$ & $47.73$ & 281 & $13\quad22.15$ & $49.57$ \\[7pt]
147 & $23\quad39\quad10.35$ & $21\quad55\quad49.89$ & 418 & $2\quad49\quad40.60$ & $21\quad55\quad49.36$ \\
148 & $39\quad52.55$ & $49.91$ & 419 & $50\quad22.80$ & $49.38$ \\
149 & $40\quad34.80$ & $49.98$ & 420 & $51\quad4.95$ & $49.35$ \\
150 & $41\quad17.05$ & $50.05$ & 421 & $51\quad47.15$ & $49.37$ \\
151 & $41\quad59.20$ & $50.02$ & 422 & $52\quad29.25$ & $49.29$
\end{tabular}\endgroup
\end{center}

In der zweiten Columne stehen hier die sich ergebenden Elongationszeiten. Die Bezifferung, in der ersten Columne, hat man, für die fünf ersten von selbst; für die spätern findet sie sich auf folgende Art.

\par\GaussVSourceGathering{48}
\par\clearpage
\SourceLeaf{384}\GaussVSourceFolio{378}{L}{ANLEITUNG ZUR BESTIMMUNG}
Die Vergleichung der. Elongation 0 mit 4 gibt als genäherten Werth der Schwingungsdauer $42''20$; dividirt man damit die Zwischenzeit zwischen der Elongation 4 und der nächstfolgenden, $1^{\mathrm{h}}40'33''90$, und erinnert sich, dass die Ordnungszahl der letztern eine ungerade sein muss, so lässt der Quotient $142.983$ keinen Zweifel übrig, dass zwischen jenen beiden Elongationen 143 Schwingungen verflossen sein müssen; denn in der That, wollte man 141 oder 145 annehmen, so würde die Schwingungsdauer $42''7936$ oder $41''6131$ sich ergeben, viel zu stark von dem genäherten Werthe $42''20$ abweichend, um zulässig zu sein. Von 143 Schwingungen ausgehend, findet man die Schwingungsdauer $42''1951$, die man bei dem Übergange zu den folgenden Beobachtungssätzen zum Grunde legen könnte, um ihre Bezifferung zu erhalten, obwohl in dem gegenwärtigen Falle, wo keine \textit{sehr} langen Unterbrechungen vorkommen, auch schon der erste genäherte Werth überall ausreicht.

Um die Schwingungsdauer genauer zu erhalten, und selbst ihre Veränderlichkeit im Laufe der ganzen Beobachtungsreihe zu erkennen, kann man nun zuerst den ersten Satz mit dem zweiten auf folgende Art vergleichen. Die Dauer von 147 Schwingungen findet sich aus
\begin{center}
\begin{tabular}{rcl}
$0\text{—}147$ & $.\ .\ .\ .\ .$ & $1^{\mathrm{h}}43'22''70$\\
$1\text{—}148$ & & $\phantom{1^{\mathrm{h}}43'}22.75$\\
$2\text{—}149$ & & $\phantom{1^{\mathrm{h}}43'}22.70$\\
$3\text{—}150$ & & $\phantom{1^{\mathrm{h}}43'}22.80$\\
$4\text{—}151$ & & $\phantom{1^{\mathrm{h}}43'}22.75$
\end{tabular}
\end{center}
im Mittel $1^{\mathrm{h}}43'22''74$ oder die Dauer Einer $=42''19551$. Auf gleiche Weise erhält man die Schwingungsdauer zwischen dem zweiten und dritten Satze $=42''17654$, zwischen dem dritten und vierten $=42''17879$, und zwischen dem ersten und vierten oder das Mittel aus der ganzen Reihe $=42''18344$.

Diese Rechnung kann auch in einer etwas abgeänderten Form geführt werden, die zugleich den Vortheil einer klaren Übersicht des regelmässigen Ganges sämmtlicher einzelnen Beobachtungen gewährt. Man fängt damit an, die einzelnen gefundenen Elongationszeiten mit einem genäherten Werthe der Schwingungsdauer auf einerlei Epoche zu reduciren, indem man von jeder den Betrag aller seit dieser Epoche verflossenen Schwingungszeiten, mit Hülfe dieses genäherten Werthes zurückrechnet. Man subtrahirt also von jeder Zahl der zweiten
\par\clearpage
\SourceLeaf{385}\GaussVSourceFolio{379}{R}{DER SCHWINGUNGSDAUER EINER MAGNETNADEL.}
\noindent Columne das Product dieses angenommenen Werthes in die entsprechende Zahl der ersten Columne. Hätten die Beobachtungen eine absolute Genauig\-keit, und wäre die Schwingungsdauer genau constant, und dem angenommenen Werthe genau gleich, so müssten sämmtliche so reducirte Zahlen genau gleich ausfallen. Aus dem Zunehmen der Zahlen von einem Satze zu dem folgenden hingegen erkennt man, dass die zum Grunde gelegte Schwingungsdauer für diesen Zeitraum zu klein war, und umgekehrt, während das unregelmässige Hinundherspringen der zu einem und demselben Satze gehörenden Resultate einen Maassstab für die Genauigkeit der Beobachtungen selbst darbietet.

In unserm Beispiele folgt aus der Vergleichung der ersten Elongationszeit mit der letzten die Schwingungsdauer $=42''18389$, anstatt welcher der genäherte Werth $42''18$ zur Berechnung der Zahlen der dritten Columne zum Grunde gelegt ist. Man sieht so mit Einem Blick, dass diese Schwingungsdauer für die Zeit vom ersten zum zweiten Satze etwas zu klein, hingegen von dem zweiten zum dritten. und eben so vom dritten zum vierten um ein geringes zu gross ist. Um genaue Resultate zu erhalten, nimmt man aus den zu jedem Satze gehörenden Zahlen der dritten Columne das Mittel; diese Mittel
\begin{center}
\begin{tabular}{r}
$21^{\mathrm{h}}55'47''69$\\
$49.97$\\
$49.52$\\
$49.35$
\end{tabular}
\end{center}
können als schärfere Werthe der zu den Ordnungszahlen 2, 149, 279, 420 gehörenden reducirten Zeiten angesehen werden. Man hat also vom ersten Satze zum zweiten ein Voreilen der Beobachtungen von $2''28$ vor dem vorausgesetzten Gange während 147 Schwingungen, was auf Eine Schwingung $0''01551$ beträgt, so dass der corrigirte Werth $42''19551$ wird, genau mit dem oben gefundenen übereinstimmend. Denselben Erfolg ergibt die Vergleichung der folgenden Sätze.

Für die Güte der Beobachtungen selbst gibt der blosse Anblick der zu einerlei Satz gehörenden Zahlen Zeugniss; indess mögen hier die Vorschriften Platz finden, wonach man in geeigneten Fällen den Maassstab für die Genauigkeit bestimmter ausmitteln kann. Bezeichnet man den mittlern bei einem Antritt zu befürchtenden Fehler mit $\varepsilon$, die Anzahl der zu einem Satze gehörenden Resultate mit $s$, und die Summe der Quadrate der Differenzen dieser einzelnen Resultate
\par\GaussVSourceGathering{48\textsuperscript{*}}
\par\clearpage
\SourceLeaf{386}\GaussVSourceFolio{380}{L}{ANLEITUNG ZUR BESTIMMUNG}
\noindent von ihrem Mittel mit $q$, so kann man näherungsweise annehmen
\[
\frac{(s-1)^2\varepsilon\varepsilon}{2s}=q
\]
oder wenn mehrere Sätze vorhanden sind,
\[
\varepsilon\varepsilon\sum\frac{(s-1)^2}{2s}=\sum q
\]
also
\[
\varepsilon=\BareRoot{\frac{\sum q}{\sum\frac{(s-1)^2}{2s}}}
\]

In unserm Beispiele sind bei dem ersten Satze die Differenzen vom Mittel $0''04$, $0''07$, $0''05$, $0''02$, $0''04$, also $q=110$, wenn man das Hunderttheil der Secunde als Einheit betrachtet; ferner $s=5$, also $\frac{(s-1)^2}{2s}=\frac85$. Für die drei folgenden Sätze ist, bei gleichem Werthe von $s$, $q=190;\ 110;\ 50$. Wir haben also
\[
\tfrac{32}{5}\varepsilon\varepsilon=460
\]
oder
\[
\varepsilon=8.5,\qquad\text{d. i. }\varepsilon=0''085.
\]

Indessen muss bemerkt werden, dass die Gültigkeit dieser Vorschrift von mehrern Bedingungen abhängig ist, die unserm Beispiele nicht hinlänglich eigen sind: erstlich nemlich, dass der vorausgesetzte genäherte Werth der Schwingungsdauer, womit die reducirten Zahlen berechnet sind, ohne merklichen Fehler als der wahre während jedes Satzes betrachtet werden dürfe; zweitens, dass die verschiedenen Sätze, die man vereinigt, unter nahe gleichen Umständen (so weit sie die Genauigkeit des Beobachtens afficiren können) beobachtet seien. Beides trifft in unserm Beispiel nicht zu, und man hat daher obige Rechnung nur wie eine Erläuterung der Formel zu betrachten. Will man genauere Bestimmungen haben, so ist es besser, zunächst zu diesem Zweck besondere Beobachtungen zu machen. Unter dem Vorbehalt, diesen Gegenstand in Zukunft ausführlicher zu behandeln, mag hier nur bemerkt werden, dass die Genauigkeit des Beobachtens — neben der Individualität des Apparats und des Beobachters — auch nach der bessern oder schlechtern Beleuchtung der Scale, der Schnelligkeit der Schwingungsbewegung, und der Beschaffenheit der Uhr ungleich ist. Eine gar zu schnelle Bewegung sowohl, als eine gar zu langsame ist der Genauigkeit des Be-
\par\clearpage
\SourceLeaf{387}\GaussVSourceFolio{381}{R}{DER SCHWINGUNGSDAUER EINER MAGNETNADEL.}
\noindent obachtens weniger günstig, als eine mittlere Geschwindigkeit, und an einer Secundenuhr beobachtet man nicht so scharf, als an einem Chronometer, welches kleinere Zeittheile schlägt. Unter den günstigsten Umständen übertrifft die Genauigkeit dieser Beobachtungen sehr weit die der besten Beobachtungen an einem Mittagsfernrohr.

Die Schwingungsdauer ist bekanntlich, alles übrige gleich gesetzt, desto kleiner, je kleiner der Schwingungsbogen ist, und zwar so, dass während dieser sich dem Verschwinden unendlich nähert, jener einen Grenzwerth hat. Bezeichnen wir diesen Grenzwerth, oder, nach gewöhnlicher Sprachweise, die Zeit einer unendlich kleinen Schwingung, mit $T$, die einem Schwingungsbogen $G$ entsprechende Dauer hingegen mit $T'$, so hat man bekanntlich
\[
T'=T(1+\tfrac14\sin\tfrac14G^2+\tfrac14.\tfrac9{16}\sin\tfrac14G^4+\tfrac14.\tfrac9{16}.\tfrac{25}{36}\sin\tfrac14G^6+\text{etc.})
\]

Bei der Kleinheit der Bögen, auf welche man beim Gebrauch des Magnetometers beschränkt bleibt, kann man die Glieder der vierten und höhern Ordnung unbedenklich bei Seite, und deshalb auch $\frac{g}{8r}$ anstatt $\sin\tfrac14G$ setzen, wo $g$ das dem Bogen $G$ entsprechende Stück der Scale, und $r$ die horizontale Entfernung der Mitte der Scale vom Spiegel bedeutet. Wir haben also $T'=T(1+\frac{gg}{256rr})$, oder mit derselben Genauigkeit $T=T'(1-\frac{gg}{256rr})$. Für unser Beispiel ist in Scalentheilen oder Millimetern $r=4775.9$. Der Schwingungsbogen zwischen den Elongationen 0 und 1 ist $=1485.8$, und damit die Reduction der Schwingungsdauer auf eine unendlich kleine Schwingung $=-0''01595$. Eben so findet sich die Reduction der zweiten Schwingung $0''01590$, die der dritten $0''01584$, die der vierten $0''01577$, so dass im Mittel aus den vier ersten Schwingungen die auf unendlich kleine reducirte Dauer sich $=42''18414$ ergibt.

Die Anwendbarkeit dieses Verfahrens setzt aber die ununterbrochene Beobachtung der Elongation voraus. Die Reduction einer Reihe von Schwingungen, wovon nur Anfang und Ende beobachtet ist, auf unendlich kleine Bögen, mag man in dem Falle, wo der Schwingungsbogen in der Zwischenzeit nur eine mässige Abnahme erlitten hat, allenfalls so ausführen, dass man einen mittlern Werth der Grösse des Schwingungsbogens dabei zum Grunde legt. Allein die Reduction einer längern Reihe solcher Schwingungen, während welcher der Bogen sich stark vermindert hat, erfordert nothwendig eine wenigstens näherungsweise richtige
\par\clearpage
\SourceLeaf{388}\GaussVSourceFolio{382}{L}{ANLEITUNG ZUR BESTIMMUNG}
\noindent Kenntniss des Gesetzes, nach welchem diese Verminderung geschieht. Ich gehe daher zu der Behandlung der beobachteten Elongationen über, deren nächste Resultate in der folgenden Tafel III. enthalten sind.
\begin{center}
\fontsize{9}{11}\selectfont
$\begin{array}{r|r|r|r@{}l}
0&1009.725&1487.45&3.17244&\\
1&1009.525&1484.55&3.17160&\\
2&1009.425&1481.85&3.17081&\smash{\left.\vphantom{\begin{array}{c}0\\0\\0\\0\\0\end{array}}\right\}\,3.170710}\\
3&1009.475&1478.85&3.16992&\\
4&1009.075&1474.95&3.16878&\\[6pt]
147&1000.575&1003.25&3.00141&\\
148&1000.375&1000.55&3.00024&\\
149&1000.225&997.75&2.99902&\smash{\left.\vphantom{\begin{array}{c}0\\0\\0\\0\\0\end{array}}\right\}\,2.999036}\\
150&1000.200&995.20&2.99791&\\
151&1000.400&992.20&2.99660&\\[6pt]
277&994.050&694.90&2.84192&\\
278&993.875&693.15&2.84083&\\
279&993.700&691.40&2.83973&\smash{\left.\vphantom{\begin{array}{c}0\\0\\0\\0\\0\end{array}}\right\}\,3.839630}\\
280&993.450&689.50&2.83853&\\
281&993.350&687.30&2.83715&\\[6pt]
418&1003.725&455.65&2.65863&\\
419&1003.575&454.85&2.65787&\\
420&1003.125&453.45&2.65653&\smash{\left.\vphantom{\begin{array}{c}0\\0\\0\\0\\0\end{array}}\right\}\,2.656152}\\
421&1002.950&451.50&2.65466&\\
422&1002.925&449.85&2.65307&
\end{array}$
\end{center}

Die erste Columne enthält die Ordnungszahl jeder Elongation; die zweite den entsprechenden Ruhestand der Nadel, nach der Formel $\tfrac14(a+2b+c)$, wenn $b$ die beobachtete Elongation, $a$ und $c$ die vorhergehende und folgende bedeuten (vergl. \textit{Resultate} für 1836, II); in der dritten Columne steht die doppelte Entfernung jeder Elongation von dem entsprechenden Ruhestande, oder der Bogen, welcher ohne die Ursachen, welche ihn zu vermindern streben, von da an beschrieben sein würde, also $\tfrac12(a-2b+c)$ oder $\tfrac12(2b-a-c)$, d. i. das Mittel des vorhergehenden und folgenden Schwingungsbogens; in der vierten Columne befindet sich der Logarithme dieser Zahl; endlich daneben der Mittelwerth aus den Zahlen der vierten Columne, die zu einem Satze gehören.

Alle Erfahrungen stimmen dahin überein, dass man, wenigstens während einer mässig grossen Zeit, die Zahlen der dritten Columne als in geometrischer,
\par\clearpage
\SourceLeaf{389}\GaussVSourceFolio{383}{R}{DER SCHWINGUNGSDAUER EINER MAGNETNADEL.}
\noindent mithin ihre Logarithmen als in arithmetischer Progression abnehmend betrachten, wenigstens dies als die plausibelste Annäherung gelten lassen darf. Die kleinen Unregelmässigkeiten, welche sich bei der Vergleichung auf einander folgender Zahlen eines Satzes finden, hat man nur den unvermeidlichen kleinen Beobachtungsfehlern oder zufälligen kleinen Störungen zuzuschreiben, und man vermindert den nachtheiligen Einfluss davon, so viel thunlich, wenn man die Mittelzahlen in der fünften Columne als den entsprechenden mittlern Ordnungszahlen angehörig betrachtet, und daraus dann den Gang während der ganzen Beobachtungsreihe ableitet.

Wir haben demnach, als Logarithmen der Amplituden für die Elongationen
\begin{center}
\begin{tabular}{rcl}
$2$ & $.\ .\ .\ .\ .\ .\ .\ .\ .\ .$ & $3.170710$\\
$149$ & $.\ .\ .\ .\ .\ .\ .\ .\ .\ .$ & $2.999036$\\
$279$ & $.\ .\ .\ .\ .\ .\ .\ .\ .\ .$ & $2.839630$\\
$420$ & $.\ .\ .\ .\ .\ .\ .\ .\ .\ .$ & $2.656152$
\end{tabular}
\end{center}

Der Logarithme hat also vom ersten zum zweiten Satze während 147 Schwingungen die Abnahme $0.171674$ erlitten, was nach gleichförmiger Vertheilung auf Eine Schwingung $0.00116785$ beträgt: ich nenne diesen Quotienten das \textit{logarithmische Decrement}. Von dem zweiten zum dritten Satze findet sich dasselbe $=0.00122620$, vom dritten zum vierten $=0.00130126$. Man sieht, dass an einer gleichförmigen Abnahme hier wenigstens nicht viel fehlt: ich werde aber unten auf die Veränderlichkeit des logarithmischen Decrements zurückkommen.

Unter der Voraussetzung nun, dass die Amplituden während einer Reihe von Schwingungen in geometrischer Progression abgenommen haben, lassen sich diese auf unendlich kleine leicht reduciren. Ist $g$ die Grösse der ersten Schwingung in Scalentheilen, $g^0$ die Grösse der letzten, $\theta$ der Exponent der geometrischen Progression, also $g^0=g\theta^\mu$, wenn $\mu$ die Anzahl der Schwingungen bedeutet, so wird die Reduction der ersten Schwingungszeit auf die unendlich kleine Schwingung
\[
-\frac{Tgg}{256rr},
\]
die der zweiten
\[
=-\frac{Tgg\theta\theta}{256rr}
\]
u. s. w. also die Summe aller
\[
=-\frac{T(gg-g^0g^0\theta\theta)}{256rr(1-\theta\theta)}
\]

\par\clearpage
\SourceLeaf{390}\GaussVSourceFolio{384}{L}{ANLEITUNG ZUR BESTIMMUNG}
Bezeichnen wir die zu der Anfangs- und End-Elongation gehörenden Amplituden, nach derselben Art berechnet wie in Tafel III, mit $h$ und $h^0$, so ist $h=\tfrac12(\frac{g}{\theta}+g)$, $h^0=\tfrac12(g^0+g^0\theta)$, mithin obige Summe
\[
=-\frac{T(hh-h^0h^0)}{64rr}.\frac{\theta\theta}{(1+\theta)^2(1-\theta\theta)}
\]

Da in allen hier in Rede stehenden Fällen $\theta$ ein von der Einheit wenig verschiedener, also das mit $\lambda$ zu bezeichnende logarithmische Decrement $=\log\frac1\theta$ ein kleiner Bruch ist, so kann man anstatt des zweiten Factors in jenem Ausdruck, für welchen sich, $m$ den Modulus des Logarithmensystems bedeutend, folgende Reihe ergibt:
\[
\frac{\theta\theta}{(1+\theta)^2(1-\theta\theta)}=\frac{m}{8\lambda}-\tfrac5{96}.\frac{\lambda}{m}+\tfrac{37}{2880}(\frac{\lambda}{m})^3\ \text{etc.}
\]
mit hinlänglicher Schärfe bloss das erste Glied $\frac{m}{8\lambda}$ setzen. Die Reduction der ganzen Dauer der $\mu$ Schwingungen wird also:
\[
=-\frac{Tm(hh-h^0h^0)}{512rr\lambda}
\]
oder die Reduction des Durchschnittwerths für Eine Schwingung
\[
=-\frac{Tm(hh-h^0h^0)}{512rr\lambda\mu}
\]

Es ist bei diesen Formeln aus den oben angeführten Gründen gleichgültig, ob man darin für $T$ den berichtigten oder den unberichtigten Werth gebraucht. In unserm Beispiele findet sich der Werth der Reduction
\begin{center}
\fontsize{9}{11}\selectfont
\begin{tabular}{r|r|r|r}
& \multicolumn{1}{c|}{für die ganze} & \multicolumn{1}{c|}{für Eine} & \multicolumn{1}{c}{Reducirter}\\
& \multicolumn{1}{c|}{Zeit} & \multicolumn{1}{c|}{Schwingung} & \multicolumn{1}{c}{Werth}\\[5pt]
$2\ .\ .\ .\ .\ 149$ & $-1''6111$ & $-0''01096$ & $42''18455$\\
$149\ .\ .\ .\ .\ 279$ & $-0.6624$ & $-0.00510$ & $42.17144$\\
$279\ .\ .\ .\ .\ 420$ & $-0.3285$ & $-0.00233$ & $42.17646$
\end{tabular}
\end{center}

Die Abnahme des Schwingungsbogens ist, auch ausser ihrem Zusammenhange mit der genauern Berechnung der Schwingungsdauer, noch in mehrern andern Beziehungen von Interesse. Man hat dabei zunächst die äussern Umstände zu unterscheiden, unter welchen die Nadel ihre Schwingungen macht.

\par\clearpage
\SourceLeaf{391}\GaussVSourceFolio{385}{R}{DER SCHWINGUNGSDAUER EINER MAGNETNADEL.}
Wenn der Apparat zweckmässig eingerichtet und in vollkommen gutem Zustande ist\HistoricalNote{391}, und in seinen nächsten Umgebungen sich Nichts befindet, was eine beträchtliche Dämpfung der Schwingungsbewegung bewirken muss, so ist die Abnahme der Schwingungsbögen immer sehr langsam, und in so fern regelmässig, als sie wenigstens während einer mässigen Zeit in geometrischer Progression erfolgt, mithin das logarithmische Decrement nahe constant ist. In unserm Beispiele ändert sich dieses logarithmische Decrement während fast sechs Stunden nur von $0.00117$ bis $0.00130$, oder die Abnahme des Bogens von einer Schwingung zur andern schwankte von $\tfrac1{371}$ bis $\tfrac1{334}$. Allein die Erfahrung zeigt, dass sehr häufig sehr verschiedene Werthe des logarithmischen Decrements vorkommen: es steigt wohl an demselben Apparate bis gegen $0.00300$, und sinkt zu andern Zeiten auf $0.00030$ und selbst, in seltenen Fällen, noch tiefer herab. Immer aber geschehen, nach unsern Erfahrungen, die Veränderungen nur allmählig. Man wird also diese Abnahme nicht wohl allein dem Widerstande der Luft zuschreiben dürfen: aber die eigentliche Ursache, welche diese Verschiedenheiten bedingt, hat sich bisher unserm vielfach wiederholten Versuchen entzogen, und wir wünschen daher sehr, dass auch Beobachter an andern Orten ihre besondere Aufmerksamkeit auf dieses zur Zeit noch räthselhafte Phänomen richten mögen. Ein Umstand ist bei diesen Versuchen so oft bemerkt, dass wir ihn kaum noch für zufällig halten können, wenn auch ein Causalnexus noch ganz unerklärlich bleibt, nemlich dass die \textit{sehr} kleinen Werthe des logarithmischen Decrements immer nur bei bedecktem, die sehr grossen hingegen gewöhnlich nur bei heiterm Himmel eintreten, wobei zum Überfluss noch bemerkt werden mag, dass der Apparat nicht an einem Seidenfaden, sondern an einem Metalldraht aufgehängt ist, und dass diese Versuche immer nur an windstillen Tagen angestellt, folglich in diesen beiden Beziehungen sowohl hygrometrischer Einfluss als Luftzug ganz ausser Frage sind.

Ist hingegen die Nadel von einem Multiplicator umgeben, der einen Theil einer geschlossenen Kette ausmacht, so tritt eine neue Ursache der Abnahme der Schwingungsbögen hinzu. Die Bewegung der Nadel inducirt nemlich in dieser Kette einen galvanischen Strom, dessen Intensität am stärksten ist, wenn die

\par\GaussVSourceGathering{49}\clearpage
%
\expandafter\def\csname HistoricalNoteText393\endcsname{Welche Mittel man auch dazu anwende, so wird man doch nicht darauf rechnen können, dass in völliger Strenge \textit{reine} Schwingungen um eine verticale Axe erzeugt werden. Schon aus diesem Grunde darf man von den Resultaten nicht die allerschärfste Übereinstimmung erwarten, worauf es jedoch hier auch gar nicht ankommt.}
\expandafter\def\csname HistoricalNoteText392\endcsname{Es ist nicht in allen Versuchen ganz gleich, da die Wirkung des Multiplicators sich mit einer, wie oben bemerkt ist, an sich nicht unveränderlichen Grösse verbindet. Auch hängt die Wirkung des Multiplicators selbst von dem mit der Temperatur veränderlichen Leitungsvermögen des Drahts mit ab.}
\SourceLeaf{392}\GaussVSourceFolio{386}{L}{ANLEITUNG ZUR BESTIMMUNG}
\noindent Schwingungsgeschwindigkeit der Nadel am grössten ist, und der die entgegengesetzte Richtung annimmt, sobald die Nadel umkehrt: die Reaction dieses Stromes auf die Nadel besteht aber immer in einer Verminderung der Schwingungsgeschwindigkeit der letztern, und die Theorie ergibt, dass auch hievon eine Abnahme des Schwingungsbogens, sehr nahe in geometrischer Progression, die Folge sein muss. Da indessen die Intensität des inducirten Stromes auch durch den Widerstand, welchen die \textit{ganze} Kette darbietet, bedingt wird, so ist die Vergrösserung des logarithmischen Decrements, welche der Multiplicator hervorbringt, am stärksten, wenn die Kette gleich hinter diesem abgeschlossen ist; sie fällt desto kleiner aus, je grösser der hinzukommende Theil der Kette ist, und bei offener Kette findet gar kein Einfluss Statt, sondern das logarithmische Decrement ist dasselbe, als wenn der Multiplicator ganz weggenommen ist. Der Apparat, an welchem die obigen Beobachtungen angestellt sind, hat einen Multiplicator von 610 Umwindungen, und wenn derselbe, ohne weitern Zusatz, geschlossen ist, steigt das logarithmische Decrement auf etwa $0.02400$\HistoricalNote{392}, so dass der Schwingungsbogen schon in etwa 9 Minuten auf die Hälfte reducirt wird, während bei offener Kette und einem solchen Werthe des logarithmischen Decrements, wie die obigen Beobachtungen ergaben, etwa drei Stunden dazu erforderlich sind. Bei der vierpfündigen Nadel des magnetischen Observatorium bewirkt der Schluss eines aus 536 Windungen bestehenden Multiplicators ein logarithmisches Decrement von nahe gleicher Grösse; da aber jene Nadel eine Schwingungsdauer von $21''6$ hat, so kommt der Schwingungsbogen hier schon nach $4\tfrac12$ Minuten auf die Hälfte herab. Bei einer so bedeutenden Dämpfungskraft können, wenn die Nadel einmal beruhigt ist, falls nicht ausserordentliche Störungen von aussen oder ungewöhnlich starke schnelle Declinationsänderungen eintreten, gar keine erhebliche Schwingungen aufkommen, und ein solcher kräftiger Multiplicator gewährt daher, ausser seinen unzähligen andern Anwendungen, auch den wichtigen Nutzen, die Terminsbeobachtungen ungemein zu erleichtern, und alle andern Beruhigungsmittel entbehrlich zu machen.

In noch viel höherm Grade leistet aber diese Wirkung die oben [S. 372 d. B.] unter dem Namen eines Dämpfers erwähnte Vorrichtung. Der für das Magnetome-
\par\clearpage
\SourceLeaf{393}\GaussVSourceFolio{387}{R}{DER SCHWINGUNGSDAUER EINER MAGNETNADEL.}
\noindent ter des magnetischen Observatorium angefertigte Dämpfer besteht in zwei länglich viereckigen kupfernen Rahmen, jeder 13 Pfund wiegend, welche in die hölzernen Rahmen der zwei Multiplicatorhälften wie eine Fütterung eingeschoben werden können. Da diese Vorrichtung in sehr vielen Fällen ungemein nützliche Dienste leistet, und auch schon mehrern vom Hrn. \textsc{Meyerstein} an auswärtige Beobachter gelieferten Magnetometern ein ähnlicher Hülfsapparat beigegeben ist, so werden einige denselben betreffende Bemerkungen hier nicht am unrechten Orte sein.

Zuvörderst wird jeder, welcher von einem solchen Apparat Gebrauch machen will, die Stärke seiner Dämpfungskraft in Zahlen kennen zu lernen wünschen. Man setzt zuerst die Nadel in sehr grosse Schwingungsbewegungen\HistoricalNote{393} und zeichnet die Elongationen, so bald sie innerhalb der Scale fallen, und so lange der Schwingungsbogen noch eine beträchtliche Grösse behält, auf. Sind $g$, $g'$, $g''$, $g'''$ u. s. w. die so hervorgehenden Amplituden in Scalentheilen, so erhält man in den Differenzen ihrer Logarithmen $\log g-\log g'$, $\log g'-\log g''$, $\log g''-\log g'''$ u. s. w. eben so viele Bestimmungen des logarithmischen Decrements. Zu einer Zeit, wo eine etwas beträchtliche Declinationsbewegung Statt findet, wird diese unter der Voraussetzung, dass sie während der Beobachtungen gleichförmig geschehe, eliminirt, wenn man sich der Formeln
\[
\log(g+g')-\log(g'+g''),\quad \log(g'+g'')-\log(g''+g''')\text{ u. s. w.}
\]
bedient, was, wie man leicht sieht, mit dem oben [S. 383 d. B.] angegebenen Verfahren auf Eins hinausläuft.

Einer der am 9. Januar 1838 angestellten Versuche gab z. B.
\begin{center}
\begin{tabular}{r|r|r|r}
Elongationen&Amplitudem&Logarithmen&Differenzen\\
$134.0$&&&\\[-3pt]
&$1057.7$&$3.02436$&\\[-3pt]
$1191.7$&&&$0.31137$\\[-3pt]
&$516.4$&$2.71299$&\\[-3pt]
$675.3$&&&$0.30850$\\[-3pt]
&$253.8$&$2.40449$&\\[-3pt]
$929.1$&&&$0.31141$\\[-3pt]
&$123.9$&$2.09307$&\\[-3pt]
$805.2$&&&
\end{tabular}
\end{center}
\GaussVSourceGathering{49\textsuperscript{*}}
\par\clearpage
\SourceLeaf{394}\GaussVSourceFolio{388}{L}{ANLEITUNG ZUR BESTIMMUNG}
\noindent Also im Mittel das logarithmische Decrement $=0.31043$. Die andern Formeln geben
\[
\log\frac{1574.1}{770.2}=0.31043,\quad \log\frac{770.2}{377.7}=0.30945
\]
also im Mittel $0.30994$. Bei diesen Versuchen war der Multiplicator nicht geschlossen, oder es wirkte der Dämpfer allein. Aus andern Versuchen an demselben Tage, bei denen zugleich der Multiplicator geschlossen war, fand sich das logarithmische Decrement $=0.33570$.

Da Kupfer, wenn es nicht ganz rein ist, einen wenn auch nur sehr schwachen directen magnetischen Einfluss ausüben kann, so ist es nicht rathsam, den Dämpfer bei solchen Beobachtungen anzuwenden, die absolute Declinationsbestimmungen zum Zweck haben, ohne sich vorher überzeugt zu haben, dass ein merklicher Einfluss dieser Art nicht vorhanden ist. Man erfährt dies durch Beobachtungen des Standes der Nadel, abwechselnd mit und ohne Dämpfer, verbunden mit gleichzeitigen Beobachtungen des Standes einer in angemessener Entfernung befindlichen zweiten Nadel, um von den während der Beobachtungen Statt findenden Declinationsveränderungen Rechnung tragen zu können. In Ermangelung eines zweiten Magnetometers kann man diese Elimination, nur weniger zuverlässig, dadurch beschaffen, dass man die alternirenden Bestimmungen in nahe gleichen Zwischenzeiten macht, und jeden Stand ohne Dämpfer mit dem Mittel des vorhergehenden und folgenden Standes mit Dämpfer, und umgekehrt, vergleicht. Bei der Anfertigung des Dämpfers für das hiesige magnetische Observatorium hat Hr. \textsc{Meyerstein} die Vorsicht angewandt, sich nur ganz neuer Feilen zu bedienen; der fertige Dämpfer ist hernach eine beträchtliche Zeit in verdünnte Salzsäure, dann in Lauge gelegt, und zuletzt mit Wasser abgespült. Versuche der beschriebenen Art haben keinen merklichen Einfluss dieses Dämpfers auf den Stand der Nadel zu erkennen gegeben.

Was bei sich immer gleich bleibenden Schwingungsbögen strenge gültig sein würde, erleidet im Fall der Natur, wo der Schwingungsbogen fortwährend abnimmt, mehrere Modificationen, die hier noch etwas näher betrachtet zu werden verdienen, wäre es auch nur, um bestimmt beurtheilen zu können, unter welchen Umständen sie als unmerklich betrachtet werden dürfen.

Eine in geometrischer Progression erfolgende Abnahme des Schwingungsbogens setzt eine der Bewegung in jedem Augenblick in einfachem Verhältniss
\expandafter\def\csname HistoricalNoteText395\endcsname{\textit{Strenge} genommen gilt beides nur für unendlich kleine Schwingungen.}%
\par\clearpage
\SourceLeaf{395}\GaussVSourceFolio{389}{R}{DER SCHWINGUNGSDAUER EINER MAGNETNADEL.}
\noindent ihrer Geschwindigkeit entgegenwirkende Kraft voraus\HistoricalNote{395}. Die allgemeine Gleichung für die Schwingungsbewegung hat daher, wenn wir die Grössen von der dritten Ordnung in Beziehung auf den Schwingungsbogen vernachlässigen, die Form
\[
0=\frac{\mathrm{d}\mathrm{d}x}{\mathrm{d}t^2}+nn(x-p)+2\epsilon.\frac{\mathrm{d}x}{\mathrm{d}t}
\]
wo $x$ den den Stand der Nadel für die Zeit $t$ bezeichnenden, $p$ den dem Ruhestande entsprechenden Scalentheil bedeuten, $nn$ und $2\epsilon$ hingegen die magnetische Directionskraft und jene retardirende Kraft, beide mit dem Trägheitsmoment der Nadel dividirt. Das vollständige Integral dieser Gleichung ist
\[
x=p+Ae^{-\epsilon t}\sin\BareRoot{(nn-\epsilon\epsilon)}.(t-B)
\]
wo $e$ die Basis der natürlichen Logarithmen, $A$ und $B$ die beiden durch die Integration eingeführten arbiträren Constanten bedeuten. Ohne die retardirende Kraft würde das Integral
\[
x=p+A\sin n(t-B)
\]
sein. Die Nadel macht also auch in jenem Fall wie in diesem periodische Oscillationen um den Punkt $p$, aber ein doppelter Unterschied findet dabei Statt. Theils ist im zweiten Fall die grösste Abweichung von der Mitte oder die halbe Amplitude constant $=A$, während sie im erstern in geometrischer Progression abnimmt, theils schreitet das Argument der periodischen Function im ersten Fall langsamer fort als im andern. Setzt man die Schwingungsdauer im zweiten Fall, wo sie allein von der magnetischen Directionskraft abhängt, $=T$, im ersten $=T'$, so hat man, $\pi$ in üblicher Bedeutung genommen,
\[
nT=\pi,\quad \BareRoot{(nn-\epsilon\epsilon)}.T'=\pi
\]

Wenn man also Kürze halber $n'$ anstatt $\BareRoot{(nn-\epsilon\epsilon)}$ schreibt, und einen Hülfswinkel $\varphi$ einführt, wonach
\[
\sin\varphi=\frac{\epsilon}{n},\quad \cos\varphi=\frac{n'}{n},\quad \operatorname{tang}\varphi=\frac{\epsilon}{n'}
\]
wird, wenn man ferner, wie oben, mit $\lambda$ das logarithmische Decrement und mit
\par\clearpage
\SourceLeaf{396}\GaussVSourceFolio{390}{L}{ANLEITUNG ZUR BESTIMMUNG}
\noindent $m$ den Modulus des Systems bezeichnet, so erhält man
\[
\begin{gathered}
T'=\frac{T}{\cos\varphi}\\
\frac{\lambda}{m}=\epsilon T'=n'\operatorname{tang}\varphi.T'=\pi\operatorname{tang}\varphi
\end{gathered}
\]
folglich
\[
\operatorname{tang}\varphi=\frac{\lambda}{m\pi}=\frac{\lambda}{1.364376}
\]

Für $\lambda=0.02400$ und $T=42''18$ findet sich nach diesen Formeln $\varphi=1^0\,0'\,28''$ und $T'=42''18653$. Der blosse Schluss des Multiplicators bringt also nur eine geringe Vergrösserung der Schwingungsdauer hervor. Dagegen geben die oben beim Gebrauch des Dämpfers, allein, oder zugleich mit dem Multiplicator, gefundenen Zahlen, wenn man $T=20''60$ setzt,
\begin{center}
\begin{tabular}{l|l|l}
$\lambda=0.30994$&$\varphi=12^0\,47'\,54''$&$T'=21''12484$\\
$\lambda=0.33570$&$\varphi=13\hphantom{{}^0}\,49\hphantom{{}'}\,22$&$T'=21.21439$
\end{tabular}
\end{center}

Die Beobachtungen stimmen mit dieser berechneten Vergrösserung der Schwingungsdauer so genau überein, als man nur von der geringen Anzahl von Schwingungen, auf die man sich dabei beschränken muss, erwarten kann.

In dem Fall abnehmender Schwingungsbögen sind die wahren Zeiten der Elongationen den aus correspondirenden Stellungen abgeleiteten nicht genau gleich, und bei so starken logarithmischen Decrementen, wie unter Anwendung eines Dämpfers Statt finden, wird dieser Unterschied ziemlich beträchtlich.

Da in dem oben gegebenen Integral offenbar $B$ die Zeit eines Durchganges durch den Ruhestand $p$ bedeutet, und es gleichgültig ist, von welchem Augenblick an die Zeit gezählt wird, so wollen wir grösserer Einfachheit wegen $B=0$ setzen. Unsere Formel wird so
\[
x=p+Ae^{-\epsilon t}\sin n't
\]

Der nächste Durchgang durch $p$, welcher auf den bei $t=0$ folgt, findet Statt bei $n't=180^0$, oder $t=T'$; die aus diesen correspondirenden Beobachtungen einfach abgeleitete Zeit der Elongation ist also $t=\tfrac12T'$, während der wirkliche Stillstand schon früher eintritt. Man hat nemlich für $\frac{\mathrm{d}x}{\mathrm{d}t}=0$,
\[
0=Ae^{-\epsilon t}(-\epsilon\sin n't+n'\cos n't)
\]
\par\clearpage
\SourceLeaf{397}\GaussVSourceFolio{391}{R}{DER SCHWINGUNGSDAUER EINER MAGNETNADEL.}
\noindent Mithin
\[
\operatorname{cotang}n't=\frac{\epsilon}{n'}=\operatorname{tang}\varphi
\]
Daher der erste positive Werth von $n't=\tfrac12\pi-\varphi$, und $t=\tfrac12T'-\frac{\varphi T'}{\pi}$, oder in so fern $\varphi$ in Graden ausgedrückt ist,
\[
t=\tfrac12T'-\frac{\varphi}{180^0}.T'
\]

Offenbar findet eine gleiche Differenz bei der folgenden Elongation Statt. Aus den oben angegebenen Zahlen findet sie sich $=0''23$ für den fünfundzwanzigpfündigen Stab unter Anwendung des Multiplicators; $=1''50$ für das Magnetometer des M. O., wenn der Dämpfer allein, und $=1''63$, wenn Dämpfer und Multiplicator zugleich gebraucht werden.

Da die wirklichen Stillstände um eine constante, von der Grösse des Schwingungsbogens unabhängige, Zeit früher eintreten, als die aus aufeinanderfolgenden Durchgängen durch den Ruhestand $p$ geschlossenen Augenblicke, so kann man auch ohne Weiteres die letztern beibehalten, da es für den Gebrauch zur Bestimmung der Schwingungsdauer nur auf die \textit{Unterschiede} der Elongationszeiten ankommt. Nur muss man Sorge tragen, den Punkt $p$ selbst oder einen sehr nahe liegenden zum Beobachten zu wählen, und kleine Schwingungsbögen auch noch um so mehr ausschliessen, weil bei solchen in dem Fall starker logarithmischer Decremente schon eine geringe Abweichung vom richtigen $p$ einen merklichen Fehler erzeugen würde. Obgleich es nicht schwer ist, jener Bedingung Genüge zu leisten, so mag doch noch die allgemeine Formel für den Fehler der aus correspondirenden Durchgängen geschlossenen Elongationen hier Platz finden.

Es sei $u$ die halbe Zwischenzeit zwischen zwei correspondirenden Durchgängen eines Punkts $x$, und $\tfrac12T'-\delta$ das Mittel der Durchgangszeiten oder die daraus geschlossene Elongationszeit. Es sind also die Durchgangszeiten selbst $\tfrac12T'-u-\delta$ und $\tfrac12T'+u-\delta$, und wir haben folglich
\[
\begin{aligned}
x&=p+Ae^{-\epsilon(\tfrac12T'-u-\delta)}\sin n'(\tfrac12T'-u-\delta)\\
x&=p+Ae^{-\epsilon(\tfrac12T'+u-\delta)}\sin n'(\tfrac12T'+u-\delta)
\end{aligned}
\]
woraus, wegen $\tfrac12n'T'=\tfrac12\pi$, folgt
\[
e^{2\epsilon u}\cos n'(u+\delta)=\cos n'(u-\delta)
\]
\par\clearpage
\SourceLeaf{398}\GaussVSourceFolio{392}{L}{ANLEITUNG ZUR BESTIMMUNG}
\noindent und mithin
\[
\operatorname{tang}n'\delta=\frac{e^{2\epsilon u}-1}{(e^{2\epsilon u}+1)\operatorname{tang}n'u}
\]

Für $u=\tfrac12T'$ gibt diese Formel $\delta=0$; dies ist der Fall, wo der Ruhestandspunkt $p$ selbst für die Durchgänge gewählt ist: hingegen entspricht die Annahme eines unendlich kleinen Werths dem wahren Stillstandspunkte, und die Formel gibt hier
\[
\operatorname{tang}n'\delta=\frac{\epsilon}{n'}=\operatorname{tang}\varphi
\]
Also $\delta=\frac{\varphi}{n'}=\frac{\varphi T'}{\pi}$, übereinstimmend mit dem oben gefundenen.

Endlich bedarf in dem Fall abnehmender Schwingungsbögen auch die Berechnung der auf den Ruhestand der Nadel bezüglichen Beobachtungen einer Modification, die freilich nur dann merklich wird, wenn die Schwingungen eine sehr starke Abnahme erleiden.

Die Stellungen der Nadel $x$, $x'$, welche zweien um eine Schwingungsdauer verschiedenen Zeiten $t$, $t+T'$ entsprechen, haben die Werthe
\[
\begin{aligned}
x&=p+Ae^{-\epsilon t}\sin n't\\
x'&=p+Ae^{-\epsilon t-\epsilon T'}\sin(n't+n'T')
\end{aligned}
\]
oder weil $n'T'=\pi$
\[
x'=p-Ae^{-\epsilon t-\epsilon T'}\sin n't
\]
oder wenn wir, wie oben, mit $\theta$ den Bruch bezeichnen, dessen briggischer Logarithme $-\lambda$, also der natürliche $\epsilon T'$ ist,
\[
x'=p-\theta Ae^{-\epsilon t}\sin n't
\]

Es erhellt also, dass man, um $p$ zu finden, nicht mehr das arithmetische Mittel zwischen $x$ und $x'$ nehmen darf, sondern die Differenz zwischen $x$ und $x$ in dem Verhältniss von 1 zu $\theta$ vertheilen muss, oder dass
\[
p=\frac{\theta x+x'}{1+\theta}=x+\frac{1}{1+\theta}.(x'-x)=x'-\frac{\theta}{1+\theta}.(x'-x)
\]
wird. Da übrigens bei diesen Beobachtungen die Differenz $x'-x$ immer sehr klein ist, so wird man zur Bequemlichkeit der Rechnung sich verstatten können, anstatt $\frac{\theta}{1+\theta}$ einen nahe kommenden durch kleine Zahlen auszudrückenden Bruch
\par\clearpage
\SourceLeaf{399}\GaussVSourceFolio{393}{R}{DER SCHWINGUNGSDAUER EINER MAGNETNADEL.}
\noindent anzuwenden, z. B. kann man für $\lambda=0.30994$, anstatt des genaueren Werths $0.3288$ den genäherten $\tfrac13$ wählen.

Hiebei entsteht nun aber die Frage, für welchen Augenblick dieses Resultat als gültig zu betrachten ist. So wie in dem Falle, wo die Schwingungsbögen nur sehr langsam abnehmen, das einfache Mittel der Scalentheile als dem einfachen Mittel der Zeiten entsprechend angenommen wird, scheint nun zwar, dass bei ungleich vertheiltem Unterschied der Stände die Zwischenzeit in demselben Verhältniss zu theilen, also der Stand $x+\frac{x'-x}{1+\theta}$ als für $t+\frac{T''}{1+\theta}$ gültig anzusehen sei: allein dies ist theoretisch nicht richtig, und es scheint eine genauere Erörterung, wenn auch in gewöhnlichen Fällen praktisch ganz unerheblich, doch in theoretischer Beziehung hier noch eines Platzes nicht unwürdig zu sein.

Offenbar kommt der Gültigkeitsaugenblick nur in so fern in Frage, als man sich nicht erlauben will, die magnetische Declination in der Zwischenzeit zwischen den beiden Aufzeichnungen als constant zu betrachten: aber als sich gleichförmig während dieser Zwischenzeit ändernd wird man sie immer betrachten können, und müssen, wenn der Rechnung eine bestimmte Unterlage gegeben werden soll\quad In diesem Falle hat also unsere Fundamentalgleichung die Form
\[
0=\frac{\mathrm{d}\mathrm{d}x}{\mathrm{d}t^2}+nn(x-p-\alpha t)+2\epsilon.\frac{\mathrm{d}x}{\mathrm{d}t}
\]
deren vollständiges Integral ist
\[
x=p-\frac{2\alpha\epsilon}{nn}+\alpha t+Ae^{-\epsilon t}\sin n'(t-B)
\]
wenn, wie oben, $n'$ für $\BareRoot{(nn-\epsilon\epsilon)}$ gesetzt wird. Wenn also $x'$ den Stand für die Zeit $t+T'$ ausdrückt, so wird, $\theta$ in voriger Bedeutung genommen,
\[
x'=p-\frac{2\alpha\epsilon}{nn}+\alpha t+\alpha T'-\theta Ae^{-\epsilon t}\sin n'(t-B)
\]
und folglich
\[
\frac{\theta x+x'}{1+\theta}=p-\frac{2\alpha\epsilon}{nn}+\alpha t+\frac{\alpha T'}{1+\theta}
\]
welches Resultat demnach der Ruhestand für die Zeit
\[
t+\frac{T'}{1+\theta}-\frac{2\epsilon}{nn}=t+\frac{T'}{1+\theta}-\frac{\sin2\varphi.T'}{\pi}
\]
ist. Für $\lambda=0.30994$ ist also die Zeit, wofür das nach obiger Vorschrift berechnete Resultat gilt $=t+0.5337T'$, für $\lambda=0.33570$ hingegen $=t+0.5365T'$.
\par\GaussVSourceGathering{50}
\par\clearpage
\SourceLeaf{400}\GaussVSourceFolio{394}{L}{ANLEITUNG ZUR BESTIMMUNG DER SCHWINGUNGSDAUER EINER MAGNETNADEL.}
\noindent Man sieht also, dass selbst bei einer so starken Dämpfung der Augenblick der Gültigkeit von dem einfachen Mittel der Zeiten nur wenig verschieden ist.

Bei allem, was bisher entwickelt ist, liegt die Voraussetzung zum Grunde, dass $\epsilon$ kleiner sei als $n$; im entgegengesetzten Fall nimmt das Integral der Fundamentalgleichung eine andere Form an. Man erhält nemlich anstatt des Gliedes $Ae^{-\epsilon t}\sin\BareRoot{(nn-\epsilon\epsilon)}.(t-B)$, in dem Fall, wo $\epsilon$ grösser ist als $n$, zwei Glieder von der Form
\[
Ae^{-(\epsilon+\BareRoot{(\epsilon\epsilon-nn)})t}+Be^{-(\epsilon-\BareRoot{(\epsilon\epsilon-nn)})t}
\]
und in dem Fall, wo $\epsilon=n$ ist, von dieser
\[
(A+Bt)e^{-\epsilon t}
\]

In beiden Fällen findet also in der Bewegung gar nichts periodisches mehr Statt, sondern der Stand nähert sich asymptotisch dem Ruhestande. Für unsern Dämpfer ist $\frac{\epsilon}{n}=0.22152$, und es müsste also ein mehr als $4\tfrac12$ mal stärker wirkender Dämpfer angewandt werden, um solchen Erfolg hervorzubringen. Offenbar aber würde es dazu nicht hinreichend sein, die Metallmenge nur in demselben Verhältniss zu vergrössern, in sofern diese Vergrösserung nach aussen angebracht werden müsste, und die äussern Schichten des Metallrahmens vergleichungsweise weniger zur Inductionswirkung beitragen als die innern. Allein es würde nicht einmal anzurathen sein, eine Dämpfung von einer solchen Stärke anzuwenden, dass die Bewegung aufhörte periodisch zu sein, theils weil, sobald $\epsilon$ den Grenzwerth $n$ überschreitet, die Annäherung zu dem Ruhestand wieder langsamer geschieht, theils weil man dann den wesentlichen Vortheil verlöre, aus zwei beliebigen, um $T'$ von einander entfernten, Aufzeichnungen den Ruhestand auf eine bequeme Art berechnen zu können.

\par\vspace{3.05\baselineskip}
\nointerlineskip
\centerline{\rule{.286\linewidth}{.50pt}}

\clearpage
\fancyhead[L]{\small BEOBACHTUNG VON ABLENKUNGEN.}
\SourceLeaf{401}\GaussVSourceUnnumbered
\pdfbookmark[0]{Über ein Mittel die Beobachtung von Ablenkungen zu erleichtern. 1839}{orig-ablenkungen-1839}\hypertarget{orig-ablenkungen-1839}{}\zlabel{orig-ablenkungen-1839}
\vspace*{1.35in}
\begin{center}
{\small ÜBER EIN MITTEL\par}
\medskip
\resizebox{.97\linewidth}{!}{{\large DIE BEOBACHTUNG VON ABLENKUNGEN ZU ERLEICHTERN.}}\par
\vspace{.33in}
\rule{.78\linewidth}{.35pt}\par
\resizebox{.68\linewidth}{!}{{\small Resultate aus den Beobachtungen des magnetischen Vereins. 1839. II.}}\par
\rule{.78\linewidth}{.35pt}
\end{center}
\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{1.}{orig-ablenkungen-art-1}\centerline{\textbf{1.}}\nobreak\smallskip
Wenn zu der erdmagnetischen Kraft noch eine andere auf die Nadel eines Magnetometers stetig, aber in einer gegen den magnetischen Meridian geneigten Richtung wirkende Kraft hinzutritt, so erhält die Nadel eine veränderte Gleichgewichtsstellung, und die Grösse der Ablenkung kann zur Abmessung der Zusatzkraft dienen. Zur Messbarkeit der Ablenkung ist aber erforderlich, dass nicht nur die neue Gleichgewichtsstellung noch innerhalb der Scale liege, sondern auch, insofern man nicht den völligen Ruhezustand der Nadel abwarten kann oder will, dass die noch Statt findenden Schwingungen die Grenzen der Scale nicht überschreiten. War die Nadel, so lange der Erdmagnetismus allein auf sie wirkte, in Ruhe, und setzt man die Zusatzkraft auf einmal in volle Wirkung, so fängt jene eine Schwingung an, deren Mitte die neue Gleichgewichtsstellung ist, während die vorige Stellung den einen Elongationspunkt bildet, und der zweite eben soweit von der Mitte auf der entgegengesetzten Seite hinausfällt. Liegt nun die neue Gleichgewichtsstellung zwar innerhalb, aber doch nahe an der Grenze der Scale, so würde man bei der langsamen Abnahme des Schwingungsbogens ohne Anwendung künstlicher Hülfsmittel auf diese Art erst lange zu warten haben, bis die Bestimmung jenes Punkts möglich würde. Dadurch würde aber in allen Fällen schon wegen der stündlichen Veränderung der Declination, die Zuverlässigkeit und Brauchbarkeit der Bestimmung sehr vermindert, und fast ganz vereitelt
\par\GaussVSourceGathering{50\textsuperscript{*}}
%
\expandafter\def\csname HistoricalNoteText404\endcsname{Resultate, 1837. IV. [S. 383. d. B.]}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{#1.}{orig-ablenkungen-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}%
\par\clearpage
\SourceLeaf{402}\GaussVSourceFolio{396}{L}{ÜBER EIN MITTEL}
\noindent werden in solchen Fällen, wo die Stärke der Zusatzkraft schon in kurzer Zeit beträchtliche Veränderungen erleidet, wie bei galvanischen Strömen.

\Article{2}
Durch folgendes einfache Verfahren wird diesem Übelstande abgeholfen. Man lässt die Zusatzkraft zuerst nur während des dritten Theils der Schwingungsdauer wirken, suspendirt sie dann während einer eben so langen Zwischenzeit, und setzt sie darauf erst in beharrliche Wirksamkeit. Ist also z. B. die Schwingungsdauer der Nadel des Magnetometers 30 Secunden, und soll die durch einen galvanischen Strom erzeugte Ablenkung gemessen werden, so schliesst man die Kette bei einem Secundenschlage, welchen man als 0 zählt; öffnet wieder bei $10''$, und schliesst endlich definitiv bei $20''$. Soll die Ablenkung durch einen an einen bestimmten Platz zu legenden Magnetstab geschehen, so nähert man sich dem vorher genau und bequem bezeichneten Platze mit dem anfangs vertical gehaltenen Magnetstabe, legt denselben bei $0''$ plötzlich nieder, richtet ihn bei $10''$ eben so schnell wieder auf und legt ihn zum zweiten Male bei $20''$ definitiv hin. Der Erfolg ist, dass die Nadel von ihrer ursprünglichen Ruhestellung sich derjenigen Stellung, welche der Ablenkung entspricht, während der ersten 10 Secunden mit beschleunigter Geschwindigkeit nähert, bei $10''$ gerade die Mitte zwischen beiden Stellungen erreicht hat, und dann während der zweiten 10 Secunden die andere Hälfte des Zwischenraumes mit retardirter Bewegung durchläuft, so dass sie bei 20 Secunden die neue Stellung erreicht und alle Bewegung verloren haben wird.

Man sieht leicht, dass auf ganz ähnliche Weise die Nadel von einem ruhigen Ablenkungszustande zu dem entgegengesetzten so hinübergeführt werden kann, dass sie in demselben ohne Bewegung ist: man lässt nemlich die ablenkende Kraft während des dritten Theils der Schwingungsdauer im entgegengesetzten Sinne wirken, dann während eben so langer Zeit wieder im frühern Sinn, und wechselt darauf von neuem. Für galvanische Ströme erhält man den Wechsel fast augenblicklich durch einen zweckmässigen Commutator; für ablenkende Magnetstäbe durch eine rasche halbe Umdrehung (am bequemsten durch eine horizontale), so dass der Nordpol des Stabes an den Platz des Südpols kommt.

Endlich ist klar, dass auf dieselbe Weise nach beobachteter Ablenkung die Nadel wieder ruhig in den reinen magnetischen Meridian gebracht werden kann: man braucht nur die ablenkende Kraft zuerst während eines Drittheils der Schwin-
\par\clearpage
\SourceLeaf{403}\GaussVSourceFolio{397}{R}{DIE BEOBACHTUNG VON ABLENKUNGEN ZU ERLEICHTERN.}
\noindent gungsdauer zu suspendiren, dann eben so lange noch einmal wirken und endlich aufhören zu lassen.

\Article{3}
Dem beschriebenen Verfahren liegt die Voraussetzung zum Grunde dass

\textit{erstens} die Schwingungen der Nadel so erfolgen, dass der Abstand von der Mitte der Schwingung (so lange diese Mitte selbst nicht abgeändert wird) dem Sinus eines sich gleichförmig ändernden und während einer Schwingungsdauer um $180^0$ zunehmenden Winkels proportional bleibt, und

\textit{zweitens}, die Schwingungsdauer durch die Zusatzkraft nicht verändert wird.

Insofern beide Voraussetzungen nicht \textit{in absoluter Schärfe} gültig sind, und ausserdem auch bei der Ausführung weder der Wechsel ganz augenblicklich geschehen, noch die vorgeschriebenen Zwischenzeiten absolut genau eingehalten werden können, wird allerdings nach Vollendung der Operation die Nadel selten in vollkommener Ruhe angetroffen werden: allein für den praktischen Zweck ist es schon hinreichend, wenn die übrig bleibende Bewegung so gering ist, dass man die wahre Gleichgewichtsstellung auf gewöhnliche Weise sogleich zu beobachten anfangen kann.

Unter den Statt findenden Umständen werden jene Voraussetzungen nur sehr wenig von der Wahrheit abweichen können. Die Anwendbarkeit des Magnetometers beruht an sich schon darauf, dass die Zusatzkraft nur eine mässige Ablenkung hervorbringt, wobei (einen sogleich zu erwähnenden Ausnahmefall beiseite gesetzt) das in der ersten Voraussetzung enthaltene Gesetz hinreichend genau gilt. Die Veränderung der Schwingungsdauer durch die ablenkende Kraft ist ganz unmerklich, wenn diese senkrecht gegen den magnetischen Meridian wirkt, wie fast immer der Fall ist: wirkte sie aber auch in einer schiefen Richtung, so würde, insofern sie selbst nur ein kleiner Bruchtheil der erdmagnetischen Kraft ist, die dadurch bewirkte Veränderung der Schwingungsdauer doch für die kurze Zeit der Operation ganz unerheblich bleiben.

Nur Ein Fall ist auszunehmen, nemlich wenn die Nadel ihre Schwingungen unter dem Einflusse eines die Grösse des Schwingungsbogens bedeutend vermindernden Dämpfers macht. In diesem Falle ist das obige Gesetz nicht mehr gültig, und eine genaue Befolgung des oben beschriebenen Verfahrens würde nicht zum Ziele führen: von der andern Seite ist dann aber auch allerdings der
\par\clearpage
\SourceLeaf{404}\GaussVSourceFolio{398}{L}{ÜBER EIN MITTEL}
\noindent im 1. Art. bemerkte Übelstand viel geringer, da ein kräftiger Dämpfer die Nadel von selbst in mässiger Zeit zur Ruhe bringt. Da indessen für diesen Fall jenes Verfahren nur einer Modification bedarf, um denselben Erfolg zu erreichen, und es allemal erwünscht sein muss, jeden unnöthigen Zeitverlust vermeiden zu können, so ist es, in praktischer wie in theoretischer Beziehung, der Mühe werth, die Frage ganz allgemein zu betrachten.

\Article{4}
Wir haben zuvörderst folgende allgemeine Aufgabe aufzulösen.

Ein Magnetstab schwingt unter wiederholter Abänderung der auf ihn wirkenden Kräfte, wobei jedoch die Schwingungsdauer und das logarithmische Decrement\HistoricalNote{404} unverändert, und die Schwingungsbogen klein genug bleiben, um Grössen der dritten Ordnung vernachlässigen zu können. Man soll aus dem anfänglichen Bewegungszustande denjenigen, welcher nach der letzten Abänderung Statt findet, ableiten.

Es sei $T$ die Schwingungsdauer, $\epsilon$ das logarithmische Decrement, $e$ die Basis der hyperbolischen, $m$ der Modulus der briggischen Logarithmen, $\pi$ das Verhältniss des Kreisumfanges zum Durchmesser. Man setze
\[
n=\frac{\pi}{T},\qquad \epsilon=\frac{\lambda}{mT}
\]

Unter obigen Voraussetzungen wird demnach der Stand $x$ für die Zeit $t$ durch die Formel ausgedrückt
\[
x=p+Ae^{-\epsilon t}\sin(nt-B)
\]
welcher man auch die Gestalt geben kann
\[
x=p+ae^{-\epsilon t}\cos nt+be^{-\epsilon t}\sin nt
\]
wo $p$ die Gleichgewichtsstellung ausdrückt, und die Coëfficienten $a,b$ so lange constant bleiben, als $p$ constant ist. Die Geschwindigkeit der Bewegung findet sich hieraus
\[
\frac{\mathrm{d}x}{\mathrm{d}t}=-e^{-\epsilon t}(na\sin nt+\epsilon a\cos nt-nb\cos nt+\epsilon b\sin nt)
\]
oder wenn man einen Hülfswinkel $\varphi$ einführt, so dass $\frac{\epsilon}{n}=\operatorname{tang}\varphi$ wird,
\par\clearpage
\SourceLeaf{405}\GaussVSourceFolio{399}{R}{DIE BEOBACHTUNG VON ABLENKUNGEN ZU ERLEICHTERN.}
\[
\frac{\mathrm{d}x}{\mathrm{d}t}=-\frac{ne^{-\epsilon t}}{\cos\varphi}(a\sin(nt+\varphi)-b\cos(nt+\varphi))
\]
Für $ae^{-\epsilon t}\cos nt+be^{-\epsilon t}\sin nt$ schreiben wir $u$, so dass $x=p+u$ wird.

Es seien nun $t',t'',t'''$ die bestimmten Werthe von $t$, wo eine Veränderung der wirkenden Kraft vorgenommen wird; ferner seien die bestimmten Werthe von $p,a,b$ in den verschiedenen Zeitabschnitten folgende:
\[
\begin{array}{lll}
p^0,\ a^0,\ b^0&\text{vor}&t'\\
p',\ a',\ b'&\text{von}&t'\ \text{bis}\ t''\\
p'',\ a'',\ b''&\text{von}&t''\ \text{bis}\ t'''\\
p''',\ a''',\ b'''&\text{nach}&t'''
\end{array}
\]

Endlich gehe der allgemeine Ausdruck von $u$, wenn für $a$ und $b$ die bestimmten Werthe substituirt werden, über in $u^0,u',u'',u'''$, so dass vor dem ersten Wechsel $x=p^0+u^0$ wird, von da bis zum zweiten $x=p'+u'$ u. s. f.

Da der Augenblick $t'$ zugleich der letzte des ersten Zeitabschnitts und der erste des folgenden ist, so müssen für $t=t'$ sowohl $x$ als $\frac{\mathrm{d}x}{dt}$ einerlei Werth erhalten, man möge in den obigen allgemeinen Ausdrücken für $p,a,b$ die Werthe $p^0,a^0,b^0$, oder $p',a',b'$ substituiren.

Es ist also
\[
\begin{aligned}
0&=p'-p^0+(a'-a^0)e^{-\epsilon t'}\cos nt'+(b'-b^0)e^{-\epsilon t'}\sin nt'\\
0&=(a'-a^0)\sin(nt'+\varphi)-(b'-b^0)\cos(nt'+\varphi)
\end{aligned}
\]
woraus man leicht ableitet
\[
\begin{aligned}
a'-a^0&=-\frac{p'-p^0}{\cos\varphi}.e^{\epsilon t'}\cos(nt'+\varphi)\\
b'-b^0&=-\frac{p'-p^0}{\cos\varphi}.e^{\epsilon t'}\sin(nt'+\varphi)
\end{aligned}
\]
und hieraus
\[
u'=u^0-\frac{p'-p^0}{\cos\varphi}.e^{-\epsilon(t-t')}\cos(n(t-t')-\varphi)
\]
Auf gleiche Art erhält man
\[
\begin{aligned}
u''&=u'-\frac{p''-p'}{\cos\varphi}.e^{-\epsilon(t-t'')}\cos(n(t-t'')-\varphi)\\
u'''&=u''-\frac{p'''-p''}{\cos\varphi}.e^{-\epsilon(t-t''')}\cos(n(t-t''')-\varphi)
\end{aligned}
\]
und so ferner, wenn noch mehrere Wechsel der bewegenden Kräfte Statt finden.

\par\clearpage
\SourceLeaf{406}\GaussVSourceFolio{400}{L}{ÜBER EIN MITTEL}
Es wird also hiedurch aus dem anfänglichen Bewegungszustande jeder nachfolgende bestimmt.

\Article{5}
Für den Fall der gegenwärtigen Untersuchung ist $p''=p^0$ und $p'''=p'$ zu setzen. Dadurch wird
\[
\begin{aligned}
u'''={}&u^0-\frac{p'-p^0}{\cos\varphi}.e^{-\epsilon t}.\\
&.\{e^{\epsilon t'}\cos(n(t-t')-\varphi)-e^{\epsilon t''}\cos(n(t-t'')-\varphi)\\
&\qquad+e^{\epsilon t'''}\cos(n(t-t''')-\varphi)\}
\end{aligned}
\]
welche Formel, wenn man
\[
\begin{aligned}
e^{-\epsilon(t''-t')}\cos n(t''-t')-1+e^{\epsilon(t'''-t'')}\cos n(t'''-t'')&=f\\
e^{-\epsilon(t''-t')}\sin n(t''-t')\phantom{-1}{}-e^{\epsilon(t'''-t'')}\sin n(t'''-t'')&=g
\end{aligned}
\]
setzt, übergeht in
\[
\begin{aligned}
u'''={}&u^0-\frac{p'-p^0}{\cos\varphi}.e^{-\epsilon(t-t'')}.\{f\cos(n(t-t'')-\varphi)\\
&\qquad-g\sin(n(t-t'')-\varphi)\}
\end{aligned}
\]

Hieraus folgt, dass wenn die Zwischenzeiten $t''-t',t'''-t''$ so bestimmt sind, dass $f=0$ und $g=0$ wird, allgemein
\[
u'''=u^0
\]
oder $a'''=a^0,b'''=b^0$ wird.

War also vor den Wechseln die Nadel in $p^0$ in Ruhe, so wird sie, nach denselben, sich in $p'$ in Ruhe befinden: im entgegengesetzten Falle wird die Nadel nach den drei Wechseln in jedem Augenblick genau dieselbe Geschwindigkeit und dieselbe Stellung gegen den Mittelpunkt ihrer Bewegung $p'$ haben, welche sie relativ gegen $p^0$ in demselben Augenblicke haben würde, wenn sie ihre ursprüngliche Bewegung ungestört fortgesetzt hätte: mit Einem Worte, bloss der Mittelpunkt der Bewegung wird versetzt, die Bewegung selbst aber gar nicht geändert sein.

\Article{6}
Es bleibt nun noch übrig, die Zwischenzeit so zu bestimmen, dass den Gleichungen $f=0,g=0$ Genüge geschehe. Setzt man
\par\clearpage
\SourceLeaf{407}\GaussVSourceFolio{401}{R}{DIE BEOBACHTUNG VON ABLENKUNGEN ZU ERLEICHTERN.}
\[
t''-t'=qT,\qquad t'''-t''=rT
\]
und erinnert sich, dass $e=10^m$, so werden jene Gleichungen
\[
\begin{aligned}
10^{-q\lambda}\cos q\pi+10^{r\lambda}\cos r\pi&=1\\
10^{-q\lambda}\sin q\pi&=10^{r\lambda}\sin r\pi
\end{aligned}
\]
Für den Fall einer unmerklichen Abnahme des Schwingungsbogens muss also $\cos q\pi+\cos r\pi=1$ und $\sin q\pi=\sin r\pi$ gesetzt werden, mithin
\[
q\pi=r\pi=60^0\ \text{oder}\ =\tfrac{1}{3}\pi,\quad\text{und}\quad t''-t'=t'''-t''=\tfrac{1}{3}T
\]
wie schon im 2. Artikel bemerkt ist. Für den Fall eines merklichen logarithmischen Decrements hingegen werden jene Gleichungen auf indirectem Wege aufzulösen sein, welcher Rechnung man folgende Form geben kann.

Aus der Verbindung der Gleichungen folgt
\[
\begin{gathered}
\operatorname{tang}r\pi=\frac{\sin q\pi}{10^{q\lambda}-\cos q\pi},\qquad
10^{2r\lambda}=1-2.10^{-q\lambda}\cos q\pi+10^{-2q\lambda}
\end{gathered}
\]
Durch Elimination von $r$ hat man also die Gleichung mit Einer unbekannten Grösse
\[
\frac{\pi}{2\lambda}\log(1-2.10^{-q\lambda}\cos q\pi+10^{-2q\lambda})=\operatorname{Arc.\,tang}\frac{\sin q\pi}{10^{q\lambda}-\cos q\pi}
\]
wo der briggische Logarithme verstanden ist. Nachdem derselben Genüge geleistet ist, hat man offenbar zugleich den Werth von $r$.

\Article{7}
Um denjenigen, welche das beschriebene Verfahren unter Anwendung eines Dämpfers ausüben wollen, die im vorhergehenden Artikel erklärte Rechnung zu ersparen, theile ich hier eine im voraus berechnete Tafel mit, aus welcher für jedes logarithmische Decrement das Verhältniss der beiden Zwischenzeiten zur Schwingungsdauer sogleich entnommen werden kann. Man sieht daraus, dass mit zunehmendem logarithmischen Decrement die erste Zwischenzeit immer grösser, die zweite immer kleiner wird. Die Summe beider ist zwar zwei Drittheilen der Schwingungsdauer nur für $\lambda=0$ genau gleich, entfernt sich aber davon viel langsamer. Dass es bei der wirklichen Anwendung zureicht, etwa nur die ersten Decimalen der Werthe von $q$ und $r$ zu berücksichtigen, bedarf keiner Erinnerung.

\GaussVSourceGathering{51}
\par\clearpage
\SourceLeaf{408}\GaussVSourceFolio{402}{L}{ÜBER EIN MITTEL}
\begin{center}\textit{\textbf{{\addfontfeatures{LetterSpace=24}Tafel}.}}\end{center}
\begingroup\fontsize{9}{11}\selectfont
\begin{center}
\begin{tabular}{c|c|c||c|c|c}
$\lambda$&$q$&$r$&$\lambda$&$q$&$r$\\\hline
0&0.33333&0.33333&0.30&0.45921&0.21406\\
0.01&0.33757&0.32911&0.31&0.46322&0.21048\\
0.02&0.34181&0.32489&0.32&0.46721&0.20694\\
0.03&0.34606&0.32068&0.33&0.47118&0.20343\\
0.04&0.35031&0.31648&0.34&0.47513&0.19996\\
0.05&0.35456&0.31229&0.35&0.47906&0.19652\\[3pt]
0.06&0.35882&0.30812&0.36&0.48297&0.19311\\
0.07&0.36308&0.30395&0.37&0.48685&0.18975\\
0.08&0.36734&0.29981&0.38&0.49071&0.18641\\
0.09&0.37160&0.29568&0.39&0.49454&0.18311\\
0.10&0.37585&0.29156&0.40&0.49835&0.17985\\[3pt]
0.11&0.38011&0.28746&0.41&0.50214&0.17663\\
0.12&0.38436&0.28338&0.42&0.50590&0.17344\\
0.13&0.38861&0.27932&0.43&0.50963&0.17029\\
0.14&0.39285&0.27528&0.44&0.51334&0.16718\\
0.15&0.39708&0.27126&0.45&0.51702&0.16411\\[3pt]
0.16&0.40131&0.26727&0.46&0.52067&0.16107\\
0.17&0.40552&0.26329&0.47&0.52430&0.15808\\
0.18&0.40973&0.25934&0.48&0.52790&0.15512\\
0.19&0.41393&0.25542&0.49&0.53147&0.15220\\
0.20&0.41812&0.25152&0.50&0.53501&0.14931\\[3pt]
0.21&0.42230&0.24764&0.51&0.53852&0.14647\\
0.22&0.42646&0.24379&0.52&0.54201&0.14367\\
0.23&0.43061&0.23997&0.53&0.54546&0.14090\\
0.24&0.43474&0.23618&0.54&0.54889&0.13817\\
0.25&0.43886&0.23242&0.55&0.55229&0.13548\\[3pt]
0.26&0.44297&0.22868&0.56&0.55566&0.13283\\
0.27&0.44705&0.22498&0.57&0.55900&0.13022\\
0.28&0.45112&0.22131&0.58&0.56231&0.12765\\
0.29&0.45517&0.21767&0.59&0.56559&0.12511\\
0.30&0.45921&0.21406&0.60&0.56884&0.12261
\end{tabular}
\end{center}\endgroup

\Article{8}
Die unserer Theorie zum Grunde liegende Voraussetzung, dass die drei Wechsel augenblicklich geschehen, findet bei der wirklichen Ausübung des Verfahrens in aller Schärfe niemals Statt, obwohl bei Ablenkungen durch galvanische Ströme die zu jedem Wechsel nöthige Zeit als unmerklich betrachtet werden kann. Bei Ablenkungen durch Magnetstäbe hingegen ist, nach Maassgabe ihrer Grösse und Schwere, diese Zeit schon mehr oder weniger bedeutend, und bei fünfundzwanzigpfündigen werden zu Vollführung eines Wechsels immer mehrere Secunden erforderlich sein, besonders wenn nicht von einem Wechsel zwischen verticaler und horizontaler Lage, sondern zwischen zweien entgegengesetzten La-
\par\clearpage
\SourceLeaf{409}\GaussVSourceFolio{403}{R}{DIE BEOBACHTUNG VON ABLENKUNGEN ZU ERLEICHTERN.}
\noindent gen die Rede ist. Für diesen Fall, welcher in der That der bei weiten wichtigste und gewöhnlichste ist, lässt sich aber die Ausführung der Operation leicht so einrichten, dass der Erfolg kaum merklich gestört wird. Man muss nur Sorge tragen, dass der zweite und dritte Wechsel auf gleiche Weise geschehen, wie der erste, also auch eine gleich lange Zeit ausfüllen, und diese Zeit den sonst nöthigen Zwischenzeiten abbrechen. Ist z. B. (wie \textit{Res.} 1837. IV.) [S. 390. d. B.] das logarithmische Decrement 0.33570, die Schwingungsdauer $21''21439$, so folgt aus obiger Tafel die erste Zwischenzeit $=10''04$, die zweite $=4''27$: findet man nun zur Ausführung eines Wechsels drei Secunden nöthig, so \textit{beginnt} man den ersten Wechsel bei $0''$; von $3''$ bis $10''$. bleibt der Stab in der neuen Lage; durch den bei $10''$ \textit{anfangenden} neuen Wechsel ist der Stab bei $13''$ in die erste Lage zurückgebracht, in welcher er nur $1\tfrac{1}{4}$ Secunden liegen bleibt, worauf der dritte Wechsel anfängt, so dass erst mit $17\tfrac{1}{4}$ Secunden die ganze Operation vollendet ist. Eine ausgedehntere, hier jedoch des Raumes wegen zu übergehende Untersuchung ergibt nemlich, dass wenn $p^0$ in $p'$ nicht sprungsweise sondern allmählig übergeht, und eben so beim zweiten Wechsel $p'$ in $p^0$, und beim dritten wiederum $p^0$ in $p'$, der Erfolg ganz derselbe bleibt, wie er am Schluss des 5. Artikels angegeben ist, falls nur die drei Übergangszeiten gleich lang sind, die drei Übergänge selbst in ähnlichen Stufenfolgen geschehen, und die berechneten Zwischenzeiten $qT,rT$ auf die Anfangsmomente der Wechsel bezogen, oder was dasselbe ist die beiden ersten Übergangszeiten ihnen eingerechnet werden.

\par\vspace{3\baselineskip}
\centerline{\rule{.253\linewidth}{.35pt}}

\clearpage
\fancyhead[L]{\small CONSTANTEN DES BIFILARMAGNETOMETERS.}
\SourceLeaf{410}\GaussVSourceUnnumbered\pdfbookmark[0]{Zur Bestimmung der Constanten des Bifilarmagnetometers.}{orig-bifilarconstanten-title}\hypertarget{orig-bifilarconstanten-title}{}\zlabel{orig-bifilarconstanten-title}
\vspace*{1.33in}
\begin{center}
{\normalsize ZUR BESTIMMUNG\par}
\medskip
{\large DER CONSTANTEN DES BIFILARMAGNETOMETERS.\par}
\vspace{.33in}
\rule{.78\linewidth}{.35pt}\par
\resizebox{.68\linewidth}{!}{{\small Resultate aus den Beobachtungen des magnetischen Vereins. 1840. I.}}\par
\rule{.78\linewidth}{.35pt}
\end{center}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{#1.}{orig-bifilarconstanten-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}%
\Article{1}
Zum richtigen und sichern Gebrauche des Bifilarmagnetometers ist die Kenntniss der Zahlenwerthe gewisser Grössen erforderlich, die sich auf bedingungsweise wie constant zu betrachtende Verhältnisse der Theile des Apparats beziehen, und von denen als wesentlichen Elementen die nach den verschiedenen Stellungen der beweglichen Theile zu beobachtenden Gleichgewichtslagen und Schwingungszeiten abhängen. Diese Elemente sind vier, nemlich

1) die Stellung, welche der Index der Spiegelalhidade haben muss, damit die Normale gegen den Spiegel mit der optischen Axe des Beobachtungsfernrohrs in Eine Verticalebene falle, wenn die beiden Aufhängungsdrähte in einer Verticalebene sind; diese Stellung (so verstanden, dass die reflectirende Fläche des Spiegels dem Fernrohre zugekehrt sei) soll mit $P$ bezeichnet werden.

2) die Stellung, welche bei eben dieser Lage der Aufhängungsdrähte dem Index des Schiffchens gegeben werden muss, damit die magnetische Axe des Magnetstabes sich in natürlicher Lage im magnetischen Meridiane befinde; ich bezeichne diese Stellung mit $Q$.

Es bedarf keiner Erinnerung, dass wenn jede der beiden Alhidaden mehr als einen Index hat, einer davon immer (nach Belieben) als Hauptindex zu wählen ist.

3) das Verhältniss der magnetischen Directionskraft zu der aus der Aufhängungsweise entspringenden, welche letztere die statische Directionskraft heissen mag: dieses Verhältniss soll durch $R:1$ ausgedrückt werden.

\par\clearpage
\SourceLeaf{411}\GaussVSourceFolio{405}{R}{ZUR BESTIMMUNG DER CONSTANTEN DES BIFILARMAGNETOMETERS.}
4) die statische Schwingungsdauer des Apparats, d. i. diejenige, welche bloss in Folge der Aufhängungsart oder ohne Einwirkung des Erdmagnetismus auf den Magnetstab, Statt finden würde: ich bezeichne das Quadrat dieser Schwingungsdauer mit $S$.

Es erhellt hieraus, dass $\frac{S}{R}$ das Quadrat der reinmagnetischen Schwingungsdauer ausdrückt, d. i. derjenigen, die bei der Aufhängung des Apparats an einem einfachen Faden ohne Torsion Statt haben würde.

\Article{2}
Es ist nun zuvörderst zu entwickeln, wie das, was am Bifilarmagnetometer unmittelbar beobachtet wird, mit der Stellung der beiden Alhidaden und diesen vier Elementen zusammenhängt.

Bei der Stellung der Alhidade des Spiegels auf $A$, der Alhidade des Schiffchens auf $B$, bezeichne $t$ die Schwingungsdauer, und $p$ den in Bogentheile verwandelten Abstand des der Gleichgewichtslage entsprechenden Skalentheils von demjenigen Punkte der Skale, der mit der optischen Axe des Beobachtungsfernrohrs in derselben Verticalebene ist, und durch den von der Mitte des Objectivs herabhängenden Lothfaden kenntlich gemacht wird. Um die Vorstellungen zu fixiren, nehme ich an, dass die Theilungen sowohl am Kreise als an der Skale von der Linken nach der Rechten laufen, und beziehe positive Zeichen von $p$ auf den Fall, wo die auf dem Fadenkreuze des Fernrohrs beobachtete Zahl grösser ist, als die Zahl am Lothfaden. Bei jener Gleichgewichtslage befindet sich also das Bifilarmagnetometer um $A-P-p$ rückwärts, d. i. von der Rechten nach der Linken gedreht gegen diejenige Lage, wo die Aufhängungsdrähte parallel waren, oder $A-P-p$ ist der Winkel zwischen der geraden Linie durch die beiden untern Enden der Aufhängungsdrähte und einer Parallele mit der die beiden obern Enden verbindenden. Das durch die Aufhängungsweise hervorgebrachte Drehungsmoment ist zwar nicht in völliger Schärfe, aber hinlänglich genau für die Ausübung, dem Sinus dieses Winkels proportional; wir setzen dasselbe $=D\sin(A-P-p)$, wo also $D$ die statische Directionskraft ausdrückt: die positiven Werthe des Drehungsmoments beziehen sich auf Drehung von der Linken nach der Rechten.

In derselben Lage des Apparats macht die magnetische Axe des Magnetstabes mit dem magnetischen Meridiane den von der Rechten nach der Linken ge-
\par\clearpage
%
\expandafter\def\csname HistoricalNoteText416\endcsname{An der Nadel einer Bussole, die sich an einer im Jahre 1709 verfertigten Sonnenuhr der hiesigen Sternwarte befindet, konnte 1841 durch neue Bestreichung bis zur Sättigung der Magnetismus nur auf das Dreifache erhöhet werden; an einer andern von 1603 nur auf das Fünffache. In der sehr wahrscheinlichen Voraussetzung, dass beide seit ihrer Verfertigung niemals neu gestrichen waren, und wenn man zugleich annimmt, dass sie ursprünglich auch bis zur Sättigung magnetisirt gewesen sind, und dass die Kraft allmählig in geometrischer Progression abgenommen hat, beträgt der jährliche Verlust bei der erstern $\frac{1}{120}$, bei der zweiten $\frac{1}{150}$, und noch weniger, falls die ursprüngliche Magnetisirung die Sättigung nicht erreicht hatte.}%
\SourceLeaf{412}\GaussVSourceFolio{406}{L}{ZUR BESTIMMUNG}
\noindent zählten Winkel $A-P-p-B+Q$, und das aus der Einwirkung des Erdmagnetismus auf den Magnetstab entspringende von der Linken nach der Rechten positiv gerechnete Drehungsmoment ist $=RD\sin(A-P-p-B+Q)$. Wir haben mithin die Gleichung (1)
\[
0=\sin(A-P-p)+R\sin(A-P-p-B+Q)
\]
Wird der ganze Apparat aus der Gleichgewichtsstellung um den Winkel $z$ von der Rechten nach der Linken gedreht, so wirkt im entgegengesetzten Sinn das Drehungsmoment
\[
D\sin(z+A-P-p)+DR\sin(z+A-P-p-B+Q)
\]
welcher Ausdruck nach Entwicklung der beiden Sinus und unter Berücksichtigung der Gleichung (1) in
\[
D\sin z(\cos(A-P-p)+R\cos(A-P-p-B+Q))
\]
übergeht, also dem Sinus von $z$ proportional ist. Man hat also
\[
D(\cos(A-P-p)+R\cos(A-P-p-B+Q))
\]
wie die Directionskraft zu betrachten, die aus der Verbindung der statischen und magnetischen resultirt, und wir haben daher (2)
\[
\frac{S}{tt}=\cos(A-P-p)+R\cos(A-P-p-B+Q)
\]
Indem man in den beiden Gleichungen (1), (2) auf beiden Seiten quadrirt, und addirt, findet man (3)
\[
\frac{SS}{t^4}=1+2R\cos(Q-B)+RR
\]
Bezeichnet man mit $e$ die Basis der hyperbolischen Logarithmen und mit $i$ die imaginäre Einheit $\BareRoot{-1}$, so lassen sich die beiden Gleichungen (1), (2) bequem in Eine zusammenziehen
\[
\frac{S}{tt}=e^{i(A-P-p)}+Re^{i(A-P-p-B+Q)}
\]
oder noch einfacher in folgende (4)
\[
1=\frac{S}{tt}e^{i(P+p-A)}-Re^{i(Q-B)}
\]
\par\clearpage
\SourceLeaf{413}\GaussVSourceFolio{407}{R}{DER CONSTANTEN DES BIFILARMAGNETOMETERS.}
\noindent welche die beiden
\[
\begin{gathered}
1=\frac{S}{tt}\cos(P+p-A)-R\cos(Q-B)\\
\frac{S}{tt}\sin(P+p-A)=R\sin(Q-B)
\end{gathered}
\]
unter sich begreift.

Für die natürliche Lage, wo $Q=B$, wird
\[
tt=\frac{S}{1+R}
\]
für die verkehrte hingegen, wo $Q=B+180^0$,
\[
tt=\frac{S}{1-R}
\]

\Article{3}
Die transversale Stellung, im engern Sinne, erfordert, dass
\[
A-P-p-B+Q=\pm90^0
\]
wird, wo das obere Zeichen sich auf den Fall bezieht, wo der Nordpol des Magnetstabs auf der Westseite des magnetischen Meridians sein soll, das untere auf die östliche Lage. Es wird also nach (1)
\[
\sin(A-P-p)=\mp R
\]
Bezeichnet man demnach mit $\varphi$ den spitzen Winkel, dessen Sinus $=R$ ist, so wird für die westliche Stellung des Nordpols
\[
A=P+p-\varphi,\quad B=Q-\varphi-90^0
\]
für die östliche hingegen
\[
A=P+p+\varphi,\quad B=Q+\varphi+90^0
\]
Damit die Gleichgewichtsstellung dem durch den Lothfaden bezeichneten Skalenpunkte selbst entspreche, muss also die Spiegelalhidade auf $P-\varphi$ für den ersten Fall, und auf $P+\varphi$ für den zweiten gestellt werden.

Für die der Transversalstellung entsprechende Schwingungsdauer ergibt die Formel (2) sogleich
\par\clearpage
\SourceLeaf{414}\GaussVSourceFolio{408}{L}{ZUR BESTIMMUNG}
\[
\frac{S}{tt}=\cos\varphi
\]
oder
\[
tt=\frac{S}{\BareRoot{(1-RR)}}
\]
Die Schwingungsdauer für die Transversalstellung ist demnach die mittlere Proportionale zwischen den Schwingungszeiten für die natürliche und für die verkehrte Stellung.

\Article{4}
Um klar übersehen zu können, in wiefern die Elemente veränderlich sind, müssen wir dieselben auf ihren Ursprung zurückführen.

Die Winkel $P$ und $Q$ sind jeder aus drei Theilen zusammengesetzt. Es besteht nemlich $P$ aus dem Winkel zwischen dem nach dem Nullpunkte des Kreises gehenden Radius und der die beiden untern Enden der Aufhängungsdrähte verbindenden geraden Linie; dem Winkel zwischen der die beiden obern Enden der Aufhängungsdrähte verbindenden geraden Linie und der optischen Axe des Fernrohrs (oder vielmehr zwischen den Projectionen dieser geraden Linie auf eine Horizontalebene, was auch bei allen andern Winkelschenkeln, die nicht selbst horizontal sind, oder unmittelbar einander nicht schneiden, stillschweigend verstanden wird); dem Winkel zwischen der Normale gegen den Spiegel und dem nach dem Hauptindex der Spiegelalhidade gehenden Radius.

Der erste Bestandtheil von $Q$ ist einerlei mit dem ersten Bestandtheile von $P$; der zweite ist der Winkel zwischen der die beiden obern Enden der Aufhängungsdrähte verbindenden geraden Linie und dem magnetischen Meridian; der dritte der Winkel zwischen der magnetischen Axe des im Schiffchen liegenden Magnetstabes und dem nach dem Hauptindex der Alhidade des Schiffchens gehenden Radius.

Alle diese fünf Winkel sind von der Linken nach der Rechten zu zählen. Es erhellt aus dieser Analyse, dass, insofern die Aufhängung des Instruments, die Verbindung des Spiegels mit seiner Alhidade und die Stellung des Beobachtungsfernrohrs unverrückt bleiben, $P$ ganz unveränderlich sein wird; dass aber $Q$ wegen seines zweiten Bestandtheils gerade dieselben Veränderungen erleidet, wie die magnetische Declination, die von der Linken nach der Rechten gehenden Veränderungen als positiv betrachtet.

\par\clearpage
\SourceLeaf{415}\GaussVSourceFolio{409}{R}{DER CONSTANTEN DES BIFILARMAGNETOMETERS.}
Die statische Directionskraft wird durch die Formel
\[
D=\frac{fgG}{4h}
\]
ausgedrückt, wo $G$ das Gewicht des Apparats (d. i. die durch die Schwerkraft multiplicirte Masse), $f$ den Abstand der Aufhängungsdrähte bei den untern, $g$ bei den obern Enden, $h$ die Höhe der obern Befestigung über der untern bedeutet; wenigstens insofern man die kleine Vergrösserung bei Seite setzt, welche jene Kraft noch durch die Reaction der einzelnen Aufhängungsdrähte gegen die Torsion erhält, was hier, wo zunächst nur von der Veränderlichkeit der ganzen Kraft die Rede ist, füglich geschehen kann. Bezeichnet man noch das Trägheitsmoment in Beziehung auf die verticale Drehungsaxe mit $K$, so wird, $\pi$ in üblicher Bedeutung genommen,
\[
S=\frac{\pi\pi K}{D}=\frac{4\pi\pi hK}{fgG}
\]
Es erhellt nun, dass die einzelnen Factoren $f,g,h,K$ in Folge des Temperaturwechsels Veränderungen erleiden, die freilich theils an sich sehr gering sind, theils wie weiter unten gezeigt werden wird, in dem Werthe von $S$ sich fast vollkommen compensiren. Als ganz unmerklich kann diejenige Ungleichheit angesehen werden, die aus dem ungleichen Gewichtsverlust in Folge ungleicher Luftdichtigkeit entspringt.

Die magnetische Directionskraft ist $=TM$, wenn $T$ die Intensität des horizontalen Erdmagnetismus, $M$ das Moment des Magnetismus im Magnetstabe ausdrückt; wir haben demnach
\[
R=\frac{TM}{D}=\frac{4TMh}{fgG}=\frac{STM}{\pi\pi K}
\]

Die Veränderlichkeit von $R$ beruht also auf einem dreifachen Grunde.

Erstlich auf der fortwährenden Veränderlichkeit von $T$; zweitens auf der Veränderlichkeit der Temperatur, welche nicht allein die Lineargrössen $f,g,h$ afficirt, sondern zugleich den Stabmagnetismus $M$; drittens auf der Veränderlichkeit von $M$ unabhängig von dem jedesmaligen Temperaturzustande.

In Beziehung auf die dritte Ursache sind unsere Kenntnisse bisher noch ziemlich unvollkommen. Bei den im 2. Bande der \textit{Resultate} mitgetheilten Versuchen des Hrn. Prof. \textsc{Weber} wurde der durch künstliche Erwärmung erlittene Verlust durch die nachherige Abkühlung niemals vollkommen ersetzt, sondern
\par\GaussVSourceGathering{52}
\par\clearpage
\SourceLeaf{416}\GaussVSourceFolio{410}{L}{ZUR BESTIMMUNG}
\noindent es blieb nach Wiederherstellung der anfänglichen Temperatur ein bedeutender nachhaltiger Verlust. Von der andern Seite lehrt die Erfahrung, dass Magnetnadeln ohne neue Bestreichung doch eine lange Reihe von Jahren, trotz der täglichen und jährlichen Abwechslung der Temperatur, einen bedeutenden Grad von Magnetismus behalten, woraus man also auf einen äusserst langsamen progressiven Verlust schliessen muss\HistoricalNote{416}. Es würde von grosser Wichtigkeit sein, die Bedingungen genau zu kennen, unter welchen der Temperaturwechsel den möglich kleinsten nachhaltigen Kraftverlust bewirkt. Ausser der Beschaffenheit und Härtung des Stahls, und einer kräftigen ursprünglichen Magnetisirung, wird es wahrscheinlich hauptsächlich darauf ankommen, dass seit dieser erst eine gewisse Zeit verflossen sein muss, dass die Temperaturänderungen gewisse Grenzen nicht überschreiten, und dass sie immer nur sehr langsam und allmählig erfolgen. Unter solchen Bedingungen wird es verstattet sein müssen, den magnetischen Zustand eines Magnetstabes --- wenn wir mit dieser Benennung sein auf eine bestimmte Normaltemperatur reducirtes magnetisches Moment bezeichnen --- während einer mässigen Zeit, z. B. einiger Tage, wie constant zu betrachten, und wenn nach einem längern Zeitraume eine entschiedene Abnahme gefunden wird, für die Zwischenzeit eine stetige Verminderung in geometrischer Progression zum Grunde zu legen. Die Ausführung des sinnreichen, von Hrn. Prof. \textsc{Weber} in dem weiter unten folgenden Aufsatze mitgetheilten Vorschlage scheint vorzüglich dazu geeignet, über diesen interessanten Gegenstand Licht zu verbreiten.

\Article{5}
Damit nun die Aufgabe, die Zahlenwerthe der Elemente eines Bifilarmagnetometers durch Versuche auszumitteln, eine präcise Bedeutung erhalte, verstehen wir unter den zu suchenden Werthen der veränderlichen Elemente diejenigen, die sich auf eine bestimmte Declination, eine bestimmte horizontale Intensität, eine bestimmte Temperatur und denjenigen magnetischen Zustand des
\par\clearpage
\SourceLeaf{417}\GaussVSourceFolio{411}{R}{DER CONSTANTEN DES BIFILARMAGNETOMETERS.}
\noindent Magnetstabes beziehen, welcher ihm zur Zeit dieser Versuche zukommt, wobei also die Veränderungen, welche letzterer nach längerer Zwischenzeit erleiden mag, gar nicht in Frage kommen. Wir bezeichnen diese Normalwerthe der veränderlichen Elemente mit $Q^0,R^0,S^0$ (indem $P$ schon für sich constant ist), und setzen allgemein
\[
Q=Q^0+q,\quad R=rR^0,\quad S=sS^0
\]
Auf gleiche Weise mögen $f^0,g^0,h^0,K^0,T^0,M^0$ die Normalwerthe der veränderlichen Grössen $f,g,h,K,T,M$ bezeichnen. Wir haben also sofort
\[
s=\frac{f^0g^0hK}{fgh^0K^0},\qquad r=\frac{f^0g^0hMT}{fgh^0M^0T^0}
\]

Um bei der Bestimmung der Elemente die während der dazu erforderlichen Operationen Statt findenden Veränderungen in der Richtung und Stärke der erdmagnetischen Kraft berücksichtigen zu können, muss natürlich ein Hülfsapparat zu Gebote stehen, am besten ein Unifilarmagnetometer, an welchem gleichzeitig Schwingungsdauer und Stand beobachtet werden. Zugleich dient dieses Hülfsmagnetometer dazu, die zu wählende Normaldeclination und Normalintensität nachweisbar zu machen, zunächst dadurch, dass man jene einem bestimmten Skalenpunkte, diese einer bestimmten Schwingungsdauer für die Normaltemperatur entsprechen lässt, wobei man dann auch in seiner Gewalt hat, beide Normalgrössen nach bekannten Methoden auf absolutes Maass zu bringen. Hiernach ist ohne weiteres $q$ der in Bogentheile verwandelte Unterschied des am Hülfsmagnetometer beobachteten Standes vom Normalstande. Bezeichnet man ferner, was am Bifilarmagnetometer $M,K,t$ ist, für das Hülfsmagnetometer mit $m,k,\theta$, und die Normalwerthe dieser Grössen mit $m^0,k^0,\theta^0$, so wird
\[
\frac{\theta\theta}{\theta^0\theta^0}=\frac{km^0T^0}{k^0mT}
\]
und folglich
\[
r=\frac{f^0g^0hkm^0M\theta^0\theta^0}{fgh^0k^0mM^0\theta\theta}=\frac{skK^0m^0M\theta^0\theta^0}{k^0KmM^0\theta\theta}
\]

Von den sieben Factoren $\frac{f^0}{f},\frac{g^0}{g},\frac{h}{h^0},\frac{k}{k^0},\frac{K^0}{K},\frac{m^0}{m},\frac{M}{M^0}$, welche in den Ausdrücken für $s$ und $r$ vorkommen, wird man die fünf ersten nach der Ausdehnung, welche die betreffenden Metalle durch die Temperatur erleiden, die beiden letzten hingegen nach der besten Kenntniss, die man vom Einfluss der Tem-
\par\GaussVSourceGathering{52\textsuperscript{*}}
\par\clearpage
\SourceLeaf{418}\GaussVSourceFolio{412}{L}{ZUR BESTIMMUNG}
\noindent peratur auf den Stabmagnetismus besitzt, zu berechnen haben, indem das, was wir den magnetischen Zustand genannt haben, bei beiden Magnetstäben während der hier in Rede stehenden Operationen wie constant betrachtet wird. Wir fügen in Beziehung auf diese Rechnung noch einige Entwickelungen bei.

Indem wir zur Normaltemperatur den Gefrierpunkt wählen, bezeichnen wir mit $c$ und $c'$ die Temperatur im Kasten des Bifilar- und des Hülfsmagnetometers, mit $c''$ die Temperatur bei der obern Befestigung der Aufhängungsdrähte des erstern; ferner, für Einen Grad Wärmezunahme, die Ausdehnung des Stahls mit $\alpha$, des Messings mit $\beta$, und die Abnahme des Stabmagnetismus für die Stäbe der beiden Apparate mit $\gamma$ und $\gamma'$. Da die Veränderung des Trägheitsmoments der beiden Apparate dem bei weitem grössten Theile nach von der Ausdehnung der Magnetstäbe selbst herrührt, so wird man ohne Bedenken
\[
\frac{K}{K^0}=(1+\alpha c)^2,\qquad \frac{k}{k^0}=(1+\alpha c')^2
\]
setzen; für die Ausdehnung der Aufhängungsdrähte, wenn sie, wie am hiesigen Apparate, Stahldrähte sind, wird man denselben Coëfficienten $\alpha$ beibehalten, und für ihre Temperatur $\tfrac{1}{2}(c+c'')$ annehmen können, so dass
\[
\frac{h}{h^0}=1+\tfrac{1}{2}\alpha(c+c'')
\]
wird. Wir haben mithin (1)
\[
s=\frac{(1+\alpha c)^2(1+\tfrac{1}{2}\alpha(c+c''))}{(1+\beta c)(1+\beta c'')}
\]
wofür man auch, hinlänglich genau,
\[
s=1+(3\alpha-2\beta)c-(\beta-\tfrac{1}{2}\alpha)(c''-c)
\]
setzen kann. Da nun, der Erfahrung zufolge, sehr nahe $\beta=\tfrac{3}{2}\alpha$ ist, so wird, sehr nahe, (2)
\[
s=1-\alpha(c''-c)
\]
d i. die Veränderung des Elements $S$ ist nur von der Ungleichheit der untern und obern Temperatur abhängig, so dass in der Regel $S$ wie ganz constant betrachtet werden kann.

Wir haben ferner (3)
\[
r=\frac{s\theta^0\theta^0}{\theta\theta}.\frac{1-\gamma c}{1-\gamma'c'}.\left(\frac{1+\alpha c'}{1+\alpha c}\right)^2
\]
\par\clearpage
\SourceLeaf{419}\GaussVSourceFolio{413}{R}{DER CONSTANTEN DES BIFILARMAGNETOMETERS.}
\noindent oder wenn die Temperaturänderungen auf beide Stäbe gleichen Einfluss haben, d. i. wenn $\gamma'=\gamma$ ist, hinlänglich genau,
\[
r=\frac{s\theta^0\theta^0}{\theta\theta}(1+(\gamma+2\alpha)(c'-c))
\]
oder in Gemässheit von (2), eben so genau (4)
\[
r=\frac{\theta^0\theta^0}{\theta\theta}(1+(\gamma+2\alpha)(c'-c)-\alpha(c''-c))
\]

Endlich muss noch der Umstand bemerkt werden, dass durch die Vergleichungsbeobachtungen am Unifilarmagnetometer nicht der für einen bestimmten Augenblick geltende Werth von $\frac{T}{T^0}$ abgeleitet werden kann, sondern nur der Mittelwerth für die ganze Zeit, welche die Schwingungsbeobachtungen umfassen. Es versteht sich also von selbst, dass auch alle die andern Grössen, mit denen jene Schwingungsbeobachtungen als gleichzeitige unmittelbar oder mittelbar combinirt werden sollen, sich gleichfalls als Mittelwerthe auf denselben Zeitraum beziehen müssen.

\Article{6}
Die kunstloseste Art, die vier Elemente auszumitteln, ist folgende:

Bei willkürlicher Stellung des Schiffchens legt man anstatt des Magnetstabes einen nicht magnetischen Stab, ungefähr von gleichem Gewicht, in dasselbe, und gibt dem Spiegel eine solche Stellung, dass in der Gleichgewichtslage das Bild irgend eines Punkts der Skale auf dem Fadenkreuz des Beobachtungsfernrohrs erscheint, wo dann, $A$ und $p$ in der obigen Bedeutung genommen, $P=A-p$ wird. Um das Resultat von einer sehr genauen Kenntniss des Werthes der Skalentheile oder von einer sehr scharfen Reduction derselben auf Bogentheile unabhängiger zu machen, mag man die Operation, wenn das erstemal $p$ noch sehr gross ausgefallen ist, mit einer neuen sehr genäherten Stellung des Spiegels wiederholen. Am meisten geeignet für diese Operation ist ein mit Blei belasteter Holzstab; das ungefähr gleiche Gewicht wird deswegen erfordert, um eine kleine Torsion, welche bei der Gleichgewichtsstellung des Ganzen die Aufhängungsdrähte für sich genommen möglicherweise haben könnten, unschädlich zu machen.

Ohne nun die Stellung des Spiegels weiter zu ändern, legt man anstatt der vorigen Belastung den Magnetstab in das Schiffchen, welches dann so gestellt
\par\clearpage
\SourceLeaf{420}\GaussVSourceFolio{414}{L}{ZUR BESTIMMUNG}
\noindent werden soll, dass dem Ruhestande derselbe Skalenpunkt entspreche, wie zuletzt bei der nicht magnetischen Belastung. Man gelangt dazu, indem man durch Versuche zwei verschiedene Stellungen des Schiffchens ermittelt, zwischen welche die gesuchte fällt, und auf die bei jenen sich ergebenden Ablesungen an der Skale ein einfaches Interpolationsverfahren anwendet. Man kann sich hiebei entweder der natürlichen oder der verkehrten Lage des Magnetstabes bedienen; im ersten Falle ist das sich für $B$ (die Stellung der Alhidade des Schiffchens) ergebende Resultat $=Q$, im zweiten $=Q\pm180^0$. Die Anwendung der verkehrten Lage hat den Vorzug grösserer Schärfe, weil einer kleinen Änderung von $B$ eine grosse Änderung der Skalentheile entspricht, die Anwendung der natürlichen Lage hingegen ist in so fern etwas bequemer, als man dabei dem Schiffchen eine nicht über die Grenzen der Skale hinausgehende Lage leichter geben kann. Man thut daher wohl, zur Vermeidung beschwerlichen Herumtastens, mit der natürlichen Lage anzufangen, das gefundene Resultat aber nur wie eine Vorbereitung zu betrachten, um bei den Versuchen in verkehrter Lage auf zwei nahe zusammenliegende Theilstriche einstellen zu können.

Das gefundene Resultat für $Q$ bezieht sich auf diejenige Lage des magnetischen Meridians, welche derselbe in oder zwischen den beiden letzten Versuchen gehabt hat, und mehr als eine solche schwankende Bestimmung ist nicht zu fordern, wenn man keinen Hülfsapparat zu vergleichenden Beobachtungen anwenden kann. Steht aber ein Hülfsapparat zu Gebote, so geben gleichzeitige Standbeobachtungen an demselben die jenen beiden Beobachtungen correspondirenden Werthe von $q$ und das obige Interpolationsverfahren auf die beiden Werthe von $B-q$ angewandt ergibt dann den Werth von $Q^0$ oder $Q^0\pm180^0$.

Endlich beobachtet man die Schwingungsdauer sowohl in der natürlichen als in der verkehrten Lage; man stellt zu dem Ende die Alhidade des Schiffchens so genau man kann auf denjenigen Werth von $Q$ (und beziehungsweise von $Q+180^0$), der eben beim Anfang der Schwingungsbeobachtungen gilt. Die Schwingungsdauer in der natürlichen Lage sei $t'$, in der verkehrten $t''$; kann man gleichzeitig Schwingungen am Hülfsmagnetometer beobachten, so erhält man dadurch die correspondirenden Werthe von $r$, die mit $r',r''$ bezeichnet werden mögen; will man auch die Veränderlichkeit von $S$ berücksichtigen, so mögen $s',s''$ die correspondirenden Werthe von $s$ sein. Die kleinen Veränderungen in der Lage des magnetischen Meridians während der Schwingungsbeobachtungen
\par\clearpage
\SourceLeaf{421}\GaussVSourceFolio{415}{R}{DER CONSTANTEN DES BIFILARMAGNETOMETERS.}
\noindent werden in der Regel keinen merklichen Einfluss auf die Resultate haben. Die beiden Gleichungen am Schluss des 2. Artikels werden demnach
\[
\begin{aligned}
t't'&=\frac{s'S^0}{1+r'R^0}\\
t''t''&=\frac{s''S^0}{1-r''R^0}
\end{aligned}
\]
woraus durch Elimination folgt
\[
\begin{aligned}
R^0&=\frac{s't''t''-s''t't'}{r''s't''t''+r's''t't'}\\
S^0&=\frac{(r'+r'')t't't''t''}{r''s't''t''+r's''t't'}
\end{aligned}
\]

Nach der im 5. Art. gemachten Bemerkung kann man füglich $S$ wie constant betrachten, oder $s'=s''=1$ setzen, wodurch die Formeln in
\[
\begin{aligned}
R^0&=\frac{t''t''-t't'}{r''t''t''+r't't'}\\
S&=\frac{(r'+r'')t't't''t''}{r''t''t''+r't't'}
\end{aligned}
\]
übergehen. Kann man aber keine Vergleichungsbeobachtungen an einem Hülfsapparat zuziehen, so bleibt nichts übrig, als geradezu
\[
\begin{aligned}
R&=\frac{t''t''-t't'}{t''t''+t't'}\\
S&=\frac{2t't't''t''}{t''t''+t't'}
\end{aligned}
\]
zu setzen, und es ist klar, dass der so gefundene Werth von $R$ nur eine Art von Mittel zwischen den für die beiden Schwingungssätze geltenden bedeuten, $S$ aber mit einer kleinen von der Ungleichheit der letztern abhängenden Unrichtigkeit behaftet bleiben wird.

\Article{7}
Die allgemeinere Auflösung unsrer Aufgabe gründen wir auf die gleichzeitigen Beobachtungen von Schwingungsdauer und Gleichgewichtsstand des Bifilarmagnetometers bei zwei beliebigen ungleichen Stellungen des Schiffchens. Wir bezeichnen die bestimmten Werthe der Grössen $A,B,p,Q,R,S,t$\newline
\hspace*{.45em}für den ersten Satz der Beobachtungen mit $A',B',p',Q^0+q',r'R^0,s'S^0,t'$;\newline
\hspace*{.45em}für den zweiten Satz mit $A'',B'',p'',Q^0+q'',r''R^0,s''S^0,t''$.

%
\par\clearpage
\SourceLeaf{422}\GaussVSourceFolio{416}{L}{ZUR BESTIMMUNG}
\noindent Anstatt aus den vier Gleichungen, welche die Substitution dieser Werthe in den beiden Gleichungen (1) und (2) Art. 2 ergibt, die unbekannten Elemente $P,Q^0,R^0,S^0$ durch Elimination abzuleiten, gelangen wir zu demselben Ziele viel leichter durch Benutzung des Calculs der imaginären Grössen, indem wir in Folge der Formel (4) Art. 2 von den beiden Gleichungen
\[
\begin{aligned}
1&=\frac{s'S^0}{t't'}e^{i(P+p'-A')}-r'R^0e^{i(Q^0+q'-B')}\\
1&=\frac{s''S^0}{t''t''}e^{i(P+p''-A'')}-r''R^0e^{i(Q^0+q''-B'')}
\end{aligned}
\]
ausgehen, die sich, wenn wir zur Abkürzung
\[
\begin{aligned}
\frac{s'}{t't'}e^{i(p'-A')}&=a'\\
\frac{s''}{t''t''}e^{i(p''-A'')}&=a''\\
r'e^{i(q'-B')}&=b'\\
r''e^{i(q''-B'')}&=b''\\
S^0e^{iP}&=x\\
R^0e^{iQ^0}&=y
\end{aligned}
\]
setzen, in folgende verwandeln
\[
\begin{aligned}
1&=a'x-b'y\\
1&=a''x-b''y
\end{aligned}
\]
woraus man
\[
\begin{aligned}
x&=\frac{b''-b'}{a'b''-a''b'}=\frac{\dfrac{b''}{b'}-1}{\dfrac{b''}{b'}-\dfrac{a''}{a'}}.\frac{1}{a'}\\[1ex]
y&=\frac{a''-a'}{a'b''-a''b'}=\frac{\dfrac{a''}{a'}-1}{\dfrac{b''}{b'}-\dfrac{a''}{a'}}.\frac{1}{b'}
\end{aligned}
\]
erhält. Es ergeben sich hieraus folgende entwickelte Rechnungsvorschriften. Man setze (I)
\par\clearpage
\SourceLeaf{423}\GaussVSourceFolio{417}{R}{DER CONSTANTEN DES BIFILARMAGNETOMETERS.}
\[
\begin{aligned}
\frac{t't'}{s'}.\frac{s''}{t''t''}.\cos(A'-A''-p'+p'')&=\mathfrak{A}\\
\frac{t't'}{s'}.\frac{s''}{t''t''}.\sin(A'-A''-p'+p'')&=\mathfrak{A}_1\\
\frac{r''}{r'}.\cos(B'-B''-q'+q'')&=\mathfrak{B}\\
\frac{r''}{r'}.\sin(B'-B''-q'+q'')&=\mathfrak{B}_1
\end{aligned}
\]
wodurch also
\[
\begin{aligned}
\frac{a''}{a'}&=\mathfrak{A}+i\mathfrak{A}_1\\
\frac{b''}{b'}&=\mathfrak{B}+i\mathfrak{B}_1
\end{aligned}
\]
wird. Man bestimme ferner die sechs Grössen $u,U,v,V,w,W$ aus den Gleichungen (II)
\[
\begin{aligned}
\mathfrak{A}-1&=u\cos U\\
\mathfrak{A}_1&=u\sin U\\
\mathfrak{B}-1&=v\cos V\\
\mathfrak{B}_1&=v\sin V\\
\mathfrak{B}-\mathfrak{A}&=w\cos W\\
\mathfrak{B}_1-\mathfrak{A}_1&=w\sin W
\end{aligned}
\]
und zwar so, dass $u,v,w$ positiv werden. Es wird dann
\[
\begin{aligned}
\frac{b''}{b'}-1&=ve^{iV}\\
\frac{a''}{a'}-1&=ue^{iU}\\
\frac{b''}{b'}-\frac{a''}{a'}&=we^{iW}
\end{aligned}
\]
und folglich
\[
\begin{aligned}
x&=\frac{t't'}{s'}.\frac{v}{w}e^{i(V-W+A'-p')}\\
y&=\frac{u}{r'w}e^{i(U-W+B'-q')}
\end{aligned}
\]
woraus man leicht schliesst, dass (III)
\GaussVSourceGathering{53}
\par\clearpage
\SourceLeaf{424}\GaussVSourceFolio{418}{L}{ZUR BESTIMMUNG}
\[
\begin{aligned}
P&=V-W+A'-p'\\
Q^0&=U-W+B'-q'\\
R^0&=\frac{u}{r'w}\\
S^0&=\frac{t't'}{s'}.\frac{v}{w}
\end{aligned}
\]
Die vierzehn Formeln I, II, III enthalten die vollständige möglich einfachste Auflösung unsrer Aufgabe.

Es verdient noch bemerkt zu werden, dass für $r'=r''$, (sei es, dass die vergleichenden Beobachtungen diese Gleichheit ergeben, oder dass man in Ermangelung solcher Beobachtungen die Veränderlichkeit von $R$ während der beiden Beobachtungssätze zu berücksichtigen nicht im Stande ist)
\[
\begin{aligned}
V&=\tfrac12(B'-B''-q'+q'')\pm90^0\\
v&=\pm2\sin\tfrac12(B'-B''-q'+q'')
\end{aligned}
\]
wird, wo die obern oder die untern Zeichen gelten, je nachdem
\[
\sin\tfrac12(B'-B''-q'+q'')
\]
positiv oder negativ ist.

\Article{8}
Zur Erläuterung dieser Vorschriften fügen wir noch die vollständige Berechnung eines Beispiels bei. Die Rechnung ist mit siebenzifrigen Logarithmen geführt, also viel schärfer, als für die Ausübung nöthig ist, wo fünfzifrige Logarithmen immer zureichen.

Am 24. März 1841 wurde die Schwingungsdauer des Bifilarmagnetometers aus Beobachtungen, welche $1^{St}21'$ umfassten (wie sich von selbst versteht, nach gehöriger Reduction auf unendlich kleine Schwingungen) $=28''89071=t'$ gefunden; die Stellung der Spiegelalhidade war $154^020'30''=A'$, die der Alhidade des Schiffchens $=27^040'25''=B'$. Im Mittel aus mehreren über jenen Zeitraum gleichförmig vertheilten Bestimmungen war der Stand $994.33$ Skalentheile, also da der Lothfaden der Skalenzahl $1000$ entspricht, und ein Skalentheil $21''5835$ beträgt, $p'=-2'2''38$. Aus ganz gleichzeitigen Beobachtungen fand sich die Schwingungsdauer des Unifilarmagnetometers im magnetischen
\par\clearpage
\SourceLeaf{425}\GaussVSourceFolio{419}{R}{DER CONSTANTEN DES BIFILARMAGNETOMETERS.}
\noindent Observatorium $=20''72725$, und der Stand im Mittel $=881.80$ Skalentheile. Als Normalstand wurde der mittlere Stand aus den täglichen Aufzeichnungen im Februar $888.40$ gewählt (welchem übrigens die absolute Declination $18^011'54''$ entspricht); da ein Skalentheil am Unifilarmagnetometer $21''3489$ beträgt, so findet sich daraus $q'=-2'20''90$.

Der mittlere Thermometerstand (aus Aufzeichnungen unmittelbar vor dem Anfange und gleich nach dem Schluss der Beobachtungen) war im Kasten des Bifilarmagnetometers $+6^096$, bei der obern Befestigung der Aufhängungsdrähte $+7^06$, im Kasten des Unifilarmagnetometers $+7^045$, alles nach Réaumur.

Auf gleiche Weise war für einen zweiten Satz von Beobachtungen am folgenden Tage
\[
\begin{aligned}
t''&=108''17\\
A''&=151^027'30''\\
B''&=185\;59\;35\\
p''&=-24'33''07\\
q''&=+2\;42.04
\end{aligned}
\]
die Schwingungsdauer des Unifilarmagnetometers $=20''73117$, die Thermometerstände in derselben Ordnung wie oben $+6^036$, $+7^00$, $+7^01$.

Zur Berechnung des Einflusses der Temperatur setze ich
\[
\alpha=0.000016,\quad\beta=0.000024,\quad\gamma=\gamma'=0.000765
\]
den letztern Werth nach \textsc{Hansteen}, da eigne entscheidende Bestimmungen zur Zeit noch fehlen. Es folgt hieraus nach den Formeln (1) und (3) des 5. Art., wenn wir $20''72=\theta^0$ zur Normalschwingungsdauer des Unifilarmagnetometers wählen,
\[
\begin{aligned}
\log r'&=-0.0001376\\
\log s'&=-0.0000043\\
\log r''&=-0.0002155\\
\log s''&=-0.0000044
\end{aligned}
\]
In Folge der abgekürzten Formeln (2) und (4) a. a. O. würde man setzen können
\[
\begin{aligned}
\log s&=-\alpha k(c''-c)\\
\log r&=2\log\frac{\theta^0}{\theta}+(\gamma+2\alpha)k(c'-c)-\alpha k(c''-c)
\end{aligned}
\]
\GaussVSourceGathering{53\textsuperscript{*}}
\par\clearpage
\SourceLeaf{426}\GaussVSourceFolio{420}{L}{ZUR BESTIMMUNG}
\noindent wenn $k$ den Modulus der briggischen Logarithmen bezeichnet, also mit obigen Werthen von $\alpha,\beta,\gamma$
\[
\begin{aligned}
\log s&=0.00000695(c''-c)\\
\log r&=2\log\frac{\theta^0}{\theta}+0.0003461(c'-c)-0.00000695(c''-c)
\end{aligned}
\]
woraus für unsre Beobachtungen folgt
\[
\begin{aligned}
\log r'&=-0.0001386\\
\log s'&=-0.0000044\\
\log r''&=-0.0002169\\
\log s''&=-0.0000044
\end{aligned}
\]
also kaum merklich von obigen Werthen verschieden.

Nach diesen Vorbereitungen sind die Hauptmomente der Rechnung selbst folgende:
\[
\begin{aligned}
A'-A''-p'+p''&=+2^030'29''31\\
B'-B''-q'+q''&=-158\;14\;7.06\\
\log\frac{t't's''}{s't''t''}&=8.8524525\\
\log\frac{r''}{r'}&=9.9999221
\end{aligned}
\]
Hieraus nach I
\[
\begin{aligned}
\log\mathfrak{A}&=8.8520363\\
\log\mathfrak{A}_1&=7.4935432\\
\log\mathfrak{B}&=9.9678043\,\mathrm{n}\\
\log\mathfrak{B}_1&=9.5690569\,\mathrm{n}
\end{aligned}
\]
woraus ferner
\[
\begin{aligned}
\log(\mathfrak{A}-1)&=9.9679562\,\mathrm{n}\\
\log(\mathfrak{B}-1)&=0.2852304\,\mathrm{n}\\
\log(\mathfrak{B}-\mathfrak{A})&=9.9998589\,\mathrm{n}\\
\log(\mathfrak{B}_1-\mathfrak{A}_1)&=9.5726915\,\mathrm{n}
\end{aligned}
\]
Hienach ergeben die Formeln II
\par\clearpage
\SourceLeaf{427}\GaussVSourceFolio{421}{R}{DER CONSTANTEN DES BIFILARMAGNETOMETERS.}
\[
\begin{aligned}
U&=179^048'28''15\\
V&=190\;52\;52.91\\
W&=200\;30\;14.79\\
\log u&=9.9679586\\
\log v&=0.2931101\\
\log w&=0.0282829
\end{aligned}
\]
und endlich die Formeln III
\[
\begin{aligned}
P^0&=144^045'10''50\\
Q^0&=7\;0\;59.26\\
\log R^0&=9.9398133\\
\log S^0&=3.1863476
\end{aligned}
\]

\Article{9}
Noch mehr lässt sich die Aufgabe generalisiren, indem man \textit{vier verschiedene} Beobachtungssätze zum Grunde legt, zwei für den Stand, zwei für die Schwingungsdauer, wobei man zugleich die Voraussetzung fahren lässt, dass diese und jene beziehungsweise denselben Werthen von $B$ entsprechen. Man hat dabei zwar den Vortheil, die Beobachtungen für den Stand des Bifilarmagnetometers nach dem in den \textit{Resultaten} für 1836. II. [S. unten] beschriebenen Verfahren bei einem beinahe ganz beruhigten Zustande des Magnetstabes machen zu können: allein dieser Vortheil verliert seinen Werth durch den Umstand, dass man genöthigt bleibt, für alle vier Sätze am Hülfsmagnetometer Schwingungsdauer und Stand zugleich zu beobachten, also letztern doch aus Elongationen bestimmen muss. Es erhellt also, dass diese Methode doppelt so viele Arbeit verursacht, als die des 7. Art., welche ausserdem den Vorzug einer so sehr einfachen Berechnung hat, während die directe Bestimmung der Elemente aus vier getrennten Beobachtungssätzen bei weitem weitläufiger ausfällt, daher wir auch ihre in mathematischer Beziehung nicht uninteressante Entwickelung lieber auf einen andern Ort versparen.

\Article{10}
Es verdient noch bemerkt zu werden, dass wenn man bei der Bestimmung des Standes aus beobachteten Elongationen das [S. unten] \textit{Resultate} 1836 II
\par\clearpage
\SourceLeaf{428}\GaussVSourceFolio{422}{L}{ZUR BESTIMMUNG}
\noindent angezeigte Verfahren schlechthin anwendet, die ungleiche Geltung der Skalentheile in Bogentheilen einen Fehler erzeugt; der desto grösser ist, je weiter der Stand von der Mitte der Skale abliegt. Verlangt man also ganz scharfe Resultate, so muss man jenes Verfahren nicht unmittelbar auf die in den Elongationen abgelesenen Skalentheile, sondern auf die nach strenger Formel in Bogentheile verwandelten Abstände der Elongationen von der Mitte der Skale anwenden. Ist der Stand nahe bei der Mitte, so ist allerdings jener Fehler unerheblich, und man wird daher immer die Stellung des Spiegels oder den Werth von $A$ so wählen, dass der Stand von der Mitte wenig abweiche, oder dass $p$ klein werde. Bei der ersten Bestimmung der Elemente ist dies freilich nur durch einen vorläufigen Versuch (auf ähnliche Art wie im Art. 6) zu erreichen: besitzt man aber schon eine genäherte Kenntniss der Elemente $P,Q,R$, so wird man zu diesem Zweck lieber eine Rechnung anwenden, welcher man am bequemsten folgende (aus Art. 2. Formel (1) oder (4) leicht abzuleitende) Gestalt gibt. Man bestimme einen Winkel $\psi$ durch die Formel
\[
\operatorname{tang}\psi=\frac{1-R}{1+R}.\operatorname{tang}\tfrac12(Q-B)=\operatorname{tang}\tfrac12\varphi^2.\operatorname{tang}\tfrac12(Q-B)
\]
und zwar so, dass $\psi$ in demselben Quadranten gewählt wird, in welchem $\tfrac12(Q-B)$ liegt, und setze dann
\[
A=\psi+P-\tfrac12(Q-B)
\]

\Article{11}
Es bleibt nun noch übrig, den Zusammenhang zu entwickeln, in welchem die Beobachtungen am Bifilarmagnetometer in der Transversalstellung mit den Veränderungen der Elemente stehen.

Es wird vorausgesetzt, dass die nach der Vorschrift von Art. 3 bestimmte Transversalstellung sich auf die Normalwerthe der Elemente beziehe: das Schiffchen ist also so gestellt, dass beim Ruhestande die magnetische Axe des Magnetstabes einen rechten Winkel mit dem magnetischen Normalmeridian macht, wenn das Verhältniss der magnetischen Richtungskraft zur statischen wie $R^0$ zu $1$ ist; der Spiegel hingegen so, dass bei jener Stellung das Bild des durch den Lothfaden bezeichneten Skalenpunkts auf dem Fadenkreuze des Beobachtungsfernrohrs erscheint. Es ist also, wenn wir die unter jenen Umständen Statt findende Schwingungsdauer mit $t^0$ bezeichnen,
\par\clearpage
\SourceLeaf{429}\GaussVSourceFolio{423}{R}{DER CONSTANTEN DES BIFILARMAGNETOMETERS.}
\[
\begin{aligned}
\sin\varphi&=R^0\\
A&=P\mp\varphi\\
B&=Q^0\mp(90^0+\varphi)\\
\frac{S^0}{t^0t^0}&=\cos\varphi
\end{aligned}
\]
wo die doppelten Zeichen sich auf die westliche oder östliche Stellung des Nordpols des Magnetstabes beziehen. Indem wir nun die Zeichen
\[
p,\quad Q=Q^0+q,\quad R=rR^0,\quad S=sS^0,\quad t
\]
in der bisherigen allgemeinen Bedeutung beibehalten, geben die Formeln (1) und (6) des 2. Art.
\[
\begin{aligned}
\sin(\varphi\pm p)&=rR^0\cos(p-q)\\
\frac{sS^0}{tt}\sin(\varphi\pm p)&=rR^0\cos(\varphi\pm q)
\end{aligned}
\]
oder
\[
\begin{aligned}
r&=\frac{\sin(\varphi\pm p)}{\sin\varphi\cos(p-q)}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\quad(1)\\
\frac{st^0t^0}{tt}&=\frac{\cos(\varphi\pm q)}{\cos\varphi\cos(p-q)}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\quad(2)
\end{aligned}
\]

\Article{12}
Die wichtigste Anwendung des Bifilarmagnetometers ist die Bestimmung der Veränderungen der horizontalen Intensität, mit welchen die Veränderungen von $R$ durch die oben (Art. 5) gegebene Formel
\[
r=\frac{f^0g^0hMT}{fgh^0M^0T^0}
\]
zusammenhängen. Man muss sich hiebei erinnern, dass $T^0$ die Anfangs gewählte Normalintensität, $M^0$ das auf die Normaltemperatur reducirte magnetische Moment des Magnetstabes nach dessen magnetischem Zustande zur Zeit der Bestimmung der Constanten ausdrückt. Bezeichnen wir das eben so auf die Normaltemperatur reducirte magnetische Moment für eine unbestimmte Zeit mit $\mathfrak{M}$, und setzen
\[
\frac{\mathfrak{M}}{M^0}=\lambda,\qquad\frac{T^0}{\lambda}=\mathfrak{T}
\]
so wird unter den im 4. Art. besprochenen Bedingungen $\lambda$ ein für eine mässige
\par\clearpage
\SourceLeaf{430}\GaussVSourceFolio{424}{L}{ZUR BESTIMMUNG}
\noindent Zeit, z. B. für Einen Tag, wie constant zu betrachtender Coëfficient sein, und so wie dieser zugleich mit $\mathfrak{M}$ allmählig sehr langsam abnimmt, wird $\mathfrak{T}$ allmählig zunehmen und stets diejenige horizontale Intensität ausdrücken, bei welcher unter der Normaltemperatur das Verhältniss der magnetischen und der statischen Richtungskraft dem Verhältnisse $R^0:1$ gleich wird. Da nun obige Gleichung die Form
\[
T=\frac{\mathfrak{M}fgh^0}{Mf^0g^0h}.r\mathfrak{T}
\]
annimmt, wo der erste Factor $\frac{\mathfrak{M}fgh^0}{Mf^0g^0h}$ bloss von der Temperatur abhängt, und (wenn wir die Bezeichnungen des 5. Art. beibehalten) durch
\[
1+(\gamma+2\beta-\alpha)c+(\theta-\tfrac12\alpha)(c''-c)
\]
ausgedrückt werden kann; $r$ hingegen durch combinirte gleichzeitige Standbeobachtungen am Bifilarmagnetometer in der transversalen Stellung für $p$, und am Unifilarmagnetometer für $q$, nach Formel (1) des vorhergehenden Art. für jeden Augenblick bestimmbar ist: so erhellt, dass sich auf diese Weise die Veränderungen der Intensität in den kleinsten Zeitfristen mit grösster Schärfe verfolgen lassen, so lange es nur darauf ankommt, die veränderten Intensitäten während eines mässigen Zeitraumes, z. B. während eines vierundzwanzigstündigen Termins, oder während der zu einer absoluten Intensitätsbestimmung vermittelst des Unifilarmagnetometers erforderlichen Zeit, \textit{unter sich} zu vergleichen. Indem man bei einer solchen absoluten Intensitätsbestimmung zu den Reductionen der einzelnen Operationen auf einerlei Normalintensität (vergl. \textit{Intensitas vis magneticae} Art. 10 und 22) die gleichzeitigen Beobachtungen am Bifilarmagnetometer verwendet (was auch an sich vortheilhafter ist, als der a. a. O. empfohlene Gebrauch eines zweiten Unifilarmagnetometers), erhält man zugleich die Kenntniss des für diese Zeit gültigen Werths von $\mathfrak{T}$ in absolutem Maasse. Wenn man nun solche absolute Bestimmungen von Zeit zu Zeit wiederholt, so bleibt man fortwährend von den etwaigen allmähligen Veränderungen von $\mathfrak{T}$ in Kenntniss, und kann dieselben für die Zwischenzeit nach geometrischer Progression durch Interpolation ohne merklichen Fehler ansetzen, und sonach sämmtliche Veränderungen der Intensität nach allen ihren Abwechslungen in absolutem Maasse angeben. Übrigens versteht sich von selbst, dass, wenn nach längerer Zwischenzeit, in Folge der Säcularänderungen der magnetischen Declination und horizontalen In-
\par\clearpage
\SourceLeaf{431}\GaussVSourceFolio{425}{R}{DER CONSTANTEN DES BIFILARMAGNETOMETERS.}
\noindent tensität, oder beträchtlicher Schwächung des Stabmagnetismus, $p$ und $q$ aufhören innerhalb mässiger Grenzen zu bleiben (wozu aber die Fälle grosser ausserordentlicher Anomalien nicht gerechnet werden müssen), man eine zweckmässige Abänderung an der Stellung des Schiffchens, des Spiegels, und wenn man es rathsam findet auch des Abstandes der Aufhängungsdrähte vornehmen, und so eine neue Reihe von Beobachtungen mit veränderten Elementen anfangen wird.

\Article{13}
So lange $p$ und $q$ nur klein sind, wird man für alle Zwecke, wo die grösste Schärfe nicht gefordert wird, anstatt der strengen Formel (1) eine abgekürzte anwenden können, wo $q$ ganz herausfällt, also gleichzeitige Beobachtungen am Unifilarmagnetometer gar nicht gebraucht werden: dies gilt namentlich von den gewöhnlichen Terminsbeobachtungen. Anstatt jener Formel kann man nemlich setzen
\[
r=1\pm\operatorname{cotang}\varphi.\operatorname{tang}p\quad\text{oder auch}\quad r=1\pm\tfrac12\operatorname{cotang}\varphi.\operatorname{tang}2p
\]
Da nun, wenn $n$ den Unterschied des abgelesenen Skalentheils von demjenigen, auf welchen der Lothfaden sich bezieht, und $d$ die horizontale Entfernung der Mitte des Spiegels von letzterm Punkte in Skalentheilen gemessen, bedeutet,
\[
\operatorname{tang}2p=\frac{n}{d}
\]
ist, so verwandelt sich diese Formel in
\[
r=1\pm\frac{n}{2\operatorname{tang}\varphi.d}
\]
und es wird dann zugleich, hinlänglich genau,
\[
T=\mathfrak{T}(1\pm\frac{n}{2\operatorname{tang}\varphi.d}+(\gamma+2\beta-\alpha)c)
\]
wenn man das geringfügige Glied $(\beta-\tfrac12\alpha)(c''-c)$ weglässt. Bei dem hiesigen Apparate ist $d=4778{,}3$ Millimeter, und nach den Resultaten der im 8. Art. als Beispiel geführten Rechnung ergibt sich $\varphi=60^031'37''9$, also $2d\operatorname{tang}\varphi=16910$. Mit den daselbst gebrauchten Werthen von $\alpha,\beta,\gamma$ erhält man also
\[
T=(1+\frac{n+13{,}65c}{16910})\mathfrak{T}
\]
\GaussVSourceGathering{54}
%
\par\clearpage
\SourceLeaf{432}\GaussVSourceFolio{426}{L}{ZUR BESTIMMUNG DER CONSTANTEN DES BIFILARMAGNETOMETERS.}
\noindent wenn der Nordpol des Magnetstabes auf der Westseite, und
\[
T=(1-\frac{n-13{,}65c}{16910})\mathfrak{T}
\]
wenn er auf der Ostseite sich befindet.

Übrigens bedarf es keiner Erinnerung, dass die Berücksichtigung der Temperatur bei den Terminsbeobachtungen füglich ganz unterbleiben kann, so lange man nur darauf ausgeht, die Gestaltung der einzelnen in kurzen Zeitfristen wechselnden Anomalien zu erkennen.

\Article{14}
Wie bei der Transversalstellung des Bifilarmagnetometers die Veränderungen der Intensität in ihrer ganzen Stärke, die der Declination hingegen kaum merklich den Stand afficiren, so haben gerade umgekehrt auf die Schwingungsdauer die letztern Veränderungen den bedeutendsten, die erstern hingegen nur einen äusserst geringen Einfluss. In sofern $p,q$ und die Abweichung des Elements $S$ von dem Normalwerthe nur klein sind, wird ohne erheblichen Fehler anstatt der Formel (2) Art. 11 gesetzt werden können
\[
\frac{t^0t^0}{tt}=1\mp q\operatorname{tang}\varphi\quad\text{oder auch}\quad t=t^0(1\pm\tfrac12q\operatorname{tang}\varphi)
\]
wenn $q$ in Theilen des Halbmessers, und folglich
\[
t=t^0\pm\frac{t^0\operatorname{tang}\varphi}{412530}.q
\]
wenn es in Bogensecunden ausgedrückt ist. Aus den Resultaten des oben berechneten Beispiels folgt $t^0=55{,}871$ Zeitsecunden, wonach also in Bogensecunden
\[
q=\pm(t-55{,}871)4172''8
\]
wird. Die ganz scharfe Transformation der Formel (2) zur Berechnung von $q$ ist folgende
\[
\pm\operatorname{tang}q=\frac{tt-st^0t^0\cos p}{tt\operatorname{tang}\varphi\pm st^0t^0\sin p}
\]
Übrigens bedarf es keiner Erinnerung, dass auf diese Weise durch Schwin\-gungsbeobachtungen nicht der für einen bestimmten Augenblick gültige Werth von $q$, sondern nur der Mittelwerth für die Dauer jener Beobachtungen bestimmt werden kann.

\par\medskip
\centerline{\rule{.282\linewidth}{.4pt}}
\clearpage
\fancyhead[L]{\small MAGNETISCHE WIRKUNG IN DER FERNE.}
\SourceLeaf{433}\GaussVSourceUnnumbered\pdfbookmark[0]{Vorschriften zur Bestimmung der magnetischen Wirkung welche ein Magnetstab in der Ferne ausübt.}{orig-fernwirkung-title}\hypertarget{orig-fernwirkung-title}{}\zlabel{orig-fernwirkung-title}
\vspace*{1.40in}
\begin{center}
\resizebox{.77\linewidth}{!}{{\normalsize VORSCHRIFTEN ZUR BESTIMMUNG DER MAGNETISCHEN WIRKUNG}}\par
\medskip
\resizebox{.71\linewidth}{!}{{\large WELCHE EIN MAGNETSTAB IN DER FERNE AUSÜBT.}}\par
\vspace{.33in}
\rule{.78\linewidth}{.35pt}\par
\resizebox{.68\linewidth}{!}{{\small Resultate aus den Beobachtungen des magnetischen Vereins. 1840. II.}}\par
\rule{.78\linewidth}{.35pt}
\end{center}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{#1.}{orig-fernwirkung-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}%
Wenn man mehrere magnetische Apparate zugleich aufgestellt hat, dürfen die gegenseitigen Einwirkungen nicht unbeachtet bleiben. Die verschiedenen Apparate in so grossen Entfernungen von einander aufzustellen, dass diese Einwirkungen unbesehens für ganz unmerklich geachtet werden können, ist ein nicht überall anwendbares, und jedenfalls mit der Aufopferung mancher sonstigen Vortheile und Bequemlichkeiten verknüpftes Auskunftsmittel. Kann man aber die Wirkungen, welche ein Apparat an dem Platze eines andern ausübt, durch Rechnung mit Schärfe bestimmen, und also von den am zweiten Apparate gemachten Beobachtungen abtrennen, so behält man die vollkommenste Freiheit, bei der Wahl der Aufstellungsplätze jeder andern Rücksicht ihr Recht widerfahren zu lassen, und die Entwickelung der zu diesen Rechnungen dienenden Formeln scheint daher hier einen Platz wohl zu verdienen.

\Article{1}
Die Lage des Punktes, für welchen die Wirkung eines Magnetstabes berechnet werden soll, werde durch drei rechtwinklige Coordinaten, $x,y,z$ bestimmt, deren Anfang wir hier in den Mittelpunkt des Magnetstabes selbst setzen; um die Vorstellungen zu fixiren, nehmen wir an, dass die beiden ersten Coordinatenaxen horizontal sind, und zwar die erste im wahren Meridiane, die dritte
\par\GaussVSourceGathering{54\textsuperscript{*}}
\clearpage
\SourceLeaf{434}\GaussVSourceFolio{428}{L}{VORSCHRIFTEN ZUR BERECHNUNG DER MAGNETISCHEN WIRKUNG}\noindent also vertical, und rechnen positiv $x$ nach Süden, $y$ nach Westen, $z$ nach oben. Zugleich setzen wir
\[
\BareRoot{(xx+yy+zz)}=r,\quad x=r\cos f\cos g,\quad y=r\cos f\sin g,\quad z=r\sin f
\]
so dass $g$ das Azimuth der von der Mitte des Stabes nach dem fraglichen Punkte gezogenen geraden Linie, und $f$ ihre Neigung gegen die Horizontalebene bedeutet.

Wir bezeichnen ferner mit $M$ das absolute magnetische Moment des Magnetstabes; mit $F$ die Neigung seiner magnetischen Axe, positiv wenn der Nordpol höher liegt; mit $G$ das Azimuth dieser Axe. Zur Abkürzung schreiben wir
\[
\cos F\cos G=A,\qquad\cos F\sin G=B,\qquad\sin F=C
\]
wodurch also die magnetischen Momente des Magnetstabes relativ gegen die drei Coordinatenaxen beziehungsweise $MA,MB,MC$ werden.

Die von dem Magnetstabe in dem Punkte $x,y,z$ ausgeübte magnetische Kraft zerlegen wir parallel mit den drei Coordinatenaxen in die partiellen Kräfte $\xi,\eta,\zeta$.

Die ganze Intensität der reinen erdmagnetischen Kraft an diesem Orte bezeichnen wir mit $U$; ihren verticalen Theil mit $Z$; den horizontalen Theil $T$ zerlegen wir parallel mit den beiden ersten Coordinatenaxen in die partiellen Kräfte $X$ und $Y$. Alle diese Kräfte $\xi,\eta,\zeta,T,U,X,Y,Z$ sind homogene Grössen.

Endlich sei $i$ die magnetische Inclination, $D$ die Declination, wobei wir, um uns dem gewöhnlichen Gebrauche zu conformiren, $D$ von Norden nach Westen zählen, und $i$ wie positiv betrachten, wenn der Nordpol der Magnetnadel nach unten geneigt ist. Wir haben demnach
\[
\begin{aligned}
X&=-T\cos D=-U\cos i\cos D\\
Y&=T\sin D=U\cos i\sin D\\
Z&=-T\operatorname{tang}i=-U\sin i
\end{aligned}
\]

\Article{2}
Die Wirkung des Magnetstabes in dem Platze $x,y,z$ besteht in geringen Veränderungen der Bestimmungsstücke der erdmagnetischen Kraft, welche wir, da sie wegen ihrer Kleinheit unbedenklich nach den Regeln der Differentialrech-
\par\clearpage
\SourceLeaf{435}\GaussVSourceFolio{429}{R}{WELCHE EIN MAGNETSTAB IN DER FERNE AUSÜBT.}
\noindent nung behandelt werden können, durch die vorgesetzte Charakteristik $\mathrm{d}$ bezeichnen wollen. Da nun
\[
\mathrm{d}X=\xi,\qquad\mathrm{d}Y=\eta,\qquad\mathrm{d}Z=\zeta
\]
so wird
\[
\begin{aligned}
\xi&=T\sin D.\mathrm{d}D-\cos D.\mathrm{d}T\\
\eta&=T\cos D.\mathrm{d}D+\sin D.\mathrm{d}T\\
\zeta&=-T\sec i^2\mathrm{d}i-\operatorname{tg}i.\mathrm{d}T
\end{aligned}
\]
woraus
\[
\begin{aligned}
\mathrm{d}D&=\frac{\sin D}{T}.\xi+\frac{\cos D}{T}.\eta\\
\mathrm{d}T&=-\cos D.\xi+\sin D.\eta\\
\mathrm{d}i&=-\frac{\cos i^2}{T}.\zeta-\frac{\sin2i}{2T}.\mathrm{d}T
\end{aligned}
\]
Endlich wird
\[
\mathrm{d}U=\cos i.\mathrm{d}T-\sin i.\zeta
\]
oder
\[
\frac{\mathrm{d}U}{U}=\frac{\cos i^2}{T}.\mathrm{d}T-\frac{\sin2i}{2T}.\zeta=\frac{\mathrm{d}T}{T}+\operatorname{tang}i.\mathrm{d}i
\]

\Article{3}
Das Potential der in dem Magnetstabe enthaltenen magnetischen Flüssigkeiten, in dem Punkte $x,y,z$, lässt sich in eine nach den Potenzen von $\frac1r$ fortschreitende Reihe entwickeln, von welcher für unsern Zweck bloss das Hauptglied beibehalten zu werden braucht, welches von der Ordnung $\frac{1}{rr}$ ist. Bezeichnen wir dies Potential mit $V$, so sieht man leicht, dass unter dieser Einschränkung
\[
V=\frac{M(Ax+By+Cz)}{r^3}
\]
wird. Bekanntlich erhält man $\xi,\eta,\zeta$ durch die partiellen Differentialquotienten von $V$ nach $x,y,z$; es ist nemlich
\[
\xi=-\frac{\mathrm{d}V}{\mathrm{d}x},\qquad\eta=-\frac{\mathrm{d}V}{\mathrm{d}y},\qquad\zeta=-\frac{\mathrm{d}V}{\mathrm{d}z}
\]
\par\clearpage
\SourceLeaf{436}\GaussVSourceFolio{430}{L}{VORSCHRIFTEN ZUR BERECHNUNG DER MAGNETISCHEN WIRKUNG}
\noindent folglich, wenn man, um abzukürzen,
\[
\frac{Ax+By+Cz}{r}=k
\]
setzt, und erwägt, dass die partiellen Differentialquotienten $\frac{\mathrm{d}r}{\mathrm{d}x},\frac{\mathrm{d}r}{\mathrm{d}y},\frac{\mathrm{d}r}{\mathrm{d}z}$ beziehungsweise $=\frac{x}{r},\frac{y}{r},\frac{z}{r}$ sind,
\[
\begin{aligned}
\xi&=\frac{3Mkx}{r^4}-\frac{MA}{r^3}\\
\eta&=\frac{3Mky}{r^4}-\frac{MB}{r^3}\\
\zeta&=\frac{3Mkz}{r^4}-\frac{MC}{r^3}
\end{aligned}
\]
Substituirt man also für $x,y,z,A,B,C$ ihre Werthe, so erhält man
\[
\begin{aligned}
k&=\cos f\cos F\cos(G-g)+\sin f\sin F\\
\mathrm{d}D&=\frac{M}{Tr^3}(3k\cos f\sin(D+g)-\cos F\sin(D+G))\\
\frac{\mathrm{d}T}{T}&=\frac{M}{Tr^3}(-3k\cos f\cos(D+g)+\cos F\cos(D+G))\\
\mathrm{d}i&=-\tfrac12\sin2i.\frac{\mathrm{d}T}{T}-\frac{M}{Tr^3}.\cos i^2(3k\sin f-\sin F)\\
\frac{\mathrm{d}U}{U}&=\cos i^2.\frac{\mathrm{d}T}{T}-\frac{M}{2Tr^3}.\sin2i(3k\sin f-\sin F)
\end{aligned}
\]
welche Formeln die vollständige Auflösung unsrer Aufgabe enthalten. Ohne unser Erinnern sieht man, dass $\mathrm{d}D$ und $\mathrm{d}i$ hier in Theilen des Halbmessers ausgedrückt sind, und also den Werthen noch der Factor $206265''$ beigefügt werden muss, um jene Änderungen in Bogentheilen zu erhalten. Der Werth von $\frac{M}{T}$ wird übrigens durch Versuche nach der in der \textit{Intensitas vis magneticae terrestris} gelehrten Methode bestimmt werden müssen.

\Article{4}
In der Ausübung sind solche Fälle die häufigsten, wo unsre allgemeinen Formeln durch specielle Verhältnisse eine bedeutende Vereinfachung erhalten. Es verdienen hier besonders die beiden folgenden bemerkt zu werden.

I. Wenn der Magnetstab vertical, also $F=\pm90^0$ ist, so nehmen die allgemeinen Formeln folgende Gestalt an:
\par\clearpage
\SourceLeaf{437}\GaussVSourceFolio{431}{R}{WELCHE EIN MAGNETSTAB IN DER FERNE AUSÜBT.}
\[
\begin{aligned}
k&=\pm\sin f\\
\mathrm{d}D&=\pm\frac{3M}{2Tr^3}\sin2f\sin(D+g)\\
\frac{\mathrm{d}T}{T}&=\mp\frac{3M}{2Tr^3}\sin2f\sin(D+g)\\
\mathrm{d}i&=-\tfrac12\sin2i.\frac{\mathrm{d}T}{T}\mp\frac{M}{Tr^3}\cos i^2(3\sin f^2-1)\\
\frac{\mathrm{d}U}{U}&=\cos i^2.\frac{\mathrm{d}T}{T}\mp\frac{M}{2Tr^3}\sin2i(3\sin f^2-1)
\end{aligned}
\]
Liegt zugleich der Punkt $x,y,z$ mit der Mitte des Magnetstabes in gleicher Höhe, so wird $z=0,f=0$ und folglich
\[
\begin{aligned}
\mathrm{d}D&=0\\
\mathrm{d}T&=0\\
\mathrm{d}i&=\pm\frac{M}{Tr^3}\cos i^2\\
\frac{\mathrm{d}U}{U}&=\pm\frac{M}{2Tr^3}\sin2i
\end{aligned}
\]
Es erhellt daraus, dass die Beobachtungen an einem Unifilar- oder Bifilarmagnetometer durch einen in demselben Locale befindlichen zweiten Magnetstab gar nicht gestört werden, so lange derselbe in verticaler Stellung und seine Mitte in derselben Höhe mit dem Stabe des Magnetometers erhalten wird.

II. Ist der Magnetstab horizontal, oder $F=0$, so gehen unsre Formeln in folgende über:
\[
\begin{aligned}
k&=\cos f\cos(G-g)\\
\mathrm{d}D&=\frac{M}{Tr^3}(3\cos f^2\cos(G-g)\sin(D+g)-\sin(D+G))\\
\frac{\mathrm{d}T}{T}&=\frac{M}{Tr^3}(-3\cos f^2\cos(G-g)\cos(D+g)+\cos(D+G))\\
\mathrm{d}i&=-\tfrac12\sin2i.\frac{\mathrm{d}T}{T}-\frac{3M}{2Tr^3}\cos i^2\sin2f\cos(G-g)\\
\frac{\mathrm{d}U}{U}&=\cos i^2.\frac{\mathrm{d}T}{T}-\frac{3M}{4Tr^3}\sin2i\sin2f\cos(G-g)
\end{aligned}
\]

Ist zugleich der Magnetstab im magnetischen Meridian (also $G=180^0-D$ für die natürliche Lage), oder senkrecht gegen denselben (also $G=90^0-D$ oder $=270^0-D$, jenachdem der Nordpol auf der Westseite oder auf der Ostseite sich befindet), so erhalten offenbar die Formeln für $\mathrm{d}D$ und $\mathrm{d}T$ noch weitere Ver-
\par\clearpage
\SourceLeaf{438}\GaussVSourceFolio{432}{L}{VORSCHRIFTEN ZUR BERECHNUNG DER MAGNETISCHEN WIRKUNG}
\noindent einfachung; diese Fälle treten ein, wenn der Stab, dessen Wirkung in der Ferne gesucht wird, den Bestandtheil eines Unifilar- oder eines Bifilarmagnetometers in transversaler Stellung ausmacht.

\Article{5}
Wenn man die Wirkung eines Magnetstabes in verschiedenen horizontalen Lagen unter einander vergleichen will, so kann man jeder der im vorhergehenden Artikel II gegebenen Formeln leicht eine dazu zweckmässige Gestalt geben. Bestimmt man z. B. zwei Grössen $p,P$ durch die Gleichungen
\[
\begin{aligned}
p\cos P&=(3\cos f^2-1)\sin(D+g)\\
p\sin P&=\cos(D+g)
\end{aligned}
\]
so verwandelt sich die Formel für $\mathrm{d}D$ in folgende
\[
\mathrm{d}D=\frac{Mp}{Tr^3}\cos(G-g+P)
\]
woraus erhellt, dass $\mathrm{d}D$ für $G=g-P$ oder für $G=180^0+g-P$ seinen grössten Werth $\frac{Mp}{Tr^3}$ mit positivem oder negativem Zeichen erhält, hingegen für $G=90^0+g-P$ und für $G=270^0+g-P$ verschwindet. Auf gleiche Weise wird, wenn man
\[
\begin{aligned}
q\cos Q&=(3\cos f^2-1)\cos(D+g)\\
q\sin Q&=\sin(D+g)
\end{aligned}
\]
setzt,
\[
\frac{\mathrm{d}T}{T}=-\frac{Mq}{Tr^3}\cos(G-g-Q)
\]
woraus für den Maximumwerth und das Verschwinden ähnliche Bestimmungen hervorgehen.

\Article{6}
Die hiesigen Einrichtungen bieten zu einer mehrfachen Anwendung der gegebenen Vorschriften Gelegenheit dar, bei Bestimmung der wechselseitigen Einwirkung der Magnetstäbe des Unifilar- und des Bifilarmagnetometers auf einander, und der Wirkungen beider Stäbe an einem dritten Platze, wo auf einem festen Steinpostamente mit andern Apparaten von Zeit zu Zeit magnetische Beobachtungen im Freien gemacht werden. Die in Metern ausgedrückten auf die Mitte
\par\clearpage
\SourceLeaf{439}\GaussVSourceFolio{433}{R}{WELCHE EIN MAGNETSTAB IN DER FERNE AUSÜBT.}
\noindent der Axe des \textsc{Reichenbach}schen Meridiankreises, und rücksichtlich der dritten Coordinate auf den Fussboden der Sternwarte bezogenen absoluten Coordinaten dieser drei Plätze sind folgende:

(I) Mitte des fünfundzwanzigpfündigen Magnetstabes des Bifilarmagnetometers, für welchen, das Meter als Längeneinheit angenommen, $\frac{M}{T}=2.63318$ ist,
\[
x=-3.391,\qquad y=+6.708,\qquad z=+0.661
\]

(II) Mitte des vierpfündigen Magnetstabes des Unifilarmagnetometers, für welchen $\frac{M}{T}=0.48592$
\[
x=-23.618,\qquad y=+69.206,\qquad z=-2.235
\]

(III) Mitte des Steinpostaments, und rücksichtlich der Höhe, Platz welchen die Mitte der Nadel eines \textsc{Robinson}schen Inclinatoriums einnimmt,
\[
x=-21.546,\qquad y=+56.979,\qquad z=-1.665
\]
Hier mögen nur die Endresultate einer vierfachen Rechnung Platz finden, in welcher für $D$ und $i$ die Werthe $18^0 11'54''$ und $67^0 36'$ zum Grunde gelegt sind. Die Veränderlichkeit dieser Grössen, so wie der Werthe von $\frac{M}{T}$ für die beiden Magnetstäbe kommt für den gegenwärtigen Zweck nicht in Betracht.

(1) und (4) Wirkungen des Magnetstabes des Unifilarmagnetometers, jene an dem Platze (III), diese an dem Platze (I).

(2) und (3) Wirkungen des Magnetstabes des Bifilarmagnetometers an den Plätzen (III) und (II), indem jener Stab in der transversalen Lage, Nordpol im Westen vorausgesetzt wird.
\[
\begin{array}{c|r|r|r|r}
&\multicolumn{1}{c|}{\mathrm{d}D}&\multicolumn{1}{c|}{\mathrm{d}T}&\multicolumn{1}{c|}{\mathrm{d}i}&\multicolumn{1}{c}{\mathrm{d}U}\\\hline
(1)&+64''72&-0.0000884\,T&+6''91&-0.0000071\,U\\
(2)&+3.04&+0.0000250\,T&-1.76&+0.0000043\,U\\
(3)&+1.82&+0.0000132\,T&-0.93&+0.0000023\,U\\
(4)&+0.50&+0.0000001\,T&-0.00&+0.0000001\,U
\end{array}
\]

Die Zahlen für (2) und (3) verändern bloss ihre Zeichen, wenn im Bifilarmagnetometer der Stab die transversale Lage Nordpol Ost hat. Es beträgt also die ganze Störung an dem Platze III durch beide Apparate
\GaussVSourceGathering{55}
\par\clearpage
\SourceLeaf{440}\GaussVSourceFolio{434}{L}{VORSCHRIFTEN ZUR BERECHNUNG DER MAGNETISCHEN WIRKUNG}
\[
\begin{array}{c|r|r}
&\multicolumn{2}{c}{\text{Nordpol im Bifilarmagnetometer.}}\\
&\multicolumn{1}{c|}{\text{West}}&\multicolumn{1}{c}{\text{Ost}}\\\hline
\mathrm{d}D&+67''76&+61''68\\
\mathrm{d}T&-0.0000634\,T&-0.0001134\,T\\
\mathrm{d}i&+5''15&+8''67\\
\mathrm{d}U&-0.0000028\,U&-0.0000114\,U
\end{array}
\]

\Article{7}
Schliesslich soll hier noch der Zusammenhang der im 2. Art. für die Wirkung eines Magnetstabes in der Ferne gegebenen Formeln mit einer einfachen schon im 2. Bande der \textit{Resultate} [1837. II.] erwähnten Construction gezeigt werden. Eine Figur kann man entweder nach den folgenden Angaben sich leicht selbst entwerfen, oder a. a. O. nachsehen.

Es sei $A$ der Mittelpunkt des Magnetstabes, $n$ ein beliebiger anderer Punkt seiner durch $A$ gelegten magnetischen Axe auf der Seite des magnetischen Nordpols, $s$ ein ähnlicher Punkt auf der Seite des Südpols, $C$ der Punkt, für welchen die magnetische Wirkung des Magnetstabs auf die daselbst concentrirt gedachte Einheit des nördlichen magnetischen Fluidums bestimmt werden soll. Die partiellen Kräfte $\xi,\eta,\zeta$ werden nach Art. 2 durch die Formeln ausgedrückt
\[
\begin{aligned}
\xi&=\frac{3Mkx}{r^4}-\frac{MA}{r^3}\\
\eta&=\frac{3Mky}{r^4}-\frac{MB}{r^3}\\
\zeta&=\frac{3Mkz}{r^4}-\frac{MC}{r^3}
\end{aligned}
\]
wo, wie man leicht sieht, $k$ dem Cosinus des Winkels zwischen $An$ und $AC$ gleich ist. Die ersten Theile von $\xi,\eta,\zeta$ vereinigen sich offenbar in Eine Kraft $\frac{3Mk}{r^3}$, die abstossend in der Richtung der geraden Linie $AC$ wirkt, wenn $k$ positiv ist, anziehend oder in der entgegengesetzten Richtung $CA$, wenn $k$ negativ ist. Eben so werden die zweiten Theile von $\xi,\eta,\zeta$ zu Einer Kraft $\frac{M}{r^3}$ zusammengesetzt, deren Richtung immer mit $ns$ parallel ist. Für den speciellen Fall, wo $AC$ mit der magnetischen Axe einen rechten Winkel macht, also $k=0$ ist, verschwindet die erste Kraft, und die zweite allein stellt also die
\par\clearpage
\SourceLeaf{441}\GaussVSourceFolio{435}{R}{WELCHE EIN MAGNETSTAB IN DER FERNE AUSÜBT.}
\noindent ganze Wirkung dar. In jedem andern Falle sei in der Ebene, in welcher $n,A,s,C$ liegen, $CB$ eine Normale gegen $CA$, $B$ ihr Durchschnittspunkt mit der magnetischen Axe, und [$D$ derjenige Punkt auf der Geraden $AB$, für welchen] $AD=\tfrac13AB$. Für den Fall der Figur im 2. Bande der \textit{Resultate}, wo $AC$ mit $An$ einen stumpfen Winkel macht, also $D$ und $B$ auf der Seite des Südpols liegen, sind die beiden oben angegebenen Kräfte den geraden Linien $CA$ und $AD$ offenbar proportional, und der Richtung nach die erste mit $CA$ zusammenfallend, die andere mit $AD$ parallel; die Richtung ihrer Resultante wird also $CD$ und die Stärke derselben $=\frac{CD}{AD}.\frac{M}{r^3}$ sein. Für den andern in der Figur a. a. O. nicht gezeichneten Fall, wo $AC$ mit $An$ einen spitzen Winkel macht, also $B$ und $D$ auf der Seite des Nordpols liegen, findet dasselbe Resultat bloss mit dem Unterschiede Statt, dass die Richtung des Winkels des Magnetstabes auf ein Element nördlichen Fluidums nicht durch $CD$, sondern durch $DC$ ausgedrückt wird, was mithin a. a. O. zur Vervollständigung noch hinzugefügt werden muss.

\par\vspace{3.4\baselineskip}
\centerline{\rule{.254\linewidth}{.35pt}}
%
\clearpage
\fancyhead[L]{\small BESTIMMUNG DER ABSOLUTEN DECLINATION.}
\SourceLeaf{442}\GaussVSourceUnnumbered\pdfbookmark[0]{Über die Anwendung des Magnetometers zur Bestimmung der absoluten Declination.}{orig-absolute-declination-title}\hypertarget{orig-absolute-declination-title}{}\zlabel{orig-absolute-declination-title}
\vspace*{.58in}
\begin{center}
\resizebox{.535\linewidth}{!}{\bfseries ÜBER DIE ANWENDUNG DES MAGNETOMETERS}\par
\vspace{.7\baselineskip}
\resizebox{.66\linewidth}{!}{\bfseries ZUR BESTIMMUNG DER ABSOLUTEN DECLINATION.}\par
\vspace{.95\baselineskip}
\parbox{.78\linewidth}{
  \centering
  \hrule height .35pt
  \vspace{4pt}
  \resizebox{.84\linewidth}{!}{\small Resultate aus den Beobachtungen des magnetischen Vereins.\quad 1841.\quad I.}\par
  \vspace{4pt}
  \hrule height .35pt
}
\end{center}

Es ist nicht meine Absicht, den in der Überschrift bezeichneten Gegenstand, über welchen bereits im 2. Bande der \textit{Resultate} [1837. VII.] ein sehr ausführlicher Aufsatz mitgetheilt ist, hier noch einmal vollständig abzuhandeln. Ich werde vielmehr mich hier auf Eine Hauptaufgabe beschränken, in Beziehung auf welche die a. a. O. S. 121—124 gegebene Entwicklung als ungenügend erscheint: diese Aufgabe betrifft die Bestimmung des Azimuths derjenigen Verticalebene, in welcher sich die optische Achse des Beobachtungsfernrohrs befindet.

Die in Rede stehende Verticalebene ist festgestellt durch die Marke und einen festen Punkt der Scale, welcher durch den über der Mitte des Objectivs des Beobachtungsfernrohrs herabhangenden Lothfaden bestimmt wird. Von dem Standpunkte des Beobachtungsfernrohrs aus muss ein entfernter Gegenstand sichtbar sein, dessen Azimuth anderweitig schon bekannt ist, und es kommt also zunächst darauf an, den auf den Horizont projicirten Winkel zwischen diesem Gegenstande und der Marke zu bestimmen. Ich nehme an, dass zu diesem Geschäft ein Theodolith nach der bekannten von \textsc{Reichenbach} eingeführten Construction angewandt wird, ohne darum zugleich vorauszusetzen, dass derselbe Theodolith auch zu den magnetischen Beobachtungen gebraucht werde, wozu vielmehr füglich ein besonderes Ablesungsfernrohr verwandt werden kann.

Der gewöhnliche Gebrauch solcher Theodolithen bezieht sich auf Winkel\-messungen zwischen Gegenständen in so grossen Entfernungen, dass eine geringe
\expandafter\def\csname HistoricalNoteText443\endcsname{Bei den weiter unten anzuführenden Beobachtungen etwa 20 Millimeter.}%
\par\clearpage
\SourceLeaf{443}\GaussVSourceFolio{437}{R}{ÜBER DIE ANWENDUNG DES MAGNETOMETERS ZUR BESTIMMUNG DER ABSOL. DECLINATION.}
\noindent Abweichung von mehrern der Idee des Instruments zum Grunde liegenden Bedingungen in der Ausführung seines Baues einen merklichen Fehler nicht hervorbringen kann, wie denn in der That absolute Vollkommenheit in keiner mechanischen Arbeit erreichbar ist. Allein wenn die Gegenstände (oder wie im vorliegenden Falle einer derselben) vergleichungsweise sehr nahe sind, so wird es allerdings nothwendig, es mit solchen Abweichungen schärfer zu nehmen, und namentlich müssen hier folgende Umstände in Erwägung kommen.

I. Die verticale Drehungsachse, die horizontale Drehungsachse und die optische Achse des Fernrohrs sollten einander in Einem Punkte schneiden. In so fern dieser Bedingung vollkommen nicht genügt ist, wird eine dreifache Abweichung vorkommen. Es seien $A,B$ resp. die beiden Punkte in der verticalen und der horizontalen Drehungsachse, wo diese einander am nächsten sind; imgleichen $C,D$ die ähnlichen Punkte der horizontalen Drehungsachse und der optischen Achse. Man bezeichne die Entfernungen $AB,BC,CD$ mit $\alpha,\beta,\gamma$, unter beliebiger Bestimmung rücksichtlich der Zeichen; man mag z. B. $\alpha$ positiv setzen, wenn $A$ auf derselben Seite der horizontalen Drehungsachse liegt wie das Ocular des Fernrohrs; $\beta$ positiv, wenn für den am Ocular stehenden Beobachter der Punkt $C$ rechts von $B$ fällt; $\gamma$ positiv, wenn $D$ oberhalb $C$ fällt.

II. Die optische Achse des Fernrohrs sollte normal gegen die horizontale Drehungsachse sein. Dieser Bedingung kann man zwar mit aller nöthigen Schärfe Genüge leisten: allein da man, um nach der Beobachtung eines entfernten Gegenstandes einen nahen deutlich sehen zu können, nothwendig die Ocularröhre weiter\HistoricalNote{443} herausziehen, also dem Fadenkreuze eine veränderte Stellung gegen das Objectiv geben muss, so ist man nicht berechtigt vorauszusetzen, dass beiden Stellungen der Ocularröhre einerlei optische Achse entspreche, sondern muss darauf gefasst sein, dass die für eine Stellung gemachte Berichtigung bei der andern wieder verloren gehe. Grösserer Allgemeinheit wegen mag man voraussetzen, dass für keine von beiden Stellungen die Berichtigung genau gemacht sei, und den Collimationsfehler für die erste Stellung mit $c$, für die zweite mit $c'$ bezeichnen: als positiv mag man dieselben annehmen, wenn die optische Achse mit dem dem Beobachter rechts liegenden Arme der horizontalen Achse einen spitzen Winkel macht.

\par\clearpage
\SourceLeaf{444}\GaussVSourceFolio{438}{L}{ÜBER DIE ANWENDUNG DES MAGNETOMETERS}
Offenbar werden auch, wenn die Grössen $\beta,\gamma$ der erstern Ocularstellung angehören, etwas veränderte Werthe bei der zweiten an ihre Stelle treten, die mit $\beta',\gamma'$ bezeichnet werden mögen.

Es ist nun zwar leicht, den Einfluss aller dieser Abweichungen auf die Messung sowohl des horizontalen Winkels zwischen den beiden Gegenständen, als ihrer Elevationen (wenn der Theodolith zugleich einen Höhenkreis hat) in strengen Gleichungen darzustellen, aus welchen die Resultate vermittelst einer biquadratischen Gleichung abzuleiten sein würden; allein da die sieben Grössen $\alpha,\beta,\gamma,\beta',\gamma',c,c'$ alle nur sehr klein sein können, so kann man unbedenklich alle Grössen, welche in Beziehung auf jene von der zweiten oder höherer Ordnung sind, vernachlässigen, und das Resultat ihres Einflusses in sehr einfache Form bringen. Aber selbst dieser Darstellung können wir hier überhoben sein. Man sieht nemlich leicht ein, dass, wenn man das Fernrohr auf gehörige Art umlegt, sämmtliche sieben Abweichungen, ohne ihre Grösse zu ändern, bloss die entgegengesetzten Zeichen annehmen, und dass mithin dasselbe auch von den Fehlern der Messungen gelten wird, die man bei den zwei verschiedenen Arten des Einliegens anstellt. Das Mittel aus diesen beiden Messungen ist folglich von dem Einflusse dieser Fehler, ohne dass man die einzelnen Bestandtheile davon zu kennen braucht, von selbst befreit, und man erhält dadurch den wahren Werth des Winkels zwischen den beiden in der Verticalachse des Instruments sich schneidenden Verticalebenen, in denen die beiden Gegenstände liegen. Dasselbe gilt von den Elevationen, welche sich dann auf den Punkt $A$ beziehen, aber für unsern gegenwärtigen Zweck unnöthig sind.

Das Umlegen muss so geschehen, dass die Zapfen wieder in dieselben Pfannen zu liegen kommen, während die obere Seite des Fernrohrs zur untern wird und das Objectiv an die Stelle des Oculars kommt: es ist also dies Umlegen dasselbe, was eine halbe Umdrehung um die horizontale Achse sein würde, welche auszuführen die Stützen nur nicht hoch genug sind. Wollte man anstatt dieser Art das Umlegen so verrichten, dass die Zapfen in die andern Pfannen gelegt würden, während das Objectivende auf derselben Seite bliebe (was geometrisch betrachtet einerlei ist mit einer halben Umdrehung um die Achse des Fernrohrs), so würden nicht alle sieben Grössen $\alpha,\beta,\gamma,\beta',\gamma',c,c'$ in dem Fall sein, schlechthin die entgegengesetzten Zeichen anzunehmen, sondern dies würde nur von $\gamma,\gamma',c,c'$ gelten. Man hat nemlich keine Sicherheit, dass die Stützen \textit{genau}
\expandafter\def\csname HistoricalNoteText445\endcsname{Auf der ersten Tafel des ersten Bandes der \textit{Resultate} [1836. I.] ist dieser Thurm angedeutet, ungefähr so, wie er bei nicht geöffnetem Fenster von dem Theodolithenplatz aus erscheint: an dem Orte des Auges, welcher der perspectivischen Zeichnung eigentlich zum Grunde liegt, wird der Thurm durch die Wand links vom Fenster verdeckt.}%
\par\clearpage
\SourceLeaf{445}\GaussVSourceFolio{439}{R}{ZUR BESTIMMUNG DER ABSOLUTEN DECLINATION.}
\noindent gleich weit von der Verticalachse abstehen, und es würden daher, nach solchem Umlegen, der Punkt $B$ ein anderer sein können als vorher, mithin auch $\beta$ und $\beta'$ andere Werthe annehmen. Dass zugleich $\alpha$ das entgegengesetzte Zeichen nicht annimmt, sondern ganz den vorigen Werth behält, ist übrigens allerdings hier unwesentlich, weil in dem linearen Ausdruck für den Fehler der horizontalen Winkelmessung $\alpha$ gar nicht vorkommt.

Wie nun eine solche Winkelmessung für den beabsichtigten Zweck zu benutzen sei, wird sich am einfachsten durch ein Beispiel zeigen lassen, wozu ich die letzte am 11. März d. J. ausgeführte Anwendung des Verfahrens wähle.

In dem hiesigen magnetischen Observatorium dient zur Anknüpfung der Beobachtungen an den wahren astronomischen Meridian ein Stadtkirchthurm, dessen Knopfstange an dem Platze des Beobachtungsfernrohrs durch das geöffnete nordliche Fenster frei sichtbar ist\HistoricalNote{445}, und zwar von der Mitte der Säule aus, welche seit Julius 1837 an die Stelle des früher gebrauchten hölzernen Stativs getreten ist, in dem Azimuth $173^0\,35'\,25''\,5$. Gefunden war dieses Azimuth, indem man einen Theodolithen an einer andern Stelle des Saales aufstellte, die Verticalachse genau im Allignement der Mitte der Säule und des Kirchthurms, und die Winkel zwischen letzterm und zweien andern daselbst sichtbaren Kirchthürmen maass; die Lage dieser verschiedenen Thürme gegen den Nullpunkt in der Sternwarte war durch frühere an die Gradmessung geknüpfte Messungen genau bekannt, und das in Rede stehende Azimuth liess sich daher aus jenen Winkelmessungen leicht berechnen.

Es wurde nun ein achtzolliger \textsc{Ertel}scher Repetitionstheodolith auf der Säule so aufgestellt, dass seine Verticalachse so genau wie möglich mit der Mitte der Säule zusammenfiel, und der horizontale Winkel zwischen der Marke und der Knopfstange des Thurms bei den beiden verschiedenen oben bezeichneten Arten des Einliegens des Fernrohrs, jedesmal durch 25 Repetitionen, gemessen. In der ersten Lage fand sich der Winkel
\[
=11^0\,40'\,54''\,50
\]
\par\clearpage
\SourceLeaf{446}\GaussVSourceFolio{440}{L}{ÜBER DIE ANWENDUNG DES MAGNETOMETERS}
\noindent in der zweiten
\[
=11^0\,41'\,36''\,18
\]

Der wahre Werth des Winkels, seinen Scheitel in die Verticalachse des Theodolithen gesetzt, ist folglich
\[
=11^0\,41'\,15''\,34
\]
mithin das Azimuth der durch diese Verticalachse und die Marke gelegten Verticalebene
\[
=161^0\,54'\,10''\,16
\]

Mit dieser Operation war eine andere verbunden, deren Zweck war, auszumitteln, in welchem Punkte die Scale von dieser Verticalebene geschnitten wird.

Auf dem Objectivende des Theodolithenfernrohrs ist ein Ring aufgesteckt, der auf seiner Vorderfläche zwei einander diametral gegenüber liegende zarte Einschnitte und diesen correspondirend auf der äussern runden Fläche zwei Häkchen hat, in welche nach der verschiedenen Lage des Fernrohrs ein feiner mit einem Gewichte beschwerter Goldfaden eingehängt wird. Der Ring wird so gedreht, dass der durch die Einschnitte gehende Diameter gegen die horizontale Drehungsachse des Fernrohrs normal ist: man erkennt die Erfüllung dieser Bedingung, wenn der in dem obern Einschnitte einliegende Lothfaden zugleich genau dem untern entspricht, zu welchem Ende man das Fernrohr nahe horizontal stellen muss, nemlich nur so wenig nach unten geneigt, dass der Faden noch eben frei vor dem Ringe spielen kann: die Coincidenz wird mit einer Loupe geprüft. Der Lothfaden spielt in einer sehr geringen Entfernung vor der Scale, und es kommt nun darauf an, die correspondirenden Punkte der Scale in den beiden verschiedenen Lagen des Fernrohrs, indem es jedesmal auf die Marke, oder vielmehr in deren Verticalebene gerichtet ist, zu notiren. Genau genommen, sind damit diejenigen Punkte der Scale gemeint, welche in der durch die Marke und den Lothfaden gehenden Verticalebene liegen, und man kann dies unmittelbar in dem Spiegel des Magnetometers erkennen, wenn der Theodolith selbst die Bestimmung hat, als Ablesungsfernrohr zu dienen, also die Scale sich in einer dieser Bestimmung angemessenen Höhe befindet. Es ist wohl überflüssig zu erinnern, dass es in diesem Falle nothwendig werden kann, den Magnetstab
\par\clearpage
\SourceLeaf{447}\GaussVSourceFolio{441}{R}{ZUR BESTIMMUNG DER ABSOLUTEN DECLINATION.}
\noindent des Magnetometers vermittelst eines aus der Ferne wirkenden Ablenkungs\-stabes erst in eine solche Stellung zu bringen, dass der betreffende Scalenpunkt nahe am Fadenkreuz des Theodolithenfernrohrs erscheint. Im hiesigen magnetischen Observatorium, wo jetzt die magnetischen Beobachtungen mit einem besondern Ablesungsfernrohre angestellt werden, welches sich in einer geringern Höhe über der Säule befindet als das Theodolithenfernrohr, ist mit diesem das Bild der in einer der Lage des Ablesungsfernrohrs angemessenen Höhe angebrachten Scale im Spiegel des Magnetometers nicht sichtbar. Ich habe daher zur Bestimmung des dem vom Theodolithenfernrohr herabgehenden Lothfaden correspondirenden Scalenpunktes das Ablesungsfernrohr selbst gebraucht, welches zu diesem Zweck nahe an der Marke in der betreffenden Verticalebene aufgestellt wurde: dass man nicht nöthig hat, wegen letzterer Bedingung gar zu ängstlich zu sein, in sofern der Lothfaden, wie schon bemerkt ist, in geringer Entfernung von der Scale spielt, leuchtet von selbst ein. Es fand sich auf diese Weise der Lothfaden correspondirend\par
\noindent\hspace*{\parindent}\resizebox{.955\linewidth}{!}{dem Scalenpunkte $850.8$ bei der ersten Lage des Theodolithenfernrohrs, und}\par
dem Punkte $849.4$ bei der zweiten Lage,\par
\noindent woraus man schliessen darf, dass die durch die Marke und die Verticalachse des Theodolithen gehende Verticalebene, deren Azimuth oben bestimmt ist, die Scale in dem Punkte $850.1$ schneidet.

Die Bestimmung des Azimuths derjenigen Verticalebene, in welcher sich die optische Achse des Beobachtungsfernrohrs befindet, hat nun weiter keine Schwierigkeit. Correspondirt der vor der Mitte des Objectivs desselben herabhängende Lothfaden dem Scalenpunkte $850{,}1+n$, so reicht es hin (weil die Scale als normal gegen jene Ebene gestellt vorausgesetzt wird), das Product $n.206265''$ mit der horizontalen Entfernung der Scale von der Marke, in Scalentheilen ausgedrückt, zu dividiren, und den Quotienten mit seinem Zeichen zu $161^0\,54'\,10''\,16$ hinzuzufügen. Gegenwärtig ist jene Entfernung $=9638.7$. Diente also der Theodolith selbst, und zwar bei der ersten Lage des Fernrohrs, zum Beobachten, so wäre dieses Azimuth
\[
=161^0\,54'\,25''\,1
\]
bei der zweiten Lage hingegen
\[
=161^0\,53'\,55''\,2
\]
\par\GaussVSourceGathering{56}
\par\clearpage
\SourceLeaf{448}\GaussVSourceFolio{442}{L}{ÜBER DIE ANWENDUNG DES MAGNETOMETERS}
\noindent Da aber, wie schon bemerkt ist, zum Beobachten ein besonderes Ablesungsfernrohr dient, welches nach der Beendigung der obigen Operationen so aufgestellt wurde, dass, bei der Richtung der optischen Achse auf die Verticale der Marke, der Lothfaden dem Punkte $850.0$ entsprach, so ist das verlangte Azimuth
\[
=161^0\,54'\,8''\,0
\]

Es mögen über das hier behandelte Geschäft noch ein Paar Bemerkungen hier beigefügt werden.

I. Wenn die horizontale Achse in ihren Lagern einigen Spielraum in dem Sinn ihrer Länge hat, so muss man Sorge tragen, dass sie bei den einzelnen Winkelmessungen immer gleiche Lage gegen die Stützen habe, etwa dadurch, dass man jedesmal den Spielraum auf Einer Seite durch einen leichten Druck gegen das Ende eines bestimmten Zapfens zum Verschwinden bringt. Ohne diese Vorsicht würde man nicht darauf rechnen können, dass die oben mit $\beta$ bezeichnete Grösse in der ersten Lage des Fernrohrs bei allen Repetitionen immer denselben, und in der zweiten immer genau den entgegengesetzten Werth behält.

II. Dass die optische Achse des Theodolithenfernrohrs für eine der beiden Ocularstellungen genau berichtigt, d. i. gegen die horizontale Drehungsachse normal sei, ist nicht nöthig für die hier beschriebenen Operationen: dient aber der Theodolith zugleich als Ablesungsfernrohr, so muss allerdings vor solchem Gebrauch diese Berichtigung gemacht sein, und zwar für diejenige Stellung der Ocularröhre, bei welcher beobachtet wird, oder wo Marke und Spiegelbild der Scale deutlich erscheinen. Bekanntlich prüft man die Normalität der optischen Achse zur horizontalen Drehungsachse durch Umlegen, und zwar gerade durch dasjenige Umlegen, welches bei obigen Winkelmessungen \textit{nicht} angewandt werden durfte [S. 439 d. B.], nemlich indem man die Zapfen in die entgegengesetzten Lager legt, ohne den Sinn der Richtung des Fernrohrs zu verändern. Gewöhnlich bezieht sich eine solche Prüfung auf diejenige Stellung der Ocularröhre, wobei man sehr entfernte Gegenstände deutlich sieht, und in diesem Falle ist allerdings weiter nichts nöthig, als dass ein solcher Gegenstand vor und nach dem Umlegen auf dem Fadenkreuze erscheine: in dem gegenwärtigen Falle aber muss man, wenn nach dem Umlegen der vor der Mitte des Objectivs herabhangende Lothfaden eine andere Lage hat als vorher, einen zweiten Zielpunkt neben dem ersten in eben so viel veränderter Lage anwenden. Offenbar muss auch ein an-
\par\clearpage
\SourceLeaf{449}\GaussVSourceFolio{443}{R}{ZUR BESTIMMUNG DER ABSOLUTEN DECLINATION.}
\noindent statt des Theodolithen angewandtes besonderes Ablesungsfernrohr derselben Berichtigung unterworfen werden, und also eine dazu taugliche Aufstellung haben; von selbst versteht sich, dass auch die horizontale Drehungsachse gehörig nivellirt sein muss. Die beiden bei den hiesigen Magnetometern gebrauchten Ablesungsfernröhre haben, bei einer bedeutend stärkern optischen Kraft, als man den Theodolithenfernröhren zu geben pflegt, fast ganz dieselbe Aufstellung, wie Theodolithen, nur ohne getheilte Kreise.

Übrigens mag noch bemerkt werden, dass der \textit{Einfluss} eines Fehlers der Collimation auf das Azimuth der optischen Achse von dem Collimationsfehler selbst nur ein sehr kleiner Bruchtheil ist, welcher durch den Unterschied der Secanten der beiden Neigungen bestimmt wird, indem das Fernrohr einmal gegen die Marke, und dann gegen den Spiegel gerichtet ist. Bei dem hiesigen Unifilarmagnetometer sind diese Neigungen $1^0\,55'$ und $5^0\,16'$: der Unterschied der Azimuthe der optischen Achse, bei der Richtung auf Marke und Spiegel, beträgt folglich nur $\frac{1}{272}$ des Collimationsfehlers selbst. Unter ähnlichen Umständen wird man sich daher gewöhnlich damit begnügen können, die Collimation an einem entfernten Gegenstande zu berichtigen: denn wenn nicht in Folge solcher Berichtigung das Fadenkreuz weit aus der Mitte der Ocularröhre gekommen ist, wird das weitere Herausziehen der letztern schwerlich einen Collimationsfehler erzeugen können, der mehr als einen kleinen Bruchtheil einer Bogenminute betrüge, so dass der Einfluss davon durchaus unmerklich bleibt.

III. Der Zweck, warum man den Lothfaden am Beobachtungsfernrohre fortwährend hängen lässt, besteht darin, dass eine zufällige Verrückung der Scale sofort erkennbar werden soll. Hat eine solche Statt gefunden, so mag man entweder die Scale wieder in ihre vorige Stellung bringen, oder auch in der Rechnung von dem Punkte der Scale, welcher dem Lothfaden nach der Veränderung entspricht, eben so zählen, wie vorher von dem frühern. Bei der gegenwärtig im magnetischen Observatorium angewandten Befestigungsart der Scale an der Säule kommen übrigens zufällige Verschiebungen gar nicht mehr vor.

\par\vspace{2.4\baselineskip}
\centerline{\rule{.253\linewidth}{.35pt}}

\clearpage
\fancyhead[L]{\small BEOBACHTUNGEN DER MAGNETISCHEN INCLINATION.}
\SourceLeaf{450}\GaussVSourceUnnumbered\pdfbookmark[0]{Beobachtungen der magnetischen Inclination in Göttingen.}{orig-inclination-observations-title}\hypertarget{orig-inclination-observations-title}{}\zlabel{orig-inclination-observations-title}
\vspace*{.52in}
\begin{center}
\resizebox{.195\linewidth}{!}{\bfseries BEOBACHTUNGEN}\par
\vspace{.7\baselineskip}
\resizebox{.665\linewidth}{!}{\bfseries DER MAGNETISCHEN INCLINATION IN GÖTTINGEN.}\par
\vspace{.95\baselineskip}
\parbox{.79\linewidth}{
  \centering
  \hrule height .35pt
  \vspace{4pt}
  \resizebox{.84\linewidth}{!}{\small Resultate aus den Beobachtungen des magnetischen Vereins.\quad 1841.\quad II.}\par
  \vspace{4pt}
  \hrule height .35pt
}
\end{center}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{#1.}{orig-inclination-observations-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}%
\Article{1}
Das Inclinatorium, mit welchem die hier mitzutheilenden Beobachtungen angestellt sind, ist von \textsc{Robinson}; es war das letzte Instrument dieser Art, welches der ausgezeichnete Künstler geliefert hat.

Der verticale Kreis hat im Lichten den Durchmesser $241.169$ Millimeter und ist von zehn zu zehn Minuten getheilt; der Abstand zweier Theilstriche an ihren innern Enden beträgt daher $0.351$ Millimeter. Die Theilstriche erscheinen auch im Mikroskop unter beträchtlicher Vergrösserung sehr edel; ihre Breite habe ich durch die an mehrern gemachten Messungen $=0.024$ Millimeter gefunden, so dass einer nahe $41$ Secunden deckt.

Der Durchmesser des horizontalen Kreises, da gemessen, wo die Theilstriche von dem Ende des Indexstriches getroffen werden, ist $148$ Millimeter; die Theilung geht durch halbe Grade und der Vernier gibt einzelne Minuten: es findet nur Eine Ablesung Statt.

Die Grade des Verticalkreises sind von beiden Endpunkten eines horizontalen Durchmessers an nach oben und nach unten bis $90$ gezählt, eine Einrichtung, welche vielleicht in den gewöhnlichen Beobachtungsfällen bequem scheinen mag, aber leicht Verwirrung hervorbringt, wenn man sich einer absichtlich belasteten Nadel bedient, und diese dadurch in einen andern Quadranten tritt, oder wenn man auch Beobachtungen in einer gegen den magnetischen Meridian rechtwinkligen Verticalebene anstellt: wenigstens macht diese Einrichtung in sol-
\par\clearpage
\SourceLeaf{451}\GaussVSourceFolio{445}{R}{BEOBACHTUNGEN DER MAGNETISCHEN INCLINATION IN GÖTTINGEN.}
\noindent chen Fällen eine etwas beschwerlichere und weniger übersichtliche Protocollführung nothwendig. Ich würde daher eine in unverändertem Sinne von $0$ bis $360^0$ oder zweimal von $0$ bis $180^0$ fortlaufende Graduirung vorziehen, und habe mich gewöhnt, immer im untern Quadranten auf der linken, oder im obern auf der rechten Seite anstatt der gravirten Zählung sofort die Ergänzung zu $180^0$ niederzuschreiben: auf diese Art sind in gegenwärtigem Aufsatze alle Ablesungen angegeben. Am horizontalen Kreise laufen die Zahlen zweimal in einerlei Sinn von $0$ bis $180^0$; natürlicher und bequemer wäre eine ununterbrochene Durchzählung bis $360^0$, und in dieser Form habe ich die hier vorkommenden Ablesungen angesetzt.

An der Libelle entspricht ein Ausschlag von einem Millimeter einer Neigung von $9$ Secunden.

\Article{2}
Zu dem Instrumente gehören vier Nadeln, die ich durch die Zahlen $1,2,3,4$ unterscheide: die beiden letzten haben drehbare Achsen, auf welche Einrichtung ich weiter unten zurückkommen werde. An allen acht Zapfen hat die mikroskopische Abmessung keinen Unterschied der Dicke erkennen lassen; ich habe diese Dicke $=0.590$ Millimeter gefunden. Die Nadeln $1$ und $2$ wiegen jede $16.5$ Gramme, die beiden andern jede $20.5$ Gramme.

In den Längen der einzelnen Nadeln finden sich kleine Unterschiede; die Messung ergibt
\begin{center}
\begin{tabular}{crcrc}
für &$1$&$.\quad.\quad.\quad.\quad.\quad.$&$240.931$&Millimeter\\
&$2$&$.\quad.\quad.\quad.\quad.\quad.$&$240.866$&—\\
&$3$&$.\quad.\quad.\quad.\quad.\quad.$&$240.938$&—\\
&$4$&$.\quad.\quad.\quad.\quad.\quad.$&$240.954$&—
\end{tabular}
\end{center}
Die kürzeste der Nadeln ist also nur um $0.303$, und die längste nur um $0.215$ Millimeter kürzer, als der Durchmesser des Kreises im Lichten. Dieser Umstand ist nun zwar dem schärfern Ablesen förderlich, hat aber zugleich die Folge, dass schon eine sehr geringe Excentricität die freie Bewegung der Nadel stören kann, und dass es daher schwer ist, diejenigen Theile des Instruments, von deren Stellungen die Excentricität abhängt, auf eine ganz befriedigende Art zu reguliren, zumal da die Stellungen noch vier andern, zusammen also \textit{sechs} Bedingungen Genüge leisten sollen.
%

\par\clearpage
\SourceLeaf{452}\GaussVSourceFolio{446}{L}{BEOBACHTUNGEN}
\Article{3}
Diese sechs Bedingungen sind folgende:

Die beiden Achatplatten, auf deren obern Rändern die Zapfen der Nadel beim Beobachten zu liegen kommen, sollen durch die beiden Schraubenpaare, auf welche sie sich stützen, so regulirt sein, dass

1) ihre obern Ränder in Einer Ebene liegen,

2) dass diese Ebene normal gegen die Ebene des Verticalkreises ist, und

3) unterhalb des Mittelpunkts dieses Kreises liegt, mit einem der halben Zapfendicke gleichkommenden Abstande,

4) dass die Durchschnittslinie jener beiden Ebenen mit der Verticalachse einen rechten Winkel macht.

Es müssen ferner die Pfannen, vermittelst welcher man die Nadel von den Achatplatten abhebt und wieder auflegt, und die auf dem Heberahmen mit einiger Verschiebbarkeit aufgeschraubt sind, so regulirt sein, dass nach dem Auflegen der Nadel

5) ihre Achse normal gegen die zuletzt (in 4) genannte Durchschnittslinie wird (mithin in Verbindung mit der Bedingung 2 auch normal gegen die Ebene des Verticalkreises) und zugleich

6) den verticalen Durchmesser des Kreises trifft.

Die Bedingungen 1, 2, 4 zusammengenommen vertreten die Stelle der einen, dass bei genau senkrechter Stellung der aufrechten Drehungsachse eine horizontale Ebene die Ränder der beiden Achatplatten der Länge nach oder in zwei Linien berühren soll, insofern vorausgesetzt wird, dass die Ebene des Verticalkreises mit jener Drehungsachse parallel ist, also mit ihr zugleich senkrecht wird: man kann dies als die siebente Bedingung betrachten, welche man stillschweigend im Vertrauen auf die Geschicklichkeit des Künstlers vorauszusetzen pflegt, und zu deren Prüfung und, eventuell, Berichtigung das Instrument, wie es ist, keine Mittel darbietet.

\Article{4}
Bei den in diesem Aufsatze anzuführenden Beobachtungen war ich in Beziehung auf die Prüfung der angegebenen Bedingungen, in Ermangelung anderer Mittel, auf folgende Art zu Werke gegangen.

\par\clearpage
\SourceLeaf{453}\GaussVSourceFolio{447}{R}{DER MAGNETISCHEN INCLINATION IN GÖTTINGEN.}
Zur Prüfung der \textit{ersten} Bedingung gebrauchte ich das Planglas eines sogenannten künstlichen Horizonts, welches (nachdem vorher der Rahmen mit den Pfannen weggenommen war) so auf die Achatläger gelegt wurde, dass die mattgeschliffene Rückseite nach oben gekehrt war. Wenn die Bedingung nicht erfüllt ist, wird immer nur \textit{eine} Achatplatte nach der ganzen Länge, die andere am einen Endpunkte berührt werden, was man, wenn der Fehler nicht sehr gering ist, schon mit dem Auge erkennt; mehr Genauigkeit und Sicherheit gibt eine auf die Glasplatte gestellte Libelle, welche zeigt, ob diese zwei verschiedene Berührungslagen hat oder nur eine. Man sieht leicht, dass mit Hülfe dieser Libelle nach Erfüllung der ersten Bedingung auch die \textit{zweite} und \textit{vierte} geprüft werden kann.

Zur Prüfung der \textit{fünften} Bedingung muss die Nadel in zwei verschiedene Gleichgewichtsstellungen gebracht werden, und zwar solche, wo bei gleicher Lage der Zapfen auf den Lägern (oder indem dieselbe Nadelfläche vorne ist) die Nadel nur eine mässige Neigung gegen die Horizontallinie hat, aber das Ende, welches in der einen Lage auf der linken Seite war, bei der andern rechts zu stehen kommt. Man verschafft sich diese beiden Stellungen am bequemsten vermittelst angemessener Belastungen der Nadel, und erkennt das Erfülltsein der in Rede stehenden Bedingung daran, dass von der Schärfe jedes Nadelendes in der einen Stellung eben so viel vor den Rand des Kreises vortreten muss, wie in der andern. In Gegenden, wo nur eine mässige Inclination Statt findet, würden die betreffenden beiden Lagen schon durch blosse halbe Umdrehung des Instruments, so dass die Kreisfläche beidemal nahe am magnetischen Meridian ist, zu erhalten sein.

Eine ähnliche Prüfungsart lässt sich übrigens auch für die \textit{zweite} Bedingung anwenden, nur dass dabei zwei entgegengesetzte nahe verticale Stellungen der Nadel hergestellt sein müssen, wovon die eine sich von selbst ergibt, wenn man die Kreisebene nahe rechtwinklig gegen den magnetischen Meridian bringt, die andere entweder durch eine angemessene Belastung, oder durch Umkehren der Pole. Man sieht aber leicht, dass dieses Verfahren mit dem oben erwähnten vermittelst der Libelle nur dann gleichgeltend ist, wenn die siebente Bedingung erfüllt ist, und dass man also durch Verbindung beider Methoden eine Art von Prüfung dieser Bedingung selbst erhält, die freilich nur eine sehr unvollkommene sein kann, da sich das gleiche Vortreten der Nadelschärfe vor den Kreisrand nur schätzungsweise beurtheilen lässt.

\expandafter\def\csname HistoricalNoteText454\endcsname{Mit Ausnahme der vom 23. September.}%
\par\clearpage
\SourceLeaf{454}\GaussVSourceFolio{448}{L}{BEOBACHTUNGEN}
Dieselben combinirten Stellungen der Nadel dienen zugleich zur Prüfung der beiden übrigen Bedingungen; die \textit{sechste} Bedingung ist erfüllt, wenn jedes Nadelende in der ersten nahe horizontalen Stellung eben so weit von der innern Fläche des Kreises absteht, wie in der zweiten; für die \textit{dritte} Bedingung gilt ähnliches bei den nahe verticalen Stellungen. Offenbar würde zu der Prüfung hinreichen, die Abstände beider Nadelenden von der innern Kreisfläche unter sich bei Einer nahe horizontalen und Einer nahe verticalen Stellung zu vergleichen, wenn die beiden Nadelhälften genau gleich lang wären, aber bei unserm Instrumente, wo die Zwischenräume überhaupt so sehr klein sind, genügt dies nicht, und selbst eine sehr geringe Ungleichheit in den beiden Nadelhälften wird dabei schon bemerkbar.

\Article{5}
Wie schwer es ist, auf solche Art allen Bedingungen zugleich Genüge zu thun, erhellt schon aus dem Umstande, dass die zwei Schrauben, auf welchen jede Achatplatte ruht, nur acht Millimeter von einander abstehen, so dass, da die Weite eines Schraubengewindes $0.283$ Millimeter beträgt, schon eine halbe Umdrehung einer Schraube die betreffende Achatplatte um einen Grad wendet.

Sehr erleichtert wird aber das Geschäft durch eine eigne Vorrichtung, die ich erst später habe anfertigen lassen, und die dazu dient die Ränder der Achatplatten in Eine Ebene zu bringen und diese horizontal zu machen; ich halte mich aber jetzt nicht bei einer Beschreibung derselben auf, da sie für die gegenwärtigen Beobachtungen\HistoricalNote{454} noch nicht hatte benutzt werden können. Eine zweite gleichfalls erst nach dem Schluss der Beobachtungen fertig gewordene Vorrichtung dient zu einer scharfen Bestimmung der Abweichung des Hauptkreises von der verticalen Lage. Sie hat diese Abweichung zu \textit{zehn Minuten} ergeben, aber die Wegschaffung der Abweichung wird erst eine Abänderung am Instrumente erfordern. Übrigens kann der Einfluss dieser Abweichung auf die Inclinationen nicht einmal eine Secunde betragen.

Überhaupt darf ich nicht unbemerkt lassen, dass kleine Fehler in den verschiedenen Berichtigungen nur einen kaum merklichen Einfluss auf die Inclina-
\par\clearpage
\SourceLeaf{455}\GaussVSourceFolio{449}{R}{DER MAGNETISCHEN INCLINATION IN GÖTTINGEN.}
\noindent tionsbestimmungen haben können. Der Einfluss, welchen auf die Stellung der Nadel ein Theil der Fehler hat, ist in Beziehung auf diese nur eine Grösse der zweiten Ordnung, und die Wirkung der andern, namentlich einer Excentricität, und einer Neigung der die Achatplatten berührenden Ebene in dem Sinn parallel mit der Ebene des Kreises (Fehler gegen die Bedingungen 3, 6 und 4) werden durch die Combination der einzelnen Beobachtungsstücke völlig eliminirt. Ich kann daher dem Urtheil \textsc{Horner}'s, dass \textit{vor allem} auf die Wegschaffung dieses letzten Fehlers zu sehen sei (Physik. Wörterb. 5. Band, S. 759) nicht beistimmen, sondern betrachte diesen Fehler als denjenigen, an dessen vollkommener Wegschaffung am wenigsten gelegen ist.

\Article{6}
Die hier aufzuführenden Inclinationsbeobachtungen sind sämmtlich im Freien an dem in den \textit{Resultaten} 1840. II. [S. 433 d. B.] bezeichneten Platze angestellt; ein Schirmdach hielt die Sonnenstrahlen von dem Instrumente ab. Dieses wurde auf dem Steine so aufgestellt, dass die gerade Linie durch zwei Fussspitzen nahe senkrecht gegen den magnetischen Meridian wurde, für welche Stellung die Plätze der drei Füsse bezeichnet waren. Die genaue magnetische Orientirung des Instruments wurde durch eine demselben beigegebene Hülfsnadel erhalten, die mit einem Achathütchen auf eine Spitze aufgehängt wird; der Träger dieser Spitze hat zwei kurze cylindrische Seitenarme, die in die beiden Pfannen eingelegt werden, wodurch sich die Spitze in Folge des Gewichts des frei herabhängenden Theils des Trägers von selbst vertical stellt. Ich habe öfters mit dieser Orientirungsart auch die sonst übliche durch correspondirende Neigungen in zwei nahe gegen den magnetischen Meridian senkrechten Stellungen des Verticalkreises verbunden und immer nur ganz unerhebliche Unterschiede gefunden, woraus hervorgeht, dass die Hülfsnadel hinlänglich empfindlich ist und keine constante Abweichung hervorbringt. Eine geringe Abweichung der Verticalebene, in welcher man beobachtet, von dem ohnehin während der Beobachtungen nicht ganz unveränderlichen magnetischen Meridian hat übrigens auf die Neigung der Inclinationsnadel nur einen als ganz unmerklich zu betrachtenden Einfluss von der zweiten Ordnung.

\par\GaussVSourceGathering{57}
\par\clearpage
\SourceLeaf{456}\GaussVSourceFolio{450}{L}{BEOBACHTUNGEN}
\Article{7}
Das Zusammenfallen des Schwerpunkts einer Nadel mit der Drehungsachse können die geschicktesten Künstler nur näherungsweise bewirken: es bleibt fast immer eine Abweichung zurück, deren Einfluss auf die Einstellung der Nadel durch die Combination von Beobachtungen unter mehrfach gewechselten Umständen ermittelt oder eliminirt werden soll: zu diesen abgeänderten Umständen gehört wesentlich die Umkehrung der Pole der Nadel. Unter sonst gleichen Umständen ist jener Einfluss desto stärker, je schwächer die Nadel magnetisirt ist; da man aber nicht befugt ist, anzunehmen. dass die Stärke des Nadelmagnetismus nach dem Umkehren der Pole wieder eben so gross wird, wie vorher, so ist eine genaue Reduction der Beobachtungen von der Kenntniss des Verhältnisses dieser Stücke abhängig. Man gelangt dazu durch Beobachtung der Schwingungsdauer der Nadel: ich habe aber aus mehrern Gründen \textit{horizontalen} Schwingungen den Vorzug gegeben, und zu deren Beobachtung einen besondern von Hrn. Inspector \textsc{Meyerstein} verfertigten Apparat angewandt. Die Nadel schwingt in einem hölzernen Kasten mit verglasten Deckeln, und liegt dabei auf einem leicht gearbeiteten Bügel, der an einem $270$ Millimeter langen von einer Glasröhre gegen Luftzug geschützten Seidenfaden hängt, und ihre Enden spielen während der Schwingungen an zwei Gradbogen, deren jeder $40$ Grad umfasst, in halbe Grade getheilt ist, und $5$ Minuten mit Sicherheit zu schätzen verstattet. Die Schwingungsdauer jeder Nadel wurde vor und nach dem Umstreichen jedesmal aus $150$ in drei Sätze vertheilten Schwingungen bestimmt, die nach gehöriger Reduction auf unendlich kleine Bögen stets vortrefflich übereinstimmende Resultate geben. Angefangen wurde gewöhnlich mit einem Schwingungsbogen von etwa $36$ Grad, und es verdient hier wohl bemerkt zu werden, dass, im Gegensatz gegen die in den \textit{Resultaten} 1837. IV [S. 385 d. B.] erwähnten Erfahrungen an schwereren Stäben, die Abnahme des Schwingungsbogens an allen Tagen und Nadeln mit fast gleicher Geschwindigkeit erfolgte, so dass die Zeit, innerhalb welcher der Bogen auf seinen vierten Theil herabkam, mit geringen Schwankungen $14$ Minuten betrug. Übrigens wurden diese Schwingungsbeobachtungen immer in der Sternwarte auf einem Steinpostamente angestellt, indem es dabei nicht sowohl auf die absolute Dauer, als auf das Verhältniss ankommt, welches von den kleinen in diesem Local möglicherweise Statt findenden fremden Einflüssen nicht merklich afficirt werden kann.

\expandafter\def\csname HistoricalNoteText457\endcsname{Das auffallendste Beispiel dieser Art wird in dem \textit{Fifth Report of the British association for the advancement of Science} S. 142 angeführt, wo acht Nadeln, mit welchen Capitaine Ross in London die Inclination bestimmte, Unterschiede bis zu 41 Minuten ergaben, obgleich die Beobachtungen mit jeder einzelnen Nadel zahlreich und unter sich gut übereinstimmend waren. Die Ursache dieser sonderbaren Erscheinung, über welche näheres Detail nicht mitgetheilt ist, hat man in England der nicht vollkommen cylindrischen Gestalt der Zapfen beigemessen, und gerade deshalb drehbare Zapfen versucht.}%
\par\clearpage
\SourceLeaf{457}\GaussVSourceFolio{451}{R}{DER MAGNETISCHEN INCLINATION IN GÖTTINGEN.}\Article{8}
Bei den im Sommer 1842 angestellten Inclinationsbeobachtungen be\-zweckte ich ausser der Feststellung der für diese Zeit geltenden magnetischen Inclination zugleich die Bestimmung des Grades der Genauigkeit, welche mit dem angewandten Instrument erreicht wird. Es schien mir nicht genügend, die Zuverlässigkeit der Endresultate, auf welche so mancherlei Umstände Einfluss haben, nach den Unterschieden abzuschätzen, die sich in den Einstellungen der Nadel bei wiederholtem Abheben \textit{vermittelst des Pfannenhebels} ergeben; eben so wenig aber kann zu diesem Zwecke die blosse Vergleichung der Resultate dienen, die man für die Inclination aus den Beobachtungen verschiedener Tage erhält, da sich dabei die zufälligen dem Instrument beizumessenden Beobachtungsfehler mit den wirklichen Schwankungen der Inclination selbst vermischen. Ich war ferner begierig zu erfahren, ob meine vier Nadeln übereinstimmende, oder wie es einigen Beobachtern begegnet ist\HistoricalNote{457}, entschieden und bedeutend ungleiche Resultate geben würden.

Diese Rücksichten haben mich bewogen, eine von der gewöhnlichen etwas abweichende Anordnung der Beobachtungen zu wählen; das Wesentliche des Unterschiedes ergibt sich aus folgendem.

Gewöhnlich beobachtet man den Stand der Nadel, d. i. die Stellung beider Spitzen gegen die Theilung des Kreises, in vier verschiedenen Combinationen der Stellung des Kreises und der Art des Einliegens der Nadel, indem die getheilte Fläche des erstern und die gezeichnete Fläche der letztern nach Osten oder Westen, nach gleicher oder nach entgegengesetzter Weltgegend gekehrt sein können. Dieselben Combinationen werden nach dem Umkehren der Pole wiederholt, so dass zusammen $16$ Ablesungszahlen vorliegen, aus welchen man, in so fern sie nicht in Folge einer starken Abweichung des Schwerpunkts der Nadel von ihrer Zapfenachse grosse Verschiedenheiten darbieten, das einfache arithmetische Mittel für die Inclination annimmt, oder im entgegengesetzten Falle eine künstlichere Rechnung anwendet. Es versteht sich, dass jede der $16$ Zahlen
\par\GaussVSourceGathering{57\textsuperscript{*}}
\par\clearpage
\SourceLeaf{458}\GaussVSourceFolio{452}{L}{BEOBACHTUNGEN}
\noindent selbst schon das Mittel aus einer kleinern oder grössern Anzahl von Einstellungen sein kann, die man in jeder Combination durch wiederholtes Aufheben erhält.

Hievon unterscheidet sich das von mir befolgte Verfahren dadurch, dass ich an jedem Tage mit zwei Nadeln beobachtet habe, ohne zwischen den Beobachtungen die Pole umzukehren; das Umkehren der Pole geschah zwischen zwei auf einander folgenden Beobachtungen und zwar wechselsweise immer nur an einer Nadel. Man sieht, dass auf diese Art die Beobachtungen von vier Tagen alle Combinationen der verschiedenen Polarisirungen beider Nadeln umfassen, wie dies mit den Nadeln 1 und 3 vom 6. bis 9. Julius, und mit den Nadeln 2 und 4 vom 17. bis 20. Julius geschehen ist. Eine Fortsetzung ähnlich combinirter Abwechslungen durch acht Beobachtungstage, wie mit den Nadeln 1 und 2 vom 20. Mai bis 5 Junius, und mit den Nadeln 3 und 4 vom 8. bis 25. Junius ausgeführt ist, gab also jede Combination der Polarisirungen zweimal. Die Beobachtungen an jedem Tage wurden so geordnet, dass die Resultate aus beiden Nadeln, so viel thunlich, gleichzeitig wurden. Dies wurde dadurch erreicht, dass zuerst die oben erwähnten vier Combinationen an der einen Nadel durchbeobachtet wurden, und zwar jede mit viermal wiederholter Auflegung; sodann die ähnlichen Combinationen an der zweiten Nadel unter achtmal wiederholter Auflegung; endlich wiederum an der ersten Nadel dieselben Combinationen, aber in verkehrter Ordnung und unter viermal wiederholter Auflegung.

Bei dieser Einrichtung geben die Beobachtungen Eines Tages für sich allein noch keine Inclinationsbestimmung; allein wenn damit die Beobachtungen des folgenden Tages verbunden werden, so lässt offenbar die nicht umgestrichene Nadel erkennen, um wie viel die Inclination an den beiden Tagen ungleich war, und die einseitigen Beobachtungen an der andern können danach auf Einen Zeitpunkt reducirt, und also vollständig gemacht werden. Zu einer strengern die Gesammtheit der Beobachtungen von allen 24 Tagen umfassenden Behandlung wird aber erst das gegenseitige Verhalten der partiellen Beobachtungsresultate näher erörtert werden müssen.

\Article{9}
Diese in mehr als einer Beziehung wichtige Entwickelung wird sich am bequemsten an ein Beispiel anknüpfen lassen, entnommen von einer~auf~die~ge-
\par\clearpage
\SourceLeaf{459}\GaussVSourceFolio{453}{R}{DER MAGNETISCHEN INCLINATION IN GÖTTINGEN.}
\noindent wöhnliche Art angestellten Beobachtung, dergleichen von mir auch an mehrern Tagen gemacht sind.

Ich wähle dazu die Beobachtung mit der Nadel 1 vom 23. September 1842 Vormittags von $8\frac{1}{2}$ bis $11$ Uhr. Die magnetische Orientirung wurde auf die im 6. Art. angezeigte Art mit der Hülfsnadel erhalten, und der Index des Azimuthalkreises (dessen von der Linken nach der Rechten wachsende Grade ich, wie schon oben bemerkt ist, von $0$ bis $360^0$ durchzähle) zeigte bei der Stellung des Verticalkreises im Meridian, die getheilte Seite nach Osten gekehrt, $90^0\ 5'$.

Ausser den gewöhnlichen acht Combinationen im magnetischen Meridian machte ich an diesem Tage noch eben so viele in der gegen denselben normalen Verticalebene: ich nehme diese Beobachtungen hier mit auf, da sie zu mehrern Erörterungen Gelegenheit geben. Die Nadel ist (eben so wie die drei andern) auf einer Seite mit den Buchstaben $A$, $B$ an den Enden gezeichnet, wodurch die Polarisirung und Einlegungsart bequem unterschieden werden kann. In jeder der $16$ Combinationen wurde die Nadel fünfmal mit dem Pfannenhebel auf die Achatplatten gelegt: in der folgenden Übersicht gebe ich aber nur die Mittelwerthe aus den zusammengehörigen Einstellungen.

\GaussNewcommand{\GaussVInclinationUnit}[1]{\rlap{\ensuremath{{}^{#1}}}}
\GaussNewcommand{\GaussVInclinationSigned}[2]{\makebox[.95em][c]{\ensuremath{#1}}\makebox[1.65em][r]{\ensuremath{#2}}}
\begin{center}
{\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{14.5pt}
\begin{tabular}{@{}r@{\enspace}r@{\hspace{5pt}}||r@{\enspace}r@{\enspace}r|r@{\enspace}r@{\enspace}r||r@{\enspace}r@{\enspace}r|r@{\enspace}r@{\enspace}r}
\multicolumn{14}{c}{\normalsize\textit{Nadelende $B$ Nordpol.}}\\[9pt]
\multicolumn{2}{@{}c@{\hspace{5pt}}||}{\normalsize Azimuthal}&\multicolumn{12}{c}{\normalsize Bezeichnete Nadelfläche}\\
\multicolumn{2}{@{}c@{\hspace{5pt}}||}{\normalsize Kreis}&\multicolumn{6}{c||}{\normalsize vorne}&\multicolumn{6}{c}{\normalsize hinten}\\
\multicolumn{2}{@{}c@{\hspace{5pt}}||}{}&\multicolumn{3}{c|}{\normalsize unten}&\multicolumn{3}{c||}{\normalsize oben}&\multicolumn{3}{c|}{\normalsize unten}&\multicolumn{3}{c}{\normalsize oben}\\\hline
\rule{0pt}{2.7ex}$90$\GaussVInclinationUnit{0} & $5$\GaussVInclinationUnit{\prime} & $67$\GaussVInclinationUnit{0} & $27$\GaussVInclinationUnit{\prime} & $54$\GaussVInclinationUnit{\prime\prime} & $67$\GaussVInclinationUnit{0} & $29$\GaussVInclinationUnit{\prime} & $36$\GaussVInclinationUnit{\prime\prime} & $67$\GaussVInclinationUnit{0} & $45$\GaussVInclinationUnit{\prime} & $39$\GaussVInclinationUnit{\prime\prime} & $67$\GaussVInclinationUnit{0} & $44$\GaussVInclinationUnit{\prime} & $51$\GaussVInclinationUnit{\prime\prime}\\
$180$ & $5$ & $89$ & $52$ & $39$ & $89$ & $52$ & $51$ & $90$ & $12$ & $30$ & $90$ & $10$ & $30$\\
$270$ & $5$ & $112$ & $18$ & $39$ & $112$ & $16$ & $45$ & $112$ & $38$ & $51$ & $112$ & $33$ & $54$\\
$0$ & $5$ & $89$ & $58$ & $33$ & $89$ & $57$ & $48$ & $90$ & $13$ & $27$ & $90$ & $10$ & $54$\\
\noalign{\vskip25pt}
\multicolumn{14}{c}{\normalsize\textit{Nadelende $A$ Nordpol.}}\\[9pt]
$90$\GaussVInclinationUnit{0} & $5$\GaussVInclinationUnit{\prime} & $68$\GaussVInclinationUnit{0} & $2$\GaussVInclinationUnit{\prime} & $51$\GaussVInclinationUnit{\prime\prime} & $68$\GaussVInclinationUnit{0} & $2$\GaussVInclinationUnit{\prime} & $33$\GaussVInclinationUnit{\prime\prime} & $67$\GaussVInclinationUnit{0} & $35$\GaussVInclinationUnit{\prime} & $15$\GaussVInclinationUnit{\prime\prime} & $67$\GaussVInclinationUnit{0} & $37$\GaussVInclinationUnit{\prime} & $0$\GaussVInclinationUnit{\prime\prime}\\
$180$ & $5$ & $90$ & $14$ & $48$ & $90$ & $12$ & $21$ & $89$ & $51$ & $12$ & $89$ & $51$ & $36$\\
$270$ & $5$ & $112$ & $27$ & $21$ & $112$ & $22$ & $33$ & $112$ & $7$ & $6$ & $112$ & $5$ & $33$\\
$0$ & $5$ & $90$ & $16$ & $15$ & $90$ & $14$ & $0$ & $89$ & $53$ & $54$ & $89$ & $54$ & $18$
\end{tabular}}
\end{center}

\par\clearpage
\SourceLeaf{460}\GaussVSourceFolio{454}{L}{BEOBACHTUNGEN}
Die Dauer einer horizontalen Schwingung wurde gefunden
\begin{center}
\begin{tabular}{lll}
vor den Beobachtungen&$.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.$&$5''83555$\\
nach den Beobachtungen&$.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.$&$5.87416$
\end{tabular}
\end{center}

\Article{10}
Ich verweile nun zuerst bei den Unterschieden zwischen den Ablesungen der untern und obern Spitze, welche davon abhängen, dass die Zapfenachse weder durch den Mittelpunkt der Theilung, noch durch die die beiden Spitzen der Nadel verbindende gerade Linie geht. Bezeichnen wir mit $x$, $y$ die Coordinaten des Schnittes der Zapfenachse mit der Kreisebene relativ gegen den Mittelpunkt der Theilung, ausgedrückt in Bogentheilen der innern Kreisperipherie, und zwar $x$ parallel mit dem Diameter durch die beiden Nullpunkte und positiv nach der rechten, $y$ parallel mit dem Diameter durch die beiden $90^0$ Punkte und positiv nach oben; ferner mit $180^0-z$ den Winkel zwischen den beiden durch die Zapfenachse und die Spitzen $A$ und $B$ gelegten Ebenen, so verstanden, dass, indem man sich die Nadel horizontal und die gezeichnete Seite nach oben gekehrt denkt, in dem Sinne von der linken nach der rechten von $A$ nach $B$ gezählt wird; endlich mit $l$ das Mittel zwischen den beiden Ablesungen: so wird der Unterschied derselben (so verstanden, dass die untere Ablesung von der obern abgezogen wird)
\[
=2x\sin l+2y\cos l\pm z
\]
wo das obere Zeichen gilt, wenn zugleich die gezeichnete Fläche vorne und $A$ oben (also hier Südpol), oder jene hinten und $B$ oben ist, das untere Zeichen in den beiden andern Fällen.

Die obigen Beobachtungen geben so $16$ Gleichungen, aus welchen nach der Methode der kleinsten Quadrate gefunden wird
\[
\begin{aligned}
x&=-38''3\\
y&=+153.2\\
z&=+75.4
\end{aligned}
\]

Die Vergleichung gibt dann, wenn man nach der Grösse von $l$ ordnet,
\par\clearpage
\SourceLeaf{461}\GaussVSourceFolio{455}{R}{DER MAGNETISCHEN INCLINATION IN GÖTTINGEN.}
\begin{center}
{\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{11pt}
\begin{tabular}{r@{\enspace}r@{\enspace}r|c|c|c}
\multicolumn{3}{c|}{\normalsize $l$}&\normalsize Beobachtung&\normalsize Rechnung&\normalsize Fehler\\\hline
\rule{0pt}{2.7ex}$67$\GaussVInclinationUnit{0} & $28$\GaussVInclinationUnit{\prime} & $45$\GaussVInclinationUnit{\prime\prime} & \GaussVInclinationSigned{+}{102}\GaussVInclinationUnit{\prime\prime} & \GaussVInclinationSigned{+}{122}\GaussVInclinationUnit{\prime\prime} & \GaussVInclinationSigned{-}{20}\GaussVInclinationUnit{\prime\prime}\\
$67$ & $36$ & $7$ & \GaussVInclinationSigned{+}{105} & \GaussVInclinationSigned{+}{121} & \GaussVInclinationSigned{-}{16}\\
$67$ & $45$ & $15$ & \GaussVInclinationSigned{-}{48} & \GaussVInclinationSigned{-}{30} & \GaussVInclinationSigned{-}{18}\\
$68$ & $2$ & $42$ & \GaussVInclinationSigned{-}{18} & \GaussVInclinationSigned{-}{32} & \GaussVInclinationSigned{+}{14}\\
$89$ & $51$ & $24$ & \GaussVInclinationSigned{+}{24} & \GaussVInclinationSigned{}{0} & \GaussVInclinationSigned{+}{24}\\
$89$ & $52$ & $45$ & \GaussVInclinationSigned{+}{12} & \GaussVInclinationSigned{-}{1} & \GaussVInclinationSigned{+}{13}\\
$89$ & $54$ & $6$ & \GaussVInclinationSigned{+}{24} & \GaussVInclinationSigned{-}{1} & \GaussVInclinationSigned{+}{25}\\
$89$ & $58$ & $10$ & \GaussVInclinationSigned{-}{45} & \GaussVInclinationSigned{-}{1} & \GaussVInclinationSigned{-}{44}\\
$90$ & $11$ & $30$ & \GaussVInclinationSigned{-}{120} & \GaussVInclinationSigned{-}{153} & \GaussVInclinationSigned{+}{33}\\
$90$ & $12$ & $10$ & \GaussVInclinationSigned{-}{153} & \GaussVInclinationSigned{-}{153} & \GaussVInclinationSigned{}{0}\\
$90$ & $13$ & $34$ & \GaussVInclinationSigned{-}{147} & \GaussVInclinationSigned{-}{153} & \GaussVInclinationSigned{+}{6}\\
$90$ & $15$ & $7$ & \GaussVInclinationSigned{-}{135} & \GaussVInclinationSigned{-}{153} & \GaussVInclinationSigned{+}{18}\\
$112$ & $6$ & $19$ & \GaussVInclinationSigned{-}{93} & \GaussVInclinationSigned{-}{111} & \GaussVInclinationSigned{+}{18}\\
$112$ & $17$ & $42$ & \GaussVInclinationSigned{-}{114} & \GaussVInclinationSigned{-}{112} & \GaussVInclinationSigned{-}{2}\\
$112$ & $24$ & $57$ & \GaussVInclinationSigned{-}{288} & \GaussVInclinationSigned{-}{264} & \GaussVInclinationSigned{-}{24}\\
$112$ & $36$ & $22$ & \GaussVInclinationSigned{-}{297} & \GaussVInclinationSigned{-}{264} & \GaussVInclinationSigned{-}{33}
\end{tabular}}
\end{center}

Die Summe der Quadrate der übrig bleibenden Fehler ist $7924$, woraus man schliesst, dass der mittlere Fehler der Differenz zweier Mittel aus fünf Ablesungen
\[
=\BareRoot{\frac{7924}{13}}=24''7
\]
und der mittlere Fehler der einfachen Ablesung Einer Spitze
\[
=\BareRoot{\frac{5}{2}.\frac{7924}{13}}=39''0
\]
angenommen werden kann, eine in der That sehr befriedigende Genauigkeit, welche durch ähnliche Discussion der Beobachtungen von andern Tagen nicht nur bestätigt, sondern zuweilen noch übertroffen wird. Es mag jedoch dabei bemerkt werden, dass die Erreichung einer solchen Übereinstimmung wesentlich von dem Umstande abhängt, dass das Abheben der Nadel immer nur dann geschieht, wenn sie in Ruhe oder ihrer Ruhestellung nahe ist. Ohne diese Vorsicht würde die Nadel, deren Schwingung in einem Rollen der Zapfen auf dem Lager besteht, an einer andern Stelle des Lagers, als wo sie niedergelegt wird, zur Ruhe kommen, und also das Excentricitätselement $x$ ein veränderliches sein.

Man erhält auf die hier angegebene Art allerdings die Werthe der Excentricitätselemente $x$ und $y$ mit vieler Genauigkeit, allein diese Werthe können
%
\par\clearpage
\SourceLeaf{462}\GaussVSourceFolio{456}{L}{BEOBACHTUNGEN}
\noindent nicht ohne Weiteres dazu dienen, uns zu belehren, ob und wie viel die Läger und Pfannen noch verrückt werden müssen, um den Bedingungen 3 und 6 im 3. Art. Genüge zu leisten, indem diese sich auf den Mittelpunkt des innern Kreises, jene aber auf den Mittelpunkt der Eintheilung beziehen, welche beide etwas verschieden sein können, und an dem in Rede stehenden Instrumente auch wirklich verschieden sind. In der That waren vor den hier angeführten Beobachtungen die betreffenden Berichtigungen mit aller möglichen Sorgfalt ausgeführt.

Die mit $z$ bezeichnete Grösse ist offenbar für jede Nadel unveränderlich, und eine ähnliche Behandlung der Beobachtungen von andern Tagen hat nahe denselben Werth ergeben. Für die drei andern Nadeln habe ich gefunden
\begin{center}
\begin{tabular}{crll}
für Nadel&$2$&$.\quad.\quad.\quad.\quad.\quad.\quad.\quad.$&$+3'\ 18''$\\
&$3$&$.\quad.\quad.\quad.\quad.\quad.\quad.\quad.$&$-1\ 4$\\
&$4$&$.\quad.\quad.\quad.\quad.\quad.\quad.\quad.$&$+1\ 2$
\end{tabular}
\end{center}

Obwohl die Kenntniss dieser Werthe kein besonderes praktisches Interesse hat, so gibt doch ihre Kleinheit ein rühmliches Zeugniss für die von dem ausgezeichneten Künstler auf die Bearbeitung der Nadeln verwandte Sorgfalt.

\Article{11}
Das Mittel der Ablesungen der beiden Spitzen gibt uns die Neigung der diese Spitzen verbindenden geraden Linie oder einer Parallele mit derselben gegen den mit $0$ bezeichneten Diameter des Verticalkreises. Ich stelle diese $16$ Mittel hier paarweise zusammen.
\begin{center}
{\fontsize{9}{11}\selectfont
\begin{tabular}{c|c||c|c}
\multicolumn{4}{c}{\normalsize\itshape Nadelende $B$ Nordpol}\\[2pt]
Azim.&Bez. Nadelfl.&Azim.&Bez. Nadelfl.\\
Kr.&vorne&Kr.&hinten\\\hline
\rule{0pt}{2.7ex}$90^0\ 5'$&$67^0\ 28'\ 45''$&$270^0\ 5'$&$112^0\ 36'\ 23''$\\
$180\ 5$&$89\ 52\ 45$&$0\ 5$&$90\ 12\ 11$\\
$270\ 5$&$112\ 17\ 43$&$90\ 5$&$67\ 45\ 15$\\
$0\ 5$&$89\ 58\ 10$&$180\ 5$&$90\ 11\ 30$\\[5pt]
\multicolumn{4}{c}{\normalsize\itshape Nadelende $A$ Nordpol}\\[2pt]
$90^0\ 5'$&$68^0\ 2'\ 42''$&$270^0\ 5'$&$112^0\ 6'\ 20''$\\
$180\ 5$&$90\ 13\ 34$&$0\ 5$&$89\ 54\ 6$\\
$270\ 5$&$112\ 24\ 57$&$90\ 5$&$67\ 36\ 7$\\
$0\ 5$&$90\ 15\ 8$&$180\ 5$&$89\ 51\ 24$
\end{tabular}}
\end{center}

\par\clearpage
\SourceLeaf{463}\GaussVSourceFolio{457}{R}{DER MAGNETISCHEN INCLINATION IN GÖTTINGEN.}Nebeneinander stehen hier diejenigen Einstellungen, bei welchen in entgegengesetzter Lage des Verticalkreises die Zapfenachse gleiche Lage (gegen die Weltgegenden) hatte. Der Zusammenhang zweier solcher Zahlen $l$ und $l'$ ist ein sehr einfacher, wenn die Läger so berichtigt sind, dass eine gegen die verticale Drehungsachse normale Ebene sie berührt. In dieser Voraussetzung liegt in beiden Einstellungen die Zapfenachse auf einer horizontalen Ebene und der Ruhestand der Nadel ist daher offenbar derselbe, d. i. wenn wir unter $L$ die Neigung der von der obern zur untern Spitze gezogenen geraden Linie gegen denjenigen horizontalen Radius des Kreises verstehen, der jedesmal auf der rechten Seite der gezeichneten Nadelfläche liegt, so wird $L$ in beiden Einstellungen gleiche Werthe haben. Diese Neigung ergibt sich aber
\[
\begin{aligned}
\text{in der ersten Einstellung }&=l-\alpha\\
\text{und in der zweiten }&=180^0-(l'-\alpha)
\end{aligned}
\]
wenn $\alpha$ den Fehler des Nullpunkts (d. i. die Ablesung an demjenigen Kreisradius, der mit der Verticalachse einen rechten Winkel macht) bedeutet. Wir haben also unter obiger Voraussetzung
\[
\alpha=\tfrac{1}{2}(l+l')-90^0,\qquad L=\tfrac{1}{2}(l+180^0-l')
\]

Aus den Beobachtungen vom 23. Sept., wo diese Berichtigung mit Hülfe der im 5. Art. erwähnten Vorrichtung auf das sorgfältigste ausgeführt war, erhalten wir also acht verschiedene Bestimmungen von $\alpha$, nemlich
\begin{center}
\begin{tabular}{r}
$+2'\ 34''$\\
$2\ 28$\\
$1\ 29$\\
$4\ 50$\\
$4\ 31$\\
$3\ 50$\\
$0\ 32$\\
$3\ 16$
\end{tabular}
\end{center}

Die Summe der Quadrate der in Secunden ausgedrückten Abweichungen von dem Mittelwerthe $2'56''$ findet sich $=57214$; wenn man also diese Abweichungen wie ganz zufällige betrachtet, so ergeben sie den mittlern Fehler des
\GaussVSourceGathering{58}
\par\clearpage
\SourceLeaf{464}\GaussVSourceFolio{458}{L}{BEOBACHTUNGEN}
\noindent Resultats aus einem Paar coordinirten Einstellungen $=\BareRoot{\frac{57214}{7}}=90''4$. Man sieht, dass bei diesem Instrumente die Anomalien der Einstellung viel beträchtlicher sind, als die reinen Ablesungsfehler.

\Article{12}
Anders verhält es sich aber, wenn die vorausgesetzte genaue Berichtigung der Läger nicht Statt findet. Nehmen wir an, dass zwar die Ränder derselben in Einer Ebene liegen, aber nicht in einer gegen die Verticalachse normalen, so ist in den beiden Einstellungen diese Ebene auf entgegengesetzte Art gegen die Horizontalebene geneigt. Hier kommt indessen nur die Neigung in dem Sinn der Lagerränder oder parallel mit der Kreisebene in Betracht, indem eine kleine Neigung in der Querrichtung oder in dem Sinn der Nadelachse keinen merklichen Einfluss auf die Ruhestellung der Nadel hat. Es bezeichne nun $L$ diejenige Neigung der Nadel (eben so verstanden wie oben), welche bei dem Aufliegen auf einem vollkommen horizontalen Lager Statt finden würde; $\delta$ die entsprechende Richtungskraft, d. i. den Coëfficienten, in welchen der Sinus einer Ablenkung von der Ruhestellung multiplicirt werden muss, um das Drehungsmoment der die Nadel nach dieser Stellung zurücktreibenden Kraft auszudrücken; endlich sei $L+\beta$ die in der ersten Einstellung auf dem geneigten Lager wirklich Statt findende Neigung. Es lässt sich dann leicht zeigen, dass
\[
\delta\sin\beta=p\rho\sin\gamma
\]
wird, wo $p$ das Gewicht der Nadel, $\rho$ den Halbmesser der Zapfen und $\gamma$ die Neigung des Lagers gegen die Horizontallinie bedeuten, letztere Grösse positiv genommen, wenn das Lager auf der rechten Seite der gezeichneten Nadelfläche niedriger ist. Offenbar muss nun aber in der zweiten Einstellung $-\gamma$ anstatt $\gamma$ gesetzt werden, wodurch $\beta$ in $-\beta$ übergeht, daher in dieser zweiten Einstellung die Neigung der Nadel $L-\beta$ wird. Wir haben also
\[
l-\alpha=L+\beta,\qquad180^0-(l'-\alpha)=L-\beta
\]
und folglich, eben so wie im vorhergehenden Art.
\[
\tfrac{1}{2}(l+180^0-l')=L
\]
hingegen anstatt der andern dortigen Gleichung jetzt
\[
\tfrac{1}{2}(l+l')-90^0=\alpha+\beta
\]

\expandafter\def\csname HistoricalNoteText465\endcsname{Eigentlich ist es die Summe der Trägheitsmomente der Nadel und des Bügels; beide von einander zu scheiden ist theils unthunlich, theils überflüssig, da keine andere Schwingungen als horizontale mit diesem Bügel gebraucht werden.}
\par\clearpage
\SourceLeaf{465}\GaussVSourceFolio{459}{R}{DER MAGNETISCHEN INCLINATION IN GÖTTINGEN.}Liegen aber die Ränder der Achatplatten gar nicht in Einer Ebene, so werden eben diese beiden Formeln auch noch hinlänglich genau gültig bleiben, wenn man nur für $\gamma$ das Mittel der Neigungen der beiden Kanten annimmt, vorausgesetzt, dass der Schwerpunkt der Nadel von den beiden aufliegenden Punkten der Zapfen nahe gleich weit absteht. Genau genommen entsteht zwar noch eine kleine Modification aus dem Umstande, dass dann die gerade Linie, welche die beiden Berührungspunkte der Zapfen und Läger verbindet, in den beiden Einstellungen nicht ganz gleiche Azimuthe hat; der Einfluss dieses Umstandes auf die Stellung der Nadel wird aber auch da, wo er am stärksten ist, nemlich bei Beobachtungen in der gegen den magnetischen Meridian normalen Ebene, wie ganz unmerklich betrachtet werden dürfen.

\Article{13}
Da es nicht uninteressant ist, übersehen zu können, in welchem Verhältnisse bei nicht berichtigtem Zustande der Läger die Neigung derselben auf die Einstellung der Nadel wirkt, so füge ich hier noch das dazu nöthige für die am 23. Sept. gebrauchte Nadel bei. Zu dem Zweck, ihr Trägheitsmoment zu bestimmen, hatte ich schon früher horizontale Schwingungen derselben beobachtet, theils ohne, theils mit Auflegung eines Ringes, dessen eignes Trägheitsmoment sich aus Gewicht und Dimensionen mit hinlänglicher Schärfe berechnen liess. Es war am 21. September
\begin{center}
{\fontsize{9}{11}\selectfont
\begin{tabular}{lrrl}
Schwingungsdauer ohne Ring&$.\quad.\quad.\quad.$&$5''88431$&\\
\hspace{2em}---\quad mit Ring&$.\quad.\quad.\quad.$&$7.32835$&\\
Gewicht des Ringes&$.\quad.\quad.\quad.\quad.\quad.\quad.$&$19.2385$&Gramme\\
Innerer Durchmesser&$.\quad.\quad.\quad.\quad.\quad.\quad.$&$75.525$&Millimeter\\
Äusserer Durchmesser&$.\quad.\quad.\quad.\quad.\quad.$&$79.767$&---
\end{tabular}}
\end{center}

\Needspace{6\baselineskip}
Hieraus folgt, Gramm und Millimeter als Einheit angenommen,
\begin{center}
\begin{tabular}{llr}
Trägheitsmoment des Ringes&$.\quad.\quad.\quad.$&$29019$\\
\hspace{2em}---\quad der Nadel\footnotemark&$.\quad.\quad.\quad.$&$52662$
\end{tabular}
\end{center}
\footnotetext{\csname HistoricalNoteText465\endcsname}

\GaussVSourceGathering{58\textsuperscript{*}}
\par\clearpage
\SourceLeaf{466}\GaussVSourceFolio{460}{L}{BEOBACHTUNGEN}Hieraus verbunden mit den oben Art. 9 angegebenen Schwingungszeiten vom 23. September, und die Länge des einfachen Secundenpendels in Göttingen zu $994.126$ Millimeter angenommen, ergibt sich auf bekannte Weise
\begin{flushleft}
\begin{tabular}{@{}llr@{}}
\multicolumn{3}{@{}l}{horizontale magnetische Richtungskraft}\\
\hspace{.233\linewidth}vor dem Umstreichen&$.\quad.\quad.\quad.$&$1.5556$\\
\hspace{.233\linewidth}nach dem Umstreichen&$.\quad.\quad.\quad.$&$1.5352$
\end{tabular}
\end{flushleft}

Diese Zahlen gelten, genau genommen, zunächst nur für den Platz, wo die Schwingungen beobachtet sind, und schliessen also die daselbst etwa statt findenden localen Einflüsse ein: für den gegenwärtigen Zweck kommt dieser jedenfalls nur geringe Einfluss nicht in Betracht.

Mit Neigung $67^0\ 40'\ 54''$ folgt hieraus ferner
\begin{flushleft}
\begin{tabular}{@{}llr@{}}
\multicolumn{3}{@{}l}{ganze magnetische Richtungskraft,}\\
\hspace{.233\linewidth}vor dem Umstreichen&$.\quad.\quad.\quad.$&$4.0965$\\
\hspace{.233\linewidth}nach dem Umstreichen&$.\quad.\quad.\quad.$&$4.0429$\\
\multicolumn{3}{@{}l}{verticale magnetische Richtungskraft}\\
\hspace{.233\linewidth}vor dem Umstreichen&$.\quad.\quad.\quad.$&$3.7897$\\
\hspace{.233\linewidth}nach dem Umstreichen&$.\quad.\quad.\quad.$&$3.7401$
\end{tabular}
\end{flushleft}

Diese vier Zahlen können, wenn man die kleine Modification, welche die magnetische Richtungskraft der Nadel durch die Excentricität des Schwerpunkts erhält, nicht berücksichtigt, als die Werthe von $\delta$ betrachtet werden, je nachdem die Beobachtung im magnetischen Meridian oder in der dagegen normalen Ebene gemacht ist. Da $\beta$ und $\gamma$ immer klein genug sind, um diese Grössen selbst an die Stelle ihrer Sinus setzen zu können, also
\[
\beta=\frac{p\rho}{\delta}.\gamma
\]
so ergibt sich hieraus, je nachdem die Stärke der Magnetisirung, wie sie vor oder wie sie nach dem Umstreichen war, zum Grunde gelegt wird

\noindent für Beobachtungen im magnetischen Meridian
\[
\beta=1{,}1882\gamma\quad\text{oder}\quad\beta=1{,}2039\gamma
\]
für Beobachtungen in der gegen den magnetischen Meridian normalen Ebene
\[
\beta=1{,}2844\gamma\quad\text{oder}\quad\beta=1{,}3014\gamma
\]

\par\clearpage
\SourceLeaf{467}\GaussVSourceFolio{461}{R}{DER MAGNETISCHEN INCLINATION IN GÖTTINGEN.}Übrigens sind zwar die bisher betrachteten Relationen zwischen den einzelnen Beobachtungsstücken nicht wesentlich, insofern es nur gilt, aus allen die magnetische Inclination abzuleiten: allein sie sind nicht unwichtig für die Prüfung und Befestigung des Resultats, indem das rechte Vertrauen in das Ganze erst aus der klaren Einsicht in die befriedigende Übereinstimmung der Theile erwachsen kann.

\Article{14}
Die Ausbeute der Beobachtungen ist nunmehr auf die acht Werthe von $L$ zurückgeführt, welche erklärt werden können als die Neigungen der von der Südpolspitze der Nadel nach der Nordpolspitze gezogenen geraden Linie gegen den auf der rechten Seite der gezeichneten Nadelfläche liegenden horizontalen Kreisradius im Zustande des Gleichgewichts, insofern die Nadelzapfen auf einer horizontalen Fläche aufliegend gedacht werden, oder, was in statischer Rücksicht offenbar ganz dasselbe ist, insofern die Nadel als nur um die Achsenlinie der Zapfen drehbar angenommen wird. Mit andern Worten, die Werthe von $L$ sind die verbesserten d. i. vom Einfluss des Fehlers des Nullpunkts und der Nichthorizontalität der Läger befreieten Werthe der im 11. Art. unter der Überschrift \textit{Bezeichnete Nadelfläche vorne} aufgeführten Zahlen
\begin{center}
\textit{Werthe von $L$.}\par\smallskip
\begin{tabular}{c|c|c}
Az. Kr.&$B$ Nordpol&$A$ Nordpol\\\hline
$90^0\ 5'$&$67^0\ 26'\ 11''$&$67^0\ 58'\ 11''$\\
$180\ 5$&$89\ 50\ 17$&$90\ 9\ 44$\\
$270\ 5$&$112\ 16\ 14$&$112\ 24\ 25$\\
$0\ 5$&$89\ 53\ 20$&$90\ 11\ 52$
\end{tabular}
\end{center}

Um nun den Zusammenhang der Werthe von $L$ mit den Elementen, von welchen er abhängt, in einer Gleichung auszudrücken, bediene ich mich folgender Bezeichnungen.

$V$\quad Stellung des Azimuthalkreises für die Beobachtung.

$V^0$\quad Stellung des Azimuthalkreises, bei welcher der Verticalkreis im magnetischen Meridian, und die getheilte Seite nach Osten gerichtet ist.

$i$\quad magnetische Inclination.

\par\clearpage
\SourceLeaf{468}\GaussVSourceFolio{462}{L}{BEOBACHTUNGEN}$m$\quad das Product des magnetischen Moments der Nadel in die ganze Intensität der erdmagnetischen Kraft, wobei die Schwere als Einheit der beschleunigenden Kräfte angenommen wird.

$q$\quad das Gewicht der Nadel multiplicirt in die Entfernung des Schwerpunkts von der Zapfenachse.

$c$\quad der spitze Winkel zwischen der die Spitzen der Nadel verbindenden geraden Linie und der magnetischen Achse derselben, positiv, wenn letztere rechts liegt, indem die Nadel mit der gezeichneten Seite nach oben horizontal liegend gedacht wird.

$Q$\quad der Winkel zwischen der geraden Linie von der Südpolspitze der Nadel nach der Nordpolspitze einerseits und der geraden Linie von der Zapfenachse nach dem Schwerpunkt andererseits, so verstanden, dass man von der ersten anfangend bei derselben Lage der Nadel wie für $c$ von der Linken nach der Rechten zählt.

$\delta$\quad die Richtungskraft.

Zerlegt man die erdmagnetische Kraft in einen verticalen und einen horizontalen Theil, so entsteht aus dem erstern das Drehungsmoment, positiv genommen in dem Sinn wachsender $L$,
\[
m\sin i\cos(L+c)
\]
aus dem andern
\[
-m\cos i\cos(V-V^0)\sin(L+c)
\]
Die Schwere hingegen bewirkt das Drehungsmoment
\[
q\cos(L+Q)
\]
Da $L$ die Gleichgewichtstellung ausdrückt, so wird die Summe dieser drei Momente $=0$; woraus wir die Hauptgleichung erhalten
\[
-\sin i\cos(L+c)+\cos i\cos(V-V^0)\sin(L+c)=\frac{q}{m}.\cos(L+Q)
\]
Schreiben wir in der Summe der drei Momente $L+z$ anstatt $L$, so erhalten wir das Drehungsmoment, welches bei einer Ablenkung $z$ von der Gleichgewichtstellung Statt findet; entwickelt man diesen Ausdruck in zwei Theile mit den Factoren $\cos z$ und $\sin z$, so verschwindet der erste vermöge der Hauptgleichung, und der zweite wird in Folge des Begriffs der Richtungskraft $=-\delta\sin z$.
\par\clearpage
\SourceLeaf{469}\GaussVSourceFolio{463}{R}{DER MAGNETISCHEN INCLINATION IN GÖTTINGEN.}
\noindent Wir haben also für $\delta$ die allgemeine Formel
\[
\delta=m\sin i\sin(L+c)+m\cos i\cos(V-V^0)\cos(L+c)+q\sin(L+Q)
\]
Für die drei speciellen Hauptfälle finden wir hieraus:

I.\quad Für $V=V^0$
\[
\begin{aligned}
\sin(L+c-i)&=\frac{q}{m}\cos(L+Q)\\
\delta&=m\cos(L+c-i)+q\sin(L+Q)\\
&=\frac{m\cos(Q+i-c)}{\cos(L+Q)}=\frac{q\cos(Q+i-c)}{\sin(L+c-i)}
\end{aligned}
\]

II.\quad Für $V=V^0+180^0$
\[
\begin{aligned}
\sin(L+c+i)&=-\frac{q}{m}\cos(L+Q)\\
\delta&=-m\cos(L+c+i)+q\sin(L+Q)\\
&=-\frac{m\cos(Q-c-i)}{\cos(L+Q)}=\frac{q\cos(Q-c-i)}{\sin(L+c+i)}
\end{aligned}
\]

III.\quad Übereinstimmend für $V=V^0+90^0$ und $V=V^0+270^0$
\[
\begin{aligned}
\sin i\cos(L+c)&=-\frac{q}{m}\cos(L+Q)\\
\delta&=m\sin i\sin(L+c)+q\sin(L+Q)\\
&=-\frac{m\sin i\sin(Q-c)}{\cos(L+Q)}=\frac{q\sin(Q-c)}{\cos(L+c)}
\end{aligned}
\]

Unser Beispiel gibt für die beiden letzten Fälle anstatt gleicher Werthe von $L$ Ungleichheiten von resp. $3'\ 3''$ und $2'\ 8''$, welche theils in den zufälligen Beobachtungsfehlern, theils in der Conspiration mehrerer Umstände ihren Grund haben: in einer kleinen Unsicherheit der anfänglichen magnetischen Orientirung; in der Veränderlichkeit der magnetischen Declination und also des Werthes von $V^0$ im Laufe der Beobachtungen; in einer kleinen Excentricität des Horizontalkreises, welche in Ermangelung einer doppelten Ablesung nicht controllirt werden kann; endlich darin, dass die Rechtwinkligkeit der Zapfenachse gegen die Kreisebene durch die Auflegung vermittelst der Pfannen nur auf eine unvollkommene Art erhalten werden kann. Alle diese Umstände werden, so viel thunlich, unschädlich gemacht, indem man aus beiden Einstellungen die Mittel nimmt, also

\par\clearpage
\SourceLeaf{470}\GaussVSourceFolio{464}{L}{BEOBACHTUNGEN}
\begin{center}
\begin{tabular}{llr}
für $B$ Nordpol&$.\quad.\quad.\quad.\quad.$&$L=89^0\ 51'\ 49''$\\
für $A$ Nordpol&$.\quad.\quad.\quad.\quad.$&$L=90\ 10\ 48$
\end{tabular}
\end{center}
setzt. Indessen wird man dieser Umstände wegen immer dem Resultate für die Einstellung bei einer gegen den magnetischen Meridian normalen Lage eine etwas geringere Zuverlässigkeit beilegen müssen, als bei den Lagen im Meridian selbst, wo der Einfluss jener Ursachen als unmerklich betrachtet werden kann.

\Article{15}
Die aus den $32$ ursprünglichen Zahlen uns übrig gebliebenen sechs mögen fortan auf folgende Art bezeichnet werden:
\begin{center}
\begin{tabular}{l|l}
\multicolumn{1}{c|}{Werthe von $L$}&\multicolumn{1}{c}{für $V-V^0=$}\\\hline
$f,\ f'$&$0$\\
$180^0-g,\ 180^0-g'$&$180^0$\\
$h,\ h'$&$90^0$ und $270^0$
\end{tabular}
\end{center}
wo die nicht accentuirten Zeichen sich auf $B$ Nordpol, die accentuirten auf $A$ Nordpol beziehen sollen. Offenbar sind so $f,f',g,g'$ für die Stellungen im magnetischen Meridian die Neigungen der von der Südpolspitze der Nadel nach der Nordpolspitze gezogenen geraden Linie sämmtlich unter der nordlichen Horizontallinie, und zwar die beiden ersten für die Stellung, wo die gezeichnete Nadelfläche nach Osten gekehrt ist, die beiden andern für die entgegengesetzte; $h,h'$ hingegen sind, für die Stellungen in der gegen den magnetischen Meridian normalen Ebene, die Neigungen derselben geraden Linie gegen die östliche oder westliche Horizontallinie, je nachdem die gezeichnete Nadelfläche nach Süden oder nach Norden gekehrt ist.

Was die Elemente betrifft, von welchen diese sechs Grössen abhängen, so ist $q$ ganz constant, und $i$ muss für alle als gleich angenommen werden, insofern wir die im Laufe der Beobachtungen etwa Statt habenden kleinen Schwankungen doch nicht berücksichtigen können; $Q,m,c$ hingegen ändern nach dem Umstreichen ihre Werthe, und zwar $Q$ genau um $180^0$, $m$ und $c$ aber so, dass weiter kein bestimmter Zusammenhang mit den frühern Statt findet, als dass wir wenn zum Umkehren der Pole eine gleichförmige \mbox{Streichmanipulation und kräf-}
\par\clearpage
\SourceLeaf{471}\GaussVSourceFolio{465}{R}{DER MAGNETISCHEN INCLINATION IN GÖTTINGEN.}
\noindent tige Streichstäbe angewandt werden, versichert sein dürfen, dass der Unterschied und für $c$ auch die absoluten Werthe nicht sehr beträchtlich sein können. Indem ich nun fortan die nicht accentuirten Zeichen $Q,m,c$ die bestimmten für die Beobachtungen mit $B$ Nordpol geltenden Werthe bedeuten, und für die Beobachtung mit $A$ Nordpol, $Q+180^0,m',c'$ an ihre Stelle treten lasse, verwandeln sich die allgemeinen Gleichungen des vorhergehenden Art. in folgende sechs:
\[
\begin{array}{lll}
\sin(f+c-i)=\frac{q}{m}\cos(f+Q)&.\ .\ .\ .\ .\ .\ .&(1)\\[4pt]
\sin(g-c-i)=\frac{q}{m}\cos(g-Q)&.\ .\ .\ .\ .\ .\ .&(2)\\[4pt]
\sin i\cos(h+c)=-\frac{q}{m}\cos(h+Q)&\phantom{.}\ .\ .\ .\ .\ .\ .&(3)\\[4pt]
\sin(f'+c'-i)=-\frac{q}{m'}\cos(f'+Q)&\phantom{.}\ .\ .\ .\ .\ .\ .&(4)\\[4pt]
\sin(g'-c'-i)=-\frac{q}{m'}\cos(g'-Q)&\phantom{.}\ .\ .\ .\ .\ .\ .&(5)\\[4pt]
\sin i\cos(h'+c')=\frac{q}{m'}\cos(h'+Q)&.\ .\ .\ .\ .\ .\ .\ .&(6)
\end{array}
\]

\Article{16}
Theoretisch betrachtet reichen diese sechs Gleichungen hin, um die sechs unbekannten Grössen $c,c',\frac{q}{m},\frac{q}{m'},Q,i$ zu bestimmen, und es mag der Auflösung dieser Aufgabe ein Platz hier vergönnt sein, obgleich sie gar keinen praktischen Werth hat, da der enorme Einfluss der unvermeidlichen Beobachtungsfehler auf die Endresultate dieses Verfahren ganz unbrauchbar macht.

Multiplicirt man die Gleichungen $1,2,3$ resp. mit
\[
\sin(g+h),\quad\sin(f-h),\quad\sin(f+g)
\]
und addirt, so erhält man nach einigen leichten Reductionen
\[
\sin(f+c).\sin(g+h)=\sin(g-c).\sin(h-f)
\]
woraus sich $c$ leicht bestimmen lässt, am bequemsten vermittelst der Formel
\[
\operatorname{tang}(c+\tfrac{1}{2}f-\tfrac{1}{2}g)=-\operatorname{tang}\tfrac{1}{2}(f+g)^2.\operatorname{cotang}(h-\tfrac{1}{2}f+\tfrac{1}{2}g)
\]
Auf ähnliche Art erhält man aus den Gleichungen $4,5,6$
\[
\operatorname{tang}(c'+\tfrac{1}{2}f'-\tfrac{1}{2}g')=-\operatorname{tang}\tfrac{1}{2}(f'+g')^2.\operatorname{cotang}(h'-\tfrac{1}{2}f'+\tfrac{1}{2}g')
\]
\GaussVSourceGathering{59}
%
\par\clearpage
\SourceLeaf{472}\GaussVSourceFolio{466}{L}{BEOBACHTUNGEN}
\noindent Die Zahlen unsers Beispiels sind
\[
\begin{array}{ll}
f=67^0\ 26'\ 11''&f'=67^0\ 58'\ 11''\\
g=67\ 43\ 46&g'=67\ 35\ 35\\
h=89\ 51\ 49&h'=90\ 10\ 48
\end{array}
\]
woraus nach obigen Formeln folgt
\[
c=+12'\ 21''\qquad c'=-14'\ 18''
\]
Werthe, deren Grösse schon fast die Wahrscheinlichkeit überschreitet, und deren geringe Zuverlässigkeit sichtbar wird, wenn man den Einfluss entwickelt, welchen kleine Fehler in den ihnen zum Grunde liegenden Zahlen auf sie haben. Man kann der dazu dienenden Differentialformel mehrere Formen geben; eine derselben ist folgende:
\[
\begin{aligned}
\mathrm{d}c={}&-\frac{\sin(g-c).\sin(h+c)}{\sin(h-f).\sin(f+g)}\mathrm{d}f\\
&+\frac{\sin(f+c).\sin(h+c)}{\sin(g+h).\sin(f+g)}.\mathrm{d}g
+\frac{\sin(f+c).\sin(g-c)}{\sin(h-f).\sin(h+g)}.\mathrm{d}h
\end{aligned}
\]
Für $\mathrm{d}c'$ gilt dieselbe Formel, wenn man nur $f,g,h$ mit $f',g',h'$ vertauscht. Auf unsere Rechnung angewandt, ergeben sie
\[
\begin{aligned}
\mathrm{d}c&=-3{,}435\mathrm{d}f+3{,}441\mathrm{d}g+5{,}876\mathrm{d}h\\
\mathrm{d}c'&=-3{,}499\mathrm{d}f'+3{,}494\mathrm{d}g'+5{,}993\mathrm{d}h'
\end{aligned}
\]
Erwägt man also, dass die Werthe von $h$ und $h'$ selbst nur eine geringere Zuverlässigkeit haben und füglich Fehler von einer oder ein Paar Minuten einschliessen können, so erhellt, dass die gefundenen Werthe von $c$ und $c'$ kein Vertrauen verdienen

Der Vollständigkeit wegen lasse ich hier noch die Art, wie die übrigen unbekannten Grössen gefunden werden können, folgen.

Aus der Verbindung der Gleichungen $(1)$ und $(2)$ folgt
\[
\cos i=-\frac{q}{m}.\frac{\sin(f+g)\sin(Q-c)}{\sin(2c+f-g)}\quad.\ .\ .\ .\ .\ .\ .\quad(7)
\]
und also unter Zuziehung von Gleichung $(3)$
\[
\operatorname{tang}i=\frac{\sin(2c+f-g)}{\sin(f+g).\cos(h+c)}.\frac{\cos(Q+h)}{\sin(Q-c)}
\]
Auf ganz ähnliche Weise geben die Gleichungen $4$---$6$
\expandafter\def\csname HistoricalNoteText473\endcsname{Alle in diesem Aufsatze vorkommenden Berechnungen sind zwar mit grösster Schärfe geführt, aber beim Abdruck die Bruchtheile der Secunden weggelassen. Wer also mit den abgekürzten Zwischenzahlen weiter rechnet, wird zuweilen etwas abweichende Resultate finden.}
\par\clearpage
\SourceLeaf{473}\GaussVSourceFolio{467}{R}{DER MAGNETISCHEN INCLINATION IN GÖTTINGEN.}
\[
\operatorname{tang}i=\frac{\sin(2c'+f'-g')}{\sin(f'+g').\cos(h'+c')}.\frac{\cos(Q+h')}{\sin(Q-c')}
\]
Es wird folglich, wenn man zur Abkürzung
\[
\frac{\sin(2c'+f'-g').\sin(f+g).\cos(h+c)}{\sin(2c+f-g).\sin(f'+g').\cos(h'+c')}=k
\]
schreibt,
\[
\cos(Q+h).\sin(Q-c')=k\cos(Q+h').\sin(Q-c)
\]
Diese Gleichung nimmt, wenn man
\[
\begin{aligned}
\cos(h-c')-k\cos(h'-c)&=A\sin B\\
\sin(h-c')-k\sin(h'-c)&=A\cos B\\
\frac{\sin(h+c')-k\sin(h'+c)}{A}&=C
\end{aligned}
\]
setzt, die einfache Form an
\[
\cos(2Q-B)=C
\]
wodurch $Q$ bestimmt wird; sodann findet sich $i$ aus einer der beiden Gleichungen für $\operatorname{tang}i$; endlich $\frac{q}{m}$ und $\frac{q}{m'}$ aus $(1)$ oder $(2)$ und aus $(4)$ oder $(5)$. Über diese Rechnungen ist noch folgendes zu bemerken.

I.\quad Um die numerische Rechnung nach obigen Formeln mit Schärfe führen zu können, müssen $c$ und $c'$ mit viel mehr Genauigkeit berechnet sein, als ihre absolute Unzuverlässigkeit an sich verdient; im entgegengesetzten Falle würde die doppelte Bestimmung für $i,\frac{q}{m},\frac{q}{m'}$ geringe Übereinstimmung geben\HistoricalNote{473}. Es lassen sich übrigens für jene Formeln andere diesem Übelstande nicht unterworfene, aber etwas weniger einfache substituiren, die ich mit Übergehung der nicht schweren Ableitung hieher setze.
\[
\begin{aligned}
\operatorname{tang}i&=-\frac{2\sin(f+c).\sin(g-c)}{\sin(f+g).\sin(h+c)}.\frac{\cos(Q+h)}{\sin(Q-c)}\\
&=-\frac{2\sin(f'+c').\sin(g'-c')}{\sin(f'+g').\sin(h'+c')}.\frac{\cos(Q+h')}{\sin(Q-c')}
\end{aligned}
\]
\[
k=\frac{\sin(f+g).\sin(f'+c').\sin(g'-c').\sin(h+c)}{\sin(f'+g').\sin(f+c).\sin(g-c).\sin(h'+c')}
\]

\par\GaussVSourceGathering{59\textsuperscript{*}}
\par\clearpage
\SourceLeaf{474}\GaussVSourceFolio{468}{L}{BEOBACHTUNGEN}
II.\quad Die Gleichung $\cos(2Q-B)=C$ hat, den speciellen Fall wo $C=\pm1$ ist ausgenommen, immer vier verschiedene Auflösungen oder zwischen $0$ und $360^0$ liegende Werthe von $Q$, welche paarweise um $180^0$ verschieden sind. Solche zwei Werthe von $Q$ gehören zu einerlei Werth von $i$, aber zu entgegengesetzten sonst gleichen Werthen von $\frac{q}{m},\frac{q}{m'}$: da nun letztere Grössen ihrer Natur nach positiv sein müssen, so fällt dadurch in jedem Paare ein Werth von $Q$ von selbst weg. Gibt aber ein Werth von $Q$ die Zeichen von $\frac{q}{m},\frac{q}{m'}$ unter sich entgegengesetzt, so ist offenbar das ganze Paar zu verwerfen, und wenn dasselbe bei beiden Paaren Statt finden sollte, so ist daraus weiter nichts zu schliessen, als dass die Beobachtungsfehler die Combination der Gleichungen $1$---$6$ zur Bestimmung der unbekannten Grössen ganz untauglich machen. In unserm Beispiele gibt die Rechnung folgende zwei Systeme von Werthen:
\begin{center}Erstes System\end{center}
\[
\begin{aligned}
Q&=\left\{\begin{array}{rrr}12^0&44'&41''\\192&44&41\end{array}\right.\\
i&=\phantom{\{}\begin{array}{rrr}67&41&33\end{array}\\
\frac{q}{m}&=\mp0.0051395\\
\frac{q}{m'}&=\mp0.0042073
\end{aligned}
\]
\begin{center}Zweites System\end{center}
\[
\begin{aligned}
Q&=\left\{\begin{array}{rrr}179^0&57'&42''\\359&57&42\end{array}\right.\\
i&=\phantom{\{}\begin{array}{rrr}60&2&11\end{array}\\
\frac{q}{m}&=\mp0.3443905\\
\frac{q}{m'}&=\pm0.3563855
\end{aligned}
\]

Hier ist offenbar das zweite System ganz, und im erstern der obere Werth von $Q$ zu verwerfen, also der Werth $Q=192^0\ 44'\ 41''$ allein zulässig. Dass aber damit ein recht guter Werth von $i$ verbunden, und dass die schon sehr starke Abweichung des Verhältnisses der Werthe von $\frac{q}{m}$ und $\frac{q}{m'}$, von dem Verhältnisse der Quadrate der Schwingungszeiten (Art.\ 9), denen jene proportional sein sollten, nicht noch viel grösser ist, hat man bloss einer zufälligen Compensation der Beobachtungsfehler zuzuschreiben. In der That bringt schon die blosse Vergrösserung des Werthes von $h'$ um Eine Minute \mbox{(bei unveränderten Werthen}
\par\clearpage
\SourceLeaf{475}\GaussVSourceFolio{469}{R}{DER MAGNETISCHEN INCLINATION IN GÖTTINGEN.}
\noindent der fünf übrigen Grössen $f,g,h,f',g'$) ganz untaugliche Resultate hervor, indem die nach obiger Methode geführte Rechnung zwei Systeme von Auflösungen ergibt, in welchen die Neigung resp.\ $68^0\ 17'\ 40''$ und $66^0\ 23'\ 12''$ wird, während in beiden Systemen die Werthe von $\frac{q}{m},\frac{q}{m'}$ entgegengesetzte Zeichen erhalten, ein schlagender Beweis, dass die Rechnung nicht auf solche Combinationen gegründet werden darf.

\Article{17}
Lassen wir nun aber die Beobachtungen in der gegen dem magnetischen Meridian rechtwinkligen Ebene fahren, so müssen diese entweder durch andere Data ersetzt werden, oder man muss gewisse willkürliche Voraussetzungen, die nicht strenge richtig sind, zum Grunde legen, und sich mit dem Grade von Genauigkeit begnügen, welchen man auf diese Weise den Resultaten verschaffen kann. Bei meinen Beobachtungen ist durchgängig ein neues Datum aus den vor und nach dem Umkehren der Pole bestimmten Schwingungszeiten zu entnehmen, deren Quadrate als den Grössen $\frac{q}{m},\frac{q}{m'}$ proportional betrachtet werden können. Derselbe Apparat, mit welchem diese Schwingungszeiten beobachtet werden, kann zwar auch zu einer unmittelbaren Bestimmung der Grössen $c$ und $c'$ dienen, wenn man bei zwei Einlegungen der Nadel in den Bügel (die gezeichnete Seite einmal oben, das andere mal unten) die Stellung der Spitzen gegen den Gradbogen beobachtet, und von den etwaigen Declinationsänderungen vermittelst gleichzeitiger Beobachtungen am Unifilar-Magnetometer Rechnung trägt. Allein jener Apparat verträgt keine so scharfen Ablesungen, als zu \textit{dieser} Anwendung (für welche er nicht bestimmt ist) erforderlich sein würden. Wäre aber ein solcher Apparat viel genauer getheilt, für eine unverrückbare Aufstellung gesorgt, und geschähe etwa die Ablesung mit Mikroskopen, so würde es allerdings möglich sein, $c$ und $c'$ mit aller nur zu wünschenden Schärfe direct zu bestimmen, und wir hätten dann sogar ein Datum mehr als nöthig, so dass durch eine angemessene Ausgleichung die Genauigkeit des Resultats noch erhöhet werden könnte.

Ich ersetze sonach einstweilen das fehlende Datum durch die Voraussetzung, dass die magnetische Achse der Nadel durch die Umkehrung der Pole nicht verändert ist, oder dass $c'=c$. Diese Voraussetzung haben alle Beobachter gemacht, welche die Inclination durch eine strengere Rechnung, als nach der sonst allgemein gebräuchlichen Formel $i=\frac14(f+g+f'+g')$ \mbox{zu bestimmen versucht}
\par\clearpage
\SourceLeaf{476}\GaussVSourceFolio{470}{L}{BEOBACHTUNGEN}
\noindent haben, und man hat allerdings Grund anzunehmen, dass sie nicht leicht \textit{viel} fehlen wird, wenn man das Streichen immer mit grosser Sorgfalt, mit einerlei Streichstäben, und bei einerlei Lage der Nadel in einem zweckmässig construirten Troge ausführt. Inzwischen zeigen meine eignen Erfahrungen, dass trotz dieser Vorsicht doch nicht unbedeutende Ungleichheiten in der Lage der magnetischen Achse der Nadel vorkommen können, und auch in den Angaben anderer Beobachter erkennt man oft sichere Spuren davon. (So geben z.\ B.\ \textsc{Ermans} Beobachtungen vom 13.\ Oct.\ 1829, nach seinen eignen Grundsätzen behandelt, die Abweichung der magnetischen Achse an der einen Nadel $36'\ 24''$, während sie zu andern Zeiten sehr klein gewesen zu sein scheint). Glücklicherweise kann übrigens selbst eine beträchtliche Unrichtigkeit bei jener Voraussetzung, unter solchen Umständen wie hier Statt finden, nur einen sehr geringen Einfluss auf das Resultat haben.

\Article{18}
Nach dieser Grundlage ergibt sich die Auflösung der Aufgabe auf folgende Art. Mit der schon oben gebrauchten Gleichung $(7)$
\[
\frac{\cos i.\sin(2c+f-g)}{\sin(f+g)}=-\frac{q}{m}.\sin(Q-c)
\]
verbinde ich die auf ähnliche Art aus $(4)$ und $(5)$ folgende, indem ich darin $c$ anstatt $c'$, und $\frac{\lambda q}{m}$ anstatt $\frac{q}{m'}$ schreibe,
\[
\frac{\cos i.\sin(2c+f'-g')}{\sin(f'+g')}=-\frac{\lambda q}{m}.\sin(Q-c)\quad.\ .\ .\ .\ .\ .\quad(8)
\]
also
\[
\lambda\sin(f'+g')\sin(2c+f-g)=\sin(f+g).\sin(2c+f'-g')
\]
wodurch $c$ bestimmt wird, am besten vermittelst der Formel $(9)$
\[
\operatorname{tang}(2c-\tfrac12(g+g'-f-f'))=\frac{\lambda\sin(f+g)-\sin(f'+g')}{\lambda\sin(f+g)+\sin(f'+g')}.\operatorname{tang}(f-g-f'+g')
\]

Es folgt ferner aus $(1)$ und $(2)$
\[
2\cos i.\sin(f+c)\sin(g-c)-\sin i.\sin(f+g)=\frac{q}{m}.\cos(Q-c)
\]
also, durch Verbindung mit $(7)$
\[
\operatorname{cotang}(Q-c)=\frac{\sin(f+g)}{\sin(2c+f-g)}.\operatorname{tang}i-\frac{2\sin(f+c).\sin(g-c)}{\sin(2c+f-g)}
\]
\par\clearpage
\SourceLeaf{477}\GaussVSourceFolio{471}{R}{DER MAGNETISCHEN INCLINATION IN GÖTTINGEN.}
\noindent Auf ähnliche Weise wird aus $(4)$, $(5)$ und $(8)$ abgeleitet
\[
\operatorname{cotang}(Q-c)=\frac{\sin(f'+g')}{\sin(2c+f'-g')}.\operatorname{tang}i-\frac{2\sin(f'+c).\sin(g'-c)}{\sin(2c+f'-g')}
\]
Schreibt man zur Abkürzung
\[
\begin{array}{ll}
\operatorname{cotang}(f+c)=F&\operatorname{cotang}(f'+c)=F'\\
\operatorname{cotang}(g-c)=G&\operatorname{cotang}(g'-c)=G'
\end{array}
\]
so erhalten diese beiden Gleichungen die Form
\[
\begin{aligned}
\operatorname{cotang}(Q-c)&=\frac{G+F}{G-F}.\operatorname{tang}i-\frac{2}{G-F}\\
\operatorname{cotang}(Q-c)&=\frac{G'+F'}{G'-F'}.\operatorname{tang}i-\frac{2}{G'-F'}
\end{aligned}
\]
woraus endlich sich ergibt
\[
\begin{aligned}
\operatorname{tang}i&=\frac{G'-F'-G+F}{G'F-GF'}\\
\operatorname{cotang}(Q-c)&=\frac{G'+F'-G-F}{G'F-GF'}
\end{aligned}
\]
Nachdem $i$ und $Q$ gefunden sind, kann man $\frac{m}{q}$ aus irgend einer der Gleichungen $1,2,4,5,7,8$ bestimmen.

In unserm Beispiele haben wir
\[
\lambda=\left(\frac{5{,}87416}{5{,}83555}\right)^2
\]
und die weitere Rechnung ergibt
\[
\begin{array}{rl}
c=&-0^0\ 1'\ 13''\\
i=&67\ 40\ 54\\
Q-c=&145\ 17\ 10\\
Q=&145\ 15\ 57\\
\dfrac{q}{m}=&0.0055111\\[4pt]
\dfrac{q}{m'}=&0.0055843
\end{array}
\]
Die nach diesen Elementen \textit{berechneten} Werthe von $h,h'$ finden sich
\[
\begin{array}{rl}
h=&89^0\ 49'\ 30''\\
h'=&90\ 12\ 59
\end{array}
\]
von welchen mithin die beobachteten um $+2'\ 19''$ und $-2'\ 11''$ abweichen.

\par\clearpage
\SourceLeaf{478}\GaussVSourceFolio{472}{L}{BEOBACHTUNGEN}
\Article{19}
In Ermangelung einer directen Bestimmung des Verhältnisses von $\frac{q}{m},\frac{q}{m'}$ ist man genöthigt, anstatt Einer willkürlichen Voraussetzung zwei zu machen. Folgende zwei Arten sind bei den Beobachtern zur Anwendung gekommen.

I.\quad Man nimmt an, dass zugleich $c=0$ und $c'=0$, wonach wir für $i$ die Formel haben
\[
\operatorname{tang}i=\frac{\operatorname{cotg}g'-\operatorname{cotg}f'-\operatorname{cotg}g+\operatorname{cotg}f}{\operatorname{cotg}g'\operatorname{cotg}f-\operatorname{cotg}f'\operatorname{cotg}g}
\]
Es ist dies das gewöhnliche Verfahren, wenn man nach \textsc{Mayers} Vorgang die Nadel vorsätzlich mit einem kleinen Seitengewicht belastet hat. Da man auf diese Weise Einstellungen der Nadel an ganz andern Stellen des Limbus erhält, als ohne Belastung, so gewinnt man, wenn keine bedeutend abweichende Resultate sich ergeben, einige Beruhigung darüber, dass der Limbus keine selbstmagnetische Theile enthalte. Es ist übrigens rathsam, sich auf mässige Belastung zu beschränken, weil im entgegengesetzten Falle die Beobachtungsfehler einen ungebührlich vergrösserten Einfluss auf das Resultat erhalten, und auch von den vernachlässigten $c,c'$ eine merklich nachtheilige Wirkung zurückbleiben würde.

II.\quad Man setzt voraus, dass $m=m'$ und $c=c'$. Man sieht, dass dies nur ein specieller Fall von dem im vorhergehenden Art.\ abgehandelten ist, und kann also die dortigen Formeln ohne weiteres anwenden, indem man $\lambda=1$ setzt. Die Formel $(9)$ für $c$ nimmt dann eine noch etwas einfachere Gestalt an, nemlich
\[
\operatorname{tang}(2c-\tfrac12(g+g'-f-f'))=\frac{\operatorname{tang}\frac12(f+g-f'-g').\operatorname{tang}\frac12(f-g-f'+g')}{\operatorname{tang}\frac12(f+g+f'+g')}
\]
Für den Fall, dass man $c$ nicht mit verlangt, sondern bloss $i$ bestimmen will, findet sich eine elegante Rechnungsvorschrift in \textsc{Ermans} Reise, 2.\ Abtheilung 2.\ Band, S.\ 22.

\Article{20}
Die bisher entwickelten Relationen der Beobachtungen zu der Inclination und den übrigen Elementen sind allgemein gültig, möge die Abweichung des Schwerpunkts von der Zapfenachse gross oder klein sein. Der letztere Fall wird aber immer Statt finden bei Nadeln, die von einem tüchtigen Künstler herrühren, so lange sie nicht durch fremde Ursachen (z.\ B.\ Rostflecken, Abschleifen, Herausnehmen der Zapfen oder vorsätzlich angebrachte Zusatzgewichte) verän-
\par\clearpage
\SourceLeaf{479}\GaussVSourceFolio{473}{R}{DER MAGNETISCHEN INCLINATION IN GÖTTINGEN.}
\noindent dert werden, und dann verstatten die Formeln eine höchst wesentliche Vereinfachung. So lange $\frac{q}{m}$ oder $\frac{q}{m'}$ den Werth $0.03$ nicht überschreitet, kann der Unterschied zwischen den Sinussen von $f+c-i,\ g-c-i,\ f'+c'-i,\ g'-c'-i$ und den Bögen selbst noch nicht den Betrag einer Secunde erreichen, und man wird also in Betracht des mässigen Grades von Genauigkeit, welchen Beobachtungen mit dem Inclinatorium verstatten, die Vertauschung des Bogens und Sinus selbst noch bei bedeutend grössern Werthen von $\frac{q}{m},\frac{q}{m'}$ ohne Bedenken sich erlauben dürfen. Bei den vier Nadeln des \textsc{Robinson}schen Inclinatoriums liegen die Werthe in noch viel engern Grenzen, und ich werde daher die hier mitzutheilenden Beobachtungen nach einem solchen abgekürzten Verfahren behandeln, vorher aber demselben das bisher betrachtete Beispiel unterwerfen.

\Article{21}
Wenn wir zur Abkürzung
\[
\begin{aligned}
\frac{206265''q\cos Q}{m}&=t\\
\frac{206265''q\sin Q}{m}&=u
\end{aligned}
\]
setzen, so nehmen unter der Voraussetzung, dass
\[
f+c-i,\quad g-c-i,\quad f'+c'-i,\quad g'-c'-i
\]
klein genug sind, um mit ihren Sinussen vertauscht werden zu können, die Gleichungen $1,2,4,5$ des 15.\ Art.\ folgende Gestalt an:
\[
\begin{aligned}
i&=f+c-t\cos f+u\sin f\\
i&=g-c-t\cos g-u\sin g\\
i&=f'+c'+\lambda t\cos f'-\lambda u\sin f'\\
i&=g'-c'+\lambda t\cos g'+\lambda u\sin g'
\end{aligned}
\]
Die fünf unbekannten Grössen $i,c,c',t,u$ lassen sich nun zwar nicht durch vier Gleichungen bestimmen, aber wohl durch Eine unbestimmt bleibende Grösse ausdrücken, und wählt man dazu $c'-c$, so erkennt man auf diese Weise auf das Klarste, in welchem Maasse man befugt ist, sie zu vernachlässigen. Die Elimination selbst führt man in jedem einzelnen Falle am bequemsten erst nach der Substitution der Zahlwerthe der Beobachtungsdata aus.

\par\GaussVSourceGathering{60}
\par\clearpage
\SourceLeaf{480}\GaussVSourceFolio{474}{L}{BEOBACHTUNGEN}
In unserm Beispiele werden die vier Gleichungen
\[
\begin{aligned}
i&=67^0\ 26'\ 11''+c-0{,}3837t+0{,}9234u\\
i&=67\ 43\ 46-c-0{,}3790t-0{,}9254u\\
i&=67\ 58\ 11+c'+0{,}3801t-0{,}9393u\\
i&=67\ 35\ 35-c'+0{,}3862t+0{,}9368u
\end{aligned}
\]
woraus man durch Elimination findet
\[
\begin{aligned}
i&=67^0\ 41'\ 54''-0{,}0006(c'-c)\\
t&=-934+0{,}0002(c'-c)\\
u&=+648+0{,}5369(c'-c)\\
\tfrac12(c'+c)&=-73+0{,}0037(c'-c)
\end{aligned}
\]

Man erkennt daraus, dass die willkürliche Voraussetzung der Gleichheit von $c$ und $c'$ zwar eine sichere Bestimmung von $u$ unthunlich macht, aber auf die Werthe von $i$ und $t$ keinen merklichen, und selbst auf die Bestimmung des Mittelwerths von $c$ und $c'$ nur einen geringen Einfluss hat.

Das Mittel aus den vier Gleichungen ist
\[
i=67^0\ 40'\ 56''+0{,}0009t-0{,}0011u
\]
wo der absolute Theil das einfache Mittel aus $f,g,f',g'$ ist, und füglich ohne weiteres für die Inclination hätte angenommen werden können. Dies ist in der That das gewöhnliche Verfahren, welches auch immer in denjenigen Fällen unbedenklich ist, wo die Werthe von $f,g,f',g'$ keine grossen Ungleichheiten darbieten.

\Article{22}
Ehe ich das bisher behandelte Beispiel verlasse, will ich noch bemerken, dass die Gleichungen $3$ und $6$ eine ganz ähnliche Abkürzung verstatten, wie die andern. Man kann nemlich setzen
\[
\begin{aligned}
c&=90^0-h+\frac{\cos h}{\sin i}.t-\frac{\sin h}{\sin i}.u\\
c'&=90^0-h'-\frac{\lambda\cos h'}{\sin i}.t+\frac{\lambda\sin h'}{\sin i}.u
\end{aligned}
\]
Bei der numerischen Berechnung kann hier unbedenklich für $i$ der Werth
\par\clearpage
\SourceLeaf{481}\GaussVSourceFolio{475}{R}{DER MAGNETISCHEN INCLINATION IN GÖTTINGEN.}
\noindent $\frac14(f+g+f'+g')$ substituirt werden, wonach in unserm Beispiele diese Gleichungen sich so stellen:
\[
\begin{aligned}
c&=+491''+0{,}0026t-1{,}0810u\\
c'&=-648+0{,}0034t+1{,}0953u
\end{aligned}
\]
Da die Werthe von $h$ und $h'$ auf doppelt so vielen Einstellungen beruhen, als die Werthe von $f,g,f',g'$, so würde man, wenn es nur auf die Anzahl der Einstellungen ankäme, jeder dieser Gleichungen das Gewicht $2\sin i^2$ beilegen müssen, das Gewicht jeder der vier Gleichungen des vorhergehenden Art.\ $=1$ gesetzt: allein aus den oben (Art.\ 14) angeführten Gründen haben die Bestimmungen von $h,h'$ eine bedeutend geringere Zuverlässigkeit, und es mag daher zur Vereinfachung der Rechnung das Gewicht aller sechs Gleichungen gleich angenommen werden. Wenn man auf diese Weise aus denselben die fünf unbekannten Grössen nach der Methode der kleinsten Quadrate berechnet, so findet sich
\[
\begin{array}{rl}
i=&67^0\ 40'\ 55''\\
t=&-934\\
u=&-211\\
c=&+719\\
c'=&-880
\end{array}
\]
durch welche Werthe den sämmtlichen Gleichungen bis auf $1''$ und $2''$ Genüge geschieht, ein Grad von Übereinstimmung, der freilich nur als zufällig betrachtet werden muss, da die Data viel grössere Unzuverlässigkeit einschliessen. Die Werthe von $u,c,c'$ verdienen auch kein Vertrauen, da überhaupt bei so grossen Inclinationen wie in unsern Gegenden, die Data zu einer nur einigermassen zuverlässigen Scheidung jener Grössen gar nicht geeignet sind.

\Article{23}
Nach dieser Musterung der verschiedenen Rechnungsmethoden gehe ich zu dem Hauptgegenstande über, und stelle zuerst die auf die im 8.\ Art.\ beschriebene Art angestellten Beobachtungen tabellarisch zusammen. Ich führe hier nur die mit $f,g,f',g'$ bezeichneten Grössen auf, mit Weglassung der partiellen Resultate, aus welchen sie auf die in den Artt.\ $11$---$13$ angegebene Art abgeleitet sind, theils des Raumes wegen, theils weil die Elemente, womit sie zusammenhängen,
\par\GaussVSourceGathering{60\textsuperscript{*}}
%
\par\clearpage
\SourceLeaf{482}\GaussVSourceFolio{476}{L}{BEOBACHTUNGEN}\noindent wegen oftmaliger Veränderungen an den Lägern und Pfannen an den verschiedenen Tagen nicht gleiche Werthe gehabt haben. Meistens sind die Beobachtungen in den Vormittagsstunden zwischen 8 und 11 Uhr angestellt; am 16.\ 22.\ 25.\ Juni und 17.\ 20.\ Juli aber Nachmittags zwischen 4 und 6 Uhr.

Die einzelnen Columnen geben an: das Zeichen des Nordpolendes der Nadel, die Werthe von $f$ und $g$ oder von $f'$ und $g'$, je nachdem $B$ oder $A$ der Nordpol gewesen, und die Dauer der horizontalen Schwingung.

\Needspace{16\baselineskip}
\begin{center}
\begin{tabular}{@{}l@{\hspace{.006\linewidth}}r@{\hspace{.032\linewidth}}|%
  @{\hspace{.017\linewidth}}c@{\hspace{.017\linewidth}}|%
  @{\hspace{.027\linewidth}}r@{}l@{\hspace{.008\linewidth}}r@{}l@{\hspace{.008\linewidth}}r@{}l@{\hspace{.026\linewidth}}|%
  @{\hspace{.027\linewidth}}r@{}l@{\hspace{.008\linewidth}}r@{}l@{\hspace{.008\linewidth}}r@{}l@{\hspace{.026\linewidth}}|%
  @{\hspace{.031\linewidth}}l@{}}
\multicolumn{16}{c}{\textit{Beobachtungen mit Nadel} 1.}\\[.45\baselineskip]
Mai&20&$B$&$67$&${}^{0}$&$11$&${}'$&$0$&${}''$&$67$&${}^{0}$&$58$&${}'$&$46$&${}''$&$5''87152$\\
&21&$A$&&&$57$&&$1$&&&&$35$&&$14$&&$5.81508$\\
&22&$A$&&&$56$&&$29$&&&&$36$&&$45$&&$5.82044$\\
&24&$B$&&&$16$&&$45$&&&&$45$&&$48$&&$5.81557$\\
&31&$B$&&&$18$&&$1$&&&&$49$&&$41$&&$5.82075$\\
Juni&2&$A$&&&$53$&&$55$&&&&$33$&&$9$&&$5.85778$\\
&4&$A$&&&$56$&&$38$&&&&$32$&&$10$&&$5.86442$\\
&5&$B$&&&$24$&&$13$&&&&$46$&&$44$&&$5.83615$\\
Juli&6&$A$&&&$59$&&$41$&&&&$35$&&$21$&&$5.83716$\\
&7&$A$&&&$58$&&$7$&&&&$37$&&$51$&&$5.83818$\\
&8&$B$&&&$20$&&$8$&&&&$44$&&$47$&&$5.89602$\\
&9&$B$&&&$20$&&$43$&&&&$44$&&$25$&&$5.90035$\\
\noalign{\vskip1.6\baselineskip}
\multicolumn{16}{c}{\textit{Beobachtungen mit Nadel} 2.}\\[.45\baselineskip]
Mai&20&$A$&$67$&${}^{0}$&$40$&${}'$&$57$&${}''$&$67$&${}^{0}$&$20$&${}'$&$37$&${}''$&$5''72416$\\
&21&$A$&&&$41$&&$8$&&&&$21$&&$5$&&$5.72453$\\
&22&$B$&&&$43$&&$28$&&&&$50$&&$45$&&$5.65355$\\
&24&$B$&&&$41$&&$43$&&&&$54$&&$32$&&$5.66875$\\
&31&$A$&&&$43$&&$34$&&&&$18$&&$29$&&$5.67439$\\
Juni&2&$A$&&&$41$&&$46$&&&&$18$&&$12$&&$5.67665$\\
&4&$B$&&&$42$&&$42$&&&&$46$&&$57$&&$5.68010$\\
&5&$B$&&&$44$&&$53$&&&&$50$&&$24$&&$5.68890$\\
Juli&17&$B$&&&$45$&&$20$&&&&$50$&&$17$&&$5.70183$\\
&18&$A$&&&$40$&&$26$&&&&$22$&&$50$&&$5.68692$\\
&19&$A$&&&$40$&&$21$&&&&$22$&&$10$&&$5.69677$\\
&20&$B$&&&$40$&&$40$&&&&$54$&&$19$&&$5.66585$
\end{tabular}
\end{center}

\par\clearpage
\SourceLeaf{483}\GaussVSourceFolio{477}{R}{DER MAGNETISCHEN INCLINATION IN GÖTTINGEN.}
\Needspace{16\baselineskip}
\begin{center}
\begin{tabular}{@{}l@{\hspace{.006\linewidth}}r@{\hspace{.032\linewidth}}|%
  @{\hspace{.017\linewidth}}c@{\hspace{.017\linewidth}}|%
  @{\hspace{.027\linewidth}}r@{}l@{\hspace{.008\linewidth}}r@{}l@{\hspace{.008\linewidth}}r@{}l@{\hspace{.026\linewidth}}|%
  @{\hspace{.027\linewidth}}r@{}l@{\hspace{.008\linewidth}}r@{}l@{\hspace{.008\linewidth}}r@{}l@{\hspace{.026\linewidth}}|%
  @{\hspace{.031\linewidth}}l@{}}
\multicolumn{16}{c}{\textit{Beobachtungen mit Nadel} 3.}\\[.45\baselineskip]
Juni&8&$B$&$67$&${}^{0}$&$47$&${}'$&$58$&${}''$&$67$&${}^{0}$&$48$&${}'$&$52$&${}''$&$6''17149$\\
&9&$B$&&&$40$&&$55$&&&&$42$&&$28$&&$6.18077$\\
&11&$A$&&&$30$&&$58$&&&&$32$&&$35$&&$6.18080$\\
&16&$B$&&&$40$&&$0$&&&&$42$&&$40$&&$6.17046$\\
&18&$B$&&&$43$&&$13$&&&&$47$&&$40$&&$6.18005$\\
&22&$A$&&&$27$&&$33$&&&&$39$&&$19$&&$6.16591$\\
&23&$A$&&&$29$&&$46$&&&&$41$&&$8$&&$6.16948$\\
&25&$A$&&&$29$&&$3$&&&&$41$&&$7$&&$6.17663$\\
Juli&6&$A$&&&$32$&&$38$&&&&$40$&&$37$&&$6.18305$\\
&7&$B$&&&$45$&&$56$&&&&$42$&&$12$&&$6.17982$\\
&8&$B$&&&$46$&&$59$&&&&$43$&&$37$&&$6.18339$\\
&9&$A$&&&$30$&&$42$&&&&$39$&&$42$&&$6.23905$\\
\noalign{\vskip1.1\baselineskip}
\multicolumn{16}{c}{\textit{Beobachtungen mit Nadel} 4.}\\[.45\baselineskip]
Juni&8&$A$&$67$&${}^{0}$&$45$&${}'$&$9$&${}''$&$67$&${}^{0}$&$27$&${}'$&$3$&${}''$&$5''96200$\\
&9&$B$&&&$22$&&$56$&&$68$&&$8$&&$28$&&$5.91653$\\
&11&$B$&&&$23$&&$16$&&&&$7$&&$48$&&$5.94665$\\
&16&$A$&&&$49$&&$54$&&$67$&&$12$&&$8$&&$6.01785$\\
&18&$B$&&&$27$&&$48$&&$68$&&$8$&&$45$&&$5.93204$\\
&22&$B$&&&$26$&&$46$&&&&$3$&&$56$&&$5.94065$\\
&23&$A$&&&$50$&&$19$&&$67$&&$15$&&$37$&&$5.93939$\\
&25&$A$&&&$50$&&$4$&&&&$15$&&$22$&&$5.94731$\\
Juli&17&$A$&&&$50$&&$13$&&&&$15$&&$43$&&$5.96850$\\
&18&$A$&&&$49$&&$57$&&&&$14$&&$48$&&$5.96931$\\
&19&$B$&&&$22$&&$43$&&$68$&&$9$&&$18$&&$5.92673$\\
&20&$B$&&&$22$&&$41$&&&&$10$&&$19$&&$5.92783$
\end{tabular}
\end{center}

\Article{24}
Bei der Berechnung dieser Beobachtungen werde ich anstatt der oben (Art.\ 21.\ 22) gebrauchten $t,u$ etwas modificirte Hülfsgrössen einführen. Wenn man für eine der Nadeln die Dauer einer horizontalen Schwingung mit $n$, die Summe der Trägheitsmomente der Nadel und des Bügels in Beziehung auf die bei diesen Schwingungen verticale Drehungsachse mit $k$, und die Länge des einfachen Secundenpendels mit $l$ bezeichnet, so ist bekanntlich
\[
lmnn\cos i=k
\]
\par\clearpage
\SourceLeaf{484}\GaussVSourceFolio{478}{L}{BEOBACHTUNGEN}
\noindent Man wähle eine Normalschwingungsdauer $N$ und eine Normalinclination, die zwischen den vorgekommenen Werthen von $n$ und $i$ ungefähr das Mittel halten, und bezeichne den entsprechenden Werth von $m$ mit $M$, so dass
\[
lMNN\cos I=k
\]
wird. Endlich sei
\[
\begin{aligned}
x&=\frac{q\cos Q.\cos I.206265''}{M}\\
y&=\frac{q\sin Q.\sin I.206265''}{M}
\end{aligned}
\]
welche Grössen also für alle Beobachtungen mit dieser Nadel constant sind. Die Gleichungen werden dann
\[
\begin{aligned}
i&=f+c-\frac{nn\cos f}{NN\cos I}.\frac{\cos i}{\cos I}.x+\frac{nn\sin f}{NN\sin I}.\frac{\cos i}{\cos I}.y\\
i&=g-c-\frac{nn\cos g}{NN\cos I}.\frac{\cos i}{\cos I}.x-\frac{nn\sin g}{NN\sin I}.\frac{\cos i}{\cos I}.y
\end{aligned}
\]
wenn $B$ der Nordpol ist; für den Fall, wo $A$ der Nordpol ist, hat man nur den $x$ und $y$ enthaltenden Gliedern die entgegengesetzten Zeichen zu geben.

Diese Form hat den Vortheil, dass die Coëfficienten von $x$ und $y$ immer wenig von der Einheit verschieden sind, und in der That kann man bei so geringer Excentricität des Schwerpunkts, wie die vier in Rede stehenden Nadeln haben, und bei so mässigen Schwankungen von $n$, anstatt jener Coëfficienten füglich die Einheit annehmen, welches ich die abgekürzte Rechnung nenne. Indessen habe ich mir doch die Mühe gegeben, die $192$ Coëfficienten genauer zu berechnen und nur den Factor $\frac{\cos i}{\cos I}$ weggelassen, wenn auch der Nutzen davon hauptsächlich nur darin besteht, die Zulässigkeit der abgekürzten Rechnung desto anschaulicher zu machen. Fortan sollen die nichtaccentuirten Buchstaben $N,x,y$ sich auf die Nadel $1$ beziehen, und die Werthe für die drei andern Nadeln der Reihe nach durch einen, zwei und drei Accente unterschieden werden.
\par\noindent Gewählt sind für gegenwärtige Rechnung die Werthe
\[
\begin{aligned}
I&=67^0\ 40'\ 0''\\
N&=5''847785\\
N'&=5.686867\\
N''&=6.181742\\
N'''&=5.949567
\end{aligned}
\]
\expandafter\def\csname HistoricalNoteText485\endcsname{Es bedarf keiner Erinnerung, dass ein solcher Fehler, der, wenn er überhaupt reell ist, nur einer Abweichung der Zapfen von der cylindrischen Gestalt zugeschrieben werden kann, nur in sofern constant ist, als immer dieselben Stellen der Zapfen zum Aufliegen kommen, also bei einer ganz andern Inclination auch einen ganz verschiedenen Werth haben könnte.}
\par\clearpage
\SourceLeaf{485}\GaussVSourceFolio{479}{R}{DER MAGNETISCHEN INCLINATION IN GÖTTINGEN.}
\noindent Die Rechnungen selbst werde ich, um den Raum zu schonen, hier nicht in extenso aufnehmen, sondern nur so viel davon mittheilen, als nöthig ist, um dem Gange im Allgemeinen folgen zu können. Übrigens sind die von der Einheit am meisten abweichenden Werthe der Coëfficienten $0.96895$ und $1.04324$, welche am 9. und 16. Juni bei Nadel 4 vorkommen.

\Article{25}
Aus den beiden Gleichungen, welche die Beobachtungen mit einer Nadel an jedem Tage liefern, bilden sich, indem man sowohl ihre Summe als ihre Differenz halbirt, zwei andere, die mit I und II bezeichnet werden mögen. Es entstehen also $48$ Gleichungen I, und eben so viele II, von denen ich die ersten als Probe hersetze. Die ursprünglichen Gleichungen aus den Beobachtungen vom 20. Mai mit Nadel 1 sind
\[
\begin{aligned}
i&=67^0\ 11'\ 0''+c-1{,}02880x+1{,}00460y\\
i&=67\ 58\ 46-c-0{,}99473x-1{,}01038y
\end{aligned}
\]
woraus die abgeleiteten entstehen
\[
\begin{alignedat}{3}
i&=67^0\ 34'\ 53''-1{,}01176x-0{,}00289y
  &&\quad.\quad.\quad.\quad.\quad.\quad. &\quad\text{(I)}&\\
c&=+1433''+0{,}01703x-1{,}00749y
  &&\quad.\quad.\quad.\quad.\quad.\quad. &\quad\text{(II)}&
\end{alignedat}
\]
Um die im 8. Art. angedeutete Prüfung anstellen zu können, habe ich aber den Gleichungen I noch ein Glied beigefügt, indem ich $i+e$ anstatt $i$ schreibe, so dass $e$ den etwanigen constanten\HistoricalNote{485} Fehler der Nadel 1 ausdrückt; bei den Nadeln 2, 3, 4 soll der präsumtive constante Fehler mit $e',e'',e'''$ bezeichnet werden.

Auf diese Weise schliessen also die $48$ Gleichungen I zusammen $36$ unbekannte Grössen ein, nemlich die Inclinationen an den 24 Beobachtungstagen, und die $12$ Grössen $x,y,e,x',y',e',x''$ u. s. w. Es muss aber zuvörderst bemerkt werden, dass die Glieder, welche $y,y',y'',y'''$ enthalten, alle nur sehr kleine Coëfficienten haben, und in der abgekürzten Rechnung ganz fehlen: der grösste dieser $48$ Coëfficienten ist eben $0.00289$ in \mbox{der obigen Probegleichung. Will}
\expandafter\def\csname HistoricalNoteText486\endcsname{Die vom 23. September ist die, welche oben Art.\ $9$—$22$ als Beispiel gedient hat; die beiden andern werden unten Art.\ $30$ angeführt.}
\par\clearpage
\SourceLeaf{486}\GaussVSourceFolio{480}{L}{BEOBACHTUNGEN}
\noindent man aber einmal den geringen nur wenige Secunden betragenden Einfluss berücksichtigen, so muss man zuvor die Werthe dieser $y,y',y'',y'''$ anderswoher abgeleitet haben, wo aber jedenfalls grob genäherte Werthe zu diesem Zweck schon zureichend sind.

\Article{26}
Zu dieser Ableitung stehen uns nun nur die Gleichungen II zu Gebote. Allein wenn man erwägt, dass in den $12$ Gleichungen dieser Abtheilung, welche sich auf Eine Nadel beziehen, der Buchstab $c$ ungleiche Werthe repräsentirt, indem bei jedem Umstreichen der Werth verändert werden kann, so erkennt man leicht, dass es unmöglich ist, diese $c$ aus den Gleichungen zu eliminiren, und dass man also \textit{gezwungen} ist, eine etwas precäre Hypothese zu Hülfe zu nehmen. Die meinige besteht in Folgendem. Da, bei allen bedeutenden Schwankungen von $c$, doch unter Anwendung eines immer gleichen Streichverfahrens ein Mittelwerth von $c$ sich herausstellen wird, so nehme ich an, dass der Mittelwerth für die eine Lage der Pole derselbe ist wie für die andere. Freilich wird nur eine sehr unvollkommene Compensation zu erwarten sein, wenn nur eine geringe Anzahl von Umstreichungen Statt gefunden hat, und der auf diese Weise abgeleitete Werth von $y$ wird also wenig Sicherheit haben; allein dieser Unsicherheit ist gar nicht auszuweichen, wenn man nicht die Werthe von $c$ durch einen besondern Apparat ausmittelt (S.\ oben Art.\ 17). Zur Benutzung jenes Princips wird man also bei jeder Nadel zuerst die Gleichungen II, welche sich auf $B$ Nord beziehen, von denen trennen, wo $A$ Nord war; dann die erstern und die letztern in so viele Gruppen zerlegen, als veränderte magnetische Zustände Statt gefunden haben; aus den zu derselben Gruppe gehörenden Gleichungen (in sofern mehrere in Eine Gruppe kommen) das Mittel, und aus diesen partiellen Mitteln wieder das Mittel nehmen; indem man dann die so hervorgehenden Mittelwerthe einander gleich setzt, erhält man die Gleichung, durch welche $y$ bestimmt wird. Zur Erläuterung setze ich die \textit{abgekürzte} Rechnung für Nadel 1 her, bei welcher ich \textit{zu diesem Zwecke} obigen $12$ Beobachtungen auch noch drei andere\HistoricalNote{486} vom 1. August, 7. August, 23. September benutzt habe. Während des ganzen Zeit-
\par\clearpage
\SourceLeaf{487}\GaussVSourceFolio{481}{R}{DER MAGNETISCHEN INCLINATION IN GÖTTINGEN.}
\noindent raumes war die Nadel neunmal umgestrichen, so dass zehn verschiedene Zustände Statt gefunden haben, wovon fünf auf jede Lage der Pole kommen.

\Needspace{16\baselineskip}
\begin{center}\textit{Nadel} 1, $B$ \textit{Nord}\end{center}
\[
\begin{array}{@{\hspace{.085\linewidth}}lr@{\hspace{.027\linewidth}}|@{\hspace{.027\linewidth}}l@{\hspace{.08\linewidth}}}
&&\qquad c+y=\\\hline
\text{Mai}&20&.\quad.\quad.\hspace{1.5em}+1433''\\
&\begin{array}{@{}r@{}}24\\31\end{array}&\left.\begin{array}{r}+871''\\+950\end{array}\right\}+910\\
\text{Juni}&5&.\quad.\quad.\hspace{1.5em}+675\\
\begin{array}{@{}l@{}}\text{Juli}\\\phantom{\text{Juli}}\\\text{Aug.}\end{array}&\begin{array}{@{}r@{}}8\\9\\1\end{array}&\left.\begin{array}{r}+739\\+711\\+720\end{array}\right\}+723\\
\begin{array}{@{}l@{}}\phantom{\text{Aug.}}\\\text{Sept.}\end{array}&\begin{array}{@{}r@{}}7\\23\end{array}&\left.\begin{array}{r}+584\\+528\end{array}\right\}+556\\[3pt]
\multicolumn{2}{r@{\hspace{.015\linewidth}}}{\text{Mittel}}&\rlap{\raisebox{2.15ex}[0pt][0pt]{\rule{.223\linewidth}{.35pt}}}c+y=+859''
\end{array}
\]
\Needspace{16\baselineskip}
\begin{center}\textit{Nadel} 1, $A$ \textit{Nord}\end{center}
\[
\begin{array}{@{\hspace{.085\linewidth}}lr@{\hspace{.027\linewidth}}|@{\hspace{.027\linewidth}}l@{\hspace{.08\linewidth}}}
&&\\\hline
\begin{array}{@{}l@{}}\text{Mai}\\{}\end{array}&\begin{array}{@{}r@{}}21\\22\end{array}&\left.\begin{array}{r}-653''\\-592\end{array}\right\}-623''\\
\begin{array}{@{}l@{}}\text{Juni}\\{}\end{array}&\begin{array}{@{}r@{}}2\\4\end{array}&\left.\begin{array}{r}-623\\-734\end{array}\right\}-678\\
\begin{array}{@{}l@{}}\text{Juli}\\{}\end{array}&\begin{array}{@{}r@{}}6\\7\end{array}&\left.\begin{array}{r}-730\\-608\end{array}\right\}-669\\
\begin{array}{@{}l@{}}\text{Aug.}\\{}\end{array}&\begin{array}{@{}r@{}}1\\7\end{array}&\left.\begin{array}{r}-720\\-785\end{array}\right\}-752\\
\text{Sept.}&23&.\quad.\quad.\hspace{1.5em}-680\\[3pt]
\multicolumn{2}{r@{\hspace{.015\linewidth}}}{\text{Mittel}}&\rlap{\raisebox{2.15ex}[0pt][0pt]{\rule{.223\linewidth}{.35pt}}}c-y=-680
\end{array}
\]
woraus also $y=+769''$ folgt. Die nicht abgekürzte Rechnung ergab
\[
\begin{aligned}
\text{für }B\text{ Nord},\quad c&=+859+0.00102x-1.00290y\\
\text{für }A\text{ Nord},\quad c&=-680+0.00082x+0.99915y
\end{aligned}
\]
woraus
\[
y=+769''+0.00097x
\]
folgt. Auf gleiche Weise findet sich für die drei andern Nadeln
\par\GaussVSourceGathering{61}
\par\clearpage
\SourceLeaf{488}\GaussVSourceFolio{482}{L}{BEOBACHTUNGEN}
\[
\begin{aligned}
y'&=+456''-0.00192x'\\
y''&=-101+0.00134x''\\
y'''&=+1107+0.00224x'''
\end{aligned}
\]
Die Schwankungen in den Werthen von $c$ gehen bei der Nadel 1 auf $14\frac12$ Minuten, bei den Nadeln 2 und 3 auf $4\frac12$ Minuten, bei der Nadel 4 auf $10$ Minuten. Damit man übrigens dem Umstande, dass gerade an dem ersten Beobachtungstage der am meisten abweichende Werth bei der Nadel 1 vorkommt, nicht eine besondere Wichtigkeit beilege, will ich noch bemerken, dass sowohl an dieser, wie an den übrigen Nadeln die Pole vor den hier mitgetheilten Beobachtungen schon oft und immer mit derselben Sorgfalt und denselben Streichmitteln umgekehrt gewesen waren.

\Article{27}
Nachdem die Werthe von $y,y',y'',y'''$ in den Gleichungen I substituirt sind, bleiben in denselben noch $32$ unbekannte Grössen, und wenn man dann immer die beiden Gleichungen, welche für die Beobachtungen eines und desselben Tages gelten, von einander abzieht, so bilden sich $24$ neue Gleichungen, welche nur die acht unbekannten Grössen $x,x',x'',x''',e,e',e'',e'''$ enthalten. Die vier letzten kommen aber nur in den Differenzen von je zweien vor, so dass man, wenn man
\[
\begin{aligned}
e'-e&=d'\\
e''-e&=d''\\
e'''-e&=d'''
\end{aligned}
\]
setzt, nur sieben unbekannte Grössen behält. Die Coëfficienten von $d',d'',d'''$ sind darin alle $+1$ oder $-1$, und die Coëfficienten von $x,x',x'',x'''$ alle von $+1$ oder $-1$ sehr wenig verschieden. Zur Bestimmung der Werthe der sieben unbekannten Grössen vermittelst der Methode der kleinsten Quadrate wird man, Behuf der Bildung der auf $x,x',x'',x'''$ sich beziehenden Normalgleichungen, die Multiplication mit den respectiven Coëfficienten ohne Bedenken unterlassen können, so dass zur Bildung sämmtlicher sieben Normalgleichungen nichts als einfache Addition erforderlich ist. Auf diese Art haben sich folgende \mbox{Normalgleichungen ergeben:}
\par\clearpage
\SourceLeaf{489}\GaussVSourceFolio{483}{R}{DER MAGNETISCHEN INCLINATION IN GÖTTINGEN.}
\[
\resizebox{.94\linewidth}{!}{$\displaystyle
\begin{alignedat}{7}
0&=+4804'' &&{}+12.00266x &&{}-0.00708x' &&{}+0.01900x''\\
0&=-5806 &&{}+0.01559x &&{}+12.01005x' &&{}-0.00072x'''\\
0&=-3228 &&{}+0.00145x &&{}+12.00544x'' &&{}+0.04561x'''\\
0&=-5267 &&{}+0.01786x' &&{}-0.00489x'' &&{}+12.00343x'''\\
0&=-297 &&{}+0.02717x &&{}+0.11088x' &&{}-0.04723x''' &&{}-12d' &&{}+4d'''\\
0&=-241 &&{}+0.06326x &&{}+0.05839x'' &&{}-0.08085x''' &&{}-12d'' &&{}+8d'''\\
0&=+254 &&{}-0.02682x' &&{}-0.02676x'' &&{}+0.12808x''' &&{}+4d' &&{}+8d'' &&{}-12d'''
\end{alignedat}$}
\]
und hieraus die Werthe
\[
\begin{aligned}
x&=-400''\\
x'&=+484\\
x''&=+267\\
x'''&=+438\\
d'&=-22\\
d''&=-23\\
d'''&=+1
\end{aligned}
\]
Anstatt der drei letzten kann man auch, indem man
\[
\tfrac14(e+e'+e''+e''')=\varepsilon
\]
setzt, schreiben
\[
\begin{aligned}
e&=+11''+\varepsilon\\
e'&=-11+\varepsilon\\
e''&=-12+\varepsilon\\
e'''&=+12+\varepsilon
\end{aligned}
\]
wo der gemeinschaftliche Theil $\varepsilon$ offenbar aus den zu Gebote stehenden Daten nicht bestimmbar ist. Die Substitution der gefundenen Werthe von $x,e,x',e'$ u. s. w. in den (von $y,y'$ u. s. w. bereits befreieten) Gleichungen I gibt uns nun, unter Weglassung von $\varepsilon$, folgende $48$ Inclinationen:
\par\clearpage
\SourceLeaf{490}\GaussVSourceFolio{484}{L}{BEOBACHTUNGEN}
\begin{center}
\begin{tabular}{@{\hspace{.062\linewidth}}l@{\hspace{.013\linewidth}}r@{\hspace{.032\linewidth}}|%
  @{\hspace{.020\linewidth}}c@{\hspace{.020\linewidth}}|%
  @{\hspace{.028\linewidth}}r@{}l@{\hspace{.009\linewidth}}r@{}l@{\hspace{.009\linewidth}}r@{}l@{\hspace{.021\linewidth}}||%
  @{\hspace{.020\linewidth}}c@{\hspace{.020\linewidth}}|%
  @{\hspace{.028\linewidth}}r@{}l@{\hspace{.009\linewidth}}r@{}l@{\hspace{.009\linewidth}}r@{}l@{\hspace{.062\linewidth}}}
&&Nadel&&&&&&&Nadel&&&&&&\\\hline
\rule{0pt}{2.7ex}Mai&20&$1$&$67$&${}^0$&$41$&${}'$&$25$&${}''$&$2$&$67$&${}^0$&$39$&${}'$&$12$&${}''$\\
&21&&&&$39$&&$21$&&&&&$39$&&$31$&\\
&22&&&&$39$&&$51$&&&&&$39$&&$22$&\\
&24&&&&$37$&&$43$&&&&&$40$&&$21$&\\
&31&&&&$40$&&$17$&&&&&$39$&&$17$&\\
Juni&2&&&&$36$&&$39$&&&&&$38$&&$16$&\\
&4&&&&$37$&&$31$&&&&&$37$&&$0$&\\
&5&&&&$41$&&$56$&&&&&$39$&&$48$&\\
&8&$3$&&&$44$&&$12$&&$4$&&&$43$&&$14$&\\
&9&&&&$37$&&$27$&&&&&$38$&&$15$&\\
&11&&&&$36$&&$27$&&&&&$38$&&$1$&\\
&16&&&&$37$&&$6$&&&&&$38$&&$17$&\\
&18&&&&$41$&&$12$&&&&&$40$&&$48$&\\
&22&&&&$38$&&$5$&&&&&$37$&&$51$&\\
&23&&&&$40$&&$6$&&&&&$40$&&$2$&\\
&25&&&&$39$&&$45$&&&&&$39$&&$49$&\\
Juli&6&$1$&&&$40$&&$42$&&$3$&&&$41$&&$17$&\\
&7&&&&$41$&&$11$&&&&&$39$&&$49$&\\
&8&&&&$39$&&$5$&&&&&$41$&&$3$&\\
&9&&&&$39$&&$12$&&&&&$39$&&$57$&\\
&17&$2$&&&$39$&&$55$&&$4$&&&$40$&&$7$&\\
&18&&&&$39$&&$56$&&&&&$39$&&$31$&\\
&19&&&&$39$&&$35$&&&&&$38$&&$32$&\\
&20&&&&$39$&&$43$&&&&&$39$&&$1$&
\end{tabular}
\end{center}

\Article{28}
Die Ungleichheiten zwischen den beiden Bestimmungen der Inclination an jedem Tage werden uns nun den Maassstab für die Unsicherheit der Beobachtungen selbst geben müssen. Die grösste Ungleichheit (am 24. Mai) beträgt $2'\ 38''$, und die Summe der Quadrate aller $24$ Unterschiede, die Secunde als Einheit angenommen, ist $124389$. Aus den Principien der Wahrscheinlichkeitsrechnung ist leicht abzuleiten, dass wenn wir den Beobachtungen mit den einzelnen vier Nadeln gleiche Zuverlässigkeit beilegen (von welcher Voraussetzung abzugehen keine Gründe vorhanden sind), die mittlere Unsicherheit eines aus den Beobachtungen gefundenen und unsern Rechnungen untergelegten Werthes von $\tfrac12(f+g)$ oder $\tfrac12(f'+g')$, so weit sich darüber nach unsern Zahlen urtheilen lässt,
\[
=\BareRoot{\frac{124389}{34}}=60''5
\]
\par\clearpage
\SourceLeaf{491}\GaussVSourceFolio{485}{R}{DER MAGNETISCHEN INCLINATION IN GÖTTINGEN.}
\noindent gesetzt werden muss, insofern nemlich nur von den zufälligen oder regellosen Beobachtungsfehlern die Rede ist. Das Mittel aus zwei solchen auf von einander unabhängige Beobachtungen gegründeten Zahlen wird folglich mit der mittlern Unzuverlässigkeit
\[
=\BareRoot{\frac{124389}{68}}=42''8
\]
behaftet sein, und dies kann auch wie der mittlere Fehler einer auf die gewöhnliche Art (d.\ i.\ mit Einer Nadel aber in \textit{beiden} Lagen der Pole) bestimmten Inclination betrachtet werden, insofern die kleine zu $\tfrac14(f+g+f'+g')$ hinzukommende Correction entweder für ganz unmerklich gilt, oder auf sonst schon feststehende Bestimmung von $u$ oder $y$ gegründet werden kann (vergl.\ Art.\ 21). Es versteht sich von selbst, dass diese Fehlerschätzung zunächst nur für dieses Instrument und für solche Beobachtungen gilt, die unter ganz ähnlichen Umständen gemacht sind, wie die zum Grunde liegenden. Bei einer geringern Anzahl von Einstellungen, als acht in jeder Combination, würde die Zuverlässigkeit geringer sein, obwohl ich nicht behaupten möchte, dass der mittlere Fehler des Endresultats genau im verkehrten Verhältnisse der Quadratwurzel aus der Zahl der mit Pfannen vervielfältigten Einstellungen stehe. Von der andern Seite darf ich nicht unbemerkt lassen, dass während der ganzen Dauer obiger Beobachtungen die Läger nicht so vollkommen berichtigt werden konnten, wie ich wünschte, und nachher durch Anwendung des oben (Art.\ 5) erwähnten Apparats wirklich erreichte: die aus einer unvollkommenen Lagerberichtigung möglicher Weise entspringende Vergrösserung der Beobachtungsfehler (wobei an einen Einfluss von constanter Grösse um so weniger zu denken ist, weil sehr oft an den Lägern Veränderungen gemacht wurden) ist demnach in obiger Zahl schon mit begriffen, und ich habe daher Grund zu erwarten, dass künftige Beobachtungen mit demselben Instrument eher noch kleinere Fehler zeigen werden.

Eine besondere Untersuchung, deren Einzelnes ich hier übergehe, hat übrigens ergeben, dass die mittlere Unsicherheit der im vorhergehenden Art.\ angegebenen $48$ Inclinationen nicht viel von der mittlern Unsicherheit der $\tfrac12(f+g)$ verschieden ist, und dass den im 30. Art. zusammenzustellenden Mitteln aus jedem zusammengehörenden Paare nahe das doppelte Gewicht, also der mittlere Fehler $42''8$, beigelegt werden muss.
%

\par\clearpage
\SourceLeaf{492}\GaussVSourceFolio{486}{L}{BEOBACHTUNGEN}\Article{29}
Als ein besonders merkwürdiges und willkommenes Resultat erscheint die Kleinheit der für $e,e',e'',e'''$, oder vielmehr zunächst für ihre Unterschiede von ihrem Mittel $\varepsilon$ gefundenen Werthe. Eine besondere Untersuchung hat das Gewicht dieser Bestimmungen $\frac{96}{11}$ mal grösser als das Gewicht von $\tfrac12(f+g)$ ergeben, folglich die mittlere daran haftende Unsicherheit $=60''5\BareRoot{\frac{11}{96}}=20''5$, woraus erhellt, dass sogar die Realität von Ungleichheiten zwischen $e,e',e'',e'''$ ganz zweifelhaft bleibt. Da es nun höchst unwahrscheinlich ist, dass bei vier Nadeln constante Fehler von fast genau gleicher Grösse Statt finden sollten, so ist man berechtigt anzunehmen, dass dieselben gar keine oder doch nur ganz unmerkliche constante Fehler haben, und es möchte daher fast unnöthig scheinen, von der Drehbarkeit der Achsen an zweien derselben zu weitern Proben einen Gebrauch zu machen.

Für eine der Nadeln, nemlich für Nr.\ 4, geben wirklich schon einige frühere Beobachtungen eine Verstärkung dieses Schlusses. Es waren nemlich an vier Tagen vom 15.—19. Mai mit den Nadeln 3 und 4 ähnlich combinirte Beobachtungen gemacht, wie später vom 8.—25. Junius, nur mit dem Unterschiede, dass jedes partielle Resultat nicht auf acht, sondern nur auf vier Einstellungen beruhte; an der Nadel 3 waren die Zapfen in derselben Lage wie später, aber an der Nadel 4 standen sie anders, indem nach dem 19. Mai eine Drehung von etwa einem Quadranten vorgenommen ist. Die Beobachtungen, eben so geschrieben wie im 23. Art., sind folgende:

\Needspace{16\baselineskip}
\begin{center}
\begin{tabular}{@{}l@{\hspace{.006\linewidth}}r@{\hspace{.032\linewidth}}|%
  @{\hspace{.017\linewidth}}c@{\hspace{.017\linewidth}}|%
  @{\hspace{.027\linewidth}}r@{}l@{\hspace{.008\linewidth}}r@{}l@{\hspace{.008\linewidth}}r@{}l@{\hspace{.026\linewidth}}|%
  @{\hspace{.027\linewidth}}r@{}l@{\hspace{.008\linewidth}}r@{}l@{\hspace{.008\linewidth}}r@{}l@{\hspace{.026\linewidth}}|%
  @{\hspace{.031\linewidth}}l@{}}
\multicolumn{16}{c}{\textit{Beobachtungen mit Nadel} 3.}\\[.35\baselineskip]
Mai&15&$B$&$67$&${}^{0}$&$41$&${}'$&$26$&${}''$&$67$&${}^{0}$&$44$&${}'$&$53$&${}''$&$6''16166$\\
&17&$B$&&&$43$&&$52$&&&&$45$&&$52$&&$6.20333$\\
&18&$A$&&&$33$&&$56$&&&&$39$&&$15$&&$6.17781$\\
&19&$A$&&&$36$&&$8$&&&&$37$&&$8$&&$6.19566$\\
\noalign{\vskip.8\baselineskip}
\multicolumn{16}{c}{\textit{Beobachtungen mit Nadel} 4.}\\[.35\baselineskip]
Mai&15&$A$&$67$&${}^{0}$&$14$&${}'$&$28$&${}''$&$67$&${}^{0}$&$47$&${}'$&$49$&${}''$&$5''94332$\\
&17&$B$&$68$&&$5$&&$39$&&&&$36$&&$36$&&$5.92034$\\
&18&$B$&&&$3$&&$30$&&&&$36$&&$13$&&$5.94235$\\
&19&$A$&$67$&&$3$&&$4$&&&&$59$&&$47$&&$5.94663$
\end{tabular}
\end{center}

Die Beobachtungen sind alle in den Vormittagsstunden gemacht.

\par\clearpage
\SourceLeaf{493}\GaussVSourceFolio{487}{R}{DER MAGNETISCHEN INCLINATION IN GÖTTINGEN.}
Zur Berechnung sind bei Nadel $3$ die oben gefundenen Werthe von $x'',y'',e''$ angewandt; bei Nadel $4$ mussten hingegen die Werthe von $x''',y''',e'''$, so gut es angeht, aus diesen Beobachtungen selbst abgeleitet werden, wobei gefunden wurde
\[
\begin{aligned}
y'''&=-1103''\\
x'''&=+556''\\
e'''-\varepsilon&=+24''
\end{aligned}
\]
Die Bestimmung von $y'''$, auf so wenige Beobachtungen gegründet, ist allerdings sehr unsicher, allein der Einfluss davon auf die Reduction von $\tfrac12(f+g)$ bleibt ganz unbedeutend, indem der grösste Coëfficient von $y'''$ in den Gleichungen I nur $0.00341$ ist. Die Resultate für $i$ stehen dann so:
\begin{center}
\begin{tabular}{lr||r@{}l@{\hspace{.35em}}r@{}l@{\hspace{.35em}}r@{}l||r@{}l@{\hspace{.35em}}r@{}l@{\hspace{.35em}}r@{}l}
\multicolumn{2}{c||}{}&\multicolumn{6}{c||}{Nadel $3$}&\multicolumn{6}{c}{Nadel $4$}\\\hline
\rule{0pt}{2.7ex}Mai&15&$67$&${}^{0}$&$38$&${}'$&$57$&${}''$&$67$&${}^{0}$&$40$&${}'$&$0$&${}''$\\
&17&&&$40$&&$36$&&&&$41$&&$36$&\\
&18&&&$41$&&$15$&&&&$40$&&$15$&\\
&19&&&$41$&&$19$&&&&$40$&&$16$&
\end{tabular}
\end{center}
Das Gewicht der Bestimmung von $e'''-\varepsilon$ wird hier nur doppelt so gross, als das Gewicht von $\tfrac12(f+g)$, und da die Beobachtungen selbst eine bedeutend geringere Genauigkeit haben, als die spätern, so erhellt, dass der jetzt gefundene Werth eben so wenig für die Realität eines constanten Fehlers spricht, als der aus den spätern Beobachtungen abgeleitete.

Die starke Abweichung der Werthe von $x'''$ und $y'''$ von den oben (Art.\ 26.\ 27) gefundenen, beweist nur, dass der drehbare Theil der Nadel für sich betrachtet seinen Schwerpunkt nicht in der Zapfenachse hat, woran übrigens auch wenig gelegen ist.

\Article{30}
Ich stelle nun noch die Endresultate für die Inclination aus den sämmtli\-chen behandelten Beobachtungen zusammen, und nehme unter dieselben auch die Resultate der schon oben erwähnten Beobachtungen vom 1. und 7. August mit auf, welche mit der Nadel 1 ganz auf dieselbe Art wie am 23. September gemacht sind. Diese Beobachtungen selbst waren folgende:
\par\clearpage
\SourceLeaf{494}\GaussVSourceFolio{488}{L}{BEOBACHTUNGEN}
\begin{center}
\begin{tabular}{r||r@{}l@{\hspace{.35em}}r@{}l@{\hspace{.35em}}r@{}l||r@{}l@{\hspace{.35em}}r@{}l@{\hspace{.35em}}r@{}l}
&\multicolumn{6}{c||}{August $1$}&\multicolumn{6}{c}{August $7$}\\\hline
\rule{0pt}{2.7ex}$f$&$67$&${}^{0}$&$20$&${}'$&$12$&${}''$&$67$&${}^{0}$&$22$&${}'$&$41$&${}''$\\
$g$&&&$44$&&$11$&&&&$42$&&$8$&\\
$f'$&&&$59$&&$53$&&$68$&&$1$&&$56$&\\
$g'$&&&$35$&&$53$&&$67$&&$35$&&$46$&
\end{tabular}
\end{center}
\Needspace{20\baselineskip}
\begin{center}\textit{Inclinationsbestimmungen}

\begin{tabular}{rlr|r@{}l@{\hspace{.35em}}r@{}l@{\hspace{.35em}}r@{}l||lr|r@{}l@{\hspace{.35em}}r@{}l@{\hspace{.35em}}r@{}l}
1842&Mai&15&$67$&${}^{0}$&$39$&${}'$&$28$&${}''$&Juni&18&$67$&${}^{0}$&$41$&${}'$&$0$&${}''$\\
&&17&&&$41$&&$6$&&&22&&&$37$&&$58$&\\
&&18&&&$40$&&$45$&&&23&&&$40$&&$4$&\\
&&19&&&$40$&&$47$&&&25&&&$39$&&$47$&\\
&&20&&&$40$&&$18$&&Juli&6&&&$41$&&$0$&\\
&&21&&&$39$&&$26$&&&7&&&$40$&&$30$&\\
&&22&&&$39$&&$36$&&&8&&&$40$&&$4$&\\
&&24&&&$39$&&$2$&&&9&&&$39$&&$34$&\\
&&31&&&$39$&&$47$&&&17&&&$40$&&$1$&\\
&Juni&2&&&$37$&&$27$&&&18&&&$39$&&$44$&\\
&&4&&&$37$&&$15$&&&19&&&$39$&&$4$&\\
&&5&&&$40$&&$52$&&&20&&&$39$&&$22$&\\
&&8&&&$43$&&$43$&&Aug.&1&&&$39$&&$57$&\\
&&9&&&$37$&&$51$&&&7&&&$40$&&$26$&\\
&&11&&&$37$&&$14$&&Sept.&23&&&$40$&&$54$&\\
&&16&&&$37$&&$42$&&\multicolumn{8}{c}{}
\end{tabular}
\end{center}

Das Mittel aus allen $31$ Bestimmungen, ohne einen Gewichtsunterschied zu berücksichtigen, wird
\[
67^0\;39'\;44''
\]
und mag als für den 21. Junius gültig angesehen werden. Das Mittel aus den $24$ Bestimmungen vom 20. Mai bis 20. Julius allein, dem als mittlerer Zeitpunkt der 19. Junius entspricht, ist
\[
67^0\;39'\;31''
\]
\Article{31}
Die Unterschiede der Inclinationen für die einzelnen $31$ Tage von ihrem Mittel sind zusammengesetzt aus der noch nachbleibenden Wirkung der Beobachtungsfehler und den wirklichen Ungleichheiten der Inclination selbst. Für die
\par\clearpage
\SourceLeaf{495}\GaussVSourceFolio{489}{R}{DER MAGNETISCHEN INCLINATION IN GÖTTINGEN.}
\noindent einzelnen Tage lassen sich zwar diese Bestandtheile nicht von einander scheiden, allein eine Abschätzung eines Mittelwerths der wirklichen Schwankungen mag bei einer so zahlreichen Reihe wohl versucht werden. In dieser Absicht habe ich zuvörderst die Inclinationen unter Voraussetzung einer regelmässigen jährlichen Abnahme von $3$ Minuten auf den 21. Junius reducirt, und dann die Quadrate der Differenzen von dem Mittelwerthe addirt; diese Summe $220184$ mit $30$ dividirt gibt $7339.5$ als Quadrat des mittlern Fehlers, dem man sich aussetzt, wenn man aufs Gerathewohl eine jener $31$ Inclinationen als die mittlere für die Zeit der Beobachtung gültige ansehen wollte. Soll die ungleiche Zuverlässigkeit der drei Beobachtungsgruppen berücksichtigt werden, so ergeben die Grundsätze der Wahrscheinlichkeitsrechnung, indem man den mittlern Fehler für die vier ersten Beobachtungen mit $m'$, für die drei letzten mit $m''$, und für die $24$ übrigen mit $m$, das mittlere Schwanken der Inclination selbst aber mit $M$ bezeichnet, folgende Gleichung:
\[
7339{,}5=\frac{24mm+4m'm'+3m''m''}{31}+MM
\]
Für $mm$ ist oben der Werth $1829.25$ gefunden, oder es kann wenigstens diese Zahl wie eine hinlängliche Annäherung angesehen werden, für die sieben andern Beobachtungen mag in Ermangelung eines sichern Maassstabes die Zahl der Einstellungen, woraus die Resultate abgeleitet sind, zum Grunde gelegt, also
\[
m'm'=2mm,\qquad m''m''=\tfrac85mm
\]
gesetzt werden. Dadurch wird
\[
MM=7339{,}5-\tfrac{184}{155}.1829{,}25=5168
\]
und $M=71''9$.

\Article{32}
Mit demselben Instrumente und an demselben Platze hatte ich auch schon im vorigen Jahre eine Reihe von Inclinationsbeobachtungen gemacht, von denen ich jedoch nur die Endresultate hieher setze.
\par\clearpage
\SourceLeaf{496}\GaussVSourceFolio{490}{L}{BEOBACHTUNGEN}
\begin{center}
\begin{tabular}{rlrcr@{}l@{\hspace{.35em}}r@{}l@{\hspace{.35em}}r@{}l}
1841&Sept.&22&$.\quad.\quad.$&$67$&${}^{0}$&$40$&${}'$&$20$&${}''$\\
&&24&&&&$40$&&$53$&\\
&&27&&&&$46$&&$41$&\\
&Oct.&2&&&&$42$&&$57$&\\
&&7&&&&$42$&&$14$&\\
&&10&&&&$42$&&$40$&\\
&&12&&&&$43$&&$15$&\\
&&20&&&&$44$&&$2$&\\
&&20&&&&$42$&&$5$&\\
&&22&&&&$42$&&$52$&\\\hline
\rule{0pt}{2.7ex}Mittel,&Oct.&8&&$67$&${}^{0}$&$42$&${}'$&$48$&${}''$
\end{tabular}
\end{center}
Die ersten acht Beobachtungen sind auf ähnliche Art angestellt, wie die diesjährigen, indem an jedem Tage, ohne die Pole zwischen den Beobachtungen umzukehren, zwei Nadeln (Nr.\ 1 und 2) angewandt wurden; die beiden letzten hingegen wurden auf die gewöhnliche Art gemacht, die zweite vom 20. Oct. mit Nadel 4, die vom 22. mit Nadel 3. Die Zeit war am 27. Sept. und 10. Oct. Nachmittags zwischen $3$ und $5$ Uhr, bei allen übrigen Vormittags. Jede dieser $10$ Inclinationen beruhete auf $16$ Einstellungen, und es wird ihnen aus diesem Grunde auch nur ein verhältnissmässig kleineres Gewicht zuzuerkennen sein, als den Inclinationen von $1842$, die resp.\ auf $32$, $64$ und $40$ Einstellungen beruheten.

\Article{33}
Sämmtliche bisher angeführte Inclinationen bedürfen noch einer kleinen gemeinschaftlichen Correction wegen des Einflusses, welchen an dem Beobachtungsplatze die Magnetstäbe der Magnetometer in der Sternwarte und im magnetischen Observatorium ausüben. Um die Resultate davon zu befreien, muss durchgehens $5''15$ abgezogen werden (vergl.\ \textit{Resultate} für 1840. II. Art.\ 6) [S.\ 433 d.\ B.]

Die \textit{absolute} Zuverlässigkeit der Inclinationsbestimmungen bleibt übrigens noch abhängig von der Richtigkeit der Voraussetzung, dass das Instrument selbst keine Theile enthält, die eine magnetische Wirkung auf die Nadel haben können. Ein Grund zu einer solchen Befürchtung ist bei dem von mir gebrauchten Instrumente nicht vorhanden; einige Beobachtungen, die ich nach der im 18. Art. erwähnten Art mit einer belasteten Nadel anstellte, haben immer nur Abweichun-
\par\clearpage
\SourceLeaf{497}\GaussVSourceFolio{491}{R}{DER MAGNETISCHEN INCLINATION IN GÖTTINGEN.}
\noindent gen von ein Paar Minuten gezeigt, die sich aus den unvermeidlichen zufälligen Beobachtungsfehlern und den wirklichen Anomalien der Inclination selbst ganz ungezwungen erklären lassen. Auch die hinlänglich befriedigende Übereinstimmung der Werthe, welche im 11. Art. für die daselbst mit $\alpha$ bezeichnete Grösse gefunden sind, spricht gegen das Vorhandensein von solchen Störungen. Zur Erkennung ganz kleiner Einflüsse sind freilich solche Prüfungen nicht geeignet, und ich muss mir daher die weitere Prüfung durch mehr durchgreifende Mittel vorbehalten.

\Article{34}
Zum Schluss stelle ich noch meine Resultate mit einigen ältern Bestimmungen zusammen.
\begingroup
\GaussNewcommand{\GaussVReviewDate}[3]{#1&\makebox[2.6em][l]{#2}&\makebox[1.15em][r]{#3}}
\GaussNewcommand{\GaussVReviewAngle}[6]{#1&\makebox[.36em][l]{\ensuremath{{}^{#2}}}&%
  #3&\makebox[.30em][l]{\ensuremath{{}^{#4}}}&%
  #5&\makebox[.48em][l]{\ensuremath{{}^{#6}}}}
\[
\begin{array}{r|l}
\begin{array}{@{}r@{\hspace{.25em}}lr@{}}\GaussVReviewDate{1805}{Dec.}{}\\\GaussVReviewDate{1826}{Sept.}{}\end{array}&
\left.\begin{array}{@{}r@{}l@{\hspace{.35em}}r@{}l@{\hspace{.35em}}r@{}l@{}}\GaussVReviewAngle{69}{0}{29}{\prime}{}{}\\\GaussVReviewAngle{68}{}{29}{}{26}{\prime\prime}\end{array}\right\}\ \text{\textsc{von Humboldt}}\\
\begin{array}{@{}r@{\hspace{.25em}}lr@{}}\GaussVReviewDate{1837}{Juli}{1}\\\GaussVReviewDate{}{—}{—}\end{array}&
\left.\begin{array}{@{}r@{}l@{\hspace{.35em}}r@{}l@{\hspace{.35em}}r@{}l@{}}\GaussVReviewAngle{67}{}{47}{}{0}{}\\\GaussVReviewAngle{67}{}{53}{}{30}{}\end{array}\right\}\ \text{\textsc{Forbes}}\\
\begin{array}{@{}r@{\hspace{.25em}}lr@{}}\GaussVReviewDate{1841}{Oct.}{8}\\\GaussVReviewDate{1842}{Juni}{21}\end{array}&
\begin{array}{@{}r@{}l@{\hspace{.35em}}r@{}l@{\hspace{.35em}}r@{}l@{}}\GaussVReviewAngle{67}{}{42}{}{43}{}\\\GaussVReviewAngle{67}{}{39}{}{39}{}\end{array}
\end{array}
\]
\endgroup
Die beiden ersten Beobachtungen habe ich aus den \textit{Additions} zu dem XIII. Bande der \textit{Voyage aux régions équinoxiales} entlehnt (S.\ 152); die erste ist mit einem Inclinatorium von \textsc{Lenoir}, die zweite mit einem Instrument von \textsc{Gambey} angestellt; letztere beruhet auf den Beobachtungen mit zwei Nadeln, deren Resultate a.\ a.\ O. zu $68^0\;30'\;7''$ und $68^0\;28'\;15''$ angegeben werden, womit das ebendaselbst angesetzte Mittel nicht übereinstimmt; vermuthlich ist die Zahl für die zweite Nadel durch einen Druckfehler um $30''$ zu klein angesetzt. Der Beobachtungsplatz $1805$ ist mir nicht bekannt; $1826$ war er im freien Felde einige hundert Schritte östlich von der Sternwarte.

\textsc{Forbes} Beobachtungen sind in den \textit{Transactions of the Royal Society of Edinburgh} Vol.\ XV, Part.\ 1, S.\ 31 und 32 abgedruckt; sie wurden an einem \textsc{Robinson}schen Instrument von kleinern Dimensionen als das hiesige mit zwei Nadeln von $6$ engl.\ Zoll Länge im Garten der Sternwarte angestellt; die zweite Nadel hält der Beobachter selbst für die bessere.

Ich habe unter diese Beobachtungen die von \textsc{Mayer} im März 1814 angestellten und in den \textit{Commentationes recent.\ Soc.\ Gotting.} T.\ III, S.\ 36 u.\ 37 ange-
\GaussVSourceGathering{62\textsuperscript{*}}
\par\clearpage
\SourceLeaf{498}\GaussVSourceFolio{492}{L}{BEOBACHTUNGEN DER MAGNETISCHEN INCLINATION IN GÖTTINGEN.}
\noindent führten nicht einreihen wollen, da dieselben gar kein Vertrauen verdienen. Wie sehr unvollkommen das von \textsc{Mayer} gebrauchte Instrument war, zeigt die von ihm selbst S.\ 35 gegebene Probe, wo bei bleibender Stellung des Instruments zehn wiederholte Einstellungen Differenzen von mehr als einem Grade gaben. Seine Resultate für die Inclination selbst, von zwei verschiedenen Tagen, weichen um einen halben Grad von einander ab.

Eben so wenig verdiente meine eigne Beobachtung vom 23. Juni 1832, die in der \textit{Intens.\ vis magneticae terrestris} art.\ 27 angeführt ist, hier einen Platz, sowohl wegen der Unvollkommenheit des Instruments, als wegen des Locals in der Sternwarte, wo nicht sehr entferntes Eisenwerk das Resultat bedeutend afficiren, und zwar nachweislich eine Vergrösserung der Inclination hervorbringen musste.

Die angeführten Inclinationen lassen sich nun zwar sehr gut durch die Annahme einer jährlichen gleichförmigen Verminderung von $3$ Minuten oder genauer $3'\;2''3$ vereinigen, wenn man bei \textsc{Forbes} Beobachtungen sich an das Resultat der zweiten Nadel hält, und es bleiben nur Abweichungen übrig, die füglich dem Conspiriren der Beobachtungsfehler und der Schwankungen der Inclination zugeschrieben werden können. Da jedoch nach \textsc{Hansteens} Untersuchungen über die Beobachtungen an andern europäischen Orten die jährliche Abnahme allmählig langsamer geworden ist, so wird man die angegebene Zahl nur wie einen mittlern etwa für $1829$ gültigen Werth zu betrachten, und die Bestätigung und genauere Festsetzung der Ungleichförmigkeit erst von künftigen Beobachtungen zu erwarten haben.

\par\vspace{3.4\baselineskip}
\centerline{\rule{.256\linewidth}{.35pt}}

\clearpage
\SourceLeaf{499}\pdfbookmark[0]{Aufsätze über verschiedene Gegenstände der mathematischen Physik.}{orig-various-physics-title}\hypertarget{orig-various-physics-title}{}\zlabel{orig-various-physics-title}
\thispagestyle{empty}
\vspace*{.28\textheight}
\begin{center}
{\Large\addfontfeatures{LetterSpace=15}AUFSÄTZE\par}
\vspace{.09\textheight}
{\large ÜBER VERSCHIEDENE GEGENSTÄNDE\par}
\vspace{.09\textheight}
\resizebox{.80\linewidth}{!}{\Large\bfseries DER MATHEMATISCHEN PHYSIK.}
\end{center}
\clearpage
\fancyhead[L]{\small FUNDAMENTALGLEICHUNGEN.}
\SourceLeaf{501}\pdfbookmark[0]{Fundamentalgleichungen für die Bewegung schwerer Körper auf der rotirenden Erde.}{orig-rotating-earth-title}\hypertarget{orig-rotating-earth-title}{}\zlabel{orig-rotating-earth-title}
\GaussVSourceUnnumbered
\vspace*{.148\textheight}
\begin{center}
{\large\bfseries FUNDAMENTALGLEICHUNGEN\par}
\smallskip
{\Large\bfseries FÜR DIE BEWEGUNG SCHWERER KÖRPER\par}
\smallskip
{\normalsize\bfseries AUF DER ROTIRENDEN ERDE.\par}
\medskip
\rule{.62\linewidth}{.35pt}\par
\resizebox{.56\linewidth}{!}{\small\textsc{Benzenberg}. Versuche über das Gesetz des Falls. 1804.}\par
\rule{.62\linewidth}{.35pt}\par
\medskip
{\large\itshape Brief von Gauss an Benzenberg.\par}
\end{center}
\noindent\hfill{\small Braunschweig 1803. Februar 2.}\hspace*{.06\linewidth}\par
—\quad—\quad—\quad In der Theorie unsres Freundes \textsc{Olbers} ist eine Voraussetzung, die mir nicht zulässig scheint. Nemlich: \textit{dass der Körper während des Falls in einer Ebene bleibe.} Allein dies darf man, meiner Meinung nach, \textit{nicht} voraussetzen, wenn man den Widerstand der Luft in Betracht zieht, den man hier \textit{nothwendig} in Betracht ziehen muss, weil die geschlossene Abweichung nach Süden lediglich darauf beruht. Eine leichte Betrachtung zeigt nemlich folgendes: die Ebene $(\mathrm{A})$, in welcher der Körper sich ursprünglich zu bewegen anfängt, geht durch den Mittelpunkt der Erde (oder allgemeiner, der Attraction), und steht auf derjenigen Ebene $(\mathrm{B})$ senkrecht, in der der Meridian des Beobachtungsorts beim Anfang des Falls war. Allein man sieht leicht, dass die Lufttheile an allen Stellen der Ebene $\mathrm{A}$ schief dadurch gehen, bloss die gerade Linie ausgenommen, wo $\mathrm{A}$ von $\mathrm{B}$ geschnitten wird. Die Luft wirkt daher dem Körper nicht in dieser Ebene $\mathrm{A}$ entgegen, sondern treibt ihn daraus weg nach Norden, und es schien mir, dass der Effect davon gerade so gross sein würde, dass er die aus der Verspätung des Falls geschlossene Abweichung nach Süden aufhöbe.

Nachdem ich durch Ihren letzten Brief veranlasst war, aufs Neue an diese Materie zu denken, betrachtete ich in einer müssigen halben Stunde die Sache auf eine ganz verschiedene Art, und entwickelte die analytischen Gleichungen,
%
\par\clearpage
\SourceLeaf{502}\GaussVSourceFolio{496}{L}{FUNDAMENTALGLEICHUNGEN}
\noindent die die relative Bewegung des Körpers gegen die bewegte Erdoberfläche in sich fassen, aus den ersten Fundamentalsätzen der Dynamik, und hier fand ich zu meiner Verwunderung

1) die Abweichung nach Süden wiederum $0$ oder ganz unvermerklich:

2) die Abweichung nach Osten nur $\tfrac23$ von dem, was Dr.\ \textsc{Olbers} gefunden hat. Nemlich in Dr.\ \textsc{Olbers} Zeichen, wenn man den Widerstand der Luft vernachlässigt,
\[
=\frac{\tfrac43\pi\cos\psi.at}{86164}
\]
oder wenn man ihn mit in Betrachtung zieht, nach einer hier zureichenden Näherung
\[
=\frac{\tfrac43\pi\cos\psi.t}{86164}(\tfrac32a'-\tfrac12a)
\]
wo $a$ die Höhe ist, durch die der Körper in der Zeit $t$ im leeren Raume fallen würde, also $=\tfrac12g'tt$ [wo ferner $\psi$ die Polhöhe des Beobachtungsortes und $a'$ die wirkliche Fallhöhe bezeichnet].

Hienach finde ich für Ihre Versuche, indem ich die Pendellänge für Hamburg $=440.75$ Linien (woraus $g'$ fast eben so kommt, wie Dr.\ \textsc{Olbers} es annimmt), \textit{die Abweichung nach Osten} $3.951$ \textit{pariser Linien}; welches sehr genau mit Ihren Versuchen übereinstimmte, — da hingegen die Abweichung nach Süden nicht zu meinen Resultaten passt.

Diese Verschiedenheit in Ansehung der Abweichung nach Osten — veranlasste mich, Dr.\ \textsc{Olbers} Schlüsse darüber aufmerksamer durchzugehen, und die Ursache davon nachzuspüren. Wie mir scheint, liegt sie darin, \mbox{dass Dr.\ \textsc{Olbers}}
\par\noindent
\begin{minipage}[t]{.24\linewidth}
\vspace{.38\baselineskip}
\centering\resizebox{!}{44mm}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (395,752);
\begin{pgfinterruptboundingbox}
\draw[line width=2.3bp] (75,215) .. controls (140,109) and (253,62) .. (326,56);
\draw[line width=1.8bp] (75,215) -- (327,218);
\draw[line width=1.7bp] (327,56) -- (327,85);
\draw[line width=1.7bp] (327,106) -- (326,257);
\draw[line width=1.7bp] (326,270) -- (324,316);
\draw[line width=1.7bp] (324,326) -- (323,411);
\draw[line width=1.7bp] (323,438) -- (317,684);
\node[inner sep=0pt,outer sep=0pt] at (315,37) {\scalebox{3.8}{\ensuremath{m}}};
\node[inner sep=0pt,outer sep=0pt] at (45,201) {\scalebox{3.8}{\ensuremath{M}}};
\node[inner sep=0pt,outer sep=0pt] at (347,207) {\scalebox{3.8}{\ensuremath{R}}};
\node[inner sep=0pt,outer sep=0pt] at (316,708) {\scalebox{3.8}{\ensuremath{C}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}
\end{minipage}\hfill
\begin{minipage}[t]{.73\linewidth}
\vspace{0pt}
\noindent die wirkliche Bewegung des Körpers gegen Osten \textit{bloss} aus seiner tangentiellen ursprünglichen Geschwindigkeit ableitet, und von der daraus entspringenden Bewegung die gleichzeitige Bewegung des Fusses des Thurms abzieht, um die scheinbare Bewegung nach Osten zu haben. — Allein wenn die Fläche des Papiers die obige Ebene $\mathrm{A}$ vorstellt, $\mathrm{C}$ den Mittelpunkt der Erde, $\mathrm{mM}$ die wirkliche Bewegung des Körpers: so darf man, meiner Meinung nach, nicht ausser Acht lassen, dass selbst die Anziehung nach $\mathrm{C}$ während die Bewegung nicht mit $\mathrm{mC}$ parallel ist, und eben da-
\end{minipage}
\par\clearpage
\SourceLeaf{503}\GaussVSourceFolio{497}{R}{FÜR DIE BEWEGUNG SCHWERER KÖRPER AUF DER ROTIRENDEN ERDE.}
\noindent her die Geschwindigkeit nach Osten wirklich vermindert wird, daher der Körper, wenn er in $\mathrm{M}$ anlangt, nicht so weit nach Osten gekommen ist, als er mit der ursprünglichen Geschwindigkeit gekommen sein würde. Nach darüber geführter Rechnung finde ich auch, dass durch diese Betrachtung die scheinbare Bewegung nach Osten wirklich um den dritten Theil vermindert wird.

\Needspace{7\baselineskip}
\begin{center}{\large\itshape Brief von Gauss an Benzenberg.}\end{center}
\noindent\hfill{\small Braunschweig 1803. März 8.}\hspace*{.06\linewidth}\par
—\quad—\quad—\quad—\quad An unsern Freund \textsc{Olbers} habe ich vor acht Tagen einen kleinen Aufsatz über die Abweichung fallender Körper eingesandt. Heute erhalte ich darauf die Antwort:

1) die Abweichung nach Osten sei nur $\tfrac23$ von der, die er berechnet hätte:

2) dass er meinen Schlüssen, dass die Abweichung nach Süden $=0$ sei, nichts entgegenzusetzen habe, aber zu wissen wünsche, \textit{worin} eigentlich \textit{sein} Raisonnement fehlerhaft sei.

Ich bemerke hiebei noch folgendes:

Vorausgesetzt, dass meine Schlüsse in Ansehung der Abweichung nach Süden gewiss sind, so scheint mir der Grund von der von Dr.\ \textsc{Olbers} herausgebrachten Abweichung noch immer darin zu liegen, dass er voraussetzt, der Körper \textit{bleibe} auch bei widerstehender Luft in der auf den Meridian senkrechten, und durch den Mittelpunkt der Erde gehenden Ebene. Es scheint mir, dass diese Voraussetzung nothwendig gerechtfertigt werden müsse, aber ich zweifle, ob sie sich rechtfertigen lasse. Die kegelförmige Bewegung der Luft macht, dass die Lufttheile, worin der Körper ist, sobald die Erde aus ihrer ersten Lage gekommen, in einem Winkel durch jene Ebene gehen, den man nicht vernachlässigen darf, und wodurch es geschieht, dass der Körper, dem die Luft nicht in der Richtung dieser Ebene widersteht, aus der Ebene gegen Norden heraustritt: und ich bin noch immer der Meinung, dass sie aus der Verzögerung dadurch vollkommen compensirt wird. Es ist mir auch wahrscheinlich, dass \textsc{Guglielmini} eben dies hat sagen wollen, und dass er nur deswegen \textsc{Olbers} Beifall nicht erhalten hat, weil er sich nicht bestimmt genug erklärt. Ich hoffe indess zuversichtlich, dass entweder ich mit Dr.\ \textsc{Olbers}, oder Dr.\ \textsc{Olbers} mit mir vollkommen zu einerlei Überzeugung kommen werden. —\quad—\quad—

\par\GaussVSourceGathering{63}
\par\clearpage
\SourceLeaf{504}\GaussVSourceFolio{498}{L}{FUNDAMENTALGLEICHUNGEN}
\vspace*{.032\textheight}
\begin{center}{\large\itshape Fundamentalgleichungen für die Bewegung schwerer Körper\par auf der rotirenden Erde.}\end{center}
Die Lage eines Punkts wird auf eine doppelte Art bestimmt.

\textit{Erstens} durch seine senkrechten Abstände $X,Y,Z$, von drei auf einander senkrechten \textit{festen} Ebnen. Den gemeinschaftlichen Durchschnittspunkt dieser Ebnen, $C$, setzen wir in einen beliebigen Punkt der Erdaxe; die Ebene der $Z$ legen wir dem Aequator parallel; die Ebene der $Y$ in denjenigen Meridian, worin sich der anfängliche Ort des Körpers befindet; endlich die Ebene der $X$ in den auf den vorigen senkrechten Meridian. Die $Z$ sind positiv auf der Nordseite; die $X$ auf der Seite des anfänglichen Orts des Körpers, die $Y$ auf derjenigen Seite, wohin dieser anfängliche Ort durch die Rotation geführt wird.

\textit{Zweitens} durch die senkrechten Abstände $x,y,z$, von drei auf einander senkrechten \textit{beweglichen} d.\,i. gegen die Erde ruhenden und mit ihr rotirenden Ebnen. Am schicklichsten setzen wir den gemeinschaftlichen Durchschnittspunkt derselben in den anfänglichen Ort des Körpers. Die Ebene der $z$ setzen wir senkrecht auf die scheinbare Richtung der Schwere; die der $y$ in den Meridian: dadurch ist die auf beide senkrechte der $x$ von selbst bestimmt; Pole dieser drei Ebnen sind also resp.\ das scheinbare Zenith, der Ostpunkt, der Südpunkt, und \textit{diese} Pole sollen zugleich diejenigen Seiten der Ebnen bezeichnen, wo die Abstände $z,y,x$ positiv genommen werden.

Es sei jetzt für den Punkt $C$, $x=a$, $(y=0)$, $z=-c$; ferner die (scheinbare, nördliche) Polhöhe des Beobachtungsorts $\varphi$, und der Winkel, um den sich die Erde nach der Zeit $t$ gegen Osten bewegt hat, $\theta$. Unter diesen Voraussetzungen ergeben sich leicht folgende Gleichungen:
\[
\left.\begin{aligned}
x&=X\sin\varphi\cos\theta+Y\sin\varphi\sin\theta-Z\cos\varphi+a\\
y&=-X\sin\theta+Y\cos\theta\\
z&=X\cos\varphi\cos\theta+Y\cos\varphi\sin\theta+Z\sin\varphi-c
\end{aligned}\right\}\quad.\quad.\quad.\quad.\quad.\quad[1]
\]
\[
\left.\begin{aligned}
X&=(x-a)\sin\varphi\cos\theta-y\sin\theta+(z+c)\cos\varphi\cos\theta\\
Y&=(x-a)\sin\varphi\sin\theta+y\cos\theta+(z+c)\cos\varphi\sin\theta\\
Z&=-(x-a)\cos\varphi+(z+c)\sin\varphi
\end{aligned}\right\}\quad.\quad.\quad.\quad[2]
\]

\par\clearpage
\SourceLeaf{505}\GaussVSourceFolio{499}{R}{FÜR DIE BEWEGUNG SCHWERER KÖRPER AUF DER ROTIRENDEN ERDE.}
Die Coordinaten $X,Y,Z$ lassen sich einerseits als Functionen von $t$ allein, anderseits aber auch als Functionen der vier veränderlichen Grössen $\theta,x,y,z$ betrachten, und haben also in letzterer Hinsicht vier partielle Differentiale. Es ist demnach
\[
\begin{aligned}
\mathrm{d}X&=(\tfrac{\mathrm{d}X}{\mathrm{d}t})\mathrm{d}t=(\tfrac{\mathrm{d}X}{\mathrm{d}\theta})\mathrm{d}\theta+(\tfrac{\mathrm{d}X}{\mathrm{d}x})\mathrm{d}x+(\tfrac{\mathrm{d}X}{\mathrm{d}y})\mathrm{d}y+(\tfrac{\mathrm{d}X}{\mathrm{d}z})\mathrm{d}z\\
\mathrm{d}Y&=\mathrm{etc.}
\end{aligned}
\]
Die Geschwindigkeit des Körpers zerlegt sich, wie seine Bewegung, in drei partielle auf die Ebnen der $X,Y,Z$ senkrechte Geschwindigkeiten, die mithin $(\tfrac{\mathrm{d}X}{\mathrm{d}t})$, $(\tfrac{\mathrm{d}Y}{\mathrm{d}t})$, $(\tfrac{\mathrm{d}Z}{\mathrm{d}t})$ sind. Die Geschwindigkeiten des Luftelements hingegen, in welchem er sich jedesmal befindet, in Beziehung auf dieselben Ebnen sind offenbar $(\tfrac{\mathrm{d}X}{\mathrm{d}\theta})\tfrac{\mathrm{d}\theta}{\mathrm{d}t}$, $(\tfrac{\mathrm{d}Y}{\mathrm{d}\theta})\tfrac{\mathrm{d}\theta}{\mathrm{d}t}$, $(\tfrac{\mathrm{d}Z}{\mathrm{d}\theta})\tfrac{\mathrm{d}\theta}{\mathrm{d}t}$. Folglich die \textit{relativen} Geschwindigkeiten des Körpers nach diesen drei Richtungen
\[
\begin{aligned}
(\tfrac{\mathrm{d}X}{\mathrm{d}x})\tfrac{\mathrm{d}x}{\mathrm{d}t}+(\tfrac{\mathrm{d}X}{\mathrm{d}y})\tfrac{\mathrm{d}y}{\mathrm{d}t}+(\tfrac{\mathrm{d}X}{\mathrm{d}z})\tfrac{\mathrm{d}z}{\mathrm{d}t}&=\xi=\sin\varphi\cos\theta\tfrac{\mathrm{d}x}{\mathrm{d}t}-\sin\theta\tfrac{\mathrm{d}y}{\mathrm{d}t}+\cos\varphi\cos\theta\tfrac{\mathrm{d}z}{\mathrm{d}t}\\
(\tfrac{\mathrm{d}Y}{\mathrm{d}x})\tfrac{\mathrm{d}x}{\mathrm{d}t}+(\tfrac{\mathrm{d}Y}{\mathrm{d}y})\tfrac{\mathrm{d}y}{\mathrm{d}t}+(\tfrac{\mathrm{d}Y}{\mathrm{d}z})\tfrac{\mathrm{d}z}{\mathrm{d}t}&=\eta=\sin\varphi\sin\theta\tfrac{\mathrm{d}x}{\mathrm{d}t}+\cos\theta\tfrac{\mathrm{d}y}{\mathrm{d}t}+\cos\varphi\sin\theta\tfrac{\mathrm{d}z}{\mathrm{d}t}\\
(\tfrac{\mathrm{d}Z}{\mathrm{d}x})\tfrac{\mathrm{d}x}{\mathrm{d}t}+(\tfrac{\mathrm{d}Z}{\mathrm{d}y})\tfrac{\mathrm{d}y}{\mathrm{d}t}+(\tfrac{\mathrm{d}Z}{\mathrm{d}z})\tfrac{\mathrm{d}z}{\mathrm{d}t}&=\zeta=-\cos\varphi\tfrac{\mathrm{d}x}{\mathrm{d}t}+\sin\varphi\tfrac{\mathrm{d}z}{\mathrm{d}t}
\end{aligned}
\]
Die totale relative Geschwindigkeit ist folglich $=\BareRoot(\xi\xi+\eta\eta+\zeta\zeta)=u$, welches, wie die Entwickelung aus obigen Werthen leicht zeigt, $=\BareRoot(\tfrac{\mathrm{d}x^2}{\mathrm{d}t^2}+\tfrac{\mathrm{d}y^2}{\mathrm{d}t^2}+\tfrac{\mathrm{d}z^2}{\mathrm{d}t^2})$ wird. Der Widerstand der Luft ist dem Quadrate davon proportional, wir setzen ihn daher $=Muu$, und zerlegen ihn nach obigen drei Richtungen in $Mu\xi$, $Mu\eta$, $Mu\zeta$.

Wir sehen hier die Erde als ein Revolutions-Sphäroid an; die Richtung der Schwere geht daher durch die Erdaxe. Der Punkt, wo diese schneidet, liege um $q$ über $C$, oder es sei für denselben $Z=q$.

Setzt man nun ferner die Stärke der Gravitation $=p$ und
\[
XX+YY+(Z-q)^2=rr
\]
so ist nach den Grundsätzen der Dynamik
\par\clearpage
\SourceLeaf{506}\GaussVSourceFolio{500}{L}{FUNDAMENTALGLEICHUNGEN}
\[
\left.\begin{aligned}
0&=\frac{\mathrm{dd}X}{\mathrm{d}t^2}+\frac{pX}{r}+Mu\xi\\
0&=\frac{\mathrm{dd}Y}{\mathrm{d}t^2}+\frac{pY}{r}+Mu\eta\\
0&=\frac{\mathrm{dd}Z}{\mathrm{d}t^2}+\frac{p(Z-q)}{r}+Mu\zeta
\end{aligned}\right\}\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad[3]
\]
Aus obigen Werthen von $X,Y,Z$ in [2] findet man, wenn man für $\tfrac{\mathrm{d}\theta}{\mathrm{d}t}$, welches beständig ist, $n$ schreibt, folgende Gleichungen:
\[
\begin{aligned}
\frac{\mathrm{dd}X}{\mathrm{d}t^2}={}&\sin\varphi\cos\theta\frac{\mathrm{dd}x}{\mathrm{d}t^2}-\sin\theta\frac{\mathrm{dd}y}{\mathrm{d}t^2}+\cos\varphi\cos\theta\frac{\mathrm{dd}z}{\mathrm{d}t^2}\\
&-2n\sin\varphi\sin\theta\frac{\mathrm{d}x}{\mathrm{d}t}-2n\cos\theta\frac{\mathrm{d}y}{\mathrm{d}t}-2n\cos\varphi\sin\theta\frac{\mathrm{d}z}{\mathrm{d}t}-nnX\\[5pt]
\frac{\mathrm{dd}Y}{\mathrm{d}t^2}={}&\sin\varphi\sin\theta\frac{\mathrm{dd}x}{\mathrm{d}t^2}+\cos\theta\frac{\mathrm{dd}y}{\mathrm{d}t^2}+\cos\varphi\sin\theta\frac{\mathrm{dd}z}{\mathrm{d}t^2}\\
&+2n\sin\varphi\cos\theta\frac{\mathrm{d}x}{\mathrm{d}t}-2n\sin\theta\frac{\mathrm{d}y}{\mathrm{d}t}+2n\cos\varphi\cos\theta\frac{\mathrm{d}z}{\mathrm{d}t}-nnY\\[5pt]
\frac{\mathrm{dd}Z}{\mathrm{d}t^2}={}&-\cos\varphi\frac{\mathrm{dd}x}{\mathrm{d}t^2}+\sin\varphi\frac{\mathrm{dd}z}{\mathrm{d}t^2}
\end{aligned}\quad[4]
\]
Multiplicirt man die drei Gleichungen [3] resp.\ mit $\sin\varphi\cos\theta$, $\sin\varphi\sin\theta$, $-\cos\varphi$ und addirt die Producte; multiplicirt man zweitens eben diese Gleichungen mit $-\sin\theta$, $\cos\theta$, $0$; und drittens mit $\cos\varphi\cos\theta$, $\cos\varphi\sin\theta$, $\sin\varphi$, und addirt beidemale die Producte: so erhält man, nachdem man statt $\tfrac{\mathrm{dd}X}{\mathrm{d}t^2}$, $\tfrac{\mathrm{dd}Y}{\mathrm{d}t^2}$, $\tfrac{\mathrm{dd}Z}{\mathrm{d}t^2}$ ihre Werthe aus [4], statt $X,Y,Z$ die aus [2], und statt $\xi$, $\eta$, $\zeta$ die ihrigen substituirt hat, folgende drei neue:
\[
\begin{aligned}
0&=\tfrac{\mathrm{dd}x}{\mathrm{d}t^2}-2n\sin\varphi\tfrac{\mathrm{d}y}{\mathrm{d}t}+(x-a)(\tfrac pr-nn)+\cos\varphi(\tfrac{pq}{r}-nnZ)+Mu\tfrac{\mathrm{d}x}{\mathrm{d}t}\\
0&=\tfrac{\mathrm{dd}y}{\mathrm{d}t^2}+2n\sin\varphi\tfrac{\mathrm{d}x}{\mathrm{d}t}+2n\cos\varphi\tfrac{\mathrm{d}z}{\mathrm{d}t}+y(\tfrac pr-nn)+Mu\tfrac{\mathrm{d}y}{\mathrm{d}t}\\
0&=\tfrac{\mathrm{dd}z}{\mathrm{d}t^2}-2n\cos\varphi\tfrac{\mathrm{d}y}{\mathrm{d}t}+(z+c)(\tfrac pr-nn)-\sin\varphi(\tfrac{pq}{r}-nnZ)+Mu\tfrac{\mathrm{d}z}{\mathrm{d}t}
\end{aligned}
\]
Ist also der Körper gegen die Erde in Ruhe, oder $\mathrm{d}x=\mathrm{d}y=\mathrm{d}z=0$, so scheint er senkrecht auf die Ebnen der $x,y,z$ von den Kräften
\par\clearpage
\SourceLeaf{507}\GaussVSourceFolio{501}{R}{FÜR DIE BEWEGUNG SCHWERER KÖRPER AUF DER ROTIRENDEN ERDE.}
\[
\begin{gathered}
(x-a)(\tfrac pr-nn)+\cos\varphi(\tfrac{pq}{r}-nnZ)\\
y(\tfrac pr-nn)\\
(z+c)(\tfrac pr-nn)-\sin\varphi(\tfrac{pq}{r}-nnZ)
\end{gathered}
\]
sollicitirt zu werden. Ein schon in Bewegung begriffener Körper hingegen wird anders afficirt. Denn ausser dem Widerstande der Luft, der den Körper nach diesen Richtungen wie Kräfte, deren Maass $Mu\tfrac{\mathrm{d}x}{\mathrm{d}t}$, $Mu\tfrac{\mathrm{d}y}{\mathrm{d}t}$, $Mu\tfrac{\mathrm{d}z}{\mathrm{d}t}$ ist, treibt und folglich auf der rotirenden Erde völlig eben so wirkt, als er auf der ruhenden wirken würde, kommen nach jenen Richtungen noch die drei Kräfte
\[
-2n\sin\varphi\frac{\mathrm{d}y}{\mathrm{d}t},\quad 2n\sin\varphi\frac{\mathrm{d}x}{\mathrm{d}t}+2n\cos\varphi\frac{\mathrm{d}z}{\mathrm{d}t},\quad -2n\cos\varphi\frac{\mathrm{d}y}{\mathrm{d}t}
\]
hinzu, und diese sind es allein, wodurch die Rotation der Erde an fallenden Körpern sichtbar wird. Die bisherigen Schlüsse und Folgerungen sind streng und allgemein richtig.

Bei \textit{Versuchen}, die in dieser Hinsicht angestellt werden, geschieht allemal die Bewegung des Körpers in einem so kleinen Raume, dass man die Stärke der auf ruhende Körper wirkenden scheinbaren Schwere innerhalb desselben, als unveränderlich $=g$, und ihre Richtung als immer parallel, also senkrecht auf die Ebene der $z$ annehmen kann. Es wird also ohne Bedenken erlaubt sein, statt der obigen drei Grössen
\[
\begin{gathered}
(x-a)(\tfrac pr-nn)+\cos\varphi(\tfrac{pq}{r}-nnZ)\\
y(\tfrac pr-nn)\\
(z+c)(\tfrac pr-nn)-\sin\varphi(\tfrac{pq}{r}-nnZ)
\end{gathered}
\]
respective $0,0,g$ zu substituiren. \newline Dadurch werden die drei Fundamentalgleichungen
\[
\begin{aligned}
0&=\frac{\mathrm{dd}x}{\mathrm{d}t^2}-2n\sin\varphi\frac{\mathrm{d}y}{\mathrm{d}t}+Mu\frac{\mathrm{d}x}{\mathrm{d}t}\\
0&=\frac{\mathrm{dd}y}{\mathrm{d}t^2}+2n\sin\varphi\frac{\mathrm{d}x}{\mathrm{d}t}+2n\cos\varphi\frac{\mathrm{d}z}{\mathrm{d}t}+Mu\frac{\mathrm{d}y}{\mathrm{d}t}\\
0&=\frac{\mathrm{dd}z}{\mathrm{d}t^2}-2n\cos\varphi\frac{\mathrm{d}y}{\mathrm{d}t}+g+Mu\frac{\mathrm{d}z}{\mathrm{d}t}
\end{aligned}
\]
\par\clearpage
\SourceLeaf{508}\GaussVSourceFolio{502}{L}{FUNDAMENTALGLEICHUNGEN}
Die Integration dieser Gleichungen ist leicht, wenn man den Widerstand der Luft vernachlässigt, oder $M=0$ setzt. Man findet nemlich
\[
\begin{aligned}
x&=\mathfrak{A}-\mathfrak{D}\cos\varphi.t+\tfrac{1}{2n}\mathfrak{E}\sin\varphi\cos(2nt+\mathfrak{F})+\tfrac12\sin\varphi\cos\varphi.gtt\\
y&=\mathfrak{B}-\tfrac{1}{2n}\mathfrak{E}\sin(2nt+\mathfrak{F})+\tfrac{1}{2n}\cos\varphi.gt\\
z&=\mathfrak{C}+\mathfrak{D}\sin\varphi.t+\tfrac{1}{2n}\mathfrak{E}\cos\varphi\cos(2nt+\mathfrak{F})-\tfrac12\sin\varphi^2.gtt
\end{aligned}
\]
Auch ist es leicht, folgende Werthe der arbiträren Grössen zu entwickeln, wenn man voraussetzt, dass der Körper anfänglich gar keine scheinbare Geschwindigkeit hat:
\[
\begin{array}{lll}
\mathfrak{A}=-\tfrac{g}{4nn}\cos\varphi\sin\varphi,&\mathfrak{B}=0,&\mathfrak{C}=-\tfrac{g}{4nn}\cos\varphi^2\\
\mathfrak{D}=0,&\mathfrak{E}=\tfrac{g}{2n}\cos\varphi,&\mathfrak{F}=0
\end{array}
\]
Also
\[
\begin{aligned}
x&=\tfrac{g}{2n}\cos\varphi\sin\varphi(ntt-\tfrac{1}{2n}+\tfrac{1}{2n}\cos2nt)\\
y&=\tfrac{g}{2n}\cos\varphi(t-\tfrac{1}{2n}\sin2nt)\\
z&=-\tfrac12gtt+\tfrac{g}{2n}\cos\varphi^2(ntt-\tfrac{1}{2n}+\tfrac{1}{2n}\cos2nt)
\end{aligned}
\]
Diese Integration ist freilich nicht \textit{allgemein} zulässig, da obige Voraussetzung nur in so fern erlaubt ist, als der Körper sich von seinem anfänglichen scheinbaren Orte nicht weit entfernt. Für diesen Fall aber können wir die trigonometrischen Functionen in Reihen auflösen, und so wird
\[
\begin{aligned}
x&=\tfrac16\cos\varphi\sin\varphi.gnnt^4\quad.\quad.\quad.\\
y&=\tfrac13\cos\varphi.gnt^3\quad.\quad.\quad.\\
z&=-\tfrac12gtt+\tfrac16\cos\varphi^2.gnnt^4\quad.\quad.\quad.
\end{aligned}
\]
Da die Zeit des Falls nur wenige Secunden, also $nt$ höchstens einige Raumminuten beträgt, und (weil Radius $=1$) $1'=\tfrac{1}{3438}$, so wird $x$ und der zweite Theil von $z$ ganz unmerklich, also $y=-\tfrac23z\cos\varphi.nt$. Bei Dr.\ \textsc{Benzenbergs} Versuche im Michaelisthurme war $z=-235$ Fuss, $\varphi=53^0\,33'$, $t=4''$ Sonnenzeit, also $nt=\tfrac{366}{365}$ Raumminuten. Hieraus wird $y=3{,}91$ Linien.

\par\clearpage
\SourceLeaf{509}\GaussVSourceFolio{503}{R}{FÜR DIE BEWEGUNG SCHWERER KÖRPER AUF DER ROTIRENDEN ERDE.}
Wenn man bei der Integration obiger Gleichungen den Widerstand der Luft mit in Betrachtung ziehen will, so wird man sich mit Näherungen begnügen müssen; die Entwickelung der Werthe von $x,y,z$ in Reihen nach den Potenzen von $n$ und $M$ ist alsdann sehr leicht. Das höchste Glied von $x$ wird wie vorhin $=\tfrac16\cos\varphi\sin\varphi.gnnt^4$, und ist also von gar keiner Bedeutung; für $y$ und $z$ findet man mit Vernachlässigung der Quadrate und höhern Potenzen von $n$ und $M$ folgende Werthe:
\[
\begin{aligned}
y&=\tfrac13\cos\varphi.gnt^3-\tfrac{1}{12}\cos\varphi.Mggnt^5\\
z&=-\tfrac12gtt+\tfrac{1}{12}Mggt^4.
\end{aligned}
\]
Setzen wir also $-z$, den wirklichen Fall, $=f$; $\tfrac12gtt$ oder den Fall im luftleeren Raume $=f+\delta$, so ist
\[
y=\tfrac23\cos\varphi.nt(f+\delta)-\cos\varphi.nt\delta=\tfrac23\cos\varphi.nt(f-\tfrac12\delta)
\]
Für die Versuche in St.\ Michael, wo $f+\delta=241{,}47$ Fuss war, erhalten wir daher die Abweichung nach Osten $y=3{,}86$ Linien.

\par\vspace{.076\textheight}
\centerline{\rule{.282\linewidth}{.35pt}}
\clearpage
\fancyhead[L]{\small ACHROMATISCHE DOPPELOBJECTIVE.}
\SourceLeaf{510}\GaussVSourceUnnumbered\pdfbookmark[0]{Über die achromatischen Doppelobjective}{orig-achromatische_doppelobjective}\hypertarget{orig-achromatische_doppelobjective}{}\zlabel{orig-achromatische_doppelobjective}
\vspace*{.132\textheight}
\begin{center}
\resizebox{.826\linewidth}{!}{\Large ÜBER DIE ACHROMATISCHEN DOPPELOBJECTIVE}\par
\vspace{.36\baselineskip}
\resizebox{.350\linewidth}{!}{\large BESONDERS IN RÜCKSICHT}\par
\vspace{.36\baselineskip}
\resizebox{.852\linewidth}{!}{\large DER VOLLKOMMENERN AUFHEBUNG DER FARBENZERSTREUUNG.}\par
\vspace{1.65\baselineskip}
\vbox{\offinterlineskip
  \centerline{\rule{.790\linewidth}{.35pt}}
  \kern4.2pt
  \centerline{\resizebox{.526\linewidth}{!}{\small Zeitschrift für Astronomie und verwandte Wissenschaften}}
  \kern5pt
  \centerline{\resizebox{.862\linewidth}{!}{\small herausgegeben von B.\ \textsc{von Lindenau} und \textsc{Bohnenberger}. Bd.\ IV. N.\ XXX. 1817. December.}}
  \kern4.1pt
  \centerline{\rule{.783\linewidth}{.35pt}}
}
\par\vspace{.55\baselineskip}
\end{center}

Der schöne Aufsatz des Hrn.\ Prof.\ \textsc{Bohnenberger} über die achromatischen Objective im ersten Bande dieser Zeitschrift hat das Verdienst, einen für diese Theorie wichtigen Umstand zuerst zur Sprache gebracht zu haben. Ich bin dadurch veranlasst, einige frühere Untersuchungen wieder vorzunehmen und weiter zu entwickeln, deren Resultate ich hier mittheilen werde.

Man begnügte sich bisher bei den Doppelobjectiven, die Farbenzerstreuung für die der Axe unendlich nahen Strahlen, und die Abweichung wegen der Kugelgestalt für die Strahlen von mittlerer Brechbarkeit zu heben, wobei also für die Randstrahlen noch eine kleine Farbenzerstreuung zurückbleiben kann. Bei dieser Einrichtung ist die Berechnung des achromatischen Objectivs eine unbestimmte Aufgabe, d.\,i., zu jeder Kronglaslinse von positiver Brennweite, wie auch immer das Verhältniss der Halbmesser der Flächen sein mag, lässt sich eine Flintglaslinse berechnen, die mit jener vereinigt ein in obiger Bedeutung achromatisches Objectiv gibt. So viel ich weiss, haben bisher alle Optiker beide Flächen der Kronglaslinse convex angenommen: allein für das Verhältniss der beiden Halbmesser haben die Theoretiker sehr verschiedene Werthe in Vorschlag gebracht, je nachdem sie von diesem oder jenem Princip ausgingen. Will man mit \textsc{Euler} die Abweichung wegen der Gestalt bei der Kronglaslinse zu einem Kleinsten machen, so müssen die Halbmesser ungefähr in dem Verhältniss von
\par\clearpage
\SourceLeaf{511}\GaussVSourceFolio{505}{R}{ÜBER DIE ACHROMATISCHEN DOPPELOBJECTIVE ETC.}
\noindent 1 zu 7 stehen; sie müssen einander gleich sein, wenn man, wie \textsc{Klügel} in der analytischen Dioptrik, die möglich kleinsten Krümmungen zu haben wünscht; sollen die Brechungen selbst die möglich kleinsten werden, wie derselbe Schriftsteller in einer spätern Abhandlung sich vorsetzt, so müssen diese Brechungen einander gleich sein, und die Halbmesser nahe in dem Verhältniss von 1 zu 3 stehen. Es scheint nicht, dass alle diese verschiedenen Vorschläge hinlänglich motivirt sind. \textsc{Klügels} Augenmerk ist besonders die Abweichung wegen der Kugelgestalt gewesen, welche für \textit{alle} Strahlen in mathematischer Schärfe zu heben bekanntlich unmöglich ist: bei \textsc{Eulers} Behandlung dieser Rechnungen ist diese Abweichung eigentlich nur für die der Axe nächsten Strahlen gehoben, und es bleibt eine sehr nahe dem Biquadrat des Abstandes von der Axe proportionale, also für die Randstrahlen am meisten merkliche Abweichung zurück; oder wenn man mit \textsc{Klügel} die Rechnung so führt, dass die Abweichung für die Randstrahlen verschwindet, so kommt sie wieder bei den Zwischenstrahlen zum Vorschein, am merklichsten bei denen, deren Entfernung nahe $\tfrac{7}{10}$ von dem Halbmesser der Öffnung ist. Diese unvermeidlich übrigbleibende Abweichung wegen der Gestalt so unschädlich wie möglich zu machen, war \textsc{Klügels} Absicht bei der Wahl des Verhältnisses der beiden ersten Halbmesser: es erhellt jedoch nicht klar genug weder, dass wirklich dieser Zweck bei dem gewählten Verhältniss am allerbesten erreicht werde, noch, dass dieser Zweck wichtig genug sei, um ihn vorzugsweise allein zur Grundlage der Bestimmung dieses Verhältnisses zu machen. Finden nemlich noch \textit{andere} Unvollkommenheiten bei einem solchen Objectiv statt, die beträchtlich grösser sind als die von der nicht ganz zu hebenden Abweichung wegen der Gestalt herrührenden, so ist es offenbar wichtiger, jene als diese zu berücksichtigen.

Aus dieser Ursache wird es vortheilhafter sein, die Freiheit, die man in der Bestimmung des Verhältnisses der beiden ersten Halbmesser hat, zur Verminderung oder Wegschaffung der Farbenzerstreuung bei den Randstrahlen zu benutzen. In der That hat Hr.\ Prof.\ \textsc{Bohnenberger} durch Rechnung gezeigt, dass in dieser Beziehung das Verhältniss 2 zu 3 dem Verhältnisse 1 zu 3 vorzuziehen ist, indem bei dem ersten eine beträchtlich kleinere Farbenzerstreuung der Randstrahlen bewirkt wird, ohne dass die übriggebliebene Abweichung wegen der Kugelgestalt erheblich geworden wäre. Inzwischen bleibt auch bei Hrn.\ Prof.\ \textsc{Bohnenbergers} Einrichtung noch eine Farbenzerstreuung der Randstrahlen zurück,
\par\GaussVSourceGathering{64}
%
\par\clearpage
\SourceLeaf{512}\GaussVSourceFolio{506}{L}{ÜBER DIE ACHROMATISCHEN DOPPELOBJECTIVE BESONDERS IN RÜCKSICHT}
\noindent die noch mehr zu vermindern oder ganz wegzuschaffen sehr wünschenswerth wäre. Da Hr.\ Prof.\ \textsc{Bohnenbergers} zu diesem Zwecke angestellte Versuche, der Äusserung S.\ 392 zufolge, ohne Erfolg gewesen sind, und die Vermuthung zu begründen scheinen könnten, dass dies unmöglich sei, so hat mich dies zu einer besondern Untersuchung veranlasst, aus der sich, was mir sehr merkwürdig scheint, das Gegentheil ergeben hat.

Die vollkommne Wegschaffung der Farbenzerstreuung bei den Randstrahlen und den der Axe nächsten Strahlen ist nemlich allerdings möglich, oder bestimmter, es lässt sich ein Objectiv berechnen, welches alle Strahlen von zwei bestimmten Farben, sowohl diejenigen, welche in einer bestimmten Entfernung von der Axe, als die, welche unendlich nahe bei derselben (und zwar, wie hier immer vorausgesetzt wird, mit ihr parallel) auffallen, in Einen und demselben Punkt vereinigt. Dies Objectiv erhält eine von den bisher ausschliesslich angewandten ganz abweichende Form, so dass beide Linsen convex-concav werden und die convexen Flächen dem Gegenstande zukehren. Inzwischen obgleich hierdurch grössere Brechungen vorkommen als bei andern Einrichtungen, ist dennoch die übrig bleibende unvermeidliche Abweichung wegen der Gestalt noch sehr unbedeutend, und also die Vereinigung \textit{aller} auf das Objectiv parallel mit der Axe auffallenden Strahlen vollkommener als bei irgend einer andern Einrichtung. Es wäre daher wohl der Mühe werth, dass geschickte Künstler diese neue Form versuchten. Es kann vielleicht sein, dass gegenwärtig dabei noch \textit{practische} Schwierigkeiten statt finden; eine davon wird die sein, dass die Glasstücken, aus denen die Linsen geschliffen werden sollen, eine grössere Dicke haben müssen. Allein bei der immer fortschreitenden Vollkommenheit des technischen Theils der Dioptrik steht zu hoffen, dass Schwierigkeiten der Art zu besiegen sein werden, und dann ist es an der Mathematik, das Ideal der Form zur vollkommensten Vereinigung zu geben.

Die von mir geführte Rechnung soll übrigens bloss als Beispiel dienen, das Gesagte zu bestätigen, nicht aber dazu, dass Künstler diese Maasse genau befolgen sollen. Es ist unumgänglich nothwendig, dass für die Glasarten, aus denen ein vollkommenes Objectiv geschliffen werden soll, die Brechungs- und Zerstreuungsverhältnisse erst besonders mit möglichster Schärfe bestimmt, und die Maasse des Objectivs diesem gemäss von Neuem berechnet werden. In meiner Rechnung habe ich genau dieselben Zahlen zum Grunde gelegt, nach denen~Hr.
\par\clearpage
\SourceLeaf{513}\GaussVSourceFolio{507}{R}{DER VOLLKOMMNERN AUFHEBUNG DER FARBENZERSTREUUNG.}
\expandafter\def\csname HistoricalNoteText513\endcsname{%
  \resizebox{.91\linewidth}{!}{[Dicke der ersten Linse $=200$, der zweiten $=80$ Abstand zwischen beiden Linsen $=50$.}\par
  \noindent\(
    \vcenter{\hbox{\makebox[.396\linewidth][l]{%
      \resizebox{.352\linewidth}{!}{\shortstack[l]{Exponenten der Brechungsverhältnisse\\
      bezüglich für Kronglas und Flintglas]}}}}}
    \left\{\begin{array}{@{}l@{\enspace}l@{\enspace}l@{\enspace}c@{}}
      1.525976&1.62173&\text{viol.}&\text{Strahlen}\\
      1.515162&1.60177&\text{mittl.}&\text{—}\\
      1.504348&1.58181&\text{rothe}&\text{—}
    \end{array}\right\}
  \)%
}
\noindent Prof.\ \textsc{Bohnenberger} gerechnet hat: auch dieselbe Dicke und Entfernung der Linsen habe ich beibehalten\HistoricalNote{513}. Da aber bei der neuen Einrichtung die convexe Fläche der Flintglaslinse eine stärkere Krümmung hat, als die concave der Kronglaslinse, so können beide Linsen einander näher kommen (welches auch in einer andern hier nicht weiter auszuführenden Rücksicht vortheilhafter sein wird); ja, wenn die Künstler sonst keine Bedenklichkeit dagegen haben, kann der Zwischenraum ganz wegfallen, oder die Linsen können einander in der Axe berühren. Es versteht sich, dass dies einige Modification der Krümmungshalbmesser nach sich ziehen wird.

Es gehört nicht zu meiner Absicht, den mathematischen Theil dieser Untersuchung hier zu entwickeln. Ich bemerke nur, dass die Aufgabe, wenn man die Abweichung wegen der Gestalt nach \textsc{Eulers} Art betrachtet, und Dicke und Entfernung der Glaslinse bei Seite setzt, auf eine Gleichung des vierten Grades führt, welche zwei reelle Wurzeln hat. Die hieraus sich ergebende genäherte Auflösung dient zur Grundlage einer indirecten Rechnung, durch welche alles genau in Übereinstimmung gebracht wird. Für Mathematiker wird diese Andeutung hinreichen. Die eine reelle Wurzel jener Gleichung muss übrigens verworfen werden, weil mit ihr zu starke Krümmungen der Glasflächen zusammenhängen, und die unvollkommene Aufhebung wegen der Gestalt zu sehr fühlbar machen würden.

Das Resultat meiner Rechnung ist nun folgendes:

Wenn die Halbmesser der Reihe nach zu
\[
+3415{,}287;\quad -10133{,}007;\quad +4207{,}421;\quad -2807{,}320
\]
angenommen werden, so vereinigen sich die rothen und violetten Strahlen, sowohl die, welche unendlich nahe bei der Axe, als die, welche in der Entfernung $1083{,}687$ auffallen, alle in Einem Punkt der Axe, dessen Entfernung von der letzten Fläche $=28293{,}3$ wird. Wird jene Entfernung von der Axe, bei welcher der Einfallswinkel $18^0\,30'$ ist, als Halbmesser der Öffnung angenommen, so ist der Durchmesser der Öffnung sehr nahe $\tfrac{1}{13}$ der Brennweite. Um~beurthei-
\par\GaussVSourceGathering{64\textsuperscript{*}}
\par\clearpage
\SourceLeaf{514}\GaussVSourceFolio{508}{L}{ÜBER DIE ACHROMATISCHEN DOPPELOBJECTIVE ETC.}
\noindent len zu können, wie gross die noch übrig bleibende Abweichung wegen der Gestalt für die Strahlen zwischen dem Rande und der Axe wird, habe ich die Vereinigungsweiten für den Einfallswinkel $13^0$ berechnet und gefunden
\[
\begin{array}{ll}
28289{,}3&\text{für die rothen}\\
28290{,}0&\text{für die violetten Strahlen.}
\end{array}
\]

Ich kann nicht umhin, hier noch eine Erinnerung über eine Äusserung des Hrn.\ Prof.\ \textsc{Bohnenberger} in dem erwähnten Aufsatze beizufügen. Ich halte nemlich dafür, dass es am vortheilhaftesten ist, die Abweichung wegen der Gestalt genau für die Randstrahlen zu heben. Hr.\ Prof.\ \textsc{Bohnenberger} hat S.\ 279 dieses Verfahren wie mir deucht mit Unrecht getadelt. Man könnte, sagt er, wenn die Abweichung für die Randstrahlen genau gehoben sei, die Öffnung ohne Schaden der Deutlichkeit bis dahin vergrössern, wo die Abweichung wieder der grössten Abweichung der Zwischenstrahlen gleich werde, und es sei daher am vortheilhaftesten, die Abweichung nicht für die Randstrahlen, sondern für Strahlen zwischen dem Rande und der Axe zu heben. Dies würde allerdings wahr sein, wenn die übrigbleibende Abweichung jenseits und diesseits der Entfernung, für welche sie gehoben ist, \textit{einerlei Zeichen} hätte, was aber nicht der Fall ist. Man könnte zwar hiegegen mit einigem Schein einwenden, dass es bei der Längenabweichung auf das Zeichen gar nicht ankomme, und dass positive und negative Abweichungen eine und dieselbe Undeutlichkeit im Auge hervorbringen. Allein hiebei nähme man offenbar stillschweigend an, dass das Ocular immer genau für das deutliche Sehen desjenigen Bildes gestellt sei, welches durch die der Axe nächsten Strahlen hervorgebracht wird, und dies kann doch nicht eingeräumt werden. Man mag dies Bild immerhin das Hauptbild nennen: es fällt mit dem von den Randstrahlen hervorgebrachten Bilde zusammen, wenn die Abweichung für diese gehoben ist, und alle übrigen Bilder werden dann (wenigstens allgemein zu reden) jenseits oder diesseits des Hauptbildes liegen. Da man nun das Ocular immer so stellt, dass die Undeutlichkeit so klein wie möglich wird, so sieht man gerade das Hauptbild am wenigsten deutlich, und jede Vergrösserung der Öffnung vergrössert auch die Undeutlichkeit. Eine ausführlichere Erörterung dieses Umstandes würde mich hier zu weit abführen.

\par\vspace{1.55\baselineskip}
\centerline{\rule{.255\linewidth}{.35pt}}
\clearpage
\fancyhead[L]{\small BRIEF AN BRANDES.}
\SourceLeaf{515}\GaussVSourceUnnumbered\pdfbookmark[0]{Brief von Gauss an Brandes}{orig-brief_brandes}\hypertarget{orig-brief_brandes}{}\zlabel{orig-brief_brandes}
\expandafter\def\csname HistoricalNoteText515\endcsname{[Über die achromatischen Doppelobjective besonders in Rücksicht der vollkommnern Aufhebung der Farbenzerstreuung.]}
\vspace*{.062\textheight}
\begin{center}
\vbox{\offinterlineskip
  \centerline{\rule{.780\linewidth}{.35pt}}
  \kern4pt
  \centerline{\resizebox{.502\linewidth}{!}{\small \textsc{Gehler}'s Physikalisches Wörterbuch.\quad 1831.\quad Artikel:}}
  \kern3.8pt
  \centerline{\resizebox{.888\linewidth}{!}{\small Linsenglas, Berechnungen über achromatische und aplanatische Linsengläser aus zwei Glaslinsen.}}
  \kern7.3pt
  \centerline{\rule{.780\linewidth}{.35pt}}
}
\par\vspace{1.07\baselineskip}
\resizebox{.345\linewidth}{!}{\large\itshape Brief von Gauss an Brandes.}\par
\end{center}

Auf Veranlassung Ihres Briefes habe ich eine freie Stunde auf den in jenem Aufsatze\HistoricalNote{515} am Ende kurz erwähnten Umstand gewandt. Der eigentliche Sinn der dortigen Bemerkung scheint nicht von allen ganz richtig aufgefasst zu sein, aber auch meine Angabe bedarf einer kleinen Modification. Ich finde nemlich jetzt durch eine \textit{tiefer eindringende} Untersuchung, dass die Undeutlichkeit, die in dem Ausdrucke für die Längen-Abweichung von der vierten Potenz des Abstandes der auffallenden Strahlen von der Axe abhängt, den möglich kleinsten Total-Einfluss hat, wenn man das Objectiv so construirt, dass diejenigen Strahlen, die unendlich nahe bei der Axe einfallen, und diejenigen, die in einer Entfernung $=R.\BareRoot{\tfrac65}$ auffallen würden, (wo $R=$ Radius des Objectivs ist) in \textit{einem} Punkte $A$ sich vereinigen, wobei das Ocular dann so steht, dass man denjenigen Punkt der Axe, wo die Strahlen, die in der Entfernung $=(\tfrac35-\tfrac{\BareRoot{6}}{10})R$ und $=(\tfrac35+\tfrac{\BareRoot{6}}{10})R$ von der Axe aufgefallen sind, sich alle vereinigen, deutlich sieht. Denken Sie Sich nemlich durch diesen Punkt eine auf die Axe senkrechte Ebene, so ist das Bild desto undeutlicher, je grösser der Kreis um $A$ ist, den die von einem Punkte des Objects auf das Objectivglas gefallenen Strahlen füllen, doch so, dass die Intensität der Strahlen an jeder Stelle dieses Kreises mit berücksichtigt werden muss. Hiebei ist nun einige Willkürlichkeit; ich halte für das zweckmässigste, hier nach denselben Principien zu verfahren, die der Methode der kleinsten Quadrate zum Grunde liegen. Ist nemlich $\mathrm{d}s$ ein Element dieses Kreises, $\rho$ die Entfernung des Elements von $A$, und $i$ die Intensität der Strahlen daselbst, so nehme ich an, dass $\int i\rho\rho\,\mathrm{d}s$ als das Maass der Total-Undeutlich-
\par\clearpage
\SourceLeaf{516}\GaussVSourceFolio{510}{L}{ÜBER DIE ACHROMATISCHEN DOPPELOBJECTIVE ETC.}
\noindent keit zu betrachten sei, und mache dies zu einem Minimum. Ich finde dabei folgende Resultate: 1. Construirte man das Objectiv so, dass dasjenige Glied der Längen-Abweichung, welches von dem Quadrate der Entfernung von der Axe abhängt, $=0$ wird, und setzte das Ocular so. dass $A$ dahin fällt, wo die der Axe unendlich nahen Strahlen diese schneiden, so sei der Werth dieses Integrals $=E$. 2. Stellte man aber \textit{bei derselben Einrichtung} das Ocular so, dass das Integral so klein wird, wie es bei dieser Einrichtung werden kann (wobei $A$ der Vereinigungspunkt der in der Entfernung $=R\BareRoot[4]{\tfrac12}$ auffallenden Strahlen sein wird), so ist das Integral $=\tfrac14E$. 3. Dagegen ist bei der obigen Einrichtung und der vortheilhaftesten Stellung des Oculars das Integral $=\tfrac{1}{100}E$, als absolutes Minimum. Obiges Resultat, dass nemlich mit dem Vereinigungspunkte der der Axe unendlich nahen Strahlen ein bloss \textit{fingirtes} Bild (von Strahlen aus grösserer Distanz von der Axe als der Halbmesser des Objectivs) vereinigt werden soll, ist anfangs sehr überraschend und paradox scheinend; aber bei näherer Betrachtung sieht man den eigentlichen Grund leicht ein. Jenes erste \textit{sogenannte} Hauptbild (von Strahlen sehr nahe bei der Axe) ist nemlich dabei gleichsam das Unwichtigste wegen seiner geringen Intensität, viel wichtiger ist, dass die Strahlen von den der Peripherie näheren Ringen des Objectivs \textit{unter sich} besser zusammen gehalten werden, was bei jener Einrichtung am besten erreicht wird. Es thut mir leid, dass die Grenzen eines Briefes jetzt grössere Ausführlichkeit nicht gestatten; der scharfe Calcül lässt sich nichts abstreiten und bei einem vagen Raisonnement übersieht man leicht einen wesentlichen Umstand; allein für den Kenner werden diese Winke schon zureichen.

Allgemein finde ich, dass immer \textit{bei der vortheilhaftesten Stellung des Oculars} jenes Integral $=\tfrac14E(1-\tfrac85\mu\mu+\tfrac23\mu^4)$ wird, wenn das Objectiv so construirt ist, dass Strahlen aus der Entfernung $\mu R$ von der Axe sich mit dem (oben sogenannten) Hauptbilde in einem Punkte vereinigen. Dies ist ein Minimum für $\mu=\BareRoot{\tfrac65}$ und ist dann $=\tfrac{1}{100}E$; für $\mu=1$ wäre es nur $=\tfrac{1}{60}E$ und für $\mu=$ unendlich klein, $=\tfrac14E$. Nicht allein hat also hienach \textsc{Bohnenberger} Unrecht, sondern auch ich habe damals Unrecht gehabt, aber insofern, als ich noch nicht weit genug von \textsc{Bohnenberger} abgewichen bin. Ich hatte damals bloss die \textit{ganze Grösse} des undeutlichen Bildes berücksichtigt, ohne auf die ungleiche Intensität der einzelnen Theile Rücksicht zu nehmen.

\par\centerline{\rule{.255\linewidth}{.35pt}}
\clearpage
\fancyhead[L]{\small BERICHTIGUNG DER SCHNEIDEN EINER WAAGE.}
\SourceLeaf{517}\GaussVSourceUnnumbered\pdfbookmark[0]{Berichtigung der Schneiden einer Waage}{orig-schneiden_waage}\hypertarget{orig-schneiden_waage}{}\zlabel{orig-schneiden_waage}
\vspace*{.67in}
\begin{center}
\resizebox{.646\linewidth}{!}{{\large [BERICHTIGUNG DER SCHNEIDEN EINER WAAGE.]}}\par
\vspace{.20in}
\begin{minipage}{.596\linewidth}
\centering
\hrule height .35pt
\vspace{1.6mm}
\noindent\resizebox{.766\linewidth}{!}{\small Göttingische gelehrte Anzeigen.\quad 1837 März 13.}\par
\vspace{1.6mm}
\hrule height .35pt
\end{minipage}
\par\vspace{.09in}
\end{center}

In der Sitzung der Königl.\ Gesellschaft der Wissenschaften vom 28. Januar nahm der Hofr.\ \textsc{Gauss} von der Vorlesung des Hrn.\ Prof.\ \textsc{Weber}, über welche im 22. Stücke dieser Blätter Bericht abgestattet ist, Veranlassung, einen Vortrag über einen nahe verwandten Gegenstand zu halten, von welchem wir den Hauptinhalt hier zur Anzeige bringen.

Er betrifft eine neue Berichtigungsmethode zur Erfüllung einer wesent\-lichen Bedingung bei den feineren Hebelwaagen, deren Wichtigkeit bisher nicht genug gewürdigt zu sein scheint. Solche Waagen haben drei prismatische Schneiden; die eine nach unten gekehrte, in der Mitte des Waagebalkens, ruht auf einem harten horizontalen Lager von Stein oder Stahl, und dient als Drehungsaxe bei dem Spiel des Waagebalkens; die beiden andern an den Enden des Waagebalkens sind aufwärts gerichtet, und auf jeder derselben schwebt das Tragestück, woran die Waageschale hängt. Die Tragestücke selbst sind von gehärtetem Stahl, und ihre unteren, auf den Schneiden aufliegenden Flächen vollkommen plan und hochpolirt.

Eine wesentliche Bedingung ist nun, dass diese beiden äussern Schneiden mit der mittleren parallel sein sollen. In der That. da vor jedem Umtausch der Gewichte in einer Schale die Waage erst gehemmt und dabei das Tragestück von der Schneide abgehoben wird, so ist nie darauf zu rechnen, dass sich nach Aufhebung der Hemmung das Tragestück \textit{genau} wieder eben so auf die Schneide legt, wie zuvor: dies ist zwar unschädlich, wenn die betreffende Schneide mit der mittleren parallel ist, verursacht aber ein verändertes Moment, wenn eine Divergenz der Schneiden statt findet. Eine unvollkommene Berichtigung in dieser Beziehung ist eine Hauptursache, warum bei oft wiederholten Wägungen zuweilen bedeutend grössere Abweichungen in den Resultaten sich zeigen, als man

\par\clearpage
\SourceLeaf{518}\GaussVSourceFolio{512}{L}{BERICHTIGUNG DER SCHNEIDEN EINER WAAGE.}
\noindent sonst von der vortrefflichen Arbeit und der Empfindlichkeit einer Waage erwarten sollte.

Die Mittel, deren sich die Künstler zur Berichtigung des Parallelismus der Schneiden bisher gewöhnlich bedient haben, sind nicht geeignet, alle zu wünschende Schärfe zu geben; auch ist es, bei feinen Waagen wie bei astronomischen Instrumenten, nicht der Verfertiger, von dem man die feinste Berichtigung zu fordern hat, sondern diese kommt dem zu, der die Waage gebraucht.

Das Verfahren, dessen sich der Hofr.\ \textsc{Gauss} zu dieser Berichtigung mit dem besten Erfolge bedient hat, beruht auf folgenden Gründen.

Bei den Schwingungen des Waagebalkens verändert die zu prüfende äussere Schneide zwar ihre Lage im Raume; diese verschiedenen Lagen sind aber alle unter einander parallel, wenn diese Schneide mit der (ruhenden) mittleren parallel ist. Anders verhält es sich dagegen, wenn die äussere Schneide der mittleren nicht parallel ist. Nehmen wir, um die Vorstellung zu fixiren, an, dass die äussere Schneide zwar mit der mittleren in Einer Ebene liege, dass aber die Richtungen der beiden Schneiden abwärts vom Beobachter divergiren. In diesem Falle wird bei dem Spiele des Waagebalkens die äussere Schneide sich auf einer Kegelfläche bewegen; ihr abwärts gekehrtes Ende wird, relativ gegen das nähere Ende, steigen oder sinken, so wie der Hebelarm, an welchem diese Schneide sich befindet, steigt oder sinkt. Dasselbe wird von dem die Schneide stets berührenden Tragestücke gelten.

Welcher von beiden Fällen nun statt finde, lässt sich erkennen, wenn auf dem Tragestücke ein Planspiegel befestigt ist. Am vortheilhaftesten ist es, diesen Spiegel so anzubringen, dass seine Ebene nahe senkrecht zu der Schneide ist, obwohl man darin nicht zu ängstlich zu sein braucht. In dem ersten der beiden Fälle bleibt der Spiegel, während des Spiels des Waagebalkens, sich selbst parallel, im zweiten nicht; im ersten Falle wird also das Bild eines in schicklicher Entfernung vor dem Spiegel sich befindenden Gegenstandes unverrückt bleiben, im zweiten hingegen (wie man leicht übersieht), mit dem betreffenden Hebelarme steigen oder sinken. Das umgekehrte würde statt finden, wenn die beiden Schneiden anstatt abwärts vom Beobachter zu divergiren, convergiren, es würde dann nemlich mit dem Steigen des Waagebalkenarmes ein Sinken des Bildes, und umgekehrt, verbunden sein.

Nun lässt sich, wenn der Spiegel ein sehr vollkommner ist, selbst eine

\par\clearpage
\SourceLeaf{519}\GaussVSourceFolio{513}{R}{BERICHTIGUNG DER SCHNEIDEN EINER WAAGE.}
\noindent äusserst kleine Verrückung des Bildes sicher und scharf mit einem Fernrohre erkennen. Der Hofr.\ \textsc{Gauss} gebrauchte als Gegenstand eine etwa 5 Meter vor dem Spiegel vertical aufgerichtete, in Millimeter eingetheilte Scale; das 35 mal vergrössernde Fernrohr stand in nahe eben so grosser Entfernung. Es erschien so das Bild eines Millimeters etwa 20 Secunden gross, wovon man noch Zehntel schätzen kann. So lange die Schneide noch nicht vollkommen berichtigt war, ging das Bild der Scale an dem Fadenkreuze des Fernrohrs auf das regelmässigste auf und ab, wie der Waagebalken seine Schwingungen machte.

Für mathematisch gebildete Leser bedarf es blos der Andeutung, dass auf diese Weise nicht blos erkannt werden kann, nach welcher Seite eine Divergenz statt findet, sondern auch, hinreichend genau, wie gross dieselbe ist, wodurch, verbunden mit der Kenntniss der Weite der Gewinde der Correctionsschrauben, das Correctionsgeschäft in einen sichern Gang gebracht wird.

Der Vollständigkeit wegen mögen noch ein Paar andere Umstände hier erwähnt werden.

Wenn man einen etwas grossen Spiegel anwendet (der vom Hofr.\ \textsc{Gauss} gebrauchte, auf das Tragestück vermittelst einer eigenen Vorrichtung befestigte, hat 75 Millimeter Höhe), so ist es nothwendig, die Schalen mit hinlänglich schweren Gewichten zu belasten, weil sonst das Tragestück seitwärts umschlagen würde.

Es ist oben vorausgesetzt, dass die zu prüfende äussere Schneide mit der mittleren in Einer Ebene liege, also, wenn man die mittlere genau horizontal gestellt hat, bei horizontalem Stande des Waagebalkens gleichfalls horizontal sei, und nur etwa seitwärts divergire. Gewöhnlich wird aber diese Voraussetzung auch nicht in äusserster Schärfe statt finden, sondern, die äussere Schneide bei jener Stellung etwas geneigt, oder das eine Ende etwas höher sein können als das andere. Man erkennt dies, bei der beschriebenen Prüfungsmethode, daran, wenn beim Steigen des Waagebalkenarmes das Spiegelbild sich zugleich seitwärts, und beim Sinken nach der entgegengesetzten Seite bewegt. Inzwischen muss bemerkt werden, dass dieser Fehler, wenn er vorhanden ist, an einer Waage von einem geschickten Künstler jedenfalls viel zu klein sein wird, um einen noch merklichen Fehler in den Resultaten der Wägungen hervor zu bringen, und dass man daher auch bei den besten Waagen keine Correctionsmittel zur Wegschaffung dieses Theils des Nicht-Parallelismus angebracht hat.

\par\centerline{\rule{.255\linewidth}{.35pt}}
\GaussVSourceGathering{65}
\clearpage
\fancyhead[L]{}
\SourceLeaf{521}\pdfbookmark[0]{Physikalische Beobachtungen}{orig-physikalische_beobachtungen}\hypertarget{orig-physikalische_beobachtungen}{}\zlabel{orig-physikalische_beobachtungen}
\GaussVSourceUnnumbered
\vspace*{57mm}
\begin{center}
\resizebox{.430\linewidth}{!}{{\Large\addfontfeatures{LetterSpace=32}PHYSIKALISCHE}}\par
\vspace{24mm}
\resizebox{.685\linewidth}{!}{{\LARGE\addfontfeatures{LetterSpace=38}BEOBACHTUNGEN.}}\par
\end{center}
\GaussVSourceGathering{65\textsuperscript{*}}
\clearpage
%
\fancyhead[L]{\small MAGNETISCHE BEOBACHTUNGEN.}
\SourceLeaf{523}\GaussVSourceUnnumbered\pdfbookmark[0]{Nordlicht vom 7. Januar 1831}{orig-nordlicht_1831_januar}\hypertarget{orig-nordlicht_1831_januar}{}\zlabel{orig-nordlicht_1831_januar}
\vspace*{2.24in}
\begin{center}
\begin{minipage}{.600\linewidth}
\centering
\hrule height .35pt
\vspace{1.6mm}
\noindent\resizebox{.828\linewidth}{!}{\small Göttingische gelehrte Anzeigen.\quad 1831. Februar 28.}\par
\vspace{1.6mm}
\hrule height .35pt
\end{minipage}
\par\vspace{.08in}
\end{center}

Herr Prof.\ \textsc{Gerling} in Marburg hat der Königl.\ Societät eine Notiz über seine Wahrnehmung
\begin{center}
\resizebox{.528\linewidth}{!}{{\itshape des am 7. Januar d.\ J. gesehenen Nordlichts}}
\end{center}
\noindent vorgelegt, welche zwar im Allgemeinen mit dem, was von andern Orten her bereits bekannt geworden ist, übereinstimmt, aber daneben noch einen, besonderer Aufmerksamkeit werthen, und wie es scheint bisher noch nicht hinlänglich gewürdigten Umstand berührt, daher wir hier einen Auszug aus derselben mittheilen.

Das Phänomen war in Marburg schon von 6 Uhr an gesehen. Herr \textsc{Gerling} erhielt aber erst um 8 Uhr eine Benachrichtigung davon, und damals war am ganzen nordlichen Himmel, so tief herab wie die Aussicht aus den Fenstern seiner Wohnung reichte, gar nichts Ungewöhnliches zu erkennen. Allein gegen 9 Uhr zeigten sich wieder auffallende rothe Streifen am nordlichen Himmel, und Herr \textsc{Gerling} begab sich sogleich auf den eine freie Aussicht beherrschenden Schlossberg, um noch so viel thunlich von der Erscheinung wahrzunehmen.

Zuerst wurden in einer Ausdehnung von etwa 50—60 Grad zwischen N.O. und N.W. blos rothe Streifen und Flecken am Himmel bemerklich, welche sich ohne vollständige Continuität in dem angegebenen Bogen im Azimuth und im Mittel etwa bis zu 45 Grad Höhe erstreckten. In der Mitte \mbox{jenes Azimuthalbo-}
\par\clearpage
\SourceLeaf{524}\GaussVSourceFolio{518}{L}{MAGNETISCHE BEOBACHTUNGEN.}
\noindent gens um den Meridian herum und nach einer Schätzung etwa in 30—40 Grad Azimuthalausdehnung zeigten sich schwarze Flecke am sonst heitern Himmel, dem Ansehn nach mit nichts anderm als schwarzen Wölkchen zu vergleichen. Diese Flecke vermehrten sich allmählich, und bildeten endlich zusammenlaufend das dunkle Segment, welches nach allen Beschreibungen bei dem Nordlicht characteristisch zu sein scheint, indem zu gleicher Zeit die ersterwähnten rothen Flecken an Intensität zunahmen, und sich strahlenförmig gegen das schwarze Segment gruppirten, von welchem aus zwischen den rothen Strahlen dann auch weisse und gelbliche erschienen, die ohne auffallend plötzliches Fortschiessen sich auf etwa 50 Grad in der Höhe erstrecken mochten.

‘So weit, fährt Herr \textsc{Gerling} fort, scheint diese Beobachtung mit dem, was andere Beobachter zu gleicher Zeit und bei früheren Nordlichtern gesehen haben, ganz übereinzustimmen, und würde also kaum eine Erwähnung verdienen, wenn nicht ein Umstand dabei mir aufgefallen wäre, welcher meines Wissens weder bei Gelegenheit dieses jetzigen Nordlichts, noch, so viel ich habe auffinden können, sonst zur Sprache gekommen ist. Nemlich, nicht bloss die Sterne des Schwans, über welchen die weissen und rothen Strahlen mit ihrer grossen Intensität hinweggingen, sondern auch der Stern $\alpha$ in der Leyer, \textit{welcher tief im schwarzen Segment stand}, verloren an Sichtbarkeit und scheinbarer Helligkeit augenfällig gar nichts. Diese Thatsache scheint über die räthselhafte Frage, welche Bewandtniss es mit dem dunkeln Segment eigentlich habe, wenigstens das negative Resultat zu geben, dass es \textit{keine gewöhnliche Wolke} ist, weil solche für das Sternlicht nicht permeabel sein könnte.’

Schon bei dem Nordlicht vom 22. October 1804 bemerkte \textsc{Wrede}, allein ohne diesen Grund beizufügen, dass man das dunkle Segment \textit{unrichtig} eine Wolke nenne, während \textsc{Gilbert} den Ausdruck in Schutz nimmt, und hinzusetzt, er habe im dunkeln Segment nichts bemerkt, was ihn hätte auf den Gedanken bringen können, dass er dort etwas anderes als eine dunkle Wolke sähe. Auch die Meinung \textsc{Mayers} im Handbuch der physischen Astronomie, dass die dichtere mit Dünsten erfüllte Luft des Horizonts hinlänglich sei, das dunkle Segment zu erklären, scheint sich mit der von Herrn \textsc{Gerling} bemerkten Thatsache nicht vereinigen zu lassen.

Herr \textsc{Gerling} fügt noch bei, dass in den frühern Stunden, wo das in seiner Ausdehnung veränderliche Segment sich sehr hoch erstreckte, ein glaubwür-
\par\clearpage
\SourceLeaf{525}\GaussVSourceFolio{519}{R}{MAGNETISCHE BEOBACHTUNGEN.}
\noindent diger Zeuge den Stern $\alpha$ Leyer \textit{in dem Segmente} so hell wie zu irgend einer andern Zeit glänzen gesehen, und ein anderer, zu einer Zeit, wo das dunkle Segment sich noch nicht bis zu jenem Sterne erstreckte, \textit{andere Sterne in dem Segment} erblickt habe.

Herr \textsc{Gerling} hat noch einen Auszug aus seinem meteorologischen Journal vom 5.—9. Januar beigefügt, welcher jedoch ausser einem dreiviertel Zoll betragenden Steigen des Barometers vom 6. Januar Nachmittags bis 7. Januar Abends nichts auffallendes darbietet. Der Wind ging am 7. Januar aus Norden.

Die hier in Göttingen von Herrn Prof.\ \textsc{Harding} an diesem Nordlichte gemachten Wahrnehmungen stimmen im Wesentlichen mit den von andern Orten bekannt gewordenen überein, doch verdient der Umstand erwähnt zu werden, dass während der Dauer des Phänomens die Magnetnadel um etwa dreiviertel Grad von ihrer gewöhnlichen Stellung nach Norden ging, und am andern Morgen wieder auf dieselbe zurückgekommen war.

\par\vspace{.084\textheight}
\pdfbookmark[0]{Magnetisches Observatorium. 1834}{orig-magnetisches_observatorium_1834}\hypertarget{orig-magnetisches_observatorium_1834}{}\zlabel{orig-magnetisches_observatorium_1834}
\begin{center}
\rule{.625\linewidth}{.35pt}\par
\resizebox{.51\linewidth}{!}{\small Göttingische gelehrte Anzeigen. 1834. August 9.}\par
\rule{.625\linewidth}{.35pt}
\end{center}
Wir verdanken der Huld unserer Regierung ein neues, einem wichtigen Theile der Naturwissenschaften gewidmetes Institut, ein eignes
\begin{center}\itshape
für die magnetischen Beobachtungen und Messungen\\
errichtetes Observatorium.
\end{center}

Obgleich der Bau desselben bereits im vorigen Herbst, und die innere Einrichtung seit Anfang dieses Jahrs so weit vollendet ist, dass seit den ersten Monaten tägliche Beobachtungen angestellt werden konnten, so haben wir doch bisher Anstand genommen, in diesen Blättern einen Bericht davon zu geben, weil wir erst einige Resultate der Beobachtungen damit verbinden zu können gewünscht haben. Die nach neuen Principien construirten magnetischen Apparate, welche im Jahre 1832 in der hiesigen Sternwarte aufgestellt sind, haben wir bereits früher in diesen Blättern [Anzeige d.\ \textit{Intensitas v.\,m.}] ausführlich beschrieben, und die damit
\par\clearpage
\SourceLeaf{526}\GaussVSourceFolio{520}{L}{MAGNETISCHE BEOBACHTUNGEN.}
\noindent erreichbare Schärfe ist aus dem dort Angeführten hinreichend ersichtlich: allein um diese Schärfe \textit{ganz} zu erreichen, war eine Ausführung in grösserm Maassstabe, und um den Resultaten eine vollkommene Reinheit von fremden Einflüssen zu verschaffen, war ein besonderes eisenfreies Gebäude unumgänglich nöthig.

Das magnetische Observatorium, auf einem freien Platze, etwa hundert Schritt westlich von der Sternwarte errichtet, ist ein genau orientirtes längliches Viereck von 32 Par.\ Fuss Länge und 15 Fuss Breite, mit zwei Vorsprüngen an den längeren Seiten; der westliche Vorsprung bildet den Eingang, und dient zugleich bei gewissen Beobachtungen als Erweiterung des Hauptsaals; der östliche Vorsprung, vom Hauptsaal ganz geschieden, dient zum Aufenthalt des Nachtwächters der Sternwarte. Im ganzen Gebäude ist ohne Ausnahme alles, wozu sonst Eisen verwandt wird, Schlösser, Thürangeln, Fensterbeschläge, Nägel u.s.w.\ von Kupfer. Für Abhaltung alles Luftzuges ist nach Möglichkeit gesorgt. Die Höhe des Saals ist etwas über 10 Fuss.

Der magnetische Apparat stimmt im Wesentlichen mit den oben erwähnten überein, daher wir uns darauf einschränken, nur die Verschiedenheiten anzugeben. Der Magnetstab ist aus Uslarschem Gussstahl, welcher sich zu magnetischen Versuchen vortrefflich qualificirt; es wird von Zeit zu Zeit mit verschiedenen Stäben gewechselt, die alle nahe gleiche Grösse haben, nemlich eine Länge von 610, Breite von 37, Dicke von 10 Millimetern; das Gewicht gegen vier Pfund. Der Spiegel ist 75 Millimeter breit und 50 hoch. Aufgehängt ist der Stab von der Mitte der Decke des Saals an einem 200fachen 7 Fuss langen ungedrehten Seidenfaden; der Torsionskreis ist aber nicht wie früher am obern Ende des Fadens, sondern am untern, und mit dem Schiffchen, welches den Stab trägt, drehbar verbunden. Seidene Aufhängungsfäden haben vor metallenen, wie bereits in der Abhandlung des Hofr.\ \textsc{Gauss} (\textit{Intensitas vis magneticae terrestris} Art.\ 9.) bemerkt ist, den grossen Vorzug, dass ihre Torsionskraft sehr klein ist; bei dem gegenwärtigen Tragfaden ist diese nur der Neunhundertste Theil der horizontalen Directionskraft des Magnetstabes, während die Torsionskraft eines Metallfadens von gleichem Tragvermögen etwa zehnmal stärker sein würde. Dagegen haben Seidenfäden, besonders wenn ihr Tragvermögen das an ihnen hängende Gewicht nicht weit übersteigt, die Inconvenienz, sich in den ersten Wochen, oder bei bedeutend verstärkter Belastung, beträchtlich zu verlängern; inzwischen wird dieser Inconvenienz hier durch den sinnreichen von Herrn Prof.\ \textsc{Weber} angege-
\par\clearpage
\SourceLeaf{527}\GaussVSourceFolio{521}{R}{MAGNETISCHE BEOBACHTUNGEN}
\noindent benen an der Decke befindlichen Aufhängungsapparat abgeholfen, womit der Faden leicht, so viel nöthig, wieder aufgewunden werden kann, ohne seinen Platz zu verändern; zugleich aber kann dieser Apparat eben so leicht an der Decke verschoben werden, wenn im Lauf der Zeit die Veränderung der magnetischen Declination dies nöthig machen wird. Der Theodolith steht bisher auf einem sehr solide gearbeiteten hölzernen Stativ über einem besondern steinernen Fundament, und von dem Platze desselben ist durch das nördliche Fenster einer der Stadtthürme sichtbar, dessen Azimuth auf das genaueste bestimmt ist. Als Berichtigungsmarke für die unverrückte Stellung des Theodolithen dient blos ein zarter verticaler Strich an der gegenüberstehenden nördlichen Wand. Zum gewöhnlichen Gebrauch dient eine in Millimeter getheilte Scale von 4 Fuss Länge; für einige Beobachtungen wird dieselbe mit einer zwei Meter langen vertauscht. Der Werth eines Scalentheils ist $21''3$. Für nächtliche Beobachtungen wurde bisher die Scale mit starken Wachskerzen beleuchtet; in Zukunft werden dazu \textsc{Argand}sche Lampen gebraucht werden.

Eine der Hauptanwendungen des Apparats besteht nun in der scharfen Bestimmung der magnetischen Declination und ihrer Veränderung in verschiedenen Tagesstunden, Monaten und Jahren. Alle Tage wird die Aufzeichnung zweimal zu bestimmten Stunden gemacht: man hat dazu die Vormittagsstunde 8 Uhr, und die Nachmittagsstunde 1 Uhr gewählt, mit welchen Zeiten bei regelmässigem Verlauf der täglichen Variationen die kleinste und die grösste Declination, wenigstens in den ersten Monaten des Jahrs, ungefähr zusammenfallen: dieser Aufzeichnung allemal genau bei derselben Uhrzeit hat man, aus wichtigen hier nicht weiter auszuführenden Gründen, vor dem jedesmaligen Abwarten des Minimum und Maximum unbedingt den Vorzug geben müssen. Diese Aufzeichnungen haben zwar schon seit dem 1. Januar den Anfang genommen: allein da zuerst ein schwächerer Aufhängungsfaden angewandt war, dessen allmähliche Verlängerungen eine öftere Aufwindung nöthig machten, wobei nicht unbeträchtliche, Anfangs nicht genug beachtete Veränderungen des Nullpunkts der Torsion eingetreten sind, so hat man die ersten drittehalb Monate lieber ausgeschlossen. Die seitdem erhaltenen Mittelwerthe für die westliche Declination der Magnetnadel sind \mbox{folgende gewesen:}
\par\GaussVSourceGathering{66}
\par\clearpage
\SourceLeaf{528}\GaussVSourceFolio{522}{L}{MAGNETISCHE BEOBACHTUNGEN.}
\begin{center}
\begin{tabular}{l|r@{}l@{\enspace}r@{}l@{\enspace}r|r@{}l@{\enspace}r@{}l@{\enspace}r}
 & \multicolumn{5}{c|}{8 Uhr. Vorm.} & \multicolumn{5}{c}{1 Uhr Nachm.}\\\hline
\rule{0pt}{2.7ex}März, zweite Hälfte & $18$ & ${}^{0}$ & $38$ & ${}'$ & $16''0$ & $18$ & ${}^{0}$ & $46$ & ${}'$ & $40''4$\\
April &  &  & $36$ &  & $6.9$ &  &  & $47$ &  & $3.8$\\
Mai &  &  & $36$ &  & $28.2$ &  &  & $47$ &  & $15.4$\\
Junius &  &  & $37$ &  & $40.7$ &  &  & $47$ &  & $59.5$\\
Julius &  &  & $37$ &  & $57.5$ &  &  & $48$ &  & $19.0$
\end{tabular}
\end{center}

Ferner werden an gewissen bestimmten Tagen im Jahre 44 Stunden hindurch ununterbrochen in kurzen Zeitfristen die Veränderungen der Declination beobachtet. Man hat dazu dieselben bereits vor mehreren Jahren durch Herrn von \textsc{Humboldt} festgesetzten Tage gewählt, an welchen nach Verabredung schon an vielen zum Theil sehr entlegenen Plätzen ähnliche Aufzeichnungen mit \textsc{Gambey}schen Apparaten gemacht werden. Bis jetzt sind hier diese Beobachtungen dreimal angestellt, nemlich den 20. 21. März; 4. 5. Mai; 21. 22. Junius, und es haben daran Theil genommen ausser dem Hofr.\ \textsc{Gauss} die Herren Prof.\ \textsc{Weber}, Prof.\ \textsc{Ulrich}, Dr.\ \textsc{Weber}, Dr.\ \textsc{Goldschmidt}, Dr.\ \textsc{Listing}, \textsc{Sartorius}, \textsc{Deahna} und \textsc{Wilh.\ Gauss}. Der Zweck dieser Beobachtungen ist, theils den regelmässigen Verlauf nach und nach immer vollständiger kennen zu lernen, theils die Bewandtniss, welche es mit den so häufig dazwischen kommenden, zuweilen, besonders bei Nordlichtern, ungemein beträchtlichen ausserordentlichen Anomalien hat, durch Vergleichung der gleichzeitigen Beobachtungen an verschiedenen Orten zu erforschen. Die Aufzeichnungen geschahen hier, im März von 20 zu 20 Minuten, und zum Theil in halb so grossen Zwischenzeiten; im Mai von 10 zu 10 Minuten und zum Theil in doppelt engen Grenzen; im Junius durchgehends von 5 zu 5 Minuten. Anomalien wurden hier bemerkt, ein Paar auffallend grosse in der Nacht vom 20. zum 21. März; sehr bedeutende und zahlreiche in den Nächten vom 4. und 5. Mai; und einige zwar nicht grosse aber doch bestimmt hervortretende am 21. Junius, während den ganzen 22. Junius der Verlauf überaus regelmässig war. Von denjenigen correspondirenden Beobachtungen, welche, wie schon erwähnt, Herrn von \textsc{Humboldt} ihre Veranlassung verdanken, sind uns bisher keine bekannt geworden, als die Berliner vom 20. 21. März, welche jedoch nur von Stunde zu Stunde aufgezeichnet waren, und daher keine besondere Resultate geben konnten, obwohl sie doch eine Andeutung der in Göttingen bemerkten und verfolgten Anomalien enthielten. Dagegen wurden von Herrn \textsc{Sartorius} mit einem zwar kleinern aber nach denselben Principien wie
\par\clearpage
\SourceLeaf{529}\GaussVSourceFolio{523}{R}{MAGNETISCHE BEOBACHTUNGEN.}
\noindent der hiesige construirten Apparate die correspondirenden Beobachtungen vom 4. und 5. Mai auf einem Gute in Baiern, einige Meilen südlich von Meiningen sehr vollständig angestellt, woraus eine wahrhaft bewundernswürdige Übereinstimmung mit den hier beobachteten grossen Anomalien, nach Zeit, Grösse und Wechsel derselben hervorgeht, so dass man in den graphischen Darstellungen die eine beinahe als eine Copie der andern mit allen barocken durch jene Anomalien hervortretenden Figuren ansehen möchte. Ein eben so schöner Erfolg hat sich am 21. und 22. Junius gezeigt, wo correspondirende Beobachtungen in Berlin zum ersten Male mit einem dem hiesigen ähnlichen obwohl kleinern Apparate von Herrn Prof.\ \textsc{Encke} unter Beistand von Herrn \textsc{Poggendorff}, \textsc{Mädler} und \textsc{Wolfers} angestellt wurden. Auch dort waren keine andere Anomalien, als die hier beobachteten, aber diese fast treu copirt, und eben dasselbe zeigten die von Herrn \textsc{Sartorius} dasmal in Frankfurt am Main gemachten Beobachtungen. Diese Resultate können bereits als eine schöne Frucht der verabredeten Beobachtungen angesehen werden, da daraus auf das klarste hervorgeht, dass kleinere und grössere Anomalien der Magnetnadel, die zuweilen in ziemlich kurzen Fristen wechseln, nicht locale, sondern kräftige, weithin wirkende Ursachen haben müssen, was man in Beziehung auf sehr grosse mit Nordlichtern in Verbindung stehenden Unregelmässigkeiten auch schon früher bemerkt hatte. So wie in Zukunft die Theilnahme an diesen verabredeten Beobachtungen mit den eben so scharfen als bequemen Apparaten sich immer weiter ausbreiten wird, wozu schon die schönsten Aussichten vorhanden sind, wird es nicht fehlen, dass wir über diese höchst merkwürdigen und räthselhaften Erscheinungen umfassende Aufklärungen erhalten.

Übrigens werden hier solche Beobachtungen auch ausser den bestimmten Zeiten häufig gemacht, wobei zuweilen ganz auffallende Anomalien vorgekommen sind. So nahm z.\ B. am 14. Januar Abends zwischen 8 und 9 Uhr die Declination innerhalb Einer Viertelstunde um 13 Minuten mit grösster Regelmässigkeit ab, und kehrte dann allmählich auf ihren vorigen Stand zurück. Dergleichen Wahrnehmungen können indess keine weitere Resultate geben, da ohne Verabredung correspondirende Beobachtungen höchst selten zu erwarten sind.

Von Zeit zu Zeit wird in dem hiesigen magnetischen Observatorium auch die Bestimmung der absoluten Intensität des Erdmagnetismus wiederholt werden. Da, um diese Operation mit grösster Schärfe auszuführen, erst verschie-
\par\GaussVSourceGathering{66\textsuperscript{*}}
\par\clearpage
\SourceLeaf{530}\GaussVSourceFolio{524}{L}{MAGNETISCHE BEOBACHTUNGEN.}
\noindent dene Vorkehrungen getroffen werden mussten, so hat sie das erste Mal erst im Julius gemacht werden können. Drei Bestimmungen mit verschiedenen Stäben gaben
\begin{center}
\begin{tabular}{@{}rl@{\enspace}*{5}{c}@{\enspace}r@{}}
17. & Julius & . & . & . & . & . & $1.7743$\\
20. & \multicolumn{1}{c}{„} & . & . & . & . & . & $1.7740$\\
21. & \multicolumn{1}{c}{„} & . & . & . & . & . & $1.7761$
\end{tabular}
\end{center}
als Werth der horizontalen Kraft, wobei, wie bei den frühern Bestimmungen mit kleinern Stäben, deren geringe Verschiedenheit von den gegenwärtigen man mit Vergnügen bemerken wird, die Zeitsecunde, das Millimeter und das Milligramm als Einheiten zum Grunde liegen.

Eben so, wie mit dem frühern in der Sternwarte aufgestellten Apparate, hat man nun auch mit dem gegenwärtigen im magnetischen Observatorium Vorrichtungen zu electro magnetischen Versuchen und Messungen verbunden. Der aufgehängte Magnetstab ist von einem aus 200 Umwindungen bestehenden Multiplicator umgeben, dessen Construction die Anwendung von nichtbesponnenem Draht erlaubte: die Drahtlänge beträgt 1100 Fuss. Mit Hülfe eines sehr einfach construirten Commutators kann der Beobachter, ohne sein Auge vom Fernrohr zu entfernen, jeden Augenblick die Richtung des galvanischen Stroms umkehren, oder den Strom ganz unterbrechen.

Wir können hiebei eine mit den beschriebenen Einrichtungen in genauer Verbindung stehende grossartige und bisher in ihrer Art einzige Anlage nicht unerwähnt lassen, die wir unserm Herrn Prof.\ \textsc{Weber} verdanken. Dieser hatte bereits im vorigen Jahre von dem physikalischen Cabinet aus über die Häuser der Stadt hin bis zur Sternwarte eine doppelte Drahtverbindung geführt, welche gegenwärtig von der Sternwarte bis zum magnetischen Observatorium fortgesetzt ist. Dadurch bildet sich eine grosse galvanische Kette, worin der galvanische Strom, die an beiden Endpunkten befindlichen Multiplicatoren mitgerechnet, eine Drahtlänge von fast neuntausend Fuss zu durchlaufen hat. Der Draht der Kette ist grösstentheils Kupferdraht von der im Handel mit 3 bezeichneten Nummer, wovon eine Länge von einem Meter acht Gramm wiegt; der Draht des Multiplicators im magnetischen Observatorium ist übersilberter Kupferdraht Nr.\ 14, wovon auf ein Gramm 2,6 Meter kommen. Diese Anlage ist ganz dazu geeignet, zu einer Menge der interessantesten Versuche Gelegenheit zu geben. Man be-
\par\clearpage
\SourceLeaf{531}\GaussVSourceFolio{525}{R}{MAGNETISCHE BEOBACHTUNGEN.}
\noindent merkt nicht ohne Bewunderung, wie ein einziges Plattenpaar am andern Ende hineingebracht, augenblicklich dem Magnetstabe eine Bewegung ertheilt, die zu einem Ausschlage von weit über tausend Scalentheilen ansteigt; noch auffallender aber findet man wenigstens anfangs, dass ein Plattenpaar von sehr geringer Grösse, z.\ B. Einen Zoll im Durchmesser, und unter Anwendung von blossem Brunnen- oder selbst destillirten Wasser eine nicht viel kleinere Wirkung hervorbringt, als ein sehr grosses Plattenpaar mit starker Säure. Und doch ist dieser Umstand bei näherer Überlegung ganz in der Ordnung, und dient nur zu neuer Bestätigung der schönen zuerst von \textsc{Ohm} aufgestellten Theorie. Bei Vermehrung der Anzahl der Plattenpaare wächst hingegen die Wirkung, und zwar dieser beinahe proportional. Die Leichtigkeit und Sicherheit, womit man durch den Commutator die Richtung des Stroms und die davon abhängige Bewegung der Nadel beherrscht, hatte schon im vorigen Jahre Versuche einer Anwendung zu telegraphischen Signalisirungen veranlasst, die auch mit ganzen Wörtern und kleinen Phrasen auf das vollkommenste gelangen. Es leidet keinen Zweifel, dass es möglich sein würde, auf ähnliche Weise eine unmittelbare telegraphische Verbindung zwischen zweien eine beträchtliche Anzahl von Meilen von einander entfernten Örtern einzurichten: allein es kann natürlich hier nicht der Ort sein, Ideen über diesen Gegenstand weiter zu entwickeln.

\par\vspace{.044\textheight}
\pdfbookmark[0]{Beobachtungen der magnetischen Variation. 1834}{orig-variation_1834_october}\hypertarget{orig-variation_1834_october}{}\zlabel{orig-variation_1834_october}
\begin{center}
{\itshape Beobachtungen der magnetischen Variation in Göttingen und Leipzig\\
am \textup{1.} und \textup{2.} October \textup{1834.}\par}
\medskip
\rule{.777\linewidth}{.35pt}\par
\resizebox{.60\linewidth}{!}{\small\textsc{Poggendorff}. Annalen der Physik und Chemie. 1834. Bd.\ 33.}\par
\rule{.777\linewidth}{.35pt}
\end{center}
Die in meinem Aufsatze über das hiesige magnetische Observatorium erwähnten Beobachtungen der magnetischen Variation an den verabredeten Tagen sind seitdem hier noch zwei Mal angestellt, am 6. und 7. August, und am 23. und 24. September. Im ersten Termin kamen recht starke und merkwürdige Anomalien vor, und es ist daher um so mehr zu bedauern, dass zufällige Ursachen die Anstellung correspondirender Beobachtungen an andern Orten gehindert haben. Die September-Beobachtungen sind hingegen ganz vollständig auch
%
\expandafter\def\csname HistoricalNoteText536\endcsname{Seit kurzem ist dieser mit einem Stahldraht vertauscht.}
\par\clearpage
\SourceLeaf{532}\GaussVSourceFolio{526}{L}{MAGNETISCHE BEOBACHTUNGEN.}\noindent in Leipzig und Berlin und beinahe vollständig in Braunschweig angestellt; ausserdem auch zur Hälfte in Copenhagen, wo durch Versehen der 24. und 25. September anstatt des 23. und 24. genommen wurden. Die vollständige Bekanntmachung dieser Beobachtungen würde jedoch geringeres Interesse haben, da der Verlauf an diesen beiden Tagen sehr regelmässig war, obgleich mehrere an sich sehr kleine Anomalien in den ersten 24 Stunden an allen vier Plätzen eine bewundrungswürdige Harmonie gezeigt haben. Merkwürdig bleibt indessen, dass, einer Zeitungsnachricht zufolge, am 23. September Abends in Glasgow ein sehr starkes Nordlicht gesehen worden ist, welches mithin ganz entschieden, wenigstens keinen sich bis Norddeutschland erstreckenden Einfluss auf die Magnetnadel gehabt hat.

Die Anwesenheit des Herrn Prof.\ \textsc{Weber} in Leipzig veranlasste inzwischen, noch einige ausserordentliche Stunden zu gleichzeitigen Beobachtungen in Göttingen und Leipzig festzusetzen, wozu die Tage 1. und 2. October Morgens $7\tfrac12$ bis $8\tfrac12$, Mittags $12\tfrac12$ bis $1\tfrac12$, und Abends 8 bis 10 Uhr gewählt wurden. Abgesehen von einigen kleinen Versäumnissen wurden diese Stunden an beiden Orten inne gehalten; im hiesigen magnetischen Observatorium beobachtete mein Sohn, \textsc{Wilhelm Gauss}, in Leipzig Herr Prof.\ \textsc{Weber}, Herr Prof.\ \textsc{Möbius} und Herr Dr.\ \textsc{Thieme}. — — — Man wird nicht ohne Vergnügen die grosse Übereinstimmung nicht blos in den grossen Bewegungen, welche am Abend des 1. October stattfanden, sondern fast in sämmtlichen kleinen bemerken, so dass deren Quellen sich als auf grosse Ferne hinwirkende, obwohl zur Zeit noch sehr räthselhafte Kräfte, auf das Unverkennbarste ausweisen. In Leipzig waren die Anomalien im Allgemeinen etwas kleiner als in Göttingen; letzterem Orte wird daher der Heerd der wirkenden Kräfte näher gewesen sein. Ich bemerke nur noch, dass während eines Theils jener Stunden ich selbst an einem zweiten in der hiesigen Sternwarte aufgestellten Apparat, wovon ich bald eine ausführlichere Nachricht zu geben gedenke, beobachtet habe, und dass diese Beobachtungen einen fast vollkommenen Parallelismus mit denen des hiesigen magnetischen Observatoriums in den grösseren und kleineren Bewegungen ergeben haben; ein ähnlicher Erfolg hatte auch am 23. und 24. September, so wie bei vielen sonstigen Versuchen, statt, in dem Maasse, dass schon öfters die Uhren an beiden Plätzen blos mittelst der magnetischen Erscheinungen bis auf einen kleinen Bruchtheil einer Zeitminute genau verglichen werden konnten. Dasselbe~gelingt~mittelst
\par\clearpage
\SourceLeaf{533}\GaussVSourceFolio{527}{R}{MAGNETISCHE BEOBACHTUNGEN.}
\noindent der grösseren Bewegungen am 1. und 2. October zwischen Göttingen und Leipzig, wo an beiden Orten, die Uhren nur wenige Secunden von der mittleren Ortszeit abwichen.

Durch diese Erfahrungen erhalten nun auch die kleinen, in sehr kurzen Zeitfristen wechselnden Schwankungen der Magnetnadel ein überaus grosses Interesse; man muss wünschen, dass auch diese durch die Beobachtungen an vielen von einander entfernten Plätzen sorgfältig verfolgt werden, und es wird daher unumgänglich nöthig alle Beobachtungen in recht kurzen Zeitintervallen zu machen. Bisher beobachteten wir von 5 zu 5 Minuten: aber auch dieses Intervall ist noch fast zu lang, und wir denken künftig immer von 3 zu 3 Minuten den Stand der Magnetnadel an den verabredeten Tagen zu bestimmen. Ich darf dabei nicht unbemerkt lassen, dass das Verfahren, welches der Herr Herausgeber dieser Annalen (Bd.\ XXXII. S.\ 569 bis 572) erklärt hat, von uns nur anfänglich gebraucht, aber schon lange mit einem etwas abgeänderten vertauscht ist. Um den Stand der Magnetnadel für einen Augenblick zu erhalten, beobachten wir sie in sechs verschiedenen, immer um Eine Schwingungsdauer getrennten Momenten, und so, dass der gewünschte Moment in die Mitte fällt. Anstatt der genauen Schwingungsdauer wird die nächste runde Zahl von Secunden (oder vielmehr von Uhrschlägen) gewählt, z.\ B. im magnetischen Observatorium $20''$ anstatt $20''4$. Die Beobachtungen am 2. October für $8^{\mathrm h}\,15'$ Abends standen daher so:
\par\smallskip\noindent
\begin{tabular}[t]{@{\hspace{.374\linewidth}}r@{}l@{\hspace{.34em}}r@{}l@{\hspace{.34em}}r@{}l@{\hspace{.023\linewidth}}|@{\hspace{.030\linewidth}}l@{}}
$8$&${}^{\mathrm h}$&$14$&${}'$&$10$&${}''$&$672.6$\\
&&&&$30$&&$672.3$\\
&&&&$50$&&$671.3$\\
&&$15$&&$10$&&$671.8$\\
&&&&$30$&&$669.9$\\
&&&&$50$&&$670.8$
\end{tabular}\par
\medskip\noindent
Hieraus ergeben sich fünf Mittel, die eigentlich den beigesetzten Zeiten correspondiren:
\par\smallskip\noindent
\begin{tabular}[t]{@{}p{.366\linewidth}@{}r@{}l@{\hspace{.34em}}r@{}l@{\hspace{.34em}}r@{}l@{\hspace{.023\linewidth}}|@{\hspace{.030\linewidth}}l@{}}
&$8$&${}^{\mathrm h}$&$14$&${}'$&$20$&${}''$&$672.45$\\
&&&&&$40$&&$671.80$\\
&&&$15$&&$0$&&$671.55$\\
&&&&&$20$&&$670.85$\\
&&&&&$40$&&$670.35$\\
\noalign{\vskip2pt}
und daraus das Mittel für&$8$&${}^{\mathrm h}$&$15$&${}'$&\multicolumn{3}{@{}r@{}}{$671.40$}
\end{tabular}\par

\par\clearpage
\SourceLeaf{534}\GaussVSourceFolio{528}{L}{MAGNETISCHE BEOBACHTUNGEN.}
Ich habe absichtlich dieses Beispiel gewählt, wo die Nadel schnelle Veränderungen zeigte, die selbst von 20 zu 20 Secunden sich so entschieden darstellen. Wir haben Fälle genug, wo ein ähnlicher Erfolg selbst in halb so grossen Zeitintervallen eintritt. Gewisse Abänderungen in jener Beobachtungsart (die wir öfters anwenden) zu erklären, so wie die Rechtfertigung jener Art das Mittel zu nehmen, die mit gutem Vorbedacht gewählt ist, muss ich mir für eine andere Gelegenheit vorbehalten. Aber unerwähnt lassen darf ich nicht (da der Herr Herausgeber dieser Annalen a.\ a.\ O. es nicht ausdrücklich bemerkt hat), dass es eine wesentliche Bedingung für die Zulässigkeit aller dieser Beobachtungsarten ist, die Nadel vorher so viel wie möglich beruhigt zu haben, so dass die Schwingungen nur eine geringe Anzahl von Scalentheilen betragen. Im hiesigen magnetischen Observatorium ist eine solche Beruhigung oder wenigstens eine Wiederholung derselben, im Laufe der Beobachtung selten nöthig. Wer aber in einem weniger günstigen Local beobachtet, darf durchaus nicht unterlassen, dies, so oft es nöthig wird, in der Zwischenzeit mit den bekannten Mitteln zu thun.

Da bei der gegenwärtig als nothwendig sich zeigenden Verengerung der Zwischenzeiten die Beobachtungen sehr viel mühsamer werden als früher, wo die Forderung sich auf die Aufzeichnung von Stunde zu Stunde beschränkte, so ist mehrseitig der Wunsch geäussert, künftig sowohl die Anzahl als die Dauer der Termine etwas zu verkürzen. — — —

Göttingen, den 5. November 1834.

\begin{samepage}
\vspace{.09\textheight}
\pdfbookmark[0]{Magnetische Beobachtungen. 1835}{orig-magnetische_beobachtungen_1835}\hypertarget{orig-magnetische_beobachtungen_1835}{}\zlabel{orig-magnetische_beobachtungen_1835}
\begin{center}
\vbox{\offinterlineskip
  \centerline{\rule{.600\linewidth}{.35pt}}
  \kern4.1pt
  \centerline{\resizebox{.446\linewidth}{!}{\small Göttingische gelehrte Anzeigen.\quad 1835 März 7.}}
  \kern4.4pt
  \centerline{\rule{.602\linewidth}{.35pt}}
}
\par\vspace{.45\baselineskip}
\end{center}

In der Sitzung der Königl.\ Societät am 14. Februar stattete der Hofr.\ \textsc{Gauss} einen Bericht über die in dem magnetischen Observatorium, und in Verbindung damit anderwärts gemachten Beobachtungen ab, woraus wir hier einen Auszug mittheilen, der als
\begin{center}\itshape eine Fortsetzung der am \textup{9.} August \textup{1834} gegebenen Nachricht\end{center}
\noindent betrachtet~werden~kann.
\end{samepage}

\par\clearpage
\SourceLeaf{535}\GaussVSourceFolio{529}{R}{MAGNETISCHE BEOBACHTUNGEN.}
Die täglich zweimaligen Aufzeichnungen des Standes der Nadel sind ununterbrochen fortgesetzt, und umfassen nun bereits beinahe ein volles Jahr. Die monatlichen Mittel, seit Julius v.\ J., waren:
\begin{center}
\begin{tabular}{@{\hspace{.028\linewidth}}r@{\hspace{.018\linewidth}}l@{\hspace{.027\linewidth}}|%
  @{\hspace{.025\linewidth}}r@{}l@{\hspace{.009\linewidth}}r@{}l@{\hspace{.009\linewidth}}r@{}l@{}r@{\hspace{.025\linewidth}}|%
  @{\hspace{.025\linewidth}}r@{}l@{\hspace{.009\linewidth}}r@{}l@{\hspace{.009\linewidth}}r@{}l@{}r@{\hspace{.025\linewidth}}}
&&\multicolumn{7}{c|}{8 Uhr Vorm.}&\multicolumn{7}{c}{1 Uhr Nachm.}\\[2.8pt]\hline
\rule{0pt}{13pt}1834&August&$18$&${}^0$&$38$&${}'$&$48$&${}''$&$1$&$18$&${}^0$&$49$&${}'$&$11$&${}''$&$0$\\
&September&&&$36$&&$58$&$.$&$4$&&&$46$&&$32$&$.$&$3$\\
&October&&&$37$&&$18$&$.$&$4$&&&$44$&&$47$&$.$&$2$\\
&November&&&$37$&&$38$&$.$&$4$&&&$43$&&$4$&$.$&$3$\\
&December&&&$37$&&$54$&$.$&$8$&&&$41$&&$32$&$.$&$7$\\
1835&Januar&&&$37$&&$51$&$.$&$5$&&&$42$&&$14$&$.$&$4$
\end{tabular}
\end{center}

Die verabredeten Beobachtungen an bestimmten Tagen in kurzen ununterbrochenen Zeitfristen, mit deren Einrichtung in den letzten Monaten einige an einem andern Orte bekannt gemachte Abänderungen getroffen sind, haben seit der letzten Nachricht an vier Hauptterminen Statt gefunden, einige ausserordentliche Nebentermine ungerechnet. Die Theilnahme an denselben hat sich bereits weiter ausgebreitet, und wird bald noch weiter verbreitet werden, auch sind daraus schon sehr merkwürdige Resultate hervorgegangen, denen ähnlich, welche in dem frühern Bericht erwähnt wurden. Eine graphische Darstellung der Harmonie unter den Beobachtungen vom 1. und 2. October, und vom 29. und 30. November in Göttingen, Leipzig und Berlin, wird nächstens in \textsc{Poggendorffs} Annalen der Physik erscheinen: noch merkwürdiger aber ist die Übereinstimmung der Beobachtungen vom 5. und 6. November in Copenhagen und Mailand in allen zahlreichen und auffallend grossen Schwankungen, von welchen gleichfalls eine Zeichnung an einem andern Orte gegeben werden wird. Wir treten hier in eine Welt von geheimnissvollen Naturkräften, deren wunderbar wechselndes Spiel sich über den halben Durchschnitt von Europa, in gleichem Augenblick, und bis in die kleinsten Nuancen auf gleiche Weise, offenbart, und deren Wirkungskreis zu ermessen diese Standlinie noch viel zu klein erscheint.

Die hiesigen Einrichtungen für magnetische Beobachtungen haben inzwischen mehrere wesentliche Erweiterungen erhalten. Für manche Beobachtungen ist, wenn grosse Schärfe verlangt wird, die Zuziehung eines zweiten Apparats, in einiger Entfernung vom Hauptapparate, unumgänglich nothwendig, um von den stündlichen Veränderungen der magnetischen Kraft Rechnung tragen zu können, Zu diesem Zweck ist seit August v.\ J., nachdem die im~Jahre~1832~ge-
\par\GaussVSourceGathering{67}
\par\clearpage
\SourceLeaf{536}\GaussVSourceFolio{530}{L}{MAGNETISCHE BEOBACHTUNGEN.}
\noindent brauchten Apparate an das physicalische Cabinet abgegeben sind, in der Sternwarte ein grosser Magnetstab aufgehängt, mit übrigens ganz ähnlichem Zubehör, wie der Stab im magnetischen Observatorium. Der Magnetstab in der Sternwarte, gleichfalls aus Uslarschem Gussstahl, ist 4 Fuss lang, fast drei Zoll breit und über einen halben Zoll dick, und wiegt 25 Pfund. Er hängt an einem 16 Fuss langen tausendfachen Seidenfaden\HistoricalNote{536}, der oberhalb der Decke des Saals seine Befestigung hat, und durch eine kleine in dieser Decke gemachte Öffnung frei durchgeht. Der nächste Grund zur Wahl eines so schweren Stabes war die Absicht, den Luftzug, welcher in diesem Local nicht immer ganz abgehalten werden kann, und der auf die kleinern Apparate, ungeachtet der Beschützung durch einen umschliessenden Kasten öfters störend einwirkte, unschädlich zu machen. Der Erfolg hat nicht nur \textit{dieser} Erwartung entsprochen, sondern auch die andern rücksichtlich der Genauigkeit aller daran zu machenden Beobachtungen noch weit übertroffen. Nur absolute Beobachtungen der Declination und Intensität bleiben natürlich wegen des in der Sternwarte vielfach vorhandenen Eisens davon ausgeschlossen.

Die grösste Schwingung, welche der den Stab einschliessende Kasten verstattet, beträgt etwa 27 Grad; die grösste, welche auf der Scale unmittelbar noch gemessen werden kann, 9 bis 10 Grad, indem bei grössern die Gesichtslinie des Fernrohrs nicht mehr auf den fast vier Zoll breiten Spiegel trifft. Ist der Stab einmal in Schwingungen gesetzt, so nehmen diese in geometrischer Progression so langsam ab, dass sie oft erst nach 10 oder mehreren Stunden auf die Hälfte herabkommen, obwohl zuweilen auch viel früher, von welchem Umstande unten noch besonders die Rede sein wird. Die Dauer einer Schwingung des jetzt eingehängten Stabes, des stärksten aus einer grössern Zahl, die für das physicalische Cabinet angefertigt sind, beträgt etwas über 42 Secunden, und diese Grösse, welche wegen Temperatur und Veränderlichkeit des Erdmagnetismus einigen, obwohl sehr kleinen Veränderungen unterworfen ist (so wie auch vielleicht im Laufe der Zeit eine bis jetzt noch gar nicht spürbare Veränderung der Kraft des Stabes selbst eintreten kann), wird aus einigen wenigen Schwingungen schon so scharf bestimmt, dass man dann den Stab auf 8 und mehrere Stunden verlassen kann, ohne nachher über die Anzahl der inzwischen vollendeten Schwingungen zweifelhaft~zu~bleiben.

\par\clearpage
\SourceLeaf{537}\GaussVSourceFolio{531}{R}{MAGNETISCHE BEOBACHTUNGEN.}
Eben so interessant, wie die rein magnetischen Beobachtungen sind die mit diesem Apparat anzustellenden electrodynamischen Versuche. Zu diesem Zweck ist der Stab von einem ähnlichen Multiplicator umgeben, wie der Stab des magnetischen Observatoriums, nur dass jener grössere Dimensionen, und eine Drahtlänge von 2700 Fuss in 270 Umwindungen hat. Dieser Multiplicator ist in die grosse schon in dem frühern Bericht erwähnte Drahtkette gebracht, welche die Sternwarte, das magnetische Observatorium und das physicalische Cabinet verbindet, und in welcher der galvanische Strom zusammen eine Drahtlänge von 11000 Fuss, also fast einer halben geographischen Meile zu durchlaufen hat, und dann drei magnetische Apparate zugleich afficirt, nemlich
\begin{list}{}{%
  \setlength{\leftmargin}{.108\linewidth}%
  \setlength{\labelwidth}{.047\linewidth}%
  \setlength{\labelsep}{.014\linewidth}%
  \setlength{\topsep}{0pt}%
  \setlength{\partopsep}{0pt}%
  \setlength{\itemsep}{0pt}%
  \setlength{\parsep}{0pt}}
\item[I.] den 25pfündigen Stab in der Sternwarte,
\item[II.] den 4pfündigen Stab im magnetischen Observatorium\newline (Multiplicator von 200 Umwindungen)
\item[III.] den einpfündigen Stab im physikalischen Cabinet\newline (Multiplicator von 160 Umwindungen).
\end{list}
\noindent Einzelne Theile der Kette können in vielfachen Combinationen nach Gefallen mit Leichtigkeit abgesperrt werden.

Von den zahlreichen Versuchen, welche schon jetzt mit diesen Apparaten gemacht sind, führen wir hier nur einige an.

Wenn ein galvanischer Strom mit der Kette in Verbindung gesetzt wird, so erscheinen die Bewegungen der Magnetstäbe in den drei Apparaten so augenblicklich, dass ihr Anfang sich auf einen kleinen Bruch einer Zeitsecunde genau beobachten lässt. Die Vergleichung der Uhren bei den drei Apparaten liefert so vollkommen übereinstimmende Resultate, der Strom möge an dem einen Ende, oder an dem andern, oder in der Mitte erzeugt sein, dass daraus die Unmessbarkeit der Zeit, in welcher der Strom eine halbe Meile durchläuft, vollkommen bestätigt wird. Nach den interessanten Versuchen von \textsc{Wheatstone}, welche neuerlich in den \textit{Philosophical Transactions} für 1834 bekannt gemacht sind, und nach welchen der electrische Strom im Metall eine grössere Geschwindigkeit zu haben scheint, als das Licht im Raume, liess sich freilich ein solcher Erfolg schon vermuthen, obwohl sich daraus doch nicht unbedingt auf das Verhalten eines \textit{galvanischen} Stroms, und dessen Einwirkung auf die Magnetnadel schliessen liess.

Die Intensität eines galvanischen Stroms wird durch die Ablenkung der Magnetnadel, also zunächst durch Scalentheile gemessen oder~bestimmt,~allein
\par\GaussVSourceGathering{67\textsuperscript{*}}
\par\clearpage
\SourceLeaf{538}\GaussVSourceFolio{532}{L}{MAGNETISCHE BEOBACHTUNGEN.}
\noindent offenbar in den drei Apparaten mit verschiedenen Einheiten, welche von den Dimensionen der Multiplicatoren und der Geltung der Scalentheile in Bogensecunden abhangen. Nun zeigen aber zahlreiche angestellte Versuche, dass zwischen den Ablenkungen an den drei Apparaten durch denselben Strom in einerlei Augenblick stets genau ein constantes Verhältniss Statt findet, der Strom möge an dem einen, oder an dem andern Ende, oder in der Mitte erzeugt sein. Es ergibt sich daraus das wichtige Resultat, dass der Strom in seiner ganzen Länge dieselbe Intensität hat, wenigstens nichts merkliches davon verliert. Man wird in Zukunft besonders aufmerksam darauf sein, ob dieses Resultat auch unter eigenthümlichen Umständen, namentlich während starken Regens, seine Gültigkeit behält.

Bei allen drei Apparaten sind Commutatoren (Gyrotrope) mit der Kette verbunden, wodurch man die Richtung des Stroms mit Leichtigkeit umkehren kann. Dem Commutator in der Sternwarte hat der Hofr.\ \textsc{Gauss} eine eigenthümliche Einrichtung gegeben, wonach diese Umkehrung durch einen einzigen Druck mit dem Finger, also ganz augenblicklich, bewirkt wird. Wenn man diese Umkehrung, immer in so grossen Zeitfristen wie die Schwingungsdauer des Einen Stabes, wiederholt ausführt, so werden die Schwingungen dieses Stabes immer grösser. Man hat dies zu einem Experiment benutzt, wobei eine auffallende mechanische Wirkung hervorgebracht wird. Herr Prof.\ \textsc{Weber} liess zur Seite des Magnetstabes im physikalischen Cabinet eine leichte Auslösung für einen Wecker oder eine Pendeluhr anbringen. Dieses Auslösen gelingt jedesmal durch den von der Sternwarte aus geleiteten Strom nach ein Paar Schwingungen auf das vollkommenste. Dass man mit dem 25pfündigen Stabe eine noch viel stärkere mechanische Wirkung würde hervorbringen können, leuchtet von selbst ein.

Besonders wichtige Dienste leisten diese Apparate bei der Erforschung der mathematischen Gesetze, nach welchen sich die Erzeugung und die Wirkung der von \textsc{Faraday} entdeckten magneto-electrischen Induction richten, und ihrer Zurückführung auf absolute Maasse, worüber der Hofr.\ \textsc{Gauss} den Erfolg seiner Untersuchungen zu seiner Zeit an einem andern Orte bekannt machen wird. Von den dabei angewandten Vorrichtungen erwähnen wir hier nur einer, womit diese Induction auf eine eben so einfache als scharf messbare Art dargestellt wird. Um eine hölzerne Rolle ist ein übersponnener Draht mit 1050 Umwindungen geführt, dessen Enden durch den Commutator mit der Kette in Verbindung gebracht~wer-
\par\clearpage
\SourceLeaf{539}\GaussVSourceFolio{533}{R}{MAGNETISCHE BEOBACHTUNGEN.}
\noindent den. Diese Rolle kann über die freistehende Hälfte eines starken Magnetstabes geführt werden, und während dieser Operation geht allemal durch die Kette ein galvanischer Strom, ein starker, aber von kurzer Dauer, oder ein schwächerer von längerer Dauer, je nachdem die Manipulation schneller oder langsamer geschieht, so dass die Gesammtwirkung Eines Aufschiebens von der Schnelligkeit der Operation unabhängig ist. Der Strom an sich dauert immer nur so lange, wie die Bewegung der Rolle. Das Abziehen der Rolle bringt einen entgegengesetzten Strom hervor, eben so das Aufschieben mit dem entgegengesetzten Ende. Geschieht die Bewegung sehr schnell, so ist die Wirkung des Stroms auf die Magnetnadel in einem der mit der Kette verbundenen Multiplicatoren einem augenblicklichen Stosse von bestimmter Stärke gleich zu setzen. Abziehen und verkehrt wieder Aufstecken bewirkt also zwei gleichnamige Impulse der Magnetnadel, und ein neues Abziehen und wieder umgekehrt Aufschieben würde daher zwei unter sich gleiche, aber den vorigen entgegengesetzte Impulse hervorbringen; allein wenn dazwischen der Commutator gewechselt ist, so geschehen auch die letzten beiden Wirkungen in demselben Sinn, wie die beiden ersten. Ein solcher vollständiger Wechsel (Abziehen, Verkehrtaufstecken und Commutatorumstellung) geschieht ganz bequem in zwei Secunden, und man kann daher, wenn man will, während einer Schwingungsdauer des grossen Magnetstabes bequem und tactmässig 21 Wechsel vollenden, und dadurch letztern in so starke Bewegung bringen, dass die ganze Scale aus dem Gesichtsfelde des Fernrohrs geht. Diese Andeutung wird hinreichen zu übersehen wie die Stärke des durch diese Inductionsart entstehenden galvanischen Stroms mit Schärfe gemessen werden kann. Diese Stärke hängt aber zugleich von dem Widerstande ab, welchen die Kette selbst darbietet, und nimmt mehr oder weniger zu, je nachdem mehr oder weniger Stücke der Kette abgesperrt werden. Auf diese Weise ist das Verhältniss des Widerstandes in den einzelnen Bestandtheilen der Kette und den Multiplicatoren mit grosser Schärfe bestimmt, und durch mannigfaltige Combinationen das schöne von \textsc{Ohm} aufgestellte Gesetz, welches die Intensität eines Stroms bei einer Theilung befolgt, auf das vollkommenste bestätigt. Nahe übereinstimmende Resultate sind auch mit hydrogalvanischen Strömen gefunden; indessen eignen sich diese, wegen der Veränderlichkeit ihrer Stärke weniger zu solchen Bestimmungen, und erfordern jedenfalls deshalb noch besondere Vorsichtsmaassregeln bei den Versuchen. Vielleicht ist nicht uninteressant, wenn~hier~bemerkt
\par\clearpage
\SourceLeaf{540}\GaussVSourceFolio{534}{L}{MAGNETISCHE BEOBACHTUNGEN.}
\noindent wird, dass der ganze Widerstand in der in der Luft geführten doppelten Drahtverbindung zwischen der Sternwarte und dem physikalischen Cabinet, in einer Drahtlänge von mehr als 6000 Fuss nur ungefähr halb so gross ist, als der Widerstand, welchen der Strom bloss in dem Multiplicator des magnetischen Observatoriums (Drahtlänge 1100 Fuss) findet, oder nur den sechsten Theil des Widerstandes in der ganzen Kette beträgt: indessen erklärt sich dies leicht aus der ungleichen Dicke des Drahts, und alle Versuche bestätigen, dass bei Drähten von einerlei Metall der Widerstand immer im geraden Verhältniss der Länge und im umgekehrten der \textit{Fläche} des Querschnitts steht.

Wir haben oben erwähnt, dass die Abnahme des Schwingungsbogens bei der grossen Nadel in verschiedenen Zeiten sehr ungleich gewesen ist. Ähnliche Verschiedenheiten hatten sich schon im Jahr 1832 bei den kleinen Apparaten gezeigt, auch später bei der Nadel im magnetischen Observatorium: allein diese Verschiedenheiten bleiben immer innerhalb viel engerer Grenzen, als bei dem Stabe der Sternwarte, wo die Abnahme des Schwingungsbogens von einer Schwingung zur folgenden in verschiedenen Versuchsreihen zwischen $\frac{1}{5000}$ und $\frac{1}{50}$ schwankte. Diese merkwürdige Erscheinung hat die Aufmerksamkeit des Hofr.\ \textsc{Gauss} besonders auf sich gezogen, und es scheint dabei ein Zusammentreffen \textit{mehrerer} Ursachen Statt zu finden, die zum Theil noch jetzt räthselhaft bleiben: inzwischen ist es dem Hofr.\ \textsc{Gauss} gelungen, diejenige Ursache, welche bei weitem den stärksten Einfluss hat, auszumitteln. Er bemerkte nemlich, dass allemal der Schwingungsbogen viel schneller abnahm, wenn die Kette geschlossen, als wenn sie offen war, und so war es leicht, als Ursache jener schnellen Abnahme, die Reaction eines in der Kette durch die Schwingung der Nadel selbst, vermöge der Induction, erzeugten galvanischen Stroms zu erkennen, welcher bei der folgenden Rückschwingung die entgegengesetzte Richtung hat, und stets auf Verminderung des Schwingungsbogens wirkt. Diese Erklärung bestätigte sich vollkommen, indem die Abnahme des Schwingungsbogens am langsamsten war bei offner Kette, schneller bei geschlossener aber vollständiger Kette; noch schneller, wenn einzelne Stücke der Kette abgesperrt waren; und am allerschnellsten (so dass der Schwingungsbogen in einer halben Stunde auf die Hälfte kam), wenn die Kette gleich hinter dem Multiplicator des grossen Stabes geschlossen war. Ja diese Unterschiede richteten sich vollkommen nach der Grösse des wirksam bleibenden Theils~der~Kette.

\par\clearpage
\SourceLeaf{541}\GaussVSourceFolio{535}{R}{MAGNETISCHE BEOBACHTUNGEN.}
Nachdem diese Erklärung gefunden war, war es leicht, den Erfolg einiger Versuche vorauszusehen, welche wohl zu den auffallendsten im Gebiet des Electromagnetismus gerechnet werden dürfen, und selbst die quantitativen Verhältnisse der Erscheinungen im Voraus zu berechnen, welche auch bei den wiederholt angestellten Versuchen stets auf das vollkommenste bestätigt sind. Es sind folgende.

Wenn der Magnetstab in der Sternwarte (I) in Schwingungen gesetzt wird, etwa so grosse wie der Kasten verstattet, so haben diese gar keinen Einfluss auf die Nadeln im magnetischen Observatorium (II) oder im physikalischen Cabinet (III), sondern diese \textit{bleiben} in Ruhe, wenn sie vorher in Ruhe waren, vorausgesetzt, dass die Kette offen, oder wenigstens die die letzten Nadeln einschliessenden Multiplicatoren davon abgesperrt sind. Allein in dem Augenblick, wo die Kette geschlossen oder z.\ B.\ der Multiplicator von II in die geschlossene Kette hineingebracht wird, fängt die Nadel II sogleich an mitzuschwingen. Ist die Nadel II schon vorher in Schwingung gewesen, so erhalten die Schwingungen den eigenthümlichen Character \textit{gemischter} Schwingungen, wovon die eine von dem Initialzustande abhängt, und dieselbe Periode hat, wie die Schwingungen dieser Nadel unter dem blossen Einfluss des Erdmagnetismus ($20''$), während die andere eine Periode von $42''$ befolgt (wie die grosse Nadel I), und ihre Grösse dem Schwingungsbogen von I proportional ist (etwa $\frac{1}{200}$, wenn die Kette hinter dem Multiplicator von II abgesperrt ist). Dies ist vollkommen mit den Resultaten der Theorie in Übereinstimmung, eben so wie der stets genau bestätigte Umstand, dass die Schwingungen von I und die inducirten Schwingungen von II, obwohl Perioden von gleicher Dauer, doch nicht gleichen Anfang haben, sondern stets eine halbe Schwingungszeit ($21''$) in dieser Beziehung differiren, und zwar in dem Sinn, wie es nach den Statt findenden Umständen die Theorie vorausbestimmt. Was hier beispielsweise von der Nadel II gesagt ist, findet auf ganz ähnliche Weise bei der Nadel III Statt, deren natürliche Schwingungsdauer $14''$ beträgt, und die unter der Einwirkung der Induction zusammengesetzte Schwingungen von $14''$ und $42''$ Periode befolgt.

Ein ganz anderer Erfolg muss der Theorie zufolge in dem Fall Statt finden, wenn eine zweite Nadel, deren natürliche Schwingungsdauer genau eben so gross ist, wie die des grossen Magnetstabes, mit einem Multiplicator sich in der Kette befindet, in welcher der grosse Stab schwingt. Jene,~so~lange~vollkommen~ruhig,
%
\expandafter\def\csname HistoricalNoteText550\endcsname{Zuweilen (obwohl äusserst selten) sind uns allerdings Fälle vorgekommen, die eine Ausnahme davon machten, und wo Spuren von Beschleunigung oder Retardation der Änderung in so kurzen Zwischenzeiten sich doch unverkennbar nachweisen liessen. Mit Ausführlichkeit soll dieser Gegenstand in Zukunft abgehandelt werden,}
\expandafter\def\csname HistoricalNoteText544\endcsname{\enspace\resizebox{.925\linewidth}{!}{Im 9. Bande der Astronomischen Nachrichten hat dieser hochverdiente Naturforscher uns auch mit}}
\par\clearpage
\SourceLeaf{542}\GaussVSourceFolio{536}{L}{MAGNETISCHE BEOBACHTUNGEN.}
\noindent als die Kette offen ist, fängt gleichfalls in dem Augenblick an mitzuschwingen, wo die Kette geschlossen wird, allein diese Schwingungen, von derselben Dauer, wie die natürlichen, nehmen an Grösse beständig zu, bis diese (erst nach sehr langer Zeit) zu einem Maximum kommt, wo der Widerstand der Luft der Vergrösserung durch die Inductionskraft das Gleichgewicht hält. Um diesen merkwürdigen Versuch wirklich anstellen zu können, wurde (da die Aufhängung eines grossen Stabes wegen Mangel eines zweiten dafür passenden Multiplicators jetzt nicht thunlich war) der einpfündige Stab des physicalischen Cabinets durch Verbindung mit einem ähnlichen etwas schwächer magnetisirten auf bekannte Weise astatisch gemacht, oder vielmehr zu einer Doppelnadel, deren natürliche Schwingungsdauer genau auf $42''3$ gebracht wurde. Der Versuch gelang damit auf das vollkommenste. Der in der Sternwarte schwingende Stab theilte dieser Doppelnadel im physicalischen Cabinet, in dem Augenblick wo die Kette geschlossen wurde, wie durch eine wunderbare Sympathie seine Schwingungen mit, und zwar so, dass jede folgende etwa 50 Scalentheile oder einen halben Grad grösser wurde, als die vorhergehende. Bald ging das ganze Scalenbild aus dem Felde, allein fortwährend konnte man an der immer wachsenden Schnelligkeit, mit welcher das Scalenbild durch das Gesichtsfeld ging, die Zunahme des Schwingungsbogens erkennen. Über eine Stunde wurde dies wunderbar sympathetische Spiel beobachtet.

Es braucht kaum bemerkt zu werden, dass auch der vierpfündige Stab im magnetischen Observatorium in die geschlossene Kette einen Strom inducirt, dessen Dasein an der schnellen Abnahme des Schwingungsbogens auf das bestimmteste erkannt wird, und der daher auch auf die beiden andern Stäbe Wirkungen ausüben muss, denen ähnlich, welche der erstere Versuch gezeigt hat; allein die Rechnung ergibt, und die Erfahrung bestätigt, dass diese Wirkungen zu klein ausfallen, um merklich zu sein. Noch weniger könnte also der schwächste Stab unter den dreien merkliche Wirkungen dieser Art erzeugen.

\par\vspace{.85\baselineskip}
\centerline{\rule{.255\linewidth}{.35pt}}
\clearpage
\SourceLeaf{543}\GaussVSourceFolio{537}{R}{MAGNETISCHE BEOBACHTUNGEN}
\pdfbookmark[0]{Magnetnadel in Copenhagen und Mailand. 1834}{orig-copenhagen_mailand_1834}\hypertarget{orig-copenhagen_mailand_1834}{}\zlabel{orig-copenhagen_mailand_1834}
\begin{center}
\resizebox{.939\linewidth}{!}{{\itshape Beobachtungenen der Variationen der Magnetnadel in Copenhagen und Mailand}}\par
\resizebox{.356\linewidth}{!}{{\itshape am \textup{5.} und \textup{6.} November \textup{1834.}}}\par
\vspace{.19in}
\begin{minipage}{.779\linewidth}
\centering
\hrule height .35pt
\vspace{1.55mm}
\noindent\resizebox{.810\linewidth}{!}{\small \textsc{Schumacher}.\quad Astronomische Nachrichten Nr.\ 276.\quad 1835 März 21.}\par
\vspace{1.55mm}
\hrule height .35pt
\end{minipage}
\end{center}

Seit der Vollendung des hiesigen magnetischen Observatoriums werden hier unter andern regelmässig an gewissen im Voraus bestimmten Tagen die Variationen der magnetischen Declination ununterbrochen in kurzen Zeitintervallen beobachtet, wozu anfangs dieselben Termine gewählt waren, welche Herr \textsc{von Humboldt} schon vor mehreren Jahren angeordnet hatte. Seit dem vorigen Frühjahr haben sich schon ziemlich viele Astronomen und Physiker in den Besitz von ähnlichen Apparaten gesetzt, wie der hiesige ist, den ich an einem andern Orte hinlänglich beschrieben habe, und nehmen an jenen verabredeten Beobachtungen Theil. Gleich die ersten auf diese Weise gewonnenen gleichzeitigen Beobachtungen am 4. und 5. Mai, in Göttingen und Waltershausen (einem Gute in der Gegend von Schweinfurt, wo Herr \textsc{Sartorius} mit einem zwar kleinen, aber sonst dem hiesigen ganz ähnlichen Apparat beobachtete), zeigten eine überaus merkwürdige Harmonie in dem vielfach hin und her springenden Gange der Variationen, nicht blos in den grössern sondern auch in den geringern. Ähnliche Erfolge haben sich seitdem in den spätern Terminen, wo Leipzig, Berlin, Braunschweig und Copenhagen Theil genommen haben, schon vielfach wiederholt; einige Proben sind in graphischen Darstellungen in \textsc{Poggendorffs} Annalen mitgetheilt.

So wie sich die Theilnahme an diesen verabredeten Beobachtungen immer weiter verbreiten wird, stehen natürlich immer interessantere und fruchtbarere Resultate zu erwarten. Ich wiederhole daher hier die bereits anderwärts gemachte Anzeige, dass wir, seitdem die Nothwendigkeit, in \textit{sehr} kurzen Zeitintervallen zu beobachten, sich so klar herausgestellt hat, uns veranlasst gefunden haben, mit den Terminen eine Abänderung zu treffen, indem wir die Anzahl der Termine von 8 auf 6 im Jahr, und ihre Dauer von 44 auf 24 Stunden herabgesetzt haben. Die gegenwärtige Bestimmung ist der letzte Sonnabend jedes ungeraden Monats, vom Göttinger Mittag an bis zum Mittag des folgenden Tages. Es kommen zu diesen Hauptterminen noch jedesmal zwei Nebentermine, nemlich am
\GaussVSourceGathering{68}
\par\clearpage
\begingroup
\GaussNewcommand{\footnoterule}{\kern-4.35pt\hbox{\hspace{.012\columnwidth}\rule{.255\columnwidth}{.35pt}}\kern4pt}
\SourceLeaf{544}\GaussVSourceFolio{538}{L}{MAGNETISCHE BEOBACHTUNGEN.}
\noindent nächstfolgenden Dinstag und Mittwoch Abends von 8 bis 10 Uhr. Umständlichere Nachricht, auch über Beobachtungsweise, findet man in \textsc{Poggendorffs} Annalen Bd.\ 33. [S.\ 528 d.\ B.]

Das merkwürdigste bisher erhaltene Resultat bieten die gleichzeitigen Beobachtungen von Copenhagen und Mailand dar, am 5. und 6. November d.\ J., einem Termine nach dem frühern Arrangement, von dessen Abänderung die Beobachter an jenen Orten die Nachricht noch nicht erhalten hatten. In Copenhagen, wo jetzt unter Leitung des Herrn Etatsrath \textsc{Oersted} ein dem hiesigen ganz ähnliches magnetisches Observatorium errichtet ist, wurde eine Nadel von derselben Stärke, wie die hiesige, gebraucht (vier Pfund schwer); in Mailand beobachteten auf der dortigen Sternwarte die Herrn \textsc{Sartorius} und Doctor \textsc{Listing}, unter Beistand des Herrn \textsc{Kreil}, Eleven der Sternwarte, mit der schon oben erwähnten kleinern Nadel. Ich gestehe, dass ich, auch nach den vielen schon früher vorgekommenen Erfahrungen ähnlicher Art, doch durch die Grösse der Übereinstimmung an zwei mehr als 150 Meilen von einander entfernten Orten überrascht wurde. Der blosse Anblick der beigefügten graphischen Darstellung spricht hier für sich. Ich begleite dieselbe nur mit einigen Erläuterungen und Bemerkungen.

Da mir anfangs der Werth der Scalentheile in Copenhagen noch unbekannt war, so entwarf ich die Zeichnung nach solchem Maassstabe, dass die Anomalien ungefähr gleich gross erscheinen, was ich erhielt, indem ich der Seite der Netzquadrate neun Scalentheile der Copenhagner, und drei der Mailänder Beobachtungen entsprechen liess. Ein Scalentheil in Copenhagen beträgt übrigens $21''576$, einer in Mailand $29''341$. In Bogentheilen waren also die Copenhagner Bewegungen etwa $2{,}2$ mal grösser als die Mailänder. Will man hieraus auf das Verhältniss der dabei thätigen Kräfte schliessen, so muss man nicht übersehen, dass diese Erscheinungen nur als Störungen der horizontalen erdmagnetischen Kraft an beiden Orten zu betrachten sind, und dass an einem Orte, wo letztere kleiner ist, eine gleiche störende Kraft grössere Änderungen hervorbringen muss, als an einem andern, wo jene grösser ist. Das Verhältniss der horizontalen Kraft des Erdmagnetismus in Copenhagen und Mailand schätzte ich nach \textsc{Hansteens} schöner Karte im 7. Bande der Astronomischen Nachrichten\HistoricalNote{544} wie
\par\vfill
\clearpage
\endgroup
\SourceLeaf{545}\GaussVSourceFolio{539}{R}{MAGNETISCHE BEOBACHTUNGEN.}
\noindent 1 zu $1{,}23$; danach würde sich also das Verhältniss der störenden Kräfte, die die beträchtlichsten Anomalien an jenen Tagen in Copenhagen und Mailand hervorgebracht haben, etwa wie $1{,}8$ zu 1 schätzen lassen. Wie viel besser werden wir aber in Zukunft über solche räthselhafte Naturkräfte urtheilen können, wenn erst ähnliche gleichzeitige Beobachtungen an vielen weit von einander entlegenen Orten uns zu Gebote stehen werden.

Neben der überraschend grossen Übereinstimmung in dem Gange der Anomalien bemerken wir allerdings auch Verschiedenheiten. Aber es scheint, dass wir nicht über diese uns zu verwundern haben, sondern vielmehr darüber, dass die Unterschiede vergleichungsweise so klein sind. Wir kennen freilich die Ursachen der Erscheinungen noch gar nicht; aber gerade bei dem bunten Spiel ihres Wechsels scheint es unnatürlich, anzunehmen, dass sie alle von Einem Punkt her wirkten: einige Ursachen mögen hier, andere dort ihren Sitz gehabt haben, und so mögen in den 44 Stunden auch wol manche Kräfte von ganz andern Gegenden her, die ein ganz anderes Verhältniss für die beiden Örter hatten, ihr Spiel eingemischt haben. Dass im Allgemeinen die Curve für Mailand viel krauser erscheint, als die für Copenhagen, erklärt sich übrigens von selbst durch den Umstand, dass an ersterm Orte alle 5 Minuten, an letzterm alle 10 Minuten beobachtet wurde; bei den längern Zwischenzeiten mussten folglich manche kleinere und schneller wechselnde Anomalien unbemerkt bleiben.

Wenngleich das Interesse für diese Forschungen einer Verstärkung nicht bedarf, so glaube ich doch noch einen Umstand hervorheben zu müssen, der die Astronomen noch besonders berührt. Ob die bei diesen Bewegungen thätigen Kräfte eine messbare Zeit gebrauchen, um sich durch grosse Räume fortzupflanzen, wissen wir noch nicht; diese interessante Frage wird aber ohne Zweifel in
\par\vfill
\begingroup
\footnotesize
\noindent\rule{.252\linewidth}{.35pt}\par
\nobreak\vspace{2mm}
\noindent einer allgemeinen Karte für die \textit{ganze} Intensität beschenkt. So dankbar man diese schöne Arbeit anerkennen muss, so kann ich doch die Bemerkung nicht unterdrücken, dass eine allgemeine Karte für die \textit{horizontale} Intensität in \textit{vielfacher} Hinsicht noch ungleich nützlicher sein würde, namentlich auch in Verbindung mit einer zuverlässigen allgemeinen Declinations-Karte, zu einer durchgreifenden Begründung einer allgemeinen Theorie. Zu \textit{diesem} Zweck ist die Bestimmung der magnetischen Kraft durch Angabe der ganzen Intensität, Inclination und Declination (die man wol als die einfachste Wahl der Elemente zu betrachten gewohnt ist) gerade die am wenigsten brauchbare. Die weitere Entwickelung dieser Behauptung, die vielleicht manchem paradox scheinen könnte, muss ich mir aber für einen andern Ort vorbehalten. Möchte nur jener Naturforscher uns aus der Fülle seiner gesammelten Schätze bald mit jenen Erfordernissen beschenken.\par
\endgroup
\GaussVSourceGathering{68\textsuperscript{*}}
\clearpage
\SourceLeaf{546}\GaussVSourceFolio{540}{L}{MAGNETISCHE BEOBACHTUNGEN.}
\noindent Zukunft ihre Beantwortung finden. Ist die Zeit unmessbar klein, so werden solche Beobachtungen schneller auf- und abgehender Bewegungen zu Längenbestimmungen dienen können, die unter vortheilhaften Umständen selbst den schärfern zur Seite gestellt werden dürfen. Aus vorgekommenen Bewegungen in Göttingen und Leipzig habe ich schon mehreremale unter jener Voraussetzung den Längenunterschied auf eine halbe Zeitminute richtig ableiten können. Allein zuweilen zeigen sich so schnelle Bewegungen, dass daraus noch viel schärfere Zeitbestimmungen abgeleitet werden können. Die stärksten Bewegungen, die mir bisher vorgekommen sind, fanden statt am 7. Februar d.\ J., wo den ganzen Tag die Nadel überaus unruhig war. Ich beobachtete Bewegungen von 17 Scalentheilen oder 6 Bogenminuten in Einer Zeitminute, einige Minuten regelmässig andauernd, dann nach und nach langsamer werdend, und nachher in die entgegengesetzte übergehend. Dergleichen Erscheinungen an zwei Orten mit guten Apparaten (die selbst in einzelnen Beobachtungen eine Genauigkeit bis auf wenige Bogensecunden geben) sorgfältig verfolgt, könnten, wenn die Wirkung der Kräfte in unmessbar kleiner Zeit geschieht, den Längenunterschied auf eine Zeitsecunde genau geben. Jedenfalls erhellt, wie wichtig es zur Aufklärung des Gegenstandes sein wird, dass alle Beobachter, denen die Mittel dazu zu Gebote stehen, immer für eine gute Zeitbestimmung Sorge tragen.

Schliesslich bemerke ich noch, dass die Beobachter in Mailand die dortige Inclination mit einem \textsc{Lenoir}schen Inclinatorium am 2. November $=63^0\,55'\,26''$ gefunden haben.

\par\vspace{2.9\baselineskip}
\pdfbookmark[1]{Brief von Gauss an Schumacher. 1836}{orig-letter546}
\begin{center}
\resizebox{.386\linewidth}{!}{{\itshape Brief von Gauss an Schumacher.}}\par
\vspace{.17in}
\begin{minipage}{.724\linewidth}
\centering
\hrule height .35pt
\vspace{1.55mm}
\noindent\resizebox{.887\linewidth}{!}{\small \textsc{Schumacher}.\quad Astronomische Nachrichten Nr.\ 310.\quad 1836. Juni 11.}\par
\vspace{1.55mm}
\hrule height .35pt
\end{minipage}
\end{center}
\noindent\makebox[\linewidth][r]{\small Göttingen. 1836. \quad April 23.\hspace{.064\linewidth}}\par
Es waren heute Morgen ausserordentliche Bewegungen der Magnetnadel, noch grösser als am 7. Februar 1835. Dies veranlasste mich einige Sets in der Sternwarte zu beobachten, während Dr.\ \textsc{Goldschmidt} im magnetischen~Observa-
\par\clearpage
\SourceLeaf{547}\GaussVSourceFolio{541}{R}{MAGNETISCHE BEOBACHTUNGEN.}
\noindent torium aufzeichnete. Der gleichförmige Gang bestätigte sich hier so schön, dass ich es wagte den gegenseitigen Uhrstand daraus abzuleiten.

\par
\begingroup
\GaussNewcommand{\GaussVClockReading}[2]{\makebox[.110\linewidth][l]{%
  \hspace{.005\linewidth}\makebox[.030\linewidth][l]{\ensuremath{#1}}\ensuremath{#2}}}
\GaussNewcommand{\GaussVClockLeaders}{\makebox[.363\linewidth][l]{%
  .\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hspace{.024\linewidth}}}
\noindent\hspace{.073\linewidth}%
\begin{tabular}{@{}l@{}l@{}}
\makebox[.813\linewidth][l]{\resizebox{.802\linewidth}{!}{Es fand sich, aus einem schnellen Aufsteigen Campa vor Shelton}}&
  \GaussVClockReading{4'}{41''1}\\
\makebox[.813\linewidth][l]{\resizebox{.742\linewidth}{!}{Aus einem wenige Minuten nachher erfolgten Niedersteigen}}&
  \GaussVClockReading{4}{42.4}\\[1.35pt]
\cline{2-2}\noalign{\vskip 1.9pt}
\makebox[.813\linewidth][r]{Mittel\hspace{.023\linewidth}}&
  \GaussVClockReading{4'}{41''7}
\end{tabular}\par
\noindent\hspace{.073\linewidth}Eine directe Vergleichung der Uhren gab,\par
\noindent\hspace{.073\linewidth}%
\begin{tabular}{@{}l@{}l@{}l@{}}
\makebox[.450\linewidth][l]{1) durch ein Zeichen am Fenster}&
  \GaussVClockLeaders&\GaussVClockReading{4'}{41''5}\\
\makebox[.450\linewidth][l]{2) durch einen Inductionsimpuls}&
  \GaussVClockLeaders&\GaussVClockReading{4}{41.5}
\end{tabular}\par
\endgroup
\noindent Also eine herrliche Bestätigung dessen, was ich Astronomische Nachrichten Nr.\ 276 [S.\ 539 d.\ B.] gesagt habe.

\par\vspace{3.5\baselineskip}
\pdfbookmark[1]{Das in den Beobachtungsterminen anzuwendende Verfahren.}{orig-verfahren547}
\begin{center}
\resizebox{.708\linewidth}{!}{{\itshape Das in den Beobachtungsterminen anzuwendende Verfahren.}}\par
\vspace{.17in}
\begin{minipage}{.749\linewidth}
\centering
\hrule height .35pt
\vspace{1.55mm}
\noindent\resizebox{.892\linewidth}{!}{\small Resultate aus den Beobachtungen des magnetischen Vereins.\quad 1836.\quad II.}\par
\vspace{1.55mm}
\hrule height .35pt
\end{minipage}
\end{center}

Die sechs jährlich festgesetzten Termine fallen gegen das Ende der Monate Januar, März, Mai, Julius, September, November; sie fangen an am letzten Sonnabend in jedem dieser Monate, Mittags nach Göttinger mittlerer Zeit, und schliessen am Mittag des folgenden Tages; die bisher jedem Haupttermine hinzugefügten Nebentermine (Abends von 8—10 Uhr am Dinstag und Mittwoch der folgenden Woche) werden künftig wegfallen.

In jedem Termine wird, der Regel nach, der Stand der Magnetnadel von fünf zu fünf Minuten bestimmt, so dass ein Termin 289 Resultate gibt. In Göttingen wird die Uhr vor Anfang jedes Termins genau auf mittlere Zeit gestellt. Da eine nahe Gleichzeitigkeit der einzelnen Bestimmungen an den verschiedenen Beobachtungsorten sehr wünschenswerth ist, so haben die Beobachter an den meisten andern Orten die Gewohnheit, ihre Uhren gleichfalls auf Göttinger mittlere Zeit zu stellen. Wo dies nicht wohl geschehen kann, ist zu empfehlen, dass man zu den Beobachtungsmomenten diejenigen vollen Minuten der Uhr wähle, die den Göttinger Beobachtungszeiten am nächsten kommen. Hätte man z.\ B.\ vor
\par\clearpage
\SourceLeaf{548}\GaussVSourceFolio{542}{L}{MAGNETISCHE BEOBACHTUNGEN.}
\noindent Anfang des Termins ausgemittelt, dass die bei der Beobachtung zu gebrauchende Uhr um $13'\,48''$ vor Göttinger mittlerer Zeit voraus sei, so würden die Bestimmungen des Standes der Nadel für die Uhrzeiten $0^{\mathrm h}\,14'\,.\ .\ .\ .\ .\allowbreak\,0^{\mathrm h}\,19'\,.\ .\ .\ .\ .\allowbreak\,0^{\mathrm h}\,24'\,.\ .\ .\ .\ .\allowbreak\,0^{\mathrm h}\,29'$ u.\ s.\ f.\ zu machen sein. \textit{Volle} Minuten zu wählen, ist aber jedenfalls anzurathen, weil man sich so die einzelnen Operationen leichter mechanisch macht.

Unter dem Stand der Magnetnadel, welcher für die einzelnen Zeitmomente bestimmt werden soll, ist hier nicht diejenige Stellung verstanden, welche der aufgehängte Magnetstab in dem betreffenden Augenblick wirklich eben hat, sondern diejenige, welche er haben würde, wenn er (oder genauer zu reden, seine magnetische Axe) in diesem Augenblick genau im magnetischen Meridian wäre. Diese Distinction war unnöthig, so lange man sich nur solcher Nadeln bediente, die eine sehr grosse Genauigkeit nicht geben konnten: man brauchte nur dafür zu sorgen, dass die Nadel um die Zeit der Beobachtung in keiner erkennbaren Schwingung begriffen war, und erhielt damit das Gesuchte unmittelbar. Bei den viel grössern Forderungen, die man an die Genauigkeit der Bestimmungen durch die jetzt eingeführten Apparate machen kann und machen muss, kann aber von einer solchen unmittelbaren Bestimmung nicht mehr die Rede sein. Es steht nicht in unsrer Macht, die Nadel des Magnetometers \textit{so} vollkommen zu beruhigen, dass gar keine erkennbaren Schwingungsbewegungen zurückbleiben; wenigstens kann es nicht mit Sicherheit ohne Zeitaufwand, und nicht auf die Dauer geschehen. Es werden daher an die Stelle der unmittelbaren Beobachtung solche mittelbare Bestimmungen treten müssen, zu denen eine vollkommene Beruhigung unnöthig ist.

Die sich zuerst darbietende Methode besteht darin, dass man die Nadel absichtlich im schwingenden Zustande beobachtet, zwei auf einander folgende äusserste Stellungen (ein Minimum und ein Maximum) an der Scale aufzeichnet, und zwischen beiden das Mittel nimmt. Dieses an sich unverwerfliche Verfahren erfordert jedoch, wenn die Schwingungen eine beträchtliche Grösse haben, eine Modification, und ist, wenn die Schwingungen klein sind, nur unter einer einschränkenden Bedingung zulässig. Im ersten Fall nemlich wird selbst von einer Schwingung zur andern die successive Abnahme des Schwingungsbogens nicht unmerklich, daher auch schon die Abweichung vom wirklichen Meridian auf der Maximum-Seite geringer sein, als sie beim vorhergehenden Minimum auf der ent-
\par\clearpage
\SourceLeaf{549}\GaussVSourceFolio{543}{R}{MAGNETISCHE BEOBACHTUNGEN.}
\noindent gegengesetzten Seite gewesen war, folglich das Mittel aus diesem Minimum und dem folgenden Maximum zu klein werden. Aus derselben Ursache wird das Mittel aus diesem Maximum und dem folgenden Minimum ein zu grosses Resultat geben. Da nun aber die Abnahme des Schwingungsbogens einige Schwingungen hindurch beinahe gleichförmig bleibt, so kann man das Mittel aus zwei solchen Mitteln als hinlänglich genau, und zwar als geltend für den Augenblick der zweiten Elongation betrachten. Oder, um es durch eine Formel auszudrücken, wenn $a,b,c$ die Ablesungen in drei auf einander folgenden Elongationen sind (gleich viel, ob die erste und dritte Minima sind, und die zweite ein Maximum, oder umgekehrt), so stellt $\tfrac14(a+2b+c)$ den im Augenblick der Elongation $b$ Statt findenden Stand des magnetischen Meridians dar.

Bei kleinen Schwingungen ist dieses Verfahren nur dann zulässig, wenn die Declination keinen in kurzer Zeit merklichen Veränderungen unterworfen ist, und man kann dann schon das Mittel aus zwei auf einander folgenden Elongationen, als für den in der Mitte liegenden Augenblick gültig ansetzen: im entgegengesetzten Fall aber, d.\ i.\ zu einer Zeit, wo in der Declination schnell beträchtliche Änderungen vorgehen, kann dies Verfahren seine Brauchbarkeit gänzlich verlieren.

Immer aber behält die Methode, den Stand des magnetischen Meridians aus beobachteten Elongationen zu bestimmen, die Unbequemlichkeit, dass die Augenblicke, für welche das erhaltene Resultat gilt, nicht dieselben sind (oder es nur zufällig werden), für welche man den Stand verlangt. Und wenn auch dies in der Mehrzahl der Fälle wenig erheblich sein mag, so verdient doch offenbar ein anderes Verfahren den Vorzug, welches, von jener Inconvenienz frei, Bequemlichkeit, Gleichförmigkeit und alle nur zu wünschende Schärfe in sich vereinigt, und deshalb von sämmtlichen Theilnehmern an den Terminsbeobachtungen befolgt wird.

Dieses Verfahren beruht auf dem Satze, dass das Mittel aus zwei Stellungen der Nadel, die zweien genau um eine Schwingungsdauer von einander abstehenden Augenblicken entsprechen, mit derjenigen Lage des magnetischen Meridians übereinstimmt, welche für das Mittel dieser Zeiten Statt fand, in welche Theile der Schwingungsperiode diese Zeiten auch fallen mögen. Dieser Satz würde in mathematischer Schärfe wahr sein, wenn theils keine äussere Ursachen (wie der Widerstand der Luft u.\ dergl.) zur successiven Verkleinerung~des~Schwingungs-
\par\clearpage
\begingroup
\GaussNewcommand{\footnoterule}{\kern-4.35pt\hrule width .256\columnwidth height .35pt\kern4pt}
\SourceLeaf{550}\GaussVSourceFolio{544}{L}{MAGNETISCHE BEOBACHTUNGEN.}
\noindent bogens. wirkten, theils die etwaige Veränderung in der Lage des magnetischen Meridians während jener kurzen Zwischenzeit nur als \textit{gleichförmig} betrachtet werden dürfte. Der erstere Umstand hat aber gar keinen merklichen Einfluss, wenn man das Verfahren immer nur auf sehr kleine Schwingungsbewegungen anwendet, und was den zweiten betrifft, so sind die Veränderungen der Declination während einer so kurzen Zwischenzeit in der Regel schon an sich kaum merklich, und um so mehr ist man berechtigt, wenigstens die Gleichförmigkeit der Veränderungen während dieser kurzen Zeit gelten zu lassen\HistoricalNote{550}.

Hiemit ist nun die Aufgabe von selbst gelöst. Um den der Declination für die Zeit $T$ entsprechenden Stand der Nadel zu erfahren, braucht man nur, nachdem nöthigenfalls vorher ihre Bewegungen durch angemessene Beruhigungsmittel auf sehr kleine gebracht sind, die wirklichen Stellungen für die Zeiten $T-\tfrac12t$ und $T+\tfrac12t$ zu beobachten, und daraus das Mittel zu nehmen, wo $t$ die Schwingungsdauer bedeutet. Inzwischen, grösserer Genauigkeit und Sicherheit wegen, beschränkt man sich hierauf nicht, sondern macht noch einige ähnliche Bestimmungen für ein Paar Zeitmomente kurz vor, und eben so viele nach $T$, immer in gleichen Intervallen, unter welcher Voraussetzung, insofern während dieser Zeit die Änderung der Declination als gleichförmig betrachtet werden darf, das Mittel aus allen diesen Resultaten das für die Zeit $T$ geltende \textit{Endresultat} sein wird, und zuverlässiger als die einzelne Bestimmung für $T$ selbst.

Die einfachste Art, dies auszuführen, besteht, wenn z.\ B.\ das Endresultat auf fünf partiellen Resultaten beruhen soll, darin, dass man den wirklichen Stand der Nadel für die sechs Zeiten
\[
T-\tfrac52t,\quad T-\tfrac32t,\quad T-\tfrac12t,\quad T+\tfrac12t,\quad T+\tfrac32t,\quad T+\tfrac52t
\]
aufzeichnet. Sind die aufgezeichneten Zahlen $a,b,c,d,e,f$, so wird $\tfrac12(a+b)$ das für die Zeit $T-2t$ geltende Resultat sein; eben so
\[
\tfrac12(b+c),\quad\tfrac12(c+d),\quad\tfrac12(d+e),\quad\tfrac12(e+f)
\]
für die Zeiten $T-t$, $T$, $T+t$, $T+2t$; und das Mittel aus diesen partiellen
\par\clearpage
\endgroup
\SourceLeaf{551}\GaussVSourceFolio{545}{R}{MAGNETISCHE BEOBACHTUNGEN.}
\noindent Resultaten oder der fünfte Theil ihrer Summe wird als berichtigtes Endresultat für die Zeit $T$ anzunehmen sein.

\Needspace{15\baselineskip}
Als Beispiel möge hier das Detail der Beobachtung in Göttingen am 17. August 1836 für $15^{\mathrm h}\,30'$ stehen. Der Beobachter war Hr.\ Dr.\ \textsc{Wappäus}. Für $t$ war angenommen $20''$.
\begingroup
\GaussNewcommand{\arraystretch}{1.12}
\[
\begin{array}{@{}r@{}l@{\hspace{.40em}}r@{}l@{\hspace{.40em}}r@{}l|r|}
15&{}^{\mathrm h}&29&{}'&10&{}''&865.2\\
&&&&30&&867.5\\
&&&&50&&866.2\\
&&30&&10&&868.0\\
&&&&30&&867.3\\
&&&&50&&868.5
\end{array}
\quad
\left.\begin{array}{@{}r@{}}866.35\\866.85\\867.10\\867.65\\867.90\end{array}\right\}\,867.16
\]
\endgroup

Die erste Columne enthält hier die Beobachtungszeiten, die zweite die aufgezeichneten Scalentheile, die dritte das Mittel zwischen je zwei auf einander folgenden Aufzeichnungen, mithin die für
\[
15^{\mathrm h}\,29'\,20'',\quad15^{\mathrm h}\,29'\,40'',\quad15^{\mathrm h}\,30'\,0'',\quad15^{\mathrm h}\,30'\,20'',\quad15^{\mathrm h}\,30'\,40''
\]
geltenden partiellen Resultate, und daneben das für $15^{\mathrm h}\,30'\,0''$ geltende Endresultat. In diesem Beispiele ist die im Laufe der Beobachtungen fortwährend Statt habende Veränderung der Declination offenbar, und wird auch durch die vorhergehenden und folgenden Resultate bestätigt. Es war nemlich das Resultat
\[
\begin{array}{@{}lr@{}l@{\hspace{.40em}}r@{}l@{\hspace{.40em}}r@{}lll@{}}
\text{für}&15&{}^{\mathrm h}&25&{}'&0&{}''&.\ .\ .\ .\ .\ .&862.82\\
&&&35&&0&&.\ .\ .\ .\ .\ .&872.32
\end{array}
\]

Gewöhnlicher übrigens, als so beträchtliche Änderungen, ist der während der Zeit, welche ein Beobachtungssatz erfordert, fast stationäre Stand der Declination, und in solchen Fällen dient das kleinere oder grössere Hinundherschwanken der partiellen Resultate als ein Maassstab für die grössere oder geringere Zuverlässigkeit der Beobachtungen selbst, möge sie nun von dem Grad der Geschicklichkeit und Aufmerksamkeit des Beobachters, oder der Güte des Apparats selbst, oder von den mehr oder weniger günstigen äussern Umständen abhängen.

Das beschriebene Verfahren ist dasjenige, welches die meisten Theilnehmer an den Terminsbeobachtungen befolgen. Es setzt die Kenntniss der Schwingungsdauer der Nadel voraus, welche bekanntlich zugleich von~der~Stärke~der
\GaussVSourceGathering{69}
%
\expandafter\def\csname HistoricalNoteText559\endcsname{In Beziehung auf diese Einrichtung mag hier noch einiges bemerkt werden. Das Vorhandensein einer Marke zu der erwähnten Prüfung muss als ein unerlässliches Erforderniss für die Zuverlässigkeit der Beobachtungen betrachtet, und also bei der Errichtung eines neuen Gebäudes nothwendig gehörig Bedacht darauf genommen werden. Vor Erbauung des hiesigen magnetischen Observatoriums war auch in Erwägung gekommen, ob es nicht besser sei, diese Marke auf einem eignen besonders fundirten Postament im Innern des Saals anzubringen, als an der von aussen der Witterung ausgesetzten Wand. Man entschied sich für das letztere, da man sonst entweder die Entfernung des Beobachters von der Nadel hätte verringern, oder den Vortheil, Marke und Scale bei einerlei Ocularstellung deutlich zu sehen, aufgeben, oder dem Saale eine noch grössere Länge geben müssen. was auf dem bestimmten Platze nicht einmal thunlich gewesen wäre. Ein künstliches Surrogat anstatt einer Marke anzubringen wurde aus mehrern Gründen für verwerflich gehalten. Auch hielt man die Besorgniss, dass der absolute Ort der Marke, wegen Einflusses}
\par\clearpage
\SourceLeaf{552}\GaussVSourceFolio{546}{L}{MAGNETISCHE BEOBACHTUNGEN.}
\noindent Magnetisirung der Nadel und von der Intensität des horizontalen Theils der erdmagnetischen Kraft abhängig, mithin streng genommen zu verschiedenen Zeiten nicht ganz dieselbe ist. Eine Anleitung zur scharfen Bestimmung der Schwingungsdauer wird in der Folge gegeben werden [S.\ 374 d.\ B.], für den gegenwärtigen Zweck ist aber eine sehr genaue Kenntniss nicht nöthig, und man kann daher nicht allein die kleinen Veränderungen, denen sie unterworfen ist, ignoriren, sondern man darf sich sogar verstatten, anstatt des genauen Werths die nächste volle Secunde zu substituiren, um dadurch zu bewirken, dass die Augenblicke, wo der Beobachter die unter dem Verticalfaden des Fernrohrs erscheinende Stelle des Scalenbildes scharf zu fixiren hat, immer auf volle Secunden fallen. Dies geschieht von selbst, wenn die dem wahren Werth der Schwingungsdauer am nächsten kommende ganze Zahl eine gerade ist. Ist sie aber ungerade, so hat man, um diese Bequemlichkeit nicht zu verlieren. die Wahl unter folgenden drei Mitteln.

I. Man hält sich dennoch an die nächste gerade Zahl, und darf dies um so mehr, je weniger ihr Unterschied von dem wahren Werth eine halbe Einheit übersteigt, je grösser überhaupt die Schwingungsdauer ist, und je vollkommner man immer die Nadel im beinahe beruhigten Zustande zu erhalten vermag. Die Nadel im magnetischen Observatorium zu Göttingen z.\ B.\ hat gegenwärtig eine Schwingungsdauer von $20''64$; allein obgleich die Zahl 21 hier die nächste ist, so kann man sich doch bei den hier obwaltenden Umständen, wo der Schwingungsbogen selten ein Paar Scalentheile übersteigt, meistens unbedenklich an die bequemere Zahl 20 halten, da sich leicht darthun lässt, dass der \textit{daraus} entspringende Fehler in einem partiellen Resultat nicht den zwanzigsten Theil des Schwingungsbogens, und der Fehler des Endresultats nicht den hundertsten Theil übersteigen kann. Dagegen würde einem Beobachter, dessen Nadel die Schwingungsdauer $10''64$ hätte, zumal wenn er eine gleich vollkommene Beruhigung nicht in seiner Gewalt hätte, zu empfehlen sein, die Zahl 11 und eine der folgenden Abänderungen zu wählen.

II. Man wählt zwar die ungerade Zahl, nimmt aber die Beobachtungsaugenblicke, die nach obiger Formel auf halbe Secunden fallen würden, entweder alle eine halbe Secunde später, oder alle eine halbe früher, was offenbar weiter keinen Unterschied macht, als dass nun auch die sämmtlichen Endresultate nicht für die volle Minute der Uhrzeit, sondern für eine halbe Secunde mehr oder weniger gelten.

\par\clearpage
\SourceLeaf{553}\GaussVSourceFolio{547}{R}{MAGNETISCHE BEOBACHTUNGEN.}
III. Wenn man das Endresultat nicht, wie in dem oben entwickelten Verfahren, auf eine ungerade, sondern auf eine gerade Anzahl partieller Resultate gründet, so fallen die Beobachtungszeiten von selbst auf volle Secunden, die anstatt der wahren Schwingungsdauer angenommene nächste ganze Zahl möge gerade oder ungerade sein. Soll z.\ B.\ das Endresultat von sechs partiellen abhängen, so sind die Beobachtungszeiten
\[
T-3t,\quad T-2t,\quad T-t,\quad T,\quad T+t,\quad T+2t,\quad T+3t
\]

Dies Verfahren, wobei der Einfluss des von der Schwingungsdauer weggelassenen Bruchs im Endresultat noch vollkommner eliminirt wird, als in dem vorhin beschriebenen, ist vorzüglich solchen Beobachtern zu empfehlen, die kleinere Apparate oder Nadeln von vergleichungsweise kurzer Schwingungsdauer gebrauchen.

Es mag noch bemerkt werden, dass, da durch Auflegung eines kleinen Gewichts die Schwingungsdauer der Nadel vergrössert wird, man durch eine schickliche Wahl des Gewichts und der Auflegungsstelle im Stande ist, die Schwingungsdauer äusserst nahe auf eine ganze Zahl von Secunden zu bringen. Dieser Ausweg ist wohl von einigen Beobachtern gewählt, die nicht genug in ihrer Gewalt hatten, etwas grössere Schwingungsbewegungen von ihrer Nadel abzuwehren. Immer aber bleibt dies ein sehr ungenügender Nothbehelf; denn wenn auch unter solchen Umständen das obige Theorem als ganz scharf gilt, so werden doch die Resultate immer einen viel geringern Grad von Genauigkeit haben, weil es unmöglich ist, wenn die Nadel in einer stark augenfälligen Bewegung begriffen ist, den einem bestimmten Secundenschlage entsprechenden Scalentheil, und dessen Bruchtheil, mit derselben Schärfe zu fixiren, als wenn die Langsamkeit der Bewegung eine Veränderung in einer Secunde kaum bemerken lässt. Die Nadel immer gehörig beruhigt zu halten ist daher eine Vorschrift, deren Wichtigkeit nicht genug eingeschärft werden kann.

Gerade dieser Ursache wegen ist es wichtig, dass immer zwischen zwei auf einander folgenden Beobachtungssätzen, nöthigenfalls gehörige Zeit zu einer Beruhigung bleibe. Bei der Nadel des Göttinger magnetischen Observatoriums ist diese Zwischenzeit, unter Anwendung der ersten Methode $3'\,20''$, bei Anwendung der zweiten würde sie $2'\,54''$ sein: in beiden Fällen für Geübte zu obigem Zweck hinreichend. Gewöhnlich benutzen die Beobachter die~Zwischenzeit~(da\par\GaussVSourceGathering{69\textsuperscript{*}}
\par\clearpage
\SourceLeaf{554}\GaussVSourceFolio{548}{L}{MAGNETISCHE BEOBACHTUNGEN.}
\noindent das Bedürfniss, zu beruhigen, äusserst selten eintritt), dazu, eine Reinschrift der Beobachtung zu machen, und das Endresultat zu berechnen. Wo hingegen die Nadel eine viel längere Schwingungsdauer hat, und mithin jene Zwischenzeit zwischen zwei Beobachtungssätzen viel kürzer ausfällt, wird eine diesen Übelstand beseitigende Abänderung der obigen Methoden vorzuziehen sein.

Die Abänderung besteht darin, dass man die einzelnen Beobachtungszeiten nicht um eine Schwingungsdauer, sondern um einen aliquoten Theil derselben (die Hälfte, oder den dritten Theil) von einander abstehen lässt. Ausser dem Vortheile, die Aufzeichnungen zu jedem Satz in kürzerer Zeit abzuthun, und also grössere Zwischenzeit zwischen zwei Sätzen zu gewinnen, entgeht man dabei auch der Unannehmlichkeit des erstern Verfahrens, den grössern Theil der Zwischenzeit zwischen zwei Aufzeichnungen unbeschäftigt zu sein. Geübtere Beobachter wenden daher gern das abgeänderte Verfahren selbst da an, wo die Schwingungsdauer nicht eben sehr lang ist. Bei der hiesigen Anstalt machen mehrere Beobachter ihre Aufzeichnungen in Zwischenzeiten von $10''$ (als Hälfte von $20''$), ja selbst von $7''$ (als drittem Theil von $21''$). Einige Beispiele werden das weiter dabei zu Bemerkende am besten erläutern.

\begin{center}\textit{Beobachtung am} 17. \textit{August} 1836, \textit{für} $10^{\mathrm h}\,20'$ \textit{durch Herrn Prof. Ulrich.}\end{center}
\[
\begin{array}{r@{}l@{\enspace}r@{}l@{\enspace}r@{}l|r|}
10&{}^{\mathrm h}&19&{}'&30&{}''&869.9\\
&&&&40&&871.3\\
&&&&50&&871.7\\
&&20&&0&&870.8\\
&&&&10&&871.0\\
&&&&20&&872.4\\
&&&&30&&872.9
\end{array}\quad
\left.\begin{array}{r}870.80\\871.05\\871.35\\871.60\\871.95\end{array}\right\}871.35
\]
Die zweite Columne enthält die einzelnen Aufzeichnungen, die dritte die partiellen Resultate, und zwar ist $870.80$ das Mittel der ersten und dritten Aufzeichnung und gilt also für $10^{\mathrm h}\,19'\,40''$ u.\ s.\ f.\ Man sieht in diesem aus einer Zeit schneller Veränderung der Declination gewählten Beispiele mit Vergnügen, wie ein geübter Beobachter die Veränderungen in 10 Secunden mit Sicherheit erkennen kann.

\par\clearpage
\SourceLeaf{555}\GaussVSourceFolio{549}{R}{MAGNETISCHE BEOBACHTUNGEN.}

\begin{center}\textit{Beobachtung am} 25. \textit{März} 1837, \textit{für} $0^{\mathrm h}\,5'$ \textit{durch Herrn Dr. Goldschmidt.}\end{center}
\[
\begin{array}{r@{}l@{\enspace}r@{}l@{\enspace}r@{}l|r|}
0&{}^{\mathrm h}&4&{}'&32&{}''&847.3\\
&&&&39&&847.2\\
&&&&46&&847.8\\
&&&&53&&848.7\\
&&5&&0&&848.9\\
&&&&7&&848.1\\
&&&&14&&847.0\\
&&&&21&&846.9\\
&&&&28&&847.3
\end{array}\quad
\left.\begin{array}{r}848.00\\848.05\\847.95\\847.85\\847.90\\847.70\end{array}\right\}847.91
\]
Das erste partielle Resultat entspringt hier aus der Combination der ersten und vierten Aufzeichnung, das zweite aus der zweiten und fünften u.\ s.\ w.

In diesen Beispielen war das Submultiplum der zum Grunde gelegten genäherten Schwingungsdauer eine ganze Zahl; wo dies nicht der Fall ist, muss man die Schwingungsdauer in ungleiche Theile zerlegen, was aber keinen Nachtheil hat, wenn man nur die Einrichtung so macht, dass den zu combinirenden Aufzeichnungen immer \textit{derselbe} genäherte Werth der Schwingungsdauer als Zwischenzeit entspreche, und, falls man es der Mühe werth hält, im Protocollauszuge die Zeit, welcher das Endresultat entspricht, mit ihrem Bruchtheile bemerkt. So werden z.\ B.\ die Beobachtungen mit dem 25pfündigen Stabe in der Sternwarte, dessen Schwingungsdauer jetzt $43''14$ ist, wenn man den dafür zu setzenden genäherten Werth $43''$ in vier Theile abtheilen, und das Endresultat auf fünf partielle Resultate gründen will, nach folgendem Schema angestellt:
\[
\begin{array}{r@{}l@{\enspace}r@{}l@{\enspace}r@{}l|}
0&{}^{\mathrm h}&4&{}'&17&{}''\\
&&&&28&\\
&&&&39&\\
&&&&49&\\
&&5&&0&\\
&&&&11&\\
&&&&22&\\
&&&&32&\\
&&&&43&
\end{array}\quad
\left.\begin{array}{r@{}l@{\enspace}r@{}l@{\enspace}r@{}c@{}r}
0&{}^{\mathrm h}&4&{}'&38&{}''&5\\
&&&&49&{}.&5\\
&&5&&0&{}.&5\\
&&&&10&{}.&5\\
&&&&21&{}.&5
\end{array}\right\}0^{\mathrm h}\,5'\,0''1
\]
Hier enthält die erste Columne die Aufzeichnungszeiten, die zweite die Zeiten, für welche die partiellen Resultate eigentlich gelten, und wo natürlich
\par\clearpage
\SourceLeaf{556}\GaussVSourceFolio{550}{L}{MAGNETISCHE BEOBACHTUNGEN.}
\noindent ganz gleichgültig ist, dass das Endresultat genau genommen auf $0^{\mathrm h}\,5'\,0''1$ fällt. Soll das Endresultat auf sechs partielle Resultate gegründet sein, so wird folgendes Schema befolgt:
\[
\begin{array}{r@{}l@{\enspace}r@{}l@{\enspace}r@{}l|}
0&{}^{\mathrm h}&4&{}'&12&{}'\\
&&&&22&\\
&&&&33&\\
&&&&44&\\
&&&&55&\\
&&5&&5&\\
&&&&16&\\
&&&&27&\\
&&&&38&\\
&&&&48&
\end{array}\quad
\left.\begin{array}{r@{}l@{\enspace}r@{}l@{\enspace}r@{}c@{}r}
0&{}^{\mathrm h}&4&{}'&33&{}''&5\\
&&&&43&{}.&5\\
&&&&54&{}.&5\\
&&5&&5&{}.&5\\
&&&&16&{}.&5\\
&&&&26&{}.&5
\end{array}\right\}0^{\mathrm h}\,5'\,0''
\]

Am klarsten tritt der Vortheil der abgeänderten Beobachtungsart hervor, wenn der Gang der magnetischen Declination in engern Zwischenzeiten als von fünf zu fünf Minuten verfolgt werden soll. Diese Zwischenzeiten, ausreichend bei dem gewöhnlichen Hergange der Declinationsveränderungen, sind in der That noch zu gross, um den stärkern und schneller wechselnden Änderungen ganz ihr Recht wiederfahren zu lassen, und gerade diese Rücksicht hatte, weil engere Intervalle nicht wohl zur allgemeinen und durchgängigen Regel für die vierundzwanzigstündigen Termine gemacht werden konnten, die Festsetzung der Nebentermine veranlasst, in welchen jedesmal zwei Stunden von drei zu drei Minuten beobachtet werden sollte. Da indessen die Abhaltung dieser Nebentermine an manchen Orten Schwierigkeiten gefunden, und es sich auch so gefügt hat, dass bisher nur in wenigen beträchtliche Bewegungen vorgekommen sind, so ist beschlossen, sie von jetzt an fallen zu lassen, zumal da derselbe wichtige Zweck auch auf andere Art, und selbst noch besser sich wird erreichen lassen. Die Zwischenzeiten von fünf zu fünf Minuten bleiben nach wie vor die Regel; so oft aber das Vorhandensein schneller Declinationsänderung bemerkt wird, werden die Sätze, so lange es als nöthig erscheint, von $2\frac12$ zu $2\frac12$ Minuten ausgeführt. Nach dem, was oben entwickelt ist, wird, anstatt aller weitern Erläuterung, genügen, wenn dem obigen Beispiele vom 17. August [S.\ 548] noch die unmittelbar darauf folgende Beobachtung beigefügt~wird:
\par\clearpage
\SourceLeaf{557}\GaussVSourceFolio{551}{R}{MAGNETISCHE BEOBACHTUNGEN.}
\[
\begin{array}{r@{}l@{\enspace}r@{}l@{\enspace}r@{}l|r|}
10&{}^{\mathrm h}&22&{}'&0&{}''&875.0\\
&&&&10&&874.8\\
&&&&20&&876.0\\
&&&&30&&877.1\\
&&&&40&&876.8\\
&&&&50&&876.1\\
&&23&&0&&877.1
\end{array}\quad
\left.\begin{array}{r}875.50\\875.95\\876.40\\876.60\\876.90\end{array}\right\}876.27\quad\text{für }10^{\mathrm h}\,22'\,30''
\]

Die sämmtlichen auswärtigen Theilnehmer werden aufgefordert, es in vorkommenden Fällen auf dieselbe Weise zu halten: es lässt sich nicht zweifeln, dass dann immer für alle grössern Bewegungen eine Menge im engen Detail correspondirender Beobachtungen zusammenkommen, und über die Verhältnisse dieser merkwürdigen Erscheinungen interessante Aufschlüsse geben werden.

Für den Fall, wo man sich beim Beobachten nicht einer Secundenpendeluhr, sondern einer Uhr bedient, die andere Zeittheile schlägt, wird eine besondere Anweisung nicht nöthig sein. Man zählt dann, anstatt der Secunden, die Uhrschläge, und ordnet das Geschäft auf ganz analoge Weise so an, dass alle Beobachtungen auf bestimmte Schläge gemacht werden. Es wird aber eine etwas grössere Aufmerksamkeit erfordert, die Schläge eines Chronometers immer richtig zu zählen, als die Schläge einer Pendeluhr, zumal wenn bei jenem der Zeiger einigeExcentricität hat, und deswegen nicht an allen Stellen des Zifferblatts, wo er sollte, genau auf die Secundenstriche springt.

Einige allgemeine Vorsichtsmaassregeln, obwohl zum Theil scheinbare Geringfügigkeiten betreffend, verdienen noch hier erwähnt zu werden, da mancher angehende Beobachter, ohne im voraus aufmerksam darauf gemacht zu sein, sie anfangs leicht übersehen könnte.

Das allererste Erforderniss ist, dass die Nadel völlig frei schwingen könne. Solche Hindernisse der freien Bewegung, die sogleich offenbar ins Auge fallen, wird natürlich jeder Beobachter von selbst wegzuräumen wissen: es gibt aber auch andere, dem Auge sich fast entziehende, die gleichwohl die Beobachtungen ganz verderben können.

In der wärmern Jahrszeit findet sich zuweilen wohl eine Spinne im Kasten ein (am leichtesten, wenn die Seitenöffnung vor dem Spiegel stets offen bleibt), knüpft ein Gewebe oder einen einzelnen Faden zwischen dem Magnetstabe oder dessen Zubehör, und dem Kasten, und hemmt dadurch die freie~Bewegung~des
\par\clearpage
\SourceLeaf{558}\GaussVSourceFolio{552}{L}{MAGNETISCHE BEOBACHTUNGEN.}
\noindent Magnetstabes. Man thut daher wohl, sich kurz vor jedem Termin erst zu überzeugen, dass der Kasten innen rein ist. Ist der Deckel des Kastens verglaset, so erkennt man die Gegenwart grösserer Insecten oder Gewebe schon von aussen; allein man unterlasse nicht, den Deckel abzuheben und genauer nachzusehen; ja man beruhige sich nicht dabei, wenn man gar keinen Faden sieht, denn in der That reicht, wie öftere Erfahrungen bewiesen haben, auch der allerfeinste dem blossen Auge unsichtbare oder nur unter ganz besonderer Beleuchtung erkennbare Faden schon hin, die freie Bewegung zu hemmen, und die Beobachtungen zu verderben. Um sich gegen solchen, weil unsichtbar gefährlichsten, Feind zu sichern, umfahre man den Magnetstab mit dem Finger, einem Stäbchen oder dergl.\ auf allen Seiten, rechts, links, vorne, hinten, oben und unten, wodurch ein solcher Faden, wenn einer da war, zerrissen wird. Fast eben so sicher erreicht man dieselbe Wirkung dadurch, dass man den Stab in sehr grosse Schwingungen versetzt. Es verdient noch bemerkt zu werden, dass solche und ähnliche Hindernisse der freien Bewegung allemal mit einer Verminderung der Schwingungsdauer der Nadel verbunden sind, und zwar bewirken selbst äusserst zarte Spinnefäden schon eine sehr bedeutende Verminderung der Schwingungsdauer, wovon unten ein merkwürdiges Beispiel vorkommen wird.

Für die nächtlichen Beobachtungen ist es nothwendig, die Scale zu erleuchten, was in Göttingen in den Terminsbeobachtungen durch zwei \textsc{Argand}sche Lampen geschieht. Über der Lichtflamme findet immer ein Aufströmen erwärmter Luft Statt, und wenn dabei eine der Lampen nahe eben unter dem Fernrohr steht, so hat solche Luftströmung vor dem Objectiv auf die Deutlichkeit des Sehens einen nachtheiligen Einfluss; die Theilstriche der Scale erscheinen zitternd oder wallend. Dieser Übelstand trat in Göttingen bei den ersten Beobachtungen öfters ein, hat aber vollkommen aufgehört, seitdem jede Lampe mit einem seitwärts gebogenen Schorstein aus Kupferblech versehen ist.

Da in die Arbeit zu den Terminsbeobachtungen sich immer eine grössere oder kleinere Zahl von Personen theilen muss, so wird gewöhnlich eine beträchtliche Ungleichheit der Sehweite bei denselben Statt finden: das vollkommen deutliche Sehen ist aber ein durchaus wesentliches Erforderniss für gute Beobachtungen. Wird ein Weitsichtiger, für dessen Auge das Fernrohr zum vollkommen deutlichen Sehen gestellt war, von einem Kurzsichtigen abgelöst, so würde dieser ohne eine Veränderung am Fernrohr gar keine brauchbaren~Beobachtungen
\par\clearpage
\begingroup
\GaussNewcommand{\footnoterule}{\kern-4.35pt\hrule width .253\columnwidth height .35pt\kern4pt}
\SourceLeaf{559}\GaussVSourceFolio{553}{R}{MAGNETISCHE BEOBACHTUNGEN.}
\noindent anstellen können. Die Zuziehung eines Hohlglases würde unbequem und auch wegen des bedeutenden Lichtverlustes nicht anzurathen sein. Das blosse Einschieben der Ocularröhre reicht nicht hin, weil, wenn gleich dadurch das Scalenbild zur Deutlichkeit gebracht wird, doch das Fadenkreuz undeutlich bleiben und gegen das Bild des Gegenstandes eine Parallaxe erhalten würde. Es müsste daher (bei der Einrichtung, die die zu solchen Beobachtungen angewandten Fernröhre zu haben pflegen) zugleich die das Fadenkreuz tragende innere Hülse in der Ocularröhre verschoben und dem Ocularglase näher gebracht werden, was aber eine geübte Hand erfordert, Zeitaufwand veranlasst, und auch aus andern Gründen für den vorliegenden Fall nicht zu empfehlen ist. Man kann aber dem Bedürfniss auf eine sehr einfache Art abhelfen, wenn man sich folgendes Verfahren zur Regel macht. Die Ocularröhre im Fernrohr und das Fadenkreuz in derselben ist vor Anfang der Beobachtungen so gestellt, dass der Kurzsichtigste unter den Beobachtern Fadenkreuz und Scalenbild zugleich vollkommen deutlich sieht: so oft ein weitsichtiger Beobachter an die Reihe kommt, hat derselbe, ohne die Ocularröhre oder das Fadenkreuz in derselben zu verrücken, nur das dem Auge nächste Glas so weit zurückzuschrauben, dass er das Fadenkreuz vollkommen scharf sieht, womit denn ein völlig deutliches Sehen des Scalenbildes schon von selbst verbunden ist. Ein später eintretender Kurzsichtiger hat dann nur dieses Glas so viel sein Auge erfordert wieder hineinzuschrauben.

Zur Prüfung des unverrückten Standes des Fernrohrs dient eine Marke, die in solcher Entfernung angebracht ist, dass sie bei der zum deutlichen Sehen des Scalenbildes erforderlichen Ocularstellung gleichfalls deutlich erscheint, und im Göttinger magnetischen Observatorium blos in einem feinen verticalen Strich an der nördlichen Wand besteht\HistoricalNote{559}.\par\GaussVSourceGathering{70}

\par\clearpage
\endgroup
\SourceLeaf{560}\GaussVSourceFolio{554}{L}{MAGNETISCHE BEOBACHTUNGEN.}
Vor Anfang der Beobachtungen hat man das Fernrohr nach der Marke zu richten, nachher von Zeit zu Zeit die Prüfung zu wiederholen, und sobald sich eine Abweichung zeigt, die optische Axe des Fernrohrs wieder in die vorige Verticalebene zurückzubringen. Hat man neben der Marke auf beiden Seiten noch eine Eintheilung angebracht, so erkennt man dadurch zugleich die Grösse der nöthig gewordenen Correction, wobei jedoch erinnert werden mag, dass jene Theile, wenn sie auch wie die Scalentheile Millimeter sind, genau genommen nicht ganz denselben Werth in Secunden haben werden, wie die letztern. In Ermangelung jener Hülfseintheilung kann man sich jedoch schon begnügen, die Grösse der gefundenen Abweichung in Scalentheilen, blos wie diese erscheinen, nach dem Augenmaass zu schätzen.

Die Beobachtungen werden am verticalen Faden des Fadenkreuzes gemacht, während der horizontale blos dient, ungefähr die Mitte des erstern zu bezeichnen. Damit es keinen Unterschied mache, ob man die Theile der Scale etwas höher oder tiefer im Gesichtsfelde erscheinen lasse, muss das Fadenkreuz eine solche Stellung haben, dass ein festes auf der Kreuzung der Fäden sich abbildendes Object genau auf dem Verticalfaden bleibe, wenn man das Fernrohr etwas auf und nieder bewegt. Auch zu dieser Berichtigung, die übrigens selten wiederholt zu werden braucht, wenn man die Stellung der Ocularröhre unverändert lässt, dient die Marke.

Der von der Mitte des Objectivs herabhängende Lothfaden ist der Scale so nahe, dass das Bild von beiden im Fernrohr mit gleicher Deutlichkeit erscheint, und man also den Theilstrich, welchen jener Faden deckt, sehr scharf beobachten kann. Man bringt die Scale so an, dass jener Punkt der Scale ihre Mitte, oder ein willkürlich dafür angenommener Theilstrich ist. Die Prüfung des unverrückten Standes der Scale ist im Laufe der Beobachtungen von Zeit zu Zeit zu wiederholen; es ist jedoch nicht nöthig, wenn man eine kleine Änderung findet, die Scale wieder in die vorige Stellung zu bringen, sondern es reicht hin, den dem Lothfaden entsprechenden Theilungspunkt im Protocoll zu bemerken.
\par\vfill
\begingroup\footnotesize
\noindent\rule{.253\linewidth}{.35pt}\par
\nobreak\vspace{2mm}
\noindent der Witterung auf die Wand, einer merklichen Änderung unterworfen sein könne, bei einer soliden Ausführung des Baues und bei der sehr geringen Höhe der Marke über der Grundmauer für wenig erheblich, zumal da man in seiner Gewalt hat, so oft man will, die Winkelmessung zwischen der Marke und dem durch das nördliche Fenster sichtbaren Kirchthurme zu wiederholen. Für die Richtigkeit dieser Ansicht spricht jetzt eine dreijährige Erfahrung.
\par\endgroup

\par\clearpage
\SourceLeaf{561}\GaussVSourceFolio{555}{R}{MAGNETISCHE BEOBACHTUNGEN.}
Hiebei ist es jedoch vielleicht nicht überflüssig, auf ein Paar Kleinigkeiten besonders aufmerksam zu machen.

Es wird zwar vorausgesetzt, dass Magnetometer und Fernrohr so aufgestellt sind, dass der mittlere Stand der magnetischen Declination ungefähr der Mitte der Scale entspricht. Allein zur Zeit beträchtlicher Variationen kommt nicht selten diese Mitte ganz aus dem Gesichtsfelde, und man kann so obige Prüfung nicht vornehmen. Hat man zu solcher Zeit Veranlassung zu jener Prüfung, so muss man den Beruhigungsmagnet einen seinem gewöhnlichen Gebrauch gerade entgegengesetzten Dienst leisten lassen, nemlich die Nadel des Magnetometers in solche Schwingungen versetzen, die bis zu der gesuchten Stelle oder ein wenig darüber hinausgehen, wodurch man also Gelegenheit erhält, den Lothfaden in der Mitte des Gesichtsfeldes zu sehen, und zwar in einer solchen Zeit einer Schwingungsperiode, wo die Geschwindigkeit der Bewegung gering, also das scharfe Auffassen des entsprechenden Theilungspunkts nicht gehindert ist. Da man, wenn dergleichen im Laufe der Beobachtungen vorfällt, sogleich wieder zur Beruhigung schreiten muss, um wo möglich den folgenden Beobachtungssatz nicht zu verlieren, so erhellt, wie nützlich es ist, mit dem Gebrauch des Beruhigungsmagnets recht vertraut zu sein.

Im umgekehrten Fall, nemlich so oft die Declination in die Nähe der Mitte der Scale trifft, ist für Ungeübte eine andere Warnung nöthig, nemlich den Lothfaden nicht mit dem Verticalfaden des Fernrohrs zu verwechseln. Am hiesigen Apparat erscheinen in der That beide einander so sehr gleich, dass bei sehr ruhigem Stande der Nadel ohne ein Paar an letzterem Faden haftende Stäbchen eine Verwechslung wohl möglich wäre, und an einem andern Orte ist wirklich früher einmal der Fall vorgekommen, dass ein Beobachter eine halbe Stunde hindurch die Nadel völlig stationär fand, während er immer den unrechten Faden beobachtet hatte. Da bei einer sehr grossen Annäherung beider Fäden das Beobachten immer ein wenig erschwert wird, so thut man wohl, in einem solchen Falle den Lothfaden eine Zeitlang zu beseitigen.

Was die Form der Mittheilung betrifft, so pflegen einige die Beobachtungen ganz \textit{in extenso}, andere die partiellen und die Endresultate, und mehrere blos die letztern einzusenden. In der Voraussetzung, dass vorher die Rechnungen durchgesehen und die mitgetheilten Zahlen collationirt sind, kann dieser Auszug auch genügen: indessen werden die Beobachtungen selbst, um~erforderlichen\par\GaussVSourceGathering{70\textsuperscript{*}}
%
\par\clearpage
\SourceLeaf{562}\noindent Falls darauf recurriren zu. können, aufbewahrt werden müssen. Für die Zeiten, wo ungewöhnlich starke Bewegungen vorkommen, bleibt jedoch die sofortige vollständige Mittheilung wünschenswerth. Ausser den Beobachtungszahlen sind die sonstigen damit in Verbindung stehenden Umstände, der Werth der Scalentheile (oder die Messungen, auf denen die Bestimmung beruht), die Schwingungsdauer, Stand und Gang der Uhr, Namen der Beobachter, Erläuterungen zu solchen Beobachtungen, die etwa als zweifelhaft bezeichnet werden, u.\ dergl.\ beizufügen. Dass endlich immer eine \textit{baldige} Einsendung gewünscht werden muss, bedarf keiner Erinnerung.

\Needspace{24\baselineskip}\vspace{6mm}
\pdfbookmark[1]{Auszug aus dreijährigen täglichen Beobachtungen der magnetischen Declination zu Göttingen.}{orig-dreijaehrige-declination}
\begin{center}\large\textit{Auszug aus dreijährigen täglichen Beobachtungen der magnetischen Declination zu Göttingen.}\end{center}
\begin{center}\small Resultate aus den Beobachtungen des magnetischen Vereins.\quad 1836.\quad III.\end{center}

Bei dem unaufhörlichen Wechsel kleinerer und grösserer Schwankungen in der magnetischen Declination, die wir unregelmässige nennen, insofern ihr Vorkommen an keine Zeitregel gebunden ist, gibt es zum Ausscheiden des Regelmässigen keinen andern Weg, als eine grosse Menge von Beobachtungen nach einem bestimmten Plane anzustellen, mit beharrlicher Consequenz eine lange Zeit fortzusetzen, und in schicklichen Combinationen Mittelwerthe abzuleiten, aus welchen der Einfluss der das Einzelne stets treffenden Anomalien, so viel zu erreichen möglich ist, verschwindet. Während der Vormittagsstunden nimmt in unsern Gegenden die Declination gewöhnlich zu, aber einen Tag viel, einen andern wenig, ja zuweilen (wenn auch selten) beobachtet man in der Stunde, wo gewöhnlich die Declination am grössten ist, eine kleinere, als in den Frühstunden desselben Tages. Die Ursache der vormittägigen Zunahme mag immerhin an jedem Tage wirksam sein: aber die Wirkung wird durch andere regellos dazwischen kommende Kräfte zuweilen vergrössert, zuweilen vermindert, zuweilen ganz verdunkelt. Wie viel also eigentlich die regelmässige Ursache wirkt, wie sie in den verschiedenen Jahreszeiten ungleich wirkt, lässt sich nicht aus einzelnen oder wenigen Tagen, sondern nur durch Mittelwerthe aus sehr vielen Tagen
\SourceLeaf{563}erkennen. Auf ähnliche Weise verhält es sich mit den allmählich, aber wenigstens auf sehr lange Zeit in einerlei Sinn fortschreitenden Änderungen, die wir säculare nennen, weil ihre Anhäufung auf viele Grade eine lange Reihe von Jahren erfordert. Einzelne Beobachtungen, die nur einige wenige Jahre von einander entfernt sind, mögen sie immerhin an einerlei Monatstag und zu gleicher Stunde angestellt sein, können uns darüber noch gar keine sichere Belehrung geben: aber consequent gewonnene Mittelzahlen lassen uns das schon nach wenigen Jahren anticipiren, was sonst mit einiger Annäherung erst nach mehrern Jahrzehnden festgestellt werden könnte.

Von diesem Gesichtspunkt ausgehend habe ich unter die im hiesigen magnetischen Observatorium anzustellenden Beobachtungen gleich vom Anfang an die tägliche Bestimmung der absoluten Declination, immer zu denselben Stunden, mit aufgenommen. Um jedoch leichter auf die Thunlichkeit einer langen und ununterbrochenen Fortsetzung rechnen zu können, wodurch Arbeiten dieser Art erst ihren Werth erhalten, habe ich lieber zuerst einen beschränkten Plan wählen, als auf einmal zu viel umfassen wollen. Deshalb werden täglich nur zwei Bestimmungen gemacht, Vormittags um 8 Uhr, und Nachmittags um 1 Uhr nach mittlerer Zeit. Diese mit andern Obliegenheiten am leichtesten vereinbare Stundenwahl empfahl sich auch dadurch, dass bei einem regelmässigen Verlauf der magnetischen Bewegungen der Stand der Nadel um 1 Uhr Nachmittags immer wenig von dem Maximum der Declination, so wie um 8 Uhr Vormittags in dem grössern Theile des Jahres wenig von dem Minimum entfernt ist. Das Beobachten zu bestimmten Stunden \textit{wahrer} Sonnenzeit wäre allerdings an sich noch etwas mehr naturgemäss gewesen, allein die Rücksicht auf die viel grössere Bequemlichkeit einer Anordnung nach mittlerer Zeit musste hier, wo es hauptsächlich nur auf eine consequente Durchführung nach einerlei Princip ankam, überwiegen.

Diese regelmässigen Aufzeichnungen haben mit dem ersten Januar 1834 den Anfang genommen: indessen sind die ersten drittehalb Monate von dem folgenden Auszuge ausgeschlossen, weil während dieser Zeit öfters nöthig gewordene Aufwindungen des Aufhängungsfadens Veränderungen des Nullpunkts der Torsion hervorgebracht hatten, die anfangs nicht genug beachtet wurden. Vom 17. März an ist ein stärkerer (zweihundertfacher) Aufhängungsfaden gebraucht, nachdem dessen Torsions-Nullpunkt vorher genau berichtigt war; so oft später eine Veränderung mit diesem Faden oder in Beziehung auf einen andern mit den Re\SourceLeaf{564}ductionselementen zusammenhängenden Umstand vorgenommen ist, hat man jedesmal die nöthigen Berichtigungen oder die Modificationen der Reductionselemente angebracht. Während der ersten Monate haben verschiedene hinlänglich geübte Beobachter sich mit mir in die Beobachtungen getheilt; vom 1. October 1834 an aber sind sie regelmässig durch Hrn.\ Doctor \textsc{Goldschmidt} angestellt, der nur in Behinderungsfällen durch andere geschickte Beobachter vertreten ist.

Die monatlichen Mittel aus diesen Bestimmungen bis Januar 1835 habe ich bereits in den Göttingischen gelehrten Anzeigen 1834 u.\ 1835 [S.\ 519 u.\ S.\ 528 d.\ B.] mitgetheilt: hier folgen nunmehr dieselben für drei vollständige Jahrgänge.

\Needspace{31\baselineskip}
\begin{center}\textit{Mittelwerth der westlichen magnetischen Declination zu Göttingen.}\end{center}
\begin{center}\small
\begin{tabular}{rl|rrr|rrr}
&&\multicolumn{3}{c|}{8 Uhr Vorm.}&\multicolumn{3}{c}{1 Uhr Nachm.}\\\hline
1834&März zweite Hälfte&$18^0$&$38'$&$16''0$&$18^0$&$46'$&$40''4$\\
&April&&36&6.9&&47&3.8\\
&Mai&&36&28.2&&47&15.4\\
&Junius&&37&40.7&&47&59.5\\
&Julius&&37&57.5&&48&19.0\\
&August&&38&48.1&&49&11.0\\
&September&&36&58.4&&46&32.3\\
&October&&37&18.4&&44&47.2\\
&November&&37&38.4&&43&4.3\\
&December&&37&54.8&&41&32.7\\[4pt]
1835&Januar&&37&51.5&&42&14.4\\
&Februar&&37&3.5&&42&29.4\\
&März&&34&47.5&&44&55.2\\
&April&&32&57.7&&46&31.6\\
&Mai&&32&13.4&&45&17.1\\
&Junius&&32&56.4&&44&41.3\\
&Julius&&34&8.0&&44&42.8\\
&August&&34&12.4&&46&56.8\\
&September&&33&21.2&&44&27.6\\
&October&&33&23.0&&43&5.3\\
&November&&36&15.3&&43&49.5\\
&December&&35&25.9&&40&19.1\\[4pt]
1836&Januar&&35&2.4&&40&34.6\\
&Februar&&33&26.7&&41&15.2\\
&März&&31&1.4&&43&16.4\\
&April&&26&32.9&&43&42.6\\
&Mai&&28&0.8&&44&37.2
\end{tabular}
\end{center}
\SourceLeaf{565}\Needspace{15\baselineskip}
\begin{center}\small
\begin{tabular}{rl|rrr|rrr}
&&\multicolumn{3}{c|}{8 Uhr Vorm.}&\multicolumn{3}{c}{1 Uhr Nachm.}\\\hline
1836&Junius&$18^0$&$27'$&$35''1$&$18^0$&$42'$&$52''4$\\
&Julius&&26&54.2&&42&26.0\\
&August&&25&42.4&&41&45.0\\
&September&&26&14.6&&40&59.6\\
&October&&27&34.0&&40&32.8\\
&November&&29&21.0&&36&54.3\\
&December&&29&13.7&&35&46.8\\[4pt]
1837&Januar&&27&35.3&&37&46.2\\
&Februar&&27&35.6&&36&28.3\\
&März&&25&44.2&&39&4.2
\end{tabular}
\end{center}

Es mögen nun einige Combinationen dieser Beobachtungen hier Platz finden.

Der Unterschied der Vormittags- und Nachmittags-Declination hat in den Mittelzahlen durchgängig einerlei Zeichen; die Abhängigkeit der Grösse dieses Unterschiedes von der Jahreszeit erkennt man in folgender Übersicht:
\begin{center}\small
\begin{tabular}{l||rr|rr|rr||rr}
&\multicolumn{2}{c|}{1834. 1835}&\multicolumn{2}{c|}{1835. 1836}&\multicolumn{2}{c||}{1836. 1837}&\multicolumn{2}{c}{Mittel}\\\hline\hline
April&$10'$&$56''9$&$13'$&$33''9$&$17'$&$9''7$&$13'$&$53''5$\\
Mai&10&47.2&13&3.7&16&36.4&13&29.1\\
Junius&10&18.8&11&44.9&15&17.3&12&27.0\\
Julius&10&21.5&10&34.8&15&31.8&12&9.4\\
August&10&22.9&12&44.4&16&2.6&13&3.3\\
September&9&33.9&11&6.4&14&45.0&11&48.4\\
October&7&28.8&9&42.3&12&58.8&10&3.3\\
November&5&25.9&7&34.2&7&33.3&6&51.1\\
December&3&37.9&4&53.2&6&33.1&5&1.4\\
Januar&4&22.9&5&32.2&10&10.9&6&42.0\\
Februar&5&25.9&7&48.5&8&52.7&7&22.4\\
März&10&7.7&12&15.0&13&20.0&11&54.2\\\hline\hline
Mittel&$8'$&$14''2$&$10'$&$2''8$&$12'$&$54''3$&$10'$&$23''8$
\end{tabular}
\end{center}
Man sieht, dass nicht blos in den Mittelwerthen, sondern auch in jedem einzelnen Jahre der Unterschied im December am kleinsten gewesen ist, und findet dies auch sehr natürlich, da die nach den Tageszeiten wechselnden Änderungen nothwendig einer Einwirkung der Sonne zugeschrieben werden müssen, wenn wir auch für jetzt noch nicht wissen, \textit{wie} diese Einwirkung geschieht. Dass dagegen die in den Sommermonaten ungleich grössern Unterschiede nicht um die
\SourceLeaf{566}Zeit des Solstitium am grössten, sondern im Junius und Julius kleiner waren, als im April, Mai und August, kann anfangs auffallend scheinen, zumal da die Übereinstimmung aller drei einzelnen Jahre in diesem Umstande eine Präsumtion gibt, dass dies nicht zufällig ist. Indessen darf dabei nicht übersehen werden, dass in den dem Solstitium nächsten Monaten die Zeit des Minimum der Declination schon auf eine frühere Stunde trifft, und daher die ganze Zunahme merklich grösser sein würde, als die Bewegung von 8 Uhr an gerechnet.

Es ist ferner auffallend, dass der Unterschied im zweiten Jahre in allen einzelnen Monaten grösser gewesen ist, als im ersten, und im dritten wieder grösser als im zweiten. Aber die Unterschiede sind viel zu gross, als dass man hierin etwas auf eine Säcularzunahme hinauslaufendes suchen dürfte, und es steht vielmehr zu erwarten, dass bei der Fortsetzung der Beobachtungen durch mehrere Jahre ein Hinundherschwanken nicht ausbleiben werde. Aber jedenfalls lernen wir daraus, dass auch bei dem Einwirken der Sonne auf den Erdmagnetismus ein Jahr vor dem andern ausgezeichnet sein kann, etwa ebenso, wie ein ganzer Sommer oder ein ganzer Winter von andern durch die Witterungsbeschaffenheit bedeutend verschieden ist. Eben deshalb aber wird man zu einer genauen Bestimmung der Mittelwerthe erst durch mehrjährige Beobachtungen gelangen können.

Dass ausnahmsweise an einzelnen Tagen der Unterschied der vormittägigen und nachmittägigen Declination das entgegengesetzte Zeichen haben kann, ist schon oben bemerkt. Die Seltenheit solcher Ausnahmen erhellt daraus, dass während der dreijährigen Beobachtungen nur vierzehn Fälle der Art vorgekommen sind, mithin durchschnittlich unter 79 Tagen einer. Ich setze sie hier her, nebst der Angabe, wie viel jedesmal die Declination 8 Uhr Morgens grösser gewesen ist, als 1 Uhr Nachmittags.
\begin{center}\small
\begin{tabular}{rlr|rr||rlr|rr}
1834&August&15&$6'$&$8''0$&1835&November&8&$3'$&$42''2$\\
&December&24&3&43.0&&December&8&18&35.6\\
&December&25&0&38.2&1836&Januar&20&0&46.3\\
&December&26&2&20.3&&Julius&20&5&8.8\\
1835&Januar&30&0&23.8&&November&9&11&9.5\\
&Februar&7&0&32.5&1837&Februar&13&4&1.0\\
&October&4&0&43.1&&März&14&1&22.6
\end{tabular}
\end{center}
Dass von diesen vierzehn Ausnahmen zwölf auf die Wintermonate und nur zwei auf die Sommermonate fallen, ist ganz in der Ordnung, da die geringe re\SourceLeaf{567}gelmässige Sonnenwirkung in den erstern leichter durch eine anomalische Bewegung überragt werden kann, als die viel grössere in den letztern.

Um zu versuchen, in wie fern sich aus den vorliegenden Beobachtungen die Säcularänderung schon erkennen lasse, sind die monatlichen Mittel des ersten Jahrs mit den entsprechenden des zweiten, und eben so die des zweiten mit denen des dritten verglichen. Unter den 48 auf diese Art hervorgehenden Vergleichungen (denn der unvollständige März 1834 ist von dieser wie von den übrigen Combinationen ausgeschlossen) geben 47 eine Abnahme, und nur eine eine Zunahme, welche deshalb in folgender Übersicht mit dem Minuszeichen bezeichnet ist.
\Needspace{17\baselineskip}
\begin{center}\small\setlength{\tabcolsep}{3pt}
\textit{Jährliche Abnahme der Declination.}\par\smallskip
\begin{tabular}{l||rr|rr||rr|rr||rr}
&\multicolumn{4}{c||}{Erstes Jahr}&\multicolumn{4}{c||}{Zweites Jahr}&\multicolumn{2}{c}{Mittel}\\
&\multicolumn{2}{c|}{8 Uhr Vorm.}&\multicolumn{2}{c||}{1 Uhr Nachm.}&\multicolumn{2}{c|}{8 Uhr Vorm.}&\multicolumn{2}{c||}{1 Uhr Nachm.}&&\\\hline\hline
April&$3'$&$9''2$&$0'$&$32''2$&$6'$&$24''8$&$2'$&$49''0$&$3'$&$13''8$\\
Mai&4&14.8&1&58.3&4&12.6&0&39.9&2&46.4\\
Junius&4&44.3&3&18.2&5&21.3&1&48.9&3&48.1\\
Julius&3&49.5&3&36.2&7&13.8&2&16.8&4&14.1\\
August&4&35.7&2&14.2&8&30.0&5&11.8&5&7.9\\
September&3&37.2&2&4.7&7&6.6&3&28.0&4&4.1\\
October&3&55.4&1&41.9&5&49.0&2&32.5&3&29.6\\
November&1&23.1&$-0$&45.2&6&54.3&6&55.2&3&36.8\\
December&2&28.9&1&13.6&6&12.2&4&32.3&3&36.7\\
Januar&2&49.1&1&39.8&7&27.1&2&48.4&3&41.1\\
Februar&3&36.8&1&14.2&5&51.1&4&46.9&3&52.2\\
März&3&46.1&1&38.8&5&17.2&4&12.2&3&43.6\\\hline\hline
Mittel&3&30.8&1&42.2&6&21.7&3&20.2&3&46.2
\end{tabular}
\end{center}
Dass die Vergleichung der vormittägigen Mittel hier meistens eine stärkere Abnahme gibt als die Vergleichung der nachmittägigen, ist nichts weiter als eine andere Einkleidung des schon oben bemerkten, dass die täglichen Änderungen im ersten Jahre geringer als im zweiten, und im zweiten geringer als im dritten gefunden waren. Es wird daher jener Unterschied nicht als ein reeller, sondern nur wie ein zufälliger zu betrachten, und bei längerer Fortsetzung der Beobachtungen auch ein Unterschied im entgegengesetzten Sinn zu erwarten sein. In so fern man also keinen hinreichenden Grund hat, dem einen Resultate vor dem andern einen Vorzug zu geben, bleibt nichts übrig, als sich an das Mittel aus
\SourceLeaf{568}beiden zu halten. Dieses Mittel ist beim ersten Jahre $2'36''5$, beim zweiten $4'55''9$, und man könnte versucht sein, dies als einen Beweis anzusehen, dass die Abnahme der Declination sich beschleunigt. Dies würde jedoch nichts weiter sein als ein schlechter Grund für eine an sich richtige Sache. Es ist nemlich bekannt, dass die während des vorigen Jahrhunderts in ganz Europa zunehmende Declination im gegenwärtigen ihr Maximum erreicht hat und seitdem wieder zurückgeht. Der Natur der Sache nach muss dieser Übergang eine anfangs unmerkliche und nach und nach stärker werdende Abnahme erzeugen. Allein obgleich in Ermangelung früherer Beobachtungen das Jahr, wo für Göttingen dieser Übergang Statt gefunden hat, sich nicht bestimmt angeben lässt, so muss man doch nach den von andern Orten bekannt gewordenen Beobachtungen dieses Jahr für beträchtlich weiter zurückliegend ansehen, als aus jenen beiden Zahlen folgen würde, wenn man sie als reine Wirkungen der langsamen Bewegung, die wir Säcularbewegung nennen, betrachten wollte. Und eben so ist nach allen sonstigen Erfahrungen eine so starke Änderung wie $2'19''4$ als regelmässige Zunahme für ein Jahr schlechterdings nicht zulässig. Wir halten daher auch diesen Unterschied grösstentheils für zufällig, so dass vor der Hand und bis weiter reichende Erfahrungen zu Gebote stehen werden, das Mittel $3'46''2$ als einjährige Abnahme der Declination für 1834---1837 gelten muss.

Da der Unterschied der Declinationen für die Vormittags- und die Nachmittagsstunde einer so offenbar mit der Jahreszeit wechselnden Ungleichheit unterworfen ist, so entsteht die Frage, ob nur die eine allein oder vorzugsweise, oder ob beide zugleich an einem von der Jahreszeit abhängenden Wechsel Theil nehmen, und welche Gesetze dabei zum Grunde liegen. Zur Ausmittelung dieser Gesetze wird zwar eine längere Reihe von Jahren noch nothwendiger sein, als für den blossen Unterschied der Declinationen: inzwischen wird man doch gern sehen, was die bisherigen Beobachtungen, so weit sie reichen, aussagen.

Es sind in dieser Absicht zuvörderst die Mittelwerthe aus je zwölf Monaten für die drei Beobachtungsjahre berechnet. Diese sind:
\begin{center}\small
\begin{tabular}{l|rrr|rrr}
&\multicolumn{3}{c|}{8 Uhr Vorm.}&\multicolumn{3}{c}{1 Uhr Nachm.}\\\hline
1834---1835&$18^0$&$37'$&$12''5$&$18^0$&$45'$&$27''0$\\
1835---1836&&33&42.0&&43&44.8\\
1836---1837&&27&20.3&&40&14.6
\end{tabular}
\end{center}

\SourceLeaf{569}Diese Mittelwerthe sind als gültig für den mittleren Tag jedes Rechnungsjahrs zu betrachten, also die ersten für den 1. October 1834 u. s. f.

Die Vergleichung der einzelnen Monate jedes Jahres mit dem zugehörigen Mittelwerthe gibt folgende Unterschiede:
\begin{center}\small
\textit{Declination 8 Uhr Vormittags.}\par\smallskip
\begin{tabular}{l|rr|rr|rr||rr}
&\multicolumn{2}{c|}{Erstes Jahr}&\multicolumn{2}{c|}{Zweites Jahr}&\multicolumn{2}{c||}{Drittes Jahr}&\multicolumn{2}{c}{Mittel}\\\hline
April&$-1'$&$5''9$&$-0'$&$44''3$&$-0'$&$47''4$&$-0'$&$52''5$\\
Mai&$-0$&44.6&$-1$&28.6&$+0$&40.5&$-0$&30.9\\
Junius&$+0$&27.9&$-0$&45.6&$+0$&14.8&$-0$&1.0\\
Julius&$+0$&44.7&$+0$&26.0&$-0$&26.1&$+0$&14.9\\
August&$+1$&35.3&$+0$&30.4&$-1$&37.9&$+0$&9.3\\
September&$-0$&14.4&$-0$&20.8&$-1$&5.7&$-0$&33.6\\
October&$+0$&5.6&$-0$&19.0&$+0$&13.7&$-0$&0.1\\
November&$+0$&25.6&$+2$&33.3&$+2$&0.7&$+1$&39.9\\
December&$+0$&42.0&$+1$&43.9&$+1$&53.4&$+1$&26.4\\
Januar&$+0$&38.7&$+1$&20.4&$+0$&15.0&$+0$&44.7\\
Februar&$-0$&9.3&$-0$&15.3&$+0$&15.3&$-0$&3.1\\
März&$-2$&25.3&$-2$&40.6&$-1$&36.1&$-2$&14.0
\end{tabular}
\end{center}
\Needspace{16\baselineskip}
\begin{center}\small
\textit{Declination 1 Uhr Nachmittags.}\par\smallskip
\begin{tabular}{l|rr|rr|rr||rr}
&\multicolumn{2}{c|}{Erstes Jahr}&\multicolumn{2}{c|}{Zweites Jahr}&\multicolumn{2}{c||}{Drittes Jahr}&\multicolumn{2}{c}{Mittel}\\\hline
April&$+1'$&$36''8$&$+2'$&$46''8$&$+3'$&$28''0$&$+2'$&$37''2$\\
Mai&$+1$&48.4&$+1$&32.3&$+4$&22.6&$+2$&34.4\\
Junius&$+2$&32.5&$+0$&56.5&$+2$&37.8&$+2$&2.3\\
Julius&$+2$&52.0&$+0$&58.0&$+2$&11.4&$+2$&0.5\\
August&$+3$&44.0&$+3$&12.0&$+1$&30.4&$+2$&48.8\\
September&$+1$&5.3&$+0$&42.8&$+0$&45.0&$+0$&51.0\\
October&$-0$&39.8&$-0$&39.5&$+0$&18.2&$-0$&20.4\\
November&$-2$&22.7&$+0$&4.7&$-3$&20.3&$-1$&52.8\\
December&$-3$&54.3&$-3$&25.7&$-4$&27.8&$-3$&55.9\\
Januar&$-3$&12.6&$-3$&10.2&$-2$&28.4&$-2$&57.1\\
Februar&$-2$&57.6&$-2$&29.6&$-3$&46.3&$-3$&4.5\\
März&$-0$&31.8&$-0$&28.4&$-1$&10.4&$-0$&43.5
\end{tabular}
\end{center}
Die Zahlen der letzten Columne sind als Mittel aus drei Jahren einigermaassen, wenn auch nur erst sehr unvollkommen, von dem Einflusse der unregelmässigen Anomalien befreit, allein offenbar noch mit der Säcularänderung behaftet. Um diese abzulösen, muss noch der Betrag derselben zwischen der
\SourceLeaf{570}Mitte jedes Monats und dem 1. October für die ersten sechs Monate mit negativem, für die letzten sechs mit positivem Zeichen angebracht werden. Unter Zugrundlegung des oben bestimmten zwölfmonatlichen Werths $3'46''2$ erhalten wir so folgende Resultate.
\begin{center}\small
\begin{tabular}{l|rr|rr||rr}
&\multicolumn{2}{c|}{8 Uhr Vorm.}&\multicolumn{2}{c||}{1 Uhr Nachm.}&\multicolumn{2}{c}{Mittel}\\\hline
April&$-2'$&$35''6$&$+0'$&$54''2$&$-0'$&$50''7$\\
Mai&$-1$&55.3&$+1$&10.0&$-0$&22.6\\
Junius&$-1$&6\phantom{.}6&$+0$&56.7&$-0$&4.9\\
Julius&$-0$&32.0&$+1$&13.6&$+0$&20.8\\
August&$-0$&18.8&$+2$&20.7&$+1$&0.9\\
September&$-0$&43.0&$+0$&41.6&$-0$&0.7\\
October&$+0$&9.3&$-0$&11.0&$-0$&0.8\\
November&$+2$&8.0&$-1$&24.7&$+0$&21.6\\
December&$+2$&13.3&$-3$&9.0&$-0$&27.8\\
Januar&$+1$&50.3&$-1$&51.5&$-0$&0.6\\
Februar&$+1$&21.3&$-1$&40.1&$-0$&9.4\\
März&$-0$&30.9&$+0$&59.6&$+0$&14.3
\end{tabular}
\end{center}
In diesen Resultaten zeigt sich schon so viele Regelmässigkeit, wie man von nur dreijährigen Beobachtungen erwarten konnte. Die erste Columne zeigt, wie viel die vormittägige Declination in den einzelnen Monaten von der mittlern vormittägigen Declination abweicht, und eben so gibt die zweite Columne den Unterschied der nachmittägigen Declination in jedem Monat von der mittlern nachmittägigen Declination, wobei man sich erinnern muss, dass die letztere selbst $10'23''8$ grösser ist, als die mittlere vormittägige.

Merkwürdig scheint nun, dass in allen zwölf Monaten die vormittägige und nachmittägige Declination \textit{auf entgegengesetzten Seiten} über ihre mittleren Werthe hinaus schwanken. In den fünf Wintermonaten von October bis Februar ist die vormittägige grösser als ihr mittlerer Werth, die nachmittägige kleiner, und beide Umstände tragen also \textit{zugleich} dazu bei, in dieser Jahreszeit die ganze Differenz unter ihren mittlern Werth zu bringen: in den übrigen sieben Monaten findet gerade das Entgegengesetzte Statt. Überdiess sind diese entgegengesetzten Schwankungen durchschnittlich nahe von gleicher Grösse, wovon die Folge ist, dass sie sich in ihrem Mittelwerth, welchen die letzte Columne darstellt, fast aufheben. Mit andern Worten ist dies auch so auszusprechen: das Mittel zwischen der magnetischen Declination Vormittags 8 Uhr und Nachmittags 1 Uhr
\SourceLeaf{571}enthält neben den unregelmässigen Anomalien und der Säcularabnahme keine erheblichen von der Jahreszeit abhängigen Schwankungen, wenigstens tritt gar kein Unterschied der Sommermonate gegen die Wintermonate mit Sicherheit hervor.

Der mittlere Werth selbst, aus sämmtlichen dreijährigen Beobachtungen abgeleitet, würde für den 1. October 1835
\[
=18^0\;37'\;56''9
\]
anzusetzen sein. Übrigens versteht sich von selbst, dass hier nur der Mittelwerth aus den bei unserm Beobachten gewählten Stunden gemeint ist, von welchem der Mittelwerth aus \textit{allen} Stunden des Tages wohl etwas verschieden sein könnte, wenn gleich wahrscheinlich nur wenig. Allein alle bisherigen Untersuchungen zeigen zur Genüge, dass ohne sehr langwierige Arbeiten darüber mit Sicherheit nichts wird festgesetzt werden können.

Bisher ist nur von den monatlichen Mittelzahlen die Rede gewesen. Der vollständige Abdruck der einzelnen Beobachtungen wurde für jetzt für überflüssig gehalten, da dieselben, so lange sie nur von Einem Orte vorliegen, nur in so fern ein Interesse haben könnten, als das unregelmässige Hinundherspringen sich daran erkennen lässt. Dieser Zweck lässt sich jedoch besser, als durch den blossen Anblick der Zahlen, vermittelst einer methodischen Combination derselben erreichen, wodurch die Grösse des Schwankens auf ein bestimmtes Maass zurückgeführt, und der allgemeine Charakter verschiedener Zeiträume, in Beziehung auf stärkeres oder geringeres Schwanken während derselben, genau vergleichbar wird. Ich verstehe hier Kürze halber unter dem Schwanken der magnetischen Declination die Differenz von der des vorhergehenden Tages zu derselben Stunde, und (nach der Analogie der sogenannten mittlern Beobachtungsfehler) unter mittlerm Schwanken während eines beliebigen Zeitraumes die Quadratwurzel aus dem Mittel der Quadrate der einzelnen Schwankungen. Man hat dabei zu bemerken, dass wenn mehrere gleiche oder als gleich betrachtete Zeiträume nachher zu einem einzigen vereinigt werden sollen, man zur Bestimmung des Generalmittels nicht das arithmetische Mittel aus den partiellen mittlern Schwankungen nehmen darf, sondern erst von letztern auf ihre Quadrate zurückkommen, aus diesen das arithmetische Mittel suchen muss, und sich an dessen Quadratwurzel zu halten hat. Die Resultate der auf diese Art über die dreijährigen
%
\GaussNewcommand{\GaussVMagneticFolio}[3]{%
  \fancypagestyle{GaussVPrinted#1}{%
    \fancyhead{}%
    \fancyhead[C]{\small MAGNETISCHE BEOBACHTUNGEN.}%
    \fancyhead[#2]{\small #1}%
    \fancyfoot[R]{\small #3\hspace{.18\headwidth}}%
    \GaussNewcommand{\headrulewidth}{0pt}%
  }%
  \thispagestyle{GaussVPrinted#1}%
}
\SourceLeaf{572}Beobachtungen geführten Rechnung enthält folgende Tafel in Secunden ausgedrückt:
\Needspace{19\baselineskip}
\begin{center}\small
\textit{Mittleres Schwanken der magnetischen Declination während der drei Jahre}\par
1834---1837.\par\smallskip
\begin{tabular}{l|r|r|r||r||r|r|r||r}
&\multicolumn{4}{c||}{8 Uhr Vormittag}&\multicolumn{4}{c}{1 Uhr Nachmittag}\\\cline{2-9}
&I&II&III&Mittel&I&II&III&Mittel\\\hline
April&74&126&205&147&129&101&264&180\\
Mai&192&124&277&207&158&183&210&185\\
Junius&172&171&199&181&95&151&217&162\\
Julius&213&243&287&250&119&184&252&193\\
August&264&253&269&262&175&165&307&225\\
September&162&325&207&241&172&143&161&159\\
October&116&296&216&222&182&202&242&210\\
November&79&205&308&218&170&173&126&158\\
December&132&324&71&206&184&206&154&182\\
Januar&146&274&138&196&174&212&154&181\\
Februar&116&146&164&143&178&183&129&165\\
März&100&109&366&228&127&153&246&183\\\hline
Mittel&157&229&238&211&156&174&213&183
\end{tabular}
\end{center}

Von den einzelnen Beobachtungen mögen hier noch die \textit{grössten} Schwan\-kungen angeführt werden, die im Laufe der drei Jahre bei den vormittägigen und nachmittägigen Declinationen vorgekommen sind. Jene war am 8. October 1835 um $20'1''$ grösser als am 7. October, und die nachmittägige Declination am 24. April 1836 um $13'0''$ grösser als am vorhergehenden Tage. Dagegen ist auch völlige Gleichheit der vormittägigen oder der nachmittägigen Declination an zweien auf einander folgenden Tagen öfters vorgekommen. In den monatlichen Mittelschwankungen rücken natürlich diese Extreme viel näher zusammen; gleichwohl bleibt die grosse Ungleichheit der einzelnen Monate in dieser Beziehung sehr bemerkenswerth, da nach obiger Übersicht das mittlere Schwanken bei der Vormittagsdeclination im März 1837 die Grösse von $6'6''$ hatte, im December 1836 hingegen nur $1'11''$ betrug.

Ob im Allgemeinen zu einer Tageszeit grössere Schwankungen vorherrschen als zu einer andern, ist aus den Resultaten für unsere beiden Stunden mit Sicherheit noch nicht zu entscheiden. Im Mittelwerth stehen im ersten Jahre beide
\SourceLeaf{573}nahe gleich, in den beiden andern überwiegen die Vormittagsschwankungen, aber der Unterschied der Endresultate aus allen drei Jahren $3'31''$ und $3'3''$ ist zu klein, als dass man ihn durch so wenige Jahre für festgestellt halten dürfte, wiewohl in den Mittelzahlen für die einzelnen Monate in der vierten und achten Columne zehn Monate eine Differenz in demselben Sinn gegeben haben.

Wirft man Vormittags- und Nachmittagsbeobachtungen zusammen, so erhält man folgende mittlere Schwankungen:
\begin{center}\small
\begin{tabular}{l|r|r|r||r}
&Jahr I&Jahr II&Jahr III&Mittel\\\hline
April&108&114&237&164\\
Mai&176&156&245&196\\
Junius&139&161&208&172\\
Julius&173&215&270&223\\
August&224&214&289&244\\
September&167&251&185&204\\
October&152&254&229&216\\
November&133&190&235&191\\
December&160&271&120&195\\
Januar&160&245&146&189\\
Februar&150&166&148&155\\
März&114&133&312&206
\end{tabular}
\end{center}
\Needspace{7\baselineskip}
\begin{center}\small
\textit{Mittelwerthe.}\par\smallskip
\begin{tabular}{l|r|r|r||r}
&Jahr I&Jahr II&Jahr III&Mittel\\\hline
Julius---December&170&234&228&213\\
Übrige Monate&143&167&223&181\\
Ganzes Jahr&158&204&226&198
\end{tabular}
\end{center}

Nach den Zahlen der vierten Columne herrschen in den Monaten Julius---December etwas grössere Schwankungen vor, als in den sechs übrigen, aber die Mittelwerthe $3'33''$ und $3'1''$ sind doch wohl zu wenig verschieden, um daraus mit Sicherheit schliessen zu können, dass jene Jahreszeit grössere Schwankungen mehr begünstigt, zumal da der Unterschied nur hauptsächlich in dem einen Jahre 1835---1836 auf diese Art stark hervorgetreten ist.

Sehr kenntlich ist hingegen die Ungleichheit der Veränderlichkeit in den einzelnen drei Jahren gegen einander gehalten; der Mittelwerth für das dritte Jahr ist fast um die Hälfte grösser, als der Mittelwerth für das erste. Das Ge-\par
\clearpage
\SourceLeaf{574}\GaussVMagneticFolio{568}{L}{}
\noindent neralmittel aus sämmtlichen bisherigen Beobachtungen $3'18''$ könnte daher nach längerer Fortsetzung wohl noch erhebliche Abänderung erhalten.

Dies sind die Resultate, die sich aus den bisherigen täglichen Aufzeichnungen der magnetischen Declination ziehen lassen. Es ist sehr zu wünschen, dass ähnliche Arbeiten an mehrern Orten ausgeführt werden, und an einigen ist seit kurzem schon der Anfang damit gemacht. Wenn, wie in Mailand geschieht, die Beobachtungen nicht nach der Ortszeit, sondern genau gleichzeitig mit den hiesigen angestellt werden, so bietet die Vergleichung der einzelnen Tage noch zu andern Combinationen Gelegenheit dar, welche. wenn sie erst eine etwas beträchtliche Zeit umfassen können, von grossem Interesse sein werden. Die Beobachter, welche es auf eine ähnliche Weise halten, d.\ i.\ ihre Aufzeichnungen zu solchen Zeiten machen, welche mit den hiesigen übereinstimmen, werden daher ersucht, die Resultate aller Tage einzeln mitzutheilen, wobei es jedoch zureicht, sie nur nach Scalentheilen anzugeben, so dass die Verwandlung in Bogentheile erspart werden kann, wenn nur zugleich die nöthigen Reductionselemente bemerkt werden.

\Needspace{20\baselineskip}\vspace{6mm}
\pdfbookmark[1]{Erläuterungen zu den Terminszeichnungen und den Beobachtungszahlen.}{orig-erlaeuterungen-termine}
\begin{center}\large\textbf{\textit{Erläuterungen zu den Terminszeichnungen und den Beobachtungszahlen.}}\par
[\textbf{\textit{Im Auszuge.}}]\end{center}
\begin{center}
\begin{minipage}{.96\linewidth}
\centering\fontsize{8.7}{10.5}\selectfont\bfseries
\hrule height .35pt\relax
\smallskip
Resultate aus den Beobachtungen des magnetischen Vereins.\quad 1836.\quad V.\par
\smallskip
\hrule height .35pt\relax
\end{minipage}
\end{center}

Es werden hier ---\quad---\quad---\quad---\quad--- die graphischen Darstellungen der Variationsbeobachtungen von sechs Terminen gegeben, zusammen sechsundvierzig Curven aus vierzehn verschiedenen Beobachtungsörtern: Berlin, Breda, Breslau, Catania, Freiberg, Göttingen, Haag, Leipzig, Mailand, Marburg, Messina, München, Palermo und Upsala.
\par\smallskip\noindent\hspace*{.07\linewidth}\makebox[.93\linewidth][s]{---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---}\par\smallskip
Am 28. November 1835 und während der folgenden Nacht wurden die Beobachtungen in Palermo durch einen überaus heftigen Siroccowind sehr gestört, so dass sie einmal sogar auf anderthalb Stunden unterbrochen werden mussten:
\par
\clearpage
\SourceLeaf{575}\GaussVMagneticFolio{569}{R}{72}
\noindent zu vielen Sätzen konnten nur einzelne unzuverlässige Bestimmungen erhalten werden. Es ist daher zu vermuthen, dass viele der sich ergebenden Schwankungen keine reell magnetische Bewegungen gewesen sind. Wir haben indessen doch diese Curve nicht ausschliessen wollen, da der letzte Theil, vom Vormittage des 29. November, wo der Sturm sich ziemlich gelegt hatte, eine ganz befriedigende Harmonie mit den nordlichen Beobachtungsorten zeigt.

Es mag bei dieser Gelegenheit hier noch bemerkt werden. dass nach allen sonstigen Erfahrungen die heftigsten Sturmwinde ohne alle Wirkung auf die Magnetnadel sind, wenn nur durch Dichtigkeit des Locals und Kastens ihr unmittelbarer mechanischer Einfluss hinlänglich abgewehrt ist. Sehr oft ist im Göttinger magnetischen Observatorium während des heftigsten Sturmes von aussen ein äusserst ruhiges Verhalten der Nadel oder ein sehr gleichförmiges Fortschreiten der Variation beobachtet. Wer jedoch nach solchen Erfahrungen gerade umgekehrt vermuthen wollte, dass Stürme in der Atmosphäre den magnetischen Potenzen lähmend entgegenwirkten, würde durch den Hergang des Januartermins 1836 widerlegt werden. Während dieses Termins herrschte in Göttingen und an mehrern andern Beobachtungsorten ein sehr heftiger Sturm, und mehrere auswärtige Beobachter äusserten bei der Einsendung der Resultate die Besorgniss, dass diesmal jenes Umstandes wegen wohl eine geringe Übereinstimmung in den ungemein starken Bewegungen Statt finden werde: gleichwohl war in diesem Termine, wie die Darstellung ---\quad---\quad---\quad--- zeigt, die Harmonie der Curven von den verschiedenen Beobachtungsorten so vollkommen, dass man sie bewundernswürdig nennen müsste, wenn sie nicht nach so vielen Erfahrungen etwas Gewohntes geworden wäre. Eben so wenig wie Stürme haben Gewitter, selbst wenn sie nahe waren, nach mehrern hier und an andern Orten vorgekommenen Erfahrungen, einen erkennbaren Einfluss auf die Magnetnadel gezeigt\expandafter\def\csname HistoricalNoteText575\endcsname{Natürlich ist hier nicht die Rede von dem Falle, wo die atmosphärische Electricität vermittelst eines Zuleitungsdrahts durch einen die Nadel umgebenden Multiplicator zur Erde geführt wird.}\HistoricalNote{575}.

Ein im August 1836 eingelaufenes Schreiben des Hrn.\ \textsc{von Humboldt} enthielt die Nachricht, dass vom 10---18. August zu Reikiavik auf Island die magnetische Variation durch einen geübten französischen Astronomen Hrn.\ \textsc{Lottin} mit einem \textsc{Gambey}schen Apparat ununterbrochen von Viertelstunde zu Viertelstunde beobachtet werden würde, und den Wunsch, dass an einem oder einigen jener Tage correspondirende Beobachtungen mit Magnetometern gemacht werden
\par
\clearpage
\SourceLeaf{576}\GaussVMagneticFolio{570}{L}{}
\noindent möchten. Es wurde dem zu Folge ein ausserordentlicher Termin auf den 17---18. August veranstaltet, und so viel die Kürze der Zeit verstattete, auswärtige Mitglieder unsers Vereins zur Theilnahme eingeladen. Dieser ausserordentliche Termin ist in Upsala, Haag, Göttingen, Berlin, Leipzig und München ganz auf die in den ordentlichen Terminen eingeführte Art abgehalten, und wenn die ---\quad---\quad---\quad---\quad--- graphisch dargestellten Beobachtungen recht interessante Bewegungen zeigen, so müssen wir nur bedauern, dass der ---\quad---\quad---\quad--- für die französischen Isländer Beobachtungen offen gehaltene Platz hat leer bleiben müssen, da wir über den Erfolg dieser französischen Beobachtungen Nichts haben in Erfahrung bringen können.

Der Septembertermin bietet eine Erfahrung dar, die hier etwas ausführlich erwähnt werden mag, da sie das oben [S.\ 552 d.\ B.] bemerkte auf eine lehrreiche Weise bestätigt. Im Protocoll der Marburger Beobachtungen, die dasmal in Abwesenheit des Hrn.\ Prof.\ \textsc{Gerling} ohne dessen persönliche Theilnahme ausgeführt waren, fanden sich für $12^{\mathrm h}5'$ nur ganz unordentlich laufende Zahlen aufgeführt, die gar kein Resultat geben; für $12^{\mathrm h}10'$ erscheint auf einmal eine um $30{,}54$ Scalentheile grössere Zahl, als für $12^{\mathrm h}0'$. ---\quad---\quad---\quad---\quad---\quad---\quad---\quad---\quad---\quad---\quad---\quad--- Diese Erscheinung erregte die Vermuthung, dass um die Zeit $12^{\mathrm h}5'$ eine Spinne die freie Bewegung der Nadel durch Anknüpfung eines Fadens gehemmt habe, und diese Vermuthung erhielt noch eine verstärkte Wahrscheinlichkeit durch den Umstand, dass von $12^{\mathrm h}10'$ bis zu Ende die Bewegungen der Nadel zwar denen, welche die Beobachtungen von andern Orten ergaben, ganz ähnlich, aber verhältnissmässig viel kleiner hervortraten, als man nach den Erfahrungen aus andern Terminen hätte erwarten müssen. Hr.\ Prof.\ \textsc{Gerling} wurde deshalb gebeten, nach seiner Zurückkunft nach Marburg eine genaue Besichtigung des Apparats vorzunehmen, wovon das Resultat aus einem Schreiben des Hrn.\ Prof.\ \textsc{Gerling} vom 12. November hier noch beigefügt werden mag.

Die Untersuchung wurde am 5. November vorgenommen, bis wohin seit dem Septembertermine Niemand wieder in das Beobachtungszimmer gekommen war. Zuerst wurde der Stand der Nadel bestimmt und gefunden
\begin{center}
\begin{tabular}{rrc l}
$3^{\mathrm h}$&$33'$&.\quad.\quad.\quad.\quad.\quad.&$445{,}63$ Scalentheile\\
&35&.\quad.\quad.\quad.\quad.\quad.&$445{,}73$\\
&37&.\quad.\quad.\quad.\quad.\quad.&$445{,}71$
\end{tabular}
\end{center}

\par
\clearpage
\SourceLeaf{577}\GaussVMagneticFolio{571}{R}{72\textsuperscript{*}}
Hierauf wurde die Nadel mit Hülfe des sogen. Beruhigungsstabes in mässige Schwingungen versetzt, und daraus eine Schwingungsdauer von 17 Secunden gefunden, neun Secunden geringer als die sonst bekannte Schwingungsdauer. Als darauf der Deckel des Kastens vorsichtig abgehoben wurde, bemerkte man an dessen unterer Fläche eine sehr kleine lebendige Spinne; auch glaubte man einen daran hängenden, wiewohl kaum bemerkbaren Faden zu gewahren: man fand ferner im Kasten eine Anzahl kleiner schwarzer punktartiger Körper, die sich unter dem Mikroskop als Mückencadaver erwiesen, imgleichen zuletzt in einer Ecke des Kastens ein förmliches unversehrtes Gewebe, von solcher Feinheit, dass es ohne den Wiederschein der Lichter schwerlich erkennbar gewesen wäre. Nach allen Umständen konnte man nur annehmen, dass die Spinne schon seit längerer Zeit ihren Aufenthalt im Kasten gehabt habe.

Nachdem dann noch der Magnetstab auf allen Seiten mit dem Finger umfahren war, ergaben neue Beobachtungen der Schwingungsdauer genau wieder den alten Werth von 26 Secunden. Auch fand sich der Stand wieder bedeutend kleiner als vorher, nemlich
\begin{center}
\begin{tabular}{rrc l}
$4^{\mathrm h}$&$43'$&.\quad.\quad.\quad.\quad.\quad.&$431{,}15$ Scalentheile\\
&45&.\quad.\quad.\quad.\quad.\quad.&$431{,}46$\\
&47&.\quad.\quad.\quad.\quad.\quad.&$431{,}12$
\end{tabular}
\end{center}
Indessen können natürlich diese Standbeobachtungen zu einer genauen Bestimmung, um wieviel die Stellung durch das jetzt weggeschaffte Hinderniss verfälscht gewesen war, nicht dienen, da die etwaige Veränderung der Declination während der mehr als eine Stunde betragenden Zwischenzeit unbekannt blieb.

Bei dieser Gelegenheit mag hier noch ein zweiter Vorfall ähnlicher Art erwähnt werden. Die Schwingungsdauer des Magnetstabes in Breslau, welche im März 1836 beinahe 32 Secunden betrug, hatte von da bis zum November ganz allmählich sich vergrössert, und während dieser Zeit zusammen um etwa $0''4$ zugenommen. Dies ist ganz in der Ordnung, da alle Magnetstäbe (wenn gleich, nach Maassgabe der ungleichen Härtung des Stahls und anderer Umstände, in sehr ungleichen Verhältnissen) im Laufe der Zeit etwas von ihrer Kraft verlieren. Allein vom November 1836 bis Januar 1837\expandafter\def\csname HistoricalNoteText577\endcsname{Vermuthlich waren in der \textit{Zwischenzeit} keine Bestimmungen der Schwingungsdauer gemacht.}\HistoricalNote{577} hatte im Gegentheil wieder eine
\par
\clearpage
\SourceLeaf{578}\GaussVMagneticFolio{572}{L}{}
\noindent Abnahme der Schwingungsdauer von $1''27$ Statt gefunden. und Hr.\ Prof.\ \textsc{von Boguslawski}, welcher mir diesen auffallenden Umstand in einem Schreiben vom 5. März anzeigte, schien geneigt, dies zum Theil auf eine vergrösserte Intensität des Erdmagnetismus zu schieben. Mir jedoch schien nicht zweifelhaft, dass der Grund dieses Phänomens in der nächsten Umgebung des Magnetstabs gesucht werden müsse, wahrscheinlich in nicht ganz freier Beweglichkeit desselben, obwohl von einem Spinnefaden in Gemässheit der Marburger Erfahrungen eher eine bedeutend stärkere Wirkung zu erwarten gewesen sei. Diese Vermuthung fand auch Hr.\ \textsc{von Boguslawski} bestätigt. Unter dem 21. März erwiederte er: `Die Ursache der Änderung der Schwingungsdauer haben Sie richtig errathen. Der Kasten war durch Zufall etwas seitwärts geschoben, so dass der Rand des kleinen Loches, durch welches der Faden von oben eintritt, dem letztern nahe gekommen war, jedoch keineswegs bis zur Berührung. Dennoch müssen einige feine Fasern bis zum Rande gereicht haben, denn seitdem der Faden wieder durch die Mitte des Loches geht, ist auch die Schwingungsdauer wieder nahe dieselbe wie früher.'

Über die Bewegungen selbst, die hier aus sechs Terminen dargestellt werden, mögen einige Bemerkungen hier noch Platz finden.

In den drei Sommerterminen ---\quad---\quad---\quad---\quad---\quad---\quad--- sieht man durch alle grossen Anomalien doch auch die tägliche regelmässige Bewegung durchscheinen, in so fern die Curven in den Nachmittagsstunden aufsteigen, und in den folgenden Vormittagsstunden niedersteigen; in den drei Winterterminen hingegen ---\quad---\quad---\quad---\quad---\quad---\quad--- ist davon kaum noch etwas zu erkennen. Dass das Regelmässige von dem Unregelmässigen überragt wird, oder ganz darin untergeht, ist in der That nach allen unsern Erfahrungen ein sehr gewöhnlicher Hergang: es sind jedoch in den Jahren 1834 und 1835 auch einige Termine vorgekommen, wo der regelmässige Gang durch gar keine grössere Anomalieen verdunkelt wurde, während kleine nie fehlten.

Was aber die anomalen Bewegungen so merkwürdig macht, ist die ausserordentlich grosse, gewöhnlich bis auf die kleinsten Nuancen sich erstreckende Übereinstimmung an verschiedenen Orten, ja meistens an sämmtlichen Orten, nur in ungleichen Grössenverhältnissen. Es würde ganz unnöthig sein, diese Harmonie im Einzelnen nachzuweisen: der Anblick unserer sechs Termindarstellungen spricht hier schon hinlänglich für sich selbst.

\par
\clearpage
\SourceLeaf{579}\GaussVMagneticFolio{573}{R}{}
Für jetzt kann es noch gar nicht unser Beruf sein, diese räthselhafte Hieroglyphenschrift der Natur zu entziffern: wir müssen vorerst unser Bestreben nur sein lassen, Abschriften von dem, was sich darbietet, zu sammeln, und denselben immer mehr Zuverlässigkeit, Treue und Mannigfaltigkeit zu verschaffen: reichem Stoff wird, wie wir zuversichtlich hoffen dürfen, dereinst auch die Entzifferung nicht fehlen. Inzwischen wird es verstattet sein, einige Bemerkungen beizufügen, die zu einer richtigern Beurtheilung beitragen können.

Zuvörderst darf nicht vergessen werden, dass alle solche Anomalieen vergleichungsweise nur geringe Abänderungen oder Zusätze zu der grossen erdmagnetischen Kraft sind (oder genau zu reden, zu dem horizontalen Theile derselben); dass wir zwischen jenen und dieser wohl unterscheiden müssen, und dass, wie die Sache bis jetzt steht, Nichts uns nöthigt, beide gleichen oder gleichartigen Ursachen zuzuschreiben. Immerhin mag man es für wahrscheinlich halten --- was wir ganz auf sich beruhen lassen --- dass jene Anomalieen Wirkungen von electrischen Strömungen oder Ausgleichungen, vielleicht weit ausserhalb der Atmosphäre, sein können: man braucht deshalb doch die ältere Vorstellung noch nicht fahren zu lassen, dass die Hauptkraft in dem festen Theile des Erdkörpers selbst ihren Sitz habe, oder vielmehr die Gesammtwirkung aller magnetisirten Theile des Erdkörpers sei. Wäre, nach der Meinung einiger Naturforscher, das Innere der Erde noch in flüssigem Zustande, so böte die immer fortschreitende Erhärtung und die daraus folgende Verdickung der festen Erdrinde die natürlichste Erklärung der Säcularänderungen der magnetischen Kraft dar.

Wir verlassen jedoch lieber den lockern Boden der Hypothesen, und kehren zu den Thatsachen zurück. Bei weiten die meisten Anomalieen finden wir kleiner an den südlichern Beobachtungsorten, grösser an den nordlichern. So beträgt z.\ B.\ das merkwürdige Aufsteigen am 30. Januar 1836 zwischen $9^{\mathrm h}25'$ und $9^{\mathrm h}40'$, auf Bogentheile reducirt, in Catania 6, in Mailand 12, in München $13\frac12$, in Leipzig 16, in Marburg 20, in Göttingen 26, im Haag 29 Minuten. Von dieser Ungleichheit ist nun zwar etwas abzurechnen wegen des Umstandes, dass an den nordlichern Punkten, wo der horizontale Theil der erdmagnetischen Kraft selbst eine geringere Intensität hat, als an den südlichern, gleiche störende Kräfte eine stärkere Wirkung hervorbringen müssen als an den letztern: allein der Unterschied der Intensitäten vom Haag bis Catania ist im Vergleich mit den beobachteten Ungleichheiten nur gering, und es steht also fest, dass die Energie der
\par
\clearpage
\SourceLeaf{580}\GaussVMagneticFolio{574}{L}{}
\noindent damaligen störenden Kraft desto schwächer war, je weiter nach Süden wir ihre Wirkung verfolgen. Bei aller Unwissenheit, in der wir uns in Beziehung auf das Wesen solcher störenden Kräfte befinden, können wir doch nicht zweifelhaft sein, dass die Quelle einer jeden irgendwo im Raume ihren bestimmten Sitz haben müsse, und so wie wir den Sitz von derjenigen, welche die erwähnten Erscheinungen hervorbrachte, nothwendig nordlich oder nordwestlich von den Beobachtungsorten annehmen müssen (ohne nach so wenigen Datis eine nähere Bestimmung zu wagen), so scheinen überhaupt die nordlichsten Gegenden der Hauptheerd zu sein, von wo die meisten und grössten Wirkungen ausgehen, so weit man nemlich auf Erfahrungen aus einem gegen die ganze Erdfläche doch nur kleinen Umkreise schon derartige Folgerungen stützen darf.

Betrachtet man den bis jetzt vorliegenden Stoff genauer, so finden sich doch bei den verschiedenen Bewegungen, die nach einander vorkommen, rücksichtlich ihrer Grössenverhältnisse an verschiedenen Orten, auch wenn sonst die Ähnlichkeit ganz unverkennbar ist, bedeutende Verschiedenheiten: so ist z.\ B.\ oft von zwei kurz nach einander folgenden Hervorragungen an einem Orte die erste die grössere, an einem andern Orte umgekehrt. Wir werden daher genöthigt, anzunehmen, dass an demselben Tage und in derselben Stunde viele Kräfte zugleich thätig sind, die vielleicht ganz von einander unabhängig sein, sehr verschiedene Sitze haben, und deren Wirkungen an verschiedenen Beobachtungsörtern nach Maassgabe der Lage und Entfernung in sehr ungleichen Verhältnissen sich vermengen, oder, indem die eine zu wirken anfängt, bevor die andere aufgehört hat, in einander eingreifen können. Die Lösung der Verwicklungen, welche dadurch in die Erscheinungen an jedem einzelnen Orte kommen, wird unstreitig sehr schwer sein: gleichwohl dürfen wir zuversichtlich hoffen, dass diese Schwierigkeiten nicht immer unüberwindlich bleiben werden, wenn die Theilnahme an den gleichzeitigen Beobachtungen eine noch viel ausgedehntere Verbreitung erhalten haben wird. Es wird der Triumph der Wissenschaft sein, wenn es dereinst gelingt, das bunte Gewirre der Erscheinungen zu ordnen, die \textit{einzelnen} Kräfte, von denen sie das zusammengesetzte Resultat sind, auseinander zu legen, und einer jeden Sitz und Maass nachzuweisen.

Nicht ganz selten findet man auch bei einzelnen Orten eine kleine Aufwallung, wozu an den übrigen Orten sich kein Gegenstück erkennen lässt. Es würde aber zu gewagt sein, dergleichen sofort für eine blos locale magnetische Einwir-\par
\clearpage
\SourceLeaf{581}\GaussVMagneticFolio{575}{R}{}
\noindent kung zu erklären. Bei einer so grossen Menge von Zahlen kann in der That zuweilen einmal ein Irrthum vorgefallen sein. Öfters sind uns solche Fälle vorgekommen, wo das Nachsehen der Originalbeobachtungen, wenn dieselben in unsern Händen waren, einen Rechnungsfehler in der Reduction oder einen offenbaren Schreibfehler erkennen liess. Zuweilen hat in ähnlichen Fällen, wo wir aber nur den Auszug aus den Beobachtungen zu Händen hatten, die Anzeige eines solchen Verdachts bei dem Einsender einen gleichen Erfolg gehabt. Da jedoch unthunlich ist, alle dergleichen Fälle immer erst durch Briefwechsel zu discutiren, so werden diejenigen Theilnehmer, welche nicht die Originalbeobachtungen selbst einsenden, in Beziehung auf solche Stellen in den ihre Beobachtungen darstellenden Curven, wie z.\ B.\ bei Leipzig am 26. November 1836 für $6^{\mathrm h}15'$ Göttinger Zeit, die Originalbeobachtungen selbst nachzusehen Anlass nehmen können: Berichtigungen, die auf solche Art hervorgehen, sollen dann nachträglich angezeigt werden. Völlige Gewissheit hat man jedoch in Beziehung auf solche Stellen, die nur auf Einem Beobachtungssatze beruhen, auch dann noch nicht, wenn die Originalpapiere keinen Fehler bestimmt nachweisen, da es auch einem nicht ganz ungeübten Beobachter wohl einmal begegnen kann, in demselben Satze wiederholt unrichtige Zehner der Scalentheile niederzuschreiben. Durch eine solche, freilich etwas gewagte Conjectur würde sich z.\ B.\ die oben bemerkte Zahl von $11.69$ auf $6.69$ bringen, also in die übrigen hereintretend machen lassen.

Für local im \textit{engsten} Sinn würde man übrigens eine solche isolirte Aufwallung, auch wo die Thatsache keinem Zweifel mehr unterliegt, immer noch nicht halten dürfen. Wie die Quelle jeder Anomalie irgendwo ihren Sitz haben muss, so kann von dieser oder jener der Sitz auch einmal in der Nähe eines der Beobachtungsörter selbst sein: ist eine solche Kraft an sich nur schwach, so kann ihre Wirkung an dem nächsten Orte, eben wegen der Nähe, augenfällig sein, und verschwindend (d.\ i.\ uns nicht mehr erkennbar) an allen übrigen Orten, \textit{wo beobachtet wird}, eben weil diese schon \textit{zu} entfernt sind. Es scheint daher, bis jetzt wenigstens, gar kein Grund vorhanden zu sein, unter den Anomalieen andere als quantitative Verschiedenheiten anzunehmen. Zugleich aber knüpft sich hieran die Folgerung, dass es in manchen Fällen sehr nützlich sein kann, wenn zwei oder mehrere Beobachtungsörter in nur mässiger Entfernung von einander liegen. Es wäre z.\ B.\ recht erwünscht gewesen, wenn in Augsburg (wo jetzt regelmässig Theil an den Terminsbeobachtungen genommen wird) schon der Septembertermin
%
\par\clearpage
\SourceLeaf{582}\GaussVSourceFolio{576}{L}{MAGNETISCHE BEOBACHTUNGEN.}
\noindent 1836 beobachtet wäre; sehr wahrscheinlich hätte sich dann über die zwar an den meisten Orten durchscheinende, aber in München auffallend grössere Bewegung um $2^{\mathrm h}10'$ schon mit mehr Sicherheit urtheilen lassen, als jetzt möglich ist.
\par\smallskip\noindent\hspace*{.07\linewidth}\makebox[.93\linewidth][s]{---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---}\par\smallskip

\vspace{.075\textheight}
\pdfbookmark[1]{Erläuterungen zu den Terminszeichnungen und den Beobachtungszahlen. 1837.}{orig-erlaeuterungen-termine-1837}
\begin{center}
\resizebox{.845\linewidth}{!}{\textit{Erläuterungen zu den Terminszeichnungen und den Beobachtungszahlen.}}\par
\smallskip[\textit{Im Auszuge.}]
\end{center}
\begin{center}
\vbox{\offinterlineskip
\centerline{\rule{.780\linewidth}{.35pt}}
\kern4pt
\centerline{\resizebox{.680\linewidth}{!}{\small Resultate aus den Beobachtungen des magnetischen Vereins.\quad 1837.\quad VIII.}}
\kern4.5pt
\centerline{\rule{.780\linewidth}{.35pt}}}
\end{center}

Es sind im Jahre 1837 sieben vierundzwanzigstündige Termine abgehalten, da zu den sechs gewöhnlichen noch ein ausserordentlicher am 31. August hinzugekommen ist. Die in den ---\quad---\quad--- Tafeln mitgetheilten Zahlen enthalten 80 Beobachtungsreihen für die Variationen der Declination aus 16 verschiedenen Beobachtungsorten, nemlich Altona, Augsburg, Berlin, Breda, Breslau, Copenhagen, Dublin, Freiberg, Göttingen, Leipzig, Mailand, Marburg, München, Petersburg, Stockholm und Upsala. Es sind uns ausserdem noch einige andere Beobachtungsreihen zugekommen, die wegen zu späten Empfangs nicht mit abgedruckt werden konnten.
\par\smallskip\noindent\hspace*{.07\linewidth}\makebox[.93\linewidth][s]{---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---}\par\smallskip
Zur Ansetzung eines ausserordentlichen Termins am 31. August gab Veranlassung die Nachricht, dass Hr.\ Prof.\ \textsc{Parrot} an diesem Tage (so wie an einigen vorhergehenden) die Variation der magnetischen Declination auf dem Nordcap beobachten würde. Die Einladung zur Theilnahme wurde daher, so weit es die Kürze der Zeit verstattete, verbreitet. Es sind dadurch recht interessante Beobachtungsreihen eingebracht, aber die Beobachtungen vom Nordcap selbst sind bisher nicht zu unsrer Kenntniss gekommen.\hfill\mbox{---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---}

Für den Novembertermin war die sonst befolgte Bestimmung dahin abgeändert, dass er auf den 13. verlegt wurde. Es geschah dies in Folge eines Gesprächs mit Hrn \textsc{von Humboldt} über die Möglichkeit, dass an den Monatstagen, die in mehrern frühern Jahren durch eine ausserordentliche Menge von~Stern-\par
\clearpage
\begingroup\GaussNewcommand{\footnoterule}{\kern-4.35pt\hrule width .253\columnwidth height .35pt\kern4pt}
\SourceLeaf{583}\GaussVSourceFolio{577}{R}{MAGNETISCHE BEOBACHTUNGEN.}
\noindent schnuppen ausgezeichnet gewesen waren, vielleicht auch ungewöhnliche magnetische Bewegungen eintreten könnten. Diese Erwartung hat sich jedoch in sofern nicht bestätigt, als die magnetischen Bewegungen während dieser vierundzwanzig Stunden, wenn gleich sehr beträchtlich, doch nicht grösser als in vielen frühern Terminen zu jeder andern Jahreszeit gewesen sind. Dagegen waren am vorhergehenden und am folgenden Abend an mehrern Orten sehr starke und schnell wechselnde Anomalien in der magnetischen Declination beobachtet, zwischen denen und den Sternschnuppenerscheinungen man aber nicht berechtigt ist, einen Zusammenhang anzunehmen, da jene nur die gewöhnlichen Begleiter von Nordlichtern sind, und sehr glänzende Nordlichter in diesen beiden Nächten wirklich Statt gefunden haben\expandafter\def\csname HistoricalNoteText583\endcsname{Es sind uns die magnetischen Beobachtungen vom 12. November aus Upsala, Leipzig, Breslau und Mailand, und vom 14. November aus Upsala, Dublin, Berlin, Breslau und Mailand mitgetheilt. Ähnlichkeit der Bewegungen ist hier an einigen Stellen unverkennbar, an andern nur schwach durchscheinend. Aber es wiederholt sich hier die auch schon bei anderer Gelegenheit gemachte Bemerkung, dass unter solchen Umständen die Bewegungen viel zu schnell wechseln, als dass Beobachtungen von fünf zu fünf Minuten, oder gar in noch weitern Zwischenzeiten, ein treues Bild davon geben könnten.}\HistoricalNote{583}.
\par\smallskip\noindent\hspace*{.07\linewidth}\makebox[.93\linewidth][s]{---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---\hfill---}\par\smallskip
In den Terminen vom Julius, August und November sind in Göttingen nun auch die Variationen der Intensität mit dem Bifilar-Magnetometer vollständig beobachtet. In die Tafeln sind aber nicht die unmittelbar beobachteten Scalentheile selbst aufgenommen, sondern ihre Differenzen von dem grössten in jedem Termine vorgekommenen Werthe. Da in den beiden ersten Terminen diejenige transversale Lage Statt hatte, für welche wachsenden Scalentheilen abnehmende Intensitäten entsprechen, so zeigen hier die Zahlen an, um wie viel die jedesmalige Intensität grösser war, als die kleinste des Termins, und zwar in solchen Einheiten gemessen, wovon für den Juliustermin 22000 auf die kleinste selbst kommen. Da es für jetzt, so lange dergleichen Beobachtungen nur an Einem Orte gemacht werden, auf die schärfste Angabe des \textit{absoluten} Werthes der Scalentheile eben nicht ankommt, so waren zu dem Ende für den Augusttermin keine neuen Bestimmungen gemacht. Vor dem Novembertermine war dies aber geschehen: die geänderte absolute Zahl steht im Zusammenhange mit dem Verluste, welchen der Magnetismus des Stabes in den vier Monaten erlitten hatte. Nur muss bemerkt werden, dass im Novembertermin die Zahlen die Bedeutung haben,\par
\GaussVSourceGathering{73}
\clearpage
\endgroup
\SourceLeaf{584}\GaussVSourceFolio{578}{L}{MAGNETISCHE BEOBACHTUNGEN.}
\noindent um wie viel die jedesmalige Intensität kleiner ist, als die grösste, diese selbst $=18290$ angenommen. Da nemlich in diesem Termine der Stab die entgegengesetzte transversale Lage hatte, für welche Intensität und Scalentheile zugleich wachsen, so hätten, behuf gleichförmiger Bedeutung der Zahlen, die einzelnen unmittelbar beobachteten Scalentheile nicht mit dem Maximum, sondern mit dem Minimum verglichen werden müssen, was durch Versehen nicht beachtet ist.

Auf den Tafeln ---\quad---\quad---\quad--- sind die beobachteten Intensitätsänderungen graphisch dargestellt. Einmal in Einer Curve, unter welcher die Curve für die gleichzeitigen Declinationsänderungen in Göttingen wiederholt ist, wodurch die oben [S.\ 365 d.\ B.] gemachte Bemerkung augenfällig wird, dass nemlich um die Zeit starker Störungen der Declination meistens auch starke Anomalien der Intensität eintreten. Zweitens ist auch der Gang der Veränderungen beider Elemente in Eine Curve zusammengefasst, wodurch man ein anschauliches Bild der Veränderungen des horizontalen Theils der erdmagnetischen Kraft während jedes Termins erhält. Nur haben, um Verwirrung wegen der vielfachen Durchkreuzungen zu vermeiden, die Bewegungen im Julius- und Augusttermin in zwei Stücken, die im Novembertermin in drei Stücken gezeichnet werden müssen, wobei ausserdem zu grösserer Erleichterung der Übersicht jedes Stück zur einen Hälfte in ausgezogenen Linien, zur andern Hälfte punktirt dargestellt ist. Nach dem, was bereits oben [S.\ 366 d.\ B.] bemerkt ist, werden diese Darstellungen einer weitern Erläuterung nicht bedürfen.

Über die Ausbeute selbst können hier nur noch einige Bemerkungen Platz finden. Die ausserordentlich grosse Ähnlichkeit der gleichzeitigen Declinationsbewegungen, an verschiedenen Orten, meistens bis zu den kleinsten Schattirungen herab, bestätigt sich hier wieder eben so schön, wie bei den Beobachtungen des vorhergehenden Jahres. Allein, es werden doch auch hin und wieder schon erhebliche Unterschiede kenntlich, besonders in denjenigen Terminen, wo die Beobachtungen sich über einen noch weitern Umfang erstrecken, obwohl diese Ausdehnung noch immer zu klein, und die Anzahl weit von einander entlegener Örter zu gering erscheint, als dass man schon Schlüsse über die Sitze der Ursachen der einzelnen Bewegungen darauf gründen dürfte. Immerhin würde zwar die nähere Betrachtung mancher einzelnen Bewegungen, zumal von denjenigen Terminen, wo in Göttingen zugleich die Intensitätsänderungen beobachtet sind, zu allerlei Bemerkungen und selbst allgemeinen Betrachtungen Anlass geben~kön-\par
\clearpage
\SourceLeaf{585}\GaussVSourceFolio{579}{R}{MAGNETISCHE BEOBACHTUNGEN.}
\noindent nen, worin wir jedoch unsern Lesern nicht vorgreifen, dagegen aber die Erinnerung beifügen wollen, dass man bei allen erscheinenden Unähnlichkeiten vor allen Dingen die äussern Umstände sorgfältig erwägen muss, ehe man sie zur Grundlage von gewagten Vermuthungen macht. Als ein Beispiel kann die kleine Erhöhung dienen, die man in den graphischen Darstellungen des Augusttermins ---\quad---\quad---\quad--- für $18^{\mathrm u}5'$ bei den meisten Beobachtungsorten, am stärksten bei dem nordlichsten, Upsala, bemerkt. Dass dieselbe bei Dublin fehlt, oder nur eine schwache Spur davon sichtbar ist, ist allerdings merkwürdig, da kein Grund vorhanden ist, die Richtigkeit der Beobachtung selbst in Zweifel zu ziehen, und würde uns, zumal in Verbindung mit der vollständigen Erscheinung in Göttingen ---\quad--- zu interessanten Betrachtungen Anlass geben, wenn es überhaupt angemessen wäre, hier schon in solche uns einzulassen: allein dass diese Erhöhung auch bei Copenhagen fehlt, ist schlechterdings ohne alle Bedeutung, weil in diesem Termin in Copenhagen nur von 10 zu 10 Minuten, also um $18^{\mathrm u}5'$ gar nicht beobachtet ist.

Über die labyrinthischen Formen, welche die magnetischen Beobachtungen, bei Vereinigung der Declinations- und Intensitätsbewegungen in Einer Curve ---\quad---\quad---\quad---\quad--- uns vorführen, enthalten wir uns jeder Bemerkung hier nur deswegen, weil gegründete Hoffnung vorhanden ist, dass bald ein viel reicherer Stoff zu Gebote stehen wird. Wer inzwischen sich schon selbst in Betrachtungen über jene versuchen möchte, braucht sich wenigstens durch keine Zweifel an der Realität der durch das Bifilar-Magnetometer angezeigten Intensitätsbewegungen davon abhalten zu lassen. In der That sind solche Zweifel ganz unstatthaft geworden, nachdem bereits im Märztermin des gegenwärtigen Jahres 1838 ausser Göttingen noch an \textit{drei andern Orten} die gleichzeitigen Intensitätsbewegungen mit ähnlichen Bifilarapparaten beobachtet sind, und eine eben so bewundernswürdige Übereinstimmung gezeigt haben, wie wir seit vier Jahren an den Declinationsbewegungen zu finden gewohnt sind. Das Nähere darüber wird aber an die Bekanntmachung der Resultate der Beobachtungen von 1838 geknüpft bleiben müssen.

\clearpage
\SourceLeaf{586}\GaussVSourceFolio{580}{L}{MAGNETISCHE BEOBACHTUNGEN.}
\vspace*{.062\textheight}\pdfbookmark[1]{Astronomische Nachrichten Nr. 417. 1841. Februar 9.}{orig-nachrichten-417}
\begin{center}
\vbox{\offinterlineskip
\centerline{\rule{.780\linewidth}{.35pt}}
\kern4pt
\centerline{\resizebox{.662\linewidth}{!}{\small \textsc{Schumacher}.\quad Astronomische Nachrichten Nr.\ 417.\quad 1841.\quad Februar 9.}}
\kern4.5pt
\centerline{\rule{.780\linewidth}{.35pt}}}
\end{center}

In einem öffentlichen Blatte fand ich unlängst die Nachricht, dass der Amerikanische Marine-Capitain \textsc{Wilkes}
\begin{center}\textit{dem magnetischen Südpole}\end{center}
\noindent ziemlich nahe gekommen sei, und dass er in $67^0\;4'$ südl.\ Breite und $147^0\;30'$ Länge (ohne Zweifel östlich von Greenwich) die magnetische Abweichung $12^0\;35'$ östlich, und die Neigung $87^0\;30'$ gefunden habe. Nach einer flüchtig angestellten Rechnung würde ich nun hienach einstweilen den wirklichen Pol
\begin{center}in $70^0\;21'$ südlicher Breite,\qquad $146^0\;17'$ Länge\end{center}
\noindent setzen. Dieser Platz liegt demjenigen, welchen meine Theorie [S.\ 163 d.\ B.] angegeben hat, viel näher, als ich selbst erwartet hatte. Der wirkliche Pol, wie ich dort vermuthet hatte, nordlicher, als der nach der Theorie berechnete; aber der Unterschied in der Breite erreicht nur den dritten Theil von dem, auf welchen ich nach Ansicht der Beobachtungen von Hobarttown gefasst war. Eben so liegt der wirkliche Pol westlicher, als der nach der Theorie berechnete, und hier ist der Unterschied fast genau so gross wie der a.\ a.\ O.\ von mir präsumirte. Übrigens ist unnöthig zu bemerken, dass in diesen hohen Breiten der Unterschied von sechs Längengraden nur eben so viel bedeutet, wie zwei Breitengrade.
\par\vspace{.07\textheight}\centerline{\rule{.255\linewidth}{.35pt}}

\clearpage
\SourceLeaf{587}\pdfbookmark[0]{Anzeigen nicht eigner Schriften.}{orig-anzeigen-nicht-eigner}\hypertarget{orig-anzeigen-nicht-eigner}{}\zlabel{orig-anzeigen-nicht-eigner}
\GaussVSourceUnnumbered
\vspace*{.26\textheight}
\begin{center}
{\LARGE\textls[140]{ANZEIGEN}}\par\vspace{.079\textheight}
{\large NICHT EIGNER}\par\vspace{.079\textheight}
{\LARGE\textls[480]{SCHRIFTEN.}}
\end{center}
\clearpage
\SourceLeaf{589}\GaussVSourceUnnumbered\fancyhead[L]{\small ANZEIGEN NICHT EIGNER SCHRIFTEN.}
\pdfbookmark[1]{Ueber die Daltonsche Theorie. 1830.}{orig-daltonsche-theorie}
\vspace*{.079\textheight}
\begin{center}
\vbox{\offinterlineskip
\centerline{\rule{.600\linewidth}{.35pt}}
\kern4pt
\centerline{\resizebox{.507\linewidth}{!}{\small Göttingische gelehrte Anzeigen.\quad 1830 December 11.}}
\kern4.5pt
\centerline{\rule{.600\linewidth}{.35pt}}}
\end{center}

\textit{Ueber die \textup{\textsc{Dalton}}sche Theorie, von \textup{J. F.\ \textsc{Benzenberg}.} Düsseldorf, \textup{1830.} Bei J. E.\ Schaub.} (192 Seiten in 8., nebst drei Steindrucktafeln).

Die von \textsc{Dalton} aufgestellte Hypothese, dass die verschiedenen Gasarten, aus welchen die atmosphärische Luft besteht, gar nicht gegenseitig auf einander drücken, sondern eben so viele von einander gleichsam unabhängige Atmosphären ausmachen, hat bei wenigen Physikern bisher Beifall gefunden. Unter diesen zeichnet sich aber Herr \textsc{Benzenberg} durch den unermüdeten warmen Eifer, mit welchem er jene Hypothese seit beinahe zwanzig Jahren in Schutz nimmt, ganz besonders aus. Namentlich hat er in der \textsc{Daubuisson}schen trigonometrisch-barometrischen Messung der Höhe des Monte Gregorio einen wichtigen Grund \textit{für} die \textsc{Dalton}sche Hypothese gefunden. Es ist klar, dass die barometrischen Höhenmessungen, wenn die \textsc{Dalton}sche Hypothese wahr ist, anders berechnet werden müssen, als nach der gewöhnlichen Theorie. Bei dem 5260 Fuss hohen Monte Gregorio fand Herr \textsc{Benzenberg} das Resultat der ersten Rechnung um 16 Fuss kleiner, als nach der andern, und sehr nahe eben so viel übertraf letztere das Resultat der trigonometrischen Messung, welche Differenz mithin nach Herrn \textsc{Benzenberg}s Rechnung durch die Annahme der \textsc{Dalton}schen Hypothese fast vollkommen gehoben werden würde. Herr \textsc{Benzenberg} hat diese Rechnungen zuerst in \textsc{Gilbert}'s Annalen der Physik 1812 bekannt gemacht, und ist auch nachher
\par\clearpage
\SourceLeaf{590}\GaussVSourceFolio{584}{L}{ANZEIGEN.}
\noindent an andern Orten zu wiederholten Malen damit aufgetreten. Auch über andere Abschnitte der Physik, welche mit der \textsc{Dalton}schen Vorstellungsart in Berührung kommen, wie die Akustik und Eudiometrie, hat Herr \textsc{Benzenberg} sich ausgelassen, nicht sowohl, um Gründe \textit{für} jene Hypothese darin zu suchen, als vielmehr, um diejenigen Gründe, welche man daraus gegen dieselbe hernehmen kann und hergenommen hat, zu bekämpfen. In gegenwärtiger Schrift ist alles abermals vereinigt aufgestellt.

Die Anerkennung, welche diese Bemühungen bei den Physikern und Mathematikern gefunden haben, scheint, wenigstens was die ausländischen betrifft, nicht genügend gewesen zu sein. Herr \textsc{Benzenberg} erzählt in der Vorrede seines Buchs, dass er bei seinem Aufenthalt in Paris im Jahre 1815 \textsc{Gilberts} Annalen in der Bibliothek des Instituts gar nicht, und das Exemplar in der grossen Königlichen Bibliothek nicht aufgeschnitten gefunden habe. Mit \textsc{Laplace} habe er von seiner Theorie der Berechnung der Barometerhöhen in \textsc{Daltons} Hypothese gesprochen; allein dieser grosse Geometer sei damals schon alt gewesen.

Den deutschen Physikern kann doch der Vorwurf der Nichtbeachtung nicht mit Recht gemacht werden. Wir lesen in der neuen Ausgabe des physikalischen Wörterbuchs im Artikel Atmosphäre, dass `Herr \textsc{Benzenberg} der bedeutendste, gründlichste und eifrigste Vertheidiger der \textsc{Dalton}schen Theorie ist, dass mit Anwendung derselben die Höhen genauer, als ohne sie, berechnet werden, und dass darin ein bedeutender Beweis für die Richtigkeit derselben liege.'

Allein \textit{geprüft} scheint der Verfasser dieses Artikels die \textsc{Benzenberg}schen Rechnungen nicht zu haben: alle Zahlen sind nur ohne weiteres aus den \textsc{Gilbert}schen Annalen copirt. Dasselbe gilt von demjenigen, was über jene Rechnungen in dem Artikel Höhenmessung in dem erwähnten Wörterbuche gesagt ist. Vielleicht haben die Verfasser beider Artikel eine Prüfung deswegen für minder wesentlich gehalten, weil sie, den barometrischen Höhenmessungen überhaupt eine geringere Zuverlässigkeit beilegend, als Herr \textsc{Benzenberg}, die Beweiskraft von dessen Rechnungen doch nicht anerkannten, obwohl freilich der Verfasser des ersten Artikels dadurch das vorher angeführte zum Theil wieder aufhebt.

Es kann nicht die Absicht der gegenwärtigen Anzeige sein, unsere eigene Ansicht von der Zulässigkeit oder Unzulässigkeit der \textsc{Dalton}schen Hypothese selbst zu entwickeln, sondern wir beschränken uns auf dasjenige, was Herr~\textsc{Ben}-\par\clearpage
\SourceLeaf{591}\GaussVSourceFolio{585}{R}{BENZENBERG.\quad ÜBER DIE DALTONSCHE THEORIE.}
\noindent \textsc{zenberg} zur Unterstützung derselben in vorliegender Schrift von neuem vorgetragen hat, und namentlich auf seine Berechnung der barometrischen Höhenmessungen.

Es schien vor allen Dingen nöthig, erst die Richtigkeit dieser \textsc{Benzenberg}schen Berechnung selbst zu prüfen. Zu unserer Verwunderung ist daraus hervorgegangen, dass diese Berechnung unrichtig ist, und dass eine richtig geführte Rechnung ein ganz entgegengesetztes Resultat gibt.

Es wird nöthig sein, dies hier mit einiger Ausführlichkeit und so weit nachzuweisen, dass jeder in den Stand gesetzt wird, selbst zu urtheilen, um so mehr, da es sich hier nicht sowohl um einen Rechnungsfehler im eigentlichen Sinn, als um einen Irrthum im Räsonnement handelt.

Auf der zweiten und dritten Seite des Buchs finden wir zwei tabellarische Übersichten, jede von drei Columnen, welche wir einzeln durchgehen müssen (dieselben stehen in \textsc{Gilberts} Annalen der Physik, B.\ 42.\ S.\ 163 und 164).

In der ersten Columne wird, nach \textsc{Dalton}, die in 100 Theilen trockner atmosphärischer Luft enthaltene
\begin{center}
\begin{tabular}{@{}l@{\hspace{.119\linewidth}}c@{\hspace{.031\linewidth}}c@{\hspace{.031\linewidth}}c@{\hspace{.023\linewidth}}crl@{}}
\makebox[0pt][l]{Stickluft}&.&.&.&zu&$78.93$&Theilen\\
\makebox[0pt][l]{Sauerstoffluft}&&&.&--&$21.00$&\multicolumn{1}{c@{}}{--}\\
\makebox[0pt][l]{Kohlensaure Luft}&&&&--&$0.07$&\multicolumn{1}{c@{}}{--}
\end{tabular}
\end{center}
alles dem Raume nach, angegeben (Statt der zweiten Zahl steht im Buche selbst $21.90$, welches ein offenbarer Druckfehler ist).

Die zweite Columne setzt die specifischen Gewichte
\begin{center}
\begin{tabular}{@{}l@{\hspace{.191\linewidth}}c@{\hspace{.031\linewidth}}c@{\hspace{.031\linewidth}}c@{\hspace{.026\linewidth}}r@{}}
\makebox[0pt][l]{der Stickluft}&.&.&.&$0.9691$\\
\makebox[0pt][l]{der Sauerstoffluft}&&.&.&$1.1148$\\
\makebox[0pt][l]{der kohlensauren Luft}&&&&$1.5000$
\end{tabular}
\end{center}
das der gemeinen atmosphärischen Luft zur Einheit angenommen. Die erste und dritte Zahl sind von \textsc{Biot} entlehnt; die zweite hat Herr \textsc{Benzenberg}, wie er selbst sagt, so berechnet, `dass die Mischung genau das von \textsc{Biot} gegebene Gewicht trockner atmosphärischer Luft habe, nemlich $\frac{1}{10493}$ des Quecksilbers bei $0^0$ Reaumur und 28 Zoll Druck.' Man sieht, dass Herr \textsc{Benzenberg} sich selbst nicht klar gemacht hat, was er hier eigentlich hat rechnen wollen, denn das eben angezeigte ist \textit{dieser} Rechnung fremd, und offenbar kam es blos darauf an, der~Mi-\par\GaussVSourceGathering{74}
%
\par\clearpage
\SourceLeaf{592}\noindent schung das specifische Gewicht 1 zu verschaffen. Übrigens hat diese Unklarheit hier weiter keinen Einfluss. Die Rechnung ist aber nicht sehr genau geführt, da aus den angegebenen Datis das specifische Gewicht des Sauerstoffgases nicht $1.1148$, sondern $1.11447$ folgt. Dieser Fehler. ist jedoch ganz unerheblich.

Die dritte Columne gibt die in 100 Theilen trockner Luft \textit{dem Gewichte nach} enthaltenen Theile der einzelnen Gasarten, nemlich
\begin{center}\begin{tabular}{lcrl}
Stickluft & .\quad .\quad . & $76.49$ & Theile\\
Sauerstoffluft & . & $23.41$ & —\\
Kohlensaure Luft & & $0.10$ & —
\end{tabular}\end{center}
Diese Zahlen sind offenbar nur die Producte der Zahlen der ersten Columne in die dazu gehörigen der zweiten.

Die vierte Columne gibt die Höhe an, auf welcher (unter Voraussetzung der Richtigkeit der \textsc{Dalton}schen Hypothese) jede einzelne Atmosphäre das Barometer halten würde, oder den Antheil an dem Totaldruck, letztern für trockne Luft zu $27.76$ Zoll Quecksilberhöhe angenommen. Herrn \textsc{Benzenbergs} Zahlen sind
\begin{center}\begin{tabular}{llcrl}
für die & Stickluft-Atmosphäre & .\quad .\quad . & $21.2326$ & Zoll\\
—\quad — & Sauerstoffluft-Atmosphäre & . & $6.4986$ & —\\
—\quad — & kohlensaure Luft-Atmosphäre & & $0.0278$ & —
\end{tabular}\end{center}
Wir werden auf die Berechnung dieser Columne sogleich zurückkommen.

Die fünfte Columne enthält die specifischen Gewichte der Luftarten mit Quecksilber verglichen, beim Gefrierpunkte und 28 Zoll Quecksilberdruck. Diese Zahlen, nemlich resp.\ $\frac{1}{10830}$, $\frac{1}{9414}$, $\frac{1}{6997}$ sind nichts anderes, als die Producte der Zahlen der zweiten Columne in $\frac{1}{10495}$.

Die sechste Columne hat nur die Überschrift: \textit{Beständige Zahl.} Man sieht aber, dass die sogenannte Subtangente gemeint ist, oder die Höhe, welche eine fingirte Atmosphäre von gleichförmiger und zwar so grosser Dichtigkeit, wie die wirkliche unten hat, haben müsste, um eben so stark zu drücken, wie diese. Für gemeine trockne Luft ist also diese Zahl das Product aus 10495 in 28 Zoll, oder $24488\frac{1}{3}$ Fuss; für die drei einzelnen Atmosphären, in \textsc{Daltons} Vorstellungsweise, werden die Zahlen eben so die Producte aus 28 Zoll in die Nenner der Brüche der fünften Columne sein, oder einfacher, man findet sie, wenn man $24488.33$ Fuss mit den Zahlen der zweiten Columne dividirt. Wir schreiben diese Zahlen
\SourceLeaf{593}sowohl wie sie Herr \textsc{Benzenberg} angibt, als wie sie aus einer schärfern Rechnung folgen, hier her
\begin{center}\begin{tabular}{lcrlrl}
& & \multicolumn{2}{c}{nach Hr.\ \textsc{Benz}.} & \multicolumn{2}{c}{nach schärf.\ R.}\\
Stickstoffluft & .\quad . & $25270$ & Fuss & $25269.15$ & Fuss\\
Sauerstoffluft & . & $21966$ & — & $21973.01$ & —\\
Kohlensaure Luft & & $16326$ & — & $16325.56$ & —
\end{tabular}\end{center}

Alles bisher gegen Herrn \textsc{Benzenberg} erinnerte ist durchaus unerheblich: wir kommen aber jetzt zu dem wesentlichen Punkte, der Berechnungsart der vierten Columne. Herr \textsc{Benzenberg} erklärt sich gar nicht darüber, \textit{wie} er diese Berechnung gemacht habe: er sagt blos, dass es Beispiele aus der Gesellschaftsrechnung seien. Man erkennt aber leicht, dass er die Zahlen der vierten Columne denen der dritten schlechthin proportional gesetzt, oder jene aus der Multiplication von $27.76$ Zoll mit
\begin{center}\begin{tabular}{rl}
$0.7649$ & für Stickstoffluft\\
$0.2341$ & für Sauerstoffluft\\
$0.0010$ & für kohlensaure Luft
\end{tabular}\end{center}
abgeleitet hat.

Und dies ist unrichtig.

Denn der ganze Druck der Stickstoffluft-Atmosphäre wird sich, in \textsc{Daltons} Hypothese, zu dem ganzen Druck der Sauerstoffluft-Atmosphäre, nicht wie die Gewichtsantheile, welche diese Gasarten an dem untersten Cubikfuss gemischter Luft haben, verhalten, sondern im \textit{zusammengesetzten} Verhältniss dieser Gewichtsantheile einerseits, und der den beiden Gasarten zukommenden Subtangenten andererseits, stehen, also den \textit{Producten} aus den Zahlen der dritten und sechsten Columne proportional sein müssen, oder was dasselbe ist, den Quotienten, wenn die Zahlen der dritten Columne mit denen der zweiten dividirt werden, also schlechthin den Zahlen der ersten Columne.

Bei einiger Überlegung ist dies auch von selbst klar, denn die Bedeutung der Zahlen der ersten Columne kann auch so ausgesprochen werden: die in einem Volumen von 100 Theilen gemeiner trockner Luft am Boden der Atmosphäre enthaltene Stickluft würde, für sich allein genommen, unter demselben Druck, unter welchem jene steht, nur den Raum von $76.93$ Theilen einnehmen, und eben
\SourceLeaf{594}so die andern Gasarten: indem also jede dieser drei Gasarten jetzt in den Raum von 100 Theilen verbreitet ist und von den übrigen unabhängig gedacht wird, verhalten sich die Quecksilberdrucke, denen sie einzeln das Gleichgewicht halten, wie
\begin{center}\begin{tabular}{rl}
$78.93$ & für Stickstoffluft\\
$21.00$ & für Sauerstoffluft\\
$0.07$ & für kohlensaure Luft.
\end{tabular}\end{center}

Man sieht also, dass Herr \textsc{Benzenberg} in seiner vierten Columne den Totaldruck von $27.76$ Zoll unrichtig vertheilt hat. Die richtigen Zahlen sind
\begin{center}\begin{tabular}{rlll}
$21.9110$ & Zoll & für & Stickstoffluft\\
$5.8296$ & — & — & Sauerstoffluft\\
$0.0194$ & — & — & kohlensaure Luft.
\end{tabular}\end{center}
Die Zahlen der vierten und sechsten Columne sind aber die Elemente, nach denen der Druck der Atmosphäre in jeder Höhe, in der \textsc{Dalton}schen Hypothese berechnet werden muss. Natürlich ergeben sich daher mit den verbesserten Werthen andere Resultate.

Wir haben uns die Mühe gegeben, diese Rechnung für einige Höhen zu führen. Folgende Tafel enthält die Resultate:
\begin{center}\begin{tabular}{r|r|r|r}
& \multicolumn{3}{c}{Barometer-Höhe in Zollen}\\
\multicolumn{1}{c|}{Höhe} & \multicolumn{1}{c|}{n.\ gewöhnl.} & \multicolumn{2}{c}{in \textsc{Daltons} Hypothese}\\
\multicolumn{1}{c|}{Fuss} & \multicolumn{1}{c|}{Theorie} & \multicolumn{1}{c|}{unsre R.} & \multicolumn{1}{c}{H.\ \textsc{Benz}.\ R.}\\\hline
$5000$ & $22.6332$ & $22.6350$ & $22.6179$\\
$10000$ & $18.4532$ & $18.4589$ & $18.4314$\\
$15000$ & $15.0452$ & $15.0555$ & $15.0221$\\
$20000$ & $12.2666$ & $12.2814$ & $12.2458$
\end{tabular}\end{center}

Die Zahlen für die Barometerhöhe nach der gewöhnlichen Theorie haben wir hier nach unserer eigenen Berechnung angesetzt; die von Hrn.\ \textsc{Benzenberg} für dieselben Höhen auch nach der gewöhnlichen Theorie berechneten (S.\ 12) weichen davon zum Theil etwas ab. Die Richtigkeit unserer Rechnung können wir verbürgen.

Die Barometerhöhe in der \textsc{Dalton}schen Hypothese weicht also von der Barometerhöhe nach der gewöhnlichen Theorie um folgende Unterschiede ab:
\SourceLeaf{595}\begin{center}\begin{tabular}{rl|rl|rl}
& & \multicolumn{4}{c}{Unterschied der Barometerhöhe}\\
\multicolumn{2}{c|}{Höhe} & \multicolumn{2}{c|}{nach unserer R.} & \multicolumn{2}{c}{nach H.\ \textsc{Benz}.}\\\hline
$5000$ & Fuss & $+0.0018$ & Zoll & $-0.0153$ & Zoll\\
$10000$ & — & $+0.0057$ & — & $-0.0218$ & —\\
$15000$ & — & $+0.0103$ & — & $-0.0231$ & —\\
$20000$ & — & $+0.0148$ & — & $-0.0208$ & —
\end{tabular}\end{center}

Einer bestimmten Höhe entspricht daher, in \textsc{Daltons} Hypothese, nicht, wie Herr \textsc{Benzenberg} meint, ein kleinerer, sondern ein grösserer Barometerstand, als in der gewöhnlichen Theorie, und eben so wird folglich aus einem bestimmten Barometerstande in jener Hypothese nicht eine kleinere, sondern eine grössere Höhe berechnet werden. Für den Monte Gregorio ist dieser Unterschied nicht $-16$ Fuss, sondern $+2$ Fuss. Bei kleineren Höhen wird der Unterschied sehr nahe dem Quadrat der Höhe proportional; dies liess sich auch leicht durch eine nahe liegende Betrachtung \textit{a priori} voraussehen, welche wir jedoch Kürze halber hier nicht weiter entwickeln. Herrn \textsc{Benzenbergs} Unterschiede hingegen sind für kleine Höhen diesen nahe proportional, was allein schon zureichte, die Unrichtigkeit derselben zu erkennen. Übrigens ist obige numerische Rechnung nur für trockene Luft geführt: die Berücksichtigung der Wasserdämpfe würde die relativen Unterschiede nur sehr wenig ändern.

Wir fügen dieser Darstellung noch einige Bemerkungen bei.

I.\quad Unser Resultat, dass der Unterschied der Barometerhöhe in \textsc{Daltons} Hypothese von der auf gewöhnliche Weise berechneten \textit{positiv}, und für mässige Höhen deren Quadraten nahe proportional wird, ist allgemein, und von den angenommenen Werthen der specifischen Gewichte der einzelnen Gasarten, aus denen die gemischte Luft besteht, unabhängig. Es würde also vergeblich sein, von andern Werthen dieser specifischen Gewichte ein günstigeres Resultat zu erwarten.

II.\quad Schon im Jahre 1807 hat \textsc{Tralles} eine richtige Darstellung der Berechnung der Barometerhöhen in \textsc{Daltons} Hypothese geliefert, welche man nur oberflächlich anzusehen braucht, um zu erkennen, dass sein Resultat mit dem unsrigen im Wesentlichen ganz übereinstimmt. Man muss sich daher wundern dass der Verfasser des einen oben erwähnten Artikels des physikalischen Wörterbuchs behauptet, \textsc{Tralles} finde sehr nahe dieselbe Differenz, wie Herr \textsc{Benzenberg}. In der That ist sie im Zeichen und im Gesetz verschieden (für mässige
\SourceLeaf{596}Höhen dem Quadrate der Höhe, und nicht dieser selbst proportional). Vielleicht hat ein, doch leicht als solcher zu erkennender, Druckfehler an diesem Versehen Schuld, da in dem Aufsatz von \textsc{Tralles} (\textsc{Gilberts} Annalen B.\ 27.\ S.\ 445) einmal $\frac{B}{b+\beta}$ anstatt $\frac{b+\beta}{B}$ gesetzt ist: bei der Anwendung auf ein bestimmtes Beispiel (ebendas.\ unterste Zeile) steht aber doch dieser Bruch wieder richtig, so wie auf der folgenden Seite der Unterschied mit seinem richtigen Zeichen angesetzt ist. Noch mehr aber muss man sich wundern, dass Herr \textsc{Benzenberg} es unterliess, das Resultat seines als gründlicher Mathematiker bekannten Vorgängers mit dem seinigen, dem es ganz entgegengesetzt ist, zu vergleichen. Man würde in der That vermuthen, dass Herr \textsc{Benzenberg} diesen Aufsatz gar nicht gekannt habe, wenn er nicht desselben ausdrücklich erwähnte, obwohl nur mit der Abfertigung S.\ 15, `Herr \textsc{Tralles} hat Buchstabenrechnung angewendet. Dieses ist unnöthig. Wenn man die Vorstellung von vier Barometern hat, so kann man es mit der Regel von dreien ausführen, und man gebraucht gar keine Gelehrsamkeit'. Dieser Grundsatz, zu welchem Herr \textsc{Benzenberg} sich bei vielen Gelegenheiten — wir wollen hier nicht untersuchen, ob allemal bei den rechten — laut bekannt hat, mag übrigens für den vorliegenden Fall eingeräumt werden, und unsere Darstellung, wenn es uns gelungen ist, ihr die erforderliche Klarheit zu geben, dann selbst als Bestätigung dienen.

III.\quad Wenn es nun eine vergebliche Mühe ist, den Unterschied der barometrischen und der trigonometrischen Messung des Monte Gregorio durch \textsc{Daltons} Hypothese heben zu wollen (in welcher er sogar noch um zwei Fuss vergrössert wird), so steht es als eine entschiedene Thatsache fest, dass eine von beiden, oder beide, nicht diejenige Genauigkeit haben, welche Herr \textsc{Benzenberg} ihnen beilegen zu können glaubte. Nach unserer Meinung mögen alle drei hier in Frage kommenden Fehlerquellen ihren Antheil daran haben. Erstlich das Schwanken der gemessenen Barometerhöhen selbst. Zweitens die in der Berechnung gebrauchte Constante, welche Herr \textsc{Benzenberg} auf \textsc{Biots} Abwägung der atmosphärischen Luft gegründet hatte, und die wohl viel sicherer aus einer zweckmässigen Benutzung zahlreicher zugleich barometrisch und trigonometrisch gemessener Berghöhen bestimmt werden kann. Aber drittens mag auch die trigonometrische Messung des Monte Gregorio selbst ihren Theil zu dem Unterschiede beigetragen haben, da wir dem Urtheil des Herrn \textsc{Benzenberg} über ihre unübertreffliche Genauigkeit nicht ganz beipflichten können. Die Bestimmung der Ent\SourceLeaf{597}fernung der Spitze des Berges von dem Standpunkte am Fusse desselben gründete sich nur auf eine kleine Basis. Ihre Länge (670 Meter) scheint zwar mit vieler Sorgfalt gemessen zu sein (man brachte vier Tage damit zu); allein der ihr gegenüber stehende Winkel (nur $6^0\;14'$) wurde nicht gemessen, sondern nur aus den beiden andern geschlossen. Ein solches Verfahren erfordert immer selbst bei dem Gebrauch vortrefflicher Werkzeuge grosse Behutsamkeit: allein \textsc{Daubuissons} Winkelmessungs-Instrument, ein \textsc{Lenoir}scher Repetitionskreis von acht Zoll Durchmesser, scheint nur ein sehr mittelmässiges gewesen zu sein, da wir sehen, dass von den zehn Repetitionen, aus welchen die Winkelmessungen an jedem der beiden Standpunkte bestehen, die einzelnen Paare einmal Unterschiede für den einfachen Winkel geben, die über eine Minute gehen. Auch sagt \textsc{Daubuisson} nichts über die Beschaffenheit der von ihm zu Zielpunkten gebrauchten Signale, und es lässt sich daher nicht beurtheilen, mit welcher Schärfe sich dieselben einschneiden liessen, und ob nicht dabei eine nachtheilige Beleuchtungsphase Statt finden konnte. Ein Fehler von einer halben Minute in dem geschlossenen dritten Winkel würde die gemessene Höhe schon um sieben Fuss ändern. — Übrigens können wir dies auf sich beruhen lassen, da es für die gegenwärtige Frage ganz gleichgültig ist, wie man den Unterschied erklären will: genug, dass \textsc{Daltons} Hypothese gar nichts dazu beitragen kann.

\Needspace{22\baselineskip}\vspace{6mm}
\pdfbookmark[1]{Practische Anweisung zur Verfertigung künstlicher Magnete.}{orig-fischer-magnete}
\begin{center}\small Göttingische gelehrte Anzeigen.\quad 1832.\quad September 10.\end{center}

\textit{Practische Anweisung zur vortheilhaften Verfertigung und Zusammenfügung künstlicher Magnete, besonders der Hufeisen, geraden Stäbe, Compass- und anderer Nadeln, so wie die neueste Entdeckung, denselben die höchste Anziehungskraft zu ertheilen, für Naturforscher, Ärzte, Seefahrer, Techniker und alle andere Arten von Metallarbeitern, von \textup{\textsc{Friedrich Fischer}}, Lehrer und practischem Techniker. Heilbronn.\ \textup{1833.} In der Classschen Buchhandlung.} (58 S.\ in 8.\ Mit zwei lithographirten Tafeln.)

Unter den mannigfaltigen Phänomenen, welche die magnetische Kraft darbietet, zieht das Tragen bedeutender Lasten durch künstliche Magnete, deren Gewicht nur einen sehr kleinen Theil derselben beträgt, vorzüglich die Bewun\SourceLeaf{598}derung der Liebhaber auf sich, während es in wissenschaftlicher Rücksicht nur ein untergeordnetes Interesse hat, und in dem reichhaltigsten Werke der neuesten Zeit über die Physik kaum mit einigen Worten erwähnt wird. Die Anordnung der für jenen Zweck am meisten geeigneten künstlichen Magnete in Hufeisenform, wird daher weniger als Sache des Physikers betrachtet, sondern ist mehr in den Händen von Personen, die einen Erwerb daraus machen, und zuweilen angeblich neue und eigenthümliche Methoden unter dem Siegel des Geheimnisses zum Verkauf ausbieten. Durch einen neuern Fall dieser Art ist der Verfasser der vorliegenden kleinen Schrift zu eigenen Versuchen veranlasst, und es gereicht ihm zur Ehre, dass er die Resultate derselben ohne Rückhalt und Geheimnisskrämerei veröffentlicht. Bei weitem der grösste Theil der Schrift ist den künstlichen Magneten in Hufeisenform gewidmet, ihre vortheilhaftesten Verhältnisse, die Auswahl und Behandlung des Stahls und die anzuwendenden Streichmethoden werden auf eine fassliche Art beschrieben, und die Liebhaber können versichert sein, dass sie durch Befolgung der gegebenen Vorschriften sich allezeit solche Magnete von sehr grossem Tragvermögen verschaffen.

Referent würde sich auf diese Empfehlung der vorliegenden Schrift beschränken, wenn nicht eben die von dem Verfasser gebrauchten Streichmethoden (die vermuthlich unter der auf dem Titel erwähnten neuesten Entdeckung verstanden sein sollen, obwohl er selbst einräumt, dass solche auch sonst bekannt sein mögen) dem Referenten zu einigen eigenen Bemerkungen Anlass gäben, die als eine nicht unwichtige Ergänzung von \textsc{Coulombs} Erfahrungen über die allen Physikern wohlbekannten Methoden von \textsc{Knight}, \textsc{Duhamel}, \textsc{Michell}, \textsc{Canton} und \textsc{Aepinus} betrachtet werden können.

Der Verfasser bedient sich zur Erregung des Magnetismus in einem anzufertigenden Hufeisenmagnet eines schon vorhandenen Magnets von derselben Form, und sein Verfahren besteht aus zwei nach einander anzuwendenden Operationen, wo immer beide Pole zugleich streichen, aber in der ersten der eine Pol des Streichmagnets dem andern auf seinem Wege folgt, in der zweiten hingegen der eine Pol auf dem einen Arm, der andere auf den andern von der Krümmung nach dem Ende zu geführt wird. Es ist unnöthig, die dabei erforderliche Ordnung der Pole hier besonders zu bemerken. Vor der zweiten Operation räth der Verfasser noch an, den zu bestreichenden Magnet zu erwärmen, und die Arbeit bis zu erfolgter Abkühlung fortzusetzen.

\SourceLeaf{599}Man sieht nun leicht, dass die erste Operation mit dem vom \textsc{Michell} erfundenen Doppelstrich ganz einerlei ist. Die zweite Operation kommt hingegen im Wesentlichen mit \textsc{Duhamels} Verfahren überein, nur dass die von \textsc{Duhamel} zum Streichen angewandten getrennten geraden Stäbe (oder Büschel von Stäben) einige Vortheile für kräftigere Erregung gewähren, deren man bei Anwendung Eines Hufeisen-Magnets entbehrt (besonders insofern man nicht von der Mitte der Krümmung ausgehen kann). Da nun bekanntlich \textsc{Cantons} Methode lediglich in einer Verbindung der Methoden von \textsc{Michell} und \textsc{Duhamel} besteht, so ist das Verfahren des Verfassers im Wesentlichen nur das \textsc{Canton}sche mit den Modificationen, die die Anwendung eines hufeisenförmigen Streichmagnets von selbst mit sich bringt, und enthält daher nichts eigentlich Neues, als die vorgängige Erwärmung, deren Wirksamkeit jedoch wohl erst noch weiterer Bewährung bedürfen wird: Referent hat in einigen von ihm angestellten Versuchen gar keine besondere Wirkung davon gefunden.

Was nun aber hier besonders bemerkt werden muss, ist der Umstand, dass die Physiker, nach \textsc{Coulombs} Vorgange, die Methode von \textsc{Canton} gar nicht als eine Verbesserung gelten lassen, weil, nach dem Urtheil jenes berühmten Physikers, immer nur die zuletzt angewandte Methode die Intensität des erregten Magnetismus bestimme, und daher das Vorangehen von \textsc{Michells} Streichart etwas ganz Überflüssiges sei. Von der andern Seite sieht man aus den Äusserungen unsers Verfassers, dass er die Vereinigung seiner beiden Operationen als wesentlich betrachtet, und Referent erkennt gern an, dass er selbst durch diese Äusserungen, die das Gepräge anspruchsloser Wahrheitsliebe tragen, zuerst veranlasst wurde, die Allgemeingültigkeit des Princips, welches \textsc{Coulombs} Urtheil zum Grunde liegt, in Zweifel zu ziehen: eine zahlreiche Menge von Versuchen, bei denen eigenthümliche, die grösste Schärfe gewährende, an einem andern Orte zu beschreibende Prüfungsmittel angewendet wurden, haben diesen Zweifel vollkommen gerechtfertigt.

Bekanntlich hat diejenige Verbesserung von \textsc{Michells} Streichmethode, welche wir \textsc{Aepinus} verdanken, die ausgezeichnetste Wirksamkeit, so dass bei etwas stärkern Stählen jede andere, und auch die \textsc{Duhamel}sche, bedeutend gegen sie zurücksteht. \textsc{Coulombs} Versuche haben dies ausser allen Zweifel gesetzt, und die Physiker gebrauchen daher zur kräftigsten Magnetisirung solcher Stähle ausschliesslich die Methode von \textsc{Aepinus}. Merkwürdig, und nach den bisher ange\SourceLeaf{600}nommenen Voraussetzungen unerwartet ist daher das Resultat, welches aus den erwähnten Versuchen des Referenten übereinstimmend hervorgegangen ist, dass die nach \textsc{Aepinus} Methode so stark wie möglich magnetisirten Stähle allemal noch einen bedeutenden Zuwachs von Kraft erhalten, wenn sie \textit{nachher} noch wiederholt nach \textsc{Duhamels} Verfahren gestrichen werden, wenn gleich letzteres für sich allein nur eine bedeutend schwächere Kraft entwickeln kann, als \textsc{Aepinus} Methode. Referent begnügt sich hier, diese Thatsache anzuzeigen, ohne in den Versuch einer übrigens ziemlich nahe liegenden Erklärung einzugehen. Obgleich diese Erfahrungen unmittelbar nur an der Magnetisirung gerader Stäbe gemacht sind, so ist doch nicht zu zweifeln, dass die Verbindung von \textsc{Aepinus} und \textsc{Duhamels} Methode eben so auch in hufeisenförmigen Lamellen die möglich stärkste Entwickelung des Magnetismus hervorbringen muss, nur erfordert dann die Anwendung derselben in ihrer Reinheit, wenn sie mit Bequemlichkeit ausgeführt werden soll, einige besondere Vorkehrungen. Wer diese nicht treffen mag, oder passende gerade Stäbe nicht zur Hand hat, wird, wenn auch bei etwas dickern Lamellen, nicht die höchste erreichbare, doch immer eine sehr grosse Stärke erhalten, wenn er nach des Verfassers Vorschrift einen hufeisenförmigen Streichmagnet anwendet, dessen Handhabung zugleich mit aller Bequemlichkeit geschieht.

Was der Verfasser von der Magnetisirung gerader Stäbe sagt, beschränkt sich auf die Manipulationen, die man anzuwenden hat, wenn man die Bestreichung mit einem Hufeisenmagnet ausführen will. Man erhält dadurch zwar eine grosse, aber nicht eine eben so grosse Stärke, wie durch die oben erwähnte Folge von \textsc{Aepinus} und \textsc{Duhamels} Methoden, die auch in Rücksicht auf Bequemlichkeit nichts zu wünschen übrig lassen.

Die Art, wie der Verfasser magnetisirte gerade Stäbe aufzubewahren empfiehlt, nemlich sie mit den gleichnamigen Polen auf einander zu legen, ist ganz verwerflich, wenn man wünscht, dass sie so viel wie möglich ihre Kraft behalten sollen. Am besten ist es, sie paarweise in geringer Entfernung so neben einander zu legen, dass ungleichnamige Pole zusammenkommen, und Anker aus ganz weichem Eisen von schicklicher Länge daran zu legen.

\SourceLeaf{601}\Needspace{22\baselineskip}\vspace{6mm}
\pdfbookmark[1]{Resultate aus dem Beobachtungen des magnetischen Vereins im Jahre 1836.}{orig-resultate-1836-anzeige}
\begin{center}\small Gottingische gelehrte Anzeigen.\quad 1837.\quad Junius 29.\end{center}

\textit{Resultate aus dem Beobachtungen des magnetischen Vereins im Jahre \textup{1836.} Herausgegeben von \textup{\textsc{Carl Friedrich Gauss}} und \textup{\textsc{Wilhelm Weber}}. Göttingen \textup{1838.} Im Verlage der Dieterichschen Buchhandlung.} (124 Seiten in 8., nebst 10 Steindrucktafeln.)

Durch den Titel dieses Werks wird nur ein Theil des Inhalts bezeichnet, derjenige nemlich, welcher die nächste Veranlassung dazu gegeben hat. Von dem Vereine, welcher sich seit mehreren Jahren gebildet hat, um diejenigen Erscheinungen des tellurischen Magnetismus, die zu den interessantesten gehören, in bestimmten verabredeten Terminen gleichzeitig zu beobachten, ist schon mehrere Male in diesen Blättern die Rede gewesen (1834.\ Aug.\ 9.; 1835.\ März 7.\ [S.\ 518.\ 529 d.\ B.]), und es ist daher unnöthig, Bekanntes hier zu wiederholen. Die Theilnahme an diesem Vereine befasst schon eine grosse Anzahl von Örtern innerhalb und ausserhalb Deutschlands, und ist fortwährend im Zunehmen begriffen. Die Mittheilung der immer reichhaltiger werdenden Resultate konnte nicht länger auf einen Privatverkehr durch Briefwechsel beschränkt bleiben, sondern eine Veröffentlichung durch den Druck wurde ein Bedürfniss nicht blos für die unmittelbaren Theilnehmer, sondern auch deshalb, damit die Resultate ein Gemeingut Aller werden können, die ein Interesse an den Naturwissenschaften nehmen. Zugleich aber bietet die Herausgabe die angemessenste Gelegenheit dar, um in besondern damit zu verbindenden kleinern und grössern Aufsätzen nach und nach zur Sprache zu bringen, nicht allein was in unmittelbarem Zusammenhange mit dem nächsten Gegenstande steht, oder in mittelbarem, wie die Instrumente, ihre Berichtigung und Behandlung. sondern auch Anderes, was nur immer zu strengerer wissenschaftlicher Begründung der Lehre vom Magnetismus und Galvanismus beitragen kann.

Die vorliegende erste Lieferung enthält die graphischen Darstellungen der magnetischen Variationsbeobachtungen von sechs Terminen auf eben so vielen Steindrucktafeln, zusammen 46 Curven aus vierzehn verschiedenen Beobachtungsörtern, auch von den drei letzten Terminen die Beobachtungen selbst in Zahlen. Den grösseren Theil des Werks machen aber ausser einer historischen Einleitung
%
\SourceLeaf{602}folgende Aufsätze aus. I. Bemerkungen über die Einrichtung magnetischer Observatorien und Beschreibung der darin aufzustellenden Instrumente. Vielen Lesern wird es angenehm sein, dass dabei auch die Kosten und Preise angegeben sind. II. Das in den Beobachtungsterminen anzuwendende Verfahren. III. Auszug aus dreijährigen Beobachtungen der magnetischen Declination zu Göttingen. IV. Beschreibung eines kleinen Apparats für Reisende zur Messung der Intensität des Erdmagnetismus nach absolutem Maasse. V. Erläuterungen zu den (hier gelieferten) Terminszeichnungen und den Beobachtungszahlen.

Die übrigen vier Steindrucktafeln geben einen Situationsplan des Göttingischen magnetischen Observatoriums: eine perspectivische Darstellung des Beobachtungssaales und der darin aufgestellten Instrumente, den Grundriss desselben, und genaue Abbildungen aller einzelnen Theile des Magnetometers.

\Needspace{20\baselineskip}\vspace{6mm}
\pdfbookmark[1]{Die neue Einrichtung des Marburger mathematisch-physikalischen Instituts.}{orig-gerling-institut-1842}
\begin{center}\small Göttingische gelehrte Anzeigen.\quad 1842.\quad April 4.\end{center}

Herr Prof.\ \textsc{Gerling} in Marburg, Correspondent der königl.\ Societät, hat in einem Schreiben an Herrn Hofr.\ \textsc{Gauss} einen Bericht über
\begin{center}\textit{die neue Einrichtung des dortigen mathematisch-physikalischen Instituts}\end{center}
mitgetheilt, woraus wir hier einen Auszug um so lieber geben, da bei jener nicht blos auf die gewöhnlichen Bedürfnisse des Unterrichts, sondern auch auf die Wissenschaft selbst Bedacht genommen ist, und die Localität mehrere Eigenthümlichkeiten darbietet.

Das Institut hat seit vorigem Herbst sein Local in einem auf Befehl seiner Hoheit des Kurprinzen und Mitregenten umgebauten und der Universität überwiesenen Staatsgebäude, dem so genannten Dörnberger Hofe. Das zweite Stockwerk enthält ausser dem Auditorium vier helle Säle, ein kleineres Zimmer, welches zu optischen Versuchen verdunkelt werden kann, und noch zwei besondere Arbeitszimmer. Durch die so geräumige Aufstellung der Instrumente ist bezweckt, dass jedes einzelne Instrument an seinem Platze unmittelbar benutzt werden kann, ohne dass dadurch der gleichzeitige Gebrauch anderer verhindert oder
\SourceLeaf{603}gestört wird, und dass eigene Übungen solcher Studirenden, die dazu Neigung und hinlängliche Vorbereitung haben, mit Bequemlichkeit geschehen können. Das Institut besitzt übrigens schon einen reichen physikalischen Apparat, der jährlich noch vervollständigt und vermehrt wird. Bei geöffneten Zwischenthüren bietet diese Reihe von Zimmern eine freie gerade Linie von 150 Fuss Länge dar, ein für mancherlei Zwecke in der That sehr schätzbarer Vortheil.

Die Officialwohnung des Directors befindet sich im dritten Stockwerk; auch hat das Institut eine eigene Werkstatt und Schmiede, die in das Erdgeschoss verlegt sind.

Zu Versuchen, die im Freien angestellt werden müssen, findet sich hinlängliche Gelegenheit sowohl in der Umgebung des Gebäudes, als auf der Plattform eines mit diesem in unmittelbarer Verbindung stehenden auf dem Felsen gegründeten Thurms. Dieser bietet zugleich ein bei manchen physikalischen Arbeiten überaus schätzbares Hülfsmittel dar, nemlich eine freie Fallhöhe von etwa 80 Fuss. Um diese zu erlangen, sind die Fussböden in den drei Stockwerken des Thurms so wie über dem Keller (ehemaligem Verlies) mit quadratischen Öffnungen durchbrochen; zugleich befindet sich auf der obern Plattform, zu welcher vom Hausdache aus eine Wendeltreppe führt, ein achteckiger Pavillon von 15 Fuss Durchmesser, in dessen Fussboden eine ähnliche Öffnung ist. die je nach Umständen mit einer Fallthür zugelegt, oder mit einer Gallerie umgeben werden kann. In dem Thurme findet sich auch eine nahe 20 Fuss hohe, sehr feste Mauer, die bei manchen Gelegenheiten wichtige Vortheile gewähren kann.

In Verbindung mit dieser Einrichtung wurde nun auch Abhülfe für ein Bedürfniss gewonnen, welches an einer Universität, die keine Sternwarte besitzt, und wo also z.\ B.\ die zu so vielen physikalischen Geschäften jetzt unentbehrlichen Zeitbestimmungen bisher immer blos durch Zeit raubende correspondirende Sonnenhöhen erhalten werden konnten, besonders fühlbar wird. Es war dazu nur nöthig, den Thüren und Fenstern jenes Pavillons eine angemessene Einrichtung zu geben, um denselben zu allen erforderlichen Beobachtungen mit den beweglichen astronomischen Instrumenten brauchbar zu machen, welche das Institut zum Theil schon lange besass. Ein \textsc{Ertel}sches tragbares Passageninstrument z.\ B.\ hat von seinem regelmässigen Standpunkte aus einen ganz freien Spielraum, im Meridian von Horizont zu Horizont, und im ersten Vertical vom westlichen Horizont bis zu etwa 11 Grad östlicher Zenithdistanz. Die Lage dieses Platzes
\SourceLeaf{604}ist durch die von Herrn Prof.\ \textsc{Gerling} ausgeführte, an die hannoversche Gradmessung angeknüpfte trigonometrische Vermessung des Kurfürstenthums, deren ausführlicher Bekanntmachung wir mit Verlangen entgegensehen, gefunden: Breite $50^0\;48'\;46''9$, Länge von Ferro $26^0\;26'\;2''3$.

Endlich muss noch einer Einrichtung Erwähnung geschehen, welche als wesentlich zur Vollendung des ganzen Planes betrachtet wurde. So ganz vorzüglich sich auch das Hauptgebäude für alle übrigen Zwecke eignete, so hatte es doch den Mangel, dass es verhältnissmässig am wenigsten zu meteorologischen Beobachtungen sich benutzen liess, da es von dem bedeutend höhern Schlossberge überragt wird. Ausserdem bleibt es für mancherlei Zwecke sehr wünschenswerth, zwei ziemlich weit von einander getrennte und doch gegenseitig erreichbare Locale bereit zu haben. Diesem zweifachen Bedürfnisse wurde dadurch abgeholfen, dass ein vorhandenes altes Thürmchen auf dem höchsten Punkte des Schlossberges, in gerader Linie 1900 Fuss entfernt und etwa 100 Fuss höher liegend, zu einem meteorologischen Thurm ausgebaut wurde. Hiedurch ist mithin unter andern vermittelt, dass entfernt von der Stadt, und also mit Beseitigung jeder denkbaren Gefahr, ein Blitzableiter zu Beobachtungen vorgerichtet werden kann, und auch die Möglichkeit gegeben ist, demnächst z.\ B.\ Versuche, die sich auf magnetische Telegraphie beziehen, hier anzustellen.

\clearpage
\SourceLeaf{605}\pdfbookmark[0]{Handschriftlicher Nachlass.}{orig-handschriftlicher-nachlass}\hypertarget{orig-handschriftlicher-nachlass}{}\zlabel{orig-handschriftlicher-nachlass}
\thispagestyle{empty}
\vspace*{35mm}
\begin{center}
{\large HANDSCHRIFTLICHER}\par\vspace{20mm}
{\LARGE NACHLASS.}
\end{center}
\clearpage
\SourceLeaf{607}\fancyhead[L]{\small HANDSCHRIFTLICHER NACHLASS.}
\pdfbookmark[1]{Zur mathematischen Theorie der electrodynamischen Wirkungen.}{orig-electrodynamische-wirkungen}
\begin{center}
{\large ZUR MATHEMATISCHEN THEORIE}\par\vspace{3mm}
{\large DER ELECTRODYNAMISCHEN WIRKUNGEN.}
\end{center}
\begin{center}[1.]\end{center}
Das allgemeine Grundgesetz für die \textit{Intensität in den einzelnen Theilen eines galvanischen Stromsystems} wird sich auf folgende Ansicht zurückführen lassen:

Man hat nur nöthig, Drähte von gleicher Dicke in Betracht zu ziehen, da man für ungleichförmige durch die Zahl der Drähte aushelfen kann; wäre z.\ B.\ ein Draht in einem Theile $=2$, in einem andern $=3$ stark, so könnte man dafür das System
\begin{center}\resizebox{.62\linewidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (1254,184);
\begin{pgfinterruptboundingbox}
\draw[line width=2bp] (30,65) -- (43,65);
\draw[line width=2bp] (396,65) -- (407,65);
\draw[line width=2bp] (422,65) -- (440,65);
\draw[line width=2bp] (477,65) -- (493,65);
\draw[line width=2bp] (498,65) -- (517,65);
\draw[line width=2bp] (30,118) -- (48,118);
\draw[line width=2bp] (61,118) -- (80,118);
\draw[line width=2bp] (88,118) -- (110,118);
\draw[line width=2bp] (134,118) -- (168,118);
\draw[line width=2bp] (174,118) -- (202,118);
\draw[line width=2bp] (218,118) -- (243,118);
\draw[line width=2bp] (257,118) -- (270,118);
\draw[line width=2bp] (280,118) -- (535,118);
\draw[line width=3bp] (566,37) -- (585,37);
\draw[line width=3bp] (630,37) -- (1217,38);
\draw[line width=3bp] (569,93) -- (1221,94);
\draw[line width=3bp] (550,150) -- (1221,151);
\draw[line width=2.1bp,dash pattern=on 9bp off 6bp] (550,39) -- (550,145);
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}\end{center}
substituiren.

So handelt es sich um die Intensität an jeder Stelle eines zu einem Netz verknüpften Systems von Linien
\begin{center}\resizebox{.63\linewidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (1170,421);
\begin{pgfinterruptboundingbox}
\draw[line width=2.2bp] (262,367) -- (58,208) -- (260,60) -- (407,210) -- (262,367);
\draw[line width=2.2bp] (260,60) -- (262,367);
\draw[line width=2.2bp] (260,60) -- (1104,206) -- (407,210);
\draw[line width=2.2bp] (262,367) -- (706,339) -- (1104,206);
\draw[line width=4bp] (691,307) -- (707,369);
\draw[line width=4bp] (701,305) -- (718,365);
\node[inner sep=0pt,outer sep=0pt] at (259,390) {\scalebox{3.9}{\ensuremath{1}}};
\node[inner sep=0pt,outer sep=0pt] at (37,206) {\scalebox{3.9}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt] at (258,39) {\scalebox{3.9}{\ensuremath{3}}};
\node[inner sep=0pt,outer sep=0pt] at (416,187) {\scalebox{3.9}{\ensuremath{4}}};
\node[inner sep=0pt,outer sep=0pt] at (1122,201) {\scalebox{3.9}{\ensuremath{5}}};
\node[inner sep=0pt,outer sep=0pt] at (736,355) {\scalebox{3.9}{\ensuremath{0}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}\end{center}
Man braucht statt derselben nur die Punkte, wo mehr als 2 Linien zusammentreffen, und die Kraftsitze zu betrachten. Für jeden Punkt des Systems hat die Intensität \textit{einen} Werth, für die Kraftsitze \textit{zwei}.

\SourceLeaf{608}Das allgemeine Grundgesetz ist nun, dass wenn $A$ ein beliebiger Punkt ist, $A',\ A'',\ A'''\,.\,.$ Punkte, die jeder mit $A$ einfach verbunden sind, und es keinen Punkt $B$ gibt, so dass nicht $AB$ entweder ein Stück von $AA',\ AA'',\ AA'''\,.\,.$ wäre oder umgekehrt, man für jeden Punkt etwas einer Höhe analoges anzunehmen hat, also $a$ im Punkt $A$; $a'$ im Punkt $A'$ u.\ s.\ w., dass dann immer
\[
0=\frac{a'-a}{AA'}+\frac{a''-a}{AA''}+\frac{a'''-a}{AA'''}+\,.\,.
\]
und dass dann immer die einzelnen Theile dieses Aggregats die Stromintensität in den einzelnen Theilen ausdrücken.

\vspace{3mm}
Die allgemeine Auflösung obiger Aufgabe besteht in Folgendem: Es seien $A^0,\ A^{n+1}$ die beiden Pole, $A',\ A'',\ A'''$ etc.\ $A^n$ die einzelnen Knotenpunkte des Systems, $\frac{1}{f^{\alpha,\beta}}$ der ganze Widerstand auf dem einfachen Wege von $A^\alpha$ nach $A^\beta$, wo also der Nenner $=0$ zu setzen ist, wenn zwischen den Punkten eine directe Verbindung fehlt; man bestimme aus den Gleichungen
\[
\begin{aligned}
(f^{1,0}+f^{1,2}+f^{1,3}+\,.\,.)p'-f^{1,0}p^0-f^{1,2}p''-f^{1,3}p'''-\text{etc.}&=0\\
(f^{2,0}+f^{2,1}+f^{2,3}+\,.\,.)p''-f^{2,0}p^0-f^{2,1}p'-f^{2,3}p'''-\text{etc.}&=0\\
(f^{3,0}+f^{3,1}+f^{3,2}+\,.\,.)p'''-f^{3,0}p^0-f^{3,1}p'-f^{3,2}p''-\text{etc.}&=0
\end{aligned}
\]
u.\ s.\ w.\quad in Verbindung mit folgenden
\[
p^0\ \text{willkürlich},\quad p^{n+1}=p^0+k,\quad k\ \text{die erzeugende Kraft bedeutend},
\]
die Grössen $p',p'',p'''\,.\,.$ dann ist Stromkraft zwischen $A^\alpha$ und $A^\beta$
\[
=f^{\alpha,\beta}(p^\beta-p^\alpha)
\]

\vspace{3mm}
Noch einfacher lässt sich das Grundprincip folgendermaassen darstellen.

In jedem Punkt findet ein \textit{bestimmter} Druck statt, sobald an \textit{Einem} Punkt dessen Werth willkürlich angenommen ist. Zwei Sätze reichen dann zu, alles in Gleichungen zu bringen.

I.\quad Sind $A,\ B$ zwei Punkte, zwischen welchen kein Knotenpunkt ist, ist $P$ die Summe der Kräfte zwischen diesen Punkten von $A$ nach $B$ zugeschätzt, $\rho$ der Gesammtwiderstand zwischen diesen Punkten; $a,\ b$ die Werthe des Drucks für jene Punkte, so ist $\frac{a-b+P}{\rho}=$ Intensität des Stromes von $A$ nach $B$ zu.

\SourceLeaf{609}II.\quad Die Summe der Intensitäten aller Ströme von Einem Punkte aus gerechnet (mehr als zwei wenn ein Knotenpunkt) ist $=0$.

\begin{center}[2.]\end{center}
In dem Schema, seien $a,b,c,d,e,f$ die Widerstände in den bezeichneten Stücken, in $a$ die Stromquelle, ferner
\begin{center}\resizebox{.28\linewidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (588,535);
\begin{pgfinterruptboundingbox}
\draw[line width=3bp] (321,38) .. controls (448.60,38) and (553,142.40) .. (553,270) .. controls (553,397.60) and (448.60,502) .. (321,502) .. controls (193.40,502) and (89,397.60) .. (89,270) .. controls (89,142.40) and (193.40,38) .. (321,38);
\draw[line width=2.5bp] (216,64) -- (320,266);
\draw[line width=2.5bp] (325,267) -- (553,273);
\draw[line width=2.5bp] (317,275) -- (189,452);
\draw[line width=2.5bp] (72,263) -- (109,265);
\draw[line width=2.2bp] (49,345) .. controls (29,284) and (40,210) .. (62,155);
\draw[line width=2.2bp] (47,178) -- (62,155) -- (60,185);
\node[inner sep=0pt,outer sep=0pt] at (55,261) {\scalebox{3.8}{\ensuremath{\mathrm{a}}}};
\node[inner sep=0pt,outer sep=0pt] at (460,56) {\scalebox{3.8}{\ensuremath{\mathrm{b}}}};
\node[inner sep=0pt,outer sep=0pt] at (275,147) {\scalebox{3.8}{\ensuremath{\mathrm{o}}}};
\node[inner sep=0pt,outer sep=0pt] at (467,473) {\scalebox{3.8}{\ensuremath{\mathrm{d}}}};
\node[inner sep=0pt,outer sep=0pt] at (262,375) {\scalebox{3.8}{\ensuremath{\mathrm{e}}}};
\node[inner sep=0pt,outer sep=0pt] at (430,248) {\scalebox{3.8}{\ensuremath{\mathrm{f}}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}\end{center}
\[
\begin{aligned}
(b+c)(d+e)+f(b+d+c+e)&=p\\
bcde\left(\frac{1}{b}+\frac{1}{c}+\frac{1}{d}+\frac{1}{e}\right)+f(b+d)(c+e)&=q
\end{aligned}
\]
dann ist der Gesammtwiderstand des Systems ohne das Stück $a$
\[
=\frac{q}{p}
\]
die Intensität
\[
\begin{aligned}
A&=\frac{(b+c)(d+e)+f(b+c+d+e)}{ap+q}=\frac{p}{ap+q}\\[4pt]
B&=\frac{cd+ce+cf+ef}{ap+q}\\[4pt]
C&=\frac{bd+be+bf+df}{ap+q}\\[4pt]
D&=\frac{be+ce+cf+ef}{ap+q}\\[4pt]
E&=\frac{bd+cd+bf+df}{ap+q}\\[4pt]
F&=\frac{be-cd}{ap+q}
\end{aligned}
\]
Das Grundprincip führt zugleich dahin, dass
\[
\sum rii
\]
ein Minimum sein muss, wo $r$ den einem Elemente entsprechenden Widerstand, $i$ die Intensität des Stromes bedeuten. Noch einfacher muss
\[
\sum\varepsilon vv
\]
ein Minimum werden, wo $\varepsilon$ ein Element des bewegten Fluidum, $v$ die Geschwindigkeit bedeutet.

\SourceLeaf{610}Sind in einem Leitungsnetz 0, 1, 2 etc.\ die Knotenpunkte
\begin{center}\begin{tabular}{rl}
$r^{01}$ & der Widerstand\\
$i^{01}$ & die Stromstärke von 0 nach 1\\
$p^{01}$ & die bewegende Kraft von 0 nach 1 im Verbindungsstück 01\\
$q^0$ & der Druck in 0\quad u.\ s.\ w.\ so ist
\end{tabular}\end{center}
\[
\begin{aligned}
\text{I.}\quad q'-q^0&=p^{01}-i^{01}r^{01}\\
\text{II.}\quad 0&=i^{01}+i^{02}+i^{03}+\text{etc.}
\end{aligned}
\]
daraus lassen sich, wenn alle $p$ und $r$ gegeben sind, alle $q$ und $i$ bestimmen.

Es sei $\Omega=\sum pi$ durch alle Combinationen, so ist, da aus II.
\[
\sum(q'-q^0)i^{01}=0
\]
folgt,
\[
\Omega=\sum iir
\]
betrachtet man ein zweites System von Werthen, wo die $p$ ungeändert bleiben, die $r$ unendlich wenig geändert sind, so ist
\[
\begin{aligned}
\mathrm d\Omega&=\sum ii\,\mathrm dr+2\sum ir\,\mathrm di=-\sum ii\,\mathrm dr+2\sum i\,.\,\mathrm dir\\
&=-\sum ii\,\mathrm dr-2\sum i^{01}(\mathrm dq'-\mathrm dq^0)=-\sum ii\,\mathrm dr
\end{aligned}
\]
Jede Verminderung eines $r$, während die andern bleiben, vergrössert also das $\Omega$.

\begin{center}[3.]\end{center}
Die Wirkung \textit{zweier galvanischer Stromelemente} 0, 1 \textit{auf einander} ist nach meiner übrigens erst noch weiter zu prüfenden Vorstellung folgende.

Es seien die Coordinaten der beiden Stromelemente $x,y,z$ und $x',y',z'$ Distanz $=r$. Die Stromelemente selbst $\mathrm dx=\xi$, $\mathrm dy=\eta$, $\mathrm dz=\zeta$, $\mathrm dx'=\xi'$ etc.\ Die Wirkung, welche das zweite erleidet $\delta\xi'=X'$, $\delta\eta'=Y'$ etc.\ Dann ist
\[
\begin{aligned}
r^3X'&=\xi\{(y'-y)\eta'+(z'-z)\zeta'\}-(x'-x)(\eta\eta'+\zeta\zeta')\\
r^3Y'&=\eta\{(z'-z)\zeta'+(x'-x)\xi'\}-(y'-y)(\zeta\zeta'+\xi\xi')\\
r^3Z'&=\zeta\{(x'-x)\xi'+(y'-y)\eta'\}-(z'-z)(\xi\xi'+\eta\eta')
\end{aligned}
\]

\SourceLeaf{611}\begin{center}[4.]\end{center}
Von der \textit{Geometria Situs}, die \textsc{Leibnitz} ahnte und in die nur einem Paar Geometern (\textsc{Euler} und \textsc{Vandermonde}) einen schwachen Blick zu thun vergönnt war, wissen und haben wir nach anderthalbhundert Jahren noch nicht viel mehr wie nichts.

Eine Hauptaufgabe aus dem \textit{Grenzgebiet} der \textit{Geometria Situs} und der \textit{Geometria Magnitudinis} wird die sein, die Umschlingungen zweier geschlossener oder unendlicher Linien zu zählen.

Es seien die Coordinaten eines unbestimmten Punkts der ersten Linie $x,y,z$; der zweiten $x',y',z'$ und
\[
\int\int\frac{\begin{gathered}
(x'-x)(\mathrm dy\,\mathrm dz'-\mathrm dz\,\mathrm dy')\\
+(y'-y)(\mathrm dz\,\mathrm dx'-\mathrm dx\,\mathrm dz')\\
+(z-z')(\mathrm dx\,\mathrm dy'-\mathrm dy\,\mathrm dx')
\end{gathered}}{[(x'-x)^2+(y'-y)^2+(z'-z)^2]^{\frac{3}{2}}}=V
\]
dann ist dies Integral durch beide Linien ausgedehnt
\[
=4m\pi
\]
und $m$ die Anzahl der Umschlingungen.

Der Werth ist gegenseitig, d.\ i.\ er bleibt derselbe, wenn beide Linien gegen einander umgetauscht werden.\quad 1833.\ Jan.\ 22.

\begin{center}[5.]\par\medskip\textit{Gesetz des Galvanischen Stroms:}\end{center}
1.\quad Positiver Strom ist der, welcher an der Wasserberührung in dem Sinn Zink, Wasser, Kupfer fliesst.

2.\quad Es sei $RR'$ ein Strom-Element, wo die Richtung des positiven Stroms von $R$ nach $R'$ geht, $P$ ein Punkt, worin sich ein Element positiven nordlichen magnetischen Fluidums befindet.

Das Strom-Element $RR'=\mu$ übt dann auf $P$ eine Kraft aus, deren Stärke
\[
=\frac{\mu\,.\,\sin R'RP}{(RR')^2}
\]
ist und deren Richtung $PQ$ senkrecht gegen die Ebene durch $P,R,R'$ ist und nach unten geht, in sofern $P$ rechts von $RR'$ oder $R'$ rechts von $PR$ liegt.
%
\par
\SourceLeaf{612}
3.\quad Der Wirkung eines geschlossenen Stroms $RR'R''R$ kann man magnetische Wirkung auf folgende Art gleich setzen. Es begrenze $RR'R''R$ eine beliebige Fläche, auf welcher man nordlichen Magnetismus nach beliebigem Verhältnisse ausgebreitet denke, mit Dichtigkeit $=\delta$. An jeder Stelle der Fläche errichte man eine unendlich kleine Normale im zusammengesetzten geraden Verhältniss der Intensität des Stromes, des verkehrten von $\delta$ und zwar nach oben oder nach unten gerichtet, je nachdem der Strom beim Umlauf um die Fläche diese rechts oder links hat. Die Endpunkte jener Normalen liegen in einer zweiten Fläche, auf welcher und in deren Theilen man genau ebenso viel südlichen Magnetismus ausbreite, als sich auf der andern und deren correspondirenden Theilen befindet. Diese zwei magnetischen Flächen aequivaliren für jeden ausser ihnen liegenden Punkt jenem galvanischen Strom.

\begin{center}[6.]\par\medskip\textit{Zur mathematischen Theorie der electrodynamischen Wirkungen.}\end{center}
1.\quad Die gegenseitige Wirkung zweier Stromelemente $\mathrm ds,\mathrm ds'$ auf einander, die Intensität der Ströme durch $i,i'$ bezeichnet, drückt \textsc{Ampère} durch die Formel
\[
ii'(\sin\theta\sin\theta'\cos\omega+k\cos\theta\cos\theta')r^n\mathrm ds\,.\,\mathrm ds'
\]
aus, indem er voraussetzt, sie habe in der verbindenden geraden Linie Statt, und positive oder negative Zeichen beziehen sich auf Anziehung oder Abstossung. Es bedeuten hier $r$ den Abstand der Elemente von einander, $\theta$ und $\theta'$ die Winkel der Elemente $\mathrm ds,\mathrm ds'$ mit $r$, letztere Linie bei beiden in gleicher Richtung genommen, endlich $\omega$ den Winkel der beiden Ebenen durch $r$ und $\mathrm ds$ einerseits, und $r$ und $\mathrm ds'$ andererseits. Aus seinen Versuchen hat \textsc{Ampère} geschlossen, dass $n=-2$, $k=-\frac{1}{2}$ gesetzt werden müsse. Die gegenseitige Anziehung wird also durch
\[
\frac{ii'(\sin\theta\sin\theta'\cos\omega-\frac{1}{2}\cos\theta\cos\theta')\mathrm ds\,.\,\mathrm ds'}{rr}
\]
gemessen, und ein negativer Werth dieses Ausdrucks bedeutet eine Abstossung.

2.\quad Wir bezeichnen noch durch $a,a'$ die ganzen Stromlängen, durch $\rho$ die Quadratwurzel aus $r$, durch $x,y,z$ die Coordinaten eines beliebigen Punkts in $s$, durch $x',y',z'$ die Coordinaten eines beliebigen Punkts in $s'$, durch $\varepsilon$ den
\SourceLeaf{613}Winkel, welchen zwei Stromelemente $\mathrm ds,\mathrm ds'$ mit einander machen. Partielle Differentiationen in Beziehung auf $s$ und $s'$ sollen durch die Charakteristiken $\mathrm d,\mathrm d'$ unterschieden werden; eben so partielle Integrationen durch die Zeichen $\int,\int'$. Wir haben
\[
\begin{gathered}
\mathrm dr=2\rho\,\mathrm d\rho=\cos\theta\,.\,\mathrm ds,\qquad \mathrm d'r=2\rho\,\mathrm d'\rho=-\cos\theta'\,.\,\mathrm ds'\\
\rho^4=(x'-x)^2+(y'-y)^2+(z'-z)^2\\
2\rho^3\mathrm d\rho=-(x'-x)\mathrm dx-(y'-y)\mathrm dy-(z'-z)\mathrm dz\\
\begin{aligned}
6\rho\rho\,\mathrm d\rho\,.\,\mathrm d'\rho+2\rho^3\mathrm d\mathrm d'\rho
&=-\mathrm dx\,.\,\mathrm d'x'-\mathrm dy\,.\,\mathrm d'y'-\mathrm dz\,.\,\mathrm d'z'\\
&=-\cos\varepsilon\,.\,\mathrm ds\,.\,\mathrm ds'\\
2\rho^3\mathrm d\mathrm d'\rho&=(-\cos\varepsilon+\tfrac{3}{2}\cos\theta\,.\,\cos\theta')\mathrm ds\,.\,\mathrm ds'\\
&=-(\sin\theta\sin\theta'\,.\,\cos\omega-\tfrac{1}{2}\cos\theta\,.\,\cos\theta')\mathrm ds\,.\,\mathrm ds'
\end{aligned}
\end{gathered}
\]
Der obige \textsc{Ampère}sche Ausdruck verwandelt sich also in
\[
-\frac{2ii'\mathrm d\mathrm d'\rho}{\rho}
\]

3.\quad Durch die Charakteristik $\delta$ bezeichnen wir die unendlich kleinen Variationen der Grösse, welcher sie vorgesetzt ist, in so fern solche von unendlich kleinen virtuellen Ortsänderungen der Punkte der Reophoren $s,s'$ abhängen. Virtuelle Ortsänderungen sind alle willkürlich gedachte, die mit den Bedingungen verträglich sind, die die Natur der Reophoren und ihre äussern Verhältnisse mit sich bringen.

4.\quad Man hat die ganze Wirkung der Ströme auf einander als bekannt anzusehen, wenn man andere Kräfte, die auf einzelne Punkte derselben in endlicher oder unendlicher Anzahl wirken, angeben kann, die ihnen aequivaliren, d.\ i.\ deren entgegengesetzte jenen das Gleichgewicht halten. Es sei $W$ das Aggregat der letztern Kräfte in ihre virtuellen Bewegungen multiplicirt. Es wird dann nach dem Princip der virtuellen Bewegungen
\[
W+\int\int'\delta r\,.\,\frac{2ii'\mathrm d\mathrm d'\rho}{\rho}=W+4ii'\int\int'\mathrm d\mathrm d'\rho\,.\,\delta\rho
\]
$=0$ sein müssen, oder wenigstens nicht positiv werden können, für jedes System von virtuellen Bewegungen der Reophoren, welches mit den Statt findenden Bedingungen verträglich ist. Für sich allein hingegen halten die Stromkräfte die Reophoren im Gleichgewicht, wenn $\int\int'\delta\rho\frac{\mathrm d\mathrm d'\rho}{\rho}$ für alle virtuelle Bewegungen $=0$ oder negativ ist. Die Integrationen sind hier von $s=0$ bis $s=a$, und von $s'=0$ bis $s'=a'$ auszuführen.

\SourceLeaf{614}5.\quad Um die Natur dieses Integrals kennen zu lernen, entwickeln wir die Variation von $\int\int'\mathrm d\rho\,.\,\mathrm d'\rho$. Wir haben
\[
\begin{aligned}
\delta\int\int'\mathrm d\rho\,.\,\mathrm d'\rho&=\int\int'\delta(\mathrm d\rho\,.\,\mathrm d'\rho)\\
&=\int\int'\delta\mathrm d\rho\,.\,\mathrm d'\rho+\int\int'\delta\mathrm d'\rho\,.\,\mathrm d\rho
\end{aligned}
\]
Nun aber ist
\[
\mathrm d\int'\mathrm d'\rho\delta\rho=\int'\mathrm d\delta\rho\,.\,\mathrm d'\rho+\int'\delta\rho\,.\,\mathrm d\mathrm d'\rho
\]
oder wenn man von $s=0$ bis $s=a$ integrirt und die Werthe von $\int'\mathrm d'\rho\,.\,\delta\rho$ für $s=0$ und $s=a$ durch $F',G'$,
\[
-F'+G'=\int\int'\mathrm d\delta\rho\,.\,\mathrm d'\rho+\int\int'\delta\rho\,.\,\mathrm d\mathrm d'\rho
\]
und eben so wenn man die Werthe von $\int\mathrm d\rho\,.\,\delta\rho$ für $s'=0$, und $s'=a'$ durch $F,G$ bezeichnet
\[
-F+G=\int\int'\mathrm d'\delta\rho\,.\,\mathrm d\rho+\int\int'\delta\rho\,.\,\mathrm d\mathrm d'\rho
\]
Folglich
\[
\begin{aligned}
-F-F'+G+G'&=\int\int'\mathrm d\delta\rho\,.\,\mathrm d'\rho+\int\int'\mathrm d'\delta\rho\,.\,\mathrm d\rho\\
&\qquad+2\int\int'\delta\rho\,.\,\mathrm d\mathrm d'\rho\\
&=\delta\int\int'\mathrm d\rho\,.\,\mathrm d'\rho+2\int\int'\delta\rho\,.\,\mathrm d\mathrm d'\rho
\end{aligned}
\]

Es ist also das virtuelle Moment der gegenseitigen Einwirkung der Stromstücke $s,s'$ auf einander
\[
\begin{aligned}
V=4ii'\int\int'\mathrm d\mathrm d'\rho\,.\,\delta\rho&=-2ii'\delta\int\int'\mathrm d\rho\,.\,\mathrm d'\rho\\
&\qquad+2ii'(G+G'-F-F')
\end{aligned}
\]

6.\quad Eine stromerzeugende oder electromotorische Kraft übt ein Strom nur aus, indem er entsteht oder indem er sich bewegt. Die electromotorische Kraft eines Stromelements $i\,\mathrm ds$ wirkt in jedem Punkt mit einer Stärke, welche der Entfernung $r$ verkehrt, hingegen dem auf diese Linie projicirten Stromelement direct proportional ist, und in der Richtung der Linie $r$ selbst, aber stets im entgegengesetzten Sinn. Man schliesst hieraus leicht, dass das virtuelle Moment der electromotorischen Kraft des Elements $i\,\mathrm ds$ durch
\[
+\frac{i\,\mathrm ds}{r}\,.\,\frac{\mathrm dr}{\mathrm ds}\,.\,\delta r
\]
ausgedrückt werden kann oder durch
\SourceLeaf{615}\[
4i\,\mathrm d\rho\,.\,\delta\rho
\]

In dem Rheophorelement $\mathrm ds'$ ist also die electromotorische Kraft des Stromelements $i\,\mathrm ds$
\[
=4i\,\mathrm d\rho\,.\,\frac{\mathrm d\rho}{\mathrm ds'}\,.\,\mathrm ds'=4i\,\mathrm d\rho\,.\,\mathrm d'\rho
\]

Das doppelte Integral $4i\int\int'\mathrm d\rho\,.\,\mathrm d'\rho$ ist also die ganze electromotorische Kraft in dem Rheophorstück $s'=0$ bis $s'=a'$, welche durch das Stromstück $is$, von $s=0$ bis $s=a$ ausgeübt wird. Wir bezeichnen diese mit $A$. Ferner ist das virtuelle Moment der electromotorischen Kraft, welche dasselbe Stromstück in einem gegebenen Punkte ausübt
\[
=4i\int\mathrm d\rho\,.\,\delta\rho\qquad\text{von }s=0\text{ bis }s=a
\]
ist diese, in dem Anfang des Rheophorstücks $s'$, $=B$, an dessen Ende $=C$, so ist
\[
B=4iF,\qquad C=4iG
\]
Bedeuten ebenso $B',C'$ die virtuellen Momente der electromotorischen Kraft, welche ein Stromstück $i's'$ von $s'=0$ bis $s'=a'$ in den Punkten Anfang und Ende von $s$ ausübt, so ist $B'=4i'F'$, $C'=4i'G'$.

Wir haben folglich
\[
V=-\tfrac{1}{2}i'\delta A-\tfrac{1}{2}i'B+\tfrac{1}{2}i'C-\tfrac{1}{2}iB'+\tfrac{1}{2}iC'
\]

\begin{center}[7.]\par\medskip\textit{Das Inductionsgesetz.}\par\medskip
{\small (Gefunden 1835. Januar 23. Morgens $7^{\mathrm u}$ v.\ d.\ Aufst.)}
\end{center}
I.\quad Die Stromerzeugende Kraft, welche in einem Punkte $P$ hervorgebracht wird durch ein Rheophorelement $\gamma$, dessen Entfernung von $P$, $=r$, ist während des Zeitelements $\mathrm dt$ die Differenz der beiden Werthe von $\frac{\gamma}{r}$, welche den Augenblicken $t$ und $t+\mathrm dt$ entsprechen, durch $\mathrm dt$ dividirt, wo $\gamma$ nach Grösse und Richtung zu berücksichtigen ist, was kurz und verständlich durch
\[
-\frac{\mathrm d\dfrac{\gamma}{r}}{\mathrm dt}
\]
ausgedrückt werden kann.

\SourceLeaf{616}II.\quad Die Stärke eines erzeugten Stroms ist
\[
=\frac{\int p\,\mathrm ds}{\theta}
\]
wo $p$ die Stromerzeugende Kraft in jedem Element $\mathrm ds$ des Rheophors, $\theta$ der ganze Widerstand.

\begin{center}[8.]\end{center}
Es seien $s,s'$ zwei geschlossene Rheophoren, $r$ die gegenseitige Distanz zweier Punkte in $s$ und $s'$, $r=\rho\rho$, $\theta$ der ganze Widerstand in $s'$.

Folgendes sind die beiden Grundgesetze:

I.\quad Sind in $s$ und $s'$ galvanische Ströme mit den Intensitäten $\varepsilon,\varepsilon'$, die als positiv betrachtet werden, wenn sie die Rheophoren in dem Sinn durchlaufen, in welchem deren Elemente $\mathrm ds,\mathrm ds'$ gewählt werden, so ist die abstossende Kraft der Elemente
\[
=+\frac{\varepsilon\varepsilon'}{\rho}\,.\,\frac{\mathrm d\mathrm d\rho}{\mathrm ds\,.\,\mathrm ds'}\,.\,\mathrm ds\,.\,\mathrm ds'
\]
oder wenn man durch $\mathrm d,\mathrm d'$ die partiellen auf beide Ströme sich beziehenden Differentiationen bezeichnet
\[
=+\frac{\varepsilon\varepsilon'}{\rho}\,.\,\mathrm d\mathrm d'\rho
\]
Diese Kraft wirkt in der Richtung der geraden Linie $r$.

\vspace{3mm}
II.\quad Entsteht während der sehr kleinen Zeit $\delta t$ der Strom in $s$, so ist damit eine oben bemerkte Stromerzeugende Kraft in jedem Punkte begleitet; vom Element $\mathrm ds'$ ist das Maass derselben
\[
=-\frac{\varepsilon\,\mathrm ds\,.\,\mathrm ds'}{\delta t\,.\,r}\cos u
\]
wenn $u$ die Neigung der Richtungen $\mathrm ds,\mathrm ds'$ gegen einander bezeichnet.

Bezeichnet man durch $z$ die Projection von $r$ auf die Richtung von $\mathrm ds'$, so ist $\mathrm ds\,.\,\cos u=\mathrm dz$, also jene Formel
\[
=-\frac{\varepsilon\,\mathrm dz}{\delta t\,.\,r}\,.\,\mathrm ds'
\]
oder die ganze aus $is$ in $\mathrm ds'$ erregte Stromerzeugende Kraft
\SourceLeaf{617}\[
=-\frac{\varepsilon\,.\,\mathrm ds'}{\delta t}\int\frac{\mathrm dz}{r}
\]

Da $\frac{\mathrm dz}{r}-\frac{z\,\mathrm dr}{rr}$ ein vollständiges Differential, mithin dessen Integral durch den geschlossenen Rheophor $s$ ausgedehnt $=0$ ist, so ist obiges Integral auch
\[
=-\frac{\varepsilon\,\mathrm ds'}{\delta t}\int\frac{z\,\mathrm dr}{rr}
\]
oder da $-\frac{z}{r}\,.\,\mathrm ds'=\mathrm d'r$
\[
=+\frac{\varepsilon}{\delta t}\int\frac{\mathrm dr\,.\,\mathrm d'r}{r}=+\frac{4\varepsilon}{\delta t}\int\mathrm d\rho\,.\,\mathrm d'\rho
\]
oder die ganze Stromerzeugende Kraft $=\frac{4\varepsilon}{\delta t}\int\int'\mathrm d\rho\,.\,\mathrm d'\rho$ folglich hat der in $s'$ während der Zeit $\delta t$ Statt findende Strom die Intensität
\[
\frac{4\varepsilon}{\theta\delta t}\,.\,\int\int'\mathrm d\rho\,.\,\mathrm d'\rho
\]
wofür man auch offenbar
\[
-\frac{4\varepsilon}{\theta\delta t}\,.\,\int\int'\rho\,\mathrm d\mathrm d'\rho
\]
schreiben kann. Es ist nemlich $\int\,.\,\int'\mathrm d\rho\,.\,\mathrm d'\rho=\int\rho\,\mathrm d\rho-\int\int'\rho\,\mathrm d\mathrm d'\rho$ und $\int\rho\,\mathrm d\rho=0$ indem es durch die ganze Stromlinie $s$ ausgedehnt wird.

\begin{center}[9.]\par\medskip\textit{Induction durch Bewegung.}\end{center}
I.\quad In jedem Punkte des Raumes, dessen Coordinaten $x,y,z$, bezeichne $V$ den körperlichen Winkel, welchen ein Strom $S'$ in jenem Punkte umspannt.

$V=\text{Const.}$ bestimmt daher eine Fläche, deren tangirende Ebene und Normale dasselbe sind, was \textsc{Ampère} Plan directeur. und Directrice nennt.

II.\quad In jedem bewegten körperlichen Molecule $\mu$, dessen partielle Geschwin\-digkeiten $\frac{\mathrm dx}{\mathrm dt},\frac{\mathrm dy}{\mathrm dt},\frac{\mathrm dz}{\mathrm dt}$ sind, findet eine electrodynamische \textit{Kraft} Statt, deren partielle Zerlegungen $\xi,\eta,\zeta$ sein mögen. Man hat dann
\[
\begin{aligned}
\xi&=\left(\frac{\mathrm dV}{\mathrm dy}\,.\,\frac{\mathrm dz}{\mathrm dt}-\frac{\mathrm dV}{\mathrm dz}\,.\,\frac{\mathrm dy}{\mathrm dt}\right)\mu\\[4pt]
\eta&=\left(\frac{\mathrm dV}{\mathrm dz}\,.\,\frac{\mathrm dx}{\mathrm dt}-\frac{\mathrm dV}{\mathrm dx}\,.\,\frac{\mathrm dz}{\mathrm dt}\right)\mu\\[4pt]
\zeta&=\left(\frac{\mathrm dV}{\mathrm dx}\,.\,\frac{\mathrm dy}{\mathrm dt}-\frac{\mathrm dV}{\mathrm dy}\,.\,\frac{\mathrm dx}{\mathrm dt}\right)\mu
\end{aligned}
\]

\SourceLeaf{618}III.\quad Geht hingegen durch jenen Punkt ein Element eines Stromkörpers $\mathrm ds$, so wird solcher von $S$ sollicitirt, und sind die partiellen Kräfte $\xi,\eta,\zeta$, so ist, $i$ Intensität des Stroms,
\[
\begin{aligned}
\xi&=\left(\frac{\mathrm dV}{\mathrm dy}\,.\,\frac{\mathrm dz}{\mathrm ds}-\frac{\mathrm dV}{\mathrm dz}\,.\,\frac{\mathrm dy}{\mathrm ds}\right)i\,\mathrm ds\\
&\text{etc.}
\end{aligned}
\]

Es ist übrigens
\[
\begin{aligned}
V&=\int\frac{z'(x'\mathrm dy'-y'\mathrm dx')}{r'(x'x'+y'y')}=\int\frac{x'(y'\mathrm dz'-z'\mathrm dy')}{r'(y'y'+z'z')}\\
&=\int\frac{y'(z'\mathrm dx'-x'\mathrm dz')}{r'(z'z'+x'x')}
\end{aligned}
\]
wenn $x',y',z'$ sich auf den \textit{wirkenden} Strom $S'$ beziehen, woraus
\[
\frac{\mathrm dV}{\mathrm dz}=\int\frac{x'\mathrm dy'-y'\mathrm dx'}{r'^3}
\]
welches \textsc{Ampères} Ausdruck ist. Es ist indefinit
\[
\int\left\{\frac{z(x\mathrm dy-y\mathrm dx)}{r(xx+yy)}-\frac{y(z\mathrm dx-x\mathrm dz)}{r(xx+zz)}\right\}=\text{Arc.}\,\operatorname{tg}\frac{yz}{xr}
\]
am einfachsten bewiesen indem man es in die Form setzt
\[
\frac{-yzrr\,\mathrm dx-xyzx\,\mathrm dx+xzrr\,\mathrm dy-xyzy\,\mathrm dy+xyrr\,\mathrm dz-xyzz\,\mathrm dz}{r(xx+yy)(xx+zz)}
\]

\vspace{4mm}
Die ganze, von der \textit{Entstehung eines Stroms} herrührende Stromerzeugende Kraft in jedem Punkte des Raums, z.\ B.\ in dem Punkte, dessen Coordinaten alle $=0$, wird in drei partielle Kräfte zerlegt, nemlich
\[
\begin{aligned}
X&=\int\frac{\mathrm dx'}{r}&\quad\text{also }\frac{\mathrm dV}{\mathrm dx}&=\frac{\mathrm dZ}{\mathrm dy}-\frac{\mathrm dY}{\mathrm dz}\\[4pt]
Y&=\int\frac{\mathrm dy'}{r}&\frac{\mathrm dV}{\mathrm dy}&=\frac{\mathrm dX}{\mathrm dz}-\frac{\mathrm dZ}{\mathrm dx}\\[4pt]
Z&=\int\frac{\mathrm dz'}{r}&\frac{\mathrm dV}{\mathrm dz}&=\frac{\mathrm dY}{\mathrm dx}-\frac{\mathrm dX}{\mathrm dy}
\end{aligned}
\]

(Februar 4.) [Späterer Zusatz:] (1836 April 7.)

(Für plane Curve ist $z'$ constant also $Z=0$. Es sei
\[
\int r\frac{(x'-x)\mathrm dy'-(y'-y)\mathrm dx'}{(x'-x)^2+(y'-y)^2}=U
\]
\[
U=\int r\,\mathrm d'\lambda=(z'-z)\int\frac{\mathrm d'\lambda}{\sin\beta}\quad\text{wenn}\quad z'-z=r\sin\beta,\quad\frac{y'-y}{x'-x}=\operatorname{tg}\lambda
\]
\SourceLeaf{619}dann erhält man
\[
\begin{aligned}
X&=\frac{\mathrm dU}{\mathrm dy}\\[4pt]
Y&=-\frac{\mathrm dU}{\mathrm dx}
\end{aligned}
\]

Die Richtung der Kraft, deren Componenten $X,Y,Z$, fällt also immer in die Fläche, wofür $U=\text{const.}$ und zugleich in das Planum, wofür $z$ constant. Diese Linie kehrt also in sich selbst zurück.)

Man hat
\[
\begin{aligned}
\xi&=\frac{\mathrm dV}{\mathrm dy}\,.\,\mathrm dz-\frac{\mathrm dV}{\mathrm dz}\,.\,\mathrm dy\\[4pt]
&=\int'\frac{\begin{gathered}((z'-z)\mathrm dx'-(x'-x)\mathrm dz')\mathrm dz\\-((x'-x)\mathrm dy'-(y'-y)\mathrm dx')\mathrm dy\end{gathered}}{r^3}\\[4pt]
&=\int'\left\{\begin{gathered}\frac{\mathrm dx'[(x'-x)\mathrm dx+(y'-y)\mathrm dy+(z'-z)\mathrm dz]}{r^3}\\-\frac{(x'-x)(\mathrm dx\,\mathrm dx'+\mathrm dy\,\mathrm dy'+\mathrm dz\,\mathrm dz')}{r^3}\end{gathered}\right\}
\end{aligned}
\]
also
\[
\begin{aligned}
\xi\delta x+\eta\delta y+\zeta\delta z&=-\int'\frac{\mathrm dr}{rr}(\mathrm dx'\,.\,\delta x+\mathrm dy'\,.\,\delta y+\mathrm dz'\,.\,\delta z)\\
&\qquad+\int'\frac{\delta r}{rr}(\mathrm dx'\,.\,\mathrm dx+\mathrm dy'\,.\,\mathrm dy+\mathrm dz'\,.\,\mathrm dz)\\
&=-\int'\delta\,.\,\frac{\mathrm dx\,.\,\mathrm dx'+\mathrm dy\,.\,\mathrm dy'+\mathrm dz\,.\,\mathrm dz'}{r}\\
&\qquad+\int'\left(\mathrm dx'\,.\,\frac{\delta\mathrm dx}{r}+\mathrm dy'\,.\,\frac{\delta\mathrm dy}{r}+\mathrm dz'\,.\,\frac{\delta\mathrm dz}{r}\right)\\
&\qquad-\int'\left(\mathrm dx'\,.\,\frac{\delta x\,.\,\mathrm dr}{rr}+\mathrm dy'\,.\,\frac{\delta y\,.\,\mathrm dr}{rr}+\mathrm dz'\,.\,\frac{\delta z\,.\,\mathrm dr}{rr}\right)
\end{aligned}
\]
die beiden letzten Theile werden
\[
\int'\mathrm dx'\,.\,\mathrm d\frac{\delta x}{r}+\mathrm dy'\,.\,\mathrm d\frac{\delta y}{r}+\mathrm dz'\,.\,\mathrm d\frac{\delta z}{r}
\]
welches durch ganz $S$ integrirt verschwindet. Man hat also
\[
\int\xi\delta x+\eta\delta y+\zeta\,\mathrm dz=-\delta\int\int'\frac{\mathrm dx\,.\,\mathrm dx'+\mathrm dy\,.\,\mathrm dy'+\mathrm dz\,.\,\mathrm dz'}{r}
\]

Kürzer wird der Beweis so geführt. Man hat
\[
\begin{aligned}
\text{1)}\qquad\delta\int\int\rho\,\mathrm d\mathrm d'\rho&=\int\int\delta\rho\,.\,\mathrm d\mathrm d'\rho+\int\int\rho\delta\mathrm d\mathrm d'\rho\\[4pt]
\text{2)}\qquad\int\int\rho\,\mathrm d'\mathrm d\delta\rho+\int\int\mathrm d'\rho\,.\,\mathrm d\delta\rho&=\int\int\mathrm d'(\rho\,\mathrm d\delta\rho)=0\\[4pt]
\text{3)}\qquad0=\int\int\mathrm d(\delta\rho\,.\,\mathrm d'\rho)&=\int\int\mathrm d'\rho\,.\,\mathrm d\delta\rho+\int\int\mathrm d\mathrm d'\rho\,.\,\delta\rho
\end{aligned}
\]
\SourceLeaf{620}also durch Addition
\[
\delta\int\int\rho\,\mathrm d\mathrm d'\rho=2\int\int\delta\rho\,.\,\mathrm d\mathrm d'\rho=\int\int\delta r\,.\,\frac{\mathrm d\mathrm d'\rho}{\rho}
\]

Das unter dem Variationszeichen stehende Doppel-Integral kann auf verschiedene Arten ausgedrückt werden
\[
\begin{aligned}
\int\int\rho\,\mathrm d\mathrm d'\rho&=-\int\int\mathrm d\rho\,.\,\mathrm d'\rho\\
&=\int\int\frac{1}{4r}\cos\theta\,.\,\cos\theta'\,.\,\mathrm ds\,.\,\mathrm ds'\\
&=\int\int\frac{1}{4r}(\cos\theta\,.\,\cos\theta'+\sin\theta\sin\theta'\cos\omega)\mathrm ds\,.\,\mathrm ds'\\
&=\frac{1}{m}\,.\,\frac{1}{2-m}\int\int\rho^{2-m}\mathrm d\mathrm d'\rho^m\\
&=-\frac{1}{mm}\int\int\rho^{2-2m}\mathrm d\rho^m\,.\,\mathrm d'\rho^m
\end{aligned}
\]

\begin{center}[10.]\par\medskip\textit{Einfachste Ausdrücke für die Wirkungen galvanischer Ströme.}\end{center}
Die Fundamentalebene geht durch das wirkende Stromelement $AB$ und den Punkt auf welchen gewirkt wird $C$.

Die complexen Grössen, welche die Plätze $B,C$ relativ gegen $A$ bezeichnen, seien $\beta,\gamma$; ferner sei $r$ der Modul von $\beta$. Endlich, falls auch in $C$ ein Strom in dessen Element $CD$ bereits vorhanden, sei $\gamma+\delta+i'\zeta$ die complexe Grösse, die den Platz von $D$ gegen $A$ bezeichnet. Man hat dann

I.\quad Wenn in $C$ ein Strom ist, für die Kraft, welche dessen materieller Träger durch $AB$ erleidet
\[
\frac{\delta}{r}\quad\mathrm{Im.}\quad\frac{\beta}{\gamma}
\]

II.\quad Wenn in $C$ kein Strom ist, aber eine Bewegung in $C$ Statt findet die durch $\varepsilon$ in dem durch $BC$ gehenden Planum bezeichnet wird, die electromotorische Kraft
\[
\frac{\beta}{r}\quad\mathrm R\quad\frac{\varepsilon}{\gamma}
\]
oder in übersichtlichern Zeichen
\SourceLeaf{621}\[
\begin{gathered}
G\quad\text{wirkendes Stromelement}\\[4pt]
\left.\begin{gathered}g\\m\end{gathered}\right\}\quad
\left.\begin{gathered}\text{vorhandenes Stromelement}\\\text{vorhandene Bewegung}\end{gathered}\right\}\quad
\begin{gathered}\text{in dem Punkte auf}\\\text{welchen gewirkt wird}\end{gathered}\\[4pt]
\left.\begin{gathered}\gamma\\\mu\end{gathered}\right\}\quad
\text{Kraft zur Erregung}\Bigg\}\quad
\begin{gathered}\text{eines Stroms}\\\text{einer Bewegung}\end{gathered}\\[4pt]
r\quad\text{Entfernung als Modul der complexen Grösse }l
\end{gathered}
\]
\[
\begin{aligned}
\text{1)}\qquad r\mu&=g\,.\,\mathrm{J.}\,\frac{G}{l}\\[4pt]
\text{2)}\qquad r\gamma&=G\,.\,\mathrm{R.}\,\frac{m}{l}
\end{aligned}
\]

\begin{center}[11.]\par\medskip\textit{Geradlinige Polygone.}\end{center}
Der Punkt auf welchen gewirkt wird sei der Nullpunkt, dann ist
\[
\text{I. für}\qquad X=\int\frac{\mathrm dx}{r}
\]
der Betrag aus der ersten Seite $PP'$
\[
\frac{x'-x}{r}\log\frac{\operatorname{cotg}\tfrac{1}{2}\theta'}{\operatorname{cotg}\tfrac{1}{2}\theta}
\]
wenn $\theta,\theta'$ die Winkel zwischen $PP'$ und $0P,0P'$ sind, $PP'$ in gleicher Richtung verstanden. Die Grösse unter der Characteristik log.\ ist
\[
\begin{aligned}
&=\frac{r'+\dfrac{(x'-x)x'+(y'-y)y'+(z'-z)z'}{PP'}}{r+\dfrac{(x'-x)x+(y'-y)y+(z'-z)z}{PP'}}\\[6pt]
&=\frac{PP'\,.\,r'+r'r'-(r',PP')}{PP'\,.\,r-rr+(r,PP')}
\end{aligned}
\]

II.\quad Für $V$ der Betrag aus dem Winkel an $P'$, der Unterschied des Winkels zwischen den Ebenen $0PP',0P'P''$ von $180^0$. Der Flächeninhalt eines sphärischen Dreiecks, dessen Seiten $a,b,c$, $=\omega$ gesetzt ist
\[
\sin\tfrac{1}{2}\omega=\frac{6\text{ Pyramide }0PP'P''}{4rr'r'\cos\tfrac{1}{2}a\,.\,\cos\tfrac{1}{2}b\,.\,\cos\tfrac{1}{2}c}
\]
%
\SourceLeaf{622}
\begin{center}[12.]\end{center}
\noindent$g$\quad Intensität eines galvanischen Stroms\par
\noindent$\mu$\quad Dichtigkeit des Magnetismus auf einer durch den Rheophor begrenzten Fläche\par
\noindent$\rho$\quad Abstand dieser Fläche von einer zweiten negativ magnetisirten
\[
\text{1.}\qquad g=\mu\rho
\]

2.\quad Wirkung eines electrischen Elements auf ein anderes, relativ gegen welches der Platz des erstern durch die complexe Grösse $u$ für die Zeit $t$ bestimmt wird, Entfernung $=r$
\[
-\frac{u}{r^3}-\frac{\alpha}{ur}\left(\frac{\mathrm du}{\mathrm dt}\right)^2-\frac{\beta}{r}\frac{\mathrm d\mathrm du}{\mathrm dt^2}
\]

3.\quad Gegenseitige Wirkung zwischen einem electrischen und magnetischen Elemente unter relativer Geschwindigkeit $v$
\[
\frac{\gamma v}{rr}
\]

4.\quad In einer galvanischen Strömung von der Intensität $g$, schiebt sich in der Zeit $t$ durch jeden Querschnitt die positive Electricität $\varepsilon gt$ nach der einen, die negative $-\varepsilon gt$ nach der andern Richtung.

5.\quad Es handelt sich darum die Relationen zwischen $\alpha,\beta,\gamma,\varepsilon$ zu bestimmen, $\gamma=2\beta\varepsilon$ aus der Induction bei Entstehung eines Stromes während der Zeit $\theta$ wobei die Kraft, so lange die Entstehung dauert —
\[
\begin{gathered}
=\frac{\gamma\pi hhg}{\theta RR}=\frac{2\beta\pi hh\varepsilon g}{\theta RR}\quad\text{wird}\\[6pt]
\gamma=4\alpha\varepsilon,\qquad\frac{\gamma\pi hhgv}{R^3}=\frac{4\alpha\pi hh\varepsilon gv}{R^3}\\[6pt]
2\gamma\varepsilon=1,\qquad\alpha=\frac{1}{8\varepsilon\varepsilon}=\tfrac{1}{2}\gamma\gamma,\qquad\beta=\frac{1}{4\varepsilon\varepsilon}=\gamma\gamma
\end{gathered}
\]

\begin{center}[13.]\par\medskip\textit{Grundgesetz für alle Wechselwirkungen galvanischer Ströme.}\par\smallskip(Gefunden im Juli 1835.)\end{center}
Zwei Elemente von Electricität in gegenseitiger Bewegung ziehen einander an, oder stossen einander ab, nicht eben so als wenn sie in gegenseitiger Ruhe sind.
\SourceLeaf{623}\[
\begin{gathered}
\begin{aligned}
e,x,y,z&\qquad\text{Element und Coordinaten}\\
e',x',y',z'&
\end{aligned}\\[4pt]
(x'-x)^2+(y'-y)^2+(z'-z)^2=rr
\end{gathered}
\]
Gegenseitige Wirkung (Abstossung)
\[
=\frac{ee'}{rr}\left\{1+k\left(\begin{gathered}
\left(\frac{\mathrm d(x'-x)}{\mathrm dt}\right)^2+\left(\frac{\mathrm d(y'-y)}{\mathrm dt}\right)^2\\
+\left(\frac{\mathrm d(z'-z)}{\mathrm dt}\right)^2-\tfrac{3}{2}\left(\frac{\mathrm dr}{\mathrm dt}\right)^2
\end{gathered}\right)\right\}
\]
wo $\BareRoot{\frac{1}{k}}$ eine bestimmte Geschwindigkeit vorstellt.

\begin{center}[14.]\end{center}
Auf \textit{andere} Weise stellt sich das \textit{Grundgesetz} folgendermaassen dar.

Es seien $P$ und $P'$ Punkte in zwei Strömen; $x,y,z$ und $x',y',z'$ die Coordinaten dieser Punkte, $r$ ihre Distanz; $\mathrm ds,\mathrm ds'$ zwei bei jenen Punkten anfangende Stromelemente.
\[
\begin{array}{rllll}
u&\text{Winkel}&\text{zwischen}&\mathrm ds\text{ und }\mathrm ds'\\
q&\text{-}&\text{-}&\mathrm ds\text{ und }PP'\\
q'&\text{-}&\text{-}&\mathrm ds'\text{ und }P'P
\end{array}
\]

Mit Weglassung der von der Intensität der Ströme abhangenden Factoren, üben die Elemente $\mathrm ds,\mathrm ds'$ eine gegenseitige Anziehung auf einander aus, die durch
\[
\frac{\mathrm ds\,.\,\mathrm ds'\,.\,(\cos u+\tfrac{3}{2}\cos q\,.\,\cos q')}{rr}
\]
gemessen werden kann.

Setzen wir $\mathrm dx=\mathrm dy=0$, so ist diese Kraft
\[
=\frac{\mathrm ds\,.\,\mathrm dz'}{rr}-\tfrac{3}{2}\,.\,\frac{z'-z}{r^3}\mathrm ds\,.\,\mathrm ds'\,.\,\left(\frac{\mathrm dr}{\mathrm ds'}\right)
\]
oder die partiellen Kräfte, welche $\mathrm ds$ parallel mit den Coordinatenaxen sollicitiren
\[
\begin{gathered}
\mathrm ds\,.\,\left\{\frac{(x'-x)\mathrm dz'}{r^3}-\frac{3(x'-x)(z'-z)\mathrm d'r}{2r^4}\right\}\\[4pt]
\mathrm ds\,.\,\left\{\frac{(y'-y)\mathrm dz'}{r^3}-\frac{3(y'-y)(z'-z)\mathrm d'r}{2r^4}\right\}\\[4pt]
\mathrm ds\,.\,\left\{\frac{(z'-z)\mathrm dz'}{r^3}-\frac{3(z'-z)(z'-z)\mathrm d'r}{2r^4}\right\}
\end{gathered}
\]
\SourceLeaf{624}oder, wenn man die Kräfte
\[
\begin{gathered}
-\mathrm ds\,.\,\mathrm d'\frac{(x'-x)(z'-z)}{2r^3}\\[4pt]
-\mathrm ds\,.\,\mathrm d'\frac{(y'-y)(z'-z)}{2r^3}\\[4pt]
-\mathrm ds\,.\,\mathrm d'\frac{(z'-z)(z'-z)}{2r^3}
\end{gathered}
\]
hinzusetzt, was, in sofern $\mathrm ds'$ Element eines geschlossenen Stroms ist, erlaubt ist
\[
\begin{gathered}
\frac{\mathrm ds}{2r^3}((x'-x)\mathrm dz'-(z'-z)\mathrm dx')\\[4pt]
\frac{\mathrm ds}{2r^3}((y'-y)\mathrm dz'-(z'-z)\mathrm dy')\\[4pt]
\frac{\mathrm ds}{2r^3}((z'-z)\mathrm dz'-(z'-z)\mathrm dz')
\end{gathered}
\]
Die letzte offenbar $=0$. Diesen Kräften aequivaliren aber offenbar folgende, insofern auf $\mathrm ds$ gewirkt wird
\[
\begin{aligned}
\text{1. In der Richtung }PP'\; .\;.\;.\;.\;.\quad&\frac{\mathrm ds\,.\,\mathrm dz'}{2rr}=\frac{\mathrm ds\,.\,\mathrm ds'}{2rr}\cos u\\[4pt]
\text{2. in der Richtung parallel mit }\mathrm ds'\; .\;.\;.\;.\;.\quad&-\frac{\mathrm ds\,.\,\mathrm ds'}{2rr}\,.\,\cos q
\end{aligned}
\]
welchen man noch beifügen darf
\[
\text{3. in der Richtung }\mathrm ds\; .\;.\;.\;.\;.\;.\quad+\frac{\mathrm ds\,.\,\mathrm ds'}{2rr}\,.\,\cos q'
\]
wogegen dann auf $\mathrm ds'$ drei diesen genau entgegengesetzte Kräfte wirken werden.

Sind die Coordinaten des wirkenden Stromelements $x,y,z$, die des Elements, auf welches gewirkt wird $0,0,0$; die Richtung und Stärke des ersten und zweiten Elements nach den Coordinaten geschätzt $\xi',\eta',\zeta';\ \xi,\eta,\zeta$, so ist nach \textsc{Ampère} die ganze Kraft anziehend
\[
\frac{\xi\xi'+\eta\eta'+\zeta\zeta'}{rr}-\tfrac{3}{2}\frac{(x\xi+y\eta+z\zeta)(x\xi'+y\eta'+z\zeta')}{r^4}
\]
also die eine partielle Kraft
\[
\begin{aligned}
&\frac{x}{r^3}(\xi'\mathrm dx+\eta'\mathrm dy+\zeta'\mathrm dz)-\frac{3x}{2r^4}(x\xi'+y\eta'+z\zeta')\mathrm dr\\[5pt]
&=\tfrac{1}{2}\xi'\mathrm d\frac{xx}{r^3}+\tfrac{1}{2}\eta'\mathrm d\frac{xy}{r^3}+\tfrac{1}{2}\zeta'\mathrm d\frac{xz}{r^3}\\
&\qquad+\frac{\eta'}{2r^3}(x\mathrm dy-y\mathrm dx)+\frac{\zeta'}{2r^3}(x\mathrm dz-z\mathrm dx)
\end{aligned}
\]
\SourceLeaf{625}oder da man vollständige Differentiale weglassen kann
\[
\frac{\eta'(x\eta-y\xi)+\zeta'(x\zeta-z\xi)}{2r^3}=\frac{x(\eta\eta'+\zeta\zeta')-y\xi\eta'-z\xi\zeta'}{2r^3}
\]
Hier ist es nun erlaubt noch zuzusetzen oder wegzulassen
\[
\frac{x\xi\xi'+y\eta\xi'+z\zeta\xi'}{2r^3}
\]
wodurch die Formel symmetrisch in Beziehung auf beide Elemente wird. Wählen wir das letztere, so haben wir die Kraft
\[
\frac{x(-\xi\xi'+\eta\eta'+\zeta\zeta')-y(\xi\eta'+\eta\xi')-z(\xi\zeta'+\zeta\xi')}{2r^3}
\]
Dies erklärt sich durch eine Kraft, die von den \textit{relativen} Bewegungen $\alpha,\beta,\gamma$ abhangt
\[
=-\frac{x(\alpha\alpha+\beta\beta+\gamma\gamma)-2\alpha(x\alpha+y\beta+z\gamma)}{2r^3}
\]

Hier reichen wir nun mit Einer Zusatzkraft aus, die nach $\mathrm{eb}$ mit der Stärke $\frac{vv}{kk}ee$ wirkt, wenn $\mathrm{ea}$ die Richtung der relativen Bewegung $v$ ist
\[
\mathrm{aeb}=180^0-\mathrm{aeE},\qquad\mathrm{eE}\text{ positiv}
\]
\begin{center}\resizebox{.64\textwidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (890,375);
\begin{pgfinterruptboundingbox}
\draw[line width=2bp] (65,284) -- (618,285);
\draw[line width=2.3bp] (499,360) -- (845,146);
\draw[line width=2.3bp] (822,150) -- (845,146) -- (833,165);
\draw[line width=2.3bp,dash pattern=on 13bp off 8bp] (622,276) -- (749,62);
\draw[line width=2.3bp] (731,78) -- (749,62) -- (746,86);
\draw[fill=white,line width=2bp] (65,284) circle[radius=6bp];
\draw[fill=white,line width=2bp] (618,285) circle[radius=7bp];
\node[inner sep=0pt,outer sep=0pt] at (38,270) {\scalebox{4}{\ensuremath{E}}};
\node[inner sep=0pt,outer sep=0pt] at (622,311) {\scalebox{4}{\ensuremath{e}}};
\node[inner sep=0pt,outer sep=0pt] at (844,130) {\scalebox{4}{\ensuremath{a}}};
\node[inner sep=0pt,outer sep=0pt] at (753,44) {\scalebox{4}{\ensuremath{b}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}\end{center}

Noch einfacher und ganz allgemein wird das Gesetz folgendermaassen ausgedrückt
\begin{center}\resizebox{.64\textwidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (940,370);
\begin{pgfinterruptboundingbox}
\draw[line width=2.5bp] (70,180) -- (500,42);
\draw[line width=2.5bp] (475,42) -- (500,42) -- (480,57);
\draw[line width=2.7bp] (70,180) -- (866,165);
\draw[line width=2.2bp,dash pattern=on 14bp off 9bp] (82,188) -- (504,304);
\draw[line width=2.3bp] (483,289) -- (504,304) -- (478,305);
\draw[fill=white,line width=2.3bp] (70,180) circle[radius=7bp];
\draw[fill=white,line width=1.8bp] (85,184) circle[radius=4.7bp];
\node[inner sep=0pt,outer sep=0pt] at (45,166) {\scalebox{4}{\ensuremath{E}}};
\node[inner sep=0pt,outer sep=0pt] at (493,21) {\scalebox{4}{\ensuremath{A}}};
\node[inner sep=0pt,outer sep=0pt] at (904,172) {\scalebox{4}{\ensuremath{B}}};
\node[inner sep=0pt,outer sep=0pt] at (493,330) {\scalebox{4}{\ensuremath{C}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}\end{center}

Wenn ein electrisches Element $\mathrm E$ durch die Wirkung eines andern nach der Richtung $\mathrm{EA}$ mit der Kraft $p$ sollicitirt wird, insofern beide in gegenseitiger Ruhe sind, so kommt, im Fall einer gegenseitigen Bewegung, deren Rich%
\SourceLeaf{626}%
tung in Beziehung auf $\mathrm E$, die Gerade $\mathrm{EB}$ und Geschwindigkeit $=v$ ist, zu jener Kraft noch eine zweite hinzu, deren
\[
\text{Stärke}\quad=\frac{pvv}{kk},\qquad\text{Richtung}\quad=\mathrm{EC}
\]
wobei $\mathrm{EA,EB,EC}$ in Einem Planum liegen und $\mathrm{EB}$ mitten zwischen $\mathrm{EA}$ und $\mathrm{EC}$.

\begin{center}[15.]\par\medskip\textit{Kugelfläche.}\end{center}
Es seien $x,y,z$ die Coordinaten eines Punktes in einer auf der Kugelfläche liegenden in sich selbst zurückkehrenden Linie. $xx+yy+zz=rr$

Das Integral
\[
\int\frac{z(x\mathrm dy-y\mathrm dx)}{r(xx+yy)}=V
\]
wird durch die Länge der ganzen Linie genommen verstanden.

Jene Linie scheidet die Kugelfläche in zwei oder mehrere Theile $A,B,C$ u.\ s.\ w.

Es wird dann
\[
V=\alpha A+\beta B+\gamma C+\,.\,.
\]
sein, wo die Coefficienten $\alpha,\beta,\gamma,\,.\,.$ folgenden zwei Bedingungen Genüge leisten:

1.\quad Die Coefficienten zweier an einander grenzenden Stücke sind immer um eine Einheit verschieden, und zwar gehört demjenigen Stück der kleinere Coefficient an, welches gegen die Scheidungslinie ebenso liegt, wie der positive Pol der $z$ gegen den grössten Kreis, der vom Pole der $x$ nach dem Pole der $y$ gezogen ist.

2.\quad Die Summe der Coefficienten, welche denjenigen Stücken angehören, in denen die beiden Pole der $z$ liegen, ist $=0$.

Der Beweis ist leicht geführt, indem man vom negativen zum positiven Pole der $z$ eine unendlich grosse Menge von Halbkreisen zieht.

Der Fall, wo einer der beiden Pole in die Linie selbst fiele, ist durch die Natur des Integrals von selbst ausgeschlossen.

\SourceLeaf{627}
\begin{center}[16.]\par\medskip\textit{Electromotorische Kraft, durch Entstehung eines Stromes.}\end{center}
\begin{center}\resizebox{.76\textwidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (1130,250);
\begin{pgfinterruptboundingbox}
\draw[line width=2bp,dash pattern=on 11bp off 8bp] (46,79) -- (46,184);
\draw[line width=2bp,dash pattern=on 12bp off 8bp] (46,184) -- (285,185);
\draw[line width=2.8bp] (285,185) -- (1071,186);
\fill (46,70) circle[radius=4bp];
\node[inner sep=0pt,outer sep=0pt] at (47,39) {\scalebox{4}{\ensuremath{P}}};
\node[inner sep=0pt,outer sep=0pt] at (50,211) {\scalebox{4}{\ensuremath{O}}};
\node[inner sep=0pt,outer sep=0pt] at (285,211) {\scalebox{4}{\ensuremath{A}}};
\node[inner sep=0pt,outer sep=0pt] at (1096,174) {\scalebox{4}{\ensuremath{B}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}\end{center}
Electromotorische Kraft in $P$, vermöge Entstehung des Stromes in $A\, .\, .\, .\, B$
\[
=\log\frac{x'+\BareRoot{(x'x'+yy)}}{x^0+\BareRoot{(x^0x^0+yy)}},\quad\text{wenn}\quad0A=x^0,\quad0B=x',\quad0P=y
\]

Electromotorische Kraft in $P$ vermöge Entstehung eines Stromes durch den Kreis
\begin{center}\resizebox{.36\textwidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (585,510);
\begin{pgfinterruptboundingbox}
\draw[line width=2.5bp] (314,36) .. controls (431.15,36) and (527,131.85) .. (527,249) .. controls (527,366.15) and (431.15,462) .. (314,462) .. controls (196.85,462) and (101,366.15) .. (101,249) .. controls (101,131.85) and (196.85,36) .. (314,36);
\draw[line width=1.9bp,dash pattern=on 10bp off 7bp] (64,250) -- (527,246);
\draw[line width=1.9bp,dash pattern=on 10bp off 7bp] (147,116) -- (319,248);
\fill (64,250) circle[radius=4bp];
\node[inner sep=0pt,outer sep=0pt] at (44,235) {\scalebox{3.7}{\ensuremath{P}}};
\node[inner sep=0pt,outer sep=0pt] at (87,270) {\scalebox{3.7}{\ensuremath{a}}};
\node[inner sep=0pt,outer sep=0pt] at (125,285) {\scalebox{3.7}{\ensuremath{A}}};
\node[inner sep=0pt,outer sep=0pt] at (254,273) {\scalebox{3.7}{\ensuremath{r}}};
\node[inner sep=0pt,outer sep=0pt] at (244,216) {\scalebox{3.7}{\ensuremath{\varphi}}};
\node[inner sep=0pt,outer sep=0pt] at (127,101) {\scalebox{3.7}{\ensuremath{B}}};
\node[inner sep=0pt,outer sep=0pt] at (547,245) {\scalebox{3.7}{\ensuremath{c}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}\end{center}
\[
\begin{aligned}
&\text{1) durch das Stück }AB\,.\,.\text{ proxime }\log\frac{2r\sin\varphi}{a}\\
&\text{2) durch das Stück }BC\text{ proxime }-2-\log\operatorname{tg}\tfrac14\varphi\\
&\text{Zusammen}\quad\log\frac{8r\varphi}{a}-2=\log\frac{8r\varphi}{aee}\\
&\text{Durch den ganzen Kreis}\quad2\log\frac{8r}{aee}
\end{aligned}
\]

\begin{center}[17.]\end{center}
Es entstehe durch Umdrehung eines Kreises, dessen Halbmesser $=\rho$ um eine in jener Ebene liegende Axe, von welcher der Mittelpunkt des Kreises die Entfernung $=R$ hat, ein ringförmiger körperlicher Raum der gleichförmig mit einer Rheophorkette ausgefüllt ist. Die Anzahl der Umwindungen sei $M$. Es wird angenommen, dass $\rho$ gegen $R$ sehr klein sei. Man verlangt die electromotorische Wirkung des Ringes auf einen Punkt, der entweder innerhalb oder sehr nahe am Ringe liegt.
\begin{center}\resizebox{.44\textwidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (735,410);
\begin{pgfinterruptboundingbox}
\draw[line width=2.4bp] (164,78) .. controls (238.80,78) and (300,139.20) .. (300,214) .. controls (300,288.80) and (238.80,350) .. (164,350) .. controls (89.20,350) and (28,288.80) .. (28,214) .. controls (28,139.20) and (89.20,78) .. (164,78);
\draw[line width=1.9bp,dash pattern=on 11bp off 8bp] (165,213) -- (687,209);
\draw[line width=1.9bp,dash pattern=on 11bp off 8bp] (685,24) -- (693,374);
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}\end{center}

Es sei $a$ die Distanz des Punktes von der Centrallinie des Ringes, so wird die verlangte Wirkung sein
\[
\begin{aligned}
2M\log\frac{8R}{aee}&=2M\left\{\log\frac{8R}{a}-2\right\}\quad\text{wenn}\quad a>\rho\\
2M\left(\log\frac{8R}{\rho}-\tfrac32-\frac{aa}{2\rho\rho}\right)&\quad\text{wenn}\quad a<\rho
\end{aligned}
\]

\SourceLeaf{628}
Der mittlere Werth für alle \textit{im} Ringe gleichförmig vertheilten Punkte ist
\[
2M\left\{\log\frac{8R}{\rho}-\tfrac74\right\}
\]
oder die ganze electromotorische Kraft, welche eindem inducirenden Ringe gleichförmig eingewirkter von $m$ Umwindungen erleidet
\[
=4\pi mMR\left\{\log\frac{8R}{\rho}-\tfrac74\right\}=E
\]

Bei gegebenem Drahtvorrath für jede Kette ist $mR,MR$ und $\dfrac{m}{\rho\rho}$ gegeben, da nun
\[
E=16\pi.\ MR.\ (mR)^{\frac23}.\ \left(\frac{m}{\rho\rho}\right)^{\frac13}.\ \left(\frac{8R}{\rho}\right)^{-\frac23}\left(\log\frac{8R}{\rho}-\tfrac74\right)
\]
so muss, damit $E$ \textit{ein Maximum} werde
\[
\left(\frac{8R}{\rho}\right)^{-\frac23}\left(\log\frac{8R}{\rho}-\tfrac74\right)
\]
ein Maximum werden, oder $\left(\dfrac{8R}{\rho}\right)^{\frac23}=x$ gesetzt, muss
\[
\frac{\log x^{\frac32}-\tfrac74}{x}=\tfrac32\left\{\frac{\log x-\tfrac76}{x}\right\}
\]
ein Maximum werden.

Dies geschieht, wenn $\log x=\tfrac{13}{6}$
\[
\begin{aligned}
&\text{oder}\quad\log\frac{8R}{\rho}=\tfrac{13}{4}\quad\text{wird}\\
&\text{oder}\quad\log\operatorname{Brigg}\frac{8R}{\rho}=1{,}4114580\\
&\text{oder}\quad\frac{8R}{\rho}=25{,}79\\
&\hphantom{\text{oder}\quad}R=3{,}22\rho
\end{aligned}
\]

\begin{center}[18.]\end{center}
Wenn man zu \textit{den Massen im Innern eines körperlichen Raumes} noch die ihnen für den äussern Raum aequivalirenden auf der Oberfläche mit entgegengesetzten Zeichen beifügt, so erhält man einen Körper als Träger von positiven und negativen Massen, deren Complex auf alle Punkte des äussern Raumes gar keine Anziehungskraft ausübt.

\SourceLeaf{629}
Man beweiset leicht

1.\quad dass in Folge der Reaction äusserer Massen jener Körper auch im Gleichgewicht bleibt

2.\quad dass der Körper, wenn die betreffenden Massen magnetische Fluida sind, auch auf einen Rheophor gar keine Kraft ausübt.

Schwerer aber

3.\quad dass auch trotz der Reaction des Rheophors jener Körper im Gleichgewichte bleibt.

Das letzte beruht auf folgenden Momenten:

Es sei $\mathrm dm$ ein Element des Körpers; $x,y,z$ dessen Coordinaten; die Characteristik $\int$ beziehe sich auf alle $\mathrm dm$. Es sei ferner $\mathrm ds$ ein Element eines galvanischen Stroms, $a,b,c;\ a+\mathrm da,\ b+\mathrm db,\ c+\mathrm dc$ die Coordinaten seiner Endpunkte, wo also $a,b,c$ Functionen von $s$. Die Intensität des Stromes $=1$. Charakteristik $S$ Summation in Beziehung auf $\mathrm ds$.

Sind $X,Y,Z$ die Componenten der ganzen auf $\mathrm dm$ wirkenden beschleunigenden Kraft, so sind die Bedingungen des Gleichgewichts bekanntlich
\[
\begin{gathered}
\int X\mathrm dm,\int Y\mathrm dm,\int Z\mathrm dm,\int(zY-yZ)\mathrm dm,\\
\int(xZ-zX)\mathrm dm,\int(yX-xY)\mathrm dm\text{ alle }=0
\end{gathered}
\]

Es ist $(x-a)^2+(y-b)^2+(z-c)^2=rr$ gesetzt (die positiven $x,y,z$ bez. nach vorn, rechts oben gerichtet)
\[
\begin{aligned}
X&=S\frac{(y-b)\mathrm dc-(z-c)\mathrm db}{r^3},\\
Y&=S\frac{(z-c)\mathrm da-(x-a)\mathrm dc}{r^3},\\
Z&=S\frac{(x-a)\mathrm db-(y-b)\mathrm da}{r^3}
\end{aligned}
\]
\[
\text{also}\qquad\int X\mathrm dm=S(\eta\mathrm dc-\zeta\mathrm db)
\]
\[
\begin{aligned}
&\int(yX-xY)\mathrm dm\\
&=SV\mathrm dc+S\{(\xi c-\zeta a)\mathrm da+(\eta c-\zeta b)\mathrm db+(a\xi+b\eta+c\zeta)\mathrm dc\}\\
&\qquad-\int z\mathrm dmS\frac{\mathrm d\frac1r}{\mathrm ds}\mathrm ds
\end{aligned}
\]
[wo $\displaystyle\int\frac{\mathrm dm}{r}=V,\quad\int\frac{x-a}{r^3}\mathrm dm=\xi$ u.\ s.\ f. gesetzt sind, welche alle zu Null werden.]

\medskip
1836 Februar 18.

Viel einfacher wird die Ableitung auf folgende Art gemacht.

Wenn $x,y,z;\ x+\mathrm dx,\ y+\mathrm dy,\ z+\mathrm dz$ die Coordinaten zweier beliebiger einander unendlich naher Punkte sind, so muss die Variation von
\[
\mathrm dx^2+\mathrm dy^2+\mathrm dz^2
\]
\SourceLeaf{630}
unabhängig von den Werthen von $\mathrm dx,\mathrm dy,\mathrm dz,=0$ werden. Zur Abkürzung bezeichnen wir $\delta x,\delta y,\delta z$ mit $\alpha\xi,\alpha\eta,\alpha\zeta$, wo $\alpha$ einen constanten unendlich kleinen Coëfficienten bedeutet. Man hat also
\[
\begin{aligned}
\delta(\mathrm dx^2+\mathrm dy^2+\mathrm dz^2)&=2\alpha(\mathrm dx.\mathrm d\xi+\mathrm dy.\mathrm d\eta+\mathrm dz.\mathrm d\zeta)\\
&=2\alpha\Big\{\frac{\mathrm d\xi}{\mathrm dx}.\mathrm dx^2+\frac{\mathrm d\eta}{\mathrm dy}.\mathrm dy^2+\frac{\mathrm d\zeta}{\mathrm dz}.\mathrm dz^2\\
&\quad+\left(\frac{\mathrm d\xi}{\mathrm dy}+\frac{\mathrm d\eta}{\mathrm dx}\right)\mathrm dx\mathrm dy+\left(\frac{\mathrm d\xi}{\mathrm dz}+\frac{\mathrm d\zeta}{\mathrm dx}\right)\mathrm dx\mathrm dz\\
&\quad+\left(\frac{\mathrm d\eta}{\mathrm dz}+\frac{\mathrm dz}{\mathrm dy}\right)\mathrm dy\mathrm dz\Big\}
\end{aligned}
\]
Offenbar muss also sein
\[
\begin{aligned}
1.\quad0&=\frac{\mathrm d\xi}{\mathrm dx}\\
2.\quad0&=\frac{\mathrm d\eta}{\mathrm dy}\\
3.\quad0&=\frac{\mathrm d\zeta}{\mathrm dz}\\
4.\quad\frac{\mathrm d\xi}{\mathrm dy}&=-\frac{\mathrm d\eta}{\mathrm dx}=r\\
5.\quad\frac{\mathrm d\zeta}{\mathrm dx}&=-\frac{\mathrm d\xi}{\mathrm dz}=q\\
6.\quad\frac{\mathrm d\eta}{\mathrm dz}&=-\frac{\mathrm d\zeta}{\mathrm dy}=p
\end{aligned}
\]
Man hat aus (6) (4) (5) (6), aus (6) (2), aus (6) (3):
\[
\begin{aligned}
\frac{\mathrm dp}{\mathrm dx}&=\frac{\mathrm dd\eta}{\mathrm dx\mathrm dz}=-\frac{\mathrm dd\xi}{\mathrm dz\mathrm dy}=\frac{\mathrm dd\zeta}{\mathrm dy\mathrm dx}=-\frac{\mathrm dp}{\mathrm dx}=0\\
\frac{\mathrm dp}{\mathrm dy}&=\frac{\mathrm dd\eta}{\mathrm dy\mathrm dz}=0\\
\frac{\mathrm dp}{\mathrm dz}&=-\frac{\mathrm dd\zeta}{\mathrm dz\mathrm dy}=0
\end{aligned}
\]
also $p$ constant,

ebenso folgt $q,r$ constant

und daher
\[
\begin{aligned}
\xi&=a+ry-qz\\
\eta&=b+pz-rx\\
\zeta&=c+qx-py
\end{aligned}
\]

\begin{center}[19.]\par\medskip\textit{Beweis von} \textsc{Ampères} \textit{Fundamentalsatze.}\end{center}
Über eine begrenzte Fläche (I), in der jedem unbestimmten Punkte die Coordinaten $x,y,z$ angehören, sei positives magnetisches Fluidum gleichförmig so verbreitet, dass auf die Flächeneinheit das Quantum magnetischen Fluidums $=k$ komme.

Ein Element eines galvanischen Stroms von der Intensität $i$ erstrecke sich von $0,0,0$, bis $0,0,\zeta$.

\SourceLeaf{631}
Zur Abkürzung schreibe man
\[
r=\BareRoot{(xx+yy+zz)}
\]

Einem Elemente $\omega$ der Coordinatenebene der $x,y$ entspricht das Element der Fläche (I) $\, .\, .\, .\,\omega\BareRoot{\left(1+\left(\dfrac{\mathrm dz}{\mathrm dx}\right)^2+\left(\dfrac{\mathrm dz}{\mathrm dy}\right)^2\right)}$ und das Quantum magnetischen Fluidums $k\omega\BareRoot{\left(1+\left(\dfrac{\mathrm dz}{\mathrm dx}\right)^2+\left(\dfrac{\mathrm dz}{\mathrm dy}\right)^2\right)}$. Dessen Wirkung auf das Stromelement $i\zeta$ zerlegt sich also in die drei partiellen Kräfte
\[
\begin{gathered}
ik\zeta\omega.\frac{y}{r^3}\BareRoot{\left(1+\left(\frac{\mathrm dz}{\mathrm dx}\right)^2+\left(\frac{\mathrm dz}{\mathrm dy}\right)^2\right)}\\
-ik\zeta\omega.\frac{x}{r^3}\BareRoot{\left(1+\left(\frac{\mathrm dz}{\mathrm dx}\right)^2+\left(\frac{\mathrm dz}{\mathrm dy}\right)^2\right)}\\
0
\end{gathered}
\]

Nehmen wir jetzt eine zweite Fläche (II) mit (I) parallel in der unendlich kleinen Entfernung $\varepsilon$ unter dieser, d.\ i. jedem Punkte $x,y,z$, in (I) entspreche in II der Punkt
\[
\begin{gathered}
x+\frac{\varepsilon}{\BareRoot{\left(1+\left(\frac{\mathrm dz}{\mathrm dx}\right)^2+\left(\frac{\mathrm dz}{\mathrm dy}\right)^2\right)}}.\left(\frac{\mathrm dz}{\mathrm dx}\right)\\
y+\frac{\varepsilon}{\BareRoot{\left(1+\left(\frac{\mathrm dz}{\mathrm dx}\right)^2+\left(\frac{\mathrm dz}{\mathrm dy}\right)^2\right)}}.\left(\frac{\mathrm dz}{\mathrm dy}\right)\\
z-\frac{\varepsilon}{\BareRoot{\left(1+\left(\frac{\mathrm dz}{\mathrm dx}\right)^2+\left(\frac{\mathrm dz}{\mathrm dy}\right)^2\right)}}
\end{gathered}
\]

Über diese zweite Fläche sei negatives magnetisches Fluidum dergestalt verbreitet, dass jeder Flächentheil von II eben so viel negatives Fluidum enthalte, als der entsprechende Flächentheil von I positives. Die Gesammtwirkung derjenigen Fluida, die auf den einander entsprechenden Elementen von I. II enthalten sind, werden demnach
\[
\begin{aligned}
\frac{\varepsilon ik\zeta.\omega}{r^5}\left\{3xy.\left(\frac{\mathrm dz}{\mathrm dx}\right)+(3yy-rr)\left(\frac{\mathrm dz}{\mathrm dy}\right)-3yz\right\}&=X\omega\\
-\frac{\varepsilon ik\zeta.\omega}{r^5}\left\{(3xx-rr)\left(\frac{\mathrm dz}{\mathrm dx}\right)+3xy\left(\frac{\mathrm dz}{\mathrm dy}\right)-3xz\right\}&=Y\omega\\
0&=Z\omega
\end{aligned}
\]

Fangen wir mit der Umformung von $\omega X$ an, welches wir zuerst in die Form setzen
%
\SourceLeaf{632}
\[
\begin{aligned}
\omega X&=\frac{\varepsilon ik\zeta\omega}{r^5}\left\{3xy\left(\frac{\mathrm dz}{\mathrm dx}\right)+(2rr-3xx-3zz)\left(\frac{\mathrm dz}{\mathrm dy}\right)-3yz\right\}\\
&=\frac{\varepsilon ik\zeta\omega}{r^5}\Big\{\left(x\frac{\mathrm ddz}{\mathrm dx\mathrm dy}+\frac{\mathrm dz}{\mathrm dy}\right)rr-3\left(x+z\frac{\mathrm dz}{\mathrm dx}\right)x\frac{\mathrm dz}{\mathrm dy}\\
&\quad-\left(x\frac{\mathrm ddz}{\mathrm dx\mathrm dy}-\frac{\mathrm dz}{\mathrm dy}\right)rr+3\left(y+z\frac{\mathrm dz}{\mathrm dy}\right)\left(x\frac{\mathrm dz}{\mathrm dx}-z\right)\Big\}\\
&=\varepsilon ik\zeta\omega\left\{\frac{\mathrm d\dfrac{x\left(\frac{\mathrm dz}{\mathrm dy}\right)}{r^3}}{\mathrm dx}-\frac{\mathrm d\dfrac{x\left(\frac{\mathrm dz}{\mathrm dx}\right)-z}{r^3}}{\mathrm dy}\right\}
\end{aligned}
\]

Soll nun die Totalwirkung parallel mit der Axe der $x$ ermittelt werden, so nennen wir III die Projection von I auf die Ebene der $x,y$ oder den Inbegriff aller $\omega$ und haben mithin das Integral $\int\omega X$ über alle $\omega$ ausgedehnt aufzusuchen, oder wenn wir $\mathrm dx\mathrm dy$ anstatt $\omega$ schreiben, haben wir die doppelte Integration von $X\mathrm dx\mathrm dy$ auszuführen.

Man hat hiebei
\[
\varepsilon ik\zeta\mathrm dy.\left\{\frac{\mathrm d\dfrac{x\left(\frac{\mathrm dz}{\mathrm dy}\right)}{r^3}}{\mathrm dx}.\mathrm dx\right\}
\]
und
\[
\varepsilon ik\zeta\mathrm dx.\left\{\frac{\mathrm d\dfrac{x\left(\frac{\mathrm dz}{\mathrm dx}\right)-z}{r^3}}{\mathrm dy}.\mathrm dy\right\}
\]
besonders zu betrachten. Für ersteres theilt man III in unendlich viele unendlich schmale Streifen parallel mit der Axe der $x$, für zweites in ähnliche Streifen, aber parallel mit der Axe der $y$. Daraus folgt dann sehr leicht, dass das Ganze wird
\[
\varepsilon ik\zeta\int\frac{x\mathrm dz-z\mathrm dx}{r^3}=\varepsilon ik\zeta\int\frac{x\dfrac{\mathrm dz}{\mathrm ds}-z\dfrac{\mathrm dx}{\mathrm ds}}{r^3}.\mathrm ds
\]
durch den ganzen Umfang von III ausgedehnt, indem man diesen in einer solchen Richtung durchläuft, dass III rechts liegt.

Auf ähnliche Weise erhält man für die Summe aller $Y\omega$
\[
\varepsilon ik\zeta\int\frac{y\mathrm dz-z\mathrm dy}{r^3}=\varepsilon ik\zeta\int\frac{y\dfrac{\mathrm dz}{\mathrm ds}-z\dfrac{\mathrm dy}{\mathrm ds}}{r^3}.\mathrm ds
\]
Hiedurch in Verbindung mit [Nr. 14] ist das \textsc{Ampère}sche Gesetz bewiesen.

\SourceLeaf{633}
\begin{center}[20]\par\medskip[\textit{C. F. Gauss an W. Weber.}]\end{center}
Hoch geschätzter Freund.

Seit Anfang dieses Jahrs ist unaufhörlich auf so vielfache Weise meine Zeit in Anspruch genommen und zersplittert, und von der andern Seite mein Gesundheitszustand anhaltenden Arbeiten so wenig günstig gewesen, dass ich bisher gar nicht habe dazu kommen können, den mir von Ihnen gütigst vor zwei Monaten zugesandten kleinen Aufsatz durchzugehen, und dass ich erst jetzt eine flüchtige Durchsicht habe vornehmen können. Diese hat mir aber gezeigt, dass der Gegenstand zu denselben Untersuchungen gehört, mit denen ich mich vor etwa 10 Jahren (ich meine besonders 1834—1836) sehr ausgedehnt beschäftigt habe, und dass um ein gründliches und erschöpfendes Urtheil über Ihren Aufsatz aussprechen zu können, es nicht zureicht \textit{diesen} durchzulesen, sondern dass ich mich erst ganz wieder in meine eignen Arbeiten aus jener Zeit würde hineinstudiren müssen, was einen um so längern Zeitraum erfordern würde, da ich jetzt, bei einer versuchsweise vorgenommenen Papier-Durchmusterung erst einige nur fragmentarische Bruchstücke aufgefunden habe, obwohl wahrscheinlich viel mehr noch vorhanden sein wird, wenn auch nicht in vollständig geordneter Form.

Darf ich aber, jenen Gegenständen seit mehreren Jahren entfremdet, auf den Grund des Gedächtnisses eine Urtheilsäusserung mir verstatten, so würde ich glauben, dass von vorne herein \textsc{Ampère}, lebte er noch, entschieden dagegen protestiren würde, wenn Sie das \textsc{Ampère}sche Fundamentalgesetz durch die Formel
\[
-\frac{\alpha\alpha'}{rr}ii'\sin\theta\sin\theta'\cos\varepsilon\tag*{(I)}
\]
ausdrücken, da jenes ein ganz davon verschiedenes nemlich in der Formel
\[
-\frac{\alpha\alpha'}{rr}ii'\left(\tfrac12\cos\theta\cos\theta'+\sin\theta\sin\theta'\cos\varepsilon\right)\tag*{(II)}
\]
enthaltenes ist. Ich glaube auch nicht, dass \textsc{Ampère} durch die Zusatznote, deren Sie in einem spätern Briefe erwähnen, befriedigt sein würde, wo Sie nemlich den Unterschied so einkleiden, dass \textsc{Ampères} Formel eine \textit{allgemeinere} sei, eben wie $-\dfrac{\alpha\alpha'}{rr}(F\cos\theta\cos\theta'+G\sin\theta\sin\theta'\cos\varepsilon)$. wo \textsc{Ampère} aus Versuchen $F=\tfrac12G$ abgeleitet habe, während Sie, weil \textsc{Ampères} Versuche nicht sehr scharf seien, mit demselben Rechte den Werth $F=0$ in Anspruch nehmen zu können glauben. In jedem andern Falle, als dem vorliegenden, würde ich zugeben, dass ein dritter bei dieser Discordanz zwischen Ihnen und \textsc{Ampère} sich etwa so erklärte:

\SourceLeaf{634}
ob man (mit Ihnen) dies nur als eine Modification des \textsc{Ampère}schen Gesetzes ansehen, oder

ob (wie meines Erachtens \textsc{Ampère} die Sache würde ansehen müssen) dies ebenso viel heisse als ein completer Umsturz der \textsc{Ampère}schen Fundamentalformel und das Einsetzen einer wesentlich andern

sei doch im Grunde wenig mehr als ein müssiger Wortstreit. Wie gesagt, in jedem andern Fall würde ich dies gern einräumen, da niemand \textit{in verbis facilior} als ich sein kann. Aber in gegenwärtigem ist der Unterschied eine Lebensfrage, denn die ganze \textsc{Ampère}sche Theorie der Umtauschbarkeit des Magnetismus mit galvanischen Strömen hängt durchaus von der Richtigkeit der Formel II ab und geht gänzlich verloren, wenn eine andere dafür gewählt würde.

Ich kann Ihnen nicht widersprechen, wenn Sie die Versuche von \textsc{Ampère} für nicht sehr concludent erklären, zumal, da ich \textsc{Ampères} classische Abhandlung nicht zur Hand und die Art seiner Versuche gar nicht im Gedächtniss habe, indessen glaube ich doch nicht, dass \textsc{Ampère}, auch wenn er die Unvollkommenheit seiner Versuche selbst einräumte, die Befugniss, eine ganz andere Formel (I), wodurch seine ganze Theorie zerfiele, zu adoptiren zugeben würde, so lange nicht diese andere Formel durch \textit{ganz entscheidende} Versuche befestigt wäre. Die Bedenken, die ich selbst Ihrem zweiten Briefe zufolge, geäussert habe, müssen von Ihnen misverstanden sein. Ich habe früh die Überzeugung gewonnen und festgehalten, dass die oben erwähnte Vertauschbarkeit \textit{nothwendig} die \textsc{Ampère}sche Formel II erfordert und keine andere zulässt, die nicht mit jener, für einen geschlossenen Strom identisch wird, \textit{wenn die Wirkung in der Richtung der die beiden Stromelemente verbindenden geraden Linie} geschehen soll, dass man aber allerdings unzählige andere Formen wählen kann, wenn man die eben ausgesprochene Bedingung verlässt, die aber für einen geschlossenen Strom immer dasselbe Endresultat geben müssen wie \textsc{Ampères} Formel. Man könnte übrigens auch noch hinzufügen, dass da es bei jenen Zwecken immer nur um Wirkungen in messbaren Entfernungen sich handelt, nichts uns hindern würde, vorauszusetzen, dass auch noch möglicherweise andere Theile zu der Formel hinzukommen mögen, die nur in unmessbar kleinen Entfernungen wirksam sind (wie die Molecularattraction zu der Gravitation hinzutritt), und dass dadurch die Schwierigkeit des Abstossens zweier auf einander folgenden Elemente desselben Stromes beseitigt werden könnte.

\SourceLeaf{635}
Um Missverständniss zu verhüten; will ich noch bemerken, dass die obige Formel II auch so geschrieben werden kann
\[
-\frac{\alpha\alpha'}{rr}ii'\left(-\tfrac12\cos\theta\cos\theta'+\sin\theta\sin\theta'\cos\varepsilon\right)
\]
und dass ich nicht weiss, ob \textsc{Ampère} (dessen Memoire ich wie gesagt nicht zur Hand habe) die erste oder zweite Schreibart gebraucht hat. Beide bedeuten nemlich dasselbe, und man schreibt die erste Form, wenn man die Winkel $\theta$, $\theta'$ mit derselben (begrenzten) geraden Linie misst, also diese Linie bei dem zweiten Winkel im entgegengesetzten Sinn zum Schenkel wählt; die andere Form hingegen, wenn man eine gerade Linie von unbestimmter Länge betrachtet und zur Messung der Winkel $\theta$, $\theta'$, jene Linie beidemal in einerlei Sinn zuzieht. Und ebenso kann man der ganzen Formel anstatt des $-$ Zeichens ein $+$ Zeichen vorsetzen, wenn man nicht Abstossung sondern Anziehung wie eine positive Wirkung betrachtet.

Vielleicht bin ich im Stande, mich etwas mehr wieder in diese mir jetzt so fremd gewordenen Sachen hineinzustudiren, bis Sie, wie Sie mir Hoffnung gemacht haben Ende April oder Anfang Mai mich mit einem Besuche erfreuen. Ich würde ohne Zweifel meine Untersuchungen längst bekannt gemacht haben, hätte nicht zu der Zeit, wo ich sie abbrach, das gefehlt, was ich wie den eigentlichen Schlussstein betrachtet hatte
\begin{center}\textit{Nil actum reputans si quid superesset agendum}\end{center}
nemlich \textit{die Ableitung} der Zusatzkräfte (die zu der gegenseitigen Wirkung ruhender Electricitätstheile noch hinzukommen, wenn sie in gegenseitiger Bewegung sind) \textit{aus der nicht instantanen}, sondern (auf ähnliche Weise wie beim Licht) in der Zeit sich fortpflanzenden Wirkung. Mir hatte dies damals nicht gelingen wollen; ich verliess aber so viel ich mich erinnere die Untersuchung damals doch nicht ganz ohne Hoffnung, dass dies später vielleicht gelingen könnte, obwohl — erinnere ich mich recht — mit der subjectiven Überzeugung, dass es vorher nöthig sei, sich von der Art, \textit{wie} die Fortpflanzung geschieht, eine construirbare Vorstellung zu machen.
\begin{center}—\quad —\quad —\quad —\quad —\quad —\quad —\quad —\quad —\quad —\quad —\quad —\quad —\quad —\quad —\quad —\end{center}
\noindent\begin{minipage}{\linewidth}
Unter herzlichen Grüssen an Ihre Geschwister und an Herrn Prof. \textsc{Möbius}

Göttingen, 19. März 1845.\hfill stets der Ihrige
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}
\end{minipage}

\SourceLeaf{636}
\begin{center}[21.]\end{center}
\noindent Lineargrösse $=$ Widerstand eines gegebenen Drahts $=r$\par
\noindent Zeitgrösse $=t$\par
\noindent Geschwindigkeit $=\dfrac rt$\par
\noindent Dichtigkeit $=\dfrac1{tt}=\dfrac p{r^3}$, Dichtigkeit des Wassers ist etwa $\dfrac1{15\,000\,000(1'')^2}$\par
\noindent Expansibilität der Flüssigkeit $=\dfrac{rr}{t^4}=\dfrac p{rtt}$\par
\noindent Specifische Elasticität bei bestimmter Temperatur $=\dfrac{rr}{tt}$\par
\noindent Beschleunigungskraft $=\dfrac r{tt}$\par
\noindent Masse $=\dfrac{r^3}{tt}=p$\par
\noindent Druck $=\dfrac{r^4}{t^4}=\dfrac{pr}{tt}$\par
\noindent Wirkung $=$ Lebend. Kraft $=$ Drehungsmoment $=\dfrac{r^5}{t^4}=\dfrac{prr}{tt}$\par
\noindent Wirksamkeit $=\dfrac{r^5}{t^5}=\dfrac{prr}{t^3}$\par
\noindent Erdmagnetismus $=\BareRoot{\dfrac p{rtt}}$\par
\noindent Freier Magnetismus $=$ Stärke eines ganzen Stroms $=\BareRoot{\dfrac{pr^3}{tt}}$\par
\noindent Specifische Intensität eines galvanischen Stroms $=\BareRoot{\dfrac{pr}{tt}}$\par
\noindent Erregungskraft von Kupfer: Zink $=\BareRoot{\dfrac{pr^3}{t^4}}$\par
\noindent Leitungsvermögen bestimmten Metalls $=\dfrac t{rr}$\par

\begin{center}KUGELFUNCTIONEN.\end{center}
\begin{center}[1.]\end{center}
Um $P$, \textit{eine homogene Function} von $x,y,z$ von der Ordnung $i$, in \textit{reine Kugelfunctionen} zu zerlegen dient folgendes:

Man setze
\[
\frac{\mathrm d\mathrm dP}{\mathrm dx^2}+\frac{\mathrm d\mathrm dP}{\mathrm dy^2}+\frac{\mathrm d\mathrm dP}{\mathrm dz^2}=P'=fP,\quad fP'=P'',\quad fP''=fP''',\ \text{etc.}
\]
und schreibe Kürze halber $xx+yy+zz=\rho$. Man wird dann $P$ in die Form
\[
P=A+\rho B+\rho\rho C+\rho^3D+\text{u. s. w.}
\]
bringen, so dass $A$, $B$, $C$, $D$ etc. reine Kugelfunctionen werden, vermittelst folgender Gleichungen
\SourceLeaf{637}
\[
\begin{aligned}
P&=A+\rho B+\rho\rho C+\rho^3D+\rho^4E+\text{u. s. w.}\\
P'&=2(2i-1)B+4(2i-3)\rho C+6(2i-5)\rho\rho D\\
&\qquad+8(2i-7)\rho^3E+\text{u. s. w.}\\
P''&=2.4(2i-3)(2i-5)C+4.6(2i-5)(2i-7)\rho D\\
&\qquad+6.8(2i-7)(2i-9)\rho\rho E+\text{u. s. w.}\\
P'''&=2.4.6(2i-5)(2i-7)(2i-9)D\\
&\qquad+4.6.8(2i-7)(2i-9)(2i-11)\rho E+\text{u. s. w.}\\
P''''&=2.4.6.8(2i-7)(2i-9)(2i-11)(2i-13)E+\text{u. s. w.}
\end{aligned}
\]

Man kann diese Gleichungen auch so vorstellen, indem man statt $\rho\, .\, .\, .\,RR$ schreibt und bei den Differentiationen blos $R$ als veränderlich betrachtet:
\[
\frac{\mathrm d\mathrm d.R^{-i}P}{\mathrm dR^2}+R^{-i}.P'=i(i+1).R^{-i-2}P
\]

\begin{center}[2.]\\\textit{Geometrische Bedeutung der Kugelfunctionen.}\end{center}
$P$ der unbestimmte Punkt.

$A$, $B$, $C$, $D$ etc. bestimmte Punkte

Kugelfunct. der ersten Ordnung $\alpha\cos PA$

Zweite Ordnung
\[
\alpha\cos PA.\cos PC+\beta\cos PB.\cos PD
\]
wo $A$, $B$, $C$, $D$ sich auf vier Flächen eines regelmässigen Octaeders beziehen.
\begin{center}\resizebox{.36\linewidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (640,655);
\begin{pgfinterruptboundingbox}
\draw[line width=2.8bp] (70,312) .. controls (130,220) and (240,110) .. (331,60) .. controls (420,115) and (520,215) .. (577,316) .. controls (514,417) and (420,520) .. (329,574) .. controls (232,518) and (126,418) .. (70,312);
\draw[line width=1.8bp,dash pattern=on 11bp off 9bp] (70,312) -- (577,316);
\draw[line width=1.8bp,dash pattern=on 11bp off 9bp] (331,60) -- (329,574);
\node[inner sep=0pt,outer sep=0pt] at (47,297) {\scalebox{3.8}{\ensuremath{A}}};
\node[inner sep=0pt,outer sep=0pt] at (328,36) {\scalebox{3.8}{\ensuremath{B}}};
\node[inner sep=0pt,outer sep=0pt] at (598,307) {\scalebox{3.8}{\ensuremath{C}}};
\node[inner sep=0pt,outer sep=0pt] at (331,600) {\scalebox{3.8}{\ensuremath{D}}};
\node[inner sep=0pt,outer sep=0pt] at (363,182) {\scalebox{3.8}{\ensuremath{45^0}}};
\node[inner sep=0pt,outer sep=0pt] at (445,343) {\scalebox{3.8}{\ensuremath{45^0}}};
\node[inner sep=0pt,outer sep=0pt] at (363,425) {\scalebox{3.8}{\ensuremath{45^0}}};
\node[inner sep=0pt,outer sep=0pt] at (202,344) {\scalebox{3.8}{\ensuremath{45^0}}};
\node[inner sep=0pt,outer sep=0pt] at (514,151) {\scalebox{3.8}{\ensuremath{60^0}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}\end{center}
Dritte Ordnung
\[
\alpha\cos PA.\cos PB.\cos PC+\beta\cos PA'.\cos PB'.\cos PC'
\]
wo $A$, $B$, $C$ in einem. $A'$, $B'$, $C'$ in einem andern grössten Kreise liegen und zwar so, dass $AB=BC=CA=A'B'=B'C'=C'A'=120^0$ und beide Kreise einander rechtwinklig schneiden.

Vierte Ordnung: Aggregat dreier Producte aus je vier Cosinus; die drei grössten Kreise schneiden einander unter rechten Winkeln.

Fünfte Ordnung: Aggregat dreier Producte aus je fünf Cosinus. Die drei grössten Kreise schneiden einander in Einem Punkte.

\SourceLeaf{638}
\begin{center}ZUM GEBRAUCH DES COMPARATORS.\end{center}
\begin{center}[1.]\end{center}
Drei in nahe gleichen Entfernungen gesetzte Mikroskope werden successive auf die Theile eines Maassstabes gebracht, die jenen Entfernungen nahe gleich sind.

Die Theilstriche des Maassstabes überschiessen die Sehlinien der Mikro\-skope in diesen successiven Versuchen um
\[
\begin{array}{ccc}
a^0&b^0&c^0\\
a'&b'&c'\\
a''&b''&c''\\
a'''&b'''&c'''\\
&\text{etc.}&
\end{array}
\]
Durch $x^0,y^0,z^0;\ x',y',z';\ x''$ etc. bezeichnen wir die Fehler dieser Grössen. Die Fehlergleichungen sind, wenn
\[
\begin{aligned}
a'-a''-b^0+b''+c^0-c'&=e^0\\
a''-a'''-b'+b'''+c'-c''&=e'
\end{aligned}
\]
u. s. w. gesetzt wird,
\[
\begin{aligned}
x'-x''-y^0+y''+z^0-z'&=e^0\\
x''-x'''-y'+y'''+z'-z''&=e'\ \text{u. s. w.}
\end{aligned}
\]
Hienach haben die plausibelsten Werthe der Fehler die Form
\[
\begin{array}{lll}
x^0=0&y^0=-h^0&z^0=h^0\\
x'=h^0&y'=-h'&z'=h'-h^0\\
x''=h'-h^0&y''=-h''+h^0&z''=h''-h'\\
x'''=h''-h'&y'''=-h'''+h'&z'''=h'''-h''\\
\text{u. s. w.}&&
\end{array}
\]
\SourceLeaf{639}
und die Hülfsgrössen $h^0,h'$ etc. hangen von den Gleichungen ab
\[
\begin{aligned}
6h^0-2h'-h''&=e^0\\
-2h^0+6h'-2h''-h'''&=e'\\
-h^0-2h'+6h''-2h'''-h''''&=e''\\
-h'-2h''+6h'''-2h''''-h^{\mathrm V}&=e'''\\
-h''-2h'''+6h''''-2h^{\mathrm V}-h^{\mathrm {VI}}&=e''''\\
\text{etc.}&
\end{aligned}
\]

\begin{center}[2.]\end{center}
Anordnung der Längen-Comparirungen, um eine Abtheilung eines getheilten Maassstabs in Theilen des ganzen Maassstabs zu bestimmen.

\textit{Beispiel.} Die Theilstriche des Maassstabs waren mit Ziffern von 0 bis 840 bezeichnet. Es sollte die Abtheilung von 0 bis 87 in Theilen des ganzen Maassstabs von 0 bis 840 bestimmt werden. — Zur Abkürzung möge
\[
0\ .\ 87\ .\ 174=\alpha
\]
bedeuten, dass durch Comparirung der Länge 0 bis 87 mit der Länge 87 bis 174 die erstere um $\alpha$ Mikrometertheile grösser als die letztere gefunden worden sei, u. s. f.
\begin{center}Anordnung:\end{center}
\[
\begin{array}{rcrcrcl}
0&.&87&.&174&=&\alpha\\
0&.&174&.&348&=&\beta\\
0&.&348&.&696&=&\gamma\\
840&.&696&.&552&=&\delta\\
840&.&552&.&264&=&\varepsilon\\
0&.&264&.&528&=&\zeta\\
840&.&528&.&216&=&\eta\\
0&.&216&.&432&=&\theta\\
840&.&432&.&24&=&\iota\\
0&.&24&.&48&=&\kappa\\
0&.&48&.&96&=&\lambda\\
0&.&96&.&192&=&\mu\\
0&.&192&.&384&=&\nu\\
0&.&384&.&768&=&\pi\\
840&.&768&.&696&=&\rho
\end{array}
\]

\SourceLeaf{640}
\textit{Berechnung.} Bezeichnet man die ganze Länge des Maassstabs mit $840'$, die gesuchte Länge (von 0 bis 87) mit $87'$, die Länge von 87 bis 174 mit $174'-87'$, u. s. w. so hat man folgende Gleichungen:
\[
\begin{aligned}
2\ .\ 87'-\alpha&=174'\\
2\ .\ 174'-\beta&=348'\\
2\ .\ 348'-\gamma&=696'\\
2\ .\ 696'-840'+\delta&=552'\\
2\ .\ 552'-840'+\varepsilon&=264'\\
2\ .\ 264'-\zeta&=528'\\
2\ .\ 528'-840'+\eta&=216'\\
2\ .\ 216'-\theta&=432'\\
2\ .\ 432'-840'+\iota&=24'\\
2\ .\ 24'-\kappa&=48'\\
2\ .\ 48'-\lambda&=96'\\
2\ .\ 96'-\mu&=192'\\
2\ .\ 192'-\nu&=384'\\
2\ .\ 384'-\pi&=768'\\
2\ .\ 768'-840'+\rho&=696'
\end{aligned}
\]
Hieraus ergibt sich
\[
\begin{aligned}
696'&=-840'+\rho-64.840'+64\iota-256.840'+256\eta-1024.840'\\
&\quad-2\pi-128\theta-512\zeta+1024\varepsilon\\
&\quad-4\nu-2048.840'\\
&\quad-8\mu+2048\delta\\
&\quad-16\lambda+4096.696'\\
&\quad-32\kappa
\end{aligned}
\]
Also ist, wenn $840'=L$, $696'=y$, $87'=z$.
\SourceLeaf{641}
\[
\begin{aligned}
3393L&=4095y+\rho\\
&\qquad-2\pi\\
&\qquad-4\nu\\
&\qquad-8\mu\\
&\qquad-16\lambda\\
&\qquad-32\kappa\\
&\qquad+64\iota\\
&\qquad-128\theta\\
&\qquad+256\eta\\
&\qquad-512\zeta\\
&\qquad+1024\varepsilon\\
&\qquad+2048\delta
\end{aligned}
\]
\[
z=\tfrac18y+\tfrac12\alpha+\tfrac14\beta+\tfrac18\gamma
\]
Hienach wird also der gesuchte Werth von $z=87'$ in Theilen des ganzen Maassstabs $L=840'$ erhalten, wenn das Mikrometer geprüft und dadurch der Werth seiner Theile gleich und in Theilen des Abstands zweier nach obiger Anordnung eingestellter Theilstriche des Maassstabs (z. B. in Theilen der Länge von 87 bis 96) gegeben ist.

\begin{center}ALLGEMEINE FORMELN FÜR DIE WIRKUNG EINES LEUCHTENDEN PUNKTS $P$ AUF EINEN PUNKT $p$.\end{center}
I. Es sei $P$ von $p$ durch eine entweder geschlossene oder unendliche Fläche geschieden, deren offener Theil $s$ heisse, $\mathrm ds$ sei ein Element von $s$, $R,r$ seine Entfernung von $P,p$; $\rho$ eine unbestimmte Normale auf $\mathrm ds$ nach der Seite gerichtet wo $p$ liegt, $\lambda$ eine Wellenlänge, $\dfrac{2\pi i}{\lambda}=\alpha$, $w$ der Winkel zwischen $R$ und $r$: dann wird der Vibrationszustand in $p$ durch
\[
\int\frac{\mathrm ds}{Rr}\left(\frac{\partial R}{\partial\rho}+\frac{\partial r}{\partial\rho}\right)\frac{e^{\alpha(R+r)}}{\sin w}
\]
ausgedrückt, dies Integral durch alle Theile von $s$ erstreckt. Offenbar sind hier $\dfrac{\partial R}{\partial\rho},-\dfrac{\partial r}{\partial\rho}$ die Sinus der Neigungen von $R$ und $r$ gegen $\mathrm ds$.
%
\SourceLeaf{642}

II. Der Flächenraum $s$ sei von der Linie $u$ begrenzt, $\mathrm du$ ein. Element von $u$; $R,r$ seine Entfernung von $P$ und $p$; $w$ der Winkel zwischen $R$ und $r$, und $v$ der Winkel zwischen $u$ und dem Planum durch $R,r$.

Dann ist der Vibrationszustand in $p$
\[
=\int\frac{\mathrm du.\sin v}{Rr.\sin w}e^{\alpha(R+r)}
\]
Kürzer so:

es seien $x,y,z$ Coordinaten jedes Punktes im Raume und für
\[
\begin{array}{lccc}
P\, .\, .\, .&0,&0,&0\\
p\, .\, .\, .&0,&0,&h
\end{array}
\]
dann ist der Vibrationszustand in $p$
\[
=\int\frac{x\mathrm dy-y\mathrm dx}{xx+yy}.e^{\alpha(R+r)}:h
\]
durch die Randlinie ausgedehnt: oder kürzer, wenn $\dfrac yx=\operatorname{tg}\theta$,
\[
=\int e^{\alpha(R+r)}\mathrm d\theta:h
\]

\SourceLeaf{643}
\section*{BEMERKUNGEN.}
\addcontentsline{toc}{section}{Bemerkungen}

Die hier unter 21 Nummern zusammengestellten bruchstücksweise aufgezeichneten Untersuchungen gehören ziemlich weit auseinanderliegenden Zeiten an. Nr. 1 und 2. befinden sich in einem Tagebuche zwischen den Protocollen von Beobachtungen, die im März, Juni und Juli 1833 über die durch Magnete inducirten Galvanischen Ströme angestellt sind. Nr. 6. 12. 18. 21. stehen auf besondern Blättern und lassen ausser 18., welches ein Datum trägt, keine besondere Zeitbestimmung zu. Die übrigen Nummern mit Ausschluss des Briefes [20.] sind hier in gleicher Reihenfolge wieder gegeben, wie sie sich in einem Handbuche befinden, wo sie aber zahlreiche ganz heterogene Entwickelungen zwischen sich enthalten. Die letzte jener Nummern mit dem Beweise von \textsc{Ampères} Fundamentalsatz ist erst nach 1843 eingetragen, die andern scheinen der Zeit von 1833 bis 1836 anzugehören.

Die verschiedenen Formen, welche hier für das Gesetz der Wechselwirkungen zwischen Galvanischen Stromelementen angenommen werden, ergeben sich alle aus dem besonders in Nr. 20. hervorgehobenen Princip der Umtauschbarkeit des Magnetismus mit galvanischen Strömen. Die in diesem Briefe angedeuteten Untersuchungen von \textsc{Wilhelm Weber} bilden die Vorarbeiten zu der (im Jahre 1846, in der ersten Abhandlung über Electrodynamische Maassbestimmungen, vollendeten) Aufstellung einer Theorie, nach welcher die ganze Wechselwirkung zwischen zwei (mit dem entsprechenden Vorzeichen versehenen $e$, $e'$) electrischen Theilchen, in der gegenseitigen Entfernung $r$, durch
\[
ee'\left(\frac1{rr}-\frac1{cc}\frac1{rr}\frac{\mathrm dr^2}{\mathrm dt^2}+\frac2{cc}\frac1r\frac{\mathrm ddr}{\mathrm dt^2}\right)
\]
gemessen wird und ein positiver Werth dieser Grösse eine Abstossung, ein negativer eine Anziehung bedeutet. In dem Ausdrucke bezeichnet $t$ die Zeit, $c$ eine Geschwindigkeit, welche \textsc{Kohlrausch} und \textsc{Weber} durch Untersuchungen (1855) zur Zurückführung der Stromintensitäts-Messungen auf mechanisches Maass gleich $439450.10^6\,\dfrac{\text{Millimeter}}{\text{Secunde}}$ gefunden haben.

\SourceLeaf{644}

Dem Lehrsatze in Nr. 4 ist eine rein geometrische Einkleidung gegeben; wegen seiner Wichtigkeit für die Theorie der galvanischen Ströme glaubte ich ihm diese Stelle zuweisen zu müssen. Das Integral, durch welches die Anzahl der Umschlingungen der geschlossenen Curve $s$ mit dem System geschlossener Curven $s'$ bestimmt wird, gibt nemlich, wenn statt $\mathrm ds'$ die Elemente aller im Raume vorhandenen geschlossenen galvanischen Ströme gesetzt werden, die algebraische Summe der Intensitäten derjenigen unter diesen Strömen, welche eine von $s$ begrenzte aber im übrigen beliebig bestimmt angenommene Fläche durchdringen. Das Integral selbst ist aber nach dieser Deutung der $\mathrm ds'$ gleich $\dfrac1{4\pi}\int\dfrac{\mathrm dV}{\mathrm ds}\mathrm ds$, wenn $V$ die Potentialfunction für die magnetischen Wirkungen der Ströme $s'$ wie in Nr. 9 bezeichnet. Der Satz bildet also das Analogon zu dem von \textsc{Gauss} in der Abhandlung über die Attraction der Ellipsoide aufgestellten, welcher die innerhalb einer geschlossenen Fläche $(\omega)$ befindliche Masse aus der zur Fläche nach innen gerichteten Normalkräften ihrer Attraction $\left(\dfrac{\mathrm dV}{\mathrm dN}\right)$ durch $\dfrac1{4\pi}\int\dfrac{\mathrm dV}{\mathrm dN}\mathrm d\omega$ bestimmt.

Die Ermittelung des angedeuteten Werthes des obigen Integrals $\dfrac1{4\pi}\allowbreak\int\dfrac{\mathrm dV}{\mathrm ds}\mathrm ds$ ergibt sich z. B. wenn man die Integral-Ausdrucke für die Derivirten von $V$ nach den Coordinaten verwandelt in Integrale, welche sich über irgend beliebig bestimmt angenommene von den einzelnen Stromleitern $s'$ begrenzte Flächen $\omega$ erstrecken. Die dadurch erhaltene Form für die Derivirte von $V$ nach $s$ lässt nach einem im Art. 38 der allgemeinen Theorie des Erdmagnetismus angedeuteten Satze, welcher den Unterschied der Werthe der Potentialfunction für eine auf beiden Seiten mit entgegengesetztem magnetischen Fluidum in geeigneter Weise belegte Fläche und zwar der Werthe an entsprechenden Stellen der beiden Seiten der Fläche angibt, unmittelbar erkennen, dass das gesuchte Integral gleich ist der algebraischen Summe der Intensitäten der Ströme, welche in den Begrenzungslinien der von der Curve $s$ durchsetzten Flächen $\omega'$ sich bewegen.

Die Verwandlung der über eine geschlossene Curve $s$ ausgedehnten Integrale in solche, die sich auf eine von $s$ begrenzte Fläche $\omega$ beziehen, kann mit Hülfe des Satzes ausgeführt werden, dass für irgend welche rechtwinklige gerad- oder krummlinige Coordinaten $\xi,\eta,\zeta$, die also das Quadrat des Längenelements allgemein durch einen Ausdruck von der Form
\[
\xi'\xi'\mathrm d\xi^2+\eta'\eta'\mathrm d\eta^2+\zeta'\zeta'\mathrm d\zeta^2
\]
darstellen, und für beliebige mit ihren ersten Derivirten in den Punkten der Fläche $\omega$ stetig veränderliche Functionen $\lambda,\mu,\nu$ der Coordinaten $\xi,\eta,\zeta$ immer
\[
\begin{aligned}
&\int\left(\lambda\frac{\mathrm d\xi}{\mathrm ds}+\mu\frac{\mathrm d\eta}{\mathrm ds}+\nu\frac{\mathrm d\zeta}{\mathrm ds}\right)\mathrm ds\\
&=\int\left\{\left(\frac{\mathrm d\mu}{\mathrm d\zeta}-\frac{\mathrm d\nu}{\mathrm d\eta}\right)\frac{\xi'}{\eta'\zeta'}\frac{\mathrm d\xi}{\mathrm dn}+\left(\frac{\mathrm d\nu}{\mathrm d\xi}-\frac{\mathrm d\lambda}{\mathrm d\zeta}\right)\frac{\eta'}{\zeta'\xi'}\frac{\mathrm d\eta}{\mathrm dn}\right.\\
&\qquad\left.+\left(\frac{\mathrm d\lambda}{\mathrm d\eta}-\frac{\mathrm d\mu}{\mathrm d\xi}\right)\frac{\zeta'}{\xi'\eta'}\frac{\mathrm d\zeta}{\mathrm dn}\right\}\mathrm d\omega
\end{aligned}
\]
ist, wenn $\xi,\eta,\zeta$ im ersten Integral die Coordinaten eines Punktes des Längenelements $\mathrm ds$, im zweiten $\xi,\eta,\zeta$ die Coordinaten eines Punktes des Flächenelements $\mathrm d\omega$ und $n$ die Normale zu diesem Flächenelement bedeuten. Die positive Richtung der Normale ist so zu wählen, dass, wenn $\mathrm dt$ das erste Element einer von einem Punkte des $\mathrm ds$ zu diesem selbst normal aber in der Fläche $\omega$ liegenden Curve bezeichnet, die positiven Richtungen der $\xi'\mathrm d\xi$, $\eta'\mathrm d\eta$, $\zeta'\mathrm d\zeta$ durch stetige Verschiebung der Lage des Coordinatensystems im Raume der Reihe nach mit den positiven Richtungen der $\mathrm dn$, $\mathrm ds$, $\mathrm dt$ zur Deckung gebracht werden können.

\SourceLeaf{645}

Dieser Satz gibt durch wiederholte Anwendung auch den Beweis von \textsc{Ampères} Fundamentalsatz in der allgemeinen Form, dass unmittelbar die Potentialfunction für die Wechselwirkung zwischen den auf bestimmte Weise mit magnetischem Fluidum belegten Flächen zurückgeführt wird auf die Potentialfunction für die Wechselwirkung zwischen galvanischen Strömen, die nach Lage und Intensität durch jene Flächen und die Magnetisirung bestimmt sind.

Dem in Nr. 9. aufgestellten Beweise für die Gleichheit der Werthe der verschiedenen Ausdrücke für die Potentialfunction $V$ kann man eine symmetrische Form geben, wenn man die Function $R$
\[
\begin{aligned}
={}&xx\operatorname{arctang}\frac{yz}{xr}+yy\operatorname{arctang}\frac{zx}{yr}+zz\operatorname{arctang}\frac{xy}{zx}\\
&+2yzi\operatorname{arctang}\frac{xi}r+2zxi\operatorname{arctang}\frac{yi}r+2xyi\operatorname{arctang}\frac{zi}r
\end{aligned}
\]
worin $i$ statt $\BareRoot{-1}$ gesetzt ist, einführt und berücksichtigt, dass die Gleichungen
\[
\begin{array}{ll}
\dfrac{\mathrm ddR}{\mathrm dx^2}=2\operatorname{arctang}\dfrac{yz}{xr},&\dfrac{\mathrm ddR}{\mathrm dy\mathrm dz}=2i\operatorname{arctang}\dfrac{xi}r\\[5pt]
\dfrac{\mathrm ddR}{\mathrm dy^2}=2\operatorname{arctang}\dfrac{zx}{yr},&\dfrac{\mathrm ddR}{\mathrm dz\mathrm dx}=2i\operatorname{arctang}\dfrac{yi}r\\[5pt]
\dfrac{\mathrm ddR}{\mathrm dz^2}=2\operatorname{arctang}\dfrac{xy}{zr}.&\dfrac{\mathrm ddR}{\mathrm dx\mathrm dy}=2i\operatorname{arctang}\dfrac{zi}r
\end{array}
\]
\[
\frac{\mathrm ddR}{\mathrm dx^2}+\frac{\mathrm ddR}{\mathrm dy^2}+\frac{\mathrm ddR}{\mathrm dz^2}=(2m+1)\pi,\qquad\frac{\mathrm d^3R}{\mathrm dx\mathrm dy\mathrm dz}=-2\frac1r
\]
Statt haben. Durch die Derivirten der Function $R(x,y,z)$ können in endlicher Form auch die Potentialfunctionen für die magnetische Wirkung solcher galvanischer Ströme dargestellt werden, deren Leiter aus geradlinigen den Axen eines rechtwinkligen Coordinatensystems parallelen linearen Theilen bestehen.

Die von \textsc{Gauss} bei der Bestimmung einer Abtheilung eines getheilten Maassstabes in Theilen des ganzen Maassstabes angewandte Anordnung der Längen-Comparirungen danken wir der Aufzeichnung, die sich der Herr Geh. Hofrath \textsc{Weber} im Jahre 1839 oder 1840 gemacht hat.

Die über die Beugungserscheinungen angestellten theoretischen Untersuchungen sind wahrscheinlich durch das von \textsc{F. M. Schwerd} im Jahre 1835 herausgegebene diesen Gegenstand betreffende Werk veranlasst. Die beiden für die Wirkung eines leuchtenden Punkts $P$ auf einen Punkt $p$ aufgestellten allgemeinen Formeln sind nicht identisch; die allgemeine Verwandlung solcher Flächen-Integrale, deren Elemente von der Lage der durch einen Punkt des zugehörigen Flächentheils $\mathrm ds$ und durch die Punkte $P$ und $p$ gehenden Ebene nicht abhangen, in solche Curven-Integrale, deren Elemente ebenfalls von der Lage der durch einen Punkt des zugehörigen Theilchens der Begrenzungslinie $u$ und durch die Punkte $P$ und $p$ gehenden Ebene nicht abhangen, deren Differentiale aber eine Änderung allein des Winkels $\theta$ bedeuten, welchen jene Ebene mit einer durch $P$ und $p$ gelegten festen Ebene einschliesst, ergibt sich aus der Gleichung
\SourceLeaf{646}
\[
\begin{aligned}
\int Q\mathrm d\theta=\int\frac{h.Q.\sin v.\mathrm du}{rR\sin w}
={}&\int\frac h{rR}.\frac1{2\sin\frac12w^2}.\frac{\mathrm dQ}{\mathrm d(R-r)}\frac{\mathrm d(R+r)}{\mathrm d\rho}.\mathrm ds\\
&-\int\frac h{rR}.\frac1{2\cos\frac12w^2}.\frac{\mathrm dQ}{\mathrm d(R+r)}.\frac{\mathrm d(R-r)}{\mathrm d\rho}\,\mathrm ds
\end{aligned}
\]
die einen speciellen Fall des in der vorhergehenden Bemerkung erwähnten Satzes bildet, wenn nemlich $Q$ eine von $R$ und $r$ allein abhängige mit ihren nach $R+r$ und $R-r$ genommenen partiellen Derivirten für die Punkte der Fläche $s$ stetig veränderliche Grösse bedeutet, ferner $w$ genauer als im Text dahin bestimmt ist, dass es den Winkel zwischen $R$ und $r$ bezeichnet, den die mit den Richtungen des fortschreitenden Lichtstrahls übereinstimmend angenommenen positiven Richtungen jener Linien einschliessen.

\begin{flushright}\textsc{Schering.}\end{flushright}

\clearpage
\SourceLeaf{647}
\section*{INHALT.}
\addcontentsline{toc}{section}{Inhalt}
\begin{center}\bfseries GAUSS WERKE BAND V.\par MATHEMATISCHE PHYSIK.\end{center}
\begingroup\fontsize{9}{11}\selectfont\raggedright
\par\Needspace{5\baselineskip}\medskip\noindent\textit{Abhandlungen}\par\smallskip
\noindent\hangindent=1em Theoria attractionis corporum sphaeroidicorum ellipticorum homogeneorum \unskip\hspace{1em plus 1fill}\mbox{1813 März . .\quad Seite 1}\par\smallskip
\noindent\hangindent=1em Uber ein neues allgemeines Grundgesetz der Mechanik \unskip\hspace{1em plus 1fill}\mbox{1829\quad — 23}\par\smallskip
\noindent\hangindent=1em Principia generalia theoriae figurae fluidorum in statu aequilibrii . . .\unskip\hspace{1em plus 1fill}\mbox{1829 Sept. . .\quad — 29}\par\smallskip
\noindent\hangindent=1em Intensitas vis magneticae terrestris ad mensuram absolutam revocata . . .\unskip\hspace{1em plus 1fill}\mbox{1832 Dec. . .\quad — 79}\par\smallskip
\noindent\hangindent=1em Allgemeine Theorie des Erdmagnetismus . . . .\unskip\hspace{1em plus 1fill}\mbox{1838\quad 119}\par\smallskip
\noindent\hangindent=1em Allgemeine Lehrsätze in Beziehung auf die im verkehrten Verhältnisse des Quadrats der Entfernung wirkenden Anziehungs- und Abstossungs-Kräfte \unskip\hspace{1em plus 1fill}\mbox{1839\quad — 195}\par\smallskip
\noindent\hangindent=1em Dioptrische Untersuchungen . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1840 Dec. . .\quad — 243}\par\smallskip
\par\Needspace{5\baselineskip}\medskip\noindent\textit{Anzeigen eigner Abhandlungen.}\par\smallskip
\noindent\hangindent=1em Theoria attractionis corporum sphaeroidicorum ellipticorum homogeneorum .\unskip\hspace{1em plus 1fill}\mbox{1813 April . .\quad — 279}\par\smallskip
\noindent\hangindent=1em Principia generalia theoriae figurae fluidorum in statu aequilibrii . . . .\unskip\hspace{1em plus 1fill}\mbox{1829 Oct. . .\quad — 287}\par\smallskip
\noindent\hangindent=1em Intensitas vis magneticae terrestris ad mensuram absolutam revocata . . .\unskip\hspace{1em plus 1fill}\mbox{1832 Dec. . .\quad — 293}\par\smallskip
\noindent\hangindent=1em Allgemeine Lehrsätze in Beziehung auf die im verkehrten Verhältnisse u. s. w. \unskip\hspace{1em plus 1fill}\mbox{1840 März .\quad — 305}\par\smallskip
\noindent\hangindent=1em Dioptrische Untersuchungen . . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1841 Jan. . .\quad — 309}\par\smallskip
\par\Needspace{5\baselineskip}\medskip\noindent\textit{Verschiedene Aufsätze über Magnetismus.}\par\smallskip
\noindent\hangindent=1em Erdmagnetismus und Magnetometer . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1836\quad — 315}\par\smallskip
\noindent\hangindent=1em Einleitung für die Zeitschrift: Resultate u. s. w. . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1836\quad — 345}\par\smallskip
\noindent\hangindent=1em Ein neues Hülfsmittel für die magnetischen Beobachtungen . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1837 Oct\quad — 352}\par\smallskip
\noindent\hangindent=1em Uber ein neues, zunächst zur unmittelbaren Beobachtung der Veränderungen in der Intensität des horizontalen Theils des Erdmagnetismus bestimmten Instruments . . . . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1837\quad — 357}\par\smallskip
\noindent\hangindent=1em Anleitung zur Bestimmung der Schwingungsdauer einer Magnetnadel . .\unskip\hspace{1em plus 1fill}\mbox{1837\quad — 374}\par\smallskip
\noindent\hangindent=1em Über ein Mittel die Beobachtung von Ablenkungen zu erleichtern . .\unskip\hspace{1em plus 1fill}\mbox{1839\quad — 395}\par\smallskip
\noindent\hangindent=1em Zur Bestimmung der Constanten des Bifilarmagnetometers . . . . .\unskip\hspace{1em plus 1fill}\mbox{1840\quad — 404}\par\smallskip
\noindent\hangindent=1em Vorschriften zur Bestimmung der magnetischen Wirkung, welche ein Magnetstab in der Ferne ausübt . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1840\quad — 427}\par\smallskip
\SourceLeaf{648}
\noindent\hangindent=1em Über die Anwendung des Magnetometers zur Bestimmung der absoluten Declination . . . . . . . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1841\quad Seite 436}\par\smallskip
\noindent\hangindent=1em Beobachtungen der magnetischen Inclination in Göttingen . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1841\quad — 444}\par\smallskip
\par\Needspace{5\baselineskip}\medskip\noindent\textit{Aufsätze über verschiedene Gegenstände der mathematischen Physik.}\par\smallskip
\noindent\hangindent=1em Fundamentalgleichungen für die Bewegung schwerer Körper auf der rotirenden Erde . . . . . . . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1803\quad — 495}\par\smallskip
\noindent\hangindent=1em Über die achromatischen Doppelobjective besonders in Rücksicht der vollkommenern Aufhebung der Farbenzerstreuung . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1817 Dec. . .\quad — 504}\par\smallskip
\noindent\hangindent=1em Brief an \textsc{Brandes} über denselben Gegenstand . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1831\quad — 509}\par\smallskip
\noindent\hangindent=1em Berichtigung der Stellung der Schneiden einer Waage . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1837 März . .\quad — 511}\par\smallskip
\par\Needspace{5\baselineskip}\medskip\noindent\textit{Physicalische Beobachtungen.}\par\smallskip
\noindent\hangindent=1em Nordlicht am 7. Januar 1831 . . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1831 Febr. . .\quad — 517}\par\smallskip
\noindent\hangindent=1em Magnetisches Observatorium in Göttingen . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1834 Aug. . .\quad — 519}\par\smallskip
\noindent\hangindent=1em Beobachtungen der magnetischen Variation in Göttingen und Leipzig . .\unskip\hspace{1em plus 1fill}\mbox{1834 Oct. . .\quad — 523}\par\smallskip
\noindent\hangindent=1em Magnetisches Observatorium in Göttingen . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1835 März . .\quad — 528}\par\smallskip
\noindent\hangindent=1em Beobachtungen der magnetischen Variation in Copenhagen und Mailand .\unskip\hspace{1em plus 1fill}\mbox{1835 März . .\quad — 537}\par\smallskip
\noindent\hangindent=1em Magnetisches Observatorium in Göttingen . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1836 Juni . .\quad — 540}\par\smallskip
\noindent\hangindent=1em Das in den Beobachtungsterminen anzuwendende Verfahren . . . . .\unskip\hspace{1em plus 1fill}\mbox{1836\quad — 541}\par\smallskip
\noindent\hangindent=1em Auszug aus dreijährigen täglichen Beobachtungen der magnetischen Declination zu Göttingen . . . . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1836\quad — 556}\par\smallskip
\noindent\hangindent=1em Erläuterungen zu den Terminszeichnungen und den Beobachtungszahlen .\unskip\hspace{1em plus 1fill}\mbox{1836\quad — 568}\par\smallskip
\noindent\hangindent=1em Erläuterungen zu den Terminszeichnungen und den Beobachtungszahlen .\unskip\hspace{1em plus 1fill}\mbox{1837\quad — 576}\par\smallskip
\noindent\hangindent=1em Der magnetische Südpol der Erde . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1841\quad — 580}\par\smallskip
\par\Needspace{5\baselineskip}\medskip\noindent\textit{Anzeigen nicht eigner Schriften.}\par\smallskip
\noindent\hangindent=1em \textsc{Benzenberg.} Über die \textsc{Dalton}sche Theorie . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1830 Dec. . .\quad — 583}\par\smallskip
\noindent\hangindent=1em \textsc{Fischer.} Künstliche Magnete . . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1832 Sept. .\quad — 591}\par\smallskip
\noindent\hangindent=1em Resultate aus den Beobachtungen des magnetischen Vereins . . . . .\unskip\hspace{1em plus 1fill}\mbox{1837 Juni . .\quad — 595}\par\smallskip
\noindent\hangindent=1em \textsc{Gerling.} Einrichtung des mathematisch-physicalischen Instituts . . .\unskip\hspace{1em plus 1fill}\mbox{1842 April .\quad — 596}\par\smallskip
\par\Needspace{5\baselineskip}\medskip\noindent\textit{Nachlass.}\par\smallskip
\noindent\hangindent=1em Zur Electrodynamik . . . . . . . . . . . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{\quad — 601}\par\smallskip
\noindent\hangindent=1em Über Kugelfunctionen . . . . . . . . . . . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{\quad — 630}\par\smallskip
\noindent\hangindent=1em Zum Gebrauch des Comparators . . . . . . . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{\quad — 632}\par\smallskip
\noindent\hangindent=1em Allgemeine Formeln für die Wirkung eines leuchtenden Punkts $P$ auf einen Punkt $p$ . .\unskip\hspace{1em plus 1fill}\mbox{\quad — 635}\par\smallskip
\noindent\hangindent=1em Bemerkungen . . . . . . . . . . . . . . . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{\quad — 637}\par\smallskip
\par\medskip\noindent Steindrucktafel zur Theorie des Erdmagnetismus Seite 176.
\endgroup

\bigskip
\begin{center}
GÖTTINGEN,\par
\small GEDRUCKT IN DER DIETERICHSCHEN UNIVERSITÄTS-DRUCKEREI\par
W. FR. KAESTNER.
\end{center}
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Zur vorliegenden Ausgabe}{orig-edition-notice}\hypertarget{orig-edition-notice}{}\zlabel{orig-edition-notice}
\vspace*{.7in}
{\Large Zur vorliegenden Ausgabe\par}
\bigskip
Diese Auswahl folgt dem fünften Band der \textit{Werke} von Carl Friedrich Gauss,
herausgegeben von der Königlichen Gesellschaft der Wissenschaften zu Göttingen, 1867.
Sie umfasst die Blätter \GaussVEditionScope{} des
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Göttinger Digitalisierungszentrums (PPN236006339)}.
Die historischen Inhaltsseiten beschreiben den gesamten Band.
Die geographischen Karten zur Allgemeinen Theorie des Erdmagnetismus
sind in dieser Auswahl nicht enthalten.

\medskip
Die beiden Erläuterungen zu den Terminszeichnungen und den Beobachtungszahlen stehen hier
in der Form der Göttinger Ausgabe, mit ihren Auslassungsstrichen.
Die ursprünglichen Berichte gehören zu den
\href{https://wellcomecollection.org/works/mgyhbnkb}{\textit{Resultaten aus den Beobachtungen des magnetischen Vereins}}
für 1836 und 1837. Die Kupfertafel zum Aufsatz über Copenhagen und Mailand erschien mit
der \href{https://doi.org/10.1002/asna.18350121302}{Erstveröffentlichung von 1835}.

\medskip
Die Transkription, der LaTeX-Satz und die Neuzeichnung mathematischer Figuren
wurden von KI erstellt. Zum Einsatz kamen OpenAI GPT-6 Astra mit der Einstellung max und GPT-6.1 Sol
mit der Einstellung Ultra. Die historischen Verfasser- und Herausgeberangaben
stehen an ihren jeweiligen Stellen im Band.

\clearpage
\endgroup
\clearpage
\markboth{}{}
\pagenumbering{arabic}
\renewcommand{\EdPrefix}{en-}
\pdfbookmark[-1]{Part II. English translation}{en-edition}
\hypertarget{part-en}{}\zlabel{part-en}
\begingroup
\selectlanguage{english}
\setlength{\parindent}{1.2em}\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small THEORY OF ATTRACTION}
\fancyfoot[C]{\thepage}\GaussNewcommand{\headrulewidth}{.25pt}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}\label{\EdPrefix native-#1}}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{\EdPrefix attractionis-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\thefootnote}{*)}
\GaussNewcommand{\HistoricalNote}[1]{\footnote{\csname HistoricalNoteText#1\endcsname}}
\GaussNewcommand{\BareRoot}[2][]{\mathord{{}^{#1}\!\surd}#2}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\raggedbottom
\ifdefined\GaussVSourceHeadBox\else\newsavebox{\GaussVSourceHeadBox}\fi
\GaussNewcommand{\GaussVSourceFitHead}[1]{%
  \sbox{\GaussVSourceHeadBox}{\small #1}%
  \ifdim\wd\GaussVSourceHeadBox>.80\headwidth
    \resizebox{.80\headwidth}{!}{\usebox{\GaussVSourceHeadBox}}%
  \else
    \usebox{\GaussVSourceHeadBox}%
  \fi
}
\GaussNewcommand{\GaussVSourceGathering}[1]{\gdef\GaussVSourceGatheringText{#1}}
\GaussNewcommand{\GaussVSourceFoot}{%
  \fancyfoot[R]{\small \GaussVSourceGatheringText\hspace{.10\headwidth}}%
  \GaussNewcommand{\headrulewidth}{0pt}%
}
\GaussNewcommand{\GaussVSourceFolio}[3]{%
  \GaussVSourceGathering{}%
  \fancypagestyle{GaussVSource#1}{%
    \fancyhead{}%
    \fancyhead[C]{\GaussVSourceFitHead{#3}}%
    \fancyhead[#2]{\small #1}%
    \GaussVSourceFoot
  }%
  \thispagestyle{GaussVSource#1}%
}
\fancypagestyle{GaussVSourceTitle}{\fancyhead{}\GaussVSourceFoot}
\GaussNewcommand{\GaussVSourceUnnumbered}{%
  \GaussVSourceGathering{}\thispagestyle{GaussVSourceTitle}%
}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}
\OmitOtherRightstrue


\frontmatter
\thispagestyle{empty}
\pdfbookmark[0]{Title page}{en-edition-title}\hypertarget{en-edition-title}{}\zlabel{en-edition-title}
\begin{center}
\textsc{Carl Friedrich Gauss}\par\smallskip
{\Large Theory of the Attraction of Homogeneous Elliptic Spheroidal Bodies\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont On a New General Fundamental Law of Mechanics\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont General Principles of the Theory of the Shape of Fluids in Equilibrium\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont The Intensity of the Earth's Magnetic Force Expressed in Absolute Units\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont General Theory of Terrestrial Magnetism\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont General Theorems on Forces of Attraction and Repulsion\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont Dioptrical Investigations\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont Notices of the Author’s Own Papers\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont Introduction to the Magnetic Association's 1836 Observations\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont A New Aid for Magnetic Observations\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont A New Instrument for Measuring Changes in Magnetic Intensity\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont Instructions for Determining the Duration of a Magnetic Needle’s Swing\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont On a Way to Make Deflections Easier to Observe\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont On Determining the Constants of the Bifilar Magnetometer\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont Instructions for Determining the Magnetic Effect Exerted by a Bar Magnet at a Distance\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont On Using the Magnetometer to Determine Absolute Declination\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont Observations of Magnetic Inclination in Göttingen\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont Fundamental Equations for the Motion of Heavy Bodies on the Rotating Earth\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont On Achromatic Doublet Objectives\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont Letter from Gauss to Brandes\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont Adjusting the Knife Edges of a Balance\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont Physical Observations\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont Northern Lights on 7 January 1831\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont Magnetic Observatory in Göttingen (August 1834)\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont Observations of Magnetic Variation in Göttingen and Leipzig\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont Magnetic Observations (March 1835)\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont Magnetic Needle in Copenhagen and Milan\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont Letter from Gauss to Schumacher (1836)\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont Procedure for Scheduled Observations\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont Three Years of Daily Declination Observations\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont Plots and Numerical Readings for the Scheduled Observations of 1836\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont Plots and Numerical Readings for the Scheduled Observations of 1837\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont On Wilkes’s Observations near the Magnetic South Pole\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont Review of Benzenberg’s On Dalton’s Theory\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont Review of Fischer’s Instructions for Making Artificial Magnets\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont Review of the Magnetic Association’s 1836 Results\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont The Mathematical and Physical Institute in Marburg\par}
\vspace{0pt}{\fontsize{11}{12}\selectfont On the Mathematical Theory of Electrodynamic Effects, §§ 1–21, Spherical Harmonics, On Using the Comparator, Effect of a Luminous Point, Schering’s Remarks, Historical Contents and Imprint\par}
\smallskip
AI-translated from Latin and German, with AI-produced typesetting.\\English edition
\end{center}
\clearpage
%
\thispagestyle{empty}\SourceLeaf{2}
\pdfbookmark[0]{Carl Friedrich Gauss, Works. Volume V}{en-volume-title}\hypertarget{en-volume-title}{}\zlabel{en-volume-title}
\vspace*{1.8in}
\begin{center}
{\fontsize{18}{23}\selectfont CARL FRIEDRICH GAUSS WORKS\par}
\vspace{.5in}
{\Large VOLUME V.\par}
\end{center}
\clearpage
\thispagestyle{empty}\SourceLeaf{3}\SourceLeaf{4}
\begin{center}
{\Large CARL FRIEDRICH GAUSS\par}
\vspace{.3in}
{\Huge WORKS\par}
\vspace{.3in}
{\large FIFTH VOLUME\par}
\vspace{.35in}
\includegraphics[height=2.2in]{en_gauss_portrait_native004.png}\par
\vspace{.35in}
{\normalsize EDITED\par}
\medskip
{\small BY THE\par}
\medskip
{\normalsize ROYAL SOCIETY OF SCIENCES\par}
\medskip
{\small AT\par}
\medskip
{\Large GÖTTINGEN\par}
\medskip
{\large 1867.\par}
\end{center}
\clearpage
\thispagestyle{empty}\SourceLeaf{5}
\pdfbookmark[0]{Theory of attraction. Title}{en-attractionis-title}\hypertarget{en-attractionis-title}{}\zlabel{en-attractionis-title}
\begin{center}
\vspace*{.45in}
{\large THEORY OF THE ATTRACTION OF\par}
\bigskip
{\Large HOMOGENEOUS ELLIPTIC\par}
\bigskip
{\large SPHEROIDAL BODIES\par}
\bigskip
{\normalsize TREATED BY A NEW METHOD\par}
\vspace{.5in}
{\small BY\par}
\vspace{.5in}
{\large CARL FRIEDRICH GAUSS\par}
\vspace{.55in}
{\small PRESENTED TO THE ROYAL SOCIETY OF SCIENCES ON 18 MARCH 1813.\par}
\vfill
\rule{.8\textwidth}{.3pt}\par
\medskip
{\small Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol.~\textsc{ii}\par}
\smallskip
Göttingen \textsc{mdcccxiii}.\par
\medskip
\rule{.8\textwidth}{.3pt}\par
\end{center}
\clearpage
\mainmatter
\pdfbookmark[0]{Theory of the Attraction of Homogeneous Elliptic Spheroidal Bodies}{en-attractionis}\hypertarget{en-attractionis}{}\zlabel{en-attractionis}
\SourceLeaf{7}
\begin{center}
THEORY OF THE ATTRACTION OF\par
\bigskip
HOMOGENEOUS ELLIPTIC SPHEROIDAL BODIES\par
\bigskip
TREATED BY A NEW METHOD.\par
\medskip
\rule{.16\textwidth}{.3pt}
\end{center}
\Article{1}
\par
It is well known that the problem of determining exactly the attraction of a homogeneous elliptic spheroidal body on any given point is one of the most difficult problems of physical astronomy, and that several geometers since \textsc{Newton}’s time have applied themselves to it repeatedly and with great energy. At first the investigation was restricted to a spheroid generated by revolving a half ellipse about either axis. The great \textsc{Newton} himself showed how to find the attraction experienced by a point on the axis and at the same time established the relation between the attractions experienced by points inside the spheroid lying on the same diameter (\textit{Princip. Lib.} I. \textit{Prop.} XCI). Next, the keen-minded \textsc{Mac Laurin} used a most elegant synthesis to determine the attraction on points on the spheroid’s surface or in the extended plane of its equator. This also completed the theory of attraction for points inside the spheroid, since \textsc{Newton}’s theorem readily reduced their case to the attraction on points on the surface (De caussa physica fluxus et refluxus maris, in \textit{Recueil des pièces qui ont remporté les prix de l’acad. roi. des sc. T.} IV; \textit{Treatise of fluxions B.} I. \textit{Ch.} 14). The distinguished \textsc{Lagrange} later showed, no less elegantly, how to obtain by analysis what \textsc{Mac Laurin} had worked out by synthesis. Such questions had previously seemed beyond the reach of analysis. His work thus opened the way to further advances (\textit{Nouv. Mém. de l’Acad. de Berlin} 1773). What still remained to be worked out was the attraction on points outside the spheroid lying on neither the extension of the axis nor that of the equator,
%
\SourceLeaf{8}
and the distinguished \textsc{Legendre} succeeded in completing this most difficult part of the problem (\textit{Recherches sur l’attraction des sphéroïdes homogènes, Mémoires présentés à l’acad. roi. des sc. T.} X.)

\textsc{Mac Laurin} had already begun the most general investigation of the attraction of spheroids that are not generated by revolution, but whose sections by any plane are ellipses. He had stopped, however, at the attraction on points lying on one of the three axes. In the paper just cited, the distinguished \textsc{Legendre} had already conjectured by induction the principal theorem on which the most general solution of the problem chiefly rests. But the distinguished \textsc{Laplace} was the first to succeed in proving everything rigorously and so making the solution complete in every respect (\textit{Hist. de l’acad. roi. des sc. de Paris} 1782; the same solution is repeated in \textit{Théorie du mouvement et de la figure elliptique des planètes} and \textit{Mécanique céleste} Vol. 2).

\expandafter\def\csname HistoricalNoteText008\endcsname{The distinguished \textsc{Lagrange}, for example, judges these two solutions as follows. \textit{Their solutions can only be regarded as masterpieces of analysis. Yet one may still wish for a more direct and simpler solution, and the continuing advances of analysis give reason to hope for one.} Nouv. Mém. de l’acad. de Berlin 1793. p. 263.}
Everyone will surely admire the outstanding elegance and subtle ingenuity of this solution by the distinguished \textsc{Laplace}. Yet the very subtlety and admirable skill with which he overcame the formidable difficulties left geometers wishing for a simpler, less intricate, and more direct solution. The distinguished \textsc{Legendre} did not fully satisfy this wish with his new proof of the principal theorem (\textit{Hist. de l’acad. roi. des sc.} 1788, \textit{Sur les intégrales doubles}), although his exquisite analytical skill deservedly won the approval of all geometers\HistoricalNote{008}. Later the eminent \textsc{Biot} tried to simplify one solution, and the eminent \textsc{Plana} the other (\textit{Mém. de l’institut T.} VI, \textit{Memorie di matematica e di fisica della società italiana T.} XV). Even so, anyone will readily grant that both solutions rank among the most intricate applications of analysis.

We therefore hope that analysts and astronomers will welcome a new solution of this much-celebrated problem that proceeds along an entirely different path and, if we are not mistaken, has a simplicity that leaves nothing further to be desired.

Our solution itself will take up very few pages. Before turning to the problem itself, to which this paper is devoted, we nevertheless think it worthwhile to carry out some preliminary investigations somewhat more generally and explain them at greater length than our purpose in itself would require, since they can also be applied to advantage on other occasions.
%
\SourceLeaf{9}
\Article{2}
\par
We will consider, in the greatest generality, a finite body of any shape, separated from the rest of infinite space by one continuous surface or by several continuous surfaces distinct from one another (if the body happens to enclose one or more cavities). We will call the totality of these surfaces simply the surface of the body. Imagine this surface divided into an infinity of elements $\mathrm{d}s$. Let $P$ be a point of the element $\mathrm{d}s$, and let its coordinates referred to three mutually perpendicular planes be denoted by $x,y,z$. Let $PX,PY,PZ$ be straight lines parallel to the respective coordinate axes and directed toward the sides on which the coordinates are assumed to take positive increments. Let $PQ$ further be the outward-directed normal to the surface. Let $M$ be the attracted point, situated anywhere, let its coordinates be $a,b,c$, and let the distance $PM$ (always to be taken as positive) be $=r$. We will denote the angles that the line $PM$ makes with $PX,PY,PZ$ by $MX,MY,MZ$, and the angles between $PQ$ and $PX,PY,PZ,PM$ by $QX,QY,QZ,QM$. All this refers to points of the surface without specifying which points. Whenever we need to deal with several definite points of the surface, we will use the same symbols distinguished by primes.

\Article{3}
\par
Imagine a plane perpendicular to the $x$-coordinate axis, situated so that, if its equation is written as $x=\alpha$, $\alpha$ is less than the least value of the coordinate $x$ on the surface of the body. The body projected onto this plane will trace a finite figure there, which we suppose divided into infinitely many elements $\mathrm{d}\Sigma$. In the element $\mathrm{d}\Sigma$, erect a perpendicular at a point $\Pi$ (thus parallel to the $x$-coordinate axis) that intersects the body at the points $P',P'',P'''$ etc. The number of these points will evidently be even. Also erect perpendiculars to the plane at every point on the boundary of the element $\mathrm{d}\Sigma$. They will form a cylindrical surface in the broader sense and cut out elements $\mathrm{d}s',\mathrm{d}s'',\mathrm{d}s'''$ etc. from the surface of the body. The element $\mathrm{d}\Sigma$ will be the projection of each of the elements $\mathrm{d}s',\mathrm{d}s'',\mathrm{d}s'''$ etc. Hence $\mathrm{d}\Sigma=\pm\mathrm{d}s'.\cos QX'=\pm\mathrm{d}s''.\cos QX''=\pm\mathrm{d}s'''.\cos QX'''$ etc., with the upper or lower sign applying according as the cosine is that of an acute or an obtuse angle. Since the perpendicular evidently enters the body at $P'$, leaves it at $P''$, enters it again at $P'''$, and so on, it is easy to see that $QX'$ is obtuse, $QX''$ acute, $QX'''$ obtuse, and so on, so that we have
%
\SourceLeaf{10}
\[
\mathrm{d}\Sigma=-\mathrm{d}s'.\cos QX'=+\mathrm{d}s''.\cos QX''=-\mathrm{d}s'''.\cos QX'''\text{ etc.}
\]
and therefore, since the number of parts is even,
\[
\mathrm{d}s'.\cos QX'+\mathrm{d}s''.\cos QX''+\mathrm{d}s'''.\cos QX'''+\text{ etc.}=0
\]
\par
By treating all the remaining elements $\mathrm{d}\Sigma$ in the same way and summing, we obtain
\par\medskip\Needspace{4\baselineskip}
\begin{center}THEOREM ONE.\end{center}
\par
\textit{The integral $\int\mathrm{d}s\cos QX$ taken over the whole surface of the body is $=0$.}
\par
More generally, the same method shows that the integral
\[
\int(T\cos QX+U\cos QY+V\cos QZ)\mathrm{d}s
\]
vanishes if $T,U,V$ denote rational functions of $y,z$ alone, of $x,z$ alone, and of $x,y$ alone, respectively.

\Article{4}
\par
Since the volumes of the portions of the cylinder from our plane to the respective points $P',P'',P'''$ and so on are $=\mathrm{d}\Sigma.(x'-\alpha)$, $\mathrm{d}\Sigma.(x''-\alpha)$, $\mathrm{d}\Sigma.(x'''-\alpha)$ etc., the part of the volume of the body that lies inside the cylinder will be
\[
\begin{aligned}
&=-x'\mathrm{d}\Sigma+x''\mathrm{d}\Sigma-x'''\mathrm{d}\Sigma+\text{ etc.}\\
&=\mathrm{d}s'.x'\cos QX'+\mathrm{d}s''.x''\cos QX''+\mathrm{d}s'''.x'''\cos QX'''+\text{ etc.}
\end{aligned}
\]
and summing over all $\mathrm{d}\Sigma$ we obtain
\par\medskip\Needspace{4\baselineskip}
\begin{center}THEOREM TWO.\end{center}
\par
\textit{The entire volume of the body is expressed by the integral $\int\mathrm{d}s.x\cos QX$ taken over the whole surface.}
\par
Evidently the same volume can also be expressed by $\int\mathrm{d}s.y\cos QY$ or by $\int\mathrm{d}s.z\cos QZ$.

\Article{5}
\par
First imagine the entire cylinder filled with matter of uniform density, and let us see how much attraction each of its elements exerts on point $M$\SourceLeaf{11}. Divide the cylinder into elementary cylinders by planes infinitely close to one another and parallel to the base. One such elementary cylinder, at the point whose coordinates are $\xi,\eta,\zeta$, can be expressed by $\mathrm{d}\Sigma.\mathrm{d}\xi$. Its distance from point $M$ will be
\[
=\BareRoot{((a-\xi)^2+(b-\eta)^2+(c-\zeta)^2)}=\rho
\]
Hence its attraction on point $M$ can be expressed by $\mathrm{d}\Sigma.\mathrm{d}\xi.f\rho$, where the function $f\rho$ denotes the law of attraction. Since throughout the cylinder only $\xi$ is to be regarded as variable, we have $\rho\mathrm{d}\rho=-(a-\xi)\mathrm{d}\xi$, and consequently the attraction of the element is $=-\frac{\rho f\rho.\mathrm{d}\rho.\mathrm{d}\Sigma}{(a-\xi)}$. Resolving this attraction into three components parallel and opposite to the coordinate axes $x,y,z$, we find that the first is $=-f\rho.\mathrm{d}\rho.\mathrm{d}\Sigma$. Thus, denoting the integral $\int f\rho.\mathrm{d}\rho$ by $F\rho$, the attraction of the cylinder from the base $\mathrm{d}\Sigma$ up to the point whose first coordinate is $=\xi$, exerted on point $M$ along the $x$-coordinate axis, will be $=-(F\rho-\mathrm{Const.})\mathrm{d}\Sigma=-(F\rho-FR)\mathrm{d}\Sigma$, if $R$ is taken to denote the distance of the base $\mathrm{d}\Sigma$ from point $M$. It follows that this same component of the attraction from all the parts of the body lying inside the cylinder is
\[
\begin{aligned}
&=(Fr'-Fr''+Fr'''-\text{ etc.})\mathrm{d}\Sigma\\
&=-Fr'.\mathrm{d}s'.\cos QX'-Fr''.\mathrm{d}s''.\cos QX''-Fr'''.\mathrm{d}s'''.\cos QX'''-\text{ etc.}
\end{aligned}
\]
\par
Extending this reasoning to all elements $\mathrm{d}\Sigma$, we obtain
\par\medskip\Needspace{4\baselineskip}
\begin{center}THEOREM THREE.\end{center}
\par
\textit{The attraction that the body exerts on point $M$ in the direction parallel and opposite to the $x$-coordinate axis is expressed by the integral $-\int Fr.\mathrm{d}s.\cos QX$ taken over the whole surface.}
\par
{\rightskip=0pt plus 3em Evidently, in exactly the same way, the attraction along the other two principal directions is expressed by the integrals $-\int Fr.\mathrm{d}s.\cos QY$, $-\int Fr.\mathrm{d}s.\cos QZ$.\par}

\Article{6}
\par
We will now approach the matter by another route. Imagine a spherical surface of radius $=1$ drawn about the center $M$ and divided into infinitely small elements. Let $\Pi$ be a point on this surface belonging to the small patch $\mathrm{d}\Sigma$ on it. Draw the radius $M\Pi$ and, if necessary, extend it indefinitely beyond the surface of the sphere. Let $P',P'',P''$ etc. be the points at which this radius successively intersects the surface of our body, excluding point $M$ itself if it happens to lie on the surface. The number of these
%
\SourceLeaf{12}
points will therefore be even or odd according as $M$ lies outside or within the solid part of the body. Evidently, the case in which $M$ lies on the surface of the body itself is to be counted with the former or the latter case according as the radius $M\Pi$ initially goes away from the solid part of the body or enters it. Next, imagine straight lines drawn from $M$ to the boundary of the small patch $\mathrm{d}\Sigma$. They will form a conical surface (in the broader sense) and will define on the surface of our body at the points $P',P'',P'''$ etc., respectively, the small patches $\mathrm{d}s',\mathrm{d}s'',\mathrm{d}s'''$ etc. Finally, through the points $P',P'',P'''$ etc. draw small portions of spherical surfaces about the center $M$ with radii
\[
MP'=r',\quad MP''=r'',\quad MP'''=r'''\text{ etc.}
\]
and let the small patches that the cone cuts out from them be $\mathrm{d}\sigma',\mathrm{d}\sigma'',\mathrm{d}\sigma'''$ etc. We will regard all these small patches $\mathrm{d}\Sigma,\mathrm{d}s',\mathrm{d}\sigma'$ etc. as positive. With these preliminaries we have
\[
\mathrm{d}\Sigma=\frac{\mathrm{d}\sigma'}{r'r'}=\frac{\mathrm{d}\sigma''}{r''r''}=\frac{\mathrm{d}\sigma'''}{r'''r'''}\text{ etc.}
\]
The small patch $\mathrm{d}\sigma'$ can be regarded as the projection of the small patch $\mathrm{d}s'$ onto a plane normal to the straight line $P'M$. Hence $\mathrm{d}\sigma'=\pm\mathrm{d}s'.\cos MQ'$, taking the upper or lower sign according as $MQ'$ is acute or obtuse. The former case occurs whenever the straight line drawn from $P'$ to $M$ goes away from the body, that is, whenever $M$ lies outside the body. The latter occurs whenever the straight line $P'M$ enters the body at $P'$, that is, whenever $M$ lies inside the body. Likewise $\mathrm{d}\sigma''=\mp\mathrm{d}s''\cos MQ''$, $\mathrm{d}\sigma'''=\pm\mathrm{d}s'''.\cos MQ'''$ etc. It follows that
\par
I.\quad If $M$ lies outside the body, we have
\[
\begin{aligned}
\mathrm{d}s'.\cos MQ'&=+r'r'\mathrm{d}\Sigma\\
\mathrm{d}s''.\cos MQ''&=-r''r''\mathrm{d}\Sigma\\
\mathrm{d}s'''.\cos MQ'''&=+r'''r'''\mathrm{d}\Sigma\\
&\text{etc.}
\end{aligned}
\]
\par
II.\quad If, however, $M$ lies inside the body, we have
\[
\begin{aligned}
\mathrm{d}s'.\cos MQ'&=-r'r'\mathrm{d}\Sigma\\
\mathrm{d}s''.\cos MQ''&=+r''r''\mathrm{d}\Sigma\\
\mathrm{d}s'''.\cos MQ'''&=-r'''r'''\mathrm{d}\Sigma\\
&\text{etc.}
\end{aligned}
\]
\par
In case I, then, we have (because the number of equations is even)
%
\SourceLeaf{13}
\[
\frac{\mathrm{d}s'.\cos MQ'}{r'r'}+\frac{\mathrm{d}s''.\cos MQ''}{r''r''}+\frac{\mathrm{d}s'''.\cos MQ'''}{r'''r'''}+\text{ etc.}=0
\]
whereas in case II (because the number of equations is odd) we have
\[
\frac{\mathrm{d}s'.\cos MQ'}{r'r'}+\frac{\mathrm{d}s''.\cos MQ''}{r''r''}+\frac{\mathrm{d}s'''.\cos MQ'''}{r'''r'''}+\text{ etc.}=-\mathrm{d}\Sigma
\]
\par
Treating all elements $\mathrm{d}\Sigma$ in the same way and summing, we will evidently have on the left the integral $\int\frac{\mathrm{d}s.\cos MQ}{rr}$ taken over the whole surface of the body. On the right we will have $0$ in the former case and in the latter the entire area of the spherical surface of radius $=1$ with a minus sign, that is, $-4\pi$, where $\pi$ denotes half the circumference of a circle of radius $=1$.

The case in which $M$ lies on the surface of the body itself must be discussed separately. Imagine the plane tangent to the surface of the body at point $M$. It divides the spherical surface into two equal hemispheres, one on the same side of the plane as the solid part of the body at $M$, the other on the opposite side. For all the elements $\mathrm{d}\Sigma$ in the first hemisphere, point $M$ must be regarded as an interior point, and for the remaining elements as an exterior point. It is clear from this that summing all the expressions
\[
\frac{\mathrm{d}s'.\cos MQ'}{r'r'}+\frac{\mathrm{d}s''.\cos MQ''}{r''r''}+\frac{\mathrm{d}s'''.\cos MQ'''}{r'''r'''}+\text{ etc.}
\]
gives only half the area of the sphere with a minus sign. Thus we establish
\par\medskip\Needspace{4\baselineskip}
\begin{center}THEOREM FOUR.\end{center}
\par
\textit{The integral $\int\frac{\mathrm{d}s.\cos MQ}{rr}$ taken over the whole surface of the body is $=0$, $=-2\pi$, or $=-4\pi$, according as $M$ lies outside the body, on its surface, or inside it.}
\par
{\rightskip=0pt plus 1em\noindent\hspace*{\parindent}The same reasoning also shows that, in general, the integral $\int\frac{P\mathrm{d}s.\cos MQ}{rr}$ vanishes in the first case if $P$ denotes any rational function of the quantities $\cos MX$, $\cos MY$, $\cos MZ$.\par}

\Article{7}
\par
The volumes of the conical region from the vertex as far as the respective points $P',P'',P'''$ etc. are
\[
=\tfrac13r'\mathrm{d}\sigma',\quad\tfrac13r''\mathrm{d}\sigma'',\quad\tfrac13r'''\mathrm{d}\sigma'''\text{ etc.}
\]
or
\[
=\pm\tfrac13r'\mathrm{d}s'.\cos MQ',\quad\mp\tfrac13r''\mathrm{d}s''.\cos MQ'',\quad\pm\tfrac13r'''\mathrm{d}s'''.\cos MQ'''\text{ etc.}
\]
%
\SourceLeaf{14}
with the upper or lower signs applying according as $M$ lies outside or inside the body. In the former case, the portions of the cone from $P'$ to $P''$, from $P'''$ to $P''''$, and so on constitute part of the solid body. In the latter case, the portions from $M$ to $P'$, from $P''$ to $P'''$, and so on do so. In either case, then, the portion of the body lying inside the cone on base $\mathrm{d}\Sigma$ is
\[
=-\tfrac13(r'\mathrm{d}s'.\cos MQ'+r''\mathrm{d}s''.\cos MQ''+r'''\mathrm{d}s'''.\cos MQ'''+\text{ etc.})
\]
Treating all elements $\mathrm{d}\Sigma$ in the same way and summing, we obtain
\par\medskip\Needspace{4\baselineskip}
\begin{center}THEOREM FIVE.\end{center}
\par
\textit{The volume of the whole body is equal to the integral $-\tfrac13\int r\mathrm{d}s.\cos MQ$ taken over the whole surface of the body.}

\Article{8}
\par
Let us now suppose that the body is of uniform density and that each of its elements exerts on point $M$ an attraction proportional to some function of the distance. Then, with $\rho$ denoting the distance of the element from the attracted point, the attraction is expressed by the volume of the element multiplied by $f\rho$. First imagine our cone standing on base $\mathrm{d}\Sigma$, entirely filled with matter and divided into infinitely many elements by spherical surfaces infinitely close to one another and drawn about the center $M$. Such an element, at the sphere whose radius is $=\rho$, is expressed by $\rho\rho\mathrm{d}\rho.\mathrm{d}\Sigma$, and the force with which it acts on $M$ by $\mathrm{d}\Sigma.\rho\rho f\rho.\mathrm{d}\rho$. Thus, denoting the integral $\int\rho\rho f\rho.\mathrm{d}\rho$ by $\Phi\rho$, we see that $\mathrm{d}\Sigma.(\Phi\rho-\Phi0)$ expresses the attraction that the part of the cone extending from the vertex as far as distance $\rho$ exerts on point $M$, or, more generally, that $\mathrm{d}\Sigma.(\Phi\rho'-\Phi\rho)$ expresses the attraction of the cone between the distances $\rho$ and $\rho'$ from the vertex. All the parts of our body lying inside the cone will therefore attract point $M$ in direction $M\Pi$ with a force expressed by
\[
\mathrm{d}\Sigma.(-\Phi r'+\Phi r''-\Phi r'''+\text{ etc.})
\]
whenever $M$ lies outside the body, or by
\[
\mathrm{d}\Sigma.(-\Phi0+\Phi r'-\Phi r''+\Phi r'''-\text{ etc.})
\]
whenever $M$ lies inside the body, or equivalently
\par
in the former case by
%
\SourceLeaf{15}
\[
-\frac{\mathrm{d}s'.\Phi r'.\cos MQ'}{r'r'}-\frac{\mathrm{d}s''.\Phi r''.\cos MQ''}{r''r''}-\frac{\mathrm{d}s'''.\Phi r'''.\cos MQ'''}{r'''r'''}-\text{ etc.}
\]
\par
and in the latter case by the same formula, adding the term
\[
-\mathrm{d}\Sigma.\Phi0
\]
\par
Multiplying this expression by $\cos MX$, we obtain the force with which the parts of the body inside the cone attract the point in the direction parallel and opposite to the $x$-coordinate axis. Hence the force with which the whole body acts in the same direction is expressed by the integral $-\int\frac{\mathrm{d}s.\Phi r.\cos MQ.\cos MX}{rr}$ taken over the whole surface of the body, provided the attracted point lies outside the body. But the integral $-\Phi0.\int\mathrm{d}\Sigma.\cos MX$ taken over the whole spherical surface must also be added whenever $M$ lies inside the body. It is also easy to see that, when $M$ lies on the surface of the body, the same integral $-\Phi0.\int\mathrm{d}\Sigma.\cos MX$ must indeed be added, but taken over only half the surface of the sphere. It is taken over the hemisphere bounded by the plane tangent to the surface of the body at $M$ and lying on the same side of that plane as the solid part of the body at point $M$. To determine the value of this integral, let us imagine the solid enclosed by that hemisphere and the plane. Let $\theta$ denote, in general, the angle between a line normal to the surface of this solid and directed outward and a line parallel to the $x$-coordinate axis. By Theorem One the integral $\int\mathrm{d}s.\cos\theta$ taken over the \textit{whole} surface of the solid vanishes. Thus, if the integral taken over the flat part of the surface alone is assumed to be $=J$, the integral taken over the curved part must be $=-J$. But on the curved part $\mathrm{d}s$ coincides with our $\mathrm{d}\Sigma$, and $\theta$ is $=180^0-MX$. Hence the integral $-\int\mathrm{d}\Sigma.\cos MX$ taken over the hemisphere is $=-J$. On the flat part of the surface, however, $\theta$ is evidently constant and equal to the value of $QX$ at point $M$. Thus $J$ is equal to the cosine of this angle multiplied by the area of the plane region, which is $=\pi$. It follows that the integral $-\Phi0.\int\mathrm{d}\Sigma.\cos MX$ taken over the hemisphere defined above is $=-\pi\Phi0.\cos QX$, with $QX$ evaluated at point $M$. In exactly the same way we find that the value of the integral $-\Phi0.\int\mathrm{d}\Sigma.\cos MX$ taken over the other hemisphere is $=+\pi\Phi0.\cos QX$, so that the integral over the whole sphere is $=0$. From all this we obtain
%
\SourceLeaf{16}
\par\medskip\Needspace{4\baselineskip}
\centerline{THEOREM SIX.}\medskip
\par
{\itshape The attraction that the body exerts on point $M$ in the direction parallel and opposite to the $x$-coordinate axis is expressed by the integral
\[
-\int\frac{\mathrm{d}s.\Phi r.\cos MQ.\cos MX}{rr}
\]
taken over the whole surface, whether $M$ lies outside the body or inside it. The term $-\pi\Phi0.\cos QX$ must be added whenever $M$ lies on the surface itself, in which case the particular value that $QX$ has at $M$ is to be used.}\par
Evidently the forces in the directions parallel and opposite to the coordinate axes $y,z$ are likewise expressed by the integrals
\[
-\int\frac{\mathrm{d}s.\Phi r.\cos MQ.\cos MY}{rr},\quad-\int\frac{\mathrm{d}s.\Phi r.\cos MQ.\cos MZ}{rr}
\]
to which $-\pi\Phi0.\cos QY$, $-\pi\Phi0.\cos QZ$ must be added (taking the particular values of the angles at $M$) whenever $M$ lies on the surface of the body.

It is also easy to see that the three forces
\[
-\pi\Phi0.\cos QX,\quad-\pi\Phi0.\cos QY,\quad-\pi\Phi0.\cos QZ
\]
are equivalent to a single force $=-\pi\Phi0$ normal to the surface itself and directed inward.

{\rightskip=0pt plus 3em We could evidently have dispensed with evaluating the integral $-\Phi0.\int\mathrm{d}\Sigma.\cos MX$ if the function $f$ had the appropriate form. It would have to allow us to set $\Phi0=0$. But we preferred to pursue the investigation in full generality. Whenever the attraction is assumed to be inversely proportional to the cube or a higher power of the distance, it is clear that this is impossible and that we necessarily have $\Phi0=-\infty$. It follows that under this assumption a point on the surface of the body is pressed toward the solid with infinite force.\par}

\Article{9}
\par
The integrals we have considered would have had to be taken over the whole volume of the body (triple integrals). By the methods explained so far, we have reduced them, in two different ways, to integrals that need only be taken over the surface of the body. The form of the surface is expressed by an equation between the coordinates $x,y,z$, that is, by the equation $W=0$, where $W$ denotes a function of the variables $x,y,z$ that may be assumed free of irrational terms. Let the differentiation of the function $W$ give
\[
\mathrm{d}W=T\mathrm{d}x+U\mathrm{d}y+V\mathrm{d}z
\]
%
\SourceLeaf{17}
and it is well known that $T,U,V$ are respectively proportional to the cosines of the angles that a line normal to the surface makes with lines parallel to the coordinate axes $x,y,z$, that is, the angles $QX,QY,QZ$. From this we find
\[
\begin{aligned}
\cos QX&=\frac{\pm T}{\BareRoot{(TT+UU+VV)}}\\
\cos QY&=\frac{\pm U}{\BareRoot{(TT+UU+VV)}}\\
\cos QZ&=\frac{\pm V}{\BareRoot{(TT+UU+VV)}}
\end{aligned}
\]
but it remains uncertain whether to take the upper or the lower signs. To decide this, let us take on the line $PQ$, which is normal to the surface at $P$ and directed \textit{outward}, a point $P'$ infinitely close to $P$. Let the distance be $PP'=\mathrm{d}w$. The coordinates of point $P'$ will then be, respectively,
\[
\begin{aligned}
x+\mathrm{d}w.\cos QX&=x+\mathrm{d}x\\
y+\mathrm{d}w.\cos QY&=y+\mathrm{d}y\\
z+\mathrm{d}w.\cos QZ&=z+\mathrm{d}z
\end{aligned}
\]
and hence the increase in the value of the function $W$ from point $P$ (where it is $=0$) to point $P'$ is
\[
\begin{aligned}
&=\mathrm{d}w.(T\cos QX+U\cos QY+V\cos QZ)\\
&=\pm\mathrm{d}w.\BareRoot{(TT+UU+VV)}
\end{aligned}
\]
This shows that the upper signs apply if, on moving away from the solid part of the body, the function $W$ takes a positive value and hence takes a negative value on entering the solid part of the body. The lower signs apply in the opposite case. Indeed, our surface separates the solid part of the body from the rest of empty space and also separates those regions of space where $W$ takes a positive value from those where the function $W$ takes a negative value. Generally speaking, \textit{either} the value of the function $W$ is positive outside the body and negative inside, in which case the upper signs are to be taken, \textit{or} the function $W$ is negative outside and positive inside the body, in which case the lower signs apply.

The cosines of the remaining angles needed in our formulas are obtained even more easily. We have
\[
\begin{aligned}
a&=x+r\cos MX\\
b&=y+r\sin MY\\
c&=z+r\sin MZ
\end{aligned}
\]
%
\SourceLeaf{18}
whence $r=\BareRoot{((a-x)^2+(b-y)^2+(c-z)^2)}$
\[
\begin{aligned}
\cos MX&=\frac{a-x}{r}\\
\cos MY&=\frac{b-y}{r}\\
\cos MZ&=\frac{c-z}{r}
\end{aligned}
\]
Finally, by a well-known theorem, we have
\[
\cos MQ=\cos MX.\cos QX+\cos MY.\cos QY+\cos MZ.\cos QZ
\]
or
\[
\cos MQ=\pm\frac{T(a-x)+U(b-y)+V(c-z)}{r\BareRoot{(TT+UU+VV)}}
\]

\Article{10}
\par
To carry out the integration of the differential expressions over the whole surface, we must now transform them so that they contain only two variables. This can be done by eliminating one of the variables $x,y,z$ using the equation $W=0$, though this usually leads to formulas that are less easy to handle. It is therefore preferable to introduce two new indeterminates $p,q$, so that each of $x$, $y$, and $z$ is regarded as a function of these indeterminates.

\begingroup\rightskip=0pt plus 1em
As soon as definite values are assigned to $p,q$, $x,y,z$ will also be determined. That is, a definite point on the surface of the body will correspond to those values. This correspondence in both directions becomes clearer if we imagine an unbounded plane whose points are given by rectangular coordinates $p,q$. Every point of the plane will then correspond to a point on the surface of the body, and to just one point if the correspondence is arranged so that $x,y,z$ are single-valued functions of the indeterminates $p,q$. Conversely, if $x,y,z$ also determine $p$ and $q$ fully and unambiguously, then clearly there will be just one point of the plane corresponding to each point on the surface of the body. In this case the plane must extend to infinity in every direction to cover the entire surface of the body. Otherwise we need consider only a portion of the plane, with finite or infinite bounds, that represents, as it were, the surface of the body. Imagine that the plane is divided by infinitely many straight lines, some parallel to the axis of abscissas and others perpendicular to it,
%
\SourceLeaf{19}
into rectangular elements. Such an element is enclosed by the points with coordinates
\[
\begin{array}{ll}
p,&q\\
p+\mathrm{d}p,&q\\
p,&q+\mathrm{d}q\\
p+\mathrm{d}p,&q+\mathrm{d}q
\end{array}
\]
Its area will be $=\mathrm{d}p.\mathrm{d}q$, and it corresponds to a parallelogram-shaped element on the surface of the body, enclosed by four points whose respective coordinates will be
\[
\begin{array}{rlll}
\mathrm{I.}&x,&y,&z\\
\mathrm{II.}&x+\lambda\mathrm{d}p,&y+\mu\mathrm{d}p,&z+\nu\mathrm{d}p\\
\mathrm{III.}&x+\lambda'\mathrm{d}q,&y+\mu'\mathrm{d}q,&z+\nu'\mathrm{d}q\\
\mathrm{IV.}&x+\lambda\mathrm{d}p+\lambda'\mathrm{d}q,&y+\mu\mathrm{d}p+\mu'\mathrm{d}q,&z+\nu\mathrm{d}p+\nu'\mathrm{d}q
\end{array}
\]
if we assume that
\[
\begin{aligned}
\mathrm{d}x&=\lambda\mathrm{d}p+\lambda'\mathrm{d}q\\
\mathrm{d}y&=\mu\mathrm{d}p+\mu'\mathrm{d}q\\
\mathrm{d}z&=\nu\mathrm{d}p+\nu'\mathrm{d}q
\end{aligned}
\]
The projections of this area, which we set $=\mathrm{d}s$, onto the three planes normal to the coordinate axes $x,y,z$ are easily found to be, respectively, $=$
\[
\begin{aligned}
&\pm(\mu\nu'-\nu\mu')\mathrm{d}p.\mathrm{d}q\\
&\pm(\nu\lambda'-\lambda\nu')\mathrm{d}p.\mathrm{d}q\\
&\pm(\lambda\mu'-\mu\lambda')\mathrm{d}p.\mathrm{d}q
\end{aligned}
\]
so by a well-known theorem the area of the element itself will be
\[
=\mathrm{d}p.\mathrm{d}q.\BareRoot{((\mu\nu'-\nu\mu')^2+(\nu\lambda'-\lambda\nu')^2+(\lambda\mu'-\mu\lambda')^2)}
\]
\par\endgroup
\par
It follows that each integral given in our six theorems can be reduced to the form $\int S\mathrm{d}p.\mathrm{d}q$, where $S$ is either explicitly or implicitly a function of the two indeterminates $p,q$. The integration is to be extended either over the whole infinite plane or over the portion of it that represents, as it were, the entire surface of our body. The integration itself will be carried out by one device or another, for which no general rules can be given.
%
\SourceLeaf{20}
\par
We also note that, on substituting for $x,y,z$ their values expressed in terms of $p,q$, the function $W$ must necessarily be identically $=0$. Therefore the following must likewise hold identically, that is, independently of the values of $\mathrm{d}p,\mathrm{d}q$.
\[
0=(\lambda T+\mu U+\nu V)\mathrm{d}p+(\lambda'T+\mu'U+\nu'V)\mathrm{d}q
\]
Equivalently, we have
\[
\begin{aligned}
\lambda T+\mu U+\nu V&=0\\
\lambda'T+\mu'U+\nu'V&=0
\end{aligned}
\]
It follows that the quantities $\mu\nu'-\nu\mu'$, $\nu\lambda'-\lambda\nu'$, $\lambda\mu'-\mu\lambda'$ are respectively proportional to $T,U,V$, or to the cosines of the angles $QX,QY,QZ$. This could already have been inferred from what was said above, with the signs still undetermined.

\Article{11}
\par
We turn from these general investigations to elliptic spheroidal bodies, for whose sake they were undertaken. If the origin is taken at the center of the body and the semiaxes are denoted by $A,B,C$, the equation of the surface will be
\[
\frac{xx}{AA}+\frac{yy}{BB}+\frac{zz}{CC}=1
\]
\par
We therefore set $W=\frac{xx}{AA}+\frac{yy}{BB}+\frac{zz}{CC}-1$. It is clear that at every point inside the body $W$ takes a negative value, and at every point outside it a positive value. We further have $T=\frac{2x}{AA}$, $U=\frac{2y}{BB}$, $V=\frac{2z}{CC}$. Thus, setting
\[
\BareRoot{(\frac{xx}{A^4}+\frac{yy}{B^4}+\frac{zz}{C^4})}=\psi
\]
we have
\[
\cos QX=\frac{x}{\psi AA},\quad\cos QY=\frac{y}{\psi BB},\quad\cos QZ=\frac{z}{\psi CC}
\]
\[
\cos QM=\frac{1}{\psi r}(\frac{(a-x)x}{AA}+\frac{(b-y)y}{BB}+\frac{(c-z)z}{CC})
\]

\Article{12}
\par
Let us now introduce two indeterminates $p,q$ such that
\[
\begin{aligned}
x&=A\cos p\\
y&=B\sin p.\cos q\\
z&=C\sin p.\sin q
\end{aligned}
\]
%
\SourceLeaf{21}
\par
It is easy to see that the entire surface of the spheroid is covered in this way if $p$ runs from $0$ to $180^0$, and $q$ from $0$ to $360^0$. We will further have
\[
\begin{aligned}
\lambda&=-A\sin p, &\quad\lambda'&=0\\
\mu&=B\cos p.\cos q, &\quad\mu'&=-B\sin p.\sin q\\
\nu&=C\cos p.\sin q, &\quad\nu'&=C\sin p.\cos q
\end{aligned}
\]
\[
\begin{aligned}
\mu\nu'-\nu\mu'&=BC\cos p.\sin p=ABC\sin p.\frac{x}{AA}\\
\nu\lambda'-\lambda\nu'&=AC\sin p^2.\cos q=ABC\sin p.\frac{y}{BB}\\
\lambda\mu'-\mu\lambda'&=AB\sin p^2.\sin q=ABC\sin p.\frac{z}{CC}
\end{aligned}
\]
\par
Hence, since $\sin p$ is positive everywhere within the limits considered here, we must set
\[
\mathrm{d}s=\mathrm{d}p.\mathrm{d}q.ABC.\psi.\sin p
\]
\par
Applying these formulas to Theorem Two, we obtain the volume of the body or (setting the density $=1$) its mass
\[
=\int\!\int\mathrm{d}p.\mathrm{d}q.ABC.\cos p^2.\sin p
\]
or, integrating first with respect to $q$,
\[
=2\pi\int\mathrm{d}p.ABC.\cos p^2.\sin p=\tfrac12\pi ABC\int\mathrm{d}p.(\sin p+\sin3p)
\]
This integral is to be taken from $p=0$ to $p=180^0$. It gives $\tfrac43\pi ABC$, as is known from other considerations.

\Article{13}
\par
To determine the attraction that the spheroid exerts on any point, assuming that the attraction of each element is inversely proportional to the square of its distance from the attracted point, we have $fr=\frac{1}{rr}$, $Fr=-\frac{1}{r}$, $\Phi r=r$. Let the attraction of the entire spheroid in the direction parallel and opposite to the $x$-coordinate axis be $=X$, and set $X=ABC\xi$. Then by Theorem Three we have
\[
X=\int\!\int\mathrm{d}p.\mathrm{d}q\frac{BCx\sin p}{rA}=\int\!\int\mathrm{d}p.\mathrm{d}q\frac{BC\cos p.\sin p}{r}
\]
and therefore
%
\SourceLeaf{22}
\[
[1]\qquad \xi=\int\!\int\frac{\mathrm{d}p.\mathrm{d}q.\cos p.\sin p}{Ar}
\]
\par
Likewise, by Theorem Six we obtain
\[
\begin{aligned}
[2]\qquad \xi&=-\int\!\int\frac{\mathrm{d}p.\mathrm{d}q.\sin p}{r^3}.(a-x)\bigl(\frac{(a-x)x}{AA}+\frac{(b-y)y}{BB}+\frac{(c-z)z}{CC}\bigr)
\end{aligned}
\]
\par
Finally, Theorem Four gives us
\[
\begin{aligned}
[3]\qquad &\int\!\int\frac{\mathrm{d}p.\mathrm{d}q.\sin p}{r^3}\bigl(\frac{(a-x)x}{AA}+\frac{(b-y)y}{BB}+\frac{(c-z)z}{CC}\bigr)=0\\
&\hspace{6em}\text{or }=-\frac{4\pi}{ABC}
\end{aligned}
\]
according as point $M$ lies outside or inside the body.

We now regard the quantities $A,B,C$ as particular values of three variables $\alpha,\beta,\gamma$ chosen as follows. The differences $\alpha\alpha-\beta\beta$ and $\alpha\alpha-\gamma\gamma$ are to be constant. Thus $\xi$ can be regarded as a function of the variables $\alpha,\beta,\gamma$, or rather of one of them. We denote simultaneous variations of the quantities $\xi,\alpha,\beta,\gamma$ by the sign $\delta$. It follows readily from equation $[1]$ that as $\alpha,\beta,\gamma$ increase without limit, $\xi$ decreases beyond all bounds, since clearly even the least value of $r$ increases beyond all bounds. We must therefore set $\xi=0$ for $\alpha=\infty$. Differentiating equation $[1]$ in the form
\[
\alpha\xi=\int\!\int\frac{\mathrm{d}p.\mathrm{d}q.\cos p.\sin p}{r}
\]
using $\delta$ as the sign of variation gives
\[
\alpha\delta\xi+\xi\delta\alpha=-\int\!\int\frac{\mathrm{d}p.\mathrm{d}q.\cos p.\sin p.\delta r}{rr}
\]
But we have
\[
\begin{aligned}
r\delta r&=-(a-x)\delta x-(b-y)\delta y-(c-z)\delta z\\
&=-(a-x)\cos p.\delta\alpha-(b-y)\sin p.\cos q.\delta\beta-(c-z)\sin p\sin q.\delta\gamma\\
&=-(a-x)x.\frac{\delta\alpha}{\alpha}-(b-y)y.\frac{\delta\beta}{\beta}-(c-z)z.\frac{\delta\gamma}{\gamma}\\
&=-\alpha\delta\alpha.\bigl(\frac{(a-x)x}{\alpha\alpha}+\frac{(b-y)y}{\beta\beta}+\frac{(c-z)z}{\gamma\gamma}\bigr)
\end{aligned}
\]
by virtue of $\alpha\delta\alpha-\beta\delta\beta=0$, $\alpha\delta\alpha-\gamma\delta\gamma=0$. Hence
\[
\alpha\delta\xi+\xi\delta\alpha=\delta\alpha.\int\!\int\frac{\mathrm{d}p.\mathrm{d}q.x\sin p}{r^3}\bigl(\frac{(a-x)x}{\alpha\alpha}+\frac{(b-y)y}{\beta\beta}+\frac{(c-z)z}{\gamma\gamma}\bigr)
\]
\par
Subtracting equation $[2]$ multiplied by $\delta\alpha$ from this, after replacing $A,B,C$ by $\alpha,\beta,\gamma$, gives
%
\SourceLeaf{23}
\[
\alpha\delta\xi=\delta\alpha.\int\!\int\frac{\mathrm{d}p.\mathrm{d}q.a\sin p}{r^3}\bigl(\frac{(a-x)x}{\alpha\alpha}+\frac{(b-y)y}{\beta\beta}+\frac{(c-z)z}{\gamma\gamma}\bigr)
\]
By equation $[3]$ the right-hand side of this equation is either $=0$ or $=-\frac{4\pi a\delta\alpha}{\alpha\beta\gamma}$, according as $M$ lies outside or inside the body. Thus in the former case we have
\[
[4]\qquad\delta\xi=0
\]
and in the latter case
\[
[5]\qquad\delta\xi=-\frac{4\pi a\delta\alpha}{\alpha\alpha\beta\gamma}
\]
\par
Equation $[4]$ shows at once that $\xi$ is constant, or that the attraction $X$ is proportional to the mass, for all ellipsoids in which $\alpha\alpha-\beta\beta$ and $\alpha\alpha-\gamma\gamma$ are constant quantities, that is, whose three principal sections are ellipses drawn from the same foci, as long as the attracted point lies outside the spheroid. Since this conclusion is rigorously true however close the surface of the spheroid comes to the attracted point, it must also be possible to extend it to the spheroid itself whose surface passes through the attracted point.

The problem of determining the attraction of a spheroid on any exterior point is thus reduced to two other problems. The first is to determine the dimensions of another spheroid drawn from the same foci as the given one and passing through the attracted point. The second is to determine the attraction of a spheroid on a point on its surface. The first problem depends on solving a cubic equation. It is easy to show that this equation always has exactly one real root, and there seems to be no need to dwell on it here. To solve the second problem, however, let us consider the second case, in which the attracted point lies inside the body. Since $\beta\beta=\alpha\alpha+BB-AA$, $\gamma\gamma=\alpha\alpha+CC-AA$, we will substitute these values into equation $5$ and at the same time set $\frac{A}{\alpha}=t$. This yields
\[
\delta\xi=\frac{4a\pi tt\delta t}{A^3\BareRoot{((1-(1-\frac{BB}{AA})tt)(1-(1-\frac{CC}{AA})tt)}}
\]
or, returning to the differential sign $\mathrm{d}$ and integrating,
\[
\xi=\frac{4a\pi}{A^3}\int\frac{tt\mathrm{d}t}{\BareRoot{((1-(1-\frac{BB}{AA})tt)(1-(1-\frac{CC}{AA})tt)}}
\]
The integral is to be taken so that it vanishes for $t=0$, and then, for the particular spheroid whose semiaxes are $A,B,C$, it is to be extended as far as $t=1$. We thus have
%
\SourceLeaf{24}
\[
[6]\qquad X=\frac{4a\pi BC}{AA}\int\frac{tt\mathrm{d}t}{\BareRoot{((1-(1-\frac{BB}{AA})tt)(1-(1-\frac{CC}{AA})tt)}}
\]
with the integration taken from $t=0$ to $t=1$. The attractions parallel to the coordinate axes $y,z$ evidently follow directly by interchanging $a,A$ with $b,B$ or with $c,C$.

This formula therefore gives the attraction on all points inside the spheroid. Since it is rigorously true however close the attracted point is to the spheroid’s surface, it will also hold for points on the surface. The attraction on exterior points has already been reduced to the attraction on points on this surface, so the problem is now completely solved.

Equation $[6]$ further shows that, for an interior point, the attraction of all similar and similarly situated spheroids is exactly the same. Imagine such a spheroid divided into several layers whose inner and outer surfaces are similar to the surface of the spheroid and similarly situated. Clearly, the individual layers surrounding the attracted point will contribute nothing to the attraction on it, leaving only the attraction of the inner core. The surface of that core passes through the point itself.

\Article{14}
\par
There is no need to discuss the integration of formula $[6]$ at length. As is well known, it depends on transcendental functions higher than circular functions and logarithms if $A,B,C$ are all unequal. In that case, then, we turn to series, which converge the faster the less the spheroid differs from the sphere. But if two of the quantities $A,B,C$ are equal, for example $A=B$, in which case the spheroid is generated by revolution about the axis $=2C$, we have
\[
\begin{aligned}
X&=\frac{4\pi aC}{A}\int\frac{tt\mathrm{d}t}{\BareRoot{(1-(1-\frac{CC}{AA})tt)}}\\
&=\frac{2\pi a\cos\varphi}{\sin\varphi^3}(\varphi-\tfrac12\sin2\varphi)
\end{aligned}
\]
on setting $\frac{C}{A}=\cos\varphi$, or $\BareRoot{(1-\frac{CC}{AA})}=\sin\varphi$, if $C<A$, or
\[
X=\frac{2\pi aCC}{CC-AA}-\frac{2\pi aAAC}{(CC-AA)^{\frac32}}\log\frac{C+\BareRoot{(CC-AA)}}{A}
\]
if $C>A$.
%
\SourceLeaf{25}
\par
The attraction in the direction parallel and opposite to the $y$-coordinate axis is obtained by replacing $a$ with $b$ in these formulas. It is clear that these two forces are equivalent to a single force whose direction is normal to the axis $2C$ and whose magnitude is found by replacing $a$ in the formula just given with the distance of the attracted point from that axis.

Finally, the attraction in the direction parallel and opposite to the $z$-coordinate axis, that is, normal to the equator, is, in the case where $B=A$,
\[
=\frac{4\pi cAA}{CC}\int\frac{tt\mathrm{d}t}{1-(1-\frac{AA}{CC})tt}
\]
from which, if $C<A$, setting $\frac{C}{A}=\cos\varphi$ as above gives
\[
=\frac{4\pi c\cos\varphi}{\sin\varphi^3}(\operatorname{tang}\varphi-\varphi)
\]
whereas if $C>A$ we obtain
\[
\frac{4\pi cAAC}{(CC-AA)^{\frac32}}\log\frac{C+\BareRoot{(CC-AA)}}{A}-\frac{4\pi cAA}{CC-AA}
\]
Lastly, if all three $A,B,C$ are equal, that is, if the body is a sphere, the attractions along the three principal directions become
\[
\tfrac43\pi a,\quad\tfrac43\pi b,\quad\tfrac43\pi c
\]
That is, they are identical to the attractions that a spherical core with the attracted point on its surface would exert if its mass were concentrated at its center. It follows at once that \textit{exterior} points are attracted by a sphere just as if its entire mass were at its center, as \textsc{Newton} first showed.

\par\bigskip\Needspace{6\baselineskip}
\pdfbookmark[1]{Addendum}{en-attractionis-additamentum}
\centerline{ADDENDUM.}\medskip
\par
After this had already been written, the distinguished \textsc{Laplace} drew attention to an excellent paper by the eminent \textsc{Ivory} in the \textit{Philosophical Transactions} for 1809. There the same subject is treated by a method entirely different from those used by the distinguished \textsc{Laplace} and \textsc{Legendre}. With the greatest elegance, that geometer showed how to reduce the attraction on an exterior point to the attraction on an interior point, that is, how to reduce the part of the problem always regarded as harder to the easier part. But the method by which
%
\SourceLeaf{26}
he treated this second part is much more complicated. In part, like the method the distinguished \textsc{Laplace} had used for exterior points, it relies on considering infinite series that do not always converge, a consideration that could certainly have been avoided. Moreover, on closer examination, this solution by the eminent \textsc{Ivory}, which at a glance might seem to bear some resemblance to ours, will be found to rest on \textit{entirely different} principles. The two solutions have scarcely anything in common apart from the use of the indeterminates we have denoted by $p,q$.
%
\clearpage
\thispagestyle{empty}\SourceLeaf{27}
\pdfbookmark[0]{On a New General Fundamental Law of Mechanics. Title}{en-mechanik-title}\hypertarget{en-mechanik-title}{}\zlabel{en-mechanik-title}
\begin{center}
\vspace*{1.2in}
{\large ON A NEW\par}
\bigskip
{\Large GENERAL FUNDAMENTAL LAW\par}
\bigskip
{\Large OF MECHANICS.\par}
\vfill
\rule{.8\textwidth}{.3pt}\par
\medskip
{\small Journal für die reine und angew. Mathematik, edited by \textsc{Crelle}. Volume \textsc{iv}.\par}
\smallskip
1829.\par
\medskip
\rule{.8\textwidth}{.3pt}\par
\end{center}
\clearpage
%
\SourceLeaf{29}
\fancyhead[L]{\small GENERAL FUNDAMENTAL LAW OF MECHANICS.}
\pdfbookmark[0]{On a New General Fundamental Law of Mechanics}{en-mechanik}\hypertarget{en-mechanik}{}\zlabel{en-mechanik}
\begin{center}
ON A NEW\par
\bigskip
GENERAL FUNDAMENTAL LAW OF MECHANICS.\par
\medskip
\rule{.16\textwidth}{.3pt}
\end{center}
\expandafter\def\csname HistoricalNoteText2\endcsname{Allow me to remark here, however, that I find unsatisfactory the way another great geometer tried to prove \textsc{Huyghens}’ law for the extraordinary refraction of light in doubly refracting crystals by means of the principle of least action. Indeed, whether this principle is applicable depends essentially on the principle of conservation of vis viva. According to the latter, the speeds of the moving material points are determined solely by their positions, with no possible influence from the direction of motion. Yet the attempt just mentioned assumes that the direction does have an influence. It seems to me that under the emission theory of light all efforts to connect the phenomena of double refraction with the general laws of dynamics are bound to fail as long as the particles of light are treated simply as points.}
\par
As is well known, the principle of virtual velocities turns all of statics into a mathematical problem, and \textsc{d’Alembert}’s principle for dynamics in turn reduces dynamics to statics. It follows from the nature of the subject that there \textit{can} be no new fundamental principle for the study of motion and equilibrium that is not already contained in substance in those two principles and derivable from them. Even so, it hardly follows that every new principle is worthless. It will always be interesting and instructive to find a new and advantageous way of looking at the laws of nature, whether it makes one particular problem or another easier to solve or brings out some special appropriateness. The great geometer who built the edifice of mechanics so brilliantly on the foundation of the principle of virtual velocities did not disdain to give \textsc{Maupertuis}’ principle of least action greater precision and generality. This is a principle that can sometimes be used to great advantage\HistoricalNote{2}.
%
\par\SourceLeaf{30}
{\rightskip=0pt plus 1em What is distinctive about the principle of virtual velocities is that it provides a general formula for solving all problems of statics and thus stands in for all the other principles. Yet it does not show its credentials for doing so directly enough to make itself seem plausible as soon as it is stated.\par}

In \textit{this} respect, the principle I am about to put forward seems to have the advantage. It also has a second advantage, in that it encompasses the law of motion and of rest in exactly the same way and with the utmost generality. In the gradual development of science and in the instruction of the individual, it is entirely proper for what is easier to precede what is harder, for what is simpler to precede what is more involved, and for the particular to precede the general. Once the mind has reached the higher standpoint, however, it demands the reverse course, in which all of statics appears as only a very special case of mechanics. Even the geometer mentioned above seems to value this. He regards it as an advantage of the principle of least action that it encompasses equilibrium and motion together, provided equilibrium is expressed so that the quantities of vis viva are minima in both cases. This remark seems more witty than true, since the minimum occurs in an entirely different respect in each case.

The new principle is as follows.

\textit{A system of material points connected to one another in any manner whatsoever and whose motions are also subject to any external restrictions moves at every instant in the closest possible agreement with free motion, or under the least possible constraint. Here the constraint on the entire system in each interval of time is measured by the sum of the products of the square of each point’s deviation from its free motion and the mass of that point.}

Let $m,m',m''$ and so on be the masses of the points, $a,a',a''$ and so on their positions at time $t$, and $b,b',b''$ and so on the positions they would occupy after the infinitesimal
%
\SourceLeaf{31} time interval $\mathrm{d}t$ as a result of the forces acting on them during that time and the speeds and directions they had attained at time $t$, if they were all completely free. The actual positions $c,c',c''$ and so on will then be those, among all positions compatible with the conditions of the system, for which $m(bc)^2+m'(b'c')^2+m''(b''c'')^2$ and so on becomes a minimum.

Equilibrium is evidently only a particular case of the general law. Its condition is that
\[
m(ab)^2+m'(a'b')^2+m''(a''b'')^2\ \text{and so on}
\]
itself be a minimum, or that the system’s remaining at rest come closer to the free motion of the individual points than any possible departure from that state.

Our principle is readily derived from the principles cited above in the following way.

The force acting on the material point $m$ is evidently made up of two forces. The first, together with the speed and direction at time $t$, takes the point in the time $\mathrm{d}t$ from $a$ to $c$. The second would, in the same time, take it from rest at $c$ along $cb$ if the point were regarded as free. The same holds for the other points. By \textsc{d’Alembert}’s principle, the points $m,m',m''$ and so on must therefore be in equilibrium under the action of the second forces alone, directed along $cb,c'b',c''b''$ and so on, at the positions $c,c',c''$ and so on, by virtue of the conditions of the system.

\expandafter\def\csname HistoricalNoteText3\endcsname{The usual formulation tacitly assumes conditions under which the reverse of every possible motion is also possible. A point may, for instance, be required to stay on a given surface, or the distance between two points may be fixed, and so forth. But this restriction is unnecessary and does not always fit nature. The surface of an impenetrable body does not compel a material point on it to stay there. It merely prevents the point from passing to one side. A taut thread between two points, inextensible but flexible, prevents only an increase in their distance and allows a decrease, and so on. Why then should we not state the law of virtual velocities from the outset so that it covers \textit{all} cases?}
By the principle of virtual velocities, this equilibrium requires that the sum of the products of three factors for each point, namely the corresponding masses $m,m',m''$ and so on, the line segments $cb,c'b'\ c''b''$ and so on, and any motions of those points that the conditions of the system allow, projected onto the corresponding line segments, always be $=0$, as it is usually put\HistoricalNote{3}
%
\SourceLeaf{32} or, more accurately, that this sum can never be positive. Suppose then that $\gamma,\gamma',\gamma''$ and so on are positions different from $c,c',c''$ and so on but compatible with the conditions of the system, and that $\theta,\theta';\theta''$ and so on are the angles that $c\gamma,c'\gamma',c''\gamma''$ and so on make with $cb,c'b',c''b''$ and so on. Then $\Sigma m.cb.c\gamma.\cos\theta$ is always either $0$ or negative. Now since
\[
\gamma b^2=cb^2+c\gamma^2-2cb.c\gamma.\cos\theta
\]
it is clear that
\[
\Sigma m.\gamma b^2-\Sigma m.cb^2=\Sigma m.c\gamma^2-2\Sigma m.cb.c\gamma.\cos\theta
\]
will consequently always be positive. Thus $\Sigma m.\gamma b^2$ will always be greater than $\Sigma m.cb^2$, so that $\Sigma m.cb^2$ will be a minimum. W. Z. B. W.

It is very remarkable that, when the free motions are incompatible with the necessary conditions, nature modifies them in just the same way as a mathematician uses the method of least squares to adjust observations of quantities that are linked to one another by necessary relations. This analogy could be pursued further, but that lies outside my present purpose.
\par\medskip\centerline{\rule{.3\textwidth}{.3pt}}
%
\clearpage
\thispagestyle{empty}\SourceLeaf{33}
\pdfbookmark[0]{General Principles of the Theory of the Shape of Fluids in Equilibrium. Title}{en-fluidorum-title}\hypertarget{en-fluidorum-title}{}\zlabel{en-fluidorum-title}
\begin{center}
\vspace*{.7in}
{\large GENERAL PRINCIPLES\par}
\bigskip
{\Large OF THE THEORY OF THE SHAPE OF FLUIDS\par}
\bigskip
{\Large IN EQUILIBRIUM\par}
\vspace{.6in}
{\small BY\par}
\bigskip
CARL FRIEDRICH GAUSS\par
\bigskip
{\small PRESENTED TO THE ROYAL SOCIETY OF SCIENCES ON 28 SEPTEMBER 1829.\par}
\vfill
\rule{.8\textwidth}{.3pt}\par
\medskip
{\small Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol. \textsc{vii}.\par}
Göttingen \textsc{mdcccxxx}.\par
\medskip
\rule{.8\textwidth}{.3pt}\par
\end{center}
\clearpage
%
\SourceLeaf{35}
\fancyhead[L]{\small General principles of the theory of the shape of fluids}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{en-fluidorum-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\pdfbookmark[0]{General Principles of the Theory of the Shape of Fluids in Equilibrium}{en-fluidorum-body}\hypertarget{en-fluidorum-body}{}\zlabel{en-fluidorum-body}
\par\medskip
\centerline{GENERAL PRINCIPLES}
\centerline{OF THE THEORY OF THE SHAPE OF FLUIDS}
\centerline{IN EQUILIBRIUM.}
\medskip
\expandafter\def\csname HistoricalNoteText4\endcsname{It is established that the greatest attraction a given homogeneous mass can exert on a given point under that law is to the attraction the same mass, formed into a sphere, exerts on a point on its surface as $3$ is to $\BareRoot[3]{25}$. The latter attraction, in turn, is easily compared with gravity.}
\expandafter\def\csname HistoricalNoteText5\endcsname{This is how most of the objections raised in the Pavia journal (Giornale di fisica etc. T. 9) should be judged. The distinguished \textsc{Petit} answered them aptly in Annales de chimie et de physique T. 4.}
The perceptive \textsc{Clairaut} was the first to enumerate with insight and precision the forces governing the rise or depression of fluids in capillary tubes. But he left the law of the forces entirely untouched, so his enumeration could yield nothing toward a mathematical explanation of the phenomena. Ordinary attraction, inversely proportional to the square of the distance, explains all celestial motions with such success, yet it is of no use in explaining capillary phenomena or those of adhesion and cohesion. A correctly carried out calculation readily shows that, under this law, the attraction of any body with which experiments can be performed, that is, any body whose bulk can be treated as nothing in comparison with the entire Earth, vanishes in comparison with gravity at a point wherever it lies, even if it is in contact with the body\HistoricalNote{4}. The proper conclusion is that at the smallest distances this law of attraction no longer agrees with nature and requires some modification. Equivalently, the particles of bodies exert another force alongside that attraction, noticeable only at the smallest distances. All the phenomena point to this second part of the attractive force (\textit{mole\SourceLeaf{36}cular attraction}) being imperceptible even at the smallest distances we can measure, while at imperceptibly small distances it can far exceed the first part, which is inversely proportional to the square of the distance.

The distinguished \textsc{Laplace} proceeded from this single assumption about the nature of molecular forces, leaving the law of their decrease with increasing distance otherwise entirely undetermined. He was the first to calculate their effect on the shape of fluid surfaces with precision. Having established a general equation for the equilibrium shape, he tried to use it to explain both capillary phenomena in the strict sense and many related phenomena. The remarkable agreement with careful experiments has confirmed these investigations throughout. They rank among the finest advances in natural philosophy that we owe to that great geometer. The objections some authors have raised against them are, for the most part, of little or no consequence\HistoricalNote{5}.

There are, to be sure, points in the calculations of the distinguished \textsc{Laplace} that do not fully accord with rigorous reasoning. In the earlier memoir, \textit{théorie de l’action capillaire}, $\varphi f$ denotes the strength of attraction at distance $f$, and the integral $\int\varphi f.\mathrm{d}f$ taken from $f=x$ to $f=\infty$ is set $=\Pi x$. Next the integral $\int\Pi f.f\mathrm{d}f$ taken from $f=x$ to $f=\infty$ is set $=\Psi x$. Finally the values of the integrals $2\pi\int\Psi f.\mathrm{d}f$, $2\pi\int\Psi f.f\mathrm{d}f$ taken from $f=0$ to $f=\infty$ are set respectively $=K$ and $=H$, with $\pi$ denoting half the circumference of a circle of radius $=1$. The nature of the function $\varphi f$ is left entirely unspecified, provided it is imperceptible for all perceptible values of $f$. From this assumption \textit{alone}, however, it would by no means follow that $\Pi f,\Psi f$ must also be imperceptible for perceptible values of $f$. Nor is there any more reason to infer, as the memoir states, that the integrals $2\pi\int\Psi f.\mathrm{d}f$, $2\pi\int\Psi f.f\mathrm{d}f$ taken from $f=0$ to a perceptible \textit{finite} value of $f$ differ imperceptibly from $K,H$. One could imagine infinitely many forms of the function $\varphi f$ satisfying the fundamental assumption for which these conclusions would be wrong. Indeed, if $\varphi f$ is taken to express the total attraction, it will also contain a part of the form $\frac{a}{ff}$, on which ordinary attraction depends. Even if this term is to be regarded as imperceptible when the di\SourceLeaf{37}mensions of attracting bodies such as those used in experiments are imperceptible in comparison with the entire Earth, the second integration, if extended to infinity, would already introduce an infinite term into the function $\Psi f$.

If these and similar points appear to suggest some slight carelessness, it certainly concerns the manner of exposition more than the substance. The second memoir, \textit{Supplément à la théorie de l’action capillaire}, makes it clear that the distinguished \textsc{Laplace} tacitly understood $\varphi f$ to mean the part added to ordinary attraction, rather than the total attraction. It is readily apparent that ordinary attraction can make no perceptible difference in our experiments. He even indicates that he thinks of the function $\varphi f$ as like the exponential $e^{-if}$, with $i$ denoting a very large quantity, or rather with $\frac{1}{i}$ denoting a very small length. There is no need, however, to restrict the generality so much. Anyone who looks to the substance more than the words can readily see that it suffices to extend these integrations only to an arbitrary perceptible distance instead of to infinity, or, if one prefers, to a finite distance greater than the dimensions encountered in experiments.

The theory has another and much more serious defect, one that, so far as we know, its critics did not even notice. It has two parts. One establishes a general equation between the partial differentials of the coordinates for the free surface of the fluid. This equation depends on the molecular force of attraction that the fluid particles exert on one another, and this part of the theory is so fully worked out that nothing essential remains to be desired. But an equation between partial differentials of this kind, whose integration, if analysis could perform it, would introduce arbitrary functions, is insufficient to determine the shape of the surface \textit{completely}. That requires a \textit{new} condition determining the nature of the shape at the boundaries and such a condition is supplied by the second part of the theory. It requires that the angle between the plane tangent to the free surface of the fluid where it meets the vessel, or more precisely at the limit of the perceptible attractive force of the vessel wall, and the plane tangent to the vessel wall at that same place be \textit{constant}. This angle is determined by the relation between the strengths of the molecular forces of the vessel and the fluid, provided that the shape of the vessel is continuous where it meets the free surface of the fluid. Yet the distinguished \textsc{Laplace} did not even undertake to demonstrate this central proposition of the entire theory by calculation. The relevant considerations pre\SourceLeaf{38}sented on p. 5 of the earlier memoir amount only to a vague argument and already assume what had to be demonstrated. The calculations undertaken on p. 44 and following yield no result. The second memoir does treat the rise of fluid in capillary tubes by another method, whose outcome, when compared with that of the earlier method, supplies a formula for that angle between the tangent planes. The formula is indeed correct. But it must be noted that the constancy of the angle is already \textit{assumed} here, strictly speaking. Moreover, the method, itself rather unsatisfactory, is restricted to the very special case of a prismatic vessel with vertical walls. In view of this, it must be admitted that the theory proposed by the distinguished \textsc{Laplace} still falls short and remains incomplete in essential respects.

We will therefore take up again from the beginning the theory of the equilibrium shape of fluids under the action of gravity and of the molecular forces of both the fluid itself and the vessel. We will follow an entirely different method, drawn from the first principles of dynamics, and adopt the utmost generality from the outset. This investigation will lead to a striking new theorem that brings the complete theory together in a single, exceedingly simple formula. Both parts of the distinguished \textsc{Laplace}’s theory will follow naturally from this theorem.
\par\medskip\centerline{\rule{.3\textwidth}{.3pt}}

%
\SourceLeaf{39}\Article{1}
The principle of virtual motions is best suited to establishing the equation of equilibrium of a system of any number of material points whose motions are subject to any conditions whatsoever. We state it as follows.

Let the system consist of material points $m,m',m''$ etc., at which masses denoted by the same letters are conceived to be concentrated. Let $P$ be one of the accelerating forces acting on point $m$. Imagine that the system is given any infinitely small motion compatible with its conditions, a virtual motion. Let $\mathrm{d}p$ be the motion of point $m$ projected in the direction of the force $P$, that is, multiplied by the cosine of the angle it makes with the direction of force $P$. Finally, let $\Sigma P\mathrm{d}p$ be the sum of all such products for all the forces acting on point $m$. Similarly, let $P'$ stand generally for the forces acting on point $m'$ and $\mathrm{d}p'$ for the motions of point $m'$ projected in the respective directions of those forces, and similarly for the remaining points. With these conventions, the condition for equilibrium of the system is that the sum
\[
m\Sigma P\mathrm{d}p+m'\Sigma P'\mathrm{d}p'+m''\Sigma P''\mathrm{d}p''+\ \text{etc.}
\]
become $=0$ for every virtual motion, as the principle of virtual motions is usually expressed. More precisely, no virtual motion can give this sum a positive value.

\Article{2}
The forces to be considered here fall into three classes.

I. Gravity. Its strength may be taken to be the same at each point and its directions to be parallel. We shall denote its strength by $g$.

\SourceLeaf{40}II. The attractive forces that the points $m,m',m''$ etc. exert on one another. The strength of the attraction is assumed to be proportional to a function of distance, or, equivalently, equal to the product of this function, denoted by the symbol $f$, and the mass concentrated at the attracting point.

III. The forces by which the points $m,m',m''$ etc. are attracted to any number of fixed points. For these forces we shall similarly use the symbol $F$ placed before the distance, and use $M,M',M''$ etc. to denote both the fixed points and the masses assumed to be concentrated at them.

If we now denote the distance between the two points $m,m'$ by $(m,m')$ and likewise denote by $(m,M)$ the distance between the points $m,M$ etc., and if we denote by $z,z',z''$ etc. the heights of the points $m,m',m''$ etc. above an arbitrary horizontal plane $H$, the expression $\Sigma P\mathrm{d}p$ will have the following parts:
\par\begingroup\small
\[
\begin{aligned}
&-g\mathrm{d}z\\
&-m'f(m,m')\mathrm{d}(m,m')-m''f(m,m'')\mathrm{d}(m,m'')-m'''f(m,m''')\mathrm{d}(m,m''')-\ \text{etc.}\\
&-MF(m,M)\mathrm{d}(m,M)-M'F(m,M')\mathrm{d}(m,M')-M''F(m,M'')\mathrm{d}(m,M'')-\ \text{etc.}
\end{aligned}
\]
\endgroup
where the differentials $\mathrm{d}(m,m'),\mathrm{d}(m,m'')$ etc. are partial, since they refer to the virtual motion of point $m$ alone.

In place of the function $f$, let us now introduce the function from which it arises by differentiation. Set $-fx.\mathrm{d}x=\mathrm{d}\varphi x$, or $\int fx.\mathrm{d}x=-\varphi x$. The constant of integration may be chosen at will. If desired, and if the case permits, it may be fixed so that $\varphi\infty=0$, in which case $\varphi t$ will represent the integral $\int fx.\mathrm{d}x$ taken from $x=t$ to $x=\infty$. In just the same way, in place of the function $F$ introduce another function $\Phi$ such that $-Fx.\mathrm{d}x=\mathrm{d}\Phi x$. The expression $\Sigma P\mathrm{d}p$ thus becomes $=$
\[
\begin{aligned}
&-g\mathrm{d}z\\
&+m'\mathrm{d}\varphi(m,m')+m''\mathrm{d}\varphi(m,m'')+m'''\mathrm{d}\varphi(m,m''')+\ \text{etc.}\\
&+M\mathrm{d}\Phi(m,M)+M'\mathrm{d}\Phi(m,M')+M''\mathrm{d}\Phi(m,M'')+\ \text{etc.}
\end{aligned}
\]
Here it should be noted that the differentials in the second line are partial and refer to the motion of point $m$ alone.

But each of these partial differentials clearly has its complement in another expression. Thus both the expression $m\Sigma P\mathrm{d}p$ and the expression $m'\Sigma P'\mathrm{d}p'$ contain the partial differential $mm'\mathrm{d}\varphi(m,m')$. In the first it refers only to the motion of $m$, and in the second only to the motion of $m'$. It follows that the aggre\SourceLeaf{41}gate given in Article 1 is indeed a total differential, specifically $=\mathrm{d}\Omega$, if we set $\Omega=$
\[
\begin{aligned}
&-gmz-gm'z'-gm''z''-\ \text{etc.}\\
&+mm'\varphi(m,m')+mm''\varphi(m,m'')+mm'''\varphi(m,m''')+\ \text{etc.}\\
&\phantom{+mm'\varphi(m,m')}+m'm''\varphi(m',m'')+m'm'''\varphi(m',m''')+\ \text{etc.}\\
&\phantom{+mm'\varphi(m,m')+mm''\varphi(m,m'')}+m''m'''\varphi(m'',m''')+\ \text{etc.}\\
&\phantom{+mm'\varphi(m,m')+mm''\varphi(m,m'')+mm'''\varphi(m,m''')}+\ \text{etc.}\\
&+mM\Phi(m,M)+mM'\Phi(m,M')+mM''\Phi(m,M'')+\ \text{etc.}\\
&+m'M\Phi(m',M)+m'M'\Phi(m',M')+m'M''\Phi(m',M'')+\ \text{etc.}\\
&+m''M\Phi(m'',M)+m''M'\Phi(m'',M')+m''M''\Phi(m'',M'')+\ \text{etc.}\\
&+\ \text{etc.}
\end{aligned}
\]
The condition for equilibrium, then, is that no virtual motion can give the value of the function $\Omega$ a positive increment, or equivalently \textit{that $\Omega$ be a maximum}.

The function $\Omega$ can also be written as follows:
\[
\begin{aligned}
\Omega=\Sigma m\{&-gz+\tfrac12m'\varphi(m,m')+\tfrac12m''\varphi(m,m'')+\tfrac12m'''\varphi(m,m''')+\ \text{etc.}\\
&+M\varphi(m,M)+M'\Phi(m,M')+M''\Phi(m,M'')+\ \text{etc.}\}
\end{aligned}
\]
where the symbol $\Sigma$ represents the sum of the expression written beside it and all the expressions obtained from it when $m$ is exchanged in turn with $m',m'',m'''$ etc.

%
\Article{3}
If in place of the discrete points $M,M',M''$ etc. we take a continuous body filling a region $S$ with uniform density $=C$, the sum
\[
M\Phi(m,M)+M'\Phi(m,M')+M''\Phi(m,M'')+\ \text{etc.}
\]
becomes the integral $C\int\mathrm{d}S.\Phi(m,\mathrm{d}S)$ taken over the entire region $S$. By analogy we denote by $(m,\mathrm{d}S)$ the distance from point $m$ to any element of the region $S$, denoted by $\mathrm{d}S$.

If in addition, in place of the discrete points $m,m',m''$ etc., we consider a continuous body filling a region $s$ with uniform density $=c$, the calculation of $\Omega$ will require a double integration. It is to be carried out by first finding, for an unspecified point $\mu$, the value of the expression
\SourceLeaf{42}
\[
-gz+\tfrac12c\int\mathrm{d}s.\varphi(\mu,\mathrm{d}s)+C\int\mathrm{d}S.\Phi(\mu,\mathrm{d}S)
\]
where $z$ is the height of point $\mu$ above plane $H$, and the first integral is to be taken over the entire region $s$, the second over the entire region $S$. This value depends only on the position of point $\mu$. If we denote it by $[\mu]$, then
\[
\Omega=c\int\mathrm{d}s.[\mathrm{d}s]
\]
with the integration extended over the entire region $s$.

This may be written more briefly as follows:
\[
\Omega=-gc\int z\mathrm{d}s+\tfrac12cc\int\int\mathrm{d}s.\mathrm{d}s'.\varphi(\mathrm{d}s,\mathrm{d}s')+cC\int\int\mathrm{d}s.\mathrm{d}S.\Phi(\mathrm{d}s,\mathrm{d}S)
\]
Here $s,s'$ properly denote one and the same region, filled by the movable body, but it must be resolved into its elements twice for the double integration.

\Article{4}
What distinguishes fluid bodies is the perfect mobility of even their smallest parts, so that they can assume any shape and yield to even the slightest force tending to change it. In fluids that do not expand, that is, liquids, to which our investigation is devoted, the volume of every particle must remain constant through all changes of shape. Let us therefore consider a fluid body whose motion is limited by a fixed solid body, a vessel. In addition to gravity, we assume that the particles experience both their mutual attraction and the attraction of the parts of the vessel. Equilibrium will require that the value of $\Omega$ be a maximum, that is, that no infinitely small rearrangement of the parts of the fluid can give $\Omega$ a positive increment. Now the value of $\Omega$ can clearly change only insofar as the shape of the region filled by the whole fluid changes. Motion within the fluid alone cannot change it. There will therefore be equilibrium whenever $\Omega$ cannot increase under any infinitely small change of that shape compatible with the shape of the vessel, with the volume remaining constant. It follows directly that if the shape cannot change at all, the vessel surrounding and touching the fluid on every side, those forces acting on the fluid cannot produce internal motion in it and instead balance one another.

\Article{5}
We proceed to a more detailed investigation of the expression $\Omega$, which must be regarded as the foundation of the theory of fluid equilibrium. Starting \SourceLeaf{43}with the first term, it is immediately clear that $\int z\mathrm{d}s$ represents the product of the volume of the region $s$ and the height of its center of gravity above the plane $H$. The products of that same height with the mass and with the weight of the fluid are accordingly $c\int z\mathrm{d}s$ and $gc\int z\mathrm{d}s$, respectively. If the parts of the fluid were subject to no force other than gravity, the height of the center of gravity would have to be as small as possible in equilibrium. From this it is readily inferred that the free part of the surface, or its free parts, must lie in one and the same horizontal plane, bounding the fluid from above.

\Article{6}
The expansion of the second and third terms concerns two particular cases of a general problem. Given any two regions, each element of the first is to be paired with each element of the second, and the products of three factors are to be added together. The factors are the volume of the element of the first region, the volume of the element of the second, and a given function of the distance between them. The second term concerns the case in which the two regions are identical, and the third the case in which one region is entirely outside the other. The full problem comprises two more cases, where one region is a part of the other or where they share a common part. Although the first two cases could suffice for our purpose and the other two could readily be reduced to them, it will be worthwhile to take up the problem in full generality, since it is of considerable interest in its own right. In this general investigation we shall denote the regions by $s,S$ and the function of distance by the symbol $\varphi$. In applying the result to the second term we must substitute for $S$ the region $s$ itself, and in applying it to the third we must substitute for the function $\varphi$ the function $\Phi$ itself. The integral in question is therefore
\[
\int\int\mathrm{d}s.\mathrm{d}S.\varphi(\mathrm{d}s,\mathrm{d}S)
\]
which has the appearance of a double integration. In fact, since the elements of each of the two regions depend on three variables, it involves a sixfold integration, and we shall now show how to reduce it to a fourfold integration.

%
\Article{7}
We begin by evaluating the integral $\int\mathrm{d}s.\varphi(\mu,\mathrm{d}s)$ over all parts of the region $s$, with $\mu$ denoting a given point outside or inside the region $s$. Imagine a spherical surface of radius $=1$ de\SourceLeaf{44}scribed about the center $\mu$ and divided into infinitely small elements. Let $\mathrm{d}\Pi$ be such an element, and let a straight line drawn from $\mu$ toward a point of this element cut the surface of the region $s$ successively at the points $p',p'',p'''$ etc. Their number will be even or odd according as $\mu$ lies outside or inside the region $s$. We shall denote the distances $\mu p',\mu p'',\mu p'''$ etc. by $r',r'',r'''$ etc. Now draw straight lines from $\mu$ toward each point on the boundary of the element $\mathrm{d}\Pi$. They form a pyramidal region and cut out elements of the surface of the region $s$ at the points $p',p'',p'''$ etc., which we shall denote respectively by $\mathrm{d}t',\mathrm{d}t'',\mathrm{d}t'''$ etc. Finally let $q'$ be the angle between the straight line $p'\mu$ and the outward normal to the element $\mathrm{d}t'$. Likewise, let $q'',q'''$ etc. be the inclinations of the corresponding normals at the points $p'',p'''$ etc. to the straight line drawn toward $\mu$. Clearly, then,
\[
\mathrm{d}\Pi=\pm\frac{\mathrm{d}t'.\cos q'}{r'r'}=\mp\frac{\mathrm{d}t''.\cos q''}{r''r''}=\pm\frac{\mathrm{d}t'''.\cos q'''}{r'''r'''}\ \text{etc.}
\]
where the upper or lower signs apply according as $\mu$ is outside or inside the region $s$.

Further, it is clear that the integral $\int\mathrm{d}s.\varphi(\mu,\mathrm{d}s)$ over the parts of the region $s$ contained within that pyramidal region is given by the integral $\mathrm{d}\Pi.\int rr\varphi r.\mathrm{d}r$ taken from $r=r'$ to $r=r''$, then from $r=r'''$ to $r=r''''$ etc., if $\mu$ lies outside the region $s$, or taken from $r=0$ to $r=r'$, then from $r=r''$ to $r=r'''$ etc., if $\mu$ lies inside the region $s$. If, then, we set the indefinite integral
\[
\int rr\varphi r.\mathrm{d}r=-\psi r
\]
with the constant of integration chosen at will, the integral $\int\mathrm{d}s.\varphi(\mu,\mathrm{d}s)$, insofar as it extends over the parts of the region $s$ within that pyramidal region, will be
\[
\begin{aligned}
&=\mathrm{d}\Pi.(\psi r'-\psi r''+\psi r'''-\ \text{etc.})\\
&=\frac{\mathrm{d}t'.\cos q'.\psi r'}{r'r'}+\frac{\mathrm{d}t''.\cos q''.\psi r''}{r''r''}+\frac{\mathrm{d}t'''.\cos q'''.\psi r'''}{r'''r'''}+\ \text{etc.}
\end{aligned}
\]
whenever $\mu$ lies outside the region $s$, and
\[
\begin{aligned}
&=\mathrm{d}\Pi.(\psi0-\psi r'+\psi r''-\psi r'''+\ \text{etc.})\\
&=\mathrm{d}\Pi.\psi0+\frac{\mathrm{d}t'.\cos q'.\psi r'}{r'r'}+\frac{\mathrm{d}t''.\cos q''.\psi r''}{r''r''}+\frac{\mathrm{d}t'''.\cos q'''.\psi r'''}{r'''r'''}+\ \text{etc.}
\end{aligned}
\]
whenever $\mu$ lies inside the region $s$.

Now, on summing over all parts of the spherical surface, the complete integral $\int\mathrm{d}s.\varphi(\mu,\mathrm{d}s)$ becomes
\SourceLeaf{45}
\[
\begin{aligned}
\text{in the first case}\qquad&=\int\frac{\mathrm{d}t.\cos q.\psi r}{rr}\\
\text{in the second case}\qquad&=4\pi\psi0+\int\frac{\mathrm{d}t.\cos q.\psi r}{rr}
\end{aligned}
\]
where $\mathrm{d}t$ denotes any element of the surface of the region $s$, and $q,r$ denote for these elements the same quantities as the primed letters did earlier for particular elements. Finally, $\pi$ denotes half the circumference of a circle of radius $=1$.

It is also readily seen that, if the point $\mu$ lies neither outside the region $s$ nor inside it, but on its surface, the second formula holds with the factor $4\pi$ changed to $2\pi$, provided the surface at $\mu$ has neither a cusp nor an edge. For our purpose there is no need to consider this case.

\Article{8}
By the preceding article, the evaluation of the integral $\int\int\mathrm{d}s.\mathrm{d}S.\varphi(\mathrm{d}s,\mathrm{d}S)$ reduces to
\[
4\pi\sigma\psi0+\int\int\mathrm{d}t.\mathrm{d}S.\frac{\cos q.\psi(\mathrm{d}t,\mathrm{d}S)}{(\mathrm{d}t,\mathrm{d}S)^2}
\]
if we denote by $\sigma$ the volume of the region common to both regions $s,S$. The first part $4\pi\sigma\psi0$ thus drops out if the regions $s,S$ exclude one another. The remaining integral is new and still appears to be double, but it is in fact fivefold. To reduce it to a fourfold integral we shall consider the integral
\[
\int\mathrm{d}S.\frac{\cos q.\psi(\mu,\mathrm{d}S)}{(\mu,\mathrm{d}S)^2}
\]
over all elements of the region $S$. Again, $\mu$ denotes a given point, and $q$ the angle between two straight lines proceeding from it, one toward the element $\mathrm{d}S$ and the other fixed. We shall now show, in two entirely different ways, how to reduce this integral, which appears single but is actually triple, to an integral that is genuinely double.

Let the plane through the point $\mu$ perpendicular to that fixed straight line be denoted by $\Pi$. Imagine the portion of this plane reached by the projection of the region $S$ divided into infinitely small elements $\mathrm{d}\Pi$. Through a point of such an element $\mathrm{d}\Pi$ draw a straight line perpendicular to the plane $\Pi$. Let it cut the surface of the region $S$ successively, that is, as we proceed in a direction parallel to the fixed straight line, at the points $P',P'',P'''$ etc., whose distances from the point $\mu$ are respectively $R',R'',R'''$ etc. Similar straight lines through all points of the boundary of the ele\SourceLeaf{46}ment $\mathrm{d}\Pi$, drawn at right angles to the plane, will form a prismatic region. At the points $P',P'',P'''$ etc. they will cut elements out of the surface of the region $S$, which we denote by $\mathrm{d}T',\mathrm{d}T'',\mathrm{d}T'''$ etc. Finally, let $\chi'$ be the angle between two straight lines proceeding from the point $P'$, one the outward normal to the element $\mathrm{d}T'$, the other parallel to the fixed straight line. Let $P'',P'''$ etc. have the corresponding angles $\chi'',\chi'''$ etc. Clearly, then,
\[
\mathrm{d}\Pi=-\mathrm{d}T'.\cos\chi'=+\mathrm{d}T''.\cos\chi''=-\mathrm{d}T'''.\cos\chi'''\ \text{etc.}
\]
Divide the prismatic region into infinitely small elements $\mathrm{d}\Pi.\mathrm{d}z$, where $z$ denotes the distance of an arbitrary point from the plane $\Pi$, taken as positive on the side toward which the fixed line points. If we denote the distance of this same point from $\mu$ by $r$, then $z=r\cos q$, and since $rr-zz$ is constant, $z\mathrm{d}z=r\mathrm{d}r$, or $\mathrm{d}\Pi.\mathrm{d}z.\cos q=\mathrm{d}\Pi.\mathrm{d}r$. It follows that our integral $\int\mathrm{d}S.\frac{\cos q.\psi(\mu,\mathrm{d}S)}{(\mu,\mathrm{d}S)^2}$ over the parts of the region $S$ contained in that prismatic region is obtained from the integral $\mathrm{d}\Pi.\int\frac{\mathrm{d}r.\psi r}{rr}$ by taking it from $r=R'$ to $r=R''$, then from $r=R'''$ to $r=R''''$ etc. If, then, we set the indefinite integral
\[
\int\frac{\mathrm{d}r.\psi r}{rr}=-\vartheta r
\]
with the constant of integration chosen at will, our integral over the parts of the region $S$ within the prismatic region will be
\[
\begin{aligned}
&=\mathrm{d}\Pi.(\vartheta R'-\vartheta R''+\vartheta R'''-\ \text{etc.})\\
&=-\mathrm{d}T'.\cos\chi'.\vartheta R'-\mathrm{d}T''.\cos\chi''.\vartheta R''-\mathrm{d}T'''.\cos\chi'''.\vartheta R'''-\ \text{etc.}
\end{aligned}
\]
Collecting these sums over the prisms corresponding to all the elements $\mathrm{d}\Pi$ clearly accounts for all elements of the surface of the region $S$, and we obtain the complete integral
\[
\int\mathrm{d}S.\frac{\cos q.\psi(\mu,\mathrm{d}S)}{(\mu,\mathrm{d}S)^2}=-\int\mathrm{d}T.\cos\chi.\vartheta R
\]
where $\mathrm{d}T$ denotes any element of the surface of the region $S$, $R$ its distance from the point $\mu$, and $\chi$ the angle between the outward normal to the element $\mathrm{d}T$ and a straight line parallel to the fixed line.

In this way the integral $\int\int\mathrm{d}s.\mathrm{d}S.\varphi(\mathrm{d}s,\mathrm{d}S)$ has been reduced to the form
\[
4\pi\sigma\psi0-\int\int\mathrm{d}t.\mathrm{d}T.\cos\chi.\vartheta(\mathrm{d}t,\mathrm{d}T)
\]
\SourceLeaf{47}where $\chi$ clearly denotes the inclination of the elements $\mathrm{d}t,\mathrm{d}T$ to one another, measured by the inclination of their normals drawn outward with respect to the regions $s,S$, respectively. The integrations must extend over the entire surfaces of both regions.

%
\Article{9}
Just as the preceding method is based on dividing the region $S$ into prismatic elements, the second method will proceed by dividing the same region into pyramidal elements. Imagine a spherical surface of radius $=1$ drawn about the center $\mu$ and divided into infinitely small elements. Toward a point of such an element $\mathrm{d}\Pi$ draw a straight line from the point $\mu$. Let it cut the surface of the region $S$ successively at the points $P',P'',P'''$ etc. Let the distances of these points from $\mu$ be denoted by $R',R'',R'''$ etc. The straight lines drawn from $\mu$ toward all points of the boundary of the element $\mathrm{d}\Pi$ will form a pyramidal region and will cut out surface elements at the points $P',P'',P'''$ etc. of the region $S$, which we denote by $\mathrm{d}T',\mathrm{d}T'',\mathrm{d}T'''$ etc. Finally, let $Q'$ be the angle between the straight line $P'\mu$ and the outward normal to the element $\mathrm{d}T'$. Likewise, let $Q'',Q'''$ etc. be the inclinations of the corresponding normals at the points $P'',P'''$ etc. to the straight line drawn toward $\mu$. Then
\[
\mathrm{d}\Pi=\pm\frac{\mathrm{d}T'.\cos Q'}{R'R'}=\mp\frac{\mathrm{d}T''.\cos Q''}{R''R''}=\pm\frac{\mathrm{d}T'''.\cos Q'''}{R'''R'''}\ \text{etc.}
\]
where the upper or lower signs apply according as $\mu$ lies outside or inside the region $S$. The case in which $\mu$ lies on the surface of the region $S$ itself is to be counted with the first or the second case according as the line $\mu P'$ falls outside or inside the region $S$.

Further, it is clear that for all parts of the region $S$ within that pyramidal region, the angle $q$ is constant. Thus, by reasoning like that in Article 7, we conclude that, if we set the indefinite integral
\[
\int\psi r.\mathrm{d}r=-\theta r
\]
with the constant of integration chosen at will, the integral
\[
\int\frac{\mathrm{d}S.\cos q.\psi(\mu,\mathrm{d}S)}{(\mu,\mathrm{d}S)^2}
\]
taken over all parts of the region $S$ within that pyramidal region, will be in the first case
\SourceLeaf{48}
\[
=\cos q.\left(\frac{\mathrm{d}T'.\cos Q'.\theta R'}{R'R'}+\frac{\mathrm{d}T''.\cos Q''.\theta R''}{R''R''}+\frac{\mathrm{d}T'''.\cos Q'''.\theta R'''}{R'''R'''}+\ \text{etc.}\right)
\]
while in the second case the term $\mathrm{d}\Pi.\cos q.\theta0$ must be added to the same formula.

Now, on summing over all elements of the spherical surface, the complete integral
\[
\int\frac{\mathrm{d}S.\cos q.\psi(\mu,\mathrm{d}S)}{(\mu,\mathrm{d}S)^2}
\]
will be

I. in the case in which the point $\mu$ lies outside the region $S$,
\[
=\int\frac{\mathrm{d}T.\cos q.\cos Q.\theta R}{RR}
\]
where $\mathrm{d}T$ denotes any element of the surface of the region $S$, and $Q,R$ denote for these elements the same quantities as the primed letters did earlier for particular elements. Finally, $q$ is the inclination to our fixed line of the straight line drawn from the point $\mu$ toward the element $\mathrm{d}T$.

II. In the case in which the point $\mu$ lies inside the region $S$, the term
\[
\theta0.\int\mathrm{d}\Pi.\cos q
\]
must be added, where $q$ is the inclination of the straight line drawn from $\mu$ toward $\mathrm{d}\Pi$ to the fixed line, and the integration must extend over the entire spherical surface. It is easy to see, however, that this integral taken over the hemisphere on which $q$ is acute is $=+\pi$, and over the other hemisphere it is $=-\pi$. Hence the complete integral vanishes, and exactly the same formula we gave for the first case holds for this second case. The situation is different in the third case.

III. When the point $\mu$ lies on the surface of the region $S$ itself. Here too the term
\[
\theta0.\int\mathrm{d}\Pi.\cos q
\]
must be added, but the integration is to extend only over those parts of the spherical surface for which the initial portion of the straight line drawn from $\mu$ toward $\mathrm{d}\Pi$ lies within the region $S$. Equivalently, provided the surface of the region $S$ at the point $\mu$ has neither a cusp nor an edge, these are the parts for which this line makes an obtuse angle with the outward normal to the surface of the region $S$ at the point $\mu$. It remains, then, to find the integral understood in this sense.

\SourceLeaf{49}Let this normal and the fixed line cut the spherical surface at the points $G,H$, respectively. Let the arc $GH=k$, and let the arc between $G$ and an arbitrary point of the spherical surface be $=v$. Finally, let $w$ be the spherical angle between the arcs $k,v$. Then $\cos q=\cos k.\cos v+\sin k.\sin v.\cos w$, and for $\mathrm{d}\Pi$ we must take the element $\sin v.\mathrm{d}v.\mathrm{d}w$. The integral $\int\mathrm{d}\Pi.\cos q$
\[
=\int\int(\cos k.\cos v+\sin k.\sin v.\cos w)\sin v.\mathrm{d}v.\mathrm{d}w
\]
must extend from $w=0$ to $w=360^0$ and from $v=90^0$ to $v=180^0$. In this way the first integration gives
\[
\int2\pi\cos k.\cos v.\sin v.\mathrm{d}v
\]
and then the second gives $-\pi\cos k$.

For our purpose, this third case comes into consideration only insofar as the surfaces of the regions $s,S$ have a finite part in common. If the point $\mu$ lies on that part, then either $k=0$ or $=180^0$, so the integral $\int\mathrm{d}\Pi.\cos q$ is either $=-\pi$ or $=+\pi$, according as, at the point $\mu$, the regions $s,S$ lie on the same side or on opposite sides of the plane tangent to both surfaces.

Applying this to our original integral $\int\int\mathrm{d}s.\mathrm{d}S.\varphi(\mathrm{d}s,\mathrm{d}S)$, its value becomes

I. whenever the surfaces of the regions $s,S$ have no finite part in common,
\[
=4\pi\sigma\psi0+\int\int\frac{\mathrm{d}t.\mathrm{d}T.\cos q.\cos Q.\theta(\mathrm{d}t,\mathrm{d}T)}{(\mathrm{d}t,\mathrm{d}T)^2}
\]

II. whenever the surfaces of the regions $s,S$ have a finite part $=\tau$ in common,
\[
=4\pi\sigma\psi0\mp\pi\tau\theta0+\int\int\frac{\mathrm{d}t.\mathrm{d}T.\cos q.\cos Q.\theta(\mathrm{d}t,\mathrm{d}T)}{(\mathrm{d}t,\mathrm{d}T)^2}
\]
where the upper or lower sign applies according as the regions $s,S$ lie on the same side or on opposite sides of their common surface $\tau$.

III. Whenever the surfaces of the regions $s,S$ have several separate finite parts in common, let $\tau$ be the sum of those that the regions $s,S$ adjoin from the same side, and $\tau'$ the sum of those that these regions adjoin from opposite sides. Our integral will then be
\SourceLeaf{50}
\[
=4\pi\sigma\psi0+\pi(\tau'-\tau)\theta0+\int\int\frac{\mathrm{d}t.\mathrm{d}T.\cos q.\cos Q.\theta(\mathrm{d}t,\mathrm{d}T)}{(\mathrm{d}t,\mathrm{d}T)^2}
\]
This third formula can be regarded as covering all cases. The double integral must extend over all elements of both surfaces, and $q,Q$ denote the angles that the straight line joining the two elements $\mathrm{d}t,\mathrm{d}T$ makes with the outward normals to these elements, taking the direction of the line from $\mathrm{d}t$ toward $\mathrm{d}T$ for the first angle and from $\mathrm{d}T$ toward $\mathrm{d}t$ for the second.

\Article{10}
The two transformations of the integral $\int\mathrm{d}s.\mathrm{d}S.\varphi(\mathrm{d}s,\mathrm{d}S)$ developed in Articles 8 and 9 recommend themselves by their nearly equal elegance, though the latter is better suited to our purpose. The general problem cannot be reduced further unless we make specific assumptions about either the regions $s,S$ or the function $\varphi$. And since the function $\varphi$ arises from the function $f$, we shall base the rest of our investigation on the same hypothesis from which the distinguished \textsc{Laplace} started, namely that the molecular forces of attraction are perceptible only at imperceptible distances. Since this expression is somewhat vague as long as no unit is specified, we note first of all that the attractive force $fr$, expressed as a function of distance $r$, must first be multiplied by a mass to have the same dimensions as gravity $g$. The meaning of the assumption is then that, with $M$ denoting a mass such as might occur in experiments, one that may be treated as negligible in comparison with the entire Earth, $Mfr$ must always remain imperceptible in comparison with gravity as long as $r$ has a value our measurements can register, however small. Nothing prevents the value of $Mfr$ from becoming perceptible at imperceptible distances or even from exceeding all bounds as $r$ decreases. We cannot help admiring the importance and quite distinctive mathematical character of the results that can be drawn from this one hypothesis, while the law of the function $fr$ is otherwise regarded as entirely unknown. Under these circumstances they can lay no claim to absolute mathematical precision, yet they certainly retain such precision that no experiment can detect any departure from absolute truth. For as soon as we succeeded in subjecting such a departure to measurement, the assumption itself would cease to hold.

\SourceLeaf{51}\Article{11}
We may assume that the function $fr$, and likewise the function $Fr$, denotes the attraction with the part inversely proportional to $rr$ that serves to explain astronomical phenomena left out. Whatever the shapes of the fluid and the vessel, this part can cause only an imperceptible change in gravity at any point. Thus, as $r$ increases from a perceptible value to infinity, $fr$ will itself be imperceptible and will also decrease faster than $\frac{1}{rr}$. It is easy to infer from this that the integral $\int fr.\mathrm{d}r$ taken from any perceptible value to infinity is also imperceptible. We shall therefore assume that the constant of integration in $\int fr.\mathrm{d}r=-\varphi r$ is chosen so that $\varphi\infty=0$, or so that $\varphi r$ is the value itself of the integral $\int fx.\mathrm{d}x$ taken from $x=r$ to $x=\infty$. In this way $\varphi r$ denotes a positive quantity for any distance $r$, though imperceptible as long as $r$ is perceptible. For an imperceptible value of $r$, on the other hand, it may become perceptible and even exceed all bounds as the distance $r$ continues to decrease. In ordinary language, nothing prevents $\varphi0=\infty$.

%
\Article{12}
Since the function $\varphi r$ is imperceptible for every perceptible value of $r$ and continually decreases as $r$ increases, it follows at once that the integral $\int rr\varphi r.\mathrm{d}r$, extended from one perceptible value to a greater one, is still imperceptible, provided that the latter value lies within the range of values on which we can perform experiments. Yet from that property alone we could by no means conclude that the integral remains imperceptible over an arbitrarily large interval of integration. The calculations of the illustrious \textsc{Laplace} are indeed stated in a way that implies such an assumption. But as long as the nature of the function $\varphi r$ is unknown, it seems wiser to refrain from every hypothetical assumption we can dispense with. Since the constant of integration in $\int rr\varphi r.\mathrm{d}r=-\psi r$ is left to our choice, let it suffice to suppose it chosen so that $\psi r=0$ for any one perceptible value of $r$ within the range of dimensions of bodies on which we can perform experiments. In this way $\psi r$ will always be imperceptible for every other such value (positive for a smaller value and negative for a larger one). Nothing here precludes its becoming perceptible for an imperceptible value of $r$. It must be added, however, that to explain the phenomena, as the distance $r$ decreases indefinitely, the value of $\psi r$ must always remain finite, or in other words $\psi0$ must be a finite quantity. More%
\GaussNewcommand{\NearTau}{\mathord{\text{τ}}}%
\expandafter\def\csname HistoricalNoteText6\endcsname{If we accept the explanation of the phenomena of light in the emission theory, refraction depends on the molecular attraction exerted by the particles of the transparent body on the particles of light, and the ratio of refraction depends on the value of $\psi0$, so that
\[
\frac{c\psi0}{g}=\frac{(nn-1)kk}{8\pi^3l}
\]
where $l$ denotes the length of a pendulum that makes one swing in a second, $k$ the distance light travels in a vacuum in one second, and $n$ the ratio of the sine of the angle of incidence to the sine of the angle of refraction. Thus for water $\frac{c\psi0}{g}$ is two thousand times as great as the mean distance of the sun from the earth.}%
\SourceLeaf{52}over, clearly $\frac{c\psi r}{r}$ has the same dimensions as gravity $g$, or equivalently $\frac{c\psi r}{g}$ is a length, and hence $\frac{c\psi0}{g}$ is a definite length (depending on the nature of the bodies whose attractive forces the function $fr$ describes). We may well suspect it to be immense, but in particular cases we can scarcely assign even an approximate value to it, at least without making hypothetical assumptions\HistoricalNote{6}.

\Article{13}
In exactly the same way, in the integration $\int\psi r.\mathrm{d}r=-\theta r$ we suppose the constant chosen so that $\theta r=0$ for an arbitrary value of $r$ within the range of values for which we can perform experiments. In this way $\theta r$ will be imperceptible for every such perceptible value of $r$, though it may become perceptible for an imperceptible value. Clearly $\frac{c\theta r}{g}$ expresses the area of a two-dimensional figure and hence $\frac{\theta r}{\psi r}$ a length. But $\frac{\theta0}{\psi0}$ must be a length of imperceptible magnitude, as we now show. Since $\psi r$, starting at $r=0$, continually decreases, and decreases so rapidly that it has already become imperceptible by the time $r$ has acquired a perceptible value, the value of $r$ for which $\psi r=\frac12\psi0$ must be imperceptible. Let us denote it by $\rho$. Consider the integral $\int(\psi0-\psi r)\mathrm{d}r$, which, when extended from $r=0$ to $r=R$, has the value $=R\psi0-\theta0+\theta R$. Clearly this integral is greater than the same integral extended from $r=\rho$ to $r=R$, and that integral in turn is greater than the integral $\int(\psi0-\psi\rho)\mathrm{d}r$ between the same limits. Since the last integral has the value $=(\psi0-\psi\rho)(R-\rho)=\frac12\psi0.(R-\rho)$, we have in general for every value of $R$ (greater than $\rho$)
\[
R\psi0-\theta0+\theta R>\frac12\psi0.(R-\rho)
\]
Now if $R$ is taken to denote the value of the fraction $\frac{\theta0}{\psi0}$, this relation gives
\[
\theta R>\frac12\psi0.(R-\rho)
\]
which would be absurd if $R$ were a perceptible quantity.

\SourceLeaf{53}Despite the immense magnitude of $\psi0$, then, nothing prevents $\theta0$ from being quite a modest quantity comparable to the dimensions of bodies used in experiments.

\Article{14}
It remains to examine what this property of the function $\theta$ entails for the integral (I)
\[
\int\int\frac{\mathrm{d}t.\mathrm{d}T.\cos q.\cos Q.\theta(\mathrm{d}t,\mathrm{d}T)}{(\mathrm{d}t,\mathrm{d}T)^2}
\]
This investigation must start with a simpler one. We consider a fixed point $\mu$ on either surface and work out the integral (II)
\[
\int\frac{\mathrm{d}t.\cos q.\cos Q.\theta(\mu,\mathrm{d}t)}{(\mu,\mathrm{d}t)^2}
\]
to be extended over the whole surface $t$. Here $Q$ denotes the angle between two straight lines issuing from the point $\mu$, one directed toward the element $\mathrm{d}t$ and the other fixed. And $q$ denotes the angle between two straight lines issuing from the point of the element $\mathrm{d}t$, one directed toward the point $\mu$ and the other normal to the element and directed outward.

First we observe that if the point $\mu$ is at a perceptible distance from the surface $t$, the values of all the $\theta(\mu,\mathrm{d}t)$ will be imperceptible. In this case, therefore, the whole integral (II) will be imperceptible. Thus this integral can acquire a perceptible value only insofar as the surface $t$ has parts situated at an imperceptible distance from the point $\mu$. It clearly suffices to extend the integral (II) over such parts, disregarding all those at perceptible distances.

Next we replace $\frac{\mathrm{d}t.\cos q}{(\mu,\mathrm{d}t)^2}$ by $\pm\mathrm{d}\Pi$, where $\mathrm{d}\Pi$ denotes the element on the sphere of radius $=1$ described about the center $\mu$ onto which the element $\mathrm{d}t$ is projected as seen from the point $\mu$. The upper or lower sign applies according as the element $\mathrm{d}t$ turns its outer or inner face toward the point $\mu$. The integral (II) is thus expressed as
\[
\int\pm\mathrm{d}\Pi.\cos Q.\theta(\mu,\mathrm{d}t)
\]
and evidently the value of this integral can become perceptible only insofar as the elements $\mathrm{d}\Pi$ corresponding to imperceptible distances $(\mu,\mathrm{d}t)$ fill a region of perceptible size on the sphere.

From this we readily gather that, generally speaking, our integral remains imperceptible even when the point $\mu$ lies on the surface $t$ itself. For clearly the pro\SourceLeaf{54}jections of all elements $\mathrm{d}t$ at imperceptible distances from the point $\mu$ are at an imperceptible distance from the great circle formed on the sphere by the plane tangent to the surface $t$ at the point $\mu$. Three cases must be excepted.

1) The radii of curvature of the surface $t$ at the point $\mu$ are of imperceptible magnitude.

2) The continuity of the curvature is interrupted at the point $\mu$ or within an imperceptible distance of it (cf.\ \textit{Disquiss. gen. circa superficies curvas} art.\ 3).

3) The surface $t$ has another part at an imperceptible distance from the point $\mu$, for instance if the thickness of the region $s$ is imperceptible near that point. This case may, however, be counted with the one we shall treat in the next article.

%
\Article{15}
There remains, of course, the case in which the point $\mu$ is off the surface $t$ itself, yet at an imperceptible distance from it. In this case our integral can indeed have a perceptible value, which we shall now examine more closely.

Let the straight line drawn from the point $\mu$ normal to the surface $t$ and the fixed line issuing from the same point meet the spherical surface at the points $G$, $H$, respectively. Let the arc $GH=k$ and the arc between $G$ and an arbitrary point of the spherical surface be $=v$. Finally, let $w$ be the spherical angle between the arcs $k$, $v$. For the element $\mathrm{d}\Pi$ we may thus take the product $\sin v.\mathrm{d}v.\mathrm{d}w$. Writing $r$ for $(\mu,\mathrm{d}t)$ for brevity, the integral (II) becomes
\[
=\int\int\pm(\cos k.\cos v+\sin k.\sin v.\cos w)\theta r.\sin v.\mathrm{d}v.\mathrm{d}w
\]
This integration need extend only over those parts of the spherical surface onto which the imperceptible distances $r$ are projected. These correspond to the imperceptible part of the surface $t$. If we treat it as \textit{flat} and denote the least distance (corresponding to the point $G$ or the value $v=0$) by $\rho$, we get $r=\frac{\rho}{\cos v}$, which is independent of $w$. After integration with respect to $w$, say, from $w=0$ to $w=360^0$, the integral becomes
\[
=\pm\int2\pi\theta r.\cos k.\cos v.\sin v.\mathrm{d}v=\pm\int\frac{2\pi\cos k.\rho\rho\theta r.\mathrm{d}r}{r^3}
\]
This integration must extend from $r=\rho$ to an arbitrary perceptible value, however small. If, then, we set in general
\[
2rr\int\frac{\theta r.\mathrm{d}r}{r^3}=-\theta'r
\]
\SourceLeaf{55}choosing the integration constant so that $\int\frac{\theta r.\mathrm{d}r}{r^3}=0$ for an arbitrary perceptible value within the range for which we can perform experiments, the integral (II), with imperceptible quantities disregarded, will be
\[
=\pm\pi\cos k.\theta'\rho
\]

If it seems doubtful whether we may treat the part of the surface $t$ within an imperceptible distance of the point $\mu$ as flat, let us consider a spherical surface in its place. Let $R$ be the distance from the center of the sphere to the point $\mu$, taken as positive or negative according as the center is in the direction toward $G$ or in the opposite direction. Then
\[
\begin{gathered}
\cos v=\frac{\rho}{r}(1-\frac{\rho}{2R})+\frac{r}{2R}\\
\sin v.\mathrm{d}v=[\frac{\rho}{rr}(1-\frac{\rho}{2R})-\frac{1}{2R}]\mathrm{d}r
\end{gathered}
\]
It readily follows that the integral in this case does not differ by a perceptible amount from the value $\pm\pi\cos k.\theta'\rho$ found earlier, provided $R$ is a perceptible quantity. Now whatever the curvature of the surface $t$ in the part in question, provided the radii of curvature are perceptible, we can always specify two spherical surfaces tangent to the surface $t$ at its point nearest $\mu$, such that $t$ lies between them and their radii are of perceptible magnitude. Clearly our integral then lies between the integrals for those surfaces, and hence the same formula expresses it without perceptible error. The only exceptions occur when the surface $t$, within an imperceptible distance of the point $\mu$, presents either a curvature of imperceptible radius, an edge or a cusp.

\Article{16}
If we now proceed from integration (II) to integral (I), the latter clearly becomes imperceptible in either of two cases. The first is when the former has yielded a perceptible value at \textit{no} point of the surface $T$. The second is when the elements of the surface $T$ at whose points integral (II) became perceptible together form an area of only imperceptible magnitude. On due consideration it will be seen that integral (I) can acquire a perceptible value only insofar as the surface $T$ contains one or more parts of perceptible magnitude lying at an imperceptible distance from the surface $t$. Since such parts cannot depart perceptibly from being parallel to the surface $t$, at any point of them $\cos k$ will not differ percep\SourceLeaf{56}tibly from either $+1$ or $-1$, according as the outer or inner face of the surface $T$ is turned toward the surface $t$. Let $\NearTau$, $\NearTau'$ denote the parts of the surface $T$ at an imperceptible distance from the surface $t$, with $\NearTau$ denoting the parts where the outer face of one surface faces the inner face of the other, and $\NearTau'$ the parts where faces of the same kind face one another. Finally, let $\rho$ denote the least distance of any element $\mathrm{d}\NearTau$ or $\mathrm{d}\NearTau'$ from the surface $t$. Disregarding imperceptible quantities, our integral (I) becomes
\[
=-\int\pi\theta'\rho.\mathrm{d}\NearTau+\int\pi\theta'\rho.\mathrm{d}\NearTau'
\]
Clearly it makes no difference here whether the parts $\NearTau$, $\NearTau'$ are referred to the surface $T$ or to $t$.

We have thus obtained a complete solution of the problem we set ourselves in Article 6, for the property of the function $\varphi$ that underlies the main investigation into the equilibrium shape of fluids. Specifically, we have
\[
\int\int\mathrm{d}s.\mathrm{d}S.\varphi(\mathrm{d}s,\mathrm{d}S)=4\pi\sigma\psi0-\pi\tau\theta0+\pi\tau'\theta0-\pi\int\mathrm{d}\NearTau.\theta'\rho+\pi\int\mathrm{d}\NearTau'.\theta'\rho
\]

\Article{17}
The origin of the function $\theta'$ can be expressed by writing
\[
\frac{\theta'r}{rr}=\int\frac{2\theta x.\mathrm{d}x}{x^3}
\]
with the integral taken from $x=r$ up to an arbitrary perceptible constant value, which we denote here by $R$. This integral is clearly less than $\int\frac{2\theta r.\mathrm{d}x}{x^3}$ between the same limits, which is $=\frac{\theta r}{rr}-\frac{\theta r}{RR}$, and hence all the more so less than $\frac{\theta r}{rr}$. But since the indefinite integral is
\[
\int\frac{2\theta x.\mathrm{d}x}{x^3}=-\frac{\theta x}{xx}+\int\frac{\mathrm{d}\theta x}{xx}=-\frac{\theta x}{xx}-\int\frac{\psi x.\mathrm{d}x}{xx}
\]
we have
\[
\frac{\theta'r}{rr}=\frac{\theta r}{rr}-\frac{\theta R}{RR}-\int\frac{\psi x.\mathrm{d}x}{xx}
\]
with the integral taken between the same limits. It is less than the integral $\int\frac{\psi r\mathrm{d}x}{xx}$ and hence also less than $\frac{\psi r}{r}$. Therefore the value of $\frac{\theta'r}{rr}$ is greater than
\[
\frac{\theta r}{rr}-\frac{\theta R}{RR}-\frac{\psi r}{r}
\]
\SourceLeaf{57}Thus $\theta'r$ falls between the bounds
\[
\theta r\quad\text{and}\quad\theta r-rr.\frac{\theta R}{RR}-r\psi r
\]
whose difference can clearly become smaller than any assignable quantity as $r$ decreases indefinitely, since we suppose even $\psi0$ to be finite. From this we conclude that we must set $\theta'0=\theta0$. In the formula we arrived at in the preceding article, the term $-\pi\tau\theta0$ can evidently be regarded as included in the term $-\pi\int\mathrm{d}\NearTau.\theta'\rho$, and the term $\pi\tau'\theta0$ as included in the term $\pi\int\mathrm{d}\NearTau'.\theta'\rho$, if we remove the distinction we have made between an imperceptible distance and zero distance and count the parts $\tau$, $\tau'$ with the parts $\NearTau$, $\NearTau'$, respectively. Yet although this would make the solution more elegant in a mathematical sense, for our purpose it is preferable to retain the distinction.

%
\Article{18}
When we apply the preceding investigation to the evaluation of the second term of the expression $\Omega$ in Article 3, the second region, denoted by $S$ from Article 6 onward, is identical with the first. What in Article 16 were $\sigma$, $\tau$, $\tau'$ will therefore here be $s$, $t$, $0$, if $t$ denotes the whole surface of the region $s$ filled with fluid. Thus whenever this region contains neither parts of perceptible extent but imperceptible thickness nor gaps (fissures) of this kind, the second part of the expression $\Omega$ becomes
\[
=\frac12\pi cc(s\psi0-t\theta0)
\]

There are accordingly two exceptions.

1) If the region $s$ contains a part of imperceptible thickness, its surface has two parts whose sizes do not differ perceptibly. Denoting either of them by $t'$ and the thickness of the region at any element $\mathrm{d}t'$ generally by $\rho$, we must add to the preceding expression the term
\[
\pi cc\int\theta'\rho.\mathrm{d}t'
\]

2) If the region $s$ contains a cavity of imperceptible thickness, a similar term is added, namely $\pi cc\int\theta'\rho.\mathrm{d}t''$, with $t''$ denoting either of the parts of the surface $t$ adjoining the fissure, and $\rho$ the thickness of the fissure at any point.

In evaluating the third term of the expression $\Omega$, we must retain the symbol $S$ to denote the region occupied by the vessel, but in place of the function symbol $f$ we must use $F$ \SourceLeaf{58}for the attractive force of the molecules of the vessel. Likewise, for the functions represented by the symbols $\varphi$, $\psi$, $\theta$, $\theta'$ we must use others represented by the symbols $\Phi$, $\Psi$, $\Theta$, $\Theta'$, which we suppose depend on $F$ in the same way as the former depend on $f$. What in the general investigation were $\sigma$, $\tau'$ will evidently be $0$ here. For $\tau$ we shall simply use the letter $T$ to denote only the part of the surface of the region $S$ that adjoins the fluid. In this way the third part of the expression $\Omega$ becomes, generally speaking,
\[
=\pi cCT\Theta0
\]
with two exceptions here as well, namely

3) If at a perceptible part $T'$ of the surface $T$ the fluid has an imperceptible thickness, to be denoted generally by $\rho$, the term to be added is
\[
-\pi cC\int\Theta'\rho.\mathrm{d}T'
\]

4) If, besides the part $T$ adjoining the fluid, the surface of the vessel has another part $T''$ at some distance from the fluid, albeit an imperceptible one, then, with $\rho$ denoting this distance generally for any point, the term to be added is
\[
+\pi cC\int\Theta'\rho.\mathrm{d}T''
\]
It would be superfluous to dwell on the first exception insofar as it is outside the third, or on the second or fourth. Even if equilibrium of the fluid could occur in certain cases of this kind, those cases would be very special, and such an equilibrium could be neither stable nor accessible to experiment. By contrast, the first exceptional case, insofar as it is included in the third, is indeed essential to the theory. We shall nonetheless set it aside for a while here so that we can investigate the conditions for equilibrium insofar as it can subsist without an imperceptible film of fluid adhering to the vessel.

Setting all these exceptions aside, then, the expression whose value must be a maximum in the state of equilibrium will be
\[
-gc\int z\mathrm{d}s+\frac12ccs\psi0-\frac12\pi cct\theta0+\pi cCT\Theta0
\]
and since the volume $s$ remains unchanged through every change the shape of the fluid can undergo, the following expression
\[
\int z\mathrm{d}s+\frac{\pi c\theta0}{2g}.t-\frac{\pi C\Theta0}{g}.T
\]
will have to be a \textit{minimum} in the state of equilibrium.

\SourceLeaf{59}We have already noted that $\frac{c\theta0}{g}$ represents a two-dimensional region, and the same holds for $\frac{C\Theta0}{g}$. If, then, we set
\[
\frac{\pi c\theta0}{2g}=\alpha\alpha,\qquad\frac{\pi C\Theta0}{2g}=\beta\beta
\]
$\alpha$, $\beta$ will be constant lengths depending on the relation of gravity to the strength of the forces that the parts of the fluid experience from one another and from the molecules of the vessel. If we further denote the free part of the surface of the fluid, that is, the part that does not adjoin the vessel, by $U$, so that $t=T+U$, the following expression, henceforth denoted by $W$, must be a minimum in the state of equilibrium
\[
\int z\mathrm{d}s+(\alpha\alpha-2\beta\beta)T+\alpha\alpha U
\]

\Article{19}
Before we work out in full generality what follows from this important theorem, it will be worthwhile to show how readily it yields the principal phenomenon of capillary tubes.

Let us consider a fluid in equilibrium in a vessel with two limbs, with one part of the free surface of the fluid in the first limb and another part in the second. We suppose that the walls of the vessel are vertical where they border these parts. Let $a$ be the area of the internal horizontal cross-section of the first limb (or, more precisely, of the horizontal projection of the free surface of the fluid in the first limb), $b$ its perimeter, and finally $ah$ the volume of fluid in this limb with the vertical wall extended downward to the plane from which the distances $z$ are measured. Equivalently, let $h$ be the mean height of the fluid above this plane. Let $a'$, $b'$, $h'$ denote the corresponding quantities for the second limb. If we imagine that the state of the fluid undergoes an infinitely small change in which both parts of the free surface retain their shape, the variation of the first part of the expression $W$, namely the integral $\int z\mathrm{d}s$, will evidently be
\[
=ah\mathrm{d}h+a'h'\mathrm{d}h
\]
and the variation of $T$ will be
\[
=b\mathrm{d}h+b'\mathrm{d}h'
\]
and finally by hypothesis $\mathrm{d}U=0$. From this we obtain
\[
\mathrm{d}W=ah\mathrm{d}h+a'h'\mathrm{d}h'-(2\beta\beta-\alpha\alpha)(b\mathrm{d}h+b'\mathrm{d}h')
\]
\SourceLeaf{60}Further, since the total volume of the fluid remains unchanged, we have
\[
a\mathrm{d}h+a'\mathrm{d}h'=0
\]
and hence
\[
\mathrm{d}W=\mathrm{d}h[a(h-h')-(2\beta\beta-\alpha\alpha)(b-\frac{ab'}{a'})]
\]
The condition that $W$ be a minimum in the state of equilibrium thus leads to the equation embodying the principal phenomenon of capillary tubes
\[
h-h'=(2\beta\beta-\alpha\alpha)(\frac{b}{a}-\frac{b'}{a'})
\]
and it is immediately evident that this equation does indeed correspond to a \textit{minimum} of $W$, since the value of $\frac{\mathrm{d}\mathrm{d}W}{\mathrm{d}h^2}$ is $=a+\frac{aa}{a'}$, which is positive by its nature.

We call the second limb wider than the first whenever $\frac{a'}{b'}$ is greater than $\frac{a}{b}$. The fluid will therefore be depressed or raised more in the narrower limb than in the wider one according as the square $\beta\beta$ is less or greater than $\frac12\alpha\alpha$. If it should happen that $\beta\beta=\frac12\alpha\alpha$, the height would be the same in both limbs. If the second limb is so wide that $\frac{b'}{a'}$ can be neglected compared with $\frac{b}{a}$, we have approximately
\[
h-h'=(2\beta\beta-\alpha\alpha)\frac{b}{a}
\]
Thus in cylindrical capillary tubes the depression or rise of the fluid is inversely proportional to the diameter of the tube. All of this agrees both with experiment and with what the illustrious \textsc{Laplace} sought to establish by theory.

If the vessel has several vertical limbs communicating with one another, let $a''$, $b''$, $h''$ for the third limb, $a'''$, $b'''$, $h'''$ for the fourth, and so on, denote what $a$, $b$, $h$ denote for the first. Then we also have
\[
\begin{gathered}
h-h''=(2\beta\beta-\alpha\alpha)(\frac{b}{a}-\frac{b''}{a'})\\
h-h'''=(2\beta\beta-\alpha\alpha)(\frac{b}{a}-\frac{b'''}{a'''})
\end{gathered}
\]
These equations can be written more neatly as
\[
\begin{aligned}
h-(2\beta\beta-\alpha\alpha)\frac{b}{a}&=h'-(2\beta\beta-\alpha\alpha)\frac{b'}{a'}\\
&=h''-(2\beta\beta-\alpha\alpha)\frac{b''}{a''}=h'''-(2\beta\beta-\alpha\alpha)\frac{b'''}{a'''}\text{etc.}
\end{aligned}
\]
Since the horizontal plane from which heights are measured is arbitrary, if we choose it so that
\[
h=(2\beta\beta-\alpha\alpha)\frac{b}{a}
\]
\SourceLeaf{61}it is evident that in the other limbs too we shall have
\[
\begin{gathered}
h'=(2\beta\beta-\alpha\alpha)\frac{b'}{a'},\qquad h''=(2\beta\beta-\alpha\alpha)\frac{b''}{a''},\\
h'''=(2\beta\beta-\alpha\alpha)\frac{b'''}{a'''}\quad\text{etc.}
\end{gathered}
\]
This plane, whose definition we shall establish more generally below, may be called the normal horizontal plane (plan de niveau). Supposing the vertical walls of the individual limbs to be extended to this plane if necessary, $ah$, $a'h'$, $a''h''$ etc. will express, for $2\beta\beta>\alpha\alpha$, the quantities of fluid raised above this plane in the individual limbs, or for $2\beta\beta<\alpha\alpha$, the quantities of fluid missing below this plane in the individual limbs. These quantities are thus equal to the products of the constant area $2\beta\beta-\alpha\alpha$ and the perimeters $b$, $b'$, $b''$, $b'''$ etc.

%
\Article{20}
It remains to determine the nature of the equilibrium shape from the theorem in Article 18. The central task is to work out in general the variation of the expression $W$ when the shape of the region filled with fluid undergoes an arbitrary infinitely small change. But since the calculus of variations of double integrals is as yet little developed for the case in which the limits must also be treated as variables, we must go a little deeper into this delicate question.

We shall take the surface that separates the region $s$ from the rest of space and consider its part $U$, supposing each point of that part to be determined by three coordinates $x$, $y$, $z$, the third of which is the distance from an arbitrary horizontal plane. Thus $z$ can be regarded as a function of the indeterminates $x$, $y$. We shall denote its partial differentials in the usual way, with the grouping marks omitted, by
\[
\frac{\mathrm{d}z}{\mathrm{d}x}.\mathrm{d}x,\qquad\frac{\mathrm{d}z}{\mathrm{d}y}.\mathrm{d}y
\]
At any point of the surface we imagine a straight line normal to the surface and directed outward with respect to the region $s$. We denote the cosines of the angles between this normal and the straight lines parallel to the coordinate axes $x$, $y$, $z$ by $\xi$, $\eta$, $\zeta$. Thus
\[
\begin{gathered}
\xi\xi+\eta\eta+\zeta\zeta=1\\
\frac{\mathrm{d}z}{\mathrm{d}x}=-\frac{\xi}{\zeta},\qquad\frac{\mathrm{d}z}{\mathrm{d}y}=-\frac{\eta}{\zeta}
\end{gathered}
\]
The boundary of the surface $U$ will be a line that closes on itself, which we denote by $P$, and, supposing it to be \SourceLeaf{62}traced by a continuous motion, we shall always take its elements $\mathrm{d}P$ to be positive, just like the surface elements $\mathrm{d}U$. We denote the cosines of the angles that the direction of the element $\mathrm{d}P$ makes with the coordinate axes $x,y,z$ by $X,Y,Z$. To leave no ambiguity about the sense of that direction, we choose it so that it comes first, the direction normal to the element $\mathrm{d}P$ that is tangent to the surface $U$ and directed inward with respect to it comes second, and the normal to the surface directed outward with respect to the region $s$ comes third. In this order the three straight lines have the same relative orientation as the coordinate axes $x,y,z$. It is readily seen (cf. \textit{Disquiss. gen. circa superficies curvas} art. 2) that the cosines of the angles between that second direction and the coordinate axes $x,y,z$ are respectively
\[
\eta^0Z-\zeta^0Y,\qquad \zeta^0X-\xi^0Z,\qquad \xi^0Y-\eta^0X
\]
if $\xi^0,\eta^0,\zeta^0$ are the values of $\xi,\eta,\zeta$ at the point of the element $\mathrm{d}P$.

\Article{21}
With these preliminaries in place, let us suppose that the surface $U$ undergoes an arbitrary infinitely small change. If it were enough to consider only changes for which the boundary $P$ always remained unchanged or at least remained on the same vertical surface, we should evidently have to introduce a variation only in the third coordinate $z$, which would make the problem much easier. But since we have to treat the problem with the greatest generality, in such an approach taking account of the variability of the limits would lead to awkward complications that would spoil the elegance of the treatment. It is therefore preferable to subject all three coordinates to variation from the outset. We shall therefore picture the matter in this way. For each point of the surface whose coordinates are $x,y,z$ we substitute another whose coordinates are $x+\delta x$, $y+\delta y$, $z+\delta z$. Here $\delta x,\delta y,\delta z$ may be regarded as undetermined functions of $x,y$, but their values remain infinitely small. Let us now examine the variations of the individual elements of the expression $W$, beginning with the variation of the element $\mathrm{d}U$.

Imagine a triangular element of the surface $U$, denoted by $\mathrm{d}U$, between the points with coordinates
\[
\begin{array}{lll}
x,&y,&z\\
x+\mathrm{d}x,&y+\mathrm{d}y.&z+\frac{\mathrm{d}z}{\mathrm{d}x}.\mathrm{d}x+\frac{\mathrm{d}z}{\mathrm{d}y}.\mathrm{d}y\\
x+\mathrm{d}'x,&y+\mathrm{d}'y,&z+\frac{\mathrm{d}z}{\mathrm{d}x}.\mathrm{d}'x+\frac{\mathrm{d}z}{\mathrm{d}y}.\mathrm{d}'y
\end{array}
\]
\SourceLeaf{63}Twice the area of this triangle is found by familiar principles to be
\[
=(\mathrm{d}x.\mathrm{d}'y-\mathrm{d}y.\mathrm{d}'x)\BareRoot{[1+(\frac{\mathrm{d}z}{\mathrm{d}x})^2+(\frac{\mathrm{d}z}{\mathrm{d}y})^2]}
\]
if we suppose, as we may, that $\mathrm{d}x.\mathrm{d}'y-\mathrm{d}y.\mathrm{d}'x$ is a positive quantity.

On the varied surface we shall have three other points in place of those points. Their coordinates are as follows.
\[
\begin{array}{ll}
\text{of the first point}&x+\delta x,\quad y+\delta y,\quad z+\delta z
\end{array}
\]
of the second point
\[
\begin{gathered}
x+\mathrm{d}x+\delta x+\frac{\mathrm{d}\delta x}{\mathrm{d}x}.\mathrm{d}x+\frac{\mathrm{d}\delta x}{\mathrm{d}y}.\mathrm{d}y\\
y+\mathrm{d}y+\delta y+\frac{\mathrm{d}\delta y}{\mathrm{d}x}.\mathrm{d}x+\frac{\mathrm{d}\delta y}{\mathrm{d}y}.\mathrm{d}y\\
z+\frac{\mathrm{d}z}{\mathrm{d}x}.\mathrm{d}x+\frac{\mathrm{d}z}{\mathrm{d}y}.\mathrm{d}y+\delta z+\frac{\mathrm{d}\delta z}{\mathrm{d}x}.\mathrm{d}x+\frac{\mathrm{d}\delta z}{\mathrm{d}y}.\mathrm{d}y
\end{gathered}
\]
of the third point
\[
\begin{gathered}
x+\mathrm{d}'x+\delta x+\frac{\mathrm{d}\delta x}{\mathrm{d}x}.\mathrm{d}'x+\frac{\mathrm{d}\delta x}{\mathrm{d}y}.\mathrm{d}'y\\
y+\mathrm{d}'y+\delta y+\frac{\mathrm{d}\delta y}{\mathrm{d}x}.\mathrm{d}'x+\frac{\mathrm{d}\delta y}{\mathrm{d}y}.\mathrm{d}'y\\
z+\frac{\mathrm{d}z}{\mathrm{d}x}.\mathrm{d}'x+\frac{\mathrm{d}z}{\mathrm{d}y}.\mathrm{d}'y+\delta z+\frac{\mathrm{d}\delta z}{\mathrm{d}x}.\mathrm{d}'x+\frac{\mathrm{d}\delta z}{\mathrm{d}y}.\mathrm{d}'y
\end{gathered}
\]
Twice the area of the triangle between these points is found by the same method to be
\[
=(\mathrm{d}x.\mathrm{d}'y-\mathrm{d}y.\mathrm{d}'x)\BareRoot{N}
\]
if for brevity $N$ denotes the sum
\[
\begin{aligned}
&[(1+\frac{\mathrm{d}\delta x}{\mathrm{d}x})(1+\frac{\mathrm{d}\delta y}{\mathrm{d}y})-\frac{\mathrm{d}\delta x}{\mathrm{d}y}.\frac{\mathrm{d}\delta y}{\mathrm{d}x}]^2\\
+&[(1+\frac{\mathrm{d}\delta x}{\mathrm{d}x})(\frac{\mathrm{d}z}{\mathrm{d}y}+\frac{\mathrm{d}\delta z}{\mathrm{d}y})-\frac{\mathrm{d}\delta x}{\mathrm{d}y}(\frac{\mathrm{d}z}{\mathrm{d}x}+\frac{\mathrm{d}\delta z}{\mathrm{d}x})]^2\\
+&[(1+\frac{\mathrm{d}\delta y}{\mathrm{d}y})(\frac{\mathrm{d}z}{\mathrm{d}x}+\frac{\mathrm{d}\delta z}{\mathrm{d}x})-\frac{\mathrm{d}\delta y}{\mathrm{d}x}(\frac{\mathrm{d}x}{\mathrm{d}y}+\frac{\mathrm{d}\delta z}{\mathrm{d}y})]^2
\end{aligned}
\]
Expanding and discarding quantities of the second order, we find
\[
\BareRoot{N}=\BareRoot{[1+(\frac{\mathrm{d}z}{\mathrm{d}x})^2+(\frac{\mathrm{d}z}{\mathrm{d}y})^2]}.\left[1+\frac{L}{1+(\frac{\mathrm{d}z}{\mathrm{d}x})^2+(\frac{\mathrm{d}z}{\mathrm{d}y})^2}\right]
\]
if for brevity $L$ denotes the sum
\SourceLeaf{64}\[
\begin{aligned}
&\frac{\mathrm{d}\delta x}{\mathrm{d}x}[1+(\frac{\mathrm{d}z}{\mathrm{d}y})^2]-\frac{\mathrm{d}\delta x}{\mathrm{d}y}.\frac{\mathrm{d}z}{\mathrm{d}x}.\frac{\mathrm{d}z}{\mathrm{d}y}-\frac{\mathrm{d}\delta y}{\mathrm{d}x}.\frac{\mathrm{d}z}{\mathrm{d}x}.\frac{\mathrm{d}z}{\mathrm{d}y}\\
&+\frac{\mathrm{d}\delta y}{\mathrm{d}y}[1+(\frac{\mathrm{d}z}{\mathrm{d}x})^2]+\frac{\mathrm{d}\delta z}{\mathrm{d}x}.\frac{\mathrm{d}z}{\mathrm{d}x}+\frac{\mathrm{d}\delta z}{\mathrm{d}y}.\frac{\mathrm{d}z}{\mathrm{d}y}
\end{aligned}
\]
The ratio of the first triangle to the second is therefore as $1$ to
\[
1+\frac{L}{1+(\frac{\mathrm{d}z}{\mathrm{d}x})^2+(\frac{\mathrm{d}z}{\mathrm{d}y})^2}
\]
and is thus independent of the shape of the triangle $\mathrm{d}U$. The result is
\[
\delta\mathrm{d}U=\frac{L\mathrm{d}U}{1+(\frac{\mathrm{d}z}{\mathrm{d}x})^2+(\frac{\mathrm{d}z}{\mathrm{d}y})^2}
\]
or, in explicit terms,
\[
\begin{aligned}
\delta\mathrm{d}U=\mathrm{d}U\big(&\frac{\mathrm{d}\delta x}{\mathrm{d}x}(\eta\eta+\zeta\zeta)-\frac{\mathrm{d}\delta x}{\mathrm{d}y}.\xi\eta-\frac{\mathrm{d}\delta y}{\mathrm{d}x}.\xi\eta\\
&+\frac{\mathrm{d}\delta y}{\mathrm{d}y}(\xi\xi+\zeta\zeta)-\frac{\mathrm{d}\delta z}{\mathrm{d}x}.\xi\zeta-\frac{\mathrm{d}\delta z}{\mathrm{d}y}.\eta\zeta\big)
\end{aligned}
\]

%
\Article{22}
We shall obtain the variation of the whole surface $U$ by integrating this expression over all the elements $\mathrm{d}U$. For this purpose we shall treat the two parts of this integral separately, namely
\[
\int\mathrm{d}U.((\eta\eta+\zeta\zeta)\frac{\mathrm{d}\delta x}{\mathrm{d}x}-\xi\eta\frac{\mathrm{d}\delta y}{\mathrm{d}x}-\xi\zeta\frac{\mathrm{d}\delta z}{\mathrm{d}x})=A
\]
and
\[
\int\mathrm{d}U(-\xi\eta\frac{\mathrm{d}\delta x}{\mathrm{d}y}+(\xi\xi+\zeta\zeta)\frac{\mathrm{d}\delta y}{\mathrm{d}y}-\eta\zeta\frac{\mathrm{d}\delta z}{\mathrm{d}y})=B
\]

Imagine a plane normal to the coordinate axis $y$, chosen so that its fixed value of $y$ lies within the range bounded by the extreme values of $y$ on the surface $U$. This plane will cut the boundary $P$ in two, four, six, and so on, points. Their first coordinates in order are $x^0,x',x''$ etc. Let the other quantities belonging to these points be distinguished by corresponding indices. In the same way let the surface be cut by another plane, infinitely close and parallel to the first, with second coordinate $y+\mathrm{d}y$. Between these planes lie the boundary elements $\mathrm{d}P^0$, $\mathrm{d}P'$, $\mathrm{d}P''$ etc., and it is easy to see that
\[
\mathrm{d}y=-Y^0\mathrm{d}P^0=+Y'\mathrm{d}P'=-Y''\mathrm{d}P''=+Y'''\mathrm{d}P'''\quad\text{etc.}
\]
\SourceLeaf{65}If we further imagine infinitely many planes normal to the coordinate axis $x$, each element $\mathrm{d}x$ between $x^0$ and $x'$, or between $x''$ and $x'''$ etc., will have a corresponding element $\mathrm{d}U=\frac{\mathrm{d}x.\mathrm{d}y}{\zeta}$. It is thus clear that the part of the integral $A$ corresponding to the part of the surface between the planes $y,y+\mathrm{d}y$ is obtained by the integration
\[
\mathrm{d}y\int\mathrm{d}x.(\frac{\eta\eta+\zeta\zeta}{\zeta}.\frac{\mathrm{d}\delta x}{\mathrm{d}x}-\frac{\xi\eta}{\zeta}.\frac{\mathrm{d}\delta y}{\mathrm{d}x}-\xi\frac{\mathrm{d}\delta z}{\mathrm{d}x})
\]
extended from $x=x^0$ to $x=x'$, then from $x=x''$ to $x=x'''$ etc. The indefinite integral is expressed by
\[
\begin{aligned}
&(\frac{\eta\eta+\zeta\zeta}{\zeta}.\delta x-\frac{\xi\eta}{\zeta}.\delta y-\xi\delta z)\mathrm{d}y\\
&-\mathrm{d}y\int(\delta x.\frac{\mathrm{d}\frac{\eta\eta+\zeta\zeta}{\zeta}}{\mathrm{d}x}-\delta y.\frac{\mathrm{d}\frac{\xi\eta}{\zeta}}{\mathrm{d}x}-\delta z.\frac{\mathrm{d}\xi}{\mathrm{d}x})\mathrm{d}x
\end{aligned}
\]
from which in our case we obtain
\[
\begin{aligned}
&(\frac{\eta^0\eta^0+\zeta^0\zeta^0}{\zeta^0}.\delta x^0-\frac{\xi^0\eta^0}{\zeta^0}.\delta y^0-\xi^0\delta z^0)Y^0\mathrm{d}P^0\\
+&(\frac{\eta'\eta'+\zeta'\zeta'}{\zeta'}.\delta x'-\frac{\xi'\eta'}{\zeta'}.\delta y'-\xi'\delta z')Y'\mathrm{d}P'\\
+&(\frac{\eta''\eta''+\zeta''\zeta''}{\zeta''}.\delta x''-\frac{\xi''\eta''}{\zeta''}.\delta y''-\xi''\delta z'')Y''\mathrm{d}P''\\
+&\text{etc.}\\
-&\int\zeta\mathrm{d}U.(\delta x.\frac{\mathrm{d}\frac{\eta\eta+\zeta\zeta}{\zeta}}{\mathrm{d}x}-\delta y.\frac{\mathrm{d}\frac{\xi\eta}{\zeta}}{\mathrm{d}x}-\delta z.\frac{\mathrm{d}\xi}{\mathrm{d}x})
\end{aligned}
\]
or, equivalently,
\[
\begin{aligned}
&\Sigma(\frac{\eta\eta+\zeta\zeta}{\zeta}.\delta x-\frac{\xi\eta}{\zeta}.\delta y-\xi\delta z)Y\mathrm{d}P\\
&-\int\zeta\mathrm{d}U.(\delta x.\frac{\mathrm{d}\frac{\eta\eta+\zeta\zeta}{\zeta}}{\mathrm{d}x}-\delta y.\frac{\mathrm{d}\frac{\xi\eta}{\zeta}}{\mathrm{d}x}-\delta z.\frac{\mathrm{d}\xi}{\mathrm{d}x})
\end{aligned}
\]
where the summation must extend over all the elements $\mathrm{d}P$ and the integration over all the elements $\mathrm{d}U$ between the planes $y$ and $y+\mathrm{d}y$.

The whole quantity $A$ is thus expressed by
\[
\begin{aligned}
&\int(\frac{\eta\eta+\zeta\zeta}{\zeta}.\delta x-\frac{\xi\eta}{\zeta}.\delta y-\xi\delta z)Y\mathrm{d}P\\
&-\int\zeta\mathrm{d}U(\delta x.\frac{\mathrm{d}\frac{\eta\eta+\zeta\zeta}{\zeta}}{\mathrm{d}x}-\delta y.\frac{\mathrm{d}\frac{\xi\eta}{\zeta}}{\mathrm{d}x}-\delta z.\frac{\mathrm{d}\xi}{\mathrm{d}x})
\end{aligned}
\]
where the first integration must extend over the whole boundary $P$ and the second over the whole surface $U$.

\SourceLeaf{66}\Article{23}
By exactly analogous reasoning we find
\[
\begin{aligned}
B={}&\int(\frac{\xi\eta}{\zeta}.\delta x-\frac{\xi\xi+\zeta\zeta}{\zeta}.\delta y+\eta\delta z)X\mathrm{d}P\\
&+\int\zeta\mathrm{d}U(\delta x.\frac{\mathrm{d}\frac{\xi\eta}{\zeta}}{\mathrm{d}y}-\delta y.\frac{\mathrm{d}\frac{\xi\xi+\zeta\zeta}{\zeta}}{\mathrm{d}y}+\delta z.\frac{\mathrm{d}\eta}{\mathrm{d}y})
\end{aligned}
\]
Thus, setting for any point of the boundary $P$
\[
\begin{aligned}
&[X\xi\eta+Y(\eta\eta+\zeta\zeta)]\delta x-[X(\xi\xi+\zeta\zeta)+Y\xi\eta]\delta y\\
&+(X\eta\zeta-Y\xi\zeta)\delta z=\zeta Q
\end{aligned}
\]
and for any point of the surface $U$
\[
\begin{aligned}
&(\frac{\mathrm{d}\frac{\xi\eta}{\zeta}}{\mathrm{d}y}-\frac{\mathrm{d}\frac{\eta\eta+\zeta\zeta}{\zeta}}{\mathrm{d}x})\zeta\delta x+(\frac{\mathrm{d}\frac{\xi\eta}{\zeta}}{\mathrm{d}x}-\frac{\mathrm{d}\frac{\xi\xi+\zeta\zeta}{\zeta}}{\mathrm{d}y})\zeta\delta y\\
&+(\frac{\mathrm{d}\xi}{\mathrm{d}x}+\frac{\mathrm{d}\eta}{\mathrm{d}y})\zeta\delta z=V
\end{aligned}
\]
we finally have
\[
\delta U=\int Q\mathrm{d}P+\int V\mathrm{d}U
\]
where the first integration must extend over the whole boundary $P$ and the second over the whole surface $U$.

\Article{24}
The formulas just given for $Q$ and $V$ can be shortened considerably. With the help of the equation $X\xi+Y\eta+Z\zeta=0$, $Q$ at once takes the following symmetric form.
\[
Q=(Y\zeta-Z\eta)\delta x+(Z\xi-X\zeta)\delta y+(X\eta-Y\xi)\delta z
\]

To put the expression obtained for $V$ into a neater form as well, we observe that from the formulas
\[
\frac{\mathrm{d}z}{\mathrm{d}x}=-\frac{\xi}{\zeta},\qquad \frac{\mathrm{d}z}{\mathrm{d}y}=-\frac{\eta}{\zeta}
\]
it follows that
\[
\frac{\mathrm{d}\frac{\xi}{\zeta}}{\mathrm{d}y}=\frac{\mathrm{d}\frac{\eta}{\zeta}}{\mathrm{d}x}
\]
Hence
\[
\frac{\mathrm{d}\frac{\xi\eta}{\zeta}}{\mathrm{d}y}=\frac{\xi}{\zeta}.\frac{\mathrm{d}\eta}{\mathrm{d}y}+\eta\frac{\mathrm{d}\frac{\xi}{\zeta}}{\mathrm{d}y}=\frac{\xi}{\zeta}.\frac{\mathrm{d}\eta}{\mathrm{d}y}+\eta\frac{\mathrm{d}\frac{\eta}{\zeta}}{\mathrm{d}x}
\]
\SourceLeaf{67}Further, from $\xi\xi+\eta\eta+\zeta\zeta=1$ we deduce
\[
\xi\frac{\mathrm{d}\xi}{\mathrm{d}x}+\eta\frac{\mathrm{d}\eta}{\mathrm{d}x}+\zeta\frac{\mathrm{d}\zeta}{\mathrm{d}x}=0
\]
and from this
\[
\frac{\mathrm{d}\frac{\eta\eta+\zeta\zeta}{\zeta}}{\mathrm{d}x}=\eta\frac{\mathrm{d}\frac{\eta}{\zeta}}{\mathrm{d}x}+\frac{\eta}{\zeta}.\frac{\mathrm{d}\eta}{\mathrm{d}x}+\frac{\mathrm{d}\zeta}{\mathrm{d}x}=\eta\frac{\mathrm{d}\frac{\eta}{\zeta}}{\mathrm{d}x}-\frac{\xi}{\zeta}.\frac{\mathrm{d}\xi}{\mathrm{d}x}
\]
Substituting these values in the coefficient of $\delta x$ in the expression for $V$, we find that it becomes
\[
=\xi(\frac{\mathrm{d}\xi}{\mathrm{d}x}+\frac{\mathrm{d}\eta}{\mathrm{d}y})
\]
In exactly the same way the coefficient of $\delta y$ in the same expression becomes
\[
\eta(\frac{\mathrm{d}\xi}{\mathrm{d}x}+\frac{\mathrm{d}\eta}{\mathrm{d}y})
\]
We thus obtain
\[
V=(\xi\delta x+\eta\delta y+\zeta\delta z)(\frac{\mathrm{d}\xi}{\mathrm{d}x}+\frac{\mathrm{d}\eta}{\mathrm{d}y})
\]

%
\Article{25}
Before proceeding further, it will be helpful to clarify the geometrical meaning of the expressions we have obtained. To make the various directions easier to visualize, we shall follow the method we introduced in Disquiss. gen. circa superficies curvas, representing them by points on a spherical surface of radius $=1$ described about an arbitrary center. First we shall denote the directions of the coordinate axes $x,y,z$ by the points $(1)$, $(2)$, $(3)$. We then denote the direction of the normal to the surface, drawn outward with respect to the region $s$, by the point $(4)$, and finally the direction of the straight line drawn from any point of the surface toward its position after variation by the point $(5)$. For brevity we shall denote the change of position itself, or the quantity $\BareRoot{(\delta x^2+\delta y^2+\delta z^2)}$, always taken as positive, by $\delta e$. We shall write the arc between two points of the sphere, say $(1)$ and $(5)$, or the angle that measures that arc, as $(1,5)$. Thus
\[
\delta x=\delta e.\cos(1,5),\quad \delta y=\delta e.\cos(2,5),\quad \delta z=\delta e.\cos(3,5)
\]

This holds for every point of the surface. On its boundary, or perimeter $P$, two other directions come into play. First there is the direction of the element $\mathrm{d}P$, to which we assign the
\SourceLeaf{68}point $(6)$. Then there is the direction of the line perpendicular to that element, tangent to the surface and drawn inward with respect to it, to which we assign the point $(7)$. By our hypothesis the points $(6)$, $(7)$, $(4)$ lie in the same order as $(1)$, $(2)$, $(3)$. Note also that $(4,6)$, $(4,7)$, $(6,7)$ represent quadrants or right angles. This gives the equations already stated above in Article 20.
\[
\begin{gathered}
\eta Z-\zeta Y=\cos(1,7),\qquad \zeta X-\xi Z=\cos(2,7),\\
\xi Y-\eta X=\cos(3,7)
\end{gathered}
\]
The formulas of the preceding article take the following forms.
\[
\begin{aligned}
Q&=-\delta e.\cos(5,7)\\
V&=\delta e.\cos(4,5).(\frac{\mathrm{d}\xi}{\mathrm{d}x}+\frac{\mathrm{d}\eta}{\mathrm{d}y})
\end{aligned}
\]
Thus $Q$ expresses the displacement of any point of the boundary $P$ away from the plane tangent to that boundary and normal to the surface $U$, taken as positive on the side facing away from that surface. The factor of $V$ given by $\delta e.\cos(4,5)$ clearly gives the displacement of any point of the surface $U$ from its tangent plane, taken as positive on the side facing away from the region $s$.

We can also explain the other factor of $V$ by its geometrical meaning. We have
\[
\begin{gathered}
\xi=-\zeta.\frac{\mathrm{d}z}{\mathrm{d}x},\qquad \eta=-\zeta.\frac{\mathrm{d}z}{\mathrm{d}y}\\
\frac{1}{\zeta\zeta}=1+(\frac{\mathrm{d}z}{\mathrm{d}x})^2+(\frac{\mathrm{d}z}{\mathrm{d}y})^2
\end{gathered}
\]
This yields
\[
\begin{aligned}
\mathrm{d}\zeta&=\xi\zeta\zeta\mathrm{d}\frac{\mathrm{d}z}{\mathrm{d}x}+\eta\zeta\zeta\mathrm{d}\frac{\mathrm{d}z}{\mathrm{d}y}\\
\frac{\mathrm{d}\xi}{\mathrm{d}x}&=-\zeta\frac{\mathrm{dd}z}{\mathrm{d}x^2}-\frac{\mathrm{d}z}{\mathrm{d}x}.\frac{\mathrm{d}\zeta}{\mathrm{d}x}\\
&=-\zeta\frac{\mathrm{dd}z}{\mathrm{d}x^2}+\xi\xi\zeta\frac{\mathrm{dd}z}{\mathrm{d}x^2}+\xi\eta\zeta\frac{\mathrm{dd}z}{\mathrm{d}x.\mathrm{d}y}\\
&=-\zeta(\eta\eta+\zeta\zeta)\frac{\mathrm{dd}z}{\mathrm{d}x^2}+\xi\eta\zeta\frac{\mathrm{dd}z}{\mathrm{d}x.\mathrm{d}y}\\
\frac{\mathrm{d}\eta}{\mathrm{d}y}&=-\zeta\frac{\mathrm{dd}z}{\mathrm{d}y^2}+\eta\eta\zeta\frac{\mathrm{dd}z}{\mathrm{d}y^2}+\xi\eta\zeta\frac{\mathrm{dd}z}{\mathrm{d}x.\mathrm{d}y}\\
&=-\zeta(\xi\xi+\zeta\zeta)\frac{\mathrm{dd}z}{\mathrm{d}y^2}+\xi\eta\zeta\frac{\mathrm{dd}z}{\mathrm{d}x.\mathrm{d}y}
\end{aligned}
\]
and hence
\[
\begin{aligned}
\frac{\mathrm{d}\xi}{\mathrm{d}x}+\frac{\mathrm{d}\eta}{\mathrm{d}y}=-\zeta^3\big\{&\frac{\mathrm{dd}z}{\mathrm{d}x^2}[1+(\frac{\mathrm{d}z}{\mathrm{d}y})^2]-\frac{2\mathrm{dd}z}{\mathrm{d}x.\mathrm{d}y}.\frac{\mathrm{d}z}{\mathrm{d}x}.\frac{\mathrm{d}z}{\mathrm{d}y}\\
&+\frac{\mathrm{dd}z}{\mathrm{d}y^2}[1+(\frac{\mathrm{d}z}{\mathrm{d}x})^2]\big\}
\end{aligned}
\]
\SourceLeaf{69}The value of this expression is known to be
\[
=\frac{1}{R}+\frac{1}{R'}
\]
where $R,R'$ denote the extreme radii of curvature at the point in question, taken as positive whenever the surface turns its convex side outward.

\Article{26}
A careful examination of our analysis from Article 22 onward will reveal a tacit assumption underlying it. To any values of the coordinates $x,y$ there corresponds only one value of $z$, and the value of $\zeta$ is positive everywhere on the whole surface $U$. Nevertheless, the final theorem to which the analysis has led, namely (I),
\[
\delta U=-\int\delta e.\cos(5,7).\mathrm{d}P+\int\delta e.\cos(4,5).(\frac{1}{R}+\frac{1}{R'})\mathrm{d}U
\]
is valid in general and is independent of this assumption. Had we wanted to embrace this generality from the start, we would have had to encounter some complications or follow a somewhat different method. But we can also readily reach the same goal by the following considerations.

Our analysis is clearly independent of the assumption that the coordinate axis $z$ is vertical. Indeed, in it the position of the axes remains entirely arbitrary. The theorem is established for all surfaces for which the set of all points $(4)$ can be contained in a single hemisphere. It suffices to take the center (pole) of such a hemisphere as $(3)$.

If, however, we are given a surface that does not satisfy this condition, it can surely be divided into two or more parts, each of which satisfies such a condition. It will readily be seen that if a surface is divided into two parts, the validity of the theorem for the entire figure follows at once from its validity for each part. Let the figure $U$ consist of the parts $U',U''$, and let $P'$ be the boundary of the figure $U'$ and $P''$ the boundary of the figure $U''$. Further, let $P',P''$ have a common part $P'''$, so that $P'$ consists of $P'''$ and $P''''$, while $P''$ consists of $P'''$ and $P'''''$. Clearly the boundary of the whole figure $U$, namely $P$, will then consist of $P''''$ and $P'''''$. We shall indeed have
\[
\begin{aligned}
\int\delta e.\cos(5,7)\mathrm{d}P'&=\int\delta e.\cos(5,7)\mathrm{d}P'''+\int\delta e.\cos(5,7)\mathrm{d}P''''\\
\int\delta e.\cos(5,7)\mathrm{d}P''&=\int\delta e.\cos(5,7)\mathrm{d}P'''+\int\delta e.\cos(5,7)\mathrm{d}P'''''
\end{aligned}
\]
\SourceLeaf{70}but it is important to note that the value of the integral $\int\delta e.\cos(5,7)\mathrm{d}P'''$, insofar as it is part of the first integral, is exactly the opposite of the value of that same integral insofar as it is part of the second. At each point of the line $P'''$, traced in opposite directions in the two cases, the positions of the point $(7)$ are opposite and hence so are the values of the factor $\cos(5,7)$. These parts therefore cancel when we add, and we obtain
\[
\int\delta e.\cos(5,7)\mathrm{d}P'+\int\delta e.\cos(5,7)\mathrm{d}P''=\int\delta e.\cos(5,7)\mathrm{d}P
\]
Since $\delta U=\delta U'+\delta U''$, the value of $\delta U$ in agreement with the stated formula (I) follows at once when that formula is assumed to agree with the values of the variations $\delta U',\delta U''$.

Finally, we observe that the truth of theorem (I) could also have been derived from geometrical considerations, and more easily than by the analytical method. We have nevertheless preferred the latter here in order to seize the opportunity to shed some light on the calculus of variations for double integrals with variable limits, which has so far been little developed. We leave the other, geometrical method, which is fairly straightforward, to the experienced reader.

\Article{27}
It remains to work out the variations that the other elements of the expression $W$ undergo when the shape of the region $s$ is varied. We shall first deal with the variation of the volume of the region $s$.

Let us return to the two triangles considered in Article 21 and join corresponding points of their sides by straight lines to form a solid. In place of this solid we may take a prism with base $\mathrm{d}U$ and height $\xi\delta x+\eta\delta y+\zeta\delta z=\delta e.\cos(4,5)$. This expression gives a positive or negative height according as the displaced triangle, and hence the whole solid, lies outside or inside the region $s$. Hence we have (II)
\[
\delta s=\int\mathrm{d}U.\delta e.\cos(4,5)
\]
It further follows that the variation of the integral $\int z\mathrm{d}s$ is (III)
\[
\delta\int z\mathrm{d}s=\int z\mathrm{d}U.\delta e.\cos(4,5)
\]

As for the variation of the quantity $T$, we first observe that since $P$ denotes the common boundary of the surfaces $T,U$, the displacements of the
\SourceLeaf{71}points of the boundary $P$ must satisfy the condition that the new positions remain on the surface of the region $S$. Clearly, then, the displacement of the element $\mathrm{d}P$ causes the surface $T$ to undergo the change $\pm\mathrm{d}P.\delta e.\sin(5,6)$, and it is easy to see that, generally speaking, the positive or negative sign depends on the sign of the quantity $\cos(4,5)$. But this variation can be expressed more neatly by introducing a new direction in the plane tangent to the surface of the region $S$, perpendicular to the line $P$ and drawn outward with respect to the region $s$. If we denote the point corresponding to this direction by $(8)$, the variation of the surface $T$ arising from the displacement of the element $\mathrm{d}P$ will be $\mathrm{d}P.\delta e.\cos(5,8)$, or (IV)
\[
\delta T=\int\mathrm{d}P.\delta e.\cos(5,8)
\]
where the sign of the factor $\cos(5,8)$ itself determines whether the change is an increase or a decrease.

Since the point $(6)$ is the pole of the great circle drawn through the points $(7)$, $(8)$, and the point $(5)$ lies on the great circle drawn through the points $(6)$, $(8)$, the points $(5)$, $(7)$, $(8)$ form a triangle right-angled at $(8)$. Hence $\cos(5,7)=\cos(5,8).\cos(7,8)$. The arc $(7,8)$, however, measures the angle between the two planes tangent to the surfaces of the regions $s,S$ at their intersection $P$, specifically between those parts of the planes that enclose the empty space. We shall denote this angle by $i$. Then $180^0-i$ is the angle between the parts of the planes that contain the region $s$, and we have our formula (V)
\[
\cos(5,7)=\cos(5,8).\cos i.
\]

%
\Article{28}
Combining formulas I....IV gives the variation of the expression $W$
\[
\begin{aligned}
\delta W={}&\int\mathrm{d}U.\delta e.\cos(4,5).[z+\alpha\alpha(\frac{1}{R}+\frac{1}{R'})]\\
&-\int\mathrm{d}P.\delta e.\cos(5,8).(\alpha\alpha\cos i-\alpha\alpha+2\beta\beta)
\end{aligned}
\]
where the first integral must extend over all elements $\mathrm{d}U$ of the free part of the surface of the region $s$, or of the free parts if there happen to be several separate ones. The second integral must extend over all elements $\mathrm{d}P$ of the line or lines that separate that free part or those free parts from the remaining parts adjoining the region $S$.

Now the value of $W$ must be a minimum in the state of equilibrium and therefore cannot undergo a negative change for any infi%
\SourceLeaf{72}nitely small change in the shape of the fluid for which the volume $s$ remains unchanged, that is, for which
\[
\delta s=\int\mathrm{d}U.\delta e.\cos(4,5)
\]
vanishes. It is easy to see that in the state of equilibrium the shape of the surface $U$ must be such that at every point of it this element of the variation $\delta W$
\[
\mathrm{d}U.\delta e.\cos(4,5).\bigl[z+\alpha\alpha(\tfrac1R+\tfrac1{R'})\bigr]
\]
is proportional to the element of the variation $\delta s$, namely the quantity $\mathrm{d}U.\delta e.\cos(4,5)$, or equivalently that
\[
z+\alpha\alpha(\tfrac1R+\tfrac1{R'})=\mathrm{Const.}
\]
Clearly, if this proportionality did not hold, the value of $W$ could be decreased by a suitable change in the shape of the surface $U$, even while the boundary $P$ remained unchanged. Moreover, that equation holds for the \textit{whole} surface $U$, even if it consists of several separate parts, provided that the fluid itself is connected.

This equation constitutes the first fundamental theorem in the theory of the equilibrium of fluids. The illustrious \textsc{Laplace} had already obtained it by a method entirely different from ours.

If we take the plane for which $z$ equals the constant in the equation, which we may call the normal horizontal plane (plan de niveau), in place of the plane from which the coordinates $z$ were measured, we shall have
\[
z=-\alpha\alpha(\tfrac1R+\tfrac1{R'})
\]
which immediately yields the following corollaries.

I. If the normal plane cuts the free surface $U$ anywhere, the surface will necessarily be concave-convex at every point of the intersection, and the greatest radius of convexity will equal the greatest radius of concavity.

II. Above the normal plane the surface will either be concave-concave or, wherever it is concave-convex, the concave curvature will exceed the convex curvature.

III. Below the normal plane the surface will either be convex-convex or, wherever it is concave-convex, the convex curvature will exceed the concave curvature.

IV. The free surface $U$ can have a finite flat part only if that part is horizontal and coincides with the normal plane.

\SourceLeaf{73}\Article{29}
If the equation we have just established holds, the variation of the value of $W$ reduces to
\[
\delta W=-\int\mathrm{d}P.\delta e.\cos(5,8)(\alpha\alpha\cos i-\alpha\alpha+2\beta\beta)
\]
so that, on introducing an angle $A$ such that
\[
\cos A=\frac{\alpha\alpha-2\beta\beta}{\alpha\alpha}\qquad\text{or}\qquad\sin\tfrac12 A=\frac\beta\alpha
\]
we have
\[
\delta W=\alpha\alpha\int\mathrm{d}P.\delta e.\cos(5,8).(\cos A-\cos i)
\]
with the integration extending over the whole line $P$. We must remember that the factor $\cos(5,8)$ is equal to $\sin(5,6)$ with a positive or negative sign, according as we imagine the fluid in its virtual motion at the element $\mathrm{d}P$ to spill beyond the boundary $P$ or recede back within it. From this we readily conclude that in the state of equilibrium, generally speaking, $i=A$ must hold everywhere. For if at some part of the line $P$ we had $i<A$, a virtual motion of the first kind in that part, with the rest of the boundary $P$ remaining unchanged, would clearly give $W$ a negative variation. Likewise, a virtual motion of the second kind would yield a negative variation of $W$ if at any part of the line $P$ we had $i>A$. Both assumptions therefore conflict with the condition for a minimum in equilibrium.

This is the second fundamental theorem. It also enters the investigations of the illustrious \textsc{Laplace}, though we find no demonstration there from the principle of molecular forces.

%
\Article{30}
The theorem of the preceding article needs some modification in a special case that we cannot pass over in silence. We have tacitly supposed that the surface of the vessel has continuous curvature along the whole boundary $P$, so that at every point of this boundary there is a \textit{single} plane tangent to the vessel’s surface. If the continuity of the curvature is interrupted at an isolated point of the line $P$, whether there is a cusp there or an edge crosses the line $P$, it is easy to see that our conclusion is unaffected. The situation is different when the continuity of the curvature is interrupted along a finite part of the line $P$, that is, when the surface of the vessel has an edge along a finite part of the line $P$ or even along that whole line. At every point of such a part there will then be two planes
\SourceLeaf{74}tangent to the surface of the vessel, one belonging to the free part of that surface and the other to the part $T$. If we retain the symbol $i$ for the angle between the first plane and the plane tangent to the surface $U$, and denote by $k$ the angle between this tangent plane and the second plane, we shall no longer have $i+k=180^0$. The sum will be greater or smaller according as the edge is convex or concave. The element of the variation $\delta W$ for a virtual motion in which the fluid spills beyond the boundary $P$ is still expressed by
\[
\alpha\alpha\mathrm{d}P.\delta e.\sin(5,6).(\cos A-\cos i)
\]
while for a virtual motion in which the fluid recedes within the boundary $P$, the element of that variation will now be
\[
-\alpha\alpha\mathrm{d}P.\delta e.\sin(5,6).(\cos A+\cos k)
\]
To prevent a negative variation in the value of $W$, the value of $\cos A-\cos i$ must be nonnegative and that of $\cos A+\cos k$ nonpositive. That is, we must have
\[
\begin{aligned}
&\text{either}\quad i=A,\qquad\text{either}\quad i>A\\
&\text{and either}\quad k=180^0-A,\qquad\text{either}\quad k>180^0-A
\end{aligned}
\]
In the state of equilibrium, therefore, we cannot have $i+k<180^0$. Equivalently, \textit{in the state of equilibrium the boundary of the free surface $U$ of the fluid cannot lie along a finite stretch of a concave edge of the vessel’s surface.} Conversely, whenever part of that boundary coincides with a convex edge, the necessary and sufficient condition for equilibrium is that the angle between the planes tangent to the fluid and the vessel lie between $A$ and $A+a$ (inclusive) when measured outside the fluid, or between $180^0-A$ and $180^0-A+a$ when measured within the fluid. Here $180^0-a$ denotes the angle at any point between the two planes tangent to the vessel’s surface on either side of the edge, measured on the vessel side.

\Article{31}
The constants $\alpha\alpha$, $\beta\beta$, whose ratio determines the angle $A$, depend on the functions $f,F$ and can in a certain sense be regarded as measures of the strength of the molecular forces exerted by the particles of the fluid and of the vessel. If these functions are such that $fx,Fx$ are in a fixed ratio independent of the distance $x$, say as $n$ to $N$, we can evidently set
\SourceLeaf{75}$\alpha\alpha:\beta\beta=cn:CN$. In other words, the constants $\alpha\alpha$, $\beta\beta$ will be proportional to the attractions exerted at the same distance by two molecules equal in volume, one of the fluid and the other of the vessel. Now the angle $A$ is acute, equal to a right angle, obtuse, or equal to two right angles, according as $\beta\beta<\frac12\alpha\alpha$, $\beta\beta=\frac12\alpha\alpha$, $\beta\beta>\frac12\alpha\alpha$ but $<\alpha\alpha$, or $\beta\beta=\alpha\alpha$. Under this assumption, which, though unsubstantiated, is not implausible, we must say that the first case occurs whenever the mutual attraction of the parts of the fluid is greater than twice the attraction of the parts of the vessel on the fluid. The second occurs whenever the former attraction is twice the latter. The third occurs whenever the former is greater than the latter but less than twice it. Finally, the fourth occurs whenever both attractions are equal. Mercury in glass vessels is an example of the first case.

%
\Article{32}
But what is the value of the angle $A$ when the attraction of the vessel is greater than the mutual attraction of the parts of the fluid? The imaginary value that for $\beta\beta>\alpha\alpha$ the formula $\sin\frac12 A=\frac\beta\alpha$ assigns to the angle $A$ already shows that some underlying assumption cannot be admitted in this case. Indeed, whenever $\beta\beta>\alpha\alpha$, the assumption that the surface $T$ has a \textit{boundary} cannot be reconciled with the condition that the function $W$ be a minimum. Wherever you place the boundary, imagine a very thin film of fluid spread out beyond it, so that $T$ increases by $T'$ and $U$ consequently increases by nearly the same amount. The value of the function $W$ clearly undergoes a change equal, up to an imperceptible difference, to the negative quantity $-(2\beta\beta-2\alpha\alpha)T'$. Indeed, the value of $W$ can still decrease further until $T'$ has occupied the whole remaining surface of the vessel. The value $-(2\beta\beta-2\alpha\alpha)T'$ for the change will be the more exact, the smaller we take the thickness to be. Insofar as only the value of the expression $W$ is at issue, nothing prevents us from imagining that the thickness decreases until it vanishes. A film of vanishing thickness, which must be carefully distinguished from one of imperceptible thickness, would, however, be a mere mathematical fiction. The shape of the region $s$ adapted to that fiction would in fact be the same as the one for which $W$ attains a minimum in the case $\beta\beta=\alpha\alpha$.

Matters are somewhat different in our physical problem, where such an additional film must have a definite thickness, however imperceptible, if equilibrium is to be possible. Whenever such a part is present, the expression $W$ is incomplete, as we showed in Article 18. If we denote by $T'$ the part of the vessel that the film covers,
\SourceLeaf{76}and by $\rho$ its thickness at any point, the terms to be added to the expression $\Omega$ are
\[
\pi cc\int\theta'\rho.\mathrm{d}T'-\pi cC\int\Theta'\rho.\mathrm{d}T'
\]
and hence the terms to be added to the value of $W$ are
\[
\begin{gathered}
\frac{\pi C}g\int\Theta'\rho.\mathrm{d}T'-\frac{\pi c}g\int\theta'\rho.\mathrm{d}T'\\
=\int\mathrm{d}T'.\left(\frac{2\beta\beta}{\Theta0}.\Theta'\rho-\frac{2\alpha\alpha}{\theta0}.\theta'\rho\right)
\end{gathered}
\]
Consequently, since the value of $W$ has already undergone the change $(2\beta\beta-2\alpha\alpha)T'$ through the addition of that film, the total change to be added to the value of $W$ obtained by leaving out the film will be
\[
-2\int\mathrm{d}T'.\left[\beta\beta\left(1-\frac{\Theta'\rho}{\Theta0}\right)-\alpha\alpha\left(1-\frac{\theta'\rho}{\theta0}\right)\right]
\]
Because $\theta'0=\theta0$ and $\Theta'0=\Theta0$, this change would be zero for vanishing thickness. But since $\theta'\rho$ and $\Theta'\rho$ decrease very rapidly as the thickness $\rho$ increases and are already imperceptible for an imperceptible value of $\rho$, the change will converge very rapidly toward the value $-(2\beta\beta-2\alpha\alpha)T'$. In the fluid’s state of equilibrium it will have to agree with that value up to an imperceptible difference, so that the value of the corrected expression $W$ cannot undergo a further perceptible decrease. A complete investigation of the law that the thickness $\rho$ must follow would require a deeper analysis. We shall not dwell on it here, since without knowledge of the functions $f,F$, on which the functions $\theta',\Theta'$ depend, and for the reasons to be given in Article 34, such an analysis might seem rather fruitless. To investigate the substantial part of the fluid, that is, the part whose dimensions are all perceptible, it is enough in our case, where $\beta\beta>\alpha\alpha$, to imagine the vessel \textit{wetted} near the boundary of the substantial part, that is, coated with a fluid film whose thickness is imperceptible yet large enough for $\theta'\rho$ and $\Theta'\rho$ to be neglected. The function that must be a minimum in the state of equilibrium will then be
\[
\int z\mathrm{d}s-2(\beta\beta-\alpha\alpha)(T+T')-\alpha\alpha T+\alpha\alpha U
\]
where $T,U$ are understood to refer only to the substantial part of the fluid. Clearly, then, the variation of this function resulting from a virtual change in the shape of the substantial part of the fluid, a change that leaves the sum $T+T'$ unaffected, agrees with the variation of the expression
\SourceLeaf{77}%
\[
\int z\mathrm{d}s-\alpha\alpha T+\alpha\alpha U
\]
that is, the very expression that must be a minimum in the case $\beta\beta=\alpha\alpha$. We conclude that the equilibrium shape of the fluid in a vessel for which $\beta\beta>\alpha\alpha$ agrees with the equilibrium shape of the same fluid in a vessel for which $\beta\beta=\alpha\alpha$, with the difference that in strict equilibrium the former must end in a film of imperceptible thickness. Moreover, the illustrious \textsc{Laplace} already observed that in the former case a vessel coated with a fluid film of imperceptible thickness is equivalent to a vessel whose particles exert an attractive force on the fluid equal to the mutual attractive force of the parts of the fluid.

This immediately gives the modification to be added to the propositions in Article 18 on the rise of fluids in vertical capillary tubes. Whenever $\beta\beta>\alpha\alpha$, we must substitute $\alpha\alpha$ for $\beta\beta$ in the formulas given there.

\Article{33}
In the case where $\beta\beta<\alpha\alpha$, the vessel cannot be wetted by a film of fluid of imperceptible thickness if the law of the functions $\theta',\Theta'$ is such that the value of the function
\[
\alpha\alpha\left(1-\frac{\theta'\rho}{\theta'0}\right)-\beta\beta\left(1-\frac{\Theta'\rho}{\Theta'0}\right)
\]
which for brevity we shall write as $Q\rho$, increases continuously as $\rho$ passes from the value $0$ toward a perceptible value. Clearly, with the function $Q\rho$ behaving in this way, the existence of such a film would conflict with the condition for a minimum. This behavior follows at once from the hypothesis we discussed in Article 31, in which $fx,Fx$ are in a fixed ratio independent of $x$. For it also follows from this that $\frac{\theta'\rho}{\theta'0}=\frac{\Theta'\rho}{\Theta'0}$ and hence $Q\rho=(\alpha\alpha-\beta\beta)(1-\frac{\theta'\rho}{\theta'0})$. But if the functions $f,F$ followed different laws, it would not be impossible for the value of $\frac{\theta'\rho}{\theta'0}$ to decrease more rapidly than that of $\frac{\Theta'\rho}{\Theta'0}$ and for the function $Q\rho$, within the range of imperceptible values of $\rho$, first to become negative and then, after reaching its minimum value (that is, its negative extreme), to rise again through the value $0$ toward its positive limit $\alpha\alpha-\beta\beta$. In such a case equilibrium would indeed require an imperceptible film whose thickness, generally speaking, would have to be such that $Q\rho$ does not differ perceptibly from its minimum value. If we denote that minimum by $-\beta'\beta'$, we shall have $\beta'\beta'<\beta\beta$. The shape of the substantial part of the fluid will be determined just as if it were in a vessel for which we must replace the quantity $\beta\beta$ with $\beta'\beta'$. That is, the angle between the plane
\SourceLeaf{78}tangent to the free surface of the fluid at the boundary of the substantial part and the wall of the vessel will be $=2\operatorname{arc.}\sin\frac{\beta'}{\alpha'}$. But since it is very doubtful whether such a case exists in nature, it seems needless to dwell on it any longer.

%
\Article{34}
It would be foreign to our present purpose to pass from the general principles established here to particular phenomena, especially since the substance of those principles agrees with the theory by which the illustrious \textsc{Laplace} has already explained a great many phenomena observed in the equilibrium of fluids with equal skill and success. A wide field certainly remains, promising a rich new harvest, but let us leave it for future work. It will be appropriate, however, to add a few remarks that may either shed new light on the subject or guard against a mistaken interpretation.

I. Our theory makes no claim to determine the equilibrium shape with mathematical exactness. It is content to determine a shape from which the true equilibrium shape cannot differ by a perceptible amount. You would be mistaken to attribute this to any imperfection of the theory. It has accomplished in full what can be accomplished as long as the law of molecular attraction is unknown. In the state of equilibrium the function $\Omega$ must be exactly at a maximum, and hence the function
\[
\frac{2\pi cs\psi0}g-\frac\Omega{gc}
\]
at a minimum. Owing to the nature of molecular attraction, this function is only imperceptibly different from the function $W$, though it is not exactly equal to it. Thus the shape for which $W$ is a minimum is not the exact equilibrium shape, but the difference must be imperceptible insofar as any perceptible change of that shape would produce a perceptibly greater value of the function $W$. This clearly does not rule out a perceptible difference in the curvature of the surface, provided it is confined to an imperceptible part of the surface. Accordingly, in the exact equilibrium shape the constant angle denoted above by $A$ can be regarded as the inclination of the surface of the fluid to the vessel wall only at an immeasurable distance from the vessel and no longer at the point of contact itself. Or, as the illustrious \textsc{Laplace} rightly noted, the inclination at the boundary of the sphere of perceptible attraction of the vessel agrees perceptibly with the value of $A$.

\SourceLeaf{79}II. We must carefully distinguish the equilibrium shape from the shape at rest. Whenever a fluid is in equilibrium, it must certainly remain in that state. Yet whenever the shape of the fluid differs somewhat from the equilibrium shape, the fluid may nevertheless remain at rest or, if it is moving, may already lose its motion before it reaches equilibrium. In the same way, for example, a cube simply placed on a horizontal plane is in equilibrium, but it can also rest on an inclined plane when friction prevents motion. Thus a fluid in a state for which $W$ has a minimum value will certainly be at rest. But whenever the fluid is in a different state, for instance when $W$ can decrease, it will pass from that state to equilibrium only insofar as friction does not prevent it. In this respect the two conditions of equilibrium differ essentially. The first fundamental equation (Article 28) is independent of the ability of the boundary $P$ to move, that is, it is necessary for the minimum condition even when the boundary is assumed fixed. Thus insofar as the fluid has perfect fluidity, so that one part can slide freely over another when even the smallest force calls for motion, the fluid will necessarily conform to that condition. The second principle (Article 29) is quite different, for it depends essentially on the complete freedom of the boundary $P$ to move on the vessel’s surface. The condition for the value of $W$ to be a minimum does require the equation $i=A$. If, however, after the fluid surface has conformed to the first principle, the angle $i$ has yet to reach its normal value, and thus $W$ has yet to attain its absolute minimum, the transition to perfect equilibrium requires a shift of the boundary $P$, or equivalently motion of the fluid in contact with the vessel, and friction can indeed oppose such motion. This makes it clear why we encounter such great differences in the value of the angle $i$ in experiments on the same bodies. Likewise, when $\beta\beta>\alpha\alpha$, a fluid in a vessel whose walls are already wetted will indeed settle according to the law of equilibrium, under which the substantial part of the fluid must have $i=180^0$. But in a vessel whose walls are still dry beyond the fluid, a fluid starting from a state out of equilibrium and spreading over the dry vessel walls can come to rest before the angle $i$ has reached the value $180^0$. This also explains why the capillary phenomena of fluids that do not resist wetting show such irregularities in dry tubes, with the rise very often much smaller than in tubes already wetted, where we always find wonderfully close agreement with the theory.

\expandafter\def\csname HistoricalNoteText7\endcsname{It is worth noting that the quantity denoted by the illustrious \textsc{Laplace} by $H$ agrees with our $\pi c\theta0$, so that his $a$ denotes what in our notation is $\frac{g}{\pi c\theta0}$ or $\frac1{2\alpha\alpha}$.}%
\SourceLeaf{80}III. The ratio of the constants $\alpha,\beta$ cannot be derived from the phenomena whenever $\beta$ is greater than $\alpha$. In this case the shape of the same fluid in vessels of equal shape but different materials differs only in respect of the immeasurable film wetting the vessel. Whenever $\beta$ is smaller than $\alpha$, the ratio of these constants can indeed be determined by means of the angle $i$, but for the reasons just given the determination can hardly be very precise. For mercury in glass vessels the illustrious \textsc{Laplace} set the angle $i=43^0\,12'$.

The constant $\alpha$ can be determined with much greater precision, especially if we can use vessels that can be wetted. For water at a temperature of $8{,}5$ degrees on the centigrade thermometer we must set, according to the experiments cited by the illustrious \textsc{Laplace}\HistoricalNote{7},
\[
\begin{aligned}
\alpha\alpha&=7{,}5675\ \text{square millimetres, or}\\
\alpha&=2{,}7509\ \text{millimetres}
\end{aligned}
\]
For spirit of wine, whose specific gravity is $=0{,}81961$, at the same temperature,
\[
\begin{aligned}
\alpha\alpha&=3{,}0441\ \text{square millimetres, or}\\
\alpha&=1{,}7447\ \text{millimetres}
\end{aligned}
\]
For oil of turpentine at a temperature of $8$ degrees,
\[
\begin{aligned}
\alpha\alpha&=3{,}305\ \text{square millimetres, or}\\
\alpha&=1{,}818\ \text{millimetres}
\end{aligned}
\]
For mercury at a temperature of $10$ degrees, until new experiments afford greater precision, we may set
\[
\begin{aligned}
\alpha\alpha&=3{,}25\ \text{square millimetres, or}\\
\alpha&=1{,}803\ \text{millimetres}
\end{aligned}
\]
It is likely, moreover, that temperature affects the value of the constant $\alpha\alpha$ only insofar as density depends on it. On this hypothesis the value of $\alpha\alpha$ will therefore be proportional to the density.

\SourceLeaf{81}These values were inferred from the rise or depression of fluids in capillary tubes. It is very difficult, however, to measure the diameters of those tubes exactly, and more difficult still to establish that their cross sections are circular. Much greater precision is promised by experiments on the diameters and volumes of large drops of mercury resting on a horizontal plate or on one of very slight known curvature, such as those already conducted by the physicists \textsc{Segner} and \textsc{Gay-Lussac}. So too, for liquids that wet glass vessels, are experiments on the dimensions of large air bubbles in vessels closed at the top with a wetted cover that is flat and horizontal or slightly curved to a known radius. We invite physicists to undertake these experiments.

IV. To avoid exceeding the limits set for this paper, we have had to restrict the application of our general principles here to the simplest case, in which we consider a single liquid in a rigid vessel. Nothing prevents us, however, from giving the theory its fullest generality, so that it also embraces the problem of several liquids in the same vessel, as well as the case in which rigid bodies, either wholly or partly free, are also immersed in the fluid. But we must reserve a fuller treatment of these questions for another occasion.
\fancyhead[L]{\small TERRESTRIAL MAGNETISM}
\clearpage
\thispagestyle{empty}\SourceLeaf{83}
\pdfbookmark[0]{The intensity of the Earth's magnetic force expressed in absolute units}{en-magnetism-title}\hypertarget{en-magnetism-title}{}\zlabel{en-magnetism-title}
\begin{center}
\vspace*{.6in}
{\large THE INTENSITY\par}
\bigskip
{\Large OF THE EARTH'S MAGNETIC FORCE\par}
\bigskip
{\large EXPRESSED IN ABSOLUTE UNITS.\par}
\vspace{.4in}
A TREATISE\par
\vspace{.4in}
{\small BY\par}
\bigskip
CARL FRIEDRICH GAUSS\par
\vspace{.4in}
{\small READ AT THE MEETING OF THE SOCIETY ON 15 DECEMBER 1832.\par}
\vfill
\rule{.8\textwidth}{.3pt}\par
\medskip
{\small Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol. \textsc{viii}.\par}
Göttingen \textsc{mdcccxli}.\par
\medskip
\rule{.8\textwidth}{.3pt}\par
\end{center}
\clearpage
%
\SourceLeaf{85}
\fancyhead[L]{\small The Earth's magnetic force in absolute units}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{en-magnetism-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\pdfbookmark[0]{The intensity of the Earth's magnetic force expressed in absolute units}{en-magnetism-body}\hypertarget{en-magnetism-body}{}\zlabel{en-magnetism-body}
\par\medskip
\centerline{THE INTENSITY}
\centerline{OF THE EARTH'S MAGNETIC FORCE}
\centerline{EXPRESSED IN ABSOLUTE UNITS.}
\medskip
The complete determination of the Earth's magnetic force at a given place requires three elements. The first is declination, the angle between the plane in which the force acts and the meridian plane. The second is the inclination of its direction to the horizontal plane. The third is intensity. Declination is to be regarded as the principal element in all applications to navigation and geodesy. It occupied observers and physicists from the very beginning, and for a century they have also devoted constant attention to inclination. The third element, intensity, remained wholly neglected until more recent times, although it is equally worthy of scientific study. Among his many other distinctions, the illustrious \textsc{Humboldt} deserves credit for being among the first to turn his attention to this subject. On his travels he collected many observations of the relative intensity of terrestrial magnetism, which revealed that the intensity increases steadily as we go from the magnetic equator toward the pole. Very many physicists, following in the footsteps of this investigator of nature, have now brought together so many determinations that the distinguished \textsc{Hansteen}, who has done so much for the study of terrestrial magnetism, has recently been able to publish a specimen of a world map showing isodynamic lines.

Their method is to observe how long the same magnetic needle takes to make the same number of oscillations at different places, or to observe how many oscillations it makes in the same interval of time. The intensity is taken to be proportional to the square of the number of oscillations in a given time. In this way we compare total intensities when a dip needle suspended at its center of gravity oscillates about a horizontal axis perpendicular to the magnetic meridian, or intensities of the horizontal force when a horizontal needle oscillates about a \SourceLeaf{86}vertical axis. The second mode of observation is more precise, and its results can readily be converted to total intensities once the inclinations are known.

The method clearly depends on the assumption that the distribution of free magnetism in the particles of the needle used in such a comparison stays the same in each experiment. If the magnetic force of the needle had weakened somewhat over time, the needle would consequently oscillate more slowly afterward. An observer unaware of the change would assign too low a value to the intensity of terrestrial magnetism at the later location. If the experiments cover a moderate interval and the needle is made of well-hardened steel and carefully magnetized, there is little reason to fear an appreciable loss of strength. Moreover, using several needles for the comparisons will reduce the uncertainty. Finally, the assumption gains credibility if, after the journey, the time of oscillation of the needle is found to be unchanged at the first location. But whatever precautions are taken, a gradual weakening of the needle can hardly be avoided, and such agreement can seldom be expected after a longer absence. In comparisons of intensity at widely separated places on Earth, we will therefore usually fall short of the precision and certainty we must seek.

This drawback is less serious when comparing intensities measured at the same time or at times close together. But experience has taught us that both declination and inclination change continuously at a given place, and that these changes become very large after many years. There can be no doubt that the intensity of terrestrial magnetism is subject to similar, almost secular changes. Clearly the method is entirely ineffective for \textit{this} question. Yet for the advancement of natural science it would be highly desirable to shed as much light as possible on this very important question. That certainly cannot be done unless the purely comparative method is replaced by one entirely independent of accidental differences between needles, which expresses the intensity of terrestrial magnetism in fixed units and absolute measures.

It is easy to establish the theoretical principles on which such a long-desired method must rest. The number of oscillations a needle makes in a given time depends both on the intensity of terrestrial magnetism and on the constitution of the needle, namely on the static moment of its elements of free magnetism and on its moment of inertia. Since this moment of inertia can be determined \SourceLeaf{87}without difficulty, observing the oscillations evidently gives us the product of the intensity of terrestrial magnetism and the static moment of the needle's magnetism. The two quantities can be separated only by bringing in observations of another kind that involve a different combination of them. For this purpose introduce a second needle and expose it to both terrestrial magnetism and the magnetism of the first needle, so that the ratio of the two actions can be determined. Both actions will, of course, depend on the distribution of free magnetism in the second needle. The latter action depends in addition on the constitution of the first needle, the distance between the centers, the position of the line joining the centers relative to the magnetic axes of the two needles, and finally on the law of magnetic attractions and repulsions. The immortal \textsc{Tobias Mayer} had already been the first to conjecture that this law agrees with the law of gravitation in that these actions too decrease in inverse proportion to the square of the distance. The experiments of the distinguished \textsc{Coulomb} and \textsc{Hansteen} made this conjecture highly plausible, and the latest experiments put it beyond all doubt. But we must take careful note that this law refers to individual elements of free magnetism. The total effect of a magnetized body is quite different. At very great distances, as can be deduced from that very law, it will approach inverse proportionality to the cube of the distance. Thus, as the distance increases continuously with everything else unchanged, the action of the needle multiplied by the cube of the distance converges asymptotically to a constant. When distances are expressed as numbers using an arbitrary length as unit, that constant has the same dimensions as the action of the Earth's force and can be compared with it. This limiting ratio must be found by suitably arranging and carrying out the experiments. Since it involves only the static moment of the magnetism of the first needle, we then have the quotient obtained by dividing this moment by the intensity of the Earth's force. Comparing it with the product of these quantities found earlier lets us eliminate the static moment and gives the intensity of terrestrial magnetism.

There are two ways to test the actions of terrestrial magnetism and of the first needle on the second needle, since we can observe the second needle either in motion or in equilibrium. In the first method we observe its oscillations while the action of terrestrial magnetism combines with the action of the first needle. The first needle is placed at a suitable distance with its axis in the magnetic meridian through the center of the oscillating needle. The oscillations are thereby accelerated or retarded according to whether friendly or hostile poles \SourceLeaf{88}face one another. We may compare the times of oscillation for the two positions of the first needle with one another, or compare the time for either position with the time of oscillation under terrestrial magnetism alone, with the first needle removed. This gives the ratio of the Earth's force to the action of the first needle. The second method places the first needle so that the direction of the force it exerts in the region of the freely suspended second needle makes an angle, for example a right angle, with the magnetic meridian. The second needle is thereby deflected from the magnetic meridian, and the size of the deflection gives the ratio of the Earth's magnetic force to the action of the first needle.

The first method agrees in essentials with the one the distinguished \textsc{Poisson} proposed some years ago. But the attempts made by some physicists according to his directions, at least those that have come to my attention, either failed altogether or gave only a rough approximation.

The main difficulty arises from the following. From the actions of the needle observed at moderate distances we must calculate a limit that refers to a distance that is, as it were, infinitely great. The more unknowns depending on the individual condition of the needles we have to eliminate, the more the smallest errors of observation disturb, or even ruin, the eliminations needed for this purpose. Yet the number of unknowns can be reduced to very few only if the actions have been observed at distances large enough relative to the length of the needles, and are therefore already very small. The practical means used so far are insufficient to measure such small actions accurately.

I therefore saw that my first task was to devise new means of observing and measuring both the times of oscillation and the directions of the needles with far greater precision than had been possible before. The work undertaken for this purpose and continued for several months, in which the excellent \textsc{Weber} helped me in many ways, achieved the desired result, meeting expectations and going far beyond them. All that is still needed to bring the precision of these experiments up to that of astronomical observations is a place completely sheltered from the influence of nearby iron and from disturbances of the air. Two instruments are available, remarkable as much for their simplicity as for the precision they afford. I must reserve their description for another occasion. In this treatise I present to physicists the experiments made so far in our observatory to determine the intensity of terrestrial magnetism.
%
\SourceLeaf{89}
\Article{1}
To explain magnetic phenomena, we postulate two magnetic fluids. With the physicists we call one northern and the other southern. We suppose that the elements of either fluid attract those of the other, whereas two elements of the same fluid repel one another, and that both actions vary inversely as the square of the distance. It will be seen below that our own observations fully confirm this law.

These fluids do not appear by themselves, but only in association with the weighable particles of bodies capable of magnetism. Their actions manifest themselves by tending to set these particles in motion, or by preventing or altering the motion that other forces acting on them, such as gravity, would produce.

Thus the action of a given quantity of magnetic fluid on a given quantity of either the same or the other fluid at a given distance will be comparable to a given motive force, that is, to the action of a given accelerating force on a given mass. Since we can know the magnetic fluids themselves only through the effects they produce, those very effects must serve to measure them.

To give this measure a definite meaning, we must first establish units for three kinds of quantity, namely distance, weighable mass and accelerating force. For the third we may take gravity at the place of observation. If this choice is less satisfactory, a unit of time must be introduced as well. We then take the accelerating force to be $=1$ if, in one unit of time, it changes the velocity of a body moving in its direction by an amount equal to the unit of velocity.

\SourceLeaf{90}
With these conventions, the unit quantity of northern fluid is the quantity whose repulsive action on an equal quantity at a distance $=1$ is equivalent to a motive force $=1$, that is, to the action of an accelerating force $=1$ on a mass $=1$. The same applies to the unit quantity of southern fluid. In this determination, both the acting fluid and the fluid acted upon must clearly be conceived as concentrated at physical points. We must further suppose that the attraction between given quantities of unlike fluids at a given distance equals the repulsion between respectively equal quantities of like fluids. The action of a quantity $m$ of northern magnetic fluid on a quantity $m'$ of the same fluid at a distance $r$, supposing both to be concentrated at physical points, is therefore expressed by $\frac{mm'}{rr}$. Equivalently it is a motive force $=\frac{mm'}{rr}$ acting in the direction from the former quantity to the latter. Clearly this formula holds generally if we take the quantity of southern fluid as negative, as we shall always understand from now on. A negative value of the force $\frac{mm'}{rr}$ then indicates attraction in place of repulsion.

Thus if equal quantities of northern and southern fluid are present together at a physical point, no action at all will arise from them. If the quantities are unequal, only the excess of one fluid comes into consideration. We shall call it \textit{free} magnetism, positive or negative.

\Article{2}
To these fundamental assumptions we must add another, confirmed by experience on all sides. Every body containing magnetic fluids always contains an equal quantity of each. Indeed, experience shows that the assumption must extend even to the individual parts of such a body, however small, provided our senses can distinguish them. But as we noted at the end of the preceding article, an action can exist only insofar as the fluids are in some measure separated. We must therefore suppose that they separate across intervals so small that we cannot measure them.

We must therefore conceive of a body capable of magnetism as an aggregate of innumerable particles, each containing a certain quantity of northern magnetic fluid and an equal quantity of southern fluid. The fluids are either uniformly mixed, in which case the magnetism is latent, or have undergone some greater or lesser separation, in which case the magnetism is developed. This separation can never lead to a transfer of fluid from \SourceLeaf{91}one particle to another. It makes no difference whether we suppose a greater separation to arise from a greater quantity of the fluids becoming free or from a greater interval between them. Given the magnitude of the separation, its direction must clearly be considered as well. Depending on whether the directions in the different particles of the body agree or oppose one another, the total action at points outside the body may be greater or smaller.

However free magnetism may be distributed inside the body, a more general theorem always allows us to substitute, according to a definite law, another distribution on the body's surface alone, exactly equivalent to the former with respect to the forces acting outward. An element of magnetic fluid placed anywhere outside the body will thus experience exactly the same attraction or repulsion from the actual distribution of magnetism inside the body as from the fictitious one on its surface. We may extend the same fiction to \textit{two} bodies that act on each other through the free magnetism developed in them. For each body the fictitious surface distribution can then take the place of the actual internal distribution. Only in this way can we give a true meaning to the common manner of speaking that attributes only northern magnetism to one end of a magnetic needle, for example, and southern magnetism to the other. This expression clearly does not agree with the fundamental principle stated above, which other phenomena imperatively demand. Let it suffice to note this here in passing. The theorem itself is unnecessary for our present purpose, and we shall discuss it more fully on another occasion.

\Article{3}
The \textit{magnetic state} of a body consists in the way free magnetism is distributed among its individual particles. With respect to the mutability of this state we observe an essential difference among bodies capable of magnetism. In some, for example soft iron, the slightest force changes the state at once, and the former state returns when the force ceases. In others, especially hardened steel, the force must reach a certain intensity before it can produce a perceptible change in the magnetic state. Once the force ceases, the body either stays in the state it has acquired or at least does not fully return to its former state. Thus in bodies of the first kind the molecules of the magnetic fluid always arrange themselves in perfect equilibrium under the forces they exert on one another and those arising from external causes, or at least they hardly depart perceptibly from such equilibrium. In bodies of the second kind, by contrast, the \SourceLeaf{92}magnetic state can persist even without perfect equilibrium among those forces, provided stronger external forces are kept away. Though the cause of this phenomenon is unknown, we may picture it as if the weighable parts of a body of the second kind offered an obstacle like friction to the motion of the magnetic fluids associated with them. In soft iron this resistance is either absent or at least very slight.

These two cases require entirely different treatment in theoretical investigations, but in the present treatise we shall speak only of bodies of the second kind. In the experiments to be discussed, the stability of the magnetic state in each of the bodies used will be a fundamental assumption. We must therefore take great care during the experiments to keep other bodies that might alter this state from coming too close.

There is, however, one cause of change to which bodies of the second kind are also subject, namely heat. Experience shows that a body's magnetic state varies with its temperature and that increased heat weakens the intensity of its magnetism. Provided the body has not been heated excessively, its former magnetic state returns when its former temperature is restored. This dependence must be determined by suitable experiments. If operations belonging to the same experiment have been carried out at unequal temperatures, the first step is to reduce them to the same temperature.
%
\Article{4}
Apart from the magnetic forces we see individual bodies exert on one another when they are close enough together, another force acts on the magnetic fluids. Since it manifests itself everywhere on Earth, we attribute it to the globe itself and call it terrestrial magnetism. This force shows itself in two ways. If bodies of the second kind, in which the magnetism has developed, are supported at their center of gravity, the force tends to turn them in a definite direction. In bodies of the first kind, by contrast, this force spontaneously separates the magnetic fluids. The separation can be made quite perceptible by choosing bodies of a suitable shape and placing them in a suitable position. We explain both phenomena by supposing that at any given place this force drives the northern magnetic fluid in a definite direction and the southern fluid with equal intensity in the opposite direction. It is the former direction that we always mean by the direction of terrestrial magnetism. It is therefore determined by its inclination to the \SourceLeaf{93}horizontal plane and by the declination of the vertical plane in which it acts from the meridian plane. That vertical plane is called the \textit{magnetic meridian plane}. The intensity of terrestrial magnetism is to be measured by the motive force it exerts on a unit of free magnetic fluid.

This force differs from place to place on Earth and also varies at the same place over centuries and years. It varies as well through the summers of the year and the hours of the day. The variation in direction has long been known. So far, variation in intensity could be observed only over the hours of the day, since we have lacked the means to observe it over longer intervals. Expressing the intensity in absolute units will remedy this deficiency in the future.

\Article{5}
To calculate the action of terrestrial magnetism on magnetic bodies of the second kind, which we shall always mean from now on, imagine such a body divided into infinitely small parts. Let $\mathrm{d}m$ be the element of free magnetism in a particle whose coordinates with respect to three mutually perpendicular planes fixed relative to the body are denoted by $x,y,z$. We take elements of the southern fluid to be negative. First, then, it is clear that the integral $\int\mathrm{d}m$ taken over the entire body, or indeed over any measurable part of it, is $=0$. Set $\int x\mathrm{d}m=X$, $\int y\mathrm{d}m=Y$, $\int z\mathrm{d}m=Z$. We may call these quantities the moments of free magnetism with respect to the three fundamental planes, or with respect to the axes perpendicular to them. If $a$ denotes an arbitrary constant, then $\int(x-a)\mathrm{d}m=X$, so the moment with respect to a given axis clearly depends only on its direction and is independent of its origin. If we draw a fourth axis through the origin of the coordinates, making angles $A,B,C$ with the original axes, the moment of the element $\mathrm{d}m$ with respect to this axis will be $=(x\cos A+y\cos B+z\cos C)\mathrm{d}m$, and hence the moment of free magnetism in the whole body will be
\[
=X\cos A+Y\cos B+Z\cos C=V
\]
Set
\[
\BareRoot{(XX+YY+ZZ)}=M,\enspace\text{and }X=M\cos\alpha,\enspace Y=M\cos\beta,\quad Z=M\cos\gamma
\]
and draw a fifth axis making angles $\alpha,\beta,\gamma$ with the original three and an angle $\omega$ with the fourth. Since we know that
\SourceLeaf{94}
\[
\cos\omega=\cos A\cos\alpha+\cos B\cos\beta+\cos C\cos\gamma,\quad\text{we get }V=M\cos\omega
\]
We call this fifth axis simply the \textit{magnetic axis} of the body and take its \textit{direction} to correspond to the positive value of the root $\BareRoot{(XX+YY+ZZ)}$. If the fourth axis coincides with this magnetic axis, the moment $V$ becomes $=M$, which is clearly the greatest of all the moments. The moment with respect to any other axis is found by multiplying this greatest moment, which we may simply call the moment of magnetism whenever there is no risk of ambiguity, by the cosine of the angle between that axis and the magnetic axis. The moment with respect to any axis perpendicular to the magnetic axis is $=0$, and the moment with respect to any axis that makes an obtuse angle with the magnetic axis is negative.

The magnetic axis is thus no single definite straight line. It can be drawn through any point and specifies only a direction. In other words, there are infinitely many magnetic axes parallel to one another. If we choose any one of these at will and give it a definite length, its ends are called poles. The axis is directed from the southern pole toward the northern one.

\Article{6}
If a force of constant intensity and direction acts on the individual particles of the magnetic fluids, the resulting total force on the body is easily derived from the principles of statics. In the bodies we are considering, these particles have, as it were, lost their fluidity and form a single rigid mass with the weighable body. Let a motive force act on any magnetic molecule $\mathrm{d}m$, with value $=P\mathrm{d}m$ in direction $D$. For molecules of the southern fluid, the negative sign itself already implies the opposite direction. Let $A,B$ be two points of the body lying in the direction of the magnetic axis, and let their distance be $=r$, taken as positive when the magnetic axis runs from $A$ toward $B$. We readily see that if we add two new forces, each $=\frac{PM}{r}$, one acting at $A$ in direction $D$ and the other at $B$ in the opposite direction, all these forces will be in equilibrium. The original forces are therefore equivalent to two forces $=\frac{PM}{r}$, one acting at $B$ in direction $D$ and the other at $A$ in the opposite direction. Clearly these two forces cannot be combined into a single force.

If, in addition to the force $P$, another similar force $P'$ acts on the magnetic fluids of the body in direction $D'$, we may again substitute two others for it. They may act at the same points $A,B$ or, more \SourceLeaf{95}generally, at other points $A',B'$, provided $A'B'$ is also a magnetic axis. If we set the distance $A'B'=r'$, these forces must be $=\frac{P'M}{r'}$, acting at $B'$ in direction $D'$ and at $A'$ in the opposite direction. The same applies to several forces.

Within a space as small as the body to be experimented on occupies, we can safely take the intensity and direction of the terrestrial magnetic force to be constant throughout, even though they may vary with time. We may therefore apply to it what we have just said. It can be convenient, however, to resolve it at once into two forces, a horizontal one $=T$ and a vertical one $=T'$, which points downward in our regions. If we wish to replace the latter by two other forces acting at points $A',B'$, we can choose both the point $A'$ and the distance $A'B'=r'$ at will. We shall take the center of gravity for $A'$ and, denoting the body's weight, that is, the motive force gravity exerts on its mass, by $p$, set $\frac{T'M}{p}=r'$. In this way the effect of the force $T'$ is resolved into an upward force $=p$ at $A'$ and an equal downward force at $B'$. Gravity itself clearly cancels the former, so the effect of the vertical terrestrial magnetic force comes down to a shift of the center of gravity from $A'$ to $B'$. Clearly, in regions where the terrestrial magnetic force makes an acute angle with the vertical line, or where its vertical part drives the northern magnetic fluid upward, a similar shift of the center of gravity occurs along the magnetic axis toward the southern pole.

This way of looking at the matter makes it evident that whatever experiments we make with a magnetic needle in a \textit{single} magnetic state, we cannot infer the inclination from them alone. We must already know the position of the \textit{true} center of gravity by other means. This position is usually established before magnetizing the needle. But the method is hardly reliable, since a steel needle generally acquires some magnetism, however weak, during manufacture. To determine the inclination, then, we must induce \textit{another} shift of the center of gravity by suitably altering the magnetic state of the needle. To make this shift as different as possible from the first, we must reverse the poles, which can give us twice the displacement. Even for needles of the most suitable dimensions and magnetized to saturation, the shift of the center of gravity cannot exceed a certain limit. For a single shift this limit is about $0{,}4$ millimeters in our regions, and it \SourceLeaf{96}remains below $0{,}6$ millimeters in regions where the vertical force is greatest. This also shows how much mechanical precision is required in needles intended to determine the inclination.

\Article{7}
Suppose that some point $C$ of a magnetic body is fixed. For equilibrium it is necessary and sufficient that the plane drawn through $C$, the center of gravity and the magnetic axis coincide with the magnetic meridian plane, and that the moments with which the terrestrial magnetic force and gravity tend to turn this plane about $C$ cancel one another. The latter condition amounts to the following. Let $T$ denote the horizontal part of the terrestrial magnetic force and $i$ the inclination of the magnetic axis to the horizontal plane. Then $TM\sin i$ must equal the product of the body's weight and the distance of the displaced center of gravity $B'$ from the vertical line through $C$. Clearly this distance must lie on the southern or northern side according to whether $i$ is an elevation or a depression, and for $i=0$, $B'$ lies on that vertical line itself. Now suppose the body has been turned about this vertical line until the magnetic axis lies in a vertical plane whose magnetic azimuth, that is, its angle with the northern part of the magnetic meridian, is $=u$. We can take either eastward or westward angles as positive at will. Terrestrial magnetism will exert a force tending to turn the body about the vertical axis, that is, to decrease the angle $u$. Its moment will be $=TM\cos i\sin u$, and the body will oscillate about this axis. The duration of the oscillations can be calculated by known methods. Specifically, let $K$ denote the body's moment of inertia about the axis of oscillation, that is, the sum of the weighable molecules multiplied by the squares of their distances from the axis, and let $\pi$ denote, as usual, the semicircumference of a circle of radius $=1$. The time of one infinitely small oscillation will be $=\pi\BareRoot{\frac{K}{TM\cos i}}$. This holds if the unit of accelerating force underlying the quantities $T,M$ is the one that produces a velocity $=1$ in a unit of time. The reduction from finite to infinitely small oscillations can be calculated in much the same way as for the oscillations of a pendulum. If, then, the time of one infinitely small oscillation has been found from observations to be $=t$, we have $TM=\frac{\pi\pi K}{tt\cos i}$. Hence, if the body is suspended with its magnetic axis horizontal, as we shall always assume from now on, we have
\[
TM=\frac{\pi\pi K}{tt}
\]
If we prefer to take gravity as the unit of accelerating force, we would have to divide this \SourceLeaf{97}value by $\pi\pi l$, where $l$ denotes the length of a simple pendulum that makes one swing per unit of time. Thus in general we have $TM=\frac{K}{ttl\cos i}$, or in our case $TM=\frac{K}{ttl}$.
%
\Article{8}
When experiments of this kind are carried out with magnetic needles suspended from a vertical thread, the reaction exerted by torsion must be taken into account in the more precise experiments. Let us distinguish two horizontal diameters of the thread. One, $D$, is at the lower end, where the needle is attached, and is parallel to the magnetic axis of the needle. The other, $E$, is at the upper end, where the thread is fixed, and is parallel to $D$ when the thread is untwisted. Suppose that $E$ makes an angle $v$ with the magnetic meridian and that the magnetic axis, or $D$, makes an angle $u$ with it. Experience shows that the torsional force is at least approximately proportional to the angle $v-u$. Let us therefore consider the moment with which this force tends to make the angle $u$ equal to $v$. Its value is $=(v-u)\theta$. Now the moment of the terrestrial magnetic force tending to decrease the angle $u$ is $=TM\sin u$, so the condition for equilibrium is given by the equation $(v-u)\theta=TM\sin u$. The smaller $\theta$ is compared with $TM$, the more real solutions this equation admits. Here we are concerned only with small values of $u$, so we can safely use the equation $(v-u)\theta=TMu$ in its place, or $\frac vu=\frac{TM}{\theta}+1$. In our instruments the upper end of the thread is attached to a movable horizontal arm carrying a pointer that moves around the rim of a circle divided into degrees. Even if the collimation error, that is, the graduation corresponding to the value $v=0$, is still not known precisely enough, this pointer shows the difference between two values of $v$. Another part of the instrument likewise gives, with the greatest precision, the difference between the values of $u$ corresponding to equilibrium. It is clear that we obtain $\frac{TM}{\theta}+1$ by dividing the difference between two values of $v$ by the difference between the corresponding values of $u$ If a somewhat longer interval passes between the experiments made for this purpose, then, if the greatest precision is desired, we must take account of the daily variation of magnetic declination. This is easily done by making simultaneous observations with a second instrument, in which the upper end of the thread is left untouched. It hardly needs saying that the two instruments must be far enough apart that they cannot interfere perceptibly with each other.

\expandafter\def\csname HistoricalNoteText9\endcsname{Strictly speaking, these constituent threads are not truly single threads. They are merely of the kind merchants sell as unspun.}
\SourceLeaf{98}
\expandafter\def\csname HistoricalNoteText8\endcsname{The graduations on both scales increase from left to right.}
To show how precise observations of this kind can be, we give an example from the logbook. On $1832$ Sept $22$, leaving the collimation errors in place, we observed the following declinations $u$ and angles $v$\HistoricalNote{8}:
\begin{center}
\begin{tabular}{c|c||c|c||c}
&&\multicolumn{2}{c||}{First needle}&Second needle\\
Exp.&time&$u$&$v$&$u$\\\hline
I&$9^h33'$ a.m.&$+0^0\ 4'19''5$&$300^0$&$+0^0\ 2'12''1$\\
II&$9\ 57$&$-0\ 0\ 19{,}6$&$240$&$+0\ 1\ 37{,}7$\\
III&$10\ 16$&$-0\ 4\ 40{,}5$&$180$&$+0\ 1\ 18{,}8$
\end{tabular}
\end{center}
The declinations of the first needle, reduced to the state at the first observation, are therefore
\begin{center}
\begin{tabular}{crr}
I.&$u=+0^0\ 4'19''5$&$v=300^0$\\
II&$+0\ 0\ 14{,}8$&$240$\\
III&$-0\ 3\ 47{,}2$&$180$
\end{tabular}
\end{center}
Combining the observations gives the following values of the fraction $\frac{TM}{\theta}$
\begin{center}
\begin{tabular}{cr}
I and II $.\ .\ .\ .\ .$&$881{,}7$\\
II and III $.\ .\ .\ .\ .$&$891{,}5$\\
I and III $.\ .\ .\ .\ .$&$886{,}6$
\end{tabular}
\end{center}

The daily variations in magnetic declination are reduced by torsion in the ratio of unity to $\frac{n}{n+1}$, where we set $\frac{TM}{\theta}=n$. With threads whose torsion is as small as in the preceding example, this change can be regarded as imperceptible. As for the duration of the infinitely small oscillations, we can easily infer from the principles of dynamics that torsion reduces it in the ratio of unity to $\BareRoot{\frac{n}{n+1}}$. Strictly speaking, this applies to the case $v=0$. The formulas would hold generally if we set $\frac{TM\cos u^0}{\theta}=n$, with $u^0$ denoting the value of $u$ corresponding to equilibrium. But the difference will be quite imperceptible.

\Article{9}
The coefficient $\theta$ depends chiefly on the length, thickness and material of the thread. It also depends somewhat on temperature in metal threads and on the humidity of the air in silk threads. In the former, and perhaps in the latter too \textit{when they are single threads}, it appears to be \SourceLeaf{99}entirely independent of the weight they carry. Things are different with composite silk threads, such as those needed to support heavier needles. In these threads $\theta$ increases with the suspended weight, though it remains much smaller than the value of $\theta$ for a metal thread of the same length capable of bearing the same weight. For example, by a method entirely similar to the one we described in the preceding article, but using a different thread and needle, we found the value $n=597{,}4$ when the thread held the needle with only its usual fittings and the total weight was $496{,}2$ grams. We found $=424{,}8$ when the weight was increased to $710{,}8$ grams, so that in the first case $\theta=0{,}0016740\,TM$ and in the second $\theta=0{,}0023542\,TM$. The thread is $800$ millimeters long and is made up of $32$ single threads\HistoricalNote{9}. Each safely carries about $30$ grams, and they are arranged so that they are all under equal tension. It is probable, moreover, that the value of $\theta$ consists of a constant part and a part proportional to the weight, and that the constant part equals the sum of the values of $\theta$ for the individual single threads. Under this hypothesis, which experiments have yet to confirm sufficiently, the constant part in the example is found to be $=0{,}0001012\,TM$. The value of $\theta$ for a single thread is therefore $=0{,}00000316\,TM$. With the help of the value of $TM$ to be determined shortly, we infer from this hypothesis that the reaction of a single thread twisted through an arc equal to the radius $(57^0\ 18')$ is equivalent to the weight of a milligram pressing on a lever about $\frac1{17}$ millimeter long.

\Article{10}
If the oscillating body is a simple needle of regular shape and homogeneous mass, the moment of inertia $K$ can be calculated by known methods. If, for example, the body is a rectangular parallelepiped with sides $a,b,c$, density $=d$ and hence mass $q=abcd$, its moment of inertia about an axis through the center parallel to the side $c$ will be $=\frac1{12}(aa+bb)q$. In magnetic needles of this shape, the side $a$ parallel to the magnetic axis is usually much greater than the width $b$, so for rougher experiments it will even suffice to set $K=\frac1{12}aaq$. In more precise experiments, even when a simple needle is used, we would be reluctant to \SourceLeaf{100}admit the unsupported assumption of perfectly homogeneous mass and perfectly regular shape. In our experiments, where the oscillating needle is attached to more elaborate fittings, such a calculation is altogether impossible. We therefore had to devise another way to determine the moment $K$ with the greatest precision.

A transverse wooden bar was attached to the needle, and two equal weights hung from it, bearing on points $A,B$ of the bar through very sharp tips. These points lay on a horizontal line in the same vertical plane as the axis of suspension, at equal distances on either side of that axis. Denoting the mass of each weight by $p$ and the distance $AB$ by $2r$, the addition of this apparatus increases the moment $K$ by $C+2prr$, where $C$ is the sum of the moment of inertia of the bar about the line of suspension and the moments of inertia of the weights about the vertical axes through their tips and centers of gravity. Suppose, then, that we observe the oscillations both of the unloaded needle and of the needle loaded at two different distances, namely for $r=r'$ and $r=r''$. Suppose also that the periods of oscillation, reduced to infinitely small oscillations and corrected for the effect of torsion, are respectively found to be $=t,t',t''$. The three unknowns can then be obtained by combining the equations
\[
\begin{aligned}
TMtt&=\pi\pi K\\
TMt't'&=\pi\pi(K+C+2pr'r')\\
TMt''t''&=\pi\pi(K+C+2pr''r'')
\end{aligned}
\]
These unknowns are $TM,K$ and $C$. We will attain still greater precision if we observe the oscillations for several values of $r$, say $r=r',r'',r'''$ etc., with corresponding periods $t',t'',t'''$ etc., and determine the two unknowns $x,y$ by the method of least squares so that the following equations are satisfied as closely as possible
\[
\begin{aligned}
t'&=\BareRoot{\frac{r'r'+y}{x}}\\
t''&=\BareRoot{\frac{r''r''+y}{x}}\\
t'''&=\BareRoot{\frac{r'''r'''+y}{x}}\ \text{etc.}
\end{aligned}
\]
Having done this, we obtain
\[
\begin{aligned}
TM&=2\pi\pi px\\
K+C&=2py
\end{aligned}
\]

\SourceLeaf{101}
The following points about this method are also worth noting.

I. When the needle is not too highly polished, it suffices simply to set the wooden bar on it. If the surface of the needle is so smooth that friction cannot prevent the bar from sliding over it, the bar must be fastened more firmly to the rest of the apparatus so that the whole moves as a single rigid body. In either case, care must be taken that the points $A,B$ lie with sufficient precision on a horizontal straight line.

II. Since a series of such experiments takes several hours, the variation in the intensity of terrestrial magnetism over that interval cannot be neglected if the greatest precision is desired. Before proceeding to elimination, we must therefore reduce the observed periods to a constant value of $T$, for example to the mean value for the first experiment. This requires simultaneous observations on another needle, just as in Article 8. If they give the period of one oscillation at the mean times of the individual experiments as $=u,u',u'',u'''$ etc., we must use the following values in the calculation in place of the observed values $t',t'',t'''$ etc., respectively
\[
\frac{ut'}{u'},\qquad\frac{ut''}{u''},\qquad\frac{ut'''}{u'''}\quad\text{etc.}
\]

III. A similar caution applies to the variation of $M$ that arises from any change in temperature during the experiments. The reduction just described clearly includes this correction already if both needles undergo the same change in temperature and are affected by it in the same way.

IV. If we seek only the value of $TM$, the first experiment is clearly superfluous. Even so, it is useful to follow the experiments with the loaded needle at once with one using the unloaded needle. This also gives the value of $K$, which can be used for experiments made with the same needle at another time. Its value clearly remains constant, even though $T$ and $M$ may change over time.
%
\Article{11}
To illustrate this method further, we give one example from among its many applications. The experiments carried out on $1832$ Sept. $11$ yielded the following figures.
\SourceLeaf{102}
\expandafter\def\csname HistoricalNoteText10\endcsname{For example, the amplitude of the first needle's oscillations in the first experiment was $0^0\ 37'26''$ at the beginning and $0^0\ 28'34''$ at the end. In the fifth experiment it was $1^0\ 10'21''$ at the beginning. After $177$ oscillations it was $0^0\ 45'35''$ and after $677$ oscillations it was $0^0\ 6'44''$.}
\begin{center}
\begin{tabular}{c||c|c||c}
&\multicolumn{3}{c}{Simultaneous oscillations}\\
Exp.&\multicolumn{2}{c||}{first needle}&second needle\\\cline{1-4}
&Load&one oscillation&one oscillation\\
I&$r=180^{\mathrm{mm}}$&$24''63956$&$17''32191$\\
II&$r=130$&$20{,}77576$&$17{,}32051$\\
III&$r=80$&$17{,}66798$&$17{,}31653$\\
IV&$r=30$&$15{,}80310$&$17{,}30529$\\
V&unloaded&$15{,}22990$&$17{,}31107$
\end{tabular}
\end{center}

The times were measured by a chronometer that lost $14''24$ in a mean-time day. Each of the two weights $p$ was $103{,}2572$ grams. The distances $r$ were determined in millimeters with microscopic precision. The duration of one oscillation was inferred from at least $100$ oscillations (in the fifth experiment, even from $677$ for the first needle) and has already been reduced to the duration of an infinitesimal oscillation. In any case, these corrections are imperceptible because of the very small oscillation amplitude\HistoricalNote{10} that our apparatus allows us to use while retaining the highest precision. We first reduce these oscillation times to the mean value of $TM$ that prevailed during the fifth experiment, following the instructions in the preceding article under II. We then reduce them to the values that would have been obtained without torsion, by multiplying by $\BareRoot{\frac{n+1}{n}}$, where $n$ is $=424{,}8$ in the first four experiments and $=597{,}4$ in the fifth (see Article $9$), and finally to mean solar time by multiplying by $\frac{86400}{86385{,}76}$. In this way we obtain
\begin{center}
\begin{tabular}{crl}
I.&$24''65717=t'$&for $r'=180^{\mathrm{mm}}$\\
II.&$20{,}79228=t''$&for $r''=130^{\mathrm{mm}}$\\
III.&$17{,}68610=t'''$&for $r'''=80^{\mathrm{mm}}$\\
IV.&$15{,}82958=t''''$&for $r''''=30^{\mathrm{mm}}$\\
V.&$15.24515=t$&for the unloaded needle.
\end{tabular}
\end{center}

Taking the second, the millimeter and the milligram as the units of time, distance and mass, so that $p=103257.2$, we obtain the following from the first and fourth experiments.
\SourceLeaf{103}
\[
TM=179641070,\qquad K+C=4374976000
\]
and then, from the fifth experiment,
\[
K=4230282000,\quad \text{as well as}\quad C=144694000
\]
If, however, all the experiments are to be included in the calculation, the method of least squares is most conveniently applied as follows. We start from the approximate values of the unknowns $x,y$ obtained by combining the first and fourth experiments. Denoting the corrections still to be added by $\xi,\eta$, we set
\[
\begin{aligned}
x&=88{,}13646+\xi\\
y&=21184{,}85+\eta
\end{aligned}
\]
In this way the calculated values of the times $t'.\ t'',t''',t''''$ are obtained by straightforward methods
\[
\begin{aligned}
t'&=24{,}65717-0{,}13988\xi+0{,}00023008\eta\\
t''&=20{,}78731-0{,}11793\xi+0{,}00027291\eta\\
t'''&=17{,}69121-0{,}10036\xi+0{,}00032067\eta\\
t''''&=15{,}82958-0{,}08980\xi+0{,}00035838\eta
\end{aligned}
\]
Comparing them with the observed values by the method of least squares yields
\[
\begin{aligned}
\xi&=-0{,}03230,&\quad\eta&=-12{,}38\\
x&=88{,}10416,&y&=21172{,}47
\end{aligned}
\]

From this we finally obtain
\[
TM=179575250,\qquad K+C=4372419000
\]
and then, using the first experiment,
\[
K=4228732400,\qquad C=143686600
\]

Here is a comparison of the times calculated from the corrected values of $x,y$ with the observed times.
\begin{center}
\begin{tabular}{c|r|r|r}
Exp.&Calculated time&Observed time&Difference\\\hline
I&$24''65884$&$24''65717$&$+0''00167$\\
II&$20{,}78774$&$20{,}79228$&$-0{,}00454$\\
III&$17{,}69046$&$17{,}68610$&$+0{,}00436$\\
IV&$15{,}82805$&$15{,}82958$&$-0{,}00153$
\end{tabular}
\end{center}

\SourceLeaf{104}
We take the length of the simple pendulum at Göttingen to be $=994^{\mathrm{mm}}126$. Gravity, measured in the unit of accelerating forces underlying the preceding calculations, is therefore $=9811{,}63$. If we prefer to take gravity itself as the unit, we obtain $TM=18302{,}29$. This number expresses how many milligrams must press under gravity on a lever one millimeter long to produce the same effect as the force with which terrestrial magnetism tends to turn that needle about the vertical axis.

\Article{12}
Having finished determining the product of the horizontal terrestrial magnetic force $T$ and the magnetic moment $M$ of a given needle, we now turn to the second part of the investigation, the determination of the quotient $\frac MT$. We will obtain it by comparing the action of this needle on another needle with that of terrestrial magnetism on the same needle. As explained in the introduction, the comparison can be made either in motion or in equilibrium. We have often tried both methods. Since the latter is far preferable to the former for several reasons, we will confine our investigation here to it. This is all the more appropriate since the former can be treated without difficulty in exactly the same way.

\Article{13}
The principle of virtual displacements makes it very easy to reduce the conditions for equilibrium of a movable body acted on by arbitrary forces to a single formula. For each force, take the infinitesimal displacement of its point of application, project it in the direction of that force and multiply it by the force. The sum of these products must have no positive value for any virtual displacement, that is, any displacement compatible with the general conditions to which the body's motion is subject. Hence, insofar as virtual displacements in opposite directions are possible everywhere, that sum, which we will denote by $\mathrm{d}\Omega$, must be $=0$ for every virtual displacement.

The movable body we consider here is a magnetic needle whose point $G$ is attached to a twistable thread fixed at its upper end. The thread merely prevents the distance from $G$ to the fixed end of the thread from exceeding the length of the thread. Thus here too, as in the case of a completely free body, the position of the body in space depends on six variables, and its equilibrium accordingly on six conditions. But since the solution of the problem here need only serve to determine the quotient $\frac MT$, \SourceLeaf{105}it suffices to consider the virtual displacement that consists in rotation about the vertical axis through $G$. Clearly, we may regard this axis as fixed and take as the sole variable the angle between the vertical plane containing the needle's magnetic axis and the plane of the magnetic meridian. We will measure this angle from the north part of the meridian toward the east and denote it by $u$.

%
\Article{14}
Let us imagine the volume of the movable needle divided into infinitesimal elements. Let $x,y,z$ be the coordinates of an arbitrary element and $e$ the element of free magnetism it contains. On the vertical line through $G$, we place the origin at an arbitrary point $h$ inside the needle. The coordinate axes $x,y$ are to be horizontal, the former pointing north along the magnetic meridian and the latter east. We measure the coordinate $z$ upward. The action of terrestrial magnetism on the element $e$ thus contributes to $\mathrm{d}\Omega$ the term $Te\mathrm{d}x$.

Similarly, let the volume of the second, fixed needle be divided into infinitesimal elements. Let $X,Y,Z$ and the quantity of free magnetism $E$ correspond to an arbitrary element. Finally, let $r=\BareRoot{((X-x)^2+(Y-y)^2+(Z-z)^2)}$. Then the action of the element $E$ on the element $e$ contributes to the sum $\mathrm{d}\Omega$ the term $\frac{eE\mathrm{d}r}{r^n}$, if that action is assumed to be inversely proportional to the power $r^n$ of the distance $r$.

If we denote by $N$ the value of $u$ at which the thread is untwisted, the moment of the thread's torsional force can be expressed as $\theta(N-u)$. We can think of this force as acting tangentially at each end of the horizontal diameter of the thread at $G$, with the value $=\frac{\theta(N-u)}{D}$, where $D$ denotes that diameter. It is easy to see that this contributes to the sum $\mathrm{d}\Omega$ the term $\theta(N-u)\mathrm{d}u$.

The weight of the particles of the needle clearly contributes nothing to the sum $\mathrm{d}\Omega$, since $u$ is the only variable. We therefore have
\[
\mathrm{d}\Omega=\Sigma Te\mathrm{d}x+\Sigma\frac{eE\mathrm{d}r}{r^n}+\theta(N-u)\mathrm{d}u
\]
where the sum in the first term runs over all elements $e$ and the sum in the second over all pairs of individual $e$ and individual $E$. It is therefore clear that the condition for stable equilibrium is that
\[
\Omega=\Sigma Tex-\Sigma\frac{eE}{(n-1)r^{n-1}}-\tfrac12\theta(N-u)^2
\]
attain a maximum.

\SourceLeaf{106}
\Article{15}
For our purpose it is advisable always to arrange the experiments so that the magnetic axis of each needle is horizontal and the two needles are at nearly the same height. We will therefore restrict the subsequent calculations to these assumptions.

Let us refer the coordinates of the points of the first needle to axes fixed in that needle and still intersecting at the point $h$. Let the first axis point in the direction of the magnetic axis, the second lie horizontally to the right of the first and the third point vertically upward. Let the element $e$ have coordinates $a,b,c$ with respect to these axes. Likewise, let $A,B,C$ be the coordinates of the element $E$ with respect to similar axes fixed in the second needle and intersecting at a point $H$ in that needle. We assume that this point is chosen near the middle of the needle and at the same height as the point $h$.

If we were concerned with only one experiment, the position of the point $H$ would indeed be most conveniently determined by its distance from the point $h$ and the direction of the line joining them. For our purpose, however, we always need several experiments corresponding to different positions of the point $H$. These positions all lie on the same straight line, which need not pass exactly through the point $h$. It is therefore better to choose the notation from the outset so that a set of such experiments depends on a single variable. We will accordingly refer the point $H$ to an arbitrary point $h'$ in the same horizontal plane near $h$, with coordinates $\alpha,\beta,0$, and set the distance $h'H=R$. We set the angle between the line $h'H$ and the magnetic meridian $=\psi$. If we now denote the angle between the magnetic axis of the second needle and the magnetic meridian by $U$, we have
\[
\begin{aligned}
x&=a\cos u-b\sin u\\
y&=a\sin u+b\cos u\\
z&=c\\
X&=\alpha+R\cos\psi+A\cos U-B\sin U\\
Y&=\beta+R\sin\psi+A\sin U+B\cos U\\
Z&=C
\end{aligned}
\]

Everything is now ready for expanding the sum $\Omega$ and the quotient $\frac{\mathrm{d}\Omega}{\mathrm{d}u}$, which must vanish in equilibrium.

%
\Article{16}
First, we have $\Sigma Tex=T\cos u\, .\, \Sigma ae-T\sin u\, .\, \Sigma be=mT\cos u$ if we denote the \SourceLeaf{107}moment of the free magnetism of the first needle $\Sigma ae$ by $m$, since we know that $\Sigma be=0$. The contribution to $\frac{\mathrm{d}\Omega}{\mathrm{d}u}$ from the first term of $\Omega$ will be $=-mT\sin u$.

If, for brevity, we set
\[
\begin{aligned}
k={}&\alpha\cos\psi+\beta\sin\psi+A\cos(\psi-U)+B\sin(\psi-U)\\
&-a\cos(\psi-u)-b\sin(\psi-u)\\
l={}&(\alpha\sin\psi-\beta\cos\psi+A\sin(\psi-U)-B\cos(\psi-U)\\
&-a\sin(\psi-u)+b\cos(\psi-u))^2+(C-c)^2
\end{aligned}
\]
then $rr=(R+k)^2+l$.

Since in useful experiments $R$ must be much larger than the dimensions of either needle, the quantity $\frac1{r^{n-1}}$ expands into the rapidly convergent series
\[
\begin{aligned}
&R^{-(n-1)}-(n-1)kR^{-n}+\left(\frac{nn-n}{2}kk-\frac{n-1}{2}l\right)R^{-(n+1)}\\
&\qquad-\left(\tfrac16(n^3-n)k^3-\tfrac12(nn-1)kl\right)R^{-(n+2)}+\text{etc.}
\end{aligned}
\]
The rule for this series could easily be given if it were worth the trouble. Each term of the sum $\Sigma\frac{eE}{r^{n-1}}$ that results from substituting the values of $k,l$ will contain a factor of the form
\[
\Sigma eEa^\lambda b^\mu c^\nu A^{\lambda'}B^{\mu'}C^{\nu'}
\]
This factor equals the product of the factors $\Sigma ea^\lambda b^\mu c^\nu$, $\Sigma EA^{\lambda'}B^{\mu'}C^{\nu'}$, which depend respectively on the magnetic states of the first and second needles. The general conclusions we can draw in this regard are limited to the equations
\[
\begin{gathered}
\Sigma e=0,\ \Sigma ea=m,\ \Sigma eb=0,\ \Sigma ec=0,\\
\Sigma E=0,\ \Sigma EA=M,\ \Sigma EB=0,\ \Sigma EC=0
\end{gathered}
\]
where we denote by $M$ the moment of the free magnetism of the second needle. Consider the special case in which the shape of the first needle and the distribution of its magnetism are symmetric along its length, so that elements always correspond in pairs with opposite values of $a$ and $e$ and equal values of $b$ and $c$, with the center coinciding with the point $h$. Then $\Sigma ea^\lambda b^\mu c^\nu=0$ for every even value of the number $\lambda+\mu+\nu$. The same applies to the second needle if its shape and the distribution of its magnetism are symmetric about the point $H$. In general, therefore, the coefficients in the sum $\Sigma\frac{eE}{r^{(n-1)}}$ of the powers $R^{-(n-1)}$ and $R^{-n}$ vanish. If both needles are symmetric and symmetrically magnetized, and if the center of the first coincides with both $h$ and $h'$ and the center of the second with $H$, then the coefficients of the powers $R^{-(n+2)},R^{-(n+4)},R^{-(n+6)}$ and so on also vanish. Whenever those conditions hold \SourceLeaf{108}approximately, these coefficients must at least be very small. The leading term arising from the expansion of the second part of $\Omega$, namely $-\Sigma\frac{eE}{(n-1)r^{(n-1)}}$, will be
\[
\begin{aligned}
&=-\tfrac12 R^{-(n+1)}(n\Sigma eEkk-\Sigma eEl)\\
&=mMR^{-(n+1)}(n\cos(\psi-U)\cos(\psi-u)-\sin(\psi-U)\sin(\psi-u))
\end{aligned}
\]

It follows that the part of $\frac{\mathrm{d}\Omega}{\mathrm{d}u}$ corresponding to the action of the second needle is expressed by a series of the form
\[
fR^{-(n+1)}+f'R^{-(n+2)}+f''R^{-(n+3)}+\text{etc.}
\]
The coefficients are rational functions of the cosines and sines of the angles $\psi,u,U$ and of the quantities $\alpha,\beta$. They also involve constant quantities that depend on the magnetic state of the needles. In particular, we have
\[
f=mM(n\cos(\psi-U)\sin(\psi-u)+\sin(\psi-U)\cos(\psi-u))
\]
For our purpose we do not need the full expansion of the subsequent coefficients $f',f''$ and so on. It is enough to observe the following.

1) In the case of perfect symmetry just described, the coefficients $f',f'''$ and so on vanish.

2) If, with all other quantities unchanged, $\psi$ is increased by two right angles (or, equivalently, if the distance $R$ is taken on the same straight line extended backward on the other side of the point $h'$), the coefficients $f,f'',f''''$ and so on retain their values, while $f',f''',f^{\mathrm{v}}$ and so on take the opposite values. Thus the series becomes
\[
fR^{-(n+1)}-f'R^{-(n+2)}+f''R^{-(n+3)}-\text{etc.}
\]
This is readily seen from the fact that this change in $\psi$ takes $k$ to $-k$ while leaving $l$ unchanged.

%
\Article{17}
The following equation thus expresses the condition that the combined forces do not turn the movable needle about the vertical axis.
\[
0=-mT\sin u+fR^{-(n+1)}+f'R^{-(n+2)}+f''R^{-(n+3)}+\text{etc.}-\theta(u-N)
\]

It is easy to ensure that the value of $N$, if not exactly $=0$, is at least very small. In the experiments in question, $u$ also remains within narrow \SourceLeaf{109}limits. We can therefore replace the term $\theta(u-N)$ by $\theta\sin(u-N)$ without fear of appreciable error, especially since $\frac{\theta}{mT}$ is a very small fraction. Let $u^0$ be the value of $u$ corresponding to equilibrium of the first needle in the absence of the second, or equivalently let
\[
mT\sin u^0+\theta\sin(u^0-N)=0
\]
from which it readily follows that
\[
mT\sin u+\theta\sin(u-N)=(mT\cos u^0+\theta\cos(u^0-N))\sin(u-u^0)
\]
Here we can safely replace the first factor by $mT+\theta$. Our equation thus becomes
\[
(mT+\theta)\sin(u-u^0)=fR^{-(n+1)}+f'R^{-(n+2)}+f''R^{-(n+3)}+\text{etc.}
\]
If we retain only the first term $fR^{-(n+1)}$ here, the solution is readily obtained. We have
\[
\begin{aligned}
&\operatorname{tang}(u-u^0)\\
&=\frac{\begin{gathered}mM(n\cos(\psi-U)\sin(\psi-u^0)\\+\sin(\psi-U)\cos(\psi-u^0))R^{-(n+1)}\end{gathered}}{\begin{gathered}mT+\theta+mM(n\cos(\psi-U)\cos(\psi-u^0)\\-\sin(\psi-U)\sin(\psi-u^0))R^{-(n+1)}\end{gathered}}
\end{aligned}
\]
We are just as well justified in dropping the part of the denominator that contains the factor $R^{-(n+1)}$, or in setting
\[
\begin{aligned}
\operatorname{tang}(u-u^0)&=\frac{mM}{mT+\theta}(n\cos(\psi-U)\sin(\psi-u^0)\\
&\qquad+\sin(\psi-U)\cos(\psi-u^0))R^{-(n+1)}\\
&=FR^{-(n+1)}
\end{aligned}
\]

If we wish to take the further terms into account, it is clear that $\operatorname{tang}(u-u^0)$ expands into a series of the form
\[
\operatorname{tang}(u-u^0)=FR^{-(n+1)}+F'R^{-(n+2)}+F''R^{-(n+3)}+\text{etc.}
\]
A moment's thought shows that the coefficients $F,F',F''$ and so on, up to and including the coefficient of the power $R^{-(2n+1)}$, arise respectively from
\[
\frac{f}{mT+\theta},\quad\frac{f'}{mT+\theta},\quad\frac{f''}{mT+\theta}\quad\text{etc.}
\]
by replacing $u$ with $u^0$. From the next term onward, new contributions appear, which we need not pursue more closely for our purpose. Moreover, it is clear that $u-u^0$ will expand into a series of similar form, which agrees even as far as the power $R^{-(3n+2}$ with the series for $\operatorname{tang}(u-u^0)$.

%
\SourceLeaf{110}
\Article{18}
Suppose we place the second needle at different points on the same straight line, so that $\psi$ and $U$ stay fixed and only the distance $R$ changes, and observe the deflections of the movable needle from its equilibrium in the absence of the second needle, that is, the angles $u-u^0$. It is now clear that we can use elimination to find the values of as many of the coefficients $F,F',F''$ and so on as still have an appreciable effect. This gives us
\[
\frac MT=\left(1+\frac{\theta}{Tm}\right)\frac{F}{n\cos(\psi-U)\sin(\psi-u^0)+\sin(\psi-U)\cos(\psi-u^0)}
\]
Here the value of $\frac{\theta}{Tm}$ can be found by the method we described in Article $8$. The following observations will make the procedure easier in practice.

I. Instead of comparing $u$ with $u^0$, it is better to compare two opposite deflections by reversing the position of the second needle, that is, by keeping $R$ and $\psi$ fixed and increasing the angle $U$ by two right angles. Denote the corresponding values of $u$ by $u',u''$. With perfect symmetry we would have \textit{exactly} $u''=-u'$ if also $u^0=0$. But there is no need to adhere scrupulously to these conditions. Clearly, $u'$ and $u''$ are given by similar series whose first terms have \textit{exactly} opposite values. Thus $\tfrac12(u'-u'')$ and $\operatorname{tang}\tfrac12(u'-u'')$ are also given by a similar series whose first coefficient is \textit{exactly} $=F$.

II. It is better still to combine the experiments in groups of four, also changing the angle $\psi$ by two right angles, or taking the distance $R$ on the other side. If the values of $u$ in the latter two experiments are $u''',u''''$, the difference $\tfrac12(u'''-u'''')$ will likewise be expressed by a similar series, whose first term will also have coefficient $=F$. It is worth noting, as follows readily from the foregoing, that if $n$ were odd, the coefficients $F,F'',F''''$ and so on would be exactly equal to all orders in the two series for $u'-u^0$ and $u'''-u^0$, whereas the coefficients $F',F''',F^{\mathrm{v}}$ and so on would be exactly opposite to all orders. The same would hold for $u''-u^0$ and $u''''-u^0$, so that alternate terms would drop out of the series for $u'-u''+u'''-u''''$. But in nature, where $n=2$, this relation between the series for $u'-u^0$ and $u'''-u^0$ does not in general hold exactly. Already at the power $R^{-6}$, the coefficients fail to be exactly opposite. It can nevertheless be shown that this term too cancels completely in the combination $u'-u''+u'''-u''''$, so that $\operatorname{tang}\tfrac14(u'-u''+u'''-u'''')$ has the form
\[
LR^{-3}+L'R^{-5}+L''R^{-7}+\text{etc.}
\]
\SourceLeaf{111}or, more generally, if we leave the value of $n$ undetermined for now, the form
\[
LR^{-(n+1)}+L'R^{-(n+3)}+L''R^{-(n+5)}+\text{etc.}
\]
with $L=F$.

III. It is advisable to choose the angles $\psi,U$ so that small errors in measuring them do not appreciably change the value of $F$. To this end, the value of $U$ for a \textit{given} value of $\psi$ must be chosen so that $F$ attains a maximum. The condition is
\[
\operatorname{cotang}(\psi-U)=n\operatorname{tang}(\psi-u^0)
\]
which gives
\[
F=\pm\frac{mM}{mT+\theta}\BareRoot{(nn\sin(\psi-u^0)^2+\cos(\psi-u^0)^2)}
\]

The angle $\psi$, in turn, must be chosen so that this value of $F$ attains either a maximum or a minimum. The former occurs for $\psi-u^0=90^0$ or $270^0$, where
\[
F=\pm\frac{nmT}{mT+\theta}
\]
and the latter for $\psi-u^0=0$ or $180^0$, where
\[
F=\pm\frac{mM}{mT+\theta}
\]

%
\Needspace{18\baselineskip}
\Article{19}
Thus we have two methods particularly well suited to practical use. The tables below show their essential arrangements.

\expandafter\def\csname HistoricalNoteText11\endcsname{More precisely, perpendicular to the vertical plane corresponding to the value $u=u^0$, that is, the plane containing the magnetic axis in equilibrium when the second needle is absent. In practice, however, the difference can always safely be neglected, both because it is small and because of the very reasoning we started from in Part III of the preceding article.}
\begin{center}
\textit{First method.}

Both the center and the axis of the second needle lie on a line perpendicular to the magnetic meridian\HistoricalNote{11}.

\begin{tabular}{c|c|c|l|l}
& & &center&north pole\\
Deflection&\multicolumn{2}{c|}{Needle position}&toward&toward\\\hline
$u=u'$&$\psi=90^0$&$U=90^0$&east&east\\
$u=u''$&$\psi=90^0$&$U=270^0$&east&west\\
$u=u'''$&$\psi=270^0$&$U=90^0$&west&east\\
$u=u''''$&$\psi=270^0$&$U=270^0$&west&west
\end{tabular}
\end{center}
\SourceLeaf{112}
\expandafter\def\csname HistoricalNoteText12\endcsname{The needles used in these experiments are about $0^{\mathrm m}3$ long. Had we ventured to include the term $R^{-7}$ in the calculations, we would have diminished the certainty rather than increased it.}
\Needspace{13\baselineskip}
\begin{center}
\textit{Second method.}\par
The center of the second needle lies on the magnetic meridian, and its axis is perpendicular to that meridian.
\begin{tabular}{c|cc|cc}
Deflection&\multicolumn{4}{c}{Needle position}\\
&&&Center toward&North pole toward\\\hline
$u=u'$&$\psi=0$&$U=270^0$&north&west\\
$u=u''$&$\psi=0$&$U=270^0$&north&east\\
$u=u'''$&$\psi=180^0$&$U=90^0$&south&west\\
$u=u''''$&$\psi=180^0$&$U=90^0$&south&east
\end{tabular}
\end{center}

If we then set $\frac14(u'-u''+u'''-u'''')=v$ and
\[
\operatorname{tang}v=LR^{-(n+1)}+L'R^{-(n+3)}+L''R^{-(n+5)}+\text{etc.}
\]
we obtain
\[
\begin{aligned}
\text{first method}\qquad L&=\frac{nmM}{mT+\theta}\\
\text{second method}\qquad L&=\frac{mM}{mT+\theta}
\end{aligned}
\]
%
\Article{20}
It follows readily from elimination theory that the unavoidable errors in observation make the calculation less certain. The more coefficients we must determine by elimination, the greater the uncertainty. This makes the method prescribed in Article $18$, II. particularly valuable, since it suppresses the coefficients of the powers $R^{-(n+2)},R^{-(n+4)}$. With perfect symmetry, these terms would drop out by themselves, but it would be unsafe to rely on that symmetry. A small departure from symmetry would be far less important in the first method than in the second. In the first method, at least, care should be taken with the point $h'$. If this point, from which the distances are measured, lies sufficiently accurately on the magnetic meridian through $h$, there will scarcely be an appreciable difference between $u'-u''$ and $u'''-u''''$. The second method is different, especially if the apparatus requires an eccentric suspension. With this method you will always achieve much less precision whenever there is no room for observations from both sides. The first method is preferable for a further reason. Since in nature $n=2$, it yields twice the value of $L$ that the second method does. If, however, in the second method with eccentric suspension we wish to eliminate the term depending on $R^{-(n+2)}$ as far as possible, \SourceLeaf{113}the point $h'$ must be chosen so that the center of the needle (for $u=u^0$) lies midway between $h$ and $h'$. The calculation that gave this result must, however, be omitted here for brevity.

%
\Article{21}
In the preceding calculations we left the exponent $n$ undetermined. On June $24$—$28$, $1832$, we carried out two series of experiments, extending them to the greatest distances the room permitted. They will show very clearly what value nature requires. In the first series the second needle was placed on a straight line perpendicular to the magnetic meridian (following the first method of Article $19$), and in the second series the center of the needle was placed on the meridian itself. The table gives an overview of the results of these experiments. The distances $R$ are expressed in fractions of a meter, and the values of the angle $\frac14(u-u'+u''-u''')$ are denoted by $v$ for the first series and by $v'$ for the second.
\begin{center}
\begin{tabular}{c|rrr|rrr}
$R$&\multicolumn{3}{c|}{$v$}&\multicolumn{3}{c}{$v'$}\\\hline
$1^{\mathrm m}1$&&&&$1^0$&$57'$&$24''8$\\
$1{,}2$&&&&$1$&$29$&$40{,}5$\\
$1{,}3$&$2^0$&$13'$&$51''2$&$1$&$10$&$19{,}3$\\
$1{,}4$&$1$&$47$&$28{,}6$&$0$&$55$&$58{,}9$\\
$1{,}5$&$1$&$27$&$19{,}1$&$0$&$45$&$14{,}3$\\
$1{,}6$&$1$&$12$&$7{,}6$&$0$&$37$&$12{,}2$\\
$1{,}7$&$1$&$0$&$9{,}9$&$0$&$30$&$57{,}9$\\
$1{,}8$&$0$&$50$&$52{,}5$&$0$&$25$&$59{,}5$\\
$1{,}9$&$0$&$43$&$21{,}8$&$0$&$22$&$9{,}2$\\
$2{,}0$&$0$&$37$&$16{,}2$&$0$&$19$&$1{,}6$\\
$2{,}1$&$0$&$32$&$4{,}6$&$0$&$16$&$24{,}7$\\
$2{,}5$&$0$&$18$&$51{,}9$&$0$&$9$&$36{,}1$\\
$3{,}0$&$0$&$11$&$0{,}7$&$0$&$5$&$33{,}7$\\
$3{,}5$&$0$&$6$&$56{,}9$&$0$&$3$&$28{,}9$\\
$4{,}0$&$0$&$4$&$35{,}9$&$0$&$2$&$22{,}2$
\end{tabular}
\end{center}

Even a glance at these figures shows that for larger values the numbers in the second column are approximately twice those in the third, and the numbers in both columns are approximately inversely proportional to the cube of the distances. Thus no doubt can remain that the value $n=2$ is correct. To confirm this \SourceLeaf{114}law still further in the individual experiments, we applied the method of least squares to all the figures and obtained the following coefficients.
\[
\begin{aligned}
\operatorname{tang}v&=0{,}086870R^{-3}-0{,}002185R^{-5}\\
\operatorname{tang}v'&=0{,}043435R^{-3}+0{,}002449R^{-5}
\end{aligned}
\]

Here is a comparison of the values calculated from these formulas with the observed values.
\begin{center}
\textit{Calculated values.}\par
\nopagebreak[4]
\setlength{\tabcolsep}{4pt}
\begin{tabular}{c||rrr|r||rrr|r}
$R$&\multicolumn{3}{c|}{$v$}&Difference&\multicolumn{3}{c|}{$v'$}&Difference\\\hline
$1^{\mathrm m}1$&&&&&$1^0$&$57'$&$22''0$&$+2''8$\\
$1{,}2$&&&&&$1$&$29$&$46{,}5$&$-6{,}0$\\
$1{,}3$&$2^0$&$13'$&$50''4$&$+0''8$&$1$&$10$&$13{,}3$&$+6{,}0$\\
$1{,}4$&$1$&$47$&$24{,}1$&$+4{,}5$&$0$&$55$&$58{,}7$&$+0{,}2$\\
$1{,}5$&$1$&$27$&$28{,}7$&$-9{,}6$&$0$&$45$&$20{,}9$&$-6{,}6$\\
$1{,}6$&$1$&$12$&$10{,}9$&$-3{,}3$&$0$&$37$&$15{,}4$&$-3{,}2$\\
$1{,}7$&$1$&$0$&$14{,}9$&$-5.0$&$0$&$30$&$59{,}1$&$-1{,}2$\\
$1{,}8$&$0$&$50$&$48{,}3$&$+4{,}2$&$0$&$26$&$2{,}9$&$-3{,}4$\\
$1{,}9$&$0$&$43$&$14{,}0$&$+7{,}8$&$0$&$22$&$6{,}6$&$+2{,}6$\\
$2{,}0$&$0$&$37$&$5{,}6$&$+10{,}6$&$0$&$18$&$55{,}7$&$+5{,}9$\\
$2{,}1$&$0$&$32$&$3{,}7$&$+0{,}9$&$0$&$16$&$19{,}8$&$+4{,}9$\\
$2{,}5$&$0$&$19$&$2{,}1$&$-10{,}2$&$0$&$9$&$38{,}6$&$-2{,}5$\\
$3{,}0$&$0$&$11$&$1{,}8$&$-1{,}1$&$0$&$5$&$33{,}9$&$-0{,}2$\\
$3{,}5$&$0$&$6$&$57{,}1$&$-0{,}2$&$0$&$3$&$29{,}8$&$-1{,}0$\\
$4{,}0$&$0$&$4$&$39.6$&$-3{,}7$&$0$&$2$&$20{,}5$&$+1{,}7$
\end{tabular}
\end{center}

%
\Article{22}
The preceding experiments were undertaken chiefly to put the law of magnetic action beyond all doubt. They were also meant to show how many terms of the series should be included and what precision the experiments allow. They showed that if we keep the distances from \SourceLeaf{115}falling below four times the length of the needles, two terms of the series suffice\HistoricalNote{12}. In any case, the differences yielded by the calculation must by no means be treated simply as observational errors. Several precautions from which we may expect still closer agreement were not yet ready at that time. Among them are corrections for hourly variations in the intensity of terrestrial magnetism. These must be taken into account with another needle for comparison, following the method we discussed in Article $10$, II. To ascertain the value of terrestrial magnetism insofar as it can be derived from \textit{these} experiments, we add an account of the remaining experiments that bear on it.

For the first needle and the thread from which it hung, the value of the fraction $\frac{\theta}{Tm}$ was found by the method given in Article $8$ to be $=\frac{1}{251{,}96}$. This gives
\[
\frac MT=0{,}0436074
\]
This number uses the meter as the unit of distance. If we prefer to use the millimeter as the unit, we must multiply this number by the cube of one thousand, giving
\[
\frac MT=43607400
\]

For the second needle, experiments carried out on June $28$, exactly like those we discussed for another needle in Article $11$, gave the following result when the millimeter, the milligram and the second of mean solar time were taken as the units.
\[
TM=135457900
\]
Eliminating the quantity $M$ then gives
\[
T=1{,}7625
\]
%
\Article{23}
Whenever experiments are carried out to determine the absolute value $T$ of terrestrial magnetism, it is important to complete them all within a fairly short time, so that there is no reason to fear any appreciable change in the magnetic state of the needles used. In observing the deflections of the movable needle, it is therefore advisable to follow only the first method of Article $20$, using just \SourceLeaf{116}two distinct, suitably chosen distances, provided two terms of the series suffice. Of the several applications of this method, we choose as an example the one to which we devoted the most scrupulous care, measuring the distances with microscopic precision.

The experiments were carried out on $1832$ Sept. $18$ with two instruments, which we will distinguish by the letters $A,B$, and with three needles, which we will distinguish by the numbers $1,2,3$. Needles $1,2$ are the ones called the first and second in Article $11$. The experiments fall into two parts.

First the simultaneous oscillations of needle $1$ in instrument $A$ and needle $2$ in instrument $B$ were observed. The time for one oscillation, reduced to infinitesimal amplitude, was
\begin{center}
\begin{tabular}{lcl}
needle $1$&.\ .\ .\ .\ .\ .&$15''22450$\\
needle $2$&.\ .\ .\ .\ .\ .&$17{,}29995$
\end{tabular}
\end{center}
The former value was inferred from $305$ oscillations and the latter from $264$.

Next needle $3$ was suspended in instrument $A$, while needle $1$ was placed on a straight line perpendicular to the magnetic meridian, both to the east and to the west, in two ways on each side. The deflection of needle $3$ was observed for each position of needle $1$. Repeating these experiments at two different distances $R$ yielded the following values of the angle $v$, understood as in Articles $19$, $21$.
\[
\begin{aligned}
R&=1^{\mathrm m}2,&\qquad v&=3^0\ 42'\ 19''4\\
R'&=1{,}6.&v'&=1\ 34\ 19{,}3
\end{aligned}
\]
The oscillations of needle $2$ in instrument $B$ were also observed during these experiments. The time for one infinitesimal oscillation corresponding to the mean time was inferred from $414$ oscillations and was $=17''29484$.

The times were measured by a chronometer whose daily loss was $=14''24$.

Let $M,m$ denote the moments of free magnetism for needles $1$ and $3$, and let $\theta$ be the torsion constant of the thread in instrument $A$ while it supported needle $1$ or $3$ (their weights are nearly the same). We have
\[
\frac{\theta}{TM}=\frac1{597{,}4}
\]
as in Article $11$, and
\[
\frac{\theta}{Tm}=\frac1{721{,}6}
\]
since needle $3$ was more strongly magnetized than needle $1$.
\par
\SourceLeaf{117}
The moment of inertia of needle $1$ was already known from earlier experiments (see Article $11$). They had yielded $K=4228732400$ with the millimeter and the milligram as units.

The thermometer reading in each of the two rooms where the instruments were set up varied so little throughout the experiments that there is no need to take it into account.

Let us now calculate the results of these experiments to obtain the intensity $T$ of terrestrial magnetism. The variation in the oscillations of needle $2$ reveals a slight change in this intensity. To arrive at a definite value, we will therefore reduce the observed oscillation time of needle $1$ to the mean state of terrestrial magnetism during the second part of the observations. This time requires a further correction for the chronometer's loss and a third for the torsion of the thread. This gives the reduced time of one oscillation of needle $1$
\[
\begin{aligned}
&=15{,}22450\times\frac{17{,}29484}{17{,}29995}\mathpunct{.}\frac{86400}{86385{,}76}\mathpunct{.}\BareRoot{\frac{598{,}4}{597{,}4}}\\
&=15''23530=t
\end{aligned}
\]

From this we obtain the product $TM=\frac{\pi\pi K}{tt}=179770600$. The slight difference between this value and the one we found above in Article $11$ for September $11$ is due both to the change in terrestrial magnetism and to the change in the magnetic state of the needle.

From the observed deflections we obtain
\[
F=\frac{R'^5\operatorname{tang}v'-R^5\operatorname{tang}v}{R'R'-RR}=113056200
\]
if we take the millimeter as the unit. From this we obtain
\[
\frac MT=\frac12F\left(1+\frac{\theta}{Tm}\right)=56606437
\]
Comparing this number with the value of $TM$ finally gives
\[
T=1{,}782088
\]
for the intensity of the horizontal terrestrial magnetic force on September $18$ at $5$ o'clock.

%
\SourceLeaf{118}
\Article{24}
The preceding experiments were made at the observatory. The instruments were placed so as to keep iron as far from them as possible. Even so, there is no doubt that the masses of iron scattered throughout the walls, windows and doors of the building, and even the iron parts of the larger astronomical instruments, in which the Earth's magnetic force itself induces magnetism, have a perceptible effect on the suspended needles. The forces arising from this slightly alter both the direction and the intensity of terrestrial magnetism. Our experiments thus give the intensity as modified at the location of instrument $A$, with this disturbance included in the reading. The modification must remain effectively constant as long as the masses of iron stay in place and the elements of terrestrial magnetism itself, namely its intensity and direction, do not change much. Its size remains unknown, though I would scarcely believe it exceeds one or two hundredths of the total value. It should be fairly easy to determine the size at least approximately by experiment. We would observe the simultaneous oscillations of two needles, one suspended at the usual place in the observatory and the other outdoors at a sufficient distance from the building or any other disturbing masses of iron. The needles would then have to exchange places. So far there has been no opportunity to carry out these experiments. The surest remedy, however, will be a special building for magnetic observations, soon to be erected through royal generosity. Iron will be excluded entirely from its construction.

%
\Article{25}
Besides the experiments just described, we carried out many others of the same kind, though we took much less care with the earlier ones. Still, it will be useful to bring their results together here. We leave out those obtained before the more refined instruments were set up, using cruder means and needles of widely differing dimensions, even though \textit{all} of them gave at least an approximation to the true value. The following values of $T$ were obtained in successive experiments.
\SourceLeaf{119}
\begin{center}
\begin{tabular}{c|l|l}
Number&Date, $1832$&$T$\\
I&May $21$&$1{,}7820$\\
II&May $24$&$1{,}7694$\\
III&June $4$&$1{,}7713$\\
IV&June $24$—$28$&$1{,}7625$\\
V&July $23$, $24$&$1{,}7826$\\
VI&July $25$, $26$&$1{,}7845$\\
VII&Sept. $9$&$1{,}7764$\\
VIII&Sept. $18$&$1{,}7821$\\
IX&Sept. $27$&$1{,}7965$\\
X&Oct. $15$&$1{,}7860$
\end{tabular}
\end{center}
Experiments V—IX were all carried out at the same place, whereas I—IV were carried out at other places. Experiment X is really a mixed case, since the deflections were observed at the usual place and the oscillations elsewhere. Almost equal care was taken with experiments VII and VIII, a little less with IV, V, VI, X, and much less with I—III. Experiments I—VIII used different needles of nearly the same weight and length (the weight was between $400$ and $440$ grams), whereas experiment X used a needle weighing $1062$ grams and measuring $485$ millimeters in length. Experiment IX was undertaken solely to see what degree of precision can be attained with a rather small needle. The needle used weighed only $58$ grams, but otherwise we took no less care than in experiments VII and VIII. There is no doubt that the precision of the observations will increase noticeably if still heavier needles are used, for example, needles weighing up to $2000$ or $3000$ grams.

%
\Article{26}
When the intensity of terrestrial magnetism $T$ is expressed by a \textit{number} $k$, that number is based on a particular unit $V$, namely a force of the same kind. Its relation to the other units given directly is contained in what precedes, though in a somewhat complicated form. It is therefore worth setting out this relation again here, so that we can see in elementary terms how the number $k$ changes if we start from different fundamental units.

\SourceLeaf{120}
\expandafter\def\csname HistoricalNoteText13\endcsname{It will hardly be necessary to point out that the meanings previously assigned to the letters no longer apply here.}
To establish the unit $V$, we had to start from the unit of free magnetism $M$\HistoricalNote{13} and the unit of distance $R$. We set $V$ equal to the force exerted by $M$ at distance $R$.

As the unit $M$ we took the quantity of magnetic fluid that, acting on an equal quantity $M$ at distance $R$, produces a motive force (or a pressure, if you prefer) equal to $W$, the force taken as the unit. That is, it equals the force exerted by the accelerating force $A$ taken as the unit on the mass $P$ taken as the unit.

There are two ways to establish the unit $A$. It can be taken from a similar force given directly, for example from gravity at the place of observation, or from its effect in moving bodies. The latter method, which we followed in our calculations, requires two new units, the unit of time $S$ and the unit of velocity $C$. We take as the unit $A$ the accelerating force that, acting for a time $S$, produces velocity $C$. Finally, we take this velocity to be that of uniform motion over a distance $R$ in time $S$.

Thus the unit $V$ clearly depends on three units, either $R,P,A$ or $R,P,S$.

Suppose we now replace the units $V,R,M,W,A,P,C,S$ with $V',\allowbreak R',\allowbreak M',\allowbreak W',\allowbreak A',\allowbreak P'.\allowbreak\ C',\allowbreak S'$, related to each other in the same way as the previous ones. Suppose also that in the unit $V'$ terrestrial magnetism is expressed by the number $k'$. We must find how it is related to $k$.

If we set
\[
\begin{aligned}
V&=vV'\\
R&=rR'\\
M&=mM'\\
W&=wW'\\
A&=aA'\\
P&=pP'\\
C&=cC'\\
S&=sS'
\end{aligned}
\]
then $v,r,m,w,a,p,c,s$ are pure numbers, and we have
\SourceLeaf{121}
\[
\begin{aligned}
kV&=k'V'\quad\text{or}\quad kv=k'\\
v&=\frac m{rr}\\
\frac{mm}{rr}&=w=pa\\
a&=\frac cs\\
c&=\frac rs
\end{aligned}
\]
Combining these equations gives
\[
\begin{aligned}
\text{I.}\qquad k'&=k\BareRoot{\frac p{rss}}\\
\text{II.}\qquad k'&=k\BareRoot{\frac{pa}{rr}}
\end{aligned}
\]
As long as we keep to the method we followed in our calculations, we must use the first formula. If, for example, we take the meter and gram as units in place of the millimeter and milligram, then $r=\frac1{1000}$ and $p=\frac1{1000}$, so that $k'=k$. If we take the Paris line and the Berlin pound, we have $r=\frac1{2{,}255829}$ and $p=\frac1{467711{,}4}$, so that $k'=0{,}002196161k$. Thus, for example, experiments VIII yield the value $T=0{,}0039131$.

If we prefer to follow the other method and take gravity as the unit of accelerating forces, we set $a=\frac1{9811{,}63}$ for the Göttingen observatory. As long as we keep the millimeter and milligram, the numbers $k$ must then be multiplied by $0{,}01009554$, and any changes to those units must be handled according to formula II.

%
\Article{27}
To obtain the absolute intensity, the intensity $T$ of the horizontal terrestrial magnetic force must be multiplied by the secant of the inclination. The observations of the distinguished \textsc{Humboldt} showed that the inclination varies in Göttingen and is decreasing in our time. In December $1805$ he found $69^0\ 29'$, and in September $1826$ he found $68^0\ 29'\ 26''$. On June $23$, $1832$, I myself found $68^0\ 22'\ 52''$ with the same inclination instrument that the late \textsc{Mayer} had once used. This seems to indicate a slowing of the decrease. I would, however, put less trust in this observation, both because the instrument was less perfect and because the observation was made in the observatory, where it was inadequately protected from disturbance by masses of iron. This quantity, too, will receive closer attention in future.
%
\SourceLeaf{122}
\Article{28}
In this treatise we have followed the commonly accepted way of explaining magnetic phenomena, both because it fully accounts for them and because it uses much simpler calculations than the account that attributes magnetism to galvano-electric circuits around the particles of the magnetic body. Our intention was to leave judgment open on this other account, which certainly has several points in its favor. It would have been premature to take a position, since the law of mutual action between the elements of such circuits still seems insufficiently understood. Whatever account of purely magnetic and electromagnetic phenomena is adopted in future, it must in every case lead to the same result as the usual account for the purely magnetic phenomena. What we have developed in this treatise by following that account can change in form alone, while its substance remains the same.
%
\clearpage
\thispagestyle{empty}\SourceLeaf{123}
\pdfbookmark[0]{General Theory of Terrestrial Magnetism. Title}{en-erdmagnetismus-title}\hypertarget{en-erdmagnetismus-title}{}\zlabel{en-erdmagnetismus-title}
\begin{center}
\vspace*{1in}
{\Large GENERAL THEORY\par}
\bigskip
OF\par
\bigskip
{\Large TERRESTRIAL MAGNETISM\par}
\vspace{.5in}
{\small BY\par}
\bigskip
CARL FRIEDRICH GAUSS.\par
\vfill
\rule{.8\textwidth}{.3pt}\par
\medskip
{\small Resultate aus den Beobachtungen des magnetischen Vereins im Jahre 1838.\par
Edited by \textsc{Gauss} and \textsc{Weber}. Leipzig 1839.\par}
\medskip
\rule{.8\textwidth}{.3pt}\par
\end{center}
\clearpage
%
\SourceLeaf{124}\SourceLeaf{125}
\fancyhead[L]{\small General Theory of Terrestrial Magnetism}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{en-erdmagnetismus-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\pdfbookmark[0]{General Theory of Terrestrial Magnetism}{en-erdmagnetismus-body}\hypertarget{en-erdmagnetismus-body}{}\zlabel{en-erdmagnetismus-body}
\par\medskip
\centerline{GENERAL THEORY}
\centerline{OF}
\centerline{TERRESTRIAL MAGNETISM.}
\medskip
The tireless zeal with which people have lately sought to investigate the direction and strength of the Earth's magnetic force in every part of its surface is all the more heartening as the purely scientific interest behind it becomes clearer. For navigation, it is indeed important to know the line of declination as thoroughly as possible. Navigation requires nothing beyond that and has scarcely any interest in the rest. Science gladly serves material interests as well, but its scope is wider and it calls for equal effort on every aspect of its inquiry.

The results of magnetic observations are usually represented on maps of the Earth by three systems of lines, which have been called isogonic, isoclinic, and isodynamic lines. Their shapes and positions change considerably over time, so a single drawing shows the state of the phenomenon only at a particular moment. \textsc{Halley}'s declination map differs greatly from \textsc{Barlow}'s representation in 1833, and \textsc{Hansteen}'s inclination map for 1780 already differs greatly from the present position of the isoclinic lines. Attempts to map the intensity are too recent for similar changes \SourceLeaf{126}to be demonstrated in it yet, though such changes will undoubtedly occur in time. All these maps still have gaps to a greater or lesser extent, or are unreliable in places. Even if the inaccessibility of some parts of the Earth's surface keeps the maps from becoming quite complete, there is hope that they will come much closer to completeness in rapid strides.

Viewed from the higher standpoint of science, however, assembling as complete an account of the phenomena as observation allows is still short of the actual goal. It is much like what an astronomer has done after observing, for example, the apparent path of a comet on the celestial sphere. There are only building stones and no building until the intricate phenomena have been brought under a single principle. The astronomer's main work begins only after the celestial body has passed out of sight. Relying on the law of gravitation, the astronomer calculates the elements of its true orbit from the observations and can even predict its further course with certainty. In the same way, the physicist should undertake, at least as far as the different and in some respects less favorable circumstances permit, to investigate the fundamental forces that produce the phenomena of terrestrial magnetism, both how they act and what their magnitudes are. The physicist should bring the observations, as far as they extend, under these elements and thus be able to anticipate the phenomena, at least with some degree of reliable approximation, in regions that observation has been unable to reach. In any event, it is worth keeping this highest goal in sight and trying to open up the paths that lead to it, even though the great imperfection of the available data still allows only a very rough approximation to the goal itself.

I do not intend to discuss the earlier unsuccessful attempts whose authors thought they could guess the answer to the great riddle without any physical basis. A physical basis can be granted only to attempts that treat the Earth as a real magnet and base the calculation solely on the established way a magnet acts at a distance. But all attempts of this kind so far have one feature in common. Instead of first asking \textit{how} this great magnet must be constituted to account for the phenomena, with an open mind as to whether its constitution would prove \SourceLeaf{127}simple or highly complex, they took a particular simple constitution as their starting point and tested whether the phenomena were compatible with that hypothesis. This merely repeats what the history of astronomy and the natural sciences tells us about the beginnings of so much of our knowledge.

The simplest hypothesis of this kind assumes a single very small magnet at the Earth's center. More precisely, since hardly anyone seriously believed such a magnet actually existed, it assumes that magnetism is distributed through the Earth so that its total outward action is equivalent to that of an imaginary infinitely small magnet. This is much like gravitation toward a homogeneous sphere being equivalent to attraction by an equal mass concentrated at its center. On this assumption, the Earth's magnetic poles are the two points where the extended magnetic axis of that central magnet intersects the Earth's surface. At these points the magnetic needle stands vertical and the intensity is greatest. On the great circle midway between the two poles, the magnetic equator, the inclination is $=0$ and the intensity is half what it is at the poles. Between the magnetic equator and a pole, both inclination and intensity depend only on the distance from that equator, the magnetic latitude, with the tangent of the inclination equal to twice the tangent of this latitude. Finally, the horizontal needle everywhere points along a great circle drawn toward the northern magnetic pole. Nature agrees with all these necessary consequences of the hypothesis only roughly. In reality the line of zero inclination is a curve of double curvature rather than a great circle. Equal inclinations do not give equal intensities. The directions of the horizontal needle are far from all converging on a single point, and so on. Even a cursory look therefore suffices to show that the hypothesis must be rejected. Yet one of the propositions above is still used as an approximation to determine the position of the line of zero inclination from observations made some distance from it, where the inclinations are moderate.

Eighty years ago \textsc{Tobias Mayer} had already \SourceLeaf{128}started from a similar hypothesis, with the difference that he placed the infinitely small magnet about one seventh of the Earth's radius from the center. Presumably to avoid complicating the calculation further, he retained the otherwise wholly arbitrary restriction that the plane perpendicular to the magnet's axis should pass through the Earth's center. In this way he found quite good agreement between his calculation and the observed declinations and inclinations, admittedly at only a very small number of places. A more extensive test would soon have shown, however, that this hypothesis could represent the full range of phenomena of these two elements little better than the first one. As is well known, there were as yet no intensity measurements at all.

\expandafter\def\csname HistoricalNoteText14\endcsname{For declination there is even one case of a difference exceeding 29 degrees. It is only fair, however, to judge the error of the calculation by the actual difference between the calculated and observed directions as a whole. The number of degrees of declination by itself does not give that difference, which is $11\frac{1}{2}$ degrees at the place in question.}
\textsc{Hansteen} went a step further by trying to fit the hypothesis of \textit{two} infinitely small magnets of unequal position and strength to the phenomena. The decisive test of whether a hypothesis is admissible is always to compare the results it yields with experience. \textsc{Hansteen} compared his hypothesis with observations at 48 different places. Intensity was also determined at only 12 of them, and all three elements are available at only 6. We still find discrepancies between calculation and observation, reaching nearly 13 degrees in inclination\HistoricalNote{14}.

If we find discrepancies of this size incompatible with what a satisfactory theory must provide, we cannot avoid concluding that the Earth's magnetic constitution cannot be represented by a concentration in one or a pair of individual infinitely small magnets. It remains possible that a \textit{greater} number of such imaginary magnets might eventually yield satisfactory agreement. Whether it would be advisable to solve the problem in that form is an entirely different question. Indeed, the calculations, already so \SourceLeaf{129}extremely laborious with two magnets, seem likely to present insurmountable practical difficulties for a considerably greater number. The best course will be to abandon this path altogether, which inevitably brings to mind. the attempts to explain planetary motions by piling up more and more epicycles.

In the present treatise I will develop the general theory of terrestrial magnetism independently of all particular hypotheses about the distribution of the magnetic fluid within the Earth, and I will also report the results I obtained from the first application of the method. Imperfect as these results must be, they can still give some idea of what may be hoped for in the future, once reliable and complete observations from every part of the Earth can serve as the basis for refining them more closely and repeatedly.

%
\Article{1}
At any place on Earth, the force that gives a definite direction to a magnetic needle suspended at its center of gravity is called the Earth's magnetic force, insofar as the seat of its cause can be sought only in the body of the Earth itself. This assumes that every extraneous cause capable of acting on the needle has been removed, such as a nearby artificial magnet or a nearby conductor carrying a galvanic current. It is indeed an open question whether the immediate causes of the regular and irregular hourly changes in this force might lie outside the body of the Earth. We may hope that the general attention natural scientists are now giving to these phenomena will yield significant insight in the future. But we must remember that these changes are comparatively very small. There must therefore be a much stronger, persistently acting principal force, which we take to have its seat in the Earth itself. It follows at once that the observational basis for investigating this principal force ought properly to be freed from those anomalous changes. This can only be done by taking \SourceLeaf{130}averages from numerous sustained observations. As long as such results, free of these changes, are unavailable for a large number of points across the entire surface of the Earth, the best that can be achieved is an approximation in which differences of the order of these anomalies may remain.

\Article{2}
The premise of our investigation is that the Earth's magnetic force is the combined action of the magnetized parts of the Earth's body. We picture magnetization as a separation of the magnetic fluid. Once we adopt this picture, the way these fluids act belongs among established physical facts. Like kinds of fluid repel and unlike kinds attract, inversely as the square of the distance. Replacing this picture with \textsc{Ampère}'s, which dispenses with magnetic fluids and holds that magnetism consists solely in persistent galvanic currents in the smallest parts of bodies, would change nothing in the results. The same would hold if we attributed terrestrial magnetism to a mixed cause, arising partly from separation of the magnetic fluids within the Earth and partly from galvanic currents within it. As is well known, for any galvanic current we can substitute a particular distribution of magnetic fluids on a surface bounded by the line of the current, such that it exerts exactly the same magnetic action as the galvanic current at every point of the space outside.

\Article{3}
To measure the magnetic fluids, we take as the positive unit, as in \textit{Intensitas vis magneticae} etc., that quantity of northern fluid which, at the distance chosen as the unit, exerts a motive force equal to the chosen unit of force on an equal quantity of the same fluid. When we speak simply of the magnetic force at any point in space due to magnetic fluid elsewhere, we always mean \SourceLeaf{131}the motive force exerted there on a unit of positive magnetic fluid. In this sense, therefore, the magnetic fluid $\mu$, thought of as concentrated at a single point, exerts at the distance $\rho$ the magnetic force $\frac{\mu}{\rho\rho}$, repelling or attracting along the straight line $\rho$ according as $\mu$ is positive or negative. Let $a,b,c$ denote the coordinates of $\mu$ with respect to three axes intersecting one another at right angles, and $x,y,z$ the coordinates of the point at which the force is exerted, so that $\rho=\BareRoot{((x-a)^2+(y-b)^2+(z-c)^2)}$. If we resolve the force parallel to the coordinate axes, its components are
\[
\frac{\mu(x-a)}{\rho^3},\qquad \frac{\mu(y-b)}{\rho^3},\qquad \frac{\mu(z-c)}{\rho^3}
\]
which, as is easily seen, equal the partial derivatives of $-\frac{\mu}{\rho}$ with respect to $x,y$ and $z$.

If, in addition to $\mu$, other portions of magnetic fluid, $\mu',\mu'',\mu'''$ and so on, act while concentrated at points whose distances from the point of action are respectively $\rho',\rho'',\rho'''$ and so on, then the components of the total magnetic force that results, parallel to the coordinate axes, equal the partial derivatives of
\[
-\left(\frac{\mu}{\rho}+\frac{\mu'}{\rho'}+\frac{\mu''}{\rho''}+\frac{\mu'''}{\rho'''}+\text{etc.}\right)
\]
with respect to $x,y$ and $z$.

%
\Article{4}
It is now easy to see what magnetic force the Earth exerts at each point in space, however the magnetic fluids within it may be distributed. Imagine the entire volume of the Earth, insofar as it contains free magnetism, that is, separated magnetic fluids, divided into infinitely small elements. Let $\mathrm{d}\mu$ denote in general the quantity of free magnetic fluid in each element, with southern fluid always taken as negative. Let $\rho$ be the distance of $\mathrm{d}\mu$ from an arbitrary point in space with rectangular coordinates $x,y,z$. Finally, let $V$ be the sum of the terms $\frac{\mathrm{d}\mu}{\rho}$ with sign reversed, taken over all the magnetic particles of the Earth. or let
\SourceLeaf{132}
\[
V=-\int\frac{\mathrm{d}\mu}{\rho}
\]
Thus $V$ has a definite value at each point in space. It is a function of $x,y,z$, or of any other three variables by which the points of space are distinguished. The magnetic force $\psi$ at each point in space, and the components $\xi,\eta,\zeta$ obtained by resolving $\psi$ parallel to the coordinate axes, are then given by the formulas
\[
\xi=\frac{\mathrm{d}V}{\mathrm{d}x},\quad \eta=\frac{\mathrm{d}V}{\mathrm{d}y},\quad \zeta=\frac{\mathrm{d}V}{\mathrm{d}z},\quad \psi=\BareRoot{(\xi\xi+\eta\eta+\zeta\zeta)}
\]

\Article{5}
The first step is to derive some general propositions independent of the form of the function $V$, remarkable for their simplicity and elegance.

The total differential of $V$ is
\[
\begin{aligned}
\mathrm{d}V&=\frac{\mathrm{d}V}{\mathrm{d}x}\cdot\mathrm{d}x+\frac{\mathrm{d}V}{\mathrm{d}y}\cdot\mathrm{d}y+\frac{\mathrm{d}V}{\mathrm{d}z}\cdot\mathrm{d}z\\
&=\xi\,\mathrm{d}x+\eta\,\mathrm{d}y+\zeta\,\mathrm{d}z
\end{aligned}
\]

Let $\mathrm{d}s$ denote the distance between the two points to which $V$ and $V+\mathrm{d}V$ refer, and $\theta$ the angle that the direction of the magnetic force $\psi$ makes with $\mathrm{d}s$. Then
\[
\mathrm{d}V=\psi\cos\theta\cdot\mathrm{d}s
\]
because $\frac{\xi}{\psi},\frac{\eta}{\psi},\frac{\zeta}{\psi}$ are the cosines of the angles that the direction of $\psi$ makes with the coordinate axes, while $\frac{\mathrm{d}x}{\mathrm{d}s},\frac{\mathrm{d}y}{\mathrm{d}s},\frac{\mathrm{d}z}{\mathrm{d}s}$ are the cosines of the angles between $\mathrm{d}s$ and the same axes. Thus $\frac{\mathrm{d}V}{\mathrm{d}s}$ equals the force projected onto the direction of $\mathrm{d}s$. The same follows directly from the equation $\frac{\mathrm{d}V}{\mathrm{d}x}=\xi$ once we recall that the coordinate axes can be chosen arbitrarily.

\Article{6}
Suppose two points in space, $P^0,P'$, are joined by an arbitrary line, with $\mathrm{d}s$ representing an unspecified element. Let $\theta$, as before, denote the angle between $\mathrm{d}s$ and the direction of the \SourceLeaf{133}magnetic force there, and $\psi$ its intensity. Then
\[
\int\psi\cos\theta\cdot\mathrm{d}s=V'-V^0
\]
if the integration is taken along the entire line and $V^0,V'$ denote the values of $V$ at the endpoints.

The following corollaries of this fruitful proposition deserve special mention.

I. The integral $\int\psi\cos\theta\cdot\mathrm{d}s$ has the same value along any path from $P^0$ to $P'$.

II. The integral $\int\psi\cos\theta\cdot\mathrm{d}s$, taken along the entire length of any line that returns to its starting point, is always $=0$.

III. Along a closed line, unless $\theta=90^0$ throughout, some of the values of $\theta$ must be less and some greater than $90^0$.

\Article{7}
\expandafter\def\csname HistoricalNoteText15\endcsname{If the function $V$ could have any arbitrarily chosen form, then in special cases a maximum or minimum value of $V$ could correspond to an isolated point or an isolated line, with only smaller or only larger values all around it. It could also correspond to a surface with smaller or larger values on \textit{both} sides at once. The conditions imposed on the function $V$, however, rule out these exceptional cases. A full treatment of the subject is unnecessary for our present purpose and must be left for another occasion.}
The surface on which $V$ has the same definite value $=V^0$ at every point separates the points of space at which $V$ is greater than $V^0$ from those at which it is less than $V^0$\HistoricalNote{15}. It follows readily from the proposition in Article 5 that at each point of this surface the magnetic force is perpendicular to the surface, directed toward the side on which the larger values of $V$ occur. Let $\mathrm{d}s$ be an infinitely small line perpendicular to the surface and $V^0+\mathrm{d}V^0$ the value of $V$ at its other endpoint. Then the intensity of the magnetic force is $=\frac{\mathrm{d}V^0}{\mathrm{d}s}$. All the points at which $V=V^0+\mathrm{d}V^0$ form a second surface infinitely close to the first. At the various places throughout the intervening space, the intensity of the magnetic force is inversely proportional to the distance between the two surfaces. If $V$ is made to vary by infinitely small but equal steps, this gives a system \SourceLeaf{134}of surfaces dividing space into infinitely thin layers. The inverse proportionality of layer thickness to magnetic force intensity then holds at different places in one and the same layer as well as across different layers.

\Article{8}
We now consider how the values of $V$ behave on the Earth's surface.

At a point $P$ on the Earth's surface, let $\psi$ be the intensity and $PM$ the direction of the total magnetic force. Let $\omega$ be the intensity and $PN$ the direction of the force projected onto the horizontal plane. Equivalently, $PN$ is the direction of the magnetic meridian, taken from the south pole of the magnetic needle toward its north pole. Let $i$ be the angle between $PM$ and $PN$, or the inclination. Let $\theta,t$ be the angles between the element $\mathrm{d}s$ of a line lying on the Earth's surface and the directions $PM,PN$. Finally, let $V$ and $V+\mathrm{d}V$ correspond to the starting point and endpoint of $\mathrm{d}s$. We therefore have
\[
\cos\theta=\cos i\cos t,\qquad \omega=\psi\cos i
\]
and the equation in Article 5 becomes
\[
\mathrm{d}V=\omega\cos t\cdot\mathrm{d}s
\]

Suppose, then, that two points $P^0,P'$ on the Earth's surface, at which $V$ has the values $V^0,V'$, are joined by a line lying entirely on the Earth's surface, and that $\mathrm{d}s$ denotes an unspecified element of this line. Then
\[
\int\omega\cos t\cdot\mathrm{d}s=V'-V^0
\]
if the integration is taken along the entire line. Clearly, three corollaries quite similar to those given in Article 6 also apply here.

I. The integral $\int\omega\cos t\,\mathrm{d}s$ has the same value along any path on the Earth's surface from $P^0$ to $P'$.

II. The integral $\int\omega\cos t\cdot\mathrm{d}s$ along the entire length of a closed line lying on the Earth's surface is always $=0$.

III. Along such a closed line, unless \SourceLeaf{135}$t=90^0$ throughout, some of the values of $t$ must necessarily be acute and some obtuse.

\Article{9}
Propositions I and II of the preceding article (which are really only two different ways of expressing the same thing) can be tested, at least approximately, against actual observations. Let $P^0P'P''....P^0$ be a polygon on the Earth's surface whose sides are the shortest lines between their endpoints. Thus, if we treat the Earth here as spherical, the sides are arcs of great circles. Let $\omega^0,\omega',\omega''$ and so on be the intensities of the horizontal magnetic force at the points $P^0,P',P''$ and so on. Further, let $\delta^0,\delta',\delta''$ and so on be the declinations, which we may take in the usual way as positive west of north and negative east of north. Finally, let $(01)$ be the azimuth of the line $P^0P'$ at $P^0$, measured in the usual way from south in the direction of west. Likewise, let $(10)$ be the azimuth of the same line taken in reverse at $P'$, and so on.

Note. that $t$ changes continuously along each side of the polygon but jumps at the vertices, so that it has two different values there. For example, at $P'$ the quantity $t$ has

the value $(10)+\delta'$ when $P'$ is the endpoint of $P^0P'$,

the value $180^0+(12)+\delta'$ when $P'$ is the starting point of $P'P''$.

As an approximate value for the integral $\int\omega\cos t\cdot\mathrm{d}s$ along $P^0P'$, we can take
\[
\tfrac12(\omega^0\cos t^0+\omega'\cos t')\cdot P^0P'
\]
where $t^0,t'$ denote the values of $t$ at $P^0$ as the starting point and at $P'$ as the endpoint of $P^0P'$. This approximation is all that can be obtained insofar as the values of $\omega$ and $t$ are available only at the endpoints $P^0,P'$. The shorter the line, the more justified the approximation. In our notation, the expression given is
\[
=\tfrac12\{\omega'\cos((10)+\delta')-\omega^0\cos((01)+\delta^0)\}\cdot P^0P'
\]
Similarly, the approximate value of the integral along $P'P''$ is
\SourceLeaf{136}
\[
=\tfrac12\{\omega''\cos((21)+\delta'')-\omega'\cos((12)+\delta')\}\cdot P'P''
\]
and so on around the entire polygon.

For a triangle, then, our proposition gives the approximately correct equation
\[
\begin{aligned}
&\omega^0\{P^0P'\cos((01)+\delta^0)-P^0P''\cos((02)+\delta^0)\}\\
{}+{}&\omega'\{P'P''\cos((12)+\delta')-P^0P'\cos((10)+\delta')\}\\
{}+{}&\omega''\{P^0P''\cos((20)+\delta'')-P'P''\cos((21)+\delta'')\}\\
={}&0
\end{aligned}
\]

Clearly, the units of intensity and distance in this equation are arbitrary.

%
\Article{10}
To illustrate the formula, let us apply it to the magnetic elements for
\begin{center}
\begin{tabular}{l|l|l|l}
Göttingen&$\delta^0=18^0\ 38'$&$i^0=67^0\ 56'$&$\psi^0=1{,}357$\\
Milan&$\delta'=18\ 33$&$i'=63\ 49$&$\psi'=1{,}294$\\
Paris&$\delta''=22\ 4$&$i''=67\ 24$&$\psi''=1{,}348$
\end{tabular}
\end{center}
This yields
\[
\begin{aligned}
\omega^0&=0{,}50980\\
\omega'&=0{,}57094\\
\omega''&=0{,}51804
\end{aligned}
\]
If we take the following geographical positions as the basis,
\begin{center}
\begin{tabular}{l|l|l}
Göttingen&$51^0\ 32'$ latitude&$9^0\ 58'$ longitude from Greenwich\\
Milan&$45\ 28$&$9\ 9$\\
Paris&$48\ 52$&$2\ 21$
\end{tabular}
\end{center}
and carry out the calculation as for a spherical surface, we find
\[
\begin{aligned}
\left.\begin{aligned}(01)&=5^0\ 11'\ 31''\\(10)&=184\ 35\ 35\end{aligned}\right\}&\quad P^0P'=6^0\ 5'\ 20''\\[4pt]
\left.\begin{aligned}(12)&=128\ 47\ 31\\(21)&=303\ 48\ 1\end{aligned}\right\}&\quad P'P''=5\ 44\ 6\\[4pt]
\left.\begin{aligned}(20)&=238\ 20\ 20\\(02)&=64\ 10\ 12\end{aligned}\right\}&\quad P^0P''=5\ 32\ 4
\end{aligned}
\]
\par\SourceLeaf{137}
Substituting these values and the values above for $\delta^0,\delta',\delta''$ into our equation, with distances expressed in arcseconds, gives
\[
0=17556\omega^0+2774\omega'-20377\omega''
\]
or
\[
\omega''=0{,}86158\omega^0+0{,}13613\omega'
\]
The observed horizontal intensities in Göttingen and Milan thus give $\omega''=0{,}51696$ for Paris, in almost exact agreement with the observed value $0{,}51804$.

It is also easy to see that, if one is willing to replace the distances $P^0P'$ and so on by their sines, the formula above can be expressed directly in terms of the geographical longitudes and latitudes of the places.

%
\Article{11}
The line on the Earth's surface along which $V$ has the same definite value $=V^0$ at every point generally separates the parts of that surface where $V$ is greater than $V^0$ from those where it is smaller. At every point on this line the horizontal magnetic force is evidently perpendicular to it and points toward the side where the larger values of $V$ occur. Let $\mathrm{d}s$ be an infinitely small line in this direction and $V^0+\mathrm{d}V^0$ the value of $V$ at its other endpoint. Then $\frac{\mathrm{d}V^0}{\mathrm{d}s}$ is the intensity of the horizontal magnetic force at that place. Here too, all the points corresponding to the value $V=V^0+\mathrm{d}V^0$ form a second line infinitely close to the first, marking off a \textit{zone} on the Earth's surface in which the values of $V$ lie between $V^0$ and $V^0+\mathrm{d}V^0$, and in which the horizontal intensity is inversely proportional to the width of the zone. Thus, if $V$ is made to vary by infinitely small but equal steps from its smallest value on the Earth's surface to its largest, the entire surface is divided into infinitely many infinitely narrow zones. The horizontal magnetic force is everywhere perpendicular to their dividing lines, and its intensity is inversely proportional to the width of the zones at the places in question. The two extreme values of $V$ then correspond to two points enclosed by the zones, at which the horizontal force becomes $=0$ and \SourceLeaf{138}the total magnetic force can therefore only be vertical. These points are called the Earth's magnetic poles.

The lines dividing the zones are the intersections of the surfaces considered in Article 7 with the Earth's surface. At the poles these surfaces only touch it.

\Article{12}
The form of the system of lines described in the preceding article is really only the simplest type. It might admit a variety of exceptions if every possible distribution of magnetism within the Earth were taken into account. We shall confine ourselves here to a few remarks explaining the exceptions. especially since, given the Earth's \textit{actual} magnetic constitution, the system of lines on its surface does have that form. It certainly admits no large-scale exceptions and may at most have an isolated local exception here and there.

Some physicists have put forward the view that the Earth has two magnetic north poles and two south poles. Yet the most essential condition seems to have been left unmet. No \textit{precise} definition was first given of what was to count as a magnetic pole. We shall use this name for every point on the Earth's surface where the horizontal intensity is $=0$. Generally speaking, the inclination there is therefore $=90^0$. This also includes the singular case, if it should occur, where the total intensity is $=0$. If one wished to call the places where the total intensity attains a maximum magnetic poles, meaning a value greater than at every point in its immediate vicinity, one must keep in mind how different that is from the definition we have given. Such points have no necessary connection with the former ones in either location or number, and using the same name for things of different kinds leads to confusion.

Leaving aside the Earth's actual constitution and taking the question in general, more than two magnetic poles can indeed exist. But it seems to have gone unnoticed that if, for example, there are two north poles, there must also be a third point between them \SourceLeaf{139}that is likewise a magnetic pole, though strictly it is neither a north pole nor a south pole, or, if one prefers, both at once.

The best way to clarify this is to consider our system of lines.

\expandafter\def\csname HistoricalNoteText16\endcsname{Even if taken to be infinitely small, these rings need not be circular and are generally elliptical. The direction of the magnetic needle normal to them therefore coincides with the direction toward $P^*$ at only four places on each ring. One can consequently make substantial errors by taking the intersection of two compass directions extended from considerable distances to be $P^*$ without further inquiry.}
\expandafter\def\csname HistoricalNoteText17\endcsname{We follow the usual terminology here, which gives that name to the point located by Captain Ross, although it is strictly a south pole insofar as the Earth itself is regarded as a magnet.}
If the function $V$ has at a point $P^*$ on the Earth's surface a maximum value $V^*$, with smaller values all around, a series of values decreasing step by step will correspond to a system of rings. Each ring encloses all the preceding ones and the point $P^*$. On every one of these rings, the horizontal magnetic force, or the north pole of the magnetic needle, will point \textit{inward}\HistoricalNote{16}. This is the distinguishing feature of a magnetic north pole{\GaussNewcommand{\thefootnote}{**)}\HistoricalNote{17}}. The rings can clearly be taken so small, or the corresponding values of the function $V$ so close to $V^*$, that any other given point still lies outside.

Let $S$ denote the set of all points on the Earth's surface where the value of $V$ is greater than a given quantity $W$. Clearly, $S$ forms either a single connected region of the surface or several separated regions. \textit{On} the boundary line or lines separating it from the remaining parts, where $V$ is smaller than $W$, we have $V=W$. As $W$ decreases or increases, that region expands or contracts.

Suppose now that $P^{**}$ is a second point of the same kind as $P^*$, so that $V$ has a maximum value $=V^{**}$ there as well. As noted above, we can assign the quantity $W$ a value smaller than $V^*$ and so close to it that $P^{**}$ falls outside the part of $S$ in which $P^*$ lies. Suppose, as we may, that $V^{**}$ is at least as large as $V^*$ and thus also larger than $W$. Then \SourceLeaf{140}$P^{**}$ must also belong to a part of $S$. Therefore $P^*$ and $P^{**}$ both lie in $S$, but in separate parts of $S$.

On the other hand, we can clearly take $W$ so small that $P^*$ and $P^{**}$ lie in one connected part of $S$, since, if we take $W$ small enough, $S$ can cover the whole surface of the Earth.

Now let $W$ pass step by step through all the values from the first to the second. There must be a last value $V^{***}$ for which $P^*,P^{**}$ still lie in separate parts of $S$. As soon as $W$ decreases further, these parts merge into one.

If this merging occurs at a single point $P^{***}$. then the boundary line on which $V=V^{***}$ has the shape of a figure eight that crosses itself at that point, and it is easy to see that the horizontal intensity there must be $=0$. Indeed, that crossing either takes place at a measurable angle or it does not. In the first case, the horizontal force, if it were other than $=0$, would have to be normal to two different tangents, which is absurd. In the second case, the two halves of the figure eight would touch at $P^{***}$, or have the same tangent. The force normal to that tangent could point only toward the interior of one of the two regions enclosed by the figure eight. This is a contradiction, since the value of $V$ increases toward both sides. Thus $P^{***}$ is a true magnetic pole by our definition. It must be regarded as a south pole with respect to the nearest points inside the two loops of the figure eight and as a north pole with respect to the points outside. Figure 1 can illustrate this form of the system of lines.

If the merging occurs at two different places at once, what we have just proved for one point holds for both. It is easy to see that an island-shaped region will then form inside the region enclosing $P^*$ and $P^{**}$. As $W$ continues to decrease, it will grow narrower and must eventually shrink to a true south pole.

Something similar holds if the merging occurs simultaneously at three or more separate points. If it takes place all at once along an entire line, the horizontal force must also vanish at every point of that line.

\SourceLeaf{141}It is also clear that assuming two \textit{south poles} likewise requires the existence of a third pole point, which is neither a south pole nor a north pole, or rather both at once.

\Article{13}
What was developed in the preceding article makes it easy to see. how several conceivable exceptions to the simplest type of our system of lines can arise. All the points corresponding to a given value of $V$ may form a line consisting of several pieces, each of which closes on itself but is completely separate from the others. They may form a line that crosses itself. Finally, they may form a line bordered on both sides by regions of the surface where $V$ is larger than on the line, or by regions where it is smaller on both sides.

We can say that the Earth has no appreciable large-scale departures of this kind from the simplest type. But local departures are quite conceivable where magnetic masses lie just beneath the Earth's surface. At a somewhat considerable distance they no longer have an appreciable effect, but in their immediate vicinity their effect may be strong enough to overwhelm and mask the regularly varying terrestrial magnetic force. In the simplest case, the system of lines in such a region could have the form shown in the $2^{\mathrm{nd}}$ figure.

%
\Article{14}
Having described the relations of the horizontal magnetic force geometrically, we now develop a way to calculate them. On the Earth's surface $V$ becomes a function of just two variables. We take these to be geographical longitude reckoned eastward from an arbitrary initial meridian and the distance from the north pole. We denote the former by $\lambda$ and the latter, the complement of geographical latitude, by $u$. If we regard the Earth as formed by rotating an ellipse with semimajor axis $=R$ and semiminor axis $=(1-\varepsilon)R$ about the latter axis, the length of an element of the meridian is
\SourceLeaf{142}
\[
=\frac{(1-\varepsilon)^2R\cdot\mathrm{d}u}{(1-(2\varepsilon-\varepsilon\varepsilon)\cos u^2)^{\frac32}}
\]
and the length of an element of the parallel is
\[
=\frac{R\sin u\cdot\mathrm{d}\lambda}{\BareRoot{(1-(2\varepsilon-\varepsilon\varepsilon)\cos u^2)}}
\]

If the horizontal magnetic force is resolved into two parts, one, $X$, acting along the terrestrial meridian and the other, $Y$, perpendicular to it, and if $X$ is taken as positive when it points north and $Y$ as positive when it points west, we obtain
\[
\begin{aligned}
X&=-\frac{(1-(2\varepsilon-\varepsilon\varepsilon)\cos u^2)^{\frac32}}{(1-\varepsilon)^2}\cdot\frac{\mathrm{d}V}{R\mathrm{d}u}\\
Y&=-\BareRoot{(1-(2\varepsilon-\varepsilon\varepsilon)\cos u^2)}\cdot\frac{\mathrm{d}V}{R\sin u\cdot\mathrm{d}\lambda}
\end{aligned}
\]
The total horizontal force is then
\[
=\BareRoot{(XX+YY)}
\]
and the tangent of the declination is
\[
=\frac YX
\]

If the square of the flattening $\varepsilon$ is neglected, these expressions become
\[
\begin{aligned}
X&=-(1+(2-3\cos u^2)\varepsilon)\cdot\frac{\mathrm{d}V}{R\mathrm{d}u}\\
Y&=-(1-\varepsilon\cos u^2)\cdot\frac{\mathrm{d}V}{R\sin u\cdot\mathrm{d}\lambda}
\end{aligned}
\]
or, if the flattening is left out altogether,
\[
X=-\frac{\mathrm{d}V}{R\mathrm{d}u}\qquad Y=-\frac{\mathrm{d}V}{R\sin u\cdot\mathrm{d}\lambda}
\]

The observations available so far are still far too scanty, and most of them far too rough, to make it advisable at present to account for the spheroidal shape of the Earth. Doing so would pose no difficulty in itself, but it would \SourceLeaf{143}greatly complicate the calculations to no benefit. We shall therefore keep to the formulas last given and treat the Earth as a sphere whose radius is $=R$.

%
\Article{15}
If $X$ is expressed by a given function of $u$ and $\lambda$, then $Y$ can be derived from it a priori. Set the integral $\int_0^u X\mathrm{d}u=T$, treating $\lambda$ as constant during integration. Clearly, if we differentiate with respect to $u$ in the same way, we obtain $\frac{\mathrm{d}(V+RT)}{\mathrm{d}u}=0$, so $V+RT$ is independent of $u$, or, equivalently, constant at all points of any one meridian. It must therefore be constant everywhere, since all meridians meet at the poles. If we set the value of $V$ at the north pole $=V^*$, we obtain
\[
T=\frac{V^*-V}{R}
\]
and hence
\[
Y=\frac{\mathrm{d}T}{\sin u\cdot\mathrm{d}\lambda}
\]
The result can also be written as
\[
Y=\frac{1}{\sin u}\int_0^u\frac{\mathrm{d}X}{\mathrm{d}\lambda}\cdot\mathrm{d}u
\]

\Article{16}
This remarkable proposition, that \textit{if the northward component of the horizontal magnetic force is given for the entire surface of the Earth, the westward (or eastward) component follows from it automatically}, holds in reverse only with a modification. Suppose $Y$ is expressed by a given function of $u$ and $\lambda$, and let $U$ denote the indefinite integral $\int\sin u\cdot Y\mathrm{d}\lambda$, with $u$ held constant during integration. Then $\frac{\mathrm{d}(V+RU)}{\mathrm{d}\lambda}=0$. or $V+RU$ is independent of $\lambda$ and is therefore, generally speaking, a function of $u$. Thus $\frac{\mathrm{d}(V+RU)}{R\mathrm{d}u}=\frac{\mathrm{d}U}{\mathrm{d}u}-X$ is also such a function. That is, the formula $\frac{\mathrm{d}U}{\mathrm{d}u}$ gives an incomplete expression for $X$, since a part containing only $u$ remains undetermined. The missing part can be supplied if, in addition to the expression for $Y$, we have the one for $X$ along any one specified meridian, or, more generally still, along any line extending from the \SourceLeaf{144}north pole to the south pole. We thus see that \textit{if we know the westward component of the horizontal magnetic force for the entire surface of the Earth and the northward component at all points of any one line from the north pole to the south pole, the latter component follows from this automatically for the whole surface of the Earth.}

\Article{17}
The preceding investigations concern only the horizontal part of the Earth's magnetic force. To include the vertical part, we must consider the problem in its full generality and treat $V$ as a function of \textit{three} variables that specify the position of an arbitrary point $O$ in space. For these we choose the distance $r$ from the center of the Earth, the angle $u$ that $r$ makes with the northern part of the Earth's axis, and the angle $\lambda$ between the plane through $r$ and the Earth's axis and a fixed meridian, counted as positive eastward.

Let the function $V$ be expanded in descending powers of $r$ in a series to which we give the following form
\[
V=\frac{RRP^0}{r}+\frac{R^3P'}{rr}+\frac{R^4P''}{r^3}+\frac{R^5P'''}{r^4}+\text{etc.}
\]
The coefficients $P^0,P',P''$ and so on are functions of $u$ and $\lambda$ here. To see how they are related to the distribution of the magnetic fluid inside the Earth, let $\mathrm{d}\mu$ be an element of this fluid and $\rho$ its distance from $O$. For $\mathrm{d}\mu$, let $r^0,u^0,\lambda^0$ have the same meaning as $r,u,\lambda$ have for $O$. Then $V=-\int\frac{\mathrm{d}\mu}{\rho}$, with the integral taken over all $\mathrm{d}\mu$. Furthermore,
\[
\rho=\BareRoot{\{rr-2rr^0(\cos u\cos u^0+\sin u\sin u^0\cos(\lambda-\lambda^0))+r^0r^0\}}
\]
and if we expand $\frac1\rho$ in the series
\[
\frac1\rho=\frac1r(T^0+T'\cdot\frac{r^0}{r}+T''\cdot\frac{r^0r^0}{rr}+\text{etc.})
\]
we obtain
\[
\begin{aligned}RRP^0&=-\int T^0\mathrm{d}\mu,\quad R^3P'=-\int T'r^0\mathrm{d}\mu,\\R^4P''&=-\int T''r^0r^0\mathrm{d}\mu\quad\text{etc.}\end{aligned}
\]
Since $T^0=1$, it follows from the fundamental assumption that the amounts of positive and negative fluid are equal in every measurable particle of the material carrying the fluid, and thus in the \textit{whole} Earth, or that $\int\mathrm{d}\mu=0$, that
\SourceLeaf{145}
\[
P^0=0
\]
so the first term of our series for $V$ drops out.

We also see that $P'$ has the form
\[
R^3P'=\alpha\cos u+\beta\sin u\cos\lambda+\gamma\sin u\sin\lambda
\]
where $\alpha=-\int r^0\cos u^0\cdot\mathrm{d}\mu$, $\beta=-\int r^0\sin u^0\cos\lambda^0\mathrm{d}\mu$,\\
and~\mbox{$\gamma=-\int r^0\sin u^0\sin\lambda^0\cdot\mathrm{d}\mu$}. Thus $-\alpha,-\beta,-\gamma$ are, by the definition given in Article 5 of the \textit{Intensitas vis magneticae}, the moments of terrestrial magnetism with respect to three mutually perpendicular axes. The first is the Earth's axis, and the second and third are the equatorial radii at longitudes $0$ and $90^0$.

We may take the general formulas for all the coefficients of the series for $\frac1\rho$ as known. For our purpose we need only observe that, with respect to $u$ and $\lambda$, the coefficients are polynomial functions of $\cos u$, $\sin u\cos\lambda$, and $\sin u\sin\lambda$, with $T''$ of the second order, $T'''$ of the third order, and so on. The same therefore holds for the coefficients $P'',P'''$ and so on.

The series for $\frac1\rho$ and for $V$ converge as long as $r$ is at least as large as $R$, or more precisely, at least as large as the radius of a sphere enclosing all the magnetic parts of the Earth.

\Article{18}
The function $V$, by its construction from $-\int\frac{\mathrm{d}\mu}{\rho}$, satisfies the following partial differential equation
\[
0=\frac{r\mathrm{d}\mathrm{d}rV}{\mathrm{d}r^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}u^2}+\operatorname{cotg}u\cdot\frac{\mathrm{d}V}{\mathrm{d}u}+\frac1{\sin u^2}\cdot\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}\lambda^2}
\]
which is a rearrangement of the familiar equation
\[
0=\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}y^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}z^2}
\]
where $x,y,z$ denote the rectangular coordinates of $O$. If we substitute the following value of $V$ into the former equation
\[
V=\frac{R^3P'}{rr}+\frac{R^4P''}{r^3}+\frac{R^5P'''}{r^4}+\text{etc.}
\]
we see that the individual coefficients $P',P'',P'''$ and so on likewise satisfy \SourceLeaf{146}partial differential equations, whose general expression is
\[
0=n(n+1)P^{\mathrm{n}}+\frac{\mathrm{d}\mathrm{d}P^{\mathrm{n}}}{\mathrm{d}u^2}+\operatorname{cotg}u\frac{\mathrm{d}P^{\mathrm{n}}}{\mathrm{d}u}+\frac1{\sin u^2}\cdot\frac{\mathrm{d}\mathrm{d}P^{\mathrm{n}}}{\mathrm{d}\lambda^2}
\]

Combining this equation with the observation in the preceding article gives the general form of $P^{\mathrm{n}}$. If we denote by $P^{\mathrm{n,m}}$ the following function of $u$
\[
\begin{aligned}
\{\cos u^{n-m}&-\frac{(n-m)(n-m-1)}{2(2n-1)}\cos u^{n-m-2}\\
&+\frac{(n-m)(n-m-1)(n-m-2)(n-m-3)}{2\cdot4(2n-1)(2n-3)}\cos u^{n-m-4}\\&-\text{etc.}\}\sin u^m
\end{aligned}
\]
then $P^{\mathrm{n}}$ has the form of a sum of $2n+1$ parts
\[
\begin{aligned}
P^{\mathrm{n}}&=g^{\mathrm{n,0}}P^{\mathrm{n,0}}+(g^{\mathrm{n,1}}\cos\lambda+h^{\mathrm{n,1}}\sin\lambda)P^{\mathrm{n,1}}\\
&\quad+(g^{\mathrm{n,2}}\cos2\lambda+h^{\mathrm{n,2}}\sin2\lambda)P^{\mathrm{n,2}}+\text{etc.}+(g^{\mathrm{n,n}}\cos n\lambda+h^{\mathrm{n,n}}\sin n\lambda)P^{\mathrm{n,n}}
\end{aligned}
\]
where $g^{\mathrm{n,0}},g^{\mathrm{n,1}},h^{\mathrm{n,1}},g^{\mathrm{n,2}}$ and so on are determinate numerical coefficients.

%
\Article{19}
If we resolve the magnetic force at the point $O$ into three mutually perpendicular components $X,Y,Z$, with the third directed toward the center of the Earth, then $X$ and $Y$ are tangent to the spherical surface that passes through $O$ and is concentric with the Earth. Specifically, $X$ is directed northward in the plane through $O$ and the Earth's axis, and $Y$ westward parallel to the Earth's equator. We then have
\[
X=-\frac{\mathrm{d}V}{r\mathrm{d}u},\quad Y=-\frac{\mathrm{d}V}{r\sin u\,\mathrm{d}\lambda},\quad Z=-\frac{\mathrm{d}V}{\mathrm{d}r}
\]
and consequently
\[
\begin{aligned}
X&=-\frac{R^3}{r^3}\left(\frac{\mathrm{d}P'}{\mathrm{d}u}+\frac Rr\cdot\frac{\mathrm{d}P''}{\mathrm{d}u}+\frac{RR}{rr}\cdot\frac{\mathrm{d}P'''}{\mathrm{d}u}+\text{etc.}\right)\\
Y&=-\frac{R^3}{r^3\sin u}\left(\frac{\mathrm{d}P'}{\mathrm{d}\lambda}+\frac Rr\cdot\frac{\mathrm{d}P''}{\mathrm{d}\lambda}+\frac{RR}{rr}\cdot\frac{\mathrm{d}P'''}{\mathrm{d}\lambda}+\text{etc.}\right)\\
Z&=\frac{R^3}{r^3}\left(2P'+\frac{3RP''}{r}+\frac{4RRP'''}{rr}+\text{etc.}\right)
\end{aligned}
\]

On the Earth's surface, $X,Y$ are the same horizontal components denoted above by these letters, and $Z$ is the vertical component, positive when directed downward. The expressions for these forces on the Earth's surface are therefore
\SourceLeaf{147}
\[
\begin{aligned}
X&=-\left(\frac{\mathrm{d}P'}{\mathrm{d}u}+\frac{\mathrm{d}P''}{\mathrm{d}u}+\frac{\mathrm{d}P'''}{\mathrm{d}u}+\text{etc.}\right)\\
Y&=-\frac1{\sin u}\left(\frac{\mathrm{d}P'}{\mathrm{d}\lambda}+\frac{\mathrm{d}P''}{\mathrm{d}\lambda}+\frac{\mathrm{d}P'''}{\mathrm{d}\lambda}+\text{etc.}\right)\\
Z&=2P'+3P''+4P'''+\text{etc.}
\end{aligned}
\]

\Article{20}
Let us now combine these propositions with the known theorem that every function of $\lambda$ and $u$ which has a definite finite value for all values of $\lambda$ from $0$ to $360^0$, and of $u$ from $0$ to $180^0$, can be expanded in a series of the form
\[
P^0+P'+P''+P'''+\text{etc.}
\]
whose general term $P^{\mathrm{n}}$ satisfies the partial differential equation above, that such an expansion is possible in just one definite way, and that this series always converges. We obtain the following remarkable propositions.

I. Knowing the value of $V$ at all points on the Earth's surface is sufficient to derive from it the general expression for $V$ throughout the infinite space outside the Earth's surface, and thus also to determine the forces $X,Y,Z$ on the Earth's surface and throughout the infinite space outside it. Clearly, all that is needed is to expand $\frac VR$ in a series according to the theorem just mentioned.

In what follows, therefore, the symbol $V$ is always to be understood in the sense restricted to the Earth's surface, unless the contrary is expressly stated, or as the function of $\lambda$ and $u$ obtained from the general expression by setting $r=R$, so that
\[
V=R(P'+P''+P'''+\text{etc.})
\]

II. Knowing the value of $X$ at all points on the Earth's surface is sufficient to obtain everything stated in I. Indeed, according to Art. 15, we have $\int_0^u X\mathrm{d}u=\frac{V^0-V}{R}$, where $V^0$ denotes the value of $V$ at the north pole. The expansion of $\int_0^u X\mathrm{d}u$ in a series of the stated form must necessarily be identical with
\SourceLeaf{148}
\[
V^0-P'-P''-P'''-\text{etc.}
\]

III. In the same way, with reference to Art. 16, it is clear that knowing the value of $Y$ over the entire Earth, together with knowing $X$ at all points on a line running from one pole of the Earth to the other, suffices to establish the \textit{complete} theory of terrestrial magnetism.

IV. Finally, it is clear that the complete theory can also be derived simply from knowledge of the value of $Z$ over the entire surface of the Earth. Indeed, if $Z$ is expanded in a series
\[
Z=Q^0+Q'+Q''+Q'''+\text{etc.}
\]
whose general term satisfies the partial differential equation mentioned several times above, then we must have $Q^0=0$ and $P'=\frac12Q'$, $P''=\frac13Q''$, $P'''=\frac14Q'''$ and so on.

\Article{21}
Because the individual forces $X,Y,Z$ depend in such a simple way on a single function $V$ and are so simply related to each other, they are far better suited to serve as the basis of the theory than the usual expression of magnetic force by the three elements of total intensity, inclination, and declination. Or rather, the latter form. natural as it may seem in itself when all that matters is to grasp the facts, cannot directly serve to establish the theory, at least in the first instance, until it is converted into the other form. In this respect, it would therefore be very desirable to have a general graphical representation of the horizontal intensity. In part this is because it is closer than the total intensity to what the theory can use, and in part because, in the great majority of cases, it was the horizontal intensity that was actually observed in the first place, whereas the total intensity was only calculated from it using the inclination. Keeping the elements of horizontal magnetism separate is all the more advisable because the means now available allow them to be determined with markedly greater precision. At the very least, the total intensity calculated from the observed horizontal \SourceLeaf{149}intensity should never be published while withholding the observed value unless the inclination used in the calculation is also given, so that anyone who wants to use the data for the theory can recover the original figures without distortion.

It would certainly be interesting to base the entire theory of terrestrial magnetism on observations of the horizontal needle alone and thereby anticipate the vertical component or the inclination. For now, however, it is much too soon for that. The shortcomings of the data currently available do not allow us to dispense with using the vertical component as well. Indeed, the theory already gains confirmation if it can be shown that all the elements are compatible under a single principle.

%
\Article{22}
Although we are certain \textit{a priori} that the series for $V,X,Y,Z$ converge, nothing can be determined in advance about the rate of convergence. If the locations of the magnetic forces were confined to a moderate region around the center of the Earth, or if the magnetic fluids were distributed within the Earth in a way equivalent to that case, the series would have to converge very rapidly. The farther those locations extend toward the surface, however, and the more irregular the distribution, the more we must be prepared for slow convergence.

In practical applications, absolute accuracy is unattainable. Only a degree of approximation suited to the circumstances is required. The slower the convergence, the more terms will have to be taken into account to achieve a given degree of accuracy.

Now $P'$ contains three terms and therefore requires knowledge of three coefficients $g^{1,0},g^{1,1},h^{1,1}$. $P''$ requires five coefficients, $P'''$ seven, $P''''$ nine, and so on. Thus, if we regard $P',P'',P'''$ and so on as quantities of the first, second, third order, and so on, it is clear that if the calculation is to extend through quantities of order $n$ inclusive, the values of $nn+2n$ \SourceLeaf{150}coefficients must be determined, for example 24 if we wish to go as far as the fourth order.

\expandafter\def\csname HistoricalNoteText18\endcsname{In such a method of determination, these circumstances would have the least adverse effect if the eight points were distributed quite symmetrically on the surface of the Earth, that is, if they coincided with the vertices of a cube inscribed in the sphere of the Earth, or at least came very close to such an arrangement.}
Every given value of $X,Y$ or $Z$, for given values of $u$ and $\lambda$, gives us an equation relating the coefficients. Thus, when all the elements of terrestrial magnetism are known at a place, they give three equations. If we could assume that only the terms up to the fourth order remain appreciable, then, in theory, complete observations at eight distinct points would suffice to determine all the necessary coefficients. But that assumption is hardly admissible, and the random errors affecting all observations, together with the neglect of higher-order terms, could seriously distort the results of elimination\HistoricalNote{18}. To reduce the harmful effect of these circumstances, we would have to use, as a basis, many more observed quantities than there are unknowns, from widely separated points in all parts of the Earth, and derive the unknown quantities from them by the method of least squares. Monotonous as it would be to carry out such a task, since the equations are all linear, the extraordinary amount of work arising from the great number of unknown quantities and equations might deter even the boldest person doing the calculations from undertaking the work in this form at present, especially since unreliable observations or errors of calculation could creep in and spoil the result entirely.

%
{\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{en-erdmagnetismus-art-#1}\centerline{\textbf{#1}}\nobreak\smallskip}\Article{23}}
There is another procedure, however, that avoids some of these difficulties and seems particularly suited to the first attempt. We shall develop it here while stating the reservations that still apply to its use in the present circumstances. This procedure requires all three elements to be known at points grouped on a sufficient number of parallels of latitude in such a way \SourceLeaf{151}that each parallel is thereby divided into a sufficient number of equal parts.

First, the numerical values of $X,Y$ and $Z$ must be derived from the elements given in the usual form.

Then, by the known method, the values of $X,Y$ and $Z$ on each parallel are put in the form
\[
\begin{aligned}
X&=k+k'\cos\lambda+K'\sin\lambda+k''\cos2\lambda+K''\sin2\lambda\\&\quad+k'''\cos3\lambda+K'''\sin3\lambda+\text{etc.}\\
Y&=l+l'\cos\lambda+L'\sin\lambda+l''\cos2\lambda+L''\sin2\lambda\\&\quad+l'''\cos3\lambda+L'''\sin3\lambda+\text{etc.}\\
Z&=m+m'\cos\lambda+M'\sin\lambda+m''\cos2\lambda+M''\sin2\lambda\\&\quad+m'''\cos3\lambda+M'''\sin3\lambda+\text{etc.}
\end{aligned}
\]
Thus, for each of the coefficients $k,l,m,k'$ and so on, we obtain as many values as there are parallels under consideration.

According to the theory, we should have $l=0$ on each parallel. The values of $l$ that emerge from the calculation thus already provide a kind of measure of the degree of unreliability that still attaches to the numbers used as a basis.

There are twice as many equations
\[
\begin{aligned}
k&=-g^{1,0}\frac{\mathrm{d}P^{1,0}}{\mathrm{d}u}-g^{2,0}\frac{\mathrm{d}P^{2,0}}{\mathrm{d}u}-g^{3,0}\frac{\mathrm{d}P^{3,0}}{\mathrm{d}u}-\text{etc.}\\
m&=2g^{1,0}P^{1,0}+3g^{2,0}P^{2,0}+4g^{3,0}P^{3,0}+\text{etc.}
\end{aligned}
\]
as parallels. After substituting into $\frac{\mathrm{d}P^{1,0}}{\mathrm{d}u}$ and so on, and into $P^{1,0}$ and so on, the corresponding numerical values of $u$, we use the method of least squares to determine as many of the coefficients $g^{1,0},g^{2,0},g^{3,0}$ and so on as are to be taken into account.

In the same way, the equations
\[
\begin{aligned}
-k'&=g^{1,1}\frac{\mathrm{d}P^{1,1}}{\mathrm{d}u}+g^{2,1}\frac{\mathrm{d}P^{2,1}}{\mathrm{d}u}+g^{3,1}\frac{\mathrm{d}P^{3,1}}{\mathrm{d}u}+\text{etc.}\\
L'&=g^{1,1}\frac{P^{1,1}}{\sin u}+g^{2,1}\frac{P^{2,1}}{\sin u}+g^{3,1}\frac{P^{3,1}}{\sin u}+\text{etc.}\\
m'&=2g^{1,1}P^{1,1}+3g^{2,1}P^{2,1}+4g^{3,1}P^{3,1}+\text{etc.}
\end{aligned}
\]
whose combined number is three times the number of parallels, serve to determine the coefficients $g^{1,1},g^{2,1},g^{3,1}$ and so on. The following equations
\SourceLeaf{152}
\[
\begin{aligned}
-K'&=h^{1,1}\frac{\mathrm{d}P^{1,1}}{\mathrm{d}u}+h^{2,1}\frac{\mathrm{d}P^{2,1}}{\mathrm{d}u}+h^{3,1}\frac{\mathrm{d}P^{3,1}}{\mathrm{d}u}+\text{etc.}\\
-l'&=h^{1,1}\frac{P^{1,1}}{\sin u}+h^{2,1}\frac{P^{2,1}}{\sin u}+h^{3,1}\frac{P^{3,1}}{\sin u}+\text{etc.}\\
M'&=2h^{1,1}P^{1,1}+3h^{2,1}P^{2,1}+4h^{3,1}P^{3,1}+\text{etc.}
\end{aligned}
\]
likewise serve to determine the coefficients $h^{1,1}$, $h^{2,1}$, $h^{3,1}$ and so on.

Furthermore, the coefficients $g^{2,2}$, $g^{3,2}$, $g^{4,2}$ and so on are determined from the equations
\[
\begin{aligned}
-k''&=g^{2,2}\frac{\mathrm{d}P^{2,2}}{\mathrm{d}u}+g^{3,2}\frac{\mathrm{d}P^{3,2}}{\mathrm{d}u}+g^{4,2}\frac{\mathrm{d}P^{4,2}}{\mathrm{d}u}+\text{etc.}\\
L''&=2g^{2,2}\frac{P^{2,2}}{\sin u}+2g^{3,2}\frac{P^{3,2}}{\sin u}+2g^{4,2}\frac{P^{4,2}}{\sin u}+\text{etc.}\\
m''&=3g^{2,2}P^{2,2}+4g^{3,2}P^{3,2}+5g^{4,2}P^{4,2}+\text{etc.}
\end{aligned}
\]
and the coefficients of the succeeding higher orders are obtained in a similar way.

\Article{24}
The principal advantage of this procedure over the one given in Article 22 is that the unknown quantities fall into groups that are each determined separately. This makes the calculation much easier, while in the other procedure the intermingling of all the unknowns makes it extremely difficult to separate them. The drawback of the present procedure is that its basis has to come from graphical representations, since it has no direct observations to draw on. Even in regions where observations are available, these representations can show them only roughly. In regions where there are no observations far and wide, the representations have been filled out by conjecture alone, to some extent arbitrarily, and can therefore be very far from the truth. We are left with a choice. We can postpone all attempts until much more complete and reliable data are available, or venture a first attempt with the highly uncertain means now at hand, from which we can expect little more than a rough approximation. In either case, a close comparison of the results with actual observations from all parts \SourceLeaf{153}of the Earth gives a reliable measure afterward of what has been achieved. If such a test shows that the first attempt has not failed entirely, it will be of great help in preparing further attempts by either procedure.

\Article{25}
Many years ago I had already begun such attempts on several occasions, but each time I was forced to give them up because the available data proved far too scanty. Even so, I would have been inclined to carry an attempt through earlier if the wish I had expressed several times had been fulfilled. that the horizontal intensities by themselves be shown on a general map, for which the existing imperfect general maps of inclination and total intensity, even in combination, could provide no substitute.

The appearance of \textsc{Sabine}'s map of total intensity (in the seventh \textit{Report of the British association for the advancement of science}) has now prompted me to undertake and complete a new attempt, which should be viewed only from the standpoint stated in the preceding article.

The data for the calculation were taken from the map just mentioned for intensity, from \textsc{Barlow}'s map for declination (\textit{Philosophical Transactions} 1833), and from the map drawn up by \textsc{Horner} for inclination (Physikalisches Wörterbuch Band 6.), with twelve points on each of seven parallels. The gaps that these maps leave over wide regions could generally be filled only in a highly uncertain way.

It soon became clear in the course of the calculation that it would have to be extended at least to quantities of the fourth order, bringing the number of coefficients to be determined to 24. In all probability, the fifth-order terms will still be appreciable. In a first attempt, however, the values of $k$, $m$, $k'$ and so on are still much too strongly affected by the many unreliable data that such an attempt must by its nature include to permit bringing still more unknown quantities into the elimination.

\SourceLeaf{154}
It should also be noted that the intensities in \textsc{Sabine}'s map use the same arbitrary unit in which they have generally been given up to now, under which the total intensity in London is set $=1{,}372$. In calculating the coefficients here and in the auxiliary table explained below, this unit has been altered so that all the numbers are a thousand times greater, with the London intensity $=1372$ as the basis. Evidently any unit whatever may be used for the intensity, since the unit for $\mu$ can also be regarded as arbitrary and can always be chosen to correspond to it. To draw further conclusions for which $\mu$ must be expressed in absolute measure, it suffices to multiply all the coefficients by the same factor required to convert the numerical intensities expressed in that unit to absolute measure.

\Article{26}
The first calculation counts longitudes $\lambda$ eastward from Greenwich. The numerical values it gives for the 24 coefficients are as follows.
\[
\begin{array}{r|r}
g^{1,0}=+925{,}782&g^{2,2}=+0{,}493\\
g^{2,0}=-22{,}059&g^{3,2}=-73{,}193\\
g^{3,0}=-18{,}868&g^{4,2}=-45{,}791\\
g^{4,0}=-108{,}855&h^{2,2}=-39{,}010\\
g^{1,1}=+89{,}024&h^{3,2}=-22{,}766\\
g^{2,1}=-144{,}913&h^{4,2}=+42{,}573\\
g^{3,1}=+122{,}936&g^{3,3}=+1{,}396\\
g^{4,1}=-152{,}589&g^{4,3}=+19{,}774\\
h^{1,1}=-178{,}744&h^{3,3}=-18{,}750\\
h^{2,1}=-6{,}030&h^{4,3}=-0{,}178\\
h^{3,1}=+47{,}794&g^{4,4}=+4{,}127\\
h^{4,1}=+64{,}112&h^{4,4}=+3{,}175
\end{array}
\]
These numbers, which may be regarded as the \textit{elements of the theory of terrestrial magnetism}, are given here and used as the basis of the auxiliary table to be described below exactly as the calculation yielded them, with the decimal fractions included. For anyone versed in calculation, it hardly needs \SourceLeaf{155}saying that these fractions have no value in themselves, since we are still far from being able to determine even the whole units reliably. What matters, however, is that the observations be compared closely with one and the same definite system of elements. There was therefore no reason to alter what the calculation had yielded, since leaving out the decimal fractions would have made the comparison calculations no easier at all.

\Article{27}
The expression for $V$ expanded using the numbers above is given below. For brevity, $e$ is written for $\cos u$ and $f$ for $\sin u$.
\[
\begin{aligned}
\frac VR={}&-1{,}977+937{,}103e+71{,}245ee-18{,}868e^3-108{,}855e^4\\
&+(64{,}437-79{,}518e+122{,}936ee+152{,}589e^3)f\cos\lambda\\
&+(-188{,}303-33{,}507e+47{,}794ee+64{,}112e^3)f\sin\lambda\\
&+(7{,}035-73{,}193e-45{,}791ee)ff\cos2\lambda\\
&+(-45{,}092-22{,}766e-42{,}573ee)ff\sin2\lambda\\
&+(1{,}396+19{,}774e)f^3\cos3\lambda\\
&+(-18{,}750-0{,}178e)f^3\sin3\lambda\\
&+4{,}127f^4\cos4\lambda\\
&+3{,}175f^4\sin4\lambda
\end{aligned}
\]

We may also give here the fully expanded expressions for the three components of the magnetic force.
\[
\begin{aligned}
X={}&(937{,}103+142{,}490e-56{,}603ee-435{,}420e^3)f\\
&+(-79{,}518+181{,}435e-298{,}732ee\\
&\qquad-368{,}808e^3+610{,}357e^4)\cos\lambda\\
&+(-33{,}507+283{,}892e+259{,}349ee\\
&\qquad-143{,}383e^3-256{,}448e^4)\sin\lambda\\
&+(-73{,}193-105{,}652e+219{,}579ee+183{,}164e^3)f\cos2\lambda\\
&+(-22{,}766+175{,}330e+68{,}098ee-170{,}292e^3)f\sin2\lambda\\
&+(19{,}774-4{,}188e-79{,}096ee)ff\cos3\lambda\\
&+(-0{,}178+56{,}250e+0{,}716ee)ff\sin3\lambda\\
&-16{,}508ef^3\cos4\lambda\\
&-12{,}701ef^3\sin4\lambda
\end{aligned}
\]
\SourceLeaf{156}
\[
\begin{aligned}
Y={}&(188{,}303+33{,}507e-47{,}794ee-64{,}112e^3)\cos\lambda\\
&+(64{,}437-79{,}518e+122{,}936ee-152{,}589e^3)\sin\lambda\\
&+(90{,}184+45{,}532e-85{,}146ee)f\cos2\lambda\\
&+(14{,}070-146{,}386e-91{,}582ee)f\sin2\lambda\\
&+(56{,}250+0{,}534e)ff\cos3\lambda\\
&+(4{,}188+59{,}322e)ff\sin3\lambda\\
&-12{,}701f^3\cos4\lambda\\
&+16{,}508f^3\sin4\lambda
\end{aligned}
\]
\[
\begin{aligned}
Z={}&-24{,}593+1896{,}847e+400{,}343ee-75{,}471e^3-544{,}275e^4\\
&+(79{,}700-107{,}763e+491{,}744ee-762{,}946e^3)f\cos\lambda\\
&+(-395{,}724-155{,}473e+191{,}176ee+320{,}560e^3)f\sin\lambda\\
&+(34{,}187-292{,}772e-228{,}955ee)ff\cos2\lambda\\
&+(-147{,}439-91{,}064e+212{,}865ee)ff\sin2\lambda\\
&+(5{,}584+98{,}870e)f^3\cos3\lambda\\
&+(-75{,}000-0{,}890e)f^3\sin3\lambda\\
&+20{,}635f^4\cos4\lambda\\
&+15{,}876f^4\sin4\lambda
\end{aligned}
\]

Once these components have been calculated for a given place, the quantities that specify the magnetic force in its usual form are obtained as follows. Let $\delta$ be the declination, $i$ the inclination, $\psi$ the total intensity, and $\omega$ the horizontal intensity. First determine $\delta$ and $\omega$ by the formulas
\[
X=\omega\cos\delta,\qquad Y=\omega\sin\delta
\]
and then $i$ and $\psi$ by the following formulas
\[
\omega=\psi\cos i,\qquad Z=\psi\sin i
\]

%
\Article{28}
Since the formulas for $X$, $Y$, and $Z$ contain 71 terms in all, calculating directly from them is fairly laborious. Repeating the calculation for a large number of places would be all the more daunting, since without doing the same calculation twice one could hardly hope to be
\expandafter\def\csname HistoricalNoteText19\endcsname{Dr. \textsc{Goldschmidt} carried out the calculation for part of this auxiliary table.}
\SourceLeaf{157}safe from possible calculation errors. Little would be gained, either, by dropping all the terms whose coefficients are less than one unit, or even less than 10 units, since there would still be 65 terms left. But since the value of the work as a whole would remain uncertain if it were not tested against a considerable number of actual observations, I took the trouble to calculate an auxiliary table\HistoricalNote{19}. Using it greatly shortens and eases the work and thereby provides substantially better protection against calculation errors. Its arrangement is based on putting the values of the components in the following form
\[
\begin{aligned}
X={}&a^0+a'\cos(\lambda+A')+a''\cos(2\lambda+A'')\\
&+a'''\cos(3\lambda+A''')+a''''\cos(4\lambda+A'''')\\
Y={}&b'\cos(\lambda+B')+b''\cos(2\lambda+B'')\\
&+b'''\cos(3\lambda+B''')+b''''\cos(4\lambda+B'''')\\
Z={}&c^0+c'\cos(\lambda+C')+c''\cos(2\lambda+C'')\\
&+c'''\cos(3\lambda+C''')+c''''\cos(4\lambda+C'''')
\end{aligned}
\]
The first table contains the parts independent of $\lambda$ in $X$ and $Z$. The next four give the values of the auxiliary angles $A'$, $A''$ and so on, and the logarithms of $a'$, $a''$ and so on, all for each degree of latitude $\varphi=90^0-u$. [In the present printing, the table is appended to the end of this treatise in a slightly altered arrangement owing to the difference in format.]

The calculation for Göttingen may be given here as an example.

For the latitude $+51^0\,32'$, the tables give
\[
\begin{array}{r|r|r}
a^0=+500{,}8&&c^0=+1465{,}2\\
\log a'=2{,}28980&\log b'=2{,}18900&\log c'=2{,}20204\\
\log a''=1{,}79403&\log b''=2{,}03220&\log c''=2{,}12777\\
\log a'''=1{,}32522&\log b'''=1{,}46845&\log c'''=1{,}43199\\
\log a''''=0{,}59391&\log b''''=0{,}70016&\log c''''=0{,}59091\\
A'=249^0\,30'&B'=358^0\,24'&C'=105^0\,44'\\
A''=311\quad45&B''=64\quad50&C''=165\quad15\\
A'''=234\quad10&B'''=318\quad13&C'''=42\quad22\\
A''''=142\quad26&B''''=232\quad26&C''''=322\quad26
\end{array}
\]
\SourceLeaf{158}
and from these, with longitude $\lambda=9^0\,56\frac12'$, we get the contributions to
\[
\begin{array}{r|r|r}
X&Y&Z\\\hline
+500{,}8&&+1465{,}2\\
-35{,}71&+152{,}89&-68{,}99\\
+54{,}76&+9{,}92&-133{,}67\\
-2{,}21&+28{,}77&+8{,}27\\
-3{,}92&+0{,}19&+3{,}90\\\hline
X=+513{,}72&Y=+191{,}77&Z=+1274{,}71
\end{array}
\]
The rest of the calculation then gives
\[
\begin{aligned}
\delta&=+20^0\,28'\quad\log\omega=2{,}73907\\
i&=+66\quad43\\
\psi&=1387{,}6\quad\text{or in the usual unit}\\
\psi&=1{,}3876
\end{aligned}
\]

%
\Article{29}
The following table compares our formulas with observations at 91 points across all parts of the Earth. Since the three maps from which the data for our calculation were taken are intended to represent conditions in the most recent period, we included only observations from that period in the comparison, giving preference to places where all three magnetic elements had been observed. We cannot yet require the observations to be exactly contemporaneous without reducing the observations at our disposal to a very small number.

I give the following details about the observations used here [at the end of this article] for comparison.

The determinations of intensity are taken for the most part from \textsc{Sabine}'s \textit{Report on the variation of magnetic intensity} (in the \textit{Seventh Report of the British Association for the advancement of Science} already mentioned above).

We owe the large number of magnetic observations from the Russian Empire and the neighboring part of China to

\noindent\hspace*{1em}\textsc{Hansteen} (Poggendorffs Annalen).\par
\noindent\hspace*{1em}\textsc{Erman} (\textit{Reise um die Erde}, and communications in manuscript).\par
\noindent\hspace*{1em}von \textsc{Humboldt} (\textit{Voyage aux regions équinoxiales} T. 13).\par
\SourceLeaf{159}
\noindent\hspace*{1em}\textsc{Fuss} (\textit{Mémoires de l'Académie des Sciences de St. Pétersbourg, Sixième série}).\par
\noindent\hspace*{1em}\textsc{Fedor} (Communicated in manuscript through v. \textsc{Struve}).\par
\noindent\hspace*{1em}\textsc{Reinke} (\textit{Observations météorologiques et magnétiques faites dans l'étendue de l'empire de Russie, rédigées par} A. T. \textsc{Kupffer}, Nr. II).\par
At the following places, the mean was taken of the determinations made by several observers. Some of these differ from one another by more. than can be attributed to annual changes.

\begin{center}
\begin{minipage}[t]{\linewidth}\centering
(12)\quad\textit{Tobolsk}\par\smallskip
\begin{tabular}{llrr}
Declination.&Hansteen 1828&.\quad.\quad.&$-9^0\,58'$\\
&Erman 1828&.\quad.\quad.\quad.&$-9\quad47$\\
&Fuss 1830&.\quad.\quad.\quad.\quad.&$-11\quad52$\\
&Fedor 1833&.\quad.\quad.\quad.&$-10\quad20$\\
Inclination.&Erman 1828&.\quad.\quad.\quad.\quad.&$71\quad7$\\
&Von Humboldt 1829&.\quad.&$70\quad56$\\
&Fuss 1830&.\quad.\quad.\quad.\quad.\quad.&$71\quad1$\\
&Fedor 1833&.\quad.\quad.\quad.\quad.&$71\quad2$
\end{tabular}
\end{minipage}\par\medskip
\begin{minipage}[t]{\linewidth}\centering
(16)\quad\textit{Catharinenburg}\par\smallskip
\begin{tabular}{llrr}
Declination.&Hansteen 1828&.\quad.\quad.&$-6^0\,27'$\\
&Erman 1828&.\quad.\quad.\quad.&$-7\quad23$\\
&Reinke 1836&.\quad.\quad.\quad.&$-5\quad5$\\
Inclination.&Erman 1828&.\quad.\quad.\quad.\quad.&$69\quad24$\\
&Von Humboldt 1829&.\quad.&$69\quad6$\\
&Fuss 1830&.\quad.\quad.\quad.\quad.&$69\quad19$\\
&Fedor 1832&.\quad.\quad.\quad.\quad.&$69\quad15$
\end{tabular}
\end{minipage}\par\medskip
\begin{minipage}[t]{\linewidth}\centering
(17)\quad\textit{Tomsk}\par\smallskip
\begin{tabular}{llrr}
Declination.&Hansteen 1828&.\quad.\quad.&$-8^0\,32'$\\
&Erman 1829&.\quad.\quad.\quad.&$-8\quad36$\\
Inclination.&Erman 1829&.\quad.\quad.\quad.\quad.&$70\quad59$\\
&Fuss 1830&.\quad.\quad.\quad.\quad.&$70\quad51$
\end{tabular}
\end{minipage}\par\medskip
\begin{minipage}[t]{\linewidth}\centering
(18)\quad\textit{Nishny Nowgorod}\par\smallskip
\begin{tabular}{llrr}
Declination.&Erman 1828&.\quad.\quad.\quad.&$-0^0\,46'$\\
&Fuss 1830&.\quad.\quad.\quad.\quad.&$-0\quad8$
\end{tabular}
\end{minipage}
\end{center}
\SourceLeaf{160}
\begin{center}
\begin{minipage}[t]{\linewidth}\centering
(19)\quad\textit{Krasnojarsk}\par\smallskip
\begin{tabular}{llrr}
Declination.&Hansteen 1829&.\quad.\quad.&$-6^0\,43'$\\
&Erman 1829&.\quad.\quad.\quad.&$-6\quad37$\\
&Fedor 1835&.\quad.\quad.\quad.&$-7\quad26$\\
Inclination.&Erman 1829&.\quad.\quad.\quad.\quad.&$70\quad53$\\
&Fedor 1835&.\quad.\quad.\quad.\quad.&$71\quad8$
\end{tabular}
\end{minipage}\par\medskip
\begin{minipage}[t]{\linewidth}\centering
(20)\quad\textit{Kasan}\par\smallskip
\begin{tabular}{llrr}
Inclination.&Erman 1828&.\quad.\quad.\quad.\quad.&$68^0\,21'$\\
&Von Humboldt 1829&.\quad.&$68\quad27$\\
&Fuss 1830&.\quad.\quad.\quad.\quad.&$68\quad26$
\end{tabular}
\end{minipage}\par\medskip
\begin{minipage}[t]{\linewidth}\centering
(21)\quad\textit{Moskwa}\par\smallskip
\begin{tabular}{llrr}
Declination.&Hansteen 1828&.\quad.\quad.&$+3^0\,3'$\\
&Erman 1828&.\quad.\quad.\quad.&$+3\quad1$\\
Inclination.&Erman 1828&.\quad.\quad.\quad.\quad.&$68\quad58$\\
&Von Humboldt 1829&.\quad.&$68\quad57$
\end{tabular}
\end{minipage}\par\medskip
\begin{minipage}[t]{\linewidth}\centering
(30)\quad\textit{Irkuzk}\par\smallskip
\begin{tabular}{llrr}
Declination.&Hansteen 1829&.\quad.\quad.&$-1^0\,37'$\\
&Erman 1829&.\quad.\quad.\quad.&$-1\quad52$\\
&Fuss 1830&.\quad.\quad.\quad.&$-1\quad25$\\
Inclination.&Erman 1829&.\quad.\quad.\quad.\quad.&$68\quad7$\\
&Fuss 1830&.\quad.\quad.\quad.\quad.&$68\quad15$\\
&Fuss 1832&.\quad.\quad.\quad.\quad.&$68\quad20$
\end{tabular}
\end{minipage}\par\medskip
\begin{minipage}[t]{\linewidth}\centering
(36)\quad\textit{Orenburg}\par\smallskip
\begin{tabular}{llrr}
Inclination.&Von Humboldt 1829&.\quad.&$64^0\,41'$\\
&Fedor 1832&.\quad.\quad.\quad.\quad.&$64\quad47$
\end{tabular}
\end{minipage}\par\medskip
\begin{minipage}[t]{\linewidth}\centering
(44)\quad\textit{Troizkosawsk}\par\smallskip
\begin{tabular}{llrr}
Declination.&Hansteen 1829&.\quad.\quad.&$+0^0\,5'$\\
&Erman 1829&.\quad.\quad.&$+0\quad33$\\
&Fuss 1830&.\quad.\quad.\quad.&$-0\quad1$\\
Inclination.&Erman 1829&.\quad.\quad.\quad.\quad.&$66\quad14$\\
&Fuss 1830&.\quad.\quad.\quad.\quad.&$66\quad24$
\end{tabular}
\end{minipage}
\end{center}

\SourceLeaf{161}
Most of the determinations in the southern hemisphere were made by Captains \textsc{King} and \textsc{Fitz Roy} and are taken from a short work by \textsc{Sabine} (\textit{Magnetic Observations made during the voyages of the ships Adventure and Beagle} 1826—1836).

Some of the determinations for the remaining individual places are also taken from the sources cited. Among the others, I mention the following.

(1) Spitzbergen. Observer \textsc{Sabine} 1823 (From his \textit{Account of experiments to determine the figure of the earth}).

(2) Hammerfest. Mean declination and inclination from the determinations of \textsc{Sabine} 1823 (from the work cited) and of \textsc{Parry} 1827 (from his \textit{Narrative of an attempt to reach the North Pole}).

(3) Magnetic pole, according to \textsc{Ross} 1831 (\textit{Philosophical Transactions} 1834).

(4) Reikiavik, from observations by \textsc{Lottin} 1836 (\textit{Voyage en Islande}).

(28) Berlin, according to \textsc{Encke} 1836 (\textit{Astronomisches Jahrbuch} 1839).

(38) Göttingen. The declination is for October 1, 1835 (\textit{Resultate für} 1836 p. 59). The inclination was reduced to the same epoch by interpolation between von \textsc{Humboldt}'s observation in 1826 and \textsc{Forbes}'s in 1837.

(39) London, from observations communicated in manuscript by Captain \textsc{Ross} for declination and by \textsc{Philips}, \textsc{Fox}, \textsc{Ross}, \textsc{Johnson}, and \textsc{Sabine} for inclination. The mean epoch for the declination is April 1838, and for the inclination May 1838.

(48) Paris for 1835, from the \textit{Annuaire} for 1836:

(54) Milan 1837, by \textsc{Kreil}, from his communications in manuscript.

(58) Naples, 1835, from observations by \textsc{Sartorius} and \textsc{Listing}. The intensity, determined in absolute measure, was reduced to the usual unit by the factor given below (Art. 31).

(64) Madras 1837, from \textsc{Taylor}'s observations, taken from the \textit{Journal of the Asiatic Society of Bengal}, May 1837.
\clearpage
\SourceLeaf{162}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{2.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
\begin{tabular}{rl|r|r||r|r|r}
\hline
&&Latitude&Longitude&\multicolumn{3}{c}{Declination}\\
&&&&Calc.&Obs.&Diff.\\\hline
$1$&Spitzbergen&$+79^0\;50'$&$11^0\;40'$&$+26^0\;31'$&$+25^0\;12'$&$+1^0\;19'$\\
$2$&Hammerfest&$70\;40$&$23\;46$&$+12\;23$&$+10\;50$&$+1\;33$\\
$3$&Magn. Pole (Ross)&$70\;5$&$263\;14$&$-22\;23$&&\\
$4$&Reikiavik&$64\;8$&$338\;5$&$+40\;12$&$+43\;14$&$-3\;2$\\
$5$&Jakutsk&$62\;1$&$129\;45$&$+0\;5$&$+5\;50$&$-5\;45$\\
$6$&Porotowsk&$62\;1$&$131\;50$&$+0\;4$&$+4\;46$&$-4\;42$\\
$7$&Nochinsk&$61\;57$&$134\;57$&$-0\;3$&$+2\;11$&$-2\;14$\\
$8$&Tschernoljes&$61\;31$&$136\;23$&$0\;0$&$+3\;30$&$-3\;30$\\
$9$&Petersburg&$59\;56$&$30\;19$&$+6\;47$&$+6\;44$&$+0\;3$\\
$10$&Christiania&$59\;54$&$10\;44$&$+19\;55$&$+19\;50$&$+0\;5$\\[2pt]
$11$&Ochotsk&$59\;21$&$143\;11$&$-0\;18$&$+2\;18$&$-2\;36$\\
$12$&Tobolsk&$58\;11$&$68\;16$&$-7\;19$&$-10\;29$&$+3\;10$\\
$13$&Tigil River&$58\;1$&$158\;15$&$-4\;20$&$-4\;6$&$-0\;14$\\
$14$&Sitka&$57\;3$&$224\;35$&$-28\;45$&$-28\;19$&$-0\;26$\\
$15$&Tara&$56\;54$&$74\;4$&$-7\;44$&$-9\;36$&$+1\;52$\\
$16$&Catharinenburg&$56\;51$&$60\;34$&$-5\;20$&$-6\;18$&$+0\;58$\\
$17$&Tomsk&$56\;30$&$85\;9$&$-7\;21$&$-8\;34$&$+1\;13$\\
$18$&Nishny Nowgorod&$56\;19$&$43\;57$&$+1\;10$&$-0\;27$&$+1\;37$\\
$19$&Krasnojarsk&$56\;1$&$92\;57$&$-5\;49$&$-6\;40$&$+0\;51$\\
$20$&Kasan&$55\;48$&$49\;7$&$-1\;7$&$-2\;22$&$+1\;15$\\[2pt]
$21$&Moskwa&$55\;46$&$37\;37$&$+4\;26$&$+3\;2$&$+1\;24$\\
$22$&Königsberg&$54\;43$&$20\;30$&$+14\;15$&$+13\;22$&$+0\;53$\\
$23$&Barnaul&$53\;20$&$83\;56$&$-7\;0$&$-7\;25$&$+0\;25$\\
$24$&Uststretensk&$53\;20$&$121\;51$&$+1\;29$&$+4\;21$&$-2\;52$\\
$25$&Gorbizkoi&$53\;6$&$119\;9$&$+1\;5$&$+2\;54$&$-1\;49$\\
$26$&Petropaulowsk&$53\;0$&$158\;40$&$-3\;34$&$-4\;6$&$+0\;32$\\
$27$&Uriupina&$52\;47$&$120\;4$&$+1\;16$&$+4\;4$&$-2\;48$\\
$28$&Berlin&$52\;30$&$13\;24$&$+18\;31$&$+17\;5$&$+1\;26$\\
$29$&Pogromnoi&$52\;30$&$111\;3$&$-0\;38$&$+0\;18$&$-0\;56$\\
$30$&Irkuzk&$52\;17$&$104\;17$&$-2\;27$&$-1\;38$&$-0\;49$\\[2pt]
$31$&Stretensk&$52\;15$&$117\;40$&$+0\;54$&$+2\;52$&$-1\;58$\\
$32$&Stepnoi&$52\;10$&$106\;21$&$-1\;52$&$-1\;8$&$-0\;44$\\
$33$&Tschitanskoi&$52\;1$&$113\;27$&$0\;0$&$+1\;13$&$-1\;13$\\
$34$&Nertschinsk town&$51\;56$&$116\;31$&$+0\;42$&$+2\;53$&$-2\;11$\\
$35$&Werchneudinsk&$51\;50$&$107\;46$&$-1\;26$&$-0\;24$&$-1\;2$\\
$36$&Orenburg&$51\;45$&$55\;6$&$-2\;48$&$-3\;22$&$+0\;34$\\
$37$&Argunskoi&$51\;33$&$119\;56$&$+1\;22$&$+3\;44$&$-2\;22$\\
$38$&Göttingen&$51\;32$&$9\;56$&$+20\;28$&$+18\;38$&$+1\;50$\\
$39$&London&$51\;31$&$359\;50$&$+25\;37$&$+24\;0$&$+1\;37$\\
$40$&Nertschinsk mine&$51\;19$&$119\;37$&$+1\;20$&$+4\;6$&$-2\;46$\\[2pt]
$41$&Tschindant&$50\;34$&$115\;32$&$+0\;34$&$+2\;14$&$-1\;40$\\
$42$&Charazaiska&$50\;29$&$104\;44$&$-2\;9$&$-2\;27$&$+0\;18$\\
$43$&Zuruchaitu&$50\;23$&$119\;3$&$+1\;18$&$+3\;11$&$-1\;53$\\
$44$&Troizkosawsk&$50\;21$&$106\;45$&$-1\;34$&$-0\;12$&$-1\;22$\\
$45$&Abagaitujewskoi&$49\;35$&$117\;50$&$+1\;8$&$+2\;54$&$-1\;46$\\
$46$&Altanskoi&$49\;28$&$111\;30$&$-0\;16$&$+0\;48$&$-1\;4$\\
$47$&Mendschinskoi&$49\;26$&$108\;55$&$-0\;56$&$+0\;12$&$-1\;8$\\
$48$&Paris&$48\;52$&$2\;21$&$+24\;6$&$+22\;4$&$+2\;2$\\
$49$&Chunzal&$48\;13$&$106\;27$&$-1\;30$&$-1\;6$&$-0\;24$\\
$50$&Urga&$47\;55$&$106\;42$&$-1\;26$&$-1\;16$&$-0\;10$\\
\hline
\end{tabular}
\end{center}
\endgroup

\clearpage
\SourceLeaf{163}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{2.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
\begin{tabular}{r||r|r|r||r|r|r}
\hline
&\multicolumn{3}{c||}{Inclination}&\multicolumn{3}{c}{Intensity}\\
&Calc.&Obs.&Diff.&Calc.&Obs.&Diff.\\\hline
$1$&$+82^0\;1'$&$+81^0\;11'$&$+0^0\;50'$&$1.599$&$1.562$&$+0.037$\\
$2$&$77\;19$&$77\;15$&$+0\;4$&$1.545$&$1.506$&$+0.039$\\
$3$&$88\;48$&$90\;0$&$-1\;12$&$1.717$&&\\
$4$&$80\;40$&$77\;0$&$+3\;40$&$1.527$&&\\
$5$&$74\;36$&$74\;18$&$+0\;18$&$1.661$&$1.697$&$-0.036$\\
$6$&$74\;27$&$74\;0$&$+0\;27$&$1.658$&$1.721$&$-0.063$\\
$7$&$74\;12$&$73\;37$&$+0\;35$&$1.653$&$1.713$&$-0.060$\\
$8$&$73\;48$&$73\;8$&$+0\;40$&$1.648$&$1.700$&$-0.052$\\
$9$&$70\;25$&$71\;3$&$-0\;38$&$1.469$&$1.410$&$+0.059$\\
$10$&$72\;4$&$72\;7$&$-0\;3$&$1.456$&$1.419$&$+0.037$\\[2pt]
$11$&$71\;36$&$70\;41$&$+0\;55$&$1.621$&$1.615$&$+0.006$\\
$12$&$70\;13$&$71\;1$&$-0\;48$&$1.575$&$1.557$&$+0.018$\\
$13$&$69\;55$&$68\;28$&$+1\;27$&$1.583$&$1.577$&$+0.006$\\
$14$&$76\;30$&$75\;51$&$+0\;39$&$1.697$&$1.731$&$-0.034$\\
$15$&$69\;46$&$70\;28$&$-0\;42$&$1.586$&$1.575$&$+0.011$\\
$16$&$68\;24$&$69\;16$&$-0\;52$&$1.535$&$1.523$&$+0.012$\\
$17$&$70\;33$&$70\;55$&$-0\;22$&$1.613$&$1.619$&$-0.006$\\
$18$&$67\;9$&$68\;41$&$-1\;32$&$1.469$&$1.442$&$+0.027$\\
$19$&$70\;24$&$71\;0$&$-0\;36$&$1.638$&$1.657$&$-0.019$\\
$20$&$67\;13$&$68\;25$&$-1\;12$&$1.477$&$1.433$&$+0.044$\\[2pt]
$21$&$66\;45$&$68\;57$&$-2\;12$&$1.446$&$1.404$&$+0.042$\\
$22$&$67\;19$&$69\;26$&$-2\;7$&$1.410$&$1.365$&$+0.045$\\
$23$&$67\;50$&$68\;10$&$-0\;20$&$1.591$&$1.605$&$-0.014$\\
$24$&$68\;32$&$68\;11$&$+0\;21$&$1.609$&$1.656$&$-0.047$\\
$25$&$68\;32$&$68\;22$&$+0\;10$&$1.611$&$1.660$&$-0.049$\\
$26$&$65\;31$&$63\;50$&$+1\;41$&$1.521$&$1.489$&$+0.032$\\
$27$&$68\;17$&$67\;53$&$+0\;24$&$1.612$&$1.667$&$-0.055$\\
$28$&$66\;45$&$68\;7$&$-1\;22$&$1.391$&$1.367$&$+0.024$\\
$29$&$68\;25$&$68\;8$&$+0\;17$&$1.616$&$1.640$&$-0.024$\\
$30$&$68\;17$&$68\;14$&$+0\;3$&$1.616$&$1.647$&$-0.031$\\[2pt]
$31$&$67\;55$&$67\;38$&$+0\;17$&$1.606$&$1.649$&$-0.043$\\
$32$&$68\;12$&$68\;10$&$+0\;2$&$1.615$&$1.663$&$-0.048$\\
$33$&$67\;56$&$67\;42$&$+0\;14$&$1.609$&$1.668$&$-0.059$\\
$34$&$67\;43$&$67\;11$&$+0\;32$&$1.604$&$1.635$&$-0.031$\\
$35$&$67\;55$&$68\;6$&$-0\;11$&$1.612$&$1.657$&$-0.045$\\
$36$&$63\;14$&$64\;44$&$-1\;30$&$1.461$&$1.432$&$+0.029$\\
$37$&$67\;10$&$66\;54$&$+0\;16$&$1.595$&$1.655$&$-0.060$\\
$38$&$66\;43$&$67\;56$&$-1\;13$&$1.388$&$1.357$&$+0.031$\\
$39$&$68\;54$&$69\;17$&$-0\;23$&$1.410$&$1.372$&$+0.038$\\
$40$&$66\;59$&$66\;33$&$+0\;26$&$1.593$&$1.617$&$-0.024$\\[2pt]
$41$&$66\;35$&$66\;32$&$+0\;3$&$1.592$&$1.650$&$-0.058$\\
$42$&$66\;45$&$66\;56$&$-0\;11$&$1.599$&$1.643$&$-0.044$\\
$43$&$66\;12$&$66\;13$&$-0\;1$&$1.584$&$1.626$&$-0.042$\\
$44$&$66\;38$&$66\;19$&$+0\;19$&$1.597$&$1.642$&$-0.045$\\
$45$&$65\;33$&$64\;48$&$+0\;45$&$1.577$&$1.583$&$-0.006$\\
$46$&$65\;46$&$65\;20$&$+0\;26$&$1.585$&$1.619$&$-0.034$\\
$47$&$65\;48$&$65\;31$&$+0\;17$&$1.587$&$1.630$&$-0.043$\\
$48$&$66\;45$&$67\;24$&$-0\;39$&$1.389$&$1.348$&$+0.041$\\
$49$&$64\;42$&$64\;29$&$+0\;13$&$1.574$&$1.612$&$-0.038$\\
$50$&$64\;25$&$64\;4$&$+0\;21$&$1.571$&$1.583$&$-0.012$\\
\hline
\end{tabular}
\end{center}
\endgroup

\clearpage
\SourceLeaf{164}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{2.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
\begin{tabular}{rl|r|r||r|r|r}
\hline
&&Latitude&Longitude&\multicolumn{3}{c}{Declination}\\
&&&&Calc.&Obs.&Diff.\\\hline
$51$&Astrachan&$+46^0\;20'$&$48^0\;0'$&$+1^0\;40'$&$+1^0\;12'$&$+0^0\;28'$\\
$52$&Chologur&$46\;0$&$110\;34$&$-0\;20$&$+0\;49$&$-1\;9$\\
$53$&Ergi&$45\;32$&$111\;25$&$-0\;6$&$+1\;7$&$-1\;13$\\
$54$&Milan&$45\;28$&$9\;9$&$+20\;56$&$+18\;33$&$+2\;23$\\
$55$&Sendschi&$44\;45$&$110\;26$&$-0\;20$&$+0\;30$&$-0\;50$\\
$56$&Batchay&$44\;21$&$112\;55$&$+0\;16$&$+0\;59$&$-0\;43$\\
$57$&Scharabudurguna&$43\;13$&$114\;6$&$+0\;32$&$+0\;46$&$-0\;14$\\
$58$&Naples&$40\;52$&$14\;16$&$+18\;53$&$+15\;20$&$+3\;33$\\
$59$&Chalgan&$40\;49$&$114\;58$&$+0\;42$&$+1\;13$&$-0\;31$\\
$60$&Pekin&$39\;54$&$116\;26$&$+0\;58$&$+1\;48$&$-0\;50$\\[2pt]
$61$&Terceira&$38\;39$&$332\;47$&$+25\;17$&$+24\;18$&$+0\;59$\\
$62$&San Francisco&$37\;49$&$237\;35$&$-16\;22$&$-14\;55$&$-1\;27$\\
$63$&Port Praya&$14\;54$&$336\;30$&$+16\;17$&$+16\;30$&$-0\;13$\\
$64$&Madras&$+13\;4$&$80\;17$&$-4\;1$&&\\
$65$&Galapagos Island&$-0\;50$&$270\;23$&$-8\;57$&$-9\;30$&$+0\;33$\\
$66$&Ascension&$7\;56$&$345\;36$&$+14\;37$&$+13\;30$&$+1\;7$\\
$67$&Pernambuco&$8\;4$&$325\;9$&$+5\;58$&$+5\;54$&$+0\;4$\\
$68$&Callao&$12\;4$&$282\;52$&$-9\;32$&$-10\;0$&$+0\;28$\\
$69$&Keeling Island&$12\;5$&$96\;55$&$+0\;23$&$+1\;12$&$-0\;49$\\
$70$&Bahia&$12\;59$&$321\;30$&$+3\;12$&$+4\;18$&$-1\;6$\\[2pt]
$71$&St. Helena&$15\;55$&$354\;17$&$+19\;27$&$+18\;0$&$+1\;27$\\
$72$&Otaheite&$17\;29$&$210\;30$&$-5\;45$&$-7\;54$&$+2\;9$\\
$73$&Mauritius&$20\;9$&$57\;31$&$+11\;9$&$+11\;18$&$-0\;9$\\
$74$&Rio de Janeiro&$22\;55$&$316\;51$&$-1\;11$&$-2\;8$&$+0\;57$\\
$75$&Valparaiso&$33\;2$&$288\;19$&$-13\;45$&$-15\;18$&$+1\;33$\\
$76$&Sydney&$33\;51$&$151\;17$&$-7\;51$&$-10\;24$&$+2\;33$\\
$77$&Cape of Good Hope&$34\;11$&$18\;26$&$+27\;24$&$+28\;30$&$-1\;6$\\
$78$&Monte Video&$34\;53$&$303\;47$&$-11\;23$&$-12\;0$&$+0\;37$\\
$79$&K. George's Sound&$35\;2$&$117\;56$&$+5\;12$&$+5\;36$&$-0\;24$\\
$80$&New Zealand&$35\;16$&$174\;0$&$-11\;10$&$-14\;0$&$+2\;50$\\[2pt]
$81$&Concepcion&$36\;42$&$286\;50$&$-14\;43$&$-16\;48$&$+2\;5$\\
$82$&Blanco Bay&$38\;57$&$298\;1$&$-12\;57$&$-15\;0$&$+2\;3$\\
$83$&Valdivia&$39\;53$&$286\;31$&$-16\;13$&$-17\;30$&$+1\;17$\\
$84$&Chiloe&$41\;51$&$286\;4$&$-16\;56$&$-18\;0$&$+1\;4$\\
$85$&Hobarttown&$42\;53$&$147\;24$&$-5\;51$&$-11\;6$&$+5\;15$\\
$86$&Port Low&$43\;48$&$285\;58$&$-17\;32$&$-19\;48$&$+2\;16$\\
$87$&Port San Andres&$46\;35$&$284\;25$&$-19\;4$&$-20\;48$&$+1\;44$\\
$88$&Port Desire&$47\;45$&$294\;5$&$-16\;52$&$-20\;12$&$+3\;20$\\
$89$&R. Santa Cruz&$50\;7$&$291\;36$&$-18\;23$&$-20\;54$&$+2\;31$\\
$90$&Falkland Island&$51\;32$&$301\;53$&$-15\;16$&$-19\;0$&$+3\;44$\\[2pt]
$91$&Port Famine&$-53\;38$&$289\;2$&$-20\;28$&$-23\;0$&$+2\;32$\\[2pt]
$8^{\ast}$&Port Etches&$+60\;21$&$213\;19$&$-28\;33$&$-31\;38$&$+3\;5$\\
$8^{\ast\ast}$&Lerwick&$+60\;9$&$358\;53$&$+27\;10$&$+27\;16$&$-0\;6$\\
$11^{\ast}$&Stockholm&$+59\;20$&$18\;4$&$+15\;22$&$+14\;57$&$+0\;25$\\
$34^{\ast}$&Valentia&$+51\;56$&$349\;43$&$+30\;2$&$+28\;43$&$+1\;19$\\
$40^{\ast}$&Brussels&$+50\;52$&$4\;50$&$+23\;23$&$+22\;19$&$+1\;4$\\
$54^{\ast}$&Montreal&$+45\;27$&$286\;30$&$+5\;23$&$+7\;30$&$-2\;7$\\
$62^{\ast}$&Oahu&$+21\;17$&$202\;0$&$-12\;19$&$-10\;40$&$-1\;39$\\
$64^{\ast}$&Panama&$+8\;37$&$280\;31$&$-6\;44$&$-7\;37$&$+0\;53$\\
\hline
\end{tabular}
\end{center}
\endgroup

\clearpage
\SourceLeaf{165}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{2.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
\begin{tabular}{r||r|r|r||r|r|r}
\hline
&\multicolumn{3}{c||}{Inclination}&\multicolumn{3}{c}{Intensity}\\
&Calc.&Obs.&Diff.&Calc.&Obs.&Diff.\\\hline
$51$&$+56^0\;59'$&$+59^0\;58'$&$-2^0\;59'$&$1.358$&$1.334$&$+0.024$\\
$52$&$62\;31$&$61\;54$&$+0\;37$&$1.545$&$1.580$&$-0.035$\\
$53$&$61\;58$&$61\;22$&$+0\;36$&$1.539$&$1.559$&$-0.020$\\
$54$&$62\;13$&$63\;48$&$-1\;35$&$1.331$&$1.294$&$+0.037$\\
$55$&$61\;15$&$60\;42$&$+0\;33$&$1.529$&$1.530$&$-0.001$\\
$56$&$60\;46$&$60\;18$&$+0\;28$&$1.520$&$1.553$&$-0.033$\\
$57$&$59\;32$&$59\;3$&$+0\;29$&$1.502$&$1.538$&$-0.036$\\
$58$&$56\;26$&$58\;53$&$-2\;27$&$1.271$&$1.271$&$0.$\\
$59$&$56\;51$&$56\;17$&$+0\;34$&$1.465$&$1.459$&$+0.006$\\
$60$&$55\;43$&$54\;49$&$+0\;54$&$1.448$&$1.453$&$-0.005$\\[2pt]
$61$&$68\;34$&$68\;6$&$+0\;28$&$1.469$&$1.457$&$+0.012$\\
$62$&$64\;14$&$62\;38$&$+1\;36$&$1.592$&$1.591$&$+0.001$\\
$63$&$45\;51$&$46\;3$&$-0\;12$&$1.168$&$1.156$&$+0.012$\\
$64$&$4\;14$&$6\;52$&$-2\;38$&$1.038$&$1.031$&$+0.007$\\
$65$&$13\;24$&$9\;29$&$+3\;55$&$1.085$&$1.069$&$+0.016$\\
$66$&$5\;32$&$1\;39$&$+3\;53$&$0.813$&$0.873$&$-0.060$\\
$67$&$+13\;2$&$+13\;13$&$-0\;11$&$0.909$&$0.914$&$-0.005$\\
$68$&$-4\;39$&$-6\;14$&$+1\;35$&$1.003$&$0.97$&$+0.033$\\
$69$&$-39\;19$&$-38\;33$&$-0\;46$&$1.161$&&\\
$70$&$+3\;59$&$+5\;24$&$-1\;25$&$0.883$&$0.871$&$+0.012$\\[2pt]
$71$&$-14\;52$&$-18\;1$&$+3\;9$&$0.811$&$0.836$&$-0.025$\\
$72$&$-27\;26$&$-30\;26$&$+3\;0$&$1.113$&$1.094$&$+0.019$\\
$73$&$-54\;8$&$-54\;1$&$-0\;7$&$1.060$&$1.144$&$-0.084$\\
$74$&$-14\;49$&$-13\;30$&$-1\;19$&$0.879$&$0.878$&$+0.001$\\
$75$&$-37\;56$&$-39\;7$&$+1\;11$&$1.094$&$1.176$&$-0.082$\\
$76$&$-58\;11$&$-62\;49$&$+4\;38$&$1.667$&$1.685$&$-0.018$\\
$77$&$-51\;4$&$-52\;35$&$+1\;31$&$0.981$&$1.014$&$-0.033$\\
$78$&$-35\;34$&$-35\;40$&$+0\;6$&$1.022$&$1.060$&$-0.038$\\
$79$&$-62\;39$&$-64\;41$&$+2\;2$&$1.658$&$1.709$&$-0.051$\\
$80$&$-54\;46$&$-59\;32$&$+4\;46$&$1.616$&$1.591$&$+0.025$\\[2pt]
$81$&$-42\;49$&$-44\;13$&$+1\;24$&$1.147$&$1.218$&$-0.071$\\
$82$&$-42\;1$&$-41\;54$&$-0\;7$&$1.103$&$1.113$&$-0.010$\\
$83$&$-46\;13$&$-46\;47$&$+0\;34$&$1.145$&$1.238$&$-0.093$\\
$84$&$-48\;14$&$-49\;26$&$+1\;12$&$1.227$&$1.313$&$-0.086$\\
$85$&$-66\;57$&$-70\;35$&$+3\;38$&$1.894$&$1.817$&$+0.077$\\
$86$&$-50\;4$&$-51\;20$&$+1\;16$&$1.257$&$1.326$&$-0.069$\\
$87$&$-53\;0$&$-54\;14$&$+1\;14$&$1.310$&&\\
$88$&$-51\;22$&$-52\;43$&$+1\;21$&$1.263$&$1.359$&$-0.096$\\
$89$&$-53\;49$&$-55\;16$&$+1\;27$&$1.321$&$1.425$&$-0.104$\\
$90$&$-52\;46$&$-53\;25$&$+0\;39$&$1.276$&$1.367$&$-0.091$\\[2pt]
$91$&$-57\;38$&$-59\;53$&$+2\;15$&$1.424$&$1.532$&$-0.108$\\[2pt]
$8^{\ast}$&$+76\;25$&$+76\;3$&$+0\;22$&$1.678$&$1.75$&$-0.072$\\
$8^{\ast\ast}$&$+73\;46$&$+73\;45$&$+0\;1$&$1.469$&$1.421$&$+0.048$\\
$11^{\ast}$&$+70\;52$&$+71\;40$&$+0\;48$&$1.451$&$1.382$&$+0.069$\\
$34^{\ast}$&$+71\;25$&$+70\;52$&$+0\;33$&$1.448$&$1.409$&$+0.039$\\
$40^{\ast}$&$+67\;29$&$+68\;49$&$-1\;20$&$1.393$&$1.369$&$+0.024$\\
$54^{\ast}$&$+77\;24$&$+76\;19$&$+1\;5$&$1.713$&$1.805$&$-0.092$\\
$62^{\ast}$&$+37\;36$&$+41\;35$&$-3\;59$&$1.125$&$1.14$&$-0.015$\\
$64^{\ast}$&$+34\;40$&$+31\;55$&$+2\;45$&$1.238$&$1.19$&$+0.048$\\
\hline
\end{tabular}
\end{center}
\endgroup

\clearpage
%
\expandafter\def\csname HistoricalNoteText20\endcsname{The preceding article already gives some examples of the considerable disagreement between different observers at the same place. A few more may be cited here in which the differences are far too great to be attributed with any probability to regular annual change. At Valparaiso the inclination in 1829, according to \textsc{King}, was $-40^0\,11'$, and in 1835, according to \textsc{Fitz Roy}, it was $-38^0\,3'$. On the island of Mauritius the intensity in 1818, according to \textsc{Freycinet}, was $1{,}096$, and in 1836, according to \textsc{Fitz Roy}, it was $1{,}192$. The difference is greater still at Otaheite, where in 1830 \textsc{Erman} found the intensity $=1{,}172$, whereas in 1835 \textsc{Fitz Roy} found it $=1{,}017$. This last difference, at a place of the highest importance for future improvements to the elements, is considerably greater than the largest difference among all 86 of our comparisons of calculated with observed intensities.}
\SourceLeaf{166}
\Article{30}
In judging the differences between calculation and observation shown in the preceding table, we have to take two things into account. Almost all the observations are affected by errors in making the measurements and by incidental anomalies in the magnetic force itself, and the observations do not all apply to the same year\HistoricalNote{20}. On the other hand, our formulas contain only terms up to the fourth order, whereas the later terms may still be quite appreciable. The agreement between calculation and observation thus seems to meet all reasonable expectations for a first attempt. Our expression for $\frac VR$ may therefore be regarded as close to the truth, at least in its larger terms. It therefore seemed worth showing graphically how the numerical values of $\frac VR$ vary. This has been done in a map drawn by Dr. \textsc{Goldschmidt} in three parts. The first, on \textsc{Mercator}'s projection, shows the entire belt around the Earth between $70^0$ north and $70^0$ south latitude. The other two, on stereographic projections, show the polar regions as far as $65^0$ latitude. The corrections and additions to the expression for $\frac VR$ that a new calculation based on better data will require will undoubtedly still cause considerable shifts in this system of lines, especially at high southern latitudes. But an essential change in the overall pattern is inconceivable without changes in the expression for $\frac VR$ so large that agreement with the existing observations would be lost. We are thus led to the important result that the system of
\SourceLeaf{167}
lines of equal values of $V$ on the Earth's surface does indeed fall under the simplest type described above in Art. 11, so that there are \textit{only two magnetic poles} on the Earth if we set aside the case of a local exception mentioned in Article 13, whose occurrence or nonoccurrence must remain undecided for now. An exact calculation from our elements gives the positions of these two poles

1) at $73^0\,35'$ north latitude, $264^0\,21'$ longitude east of Greenwich, with total intensity $=1{,}701$ (in the usual unit).

2) at $72^0\,35'$ south latitude, $152^0\,30'$ longitude, with total intensity $=2{,}253$.

At the first point, $\frac VR$ has its greatest value $=+895{,}86$, and at the second its smallest $=-1030{,}24$.

According to \textsc{Ross}'s observation, the northern magnetic pole is $3^0\,30'$ farther south than in our calculation. As our comparison table shows, the calculation gives a direction of the magnetic force at that place that is in error by $1^0\,12'$. A considerably greater displacement is to be expected at the southern magnetic pole. Hobarttown is the observation site nearest that pole. There our calculated inclination, disregarding the sign, is $3^0\,38'$ too small, insofar as the observation can be relied on. The actual southern magnetic pole therefore probably lies considerably farther north than our calculation indicates and might be sought in the vicinity of $66^0$ latitude and $146^0$ longitude.

\Article{31}
Some significance may be attached to the two points on the Earth's surface where the horizontal force vanishes and which are called the magnetic poles, because of their relation to the overall pattern of the horizontal force on the Earth's surface. But we must take care in extending that significance any further. In particular, the chord joining the two points has no significance, and it would be quite wrong to single out \textit{this} straight line by calling it the Earth's \textit{magnetic axis}. The only way to give the concept of a body's magnetic axis a
\SourceLeaf{168}
generally valid meaning is the one laid down in Article 5 of the \textit{Intensitas vis magneticae}. There it means a straight line with respect to which the moment of the free magnetism contained in the body is a maximum. To determine the position of the Earth's magnetic axis in this sense, and at the same time the moment of terrestrial magnetism with respect to it, we need only know the first-order terms of $V$, as already noted above in Article 17. Our elements in Article 26 give
\[
P'=+925{,}782\cos u+89{,}024\sin u\cos\lambda-178{,}744\sin u\sin\lambda
\]
so that $-925{,}782R^3$, $-89{,}024R^3$, $+178{,}744R^3$ are the moments of terrestrial magnetism with respect to the Earth's axis and the two radii at longitudes $0$ and $90^0$. The direction meant for the Earth's axis is toward the north pole. The negative sign of the corresponding moment shows that the magnetic axis makes an obtuse angle with it, so that its magnetic north pole is turned toward the south. From this the direction of the magnetic axis is found to be parallel to the diameter of the Earth running from $77^0\,50'$ N. latitude, $296^0\,29'$ longitude to $77^0\,50'$ S. latitude, $116^0\,29'$ longitude, and the magnetic moment with respect to it is $=947{,}08R^3$. For the latter, we must remember that our elements use a unit of intensity that is one thousandth of the usual one. To convert to the absolute unit established in the \textit{Intensitas vis magneticae}, we note that in that work the horizontal intensity at Göttingen, on 19 July 1834, was found to be $=1{,}7748$. With the inclination $68^0\,1'$ this gives a total intensity $=4{,}7414$, while in the unit used above it is taken to be $=1357$. The conversion factor is therefore $=0{,}0034941$, and so the Earth's magnetic moment in the absolute unit is
\[
=3{,}3092R^3
\]
Since the millimeter is taken as the unit of length in this absolute unit of terrestrial magnetic force, $R$ too must be expressed in millimeters. As the ellipticity of the Earth is being left out of account here in any case, it suffices to take $R$ as the radius of a circle with circumference $40000$ million millimeters. The magnetic moment above is thus expressed by
\expandafter\def\csname HistoricalNoteText21\endcsname{Insofar, that is, as we are not entitled to assume that the magnetic axes of all the magnetized parts of the Earth are strictly parallel. The more these axes depart from parallel alignment, the stronger the average magnetization of the parts must be to produce the same total magnetic moment.}
\SourceLeaf{169}
a number whose logarithm is $=29{,}93136$, or by $853800$ quadrillion on the long scale. In the same absolute unit, the experiments made in 1832 gave the magnetic moment of a one-pound bar magnet as $=100877000$ (\textit{Intensitas} Art. 21). The Earth's magnetic moment is thus $8464$ long-scale trillion times as great. It would therefore take $8464$ trillion such bar magnets, with parallel magnetic axes, to replace the magnetic effect of the Earth in the space outside it. Distributed uniformly throughout the volume of the Earth, this comes to nearly eight bars (more exactly $7{,}831$) per cubic meter. Stated this way, the result keeps its meaning even if we were to ascribe terrestrial magnetism solely to persistent galvanic currents in the Earth rather than consider the Earth an actual magnet. But if we consider the Earth an actual magnet, we are obliged to ascribe to every part of it one eighth of a cubic meter in volume, \textit{on average} at least\HistoricalNote{21}, a magnetization as strong as that of the bar magnet. This is a result that will probably surprise physicists.

%
\Article{32}
How the magnetic fluids are actually distributed within the Earth necessarily remains undetermined. Indeed, by a general theorem already mentioned in Article 2 of the \textit{Intensitas}, which is to be treated in detail on another occasion, any distribution of the magnetic fluids within a three-dimensional region can always be replaced by a distribution on its surface in such a way that the effect at every point outside the region remains exactly the same. It follows readily that \textit{one and the same} effect throughout the exterior can arise from infinitely many \textit{different} distributions of the magnetic fluids in the interior.

We can, however, specify the fictitious distribution on the Earth's surface that is entirely equivalent to the actual distribution in the interior with respect to the forces it produces outside the Earth. Owing to the Earth's \SourceLeaf{170}spherical shape, we can even do so in a very simple way. The density of the magnetic fluid at every point on the Earth's surface. that is, the amount of fluid per unit area, is expressed by the formula
\[
\frac1{4\pi}(\frac VR-2Z)
\]
or by
\[
-\frac1{4\pi}(3P'+5P''+7P'''+9P''''+\text{etc.})
\]
The value of this formula will be illustrated in due course by a graph. Here it need only be noted that the value is negative in the northern half of the Earth and positive in the southern half, with the dividing line crossing the equator twice (at $6^0$ and $186^0$ longitude) and reaching as far as about $15^0$ north and south latitude on either side. There are \textit{two} minima in the northern half and only one maximum in the southern half. A rough calculation gives the following values and positions for these minima and the maximum
\begin{center}
\begin{tabular}{rlrlrl}
$-209{,}1$&at&$55^0$&N. latitude&$263^0$&longitude\\
$-200{,}0$&at&$71^0$&N. latitude&$116^0$&longitude\\
$+277{,}7$&at&$70^0$&S. latitude&$154^0$&longitude
\end{tabular}
\end{center}
The values themselves are based on the unit used for our elements. They must therefore still be multiplied by $0{,}0034941$ if they are to be expressed in absolute measure.

\Article{33}
As already stated above, our elements are to be regarded solely as a first approximation. As such, they agree sufficiently well with the observations, as Article 29 shows. There is no doubt that refining the calculation on the basis of these observations would bring about much closer agreement. The only difficulty with such a calculation would be its length, which remains daunting even if one tries to shorten it by methods like those astronomers use to refine the orbital elements of planets and comets. Although this difficulty could readily be
\SourceLeaf{171}
overcome if the work could be divided among a number of people doing the calculations, it may be inadvisable to make such a refinement now, when the data from so many places that would have to be included are still so unreliable. For the time being it will be best to continue comparing the elements with observations. This will provide a way of making the general maps much more reliable than was possible with the exclusively empirical method used so far. May we be allowed, however, to take a few glimpses at the theory's future progress, whose full realization may still be a long way off.

\Article{34}
To refine and complete the elements satisfactorily, the observational data must meet much higher requirements than have been met so far. At every point used, the data should have a precision thus far attained at only a very few points. They should be cleared of irregular movements and should apply to the same instant. It will be a long time before these requirements can be met. What is most urgently needed now is to obtain \textit{complete} observations (that is, observations covering all three elements) at one point or another within those large regions where such observations are still entirely lacking. Indeed, the farther a new point lies from the others already at our disposal, the more important it is for the general theory.

After a sufficient interval, the elements will be determined afresh for a second epoch, yielding their secular changes. For this purpose it will clearly be indispensable to abandon the measure of intensities used so far altogether and replace it with an absolute measure.

Over the coming centuries, these changes too will cease to appear uniform, and investigating how the elements change will furnish natural scientists with an inexhaustible subject for research.

\SourceLeaf{172}
\Article{35}
The future will also shed light on interesting points of the theory.

Our theory assumes that each measurable magnetized part of the body of the Earth contains exactly as much positive as negative fluid. If the magnetic fluids had no reality and were merely a fictitious substitute for galvanic currents in the smallest parts of the Earth, the validity of that substitution would itself entail this equality. If, however, we attribute real existence to the magnetic fluids, we could reasonably question whether the amounts of the two fluids are exactly equal. For individual magnetic bodies (natural or artificial magnets), very precise experiments could easily settle whether they contain a perceptible excess of one fluid or the other. If there were such an excess, a plumb line weighted with such a body would have to deviate from the vertical (specifically, in the direction of the magnetic meridian). If experiments of this kind, carried out with many artificial magnets at a site sufficiently far from iron, were never to show the slightest deviation (as seems likely), this equality could indeed be assumed for the whole Earth with the greatest probability, though the possibility of some inequality would still be open.

The only difference such an inequality would make to our theory is that $P^0$ (Article 17) would no longer be $=0$ The consequence would be that throughout the infinite exterior the expression for $Z$ would require the additional term $\frac{RRP^0}{rr}$, and thus the (constant) term $P^0$ would have to be added at the Earth's surface, while $X$ and $Y$ would be entirely unaffected. When the future has provided a much larger stock of precise observations than is now available, it will indeed be possible to determine whether their accurate representation requires a nonzero value of $P^0$ or not. Given the present state of the data, however, such an undertaking could still yield no result at all.
%
\SourceLeaf{173}
\Article{36}
Another part of our theory open to doubt is the assumption that the agents of the Earth's magnetic force are situated exclusively in its interior.

If the immediate causes are to be sought wholly or partly outside the Earth, we can. if we rule out groundless speculation and confine ourselves to what is scientifically known, think only of galvanic currents. The air of the atmosphere does not conduct such currents, and neither does empty space. Our knowledge therefore fails us when we look for a medium to carry galvanic currents in the upper regions. Yet the enigmatic phenomena of the northern lights, in which electricity in motion appears to play a leading role, prevent us from denying outright the possibility of such currents on the strength of that ignorance alone. It remains interesting in any case to investigate what magnetic effect they would produce on the Earth's surface.

\Article{37}
Let us therefore suppose that steady galvanic currents occur in a region $S$ that encloses the Earth like a vault or a shell. Let us denote the whole region enclosed by $S$ by $S'$, and the whole exterior region that encloses $S$ and $S'$ by $S''$. Whatever the configuration of those galvanic currents, they can always be replaced by a fictitious distribution of magnetic fluids within the region $S$ itself, which exerts exactly the same magnetic effect throughout the rest of space, $S'$ and $S''$, as the currents do. This important proposition, already mentioned in Article 3, rests first on the fact that those currents can be decomposed into infinitely many elementary currents (that is, currents that may be treated as linear). It rests second on the well-known theorem, first proved, to my knowledge, by \textsc{Ampère}, that any linear current bounding an arbitrary surface can be replaced, with the stated effect, by a distribution of the magnetic fluids on the two sides of that surface at immeasurably small distances from it. It rests third on the evident possibility of assigning to every closed line lying within $S$ a surface bounded by it that also lies entirely within $S$.

\SourceLeaf{174}
Now let $-v$ denote the sum of all the quotients obtained by dividing each element of that fictitious magnetic fluid by its distance from an unspecified point $O$ in $S'$ or $S''$. Here the elements of the southern fluid must, of course, be taken as negative. The partial derivatives of $v$ (just like those of $V$ in our theory above) then express the components of the magnetic force produced at $O$ by the galvanic currents.

\Article{38}
Although a detailed development of the theory from which the proposition used in the preceding article is taken must be left for another occasion, one important point concerning it still deserves mention here. Suppose that two \textit{different} surfaces $F$, $F'$ are constructed, each bounded by the same linear current $G$. For brevity, consider only the simplest case, in which they have no point in common apart from their common boundary line. The surfaces then enclose a three-dimensional region. If $O$ lies outside this region, we obtain \textit{one and the same} value for the component of $v$ associated with $G$, whether we distribute the magnetic fluids on $F$ or on $F'$. This value equals the product of the intensity of the galvanic current $G$ (measured in a suitable unit) and the solid angle with its vertex at $O$ and bounded by the straight lines drawn from $O$ to the points of $G$. Equivalently, it equals that intensity multiplied by the portion of the spherical surface of radius 1 about $O$ that is the common projection of both $F$ and $F'$. If, however, $O$ lies inside the region enclosed by $F$ and $F'$, the two values of the part of $v$ in question differ according to whether the magnetic fluids are distributed on $F$ or on $F'$. This is because the values correspond to different portions of the spherical surface just mentioned, which together make up the entire surface. But since the direction of the galvanic current is opposite relative to $F$ and $F'$, opposite signs must be assigned to the current's intensity in the two cases when multiplying by the portions of the spherical surface. It follows that the algebraic difference between the two values
\SourceLeaf{175}
of the part of $v$ in question equals the current's intensity multiplied by the entire spherical surface, or by $4\pi$.

We readily conclude that if $O$ lies in $S''$, the value of $v$ is entirely independent of the choice of connecting surfaces. If, however, $O$ lies in $S'$, the absolute value of $v$ does depend on that choice, while the differentials of $v$ are independent of it.

The very fruitful theorem touched on here still requires further explanation in its full generality. According to this theorem, for the magnetic effect of a linear galvanic current, the product of its intensity and the portion of the spherical surface bounded by the projection of the current line from $O$ has the same significance as the elements of mass divided by their distance from $O$ have for attractive or repulsive forces. Those explanations must be reserved for a detailed treatment of the subject.
%
\Article{39}
The value of $v$, which in general is a function of $r$, $u$ and $\lambda$, becomes a function of $u$ and $\lambda$ alone on the Earth's surface, and
\[
-\frac{\mathrm dv}{R\mathrm du},\qquad -\frac{\mathrm dv}{R\sin u\,\mathrm d\lambda}
\]
are the horizontal components of the magnetic force produced there by the galvanic currents, directed northward and westward respectively. It is therefore evident that the remarkable propositions cited above in Articles 15 and 16 apply here as well. For the third component, the vertical magnetic force, the situation differs somewhat depending on whether the agents are located above the Earth or in its interior. To determine the vertical force arising from the former, one must first take $v$ as a function of all three variables $r$, $u$ and $\lambda$, differentiate it with respect to $r$ and then substitute $r=R$. For the inner region $S'$, to which the Earth's surface belongs, however, $v$ can only be expanded in a series of ascending powers of $r$. If we put
\[
\frac vR=p^0+\frac rR\cdot p'+\frac{rr}{RR}\cdot p''+\frac{r^3}{R^3}\cdot p'''+\text{etc.}
\]
then $p^0$ is a constant, namely the value of $\frac vR$ at the centre of the
\SourceLeaf{176}
Earth. By contrast, $p'$, $p''$, $p'''$, etc. are functions of $u$ and $\lambda$ that satisfy the same partial differential equations as $P'$, $P''$, $P'''$, etc. above. It follows, in much the same way as in Article 20 above, that knowing the value of $v$ at every point on the Earth's surface is sufficient to derive the general expression valid throughout $S'$. Knowing just the horizontal forces on the Earth's surface is sufficient to obtain that value apart from a constant part, or equivalently, to determine the coefficients $p'$, $p''$, $p'''$, etc. On the same surface, however, the vertical force does not have the value
\[
=2p'+3p''+4p'''+\text{etc.}
\]
(which it would have if the forces were produced from within the Earth). Its value is
\[
=-p'-2p''-3p'''-\text{etc.}
\]

Now our numerical elements (Article 26), determined on the assumption of the first formula, already give a very satisfactory representation of the phenomena as a whole, whereas those phenomena would be entirely incompatible with the second formula. The untenability of the hypothesis that places the causes of terrestrial magnetism in the space outside the Earth must therefore be regarded as established.

\Article{40}
Even so, this cannot yet be taken to disprove conclusively the possibility that a \textit{part} of the Earth's magnetic force, even if only a comparatively very small part, is produced from above. A much fuller and much more precise knowledge of the phenomena will shed light on this important point of the theory in the future. On the assumption of mixed causes, let the symbols $V$, $P^0$, $P'$, $P''$, etc., $v$, $p^0$, $p'$, $p''$ have the same meanings as above, with the former referring to the causes acting from within the Earth and the latter to the causes acting from the space outside it. If we further set
\[
V+v=W,\quad P^0+p^0=\Pi^0,\quad P'+p'=\Pi',\quad P''+p''=\Pi''\quad\text{etc.}
\]
\SourceLeaf{177}
then on the Earth's surface we have
\[
\frac WR=\Pi^0+\Pi'+\Pi''\quad\text{etc.}
\]
where $\Pi^{\mathrm n}$ satisfies the same partial differential equation as $P^{\mathrm n}$ (Article 18), and the two components of the horizontal magnetic force acting there are expressed by
\[
-\frac{\mathrm dW}{R\mathrm du},\qquad-\frac{\mathrm dW}{R\sin u\,\mathrm d\lambda}
\]
The propositions cited in Articles 15 and 16 therefore still hold here. From the horizontal forces alone one can determine the quantities $\Pi'$, $\Pi''$, $\Pi'''$, etc., but they alone tell us nothing about whether mixed causes are present. If, however, the vertical force is considered separately and put in the form
\[
Q^0+Q'+Q''+Q'''+\text{etc.}
\]
so that $Q^{\mathrm n}$ satisfies the partial differential equation mentioned above. then we have
\[
\begin{gathered}
Q^0=P^0,\quad Q'=2P'-p',\quad Q''=3P''-2p'',\quad Q'''=4P'''-3p'''
\end{gathered}
\]
etc., and consequently
\[
\begin{aligned}
3P'&=\Pi'+Q',&3p'&=2\Pi'-Q'\\
5P''&=2\Pi''+Q'',&5p''&=3\Pi''-Q''\\
7P'''&=3\Pi'''+Q''',&7p'''&=4\Pi'''-Q'''\quad\text{etc.}
\end{aligned}
\]

Combining the horizontal forces with the vertical force thus gives us the means to separate $W$ into its parts $V$ and $v$ and to find out whether a perceptible value must be assigned to the latter. The observations leave only the constant part of $v$, namely $p^0$, wholly undetermined. The reason is evident from Article 38.

From this interesting point of view too, it therefore appears important to consider the horizontal magnetic force on its own, and we see in this a further reason to heed the recommendations made above in Article 21.

\SourceLeaf{178}
\Article{41}
There will probably be a shortage of adequate data for the investigation outlined in the preceding article for a long time to come. It is worth noting, however, that the variations in the magnetic force. as they occur simultaneously at different points on the Earth's surface, lend themselves to a very similar treatment, for which it may be possible to collect the minimum data needed much sooner. This applies both to the regular changes that vary with the time of day and of year and to the irregular changes. There may be room here for a few general remarks about these future investigations.

Once the simultaneous changes observed at each place have been put in the form of changes in the components of the magnetic force, $\Delta X$, $\Delta Y$, $\Delta Z$, the first task is to examine whether the changes in the two horizontal components behave in accordance with our theory, according to which $-\Delta X$ and $-\sin u.\Delta Y$ must be the values of the partial derivatives of a function of $u$ and $\lambda$ with respect to these variables. If they do, we conclude that the causes are either actual galvanic currents or at least act in the same way as these currents or as separated magnetic fluids. In the opposite case it would be established that the causes cannot be galvanic currents. We see that knowledge of such changes in the horizontal force alone can provide highly important insights, given sufficient precision, number and geographical spread. If the simultaneous changes in the vertical force are also known, then, \textit{assuming the former case}, the method of the preceding article will show whether the causes are located above or below the Earth's surface. Indeed, since they are probably situated in a layer rather thin compared with the whole body of the Earth, it will then be possible to determine at least approximately how they are distributed.

As for the second case mentioned above as possible, I believe I may regard it as unlikely for the regular changes in the Earth's magnetic force that depend on the time of day and of year. For the irregular changes that vary over short intervals, however, I would hardly venture to make a conjecture
\SourceLeaf{179}
in this regard at present. If they originate in large movements of electricity above the atmosphere, these would hardly belong in the category of galvanic currents. For although everything points to a galvanic current being electricity in motion, such motion constitutes a galvanic current only when it forms a circuit that closes on itself. Since only under this condition is the repeatedly mentioned substitution of separated magnetic fluids for the galvanic current permissible, our relations between the components would cease to hold under that hypothesis. That is, the second case would actually occur. Establishing this important circumstance with certainty would itself be of great interest. Moreover, even then, with sufficiently widespread and reliable observations, it would be within our reach to trace the locations and behaviour of such movements.
%
\begin{center}\large\bfseries ADDENDUM.\end{center}
After printing, a slight error was noticed in the comparison table at two locations. At Callao it arose from an incorrect longitude in the work cited, and at St. Helena from a calculation error. I take this opportunity to give the results of a revised calculation and also to compare the theory with observations at eight other locations that have since come to my attention. [The corrections have been incorporated in the reprint. For ease of reference, the comparison above already brings together the observations at those eight locations and those at the original 91 locations.]
\SourceLeaf{180}
The Stockholm observations are by \textsc{Rudberg}, the intensity and inclination from 1832 and the declination from 1833 (\textsc{Poggendorff}’s Annalen, volume 37). The observations in Brussels date from 1832. The declination and inclination are by \textsc{Quetelet} (Bulletins de l’Académie de Bruxelles, vol. VI), and the intensity is by \textsc{Rudberg} (the work by \textsc{Sabine} cited above [p. 154]). I owe to \textsc{Sabine}’s kindness in sharing his results the determinations for the other new locations, as well as the determination of the intensity and a more recent observation of the inclination at Callao. The observations at Lerwick and Valentia were made in 1838 by Captain \textsc{James Ross}, and those at Port Etches, Panama and Oahu in 1837 by Captain \textsc{Belcher}. those at Callao in 1838 were made by him as well. Finally, at Montreal the inclination and intensity were observed in 1838 by Major \textsc{Estcourt}. The declination, however, dates from 1834, and the observer is unnamed.

As for the plate illustrating the investigations developed in Article 12, it should be noted here that the skilful lithographer Mr. \textsc{Rittmüller} tried to show the variation in intensity as well. He did so in two ways, by varying both the thickness of the lines and the shading in the spaces between them.

Because printing of the present volume was delayed, it became possible to include two other maps in addition to the map of the values of $V$ [see Article 30]. Readers owe the first of these, which shows the values of the declination \textit{calculated} from the elements or from the tables, to my esteemed friend and co-editor of the \textit{Resultate}. In order to make the intricate arrangement of the system of lines of equal declination as clear as possible, the points where the declination has a maximum value were calculated with particular care, as were those where two lines of equal declination cross (or where one crosses itself). There are two points of the first kind and four of the second. What they have in common is that the first differential of the declination vanishes there in every direction. It hardly needs saying that in regions where the declination changes slowly in all directions, as in southern and southeastern Asia, small changes in the values of the declination can already produce very large changes in the arrangement of the lines.
%
\clearpage
\SourceLeaf{181}
\begin{center}
\textit{Fig 1}\par\medskip
\resizebox{!}{.39\textheight}{

}
\end{center}
%
\clearpage
\SourceLeaf{182}\SourceLeaf{183}
Something similar applies to the map of total intensity that Dr. \textsc{Goldschmidt} constructed from the tables. It yielded two maxima and one crossing point in the northern hemisphere, one maximum in the southern hemisphere, and two minima and two crossing points in the middle zone.

Work is already under way on similar maps based on the theory, for the inclination, the horizontal intensity, the three components of the Earth's magnetic force, and the distribution of the magnetic fluids on the Earth's surface. that can stand in for the actual distribution in its interior [see Article 32]. We hope to include them in the next volume of the \textit{Resultate}.

[All the maps mentioned here, together with tables of values calculated at $5$-degree intervals ($5^0$) in latitude and $10$-degree intervals ($10^0$) in longitude, both for the quantities denoted in Article 27 by $\dfrac VR$, $X$, $Y$, $Z$ and for the declination, inclination, total intensity and horizontal intensity, appeared under the title ‘\textit{Atlas des Erdmagnetismus nach den Elementen der Theorie entworfen}’ as a supplement to the Resultate aus den Beobachtungen des magnetischen Vereins, with the collaboration of \textsc{C. W. B. Goldschmidt}, edited by \textsc{Carl Friedrich Gauss} and \textsc{Wilhelm Weber} in Leipzig in 1840. As enough copies of this atlas are still available, only the map of the values of $\dfrac VR$ is included in the present reprint of the general theory of terrestrial magnetism.]

[In addition to the comparisons given in the treatise between the formulas and observations at 99 locations, the \textit{Resultate} and the \textit{Atlas} just mentioned give the comparisons collected here for 44 other locations.

The data for Zafarine Island, Toulon and the location at $70^0\;53'$ N. latitude and $170^0$ longitude can be found in the atlas.

The other comparisons were calculated by \textsc{B. Goldschmidt}. He gives the sources for the observations in the \textit{Resultate} for 1840 and 1841, as set out below.]
\clearpage
\SourceLeaf{184}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
\begin{tabular}{rl|r|r||r|r|r}
\hline
&&Latitude&Longitude&\multicolumn{3}{c}{Declination}\\
&&&&Calc.&Obs.&Diff.\\\hline
$1$&On the ice&$+70^0\;53'$&$170^0\;0'$&$-16^0\;47'$&$-18^0\;49'$&$+2^0\;2'$\\
$2$&Turuchansk&$65\;55$&$87\;33$&$-9\;19$&$-15\;0$&$+5\;41$\\
$3$&Drontheim&$63\;26$&$10\;24$&$+20\;17$&$+20\;0$&$+0\;17$\\
$4$&Viluisk&$62\;49$&$119\;27$&$+0\;37$&$+1\;52$&$-1\;15$\\
$5$&Bogoslowskoie&$59\;45$&$60\;7$&$-5\;38$&$-9\;9$&$+3\;31$\\
$6$&Fredriksvarn&$59\;0$&$10\;4$&$+20\;18$&&\\
$7$&Jeniseisk&$58\;27$&$92\;11$&$-6\;33$&$-6\;57$&$+0\;24$\\
$8$&Kodiack&$57\;20$&$207\;9$&$-24\;38$&$-26\;43$&$+2\;5$\\
$9$&Copenhagen&$55\;41$&$12\;34$&$+18\;37$&$+17\;40$&$+0\;57$\\
$10$&Altona&$53\;33$&$9\;56$&$+20\;28$&$+18\;43$&$+1\;45$\\[2pt]
$11$&Semipalatinsk&$50\;24$&$80\;21$&$-6\;50$&$-6\;43$&$-0\;7$\\
$12$&Kremsmünster&$48\;3$&$14\;8$&$+18\;26$&$+15\;46$&$+2\;40$\\
$13$&Baker’s Bay&$46\;17$&$235\;58$&$-20\;46$&$-19\;11$&$-1\;35$\\
$14$&Fort Vancouver&$45\;37$&$237\;24$&$-20\;8$&$-19\;22$&$-0\;46$\\
$15$&Toulon&$43\;6$&$5\;55$&$+22\;26$&$+19\;6$&$+3\;20$\\
$16$&Barcelona&$41\;25$&$2\;15$&$+23\;45$&&\\
$17$&Lisbon&$38\;43$&$350\;58$&$+26\;1$&&\\
$18$&Angra (Terceira)&$38\;39$&$332\;47$&$+25\;17$&$+24\;2$&$+1\;15$\\
$19$&Port Bodega&$38\;18$&$236\;58$&$-16\;41$&$-15\;20$&$-1\;21$\\
$20$&Messina&$38\;11$&$15\;34$&$+19\;16$&&\\[2pt]
$21$&Palermo&$38\;7$&$13\;21$&$+19\;29$&$+16\;3$&$+3\;26$\\
$22$&Algiers&$36\;47$&$3\;4$&$+23\;18$&$+19\;25$&$+3\;53$\\
$23$&Monterey&$36\;36$&$238\;7$&$-15\;47$&$-14\;13$&$-1\;34$\\
$24$&Gibraltar&$36\;7$&$354\;41$&$+24\;54$&$+21\;40$&$+3\;14$\\
$25$&Zafarine (Isl.)&$35\;11$&$357\;34$&$+24\;35$&$+21\;7$&$+3.\;28$\\
$26$&Sta Barbara&$34\;24$&$240\;19$&$-14\;40$&$-13\;28$&$-1\;12$\\
$27$&San Pedro&$33\;43$&$241\;45$&$-14\;13$&$-13\;8$&$-1\;5$\\
$28$&San Diego&$32\;41$&$242\;47$&$-13\;42$&$-12\;21$&$-1\;21$\\
$29$&San Quentin&$30\;22$&$244\;2$&$-12\;53$&$-12\;6$&$-0\;47$\\
$30$&San Bartolomeo&$27\;40$&$245\;7$&$-12\;1$&$-10\;46$&$-1\;15$\\[2pt]
$31$&Magdalena Bay&$24\;38$&$247\;53$&$-11\;5$&$-9\;15$&$-1\;50$\\
$32$&Mazatlan&$23\;11$&$253\;36$&$-10\;15$&$-9\;24$&$-0\;51$\\
$33$&San Lucas Bay&$22\;52$&$250\;7$&$-10\;31$&$-8\;37$&$-1\;54$\\
$34$&San Blas&$21\;32$&$254\;44$&$-9\;55$&$-9\;0$&$-0\;55$\\
$35$&Socorro Island&$18\;43$&$249\;6$&$-9\;55$&&\\
$36$&Clarion Island&$18\;21$&$245\;19$&$-10\;0$&&\\
$37$&Acapulco&$16\;50$&$260\;5$&$-9\;3$&$-8\;23$&$-0\;40$\\
$38$&Trevandrum&$8\;31$&$77\;0$&$-3\;14$&$-0\;44$&$-2\;30$\\
$39$&Cocos Island&$+5\;53$&$272\;58$&$-8\;11$&$-8\;24$&$+0\;13$\\
$40$&Puna Island&$-2\;47$&$280\;5$&$-8\;23$&$-8\;56$&$+0\;33$\\[2pt]
$41$&Martins Island&$-8\;56$&$220\;20$&$-5\;27$&&\\
$42$&Bow Island&$-18\;5$&$219\;7$&$-5\;21$&&\\
$43$&Rio Grande&$-32\;2$&$307\;40$&$-7\;29$&&\\
$44$&&$-67\;4$&$147\;30$&$+6\;20$&$-12\;35$&$+18\;55$\\
$14$&Sitka&$+57\;3$&$224\;35$&$-28\;45$&$-29\;32$&$+0\;47$\\
$62$&San Francisco&$+37\;49$&$237\;35$&$-16\;22$&$-15\;20$&$-1\;2$\\
$62^{*}$&Oahu&$+21\;17$&$202\;0$&$-12\;19$&$-10\;40$&$-1\;39$\\
$72$&Otaheite&$-17\;29$&$210\;30$&$-5\;45$&$-6\;30$&$+0\;45$\\
\hline
\end{tabular}
\end{center}
\endgroup
\clearpage
\SourceLeaf{185}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
\begin{tabular}{r||r|r|r||r|r|r}
\hline
&\multicolumn{3}{c||}{Inclination}&\multicolumn{3}{c}{Intensity}\\
&Calc.&Obs.&Diff.&Calc.&Obs.&Diff.\\\hline
$1$&$+79^0\;27'$&$+81^0\;9'$&$-1^0\;42'$&$1.675$&&\\
$2$&$77\;20$&$77\;46$&$-0\;26$&$1.662$&$1.678$&$-0.016$\\
$3$&$74\;7$&$74\;12$&$-0\;5$&$1.483$&$1.415$&$+0.068$\\
$4$&$75\;44$&$76\;46$&$-1\;2$&$1.675$&$1.765$&$-0.090$\\
$5$&$70\;45$&$71\;36$&$-0\;51$&$1.556$&$1.524$&$+0.032$\\
$6$&$71\;37$&$72\;1$&$-0\;24$&$1.450$&$1.436$&$+0.014$\\
$7$&$72\;33$&$73\;24$&$-0\;51$&$1.647$&$1.674$&$-0.027$\\
$8$&$73\;22$&$72\;43$&$+0\;39$&$1.638$&$1.603$&$+0.035$\\
$9$&$68\;52$&$70\;0$&$-1\;8$&$1.419$&$1.372$&$+0.047$\\
$10$&$68\;9$&$69\;2$&$-0\;53$&$1.405$&$1.357$&$+0.048$\\[2pt]
$11$&$64\;44$&$65\;18$&$-0\;34$&$1.551$&$1.560$&$-0.009$\\
$12$&$63\;8$&$64\;34$&$-1\;26$&$1.348$&$1.339$&$+0.009$\\
$13$&$71\;12$&$69\;27$&$+1\;45$&$1.675$&$1.643$&$+0.032$\\
$14$&$70\;56$&$69\;22$&$+1\;34$&$1.676$&$1.657$&$+0.019$\\
$15$&$61\;15$&$62\;58$&$-1\;43$&$1.320$&&\\
$16$&$61\;12$&$62\;15$&$-1\;3$&$1.324$&$1.288$&$+0.036$\\
$17$&$63\;0$&$61\;58$&$+1\;2$&$1.352$&$1.299$&$+0.053$\\
$18$&$68\;34$&$66\;50$&$+1\;44$&$1.469$&$1.449$&$+0.020$\\
$19$&$64\;28$&$62\;53$&$+1\;35$&$1.588$&$1.563$&$+0.025$\\
$20$&$54\;12$&$56\;10$&$-1\;58$&$1.219$&$1.232$&$-0.013$\\[2pt]
$21$&$53\;54$&$57\;16$&$-3\;22$&$1.242$&$1.274$&$-0.032$\\
$22$&$56\;52$&$57\;43$&$-0\;51$&$1.267$&$1.272$&$-0.005$\\
$23$&$63\;10$&$61\;4$&$+2\;6$&$1.579$&$1.531$&$+0.048$\\
$24$&$59\;35$&$59\;40$&$-0\;5$&$1.307$&$1.297$&$+0.010$\\
$25$&$57\;32$&$58\;34$&$-1\;2$&$1.283$&&\\
$26$&$61\;23$&$58\;54$&$+2\;29$&$1.559$&$1.501$&$+0.058$\\
$27$&$60\;56$&$58\;21$&$+2\;35$&$1.556$&$1.480$&$+0.076$\\
$28$&$60\;7$&$57\;6$&$+3\;1$&$1.547$&$1.482$&$+0.065$\\
$29$&$57\;42$&$54\;30$&$+3\;12$&$1.514$&$1.461$&$+0.053$\\
$30$&$54\;43$&$51\;41$&$+3\;2$&$1.475$&$1.432$&$+0.043$\\[2pt]
$31$&$51\;24$&$46\;34$&$+4\;50$&$1.434$&$1.362$&$+0.072$\\
$32$&$50\;35$&$46\;38$&$+3\;57$&$1.429$&$1.370$&$+0.059$\\
$33$&$49\;26$&$45\;39$&$+3\;47$&$1.411$&$1.359$&$+0.052$\\
$34$&$48\;35$&$44\;33$&$+4\;2$&$1.405$&$1.362$&$+0.043$\\
$35$&$43\;11$&$40\;44$&$+2\;27$&$1.331$&$1.307$&$+0.024$\\
$36$&$41\;50$&$37\;3$&$+4\;47$&$1.310$&$1.222$&$+0.088$\\
$37$&$+42\;50$&$+37\;57$&$+4\;53$&$1.335$&$1.316$&$+0.019$\\
$38$&$-7\;15$&$-2\;50$&$-4\;25$&$1.014$&$1.012$&$+0.002$\\
$39$&$+27\;46$&$+22\;56$&$+4\;50$&$1.172$&$1.125$&$+0.047$\\
$40$&$+13\;23$&$+9\;8$&$+4\;15$&$1.062$&$1.024$&$+0.038$\\[2pt]
$41$&$-12\;44$&$-14\;6$&$+1\;22$&$1.026$&$1.024$&$+0.002$\\
$42$&$-28\;46$&$-30\;16$&$+1\;30$&$1.125$&$1.123$&$+0.002$\\
$43$&$-33\;14$&$-30\;4$&$-3\;10$&$0.997$&$0.967$&$+0.030$\\
$44$&$-85\;59$&$-87\;30$&$+1\;31$&$2.248$&&\\
$14$&$+76\;30$&$+75\;49$&$+0\;41$&$1.697$&$1.704$&$-0.007$\\
$62$&$+64\;14$&$+62\;6$&$+2\;8$&$1.592$&$1.540$&$+0.052$\\
$62^{*}$&$+37\;36$&$+41\;17$&$-3\;41$&$1.125$&$1.134$&$-0.009$\\
$72$&$-27\;26$&$-30\;18$&$+2\;52$&$1.113$&$1.133$&$-0.020$\\
\hline
\end{tabular}
\end{center}
\endgroup
\clearpage
\SourceLeaf{186}
\{The observations in Palermo were made at the end of 1835 by Dr. \textsc{Sartorius von Waltershausen} and Professor \textsc{Listing}.

The determinations at Gibraltar and those of inclination and intensity at Algiers were made in 1840 on an expedition of the Norwegian corvette Ornen by Captains \textsc{Konow} and \textsc{Valeur}, and were communicated to us by Professor \textsc{Hansteen}. The declination at Algiers was determined in 1832 and is taken from the Description nautique des côtes de l’Algérie par \textsc{Bérard} (Paris 1839).

The observation at $67^0\;4'$ southern latitude was made in 1840 by the American naval captain \textsc{Wilkes} and reported in Blättern für literarische Unterhaltung, 1841, no. 6.

The observations at Kodiack, Baker’s Bay, Fort Vancouver, Bodega, Monterey, Sta Barbara, San Pedro, San Diego, San Quentin, San Bartolomeo, Magdalena Bay, Mazatlan, San Lucas Bay, San Blas, Acapulco, Cocos Island and Puna Island were made by Captain \textsc{Belcher} in the years 1837–1840 and published by \textsc{Sabine} in a paper presented to the Royal Society in London, \textit{Contributions to terrestical Magnetism}. The declinations at Socorro, Clarion, Martins and Bow Island were also determined, but had yet to be reported in \textsc{Sabine}’s paper. To resolve the remaining uncertainty about the intensity at Otaheite, \textsc{Belcher} returned by way of Otaheite and determined the elements at Point Venus by means of numerous observations. Besides this location, Sitka, San Francisco and Oahu, where \textsc{Belcher} made new observations, were already included in the first comparison table on the basis of other observations.

The elements at Kremsmünster were determined by Professor \textsc{Koller}. The observations at Trevandrum, made by Mr. \textsc{Caldecott}, the director of the magnetic observatory there, are cited in a short pamphlet by \textsc{Sabine}, \textit{Observations made at the magnetic observatories of Toronto, Trevandrum and St. Helena during a remarkable magnetic disturbance on the 25th and 26th Sept.} 1841.

I am indebted to Professor \textsc{Hansteen} for kindly communicating the observations at Turuchansk, Drontheim, Viluisk. Bogoslowskoie, Fredriksvarn, Jeniseisk, Copenhagen, Altona, Semipalatinsk, Barcelona, Lisbon, Angra, Messina and Rio Grande.\}
%
\clearpage
\thispagestyle{empty}\SourceLeaf{187}
\pdfbookmark[1]{Auxiliary Tables for Calculating the Direction and Strength of the Magnetic Forces}{en-erdmagnetismus-huelfstafeln}
\begin{center}
\vspace*{1in}
{\Large AUXILIARY TABLES\par}
\bigskip
FOR CALCULATING\par
\bigskip
{\large THE DIRECTION AND STRENGTH\par}
\bigskip
OF THE MAGNETIC FORCES\par
\bigskip
AT THE SURFACE OF THE EARTH\par
\bigskip
FROM THE ELEMENTS OF THE THEORY.\par
\end{center}
\clearpage
\SourceLeaf{188}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
TABLE FOR CALCULATING THE VALUES OF $X$.\par
\smallskip
\begin{tabular}{r|r|r|r|r|r|r|r|r}
\hline
$\varphi$&$a^0$&$A'$&$\log a'$&$A''$&$\log a''$&$A'''$&$\log a'''$&\shortstack{$A''''=142^0\;26'$\\$\log a''''$}\\\hline
$+90^0$&$+0.0$&$292^0\;9'$&$2.07430$&$347^0\;16'$&$-\infty$&$221^0\;48'$&$-\infty$&$-\infty$\\
$89$&$10.3$&$292\;4$&$2.07444$&$347\;15$&$0.60246$&$221\;48$&$8.41399$&$6.04417$\\
$88$&$20.5$&$291\;50$&$2.07488$&$347\;13$&$0.90273$&$221\;50$&$9.01555$&$6.94686$\\
$87$&$30.8$&$291\;26$&$2.07563$&$347\;8$&$1.07753$&$221\;52$&$9.36689$&$7.47447$\\
$86$&$41.2$&$290\;52$&$2.07669$&$347\;2$&$1.20066$&$221\;54$&$9.61559$&$7.84836$\\[2pt]
$85$&$51.6$&$290\;10$&$2.07811$&$346\;54$&$1.29525$&$221\;58$&$9.80790$&$8.13790$\\
$84$&$62.1$&$289\;19$&$2.07990$&$346\;44$&$1.37159$&$222\;2$&$9.96441$&$8.37399$\\
\hline
\end{tabular}
\end{center}
\endgroup
\clearpage
\SourceLeaf{189}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
TABLE FOR CALCULATING THE VALUES OF $X$.\par
\smallskip
\begin{tabular}{r|r|r|r|r|r|r|r|r}
\hline
$\varphi$&$a^0$&$A'$&$\log a'$&$A''$&$\log a''$&$A'''$&$\log a'''$&\shortstack{$A''''=142^0\;26'$\\$\log a''''$}\\\hline
$+45^0$&$+605.0$&$246^0\;43'$&$2.29724$&$289^0\;31'$&$1.75115$&$240^0\;21'$&$1.36143$&$0.71661$\\
$44$&$620.7$&$246\;24$&$2.29581$&$285\;30$&$1.74752$&$241\;30$&$1.36365$&$0.73124$\\
$43$&$636.2$&$246\;6$&$2.29367$&$281\;22$&$1.74521$&$242\;43$&$1.36514$&$0.74483$\\
$42$&$651.5$&$245\;49$&$2.29080$&$277\;9$&$1.74436$&$243\;59$&$1.36581$&$0.75740$\\
$41$&$666.6$&$245\;34$&$2.28719$&$272\;54$&$1.74504$&$245\;19$&$1.36574$&$0.76895$\\[2pt]
$40$&$681.5$&$245\;19$&$2.28282$&$268\;38$&$1.74726$&$246\;44$&$1.36494$&$0.77950$\\
$39$&$696.2$&$245\;5$&$2.27770$&$264\;24$&$1.75098$&$248\;13$&$1.36344$&$0.78905$\\
\hline
\end{tabular}
\end{center}
\endgroup
\clearpage
\SourceLeaf{190}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
TABLE FOR CALCULATING THE VALUES OF $X$.\par
\smallskip
\begin{tabular}{r|r|r|r|r|r|r|r|r}
\hline
$\varphi$&$a^0$&$A'$&$\log a'$&$A''$&$\log a''$&$A'''$&$\log a'''$&\shortstack{$A''''=322^0\;26'$\\$\log a''''$}\\\hline
$0^0$&$+937.1$&$157^0\;9'$&$1.93596$&$162^0\;43'$&$1.88452$&$0^0\;31'$&$1.29611$&$-\infty$\\
$-1$&$934.5$&$155\;7$&$1.96018$&$160\;6$&$1.87966$&$3\;21$&$1.29778$&$9.56033$\\
$2$&$931.5$&$153\;26$&$1.98393$&$157\;25$&$1.87476$&$6\;10$&$1.29918$&$9.86069$\\
$3$&$928.3$&$152\;3$&$2.00702$&$154\;41$&$1.86989$&$8\;58$&$1.30030$&$0.03568$\\
$4$&$924.8$&$150\;55$&$2.02930$&$151\;54$&$1.86509$&$11\;46$&$1.30115$&$0.15908$\\[2pt]
$5$&$921.0$&$150\;0$&$2.05070$&$149\;4$&$1.86042$&$14\;34$&$1.30175$&$0.25400$\\
$6$&$917,0$&$149\;16$&$2.07116$&$146\;11$&$1.85592$&$17\;22$&$1.30211$&$0.33075$\\
\hline
\end{tabular}
\end{center}
\endgroup
\clearpage
\SourceLeaf{191}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
TABLE FOR CALCULATING THE VALUES OF $X$.\par
\smallskip
\begin{tabular}{r|r|r|r|r|r|r|r|r}
\hline
$\varphi$&$a^0$&$A'$&$\log a'$&$A''$&$\log a''$&$A'''$&$\log a'''$&\shortstack{$A''''=322^0\;26'$\\$\log a''''$}\\\hline
$-45^0$&$+680.2$&$122^0\;10'$&$2.14420$&$48^0\;23'$&$1.69506$&$113^0\;0'$&$1.33262$&$0.71661$\\
$46$&$672.0$&$118\;16$&$2.13005$&$46\;7$&$1.68438$&$114\;15$&$1.32867$&$0.70092$\\
$47$&$663.5$&$113\;56$&$2.11708$&$43\;49$&$1.67335$&$115\;26$&$1.32395$&$0.68415$\\
$48$&$654.8$&$109\;7$&$2.10605$&$41\;29$&$1.66199$&$116\;34$&$1.31844$&$0.66626$\\
$49$&$645.9$&$103\;53$&$2.09781$&$39\;7$&$1.65036$&$117\;39$&$1.31210$&$0.64728$\\[2pt]
$50$&$636.7$&$98\;16$&$2.09320$&$36\;42$&$1.63848$&$118\;40$&$1.30491$&$0.62713$\\
$51$&$627.2$&$92\;24$&$2.09289$&$34\;16$&$1.62640$&$119\;39$&$1.29681$&$0.60579$\\
\hline
\end{tabular}
\end{center}
\endgroup
%
\clearpage
\SourceLeaf{192}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
TABLE FOR CALCULATING THE VALUES OF $Y$.\par
\smallskip
\begin{tabular}{r|r|r|r|r|r|r|r}
\hline
$\varphi$&$B'$&$\log b'$&$B''$&$\log b''$&$B'''$&$\log b'''$&\shortstack{$B''''=232^0\;26'$\\$\log b''''$}\\\hline
$+90^0$&$22^0\;9'$&$2.07430$&$77^0\;16'$&$-\infty$&$311^0\;48'$&$-\infty$&$-\infty$\\
$89$&$22\;7$&$2.07437$&$77\;16$&$0.60263$&$311\;48$&$8.41408$&$6.04423$\\
$88$&$22\;2$&$2.07458$&$77\;15$&$0.90333$&$311\;49$&$9.01591$&$6.94713$\\
$87$&$21\;54$&$2.07493$&$77\;12$&$1.07889$&$311\;50$&$9.36770$&$7.47507$\\
$86$&$21\;43$&$2.07543$&$77\;9$&$1.20311$&$311\;52$&$9.61702$&$7.84942$\\[2pt]
$85$&$21\;29$&$2.07607$&$77\;5$&$1.29903$&$311\;54$&$9.81013$&$8.13956$\\
$84$&$21\;11$&$2.07686$&$77\;0$&$1.37704$&$311\;57$&$9.96763$&$8.37637$\\
\hline
\end{tabular}
\end{center}
\endgroup
\clearpage
\SourceLeaf{193}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
TABLE FOR CALCULATING THE VALUES OF $Y$.\par
\smallskip
\begin{tabular}{r|r|r|r|r|r|r|r}
\hline
$\varphi$&$B'$&$\log b'$&$B''$&$\log b''$&$B'''$&$\log b'''$&\shortstack{$B''''=232^0\;26'$\\$\log b''''$}\\\hline
$+45^0$&$354^0\;34'$&$2.22057$&$59^0\;27'$&$2.04545$&$320^0\;50'$&$1\;56254$&$0.86712$\\
$44$&$354\;4$&$2.22512$&$58\;31$&$2.04605$&$321\;17$&$1\;57464$&$0.88947$\\
$43$&$353\;35$&$2.22956$&$57\;33$&$2.04632$&$321\;44$&$1.58619$&$0.91105$\\
$42$&$353\;7$&$2.23389$&$56\;33$&$2.04627$&$322\;13$&$1\;59721$&$0.93189$\\
$41$&$352\;40$&$2.23811$&$55\;30$&$2.04594$&$322\;42$&$1\;60771$&$0.95201$\\[2pt]
$40$&$352\;14$&$2.24221$&$54\;26$&$2.04530$&$323\;13$&$1.61772$&$0.97143$\\
$39$&$351\;50$&$2.24618$&$53\;20$&$2.04441$&$323\;44$&$1\;62725$&$0.99018$\\
\hline
\end{tabular}
\end{center}
\endgroup
\clearpage
\SourceLeaf{194}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
TABLE FOR CALCULATING THE VALUES OF $Y$.\par
\smallskip
\begin{tabular}{r|r|r|r|r|r|r|r}
\hline
$\varphi$&$B'$&$\log b'$&$B''$&$\log b''$&$B'''$&$\log b'''$&\shortstack{$B''''=232^0\;26'$\\$\log b''''$}\\\hline
$0^0$&$341^0\;7'$&$2.29800$&$351^0\;8'$&$1.96035$&$355^0\;45'$&$1.75132$&$1.31867$\\
$-1$&$340\;40$&$2.29869$&$349\;29$&$1.95846$&$356\;47$&$1.75060$&$1.31847$\\
$2$&$340\;12$&$2.29850$&$347\;50$&$1.95649$&$357\;51$&$1.74976$&$1.31788$\\
$3$&$339\;42$&$2.29836$&$346\;13$&$1.95444$&$358\;54$&$1.74880$&$1.31688$\\
$4$&$339\;11$&$2.29827$&$344\;36$&$1.95228$&$359\;57$&$1.74772$&$1.31549$\\[2pt]
$5$&$338\;38$&$2.29824$&$343\;1$&$1.95002$&$1\;0$&$1.74652$&$1.31370$\\
$6$&$338\;3$&$2.29830$&$341\;26$&$1.94764$&$2\;3$&$1.74520$&$1.31151$\\
\hline
\end{tabular}
\end{center}
\endgroup
\clearpage
\SourceLeaf{195}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
TABLE FOR CALCULATING THE VALUES OF $Y$.\par
\smallskip
\begin{tabular}{r|r|r|r|r|r|r|r}
\hline
$\varphi$&$B'$&$\log b'$&$B''$&$\log b''$&$B'''$&$\log b'''$&\shortstack{$B''''=232^0\;26'$\\$\log b''''$}\\\hline
$-45^0$&$304^0\;41'$&$2.45804$&$282^0\;7'$&$1.71533$&$34^0\;3'$&$1.52785$&$0.86712$\\
$46$&$304\;1$&$2.46539$&$280\;31$&$1.70636$&$34\;34$&$1.51502$&$0.84398$\\
$47$&$303\;22$&$2.47272$&$278\;56$&$1.69729$&$35\;3$&$1.50161$&$0.82002$\\
$48$&$302\;44$&$2.48003$&$277\;21$&$1.68810$&$35\;32$&$1.48759$&$0.79520$\\
$49$&$302\;8$&$2.48730$&$275\;47$&$1.67880$&$36\;0$&$1.47296$&$0.76950$\\[2pt]
$50$&$301\;33$&$2.49451$&$274\;13$&$1.66937$&$36\;27$&$1.45767$&$0.74287$\\
$51$&$301\;0$&$2.50166$&$272\;40$&$1.65981$&$36\;54$&$1.44170$&$0.71528$\\
\hline
\end{tabular}
\end{center}
\endgroup
\clearpage
\SourceLeaf{196}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
TABLE FOR CALCULATING THE VALUES OF $Z$.\par
\smallskip
\begin{tabular}{r|r|r|r|r|r|r|r|r}
\hline
$\varphi$&$c^0$&$C'$&$\log c'$&$C''$&$\log c''$&$C'''$&$\log c'''$&\shortstack{$C''''=322^0\;26'$\\$\log c''''$}\\\hline
$+90^0$&$+1652.9$&$172^0\;29'$&$-\infty$&$176^0\;59'$&$-\infty$&$36^0\;0'$&$-\infty$&$-\infty$\\
$89$&$1652.8$&$172\;27$&$0.72139$&$176\;59$&$9.17222$&$36\;0$&$6.83649$&$4.38300$\\
$88$&$1652.7$&$172\;20$&$1.02153$&$176\;58$&$9.77385$&$36\;1$&$7.73926$&$5.58686$\\
$87$&$1652.4$&$172\;8$&$1.19615$&$176\;56$&$0.12532$&$36\;2$&$8.26700$&$6.29078$\\
$86$&$1652.1$&$171\;51$&$1.31904$&$176\;53$&$0.37419$&$36\;4$&$8.64106$&$6.78992$\\[2pt]
$85$&$1651.7$&$171\;30$&$1.41333$&$176\;49$&$0.56672$&$36\;6$&$8.93082$&$7.17676$\\
$84$&$1651.1$&$171\;3$&$1.48952$&$176\;45$&$0.72351$&$36\;8$&$9.16719$&$7.49252$\\
\hline
\end{tabular}
\end{center}
\endgroup
\clearpage
\SourceLeaf{197}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
TABLE FOR CALCULATING THE VALUES OF $Z$.\par
\smallskip
\begin{tabular}{r|r|r|r|r|r|r|r|r}
\hline
$\varphi$&$c^0$&$C'$&$\log c'$&$C''$&$\log c''$&$C'''$&$\log c'''$&\shortstack{$C''''=322^0\;26'$\\$\log c''''$}\\\hline
$+45^0$&$+1354.1$&$93^0\;56'$&$2.32288$&$159^0\;51'$&$2.18474$&$45^0\;3'$&$1.57728$&$0.81352$\\
$44$&$1334.2$&$92\;34$&$2.34027$&$158\;53$&$2.19069$&$45\;31$&$1.59606$&$0.84332$\\
$43$&$1313.6$&$91\;18$&$2.35721$&$157\;53$&$2.19598$&$46\;0$&$1.61401$&$0.87209$\\
$42$&$1292.1$&$90\;9$&$2.37367$&$156\;50$&$2.20064$&$46\;30$&$1.63116$&$0.89987$\\
$41$&$1270.0$&$89\;5$&$2.38961$&$155\;44$&$2.20468$&$47\;1$&$1.64754$&$0.92670$\\[2pt]
$40$&$1247.1$&$88\;6$&$2.40502$&$154\;36$&$2.20815$&$47\;33$&$1.66317$&$0.95260$\\
$39$&$1223.5$&$87\;12$&$2.41988$&$153\;25$&$2.21106$&$48\;6$&$1.67807$&$0.97759$\\
\hline
\end{tabular}
\end{center}
\endgroup
\clearpage
\SourceLeaf{198}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
TABLE FOR CALCULATING THE VALUES OF $Z$.\par
\smallskip
\begin{tabular}{r|r|r|r|r|r|r|r|r}
\hline
$\varphi$&$c^0$&$C'$&$\log c'$&$C''$&$\log c''$&$C'''$&$\log c'''$&\shortstack{$C''''=322^0\;26'$\\$\log c''''$}\\\hline
$0^0$&$-24.6$&$78^0\;37'$&$2.60603$&$76^0\;57'$&$2.17998$&$85^0\;45'$&$1.87626$&$1.41558$\\
$-1$&$57.6$&$78\;15$&$2.60347$&$74\;56$&$2.17876$&$87\;3$&$1.87535$&$1.41531$\\
$2$&$90.3$&$77\;50$&$2.60075$&$72\;58$&$2.17733$&$88\;22$&$1.87426$&$1.41452$\\
$3$&$122.8$&$77\;22$&$2.59789$&$71\;1$&$2.17566$&$89\;41$&$1.87301$&$1.41320$\\
$4$&$154.9$&$76\;50$&$2.59491$&$69\;6$&$2.17374$&$91\;0$&$1.87159$&$1.41134$\\[2pt]
$5$&$186.9$&$76\;14$&$2.59185$&$67\;12$&$2.17154$&$92\;19$&$1.87000$&$1.40896$\\
$6$&$218.5$&$75\;34$&$2.58874$&$65\;20$&$2.16905$&$93\;38$&$1.86824$&$1.40604$\\
\hline
\end{tabular}
\end{center}
\endgroup
\clearpage
\SourceLeaf{199}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
TABLE FOR CALCULATING THE VALUES OF $Z$.\par
\smallskip
\begin{tabular}{r|r|r|r|r|r|r|r|r}
\hline
$\varphi$&$c^0$&$C'$&$\log c'$&$C''$&$\log c''$&$C'''$&$\log c'''$&\shortstack{$C''''=322^0\;26'$\\$\log c''''$}\\\hline
$-45^0$&$-1275.1$&$24^0\;19'$&$2.71691$&$349^0\;33'$&$1.80912$&$130^0\;52'$&$1.54115$&$0.81352$\\
$46$&$1299.5$&$23\;37$&$2.72218$&$347\;25$&$1.79558$&$131\;23$&$1.52147$&$0.78266$\\
$47$&$1323.9$&$22\;58$&$2.72698$&$345\;18$&$1.78186$&$131\;54$&$1.50092$&$0.75071$\\
$48$&$1348.1$&$22\;21$&$2.73129$&$343\;13$&$1.76793$&$132\;24$&$1.47945$&$0.71762$\\
$49$&$1372.3$&$21\;47$&$2.73508$&$341\;10$&$1.75376$&$132\;53$&$1.45705$&$0.68335$\\[2pt]
$50$&$1396.2$&$21\;14$&$2.73833$&$339\;10$&$1.73931$&$133\;21$&$1.43365$&$0.64785$\\
$51$&$1420.0$&$20\;44$&$2.74100$&$337\;12$&$1.72452$&$133\;48$&$1.40924$&$0.61107$\\
\hline
\end{tabular}
\end{center}
\endgroup
%
\clearpage
\thispagestyle{empty}\SourceLeaf{200}\SourceLeaf{201}
\pdfbookmark[0]{General Theorems on Forces of Attraction and Repulsion That Vary Inversely with the Square of the Distance}{en-allgemeine-lehrsaetze-title}\hypertarget{en-allgemeine-lehrsaetze-title}{}\zlabel{en-allgemeine-lehrsaetze-title}
\begin{center}
\vspace*{0.6in}
{\Large GENERAL THEOREMS\par}
\bigskip
ON FORCES OF ATTRACTION AND REPULSION\par
\bigskip
THAT VARY INVERSELY WITH\par
\bigskip
{\Large THE SQUARE OF THE DISTANCE\par}
\vspace{0.5in}
BY\par
\bigskip
{\large CARL FRIEDRICH GAUSS.\par}
\vfill
\rule{0.85\textwidth}{0.3pt}\par
Resultate aus den Beobachtungen des magnetischen Vereins im Jahre 1839.\par
Edited by \textsc{Gauss} and \textsc{Weber}. Leipzig 1840.\par
\rule{0.85\textwidth}{0.3pt}
\end{center}
\clearpage
\SourceLeaf{203}
\fancyhead[L]{\small General Theorems on Forces of Attraction and Repulsion}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{en-lehrsaetze-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\pdfbookmark[0]{General Theorems on Forces of Attraction and Repulsion}{en-lehrsaetze-body}\hypertarget{en-lehrsaetze-body}{}\zlabel{en-lehrsaetze-body}
\begin{center}
GENERAL THEOREMS\\
ON FORCES OF ATTRACTION AND REPULSION\\
THAT VARY INVERSELY WITH\\
THE SQUARE OF THE DISTANCE.
\end{center}
\Article{1}
Nature shows us a variety of phenomena that we explain by assuming that the smallest particles of substances exert forces on one another, in inverse proportion to the squares of their mutual distances.

Foremost among these is universal gravitation Under its action, each ponderable molecule $\mu$ exerts a motive force on another $\mu'$. If the distance is set $=r$, that force is given by $\frac{\mu\mu'}{rr}$ and tends to bring them closer along the straight line joining them.

If two magnetic fluids are assumed in order to explain magnetic phenomena, with one regarded as a positive quantity and the other as negative, two such elements $\mu$, $\mu'$ also exert a motive force on each other, measured by $\frac{\mu\mu'}{rr}$. It acts along the straight line joining them, as a repulsion if $\mu$, $\mu'$ are of the same kind and as an attraction if they are of different kinds.

Much the same applies to the way the particles of the electric fluids act on one another.

\SourceLeaf{204}
The linear element $\mathrm{d}s$ of a galvanic current likewise exerts a motive force on an element $\mu$ of the magnetic fluid (if that fluid is admitted), inversely proportional to the square of the distance $r$. but here an altogether different feature also comes into play. The force is directed perpendicular to the plane laid through $\mu$ and the direction of $\mathrm{d}s$, rather than along the straight line joining the elements, and its magnitude also depends on the angle that $r$ makes with the direction of $\mathrm{d}s$, in addition to the distance. If this angle is called $\theta$, then $\frac{\sin\theta.\mu\mathrm{d}s}{rr}$ measures the motive force that $\mathrm{d}s$ exerts on $\mu$, and $\mu$ exerts an equally large force on the current element $\mathrm{d}s$ or on its ponderable carrier, in a direction parallel and opposite to that of the first force.

If, with \textsc{Ampère}, it is assumed that two elements $\mathrm{d}s$, $\mathrm{d}s'$ of galvanic currents attract or repel each other along the straight line joining them, the phenomena compel us to take this force too as inversely proportional to the square of the distance, and at the same time they require a somewhat more complicated dependence on the direction of the current elements.

In this treatise we will confine ourselves to the first three cases, or to forces that act along the straight line between the element exerting the force and the element it acts on and are simply inversely proportional to the square of the distance, although several theorems also apply to the other cases with slight changes. A detailed treatment of those cases must be reserved for another treatise.

\Article{2}
We use $a$, $b$, $c$ for the rectangular coordinates of a material point from which a repulsive or attractive force acts. The accelerating force itself at an arbitrary point $O$, whose coordinates are $x$, $y$, $z$, is denoted by
\[
\frac{\mu}{(a-x)^2+(b-y)^2+(c-z)^2}=\frac{\mu}{rr}
\]
Here $\mu$ denotes, in the first case of the preceding article, the ponderable matter
\SourceLeaf{205}
present at the first point, and in the second and third cases the quantity of magnetic or electric fluid. Resolving this force parallel to the three coordinate axes gives the components
\[
\frac{\varepsilon\mu(a-x)}{r^3},\qquad \frac{\varepsilon\mu(b-y)}{r^3},\qquad \frac{\varepsilon\mu(c-z)}{r^3}
\]
where $\varepsilon=+1$ or $=-1$ according as the force acts attractively or repulsively, as follows from the nature of what exerts the force and what receives it. These components take the form of the partial derivatives
\[
\frac{\mathrm{d}\frac{\varepsilon\mu}{r}}{\mathrm{d}x},\qquad \frac{\mathrm{d}\frac{\varepsilon\mu}{r}}{\mathrm{d}y},\qquad \frac{\mathrm{d}\frac{\varepsilon\mu}{r}}{\mathrm{d}z}
\]
Thus if the same point $O$ is acted on by several sources of force $\mu^0$, $\mu'$, $\mu''$ and so on from distances $r^0$, $r'$, $r''$ and so on, and if we set
\[
\frac{\mu^0}{r^0}+\frac{\mu'}{r'}+\frac{\mu''}{r''}+\text{ etc.}=\Sigma\frac{\mu}{r}=V
\]
the components of the total force acting at $O$ are given by
\[
\frac{\varepsilon\mathrm{d}V}{\mathrm{d}x},\qquad \frac{\varepsilon\mathrm{d}V}{\mathrm{d}y},\qquad \frac{\varepsilon\mathrm{d}V}{\mathrm{d}z}
\]

When the sources of force fill a line, a surface or a solid region continuously in place of acting from discrete points, a single, double or triple integration takes the place of the summation $\Sigma$. Only the last case occurs in nature itself. Under certain restrictions, however, we can often substitute imagined sources concentrated at points or distributed continuously along lines or over surfaces. We will therefore include those cases in our investigation. We can speak without difficulty of \textit{masses} distributed over a surface or a line, or concentrated at a point, since the term mass here simply means that from which the forces of attraction or repulsion are supposed to act.

\Article{3}
For each point in space, then, we use $x$, $y$, $z$ for its rectangular coordinates and $V$ for the sum of all the mass particles exerting force, \SourceLeaf{206}each divided by its distance from that point. Negative mass particles may be excluded or admitted, depending on the conditions of the particular investigation. Then $V$ is a function of $x$, $y$, $z$, and investigating its characteristic properties will be the key to the theory of attractive or repulsive forces itself. To make the investigations involved easier to handle, we will take the liberty of giving this $V$ a name of its own and calling the quantity the \textit{potential} of the masses to which it refers. This narrower definition suffices for our present investigation. In a broader sense, both for laws of attraction other than the inverse-square law and for the fourth case mentioned in Article 1, the potential could mean the function of $x$, $y$, $z$ whose partial derivatives give the components of the force produced.

For the total force at the point $x$, $y$, $z$ we write $p$, and for the angles its direction makes with the three coordinate axes we write $\alpha$, $\beta$, $\gamma$. The three components are then
\[
p\cos\alpha=\varepsilon\frac{\mathrm{d}V}{\mathrm{d}x},\qquad p\cos\beta=\varepsilon\frac{\mathrm{d}V}{\mathrm{d}y},\qquad p\cos\gamma=\varepsilon\frac{\mathrm{d}V}{\mathrm{d}z}
\]
and
\[
p=\BareRoot{((\frac{\mathrm{d}V}{\mathrm{d}x})^2+(\frac{\mathrm{d}V}{\mathrm{d}y})^2+(\frac{\mathrm{d}V}{\mathrm{d}z})^2)}
\]
\Article{4}
If $\mathrm{d}s$ is the element of any straight or curved line, then $\frac{\mathrm{d}x}{\mathrm{d}s}$, $\frac{\mathrm{d}y}{\mathrm{d}s}$, $\frac{\mathrm{d}z}{\mathrm{d}s}$ are the cosines of the angles this element makes with the coordinate axes. Thus if $\theta$ denotes the angle between the direction of the element and that of the resultant force there, then
\[
\cos\theta=\frac{\mathrm{d}x}{\mathrm{d}s}.\cos\alpha+\frac{\mathrm{d}y}{\mathrm{d}s}.\cos\beta+\frac{\mathrm{d}z}{\mathrm{d}s}.\cos\gamma
\]
The force projected onto the direction of $\mathrm{d}s$ is therefore
\[
p\cos\theta=\varepsilon(\frac{\mathrm{d}V}{\mathrm{d}x}.\frac{\mathrm{d}x}{\mathrm{d}s}+\frac{\mathrm{d}V}{\mathrm{d}y}.\frac{\mathrm{d}y}{\mathrm{d}s}+\frac{\mathrm{d}V}{\mathrm{d}z}.\frac{\mathrm{d}z}{\mathrm{d}s})=\frac{\varepsilon\mathrm{d}V}{\mathrm{d}s}
\]
If we draw a surface through all points at which the potential $V$ has a constant value, it will generally separate the parts of
\SourceLeaf{207}
space where $V$ is less than that value from those where $V$ is greater. If the line $s$ lies on this surface, or at least is tangent to it at the element $\mathrm{d}s$, then $\frac{\mathrm{d}V}{\mathrm{d}s}=0$. Unless the constituents of the total force cancel one another at that point, or in other words $p=0$, in which case the force has no direction, we must have $\cos\theta=0$. From this we conclude that at each point of such a surface the resultant force is normal to the surface itself. It points toward the side of space adjoining the surface where the values of $V$ are greater if $\varepsilon=+1$, and toward the opposite side if $\varepsilon=-1$. We call such a surface a \textit{surface of equilibrium}. Since such a surface can be drawn through every point, the line $s$, unless it lies entirely on a single surface of equilibrium, will meet a different one at each of its points. If $s$ cuts all the surfaces of equilibrium at right angles, a tangent to that line gives the direction of the force everywhere, and $\frac{\mathrm{d}V}{\mathrm{d}s}$ gives its magnitude.

The integral $\int p\cos\theta.\mathrm{d}s$, taken over any segment of the line $s$, is evidently $=\varepsilon(V'-V^0)$, where $V^0$, $V'$ denote the values of the potential at the starting point and the endpoint. Thus if $s$ is a closed line, that integral taken over the entire line is $=0$.

\Article{5}
It is evident that the potential must have an assignable value at every point in space lying \textit{outside} all the attracting or repelling particles. The same is true of its derivatives, both of the first and of higher orders, since on that assumption they too take the form of sums of assignable parts or integrals of differentials whose coefficients all have assignable values. Thus we obtain
\[
\begin{array}{ll}
\displaystyle\frac{\mathrm{d}V}{\mathrm{d}x}=\Sigma\frac{(a-x)\mu}{r^3},&\displaystyle\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}=\Sigma(\frac{3(a-x)^2}{r^5}-\frac{1}{r^3})\mu\\[6pt]
\displaystyle\frac{\mathrm{d}V}{\mathrm{d}y}=\Sigma\frac{(b-y)\mu}{r^3},&\displaystyle\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}y^2}=\Sigma(\frac{3(b-y)^2}{r^5}-\frac{1}{r^3})\mu\\[6pt]
\displaystyle\frac{\mathrm{d}V}{\mathrm{d}z}=\Sigma\frac{(c-z)\mu}{r^3},&\displaystyle\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}z^2}=\Sigma(\frac{3(c-z)^2}{r^5}-\frac{1}{r^3})\mu
\end{array}
\]
\SourceLeaf{208}
The familiar equation
\[
\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}y^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}z^2}=0
\]
therefore holds for all points in space lying outside the masses exerting the force.

\Article{6}
Of the various cases in which the value of the potential $V$ or its derivatives is sought at a point that does not lie outside the masses exerting the force, we will first consider the case that occurs in nature. In this case the masses fill a definite solid region with uniform or nonuniform density, finite everywhere.

Let $t$ be the entire region containing mass and $\mathrm{d}t$ an infinitesimal element of it, with coordinates $a$, $b$, $c$ and mass element $k\mathrm{d}t$. Let $V$ be the potential at the point $O$, with coordinates $x$, $y$, $z$. The distance from that element to this point is then
\[
\BareRoot{((a-x)^2+(b-y)^2+(c-z)^2)}=r
\]
Consequently we have
\[
V=\int\frac{k\mathrm{d}t}{r}
\]
with the integral taken over the whole region $t$, which entails a triple integration. It is easy to see that the integration can indeed be carried out even if $O$ lies inside the region, although $\frac{1}{r}$ then becomes infinitely large for elements infinitely close to $O$. For if we introduce polar coordinates in place of $a$, $b$, $c$ by setting
\[
a=x+r\cos u,\qquad b=y+r\sin u\cos\lambda,\qquad c=z+r\sin u\sin\lambda
\]
we obtain $\mathrm{d}t=rr\sin u.\mathrm{d}u.\mathrm{d}\lambda.\mathrm{d}r$ and hence
\[
V=\int\!\int\!\int kr\sin u.\mathrm{d}u.\mathrm{d}\lambda.\mathrm{d}r
\]
where the integration with respect to $r$ must run from $r=0$ to the value at the boundary of $t$, from $\lambda=0$ to $\lambda=2\pi$, and from $u=0$ to $u=\pi$. Thus $V$ must have a definite finite value.

\SourceLeaf{209}
It is also easy to see that here too we may set
\[
\frac{\mathrm{d}V}{\mathrm{d}x}=\int k\mathrm{d}t.\frac{\mathrm{d}\frac{1}{r}}{\mathrm{d}x}=\int\frac{k(a-x)\mathrm{d}t}{r^3}=X
\]
This is justified because this expression too, which becomes
\[
\int\!\int\!\int k\cos u.\sin u.\mathrm{d}u.\mathrm{d}\lambda.\mathrm{d}r
\]
when polar coordinates are used, can indeed be integrated. Thus $X$ has a definite finite value that varies continuously, since all the elements infinitely close to $O$ make only an infinitesimal contribution to it. For similar reasons we may also set
\[
\begin{array}{l}
\displaystyle\frac{\mathrm{d}V}{\mathrm{d}y}=\int\frac{k(b-y)\mathrm{d}t}{r^3}=Y\\[6pt]
\displaystyle\frac{\mathrm{d}V}{\mathrm{d}z}=\int\frac{k(c-z)\mathrm{d}t}{r^3}=Z
\end{array}
\]
and these quantities, like $V$, therefore have definite values within $t$ that vary continuously. This remains true on the boundary of $t$.

\Article{7}
As for derivatives of higher orders, a different procedure is needed for points within $t$, since, for example, it is not permissible to transform $\frac{\mathrm{d}X}{\mathrm{d}x}$ into
\[
\int k\mathrm{d}t.\frac{\mathrm{d}\frac{a-x}{r^3}}{\mathrm{d}x}
\]
that is, into
\[
\int k(\frac{3(a-x)^2-rr}{r^5})\mathrm{d}t
\]
since on closer examination this expression would be merely a sign without a definite, clear meaning. In fact, in any part of $t$ that encloses the point, however small, one can find subregions over which this integral exceeds any prescribed value, positive or negative. Thus the essential
\SourceLeaf{210}
condition under which alone the whole integral can be given a clear meaning is missing here, namely the applicability of the method of exhaustion.

\Article{8}
Before undertaking this investigation in its general form, it will help to clarify our ideas by considering a very simple special case.

Let $t$ be a sphere with radius $=R$ and its center at the origin of coordinates. Let the density of the mass filling the sphere be constant $=k$, and let the distance of the point $O$ from the center be denoted by $\rho=\BareRoot{(xx+yy+zz)}$. As is known, the potential has two different expressions, according as $O$ lies inside or outside the sphere. In the first case we have
\[
V=2\pi kRR-\tfrac{2}{3}\pi k\rho\rho=2\pi kRR-\tfrac{2}{3}\pi k(xx+yy+zz)
\]
and in the second
\[
V=\frac{4\pi kR^3}{3\rho}
\]
On the surface of the sphere both expressions give the same value $\tfrac{4}{3}\pi kRR$, and the potential therefore varies continuously throughout space.

For the derivatives we obtain, in the interior,
\[
\begin{array}{l}
\displaystyle\frac{\mathrm{d}V}{\mathrm{d}x}=X=-\tfrac{4}{3}\pi kx\\[6pt]
\displaystyle\frac{\mathrm{d}V}{\mathrm{d}y}=Y=-\tfrac{4}{3}\pi ky\\[6pt]
\displaystyle\frac{\mathrm{d}V}{\mathrm{d}z}=Z=-\tfrac{4}{3}\pi kz
\end{array}
\]
and in the exterior,
\[
\begin{array}{l}
\displaystyle X=-\frac{4\pi kR^3x}{3\rho^3}\\[6pt]
\displaystyle Y=-\frac{4\pi kR^3y}{3\rho^3}\\[6pt]
\displaystyle Z=-\frac{4\pi kR^3z}{3\rho^3}
\end{array}
\]
Here too the latter formulas give the same values on the surface as the former, so that $X$, $Y$, $Z$ also vary continuously throughout space.

\SourceLeaf{211}
The derivatives of these quantities, however, behave differently. In the interior we have
\[
\frac{\mathrm{d}X}{\mathrm{d}x}=-\tfrac{4}{3}\pi k,\qquad \frac{\mathrm{d}Y}{\mathrm{d}y}=-\tfrac{4}{3}\pi k,\qquad \frac{\mathrm{d}Z}{\mathrm{d}z}=-\tfrac{4}{3}\pi k
\]
and in the exterior,
\[
\begin{array}{l}
\displaystyle\frac{\mathrm{d}X}{\mathrm{d}x}=\frac{4\pi kR^3(3xx-\rho\rho)}{3\rho^5}\\[6pt]
\displaystyle\frac{\mathrm{d}Y}{\mathrm{d}y}=\frac{4\pi kR^3(3yy-\rho\rho)}{3\rho^5}\\[6pt]
\displaystyle\frac{\mathrm{d}Z}{\mathrm{d}z}=\frac{4\pi kR^3(3zz-\rho\rho)}{3\rho^5}
\end{array}
\]
On the surface the latter values exceed the former, respectively, by
\[
\frac{4\pi kxx}{RR},\qquad \frac{4\pi kyy}{RR},\qquad \frac{4\pi kzz}{RR}
\]
Thus these derivatives vary continuously throughout the interior and throughout the exterior, but jump on passing from one to the other. On the separating surface itself, they must be assigned two values, according as $\mathrm{d}x$, $\mathrm{d}y$, $\mathrm{d}z$ are regarded as positive or negative.

The same happens with the other six derivatives
\[
\frac{\mathrm{d}X}{\mathrm{d}y},\qquad \frac{\mathrm{d}X}{\mathrm{d}z},\qquad \frac{\mathrm{d}Y}{\mathrm{d}x},\qquad \frac{\mathrm{d}Y}{\mathrm{d}z},\qquad \frac{\mathrm{d}Z}{\mathrm{d}x},\qquad \frac{\mathrm{d}Z}{\mathrm{d}y}
\]
which are all $=0$ inside the sphere and undergo the jumps
\[
\frac{4\pi kxy}{RR},\qquad \frac{4\pi kxz}{RR}\text{ etc.}
\]
on crossing the spherical surface.

The sum $\frac{\mathrm{d}X}{\mathrm{d}x}+\frac{\mathrm{d}Y}{\mathrm{d}y}+\frac{\mathrm{d}Z}{\mathrm{d}z}$ or $\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}y^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}z^2}$ is $=-4\pi k$ inside the sphere and $=0$ in the exterior. On the surface itself, however, it loses its simple meaning. Strictly speaking, we can only say that it is a sum of three parts, each with two different values. Thus there are actually eight combinations. One agrees with the value on the inner side and another with the value on the outer side, while the other six have no meaning at all. I cannot admit the validity of the ana%
\SourceLeaf{212}lysis by which some geometers have obtained the value $-2\pi k$ on the surface of the sphere, or the mean of the interior and exterior values, insofar as the concept of a differential quotient is understood in its mathematical purity.

\Article{9}
The result found in the preceding example is only a particular case of the general theorem that, when the point $O$ lies inside the mass exerting the force, the value of $\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}y^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}z^2}$ equals the product of $-4\pi$ and the density at $O$. The following seems the most satisfactory way to establish this important theorem.

We assume that the density $k$ has no jumps anywhere within $t$, or that it is a function $f(a,b,c)$ of $a$, $b$, $c$ whose value varies continuously everywhere inside $t$ and outside $t$ is $=0$.

Let $t'$ be the region into which $t$ passes when the first coordinate of every point of the boundary surface is diminished by $e$, or, equivalently, when the boundary surface is moved backward by $e$ parallel to the first coordinate axis. Let $t$ consist of the regions $t^0$ and $\theta$, and $t'$ of $t^0$ and $\theta'$, so that $t^0$ is the whole region common to $t$ and $t'$. We consider the three integrals
\[
\begin{array}{ll}
\displaystyle\int\frac{f(a,b,c)(a-x)\mathrm{d}t}{((a-x)^2+(b-y)^2+(c-z)^2)^{\frac{3}{2}}}&.\ .\ .\ .\ .\ .\ .\ .\quad(1)\\[8pt]
\displaystyle\int\frac{f(a,b,c)(a-x-e)\mathrm{d}t}{((a-x-e)^2+(b-y)^2+(c-z)^2)^{\frac{3}{2}}}&.\ .\ .\ .\ .\ .\ .\quad(2)\\[8pt]
\displaystyle\int\frac{f(a+e,b,c)(a-x)\mathrm{d}t}{((a-x)^2+(b-y)^2+(c-z)^2)^{\frac{3}{2}}}&.\ .\ .\ .\ .\ .\ .\ .\quad(3)
\end{array}
\]
where integral (1), taken over the whole region $t$, gives the value of $\frac{\mathrm{d}V}{\mathrm{d}x}$ or $X$ at the point $O$. Integral (2), also taken over all of $t$, gives the value of $\frac{\mathrm{d}V}{\mathrm{d}x}$ at the point with coordinates $x+e$, $y$, $z$, a value we will denote by $X+\xi$. Evidently this integral is entirely identical to integral (3) taken over the whole region $t'$. Thus if
\SourceLeaf{213}%
\[
\begin{array}{rlcl}
\text{integral (1), taken over}&t^0&.\ .\ .\ .\ .\ .\ .\ .&l\\
\text{over}&\theta&.\ .\ .\ .\ .\ .\ .\ .&\lambda\\
\text{integral (3), taken over}&t^0&.\ .\ .\ .\ .\ .\ .\ .&l'\\
\text{over}&\theta'&.\ .\ .\ .\ .\ .\ .\ .&\lambda'
\end{array}
\]
we have $X=l+\lambda$, $X+\xi=l'+\lambda'$.

If we set $f(a+e,b,c)-f(a,b,c)=\Delta k$, the integral
\[
\int\frac{\frac{\Delta k}{e}(a-x)\mathrm{d}t}{((a-x)^2+(b-y)^2+(c-z)^2)^{\frac{3}{2}}}\quad .\ .\ .\ .\ .\ .\ .\ .\quad(4)
\]
taken over $t^0$ is $=\frac{l'-l}{e}$.

The results so far hold generally for every position of $O$. In the further argument, the case where $O$ lies on the surface itself is to be excluded, or we are to assume that $O$ lies at a measurable distance from the surface, inside or outside $t$.

Now let $e$ become infinitely small. The regions $\theta$, $\theta'$ are then two infinitely thin layers adjoining the surface of $t$. Divide this surface into elements $\mathrm{d}s$, and use $\alpha$ for the angle an outward normal erected at $\mathrm{d}s$ makes with the first coordinate axis. Then $\alpha$ is evidently acute wherever the surface of $t$ adjoins $\theta$ and obtuse wherever it adjoins $\theta'$. The elements of $\theta$ are therefore expressed by $e\cos\alpha\mathrm{d}s$, and those of $\theta'$ by $-e\cos\alpha\mathrm{d}s$. From this it is easy to conclude that $\frac{\lambda-\lambda'}{e}$ passes into the integral
\[
\int\frac{f(a,b,c)(a-x)\cos\alpha.\mathrm{d}s}{((a-x)^2+(b-y)^2+(c-z)^2)^{\frac{3}{2}}}
\]
or, equivalently,
\[
\int\frac{k(a-x)\cos\alpha.\mathrm{d}s}{r^3}
\]
taken over the entire surface, where $k$ means the density at the element $\mathrm{d}s$.

Assuming an infinitely small value of $e$, the value of $\frac{\Delta k}{e}$ also passes into the value of the partial derivative $\frac{\mathrm{d}f(a,b,c)}{\mathrm{d}a}$ or $\frac{\mathrm{d}k}{\mathrm{d}a}$, and the value of integral (4) or $\frac{(l'-l)}{e}$ into the integral
\SourceLeaf{214}%
\[
\int\frac{\frac{\mathrm{d}k}{\mathrm{d}a}.(a-x)\mathrm{d}t}{r^3}
\]
taken over the entire region $t$.

Finally, for an infinitely small $e$, the expression $\frac{l'-l}{e}-\frac{\lambda-\lambda'}{e}$ or $\frac{\xi}{e}$ is just the value of the partial derivative $\frac{\mathrm{d}X}{\mathrm{d}x}$ or $\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}$. We therefore have the simple result
\[
\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}=\frac{\mathrm{d}X}{\mathrm{d}x}=\int\frac{\frac{\mathrm{d}k}{\mathrm{d}a}.(a-x)\mathrm{d}t}{r^3}-\int\frac{k(a-x)\cos\alpha.\mathrm{d}s}{r^3}
\]
where the first integration is over the entire region $t$ and the second over its entire surface.

This result holds however close $O$ lies to the surface on the inside or the outside, provided the point lies off the surface itself, where $\frac{\mathrm{d}X}{\mathrm{d}x}$ will have two different values. The first integral varies continuously on crossing the surface. According to a theorem to be proved below, however, $-\int\frac{k(a-x)\cos\alpha\mathrm{d}s}{r^3}$ changes by the finite amount $4\pi k\cos\alpha$ on passing from an interior point infinitely close to the surface to an exterior point, where $k$ and $\alpha$ refer to the crossing point. The difference between the two values of $\frac{\mathrm{d}X}{\mathrm{d}x}$ there will be just as great.

\Article{10}
In the same way, if $\beta$ and $\gamma$ have the same meaning with respect to the second and third coordinate axes as $\alpha$ has with respect to the first, and the position of $O$ is subject to the same restriction as before, we obtain
\[
\begin{aligned}
\frac{\mathrm{d}Y}{\mathrm{d}y}&=\int\frac{\frac{\mathrm{d}k}{\mathrm{d}b}(b-y)\mathrm{d}t}{r^3}-\int\frac{k(b-y)\cos\beta.\mathrm{d}s}{r^3}\\
\frac{\mathrm{d}Z}{\mathrm{d}z}&=\int\frac{\frac{\mathrm{d}k}{\mathrm{d}c}(c-z)\mathrm{d}t}{r^3}-\int\frac{k(c-z)\cos\gamma.\mathrm{d}s}{r^3}
\end{aligned}
\]
Now consider that
\[
\frac{\mathrm{d}k}{\mathrm{d}a}.\frac{a-x}{r}+\frac{\mathrm{d}k}{\mathrm{d}b}.\frac{b-y}{r}+\frac{\mathrm{d}k}{\mathrm{d}c}.\frac{c-z}{r}
\]
\SourceLeaf{215}%
is just the value of the derivative $\frac{\mathrm{d}k}{\mathrm{d}r}$, provided that in this differentiation only the length of $r$ is treated as variable and its direction as constant. Also,
\[
\frac{a-x}{r}.\cos\alpha+\frac{b-y}{r}.\cos\beta+\frac{c-z}{r}.\cos\gamma=\cos\psi
\]
if $\psi$ denotes the angle between the outward normal at $\mathrm{d}s$ and the extended straight line $r$. It follows that, if the integral
\[
\int\frac{\frac{\mathrm{d}k}{\mathrm{d}r}}{rr}.\mathrm{d}t
\]
taken over the entire region $t$ is denoted by $M$, and the integral
\[
\int\frac{k\cos\psi}{rr}.\mathrm{d}s
\]
taken over the entire surface of $t$ by $N$, then
\[
\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}y^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}z^2}=M-N
\]

To carry out the first integration, we draw a spherical surface with center $O$ and radius $1$ and divide it into elements $\mathrm{d}\sigma$. The straight lines drawn from $O$ through all points of the perimeter of $\mathrm{d}\sigma$ and extended indefinitely form a conical surface (in the broader sense of the word). This cuts out a region from the whole of $t$, possibly consisting of several separate pieces, with general element $rr\mathrm{d}\sigma.\mathrm{d}r$. The part of $M$ belonging to this region is therefore expressed by $\mathrm{d}\sigma.\int\frac{\mathrm{d}k}{\mathrm{d}r}.\mathrm{d}r$, when the integration is taken over all parts within $t$ of a straight line through $O$ and a point of $\mathrm{d}\sigma$. This line $r$ is extended as far as necessary. Suppose that this straight line cuts the surface of $t$ successively at $O'$, $O''$, $O'''$, $O''''$ and so on. Denote by $r'$, $r''$, $r'''$, $r''''$ and so on the values of $r$ at those points, by $\mathrm{d}s'$, $\mathrm{d}s''$, $\mathrm{d}s'''$, $\mathrm{d}s''''$ and so on the corresponding elements cut from the surface of $t$ by the elementary cone, by $k'$, $k''$, $k'''$, $k''''$ and so on the values of $k$, and by $\psi'$, $\psi''$, $\psi'''$, $\psi''''$ and so on the values of $\psi$ at those elements. It is then easy to see that
\SourceLeaf{216}%

I. In the case where $O$ lies inside $t$, the number of those points is odd, and the integration $\int\frac{\mathrm{d}k}{\mathrm{d}r}.\mathrm{d}r$ must be carried out from $r=0$ to $r=r'$, then from $r=r''$ to $r=r'''$ and so on. Thus if the density at $O$ is denoted by $k^0$, we obtain
\[
\int\frac{\mathrm{d}k}{\mathrm{d}r}.\mathrm{d}r=-k^0+k'-k''+k'''-k''''+\text{ etc.}
\]
Since the angles $\psi'$, $\psi''$, $\psi'''$, $\psi''''$ and so on are evidently alternately acute and obtuse, we have
\[
\begin{aligned}
\mathrm{d}s'.\cos\psi'&=+r'r'\mathrm{d}\sigma\\
\mathrm{d}s''.\cos\psi''&=-r''r''\mathrm{d}\sigma\\
\mathrm{d}s'''.\cos\psi'''&=+r'''r'''\mathrm{d}\sigma\\
\mathrm{d}s''''.\cos\psi''''&=-r''''r''''\mathrm{d}\sigma
\end{aligned}
\]
and so on, and consequently
\[
\begin{aligned}
\mathrm{d}\sigma\int\frac{\mathrm{d}k}{\mathrm{d}r}.\mathrm{d}r&=-k^0\mathrm{d}\sigma+\frac{k'\cos\psi'}{r'r'}\mathrm{d}s'+\frac{k''\cos\psi''}{r''r''}\mathrm{d}s''+\frac{k'''\cos\psi'''}{r'''r'''}+\text{ etc.}\\
&=-k^0\mathrm{d}\sigma+\sum\frac{k\cos\psi}{rr}\mathrm{d}s
\end{aligned}
\]
where the sum extends over all $\mathrm{d}s$ corresponding to the element $\mathrm{d}\sigma$. Integrating over all $\mathrm{d}\sigma$ therefore gives
\[
M=-4\pi k^0+\int\frac{k\cos\psi}{rr}\mathrm{d}s
\]
where the integral must be taken over the entire surface, or $M=-4\pi k^0+N$. Consequently
\[
\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}y^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}z^2}=-4\pi k^0
\]

II. In the case where $O$ lies outside $t$, only those $\mathrm{d}\sigma$ need be considered for which the straight line through $O$ and a point of $\mathrm{d}\sigma$ actually meets the region $t$. Here the number of points $O'$, $O''$, $O'''$ and so on is always even, and the angles $\psi'$, $\psi''$, $\psi'''$ and so on are alternately obtuse and acute. Thus
\[
\begin{aligned}
\mathrm{d}s'.\cos\psi'&=-r'r'\mathrm{d}\sigma,\\
\mathrm{d}s''.\cos\psi''&=+r''r''\mathrm{d}\sigma,\\
\mathrm{d}s'''\cos\psi'''&=-r'''r'''\mathrm{d}\sigma\text{ etc.}
\end{aligned}
\]
Since the integration $\int\frac{\mathrm{d}k}{\mathrm{d}r}.\mathrm{d}r$ here must be carried out from $r=r'$ to $r=r''$, then from $r=r'''$
\SourceLeaf{217}%
to $r=r''''$ and so on, we obtain
\[
\begin{aligned}
\mathrm{d}\sigma.\int\frac{\mathrm{d}k}{\mathrm{d}r}.\mathrm{d}r&=\frac{k'\cos\psi'}{r'r'}.\mathrm{d}s'+\frac{k''\cos\psi''}{r''r''}.\mathrm{d}s''\\
&\quad{}+\frac{k'''\cos\psi'''}{r'''r'''}.\mathrm{d}s'''+\text{etc.}\\
&=\sum\frac{k\cos\psi}{rr}\mathrm{d}s
\end{aligned}
\]
and after the second integration over all the relevant $\mathrm{d}\sigma$,
\[
M=\int\frac{k\cos\psi}{rr}\mathrm{d}s=N
\]
hence, as is already known,
\[
\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}y^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}z^2}=0
\]

\Article{11}
Although our proof assumes that the density varies continuously throughout the \textit{whole} region $t$, that condition is not necessary for our result to hold. It is enough for the density at $O$ to vary continuously in every direction, or for $O$ to lie inside a region, however small, satisfying this condition. If we set the potential of the mass contained in \textit{this} region $=V'$ and the potential of the remaining masses outside it $=V''$, the total potential is $V=V'+V''$. Since, by the preceding article,
\[
\begin{aligned}
\frac{\mathrm{d}\mathrm{d}V'}{\mathrm{d}x^2}+\frac{\mathrm{d}\mathrm{d}V'}{\mathrm{d}y^2}+\frac{\mathrm{d}\mathrm{d}V'}{\mathrm{d}z^2}&=-4\pi k^0\\
\frac{\mathrm{d}\mathrm{d}V''}{\mathrm{d}x^2}+\frac{\mathrm{d}\mathrm{d}V''}{\mathrm{d}y^2}+\frac{\mathrm{d}\mathrm{d}V''}{\mathrm{d}z^2}&=0
\end{aligned}
\]
we have
\[
\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}y^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}z^2}=-4\pi k^0
\]
If this condition fails at the point $O$, so that it lies on the surface separating two regions in which the density varies continuously within each region but jumps on passing from one to the other, then, generally speaking, $\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}$, $\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}y^2}$, $\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}z^2}$ each have two different values there. Their sum is subject to the same observation made at the end of Article 8.
\SourceLeaf{218}%
\Article{12}
As already noted above, we also include in our investigation the ideal case in which forces of attraction or repulsion are assumed to come from the parts of a \textit{surface}. We take the liberty of describing the source of the force as a mass distributed over the surface. By the density at any point of the surface we mean, in this case, the quotient obtained by dividing the mass contained in a surface element to which the point belongs by that element. This density may be uniform, the same at all points, or nonuniform. In the latter case it may vary continuously over the whole surface, that is, differ only infinitely little at any two infinitely close points. Or the whole surface may break up into two or more pieces, with continuous variation within each piece and a jump on passing from one to another. We can also imagine a distribution in which the density becomes infinitely great at particular points or lines, while the total mass remains finite. The surface itself, insofar as it is not a plane, will generally be assigned continuous curvature, while allowing interruptions at particular points (corners) or lines (edges).

\expandafter\def\csname HistoricalNoteText22\endcsname{It is easy to establish that the integral expressing the potential is finite by dividing the surface into elements in a manner similar to that used in Article 15 below. At the same time this shows that the parts of the surface infinitely close to the two points in question contribute only infinitely little to the whole integral, from which the preceding assertion is easily proved.}%
Under these assumptions the potential also has a definite finite value at each point of the surface itself where the density is not infinitely great. The value at a second point infinitely close to it, whether on the surface or off it, can differ from that value only infinitely little\HistoricalNote{22}. In other words, the potential varies continuously along any line, whether it lies on the surface itself or crosses it.

\Article{13}
If we denote by $k$ the density in the surface element $\mathrm{d}s$, by
\SourceLeaf{219}%
$a$, $b$, $c$ the coordinates of a point belonging to it, by $r$ its distance from a point $O$ whose coordinates are $x$, $y$, $z$, and by $V$ the potential of the mass contained in the surface at the point $O$, then $V=\int\frac{k\mathrm{d}s}{r}$, with the integral taken over the entire surface. Finally, if we denote by $X$, $Y$, $Z$ the integrals
\[
\int\frac{k(a-x)\mathrm{d}s}{r^3},\quad\int\frac{k(b-y)\mathrm{d}s}{r^3},\quad\int\frac{k(c-z)\mathrm{d}s}{r^3}
\]
understood in the same way, then $X$, $Y$, $Z$ do have exactly the same meaning as $\frac{\mathrm{d}V}{\mathrm{d}x}$, $\frac{\mathrm{d}V}{\mathrm{d}y}$, $\frac{\mathrm{d}V}{\mathrm{d}z}$ as long as $O$ lies off the surface. Strictly speaking, however, this is no longer true when $O$ is a point of the surface itself, and the discrepancy takes different forms according to the angle that the normal to the surface makes with the coordinate axis in question. It is evidently enough to describe the behavior with respect to the first coordinate axis alone.

I. If that angle $=0$, then at $O$ the integral $X$ has a definite value, whereas $\frac{\mathrm{d}V}{\mathrm{d}x}$ has two different values according to whether $\mathrm{d}x$ is regarded as positive or negative.

II. If the angle is a right angle, the expression for $X$ cannot be integrated in the true sense (since a remark similar to that in Article 7 then applies), whereas $\frac{\mathrm{d}V}{\mathrm{d}x}$ has only one definite value.

III. If the angle is acute, $X$ behaves as in the second case, and $\frac{\mathrm{d}V}{\mathrm{d}x}$ as in the first.

Further special modifications occur if continuity is interrupted at $O$ with respect to either the density or the curvature. For our main purpose, however, it is unnecessary to discuss in detail such exceptional cases, which can occur only along individual lines or at individual points. In examining the matter more closely, we shall therefore assume that there is a definite finite density and a definite tangent plane at the point in question.

\Article{14}
Before undertaking the investigation in its generality, it will be useful to consider a simple special case. Let the surface be a portion $A$ of a spherical surface, and let its density be uniform, or $k$ constant. Thus $V$, $X$ are the values of the integrals
\SourceLeaf{220}%
\[
\int\frac{k\mathrm{d}s}{r},\quad\int\frac{k(a-x)\mathrm{d}s}{r^3}
\]
taken over $A$. If we denote by $V'$, $X'$ the same integrals taken over the remaining part of the spherical surface $B$, and by $V^0$, $X^0$ those taken over the entire spherical surface, then $V=V^0-V'$, $X=X^0-X'$. We shall also denote the radius of the sphere by $R$, place the origin of coordinates at the center of the sphere, and set $\BareRoot{(xx+yy+zz)}$, or the distance of the point $O$ from the center of the sphere, $=\rho$.

It is known that $V^0=4\pi kR$ when $O$ lies inside the sphere, whereas $V^0=\frac{4\pi kRR}{\rho}$ when $O$ lies outside it. On the spherical surface itself the two values coincide. The derivative $\frac{\mathrm{d}V^0}{\mathrm{d}x}$ is therefore $=0$ inside the sphere and $=-\frac{4\pi kRRx}{\rho^3}$ outside it. On the spherical surface itself, however, both values apply at once, according to the sign of $\mathrm{d}x$. These two values are equal only when $x=0$, which corresponds to case II of the preceding article.

The expression for $X^0$, which has the same meaning as $\frac{\mathrm{d}V^0}{\mathrm{d}x}$ inside and outside the sphere, becomes an empty symbol on the surface, insofar as a true integration is not permissible. The sole exception is the case in which, for the infinitely close elements of the surface, $a-x$ becomes an infinitesimal of a higher order than $r$, namely when $y=0$, $z=0$. $x=\pm R$, in which case integration gives $X^0=\mp2\pi k$, agreeing with neither value of $\frac{\mathrm{d}V^0}{\mathrm{d}x}$, but rather with their mean. This case evidently belongs to I in the preceding article.

Now, if $O$ is a point on the spherical surface lying inside $A$, then $X'$ and $\frac{\mathrm{d}V'}{\mathrm{d}x}$ have the same meaning and have definite values that vary continuously. It follows that the relation between $X^0-X'$ and $\frac{\mathrm{d}V^0}{\mathrm{d}x}-\frac{\mathrm{d}V'}{\mathrm{d}x}$, that is, between $X$ and $\frac{\mathrm{d}V}{\mathrm{d}x}$, is exactly the same as that between $X^0$ and $\frac{\mathrm{d}V^0}{\mathrm{d}x}$. The propositions stated in the preceding article therefore follow of themselves.

\Article{15}
For the more general investigation, it is advantageous to place the origin of coordinates at a point $P$ on the surface itself and to make the first coordinate axis perpendicular to the tangent plane at $P$.
\SourceLeaf{221}%

If we denote by $\psi$ the angle between the normal to an arbitrary surface element $\mathrm{d}s$ and the first coordinate axis, then $\cos\psi.\mathrm{d}s$ is the projection of $\mathrm{d}s$ onto the plane of $b$ and $c$. If we set
\[
\BareRoot{(bb+cc)}=\rho,\quad b=\rho\cos\theta,\quad c=\rho\sin\theta
\]
then $\rho\mathrm{d}\rho.\mathrm{d}\theta$ represents an arbitrary element of this plane, and the corresponding surface element is $\mathrm{d}s=\frac{\rho\mathrm{d}\rho.\mathrm{d}\theta}{\cos\psi}$. The mass element contained in it is therefore $=h\rho\mathrm{d}\rho.\mathrm{d}\theta$, if for brevity we write $h$ for $\frac{k}{\cos\psi}$.

We shall now investigate how far the value of $X$ changes by a jump as the point $O$ passes along the first coordinate axis from one side of the surface to the other, or as $x$ passes from a negative value to a positive one. For this question it evidently makes no difference whether we consider the entire surface or only an arbitrarily small portion enclosing the point $P$, since the contribution of the remaining portion of the surface to the value of $X$ varies continuously. We may therefore take $\rho$ only from $0$ to an arbitrarily small limiting value $\rho'$ and assume that, within the surface so bounded, $h$ and $\frac{a}{\rho}$ vary continuously everywhere. For each definite value of $\theta$, if we set the value of the integral $\int\frac{h(a-x)\rho\mathrm{d}\rho}{r^3}$, taken from $\rho=0$ to $\rho=\rho'$, $=Q$, then $X=\int Q\mathrm{d}\theta$, where the integration is to extend from $\theta=0$ to $\theta=2\pi$.

We must now compare the values of $X$ for $x=0$, for an infinitely small positive $x$, and for an infinitely small negative one (the other two coordinates $y$, $z$ being taken $=0$ throughout). We denote these three values of $X$ by $X^0$, $X'$, $X''$, and the corresponding values of $Q$ by $Q^0$, $Q'$, $Q''$.

Since $r=\BareRoot{((a-x)^2+\rho\rho)}$, treating $\theta$ as constant gives
\[
\mathrm{d}\frac{h(a-x)}{r}=-\frac{h(a-x)\rho\mathrm{d}\rho}{r^3}+\frac{\mathrm{d}h}{\mathrm{d}\rho}.\frac{a-x}{r}.\mathrm{d}\rho+\frac{\mathrm{d}a}{\mathrm{d}\rho}.\frac{h\rho\rho}{r^3}.\mathrm{d}\rho
\]
and consequently
\[
Q=\int\frac{\mathrm{d}h}{\mathrm{d}\rho}.\frac{a-x}{r}.\mathrm{d}\rho+\int\frac{\mathrm{d}a}{\mathrm{d}\rho}.\frac{h\rho\rho}{r^3}.\mathrm{d}\rho-\frac{h'(a'-x)}{r'}+\text{Const.}
\]
where both integrations extend from $\rho=0$ to $\rho=\rho'$, and the values
\SourceLeaf{222}%
of $h,a,r$ for $\rho=\rho'$ are denoted by $h',a',r'$. As the constant we must take the value of $\frac{h(a-x)}{r}$ for $\rho=0$. If we denote the density at $P$ by $k^0$, this value is $=-k^0$ for a positive $x$ and $=+k^0$ for a negative one, since for $\rho=0$ we evidently have $a=0$, $\psi=0$, $h=k^0$, $x=\pm r$. For the case $x=0$, however, the constant must be the limiting value of $\frac{ha}{r}$ as $\rho$ becomes infinitely small. This is $=0$, because $a$ becomes an infinitesimal of a higher order than $r$.

The value of the integral $\int\frac{\mathrm dh}{\mathrm d\rho}.\frac{a-x}{r}.\mathrm d\rho$ remains the same up to an infinitely small difference, whether we set $x=0$ or make it infinitely small $=\pm\varepsilon$. For if we split that integral into
\[
\int_0^\delta\frac{\mathrm dh}{\mathrm d\rho}.\frac{a-x}{r}.\mathrm d\rho+\int_\delta^{\rho'}\frac{\mathrm dh}{\mathrm d\rho}.\frac{a-x}{r}.\mathrm d\rho
\]
it is clear that the assertion holds for the first part if $\delta$ is infinitely small, and for the second if $\frac{\delta}{\varepsilon}$ is infinitely large, hence for the whole if $\delta$ is an infinitesimal of a lower order than $\varepsilon$.

A similar argument also applies to the integral $\int\frac{\mathrm da}{\mathrm d\rho}.\frac{h\rho\rho}{r^3}.\mathrm d\rho$, if the points of the surface corresponding to a definite value of $\theta$ form a curve with measurable curvature at $P$, so that $\frac{a}{\rho\rho}$ has a finite, continuously varying value in the region considered here. If we denote this value by $A$, then
\[
\frac{\mathrm da}{\mathrm d\rho}=2A\rho+\frac{\mathrm dA}{\mathrm d\rho}.\rho\rho
\]
and that integral splits into the following two
\[
\int\frac{2\rho^3Ah\mathrm d\rho}{r^3}+\int\frac{\mathrm dA}{\mathrm d\rho}.\frac{\rho^4}{r^3}h\mathrm d\rho
\]
for both of which the validity of the preceding argument is evident.

Finally, the values of $\frac{h'(a'-x)}{r'}$ are also evidently equal, up to infinitely small differences, for all three values of $x$.

It follows that $Q'+k^0$, $Q^0$, $Q''-k^0$ are equal up to infinitely small differences, and the same must therefore hold for
\[
\int(Q'+k^0)\mathrm d\theta,\quad\int Q^0\mathrm d\theta,\quad\int(Q''-k^0)\mathrm d\theta
\]
or for the quantities
\[
X'+2\pi k^0,\quad X^0,\quad X''-2\pi k^0
\]

\SourceLeaf{223}%
This important proposition can also be expressed as follows. The limiting value of $X$ as positive $x$ becomes infinitely small is $X^0-2\pi k^0$, whereas as negative $x$ becomes infinitely small it is $X^0+2\pi k^0$. In other words, $X$ changes twice by a jump of $-2\pi k^0$ as $x$ passes from a negative value to a positive one, the first time when $x$ reaches the value $0$, and the second when it passes beyond it.

\Article{16}
The proof in the preceding article assumes that the intersections of the surface with planes drawn through the first coordinate axis have measurable curvature at $P$. Our result remains valid even if the curvature at $P$ is infinitely large, with a single exception. That $\frac a\rho$ must itself become infinitely small for infinitely small $\rho$ follows already from the assumption that the surface has a definite tangent plane at $P$. The two quantities are of the same order only when the radius of curvature is finite. For an infinitely small radius of curvature, however, $\frac a\rho$ will be of lower order than $\rho$. We will now show that our results remain valid in the latter case too, provided the orders of the two quantities are \textit{comparable}.

Suppose, then, that $\frac a\rho$ is of the same order as $\rho^\mu$, where $\mu$ is a finite positive exponent. Thus $\frac{a}{\rho^{1+\mu}}$ is a finite quantity that varies continuously in the region under consideration. We will denote this quantity by $B$. The integral $\int\frac{\mathrm da}{\mathrm d\rho}.\frac{h\rho\rho}{r^3}\mathrm d\rho$ therefore splits into the following two
\[
\int\frac{(1+\mu)\rho^{2+\mu}hB\mathrm d\rho}{r^3}+\int\frac{\rho^{3+\mu}}{r^3}.\frac{\mathrm dB}{\mathrm d\rho}.h\mathrm d\rho
\]
The conclusions of the preceding article apply directly to the second integral and to the first after a slight transformation. If we set $\frac1\mu=m$, $\rho^\mu=\sigma$ or $\rho=\sigma^m$, that integral becomes
\[
=(m+1)\int\frac{Bh\sigma^{3m}\mathrm d\sigma}{(\sigma^{2m}+(a-x)^2)^{\frac32}}
\]
This integral, too, evidently has only an infinitely small value as long as integration extends only from $0$ to an infinitely small value of $\sigma$. For any finite value of $\sigma$, however, the coefficient
\SourceLeaf{224}%
of $\mathrm d\sigma$ has the same value up to an infinitely small difference, whether we take $x=0$ or take it to be infinitely small. This therefore applies to the whole integral as well when it extends from $\sigma=0$ to $\sigma=\BareRoot[m]{\rho'}$.

Our conclusions cease to hold in just one case, namely when $\frac a\rho$ is no longer of the same order as any power of $\rho$, as would happen, for example, if $\frac a\rho$ were of the same order as $\frac{1}{\log\frac1\rho}$. In this case $Q$ would grow without bound as the point $O$ came infinitely close to the surface. The same would hold for $X$ if this behavior occurred for every value of $\theta$, rather than for only one or a few. There is no need to develop this further here, since we can exclude this singular case from our investigation altogether without loss.

\Article{17}
We will now use the same assumptions and notation as in Article 15 to examine the quantity $Y$, of which $\frac{hb\mathrm db.\mathrm dc}{r^3}$ is an arbitrary element. Since $r=\BareRoot{(bb+cc+(a-x)^2)}$, we have
\[
\frac{\mathrm d\frac hr}{\mathrm db}=-\frac{hb}{r^3}+\frac1r.\frac{\mathrm dh}{\mathrm db}-\frac{h(a-x)}{r^3}.\frac{\mathrm da}{\mathrm db}
\]
when $c$ is held constant. The first integration on that basis therefore gives
\[
\int\frac{hb\mathrm db}{r^3}=\frac{h^*}{r^*}-\frac{h^{**}}{r^{**}}+\int\frac1r.\frac{\mathrm dh}{\mathrm db}.\mathrm db-\int\frac{h(a-x)}{r^3}.\frac{\mathrm da}{\mathrm db}.\mathrm db
\]
where the integrations run from the smallest to the largest value of $b$ for each given value of $c$, and $h^*,r^*,h^{**},r^{**}$ denote the values of $h$ and $r$ at those bounds, If we write for brevity
\[
\frac{h^*}{r^*}-\frac{h^{**}}{r^{**}}=T,\quad\frac\rho r.\frac{\mathrm dh}{\mathrm db}-\frac{h(a-x)\rho}{r^3}.\frac{\mathrm da}{\mathrm db}=U
\]
then
\[
Y=\int T\mathrm dc+\iint\frac U\rho.\mathrm db.\mathrm dc
\]
\SourceLeaf{225}%
where the integration with respect to $c$ must extend from the smallest value of this coordinate on the surface to the largest. In the double integral, $\mathrm db.\mathrm dc$ represents the projection of an arbitrary element of the surface onto the plane of $b,c$, so we may also write $\rho\mathrm d\rho.\mathrm d\theta$ for it. We then obtain
\[
Y=\int T\mathrm dc+\iint U\mathrm d\rho.\mathrm d\theta
\]
where the double integral must be taken from $\rho=0$ to $\rho=\rho'$ and from $\theta=0$ to $\theta=2\pi$. Reasoning as in Article 15, we readily see that the values of this expression agree up to infinitely small differences whether we take $x=0$ or take it to be infinitely small. In other words, the value of $Y$ has the same limit as positive and negative values of $x$ become infinitely small, and this limit is exactly the value of the above formula when we set $x=0$. By analogy we will denote this value by $Y^0$. We must point out, however, that we cannot call this \textit{the} value of $\int\frac{kb\mathrm ds}{r^3}$ for $x=0$ (since this expression for $x=0$ cannot be integrated in the true sense). It is only \textit{a} value of the integral, the one obtained by integrating in the order used above.

This result needs a qualification, similar to the one in Article 16, in the singular case where the radii of curvature at $P$ are infinitely small, and likewise when $\frac{\mathrm dh}{\mathrm db}$ becomes infinitely large there. For our purpose, however, there is no need to consider these exceptional cases separately. They can occur only at individual points or along individual lines (thus only at the boundaries of parts of the surface, never within those parts).

Finally, it is evident that the quantity $Z$, or the integral $\int\frac{kc\mathrm ds}{r^3}$, behaves exactly as $Y$ does. When the point $O$ comes infinitely close to the point $P$ along the first coordinate axis, this integral has the same limit $Z^0$ whether the approach is from the positive or the negative side. This limit is also the value of $\iint\frac{hc\mathrm dc.\mathrm db}{r^3}$ for $x=0$ when we integrate first with respect to $c$.

\SourceLeaf{226}%

\Article{18}
Consider that the quantities $\frac{\mathrm dV}{\mathrm dx}$, $\frac{\mathrm dV}{\mathrm dy}$, $\frac{\mathrm dV}{\mathrm dz}$ agree without qualification with $X,Y,Z$ at every point of space off the surface itself, and that $V$ varies continuously everywhere. We can then readily infer from the results of the preceding article that at an infinitely small distance from $P$, or for infinitely small values of $x,y,z$, the value of $V$ is given, up to infinitely small quantities of higher order, by
\[
V^0+x(X^0-2\pi k^0)+yY^0+zZ^0
\]
when $x$ is positive, or by
\[
V^0+x(X^0+2\pi k^0)+yY^0+zZ^0
\]
when $x$ is negative. Here $V^0$ denotes the value of $V$ at the point $P$ itself, or for $x=0$, $y=0$, $z=0$. Let us therefore consider the values of $V$ along a straight line through $P$ that makes angles $A,B,C$ with the three coordinate axes. We denote an arbitrary segment of this line by $t$ and use $t^0$ for the value of $t$ at the point $P$.
If $t-t^0$ is infinitely small, then to within an infinitesimal of higher order we have
\[
V=V^0+(t-t^0)(X^0\cos A+Y^0\cos B+Z^0\cos C\mp2\pi k^0\cos A)
\]
with the upper sign for positive and the lower sign for negative values of $(t-t^0)\cos A$. In other words, $\frac{\mathrm dV}{\mathrm dt}$ at the point $P$ has two different values for an acute angle $A$, namely
\[
\begin{gathered}
X^0\cos A+Y^0\cos B+Z^0\cos C-2\pi k^0\cos A\text{ and}\\
X^0\cos A+Y^0\cos B+Z^0\cos C+2\pi k^0\cos A
\end{gathered}
\]
according to whether $\mathrm dt$ is taken as positive or negative. When $A$ is a right angle, so that the straight line only touches the surface, the two expressions coincide and we obtain
\[
\frac{\mathrm dV}{\mathrm dt}=Y^0\cos B+Z^0\cos C
\]
\begin{center}*\qquad\qquad*\\{}*\end{center}

\SourceLeaf{227}%
The propositions presented so far contain nothing essentially new, but could not be omitted for the sake of continuity. as necessary preliminaries to the investigations that follow, in. which a series of new theorems will be developed.

\Article{19}
Let $V$ be the potential of a system of masses $M',M'',M'''\ldots$ located at the points $P',P'',P'''\ldots$. Let $v$ be the potential of a second system of masses $m',m'',m'''\ldots$ placed at the points $p',p'',p'''\ldots$. Further, let $V',V'',V'''\ldots$ be the values of $V$ at the latter points, and $v',v'',v'''\ldots$ the values of $v$ at the points $P',P'',P'''\ldots$ We then have the equation
\[
M'v'+M''v''+M'''v'''+\text{etc.}=m'V'+m''V''+m'''V'''+\text{etc.}
\]
which can also be written as $\sum Mv=\sum mV$, where $M$ stands for an arbitrary mass of the first system and $m$ for an arbitrary mass of the second. In fact, each of $\sum Mv$ and $\sum mV$ is simply the sum of all the combinations $\frac{Mm}{\rho}$, where $\rho$ denotes the distance between the points containing the respective masses $M,m$.

If the masses of one or both systems are distributed continuously along lines, over surfaces or throughout regions in space, instead of being located at discrete points, the equation above still holds when the corresponding integral is substituted for the sum.

Suppose, for example, that the second system of masses is distributed on a surface so that the surface element $\mathrm ds$ carries the mass $k\mathrm ds$. Then $\sum Mv=\int kV\mathrm ds$. If the first system is likewise distributed on a surface, so that the surface element $\mathrm dS$ contains the mass $K\mathrm dS$, we obtain $\int Kv\mathrm dS=\int kV\mathrm ds$. In the latter case it is important to note that this equation still holds if the two surfaces coincide. For brevity, we will only sketch here the main steps of a rigorous justification of this extension of the proposition. It is not hard to show that the two integrals, when they refer to one and the same surface, are the limits of the integrals for two separate surfaces
\SourceLeaf{228}%
as the distance between them becomes infinitely small. For this purpose we need only take the two surfaces to be equal and parallel. This proof is immediately evident only when the given surface is such that the normals at all its points make acute angles with one straight line. A surface that fails to meet this condition (as every closed surface does) must first be divided into two or more parts that individually satisfy it, which makes it easy to reduce this case to the preceding one.

\Article{20}
Let us apply the theorem of the preceding article when the second system of masses is distributed with uniform density $k=1$ on a spherical surface of radius $=R$. The resulting potential $v$ is constant inside the sphere and $=4\pi R$. At every point outside the sphere whose distance from its center is $=r$, we have $v=\frac{4\pi RR}{r}$. This is equal to the potential produced at the center by a mass $4\pi RR$ placed at that point. On the surface of the sphere the two values of $v$ coincide. Thus if the first system of masses lies wholly inside the sphere, $\sum Mv$ equals the product of the total mass of this system and $4\pi R$. If that system of masses lies wholly outside the sphere, $\sum Mv$ equals the product of the potential of this mass at the center of the sphere and $4\pi RR$. Finally, if the first system of masses is distributed continuously on the sphere's surface, either expression can be used for $\int Kv\mathrm dS$. This gives the following theorem.

\textsc{Theorem.} Let $V$ denote the potential of a mass distributed in any manner, evaluated at an element of a spherical surface of radius $R$, with the element denoted by $\mathrm ds$. Integrating over the whole spherical surface gives
\[
\int V\mathrm ds=4\pi(RM^0+RRV^0)
\]
where $M^0$ denotes the entire mass inside the sphere and $V^0$ the potential of the exterior mass at the center of the sphere, with any masses continuously distributed on the surface of the sphere assigned at will to the exterior or interior masses.

\SourceLeaf{229}%
\Article{21}
\textsc{Theorem.} The potential $V$ of masses that all lie outside a connected region cannot have a constant value in one part of that region and at the same time a different value in another part of the same region.

\textit{Proof.} Suppose that the potential at every point of region $A$ is constant $=a$, and that at every point of another mass-free region adjoining $A$, denoted by $B$, it is (algebraically) greater than $a$. Construct a sphere with one part in $B$ and the rest, including its center, in $A$. Such a construction will always be possible. If $R$ is the radius of this sphere and $\mathrm ds$ an arbitrary element of its surface, then by the theorem of the preceding article $\int V\mathrm ds=4\pi RRa$ and $\int(V-a)\mathrm ds=0$. This is impossible because on the part of the surface that lies in $A$ we have $V-a=0$, and on the rest the difference is, by hypothesis, not $=0$ but positive.

In much the same way, we see that in a region adjoining $A$, it is impossible for $V$ to be less than $a$ at every point.

Clearly, however, at least one of these two cases would have to occur if our theorem were false.

The theorem includes the following two propositions.

I. If the region containing the masses surrounds a mass-free region like a shell, and the potential has a constant value in part of the enclosed region, then that value holds at every point of the entire enclosed region.

II. If the potential of masses contained in a finite region has a constant value in any part of the exterior region, then that value holds throughout the infinite exterior region.

It is also easy to see that in this second case the constant value of the potential can only be $0$. For let $M$ denote the total of all the masses if they all have the same sign, or, if they have different signs, the total of the positive or of the negative masses alone, according as the former or the latter predominate. Then the potential at a point whose distance from the nearest mass element is $=r$ is in any event, in abso%
\SourceLeaf{230}%
lute value, less than $\frac Mr$. This fraction can clearly become smaller than any assignable quantity in the exterior region.

\Article{22}
\textsc{Theorem.} Let $\mathrm ds$ be an element of a surface bounding a connected finite region, and let $P$ be the force that masses distributed in any manner exert at $\mathrm ds$ in the direction normal to the surface. An inward or outward force is taken as positive according as attracting or repelling masses are regarded as positive. Then the integral $\int P\mathrm ds$ over the whole surface is $=4\pi M+2\pi M'$, where $M$ denotes the total of the masses inside the region and $M'$ the total of those distributed continuously on the surface.

\textit{Proof.} Denote by $U\mathrm d\mu$ the part of $P$ due to the mass element $\mathrm d\mu$, by $r$ the distance of the element $\mathrm d\mu$ from $\mathrm ds$, and by $u$ the angle that the inward normal at $\mathrm ds$ makes with $r$. Then $U=\frac{\cos u}{rr}$. For any given $\mathrm d\mu$, a theorem proved in Article 6 of the \textit{Theoria Attractionis corporum sphaeroidicorum ellipticorum} gives $\int\frac{\cos u}{rr}.\mathrm ds=0$, $2\pi$ or $4\pi$, according as $\mathrm d\mu$ lies outside the region bounded by the surface, on the surface itself, or inside that region. Since $\int P\mathrm ds$ equals the sum of all the contributions $\mathrm d\mu.\int U\mathrm ds$, our theorem follows directly.

It remains to point out that the auxiliary theorem used here, as stated in the work just cited, needs modification in one particular case. The quantity $r$ denotes the distance of a \textit{given point} from the element $\mathrm ds$. When this point lies on the surface itself, the formula $\int\frac{\cos u}{rr}.\mathrm ds=2\pi$ is valid only if the continuity of the surface's curvature is undisturbed at that point. That continuity is broken when the point lies on an edge or at a corner. In that case $2\pi$ must be replaced by the area of the figure that all the straight lines issuing from the point and tangent to the surface cut out of a spherical surface of radius $1$ centered at the point. However, these exceptional cases concern only lines or points, and thus concern no \textit{parts} of the surface, only the bound%
\SourceLeaf{231}%
aries between parts. They therefore have no effect on the application of the auxiliary theorem here, as is clear.

\Article{23}
We draw a normal through each point of the surface and denote by $p$ the distance of an arbitrary point on the normal from its origin on the surface itself, taking the distance as positive on the inner side of the surface. The potential $V$ of the masses can be regarded as a function of $p$ and two other variables that distinguish the individual points of the surface in some way. The same holds for the partial derivative $\frac{\mathrm dV}{\mathrm dp}$, whose value we will consider here only for points on the surface itself, or for $p=0$. This derivative is identical to $P$ when masses are present only in the interior, only in the exterior, or in both, and no mass is distributed on the surface itself. In that case we have
\[
\int\frac{\mathrm dV}{\mathrm dp}.\mathrm ds=4\pi M
\]
If, on the other hand, the entire mass is distributed on the surface alone, so that the element $\mathrm ds$ contains the mass $k\mathrm ds$, then $\frac{\mathrm dV}{\mathrm dp}$ and $P$ no longer have the same meaning. The latter quantity evidently plays the same role here with respect to $p$ as $X^0$ does with respect to $x$ in Article 15. The derivative $\frac{\mathrm dV}{\mathrm dp}$, however, has two different values, namely $P-2\pi k$ and $P+2\pi k$, according as $\mathrm dp$ is taken as positive or negative. Now $\int k\mathrm ds$ is clearly equal to the entire mass $M'$ distributed on the surface, and by the theorem of the preceding article $\int P\mathrm ds=2\pi M'$. We therefore have
\[
\int\frac{\mathrm dV}{\mathrm dp}.\mathrm ds=0\quad\text{or}\quad\int\frac{\mathrm dV}{\mathrm dp}.\mathrm ds=4\pi M'
\]
according as $\frac{\mathrm dV}{\mathrm dp}$ is understood everywhere to mean the value on the inner or the outer side of the surface. In the first case the integral $\int\frac{\mathrm dV}{\mathrm dp}.\mathrm ds$ therefore behaves exactly as if the mass $M'$ belonged to the exterior, and in the second as if it belonged to the interior.

Thus, however the masses are distributed, the equation
\[
\int\frac{\mathrm dV}{\mathrm dp}.\mathrm ds=4\pi M
\]
\SourceLeaf{232}holds in general in the sense that $M$ denotes the mass contained in the interior. It is understood that any masses continuously distributed on the surface itself must be included in or excluded from the interior masses according as the value of $\frac{\mathrm dV}{\mathrm dp}$ for the outer or inner side has been chosen.

If, then, the interior contains no masses at all, and if $\frac{\mathrm dV}{\mathrm dp}$ is always understood to mean the value on the inner side, we have
\[
\int\frac{\mathrm dV}{\mathrm dp}.\mathrm ds=0
\]
\Article{24}
We use the same assumptions as at the end of the preceding article and denote the region under consideration by $T$. At an element $\mathrm dT$ of the region, let the total force due to masses outside the region or continuously distributed on its surface be denoted by $q$. We then have the following important result.

\textsc{Theorem.} We have
\[
\int V\frac{\mathrm dV}{\mathrm dp}.\mathrm ds=-\int qq\,\mathrm dT
\]
when the first integral is taken over the whole surface and the second throughout the whole region $T$.

\textit{Proof.} Introducing rectangular coordinates $x,y,z$, we first consider a straight line parallel to the $x$ axis and cutting the region $T$, so that $y,z$ have constant values. From the identity
\[
\frac{\mathrm d}{\mathrm dx}(V\frac{\mathrm dV}{\mathrm dx})=(\frac{\mathrm dV}{\mathrm dx})^2+V\frac{\mathrm d\mathrm dV}{\mathrm dx^2}
\]
it follows that the integral
\[
\int((\frac{\mathrm dV}{\mathrm dx})^2+V\frac{\mathrm d\mathrm dV}{\mathrm dx^2})\,\mathrm dx
\]
taken along the part of that straight line lying within $T$ is the difference between the two values of $V\frac{\mathrm dV}{\mathrm dx}$ at the initial and final points if the line cuts the boundary surface only twice. In general it is $=\sum\varepsilon V\frac{\mathrm dV}{\mathrm dx}$, where for $V\frac{\mathrm dV}{\mathrm dx}$ we take its individual values at the dif\SourceLeaf{233}ferent points of intersection, and where $\varepsilon$ is $=-1$ at the odd-numbered intersections (the first, third, and so on) and $=+1$ at the even-numbered ones. Now consider along this straight line the prismatic region having the rectangle $\mathrm dy.\mathrm dz$ as a cross section, and thus having $\mathrm dx.\mathrm dy.\mathrm dz$ as an element. The integral
\[
\int((\frac{\mathrm dV}{\mathrm dx})^2+V\frac{\mathrm d\mathrm dV}{\mathrm dx^2})\,\mathrm dT
\]
taken throughout the part of $T$ that lies in this prismatic region is then $=\sum\varepsilon V\frac{\mathrm dV}{\mathrm dx}.\mathrm dy.\mathrm dz$. This prism cuts out two pieces of the boundary surface, or in general an even number of pieces. Let each be denoted by $\mathrm ds$ and let $\xi$ be the angle between the $x$ axis and the inward normal to $\mathrm ds$. Then $\mathrm dy.\mathrm dz=\pm\cos\xi.\mathrm ds$, taking the upper sign at the odd-numbered intersections and the lower sign at the even-numbered ones. The above integral is therefore
\[
=-\sum V\frac{\mathrm dV}{\mathrm dx}.\cos\xi.\mathrm ds
\]
where the sum runs over all the surface elements concerned. If we now divide the whole region $T$ into such prismatic elements, the corresponding pieces of the surface also cover it completely. We thus have
\[
\int((\frac{\mathrm dV}{\mathrm dx})^2+V\frac{\mathrm d\mathrm dV}{\mathrm dx^2})\,\mathrm dT=-\int V\frac{\mathrm dV}{\mathrm dx}.\cos\xi.\mathrm ds
\]
with the first integration extending throughout the region $T$ and the second over the whole surface. Clearly, $\cos\xi$ equals the partial derivative $\frac{\mathrm dx}{\mathrm dp}$, with $p$ having the meaning fixed in Article 23, and with $x$ viewed as a function of $p$ and two other variables distinguishing the individual points of the surface. Consequently,
\[
\int((\frac{\mathrm dV}{\mathrm dx})^2+V\frac{\mathrm d\mathrm dV}{\mathrm dx^2}).\mathrm dT=-\int V\frac{\mathrm dV}{\mathrm dx}.\frac{\mathrm dx}{\mathrm dp}.\mathrm ds
\]
It is also clear that when the surface itself contains masses and $\frac{\mathrm dV}{\mathrm dx}$ therefore has two different values, the value meant here is always the one for the interior.

By entirely similar reasoning we find
\SourceLeaf{234}\[
\begin{gathered}
\int((\frac{\mathrm dV}{\mathrm dy})^2+V\frac{\mathrm d\mathrm dV}{\mathrm dy^2})\,\mathrm dT=-\int V\frac{\mathrm dV}{\mathrm dy}.\frac{\mathrm dy}{\mathrm dp}.\mathrm ds\\
\int((\frac{\mathrm dV}{\mathrm dz})^2+V\frac{\mathrm d\mathrm dV}{\mathrm dz^2})\,\mathrm dT=-\int V\frac{\mathrm dV}{\mathrm dz}.\frac{\mathrm dz}{\mathrm dp}.\mathrm ds
\end{gathered}
\]

If we now add these three equations and note that in the region $T$ we have
\[
\begin{gathered}
\frac{\mathrm d\mathrm dV}{\mathrm dx^2}+\frac{\mathrm d\mathrm dV}{\mathrm dy^2}+\frac{\mathrm d\mathrm dV}{\mathrm dz^2}=0\\
(\frac{\mathrm dV}{\mathrm dx})^2+(\frac{\mathrm dV}{\mathrm dy})^2+(\frac{\mathrm dV}{\mathrm dz})^2=qq
\end{gathered}
\]
and on the boundary surface
\[
\frac{\mathrm dV}{\mathrm dx}.\frac{\mathrm dx}{\mathrm dp}+\frac{\mathrm dV}{\mathrm dy}.\frac{\mathrm dy}{\mathrm dp}+\frac{\mathrm dV}{\mathrm dz}.\frac{\mathrm dz}{\mathrm dp}=\frac{\mathrm dV}{\mathrm dp}
\]
we obtain $\int qq\,\mathrm dT=-\int V.\frac{\mathrm dV}{\mathrm dp}.\mathrm ds$, which is our theorem itself. Using the final proposition of the preceding article as well, we can express it more generally as
\[
\int qq\,\mathrm dT=\int(A-V)\frac{\mathrm dV}{\mathrm dp}.\mathrm ds
\]
where $A$ denotes an arbitrary constant.

\Article{25}
\textsc{Theorem.} If, under the same assumptions as in the preceding article, the potential $V$ has the same value at all points on the boundary surface of the region $T$, this value also holds at all. points of the region itself, and the forces cancel completely throughout the region.

\textit{Proof.} If in the extended theorem of the preceding article we take $A$ to be the constant boundary value of the potential, then clearly $\int qq\,\mathrm dT=0$. Hence necessarily $q=0$ at every point of the region $T$, and therefore also $\frac{\mathrm dV}{\mathrm dx}=0$, $\frac{\mathrm dV}{\mathrm dy}=0$, $\frac{\mathrm dV}{\mathrm dz}=0$. It follows that $V$ is constant throughout the region $T$.

\Article{26}
\textsc{Theorem.} Suppose the masses lie solely within the finite region $T$ or are also distributed continuously, wholly or in part, over i%
\SourceLeaf{235}%
ts surface $S$. If their potential has at every point of $S$ the same value $=A$, then at every point $O$ of the infinite exterior region $T'$ the potential will be

\noindent first, if $A=0$, likewise $=0$,

\noindent second, if $A$ is not $=0$, less than $A$ and of the same sign as $A$.

\textit{Proof.} I. First it must be shown that the potential at $O$ cannot take a value outside the bounds $0$ and $A$. Suppose the potential at $O$ has such a value $B$, and let $C$ denote any quantity that lies both between $B$ and $0$ and between $B$ and $A$. If straight lines are drawn from $O$ in every direction, each will contain a point $O'$ where the potential is $=C$, with the entire line $OO'$ lying in the region $T'$. This follows directly from the fact that the potential varies continuously. If the straight line is extended far enough, the potential either passes from $B$ to $A$ or diminishes indefinitely, depending on whether the line meets the surface $S$ (see the remark at the end of Article 21). The set of all points $O'$ then forms a closed surface. Since the potential on it is constant $=C$, the theorem of the preceding article requires that it have the same value at every point in the region enclosed by this surface. Yet at $O$ it has a value different from $C$, namely $B$. The assumption therefore necessarily leads to a contradiction.

This completes the proof of our theorem for $A=0$. In the second case, where $A$ is not $=0$, it shows that at no point in $T'$ can the potential be greater than $A$ or have the opposite sign.

II. To complete our proof in the second case, we draw a spherical surface centered at $O$ with radius $R$ less than the shortest distance from the point $O$ to $S$. We divide it into elements $\mathrm ds$ and denote the potential at each element by $V$. The potential at $O$ is again denoted by $B$. By the theorem of Article 20, the integral taken over the entire spherical surface is then
\[
\int V\mathrm ds=4\pi RRB,\quad\text{and hence}\quad\int(V-B)\mathrm ds=0
\]
\SourceLeaf{236}This equality can hold only if either $V$ is constant $=B$ at every point on the spherical surface, or $V$ differs from $B$ in opposite senses on different parts of the surface. Under the first assumption, by Art.\ 25 the potential would have to be constant throughout the interior of the sphere, and hence by Art 21 throughout the infinite region $T'$, with value $=0$. This conflicts with the assumption that at the boundary of this region, on the surface $S$, the potential differs from $0$ and with the impossibility of its changing abruptly from there. The second assumption, however, would conflict with what was proved under I: if $B$ were either $=0$ or $=A$. Therefore $B$ must lie \textit{between} $0$ and $A$.

\Article{27}
\textsc{Theorem.} In the theorem of the preceding article, the first case, corresponding to the value $0$ of the constant potential $A$, can occur only if the sum of all the masses is itself $=0$. The second case can occur only if this sum is not $=0$.

\textit{Proof.} Let $\mathrm ds$ be an element of the surface of any sphere enclosing the region $T$, $R$ its radius, $M$ the sum of all the masses, and $V$ their potential at $\mathrm ds$. By the theorem of Article 20 the integral is $\int V\mathrm ds=4\pi RM$. By the preceding theorem, in the first case, where $A=0$, the potential $V$ is $=0$ at every point of the spherical surface. In the second case it is less than $A$ and has the same sign. Thus in the first case $4\pi RM=0$ and hence $M=0$, whereas in the second case $4\pi RM$, and therefore $M$ as well, must have the same sign as $A$. It also follows that in the second case $4\pi RM$ is less than $\int A\mathrm ds$, or $4\pi RRA$, so $M$ is less than $RA$, or $A$ is greater than $\frac{M}{R}$.

The second part of this theorem, taken together with the theorem of the preceding article, can clearly also be stated as follows.

Suppose the algebraic sum of masses contained in a region bounded by a closed surface, or also distributed in part continuously on the surface itself, is $=0$, and their potential has a constant value at every point on the surface. That value must itself be $=0$
\SourceLeaf{237}and hold throughout the infinite exterior region as well. Consequently the effects of the forces due to those masses cancel completely throughout the exterior region.

\Article{28}
It is easy to see that all the conclusions of the two preceding articles remain valid if $S$ is a surface that is not closed and the masses lie only on that surface. Here the region $T$ drops out altogether. All points outside the surface itself belong to the infinite exterior region. If the potential has a constant value different from $0$, namely $A$, everywhere on the surface, then it has a smaller value of the same sign everywhere outside it.

What was said about the first case, $A=0$, remains true here too, but is vacuous. In this case the potential $V$ is $=0$ at every point in space. Hence $\frac{\mathrm dV}{\mathrm dt}=0$ everywhere, where $t$ denotes any straight line. From this and Article 18 it follows readily that the density on the surface must be $=0$ everywhere, so the surface cannot contain any mass at all.

This last remark applies generally whenever the masses are to lie only on the surface itself, even if it is closed. For by the theorem of Article 25 the value of the potential in this case will clearly be $=0$ throughout the interior region as well.

\Article{29}
Before we proceed to the following investigations, in which masses distributed continuously over a surface play a central role, we must point out an important distinction between distributions. Either we allow only masses of one sign (which for brevity we will always take to be positive), or we allow masses of opposite signs as well. Suppose a mass $M$ is distributed over a surface in such a way that each surface element $\mathrm ds$ carries the mass $m\mathrm ds$. As before, we call $m$ the density, and $\int m\mathrm ds$ taken over the whole surface is $=M$. We call this a \textit{single-sign} distribution if $m$ is positive everywhere, or at least negative nowhere. If, on the other hand, $m$ is positive in some places and negative in others, we call the distribu%
\SourceLeaf{238}%
tion \textit{mixed-sign}. In that case $M$ is only the algebraic sum of the portions of mass, or the absolute difference between the positive and negative masses. A very special case of a mixed-sign distribution occurs when $M=0$. It may then admittedly seem awkward to go on speaking of the mass $0$ as distributed over the surface.

\Article{30}
However a mass $M$ is spread over a surface in a \textit{single-sign} distribution, it is evident that the resulting potential $V$ is everywhere positive and will be greater at every point of the surface than $\frac{M}{r}$, where $r$ denotes the greatest distance between two points of the surface. The potential could attain that very value only at one endpoint of the line $r$ if all the mass were concentrated at the other endpoint. That case does not arise here, since we are concerned only with continuous distribution, in which each surface element $\mathrm ds$ has only an infinitesimal mass $m\mathrm ds$. The integral $\int Vm\mathrm ds$ taken over the whole surface is therefore in any case greater than $\int\frac{M}{r}m\mathrm ds$, or $\frac{MM}{r}$, and so there must be a single-sign distribution for which this integral attains a minimum. We may state in advance that one aim of the following investigations is to prove that, for such a distribution, in which $\int Vm\mathrm ds$ attains its minimum, the potential $V$ will have the same value at every point of the surface, that no part of the surface can remain unoccupied, and that there is only one such distribution. For brevity, however, we will conduct the investigation in a more general form from the outset.

\Article{31}
Let $U$ be a quantity with a definite finite value at every point on the surface, varying continuously. The integral
\[
\Omega=\int(V-2U)m\mathrm ds
\]
taken over the whole surface can then have very different values for different single-sign distributions of the mass $M$. Clearly, however,
\SourceLeaf{239}there must be one such distribution for which this integral attains a minimum. A proof will now be given of the following

\textsc{Theorem.} For such a distribution,

1. the difference $V-U=W$ has a constant value everywhere on the surface where it is actually occupied by portions of $M$,

2. if any parts of the surface remain unoccupied, $W$ must be greater there, or at least cannot be smaller, than that constant value.

I. First it must be shown that if one distribution is replaced by another differing from it by an infinitely small amount, by substituting $m+\mu$ for $m$, the resulting variation of $\Omega$ is expressed by $2\int W\mu\mathrm ds$.

Indeed, if we denote the variations of $\Omega$ and $V$ by $\delta\Omega$ and $\delta V$, then
\[
\delta\Omega=\int\delta V.m\mathrm ds+\int(V-2U)\mu\mathrm ds
\]
But at the same time $\int\delta V.m\mathrm ds=\int V\mu\mathrm ds$, as follows readily from the theorem of Article 19. For $\delta V$ is simply the potential of the mass distribution whose density in each surface element is $\mu$. Thus what is denoted here by $V,m,\delta V,\mu$ can be substituted there for $V,K,v,k$, with $\mathrm ds$ standing for both $\mathrm dS$ and $\mathrm ds$. Consequently,
\[
\delta\Omega=\int(2V-2U)\mu\mathrm ds=2\int W\mu\mathrm ds
\]

II. The variations $\mu$ must clearly satisfy the general condition $\int\mu\mathrm ds=0$. For the present investigation they must also satisfy a second condition. The value of $\mu$ cannot be negative in the unoccupied parts of the surface, if there are any, since otherwise the distribution would cease to be single-sign.

III. Suppose now that, for a given distribution of $M$, the quantity $W$ has unequal values in different parts of the surface. Let $A$ be a quantity between the unequal values of $W$. Let $P$ be the part of the surface where the values of $W$ are greater, and $Q$ the part where they are smaller, than $A$. Further, let $p,q$ be parts of the surface of equal area, the former belonging to $P$ and the latter to $Q$. Under these assumptions, we give the variation
\SourceLeaf{240}of $m$ everywhere in $p$ the constant negative value $\mu=-\nu$, everywhere in $q$ the positive value $\mu=\nu$, and the value $0$ in all the remaining parts of the surface. This clearly satisfies the first condition in II. The second condition further requires that $p$ contain no unoccupied parts. This can always be achieved, provided the whole of $P$ is not unoccupied.

The result, however, is that $\delta\Omega$ takes a negative value, as is easy to see by writing this variation in the form $2\int(W-A)\mu\mathrm ds$.

It follows that, if a given distribution has unequal values of $W$ in the occupied part of the surface, or if the values in the occupied part are equal but smaller values occur in the unoccupied part, then changing the distribution can reduce $\Omega$. At the minimum, therefore, the conditions stated in the theorem above must hold.

\Article{32}
For our special case (Art.\ 30), where $U=0$, so that $W$ is simply the potential of the mass distributed over the surface and $\Omega$ denotes the integral $\int Vm\mathrm ds$, let us now combine the theorem of the preceding article with the one cited in Article 28. It follows immediately that when $\int Vm\mathrm ds$ attains its minimum, the surface can have no unoccupied parts. Otherwise, even if the whole surface is closed, the occupied part would have to be regarded as an unclosed surface, and the unoccupied part as belonging to the exterior region relative to it. By Art.\ 28 the potential there would therefore have to be smaller than on the occupied surface, whereas the theorem of the preceding article rules out a smaller value.

It is thus proved that a given mass has a single-sign distribution over the whole surface in which no part remains empty and which produces the same potential at every point on the surface. The only remaining step needed to complete the proof of the theorem stated in Article 30 is to show that only one distribution can do this. That will follow below as part of a more general theorem.

The requirement that no part of the surface remain unoccupied if $\int Vm\mathrm ds$ is to attain its minimum can clearly also be expressed as follows.
\SourceLeaf{241}For every distribution that leaves a finite part of the surface empty, the integral $\int Vm\mathrm ds$ exceeds its minimum by a finite difference.

\Article{33}
The vital nerve of the argument developed in Article 31 lies in how immediately evident it is that a minimum value of $\Omega$ exists as long as we restrict ourselves to single-sign distributions of a given mass. If this were equally evident without that restriction, the conclusions there would directly yield the result \textit{that there is always, if not a single-sign distribution, at least a mixed-sign distribution of the given mass, for which $W=V-U$ has a constant value at every point on the surface}, since the second condition (Art.\ 31.\ II) would then drop out. But since this ceases to be evident as soon as we remove the restriction to single-sign distributions, we must seek a rigorous proof of this most important theorem of our entire investigation by a somewhat more contrived route. The following seems the simplest way to reach the goal.

We first consider three different mass distributions, for which we use the following particular symbols in place of the general symbols for density $m$ and potential $V$.
\[
\begin{array}{rll}
\mathrm{I.}&m=m^0,&V=V^0\\
\mathrm{II.}&m=m',&V=V'\\
\mathrm{III.}&m=\mu,&V=v
\end{array}
\]
Distribution I is the single-sign distribution of the positive mass $M$ for which $\int Vm\mathrm ds$ attains its minimum.

II. is the single-sign distribution of the same mass $M$ for which $\int(V-2\varepsilon U)m\mathrm ds$ attains its minimum, where $\varepsilon$ is any constant coefficient.

III. depends on I and II through $\mu=\frac{m'-m^0}{\varepsilon}$, and is alo a mixed-sign distribution in which the total mass is $=0$.

By what was proved in Article 31, $V^0$ is constant over the entire
\SourceLeaf{242}surface; $V'-\varepsilon U$ is constant on the surface as far as it is occupied in the second distribution, and hence $v-U$ is also constant on that same part of the surface, since $v=\frac{V'-V^0}{\varepsilon}$.

Whether the second distribution occupies the whole surface, or leaves a larger or smaller part unoccupied, depends on the coefficient $\varepsilon$. Since the second distribution becomes the first when $\varepsilon=0$, generally speaking, the part of the surface left unoccupied for a given value of $\varepsilon$ will shrink as $\varepsilon$ decreases and will become entirely filled before $\varepsilon$ reaches the value $0$. In exceptional cases, however, a part may always remain unoccupied as long as $\varepsilon$ differs from $0$ and does not take the opposite sign. For our purpose it is enough to take $\varepsilon$ infinitely small. It is then easy to show that no finite part of the surface can in any case remain unoccupied. Otherwise, by the concluding remark of Art.\ 32, the integral $\int V'm'\mathrm ds$ would have to exceed $\int V^0m^0\mathrm ds$ by a finite difference. If this difference is denoted by $e$, the difference between the two integrals is
\[
\int(V'-2\varepsilon U)m'\mathrm ds-\int(V^0-2\varepsilon U)m^0\mathrm ds=e-2\varepsilon\int U(m'-m^0)\mathrm ds
\]
which remains positive for an infinitely small $\varepsilon$. This contradicts the assumption that $\int(V-2\varepsilon U)m\mathrm ds$ attains its minimum in the second distribution.

It follows that, if in the third distribution we take for $\mu$ the limiting value of $\frac{m'-m^0}{\varepsilon}$ as $\varepsilon$ decreases indefinitely, then $v-U$ has a constant value over the whole surface.

If we now form a fourth distribution by setting $m=m^0+\mu$, so that the total mass remains $=M$, the resulting potential will be $=V^0+v$. It will therefore exceed $U$ over the entire surface by the constant difference $V^0+v-U$. This proves the theorem stated above.

\Article{34}
It remains to prove that only one distribution of a given mass $M$ is possible for which $V-U$ is constant over the entire surface. Suppose there were two different distribu%
\SourceLeaf{243}%
tions with this property. Denote $m$ and $V$ in the first by $m'$, $V'$, and in the second by $m''$, $V''$. Then a third mass distribution, in which $m=m'-m''$ is taken, would have potential $=V'-V''$, which is therefore constant, and total mass $=0$. By Art.\ 27 this constant potential must be $=0$. Consequently, by Art.\ 28, $m'-m''=0$ as well, so the two distributions are identical.

Finally, it must be mentioned that there is always a mass distribution for which the difference $V-U$ has a \textit{given} constant value. Let $\alpha$ be any constant coefficient, and retain the notation for the first and third distributions in the preceding article. The potential of the distribution in which $m=\alpha m^0+\mu$ is taken will be $=\alpha V^0+v$, and the constant difference $\alpha V^0+v-U$ can be given any value by choosing the coefficient $\alpha$ suitably. The total mass of this distribution is then no longer arbitrary, but is $=\alpha M$. The same reasoning as before shows that this condition on the distribution can also be fulfilled in only one way.

\Article{35}
In most cases, actually determining the distribution of mass on a given surface for every prescribed form of $U$ exceeds the powers of analysis in its present state. The simplest case within our reach is that of an entire spherical surface. We will, however, proceed directly to the more general case where the surface differs very little from a spherical surface and quantities of higher order than the deviation itself may be neglected.

Let $R$ be the radius of the sphere, $r$ the distance of any point in space from its center, $u$ the angle between $r$ and a fixed straight line, and $\lambda$ the angle between the plane through that straight line and $r$ and a fixed plane. Let the distance of an arbitrary point on the given closed surface from the center of the sphere be $=R(1+\gamma z)$, where $\gamma$ is a very small constant factor whose higher powers are neglected, while $z$, like $U$, is a function of $u$ and $\lambda$.

\SourceLeaf{244}The potential $V$ of the mass distributed over the spherical surface is expressed at every point of the exterior region by a series in descending powers of $r$, to which we give the form
\[
A^0\frac Rr+A'\left(\frac Rr\right)^2+A''\left(\frac Rr\right)^3+\text{etc.}
\]
and at every point of the interior region by the ascending series
\[
B^0+B'\frac rR+B''\left(\frac rR\right)^2+B'''\left(\frac rR\right)^3+\text{etc.}
\]
The coefficients $A^0,A',A''$ and so on are functions of $u$ and $\lambda$ that satisfy known partial differential equations, \textit{Allg.\ Th.\ d.\ Erdm.}\ Art.\ 18, as do $B^0,B',B''$ and so on. On the given surface, the potential is to equal a given function of $u$ and $\lambda$, namely $V=U$, so
\[
\left(\frac rR\right)^{\frac12}V=(1+\gamma z)^{\frac12}U
\]
Suppose, then, that $(1+\gamma z)^{\frac12}U$ has been expanded in a series
\[
P^0+P'+P''+P'''+\text{and so on}
\]
such that the individual terms $P^0$, $P'$, $P''$, $P'''$ and so on also satisfy those differential equations. Since both series for the potential above must remain valid up to the surface itself, it follows that
\[
\begin{aligned}
&P^0+P'+P''+P'''+\text{etc.}\\
&\qquad=A^0(1+\gamma z)^{-\frac12}+A'(1+\gamma z)^{-\frac32}+A''(1+\gamma z)^{-\frac52}+\text{etc.}\\
&\qquad=B^0(1+\gamma z)^{\frac12}+B'(1+\gamma z)^{\frac32}+B''(1+\gamma z)^{\frac52}+\text{etc.}
\end{aligned}
\]
From this we conclude that, if quantities of order $\gamma$ are neglected,
\[
P^0+P'+P''+\text{etc.}=A^0+A'+A''+\text{etc.}
\]
and hence (since a function of $u$, $\lambda$ can be expanded in only one way in a series whose terms satisfy the differential equations mentioned)
\[
P^0=A^0,\qquad P'=A',\qquad P''=A''\quad\text{etc.}
\]
Similarly, neglecting quantities of order $\gamma$,
\[
P^0=B^0,\qquad P'=B',\qquad P''=B''\quad\text{etc.}
\]

\SourceLeaf{245}If we therefore set (I)
\[
\begin{aligned}
A^0&=P^0+\gamma a^0,& B^0&=P^0-\gamma b^0\\
A'&=P'+\gamma a',& B'&=P'-\gamma b'\\
A''&=P''+\gamma a'',& B''&=P''-\gamma b''\\
A'''&=P'''+\gamma a''',& B'''&=P'''-\gamma b'''\\
&\text{etc.}
\end{aligned}
\]
where clearly $a^0,a',a'',a'''$ and so on, and likewise $b^0,b',b'',b'''$ and so on, also satisfy the differential equations mentioned, and substitute these values into the equations above while neglecting quantities of order $\gamma\gamma$, then, after division by $\gamma$, we obtain, up to errors of order $\gamma$,
\[
\begin{aligned}
a^0+a'+a''+a'''+\text{etc.}&=\tfrac12 z(P^0+3P'+5P''+7P'''+\text{etc.})\\
b^0+b'+b''+b'''+\text{etc.}&=\tfrac12 z(P^0+3P'+5P''+7P'''+\text{etc.})
\end{aligned}
\]
Thus, up to errors of order $\gamma$,
\[
b^0=a^0,\qquad b'=a',\qquad b''=a''\quad\text{etc.}
\]
and consequently, up to errors of order $\gamma\gamma$, (II)
\[
B^0=P^0-\gamma a^0,\qquad B'=P'-\gamma a',\qquad B''=P''-\gamma a''\quad\text{etc.}
\]

The derivative $\frac{\mathrm dV}{\mathrm dr}$ has two different values on the surface itself. The value corresponding to a negative $\mathrm dr$, or to the inner side, exceeds the one on the outer side by $4\pi m\cos\theta$, where $m$ is the density at the point of intersection and $\theta$ the angle between $r$ and the normal (Art.\ 13, where $t,A,k^0$ mean the same as $r,\theta,m$ here). These two values are found by differentiating the two expressions for $V$ valid in the interior and exterior regions with respect to $r$, and then setting $r=R(1+\gamma z)$. Thus the first is
\[
=\frac1R\{B'+2B''(1+\gamma z)+3B'''(1+\gamma z)^2+\text{etc.}\}
\]
and the second
\[
-\frac1R\{A^0(1+\gamma z)^{-2}+2A'(1+\gamma z)^{-3}+3A''(1+\gamma z)^{-4}+\text{etc.}\}
\]

\SourceLeaf{246}Multiplying the difference by $R(1+\gamma z)^{\frac32}$, we therefore have
\[
\begin{aligned}
&4\pi mR\cos\theta.(1+\gamma z)^{\frac32}\\
&\quad=\phantom{{}+{}}A^0(1+\gamma z)^{-\frac12}+2A'(1+\gamma z)^{-\frac32}+3A''(1+\gamma z)^{-\frac52}+\text{etc.}\\
&\qquad+B'(1+\gamma z)^{\frac32}+2B''(1+\gamma z)^{\frac52}+3B'''(1+\gamma z)^{\frac72}+\text{etc.}
\end{aligned}
\]
Substituting the values from I for $A^0,A'$ and so on, and those from II for $B^0,B'$ and so forth, and omitting quantities of order $\gamma\gamma$, we obtain
\[
\begin{aligned}
4\pi mR\cos\theta.(1+\gamma z)^{\frac32}&=P^0+3P'+5P''+7P'''+\text{etc.}\\
&\quad+\gamma(a^0+a'+a''+a'''+\text{etc.})\\
&\quad-\tfrac12\gamma z(P^0+3P'+5P''+\text{etc.})
\end{aligned}
\]
and consequently, since the last two series cancel one another up to quantities of order $\gamma\gamma$,
\[
m=\frac{(1+\gamma z)^{-\frac32}}{4\pi R\cos\theta}.(P^0+3P'+5P''+7P'''+\text{etc.})
\]
which solves the problem. Instead of $(1+\gamma z)^{-\frac32}$ we can also write $1-\frac32\gamma z$ and omit the divisor $\cos\theta$, insofar as, at least generally speaking, $\theta$ is of order $\gamma$ and therefore $\cos\theta$ differs from $1$ only by a quantity of order $\gamma\gamma$.

For a sphere, where $\gamma=0$, we have exactly
\[
m=\tfrac1{4\pi R}(P^0+3P'+5P''+7P'''+\text{etc.})
\]
where $P^0+P'+P''+P'''+\text{etc.}$ is the expansion of $U$ itself.

\Article{36}
The quantity $U$ has been left unspecified in the investigations so far. Applying them to the case where $U$ is the potential of a given system of masses now leads us to the following important

\textsc{Theorem.} Any given mass distribution $D$ confined either entirely to the interior region bounded by a closed surface $S$ or entirely to the exterior region can be replaced by a mass distribution $E$ confined to the surface itself, so that the
\SourceLeaf{247}effect of $E$ equals the effect of $D$ at every point of the exterior region in the first case, or at every point of the interior region in the second.

The only requirement is the following. If the potential of $D$ at every point of $S$ is denoted by $U$ and the potential of $E$ by $V$, then over the entire surface $V-U=0$ must hold in the first case, while in the second case the difference need only be constant. For $-U$ is the potential of a distribution $D'$ opposite to $D$ (each portion of mass being replaced by its opposite). Thus $V-U$ is the potential of the distributions $D'$ and $E$ taken together. Their effects therefore cancel throughout the exterior region in the first case, and throughout the interior region in the second (Artt.\ 27 and 25). In other words, the effects of $D$ and $E$ are equal in the respective regions. Moreover, in the first case the total mass in $E$ equals that in $D$, whereas in the second it remains arbitrary.

The theorem announced in the \textit{Intensitas vis magneticae}, Art.\ 2, and also cited at various points in the \textit{Allgemeine Theorie des Erdmagnetismus}, now appears as a special case of what has been proved here.

\Article{37}
Although, as already noted in Article 35, actually finding the complete distribution $E$ presents insurmountable difficulties in most cases, there is one case where it can be carried out very easily and deserves particular mention here. This is the case where $U$ is constant, so that $S$ is an equilibrium surface for the given system of masses $D$. It is easy to see that only the case need be considered where $D$ lies in the interior region and the total mass is not $=0$. Otherwise there would be no effect to replace by a mass distribution on $S$.

Let $O$ be a point of the surface $S$, and $r$ a straight line that cuts the surface there at right angles and is regarded as increasing from the inside toward the outside. Further, let $-C$ be the value of the derivative $\frac{\mathrm dU}{\mathrm dr}$ at $O$, and let $m$ be the density of the mass distribution $E$ at $O$. The derivative $\frac{\mathrm dV}{\mathrm dr}$ has two different values at $O$. The value on the outer side,
\SourceLeaf{248}since $V=U$ on the surface and throughout the exterior region, equals the derivative $\frac{\mathrm dU}{\mathrm dr}$ and is therefore $=-C$. The value on the inner side, however, is $=0$, since $V$ is constant on the surface and throughout the interior region. But the second value exceeds the first by $4\pi m$, so we have $4\pi m=C$ or $m=\frac C{4\pi}$. Clearly, $C$ is simply the force arising from the mass distribution $D$ and has the same sign as the total mass.

%
\clearpage
\thispagestyle{empty}\SourceLeaf{249}
\pdfbookmark[0]{Dioptrical Investigations}{en-dioptrische-title}\hypertarget{en-dioptrische-title}{}\zlabel{en-dioptrische-title}
\begin{center}
\vspace*{0.6in}
{\Large DIOPTRICAL INVESTIGATIONS\par}
\vspace{0.6in}
BY\par
\vspace{0.5in}
{\large CARL FRIEDRICH GAUSS\par}
\vspace{0.4in}
PRESENTED TO THE ROYAL SOCIETY MDCCCXL DECEMBER X.\par
\vfill
\rule{0.85\textwidth}{0.3pt}\par
Transactions of the Royal Society of Sciences in Göttingen, Volume I.\par
Göttingen \textsc{mdcccxliii}.\par
\rule{0.85\textwidth}{0.3pt}
\end{center}
\clearpage
\SourceLeaf{251}
\fancyhead[L]{\small Dioptrical Investigations}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{en-dioptrische-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\pdfbookmark[0]{Dioptrical Investigations}{en-dioptrische-body}\hypertarget{en-dioptrische-body}{}\zlabel{en-dioptrische-body}
\begin{center}
DIOPTRICAL INVESTIGATIONS.
\end{center}
\medskip
The study of the path taken through glass lenses by light rays inclined very little to their common axis, and of the phenomena depending on it, yields very elegant results. The work of \textsc{Cotes}, \textsc{Euler}, \textsc{Lagrange} and \textsc{Möbius} might seem to have exhausted these results, yet much remains to be desired. An essential shortcoming of the propositions established by those mathematicians is that they neglect the thickness of the lenses. This gives them an inaccurate and unnatural character that greatly diminishes their value. The initial neglect of lens thickness is very useful, indeed necessary, for some other dioptrical investigations, particularly those taking account of the so-called aberration due to the spherical shape of the lens surfaces, since it gives simpler and more flexible rules for estimates and first approximations. Without denying this, one will nevertheless gladly be spared such a sacrifice of all precision wherever this can be done with no loss, or no substantial loss, in the simplicity of the results. Even in the initial definitions of dioptrics we already encounter, to some extent, a lack of precision that offends the mathematical sense. The concepts of the axis and focal point of a lens are precisely established; the same is not true of
\SourceLeaf{252}focal length, which most writers define as the distance of the focal point of the lens from its centre. From the outset they either tacitly assume, or expressly state, that the thickness of the lens is to be treated as infinitely small. For actual lenses, therefore, the focal length retains an indeterminacy of the order of the lens thickness. Where greater accuracy is attempted, this distance is measured sometimes from the lens surface nearest the focal point, sometimes from its so-called optical centre, and sometimes from the point midway between its front and rear surfaces. Different again from all these determinations is the value that must underlie the comparison of the size of the image of an infinitely distant object with the apparent size of that object; this last determination is in fact the only appropriate one.

I have therefore not thought it superfluous to devote a few pages to these investigations, elementary as they are in themselves, chiefly to show that the thickness of the lenses can be taken into account in the elegant propositions mentioned above without any loss of simplicity. Only the restriction to rays inclined infinitely little to the axis is to be retained here, or the aberration due to the spherical shape is to be set aside.

\Article{1}
The position of every point occurring in this investigation is determined by rectangular coordinates $x,y,z$. It is assumed that the centres of the various refracting surfaces lie on the $x$-axis, and only light rays making a very small angle with this axis are considered: the coordinates $x$, with an entirely arbitrary origin, are taken to increase in the direction of the light rays.

We first consider the effect of a single refraction on the path of a light ray. Let the ratio of refraction on passing from the first medium into the second be as $\frac1n$ to $\frac1{n'}$, or as $n'$ to $n$. We denote by $M$ the centre of the spherical surface separating the two media, and by $N$ the intersection of this surface with the first coordinate axis; the same letters are also to denote the corresponding
\SourceLeaf{253}values of $x$ for these points, a convention that will likewise be followed below for other points on the first coordinate axis. Further, let $r=M-N$, so that $r$ is the radius of the separating surface, positive or negative according as the first medium lies on the convex or the concave side; let $P$ be the point where the light ray meets the separating surface, and $\theta$ the (acute) angle between $MP$ and the $x$-axis.

The straight line described by a light ray before refraction is determined by two equations, which we put in the following form:
\[
\begin{aligned}
y&=\frac\beta n(x-N)+b\\
z&=\frac\gamma n(x-N)+c
\end{aligned}
\]
and similarly let the equations of the straight line described by the same light ray after refraction be
\[
\begin{aligned}
y&=\frac{\beta'}{n'}(x-N)+b'\\
z&=\frac{\gamma'}{n'}(x-N)+c'
\end{aligned}
\]
We must therefore determine how the four quantities $\beta',\gamma',b',c'$ depend on $\beta,\gamma,b,c$. For the point $P$ we have
\[
x=N+r(1-\cos\theta)
\]
and since both the first and the second equations hold for this point,
\[
\frac\beta n.r(1-\cos\theta)+b=\frac{\beta'}{n'}.r(1-\cos\theta)+b'
\]
Consequently, since $\beta,\beta',\theta$ count as infinitely small quantities of first order, we have, accurate apart from quantities of third order,
\[
b'=b\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\qquad(1)
\]
and likewise
\[
c'=c\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\qquad(1)
\]

Let a plane through $M$ perpendicular to the $x$-axis meet the first path of the light ray (extended if necessary) at $Q$ and the second at $Q'$. Since $PQ'$ lies in one plane with $PQ$ and $PM$, the points $M,Q,Q'$ lie on one straight line. If $\lambda,\lambda'$ denote the angles this straight line makes with $PQ,PQ'$, then evidently
\SourceLeaf{254}$MQ.\sin\lambda,MQ'.\sin\lambda'$ equal the products of the radius of the spherical surface, taken positively, with the sines of the angle of incidence and the angle of refraction, respectively, and are therefore proportional to the numbers $n',n$. Hence
\[
MQ'=\frac{n.MQ.\sin\lambda}{n'\sin\lambda'}
\]
Now for the point $Q$ we have
\[
\begin{aligned}
y&=b+\frac{\beta r}n\\
z&=c+\frac{\gamma r}n
\end{aligned}
\]
whereas for the point $Q'$,
\[
\begin{aligned}
y&=b'+\frac{\beta'r}{n'}\\
z&=c'+\frac{\gamma'r}{n'}
\end{aligned}
\]
and since the latter two coordinates are to the former two as $MQ'$ to $MQ$, we obtain
\[
\begin{aligned}
b'+\frac{\beta'r}{n'}&=\frac{n\sin\lambda}{n'\sin\lambda'}.\left(b+\frac{\beta r}n\right)\\
c'+\frac{\gamma'r}{n'}&=\frac{n\sin\lambda}{n'\sin\lambda'}.\left(c+\frac{\gamma r}n\right)
\end{aligned}
\]
or
\[
\begin{aligned}
\beta'&=\frac{nb+\beta r}{r}.\frac{\sin\lambda}{\sin\lambda'}-\frac{n'b'}r\\
\gamma'&=\frac{nc+\gamma r}{r}\raisebox{0.55em}{.}\frac{\sin\lambda}{\sin\lambda'}-\frac{n'c'}r
\end{aligned}
\]
These expressions hold exactly; but since $\lambda,\lambda'$ differ from a right angle by quantities of first order, and hence their sines differ from unity by quantities of second order, we have, accurate apart from quantities of third order,
\[
\left.\begin{aligned}
\beta'&=\beta-\frac{n'-n}r.b=\beta+\frac{n'-n}{N-M}.b\\
\gamma'&=\gamma-\frac{n'-n}r.c=\gamma+\frac{n'-n}{N-M}.c
\end{aligned}\right\}\quad .\quad .\quad .\quad .\quad .\quad .\qquad(2)
\]
These equations (1), (2) give the solution of our problem.

It deserves mention that the same formulas can also be applied directly to a reflected ray if one merely substitutes $-n$ for $n'$, and that this procedure also makes it very easy to extend all the following investigations to the case where one or more reflections take the place of the refractions.

\SourceLeaf{255}
\Article{2}
To solve the general problem of determining the path of a light ray after $(\mu+1)$ successive refractions, we shall use the following notation.

$N^0,N',N''\, .\, .\, .\, .\, .\, N^{(\mu)}$ are the points where the refracting surfaces meet the $x$-axis.

$M^0,M',M''\, .\, .\, .\, .\, M^{(\mu)}$ are the centres, on this axis, of the refracting surfaces

$n':n^0,\ n'':n',\ n''':n''\, .\, .\, .\, .\, .\, n^{(\mu+1)}:n^{(\mu)}$ are the ratios of refraction on passing from the first medium (before $N^0$) into the second (between $N^0$ and $N'$), from the second into the third, and so on. In the emission theory, therefore, the numbers $n^0,n',n''$ and so on are directly proportional to the speeds of propagation of light in the individual media, and in the wave theory inversely proportional; if the last medium is the same as the first, then $n^{(\mu+1)}=n^0$.

Let the equations for the path of the light ray before the first refraction be
\[
\begin{aligned}
y&=\frac{\beta^0}{n^0}(x-N^0)+b^0\\
z&=\frac{\gamma^0}{n^0}(x-N^0)+c^0
\end{aligned}
\]
and those for the path after the first refraction
\[
\begin{aligned}
y&=\frac{\beta'}{n'}(x-N^0)+b^0\\
z&=\frac{\gamma'}{n'}(x-N^0)+c^0
\end{aligned}
\]
or, with reference to $N^0$ replaced by reference to $N'$,
\[
\begin{aligned}
y&=\frac{\beta'}{n'}(x-N')+b'\\
z&=\frac{\gamma'}{n'}(x-N')+c'
\end{aligned}
\]
and likewise the equations for the path after the second refraction
\[
\begin{aligned}
y&=\frac{\beta''}{n''}(x-N')+b'\\
z&=\frac{\gamma''}{n''}(x-N')+c'
\end{aligned}
\]
or
\[
\begin{aligned}
y&=\frac{\beta''}{n''}(x-N'')+b''\\
z&=\frac{\gamma''}{n''}(x-N'')+c''
\end{aligned}
\]
\SourceLeaf{256}and so on. Thus, if we denote the last terms in the sequences of $\beta,\gamma,n,N,b,c$, namely $\beta^{(\mu+1)},\gamma^{(\mu+1)},n^{(\mu+1)},N^{(\mu)},b^{(\mu)},c^{(\mu)}$, by $\beta^*,\gamma^*,n^*,N^*,b^*,c^*$ to distinguish them as the last terms, the equations for the final path of the light ray are
\[
\begin{aligned}
y&=\frac{\beta^*}{n^*}(x-N^*)+b^*\\
z&=\frac{\gamma^*}{n^*}(x-N^*)+c^*
\end{aligned}
\]
Finally, for brevity we set
\[
\left.\begin{aligned}
\frac{N'-N^0}{n'}&=t',&\frac{N''-N'}{n''}&=t'',&\frac{N'''-N''}{n'''}&=t'''\ \text{etc.}\\
\frac{n'-n^0}{N^0-M^0}&=u^0,&\frac{n''-n'}{N'-M'}&=u',&\frac{n'''-n''}{N''-M''}&=u''\ \text{etc.}
\end{aligned}\right\}\quad .\quad .\qquad (3)
\]
and, by analogy, for the last terms in these sequences,
\[
t^{(\mu)}=t^*,\qquad u^{(\mu)}=u^*
\]
It follows from the preceding article that
\[
\begin{aligned}
\beta'&=\beta^0+u^0b^0\\
b'&=b^0+t'\beta'\\
\beta''&=\beta'+u'b'\\
b''&=b'+t''\beta''\\
\beta'''&=\beta''+u''b''\\
b'''&=b''+t'''\beta'''
\end{aligned}
\]
and so on. We see from this that $b^*,\beta^*$ are determined linearly by $b^0$ and $\beta^0$, and that, if we set
\[
\left.\begin{aligned}
b^*&=gb^0+h\beta^0\\
\beta^*&=kb^0+l\beta^0
\end{aligned}\right\}\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\qquad (4)
\]
then in the notation introduced by \textsc{Euler} (\textit{Comment. Nov. Acad. Petropol.} T. IX) we have
\[
\left.\begin{aligned}
g&=(u^0,t',u',t'',u''\ .\ .\ .\ .\ .\ t^*)\\
h&=(t',u',t'',u''\ .\ .\ .\ .\ .\ t^*)\\
k&=(u^0,t',u',t'',u''\ .\ .\ .\ .\ .\ .\ u^*)\\
l&=(t',u',t'',u''\ .\ .\ .\ .\ .\ .\ u^*)
\end{aligned}\right\}\quad .\quad .\quad .\quad .\quad .\quad .\quad .\qquad (5)
\]
\SourceLeaf{257}As is well known, this notation means that if, from a given sequence of quantities $a,a',a'',a'''$ and so on, another sequence, $A,A',A'',A'''$ and so on, is formed by the following algorithm,
\[
A=a,\quad A'=a'A+1,\quad A''=a''A'+A,\quad A'''=a'''A''+A'\quad\text{etc.}
\]
we write
\[
A=(a),\quad A'=(a,a'),\quad A''=(a,a',a''),\quad A'''=(a,a',a'',a''')\quad\text{etc.}
\]
It is also evident that in the equations for the third coordinate $z$ the constants for the final path are derived from those for the first in exactly the same way as in the equations for $y$, or that we have
\[
\left.\begin{aligned}
c^*&=gc^0+h\gamma^0\\
\gamma^*&=kc^0+l\gamma^0
\end{aligned}\right\}\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\qquad (4)
\]
Equations (3), (5), (4) contain the complete solution of our problem.

\Article{3}
In the work cited, \textsc{Euler} developed the principal relations concerning the algorithm just mentioned; only two will be recalled here.

First, we always have
\[
(a,a',a''\ldots a^{(\lambda)})(a',a''\ldots a^{(\lambda+1)})-(a,a',a''\ldots a^{(\lambda+1)})(a',a''\ldots a^{(\lambda)})=\pm1
\]
where the upper or lower sign applies according as the total number of elements $a,a',a''\ldots a^{(\lambda+1)}$, that is, the number $\lambda+2$, is odd or even.

Second, the order of the elements may be reversed; namely,
\[
(a,a',a''\ldots a^{(\lambda)})=(a^{(\lambda)},\ldots a'',a'\ a)
\]
Applying the first of these propositions to the quantities $g,h,k,l$ gives
\[
gl-hk=1
\]
Equations (4) can therefore also be written as follows:
\SourceLeaf{258}
\[
\begin{aligned}
b^0&=lb^*-h\beta^*\\
\beta^0&=-kb^*+g\beta^*\\
c^0&=lc^*-h\gamma^*\\
\gamma^0&=-kc^*+g\gamma^*
\end{aligned}
\]

\Article{4}
Let $P$ be a given point on the straight line representing the first path of the light ray (extended if necessary), and let $\xi,\eta,\zeta$ be its coordinates. We therefore have
\[
n^0\eta=\beta^0(\xi-N^0)+n^0b^0
\]
or, substituting for $\beta^0,b^0$ the expressions given at the end of the preceding article,
\[
n^0\eta=(g\beta^*-kb^*)(\xi-N^0)-n^0(h\beta^*-lb^*)
\]
and hence
\[
b^*=\frac{n^0\eta+(n^0h-g(\xi-N^0))\beta^*}{n^0l-k(\xi-N^0)}
\]
If this value is substituted into the first equation for the path of the light ray after the last refraction, namely,
\[
y=\frac{\beta^*}{n^*}(x-N^*)+b^*
\]
and for brevity we write
\[
\begin{aligned}
N^*-\frac{n^0h-g(\xi-N^0)}{n^0l-k(\xi-N^0)}.n^*&=\xi^*\\
\frac{n^0\eta}{n^0l-k(\xi-N^0)}&=\eta^*
\end{aligned}
\]
then this equation becomes
\[
y=\eta^*+\frac{\beta^*}{n^*}(x-\xi^*)
\]
In exactly the same way, if we also write
\[
\frac{n^0\zeta}{n^0l-k(\xi-N^0)}=\zeta^*
\]
the second equation for the path of the light ray after the last refraction becomes
\SourceLeaf{259}
\[
z=\zeta^*+\frac{\gamma^*}{n^*}(x-\xi^*)
\]
The point $P^*$, whose coordinates are $\xi^*,\eta^*,\zeta^*$, therefore lies on the straight line representing this final path (extended backwards if necessary). Since its coordinates are independent of $\beta^0,b^0,\gamma^0,c^0$, it is also clear that this point is the same for \textit{all} incident rays passing through $P$. The point $P$ may be regarded as an object and $P^*$ as its image; the object can be real only if $P$ lies in the first medium, or $\xi-N^0$ is negative, and likewise the image is real only if $P^*$ lies in the last medium, or $\xi^*-N^*$ is positive. In the opposite cases the object or image is merely virtual.

The points $P,P^*$ lie in one plane with the $x$-axis, at distances from it in the ratio of unity to the number $\frac{n^0}{n^0l-k(\xi-N^0)}$. The positive or negative sign of this number indicates that the points lie on the same side or on opposite sides of the axis. A system of points in one plane perpendicular to the $x$-axis may be regarded as a composite object whose composite image likewise lies in a plane perpendicular to the $x$-axis and is similar to the object, so that the linear ratio of corresponding parts is expressed by the number
\[
\frac{n^0}{n^0l-k(\xi-N^0)}=g+\frac{k}{n^*}(\xi^*-N^*)
\]
whose sign distinguishes the upright from the inverted orientation.

\Article{5}
What has been developed so far contains the entire theory of the changes that the paths of light rays undergo through refraction, and can easily be extended to the case where refractions are combined with one or more reflections; that case, however, is not to be worked out here in detail. It is nevertheless not superfluous to put the results into another form, referring them, instead of to the first and last surfaces or to the points $N^0,N^*$, to two other points $Q,Q^*$. Let
\[
\begin{aligned}
y&=\frac{\beta^0}{n^0}(x-Q)+B\\
z&=\frac{\gamma^0}{n^0}(x-Q)+C
\end{aligned}
\]
\SourceLeaf{260}be the equations for the first path, and
\[
\begin{aligned}
y&=\frac{\beta^*}{n^*}(x-Q^*)+B^*\\
z&=\frac{\gamma^*}{n^*}(x-Q^*)+C^*
\end{aligned}
\]
the equations for the final path of the light ray, and set
\[
\frac{N^0-Q}{n^0}=\theta,\qquad \frac{Q^*-N^*}{n^*}=\theta^*
\]
We therefore have
\[
\begin{aligned}
b^0&=B+\theta\beta^0,&c^0&=C+\theta\gamma^0\\
B^*&=b^*+\theta^*\beta^*,&C^*&=c^*+\theta^*\gamma^*
\end{aligned}
\]
Combining these with equations (4), it follows readily that, if we set
\[
\begin{aligned}
G&=g+\theta^*k\\
H&=h+\theta g+\theta\theta^*k+\theta^*l\\
K&=k\\
L&=l+\theta k
\end{aligned}
\]
then
\[
\begin{aligned}
B^*&=GB+H\beta^0,&C^*&=GC+H\gamma^0\\
\beta^*&=KB+L\beta^0,&\gamma^*&=KC+L\gamma^0
\end{aligned}
\]
The coefficients $G,H,K,L$, which thus take the place of $g,h,k,l$, also give the equation
\[
GL-HK=1
\]

\Article{6}
The purpose of introducing other points to which the positions of the incident and outgoing rays are referred is to express more simply how the latter position depends on the former. Two pairs of points are particularly suitable for this; they will be denoted by $E,E^*$ and $F,F^*$. The values of the quantities involved can conveniently be surveyed in tabular form.
\SourceLeaf{261}
\[
\GaussNewcommand{\arraystretch}{1.8}
\begin{array}{l|l|l}
&\multicolumn{1}{c|}{\mathrm{I}}&\multicolumn{1}{c}{\mathrm{II}}\\\cline{2-3}
\theta&\dfrac{1-l}{k}&-\dfrac{l}{k}\\
\theta^*&\dfrac{1-g}{k}&-\dfrac{g}{k}\\
Q&E=N^0-\dfrac{n^0(1-l)}{k}&F=N^0+\dfrac{n^0l}{k}=E+\dfrac{n^0}{k}\\
Q^*&E^*=N^*+\dfrac{n^*(1-g)}{k}&F^*=N^*-\dfrac{n^*g}{k}=E^*-\dfrac{n^*}{k}\\
G&1&0\\
H&0&-\dfrac1k\\
K&k&k\\
L&1&0
\end{array}
\]
The result is therefore that, if the equations for the incident ray are put in the form
\[
\begin{aligned}
y&=\frac{\beta^0}{n^0}(x-E)+B\\
z&=\frac{\gamma^0}{n^0}(x-E)+C
\end{aligned}
\]
or in the following form (where we distinguish the constant parts from those in the first form by primes),
\[
\begin{aligned}
y&=\frac{\beta^0}{n^0}(x-F)+B'\\
z&=\frac{\gamma^0}{n^0}(x-F)+C'
\end{aligned}
\]
the equations for the outgoing ray will be
\[
\begin{aligned}
y&=\frac{\beta^0+kB}{n^*}.(x-E^*)+B\\
z&=\frac{\gamma^0+kC}{n^*}.(x-E^*)+C
\end{aligned}
\]
or
\[
\begin{aligned}
y&=\frac{kB'}{n^*}.(x-F^*)-\frac{\beta^0}k\\
z&=\frac{kC'}{n^*}.(x-F^*)-\frac{\gamma^0}k
\end{aligned}
\]

\SourceLeaf{262}\Article{7}
Using the points $E,E^*$, the dependence of the final path of the light ray on its first path can be expressed simply as follows: relative to the point $E^*$, the final path has the same position as a ray refracted only once would have relative to $E$ if there were at $E$ a refracting surface of radius $\frac{n^0-n^*}{k}$, through which the light ray would pass directly from the first medium into the last. This applies when the first and last media are different. If, however, they are the same, or $n^*=n^0$, as in refraction through one or more glass lenses, the final path has the same position relative to $E^*$ as it would have relative to $E$ after refraction through an infinitely thin lens at $E$ with focal length $-\frac{n^0}k$. In other words, the transition from the first medium into the last through several refractions may be replaced either by a single refraction or by a single lens of infinitely small thickness, according as the first and last media are different or the same. In the first case we give the refracting surface the radius $\frac{n^0-n^*}{k}$, and in the second we give the lens the focal length $-\frac{n^0}k$; we place the refracting surface or the lens at $E$, and in both cases shift the position of the outgoing ray by the distance of the point $E^*$ from $E$. The sign of the radius of the refracting surface is to be understood as above in Article 1, and the sign of the focal length as will be stated below in Article 9.

These points $E,E^*$ are sufficiently significant that they seem to deserve a name of their own: I shall call them the \textit{principal points} of the system of media, the lens, or the system of lenses to which they refer; $E$ the first, and $E^*$ the second principal point. The planes of the principal points will be understood to be the planes drawn through them perpendicular to the $x$-axis,

\Article{8}
As for the points $F,F^*$, the formulas of Article 6 show that all incident light rays passing through the point $F$ correspond to outgoing rays parallel to the axis; incident rays parallel to the axis, on the other hand, correspond to outgoing rays intersecting at the point $F^*$; for
\SourceLeaf{263}rays coming from the opposite side, these points exchange their functions. If we therefore extend the terminology used for individual lenses, $F,F^*$ may be called the focal points of the system of media or lenses to which they refer, $F$ the first and $F^*$ the second; the planes drawn through these points perpendicular to the $x$-axis may be called the focal planes. Those formulas of Article 6 also show that all rays intersecting at any other point of the first focal plane correspond to outgoing rays inclined to the axis but parallel to one another. Conversely, all incident rays parallel to one another but not to the axis correspond to outgoing rays intersecting at a point of the second focal plane different from $F^*$.

\Article{9}
With these four planes we obtain a very simple construction for the position of the outgoing ray.

Let the incident ray intersect the first focal plane at the point $(1)$ and the first principal plane at the point $(2)$; let a line parallel to $(1)(2)$ drawn through $F$ meet the first principal plane at $(3)$; let a line through $(2)$ parallel to the axis meet the second principal plane at $(4)$; finally, let a line through $(3)$ parallel to the axis meet the second focal plane at $(5)$. Then $(4)(5)$ or $(5)(4)$ gives the position of the outgoing ray. The values of the coordinates are
\[
\GaussNewcommand{\arraystretch}{1.25}
\begin{array}{c||c|c|c}
\text{for}&x&y&z\\\hline
(1)&F&B'&C'\\
(2)&E&B&C\\
F&F&0&0\\
(3)&E&B-B'&C-C'\\
(4)&E^*&B&C\\
(5)&F^*&B-B'&C-C'
\end{array}
\]
It therefore follows from the formulas of Article 6 that the outgoing ray passes through $(4)$ and $(5)$; the former follows immediately, and the latter because
\SourceLeaf{264}
\[
\begin{aligned}
B-B'&=\frac{\beta^0}{n^0}(E-F)=-\frac{\beta^0}k\\
C-C'&=\frac{\gamma^0}{n^0}(E-F)=-\frac{\gamma^0}k
\end{aligned}
\]

In the most usual case, where $n^*=n^0$ and hence $F^*-E^*=E-F$, the construction becomes even simpler because the point $(3)$ is unnecessary; we need only determine $(1),(2),(4)$ as before and draw $(4)(5)$ parallel to $(1)E$.

If the direction of the incident ray passes through $E$, the direction of the outgoing ray always passes through $E^*$ and, in the case where $n^*=n^0$, is also parallel to the former. For simple lenses it is customary to call such a ray a principal ray.

The distances of the second focal plane from the second principal plane, and of the first principal plane from the first focal plane, or the quantities $-\frac{n^*}k,-\frac{n^0}k$, could be called the \textit{focal lengths} of the system of media, if it did not seem more appropriate to restrict this name to the case where the last medium is the same as the first and those distances are therefore equal to one another. To conform to the usual terminology, we regard the focal length as positive when the first principal point has a larger coordinate than the first focal point, so that the focal length is always expressed by $-\frac{n^0}k=-\frac{n^*}k$.

\Article{10}
As is readily seen, in the formulas given above in Article 4 for the position of the image, other points may be used in place of $N^0,N^*$, provided that $g,h,k,l$ are also replaced by the corresponding $G,H,K,L$. Choosing the principal points for this purpose, we obtain the following expressions:
\[
\begin{aligned}
\xi^*&=E^*-\frac{n^*(E-\xi)}{n^0+k(E-\xi)}\\
\eta^*&=\frac{n^0\eta}{n^0+k(E-\xi)}\\
\zeta^*&=\frac{n^0\zeta}{n^0+k(E-\xi)}
\end{aligned}
\]
The first formula can also be written in the following form
\[
\frac{n^*}{\xi^*-E^*}+\frac{n^0}{E-\xi}=-k
\]
\SourceLeaf{265}If we choose the focal points, we obtain
\[
\begin{aligned}
\xi^*&=F^*+\frac{n^0n^*}{kk(F-\xi)}\\
\eta^*&=\frac{n^0\eta}{k(F-\xi)}\\
\zeta^*&=\frac{n^0\zeta}{k(F-\xi)}
\end{aligned}
\]

Since the formulas are frequently used, they may also be given here in the form they take when the first and last media are the same and the focal length is denoted by $\varphi$.
\[
\begin{gathered}
\frac1{\xi^*-E^*}+\frac1{E-\xi}=\frac1\varphi\\
(\xi^*-F^*)(F-\xi)=\varphi\varphi\\
\eta^*=-\frac{\varphi\eta}{F-\xi}=-\frac{\eta(\xi^*-F^*)}{\varphi}\\
\zeta^*=-\frac{\varphi\zeta}{F-\xi}=-\frac{\zeta(\xi^*-F^*)}{\varphi}
\end{gathered}
\]

\Article{11}
The four auxiliary points $E,E^*,F,F^*$ cease to be applicable in the special case where $k=0$. Those points would then have to be regarded as infinitely far from the refracting surfaces. In this case one can go straight to the general formulas given above for solving the main problems. They take the following form here.

If the equations for the incident ray are written as
\[
\begin{aligned}
y&=\frac{\beta^0}{n^0}(x-N^0)+b^0\\
z&=\frac{\gamma^0}{n^0}(x-N^0)+c^0
\end{aligned}
\]
then those for the outgoing ray are
\[
\begin{aligned}
y&=\frac{l\beta^0}{n^*}.(x-N^*)+gb^0+h\beta^0\\
z&=\frac{l\gamma^0}{n^*}.(x-N^*)+gc^0+h\gamma^0
\end{aligned}
\]
If, for brevity, one sets
\[
N^*-\frac{hn^*}{l}=N^{**}
\]
or, equivalently, since $gl=1$,
\SourceLeaf{266}
\[
N^*-ghn^*=N^{**}
\]
the formulas take the still simpler form
\[
\begin{aligned}
y&=\frac{l\beta^0}{n^*}.(x-N^{**})+gb^0\\
z&=\frac{l\gamma^0}{n^*}.(x-N^{**})+gc^0
\end{aligned}
\]
For the position of the image of the point whose coordinates are $\xi,\eta,\zeta$, we obtain the coordinates
\[
\begin{aligned}
\xi^*&=N^*-ghn^*-\frac{n^*}{n^0}gg(N^0-\xi)\\
&=N^{**}-\frac{n^*}{n^0}gg(N^0-\xi)\\
\eta^*&=g\eta\\
\zeta^*&=g\zeta
\end{aligned}
\]
It follows that the point on the $x$-axis, which is to be denoted by $N^{**}$ in accordance with the notation we have used throughout, represents the image of the point $N^0$, and that the ratio of the linear dimensions of the parts of a composite image to those of the object is constant, namely $g$ to $1$ or $1$ to $l$.

\Article{12}
The case considered in the preceding article occurs in a telescope whose lenses are adjusted for a farsighted eye and for a clear view of objects at an infinite distance. The formulas above show that the direction of the outgoing ray depends only on the direction of the incident ray. Thus incident rays parallel to one another correspond to outgoing rays that are also parallel, and the tangent of the angle the incident rays make with the axis is to the tangent of the angle the outgoing rays make with it as $1$ is to $l$. The number $l=\frac1g$ is therefore what is called the magnification of the telescope. Its positive or negative sign indicates whether the objects appear upright or inverted. If the incident and outgoing rays are made to exchange roles by turning the eyepiece side toward the objects. the objects appear reduced in the same ratio, and this is the basis of the method for determining the magnification of a tele\SourceLeaf{267}scope, as convenient as it is precise, which I reported in 1823 in Volume 2 of the \textit{Astronomischen Nachrichten}.

Another method of determining the magnification compares an object with its image by the ratio of their linear dimensions. \textsc{Ramsden}'s dynameter is simply a device for measuring the diameter of the image, formed at $N^{**}$, of the circular boundary of the objective. One must of course first make sure that this image actually appears and is not obscured by an internal stop. The image must also be real, which requires $ghn^*$ to be negative. In a \textsc{Galilei}an telescope, where this image is only virtual, an accurate result could be obtained only with a micrometric microscope. That microscope would also deserve preference in \textit{all} cases. where greater precision is desired. The preceding article also shows that a suitable object at some distance from the objective can be used just as well, provided only that the distance does not become so great that the image ceases to be real or within reach of the microscope. Finally, it may be noted that $N^{**}$ is the point known in the theory of telescopes as the \textit{position of the eye}.

\Article{13}
To apply the general rules of Article 2 to a simple glass lens, we denote the ratio of refraction in passing from air into glass by $n:1$, the radii of the first and second surfaces by $(n-1)f$ and $(n-1)f'$, and the thickness of the lens by $ne$. In place of the notation there, we therefore have
\[
\begin{array}{ccc}
n^0&\mathit{here}&1\\
n'&.\,.\,.\,.&n\\
n''&.\,.\,.\,.&1\\
t'&.\,.\,.\,.&e\\
u^0&.\,.\,.\,.&-\dfrac1f\\\noalign{\vskip 4pt}
u'&.\,.\,.\,.&-\dfrac1{f'}
\end{array}
\]
and consequently
\SourceLeaf{268}
\[
\begin{aligned}
g&=1+u^0t'=\frac{f-e}{f}\\
h&=t'=e\\
k&=u^0+u'+t'u^0u'=-\frac{f+f'-e}{ff'}\\
l&=1+u't'=\frac{f'-e}{f'}
\end{aligned}
\]
Thus for the focal length $\varphi$ we have, by Article 9,
\[
\varphi=\frac{ff'}{f+f'-e}
\]
for the two principal points, denoted here by $E,E'$, by Article 6,
\[
\begin{aligned}
E&=N^0+\frac{ef}{f+f'-e}=N^0+\frac{e\varphi}{f'}\\
E'&=N'-\frac{ef'}{f+f'-e}=N'-\frac{e\varphi}{f}
\end{aligned}
\]
and for the two focal points $F,F'$
\[
\begin{aligned}
F&=E-\varphi=N^0-\frac{f(f'-e)}{f+f'-e}\\
F'&=E'+\varphi=N'+\frac{f'(f-e)}{f+f'-e}
\end{aligned}
\]
For the intersection with the axis of the straight line traced by a principal ray inside the lens, extended forward or backward if necessary, one readily finds
\[
x=N^0+\frac{nef}{f+f'}=N'-\frac{nef'}{f+f'}
\]
Some writers call this point, which is therefore independent of the inclination of the principal ray, the optical center of the lens. It scarcely seems to deserve this distinction, since it has no other noteworthy properties. The name seems to have led here and there to the mistaken belief that the simple relations between image and object that hold for an infinitely thin lens can be transferred to a lens of finite thickness simply by using that center as the point of reference. Yet, as shown above, this transfer is valid only when the object is referred to the first principal point and the image to the second. In a system of several lenses, even in an achromatic doublet objective, there can in any case be no question of a center in that sense. If the name is to be retained, I would think it more appropriate to apply it to the point midway between the two
\SourceLeaf{269}principal points (and hence also midway between the two focal points), which coincides with the former point only if the lens is symmetrical. This point has the practical advantage that it can be located easily and precisely by reversing the lens. It is evidently the point that must return to its former position when the lens is reversed if the location of the image of a fixed object is to stay the same.

It may also be noted here that the distance between the two principal points is
\[
E'-E=ne-\frac{e(f+f')}{f+f'-e}=(n-1)e-\frac{ee}{f+f'-e}
\]
and so, insofar as $e$ is usually very small compared with $f+f'-e$, it differs scarcely at all from $(n-1)e$, or from the thickness of the lens multiplied by $\frac{n-1}{n}$.

\Article{14}
For a system of lenses on a common axis, more convenient formulas can replace the general formulas of Article 2 that determine the path of the outgoing ray from that of the incident light ray. To do so, one replaces the radii of the individual refracting surfaces and the distances between them with the focal lengths of the individual lenses and the distances from their second principal points to the first principal points of the following lenses. The new formulas are very similar to those of Article 2, but contain only half as many elements. Since they are very easy to derive from what precedes, it will be enough to give them here in a form ready for use.

We denote the focal lengths of the successive individual lenses by $\varphi^0,\varphi',\varphi''$, and so on. For their principal points we depart here from the notation used so far. We denote the first principal points by $E^0,E',E''$, and so on, and the second by $I^0,I',I''$, and so on. For brevity we write
\[
\begin{aligned}
-\frac1{\varphi^0}&=u^0,&-\frac1{\varphi'}&=u',&-\frac1{\varphi''}&=u''\quad\text{etc.}\\
E'-I^0&=t',&E''-I'&=t'',&E'''-I''&=t'''\quad\text{etc.}
\end{aligned}
\]
The last terms in these series may be marked as such by an asterisk.

\SourceLeaf{270}If one now writes the equations for the incident ray in the form
\[
\begin{aligned}
y&=\beta^0(x-E^0)+b^0\\
z&=\gamma^0(x-E^0)+c^0
\end{aligned}
\]
and those for the outgoing ray in the following form
\[
\begin{aligned}
y&=\beta^*(x-I^*)+b^*\\
z&=\gamma^*(x-I^*)+c^*
\end{aligned}
\]
then, if the four quantities $g,h,k,l$ are determined by formulas identical to those designated (5) in Article 2, one obtains
\[
\begin{aligned}
b^*&=gb^0+h\beta^0,&c^*&=gc^0+h\gamma^0\\
\beta^*&=kb^0+l\beta^0,&\gamma^*&=kc^0+l\gamma^0
\end{aligned}
\]
For the two principal points of the lens system considered as a whole, the coordinates are
\[
\begin{aligned}
\text{for the first}\quad x&=E^0-\frac{1-l}{k}\\
\text{for the second}\quad x&=I^*+\frac{1-g}{k}
\end{aligned}
\]
The coordinates of the two focal points of the lens system are
\[
\begin{aligned}
\text{for the first}\quad x&=E^0+\frac{l}{k}\\
\text{for the second}\quad x&=I^*-\frac{g}{k}
\end{aligned}
\]
\[
\text{the focal length itself is}\quad=-\frac1k
\]

The formulas for the case where the system consists of only two lenses deserve to be written out separately. They are
\[
\begin{aligned}
g&=\frac{\varphi^0-t'}{\varphi^0}\\
h&=t'\\
k&=-\frac{\varphi^0+\varphi'-t'}{\varphi^0\varphi'}\\
l&=\frac{\varphi'-t'}{\varphi'}
\end{aligned}
\]
The values of $x$ for the two principal points are
\SourceLeaf{271}
\[
E^0+\frac{t'\varphi^0}{\varphi^0+\varphi'-t'}\quad\text{and}\quad I'-\frac{t'\varphi'}{\varphi^0+\varphi'-t'}
\]
and the focal length
\[
=\frac{\varphi^0\varphi'}{\varphi^0+\varphi'-t'}
\]
One sees that these formulas are entirely analogous to those given in Article 13 for determining the principal points and focal length of a simple lens, with the quantities $f^0,f',e$ used there replaced here by $\varphi^0,\varphi',t'$.

The distance between the two principal points in the case of two lenses is
\[
\begin{aligned}
&=I'-E^0-\frac{t'(\varphi^0+\varphi')}{\varphi^0+\varphi'-t'}\\
&=I^0-E^0+I'-E'-\frac{t't'}{\varphi^0+\varphi'-t'}
\end{aligned}
\]
If $t'$ is very small, as is always the case with achromatic doublets of the usual construction, the last term becomes insignificant. The distance between the two principal points for such a doublet considered as a whole is therefore very nearly equal to the sum of the two values that this distance has in the individual lenses.

It is also self-evident that all the formulas given in this article can be applied without any change when partial systems of lenses are to be combined into one whole system in place of simple lenses.

\Article{15}
As we have shown, the optical phenomena produced by a single lens or by a system of several lenses on a common axis depend on three elements. These are determined by the ratio of refraction (or by the ratios of refraction if they differ among the lenses) and by the positions and radii of the refracting surfaces. These quantities are usually not known directly, however, so something remains to be said about the converse method of deriving the three elements from observed phenomena. We denote the various points on the axis involved here as follows:
\SourceLeaf{272}$\xi$ is an object and $\xi'$ its image. $F$ and $F'$ are the first and second focal points, $E$ and $E'$ the first and second principal points, and finally $D$ is a point fixed relative to the lens (or lens system). As always, the same letters denote the coordinates of these points in each experiment. We further set the focal length $=f$ and write the distances of the point $D$ from the focal points as $D-F=p$ and $F'-D=q$. The three quantities $f,p,q$ can be regarded as the elements of the lens. Three experiments will therefore always be needed to determine them. The distances of the object and its image from the point $D$ must be measured for three different positions of the object and image relative to the lens. We shall first solve this problem in full generality.

Let the values of $D-\xi$ and $\xi'-D$ be $a,b$ in one experiment, $a',b'$ in a second and $a'',b''$ in a third. The general equation
\[
(F-\xi)(\xi'-F')=ff
\]
therefore gives us
\[
\begin{aligned}
(a-p)(b-q)&=ff\\
(a'-p)(b'-q)&=ff\\
(a''-p)(b''-q)&=ff
\end{aligned}
\]
from which elimination readily yields
\[
\begin{aligned}
p&=a-\frac{(a'-a)(a''-a)(b'-b'')}{R}\\
q&=b-\frac{(b-b')(b-b'')(a''-a')}{R}\\
ff&=\frac{(a'-a)(a''-a)(a''-a')(b-b')(b-b'')(b'-b'')}{RR}
\end{aligned}
\]
where, for brevity, we write
\[
(a''-a)(b-b')-(a'-a)(b-b'')=R
\]
The quantity $R$ can also be put in the following form
\[
\begin{aligned}
R&=(a''-a')(b-b')-(a'-a)(b'-b'')\\
&=(a''-a')(b-b'')-(a''-a)(b'-b'')
\end{aligned}
\]
and $p$ and $q$ in the following forms
\SourceLeaf{273}
\[
\begin{aligned}
p&=a'-\frac{(a'-a)(a''-a')(b-b'')}{R}\\
&=a''-\frac{(a''-a)(a''-a')(b-b')}{R}\\
q&=b'-\frac{(b-b')(b'-b'')(a''-a)}{R}\\
&=b''-\frac{(b-b'')(b'-b'')(a'-a)}{R}
\end{aligned}
\]

\Article{16}
A few remarks must be added to the general solution given in the preceding article.

I. The object is assumed to lie on the same side of the lens in all three experiments. If it is convenient to reverse the lens in one of the experiments, that experiment can be regarded as though the image were the object and the object the image. This reduces the case to the preceding one.

II. Taken by itself, the formula for $ff$ leaves open whether $f$ is to be taken as positive or negative. This is already decided by whether the image is upright or inverted, since $\xi'-F'$ and $f$ must have opposite signs in the first case and the same sign in the second. It should also be noted that, for all the generality of the analytical solution, its practical application is limited to real images (and thus, for individual lenses, to positive focal lengths), unless special means are brought in to determine the position of virtual images.

III. Since the experiments can be performed only to a limited degree of precision, the reliability of the results depends very much on which combinations are chosen. As a general rule, three experiments, two of them carried out under conditions that differ little from each other, cannot determine all three elements precisely.

\Article{17}
In a simple lens and likewise in one made up of two or more lenses lying very close together (as in achromatic objectives of the usual construction), the two principal \SourceLeaf{274}points lie a short distance apart. If this distance $E'-E=\lambda$ could be treated as a known quantity, \textit{two} experiments would suffice, since the equation
\[
p+q=2f+\lambda
\]
takes the place of the third experiment. Combining it with the other two equations
\[
\begin{aligned}
(a-p)(b-q)&=ff\\
(a'-p)(b'-q)&=ff
\end{aligned}
\]
and eliminating $p$ and $q$ gives the equation for determining $f$
\[
\begin{aligned}
\frac{(a'+b'-a-b)^2}{(a'-a)(b-b')}.ff+2(a+b+a'+b'-2\lambda)f\\
{}-(a+b'-\lambda)(a'+b-\lambda)=0
\end{aligned}
\]
This quadratic equation becomes linear when $a'+b'-a-b=0$, that is, when the two experiments are arranged so that the distance of the image from the object stays the same in both while the lens occupies two different positions. Let this distance be $=c$, so that $a=c-b$ and $a'=c-b'$. This gives
\[
4(c-\lambda)f=(c-\lambda+b'-b)(c-\lambda-b'+b)
\]
or
\[
f=\tfrac14(c-\lambda)-\frac{(b'-b)^2}{4(c-\lambda)}
\]
For each prescribed value of $c$, $F-\xi$ must satisfy the following equation.
\[
F-\xi+\frac{ff}{F-\xi}=F-\xi+\xi'-F'=c-2f-\lambda
\]
Its two roots
\[
\begin{aligned}
F-\xi&=\tfrac12(c-2f-\lambda)+\tfrac12\BareRoot{(c-4f-\lambda)(c-\lambda)}\\
F-\xi&=\tfrac12(c-2f-\lambda)-\tfrac12\BareRoot{(c-4f-\lambda)(c-\lambda)}
\end{aligned}
\]
are real and unequal when $c$ is greater than $4f+\lambda$, so that for a fixed object $\xi$ there are then always two different positions of the lens for which the image coincides with the point $\xi+c$. The product of these two values of $F-\xi$, that is, $(a-p)(a'-p)$, is $=ff$, from which it is also clear
\SourceLeaf{275}that $a'-p=b-q$ and $b'-q=a-p$, and consequently
\[
\begin{aligned}
p&=\tfrac12(2f+c+\lambda-b-b')\\
q&=\tfrac12(2f-c+\lambda+b+b')\\
E&=D+\tfrac12(b+b'-c)-\tfrac12\lambda\\
E'&=D+\tfrac12(b+b'-c)+\tfrac12\lambda
\end{aligned}
\]

\Article{18}
At the position of the lens where $F-\xi=f$, $\xi'-\xi=4f+\lambda$ holds, or the image is at its minimum distance from the object. It moves away from the object as soon as the lens is shifted from that position to either side, though evidently very slowly at first. It follows that if the value chosen for $c$ exceeds $4f+\lambda$ only slightly, the experiments for determining the two required positions of the lens, or the values of $b$ and $b'$, allow only comparatively low precision. This uncertainty carries over in full to the determination of $E$ and $E'$. Under such circumstances the method is therefore scarcely usable for \textit{this} purpose. The situation is different if the aim is only to determine the focal length. That circumstance causes no loss of precision, since the expression for $f$ contains only the square of $b'-b$. The method is also easier to carry out in this case, since in addition to the distance $c$ only the amount by which the lens is shifted, $b'-b$, need be measured. The absolute values of $b$ and $b'$ are therefore unnecessary.

\Article{19}
If one neglects $\lambda$ entirely and thus sets
\[
f=\tfrac14c-\frac{(b'-b)^2}{4c}
\]
the method described agrees with the one that \textsc{Bessel} proposed in Volume 17 of the Astronomischen Nachrichten and applied to determining the focal length of the objective of the Königsberg heliometer. The exact formula shows that when $\lambda$ is neglected, the focal length obtained is too large by
\SourceLeaf{276}
\[
\tfrac14\lambda+\frac{\lambda(b'-b)^2}{4c(c-\lambda)}
\]
where the second term may be regarded as imperceptible under the circumstances mentioned. To obtain a result commensurate with the precision that the method itself allows, it is therefore essential to take $\lambda$ into account. Obtaining an accurate knowledge of this quantity presents some difficulty, however. For a simple lens it will suffice to calculate the approximate value for $\lambda$ given above in Article 13 from the measured thickness and the roughly known ratio of refraction. For an achromatic doublet one might also use the approximate value given above in Article 14, provided one can determine the thickness of each component accurately. To get at least a rough idea of the effect that neglecting $\lambda$ can have, let us consider, by way of example, an objective whose crown glass lens is 7 lines thick and whose flint glass lens is 3 lines thick. Let us take the ratios of refraction to be 1,528 for the former and 1,618 for the latter. This makes the separation of the two principal points approximately
\[
\begin{array}{lr}
\text{for the crown glass lens}&2{,}42\\
\text{for the flint glass lens}&1{,}15\\
\text{and for the combined lens}&3{,}57\ \text{lines}
\end{array}
\]
so that the focal length is too large by 0,89 lines. For an objective with a focal length of 8 feet and the dimensions assumed here, the error would therefore amount to about $\frac1{1300}$ of the whole.

\Article{20}
If the method of determining $\lambda$ given in the preceding article cannot be used, or if one does not wish to settle for it, the following approach seems the most suitable way to find it by direct experiments.

Determine the position of the image of a very distant object (as nearly on the axis of the lens as possible) relative to the point $D$. Insofar as the distance of the object can be regarded as infinitely large, the image falls
\SourceLeaf{277}at $F'$, and the measured distance $F'-D$ gives $q$ directly. Repeat the experiment with the lens reversed. The image will then fall at $F$, and its distance from $D$ will give the value of $p$. For the third experiment, bring the object (on the side of $F$) as close to the lens as possible. Determine the distance of the image from this object $=\xi'-\xi$ and at the same time the distance $D-\xi=a''$, and set $\xi'-D=\xi'-\xi-a''=b''$. This gives
\[
(p-a'')(q-b'')=ff
\]
or
\[
\lambda=p+q-2\BareRoot{(p-a'')(q-b'')}
\]
If the measurements in all three experiments could be made with the greatest precision, they alone suffice to determine all three elements $p,q,f$ accurately enough, and no further experiments are needed. If one wishes to obtain $f$ with still greater precision, these experiments should be regarded only as preparation for the procedure of Article 18. That preparation provides the value of $\lambda$. To see more clearly what chiefly governs the precision with which $\lambda$ is determined in this way, we put the above formula for $\lambda$ in the following form
\[
\lambda=a''+b''+\frac{(p-a''-\BareRoot{(p-a'')(q-b'')})^2}{p-a''}
\]
and consider that $p-a''-\BareRoot{(p-a'')(q-b'')}$ represents the distance of the object in the third experiment from the first principal point, while $p-a''$ represents the distance of that object from the first focal point. It is clear from this that under the conditions in question, the last term of the formula for $\lambda$ becomes very small and that small inaccuracies in the values of $p,q,a'',b''$ have little effect on its calculated value. The precision of the determination of $\lambda$ therefore depends chiefly on the precision with which $\xi'-\xi=a''+b''$ is measured.

\Article{21}
A few remarks on the procedure described in the preceding article deserve a place here.

I. The means ordinarily available are insufficient for carrying out the third experiment, where the image is only virtual. The following method, however, com\SourceLeaf{278}bines convenience and precision. Draw a circle on a flat surface, as large as or slightly larger than the projecting rim of the lens mount, and mark its center with two fine intersecting lines. Place the lens and its mount on the surface so that the mount is concentric with the circle. Then set a compound microscope fitted with a crosshair vertically above it on a fixed stand and slide the microscope in its sleeve until the image of the cross mark coincides exactly with the crosshair. Finally remove the lens and bring the microscope closer to the plane by sliding it in its sleeve until the image of the cross mark again coincides with the microscope's crosshair. The amount of this last displacement is easy to measure precisely by any suitable means. It is the distance of the object (the cross mark) from its image produced by the glass line $=\xi'-\xi$. One may take the point on the axis of the lens that lies in the plane touching the projecting rim of the mount as the fixed point $D$ itself. In that case $a''=0$ and $b''=\xi'-\xi$. If a different point $D$ was chosen, one can compare the two points by readily available means to find $a''$.

II. If the object used for the first and second experiments is far away, yet its image cannot be regarded as coinciding exactly with the focal point, a correction is needed. It is obtained by dividing the square of the focal length by the distance of the object. Subtract this correction from the distances of the image from the point $D$ to obtain the quantities $q$ and $p$ exactly. Clearly, only a rough approximation to the focal length and the distance is needed for this, insofar as the distance is very large. The correction can, however, be determined just as easily by direct, rigorously exact formulas. For the first experiment let $a$ be the value of $D-\xi$ and $b$ the value of $\xi'-D$. For the second experiment, in which the lens is used in the reverse orientation, denote the distance $D-\xi$ by $b'$ and $\xi'-D$ by $a'$. This choice, which amounts to the same thing as the one given in Article 16, I, gives us the advantage that the equations for the three experiments
\SourceLeaf{279}
\[
\begin{aligned}
(a-p)(b-q)&=ff\\
(b'-q)(a'-p)&=ff\\
(a''-p)(b''-q)&=ff
\end{aligned}
\]
are identical to those from which we started in Article 15. The formulas derived from them by elimination therefore still hold. If the second experiment was carried out in such a way that the position of the image in space is the same as in the first (which is easily done, although at the assumed large distance of the object the result is unaffected to any perceptible degree even if one is less exacting about this), then $a+b=b'+a'$. We denote this quantity by $c$, which further simplifies the formulas of Article 15. Namely, the second formula for $p$ and the first for $q$ give
\[
\begin{aligned}
p&=a'-\frac{(a'-a'')(b-b'')}{c-a''-b''}\\
q&=b-\frac{(a'-a'')(b-b'')}{c-a''-b''}
\end{aligned}
\]

III. Even if one wishes to reserve the most precise determination of the focal length for the method of Article 17 instead of using the procedure of Article 20 to determine all the elements, the latter procedure is still the most suitable for establishing the positions of the two principal points. Namely,
\[
\begin{aligned}
E&=D+\tfrac12(q-p)-\tfrac12\lambda=D+\tfrac12(b-a')-\tfrac12\lambda\\
E'&=D+\tfrac12(q-p)+\tfrac12\lambda=D+\tfrac12(b-a')+\tfrac12\lambda
\end{aligned}
\]

\Article{22}
For a simple lens, and more generally for a system of lenses, a definite value can be assigned to the focal length and definite positions to the principal and focal points only when the light rays have a definite refrangibility. For rays of a different refrangibility those points take other positions and the focal length takes another value. The nonhomogeneous light from objects therefore undergoes chromatic dispersion as it passes through glass. This dispersion can be eliminated by combining two or
\SourceLeaf{280}more lenses made of different kinds of glass. For an achromatic objective to be perfect, however, parallel rays must converge at one point regardless of their color. This applies both to rays parallel to the axis and to those incident at an angle to it. In other words, the differently colored images of an extended object regarded as infinitely distant must lie in one plane and must also be the same size. The first condition rests on the second focal point being the same for differently colored rays, and the second on equality of focal length. Since the focal length is the distance of the second focal point from the second principal point, one can also express both conditions by saying that both points must be the same for red and violet rays alike. If only the first condition is satisfied, rays inclined to the axis do not give a pure image. A \textit{very} slight difference in focal length for differently colored rays may always be regarded as quite harmless, however.

In the theory of achromatic objectives, it is customary to take only the first condition into account. Yet in the usual construction of these objectives, where the two lenses are either in contact or separated by an extremely small distance, the different refrangibilities of the light rays have so little effect on the positions of the principal points that the second condition is satisfied of itself, either exactly or so nearly that no perceptible imperfection can result. If one considers it worth the trouble, one can also calculate the thicknesses of the lenses so that the second principal point is exactly the same for rays of different refrangibility.

The situation is different if the convex crown glass lens is separated from the concave flint glass lens by a considerable distance. It is easy to show that for choices of this distance and of the focal lengths of the individual lenses that keep the second focal point of the lens system the same for differently colored rays, the focal length of the system necessarily becomes greater for violet rays than for red ones. The difference is of the same order as that found, in the opposite direction, in simple lenses. The same still holds if, as in so-called dialytic telescopes, the second lens is replaced by
\SourceLeaf{281}a combination of a flint glass lens and a crown glass lens, either in contact or very slightly separated. It always remains impossible in this way to produce an image of an extended object entirely free of color errors. If the violet image is to be the same distance from the lens system as the red one, it necessarily becomes larger than the red one.

One must by no means conclude from this that \textit{telescopes} of the latter design must remain more imperfect in respect of achromatism than telescopes with achromatic objectives of the usual construction that produce an image entirely free of color errors. On the contrary, one can claim the very reverse. With a carefully calculated arrangement of the eyepieces, telescopes of the latter design can present the eye with an image with less color error.

Indeed, to the \textit{eye}, even a perfectly pure image produced by the objective, whether real or virtual, cannot \textit{appear} perfectly pure because of the dispersion produced by the eyepiece lenses. A special arrangement of the eyepieces prevents the so-called colored fringe, but cannot eliminate the longitudinal deviation, which is further increased by the fact that the human eye itself is not achromatic. This arrangement makes the final images, red and violet, appear the same size. It does not make them appear at the same distance or sharply \textit{at the same time}.

The unequal sizes of the first images, red and violet, are unavoidable with dialytic objectives. They can, however, be compensated quite well by a suitable design of the eyepieces, so that the visible colored fringe is eliminated just as well as in telescopes of the usual design. The second imperfection just mentioned persists here too as long as the first red and violet images lie at the same distance from the objective.

It is therefore clear that to produce an image entirely free of color errors \textit{in the eye}, the first image \textit{must} have a certain longitudinal deviation that depends on the properties of the eyepieces and on the lack of achromatism of the human eye. In theory, an objective of the usual design can indeed also be calculated to produce a prescribed longitudinal deviation. Yet even apart from the difficulty of achieving in manufacture all the
\SourceLeaf{282}precision required to realize such very small differences, this longitudinal deviation would still suit only one particular eyepiece. In the dialytic design, however, the doublet that forms the second part of the objective can be moved relative to the first. This makes it possible to obtain the longitudinal deviation required for each eyepiece, while the eyepiece can be designed to eliminate the colored fringe as required. For the rest, I must confine myself here to this brief indication and leave a fuller treatment of this interesting subject for another occasion.

%
\clearpage
\thispagestyle{empty}\SourceLeaf{283}
\pdfbookmark[0]{Notices of the Author's Own Papers}{en-anzeigen-title}\hypertarget{en-anzeigen-title}{}\zlabel{en-anzeigen-title}
\begin{center}
\vspace*{2in}
{\Large NOTICES\par}
\vspace{0.5in}
OF THE AUTHOR'S OWN\par
\vspace{0.5in}
{\Large PAPERS.\par}
\end{center}
\clearpage
\SourceLeaf{285}
\fancyhead[L]{\small Notices of the Author's Own Papers}
\pdfbookmark[1]{Göttingische gelehrte Anzeigen. April 5, 1813.}{en-anzeige-1813-april5}
\begin{center}
\rule{0.85\textwidth}{0.3pt}\par
Göttingische gelehrte Anzeigen. April 5, 1813.\par
\rule{0.85\textwidth}{0.3pt}
\end{center}
\medskip
On March 18, Professor \textsc{Gauss} submitted a lecture to the Royal Society under the title
\begin{center}
\textit{Theoria attractionis corporum sphaeroidicorum ellipticorum homogeneorum, methodo nova tractata.}
\end{center}
As is well known, since \textsc{Newton}'s time the foremost geometers have worked on this famous problem almost as if competing with one another. \textsc{Newton} took the first step by showing how to determine the attraction on a point on the axis of a spheroid of revolution and how to find the simple ratio between the attractions on all points lying on one and the same diameter inside the spheroid. Next, in his famous prize essay on the tides, \textsc{Maclaurin} succeeded in determining the attraction on all points on the surface of the spheroid. By \textsc{Newton}'s theorem the attractions at interior points could also be reduced to these, so that only the attraction on exterior points remained to be determined. This, of course, was the most difficult part of the problem. \textsc{Maclaurin} had already taken a step here as well. He determined the attraction on points in the extensions of the equator and of the axis. \textsc{Maclaurin}'s discoveries were universally admired as masterpieces of synthesis and were for a time regarded as proof that there are cases in which the synthetic method has a decided advantage over
\SourceLeaf{286}the analytical method. \textsc{Lagrange} restored the analytical method to its rightful place by bringing within its reach a problem that had seemed accessible only to synthesis, and by showing with his characteristic dexterity how to obtain all of \textsc{Maclaurin}'s discoveries by analysis. Although this made no new advance on the problem itself, it had to be regarded as a highly important preparation for later work. It was \textsc{Legendre} who succeeded in completing the theory of the attraction of spheroids of revolution. He discovered and proved the beautiful theorem that the attraction of a spheroid on an exterior point has the same direction as the attraction on the same point by a second spheroid whose surface passes through that point, provided that the two generating ellipses have the same focus, and that the former attraction is to the latter as the mass of the first spheroid is to that of the second.

All this concerns spheroids generated by revolving half an ellipse about one axis or the other. But there still remained the much harder problem of determining the attraction of an ellipsoid whose equator is also elliptical, that is, of a body whose every section by a plane gives an ellipse. \textsc{Maclaurin} had already indicated how to determine the attraction on points in the directions of the three principal axes, and \textsc{d'Alembert} and \textsc{Lagrange} had given analytical proofs. Further, by induction \textsc{Legendre} had surmised that his beautiful theorem cited above held generally, though he had been unable to find a rigorous proof. It fell to \textsc{Laplace} to fill this gap and complete the solution of the problem in its full generality (1782). One might suppose that this concluded the investigation. Yet the very fact that several geometers have since taken up the same subject afresh shows that much remained to be desired. The first and most essential thing about a problem is always to solve it at all. But several routes often lead to the same goal. Quite often the goal is first reached by a long, thorny detour. The shortest route, the true and genuine one, is discovered much later. \textsc{Laplace}'s solution is a fine example of the most refined analytical art, but the route by which he arrived at it. is long and arduous, and surely few geometers and
\SourceLeaf{287}astronomers have followed him along it. The use of infinite series whose convergence has not been proved also detracts somewhat from the clarity and conclusiveness of the proof. \textsc{Legendre} did give another solution in 1788, though almost everything we have said against \textsc{Laplace}'s applies to it as well. A competent judge, \textsc{Lagrange}, gives the following verdict on the solutions of those two great analysts (in the \textit{Nouv. Mém. de l'Acad. de Berlin} 1793): ‘\textit{On ne peut regarder leurs solutions que comme des chefs-d'oeuvre d'analyse, mais on peut désirer encore une solution plus directe et plus simple: et les progrès continuels de l'analyse donnent lieu de l'espérer.}’ Since then \textsc{Biot} and \textsc{Plana} have also sought to improve and simplify those two proofs. Valuable as these works are, the solutions must still be counted among the most intricate and subtle applications of analysis.

The author of the present paper had long been convinced that the \textit{genuine} method of solving this famous problem still had to be found. Six months ago he was prompted to examine it more closely. Taking a route entirely different from those taken before, he had the pleasure of arriving at a solution so surprisingly short and simple that its essentials could be set out in two pages. He has of course given a somewhat longer account here. For one thing, he wished to make it intelligible to less practiced readers, to whom these investigations, so interesting for the figure of the Earth, had until now been wholly inaccessible. He already has several proofs that the new solution is fully suited to this purpose. For another, it seemed worthwhile to develop the grounds on which it rests somewhat more fully than the immediate purpose required, since they will often be useful on other occasions too.

We now wish to present the main points of the entire solution as briefly as possible, yet in enough detail for those familiar with the subject. Here we must forgo making ourselves fully intelligible to readers still unfamiliar with investigations of this kind. We must refer them to the full paper itself, which has already been printed and will shortly appear in the Society's second volume of \textit{Commentationes recentiores}.

\SourceLeaf{288}The author begins by establishing six different general theorems by which triple integrals taken over a solid region can be reduced to double integrals taken only over the surface of the body. We give only three of these theorems here, since the others are unnecessary for the present investigation.

Let $\mathrm{d}s$ be an element of the surface of a body of any shape. Let $PQ,PM,PX,PY,PZ$ be straight lines drawn from a point $P$ of this element, respectively normal to the surface and outward, toward the attracted point $M$, and parallel to the three coordinate axes. Further, let $r$ be the distance of the point $M$ from $P$, $MQ$ the angle between $PM$ and $PQ$, $MX$ the angle between $PM$ and $PX$, and $QX$ the angle between $PQ$ and $PX$. Finally, let $\pi$ denote the ratio of the circumference of a circle to its diameter, and $X$ the attraction that the whole body exerts on the point $M$ parallel to the coordinate axis $x$. This gives
\[
\text{I.}\qquad \int\frac{\mathrm{d}s.\cos MQ}{rr}=0\text{ or }=-4\pi
\]
according as $M$ lies outside or inside the body, and
\[
\begin{aligned}
\text{II.}\qquad &\int\frac{\mathrm{d}s.\cos QX}{r}=X\\
\text{III.}\qquad &\int\frac{\mathrm{d}s.\cos MQ.\cos MX}{r}=-X
\end{aligned}
\]
where the integrals are to be taken over the entire surface of the body. We omit the proofs of these theorems here and merely observe that the first two are based on dividing the body into conical elements with their apex at $M$, whereas the third is based on dividing it into prismatic elements parallel to the coordinate axis $x$.

For the surface of an ellipsoid whose three semiaxes are $A,B,C$, the coordinates $x,y,z$ satisfy the equation
\[
\frac{xx}{AA}+\frac{yy}{BB}+\frac{zz}{CC}=1
\]
Further, $\cos QX=\frac{x}{AA\rho}$ if one sets, for brevity,
\[
\BareRoot{(\frac{xx}{A^4}+\frac{yy}{B^4}+\frac{zz}{C^4})}=\rho
\]
If $a,b,c$ denote the coordinates of the point $M$, the result is
\SourceLeaf{289}
\[
\begin{aligned}
r&=\BareRoot{[(a-x)^2+(b-y)^2+(c-z)^2]}\\
\cos MX&=\frac{a-x}{r}\\
\cos MQ&=\frac{1}{\rho r}(\frac{(a-x)x}{AA}+\frac{(b-y)y}{BB}+\frac{(c-z)z}{CC})
\end{aligned}
\]
Two new variables $p,q$ are now introduced, on which $x,y,z$ depend as follows.
\[
\begin{aligned}
x&=A\cos p\\
y&=B\sin p\cos q\\
z&=C\sin p\sin q
\end{aligned}
\]
Thus, to cover the entire surface of the ellipsoid, one must let $p$ range from $0$ to $180^0$ and $q$ from $0$ to $360^0$. Finally, set $X=ABC\xi$ as well. For familiar reasons, $\mathrm{d}s=\mathrm{d}p.\mathrm{d}q.ABC\rho\sin p$. If, for brevity, one sets
\[
\frac{(a-x)x}{AA}+\frac{(b-y)y}{BB}+\frac{(c-z)z}{CC}=\psi
\]
the three theorems above then take the following form.
\[
\begin{aligned}
[1]\qquad &\int\int\frac{\mathrm{d}p.\mathrm{d}q.\sin p.\psi}{r^3}=0\text{ or }=-\frac{4\pi}{ABC}\\
[2]\qquad &\int\int\frac{\mathrm{d}p.\mathrm{d}q.\cos p.\sin p}{r}=A\xi\\
[3]\qquad &\int\int\frac{\mathrm{d}p.\mathrm{d}q.\sin p.\psi(a-x)}{r^3}=-\xi
\end{aligned}
\]
Now regard $A,B,C$ as specified particular values of three variables $\alpha,\beta,\gamma$, which are related so that $\alpha\alpha-\beta\beta$ and $\alpha\alpha-\gamma\gamma$ remain constant. Formula [1] readily leads to the conclusion that as $\alpha$ increases without limit, $\xi$ decreases indefinitely. Differentiating [2] with respect to the variables $\alpha,\beta,\gamma$ and using the variation sign $\delta$, one obtains
\[
\begin{aligned}
\alpha\delta\xi+\xi\delta\alpha&=-\int\int\frac{\mathrm{d}p.\mathrm{d}q.\cos p.\sin p.\delta r}{rr}\\
&=\delta\alpha.\int\int\frac{\mathrm{d}p.\mathrm{d}q.\sin p.x\psi}{r^3}
\end{aligned}
\]
\SourceLeaf{290}or, if one substitutes the value from [3] for $\xi$ here,
\[
\alpha\delta\xi=\delta\alpha.\int\int\frac{\mathrm{d}p.\mathrm{d}q.\sin p.a\psi}{r^3}
\]

\Needspace{11\baselineskip}
Comparing this with [1] gives
\[
[4]\qquad\delta\xi=0
\]
if the point $M$ lies outside the ellipsoid, and
\[
[5]\qquad\delta\xi=-\frac{4\pi a\delta\alpha}{\alpha\alpha\beta\gamma}
\]
if $M$ lies inside.

It follows from [4] that $\xi$ is constant, or that the attraction is proportional to the mass, for all spheroids whose principal sections are ellipses with the same foci, provided that $M$ does not lie inside. Determining the attraction of a spheroid on an exterior point thus reduces to determining the attraction of another spheroid described from the same foci and passing through the attracted point. To determine this attraction, consider the other case, where the attracted point lies inside. Substituting
\[
\begin{aligned}
\beta\beta&=\alpha\alpha-AA+BB\\
\gamma\gamma&=\alpha\alpha-AA+CC
\end{aligned}
\]
in equation [5], also setting $\frac{A}{\alpha}=t$ and replacing the sign $\delta$ with the usual $d$, gives
\[
\xi=\frac{4\pi a}{A^3}\int\frac{tt\mathrm{d}t}{\BareRoot{[(1-(1-\frac{BB}{AA})tt)(1-(1-\frac{CC}{AA})tt)]}}
\]
where the integral must be fixed so that it vanishes for $t=0$ and must then be extended to $t=1$ for the \textit{specified} spheroid. Thus in the same sense one obtains
\[
[6]\qquad X=\frac{4\pi aBC}{AA}\int\frac{tt\mathrm{d}t}{\BareRoot{[(1-(1-\frac{BB}{AA})tt)(1-(1-\frac{CC}{AA})tt)]}}
\]
This formula gives the attraction on all points that do not lie outside. Since it must hold up to the surface itself, and since the attraction on exterior \SourceLeaf{291}points has already been reduced to the attraction on points on the surface, the problem is thereby completely solved. (It scarcely needs pointing out that the attractions parallel to the other two principal axes are obtained simply by interchanging $A,a$ with $B,b$ or with $C,c$.)

Equation [6] further shows that, for an interior point, the attraction of all spheroids that are similar to one another and similarly situated is identical. Thus if one imagines such a spheroid divided into layers bounded by similar ellipsoidal surfaces, it is clear that all layers lying outside the attracted point contribute nothing at all to the attraction, and only the attraction of the spheroidal core whose surface passes through the attracted point remains.

In closing, the author mentions the latest work on the same subject, by Mr. \textsc{Ivory} in the \textit{Philos. Transact.} of 1809. Count \textsc{Laplace} drew it to his attention, and the author only became acquainted with it when his own paper was already completely finished. By a very happy idea, Mr. \textsc{Ivory} reduced the attraction on an exterior point to the attraction on an interior point. His method of determining the attraction on interior points themselves does indeed show great ingenuity and skill. Yet, like \textsc{Laplace}'s solution for exterior points, it is based in part on considering infinite series that do not converge everywhere, and it falls far short of the simplicity one might have wished for. So \textsc{Ivory}'s solution to the problem, considered as a whole, is in fact scarcely less elaborate and intricate than the solutions of \textsc{Laplace} and \textsc{Legendre}. In other respects, that solution and the one reported here rest on quite different grounds and have nothing in common except the use of the two variables denoted above by $p,q$.

\bigskip
\begin{center}
[\textit{Manuscript Note.}]
\end{center}
\medskip
By a method similar to the one presented here, one can also determine the function $V$, that is, the sum of all the particles of a body, each divided by its distance from the point being attracted.
\begingroup
\fancyhead{}
\clearpage
\SourceLeaf{292}
\GaussVSourceFolio{286}{L}{NOTICES.}

Namely, one finds in general
\[
V=-\tfrac12\int \mathrm{d}s\,.\cos QM
\]
hence for the ellipsoid, putting $V=ABC.w$,
\[
\begin{aligned}
w&=\int\frac{\mathrm{d}p.\mathrm{d}q.\sin p}{2r}
 \left(\frac{x(x-a)}{AA}+\frac{y(y-b)}{BB}+\frac{z(z-c)}{CC}\right)\\
 &=-\tfrac12a\xi-\tfrac12b\eta-\tfrac12c\zeta
   +\int\frac{\mathrm{d}p.\mathrm{d}q.\sin p}{2r}
\end{aligned}
\]
Consequently
\[
\begin{aligned}
\delta w&=0 &&\text{for exterior points}\\
\delta w&=-\left(1-\frac{aa}{\alpha\alpha}
 -\frac{bb}{\beta\beta}-\frac{cc}{\gamma\gamma}\right)
 \frac{2\alpha\delta\alpha.\pi}{\alpha\beta\gamma}
 &&\text{for interior points}
\end{aligned}
\]

For \textit{interior} points one accordingly has (I)
\[
\begin{aligned}
W={}&\frac{2\pi}{A}\int
 \frac{\mathrm{d}t}{\BareRoot{[(1-(1-\frac{BB}{AA})tt)(1-(1-\frac{CC}{AA})tt)]}}\\
&-\frac{2\pi aa}{A^3}\int
 \frac{tt\mathrm{d}t}{\BareRoot{[(1-(1-\frac{BB}{AA})tt)(1-(1-\frac{CC}{AA})tt)]}}\\
&-\frac{2\pi bb}{B^3}\int
 \frac{tt\mathrm{d}t}{\BareRoot{[(1-(1-\frac{CC}{BB})tt)(1-(1-\frac{AA}{BB})tt)]}}\\
&-\frac{2\pi cc}{C^3}\int
 \frac{tt\mathrm{d}t}{\BareRoot{[(1-(1-\frac{AA}{CC})tt)(1-(1-\frac{BB}{CC})tt)]}}
\end{aligned}
\]
the integrations being extended from $t=0$ to $t=1$.

For \textit{exterior} points one first determines $A',B',C'$ by means of the equations
\[
\begin{gathered}
\frac{aa}{A'A'}+\frac{bb}{A'A'-AA+BB}+\frac{cc}{A'A'-AA+CC}=1,\\
B'B'=A'A'-AA+BB\\
C'C'=A'A'-AA+CC
\end{gathered}
\]
and substitutes these quantities in place of $A,B,C$ in formula I.
%
\clearpage
\SourceLeaf{293}
\GaussVSourceUnnumbered
\pdfbookmark[1]{Göttingische gelehrte Anzeigen. 1829 October 12.}{en-anzeigen-1829-october-12}
\begin{center}
\rule{.70\linewidth}{.4pt}\\[.7\baselineskip]
Göttingische gelehrte Anzeigen. 1829 October 12.\\[.7\baselineskip]
\rule{.70\linewidth}{.4pt}
\end{center}

On 28 September Court Councilor \textsc{Gauss} presented to the Royal Society a lecture:
\begin{center}
\textit{Principia generalia theoriae figurae fluidorum in statu aequilibrii,}
\end{center}
\noindent
on which we have to give a report here. Its subject belongs to that
field of mathematical physics which \textsc{Laplace}, by his two
treatises that appeared in the years 1806 and 1807 and were epoch-making in this science,
\textit{Théorie de l'action capillaire}, and \textit{Supplément à la théorie
de l'action capillaire}, opened up in so brilliant a manner. For the explanation of the
laws according to which we see the heavenly bodies move, the assumption
of a universal mutual attraction of all matter, whose strength is inversely proportional to the
square of the distance, is both necessary and
sufficient. The gravity of bodies on the surface of the earth is likewise
nothing other than an effect of this universal force. But the manifold
phenomena which bodies present in contact, the rising of some
liquids in very narrow tubes, the sinking of others, the adhesion of liquids
to some solid bodies, their drop shape above others, cohesion
etc., cannot be explained by an attraction that follows that law,
since a correctly conducted calculation easily shows that a single body whose
dimensions vanish in comparison with those of the whole earth can, toward a point located
anywhere at all, by virtue of that law,
\clearpage
\SourceLeaf{294}
\GaussVSourceFolio{288}{L}{NOTICES.}
\noindent
exert only an attraction that is imperceptible compared with gravity. One is therefore
compelled to modify the law of universal attraction for very small distances,
or, what is the same thing, besides that attraction which is inversely proportional
to the square of the distance, to assume yet another, whose actual
law we indeed lack the means to express exactly, but which, as the phenomena
teach, must be immeasurably small at every distance measurable for us, but at immeasurably
small distances, on the other hand, not merely perceptible but even exceedingly
great. One calls this force molecular attraction, a designation which, admittedly,
has really nothing descriptive about it, whereas the expression used by some German physicists,
surface force, designates something other than what is to be designated
here.

\textsc{Laplace} was the first to subject this conception of the force active in those phenomena
with regard to the equilibrium figure of liquid fluids to
calculation, found by a beautiful analysis the equation that at every point of the surface
of the fluid is necessary for equilibrium, and from it explained not
merely the capillary phenomena properly so called, but a multitude of other
phenomena related to them. These investigations, throughout
confirmed by a surprisingly exact agreement with experience,
belong among the finest works of that great geometer. There has indeed been no lack of
opponents of this theory: one does not find, however, that anything at all
significant has so far been brought forward against it, and the weakness of the
objections that have become known, which at most touch some carelessness in the presentation but not
the matter itself, is easy to demonstrate, as, e.g., \textsc{Petit} has victoriously refuted the objections
raised by \textsc{Brunacci}.

All the more must one be surprised that a real and essential
deficiency in this theory has so far been entirely overlooked. The essence of this
theory rests, namely, when closely examined, on two main propositions. The one consists
in the previously mentioned equation, which at every point of the free surface
of the fluid must hold in equilibrium, and whose justification, as
\textsc{Laplace} gave it, leaves nothing essential to be desired.
This equation is a partial differential equation which by itself alone
cannot completely determine the shape of the surface, since its integration,
if it were possible in general, would still introduce two arbitrary functions,
\clearpage
\SourceLeaf{295}
\GaussVSourceFolio{289}{R}{PRINCIPIA GENERALIA THEORIAE FIGURAE FLUIDORUM IN STATU AEQUILIBRII.}
\GaussVSourceGathering{37}
\noindent
whose determination must be borrowed from elsewhere. The place of this requirement
is now taken by the second main proposition, according to which in the state of equilibrium
the free surface of the fluid, where it is bounded by the vessel,
must make a definite constant angle with the wall of the vessel, which
depends solely on the ratio of the molecular attractions which the particles of the
fluid experience, on the one hand from one another and on the other hand from the particles of the vessel.
This highly important proposition, without which the theory would be only half
complete, likewise belongs to \textsc{Laplace}, and is woven into his
theory from beginning to end: but in vain does one seek in the two
writings cited a satisfactory justification of it, resting solely on the nature of molecular attraction.
What occurs in the first treatise S. 5 at the top
already presupposes what was to be proved, and the calculations in the same
treatise S. 44 ff. lead to no result whatsoever. Whatever else is to be said on this
must for brevity's sake be passed over here, and be looked up in due course in the present
treatise itself.

This circumstance has been one of the occasions which induced Court Councilor
\textsc{Gauss} to take up this investigation anew, and indeed
by a path of his own, entirely different from the one used by \textsc{Laplace},
even though the one and the other proceed from the same basic assumption with
regard to the nature of molecular attraction, and in the end lead to the same
goal. \textsc{Laplace} grounded the said equation for equilibrium
in a twofold way: in the first treatise by means of the principle
of equilibrium in infinitely narrow canals; in the second by means of the
proposition that the total force which acts on any point of the free surface
of the fluid is, in equilibrium, perpendicular to the surface. The
present new treatment of the theory of the equilibrium shape of fluids
proceeds, on the other hand, from the principle of virtual motions.

We would have to go far beyond the limits set for this notice
if we wished to follow the course of the investigations here in detail. But
we must dwell on a new theorem, which forms a main section of
them, and which in a single formula presents the solution of the problem with
the greatest simplicity and clarity. It is the following:

If one denotes by $s$ the volume of the fluid, by $h$ the height of its
center of gravity above an arbitrary horizontal plane, by $T$ the area
\clearpage
\SourceLeaf{296}
\GaussVSourceFolio{290}{L}{NOTICES.}
\noindent
of that part of the surface of the fluid which touches the vessel,
and by $U$ the area of the other (free) part of this surface:
then in the state of equilibrium the aggregate
\[
sh+(\alpha\alpha-2\beta\beta)T+\alpha\alpha U
\]
is a minimum, where $\alpha\alpha$ and $\beta\beta$ denote certain constants
which depend on the ratio of gravity to the intensity of the molecular attraction
of the particles of the fluid toward one another and of the particles of the vessel toward
the fluid.

Here, then, we see emerge, as the fruit of a difficult and subtle investigation,
an expression for the law of equilibrium which, comprehensible even to
ordinary understanding, clearly sets before our eyes the mediation of the conflict between the
various forces that come into play here. If
gravity were the only acting force, then in equilibrium the center of gravity
of the whole fluid would have to lie as low as possible, and thus $h$ would have to be
a minimum. If, on the other hand, one sets gravity and the attraction of the vessel entirely
aside, so that merely the mutual attraction of the particles of the fluid itself
comes into consideration, then the fluid must assume a spherical shape, and thus $T+U$
must be a minimum. Finally, if neither gravity nor mutual attraction of the
particles of the fluid were present, the fluid would spread over the entire
surface of the vessel, and thus $T$ would have to be a maximum, or $-T$ a minimum.
One finds it comprehensible that, when the three forces act together,
a quantity composed of those three quantities should become a least value, although
it goes without saying that the real firm foundation of that theorem
can be based only on the complete rigorous mathematical chains of reasoning
which depend essentially on the nature of molecular attraction.

From this formula one derives with great ease the phenomena of the
rise or fall of the fluid in capillary tubes with vertical inner
side walls: here we confine ourselves to a brief indication and to the
case where the width of the capillary tube, compared with the width of the vessel at the surface
of the fluid into which the former is immersed, can be regarded as vanishing,
so that the fall or rise of the fluid in the vessel, which
is connected with the rise or fall in the capillary tube,
\clearpage
\SourceLeaf{297}
\GaussVSourceFolio{291}{R}{PRINCIPIA GENERALIA THEORIAE FIGURAE FLUIDORUM IN STATU AEQUILIBRII.}
\GaussVSourceGathering{37*}
\noindent
may be neglected. Since the above aggregate has its least value for
the equilibrium figure of the fluid, among \textit{all} other figures
which it can assume, that value is also the least among those
which arise when merely the height of the fluid in the capillary tube is changed, without change
of the figure of the free surface in it. If one now denotes
by $h^0,T^0,U^0$ the values of $h,T,U$ when the fluid in the capillary tube
stands just as high as in the vessel (or, precisely, when on average it stands just as
high, insofar as the free surface in the former does not form a horizontal
plane); further by $a$ and $b$ the area and the perimeter of an inner
cross section of the capillary tube, then, corresponding to the (mean) height in the
capillary tube above the level in the vessel $=z$, one will have in general
\[
\begin{aligned}
sh&=sh^0+\tfrac12azz\\
T&=T^0+bz\\
U&=U^0
\end{aligned}
\]
hence the above aggregate
\[
=sh^0+(\alpha\alpha-2\beta\beta)T^0+\alpha\alpha U^0
 +\tfrac12azz+(\alpha\alpha-2\beta\beta)bz
\]
which evidently becomes a minimum for
\[
z=\frac{(2\beta\beta-\alpha\alpha)b}{a}
\]
The fluid will therefore stand higher or lower in the capillary tube than in the
vessel, according as $\beta\beta$ is greater or less than $\frac12\alpha\alpha$,
and the difference of level, for a given fluid and a capillary tube
of a given material, will be directly proportional to the periphery of the inner cross section and
inversely proportional to its area.

Of greater importance than the settling of this phenomenon, which is indeed especially
striking to the eye but is nevertheless quite special, is the
\textit{general} development of the consequences of the above theorem. It is clear
that this task belongs to the calculus of variations, but to a part of it
which until now has been little or not at all worked out, namely where the
variation of double integrals with variable limits is concerned.
In this respect the paths opened here will also offer a purely mathematical
interest: in this notice we can only remark on the results.
These consist, first,
\clearpage
\SourceLeaf{298}
\GaussVSourceFolio{292}{L}{NOTICES.}
\noindent
in an equation for every point of the free surface of the fluid,
which agrees entirely with \textsc{Laplace}'s equation mentioned above;
secondly, for the boundaries of this surface, in the equation
$\sin\frac12 i=\frac{\beta}{\alpha}$, if one denotes by $i$ the angle of inclination
between the planes tangent to the free surface of the fluid and to the surface of the
vessel, measured, namely, outside the fluid,
which is precisely the second principal theorem, used by \textsc{Laplace} without
justification.

In a notice such as these pages permit, only the principal points
of the present work could be touched upon; much else that it comprises
we pass over here entirely or merely indicate briefly. To this belong the
modifications which become necessary when a part of the fluid, as
a film of immeasurably small thickness, adheres to the vessel wall (wets
it), a case which occurs when $\beta$ is greater than $\alpha$, where
the equation $\sin\frac12 i=\frac{\beta}{\alpha}$ contains an apparent absurdity;
the consequences of the circumstance that the knowledge of the law of
molecular attraction at immeasurably small distances (whose concept is entirely different
from that of vanishing or of infinitely small distances) remains inaccessible
to us; the distinction between the state of true equilibrium and
the state of rest which, owing to friction at the vessel walls, is possible also outside it;
the consideration of the discontinuity of the shape of the
vessel walls (inward- or outward-directed angles), etc.

The actual purpose of the present work was to give a firm, general
mathematical foundation of the main principles of this doctrine: it lay,
for the present, outside the plan to explain special phenomena, in which
\textsc{Laplace} has in any case already accomplished so much. The path chosen here
is not the only one: during the working out the author has found yet another, quite
different, no less remarkable path to the same goal, and in particular to
the second principal theorem, which is difficult of access; its presentation,
as well as the further extension of the principles to the compound cases
where several fluids in one vessel, immersed, wholly or partly
free solid bodies and the like also come into consideration, he reserves for another
occasion.
%
\clearpage
\SourceLeaf{299}
\GaussVSourceUnnumbered
\pdfbookmark[1]{Göttingische gelehrte Anzeigen. 1832 December 24.}{en-anzeigen-1832-december-24}
\begin{center}
\rule{.70\linewidth}{.4pt}\\[.7\baselineskip]
Göttingische gelehrte Anzeigen. 1832 December 24.\\[.7\baselineskip]
\rule{.70\linewidth}{.4pt}
\end{center}

In the session of the Royal Society on 15 December a lecture was given by
Court Councilor \textsc{Gauss}:
\begin{center}
\textit{Intensitas vis magneticae terrestris ad mensuram absolutam revocata,}
\end{center}
\noindent
of whose subject a report is to be given here.

That of the three elements which determine the manifestation of terrestrial magnetism at a given place,
declination, inclination and intensity, the first
earliest, the second much later, and the third only in the most recent times
became the subject of observations and investigations, is explained
chiefly by the circumstance that declination for seafarers and geodesists
offers the most immediate interest, and inclination may have seemed more closely related to it
than intensity. For the natural scientist, as such,
the interest in all three elements is entirely equal: our knowledge of
terrestrial magnetism as a whole must remain imperfect patchwork as long as
not all its branches are cultivated with equal devotion.

We owe the first insights into the intensity of terrestrial magnetism to
Mr. \textsc{von Humboldt}, who on all his journeys directed principal attention
to it, and has supplied a very great number of observations,
from which the gradual decrease of this intensity, from the magnetic
equator of the earth toward the magnetic poles, has resulted. Very
\clearpage
\SourceLeaf{300}
\GaussVSourceFolio{294}{L}{NOTICES.}
\noindent
many observers have since followed in the footsteps of that great natural scientist,
and a treasure of observations from almost all parts of the
earth's surface which scientific travelers have reached in most recent times
is available, on which the highly deserving promoter of the knowledge of terrestrial magnetism
\textsc{Hansteen} has already been able to base the attempt at a general
isodynamic map.

The method applied in all these observations consists in this, that
at the places for which one wishes to compare the intensity of terrestrial magnetism with one another,
one lets one and the same magnetic needle perform oscillations,
and measures their duration with precision. This duration, other
circumstances being equal, does depend on the size of the arc of oscillation, yet in such a way that,
however small the arc becomes, it only comes ever nearer to a definite limit,
which one simply calls the period of oscillation, and to which the actually
observed one can easily be reduced by means of the knowledge of the arc
of oscillation. The intensity of terrestrial magnetism is thus inversely proportional to the square of the
period of oscillation of one and the same needle, or directly proportional to the square of the
number of oscillations in a given time, and the
result refers to the whole force, or to the horizontal part
of it, according as one has made the needle, in the plane of the magnetic meridian,
about a horizontal axis, or in a horizontal plane about a vertical axis,
oscillate.

Obviously the admissibility of this procedure depends entirely on the assumption
of the unchanged magnetic state of the needle used.
If a suitably magnetized and carefully preserved needle of well
hardened steel is used for these experiments, and these themselves do not
span too long a period of time, the danger of a significant
change in the state of the needle itself will indeed not be very great, and one
can be all the more reassured about it if, after returning to
the first place, one finds the same period of oscillation there again: yet even
experience teaches that one may not easily count on such an outcome,
and, strictly speaking, even that reassurance contains a logical
circle. In fact it has long been known that both the declination and the
inclination at a given place are by no means invariable; both
undergo in the course of time very great progressive changes, as well as, besides these, according to
the times of day and seasons of the year
\clearpage
\SourceLeaf{301}
\GaussVSourceFolio{295}{R}{INTENSITAS VIS MAGNETICAE TERRESTRIS AD MENSURAM ABSOLUTAM REVOCATA.}
\noindent
periodic changes very noticeable for finer observations; it cannot
therefore be doubted that the third element too, the intensity,
will be subject to similar changes; indeed, the periodic changes
at different times of day can be definitely demonstrated in finer observations.
Hence, even if one finds again at the same place, after a longer time, the same
time of oscillation, one still has no guarantee whatever
that this is not to be ascribed to a chance compensation of the changes which
the intensity of terrestrial magnetism at this place and the magnetic state
of the needle itself have meanwhile undergone. Even if one
grants that through this circumstance the reliability of the comparative method,
insofar as only moderate intervals occur, is only somewhat diminished, not
entirely annulled, it is nevertheless clear that this method loses all usefulness
when the question is what change the intensity of
terrestrial magnetism at a given place undergoes during a very long period,
and that this question, which is yet of the highest scientific
interest, remains entirely unanswered unless in place
of that merely comparative method one can put another which reduces the
intensity of terrestrial magnetism to quite definite, independently fixed units,
which can be reestablished at any time with the greatest precision and are entirely independent of the individuality
of the needles employed.

It is not difficult to state the theoretical principles on which such an
independent method must rest. The period of oscillation of a
given needle depends on three quantities: the intensity of terrestrial magnetism,
the static moment of the free magnetism in the needle, and the moment
of inertia of the needle: the latter can easily be ascertained by suitable methods,
and so from the observed period of oscillation there results
not the magnitude of the intensity of terrestrial magnetism, but the product of this
quantity and the static moment of the free magnetism of the needle. But it
is impossible to separate these two factors from each other unless
observations of an entirely different kind are added, which involve a different
combination of them: this purpose we attain if we
call in a second needle and subject it both to the action of terrestrial magnetism
and to that of the first needle, in order to determine the ratio of these
forces. These two actions do depend in part on the
magnetic state of the
\clearpage
\SourceLeaf{302}
\GaussVSourceFolio{296}{L}{NOTICES.}
\noindent
second needle, but a suitable arrangement of the experiments gives
us the possibility of eliminating this, since the \textit{ratio}
of the two actions becomes the more dependent on it the greater the distance
of the two needles from each other is taken. Obviously, however, in doing so
the position of the magnetic axes of the two needles and of the straight lines joining their
centers with respect to the magnetic meridian,
and the magnetic state of the first needle, must also be taken into account,
and all this cannot be subjected to calculation without
knowing the law of the force which two elements of free magnetism
exert on each other, i.e. with which, according as they are of the same name or
of opposite name, they repel or attract each other. Already
\textsc{Tobias Mayer} had put forward the conjecture that this law
is the same as that of universal gravitation, i.e. that that force
is in the inverse ratio of the square of the distance; \textsc{Coulomb}
and \textsc{Hansteen} have sought to confirm this conjecture by experiments:
by the experiments contained in the present treatise
it is placed beyond all doubt. This law, however, refers only
to the elementary action; the calculation of the total action of one
magnetic body on another becomes a purely mathematical
problem as soon as the manner of distribution of the free magnetism in these
bodies is completely known, and therefore remains dependent on their accidental
individuality; but the greater the distance becomes, the
smaller becomes the influence of this individuality, and at very great
distances one can (as indeed follows of itself from that fundamental law)
set the total action, other circumstances being equal, inversely proportional to the cube
of the distance. The product of this cube and the fraction
which expresses the ratio of the action of the first needle and the action of
terrestrial magnetism on the second needle will therefore, at ever
increasing distances, approach a definite limit; a suitable
combination of observations at different, suitably chosen
distances will, treated mathematically, make known the limit
from which the \textit{ratio} of those two quantities can
be derived whose product from the observed times of oscillation
had been deduced: the combination of the two results then obviously gives
these two quantities themselves.

The experiments for comparing the effects of terrestrial magnetism and of the
first needle on the second, which is to be suspended by a thread, can be
\clearpage
\SourceLeaf{303}
\GaussVSourceFolio{297}{R}{THE INTENSITY OF THE EARTH'S MAGNETIC FORCE REDUCED TO ABSOLUTE MEASURE.}
\GaussVSourceGathering{38}
\noindent
arranged in two ways, since the latter can be observed either in the state of
motion or in that of rest. The former is done most
advantageously by laying the first needle in the magnetic meridian
of the second, whereby the duration of an oscillation of the latter becomes either
greater or smaller, according as like or unlike
poles are turned toward each other: the comparison of the period of oscillation
thus altered with that determined by terrestrial magnetism alone,
or better, the comparison of a lengthened one with a shortened one
(for opposite positions of the first needle) then leads easily to the
ratio sought. The second way consists in laying the first
needle so that its action on the second makes an angle with the
terrestrial meridian; the angle of deflection from the meridian, in the state
of equilibrium, then likewise leads to knowledge of the required
ratio, and here too it is more advantageous to compare two opposite
deflections, for opposite positions of the first needle, with
each other. The most advantageous position of this needle is on a straight line drawn
through the middle of the second, perpendicular to the magnetic meridian.
Moreover, the first way agrees essentially with
the one which was proposed some years ago by \textsc{Poisson};
but the attempts of some physicists made known so far
to put it into application have either failed entirely,
or can at most be regarded as imperfect approximations.

The author has applied both ways many times, and has found that
for several reasons the second is by far preferable to the first.

The real difficulty lies in this, that into the observed
actions, besides the limiting value, other parts also enter
which depend on the individuality of the needles. That action is represented by
a series that proceeds according to the negative powers of the distance,
beginning with the third, but where the following terms make themselves
the more noticeable, the smaller the distance is. One should therefore
eliminate these following terms from several observations; but with
some acquaintance with the theory of elimination one easily convinces oneself
that the unavoidable errors of observation become the more dangerous to the reliability
of the result, the more coefficients are
to be eliminated, so that their number need only be very moderate
in order, for that reason, to render the results of calculation entirely
\clearpage
\SourceLeaf{304}
\GaussVSourceFolio{298}{L}{NOTICES.}
\noindent
useless. One is therefore to expect no precision in the results,
unless one uses such great distances that the series converges very
rapidly, and a couple of its terms suffice. But then
the effects themselves are again very small, hence, with the means of observation
hitherto in use, not to be determined with sharpness, and thus is easily explained
the failure of the experiments hitherto made.

However easily, then, the methods of reducing the intensity of terrestrial magnetism
to absolute units present themselves in theory, just so
precarious is their application, as long as the magnetic observations are not given
a much greater sharpness than they have possessed hitherto.
The author has thereby been induced to carry out several ideas, aimed at the improvement
of the means of observation and conceived already many years ago,
in the sure expectation that the
magnetic observations can be brought to almost, if not quite, as
great a sharpness as the finest astronomical ones.
The outcome has not disappointed this expectation, and two pieces of apparatus set up in the
observatory, which have served for the experiments partly recorded in the present
treatise, leave nothing to be
desired except a suitable room completely protected against the influence of nearby
iron and drafts of air.

This is not the place for a complete description of this
apparatus and its performance: we believe, however, that we render natural scientists
a service by communicating the most essential points.

The needles usually used by the author (if one may still call prismatic
bars of such thickness needles) are almost a foot
long, and have a weight of almost one pound. The suspension
is by an untwisted silk thread $2\tfrac12$ feet long, which,
composed of 32 single threads, carries even double the weight
safely; the upper end of the thread is rotatable, and the rotation
is measured on a graduated circle. The needle carries at its
south or north end (according as the locality makes the one or
the other more convenient) a plane mirror, whose plane can be set perpendicular to the
magnetic axis of the needle by two correction screws, as exactly
as one wishes, although it is unnecessary
to apply very anxious care to this, since whatever is
lacking in it one can measure most sharply by the observations themselves,
and take into account as collimation
\clearpage
\SourceLeaf{305}
\GaussVSourceFolio{299}{R}{THE INTENSITY OF THE EARTH'S MAGNETIC FORCE REDUCED TO ABSOLUTE MEASURE.}
\GaussVSourceGathering{38*}
\noindent
error.
The needle thus hanging freely is in a wooden
cylindrical box which, besides the small opening in the lid,
through which the thread passes, has a larger one at the side,
which is only a little higher and wider than the mirror mentioned.

Opposite the mirror a theodolite is set up; its vertical axis
and the suspension thread are in the same magnetic meridian,
and about 16 Paris feet apart. The optical axis of the
telescope on the theodolite is somewhat higher than the needle, and in the
vertical plane of the magnetic meridian is inclined downward so that it
is directed toward the middle of the mirror on the needle.

To the stand of the theodolite is fastened a horizontal scale 4 feet long, divided
into single millimeters, which makes a right angle with the magnetic meridian;
that point of the scale which lies in one vertical plane with the
optical axis of the telescope, and which for brevity's sake may here
be called the zero point, is marked by a fine gold thread hanging down from the middle of the
objective and loaded with a weight;
the scale is at such a height that the image of a
part of it in the mirror appears through the telescope, whose eyepiece
is set for distinct vision at the distance of this image.
On the opposite side from the needle, in the same
vertical plane and at a distance from the telescope equal to that of
that image, a mark is fixed, which serves to allow one to test at any
moment that the position of the theodolite is undisturbed.

It is now readily evident that if the above conditions are exactly fulfilled,
the image of the zero point of the scale must appear exactly on the optical axis of the
telescope, and that, insofar as at the place of the
theodolite an object of known azimuth is visible, one
can with the help of this instrument immediately obtain the absolute magnetic
declination. If, on the other hand, those conditions are not entirely met,
then, generally speaking, not the image of the zero point, but
that of another point of the scale will appear on the optical axis,
and if the horizontal distance of the scale from the mirror has been exactly
measured, the amount in scale divisions can easily be reduced to the
corresponding angle, and the result obtained above
corrected. The amount of the collimation error of the
mirror can be ascertained with the greatest sharpness and ease by reversing
the needle in its holder (so that the upper side becomes the
\clearpage
\SourceLeaf{306}
\GaussVSourceFolio{300}{L}{NOTICES.}
\noindent
lower one). With the apparatus that has been set up,
one scale division amounts to nearly 22 seconds, and an eye only somewhat practiced
still easily divides such an interval into 10 parts.

With these arrangements one thus determines the direction of the needle
and its changes most sharply. One need not at all
always wait until it has come to rest, since the two
elongations to the right and left can be observed with the utmost
sharpness, and their combination, properly treated, gives the corresponding
point of rest with the same sharpness. In the morning hours, when
the daily variation is fastest, one can follow it almost
from one minute of time to the next.

No less great is the gain from this arrangement for the
observation of the period of oscillation. The passage of the vertical thread
in the telescope across a definite point of the scale (properly speaking it is
the reverse) can, even if the whole excursion amounts to only a few
minutes, be observed with such sharpness that, with
due attention, one never remains uncertain by as much as a whole tenth of a
second of time. The considerable duration of an oscillation
(for the most strongly magnetized needles about 14 seconds) and
the great slowness with which the arc of oscillation decreases
afford in this further most valuable advantages. One need
only have observed a couple of oscillations to know the duration of one
oscillation already so sharply that one may then leave the needle to
itself, and yet, if one returns after one or even
several hours, one is not at all uncertain about the number of oscillations
which the needle has made in the interval.
One can begin with such small oscillations (about
as large as those at which one otherwise usually stops),
that the reduction (which is, moreover, extremely easy to compute) to
infinitely small oscillations becomes almost imperceptible, and yet
after 6 and more hours the oscillations are still large
enough for the transits to be observed with all necessary sharpness.

If anomalies still appear at times in the observations, which
however are always so small that with the earlier arrangements
they would not have been recognizable at all, these are to be attributed solely
to the draft of air, which in the present room cannot always be \textit{entirely}
avoided. They would almost entirely disappear if the
opening of the case were closed with a plane glass,
\clearpage
\SourceLeaf{307}
\GaussVSourceFolio{301}{R}{INTENSITAS VIS MAGNETICAE TERRESTRIS AD MENSURAM ABSOLUTAM REVOCATA.}
\noindent
which, however, would have to be of very great perfection. The
author has so far not had such a glass at his disposal, and in any case
it would always be accompanied by an unpleasant loss of light.

To the advantages of these arrangements noted so far one can
add the further one that the observer always remains at a great
distance from the needle, whereas with the
earlier procedures he must come very near to it, and thus, even if
it is entirely enclosed in a glass case, runs the risk, through his own
warmth, through the warmth of a lamp for illumination, or through iron
or even brass which he perhaps carries on his person, of
acting disturbingly upon the needle.

The advantage offered by strong heavy needles, which the
author uses exclusively, is so evident
that one must find it incomprehensible that for most
magnetic observations, in particular for the period of oscillation,
only extremely small needles have hitherto always been used. It would
rather be advantageous to exceed by far the dimensions
the author has employed so far, which has also already been
confirmed by a needle of more than two pounds in weight used on trial.
The author is convinced that with the use
of needles of four or six pounds, where small motions of the air
will no longer have any noticeable influence, magnetic
observations can attain a sharpness which is in no way inferior to that of the finest
astronomical observations. Admittedly
one must then use much stronger suspension threads, whose
torsion will exert a greater reaction; but this is by no means
whatsoever a reason against it, since, for fine results, the torsional force
of the thread may never be ignored anyway, but rather, which
presents no difficulty at all, must always be taken exactly into
account in the calculation.

The apparatus described serve, besides the main purpose, also
another, which, although it is not in direct
connection with the former, may nevertheless be mentioned here in a few
words. They are namely the sharpest and most convenient galvanometers,
both for the strongest and for the weakest forces of a
galvanic current, and there will be no difficulty at all in
reducing these measurements, too, to \textit{absolute} measures.
To measure the strongest forces, one need only simply lead the conducting wire
at a considerable distance (at least several feet) below
or above the
\clearpage
\SourceLeaf{308}
\GaussVSourceFolio{302}{L}{NOTICES.}
\noindent
needle in the magnetic meridian; for very weak
forces one combines with it a multiplier, which is wound around the case containing the
needle. The author has made some
experiments with a multiplier of 68 turns of wire, which give a
wire length of 300 feet: here no large
pairs of plates are needed; a pair of small buttons, indeed even the mere ends
of wires of different metals dipped into acidulated water,
produce a current which becomes visible in a motion of the
scale image by many hundreds of scale divisions;
when a pair of plates of very moderate size is used,
on the other hand, at the moment the circuit is closed the whole
scale image flies swift as an arrow through the field of view of the telescope.
One easily sees how by these means the measurements
of galvanic currents can be made with a sharpness and convenience
from which the previous laborious methods by means of
observed times of oscillation remain far removed; here one can,
with literal truth, trace the gradual, and as is well known initially
rapid, decrease of the strength of a current from second to
second. If, further, one wishes to use instead of a simple needle a double
(astatic) one, then no electromagnetic force will be too
small to be measured still with the utmost
sharpness. Thus there opens up here to the natural scientist a wide,
rich field for the most interesting investigations.

As for the actual main content of the treatise, namely
the development of the mathematical theory; various procedures peculiar to the
author, e.g. for determining
the moment of inertia of the oscillating needle, independently of
the assumption of a regular shape; the experiments
for establishing the fundamental law for magnetic actions mentioned above
that were carried out; finally the experiments for determining the
value of the intensity of terrestrial magnetism at this place: for all this
we must therefore refer to the treatise itself. We will only
state the final results here in summary.

Already before setting up the apparatus described, the
author had made a great number of experiments with needles of the
most diverse dimensions, down to a weight of
half a loth, whose results indeed all
come fairly close to the later ones, but, since they rest on much
more imperfect aids, and because it is in general
impossible
\clearpage
\SourceLeaf{309}
\GaussVSourceFolio{303}{R}{INTENSITAS VIS MAGNETICAE TERRESTRIS AD MENSURAM ABSOLUTAM REVOCATA.}
\noindent
to obtain great sharpness with smaller needles, no longer
deserve to be preserved. On the other hand, all the results obtained so far
with the help of the apparatus described
for the intensity of the horizontal part of terrestrial magnetism
may find a place here.
\begin{center}
\begin{tabular}{c|l|l}
I    & May 21       & 1.7820\\
II   & May 24       & 1.7694\\
III  & Jun. 4       & 1.7713\\
IV   & Jun. 24---28 & 1.7625\\
V    & Jul. 23, 24  & 1.7826\\
VI   & Jul. 25, 26  & 1.7845\\
VII  & Sept. 9      & 1.7764\\
VIII & Sept. 18     & 1.7821\\
IX   & Sept. 27     & 1.7965\\
X    & Octob. 15    & 1.7860
\end{tabular}
\end{center}

The units underlying this are the millimeter, the milligram and the
second of time: \textit{how}, however, the measure of that intensity
is determined by these units cannot be developed
here: moreover, the numbers remain the same if the unit of space
and the unit of weight (properly the unit of mass) are changed in the same
ratio. These experiments differ
partly by the lesser or greater care observed in them,
partly by the needles used, partly by the places
to which they refer.

Experiments VII. VIII. IX were carried out in every respect as carefully
as the apparatus in its present form only
permits; in particular the distances occurring in them were also
measured with microscopic sharpness. In experiments IV. V. VI. X
some operations were carried out with somewhat less care,
and the first three experiments are in this respect still
further behind.

For the first eight experiments, needles were used that were indeed different, but
not very unequal in size and weight (weight between
400 and 440 grams); the main needle in experiment X weighs
1062 grams; experiment IX, on the other hand, was made with a much
smaller needle (weight 55 grams), merely to see
what accuracy, with observance of every other
\clearpage
\SourceLeaf{310}
\GaussVSourceFolio{304}{L}{NOTICES.}
\noindent
precaution, can be attained with so small a needle:
the reliability of the result from this experiment
is accordingly to be ranked far below that of the others.

Experiments VII\kern.1em.\kern.1em.\kern.1em.\kern.1em X were
made at one and the same place in the observatory,
the earlier ones, on the other hand, at other places, partly in the observatory,
partly in the author's living rooms. From none of these
experiments, therefore, could a strictly pure result be obtained,
since the iron present in buildings, and especially in the observatory itself,
having itself become magnetic through terrestrial magnetism,
reacts on the needle and mixes its influence with that
of terrestrial magnetism. The places, moreover, were always
chosen so that neither fixed nor movable masses of iron were
in the \textit{vicinity}: but the more distant ones, too, have certainly not
remained without influence. Nevertheless one may
presume, from mere inspection of the various results,
that the modification of terrestrial magnetism arising from external influence
at none of these places exceeds the hundredth part
of the whole. A strictly pure result, appropriate to the sharpness
which the method in itself admits,
will however be obtainable only in a room of its own, where all iron
has been entirely removed.

To obtain the intensity of the \textit{whole} force of terrestrial magnetism,
the numbers found must still be multiplied by the
secant of the inclination. The author
intends to treat this element, too, in future by
methods of his own: meanwhile, on 23 June, with
the inclinatorium of the physical cabinet he found $68^0\,22'\,52''$,
a result which, however, since the observation was
made in the observatory, hence not free from external influence,
may easily, on that account, by several minutes
have been altered.
\begin{center}
\rule{.25\linewidth}{.4pt}
\end{center}
%
\clearpage
\SourceLeaf{311}
\GaussVSourceUnnumbered
\GaussVSourceGathering{39}
\pdfbookmark[1]{Göttingische gelehrte Anzeigen. 1840 March 26.}{en-anzeigen-1840-maerz-26}
\begin{center}
\rule{.70\linewidth}{.4pt}\\[.7\baselineskip]
Göttingische gelehrte Anzeigen. 1840 March 26.\\[.7\baselineskip]
\rule{.70\linewidth}{.4pt}
\end{center}

On 9 March a lecture was presented to the Royal Society of Sciences by court councilor
\textsc{Gauss} with the title:
\begin{center}
\textit{Allgemeine Lehrsätze in Beziehung auf die im verkehrten Verhältnisse des Quadrats
der Entfernung wirkenden Anziehungs- und Abstossungskräfte,}
\end{center}
\noindent
whose subject shall be described more closely here, as far as the purpose of these pages
permits.

If, to explain magnetic phenomena, one assumes two magnetic
fluids, whose like-named parts repel one another, and whose
unlike-named parts attract one another, then the magnetized state of a body consists
in the \textit{separation} of the fluids contained in it. Following the first impression
of sensory appearance, one is inclined to imagine this separation in a magnetic bar
as if one end contained only the northern fluid, the other
the southern: but more exact consideration soon shows the inadmissibility
of such a mode of conception, and the necessity of assuming the separation only in the
smallest parts, immeasurable for us, of the carrier of the fluids (steel or
iron), so that every \textit{measurable} part of the carrier after the separation
as before it always contains an equal quantity of both fluids. But if
now, in writings on physics, on one
\clearpage
\SourceLeaf{312}
\GaussVSourceFolio{306}{L}{NOTICES.}
\noindent
page the correct mode of conception is taught, and yet on the following one there is again talk
of the free northern magnetism that is supposed to be located in one end of the magnetic bar,
and of the southern that is supposed to be located in the other,
then such wavering language seems to confuse the concepts and
to renounce scientific precision. Light can be brought into this obscurity only
by a theorem which is announced in the \textit{Intensitas vis magneticae
terrestris} Art. 2, and which consists in this, that in place of any
distribution whatever of the magnetic fluids within a bounded solid
space one can substitute an ideal distribution on the surface
of this space, with the result that this ideal distribution exerts at every
point of the exterior space exactly the same effect as that
actual one. Also in the \textit{Allgemeinen Theorie des Erdmagnetismus} (in the third
annual volume, published by the author jointly with Mr. Prof. \textsc{Weber}, of the
\textit{Resultate des magnetischen Vereins}) the author has referred to this
theorem, remarking that, although it is impossible to investigate the actual
distribution of magnetism in the interior of the earth,
the equivalent ideal distribution on the earth's surface lies within our reach;
a graphical representation of this ideal distribution, according to the theory mentioned,
has already been drawn and lithographed, and will be included in the magnetic
atlas which shortly, with the fourth part of the \textit{Resultate},
will appear.

Now as regards the foundation of the theorem in question,
it requires a rather complex mathematical apparatus; the
theorem itself appears as a special case of a more general one, which
in its turn forms the last link of a chain of closely connected general
theorems. The complete development of these investigations is the
subject of the present treatise. It is, however, not intended
that the intermediate propositions should be regarded merely as means to the stated end;
rather, as general investigations on the forces acting in the
inverse ratio of the square of the distance (of which
the magnetic ones are only a single case), they lay claim to an independent interest
of their own: but to go more closely into details here would require a greater
fullness than the space of these pages permits. Only a couple
of the theorems which can be made intelligible without much preparation, and which
\clearpage
\SourceLeaf{313}
\GaussVSourceFolio{307}{R}{GENERAL THEOREMS RELATING TO THOSE IN THE INVERSE RATIO ETC.}
\GaussVSourceGathering{39*}
\noindent
stand in some contact with investigations of other mathematicians, may be mentioned here
as samples.

I. A surface of equilibrium with respect to masses which exert attractive or
repulsive forces is, as is well known, the name for every surface at all of whose
points the resultant of the forces is either normal to the surface, or
itself vanishes. Now one of the theorems is the following: If a closed
surface is a surface of equilibrium for the attractive or repulsive forces
of masses which are all located in the exterior space, then
the resultant of the forces both at every point of that surface and also at
every point of the whole interior space is necessarily \(=0\).

\textsc{Poisson} remarks in his famous memoir on the distribution of
electricity on the surface of conducting bodies that, for the maintenance of a
permanent electric state of an electrified conducting body, it is not
sufficient that the inner bounding surface of the free electricity located on the surface of the
conductor be a surface of equilibrium, but that it is
moreover required that this electricity also exert at no point of the interior
space attraction or repulsion.

The theorem mentioned above proves, on the contrary, that the first
condition alone does indeed suffice, inasmuch as it already comprises the second as a necessary consequence
within itself.

II. A second theorem relates to the other case, where the attracting
or repelling masses are located within the space bounded by a closed
surface. Here, at every point of the surface,
if it is a surface of equilibrium, the resulting force will be directed toward one and the same side,
even if attracting and repelling masses are present at the same
time; namely, according as the aggregate of the former or that of the latter is the
greater, the resultant will at all points be directed inward or outward:
but if the aggregate of the attracting masses is equal to that of the repelling
ones, then, if there exists at all a closed and enclosing
surface of equilibrium, the resultant of the forces at every point of it,
and at the same time in the whole infinite exterior space, will be \(=0\).

III. In the treatise a rigorous proof is given, not merely of the fact
that on every given closed surface a given total mass can be
conceived as distributed continuously in such a way that at every
\clearpage
\SourceLeaf{314}
\GaussVSourceFolio{308}{L}{NOTICES.}
\noindent
point of the interior space the resultant of the attractive or repulsive forces
becomes \(=0\), but also that this is always possible \textit{in only one single way}.
Precisely the opposite of this theorem had recently been asserted by a skilled
geometer, in a communication made to the Paris Academy of Sciences
(\textit{Comptes rendus} 1839. Nr. 6).
\begin{center}\rule{.26\linewidth}{.4pt}\end{center}
%
\clearpage
\SourceLeaf{315}
\GaussVSourceUnnumbered
\pdfbookmark[1]{Göttingische gelehrte Anzeigen. 1841 January 18.}{en-anzeigen-1841-januar-18}
\begin{center}
\rule{.70\linewidth}{.4pt}\\[.7\baselineskip]
Göttingische gelehrte Anzeigen. 1841 January 18.\\[.7\baselineskip]
\rule{.70\linewidth}{.4pt}
\end{center}

On 10 December of last year there was presented to the Royal Society by court councilor \textsc{Gauss}
a lecture with the heading:
\begin{center}\textit{Dioptrische Untersuchungen}\end{center}
\noindent
of which a brief report is to be given here.

The consideration of the path that, through any number of lens glasses arranged on a
common axis, is taken by such rays of light as
are very little inclined to the axis, and of the phenomena depending on it,
offers many results remarkable for their generality and elegance,
with the search for which several of the foremost mathematicians have occupied
themselves. The theorem found by \textsc{Cotes} was received in its time with a kind
of admiration, and one has even (although
perhaps only through a misunderstanding of the relevant passage in \textsc{Smith}’s
Optics) referred to it the well-known honoring tribute with which \textsc{Newton}
lamented the early death of that brilliant geometer. \textsc{Euler}’s works embraced all
parts of dioptrics. Quite especially, however, there belongs here the beautiful
and concise treatment of the subject in question by \textsc{Lagrange}
in the memoirs of the Berlin Academy of Sciences of 1778,
to which valuable additions were later made, partly by himself, partly by \textsc{Piola}
and \textsc{Möbius}. After such works the harvest
in this field could seem
\clearpage
\SourceLeaf{316}
\GaussVSourceFolio{310}{L}{NOTICES.}
\noindent
complete: nevertheless several things still remain to be desired. All
those theorems rest on the assumption that the thickness of the lenses
is regarded as infinitely small, an assumption to which one is so
accustomed that it is mostly not even mentioned at all, as being self-evident,
but with which, in the application to actual cases, those
theorems remain only approximations, sometimes only crude approximations. This
almost general neglect of the thickness of the lenses extends in part
even to the first definitions of dioptrics, in which the mathematical
sense is unpleasantly affected by a wavering
indeterminacy. When the focal length of a lens is spoken of without closer specification,
one does not yet know whether the distance of the focus from the
nearest surface of the lens, or from its so-called optical center,
or from the point lying in the middle between the two surfaces,
or whether the quantity, again different from all these determinations, is
meant which, in the comparison of the apparent magnitude of an infinitely
distant object with its image, must be taken as the basis.

It is indeed not to be denied that in very many cases the neglect
of the thickness of the lenses may be admissible, or useful, or even necessary,
where either nothing depends on greater exactness, or where an
exactness that also takes account of the thickness of the lenses would lead into intolerable prolixities,
or where an exact calculation is first to be prepared by preliminary approximate
estimates: but it is just as certain that the
dignity of science requires precision in its definitions, and
that one is glad to see oneself relieved of the sacrifice of exactness in all cases
where this is possible without considerable, or without any, disadvantage to the simplicity and
suppleness of the results.

Since the present treatise was to have as its main purpose to show
that the theorems indicated above can be given an extension
in which, with strict regard to the thickness of the lenses, they lose nothing at all of
their simplicity, it was necessary to return to the first fundamental doctrines of
dioptrics in a new mode of presentation. To follow this, and the
whole content of the treatise, step by step cannot be
the place here, and would be all the more superfluous since the treatise itself is already
printed. We therefore confine ourselves here to the attempt to make
\clearpage
\SourceLeaf{317}
\GaussVSourceFolio{311}{R}{DIOPTRIC INVESTIGATIONS.}
\noindent
clear how the case of a system of lenses of finite thickness is reduced to the
case of a system of infinitely thin lenses.

In the path of every ray of light that passes through a glass lens without
coinciding with its axis, three parts are to be distinguished: the first, before
the entry into the glass lens; the second, within it; the third, after
the exit. In every system of rays of light which, parallel among themselves,
or diverging from one point, or converging toward one point,
fall on a glass lens, there is one of whose path the third part becomes
parallel to the first: such a ray is called a principal ray. All
principal rays have the remarkable property that the second part of their
path, if necessary prolonged in a straight line forward or backward, meets the axis of the
lens in one and the same point: this point some writers
on dioptrics have called the optical center of the lens. It lies
inside the lens when it is convex-convex or concave-concave; in the
curved surface when it is plano-convex or plano-concave; outside, and
indeed always on the side of the stronger curvature, when the lens is convex-concave
or concave-convex. This property does indeed make the point mentioned
certainly remarkable; but since otherwise it has no practically useful applicability
at all, the bestowal of a special name upon it is a
hardly deserved distinction, which has perhaps even become harmful
in that, as it seems, it has here and there led to the error, as if
the known simple relations which hold between an object and
its image for a lens of infinitely small thickness might, for a
lens of finite thickness, without further ado, merely by means of reference to
its optical center, be carried over, or in other words, as if for a lens
of finite thickness another of infinitely small thickness at the optical
center of the former might be substituted.

Of quite another importance, on the other hand, are those two points where
the first and the third part of the path of a principal ray, if necessary prolonged forward
and backward, intersect the axis of the lens. They too have
the property of being the same for all principal rays, and deserve
to be distinguished by special names: the author calls them
the \textit{first} and the \textit{second principal point of the lens}. But at the same time they have the
important property, and one, as it seems, not noticed hitherto, that all emerging
\clearpage
\SourceLeaf{318}
\GaussVSourceFolio{312}{L}{NOTICES.}
\noindent
rays behave relative to the second principal point exactly so
as they would behave relative to the first if the incident rays
struck, instead of the actual lens, another of infinitely small thickness and of
the same focal length, located at the first principal point. As focal length
of the actual lens there counts here the distance of its focus, i.e. of the point of union
of the rays incident parallel to the axis, from the second
principal point, and it is precisely this quantity that, in the comparison of the
apparent magnitude of an infinitely distant object with the magnitude
of its image, must be taken as the basis. Hereby, therefore, the concept
of focal length receives a sharply determined character, and it may at the same time be remarked
that the focal length then remains \textit{the same}, whether the rays fall in from the
one side or from the other, except that naturally in the second case
the former first principal point takes the place of the second. One may therefore,
as long as one confines oneself to rays very little inclined to the axis
(or abstracts from the aberration due to the spherical shape), carry out all
calculations on lenses of finite thickness exactly as if
the thickness were infinitely small and the interval between the two principal points,
in one of which one imagines the ideal lens, were, as it were, annihilated.
Moreover, this interval is nearly equal to the third part of the thickness of the lens
when it is of ordinary glass, and somewhat greater (nearly \(\frac{5}{13}\) of the
thickness) when it is of flint glass.

The concepts of principal rays and principal points and their applications
can also be extended to a system of several lenses on a common
axis, whereas there can then no longer be any question at all of an optical center in the above
sense. For an achromatic objective
whose two components almost touch each other, regarded as a whole,
the distance of the two principal points from each other becomes very nearly equal to the sum
of the two respective distances in the individual lenses.

On the methods which are developed in the treatise for the determination of the focal lengths
of lens glasses in accordance with the above foundations we cannot
enlarge here. At the end of the treatise remarks are also
appended by which the peculiar advantages of which the so-called
dialytic telescopes are capable with regard to purity of color are set in their true
light.
\begin{center}\rule{.26\linewidth}{.4pt}\end{center}
%
\clearpage
\SourceLeaf{319}
\GaussVSourceUnnumbered
\GaussVSourceGathering{40}
\pdfbookmark[0]{Various Papers on Magnetism}{en-verschiedene-aufsaetze-magnetismus}\hypertarget{en-verschiedene-aufsaetze-magnetismus}{}\zlabel{en-verschiedene-aufsaetze-magnetismus}
\vspace*{.6in}
\begin{center}
{\Large VARIOUS PAPERS\par}
\vspace{.65in}
ON\par
\vspace{.65in}
{\LARGE\textls[350]{MAGNETISM.}\par}
\end{center}
\clearpage
\SourceLeaf{320}
\GaussVSourceUnnumbered
\null
%
\clearpage
\SourceLeaf{321}
\GaussVSourceUnnumbered
\GaussVSourceGathering{40*}
\pdfbookmark[1]{Terrestrial Magnetism and Magnetometer}{en-erdmagnetismus-und-magnetometer}
\begin{center}
{\large TERRESTRIAL MAGNETISM AND MAGNETOMETER.\par}
\bigskip
\rule{.70\linewidth}{.4pt}\\[.5\baselineskip]
{\small Jahrbuch für 1836, edited by \textsc{Schumacher}. Stuttgart and Tübingen 1836.}\\[.5\baselineskip]
\rule{.70\linewidth}{.4pt}
\end{center}

Two great natural forces are present on the earth everywhere and at every moment:
gravity and the terrestrial magnetic force.

We see the effects of the force of gravity meeting us at every one of our
steps. The effects of the terrestrial magnetic force do not of themselves strike
the eye, but must be sought: thousands of years passed without anyone
so much as knowing of the existence of this force. By the former force all the conditions
of physical life are pervaded; by the other they are directly touched little
or not at all.

Both forces have this in common, that they strive to produce motions in definite directions,
and that the magnitude of these motions is subject to definite
laws: but what a difference, when one considers the
manifestations of the two forces more closely!

First, with regard to the objects of the forces. Subject to gravity
are all material things, perhaps. and even then only perhaps, a few
substances excepted, which are called imponderables, and which are hypothetically
assumed because with their assumption we explain an immensity of phenomena
and without it cannot explain them: but by explaining
the natural scientist understands nothing other than the reduction to as few and
as simple fundamental laws as possible, beyond which he cannot go further, but
\clearpage
%
\SourceLeaf{322}\GaussVSourceFolio{316}{L}{TERRESTRIAL MAGNETISM AND THE MAGNETOMETER.}
\noindent must simply postulate them, but from them derives the phenomena, exhaustively and completely, as necessary.

The terrestrial magnetic force, on the other hand, exerts effects perceptible to us only on a few kinds of bodies, namely on those that can be acted upon by actual magnets, natural or artificial; thus, if we set aside the interaction between magnetism and galvanic currents discovered only in the most recent times, on magnetic or magnetizable bodies. The terrestrial magnetic force \textit{makes} soft iron magnetic without permanence; on the other hand, a body already endowed with permanent magnetism, be it a natural magnet or an artificial one of hardened steel, the terrestrial magnetic force \textit{moves} according to definite laws. Only the latter effect will be discussed here: the carriers of a permanent magnetism that are subject to this effect, best of a needle-like or elongated prismatic shape, shall, whatever size they may have, be called magnetic needles.

The direction of gravity at each place determines the straight line that we call a vertical line, and the opposition of up and down. Astronomy teaches us to determine the position of this line relative to the terrestrial equator and to an arbitrarily chosen meridian plane, and thereby supplies the mathematical foundations of geography. Our finest observations are unable to detect even the slightest change in the direction of gravity at a given place, although we know very well on theoretical grounds that this direction must be subject to incessant changes. For gravity is only the total effect of all parts of the body of the earth, somewhat modified by the centrifugal force due to the rotational motion, and by the other heavenly bodies: but the whole of this latter direct effect on gravity, and the indirect one, through the constant motions of many cubic miles of masses of water by virtue of ebb and flood, remains much too small for the measuring capacity of our finest instruments; still more, then, does the effect of other displacements of masses on the earth's surface by other natural or human forces vanish.

Quite different in this respect is the case with the direction of the terrestrial magnetic force. It too is sharply determined in itself at every place, but,
\par\clearpage
\SourceLeaf{323}\GaussVSourceFolio{317}{R}{TERRESTRIAL MAGNETISM AND THE MAGNETOMETER.}
\noindent strictly speaking, only at each instant. We refer this direction at each place to the vertical line (or, what amounts to the same thing, to the horizontal plane normal to it) and to the meridian plane. The angle that the direction of the terrestrial magnetic force makes with the horizontal plane we call the dip (inclination) of the magnetic needle; the angle between the vertical plane in which that direction lies and the meridian plane is the deviation (declination) of the needle. These two elements determine the direction of the terrestrial magnetic force completely: they differ at different places, but at one and the same place they are not constant, but subject to perpetual changes, to which we shall return later.

First, however, we must consider more closely the unequal manner \textit{in which} the two forces act according to their directions. Gravity drives a body, as soon as no obstacles stand in the way, downward in its direction, and this motion becomes ever faster as long as the body can fall freely. Gravity brings a body that can move freely only into an advancing (progressive) motion, not into a turning (rotatory) one.

With the terrestrial magnetic force it is exactly the reverse: it can impart to the bodies it sets in motion only a turning motion, never an advancing one. If, therefore, we wish to observe the effect of the terrestrial magnetic force on a body in pure form, we must first of all exclude or render impossible the progressive motions that gravity could produce. A magnetic needle that has on its lower side a conical cavity (a cap) and hangs by it on a fine point is in this case. If this point of suspension (the apex of the cap) coincides exactly with the center of gravity of the needle, the latter is entirely indifferent to gravity, and now shows itself subject to a force that strives to bring it into the direction of terrestrial magnetism. If the needle is already in this position at the outset, it remains in it: but if terrestrial magnetism finds it at the outset in another position, the latter sets it in a motion by virtue of which it approaches that position, and (because the speed of the motion increases as long as that position has not yet been reached) even goes beyond it, whereupon, however, the terrestrial magnetic force, always striving to bring the needle nearer to the normal direc-
\par\clearpage
\SourceLeaf{324}\GaussVSourceFolio{318}{L}{TERRESTRIAL MAGNETISM AND THE MAGNETOMETER.}
\noindent tion, continually diminishes the speed of the motion again until it is destroyed and goes backward. In this way the needle makes \textit{oscillations}, the larger the more the original position deviated from the normal direction, and the normal direction lies in or near the middle of the oscillations. The former would be exactly the case if external obstacles, the resistance of the air and the friction in the cap, did not gradually cripple the motion: these obstacles gradually diminish the size of the arc of oscillation, until at last the needle comes to rest in the direction of the terrestrial magnetic force.

It is customary, however, to place the apex of the cap, or the point of suspension about which the needle can move freely, not at the center of gravity of the needle but somewhat higher, whereby the phenomenon takes a somewhat different form. A conflict then arises between gravity and the terrestrial magnetic force, and the needle no longer sets itself exactly in the direction of the latter force, but as near to it as this conflict permits. Gravity strives, namely, to bring the center of gravity vertically below the point of suspension; with the needle set exactly in the direction of the terrestrial magnetic force, however, the center of gravity would obtain a somewhat higher place (unless by chance the mutual position of the two points in the needle is already the one required for that direction): nature, always administering distributive justice most strictly, therefore gives the needle, in proportion to the strength of the two forces, a mediating intermediate position, in which less or more of the exact inclination must be sacrificed, but which necessarily coincides with the magnetic meridian, i.e. the vertical plane in which the proper direction of the terrestrial magnetic force lies. As a sensible division is always to the advantage of every business, so the natural scientist too separates the determination of the declination from that of the inclination, and, where he is concerned first with the former, suspends his needle not at the center of gravity but in such a way that precisely the declination stands out best: he suspends it so that it hangs horizontally. The mariner achieves this by loading his needle on one side, when he comes into the region of a considerably changed inclination, with a light little body indifferent to magnetism, e.g. a small piece of wax. The natural scientist who, for finer purposes, suspends the needle not by a cap at all but from a
\par\clearpage
\SourceLeaf{325}\GaussVSourceFolio{319}{R}{TERRESTRIAL MAGNETISM AND THE MAGNETOMETER.}
\noindent fine thread, lays it in a stirrup tied to the lower end of the thread, in which he shifts it as far as is necessary for the above purpose, or else loads it with a light sliding weight.

The mode of action of our two natural forces thus appears essentially different: it will, however, be interesting to show how gravity can, under suitable circumstances, produce quite analogous effects. Hydrostatics teaches that a body immersed in a fluid loses as much of its weight as the weight of the displaced fluid amounts to. A body specifically heavier than water is, inside water, still driven downward along the vertical line, but only with a proportionally smaller force; a specifically lighter body, on the other hand, is driven upward, and thus stands, as it were, under the influence of a negative gravity; finally, a solid body of exactly the same specific gravity as water is driven neither downward nor upward, but maintains itself at the height at which it once finds itself at rest. If these bodies are homogeneous, then in the first two cases they also receive only progressive motions (insofar as we abstract from the resistance), and in the last case the body behaves completely indifferently in the midst of the water, as if gravity did not exist for it at all. It is otherwise, however, with a body that is composed of parts of unequal specific gravity. Let us imagine an elongated prismatic rod, one half of which is of ivory, the other of cork. The specific gravity of ivory exceeds that of water by little more than the specific gravity of cork falls short of the latter. We set aside this small inequality of the difference here, or imagine, instead of pure water, water mixed with salt to such an extent that the specific gravity of the liquid stands exactly midway between the specific gravities of the two solid parts of the rod. This rod, inside a mass of water, is now driven, since its specific gravity as a whole is the same as that of the water, neither downward nor upward, but the ivory end is driven downward, the cork end upward: the rod receives no progressive motion, but indeed a rotary one, if it was not already in a vertical position at the beginning. The same will also still hold if this rod is overlaid with a kind of wood that has the specific gravity of water, or also if in a rod of such wood a piece of ivory is inlaid at one end,
\par\clearpage
\SourceLeaf{326}\GaussVSourceFolio{320}{L}{TERRESTRIAL MAGNETISM AND MAGNETOMETER.}
\noindent and at the other an equally large piece of cork. We thus have here the complete counterpart of the mode of action of the terrestrial magnetic force, except that the place of the direction peculiar to the latter is now taken by the vertical line, and we are thereby led to a mode of representation that serves to explain the action of the terrestrial magnetic force on the magnetic needle. We namely assume two substances on which this force acts directly in a manner similar to that in which gravity acts on all ponderable bodies, in that it strives to move them in One determinate straight line indeed, but in opposite directions. These two substances we must suppose firmly bound to the magnetic needle (because otherwise the terrestrial magnetic force would move only the substances \textit{in} the needle, not the needle itself); the one at one end, the other at the other, and the quantity of the one substance must in every needle be exactly equal to the quantity of the other (because otherwise a progressive motion would also have to result). These substances are called magnetic \textit{fluids}, in order to denote their easy mobility in soft iron, which is not suited to permanent magnetization, and they are distinguished by the additions northern and southern fluid, since that end of the needle which carries the former (the north pole) points, at most places on the earth, toward the north side. The northern fluid is customarily also called the positive, the southern the negative. Steel is here merely the carrier of these fluids, as in the preceding comparison the surrounding wood was the carrier of the ivory and cork, and the terrestrial magnetic force acts on the former only indirectly.

This mode of representation, however, still requires a modification. Our ivory-cork rod would obviously still present the same phenomenon (albeit in lesser strength) if, instead of containing One piece of ivory and One equally large piece of cork, it were composed of several, even very many, pairs, provided that these pairs lie in proper order. Under our first supposition the rod would lose its property if it were cut through in the middle; under the other, on the other hand, the property remains after every cutting in which no pair belonging together is separated.

Experience shows that when a magnetic bar is broken through in the middle, or at any other place, both pieces immediately show themselves again to be magnets, which receive from the terrestrial magnetic force only a rotary, never
\par\clearpage
\SourceLeaf{327}\GaussVSourceFolio{321}{R}{TERRESTRIAL MAGNETISM AND MAGNETOMETER.}
\noindent a progressive motion. We are therefore compelled to assume that in the magnetic needle the magnetic fluids are indeed separated, but not in such a way that the one fluid is at the one end, the other at the other end, but rather in such a way that we must regard the needle as an aggregate of countless steel particles, immeasurably small for us, each of which contains just as much northern as southern fluid in the separated state.

We have so far considered the magnet only with respect to that action which the terrestrial magnetic force exerts on it, because this primarily constitutes the subject of the present essay: much longer known was that action which two magnets exert on each other, and which consists in a mutual attraction of the unlike poles and a repulsion of the like ones. Depending on the circumstances, rotary and progressive motions can thereby be excited. To explain these phenomena nothing more is needed than to assume further that the magnetic fluids act on one another, the like ones repelling, the unlike ones attracting, and we now know from exact experiments that the strength of this repulsion or attraction between two particles of such fluids stands in the inverse ratio of the square of the distance, just as does the general mutual attraction of all ponderable bodies.

Finally, we mention only briefly (since it does not belong directly to our present purpose) the action of magnets on unmagnetized steel and soft iron, which action, as is well known, consists in an attraction. It is a consequence of the behavior of the magnetic fluids just stated, which must be regarded as already present in all steel and iron, and which undergo a separation on the approach of a magnet, so that those bodies thereby themselves become magnetic. Only, soft iron is not by itself capable of permanently maintaining the separation of the magnetic fluids in its interior. A piece of soft iron, hanging by one end from a magnet (or even merely brought near to it), behaves for that time itself like a magnet, but after separation or removal from the latter loses this property again almost entirely within a few moments, whereas a piece of hardened but not yet magnetized steel (in which the separation of the magnetic fluids takes place with more difficulty, but, once it has occurred, is much more lasting) is partly in general attracted more weakly by a magnet than soft iron, partly
\par\GaussVSourceGathering{41}
\par\clearpage
\SourceLeaf{328}\GaussVSourceFolio{322}{L}{TERRESTRIAL MAGNETISM AND MAGNETOMETER.}
\noindent also retains for a longer time, even after the separation, the degree of magnetism which it received in that connection.

We return to the terrestrial magnetic force, the knowledge of which first becomes complete when, besides its direction, one can also state its strength (intensity). To measure this, one has proceeded in the following way.

We have seen above under which circumstances a suspended magnetic needle is set into oscillations: let us now consider more closely on which circumstances \textit{the duration} of an oscillation depends.

First, this duration, all else being equal, depends on the size of the arc of oscillation; the former is the smaller, the smaller the latter is, yet in such a way that with ever decreasing arcs the duration only approaches ever more closely a limiting value, without being able to reach it with mathematical exactness. The ratio of the period of oscillation for each size of the arc of oscillation to the limiting value can be calculated by known formulas. For a needle, e.g., which describes an arc of oscillation of 180 degrees in 23.6068 seconds, the limiting value of the period of oscillation is 20 seconds, and the following overview gives an idea of the successive approach to it for ever smaller arcs:

\begin{center}
\GaussNewcommand{\GaussVSourceOscillationRow}[4]{%
  \makebox[2em][r]{#1}\hspace{.4em}\makebox[2.9em][c]{#2}&%
  \makebox[3.6em][l]{#3}\hspace{.4em}\makebox[4.7em][c]{#4}%
}
\begin{tabular}{@{}r@{\hspace{1.2em}}|@{\hspace{1.1em}}l@{}}
\textit{Arc of oscillation.}&\textit{Period of oscillation.}\\
\GaussVSourceOscillationRow{180}{degrees.}{23.6068}{seconds.}\\
\GaussVSourceOscillationRow{120}{„}{21.4636}{„}\\
\GaussVSourceOscillationRow{60}{„}{20.3482}{„}\\
\GaussVSourceOscillationRow{30}{„}{20.0860}{„}\\
\GaussVSourceOscillationRow{20}{„}{20.0381}{„}\\
\GaussVSourceOscillationRow{10}{„}{20.0095}{„}\\
\GaussVSourceOscillationRow{8}{„}{20.0061}{„}\\
\GaussVSourceOscillationRow{6}{„}{20.0034}{„}\\
\GaussVSourceOscillationRow{4}{„}{20.0015}{„}\\
\GaussVSourceOscillationRow{2}{„}{20.0004}{„}\\
\GaussVSourceOscillationRow{1}{„}{20.0001}{„}\\
\end{tabular}
\end{center}

One sees from this that for arcs of oscillation of moderate size the difference of a period of oscillation from the limiting value is scarcely noticeable.
\par\clearpage
\SourceLeaf{329}\GaussVSourceFolio{323}{R}{TERRESTRIAL MAGNETISM AND MAGNETOMETER.}
\noindent This limiting value is always meant whenever one speaks of the period of oscillation without qualification, and in the customary mathematical language it is designated as the period of oscillation for an infinitely small arc.

Secondly, the period of oscillation of a needle depends on the strength of its magnetization. If a needle that was at the beginning weakly magnetized is treated with more powerful means of stroking, its oscillations become faster. There is, however, for every needle a definite highest degree of magnetism that it can take on or retain, and which one may well call saturation. But it is of importance to remark here that the determination of this saturation point, according to experience, does not appear to be capable of very great sharpness. If one magnetizes one and the same needle in frequent repetitions, even with the most powerful means, after having in between partly withdrawn its magnetism again, the times of oscillation obtained each time nevertheless by no means give \textit{such} a degree of agreement as one would have to demand for standard determinations.

The third circumstance which determines the period of oscillation is the size of the needle. Of two needles of unequal size, each equally well magnetized in its own way, the larger will oscillate more slowly. Greater thickness and breadth, as long as these dimensions still remain very small compared with the length, has a smaller influence here than increased length. A large, well magnetized needle does indeed have a stronger magnetism than a smaller one; indeed, if both have similar shapes, one will be able to call them equally well magnetized in their own way only. when the ratio of the magnetism is the same as that of the size (according to volume or weight): that, nevertheless, the larger one then oscillates more slowly is a necessary consequence of the fact that the stronger magnetism has not merely to move a greater mass, but to move it through greater spaces.

Fourthly and finally, the period of oscillation depends on the strength of the terrestrial magnetic force itself. Indeed, a given needle, magnetized to a definite strength, must make faster or slower oscillations according as the terrestrial magnetic force acting on it is stronger or weaker, and thus a means presents itself for comparing the strength of this force at different places, by letting \textit{one and the same} needle oscillate there. It is known that an oscillation twice as fast corresponds to a force four times as great,
\par\GaussVSourceGathering{41\textsuperscript{*}}
\par\clearpage
\SourceLeaf{330}\GaussVSourceFolio{324}{L}{TERRESTRIAL MAGNETISM AND MAGNETOMETER.}
\noindent an oscillation three times as fast to a force nine times as great, etc., so that the square of the number of oscillations in an arbitrarily chosen time, e.g. in one minute, can be regarded as the measure of the force. Moreover, by the terrestrial magnetic force is here always to be understood that force insofar as it acts in the plane in which the oscillation takes place; hence the whole terrestrial magnetic force when the needle, suspended at its center of gravity, oscillates in the plane of the magnetic meridian, but only the horizontal part of the terrestrial magnetic force when the needle, suspended above its center of gravity, makes oscillations in a horizontal plane. Oscillations of the latter kind can be observed much more conveniently and sharply than those of the former, and for application they are just as useful, since the ratio of the whole terrestrial magnetic force to its horizontal part depends in a known way on the inclination.

In this way the intensities of the terrestrial magnetic force at many places on the earth have been compared with one another, by carrying one or more needles along on journeys, some of which had been undertaken chiefly for this purpose, and observing their period of oscillation: as the unit for the results one may take the strength of the terrestrial magnetic force at an arbitrarily chosen place.

Evidently this procedure depends entirely on the assumption that the magnetic state of the needles employed remains entirely unchanged. But there are several causes that can alter this state. First of all, temperature has a very noticeable influence on this state. At greater warmth the magnetism of a needle becomes weaker, but returns to its former strength with the earlier state of temperature, if the warmth has remained within moderate limits. \textit{This} variability one can therefore take into account by calculation and render harmless; but one must carefully guard the needle against too strong heating, because its magnetism is thereby permanently weakened. Further, one must not bring the needle into contact with other magnets or even with iron, because otherwise, after the separation, one can by no means count on finding the former magnetic state of the needle exactly again. But even with all such precaution one has no guarantee of the complete invariability of this state. Needles of weakly hardened steel lose even within a short time a
\par\clearpage
\SourceLeaf{331}\GaussVSourceFolio{325}{R}{TERRESTRIAL MAGNETISM AND MAGNETOMETER.}
\noindent considerable part of their magnetism; well hardened ones retain it better; but even with the best hardened ones one will always have to fear some change in the course of time. One might believe that this change could be recognized from the changed period of oscillation of the needle at one and the same place, and with regard to considerable changes, and changes that have occurred already after moderate intervals of time, this is indeed quite correct: but this conclusion would be entirely illusory if one wished to extend it to small changes or to very long periods of time: for just as, according to experience, the direction of the terrestrial magnetic force at a place is subject to very great changes, this will without doubt also be the case with the intensity of this force; hence if, after a number of years, one sees the needle make different oscillations at a place than before, one remains completely in the dark as to how much share in this the change of the needle had, and how much the change in the strength of terrestrial magnetism. The result of these considerations is therefore that the comparative method mentioned renders very useful services, provided one applies it only to determinations within a moderate period of time and does not let the necessary caution be lacking; that, however, the reliability and accuracy of this procedure always remain only limited, and that the so highly interesting question, to what changes the intensity of the terrestrial magnetic force at a place may be subject in the course of long periods of time, cannot be answered at all in this way.

We free ourselves from that uncertainty, and gain the means of answering this question, by putting in place of the comparative method another one, which reduces the intensity of terrestrial magnetism to an absolute measure entirely independent of the individuality of the magnetic needles used, i.e. to one which rests only on the units of space, time and weight, which are fixed in themselves and can at any time be demonstrated again with the utmost sharpness.

For a complete insight into the nature of this method a much more detailed development would be necessary than can find room here, especially when renouncing a mathematical presentation that says much in few words. Meanwhile the following account will at least make comprehensible the possibility of reducing the strength of the terrestrial magnetic force to absolute measure. Since, according to the remark already made above, it depends only on
%
\expandafter\def\csname HistoricalNoteText337\endcsname{They stand to the previous ones in the same ratio as the square root of the number that measures gravity stands to the number one.}
\par\clearpage
\SourceLeaf{332}\GaussVSourceFolio{326}{L}{TERRESTRIAL MAGNETISM AND MAGNETOMETER.}
\noindent the horizontal part of the terrestrial magnetic force is what matters, we shall for brevity always tacitly understand the former whenever the terrestrial magnetic force is spoken of without the addition \textit{total} force.

The square of the number of oscillations of a needle in a definite time, chosen at pleasure, is a measure of the strength of terrestrial magnetism that depends on the particular constitution of the needle. The particularity of the needle, however, comes into play here in two respects: first, insofar as the magnetism of which the needle is the carrier may be more or less strong; second, insofar as the needle contains more or less ponderable mass, and in a shape that is harder or easier to move. Now the separation of the second part of the particularity of the needle is not difficult. The influence of terrestrial magnetism on the magnetic fluids separated in the needle produces a turning force or a turning moment, insofar as the needle is not in the magnetic meridian; this turning moment is the greater, the more the needle deviates from the magnetic meridian, and it is greatest in the position at right angles to the meridian. This greatest turning moment is always tacitly understood when the turning moment is spoken of without qualification; it can be specified by a definite weight acting on a lever arm of definite length, hence by a number, as soon as one expresses weights and lengths by numbers according to arbitrarily chosen units. Now this turning moment is connected, in a simple way that dynamics teaches, with the period of oscillation by means of an intermediate quantity determined by the figure and weight of the needle, which is called its moment of inertia and can be calculated by known rules. If the needle is not exactly a regular body, or if while it oscillates it carries other accessories as well, then special arrangements are of course needed for ascertaining the moment of inertia, which it would be too lengthy to give here: in any case the means for this are in our power. Now if this moment of inertia is known, one can infer back from the observed period of oscillation of the needle to the turning moment that terrestrial magnetism produces by its action on the magnetic fluids in the needle. Moreover, it is quite possible to determine this turning moment also by direct experiments without an observed period of oscillation: a peculiar apparatus serving this purpose, recently set up in the Göttingen observatory, proves capable of all the
\par\clearpage
\SourceLeaf{333}\GaussVSourceFolio{327}{R}{TERRESTRIAL MAGNETISM AND MAGNETOMETER.}
\noindent precision that could be wished for; but for the present purpose it is unnecessary to dwell on it.

This turning moment, which terrestrial magnetism produces on a given needle, now offers us a new mode of measuring the strength of the terrestrial magnetic force, or, to speak more exactly, a new form of the previous mode of measurement, over which it has the advantage that the one part of the individuality of the needle is now separated off. It remains dependent on this individuality only insofar as a stronger or weaker magnetism may be developed in the needle, and as soon as we can reduce \textit{this} to an absolute measure, in which the particularity of its carrier no longer comes into question at all, the strength of terrestrial magnetism itself will also have been reduced to an absolute measure, since the number that expresses the turning moment need only be divided by the number that measures the magnetism of the needle. In fact, the measurement of terrestrial magnetism then has as its unit a force conceived as similar to it, whose action on a unit of the needle's magnetism consists in a turning moment that is measured by the pressure of the unit of weight on a lever arm of the length of the unit of space.

One might be tempted to believe that the load which a magnetic needle is able to carry could serve as a standard for the strength of the magnetism developed in it. But a closer examination shows that this means is entirely useless for our purpose. The determination of the carrying capacity is in general capable of no precision, since repeated experiments can give very different results for it: but, what is much more important, this carrying capacity stands in no necessary connection whatever with the magnitude of the development of magnetism in the needle, in the sense in which it is to be understood here, namely insofar as it determines the turning moment. In the case of the turning moment, the magnetism in all parts of the needle, on which terrestrial magnetism acts uniformly and in parallel directions, comes into consideration: in the case of the carrying capacity, on the other hand, chiefly the magnetism in the end lying nearest the load, which moreover is being momentarily modified by the mutual action of the magnetic bar and the suspended iron. For the purpose at hand only such actions of force are usable as the magnetism of all parts of the needle exerts almost uniformly
\par\clearpage
\SourceLeaf{334}\GaussVSourceFolio{328}{L}{TERRESTRIAL MAGNETISM AND MAGNETOMETER.}
\noindent and in almost parallel directions, that is, actions at a considerable distance.

A magnetic needle located at a definite place exerts its magnetic force at every point of space, with a strength and direction determined by the distance and position. Nearby this force is strong, but very unequal at different places; at great distances it is indeed weak, but then within a moderate space almost equal in strength and direction. The greater the distance, the more nearly the law of the force approaches a simple rule, which the theory states completely: here we may confine ourselves to the consideration of one case, which suffices for our purpose. In a horizontal plane let N~S be the fixed magnetic needle whose exertion of force on a second one, n~s, suspended by a thread, is in question here: both in such a mutual position as the figure sufficiently explains.
\begin{center}
\resizebox{.50\textwidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (1000,385);
\begin{pgfinterruptboundingbox}
\draw[line width=2.5bp] (52,65) -- (52,329);
\draw[line width=2.5bp] (672,195) -- (941,192);
\draw[line width=2.3bp] (670,202) .. controls (670,229) and (677,252) .. (690,264);
\draw[line width=2.3bp] (676,255) -- (690,264) -- (685,249);
\draw[line width=2.3bp] (937,182) .. controls (938,158) and (931,139) .. (918,128);
\draw[line width=2.3bp] (923,143) -- (918,128) -- (934,135);
\node[inner sep=0pt,outer sep=0pt] at (52,42) {\scalebox{4.2}{\ensuremath{\mathbf{N}}}};
\node[inner sep=0pt,outer sep=0pt] at (52,352) {\scalebox{4.2}{\ensuremath{\mathbf{S}}}};
\node[inner sep=0pt,outer sep=0pt] at (654,188) {\scalebox{4.2}{\ensuremath{\mathbf{n}}}};
\node[inner sep=0pt,outer sep=0pt] at (954,190) {\scalebox{4.2}{\ensuremath{\mathbf{s}}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}
\end{center}
The action of the first needle on the other will then consist in a tendency to turn the latter, namely in the sense indicated by the arrows, if the letters N~n denote like poles, e.~g. the north poles, and hence S~s the south poles. The turning moment is made intelligible by a number in entirely the same way as above in the case of the action of terrestrial magnetism on a freely suspended needle. The magnitude of this turning moment, however, depends on the distance and on the strength of the magnetism in \textit{both} needles, so that, e.~g., at the same distance (assumed sufficiently great) it turns out six times stronger if the one needle carried a magnetism twice as strong and the other a magnetism three times as strong. With the distance, however, the action is connected in such a way that at double the distance the action retains only the eighth part, and at triple the distance only the twenty-seventh part, of its value at the single distance, though it is to be remarked that this law is sufficiently exact only for very great distances and is not to be extended to small ones. Now since all distances, once a measure has been chosen as unit for them, are expressed by numbers, that law can also be
\par\clearpage
\SourceLeaf{335}\GaussVSourceFolio{329}{R}{TERRESTRIAL MAGNETISM AND MAGNETOMETER.}
\noindent expressed thus: the turning moment multiplied by the cube of the distance always gives the same result for very great distances, and this product may fittingly be called the turning moment \textit{reduced} to the unit of distance, without forgetting that, according to the remark just made, the turning moment actually occurring at the unit of distance may, if that unit is small, differ considerably from the reduced one. This, however, in no way prevents us from using the reduced turning moment as a standard for the magnetism of needles, and \textit{from regarding as unit the magnetism of that needle which, in the position indicated, imparts to another needle carrying an equally great magnetism a reduced turning moment equal to the pressure of the unit of weight on a lever arm of the length of the unit of distance.} In this way, then, we have gained a perfectly clear, precise concept for the measurement of the magnetic force of a magnetic needle. A needle of twice the force will then impart to an equally magnetized one a reduced turning moment $=4$ etc., and in general, as soon as one knows the number for the reduced turning moment that a needle imparts to one equal to it, one will have in the square root of that number the absolute measure of the strength of the magnetism of each of the two needles.

Thus, in order to be able to reduce the strength of terrestrial magnetism to absolute measure, it only remains to specify a procedure by which the torque that a needle imparts to an equal needle at a considerable distance and in the position shown in the figure can be determined with precision. On a superficial consideration of the circumstance, deliberately set aside in the foregoing, that it is impossible to observe this very weak action of the needle N~S on the needle n~s (which for the time being we shall assume to be magnetized exactly as strongly as N~S) purely by itself, since the latter cannot be withdrawn from the terrestrial magnetic force, which is present everywhere and acts much more strongly, one might consider this problem very difficult: but quite the reverse, this circumstance itself provides an easy solution. Let us suppose that in our figure the straight line from the middle of the needle N~S through the needle n~s coincides with the magnetic meridian (running from north to south); then in this position the terrestrial magnetic force will not yet act at all on the needle n~s; but as soon as the
\GaussVSourceGathering{42}
\par\clearpage
\SourceLeaf{336}\GaussVSourceFolio{330}{L}{TERRESTRIAL MAGNETISM AND MAGNETOMETER.}
\noindent turning force which N~S exerts on n~s comes into play, n~s will be deflected from its first position and set in motion; but the further it moves away from the first direction in consequence of this motion, the more strongly terrestrial magnetism strives to bring it back there. The needle thus performs oscillations, whose center, however, is no longer the position in the magnetic meridian itself, but one more or less inclined to it. This center is at the same time the position of equilibrium of the needle n~s, which it assumes when the oscillations have come to rest. Evidently its direction is nothing other than the result of the composition of the two forces which terrestrial magnetism and the magnetism of the needle N~S exert at the place of the needle n~s, and which, according to our assumptions, have directions differing by a right angle. By well-known principles of statics, therefore, the ratio of the strengths of these forces, which is at the same time the ratio of the torques produced by them, can be determined from the angle of deflection, i.e. from the difference between the two positions of rest of n~s, first when both forces act, second when N~S is entirely removed. Here, however, an important remark presents itself. Namely, the angle of deflection of the needle n~s is entirely independent of the strength of its magnetization, since with stronger magnetization evidently \textit{both} torques increase in the same ratio. We are thereby entirely relieved of the condition, otherwise certainly difficult to fulfill, that n~s should carry a magnetism just as strong as N~S.

The determination of the intensity of terrestrial magnetism thus reduces to two principal operations.

I.\quad One observes the period of oscillation of a needle N~S, and computes from it the torque which terrestrial magnetism exerts on this needle.

II.\quad One suspends a second needle n~s, observes its setting first under the pure influence of terrestrial magnetism, and afterwards when N~S has been laid down at a considerable distance, as the figure shows. From the difference of the two positions, or the deflection, one computes what fraction of the terrestrial magnetic force the force of the needle N~S is at the chosen distance; an equally large fraction of the torque found in I. tells us the torque which at that distance the needle N~S would impart to an equal needle; this result, multiplied by the
\par\clearpage
\SourceLeaf{337}\GaussVSourceFolio{331}{R}{TERRESTRIAL MAGNETISM AND MAGNETOMETER.}
\noindent cube of the distance, gives the reduced torque; its square root gives the force of the needle N~S in absolute measure; finally the number found in I., divided by this square root, gives the number for the absolute measure of terrestrial magnetism.

Without the use of mathematical symbols, this presentation of the possibility of expressing the strength of terrestrial magnetism by a number which is entirely independent of the individuality of the magnetic needles used seemed the most easily intelligible: in actual application some things appear in a somewhat different form, which, however, is immaterial to the essence of the method; moreover, a number of incidental circumstances must then still be taken into account. Only on a couple of points do we wish to add something here.

It has been seen that the units underlying the measurements consisted only of a unit of distance and a unit of weight. But one must not overlook that a quantity of weight, e.g. a gram, did not mean here the quantum of ponderable matter which bears this name and which is everywhere the same, but the pressure which this quantum of matter exerts under the influence of gravity at the place of observation. This gravity, however, as is well known, is not quite the same at different places, and if we therefore chose the pressure of one gram as the unit of weight, then, in all strictness, the intensity of terrestrial magnetism at different places would not be measured with the same measure. Given the great precision of which measurements are at present capable, it is proper not to neglect this difference. The most natural way to take it into account is to reduce gravity itself to an absolute measure, by taking as its measure twice the height of fall in the chosen unit of time, e.g. in one second, and by expressing the pressure through the product of the mass into the number which measures gravity. One easily sees that in this way other numbers result both for the force of the magnetic needle used and for the terrestrial magnetic force\HistoricalNote{337}, whose foundations will now be three units instead of the previous two: a unit of distance, a unit of time and a unit of mass.

\GaussVSourceGathering{42\textsuperscript{*}}
\par\clearpage
\SourceLeaf{338}\GaussVSourceFolio{332}{L}{TERRESTRIAL MAGNETISM AND MAGNETOMETER.}
A principal difficulty in applying the method lies further in the fact that the law stated above (the inverse proportionality of the action of a magnetic needle to the cube of the distance) holds with sufficient precision only for very large distances, at which the actions are too small to be observed directly with precision. At moderate distances the deviations from the law already become very noticeable: but theory teaches that in these deviations themselves there is again a regularity, and mathematics provides the means, by combining \textit{several} experiments made at moderate but unequal distances, to recognize these deviations and to eliminate them almost entirely.

Always, however, if this elimination is to be admissible, the experiments must not be made at too small distances: the actions therefore always remain only comparatively small ones, for whose precise measurement the means formerly in use were far from sufficient. It is precisely this need that occasioned the construction of a new apparatus, which may most fittingly be designated by the name \textit{magnetometer}, since it serves to carry out all determinations of magnitude, both with respect to the magnetic force of the needles and with respect to terrestrial magnetism, at least its horizontal part, with an accuracy equal to the precision of the finest astronomical observations. With it one determines the direction of terrestrial magnetism to within one or a couple of seconds of arc; one observes the beginning and end of an oscillation reliably to a few hundredths of a second of time, thus more precisely than the transits of the stars across the threads of a transit instrument.

Instead of repeating a description, already given elsewhere, of the magnetometer, which is in any case already widely distributed by now, we confine ourselves here merely to pointing out some of the peculiarities of this apparatus.

The position of the magnetic needle suspended from a thread or a fine wire, and the change of this position, are not observed, as formerly, on the magnetic needle itself, but on the mirror image of a scale divided into small parts. The mirror is fixed to the magnetic needle, and is thus movable with it; the scale, on the other hand, is fixed horizontally at a considerable distance from it (15 feet in the magnetometers in Göttingen), and behind the scale and somewhat higher, directed toward the middle of the mirror, is the tele-
\par\clearpage
\SourceLeaf{339}\GaussVSourceFolio{333}{R}{TERRESTRIAL MAGNETISM AND MAGNETOMETER.}
\noindent scope, through which one sees the mirror image of the scale, 30 feet away, or of a piece of it. Evidently every change in the position of the magnetic needle is now connected with a proportional change in the place of the mirror image, and one easily sees how much the fineness of the observation gains in this way: indeed, if the needle is one foot long (and larger ones were otherwise almost never used), the movements of its ends are only one sixtieth as large as the movements of the mirror image. The advantage which the great distance of the observer from the magnetic needle affords in addition with the new method is self-evident, since in the former manner the immediate proximity of the observer, as also that of the lamp necessary for illumination in nocturnal observations, could cause various disturbances of the needle.

In the magnetometer large heavy bars are used as magnetic needles, with so evident a gain for the precision of the observations that one now recalls only with astonishment the extremely small needles which were formerly customarily used for most magnetic observations. In the first construction of the magnetometer, bars of one pound weight were used; in the magnetic observatory at Göttingen a bar weighing four pounds is suspended, and the needles of most of the apparatus constructed since then for other places have a similar strength; the magnetometer in the Göttingen observatory has a magnetic bar weighing twenty-five pounds. The heavier a magnetic bar is, the less it is affected by accidental disturbances, small movements of the air and the like, and the more purely, therefore, its movements represent the state of the magnetic forces acting on it. But one must by no means forget that heavy bars maintain this high preeminence over light ones only if they are also strongly magnetized, and that without this indispensable condition they would merely resemble a child in heavy man's armor.

In the observation of times of oscillation the heavy bars offer, moreover, some particular and exceedingly valuable advantages, namely that the duration of one oscillation takes up a considerable time, and that the size of the arc of oscillation decreases very slowly. The small needles of less than half a loth in weight, which were formerly used for such purposes, have in our regions a period of oscillation of three to
\par\clearpage
\SourceLeaf{340}\GaussVSourceFolio{334}{L}{TERRESTRIAL MAGNETISM AND MAGNETOMETER.}
\noindent four seconds; if one had begun an observation with arcs of oscillation of sixty degrees, these had already become so small after a quarter of an hour that one had to stop, and the oscillations themselves had to be counted one by one. The four-pound, well magnetized bars make one oscillation in twenty seconds, the large twenty-five-pound bar one in forty-two seconds; even if one begins with oscillations amounting to only a few degrees, these still remain, after many hours, large enough for the finest observations. The observation of one or of a few oscillations always gives the duration with so much precision that one can afterwards go away, and need only make a few records again from time to time, and one remains not at all uncertain about the number of oscillations which the needle, dividing time uniformly like an astronomical clock, has completed in the meantime. Often, in the observation of the oscillations of the twenty-five-pound needle of the Göttingen observatory, an interruption of eight and more hours has been allowed to occur, without the determination of the number of oscillations completed in the meantime having remained exposed to any uncertainty.

A principal purpose of the magnetometer is to follow the course of the magnetic declination. Everyone knows that it is now westerly in all of Europe, and was easterly two hundred years ago. It is thus subject to changes accumulating from year to year: but it is also unequal during a year according to the seasons; it is not the same on one day as on another, indeed it changes within one day from one hour to the next. These so-called hourly changes (which, however, on fine apparatus already become noticeable from one minute to the next, indeed often in still shorter intervals of time) deserve particular attention, and are also especially well suited to an occupation, as pleasant as it is useful, for those owners of magnetometers who lack a suitable location or the other equipment for absolute measurements of the declination and intensity. In these hourly changes of the declination one has to distinguish the regular movements from the irregular ones. The former follow the time of day, and there is no doubt that the influence of the sun, probably insofar as it warms the earth, is their cause. In general, for Europe, their course consists in this, that the needle in the morning, at about 7 or 8 o'clock, stands farthest
\par\clearpage
\SourceLeaf{341}\GaussVSourceFolio{335}{R}{TERRESTRIAL MAGNETISM AND MAGNETOMETER.}
\noindent east, or the westerly deviation is smallest, then increases steadily during the morning hours, and in the afternoon at about 1 or 2 o'clock reaches its greatest position, from which it then gradually goes back again, and after nightfall almost, or on the next morning entirely, reaches its former position again. In high summer this movement amounts in our regions to about a quarter of a degree or somewhat more; around the time of the shortest day hardly half as much. These regular movements therefore follow the local hour of each place, and thus actually occur earlier at the place lying farther east than at the one lying farther west. But irregular movements mingle with them so very often that perhaps the former never appear entirely pure: not at all rare are irregular movements which, during one hour or in still smaller periods of time, far surpass the ordinary regular ones of the whole day. Already almost a hundred years ago \textsc{Hiorter} in Upsala had made the remark that considerable movements of the magnetic needle usually occur simultaneously with northern lights: since then this experience has been confirmed many times, and one cannot doubt that, even if the northern lights themselves are not the causes of the movements of the magnetic needle, nevertheless those (unknown) causes which produce the northern lights at the same time also act on the magnetic needle, or modify the terrestrial magnetism. \textsc{Arago}, a diligent observer of the magnetic needle, almost always found strong movements of it in Paris on those days on which northern lights were noticed in northern regions, from which one could conclude that the forces active therein spread their effects to great distances. Brighter light on this interesting phenomenon could only be expected from concerted simultaneous observations at many places distant from one another, and Mr. \textsc{von Humboldt} has added to his many merits regarding the theory of terrestrial magnetism this one as well, that he was the first, already several years ago, to initiate such an arrangement among the owners of \textsc{Gambey} needles, by which that remark has already often been strikingly confirmed.

The introduction of the magnetometers now gave the opportunity to follow these phenomena with the greatest ease and precision. Already in the course of the year 1834 a great many simultaneous observations were made at many places with similar apparatus on agreed days, from which it has emerged that not merely such large movements as those mentioned above, but
%
\expandafter\def\csname HistoricalNoteText349\endcsname{It is tacitly assumed here that the passive needle is initially at rest or in very gentle motion; but if the beginning of the induction found the passive needle already oscillating, then, according to the positions within the periods of oscillation of the two needles at the time of the beginning, a steady decrease of the arc of oscillation may also occur first, and only when this arc has thereby been, as it were, absorbed will the steady increase then follow.}
\par\clearpage
\SourceLeaf{342}\GaussVSourceFolio{336}{L}{TERRESTRIAL MAGNETISM AND THE MAGNETOMETER.}
\noindent even quite small ones, with all their nuances changing within the shortest spans of time, show a quite admirable. harmony even at places lying far from one another. apart. Several samples of this have already been made known in graphical representations, of which we wish to mention here only the observations followed without interruption for 44 hours on the 5th and 6th of November in Copenhagen and Milan, and those made during two evening hours of 1 April 1835 in Copenhagen, Altona, Göttingen, Leipzig and Rome. More and more participants are already joining this association for magnetic observations on six terms fixed in advance each year; within a year it will already have collaborators in the most distant parts of the Russian empire. It is to be expected that such united efforts will in future give us closer insight into the mysterious forces whose effects spread at the same instant over half the breadth of Europe.

Of the rich material offered by the purely magnetic phenomena to be observed and measured with the magnetometer we have been able to pick out only a little here; but that apparatus is at the same time an equally useful instrument for electromagnetic phenomena. \textsc{Oersted}'s and \textsc{Faraday}'s brilliant discoveries have opened a new world to natural science, whose enchanted gardens fill us with admiration; we can make these rich domains subject to us only under the guidance of the art of measurement.

The first requirement is a means of measuring the strength of a galvanic current through its electromagnetic effect with ease and precision. For this one uses a device that is called a multiplier. This is a metal wire which is led in numerous turns around a four-sided frame and is placed in the galvanic circuit in such a way that it itself forms a part of the conducting wire. The individual turns must not touch one another metallically, which is usually prevented by using for the multiplier wire such wire as is wound over with silk. The individual turns can here be regarded as quadrilaterals parallel to one another; in use the multiplier is set up so that the plane of these quadrilaterals is vertical and, according to the different manner of application, stands either in the magnetic meridian or at right angles to it. In the inner open space of the multiplier there is a magnetic needle hanging freely on a thread,
\par\clearpage
\SourceLeaf{343}\GaussVSourceFolio{337}{R}{TERRESTRIAL MAGNETISM AND THE MAGNETOMETER.}
\noindent whose position or motion is governed solely by terrestrial magnetism as long as no galvanic current yet passes through the multiplier wire. But as soon as the circuit is closed, the current passing through the multiplier wire exerts on the needle a force whose direction is always perpendicular to the plane of the multiplier; the sense of this direction, however, is opposite with respect to the two poles of the needle. In the first of the two cases distinguished above, the effect of the force therefore shows itself in a deflection of the needle from the magnetic meridian, whose magnitude can be regarded as a measure of the strength of the current, or at least depends on it. Hitherto only extremely light needles have always been used, by which one did indeed obtain large deflections, which, however, could be measured only roughly on the divided circle attached. Somewhat greater accuracy can be obtained by the second arrangement, used by \textsc{Fechner}, where the direction of the force exerted by the galvanic current lies in the magnetic meridian itself, and consequently its effect (according to the direction of the current in the wire) either strengthens or diminishes terrestrial magnetism, and by which therefore the period of oscillation of the needle becomes either shorter or longer than it was under the pure influence of terrestrial magnetism. This procedure, however, apart from the fact that its precision is still far from being as great as one must wish, has the disadvantage that, since to determine the period of oscillation one has to observe a considerable number of oscillations, it becomes very laborious and, insofar as the current strength varies during the course of an experiment, gives only a kind of mean value; for measuring the strength of such currents as last only a few moments, like those produced by so-called induction (of which more will be said later), this method cannot be applied at all.

But one can now easily fit up the magnetometer as a galvanometer as convenient as it is precise, if one combines it with a multiplier whose plane, as in the first arrangement mentioned above, is in the magnetic meridian. Since large bars are always used in the magnetometer, both the inner width of the multiplier and its wire length are much greater than in the multipliers otherwise in use. The former circumstance contributes to making the action of the galvanic current on the needle, the latter, on the other hand, to making the intensity of the galvanic current itself
\par\GaussVSourceGathering{43}
\par\clearpage
\SourceLeaf{344}\GaussVSourceFolio{338}{L}{TERRESTRIAL MAGNETISM AND THE MAGNETOMETER.}
\noindent weaker; for both reasons, therefore, in general no such large deflections of the magnetic needle take place as with the other galvanometers. On the other hand, however, one can here measure the magnitude of the moderate deflection with the utmost precision. The magnetometer of the Göttingen observatory has a multiplier of 270 turns, that of the magnetic observatory one of 200; the wire length of the former is 2700 feet, that of the other 1100 feet; both are connected with each other by a wire connection 450 feet long, and by one 6000 feet long also with a pair of similar, though somewhat smaller, apparatus in the physical cabinet a quarter of an hour away from there, so that a galvanic current driven through this whole circuit, hitherto unique of its kind, has to traverse a wire length of almost half a mile. And yet such a current, excited only by a small pair of plates with mere well water, moves the magnetic needles in all four apparatus to swings of many hundreds of scale divisions; the current traverses this distance in a quite immeasurably small time, so that by observing the beginning of the motion of the magnetic needles the clocks at the four places can be compared with one another more precisely than by any other means. By a device. which one calls a commutator or gyrotrope one can instantly reverse the direction of the current into the opposite one, or also interrupt the current itself, which then has a corresponding influence on the motion of the needles. Through these devices one is so much master of the motions that one can use them for telegraphic signals, which are given, and likewise received, in a closed room entirely independently of the time of day and the weather. Repeated experiments in signaling whole words and short phrases in this way have had the most complete success. What here is only an interesting physical experiment could, as one can predict with confidence, if carried out on a still much greater scale and with the use of strong galvanic piles or other electrometric forces, strong multipliers and strong conducting wires, be used for telegraphic connections over ten, twenty and more miles at one stroke. There is hope that a similar experiment over a distance of several miles will shortly be carried out by a zealous and knowledgeable friend of the natural sciences. If, without prejudice to other considerations that must be taken into account, one could join the individual rails of the railways securely
\par\clearpage
\SourceLeaf{345}\GaussVSourceFolio{339}{R}{TERRESTRIAL MAGNETISM AND THE MAGNETOMETER.}
\noindent and easily in metallic connection, these could serve with advantage in place of the conducting wires. Altogether, nothing seems to stand in the way of an extension of electromagnetic telegraphy, even to enormous distances, except the growth of the costs, since greater stretches to be traversed by the galvanic current without an intermediate station at the same time require thicker conducting wires.

Above we have named \textsc{Faraday} alongside \textsc{Oersted}; the discoveries of both have marked an epoch in natural science; they are most closely connected with each other, indeed the one, as shall be shown more fully in another place, is to be regarded as the perfect counterpart of the other. \textsc{Oersted} discovered the action of an already existing galvanic current on the magnetic substances; \textsc{Faraday} found that, when the magnetic substances move next to a body capable of conducting a galvanic current, such a current is produced in this body, which, however, lasts only as long as that very motion of the magnetic substances. Without going here into the more precise conditions, we shall only remark that equal motions of the two opposite magnetic fluids generate opposite galvanic currents, so that their effects neutralize each other when those motions are simultaneous. Hence the motion of a carrier of the magnetic fluids in which they are not yet separated, of iron or of unmagnetized steel, produces no galvanic current in the neighboring metal, but the act of separation itself does, when, e.~g., soft iron is suddenly made magnetic by being suddenly attached to the poles of a horseshoe magnet, or by any other means; and likewise the sudden tearing away, after which the magnetic fluids that had been separated in the iron reunite, must in turn produce a galvanic current in the direction opposite to the previous one. The galvanic currents generated in this way are (like the act of separation or reunion of the magnetic fluids itself) of extremely short duration, but, if the other circumstances are suitably arranged, of great intensity, so that sparks and other phenomena associated with strong galvanic currents have been produced by them, which excite the astonishment of amateurs of physics. Another way of imparting unequal motions to the magnetic fluids (which always remains the condition of this mode of exciting currents),
\par\GaussVSourceGathering{43\textsuperscript{*}}
\par\clearpage
\SourceLeaf{346}\GaussVSourceFolio{340}{L}{TERRESTRIAL MAGNETISM AND THE MAGNETOMETER.}
\noindent consists, however, in moving such carriers of them in which they are already separated (a magnetic bar, or a combination of several) themselves in a suitable manner relative to a nearby conductor, or else, which is entirely the same in effect, in letting those carriers rest and moving the conductor that is to receive the current.

In essence these two kinds of current excitation (induction) are not different at all; the second, however, is alone usable for such experiments in which exact knowledge of the quantitative relations is at issue. One can make use of a very simple means for this purpose.

Just as, to strengthen the influence of the galvanic current on the magnetic needle discovered by \textsc{Oersted}, one employs a conducting wire formed into numerous windings (multiplier), so one strengthens the current that is generated by the relative change of place of the wire receiving the current with respect to the magnet, by having many parts of the wire affected in the same way. A device serving this purpose may be called an induction multiplier, or simply an inductor. One such inductor, used with the apparatus of the Göttingen observatory, consists of a cylindrical coil, almost four inches wide in the clear, around whose outer surface a silk-covered copper wire is wound 3537 times (with a length of about 3600 feet), whose ends are brought into connection with the circuit. Two strong magnetic bars, each of 25 pounds, are joined into one powerful magnet. The mere sliding of the coil onto this magnet up to its middle produces in the wire and in the entire circuit connected with it, hence also in the various multipliers that form parts of it, a powerful galvanic current, which thus produces corresponding motions in those magnetic needles that are located in the respective multipliers, and whose strength is measured sharply by the magnetometers. The current always lasts only as long as the motion of the induction coil. Drawing it off again, and likewise sliding it back on reversed, produces a current opposite to the previous one; by means of the commutators located in the circuit one has it in one's power to give the current in the multipliers any desired direction each time. It is here a most important circumstance that, although the strength of the current depends on the speed of the motion of the coil, nevertheless (because the \textit{duration} is the shorter, the faster one
\par\clearpage
\SourceLeaf{347}\GaussVSourceFolio{341}{R}{TERRESTRIAL MAGNETISM AND THE MAGNETOMETER.}
\noindent comes to the end of the operation) the total effect on the motion of the magnetic needles in the multipliers remains almost entirely independent of the rapidity of the motion, insofar as this is completed in one or a couple of seconds. In use one usually lets a drawing-off of the induction coil be followed immediately by a reversed sliding back on, which together may be called an alternation. The effect of such an alternation, even when the current is driven through the entire circuit, now almost 15000 feet long, is so strong that the respective magnetic needles thereby receive motions amounting to many hundreds of scale divisions. One can, however, in a short time let very many such alternations take place, which by a corresponding play of the commutator all reinforce one another, and set the magnetic needles of the magnetometers into motions as large as one likes. Experience shows in such experiments an agreement in the quantitative relations that leaves nothing to be desired, and that has as much consolidated as facilitated the investigation of the laws of these so highly interesting natural phenomena.

These laws, which this is not the place to develop, are confirmed everywhere so perfectly that, as soon as one knows the circumstances on which experiments depend according to their quantitative relations, one can determine the outcome of the experiments in advance as surely as the phenomena in the starry heavens. One such experiment, which belongs among the most striking in the field of electromagnetism, we shall cite here as well.

Just as a galvanic current is called forth by the relative motion of the induction coil with respect to the auxiliary magnet. in the wire of the former, when it forms a circuit closed anywhere, so also, that inductor being set entirely aside, the oscillatory motion of a magnetic needle in its multiplier, as soon as the latter forms a closed circuit or constitutes a part of one, is accompanied by a galvanic current in this circuit, only this current, according to the circumstances, is much weaker than that one. If we consider, e.~g., the twenty-five-pound magnetic bar of the magnetometer of the Göttingen observatory as oscillating, then the current generated by \textit{its} induction effect is weaker than that produced at the inductor, first because in the former case only one magnetic bar is active, in the other two of the same size; second because the multiplier wire receiving that current forms only 270 turns, but the inductor wire 3537; third because the windings of the latter are much
\par\clearpage
\SourceLeaf{348}\GaussVSourceFolio{342}{L}{TERRESTRIAL MAGNETISM AND THE MAGNETOMETER.}
\noindent narrower than those of the former; fourth because of the extremely slow oscillatory motion of the magnetometer needle, since partly the narrow box enclosing the bar permits only oscillations of moderate size, partly each oscillation requires so long a time. However weak the former current may be compared with the other, its existence nevertheless appears very definitely. For, like every other current passing through the multiplier, however generated, it must act on the needle located in the multiplier, and this reaction shows itself, entirely in accordance with theory, in that the arc of oscillation decreases much more rapidly than would happen merely by virtue of the resistance of the air, or if there were no current at all, as if the needle were oscillating in a fluid many times denser than air. Experience confirms this perfectly. Indeed this gradual paralysis of the motion (if we may use the expression) is strongest when the circuit is closed directly behind the multiplier, less strong when a greater length of wire is also brought into the circuit, least when the entire length of wire amounting to 15000 feet forms one circuit, but even then still always very considerable; as soon, however, as the circuit is opened anywhere, \textit{this} influence disappears entirely, and the decrease of the size of the arc of oscillation is at once reduced to the small amount which is chiefly to be ascribed to the resistance of the air, and which remains even when the multiplier has been removed entirely. Moreover, this reaction of the galvanic current on the needle by whose oscillation it is itself generated can be noticed very definitely even with smaller needles, provided only that the multiplier closely surrounding them has many turns, or also provided only that, with fewer turns, the wire has a considerable thickness, assuming that in the latter case the circuit is shut off directly behind the multiplier; indeed, properly speaking, the similar phenomena which \textsc{Arago}, even before the discovery of induction, noticed in magnetic needles oscillating above metal plates rest on the same ground.

But the existence of a galvanic current produced in this way stands out far more clearly still when, as in the Göttingen arrangements, other magnetometers are also located in the extended circuit. If one sets the large magnetic bar of the magnetometer of the observatory into somewhat considerable oscillations, then these, provided the circuit is not yet closed,
\par\clearpage
\SourceLeaf{349}\GaussVSourceFolio{343}{R}{TERRESTRIAL MAGNETISM AND MAGNETOMETER.}
\noindent decrease in magnitude only very slowly, and the needles of the magnetometers in the physical cabinet and in the magnetic observatory remain at rest, or in whatever regular oscillatory motion they happen to have; but from the moment at which the circuit is closed, not only do the arcs of oscillation of the large bar at once begin to decrease much faster, but, as if by a magical sympathy, the other needles are also set in motion, if they were previously entirely at rest, or, if they were already in motion of their own accord, their oscillations acquire a different character, so that two kinds of oscillations are, as it were, mixed together: the natural ones, with the oscillation period proper to them, and the induced ones, forced upon them as it were, which have an entirely different period. The period of these induced oscillations is in duration exactly equal to the oscillation period of the large inducing bar (42 seconds), but its beginning and end never coincide in time with the beginning and end of an oscillation or return oscillation of the large bar, but rather with the middle of one. Finally, as regards the magnitude of the mixed oscillations, that of the natural oscillations depends on the state of motion of the needle at the beginning of the induction, whereas the magnitude of the induced oscillations is entirely independent of this initial state and determined solely by the magnitude of the oscillations of the inducing bar.

But an almost still more remarkable result occurs when in one of the other pieces of apparatus a needle is suspended whose natural period of oscillation is likewise 42 seconds, or, to express it generally, is exactly equal to the period of oscillation of the inducing needle. In this case the sympathetically induced oscillatory motions keep the same period, but they become ever larger\HistoricalNote{349}. This interesting experiment has already been made very often and always with the same result, and the seemingly wondrous spectacle has been observed of a magnetic bar, excited solely by another oscillating at so great a distance, being torn from its rest and spurred on to ever\par\clearpage
\SourceLeaf{350}\GaussVSourceFolio{344}{L}{TERRESTRIAL MAGNETISM AND MAGNETOMETER.}
\noindent faster motion. Already after a few minutes the motion in these experiments became so large that the scale of the magnetometer no longer sufficed to measure it directly; but indirectly one could still easily convince oneself, for longer than an hour, of the continually persisting acceleration, and indeed the increase of the motion must continue so long. until the other causes which act to weaken the motion hold the cause of enlargement in equilibrium, from which point in time on the arcs then gradually become smaller again.

Here we find on a small scale a kind of reflection of the mutual action of the heavenly bodies; the first experiment reminds us of the periodic perturbations, the other of the secular perturbations, which one planet exerts on another. But just as these perturbations in all their complications arise as necessary consequences from the general law of gravitation, so too the phenomena recounted here follow of themselves from a general, very simple electromagnetic fundamental law; indeed they had been derived in advance from this fundamental law by theory, together with all the accompanying circumstances, which are only indicated here in general outline, before the experiments themselves were made.

\par\vspace{4.5\baselineskip}\centerline{\rule{.255\linewidth}{.35pt}}\par
\clearpage
\clearpage
\endgroup
\clearpage
\fancyhead[L]{\small INTRODUCTION}
\SourceLeaf{351}
\pdfbookmark[0]{Introduction to the Magnetic Association's 1836 Observations}{en-einleitung-magnetic-association-1836}\hypertarget{en-einleitung-magnetic-association-1836}{}\zlabel{en-einleitung-magnetic-association-1836}
\begin{center}
{\Large INTRODUCTION}\par\medskip
{\small [FOR THE JOURNAL: RESULTS OF THE OBSERVATIONS OF THE MAGNETIC ASSOCIATION IN 1836. EDITED BY C. F. GAUSS AND W. WEBER.]}
\end{center}
\medskip
Of the many manifestations of the Earth's magnetic force, which can only be understood through numerous precise observations carried on at widely different points on the Earth's surface, the \textit{irregular changes} that we find in this force call most for strictly coordinated work among observers. It is well known that the elements that determine the Earth's magnetic force, namely declination, inclination and no doubt also intensity, undergo continual changes. Adequate experience is still lacking for intensity, which has only been studied for a few decades. The changes include secular ones, which become noticeable only after a longer interval but grow quite considerable with time, and periodic ones, which vary with the time of year and day. Insofar as these changes occur regularly, strictly coordinated work by observers at different places is highly desirable for advancing our understanding more quickly, but it is unnecessary in principle. Each observer can also make useful contributions independently of the others.

The situation is different for irregular changes, which have begun to receive greater attention only in recent years. Al\SourceLeaf{352}most a hundred years ago, \textsc{Hiorter} and \textsc{Celsius} noticed that when an aurora is visible the magnetic needle moves irregularly, often by a very large amount. Many observations subsequently confirmed this. One could conclude that the same forces that produce the appearance of an aurora also act on the magnetic needle, and that these effects must extend over very great distances, since the northern lights are usually visible over a wide area. Mr. \textsc{Arago}'s observation gives us an even better idea of how far those puzzling forces reach. Often, on the very days when he had observed severe disturbances of the regular motion of the magnetic needle in Paris, northern lights had been seen in distant places without becoming visible above the Paris horizon.

This gave a particular interest to the irregularities in the manifestations of terrestrial magnetism. Mr. \textsc{von Humboldt}, in particular, had noticed how often they occurred in his many observations of the daily and hourly motions of the magnetic needle. Those remarks gave no grounds for treating all irregular movements as simultaneous with auroras and left open the possibility that many, perhaps most, were due solely to local causes. Yet it was hard to miss that powerful natural forces acting over long distances are not infrequently at work. Understanding how those forces act and how far they reach is a worthy subject of research into nature, even if for the time being their source remains unknown.

Observations made in passing and left to chance cannot bring us closer to this goal. To reach it, many such phenomena must be followed simultaneously and in exact detail at many places, with precise measurements of their timing and magnitude. This requires specific advance arrangements among observers who have suitable instruments at their disposal.

The famous naturalist to whom we owe so much of what we know about terrestrial magnetism was also the first to break new ground here. Toward the end of 1828, Mr. \textsc{von Humboldt} built a small iron-free building in Berlin specifically for magnetic observations. He installed a variation compass made by \textsc{Gambey} and joined with other own\SourceLeaf{353}ers of similar instruments in several, in some cases very distant, places to observe magnetic variation regularly on agreed days. Eight observing sessions a year were set, each lasting 44 hours. During them, magnetic declination was to be recorded every hour. At some places observations were made at even shorter intervals, every half hour or every twenty minutes. The details can be found on page 361 of volume 19 of \textsc{Poggendorff}'s \textit{Annalen der Physik}, along with the observations made under this agreement at the sessions in 1829 and 1830 in Berlin, Freiberg, Petersburg, Kasan and Nicolajef, and graphs of three of those sets of observations.

The magnetic observatory here was built in 1833, and its magnetic apparatus differs entirely in design from what had been used before. The first full set of observations at scheduled sessions here was made on 20 and 21 March 1834. Only Berlin was known to have made corresponding observations. In Göttingen, however, observations were taken every ten minutes, and in Berlin only every hour. Even so, the Berlin records showed several fairly large movements that were also found in the Göttingen observations. The latter showed a great many other movements in the intervals, which of course could leave no trace in the Berlin records. It therefore remained undecided whether a smaller or a larger share of the fluctuations observed in Göttingen had been purely local.

The very next session, on 4 and 5 May, settled the matter. The intervals were shortened further to five minutes, which made the results considerably clearer. No corresponding observations with \textsc{Gambey}'s instruments from this session or any later one have come to light at all. Mr. \textsc{Sartorius}, however, had taken an active part in the March observations at Göttingen and had obtained an instrument just like the Göttingen one, only smaller, for a journey to Italy that was to last several years. With it he ob\SourceLeaf{354}served the May session at short intervals, carefully and in full, at Waltershausen (an estate in Bavaria about 20 Meilen from Göttingen). The agreement was truly surprising. It extended to the larger fluctuations and to almost all the smaller fluctuations that varied over short intervals, leaving, in fact, nothing that one would have been justified in attributing to local causes.

The next three sessions, in June, August and September, were conducted in Göttingen in exactly the same way, while the number of participants elsewhere with similar or identical instruments kept growing. After Professor \textsc{Encke} had seen the arrangements here for himself, he had a similar instrument made on a smaller scale for provisional use in Berlin. Mr. \textsc{Sartorius} observed with his instrument at every session where circumstances allowed (in June in Frankfurt, in September in Bramberg in the Salzburg region). In Leipzig, Copenhagen and Braunschweig observations were made with instruments identical to the one here. The corresponding observations gave a result very similar to that reported for the May session. Almost all of the many fluctuations seen in Göttingen also appeared in the observations elsewhere, in differing relative magnitudes, yet in unmistakable agreement.

To obtain further indisputable evidence of this remarkable result, some special corresponding observations were arranged between Göttingen and Leipzig while Professor \textsc{Weber} was in Leipzig. Specific hours in the morning, at noon and in the evening of 1 and 2 October were set aside for them. These observations were made by especially experienced observers with the greatest care. They are printed in full in \textsc{Poggendorff}'s \textit{Annalen der Physik}, vol.~33, p.~426, and illustrated with graphs.

This showed very clearly the need to follow these phenomena at much shorter intervals than Mr. \textsc{von Humboldt} had chosen. For a time we conducted the scheduled observations at intervals of three minutes, as did some other participants. However, some participants elsewhere kept to five-minute intervals, which also suffice in most ordinary cases, so we later adopted those intervals as the general rule for the sake of uniformity. But at such short intervals, conducting the \SourceLeaf{355}sessions becomes incomparably more demanding than making hourly records, especially where only a few people have to share the work. It was therefore necessary. in order to keep the association going, to reduce both the number and the duration of the sessions. Since then their number has been set at six a year and the duration of each at 24 hours. Two supplementary sessions were added to each main session. More details are given below.

Under this arrangement, observations have continued without interruption and still continue in Göttingen and in an increasing number of other places. Instruments identical or similar to the one at Göttingen are found in Altona, Augsburg, Berlin, Bonn, Braunschweig, Breda, Breslau, Cassel, Copenhagen, Dublin, Freiberg, Göttingen, Greenwich, Halle, Kasan, Krakau, Leipzig, Mailand, Marburg, München, Neapel, Petersburg and Upsala. No observations from eight of these places have yet come to our attention, and at some of the others outside circumstances have so far kept participation from becoming regular and uninterrupted.

Graphs of some sessions from the early days of this association have been published in \textsc{Schumacher}'s \textit{Astronomische Nachrichten} and \textsc{Poggendorff}'s \textit{Annalen der Physik}. Since participation had already grown so much, it seemed time to arrange regular publication, so that this wealth of fruitful facts could become common knowledge among members of the public interested in the study of nature. What we present now can be regarded as the first annual volume. since the association reached a certain size. From 1837 onward, the results of each session will be published regularly, as soon as they have been collected in sufficient completeness.

The observations and their graphs will be accompanied by explanations and remarks directly concerning them, as well as by other papers. These will deal with topics from the broad field of terrestrial magnetism, the instruments used for it, their adjustment and handling, and. the many uses to which they can be put.

\SourceLeaf{356}A further remark may be permitted concerning the immediate subject of our association's work, the changes in magnetic declination. If, as there is no reason to doubt, the two other elements of the Earth's magnetic force, inclination and intensity, are subject to similar changes, one may ask why such careful efforts are devoted chiefly, or for the present exclusively, to the first element.

Knowledge of changes and disturbances in magnetic declination is indeed of very great practical interest. It must matter immensely to the navigator, the geodesist and the mine surveyor to know how often and how severely one of their main instruments is inevitably disturbed, if only to gauge how much trust they can place in it. For the last two uses of the compass, in practical geometry above and below ground, these investigations may prove far more useful still. If it is established that the irregular disturbances that vary with time are never, or only extremely rarely, purely local, and instead always or nearly always occur over wide areas at exactly the same time and with almost the same magnitude, there is a way to make them almost entirely harmless. The geodesist and the mine surveyor need only carry out all their compass operations by the clock with exact timing and arrange for simultaneous observations at another place not too far away. Comparing the observations can eliminate those disturbances in the same way that traveling observers make their barometric height measurements independent of irregular changes in barometer readings by comparing them with barometer observations at a fixed place. It goes without saying that the disturbances a compass experiences in iron-bearing mines are outside this discussion.

The reason for giving declination preference over the other elements of terrestrial magnetism is nevertheless to be sought less in these practical considerations than in the current state of the instruments. For the naturalist, the search for laws in natural phenomena has a purpose and a value of its own, and there is a peculiar charm in recognizing measure and harmony in what is appar\SourceLeaf{357}ently quite irregular. In following the wonderful interplay of the constantly shifting changes in declination, the instruments now used leave nothing to be desired in reliability, precision or ease of observation. The means available so far for observing the other two elements fall short of that standard. For now it is therefore too early to include those elements in large-scale investigations. But as soon as the means of observation have been improved to the point where we can detect the changes, especially the rapidly shifting ones, in the other elements of terrestrial magnetism with certainty, follow them easily and measure them precisely, those changes will have the same claim on the combined efforts of naturalists as the changes in declination. One may hope that this time is no longer very far off.

%
\clearpage
\fancyhead[L]{\small A NEW AID.}
\SourceLeaf{358}
\pdfbookmark[0]{Göttingische gelehrte Anzeigen. October 30, 1837.}{en-anzeige-1837-10-30}\hypertarget{en-anzeige-1837-10-30}{}\zlabel{en-anzeige-1837-10-30}
\begin{center}
Göttingische gelehrte Anzeigen. October 30, 1837.
\end{center}

The lecture given by Court Councillor \textsc{Gauss} at the meeting of the Royal Society on September 19 concerns
\begin{center}
\textit{a new aid for magnetic observations.}
\end{center}

Magnetic declination is one of the elements in which terrestrial magnetism manifests itself. It was the first to occupy observers, and even since naturalists have turned their attention to the other elements, declination has continued to take precedence over them in several respects. One of the most interesting investigations in terrestrial magnetism concerns the remarkable irregular disturbances of this force, which nevertheless act simultaneously and uniformly across an entire continent. A separate association of observers has come together in recent years to study them, and the other two elements have so far been entirely excluded from that investigation. The reason for preferring declination to the other elements lies less in the considerable practical importance of knowing the declination for navigators, geodesists and mine surveyors than in the state of the available instruments. For declination they leave nothing to be desired, while for the other elements they are still far behind. The magnetometer introduced some years ago does indeed serve to determine both declination and horizontal intensity. In fact, the problem of deter\SourceLeaf{359}mining the latter in absolute measure was what first prompted its construction. Yet it still does not solve the problem in \textit{every} respect. By its nature it can give a precise value only for the mean intensity over a certain period, and although this period. is to some extent ours to choose, it must not be made too short, because that would change the precision and reliability of the result as well. The magnetometer therefore cannot be used at all to follow changes in intensity over short intervals. The new apparatus discussed in the lecture is intended to fill this gap for intensity and make observations of this element as easy and reliable as the magnetometer makes observations of declination.

The limited space in these pages does not allow a description of the apparatus that Court Councillor \textsc{Gauss} commissioned. Such a description is all the less necessary because the lecture itself will soon appear in print. The instrument has been suspended in the astronomical observatory here for several months, and changes in intensity have already been observed on it during two magnetic observing sessions, for 24 hours each time. If the changes in declination observed at the same time in the magnetic observatory are plotted with them in a single diagram, the wonderful interplay of the magnetic disturbances stands out vividly in a new and distinctive way. Once similar simultaneous observations are made at several widely separated places, we can confidently expect soon to learn more fully where the causes of these puzzling phenomena are located. Intensity shows irregular disturbances as frequent and as considerable as those of declination. Both also show regular changes connected with the time of day. In intensity, however, these changes take a somewhat different course, as far as can be judged from a month of daily records at fixed hours. In our region the westerly declination increases from 7 or 8 in the morning until one or two hours after noon, and then recedes. Intensity, meanwhile, decreases in the early morning hours, but reaches its minimum as early as one or two hours before noon, just when declination is increas\SourceLeaf{360}ing most rapidly. It scarcely needs pointing out that on individual days irregular disturbances often obscure this regular pattern completely, and that more precise determinations can come only from observations continued over a long period.

The design of the apparatus allows it to be used for many quite different purposes besides its main one. It solves a problem that people had repeatedly tried to solve without success, namely how to display the hourly and irregular changes in declination on an enlarged scale. As the apparatus is arranged at present, the enlargement is tenfold. A change in declination that shows as 50 scale divisions on the magnetometer in the magnetic observatory appears here as 500 divisions. At the last magnetic observing session (September 30), 8 hours of simultaneous observations with both instruments confirmed this most satisfactorily.

As is well known, combining the magnetometer with a multiplier coil makes a very sensitive galvanometer. The new apparatus can be used in the same way, but its sensitivity exceeds that of the magnetometer in exactly the same ratio we gave for changes in declination. The new apparatus therefore permits precise measurement even of the weakest galvanic currents. It is often astonishing to see these currents set the 25-pound magnetic bar inside it in such considerable motion. With currents excited thermogalvanically, this very clearly refutes the mistaken view of many physicists that such currents cannot pass through a circuit of considerable length. However long the circuit, it does not extinguish these currents. It only weakens them, in exactly the same ratio as with other means of excitation. With a thermogalvanic apparatus of a particular design, merely touching the junctions with a finger produces a galvanic current. Even if it has to pass through a circuit almost two Meilen long, made mostly of very thin wire, it can still be detected by very large deflections of the magnetic bar.

When ordinary frictional electricity is passed through the multiplier coil, its electromagnetic effects are among the weakest, hard to detect and even harder to measure. As is well known, the
\SourceLeaf{361}existence of such effects was first discovered by \textsc{Colladon} and later. confirmed by \textsc{Faraday}. Instead of discharging a powerful electric battery through the conducting wire, as those physicists did, Court Councillor \textsc{Gauss} observed the effect of frictional electricity while an electrical machine set up in the physics cabinet was kept turning. Its conductor and rubbing pad were connected to the ends of the large circuit running to the astronomical observatory. This circuit included the multiplier coil surrounding the magnetic bar of the new apparatus. The bar was thereby held at a deflection of 144 scale divisions or 51 minutes of arc, positive or negative according to the direction in which the electricity passed through the coil. The length of wire in the circuit was about 13000 feet. What is particularly remarkable is that lengthening the circuit to nearly a whole Meile by adding other wire brought about no reduction at all in the electromagnetic effect. In this respect the current from the electrical machine behaves differently from galvanic currents excited hydrogalvanically, thermogalvanically or by induction. Their intensity, as measured by the magnetic effect, decreases as the length of the circuit that closes the current path increases. Far from proving an essential difference in the nature of these currents, that phenomenon confirms their sameness and the theory according to which a difference in the intensity of two currents amounts simply to a difference in the quantity of electricity passing through any cross section of the conductor in a given time. For given electromotive forces of the kinds last mentioned, less electricity is set in motion as the resistance offered by the longer circuit increases. But in the experiment described above, \textit{all} the electricity that jumped from the machine to the conductor in sparks had to pass through the whole circuit to balance the opposite electricity of the rubbing pad, whether the circuit was short or long (provided it was sufficiently insulated). The quantity of electricity passing through any cross section of the conducting wire in a given time therefore depended entirely on the operation of the machine, regardless of the length of the circuit.

In most of the experiments mentioned here, the galvanic or electric current had to pass through the large circuit laid in 1833 between the astronomical observatory and the physics \SourceLeaf{362}cabinet. The wire in the open air alone is almost 7000 feet long. The main purpose of this installation is to conduct large-scale physical investigations into the laws of galvanic currents. Yet from the outset it was also used for numerous experiments in electromagnetic telegraphy, which succeeded most satisfactorily even with whole words and short phrases. This was already mentioned in these pages in the first report on the establishment of the magnetic observatory here (Gött. gel. Anz. 1834, August 9). In 1835 the original method was replaced by another that Court Councillor \textsc{Gauss} reached by considering the laws of induction, and which is far preferable to the first. It is in precisely this mode of telegraphy that the new apparatus under discussion has a significant advantage over the ordinary magnetometer. This prompted Court Councillor \textsc{Gauss} to describe in his lecture the main features of this method, which had yet to be mentioned publicly, and to explain what it achieves. We must pass over this here because of the limited space. For the same reason we mention only briefly another new device intended to bring any untimely oscillation of a magnetic needle that interferes with a particular operation to rest on its own in a short time. It is therefore called a damper. The device can be used equally well with the new apparatus or with the magnetometer and is of substantial use both in the mode of telegraphy just mentioned and in many other magnetic measurements.

%
\expandafter\def\csname HistoricalNoteText363\endcsname{This paper contains the substance of the lecture I gave at the public meeting of the Royal Society of Sciences on 19 September 1837.}
\clearpage
\fancyhead[L]{\small ON A NEW INSTRUMENT.}
\SourceLeaf{363}
\pdfbookmark[0]{On a new instrument. 1837}{en-instrument-1837}\hypertarget{en-instrument-1837}{}\zlabel{en-instrument-1837}
\begin{center}
{\large ON A NEW INSTRUMENT INTENDED PRIMARILY FOR DIRECTLY OBSERVING CHANGES IN THE INTENSITY OF THE HORIZONTAL COMPONENT OF THE EARTH’S MAGNETISM\HistoricalNote{363}.}
\par\medskip
Resultate aus den Beobachtungen des magnetischen Vereins. 1837. I.
\end{center}

As is well known, a complete determination of the Earth’s magnetism at a given place requires a system of \textit{three} elements. The usual choice is declination, inclination and intensity. Although this is the simplest choice to conceive of, a different combination is also possible and may be preferable in some respects. In particular, for practical as well as theoretical purposes it is far more advantageous to consider the horizontal component of the Earth’s magnetic force on its own and represent it by two elements, its direction (declination) and its intensity. If either the intensity of the vertical force or the inclination of the whole force is added as a third element, the intensity of the whole force follows directly whenever it is wanted.

As for the two elements of the horizontal component of the Earth’s magnetism, the only ones at issue here, the magnetometer that has been in use for five years has fully \SourceLeaf{364}solved every problem that arises in connection with declination. It can determine its absolute value and also track its regular and chance variations from year to year, from month to month, from hour to hour and even from one minute to the next, with a reliability, convenience and precision that leave nothing to be desired.

The same instrument also serves to determine the horizontal intensity of the Earth’s magnetism in absolute measure. Indeed, as is well known, that very task first prompted the development of the magnetometer. Yet the instrument falls well short of solving the problem completely in \textit{every} respect.

To show clearly what still remains to be desired, I must first recall that using the magnetometer to determine magnetic intensity involves a combination of \textit{several} operations, one of which is observing the duration of a needle’s swing. This by its very nature takes a considerable time, since the number of swings from which the duration of a single one must be inferred cannot be too small. If the magnetic intensity is constant throughout such an operation, the measured swing duration does indeed correspond to \textit{that} value of the intensity. But if the intensity varied in the meantime, the swing duration will correspond only to \textit{the mean value} of the intensity over that interval. In this way we are left entirely in the dark as to whether there were any changes in the magnetic intensity \textit{during} that time or what those changes were. The instrument can therefore give only average values over certain intervals, without giving a complete and faithful account of the course of the changes within them. If we tried to come closer to such a record by choosing shorter intervals or always basing our results on only a few swings, the results would lose too much precision and reliability. We would run the risk of taking mere errors of observation for anomalies in the intensity.

Experience over the past few years has shown how interesting the rapidly changing disturbances in the Earth’s magnetic force can be even when seen from just one side, in the declination. The more striking this became, the more keenly one wanted a means of tracking and measuring, with the same ease, reliability and precision, the effects that these disturbances \SourceLeaf{365}undoubtedly have on the intensity.,

As I have just explained, the means of observation used so far are unsuitable for \textit{this} purpose because they rely on timing the swings, and timing them by its nature takes too long on each occasion. Here the duration of a needle’s swing serves only to determine indirectly the torque that the Earth’s magnetic force exerts on the needle when it lies outside the magnetic meridian. If this torque can therefore be determined precisely by a direct method without observing any swings, and if its changes can be measured reliably, precisely and quickly, the main part of our problem will be solved. The method I used rests on the following principle.

The conditions for equilibrium of a body of arbitrary shape suspended from two threads, assuming for the moment that its parts are subject only to gravity and are firmly connected to one another, can be stated briefly. The vertical through the body’s centre of gravity and the straight lines traced by the threads must all lie in one plane and must either be parallel to one another or meet at a single point. Thus in any equilibrium position both threads and the centre of gravity lie in one vertical plane. To make the situation definite, suppose that the two threads are equally long, that their upper attachment points are at the same height and as far apart as the two lower ones, and finally that the two lower points form an isosceles triangle with the centre of gravity. Under these assumptions both threads hang vertically in equilibrium, and a third vertical line imagined midway between them passes through the body’s centre of gravity. If the body is turned out of this position about that last line, the two threads cease to hang vertically and cease to lie in a single plane, and the body rises slightly. It then tends to return to its former position under a torque that can be taken, to sufficient accuracy, as proportional to the sine of the displacement from rest. It is therefore greatest when the displacement is 90 degrees. This greatest torque is always tacitly \SourceLeaf{366}understood whenever torque is mentioned without qualification. It can also be regarded as a measure of a force that holds the body in its equilibrium position by virtue of the way it is suspended. For brevity I shall call this force the directive force due to the suspension. Its magnitude depends on 1) the length of the suspension threads, 2) the distance between them, 3) the weight of the body. It is inversely proportional to the length of the threads, directly proportional to the square of their separation and also directly proportional to the body’s weight. If the assumptions above do not hold exactly, the expression for the directive force is more complicated, and the reaction of the threads to twisting also calls for a small modification. There are, however, ways of determining the magnitude of the directive force experimentally with the greatest precision. If the body is left to itself after a smaller or larger displacement from equilibrium, it will oscillate with the greatest regularity. The midpoint of its swings coincides with this position, and their duration depends on the magnitude of the directive force and the moment of inertia of the body.

Suppose now that a horizontal bar magnet forms part of the suspended body. A second directive force comes into play, and what happens depends on how the two directive forces combine according to the familiar rules of statics. Three cases must be distinguished. The two positions in which the body would be in equilibrium under either force acting alone may coincide, be opposite, or make an angle with each other. It is easy to see that the difference between these three cases depends on the relationship between two angles. One is the angle the straight line through the two lower attachment points of the threads makes with the bar magnet. The other is the angle the straight line through the two upper attachment points makes with the magnetic meridian. Imagine the body in the equilibrium position determined by the suspension alone. In the first of our three cases, the bar magnet must lie in the magnetic meridian in its natural position (the north pole on the north side). In the second case it must lie in the meridian in the reversed position. In the third it must make an angle with the \SourceLeaf{367}magnetic meridian. For brevity I shall call these three possible positions of the bar magnet in the apparatus natural, reversed and transverse.

In the natural position, the effect of the Earth’s magnetism on the bar magnet leaves the equilibrium position corresponding to the suspension as it was. The apparatus is held there by a stronger force equal to the sum of the two directive forces.

In the second case, the reversed position, the apparatus is also in equilibrium in that position. Its equilibrium is stable only when the magnetic directive force is smaller than the directive force due to the suspension, and the apparatus is then held there only by a force equal to the difference between the two directive forces. If instead the magnetic directive force were the greater, the equilibrium would be unstable. Once displaced, the apparatus would fail to return. It would move farther and farther away, coming to rest only in the opposite position, where the bar magnet has its natural position in space while the suspension threads cross each other.

Finally, in the third case, where the two directive forces make an angle with each other, their opposition is resolved in an intermediate position. The bar magnet lies outside the meridian, and the straight line through the lower attachment points of the threads is no longer parallel to the line through the upper ones. Both the intermediate position and the force that holds the apparatus there follow the law of statics for the composition of two forces. It is now also clear that if the apparatus provides a way of measuring the angles between the three positions in question, the ratio of the two component directive forces can be calculated. The magnetic directive force can therefore be given in absolute measure if the directive force due to the suspension is known in absolute measure. Our problem is then solved. The most advantageous arrangement is to seat the bar magnet in relation to the other parts of the apparatus so that, in the resulting equilibrium position, it makes nearly a right angle with the magnetic meridian. The name transverse position is especially apt for this case. For one thing, the departure of the threads \SourceLeaf{368}from lying in a single plane is then greatest, so the result can be calculated with the greatest precision. For another, the small change in magnetic declination due to hourly or chance variations has no perceptible effect on the position. Conversely, every change in the intensity of the Earth’s magnetism affects the position directly and can immediately be detected and measured with the same ease, speed and precision as changes in declination can be with the ordinary magnetometer.

Several years ago I had already confirmed that this idea worked in practice by preliminary experiments with a device that was admittedly quite crude. I alluded to it in my paper on the Earth’s magnetism and the magnetometer [p. 327 of this volume]. Recently, however, I have had a more refined instrument made and have hung it in the astronomical observatory where the magnetometer with the twenty-five-pound bar used to hang. After what has already been explained, a brief description of the instrument will suffice.

It hangs from two steel wires 17 feet long, or, to be precise, from a single wire whose ends are tied to the instrument below and whose middle runs over two cylinders above. The cylinders keep the two strands a suitable distance apart (about $1\frac{1}{2}$ inches). This arrangement also has the advantage that the two strands naturally have the same tension. The suspension is above the ceiling of the room, and the wires hang freely through a circular opening $3\frac{1}{2}$ inches across in the ceiling. The distance between the wires can be increased or decreased as required at both the top and the bottom. The instrument hanging from the wires itself consists of four main parts. The first, to which the wires are attached, is a horizontal circular disc four inches in diameter, with quarter-degree divisions marked on silver. The second part consists of an alidade that can turn on the graduated rim of the circle, concentric with the circle, and has two verniers that read to individual minutes of arc. A fairly stout rod perpendicular to the plane of the circle is firmly attached to the alidade. Mounted on the rod is a mirror of very exact circular form $1\frac{1}{2}$ inches in diameter. With a telescope 16 feet away, one sees in this mirror the image of part of a horizontal scale marked in individual millimetres and fixed below the telescope. In this way \SourceLeaf{369}every change in the position of the circle can be detected and measured. Small changes are measured directly with the utmost precision by the scale divisions visible in the telescope. Larger ones are measured by combining this with a movement of the alidade and reading the verniers. The third part is the cradle beneath the circle, a double frame through which the fourth component, a strong twenty-five-pound bar magnet, is inserted. This cradle can also turn about the centre of the circle and has two verniers resting on the graduated rim, so that the amount of rotation can be measured to the minute of arc.

If we first set the cradle so that the instrument keeps the same equilibrium position whether the cradle holds the bar magnet or a nonmagnetic body of the same weight, this gives the first or second of the main positions distinguished earlier, according as the bar magnet is in the natural or reversed position. The first offers no particularly important practical application, and the second is useful only on condition that the magnetic directive force is somewhat smaller than the directive force due to the suspension. In the instrument here the ratio of these directive forces is now nearly 10 to 11. The resulting directive force is thus only one tenth of the magnetic directive force. We have here, then, the analogue of an astatic magnetic needle. Any external force that disturbs the direction of a simple needle has ten times as great an effect here as it would with suspension from a single thread, and, as is easy to see, in the opposite direction. This provides, among other things, a solution to a problem that people had repeatedly tackled before without success, namely how to show the daily and hourly variations in magnetic declination on an enlarged scale. Repeated simultaneous observations of this kind with this instrument and with the magnetometer of the magnetic observatory have always given the most satisfactory results. Meanwhile this application is now losing some of its importance, since ordinary magnetometers already show the smallest changes with all the precision one could wish for, so there is no longer a need for magnification.

This and other applications with the bar mounted in the reversed position, to \SourceLeaf{370}which I shall return later, are of secondary importance. Far more important is the use of the instrument in the third or \textit{transverse} position for measuring intensity. If, starting from the natural position, one turns the cradle to move the bar magnet out of the magnetic meridian, the entire instrument must turn back through a certain angle corresponding to the ratio of the two directive forces to reach equilibrium. The difference between the two angles will be the deviation of the bar magnet from the magnetic meridian in the equilibrium position. One can readily arrange for this deviation to be nearly 90 degrees, thereby gaining the advantages mentioned earlier. The instrument is then particularly well suited to observing the \textit{changes} in intensity, which show themselves directly in its change of position. It is in the nature of the matter that several circumstances must be taken into account for changes that occur only after a longer time. In particular, they require us to use (known) suitable means from time to time to examine whether and by how much the strength of the magnetism in the bar has changed. Temperature changes also have to be considered, both insofar as they affect this strength and insofar as they affect the distance between the suspension wires and their length, and hence the directive force due to the suspension. For irregular changes in intensity that vary over short intervals, however, the instrument does exactly what the magnetometer does for similar changes in declination. The method of observation is also exactly the same with both instruments. The changes in intensity are obtained initially in scale divisions, which can easily be converted into fractions of the intensity itself. With the instrument as it is now, one scale division corresponds to the 22000\textsuperscript{th} part of the total intensity.

The experience gained with the instrument so far, though it covers only a short time and is based on relatively few observations, already points to some results of no small importance.

First, the observations so far suggest regular changes depending on the time of day. These may admittedly be mingled with irregular ones just as often as in the case of declination, and separating them with certainty \SourceLeaf{371}will require observations continued for years. If, on the strength of the little experience available so far, I may venture to offer a conjecture rather than a result, the regular course seems to be that the intensity decreases in the morning, already reaches its minimum one or two hours before noon, and increases again from then on. To get at least a preliminary indication of the quantitative relationship, in August 1837 I recorded the position on 30 days, at 10 in the morning and 3 in the afternoon. On 26 days the intensity was greater in the afternoon than in the morning, and on only 4 days was it smaller. The mean difference was 39 scale divisions, or a little more than the 600\textsuperscript{th} part of the total intensity. On most of those days the reading was also recorded at 9 in the morning. Of 28 days there were 23 on which the intensity at that hour was still greater than it was an hour later, and on only 5 days was the reverse the case: the mean difference here, however, was only $11\frac{1}{2}$ scale divisions, or a little more than the 2000\textsuperscript{th} part of the total intensity.

\expandafter\def\csname HistoricalNoteText371\endcsname{Similar observations were later made with both instruments during the scheduled observation session of 13---14 November, with the same result.}
Second, several particularly extensive series of observations confirm that irregular disturbances, sometimes very considerable and varying over short intervals, occur no less often in intensity than in declination, something that in any case could not be doubted on the grounds of analogy alone. On three occasions readings were taken without interruption for a considerable time with this intensity instrument and simultaneously with the magnetometer of the magnetic observatory. The first was on 15 July, from 6 in the morning to 6 in the evening. Then came the regular magnetic observation session of 29---30 July, and finally the special session from 31 August to 1 September, 24 hours on each of these last two occasions. Readings were always taken every 5 minutes. Graphical representations of the two sessions, with curves drawn for changes in both intensity and declination, bring this out clearly. The two motions, as goes without saying, bear not the slightest resemblance to each other. Yet it is very noticeable that where declination was strongly disturbed, strong disturbances usually occurred in the intensity as well\HistoricalNote{371}.
\expandafter\def\csname HistoricalNoteText376\endcsname{The first public mention of these experiments is in the Gött. gel. Anz. 1834, Aug. 9. See \textsc{Schumacher}’s Jahrbuch for 1836, [p. 339 of this volume].}
\expandafter\def\csname HistoricalNoteText376b\endcsname{Gött. gel. Anz. 1835, March 7. \textsc{Schumacher}’s Jahrbuch for 1836, [p. 341 of this volume.]}
\par
\SourceLeaf{372}Plotting the changes in declination and intensity as two separate curves, incidentally, gives a far less vivid picture of how the disturbances unfold than combining them in a single curve. The clearest way to see what matters here is as follows. A single straight line can give a complete picture of the Earth’s magnetic force (its horizontal component, as is always tacitly understood) at any instant. Its length is proportional to the intensity, and it makes an angle equal to the declination with a fixed straight line. To represent the force at several successive instants, we keep the starting point of the different straight lines fixed. Only their endpoints then need to be considered. These can be labelled with the corresponding times and joined by a line. The straight radii themselves are omitted entirely, and even the common starting point will always lie far outside the drawing if the representation is on any reasonably suitable scale. This way of proceeding also gives us a new way of looking at changes of this kind in the two magnetic elements. They are in fact simply the two horizontal components of the always comparatively very small disturbing force to which the mean magnetic force of the Earth is subject at any instant. The disturbing force is resolved in two directions, one \textit{in} the magnetic meridian and the other perpendicular to it. The magnetometer gives the second component directly, and the new instrument gives the first. The two need only be brought to a common scale before plotting.

One further point about using this otherwise very vivid way of representing the changes needs mention here. If the disturbances are frequent and change rapidly, it is difficult to plot the course of an entire day in one drawing without confusion, as the curve develops a great many entanglements. In that case, shorter intervals have to be plotted separately.

If we compare what the new instrument and the magnetometer can do, we find that for \textit{some} purposes they must complement one another, while for others they are equally applicable. Only the \SourceLeaf{373}magnetometer can determine absolute declination. Changes in declination, especially those that vary rapidly, can be tracked with both instruments. Both can determine absolute intensity, although using the magnetometer is somewhat less complicated than using the new instrument alone would be. The magnetometer by itself, however, can give only the mean intensity over a certain interval. It entirely misses rapid variations in intensity, which the new instrument shows most satisfactorily. For all other uses, such as comparing bar magnets with one another in magnetic strength, or for galvanometry and telegraphy in conjunction with a multiplier, both instruments are equally useful. For the last two purposes the new instrument even has a considerable advantage. As already noted, we can make it as nearly astatic as we like.

A few examples may be given here of the instrument’s sensitivity as a galvanometer. The multiplier surrounding the bar magnet contains 610 turns of silk-covered copper wire. In this coil alone a galvanic current has to pass through more than 6000 feet of wire. The length increases to 13000 feet when the current also goes to the physics cabinet. Other instruments are usually added to the circuit, however, so that in some experiments the total length of wire is 40000 feet, or almost two Meilen. It should also be noted that by far the greater part of this wire is much thinner. As far as its effect on the strength of the current is concerned, this length is equivalent to about 8 Meilen of wire of the same thickness as the wire connecting the astronomical observatory to the physics cabinet. Even with such a long circuit, the weakest galvanic forces give the heavy bar magnet a deflection that can be detected and is large enough for precise measurements. This holds, for example, for thermogalvanism, which some physicists mistakenly believe cannot pass through a very long circuit. With the arrangements here, and using a thermogalvanic device of a particular design, touching the junction with a finger is enough to produce that effect.

\SourceLeaf{374}Applying the instrument to ordinary frictional electricity suggests another interesting observation. As is well known, \textsc{Colladon} discovered that when passed through a multiplier it deflects a magnetic needle in much the same way as a hydrogalvanically excited current. His experiments were at first doubted and later confirmed by \textsc{Faraday}. The latter was the first to make clear that even in a very powerful electrical battery no more electricity is developed than very weak means of hydrogalvanic excitation drive through a wire of moderate length in a few seconds. Experiments with the instruments here had also confirmed several years earlier both the reality and the small magnitude of the electromagnetic effect of electricity generated by a machine. It seemed worth repeating these experiments with the much more sensitive new instrument. Here the procedure was to connect only the conductor and the rubbing pad of an electrical machine in the physics cabinet to the ends of the wire circuit leading to the astronomical observatory, instead of discharging a Leyden jar or a battery of jars through the wire circuit (as \textsc{Colladon} and \textsc{Faraday} had done). The circuit measured 13000 feet including the multiplier. The machine was turned continuously at a uniform speed. At one revolution per second this kept the twenty-five-pound bar magnet in the new instrument at the astronomical observatory deflected by 144 scale divisions (somewhat over 50 minutes of arc), positively or negatively according to the direction in which the electricity passed through the multiplier. The experiments were as regular as one could wish. What seems especially remarkable is that the electromagnetic effect stayed the same even when the circuit was made a whole Meile long by adding other instruments. This might appear to be a substantial difference from currents produced hydrogalvanically, thermogalvanically or by induction. The intensity of those currents, as shown by the magnitude of their electromagnetic effects, always decreases as the conducting path is lengthened. I find in this simply a striking confirmation of the theory according to which the unequal intensities of two galvanic currents, as revealed by their unequal electromagnetic effects, amount only to unequal quantities of electricity passing through each cross section of the conducting path in a given time.
\SourceLeaf{375}With the other methods of producing a current, the greater the resistance the longer circuit presents to the current, the less electricity a given electromotive force develops in a given time. In our experiment, by contrast, the amount of electricity set in motion depends only on the operation of the machine, and \textit{all} the electricity that jumps to the conductor in the form of sparks must traverse the entire circuit, short or long, to balance the opposite electricity from the rubbing pad.

To show the advantage of the new instrument over the magnetometer in electromagnetic telegraphy as well, it will first be necessary to look a little more closely at \textit{how} galvanic currents produce telegraphic signals.

\expandafter\def\csname HistoricalNoteText375\endcsname{According to a note communicated to me by Mr. von \textsc{Humboldt}, ten years earlier \textsc{Bétancourt} had already laid a wire circuit from Aranjuez to Madrid, through which the discharge of a Leyden jar was to serve as a telegraphic signal. Although the details of its outcome do not seem to be known, there can be no doubt that an experiment of this kind would succeed if carried out appropriately. Such a method would still presumably be limited to signalling yes or no in reply to one or a couple of questions agreed on in advance.}
As soon as it was known that the effects of a \textsc{Volta}ic pile could propagate through a very long circuit, it was natural to think of using these forces of nature for telegraphy. Nearly 30 years ago\HistoricalNote{375}, when only a small part of the effects of galvanism was known, \textsc{Sömmerring} already proposed using the release of gas for that purpose. The magnetic effects of galvanic currents, which became known only later, are far better suited to composite signals. Yet it is striking that quite a number of years passed after \textsc{Oersted}’s discovery before anyone seems to have thought of using them in this way. Of course, no well-founded judgment about their large-scale application is possible without precise quantitative knowledge of how galvanic currents are weakened by the length and properties of the conducting wires. Before \textsc{Ohm} and \textsc{Fechner}, ideas on this subject were very incomplete and mistaken. In 1833 a wire connection was made between our astronomical observatory and the physics cabinet, chiefly so that similar investigations into the law governing the strength of galvanic currents under different conditions could be conducted on a large scale. The credit \SourceLeaf{376}for the very difficult execution of this ambitious installation belongs to Professor \textsc{Weber} alone. From the very beginning the circuit was often used for simple telegraphic signals to compare the clocks daily and, experimentally, for composite signals as well. And the possibility of signalling letters, words and whole phrases. was thus already an evident fact\HistoricalNote{376}. These experiments used a hydrogalvanic current excited by weak means alone, namely a single or a double pair of plates and water without added acid. I will pass over a detailed description of the method used at the time, since I later replaced it with a completely different one. That method still had a drawback. With our single circuit and with instruments for which such experiments were only a secondary purpose, no more than two letters could be signalled in one minute. Even with modified apparatus designed expressly for telegraphy, this speed could hardly have been increased much as long as only a single circuit was used. The length of the circuit and the distance between its endpoints clearly have nothing to do with this speed. With a multiple circuit the speed could have been increased greatly, but there was insufficient reason to install one here. The outcome itself could not be in any doubt, and the actual scientific benefit of such a multiple circuit would have been out of proportion to its considerable cost.

The theory of the laws of induction, on the other hand, led me to a completely different method. With this method a single circuit has already served for much faster telegraphy for more than two years, with complete success. I may be all the more justified in dwelling on it a little longer, since I have yet to publish any details of it.

Several years ago I described elsewhere the device I call an inductor{\GaussNewcommand{\thefootnote}{**)}\HistoricalNote{376b}}. I should point out, however, that in place of the inductor with 1050 \SourceLeaf{377}turns described in the first notice, and the later one increased to 3537 turns, one with 7000 turns is now in use, in which the wire alone is more than 7000 feet long. A very simple operation with this inductor sends two strong galvanic currents in opposite directions through the conducting wire in quick succession, each lasting only an extremely short time. One slips the inductor quickly off the double bar magnet over which it was initially placed and immediately returns it to its former position without turning it around. Wherever a magnetic needle surrounded by a multiplier is placed in the circuit, the effect of the two currents is to impart a very high velocity to it for an instant and then immediately cancel that velocity completely. Thus the needle makes a very quick but small movement, to the right or the left as desired, and at once comes to a complete standstill again.

It is obvious that these jerks can be varied and combined in many ways and used to signal letters. Some practice will be needed both to give the signals as quickly and precisely as possible and to read them easily and quickly. Even without acquiring any special practice, however, one can readily signal about seven letters in one minute, as repeated experience has shown. If special \textit{mechanical} devices were provided for the operation, the speed and precision could undoubtedly be increased considerably.

The new instrument has a considerable advantage over the magnetometer in this very kind of telegraphy, for the following reasons. The two opposite impulses that make up one simple signal are, in \textit{strength}, \textit{exactly equal}, so the second cancels exactly as much velocity as the first has produced. Even so, the needle cannot be absolutely at rest between signals, since it can be at rest only in its natural equilibrium position. Even if it is in this position \textit{before} a signal, it is displaced somewhat, however slightly, \textit{by} the signal itself, and the directive force acting on the needle then tends to bring it back. Even though one signal can thus give rise only to an extremely \SourceLeaf{378}slight movement, the accumulation of a large number of signals can result in a substantial displacement from the natural equilibrium position. There may consequently be enough motion between signals to make them somewhat less distinct. As a little thought shows, other things being equal this disturbance is more detrimental when the needle whose jerks carry the signals has a short swing duration than when it has a long one. The disturbance is therefore more marked in the magnetometer of the magnetic observatory than in the one with a twenty-five-pound needle that used to hang in the astronomical observatory. It is less marked still in the new instrument that has now taken its place, if the bar magnet in its reversed position is set up as a nearly astatic needle. Indeed, even after it has moved substantially away from its equilibrium position, the comparatively weak directive force drawing it back does not set it in motion in a way that seriously interferes with the signals. At the same time the current in the multiplier acts on it just as strongly, so that the jerks are just as large as if the needle belonged to an ordinary magnetometer.

A special device I recently had made is exceptionally useful in dealing with the drawbacks and inconveniences of untimely oscillations, both in this kind of telegraphy and in many other uses of magnetic instruments. I call this device a \textit{damper}, because it completely stops oscillations in a very short time that would otherwise continue for many hours, diminishing only very slowly. The damper, made for the time being only for the magnetometer of the magnetic observatory, does this exceptionally well. Even the largest oscillations die out completely in a few minutes. A similar device can be fitted to any oscillating needle, in a magnetometer or in the new instrument at issue here. It will have to form an essential part of every instrument intended to be used seriously for telegraphy by the method described here. A fuller explanation of this device would take us too far from the subject at hand.

\SourceLeaf{379}The new instrument has been given no particular name so far. From its most important use, one might call it an intensity meter. Since it serves for just as wide a range of precise magnetic measurements as the magnetometer, it might equally well lay claim to \textit{the same} name. The chief difference is that the new instrument is suspended from \textit{two} threads, thereby obtaining a \textit{new} directive force with which the magnetic directive force is commensurable. The other differences, in particular how the mirror is mounted and how the rotation of the individual parts relative to one another is measured, are necessary conditions that follow from the aims themselves. One might therefore call the new instrument a \textit{bifilar} or \textit{bipensil magnetometer} to distinguish it from the older instrument, the simple or unifilar magnetometer. I may venture to express my conviction that its wider adoption, especially its use in scheduled observations alongside the simple magnetometer at several places far apart, will soon be followed by substantial advances in our knowledge of the astonishing disturbances of the Earth’s magnetism.

%
\clearpage
\fancyhead[L]{\small DURATION OF A MAGNETIC NEEDLE’S SWING.}
\SourceLeaf{380}
\pdfbookmark[0]{Instructions for determining the duration of a magnetic needle’s swing. 1837}{en-schwingungsdauer-1837}\hypertarget{en-schwingungsdauer-1837}{}\zlabel{en-schwingungsdauer-1837}
\begin{center}
{\large INSTRUCTIONS FOR DETERMINING THE DURATION OF A MAGNETIC NEEDLE’S SWING.}
\par\medskip
Resultate aus den Beobachtungen des magnetischen Vereins. 1837. IV.
\end{center}

The problem these instructions are meant to help solve is of interest in several respects. Some knowledge of the duration of a swing, even if it is not yet very precise, is already needed to apply the directions for determining the needle’s position at rest (\textit{Res.} for 1836, II.). For finding the absolute intensity of the Earth’s magnetism, however, the swing duration determined with the greatest possible precision is an essential element. In its own right, too, carrying out the operations needed to determine the duration of a swing can be regarded as good preliminary training for astronomical observations. They are especially similar to observations of stellar transits with a meridian telescope, and they have the advantage that they admit of greater precision and can be performed at any hour one chooses, without interference from unfavourable atmospheric conditions. Such observations with the magnetometer therefore also seem particularly well suited to shedding light on a subject still insufficiently understood. The results of different observers at the meridian telescope show constant differences, which can only be due to the visual or the auditory impressions, or both, reaching consciousness at different times in different people and under different circumstances.

The duration of a needle’s swing is the interval between two successive extreme positions (elongations). Strictly speaking, the needle \SourceLeaf{381}does not dwell at all at any elongation. But since the speed of its movement decreases continuously until it vanishes and then increases again just as continuously, to our senses it appears to be at rest for a longer or shorter time around the instant of elongation. With short swing durations and large arcs, however, that apparent interval of rest can scarcely be recognised as such. In every case, directly perceiving the instant of elongation in this way falls far short of the precision of an indirect determination from corresponding observations. One takes the mean of the two times at which the same division of the scale appears on the telescope’s vertical thread on the outward and return passages.

As a rule, it is best to choose a scale mark at or near the middle of the arc of the swing. The motion is fastest there, which makes the timing itself most precise. Also, when several successive swings are observed, the intervals between the recorded times are then nearly equal. In particular cases, especially when the swing duration is very long, it may sometimes be advantageous to use a different point on the scale or even several different points. We can set that possibility aside here.

For small swings it is best to choose the very division mark nearest the middle. For larger swings, prefer the nearest mark at a multiple of five or ten on the scale, since it is easier to see. For very large swings, however, the middle of the scale passes through the field of view so quickly that the chosen point on the scale has to be made sufficiently conspicuous, for example by hanging a black thread that is not too fine over the scale.

If the crossing at the thread does not coincide exactly with a one-second tick, set the fraction according to the estimated ratio of the mark’s distances from the thread at the preceding and following ticks. This is just what most astronomers are accustomed to doing when observing with a meridian telescope. It is therefore distance that one divides directly. The division of time is indirect.

Determining the swing duration from a single swing can of course give only very limited precision. It is therefore always based on a larger number of successive swings. It is true that
\expandafter\def\csname HistoricalNoteText391\endcsname{If the parts of the swinging apparatus are not firmly connected to one another, the arcs of the swings always decrease rapidly and irregularly.}
\expandafter\def\csname HistoricalNoteText382\endcsname{It hardly needs to be said that when declination is undergoing strong changes in quick succession, \textit{very small} swings (which in themselves are already ill suited for determining the duration of a swing) may show a completely distorted duration.}
\SourceLeaf{382}the swing duration depends on variable elements and is therefore, strictly speaking, itself continually changing. Apart from quite unusual cases\HistoricalNote{382}, this variability can be regarded as quite imperceptible over an interval of appreciable length. In any case, the duration of one swing deduced from a substantial number of swings will correspond to the mean values of the individual elements in question over that time. Clearly there is no need at all to follow the needle’s movements continuously over such an interval. It is enough to know the times of the first and last elongations once the swing duration is known approximately enough to leave no doubt about the \textit{number} of swings during the elapsed interval. This is further helped by the fact that one always knows in advance whether this number is even or odd, according as the first and last elongations are of the same or different kinds.

If the duration of a swing is not too short, the elongations themselves (that is, the extreme scale readings) can also be recorded between crossings, so as to derive from them the amplitudes needed for a more precise calculation of the swing duration. Moreover, the successive decrease of these amplitudes itself gives rise to some noteworthy considerations.

An example will best show how to treat the observations to obtain results from them. For this purpose, the observations made on 29 November 1835 at the astronomical observatory’s magnetometer with a twenty-five-pound bar have been chosen. The following Table I. gives the raw observations first.

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{r|r||r|r||r|r||r|r}
& $1755.1$ && $497.8$ && $645.9$ && $1232.1$ \\[-4pt]
$21^{\mathrm{h}}55'26''9$ && $23^{\mathrm{h}}38'49''2$ && $1^{\mathrm{h}}10'12''6$ && $2^{\mathrm{h}}49'19''7$ & \\[-4pt]
& $266.0$ && $1502.2$ && $1341.5$ && $775.9$ \\[-4pt]
$56\quad8.4$ && $39\quad31.5$ && $54.2$ && $50\quad1.5$ & \\[-4pt]
& $1751.8$ && $500.1$ && $647.3$ && $1231.0$ \\[-4pt]
$51.2$ && $40\quad13.6$ && $11\quad37.0$ && $44.1$ & \\[-4pt]
& $268.5$ && $1499.1$ && $1339.4$ && $776.4$ \\[-4pt]
$57\quad33.0$ && $56.0$ && $12\quad18.4$ && $51\quad25.8$ & \\[-4pt]
& $1748.9$ && $502.6$ && $648.7$ && $1228.7$ \\[-4pt]
$58\quad15.5$ && $41\quad38.1$ && $13\quad1.3$ && $52\quad8.5$ & \\[-4pt]
& $271.6$ && $1496.5$ && $1337.0$ && $778.0$ \\[-4pt]
$57.4$ && $42\quad20.3$ && $43.0$ && $50.0$ & \\[-4pt]
& $1744.2$ && $506.0$ && $650.7$ && $1227.0$
\end{tabular}\endgroup
\end{center}

\SourceLeaf{383}These observations, as one can see, form four sets. The first column contains the times when scale mark 1000 crossed the thread, and the second contains the elongation readings. This time they begin with the elongation preceding the first crossing and end with the elongation following the last crossing. If the elongations are omitted from the observations, it is best to note at every crossing whether the numbers passing the thread were increasing or decreasing. The method followed in Göttingen is shown here.
\begin{center}
\begin{tabular}{l}
$21^{\mathrm{h}}55'26''9-$ \\
$\phantom{21^{\mathrm{h}}}56\quad8.4+$ \\
and so forth \\
$23^{\mathrm{h}}38'49''2+$ \\
and so on
\end{tabular}
\end{center}

This is necessary to distinguish which of the elongation times deduced from the crossings correspond to minima and which to maxima. In numbering the elongation times, we have adopted the practice of marking the former with even numbers and the latter with odd numbers. The elongation time $21^{\mathrm{h}}55'47''65$, deduced from the first two crossings, is therefore preceded by the number 0, and so on.

The following Table II. gives the next results calculated from the direct observations.
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|r||r|r|r}
0 & $21^{\mathrm{h}}55'47''65$ & $21^{\mathrm{h}}55'47''65$ & 277 & $1^{\mathrm{h}}10'33''40$ & $21^{\mathrm{h}}55'49''54$ \\
1 & $56\quad29.80$ & $47.62$ & 278 & $11\quad15.60$ & $49.56$ \\
2 & $57\quad12.10$ & $47.74$ & 279 & $11\quad57.70$ & $49.48$ \\
3 & $57\quad54.25$ & $47.71$ & 280 & $12\quad39.85$ & $49.45$ \\
4 & $58\quad36.45$ & $47.73$ & 281 & $13\quad22.15$ & $49.57$ \\[7pt]
147 & $23\quad39\quad10.35$ & $21\quad55\quad49.89$ & 418 & $2\quad49\quad40.60$ & $21\quad55\quad49.36$ \\
148 & $39\quad52.55$ & $49.91$ & 419 & $50\quad22.80$ & $49.38$ \\
149 & $40\quad34.80$ & $49.98$ & 420 & $51\quad4.95$ & $49.35$ \\
150 & $41\quad17.05$ & $50.05$ & 421 & $51\quad47.15$ & $49.37$ \\
151 & $41\quad59.20$ & $50.02$ & 422 & $52\quad29.25$ & $49.29$
\end{tabular}\endgroup
\end{center}

The second column gives the resulting elongation times. The numbers in the first column follow directly for the first five elongations. For the later ones they are found as follows.

\SourceLeaf{384}Comparing the. elongation 0 with 4 gives $42''20$ as an approximate swing duration. If we divide the interval between elongation 4 and the next one, $1^{\mathrm{h}}40'33''90$, by this value, and recall that the index of the latter must be odd, the quotient $142.983$ leaves no doubt that 143 swings must have elapsed between those two elongations. Indeed, if we assumed 141 or 145, the resulting swing duration would be $42''7936$ or $41''6131$, both too far from the approximate value $42''20$ to be admissible. Starting from 143 swings gives a duration of $42''1951$. This could be used as the basis for numbering the subsequent sets of observations, although in the present case, where there are no \textit{very} long interruptions, the first approximation already suffices throughout.

To obtain the swing duration more accurately, and even to detect its variation over the whole series of observations, one can first compare the first set with the second as follows. The duration of 147 swings is obtained from
\begin{center}
\begin{tabular}{rcl}
$0\text{—}147$ & $.\ .\ .\ .\ .$ & $1^{\mathrm{h}}43'22''70$\\
$1\text{—}148$ & & $\phantom{1^{\mathrm{h}}43'}22.75$\\
$2\text{—}149$ & & $\phantom{1^{\mathrm{h}}43'}22.70$\\
$3\text{—}150$ & & $\phantom{1^{\mathrm{h}}43'}22.80$\\
$4\text{—}151$ & & $\phantom{1^{\mathrm{h}}43'}22.75$
\end{tabular}
\end{center}
giving a mean of $1^{\mathrm{h}}43'22''74$, or the duration of one swing $=42''19551$. In the same way, the swing duration between the second and third sets is $=42''17654$, between the third and fourth $=42''17879$, and between the first and fourth, or the mean over the whole series, $=42''18344$.

This calculation can also be carried out in a slightly different form, with the added advantage of showing clearly the regular course of all the individual observations. One starts by reducing the individual elongation times to a common epoch using an approximate swing duration, calculating back from each time by the amount taken up by all the swings since that epoch, with the aid of this approximate value. One therefore subtracts from each number in the second
\SourceLeaf{385}column the product of this assumed value and the corresponding number in the first column. If the observations were absolutely accurate, and the swing duration exactly constant and exactly equal to the assumed value, all the numbers reduced in this way would be exactly equal. An increase in the numbers from one set to the next, on the other hand, shows that the swing duration used as the basis for that interval was too small, and conversely. The irregular fluctuations of the results within one and the same set give a measure of the accuracy of the observations themselves.

In our example, comparing the first elongation time with the last gives a swing duration $=42''18389$. The approximate value $42''18$ was used in its place to calculate the numbers in the third column. One can see at a glance that this swing duration is slightly too small for the interval from the first to the second set, but a little too large from the second to the third. and likewise from the third to the fourth. For accurate results, take the mean of the third-column numbers belonging to each set. These means
\begin{center}
\begin{tabular}{r}
$21^{\mathrm{h}}55'47''69$\\
$49.97$\\
$49.52$\\
$49.35$
\end{tabular}
\end{center}
can be regarded as more accurate values of the reduced times corresponding to the indices 2, 149, 279, 420. Thus from the first set to the second the observations run $2''28$ ahead of the assumed course over 147 swings, which amounts to $0''01551$ for one swing. The corrected value is therefore $42''19551$, in exact agreement with the value found above. Comparing the subsequent sets gives the same result.

The quality of the observations themselves is evident simply from looking at the numbers belonging to one set. It is nevertheless worth giving directions here for finding a more definite measure of accuracy in suitable cases. If we denote the mean error to be expected at a crossing by $\varepsilon$, the number of results belonging to a set by $s$, and the sum of the squares of the differences of those individual results
\SourceLeaf{386}from their mean by $q$, we may assume approximately
\[
\frac{(s-1)^2\varepsilon\varepsilon}{2s}=q
\]
or, if there are several sets,
\[
\varepsilon\varepsilon\sum\frac{(s-1)^2}{2s}=\sum q
\]
hence
\[
\varepsilon=\BareRoot{\frac{\sum q}{\sum\frac{(s-1)^2}{2s}}}
\]

In our example the differences from the mean for the first set are $0''04$, $0''07$, $0''05$, $0''02$, $0''04$, so $q=110$ if one takes a hundredth of a second as the unit. Further, $s=5$, hence $\frac{(s-1)^2}{2s}=\frac85$. For the three subsequent sets, with the same value of $s$, we have $q=190;\ 110;\ 50$. We therefore have
\[
\tfrac{32}{5}\varepsilon\varepsilon=460
\]
or
\[
\varepsilon=8.5,\qquad\text{that is, }\varepsilon=0''085.
\]

It must be noted, however, that the validity of this rule depends on several conditions that our example does not sufficiently meet. First, the approximate swing duration assumed in calculating the reduced numbers must be one that can be regarded, without appreciable error, as the true duration during each set. Second, the different sets that are combined must have been observed under nearly the same conditions, insofar as those conditions can affect the accuracy of observation. Neither holds in our example, so the calculation above should be regarded only as an illustration of the formula. For more accurate determinations, it is better first to make observations specifically for that purpose. Leaving a fuller treatment of this subject for the future, let it be noted here only that the accuracy of observation varies with the particular instrument and observer, the quality of the lighting on the scale, the speed of the swing and the kind of clock. Both a movement that is too fast and one that is too slow are less favourable to the accuracy of
\SourceLeaf{387}observation than a moderate speed. Observations made with a clock that ticks every second are less precise than those made with a chronometer that marks shorter intervals. In the most favourable circumstances the accuracy of these observations far exceeds that of the best observations with a meridian telescope.

As is well known, all else being equal, the smaller the arc of the swing, the shorter the swing duration. As the arc approaches zero without limit, the duration has a limiting value. If we denote this limiting value, or in the usual language the duration of an infinitesimally small swing, by $T$, and the duration corresponding to an arc $G$ by $T'$, we have the familiar expression
\[
T'=T(1+\tfrac14\sin\tfrac14G^2+\tfrac14.\tfrac9{16}\sin\tfrac14G^4+\tfrac14.\tfrac9{16}.\tfrac{25}{36}\sin\tfrac14G^6+\text{etc.})
\]

Given the small arcs to which one is confined when using the magnetometer, one can safely set aside terms of the fourth and higher orders. One can therefore also put $\frac{g}{8r}$ in place of $\sin\tfrac14G$, where $g$ is the part of the scale corresponding to the arc $G$, and $r$ is the horizontal distance from the midpoint of the scale to the mirror. We thus have $T'=T(1+\frac{gg}{256rr})$, or, to the same accuracy, $T=T'(1-\frac{gg}{256rr})$. In our example, measured in scale divisions or millimetres, $r=4775.9$. The arc of the swing between elongations 0 and 1 is $=1485.8$, so the reduction of the swing duration to that of an infinitesimally small swing is $=-0''01595$. The reductions for the second, third and fourth swings are similarly found to be $0''01590$, $0''01584$ and $0''01577$, respectively. The mean of the first four swing durations reduced to infinitesimally small swings is thus $=42''18414$.

This method, however, requires that the elongations be observed without interruption. When only the beginning and end of a series of swings have been observed, the reduction to infinitesimally small arcs may, if the arc has decreased only moderately in the meantime, be carried out if need be by taking a mean value of its magnitude. But reducing a longer series of such swings, in which the arc has decreased considerably, necessarily requires at least an approximately correct
\SourceLeaf{388}knowledge of the law governing the decrease. I therefore turn to the treatment of the observed elongations, the first results of which are given in Table III below.
\begin{center}
\fontsize{9}{11}\selectfont
$\left.\begin{array}{r|r|r|r}
0&1009.725&1487.45&3.17244\\
1&1009.525&1484.55&3.17160\\
2&1009.425&1481.85&3.17081\\
3&1009.475&1478.85&3.16992\\
4&1009.075&1474.95&3.16878
\end{array}\right\}3.170710$\\[6pt]
$\left.\begin{array}{r|r|r|r}
147&1000.575&1003.25&3.00141\\
148&1000.375&1000.55&3.00024\\
149&1000.225&997.75&2.99902\\
150&1000.200&995.20&2.99791\\
151&1000.400&992.20&2.99660
\end{array}\right\}2.999036$\\[6pt]
$\left.\begin{array}{r|r|r|r}
277&994.050&694.90&2.84192\\
278&993.875&693.15&2.84083\\
279&993.700&691.40&2.83973\\
280&993.450&689.50&2.83853\\
281&993.350&687.30&2.83715
\end{array}\right\}3.839630$\\[6pt]
$\left.\begin{array}{r|r|r|r}
418&1003.725&455.65&2.65863\\
419&1003.575&454.85&2.65787\\
420&1003.125&453.45&2.65653\\
421&1002.950&451.50&2.65466\\
422&1002.925&449.85&2.65307
\end{array}\right\}2.656152$
\end{center}

The first column contains the index of each elongation. The second gives the corresponding position of the needle at rest, by the formula $\tfrac14(a+2b+c)$, where $b$ is the observed elongation and $a$ and $c$ are the preceding and following ones (see \textit{Resultate} for 1836, II). The third column gives twice the distance of each elongation from the corresponding position at rest, or the arc that would have been described from that point in the absence of the causes tending to reduce it. This is $\tfrac12(a-2b+c)$ or $\tfrac12(2b-a-c)$, that is, the mean of the preceding and following arcs. The fourth column contains the logarithm of this number. Finally, alongside it is the mean of the fourth-column numbers belonging to each set.

All experience agrees in indicating that, at least over a moderately long time, one may regard the numbers in the third column as decreasing in geometric progression,
\SourceLeaf{389}and hence their logarithms as decreasing in arithmetic progression, or at least accept this as the most plausible approximation. The small irregularities found in comparing successive numbers within a set are attributable only to unavoidable small errors of observation or small chance disturbances. Their detrimental influence is reduced as far as possible by treating the means in the fifth column as belonging to the corresponding middle indices, and then deducing from them the course over the whole series of observations.

We accordingly have the following logarithms of the amplitudes for the elongations
\begin{center}
\begin{tabular}{rcl}
$2$ & $.\ .\ .\ .\ .\ .\ .\ .\ .\ .$ & $3.170710$\\
$149$ & $.\ .\ .\ .\ .\ .\ .\ .\ .\ .$ & $2.999036$\\
$279$ & $.\ .\ .\ .\ .\ .\ .\ .\ .\ .$ & $2.839630$\\
$420$ & $.\ .\ .\ .\ .\ .\ .\ .\ .\ .$ & $2.656152$
\end{tabular}
\end{center}

The logarithm therefore decreased over 147 swings from the first set to the second by $0.171674$. Spread uniformly, that amounts to $0.00116785$ per swing. I call this quotient the \textit{logarithmic decrement}. From the second to the third set it is found to be $=0.00122620$, and from the third to the fourth $=0.00130126$. At least in this case the decrease is not far from uniform. I shall return below to the variability of the logarithmic decrement.

Now, on the assumption that the amplitudes over a series of swings have decreased in geometric progression, it is easy to reduce the swings to infinitesimally small ones. Let $g$ be the magnitude of the first swing in scale divisions, $g^0$ the magnitude of the last, and $\theta$ the exponent of the geometric progression, so that $g^0=g\theta^\mu$, where $\mu$ is the number of swings. Then the reduction of the first swing duration to that of an infinitesimally small swing is
\[
-\frac{Tgg}{256rr},
\]
that of the second is
\[
=-\frac{Tgg\theta\theta}{256rr}
\]
and so on. The sum of them all is therefore
\[
=-\frac{T(gg-g^0g^0\theta\theta)}{256rr(1-\theta\theta)}
\]

\SourceLeaf{390}If we denote by $h$ and $h^0$ the amplitudes corresponding to the initial and final elongations, calculated in the same way as in Table III, then $h=\tfrac12(\frac{g}{\theta}+g)$, $h^0=\tfrac12(g^0+g^0\theta)$, and hence the sum above is
\[
=-\frac{T(hh-h^0h^0)}{64rr}.\frac{\theta\theta}{(1+\theta)^2(1-\theta\theta)}
\]

In all the cases under consideration, $\theta$ differs little from unity, so the logarithmic decrement, for which we write $\lambda$, is a small fraction, $=\log\frac1\theta$. If $m$ denotes the modulus of the system of logarithms, the second factor in that expression has the following series expansion
\[
\frac{\theta\theta}{(1+\theta)^2(1-\theta\theta)}=\frac{m}{8\lambda}-\tfrac5{96}.\frac{\lambda}{m}+\tfrac{37}{2880}(\frac{\lambda}{m})^3\ \text{etc.}
\]
For sufficient accuracy we may replace that factor by just its first term $\frac{m}{8\lambda}$. The reduction of the total duration of the $\mu$ swings is therefore
\[
=-\frac{Tm(hh-h^0h^0)}{512rr\lambda}
\]
and the reduction of the average for one swing is
\[
=-\frac{Tm(hh-h^0h^0)}{512rr\lambda\mu}
\]

For the reasons given above, it makes no difference in these formulas whether we use the corrected or the uncorrected value of $T$. In our example we obtain the following values for the reduction
\begin{center}
\fontsize{9}{11}\selectfont
\begin{tabular}{r|r|r|r}
& \multicolumn{1}{c|}{For the full} & \multicolumn{1}{c|}{For one} & \multicolumn{1}{c}{Reduced}\\
& \multicolumn{1}{c|}{interval} & \multicolumn{1}{c|}{swing} & \multicolumn{1}{c}{value}\\[5pt]
$2\ .\ .\ .\ .\ 149$ & $-1''6111$ & $-0''01096$ & $42''18455$\\
$149\ .\ .\ .\ .\ 279$ & $-0.6624$ & $-0.00510$ & $42.17144$\\
$279\ .\ .\ .\ .\ 420$ & $-0.3285$ & $-0.00233$ & $42.17646$
\end{tabular}
\end{center}

The decrease in the arc of swing is of interest in several other respects besides its bearing on a more accurate calculation of the swing duration. We must first distinguish the external circumstances in which the needle swings.

\SourceLeaf{391}If the apparatus is properly set up and in perfectly good condition\HistoricalNote{391}, and there is nothing in its immediate surroundings that must appreciably damp its swinging motion, the arcs of swing always decrease very slowly. The decrease is regular in the sense that, for a moderate length of time at least, it follows a geometric progression, so the logarithmic decrement is nearly constant. In our example this logarithmic decrement changes over nearly six hours only from $0.00117$ to $0.00130$, or the decrease in the arc from one swing to the next varied from $\tfrac1{371}$ to $\tfrac1{334}$. Yet experience shows that very different values of the logarithmic decrement occur very often. In the same apparatus it can rise to around $0.00300$, and at other times it falls to $0.00030$ and, in rare cases, even lower. In our experience, however, the changes are always gradual. This decrease can therefore hardly be attributed to air resistance alone. The actual cause of these variations has so far eluded our many repeated experiments, and we therefore very much hope that observers elsewhere will give particular attention to this still puzzling phenomenon. We have noticed one circumstance so often in these experiments that we can hardly still regard it as accidental, although any causal connection remains entirely unexplained. The \textit{very} small values of the logarithmic decrement always occur only when the sky is overcast, whereas the very large ones generally occur only when it is clear. We may add, for good measure, that the apparatus is suspended from a metal wire rather than a silk thread, and that these experiments were carried out only on windless days. Both hygrometric effects and drafts are therefore out of the question in these two respects.

If, on the other hand, the needle is surrounded by a multiplier that forms part of a closed circuit, there is an additional cause for the decrease in the arcs of swing. The motion of the needle induces a galvanic current in the circuit. The current is strongest when the
\expandafter\def\csname HistoricalNoteText393\endcsname{Whatever means are used for this, one cannot expect to produce strictly \textit{pure} swings about a vertical axis. For this reason alone, one should not expect the results to agree with the utmost precision, which in any case is unnecessary here.}
\expandafter\def\csname HistoricalNoteText392\endcsname{It is not exactly the same in all experiments, since the effect of the multiplier combines with a quantity that is not itself invariable, as noted above. The effect of the multiplier itself also depends in part on the conductivity of the wire, which varies with temperature.}
\SourceLeaf{392}swinging velocity of the needle is greatest. It reverses direction as soon as the needle does. The reaction of this current on the needle, however, always consists in a reduction of the needle’s swinging velocity, and theory shows that this too must cause the arc of swing to decrease in a very nearly geometric progression. Since the intensity of the induced current also depends on the resistance offered by the \textit{whole} circuit, the increase in the logarithmic decrement produced by the multiplier is greatest when the circuit is closed immediately beyond it. The larger the part added to the circuit, the smaller the increase. With an open circuit there is no effect at all, and the logarithmic decrement is the same as if the multiplier had been removed altogether. The apparatus used for the observations above has a multiplier with 610 turns. If its circuit is closed without adding anything further, the logarithmic decrement rises to about $0.02400$\HistoricalNote{392}, so that the arc of swing is reduced by half in only about 9 minutes. With the circuit open and with a value of the logarithmic decrement such as the observations above gave, this takes about three hours. In the case of the four-pound needle at the magnetic observatory, closing the circuit of a multiplier with 536 turns produces a logarithmic decrement of nearly the same magnitude. Since that needle has a swing duration of $21''6$, however, the arc of swing is already halved after $4\tfrac12$ minutes. With such strong damping, once the needle has settled, no appreciable swings can develop unless there are extraordinary disturbances from outside or unusually large and rapid changes in declination. Besides its countless other uses, such a powerful multiplier therefore offers the important advantage of greatly facilitating the scheduled observations and making all other means of bringing the needle to rest unnecessary.

The device mentioned above [p. 372 of this volume] under the name of a damper produces this effect to a much greater degree. The damper made for the magnetome\SourceLeaf{393}ter of the magnetic observatory consists of two oblong rectangular copper frames, each weighing 13 pounds. They can be slid like a lining into the wooden frames of the two halves of the multiplier. This device proves extremely useful in very many cases, and a similar accessory has already been supplied with several magnetometers delivered by Mr. \textsc{Meyerstein} to observers elsewhere. A few remarks on it will therefore be in place here.

First of all, anyone who intends to use such an apparatus will want to know its damping strength in numbers. The needle is first set swinging through very large arcs\HistoricalNote{393}. The elongations are recorded as soon as they fall within the scale and for as long as the arc of swing still has an appreciable magnitude. If $g$, $g'$, $g''$, $g'''$ and so on are the resulting amplitudes in scale divisions, the differences of their logarithms $\log g-\log g'$, $\log g'-\log g''$, $\log g''-\log g'''$ and so on give just as many determinations of the logarithmic decrement. When the declination is changing appreciably, this change is eliminated, on the assumption that it is uniform during the observations, by using the formulas
\[
\log(g+g')-\log(g'+g''),\quad \log(g'+g'')-\log(g''+g''')\text{ and so on}
\]
As is easy to see, this comes to the same thing as the procedure given above [p. 383 of this volume].

One of the experiments carried out on January 9, 1838, gave, for example, the following results
\begin{center}
\begin{tabular}{r|r|r|r}
Elongations&Amplitudes&Logarithms&Differences\\
$134.0$&&&\\[-3pt]
&$1057.7$&$3.02436$&\\[-3pt]
$1191.7$&&&$0.31137$\\[-3pt]
&$516.4$&$2.71299$&\\[-3pt]
$675.3$&&&$0.30850$\\[-3pt]
&$253.8$&$2.40449$&\\[-3pt]
$929.1$&&&$0.31141$\\[-3pt]
&$123.9$&$2.09307$&\\[-3pt]
$805.2$&&&
\end{tabular}
\end{center}
\SourceLeaf{394}Thus the mean logarithmic decrement was $=0.31043$. The other formulas give
\[
\log\frac{1574.1}{770.2}=0.31043,\quad \log\frac{770.2}{377.7}=0.30945
\]
and hence a mean of $0.30994$. In these experiments the multiplier circuit was open, so the damper alone was acting. Other experiments on the same day, in which the multiplier circuit was closed as well, gave a logarithmic decrement $=0.33570$.

Since copper, when it is not entirely pure, can exert a direct magnetic influence, however weak, it is inadvisable to use the damper for observations aimed at determining the absolute declination before making sure that there is no appreciable influence of this kind. To find out, one observes the position of the needle alternately with and without the damper while simultaneously observing the position of a second needle at a suitable distance, so that changes in declination during the observations can be accounted for. In the absence of a second magnetometer, one can eliminate these changes, though less reliably, by taking the alternating readings at nearly equal intervals and comparing each position without the damper with the mean of the preceding and following positions with the damper, and vice versa. In making the damper for the magnetic observatory here, Mr. \textsc{Meyerstein} took the precaution of using only completely new files. The finished damper was then left for a considerable time in dilute hydrochloric acid, then put in an alkaline solution and finally rinsed with water. Experiments of the kind described showed no appreciable influence of this damper on the position of the needle.

What would hold strictly if the arc of swing always stayed the same undergoes several modifications in the actual case, where the arc of swing continually decreases. These deserve a somewhat closer look here, if only to determine precisely under what circumstances they may be regarded as imperceptible.

A decrease in the arc of swing in geometric progression presupposes a force opposing the motion at each instant, in simple proportion to
\expandafter\def\csname HistoricalNoteText395\endcsname{\textit{Strictly} speaking, both hold only for infinitesimally small swings.}%
\SourceLeaf{395}its velocity\HistoricalNote{395}. The general equation for the swinging motion therefore has the following form if we neglect quantities of the third order with respect to the arc of swing
\[
0=\frac{\mathrm{d}\mathrm{d}x}{\mathrm{d}t^2}+nn(x-p)+2\epsilon.\frac{\mathrm{d}x}{\mathrm{d}t}
\]
Here $x$ denotes the scale division marking the position of the needle at time $t$, and $p$ the scale division corresponding to the position of rest. The quantities $nn$ and $2\epsilon$ denote the magnetic directive force and the retarding force, both divided by the needle’s moment of inertia. The complete integral of this equation is
\[
x=p+Ae^{-\epsilon t}\sin\BareRoot{(nn-\epsilon\epsilon)}.(t-B)
\]
where $e$ is the base of the natural logarithms and $A$ and $B$ are the two arbitrary constants introduced by integration. Without the retarding force the integral would be
\[
x=p+A\sin n(t-B)
\]
Thus the needle oscillates periodically about the point $p$ in the former case as in the latter, but there is a twofold difference. In the second case the greatest deviation from the centre, or half the amplitude, is constant $=A$, whereas in the first it decreases in geometric progression. And in the first case the argument of the periodic function increases more slowly than in the second. If we set the swing duration in the second case, where it depends only on the magnetic directive force, $=T$, and in the first $=T'$, then, taking $\pi$ in its usual sense, we have
\[
nT=\pi,\quad \BareRoot{(nn-\epsilon\epsilon)}.T'=\pi
\]
If for brevity we write $n'$ in place of $\BareRoot{(nn-\epsilon\epsilon)}$ and introduce an auxiliary angle $\varphi$ so that
\[
\sin\varphi=\frac{\epsilon}{n},\quad \cos\varphi=\frac{n'}{n},\quad \operatorname{tang}\varphi=\frac{\epsilon}{n'}
\]
and if, as above, we denote the logarithmic decrement by $\lambda$ and the modulus of the system by
\SourceLeaf{396}$m$, we obtain
\[
\begin{gathered}
T'=\frac{T}{\cos\varphi}\\
\frac{\lambda}{m}=\epsilon T'=n'\operatorname{tang}\varphi.T'=\pi\operatorname{tang}\varphi
\end{gathered}
\]
and consequently
\[
\operatorname{tang}\varphi=\frac{\lambda}{m\pi}=\frac{\lambda}{1.364376}
\]
For $\lambda=0.02400$ and $T=42''18$ these formulas give $\varphi=1^0\,0'\,28''$ and $T'=42''18653$. Merely closing the multiplier circuit therefore produces only a slight increase in the swing duration. On the other hand, if we set $T=20''60$, the figures found above when the damper was used alone or together with the multiplier give
\begin{center}
\begin{tabular}{r|r|r}
$\lambda=0.30994$&$\varphi=12^0\,47'\,54''$&$T'=21''12484$\\
$\lambda=0.33570$&$\varphi=13\quad49\quad22$&$T'=21.21439$
\end{tabular}
\end{center}

The observations agree with this calculated increase in swing duration as closely as one could expect from the small number of swings to which one must confine oneself here.

When the arcs of swing decrease, the true times of the elongations differ slightly from the times derived from corresponding positions. With logarithmic decrements as large as those found when a damper is used, this difference becomes fairly substantial.

In the integral given above, $B$ evidently denotes the time of a passage through the position of rest $p$. Since the choice of the instant from which time is reckoned makes no difference, we shall set $B=0$ for greater simplicity. Our formula then becomes
\[
x=p+Ae^{-\epsilon t}\sin n't
\]
The next passage through $p$ after the one at $t=0$ takes place at $n't=180^0$, or $t=T'$. The time of the elongation obtained simply from these corresponding observations is therefore $t=\tfrac12T'$, whereas the needle actually comes to a stop earlier. For $\frac{\mathrm{d}x}{\mathrm{d}t}=0$ we have
\[
0=Ae^{-\epsilon t}(-\epsilon\sin n't+n'\cos n't)
\]
\SourceLeaf{397}Hence
\[
\operatorname{cotang}n't=\frac{\epsilon}{n'}=\operatorname{tang}\varphi
\]
The first positive value is therefore $n't=\tfrac12\pi-\varphi$, and $t=\tfrac12T'-\frac{\varphi T'}{\pi}$, or, with $\varphi$ expressed in degrees,
\[
t=\tfrac12T'-\frac{\varphi}{180^0}.T'
\]

The same difference evidently occurs at the next elongation. From the figures given above it is found to be $=0''23$ for the twenty-five-pound bar with the multiplier in use, $=1''50$ for the magnetometer of the M. O. with the damper alone, and $=1''63$ when the damper and multiplier are used together.

The actual stops occur earlier than the instants inferred from successive passages through the position of rest $p$ by a constant time independent of the size of the arc of swing. We may therefore simply retain the latter instants, since only the \textit{differences} between the elongation times matter when determining the swing duration. We must take care, however, to choose the point $p$ itself or a point very close to it for observation, and have all the more reason to exclude small arcs of swing. With such arcs and large logarithmic decrements even a slight departure from the correct $p$ would produce an appreciable error. Though that condition is easy to meet, it may still be worth giving the general formula here for the error in the elongation times inferred from corresponding passages.

Let $u$ be half the interval between two corresponding passages through a point $x$, and let $\tfrac12T'-\delta$ be the mean of the passage times, or the elongation time inferred from them. The passage times themselves are then $\tfrac12T'-u-\delta$ and $\tfrac12T'+u-\delta$, so we have
\[
\begin{aligned}
x&=p+Ae^{-\epsilon(\tfrac12T'-u-\delta)}\sin n'(\tfrac12T'-u-\delta)\\
x&=p+Ae^{-\epsilon(\tfrac12T'+u-\delta)}\sin n'(\tfrac12T'+u-\delta)
\end{aligned}
\]
from which it follows, since $\tfrac12n'T'=\tfrac12\pi$, that
\[
e^{2\epsilon u}\cos n'(u+\delta)=\cos n'(u-\delta)
\]
\SourceLeaf{398}and hence
\[
\operatorname{tang}n'\delta=\frac{e^{2\epsilon u}-1}{(e^{2\epsilon u}+1)\operatorname{tang}n'u}
\]

For $u=\tfrac12T'$ this formula gives $\delta=0$. This is the case in which the position of rest $p$ itself is chosen for the passages. An infinitesimally small value, on the other hand, corresponds to the true stopping point, and here the formula gives
\[
\operatorname{tang}n'\delta=\frac{\epsilon}{n'}=\operatorname{tang}\varphi
\]
Thus $\delta=\frac{\varphi}{n'}=\frac{\varphi T'}{\pi}$, in agreement with what was found above.

Finally, when the arcs of swing decrease, the calculation of the observations relating to the needle’s position of rest also needs a modification. It becomes appreciable, of course, only when the swings diminish very substantially.

The positions of the needle $x$, $x'$, corresponding to two times $t$, $t+T'$ separated by one swing duration, have the values
\[
\begin{aligned}
x&=p+Ae^{-\epsilon t}\sin n't\\
x'&=p+Ae^{-\epsilon t-\epsilon T'}\sin(n't+n'T')
\end{aligned}
\]
or, since $n'T'=\pi$,
\[
x'=p-Ae^{-\epsilon t-\epsilon T'}\sin n't
\]
or, if as above we denote by $\theta$ the fraction whose Briggs logarithm is $-\lambda$ and whose natural logarithm is therefore $\epsilon T'$,
\[
x'=p-\theta Ae^{-\epsilon t}\sin n't
\]

It is clear, then, that to find $p$ we can no longer take the arithmetic mean of $x$ and $x'$. We must divide the difference between $x$ and $x$ in the ratio of 1 to $\theta$. This gives
\[
p=\frac{\theta x+x'}{1+\theta}=x+\frac{1}{1+\theta}.(x'-x)=x'-\frac{\theta}{1+\theta}.(x'-x)
\]
Since in these observations the difference $x'-x$ is always very small, for ease of calculation we may allow ourselves to use in place of $\frac{\theta}{1+\theta}$ a nearby fraction expressed in small numbers.
\SourceLeaf{399}For example, for $\lambda=0.30994$ we may use, in place of the more accurate value $0.3288$, the approximation $\tfrac13$.

The question now arises at what instant this result is to be regarded as valid. When the arcs of swing decrease only very slowly, the simple mean of the scale readings is taken to correspond to the simple mean of the times. It might likewise seem that when the difference between the positions is divided unequally, the time interval should be divided in the same ratio, so that the position $x+\frac{x'-x}{1+\theta}$ would be valid at $t+\frac{T'}{1+\theta}$. This is theoretically incorrect, however, and a closer examination, though of no practical consequence in ordinary cases, may still deserve a place here on theoretical grounds.

Evidently the instant at which the result holds matters only insofar as we are unwilling to regard the magnetic declination as constant during the interval between the two records. We can always regard it as changing uniformly during that interval, however, and must do so if the calculation is to be given a definite basis\quad In this case our fundamental equation thus has the form
\[
0=\frac{\mathrm{d}\mathrm{d}x}{\mathrm{d}t^2}+nn(x-p-\alpha t)+2\epsilon.\frac{\mathrm{d}x}{\mathrm{d}t}
\]
whose complete integral is
\[
x=p-\frac{2\alpha\epsilon}{nn}+\alpha t+Ae^{-\epsilon t}\sin n'(t-B)
\]
if, as above, $n'$ stands for $\BareRoot{(nn-\epsilon\epsilon)}$. If $x'$ then denotes the position at time $t+T'$, we obtain, with $\theta$ in its previous sense,
\[
x'=p-\frac{2\alpha\epsilon}{nn}+\alpha t+\alpha T'-\theta Ae^{-\epsilon t}\sin n'(t-B)
\]
and consequently
\[
\frac{\theta x+x'}{1+\theta}=p-\frac{2\alpha\epsilon}{nn}+\alpha t+\frac{\alpha T'}{1+\theta}
\]
This result is therefore the position of rest at the time
\[
t+\frac{T'}{1+\theta}-\frac{2\epsilon}{nn}=t+\frac{T'}{1+\theta}-\frac{\sin2\varphi.T'}{\pi}
\]
Thus for $\lambda=0.30994$ the time for which the result calculated by the above rule holds is $=t+0.5337T'$, and for $\lambda=0.33570$ it is $=t+0.5365T'$.
\SourceLeaf{400}We see, then, that even with such strong damping the instant for which the result holds differs only slightly from the simple mean of the times.

Everything developed so far rests on the assumption that $\epsilon$ is smaller than $n$. In the opposite case the integral of the fundamental equation takes another form. In place of the term $Ae^{-\epsilon t}\sin\BareRoot{(nn-\epsilon\epsilon)}.(t-B)$, when $\epsilon$ is greater than $n$, we obtain two terms of the form
\[
Ae^{-(\epsilon+\BareRoot{(\epsilon\epsilon-nn)})t}+Be^{-(\epsilon-\BareRoot{(\epsilon\epsilon-nn)})t}
\]
and when $\epsilon=n$, a term of the following form
\[
(A+Bt)e^{-\epsilon t}
\]

In either case the motion has nothing periodic about it, and the position approaches the position of rest asymptotically. For our damper $\frac{\epsilon}{n}=0.22152$, so a damper acting more than $4\tfrac12$ times as strongly would have to be used to produce that effect. Merely increasing the amount of metal in the same proportion would evidently be insufficient, since the extra metal would have to be added on the outside and the outer layers of the metal frame contribute relatively less to the inductive effect than the inner layers. It would, in fact, be inadvisable to use damping strong enough for the motion to cease to be periodic. For one thing, as soon as $\epsilon$ exceeds the limiting value $n$, the approach to the position of rest becomes slower again. For another, we would lose the essential advantage of being able to calculate the position of rest conveniently from any two records separated by $T'$.

%
\clearpage
\fancyhead[L]{\small OBSERVING DEFLECTIONS.}
\SourceLeaf{401}
\pdfbookmark[0]{On a way to make deflections easier to observe. 1839}{en-ablenkungen-1839}\hypertarget{en-ablenkungen-1839}{}\zlabel{en-ablenkungen-1839}
\begin{center}
{\large ON A WAY\par\medskip TO MAKE DEFLECTIONS EASIER TO OBSERVE.}
\par\medskip
Resultate aus den Beobachtungen des magnetischen Vereins. 1839. II.
\end{center}
\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{1.}{en-ablenkungen-art-1}\centerline{\textbf{1.}}\nobreak\smallskip
If, in addition to the Earth’s magnetic force, another force acts steadily on the needle of a magnetometer in a direction inclined to the magnetic meridian, the needle takes up a new equilibrium position. The magnitude of the deflection can serve to measure the additional force. For the deflection to be measurable, the new equilibrium position must still lie within the scale. And if one cannot or does not wish to wait for the needle to come completely to rest, the remaining swings must also stay within the limits of the scale. Suppose the needle was at rest while the Earth’s magnetism alone acted on it, and the additional force is then brought into full effect all at once. The needle begins a swing whose midpoint is the new equilibrium position. Its former position is one point of elongation, and the other falls just as far from the midpoint on the opposite side. If the new equilibrium position is within the scale but close to its limit, then with the arc of swing decreasing slowly, and without artificial aids, one would have to wait a long time before that point could be determined in this way. In every case, however, the hourly change in declination alone would greatly diminish the reliability and usefulness of the determination, and the determination would be rendered almost entirely useless
\expandafter\def\csname HistoricalNoteText404\endcsname{Resultate, 1837. IV. [p. 383 of this volume.]}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{#1.}{en-ablenkungen-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}%
\SourceLeaf{402}in cases where the strength of the additional force changes considerably even in a short time, as with galvanic currents.

\Article{2}
The following simple procedure remedies this difficulty. First let the additional force act for only a third of the swing duration. Then suspend it for an interval of the same length, and only then let it act continuously. For example, suppose the swing duration of the magnetometer needle is 30 seconds and we wish to measure the deflection produced by a galvanic current. Close the circuit at a beat of the seconds clock, which is counted as 0, open it again at $10''$, and close it again at $20''$ and leave it closed. If the deflection is to be produced by a magnetic bar laid at a particular spot, approach the spot, which has been marked beforehand precisely and conveniently, with the bar initially held vertically. Lay it down abruptly at $0''$, stand it up again just as quickly at $10''$, and lay it down a second time at $20''$ and leave it there. The result is that for the first 10 seconds the needle approaches the position corresponding to the deflection from its original position of rest with increasing speed. At $10''$ it has reached exactly the midpoint between the two positions. During the second 10 seconds it covers the other half of the distance with slowing motion, so that at 20 seconds it will have reached the new position and lost all motion.

It is easy to see that in much the same way the needle can be moved from one stationary deflected position to the opposite one so that it is motionless there. Let the deflecting force act in the opposite direction for a third of the swing duration, then in its previous direction again for just as long, and then reverse it once more. With galvanic currents a suitable commutator makes the reversal nearly instantaneous. With deflecting magnetic bars a quick half-turn, most conveniently a horizontal one, brings the north pole of the bar to the place of the south pole.

Finally, once the deflection has been observed, it is clear that the needle can be brought to rest again in the undisturbed magnetic meridian in the same way. One need only suspend the deflecting force first for a third of the swing du\SourceLeaf{403}ration, then let it act again for just as long, and finally let it cease.

\Article{3}
The procedure described rests on the assumption that

\textit{first}, the needle swings in such a way that its distance from the midpoint of the swing, as long as that midpoint is itself unaltered, remains proportional to the sine of an angle that changes uniformly and increases by $180^0$ during one swing duration, and

\textit{second}, the additional force leaves the swing duration unchanged.

Insofar as the two assumptions fail to hold \textit{with absolute precision}, and in carrying out the procedure the reversals can neither be quite instantaneous nor the prescribed intervals kept with absolute accuracy, the needle will indeed seldom be found perfectly at rest at the end of the operation. For practical purposes, however, it is enough if the remaining motion is so slight that one can at once begin to observe the true equilibrium position in the usual way.

Under the circumstances in question, these assumptions can depart only very slightly from the truth. The applicability of the magnetometer itself depends on the additional force producing only a moderate deflection. With such a deflection, apart from an exception to be mentioned shortly, the law in the first assumption holds with sufficient accuracy. The change in swing duration caused by the deflecting force is quite imperceptible if the force acts perpendicular to the magnetic meridian, as it almost always does. Even if it acted in an oblique direction, however, provided that it was only a small fraction of the Earth’s magnetic force, the resulting change in swing duration would still be quite immaterial over the short time of the operation.

There is just one exception, namely when the needle swings under the influence of a damper that substantially reduces the size of the arc of swing. In that case the law above no longer holds, and following the procedure described above exactly would fail to achieve the desired result. On the other hand, the
\SourceLeaf{404}difficulty noted in Article 1 is then much less serious, since a powerful damper brings the needle to rest of itself in a moderate time. Yet in this case the procedure requires only a modification to achieve the same result. Since it is always desirable to avoid any unnecessary loss of time, it is worthwhile from both a practical and a theoretical point of view. to consider the question in full generality.

\Article{4}
We must first solve the following general problem.

A magnetic bar swings while the forces acting on it are repeatedly changed. The swing duration and the logarithmic decrement\HistoricalNote{404} nevertheless remain unchanged, and the arcs of swing remain small enough for quantities of the third order to be neglected. From the initial state of motion we are to deduce the state after the final change.

Let $T$ be the swing duration, $\epsilon$ the logarithmic decrement, $e$ the base of the hyperbolic logarithms, $m$ the modulus of the Briggs logarithms, and $\pi$ the ratio of the circumference of a circle to its diameter. Set
\[
n=\frac{\pi}{T},\qquad \epsilon=\frac{\lambda}{mT}
\]
Under the assumptions above, the position $x$ at time $t$ is accordingly given by the formula
\[
x=p+Ae^{-\epsilon t}\sin(nt-B)
\]
which can also be written in the form
\[
x=p+ae^{-\epsilon t}\cos nt+be^{-\epsilon t}\sin nt
\]
where $p$ denotes the equilibrium position, and the coefficients $a,b$ remain constant as long as $p$ is constant. This gives the velocity as
\[
\frac{dx}{dt}=-e^{-\epsilon t}(na\sin nt+\epsilon a\cos nt-nb\cos nt+\epsilon b\sin nt)
\]
or, if we introduce an auxiliary angle $\varphi$ such that $\frac{\epsilon}{n}=\operatorname{tang}\varphi$,
\SourceLeaf{405}\[
\frac{dx}{dt}=-\frac{ne^{-\epsilon t}}{\cos\varphi}(a\sin(nt+\varphi)-b\cos(nt+\varphi))
\]
We write $ae^{-\epsilon t}\cos nt+be^{-\epsilon t}\sin nt$ as $u$, so that $x=p+u$.

Now let $t',t'',t'''$ be the particular values of $t$ at which the acting force is changed. Let the particular values of $p,a,b$ in the different time intervals be as follows
\[
\begin{array}{lll}
p^0,\ a^0,\ b^0&\text{before}&t'\\
p',\ a',\ b'&\text{from}&t'\ \text{to}\ t''\\
p'',\ a'',\ b''&\text{from}&t''\ \text{to}\ t'''\\
p''',\ a''',\ b'''&\text{after}&t'''
\end{array}
\]
Finally, let the general expression for $u$, when the particular values of $a$ and $b$ are substituted, become $u^0,u',u'',u'''$, so that before the first change $x=p^0+u^0$, from then until the second $x=p'+u'$, and so on.

Since the instant $t'$ is both the last of the first time interval and the first of the following one, at $t=t'$ both $x$ and $\frac{dx}{dt}$ must take the same values whether we substitute for $p,a,b$ in the general expressions above the values $p^0,a^0,b^0$ or $p',a',b'$.

Thus
\[
\begin{aligned}
0&=p'-p^0+(a'-a^0)e^{-\epsilon t'}\cos nt'+(b'-b^0)e^{-\epsilon t'}\sin nt'\\
0&=(a'-a^0)\sin(nt'+\varphi)-(b'-b^0)\cos(nt'+\varphi)
\end{aligned}
\]
from which we easily deduce
\[
\begin{aligned}
a'-a^0&=-\frac{p'-p^0}{\cos\varphi}.e^{\epsilon t'}\cos(nt'+\varphi)\\
b'-b^0&=-\frac{p'-p^0}{\cos\varphi}.e^{\epsilon t'}\sin(nt'+\varphi)
\end{aligned}
\]
and hence
\[
u'=u^0-\frac{p'-p^0}{\cos\varphi}.e^{-\epsilon(t-t')}\cos(n(t-t')-\varphi)
\]
In the same way we obtain
\[
\begin{aligned}
u''&=u'-\frac{p''-p'}{\cos\varphi}.e^{-\epsilon(t-t'')}\cos(n(t-t'')-\varphi)\\
u'''&=u''-\frac{p'''-p''}{\cos\varphi}.e^{-\epsilon(t-t''')}\cos(n(t-t''')-\varphi)
\end{aligned}
\]
and so on if further changes in the forces producing the motion occur.

\SourceLeaf{406}The initial state of motion thus determines each subsequent state.

\Article{5}
In the case under investigation we must set $p''=p^0$ and $p'''=p'$. This gives
\[
\begin{aligned}
u'''={}&u^0-\frac{p'-p^0}{\cos\varphi}.e^{-\epsilon t}.\\
&.\{e^{\epsilon t'}\cos(n(t-t')-\varphi)-e^{\epsilon t''}\cos(n(t-t'')-\varphi)\\
&\qquad+e^{\epsilon t'''}\cos(n(t-t''')-\varphi)\}
\end{aligned}
\]
If we set
\[
\begin{aligned}
e^{-\epsilon(t''-t')}\cos n(t''-t')-1+e^{\epsilon(t'''-t'')}\cos n(t'''-t'')&=f\\
e^{-\epsilon(t''-t')}\sin n(t''-t')\phantom{-1}{}-e^{\epsilon(t'''-t'')}\sin n(t'''-t'')&=g
\end{aligned}
\]
the formula becomes
\[
\begin{aligned}
u'''={}&u^0-\frac{p'-p^0}{\cos\varphi}.e^{-\epsilon(t-t'')}.\{f\cos(n(t-t'')-\varphi)\\
&\qquad-g\sin(n(t-t'')-\varphi)\}
\end{aligned}
\]
It follows that if the intervals $t''-t',t'''-t''$ are chosen so that $f=0$ and $g=0$, then in general
\[
u'''=u^0
\]
or $a'''=a^0,b'''=b^0$.

Thus if the needle was at rest at $p^0$ before the changes, it will be at rest at $p'$ after them. In the opposite case, at every instant after the three changes the needle will have exactly the same velocity and the same position relative to the centre of its motion $p'$ that it would have relative to $p^0$ at the same instant if it had continued its original motion undisturbed. In short, only the centre of the motion is displaced, and the motion itself is entirely unchanged.

\Article{6}
It remains to determine the intervals so that the equations $f=0,g=0$ are satisfied. If we set
\SourceLeaf{407}\[
t''-t'=qT,\qquad t'''-t''=rT
\]
and recall that $e=10^m$, those equations become
\[
\begin{aligned}
10^{-q\lambda}\cos q\pi+10^{r\lambda}\cos r\pi&=1\\
10^{-q\lambda}\sin q\pi&=10^{r\lambda}\sin r\pi
\end{aligned}
\]
If the arc of swing decreases imperceptibly, we must therefore set $\cos q\pi+\cos r\pi=1$ and $\sin q\pi=\sin r\pi$, and hence
\[
q\pi=r\pi=60^0\ \text{or}\ =\tfrac{1}{3}\pi,\quad\text{and}\quad t''-t'=t'''-t''=\tfrac{1}{3}T
\]
as already noted in Article 2. With an appreciable logarithmic decrement, however, those equations will have to be solved indirectly. The calculation can be put in the following form.

Combining the equations gives
\[
\begin{gathered}
\operatorname{tang}r\pi=\frac{\sin q\pi}{10^{q\lambda}-\cos q\pi},\qquad
10^{2r\lambda}=1-2.10^{-q\lambda}\cos q\pi+10^{-2q\lambda}
\end{gathered}
\]
Eliminating $r$ therefore gives the equation with one unknown quantity
\[
\frac{\pi}{2\lambda}\log(1-2.10^{-q\lambda}\cos q\pi+10^{-2q\lambda})=\operatorname{Arc.\,tang}\frac{\sin q\pi}{10^{q\lambda}-\cos q\pi}
\]
where the Briggs logarithm is meant. Once this equation has been satisfied, we evidently have the value of $r$ as well.

\Article{7}
To spare those who wish to carry out the procedure described with a damper the calculation explained in the preceding article, I give here a table computed in advance, from which the ratio of each of the two intervals to the swing duration can be read off at once for every logarithmic decrement. It shows that as the logarithmic decrement increases, the first interval keeps growing and the second keeps shrinking. Their sum is exactly equal to two thirds of the swing duration only for $\lambda=0$, but departs from it much more slowly. It hardly needs pointing out that in practice it is enough to consider, say, just the first decimal places of the values of $q$ and $r$.

\SourceLeaf{408}\begin{center}\textit{\textbf{Table.}}\end{center}
\begingroup\fontsize{9}{11}\selectfont
\begin{center}
\begin{tabular}{c|c|c||c|c|c}
$\lambda$&$q$&$r$&$\lambda$&$q$&$r$\\\hline
0&0.33333&0.33333&0.30&0.45921&0.21406\\
0.01&0.33757&0.32911&0.31&0.46322&0.21048\\
0.02&0.34181&0.32489&0.32&0.46721&0.20694\\
0.03&0.34606&0.32068&0.33&0.47118&0.20343\\
0.04&0.35031&0.31648&0.34&0.47513&0.19996\\
0.05&0.35456&0.31229&0.35&0.47906&0.19652\\[3pt]
0.06&0.35882&0.30812&0.36&0.48297&0.19311\\
0.07&0.36308&0.30395&0.37&0.48685&0.18975\\
0.08&0.36734&0.29981&0.38&0.49071&0.18641\\
0.09&0.37160&0.29568&0.39&0.49454&0.18311\\
0.10&0.37585&0.29156&0.40&0.49835&0.17985\\[3pt]
0.11&0.38011&0.28746&0.41&0.50214&0.17663\\
0.12&0.38436&0.28338&0.42&0.50590&0.17344\\
0.13&0.38861&0.27932&0.43&0.50963&0.17029\\
0.14&0.39285&0.27528&0.44&0.51334&0.16718\\
0.15&0.39708&0.27126&0.45&0.51702&0.16411\\[3pt]
0.16&0.40131&0.26727&0.46&0.52067&0.16107\\
0.17&0.40552&0.26329&0.47&0.52430&0.15808\\
0.18&0.40973&0.25934&0.48&0.52790&0.15512\\
0.19&0.41393&0.25542&0.49&0.53147&0.15220\\
0.20&0.41812&0.25152&0.50&0.53501&0.14931\\[3pt]
0.21&0.42230&0.24764&0.51&0.53852&0.14647\\
0.22&0.42646&0.24379&0.52&0.54201&0.14367\\
0.23&0.43061&0.23997&0.53&0.54546&0.14090\\
0.24&0.43474&0.23618&0.54&0.54889&0.13817\\
0.25&0.43886&0.23242&0.55&0.55229&0.13548\\[3pt]
0.26&0.44297&0.22868&0.56&0.55566&0.13283\\
0.27&0.44705&0.22498&0.57&0.55900&0.13022\\
0.28&0.45112&0.22131&0.58&0.56231&0.12765\\
0.29&0.45517&0.21767&0.59&0.56559&0.12511\\
0.30&0.45921&0.21406&0.60&0.56884&0.12261
\end{tabular}
\end{center}\endgroup

\Article{8}
The assumption underlying our theory that the three changes occur instantaneously never holds with complete precision when the procedure is actually carried out, although for deflections produced by galvanic currents the time needed for each change may be regarded as imperceptible. For deflections produced by magnetic bars, however, that time is more or less considerable according to their size and weight. With twenty-five-pound bars a change will always take several seconds, especially when it is a change between two opposite posi\SourceLeaf{409}tions rather than between a vertical and a horizontal position. In this case, which is in fact by far the most important and the most common, the operation can easily be arranged so that the result is hardly affected. One need only take care that the second and third changes are made in the same way as the first and thus occupy an equal time, and subtract that time from the intervals that would otherwise be needed. For example, if (as in \textit{Res.} 1837. IV.) [p. 390 of this volume] the logarithmic decrement is 0.33570 and the swing duration is $21''21439$, then the table above gives the first interval $=10''04$ and the second $=4''27$. If three seconds are found necessary to carry out a change, one \textit{begins} the first change at $0''$. From $3''$ to $10''$. the bar remains in the new position. Through the new change \textit{beginning} at $10''$ the bar is back in its first position at $13''$. It stays in that position for only $1\tfrac{1}{4}$ seconds, after which the third change begins, so the whole operation is completed only at $17\tfrac{1}{4}$ seconds. A more extensive investigation, which must be passed over here for lack of space, shows that if $p^0$ changes to $p'$ gradually rather than in a jump, and likewise at the second change $p'$ to $p^0$, and at the third again $p^0$ to $p'$, the result remains exactly as stated at the end of Article 5, provided only that the three transition times are equally long, that the three transitions themselves proceed through similar sequences of stages, and that the calculated intervals $qT,rT$ are reckoned from the instants when the changes begin, or, equivalently, that the first two transition times are included in those intervals.

%
\clearpage
\fancyhead[L]{\small CONSTANTS OF THE BIFILAR MAGNETOMETER.}
\SourceLeaf{410}\pdfbookmark[0]{On determining the constants of the bifilar magnetometer.}{en-bifilarconstanten-title}\hypertarget{en-bifilarconstanten-title}{}\zlabel{en-bifilarconstanten-title}
\begin{center}
{\Large\bfseries ON DETERMINING\par\medskip THE CONSTANTS OF THE BIFILAR MAGNETOMETER.}
\par\bigskip
Resultate aus den Beobachtungen des magnetischen Vereins. 1840. I.
\end{center}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{#1.}{en-bifilarconstanten-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}%
\Article{1}
To use the bifilar magnetometer correctly and reliably, we need to know the numerical values of certain quantities. They relate to arrangements of the parts of the instrument that may be regarded as constant under certain conditions. These quantities are essential to determining the equilibrium positions and swing times observed at different settings of the movable parts. There are four such quantities.

1) The position that the index of the mirror alidade must have for the normal to the mirror and the optical axis of the observing telescope to lie in one vertical plane when the two suspension wires are in a vertical plane. This position, with the reflecting face of the mirror turned towards the telescope, is to be denoted by $P$.

2) The position that must be given to the index of the cradle, with the suspension wires in the same position, for the magnetic axis of the bar magnet to be in its natural position in the magnetic meridian. I denote this position by $Q$.

It goes without saying that if each alidade has more than one index, one of them must always be chosen at will as the principal index.

3) The ratio of the magnetic directive force to the one arising from the manner of suspension, which we may call the static directive force. This ratio is to be expressed by $R:1$.

\SourceLeaf{411}4) The static swing duration of the apparatus, that is, the duration that would result from the manner of suspension alone, with no action of the Earth’s magnetism on the bar magnet. I denote the square of this swing duration by $S$.

It follows that $\frac{S}{R}$ expresses the square of the purely magnetic swing duration, that is, the duration that would occur if the apparatus were suspended from a single thread without torsion.

\Article{2}
We must first work out how the direct readings of the bifilar magnetometer are related to the positions of the two alidades and to these four quantities.

With the mirror alidade at $A$ and the cradle alidade at $B$, let $t$ denote the swing duration and $p$ the distance, converted into divisions of arc, from the scale mark corresponding to the equilibrium position to the point on the scale that lies in the same vertical plane as the optical axis of the observing telescope. This point is marked by the plumb line hanging from the centre of the objective. To make the directions clear, I assume that the divisions on the circle and on the scale run from left to right, and take $p$ as positive when the number seen at the telescope’s crosshairs is greater than the number at the plumb line. In that equilibrium position, then, the bifilar magnetometer is turned back through $A-P-p$, that is, from right to left relative to the position in which the suspension wires were parallel. Equivalently, $A-P-p$ is the angle between the straight line through the two lower ends of the suspension wires and a line parallel to the one joining their two upper ends. The torque produced by the manner of suspension is only approximately proportional to the sine of this angle, but the approximation is accurate enough for practical use. We put it $=D\sin(A-P-p)$, where $D$ denotes the static directive force. Positive values of the torque refer to rotation from left to right.

In the same position of the apparatus the magnetic axis of the bar magnet makes with the magnetic meridian the angle cou%
\expandafter\def\csname HistoricalNoteText416\endcsname{The magnetism of the needle of a compass on a sundial made in 1709 and kept at the observatory here could in 1841 be increased only threefold by stroking the needle anew to saturation. In another from 1603 it could be increased to only five times its former strength. On the very probable assumption that neither had been stroked again since it was made, and if we also assume that both had originally been magnetized to saturation and that their strength had gradually decreased in geometric progression, the annual loss amounts to $\frac{1}{120}$ in the former and $\frac{1}{150}$ in the latter. It is even smaller if the original magnetization fell short of saturation.}%
\SourceLeaf{412}nted from right to left, $A-P-p-B+Q$. The torque due to the action of the Earth’s magnetism on the bar magnet, reckoned positive from left to right, is $=RD\sin(A-P-p-B+Q)$. Hence we have equation (1)
\[
0=\sin(A-P-p)+R\sin(A-P-p-B+Q)
\]
If the whole apparatus is turned from its equilibrium position through the angle $z$ from right to left, the torque acting in the opposite direction is
\[
D\sin(z+A-P-p)+DR\sin(z+A-P-p-B+Q)
\]
Expanding the two sines and taking equation (1) into account gives
\[
D\sin z(\cos(A-P-p)+R\cos(A-P-p-B+Q))
\]
which is proportional to the sine of $z$. We must therefore regard
\[
D(\cos(A-P-p)+R\cos(A-P-p-B+Q))
\]
as the directive force resulting from the combination of the static and magnetic directive forces, so we have (2)
\[
\frac{S}{tt}=\cos(A-P-p)+R\cos(A-P-p-B+Q)
\]
Squaring both sides of each of equations (1) and (2) and adding gives (3)
\[
\frac{SS}{t^4}=1+2R\cos(Q-B)+RR
\]
If $e$ denotes the base of the hyperbolic logarithms and $i$ the imaginary unit $\BareRoot{-1}$, the two equations (1) and (2) can conveniently be combined into one
\[
\frac{S}{tt}=e^{i(A-P-p)}+Re^{i(A-P-p-B+Q)}
\]
or, more simply still, into the following equation (4)
\[
1=\frac{S}{tt}e^{i(P+p-A)}-Re^{i(Q-B)}
\]
\SourceLeaf{413}which comprises the two equations
\[
\begin{gathered}
1=\frac{S}{tt}\cos(P+p-A)-R\cos(Q-B)\\
\frac{S}{tt}\sin(P+p-A)=R\sin(Q-B)
\end{gathered}
\]

For the natural position, where $Q=B$, we obtain
\[
tt=\frac{S}{1+R}
\]
and for the reversed position, where $Q=B+180^0$,
\[
tt=\frac{S}{1-R}
\]

\Article{3}
The transverse position, in the narrower sense, requires
\[
A-P-p-B+Q=\pm90^0
\]
where the upper sign applies when the north pole of the bar magnet is to lie to the west of the magnetic meridian, and the lower to the eastward position. From (1) we thus obtain
\[
\sin(A-P-p)=\mp R
\]
If $\varphi$ denotes the acute angle whose sine is $=R$, then for the westward position of the north pole we have
\[
A=P+p-\varphi,\quad B=Q-\varphi-90^0
\]
and for the eastward position
\[
A=P+p+\varphi,\quad B=Q+\varphi+90^0
\]
For the equilibrium position to correspond to the scale mark indicated by the plumb line itself, the mirror alidade must therefore be set to $P-\varphi$ in the first case and to $P+\varphi$ in the second.

For the swing duration corresponding to the transverse position, formula (2) immediately gives
\SourceLeaf{414}\[
\frac{S}{tt}=\cos\varphi
\]
or
\[
tt=\frac{S}{\BareRoot{(1-RR)}}
\]
The swing duration in the transverse position is therefore the geometric mean of the swing times in the natural and reversed positions.

\Article{4}
To see clearly to what extent the quantities can vary, we must trace them to their origins.

The angles $P$ and $Q$ each consist of three parts. The first part of $P$ is the angle between the radius to the zero point of the circle and the straight line joining the two lower ends of the suspension wires. The second is the angle between the straight line joining the two upper ends of the suspension wires and the optical axis of the telescope (or rather between the projections of this straight line onto a horizontal plane, which is also tacitly understood for all other sides of angles that are not themselves horizontal or do not intersect one another directly). The third is the angle between the normal to the mirror and the radius to the principal index of the mirror alidade.

The first part of $Q$ is the same as the first part of $P$. The second is the angle between the straight line joining the two upper ends of the suspension wires and the magnetic meridian. The third is the angle between the magnetic axis of the bar magnet in the cradle and the radius to the principal index of the cradle alidade.

All five angles are to be counted from left to right. From this analysis it is clear that as long as the suspension of the instrument, the attachment of the mirror to its alidade and the position of the observing telescope remain fixed, $P$ will be entirely invariable. Because of its second part, however, $Q$ undergoes precisely the same changes as the magnetic declination, changes from left to right being counted as positive.

\SourceLeaf{415}The static directive force is expressed by the formula
\[
D=\frac{fgG}{4h}
\]
where $G$ denotes the weight of the apparatus (that is, the mass multiplied by gravity), $f$ the distance between the suspension wires at their lower ends, $g$ that distance at their upper ends, and $h$ the height of the upper attachment above the lower. This holds at least if we set aside the small increase that the force gains from the resistance of the individual suspension wires to torsion. We can readily do so here, where our immediate concern is the variability of the total force. If we also denote by $K$ the moment of inertia about the vertical axis of rotation, then, with $\pi$ in its usual sense,
\[
S=\frac{\pi\pi K}{D}=\frac{4\pi\pi hK}{fgG}
\]
It is clear that the individual factors $f,g,h,K$ vary with changes in temperature. These variations are in part very small in themselves and, as will be shown below, almost completely compensate for one another in the value of $S$. The difference arising from the unequal loss of weight due to unequal air density may be regarded as quite imperceptible.

The magnetic directive force is $=TM$ if $T$ denotes the intensity of the horizontal component of the Earth’s magnetism and $M$ the magnetic moment of the bar magnet. We therefore have
\[
R=\frac{TM}{D}=\frac{4TMh}{fgG}=\frac{STM}{\pi\pi K}
\]

The variability of $R$ thus has three causes.

The first is the continual variability of $T$. The second is variation in temperature, which affects the linear quantities $f,g,h$ as well as the magnetism $M$ of the bar. The third is the variability of $M$ independently of the temperature at any given time.

Our knowledge of the third cause is still rather incomplete. In the experiments reported in volume 2 of the \textit{Resultate} by Professor \textsc{Weber}, the loss due to artificial heating was never fully recovered by subsequent cooling.
\SourceLeaf{416}A substantial lasting loss remained after the initial temperature was restored. On the other hand, experience shows that magnetic needles retain a considerable degree of magnetism for many years without further stroking, despite daily and annual changes in temperature. From this we must infer an extremely slow progressive loss\HistoricalNote{416}. It would be very important to know precisely the conditions under which a change in temperature produces the smallest possible lasting loss of magnetic strength. In addition to the nature and hardening of the steel and strong initial magnetization, the main requirements are likely to be that some time has elapsed since that magnetization, that the temperature changes stay within certain limits, and that they always occur very slowly and gradually. Under those conditions it should be permissible to treat the magnetic state of a bar magnet (meaning its magnetic moment reduced to a specified reference temperature) as constant for a moderate time, say a few days. If a definite decrease is found after a longer period, we may assume for the interval a steady decrease in geometric progression. Putting into practice Professor \textsc{Weber}’s ingenious proposal in the paper that follows below seems particularly well suited to shedding light on this interesting subject.

\Article{5}
To give a precise meaning to the task of determining the numerical values of the quantities of a bifilar magnetometer by experiment, we take the values sought for the variable quantities to be those corresponding to a specified declination, a specified horizontal intensity, a specified temperature, and the magnetic state of the
\SourceLeaf{417}bar magnet at the time of the experiments. Changes that the bar may undergo after a longer interval are therefore outside the question. We denote these reference values of the variable quantities by $Q^0,R^0,S^0$ (since $P$ is already constant in itself), and in general set
\[
Q=Q^0+q,\quad R=rR^0,\quad S=sS^0
\]
Similarly, let $f^0,g^0,h^0,K^0,T^0,M^0$ denote the reference values of the variable quantities $f,g,h,K,T,M$. We thus have at once
\[
s=\frac{f^0g^0hK}{fgh^0K^0},\qquad r=\frac{f^0g^0hMT}{fgh^0M^0T^0}
\]

To allow for changes in the direction and strength of the Earth’s magnetic force during the operations needed to determine these quantities, an auxiliary instrument must of course be available. A unifilar magnetometer is best, with the swing duration and position observed at the same time. This auxiliary magnetometer also makes it possible to identify the reference declination and reference intensity to be chosen. First we make the former correspond to a specified mark on the scale and the latter to a specified swing duration at the reference temperature. This also leaves us free to express both reference quantities in absolute measure by known methods. It follows directly that $q$ is the difference between the position observed on the auxiliary magnetometer and the reference position, converted into divisions of arc. Further, if the quantities denoted by $M,K,t$ for the bifilar magnetometer are denoted by $m,k,\theta$ for the auxiliary magnetometer, with reference values $m^0,k^0,\theta^0$, then
\[
\frac{\theta\theta}{\theta^0\theta^0}=\frac{km^0T^0}{k^0mT}
\]
and consequently
\[
r=\frac{f^0g^0hkm^0M\theta^0\theta^0}{fgh^0k^0mM^0\theta\theta}=\frac{skK^0m^0M\theta^0\theta^0}{k^0KmM^0\theta\theta}
\]

Of the seven factors $\frac{f^0}{f},\frac{g^0}{g},\frac{h}{h^0},\frac{k}{k^0},\frac{K^0}{K},\frac{m^0}{m},\frac{M}{M^0}$ occurring in the expressions for $s$ and $r$, the first five must be calculated from the expansion of the metals concerned under changes in temperature, and the last two from the best knowledge available of the effect of tem\SourceLeaf{418}perature on the magnetism of the bars. What we have called the magnetic state is treated as constant in both bar magnets during the operations at issue here. We add some further details concerning this calculation.

Choosing the freezing point as the reference temperature, we denote by $c$ and $c'$ the temperatures inside the cases of the bifilar and auxiliary magnetometers, and by $c''$ the temperature at the upper attachment of the suspension wires of the former. For a rise of one degree in temperature we further denote the expansion of steel by $\alpha$, that of brass by $\beta$, and the decrease in the magnetism of the bars in the two instruments by $\gamma$ and $\gamma'$. Since by far the greater part of the change in the moment of inertia of each instrument is due to the expansion of the bar magnets themselves, we can set without hesitation
\[
\frac{K}{K^0}=(1+\alpha c)^2,\qquad \frac{k}{k^0}=(1+\alpha c')^2
\]
For the expansion of the suspension wires, if they are steel wires as in the apparatus here, we may retain the same coefficient $\alpha$ and take their temperature to be $\tfrac{1}{2}(c+c'')$, so that
\[
\frac{h}{h^0}=1+\tfrac{1}{2}\alpha(c+c'')
\]
We therefore have (1)
\[
s=\frac{(1+\alpha c)^2(1+\tfrac{1}{2}\alpha(c+c''))}{(1+\beta c)(1+\beta c'')}
\]
which may also be written with sufficient accuracy as
\[
s=1+(3\alpha-2\beta)c-(\beta-\tfrac{1}{2}\alpha)(c''-c)
\]
Since experience shows that the relation $\beta=\tfrac{3}{2}\alpha$ holds to a close approximation, we have, to a close approximation, (2)
\[
s=1-\alpha(c''-c)
\]
That is, the change in $S$ depends only on the difference between the lower and upper temperatures, so that as a rule $S$ may be regarded as entirely constant.

We have further (3)
\[
r=\frac{s\theta^0\theta^0}{\theta\theta}.\frac{1-\gamma c}{1-\gamma'c'}.\left(\frac{1+\alpha c'}{1+\alpha c}\right)^2
\]
\SourceLeaf{419}or, if the temperature changes have the same effect on both bars, that is, if $\gamma'=\gamma$, with sufficient accuracy,
\[
r=\frac{s\theta^0\theta^0}{\theta\theta}(1+(\gamma+2\alpha)(c'-c))
\]
or, in accordance with (2), with the same accuracy (4)
\[
r=\frac{\theta^0\theta^0}{\theta\theta}(1+(\gamma+2\alpha)(c'-c)-\alpha(c''-c))
\]

Finally, it should be noted that the comparison observations made with the unifilar magnetometer give only the mean value of $\frac{T}{T^0}$ over the whole time covered by the swing observations, rather than the value at any particular instant. It goes without saying, then, that all the other quantities with which those swing observations are to be combined, directly or indirectly, as simultaneous must likewise be mean values over the same interval.

\Article{6}
The simplest way to determine the four quantities is as follows.

With the cradle in any position, place a nonmagnetic bar of about the same weight in it in place of the bar magnet. Set the mirror so that, at equilibrium, the image of some point on the scale appears at the crosshairs of the observing telescope. Then, with $A$ and $p$ in the senses given above, $P=A-p$. To make the result less dependent on a very precise knowledge of the value of a scale division or on a very accurate conversion into divisions of arc, one may repeat the operation with a new mirror setting very close to the desired one, if $p$ was still very large the first time. A wooden bar weighted with lead is best suited for this operation. Approximately the same weight is required so that any slight torsion that the suspension wires might have on their own when the whole apparatus is in equilibrium has no effect.

Without changing the mirror setting any further, put the bar magnet in the cradle in place of the previous load. The cradle is then to be set
\SourceLeaf{420}so that the position of rest corresponds to the same point on the scale as it last did with the nonmagnetic load. To do this, find by trial two different cradle settings between which the required setting lies, and apply a simple interpolation procedure to the scale readings at those settings. The bar magnet may be placed in either its natural or its reversed position. In the first case the resulting value of $B$ (the setting of the cradle alidade) is $=Q$, and in the second $=Q\pm180^0$. The reversed position has the advantage of greater precision, since a small change in $B$ corresponds to a large change in the scale reading. The natural position is somewhat more convenient because it is easier to set the cradle without going beyond the limits of the scale. To avoid laborious trial and error, it is therefore best to start in the natural position and use the result only as a preparation for making settings at two closely spaced scale marks in the trials with the bar reversed.

The result for $Q$ refers to the position of the magnetic meridian during or between the last two trials. Without an auxiliary instrument for comparison observations, we can expect only a determination subject to this variation. If an auxiliary instrument is available, however, simultaneous readings of its position give the values of $q$ corresponding to those two observations. Applying the interpolation procedure above to the two values of $B-q$ then gives $Q^0$ or $Q^0\pm180^0$.

Finally, observe the swing duration in both the natural and the reversed positions. For this purpose, set the cradle alidade as accurately as possible to the value of $Q$ (or of $Q+180^0$ in the corresponding case) that holds at the start of the swing observations. Let the swing duration be $t'$ in the natural position and $t''$ in the reversed one. If swings can be observed at the same time on the auxiliary magnetometer, they give the corresponding values of $r$, which may be denoted by $r',r''$. If the variability of $S$ is also to be taken into account, let $s',s''$ be the corresponding values of $s$. The small changes in the position of the magnetic meridian during the swing observations
\SourceLeaf{421}will as a rule have no appreciable effect on the results. The two equations at the end of Article 2 thus become
\[
\begin{aligned}
t't'&=\frac{s'S^0}{1+r'R^0}\\
t''t''&=\frac{s''S^0}{1-r''R^0}
\end{aligned}
\]
from which elimination gives
\[
\begin{aligned}
R^0&=\frac{s't''t''-s''t't'}{r''s't''t''+r's''t't'}\\
S^0&=\frac{(r'+r'')t't't''t''}{r''s't''t''+r's''t't'}
\end{aligned}
\]

Following the remark in Article 5, we may readily treat $S$ as constant, or set $s'=s''=1$, in which case the formulas become
\[
\begin{aligned}
R^0&=\frac{t''t''-t't'}{r''t''t''+r't't'}\\
S&=\frac{(r'+r'')t't't''t''}{r''t''t''+r't't'}
\end{aligned}
\]
If comparison observations with an auxiliary instrument are unavailable, we have no choice but to set directly
\[
\begin{aligned}
R&=\frac{t''t''-t't'}{t''t''+t't'}\\
S&=\frac{2t't't''t''}{t''t''+t't'}
\end{aligned}
\]
It is clear that the value of $R$ thus obtained is only a kind of mean of the values that hold for the two sets of swing observations, while $S$ will retain a slight error that depends on the inequality of those sets.

\Article{7}
We base the more general solution of our problem on simultaneous observations of the swing duration and equilibrium position of the bifilar magnetometer at any two different cradle settings. We denote the particular values of the quantities $A,B,p,Q,R,S,t$

for the first set of observations by $A',B',p',Q^0+q',r'R^0,s'S^0,t'$,

for the second set by $A'',B'',p'',Q^0+q'',r''R^0,s''S^0,t''$.

\SourceLeaf{422}Substituting these values in the two equations (1) and (2) of Article 2 gives four equations from which the unknown quantities $P,Q^0,R^0,S^0$ could be found by elimination. We reach the same goal much more easily by calculating with imaginary quantities. Using formula (4) of Article 2, we start from the two equations
\[
\begin{aligned}
1&=\frac{s'S^0}{t't'}e^{i(P+p'-A')}-r'R^0e^{i(Q^0+q'-B')}\\
1&=\frac{s''S^0}{t''t''}e^{i(P+p''-A'')}-r''R^0e^{i(Q^0+q''-B'')}
\end{aligned}
\]
which, if for brevity we set
\[
\begin{aligned}
\frac{s'}{t't'}e^{i(p'-A')}&=a'\\
\frac{s''}{t''t''}e^{i(p''-A'')}&=a''\\
r'e^{i(q'-B')}&=b'\\
r''e^{i(q''-B'')}&=b''\\
S^0e^{iP}&=x\\
R^0e^{iQ^0}&=y
\end{aligned}
\]
become
\[
\begin{aligned}
1&=a'x-b'y\\
1&=a''x-b''y
\end{aligned}
\]
from which we obtain
\[
\begin{aligned}
x&=\frac{b''-b'}{a'b''-a''b'}=\frac{\dfrac{b''}{b'}-1}{\dfrac{b''}{b'}-\dfrac{a''}{a'}}.\frac{1}{a'}\\[1ex]
y&=\frac{a''-a'}{a'b''-a''b'}=\frac{\dfrac{a''}{a'}-1}{\dfrac{b''}{b'}-\dfrac{a''}{a'}}.\frac{1}{b'}
\end{aligned}
\]
This gives the following detailed rules for the calculation. Set (I)
\SourceLeaf{423}
\[
\begin{aligned}
\frac{t't'}{s'}.\frac{s''}{t''t''}.\cos(A'-A''-p'+p'')&=\mathfrak{A}\\
\frac{t't'}{s'}.\frac{s''}{t''t''}.\sin(A'-A''-p'+p'')&=\mathfrak{A}_1\\
\frac{r''}{r'}.\cos(B'-B''-q'+q'')&=\mathfrak{B}\\
\frac{r''}{r'}.\sin(B'-B''-q'+q'')&=\mathfrak{B}_1
\end{aligned}
\]
so that
\[
\begin{aligned}
\frac{a''}{a'}&=\mathfrak{A}+i\mathfrak{A}_1\\
\frac{b''}{b'}&=\mathfrak{B}+i\mathfrak{B}_1
\end{aligned}
\]
Then determine the six quantities $u,U,v,V,w,W$ from the equations (II)
\[
\begin{aligned}
\mathfrak{A}-1&=u\cos U\\
\mathfrak{A}_1&=u\sin U\\
\mathfrak{B}-1&=v\cos V\\
\mathfrak{B}_1&=v\sin V\\
\mathfrak{B}-\mathfrak{A}&=w\cos W\\
\mathfrak{B}_1-\mathfrak{A}_1&=w\sin W
\end{aligned}
\]
with $u,v,w$ chosen to be positive. Then
\[
\begin{aligned}
\frac{b''}{b'}-1&=ve^{iV}\\
\frac{a''}{a'}-1&=ue^{iU}\\
\frac{b''}{b'}-\frac{a''}{a'}&=we^{iW}
\end{aligned}
\]
and consequently
\[
\begin{aligned}
x&=\frac{t't'}{s'}.\frac{v}{w}e^{i(V-W+A'-p')}\\
y&=\frac{u}{r'w}e^{i(U-W+B'-q')}
\end{aligned}
\]
from which one easily concludes that (III)
\SourceLeaf{424}
\[
\begin{aligned}
P&=V-W+A'-p'\\
Q^0&=U-W+B'-q'\\
R^0&=\frac{u}{r'w}\\
S^0&=\frac{t't'}{s'}.\frac{v}{w}
\end{aligned}
\]
The fourteen formulas I, II, III give the complete solution of our problem in the simplest possible form.

It is also worth noting that for $r'=r''$, whether the comparison observations give this equality or whether, in their absence, we are unable to take into account the variability of $R$ during the two sets of observations, we have
\[
\begin{aligned}
V&=\tfrac12(B'-B''-q'+q'')\pm90^0\\
v&=\pm2\sin\tfrac12(B'-B''-q'+q'')
\end{aligned}
\]
where the upper or lower signs apply according as
\[
\sin\tfrac12(B'-B''-q'+q'')
\]
is positive or negative.

\Article{8}
To illustrate these rules we add the complete calculation of an example. The calculation is carried out with seven-figure logarithms. This is much more precise than is needed in practice, where five-figure logarithms always suffice.

On 24 March 1841 the swing duration of the bifilar magnetometer was found from observations extending over $1^{St}21'$ (after the appropriate reduction to infinitesimally small swings, of course) to be $=28''89071=t'$. The setting of the mirror alidade was $154^020'30''=A'$, and that of the cradle alidade was $=27^040'25''=B'$. The mean position from several determinations evenly distributed over that interval was $994.33$ scale divisions. Since the plumb line corresponds to the scale reading $1000$ and a scale division amounts to $21''5835$, we have $p'=-2'2''38$. From exactly simultaneous observations, the swing duration of the unifilar magnetometer at the magnetic
\SourceLeaf{425}observatory was found to be $=20''72725$ and the mean position $=881.80$ scale divisions. The mean of the daily records for February, $888.40$, was chosen as the reference position (corresponding to the absolute declination $18^011'54''$). Since a scale division on the unifilar magnetometer amounts to $21''3489$, we obtain $q'=-2'20''90$.

The mean thermometer readings (from records taken immediately before the observations began and immediately after they ended) were $+6^096$ in the case of the bifilar magnetometer, $+7^06$ at the upper attachment of the suspension wires, and $+7^045$ in the case of the unifilar magnetometer, all on the Réaumur scale.

Likewise, for a second set of observations on the following day we had
\[
\begin{aligned}
t''&=108''17\\
A''&=151^027'30''\\
B''&=185\;59\;35\\
p''&=-24'33''07\\
q''&=+2\;42.04
\end{aligned}
\]
the swing duration of the unifilar magnetometer $=20''73117$, and the thermometer readings in the same order as above $+6^036$, $+7^00$, $+7^01$.

To calculate the effect of temperature, I set
\[
\alpha=0.000016,\quad\beta=0.000024,\quad\gamma=\gamma'=0.000765
\]
taking the last value from \textsc{Hansteen}, since I still lack conclusive determinations of my own. From formulas (1) and (3) of Article 5 it follows, if we choose $20''72=\theta^0$ as the reference swing duration of the unifilar magnetometer, that
\[
\begin{aligned}
\log r'&=-0.0001376\\
\log s'&=-0.0000043\\
\log r''&=-0.0002155\\
\log s''&=-0.0000044
\end{aligned}
\]
Using the abbreviated formulas (2) and (4) of the same article, we could set
\[
\begin{aligned}
\log s&=-\alpha k(c''-c)\\
\log r&=2\log\frac{\theta^0}{\theta}+(\gamma+2\alpha)k(c'-c)-\alpha k(c''-c)
\end{aligned}
\]
\SourceLeaf{426}if $k$ denotes the modulus of the Briggs logarithms. Thus, with the values of $\alpha,\beta,\gamma$ given above,
\[
\begin{aligned}
\log s&=0.00000695(c''-c)\\
\log r&=2\log\frac{\theta^0}{\theta}+0.0003461(c'-c)-0.00000695(c''-c)
\end{aligned}
\]
from which we obtain for our observations
\[
\begin{aligned}
\log r'&=-0.0001386\\
\log s'&=-0.0000044\\
\log r''&=-0.0002169\\
\log s''&=-0.0000044
\end{aligned}
\]
values whose difference from those above is barely perceptible.

After these preparations, the main steps of the calculation itself are as follows
\[
\begin{aligned}
A'-A''-p'+p''&=+2^030'29''31\\
B'-B''-q'+q''&=-158\;14\;7.06\\
\log\frac{t't's''}{s't''t''}&=8.8524525\\
\log\frac{r''}{r'}&=9.9999221
\end{aligned}
\]
From these, by I,
\[
\begin{aligned}
\log\mathfrak{A}&=8.8520363\\
\log\mathfrak{A}_1&=7.4935432\\
\log\mathfrak{B}&=9.9678043\,\mathrm{n}\\
\log\mathfrak{B}_1&=9.5690569\,\mathrm{n}
\end{aligned}
\]
from which further
\[
\begin{aligned}
\log(\mathfrak{A}-1)&=9.9679562\,\mathrm{n}\\
\log(\mathfrak{B}-1)&=0.2852304\,\mathrm{n}\\
\log(\mathfrak{B}-\mathfrak{A})&=9.9998589\,\mathrm{n}\\
\log(\mathfrak{B}_1-\mathfrak{A}_1)&=9.5726915\,\mathrm{n}
\end{aligned}
\]
Then formulas II give
\SourceLeaf{427}
\[
\begin{aligned}
U&=179^048'28''15\\
V&=190\;52\;52.91\\
W&=200\;30\;14.79\\
\log u&=9.9679586\\
\log v&=0.2931101\\
\log w&=0.0282829
\end{aligned}
\]
and finally formulas III give
\[
\begin{aligned}
P^0&=144^045'10''50\\
Q^0&=7\;0\;59.26\\
\log R^0&=9.9398133\\
\log S^0&=3.1863476
\end{aligned}
\]

\Article{9}
The problem can be generalized further by taking \textit{four different} sets of observations as the basis, two for the position and two for the swing duration, while dropping the assumption that the sets of either kind correspond respectively to the same values of $B$. This has the advantage that the position of the bifilar magnetometer can be observed with the bar magnet almost entirely at rest, using the procedure described in the \textit{Resultate} for 1836. II. [see below]. That advantage loses its value, however, because we still have to observe both the swing duration and the position on the auxiliary magnetometer for all four sets, and therefore still have to determine the latter from the elongations. It is clear, then, that this method takes twice as much work as the one in Article 7, which also has the advantage of a very simple calculation. Directly determining the quantities from four separate sets of observations is much more involved, and we would therefore prefer to reserve its development, which is of some mathematical interest, for another place.

\Article{10}
It is worth noting what happens when one determines the position from observed elongations by applying the procedure [see below] in the \textit{Resultate} 1836 II
\SourceLeaf{428}without modification. The unequal angular values of the scale divisions cause an error. The farther the position is from the centre of the scale, the greater the error. If fully precise results are required, the procedure must therefore be applied to the distances of the elongations from the centre of the scale after converting them into divisions of arc by an exact formula, rather than directly to the scale divisions read at the elongations. If the position is near the centre, the error is of course immaterial. We shall therefore always choose the setting of the mirror, or the value of $A$, so that the position differs little from the centre, or so that $p$ is small. When the quantities are first determined, this can of course be achieved only by a preliminary trial (in much the same way as in Article 6). If the quantities $P,Q,R$ are already known approximately, however, a calculation is preferable for this purpose. It is most conveniently given the following form, which is easily derived from Article 2, formula (1) or (4). Determine an angle $\psi$ from the formula
\[
\operatorname{tang}\psi=\frac{1-R}{1+R}.\operatorname{tang}\tfrac12(Q-B)=\operatorname{tang}\tfrac12\varphi^2.\operatorname{tang}\tfrac12(Q-B)
\]
choosing $\psi$ in the same quadrant as $\tfrac12(Q-B)$, and then set
\[
A=\psi+P-\tfrac12(Q-B)
\]

\Article{11}
It remains to establish how the observations with the bifilar magnetometer in the transverse position are related to changes in the quantities.

We assume that the transverse position determined by the procedure of Article 3 refers to the reference values of the quantities. The cradle is thus set so that, at rest, the magnetic axis of the bar magnet makes a right angle with the reference magnetic meridian when the ratio of the magnetic directive force to the static directive force is $R^0$ to $1$. The mirror is set so that in this position the image of the point on the scale marked by the plumb line appears at the crosshairs of the observing telescope. Thus, if we denote the swing duration under these conditions by $t^0$, we have
\SourceLeaf{429}
\[
\begin{aligned}
\sin\varphi&=R^0\\
A&=P\mp\varphi\\
B&=Q^0\mp(90^0+\varphi)\\
\frac{S^0}{t^0t^0}&=\cos\varphi
\end{aligned}
\]
where the paired signs refer to the westward or eastward position of the north pole of the bar magnet. If we now retain the symbols
\[
p,\quad Q=Q^0+q,\quad R=rR^0,\quad S=sS^0,\quad t
\]
in their previous general sense, formulas (1) and (6) of Article 2 give
\[
\begin{aligned}
\sin(\varphi\pm p)&=rR^0\cos(p-q)\\
\frac{sS^0}{tt}\sin(\varphi\pm p)&=rR^0\cos(\varphi\pm q)
\end{aligned}
\]
or
\[
\begin{aligned}
r&=\frac{\sin(\varphi\pm p)}{\sin\varphi\cos(p-q)}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\quad(1)\\
\frac{st^0t^0}{tt}&=\frac{\cos(\varphi\pm q)}{\cos\varphi\cos(p-q)}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\quad(2)
\end{aligned}
\]

\Article{12}
The most important use of the bifilar magnetometer is to determine changes in horizontal intensity. These are related to changes in $R$ by the formula given above (Article 5)
\[
r=\frac{f^0g^0hMT}{fgh^0M^0T^0}
\]
Recall that $T^0$ denotes the reference intensity chosen at the outset and $M^0$ denotes the magnetic moment of the bar magnet reduced to the reference temperature, according to the magnetic state of the bar when the constants were determined. If we denote the magnetic moment at an unspecified time, likewise reduced to the reference temperature, by $\mathfrak{M}$ and set
\[
\frac{\mathfrak{M}}{M^0}=\lambda,\qquad\frac{T^0}{\lambda}=\mathfrak{T}
\]
then, under the conditions discussed in Article 4, $\lambda$ is a coefficient that can be regarded as constant for a moderate period of
\SourceLeaf{430}time, say one day. As it and $\mathfrak{M}$ gradually decrease very slowly, $\mathfrak{T}$ will gradually increase and will always denote the horizontal intensity at which, at the reference temperature, the ratio of the magnetic directive force to the static directive force equals the ratio $R^0:1$. The equation above now takes the form
\[
T=\frac{\mathfrak{M}fgh^0}{Mf^0g^0h}.r\mathfrak{T}
\]
where the first factor $\frac{\mathfrak{M}fgh^0}{Mf^0g^0h}$ depends only on the temperature and (if we retain the notation of Article 5) can be expressed by
\[
1+(\gamma+2\beta-\alpha)c+(\theta-\tfrac12\alpha)(c''-c)
\]
Meanwhile $r$ can be determined at any instant from formula (1) of the preceding article by combining simultaneous position observations with the bifilar magnetometer in the transverse position for $p$ and with the unifilar magnetometer for $q$. It is therefore clear that changes in intensity can be followed with the greatest precision over the shortest intervals in this way, so long as we only need to compare the changed intensities \textit{with one another} over a moderate period, for example during a twenty-four-hour scheduled observation session or during the time required for an absolute determination of intensity with the unifilar magnetometer. If, in such an absolute determination, we use simultaneous observations with the bifilar magnetometer to reduce the individual operations to a single reference intensity (see \textit{Intensitas vis magneticae}, Articles 10 and 22), we also obtain the value of $\mathfrak{T}$ valid for that time in absolute measure. This is in itself preferable to using a second unifilar magnetometer as recommended there. If we repeat such absolute determinations from time to time, we can keep track of any gradual changes in $\mathfrak{T}$ and estimate those changes for the intervening time by interpolation in geometric progression without appreciable error. In this way we can give all changes in intensity, in all their variations, in absolute measure. It goes without saying that if, after a longer interval, secular changes in magnetic declination and horizontal in%
\SourceLeaf{431}tensity or a considerable weakening of the bar’s magnetism cause $p$ and $q$ to cease to stay within moderate limits (cases of large, exceptional anomalies need not count here), we shall make a suitable adjustment to the setting of the cradle and the mirror and, if we consider it advisable, to the separation of the suspension wires. We shall then begin a new series of observations with changed quantities.

\Article{13}
As long as $p$ and $q$ are small, for any purpose that does not require the greatest precision we can replace the exact formula (1) with a shorter one in which $q$ drops out entirely. There is then no need for simultaneous observations with the unifilar magnetometer. This applies in particular to ordinary scheduled observations. In place of that formula we can set
\[
r=1\pm\operatorname{cotang}\varphi.\operatorname{tang}p\quad\text{or also}\quad r=1\pm\tfrac12\operatorname{cotang}\varphi.\operatorname{tang}2p
\]
Now, if $n$ denotes the difference between the scale division read and the one to which the plumb line refers, and $d$ denotes the horizontal distance from the centre of the mirror to the latter point, measured in scale divisions, then
\[
\operatorname{tang}2p=\frac{n}{d}
\]
so the formula becomes
\[
r=1\pm\frac{n}{2\operatorname{tang}\varphi.d}
\]
and at the same time, with sufficient accuracy,
\[
T=\mathfrak{T}(1\pm\frac{n}{2\operatorname{tang}\varphi.d}+(\gamma+2\beta-\alpha)c)
\]
if we omit the small term $(\beta-\tfrac12\alpha)(c''-c)$. With the apparatus used here, $d=4778{,}3$ millimetres, and the results of the calculation given as an example in Article 8 yield $\varphi=60^031'37''9$, hence $2d\operatorname{tang}\varphi=16910$. With the values of $\alpha,\beta,\gamma$ used there we thus obtain
\[
T=(1+\frac{n+13{,}65c}{16910})\mathfrak{T}
\]
\SourceLeaf{432}if the north pole of the bar magnet is on the west side, and
\[
T=(1-\frac{n-13{,}65c}{16910})\mathfrak{T}
\]
if it is on the east side.

It goes without saying that temperature can safely be disregarded altogether in scheduled observations so long as the only aim is to discern the shape of the individual anomalies that change over short intervals.

\Article{14}
Just as in the transverse position of the bifilar magnetometer changes in intensity affect the position with their full strength and changes in declination barely affect it, so the reverse holds for the swing duration. The latter changes have the greatest effect on it, and the former have only an extremely small effect. Insofar as $p,q$ and the deviation of the quantity $S$ from its reference value are small, we can, without appreciable error, replace formula (2) of Article 11 with
\[
\frac{t^0t^0}{tt}=1\mp q\operatorname{tang}\varphi\quad\text{or also}\quad t=t^0(1\pm\tfrac12q\operatorname{tang}\varphi)
\]
when $q$ is expressed in units of the radius, and consequently with
\[
t=t^0\pm\frac{t^0\operatorname{tang}\varphi}{412530}.q
\]
when it is expressed in seconds of arc. The results of the example calculated above give $t^0=55{,}871$ seconds of time, so in seconds of arc we have
\[
q=\pm(t-55{,}871)4172''8
\]
The exact transformation of formula (2) for calculating $q$ is as follows
\[
\pm\operatorname{tang}q=\frac{tt-st^0t^0\cos p}{tt\operatorname{tang}\varphi\pm st^0t^0\sin p}
\]
It goes without saying that swing obser\-vations cannot determine the value of $q$ at a particular instant this way and can determine only its mean value over the duration of those observations.

%
\clearpage
\fancyhead[L]{\small MAGNETIC EFFECT AT A DISTANCE.}
\SourceLeaf{433}\pdfbookmark[0]{Instructions for determining the magnetic effect exerted by a bar magnet at a distance.}{en-fernwirkung-title}\hypertarget{en-fernwirkung-title}{}\zlabel{en-fernwirkung-title}
\begin{center}
{\Large\bfseries INSTRUCTIONS FOR DETERMINING\par\medskip THE MAGNETIC EFFECT EXERTED\par\medskip BY A BAR MAGNET\par\medskip AT A DISTANCE.}
\par\bigskip
Resultate aus den Beobachtungen des magnetischen Vereins. 1840. II.
\end{center}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{#1.}{en-fernwirkung-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}%
When several magnetic instruments are set up at the same time, their effects on one another must be taken into account. Placing the instruments so far apart that these effects can be assumed without further examination to be entirely imperceptible is a way around the problem that cannot be used everywhere and in any case entails giving up some other advantages and conveniences. If, however, we can calculate precisely the effects that one instrument exerts at the site of another, and thus separate them from the observations made with the second instrument, we are entirely free to give every other consideration its due when choosing the sites. The derivation of the formulas for these calculations therefore seems well worth including here.

\Article{1}
Let the position of the point at which the effect of a bar magnet is to be calculated be given by three rectangular coordinates, $x,y,z$, with the origin here placed at the centre of the bar magnet itself. To fix ideas, we assume that the first two coordinate axes are horizontal, the first in the true meridian, and that the third is
\SourceLeaf{434}therefore vertical. We count $x$ positive towards the south, $y$ towards the west and $z$ upwards. We also set
\[
\BareRoot{(xx+yy+zz)}=r,\quad x=r\cos f\cos g,\quad y=r\cos f\sin g,\quad z=r\sin f
\]
so that $g$ denotes the azimuth of the straight line drawn from the centre of the bar to the point in question and $f$ its inclination to the horizontal plane.

Further, let $M$ denote the absolute magnetic moment of the bar magnet, $F$ the inclination of its magnetic axis, taken as positive when the north pole is higher, and $G$ the azimuth of that axis. For brevity we write
\[
\cos F\cos G=A,\qquad\cos F\sin G=B,\qquad\sin F=C
\]
so the magnetic moments of the bar magnet with respect to the three coordinate axes are $MA,MB,MC$, respectively.

We resolve the magnetic force exerted by the bar magnet at the point $x,y,z$ into the component forces $\xi,\eta,\zeta$ parallel to the three coordinate axes.

Let $U$ denote the total intensity of the purely geomagnetic force at this location and $Z$ its vertical component. We resolve the horizontal component $T$ into the component forces $X$ and $Y$ parallel to the first two coordinate axes. All these forces $\xi,\eta,\zeta,T,U,X,Y,Z$ are quantities of the same kind.

Finally, let $i$ be the magnetic inclination and $D$ the declination. To follow ordinary usage, we count $D$ from north towards west and regard $i$ as positive when the north pole of the magnetic needle dips downwards. Thus we have
\[
\begin{aligned}
X&=-T\cos D=-U\cos i\cos D\\
Y&=T\sin D=U\cos i\sin D\\
Z&=-T\operatorname{tang}i=-U\sin i
\end{aligned}
\]

\Article{2}
The effect of the bar magnet at the point $x,y,z$ consists in small changes in the quantities that determine the geomagnetic force. Because these changes are small, we can safely treat them according to the rules of differential calcu%
\SourceLeaf{435}lus, and we shall denote them by prefixing the symbol $\mathrm{d}$. Since
\[
\mathrm{d}X=\xi,\qquad\mathrm{d}Y=\eta,\qquad\mathrm{d}Z=\zeta
\]
we have
\[
\begin{aligned}
\xi&=T\sin D.\mathrm{d}D-\cos D.\mathrm{d}T\\
\eta&=T\cos D.\mathrm{d}D+\sin D.\mathrm{d}T\\
\zeta&=-T\sec i^2\mathrm{d}i-\operatorname{tg}i.\mathrm{d}T
\end{aligned}
\]
from which we obtain
\[
\begin{aligned}
\mathrm{d}D&=\frac{\sin D}{T}.\xi+\frac{\cos D}{T}.\eta\\
\mathrm{d}T&=-\cos D.\xi+\sin D.\eta\\
\mathrm{d}i&=-\frac{\cos i^2}{T}.\zeta-\frac{\sin2i}{2T}.\mathrm{d}T
\end{aligned}
\]
Finally, we have
\[
\mathrm{d}U=\cos i.\mathrm{d}T-\sin i.\zeta
\]
or
\[
\frac{\mathrm{d}U}{U}=\frac{\cos i^2}{T}.\mathrm{d}T-\frac{\sin2i}{2T}.\zeta=\frac{\mathrm{d}T}{T}+\operatorname{tang}i.\mathrm{d}i
\]

\Article{3}
The potential at the point $x,y,z$ of the magnetic fluids contained in the bar magnet can be expanded in a series in powers of $\frac1r$. For our purpose we need to retain only the leading term, which is of order $\frac{1}{rr}$. If we denote this potential by $V$, it is easy to see that under this restriction we have
\[
V=\frac{M(Ax+By+Cz)}{r^3}
\]
As is well known, $\xi,\eta,\zeta$ are obtained from the partial derivatives of $V$ with respect to $x,y,z$. We have
\[
\xi=-\frac{\mathrm{d}V}{\mathrm{d}x},\qquad\eta=-\frac{\mathrm{d}V}{\mathrm{d}y},\qquad\zeta=-\frac{\mathrm{d}V}{\mathrm{d}z}
\]
\SourceLeaf{436}and consequently, if for brevity we set
\[
\frac{Ax+By+Cz}{r}=k
\]
and note that the partial derivatives $\frac{\mathrm{d}r}{\mathrm{d}x},\frac{\mathrm{d}r}{\mathrm{d}y},\frac{\mathrm{d}r}{\mathrm{d}z}$ are respectively $=\frac{x}{r},\frac{y}{r},\frac{z}{r}$, we obtain
\[
\begin{aligned}
\xi&=\frac{3Mkx}{r^4}-\frac{MA}{r^3}\\
\eta&=\frac{3Mky}{r^4}-\frac{MB}{r^3}\\
\zeta&=\frac{3Mkz}{r^4}-\frac{MC}{r^3}
\end{aligned}
\]
Substituting the values of $x,y,z,A,B,C$, we thus obtain
\[
\begin{aligned}
k&=\cos f\cos F\cos(G-g)+\sin f\sin F\\
\mathrm{d}D&=\frac{M}{Tr^3}(3k\cos f\sin(D+g)-\cos F\sin(D+G))\\
\frac{\mathrm{d}T}{T}&=\frac{M}{Tr^3}(-3k\cos f\cos(D+g)+\cos F\cos(D+G))\\
\mathrm{d}i&=-\tfrac12\sin2i.\frac{\mathrm{d}T}{T}-\frac{M}{Tr^3}.\cos i^2(3k\sin f-\sin F)\\
\frac{\mathrm{d}U}{U}&=\cos i^2.\frac{\mathrm{d}T}{T}-\frac{M}{2Tr^3}.\sin2i(3k\sin f-\sin F)
\end{aligned}
\]
These formulas give the complete solution to our problem. It is clear without our pointing it out that $\mathrm{d}D$ and $\mathrm{d}i$ are expressed here in units of the radius, so the factor $206265''$ must still be applied to the values to obtain those changes in units of arc. The value of $\frac{M}{T}$ will have to be determined by experiments using the method given in \textit{Intensitas vis magneticae terrestris}.

\Article{4}
In practice, the most common cases are those in which special circumstances considerably simplify our general formulas. The following two in particular deserve mention.

I. If the bar magnet is vertical, so that $F=\pm90^0$, the general formulas take the following form:
\SourceLeaf{437}
\[
\begin{aligned}
k&=\pm\sin f\\
\mathrm{d}D&=\pm\frac{3M}{2Tr^3}\sin2f\sin(D+g)\\
\frac{\mathrm{d}T}{T}&=\mp\frac{3M}{2Tr^3}\sin2f\sin(D+g)\\
\mathrm{d}i&=-\tfrac12\sin2i.\frac{\mathrm{d}T}{T}\mp\frac{M}{Tr^3}\cos i^2(3\sin f^2-1)\\
\frac{\mathrm{d}U}{U}&=\cos i^2.\frac{\mathrm{d}T}{T}\mp\frac{M}{2Tr^3}\sin2i(3\sin f^2-1)
\end{aligned}
\]
If the point $x,y,z$ is also at the same height as the centre of the bar magnet, then $z=0,f=0$, and consequently
\[
\begin{aligned}
\mathrm{d}D&=0\\
\mathrm{d}T&=0\\
\mathrm{d}i&=\pm\frac{M}{Tr^3}\cos i^2\\
\frac{\mathrm{d}U}{U}&=\pm\frac{M}{2Tr^3}\sin2i
\end{aligned}
\]
It follows that observations with a unifilar or bifilar magnetometer are entirely undisturbed by a second bar magnet in the same room, as long as that bar is kept vertical and its centre at the same height as the magnetometer bar.

II. If the bar magnet is horizontal, or $F=0$, our formulas become:
\[
\begin{aligned}
k&=\cos f\cos(G-g)\\
\mathrm{d}D&=\frac{M}{Tr^3}(3\cos f^2\cos(G-g)\sin(D+g)-\sin(D+G))\\
\frac{\mathrm{d}T}{T}&=\frac{M}{Tr^3}(-3\cos f^2\cos(G-g)\cos(D+g)+\cos(D+G))\\
\mathrm{d}i&=-\tfrac12\sin2i.\frac{\mathrm{d}T}{T}-\frac{3M}{2Tr^3}\cos i^2\sin2f\cos(G-g)\\
\frac{\mathrm{d}U}{U}&=\cos i^2.\frac{\mathrm{d}T}{T}-\frac{3M}{4Tr^3}\sin2i\sin2f\cos(G-g)
\end{aligned}
\]
If the bar magnet also lies in the magnetic meridian (so that $G=180^0-D$ in the natural position) or perpendicular to it (so that $G=90^0-D$ or $=270^0-D$, according as the north pole is on the west or east side), the formulas for $\mathrm{d}D$ and $\mathrm{d}T$ evidently admit still further simpli%
\SourceLeaf{438}fication. These cases occur when the bar whose effect at a distance is sought forms part of a unifilar magnetometer or of a bifilar magnetometer in the transverse position.

\Article{5}
If we want to compare the effects of a bar magnet in different horizontal positions, we can easily put each of the formulas given in the preceding article II into a form suited to this purpose. If, for example, we determine two quantities $p,P$ by the equations
\[
\begin{aligned}
p\cos P&=(3\cos f^2-1)\sin(D+g)\\
p\sin P&=\cos(D+g)
\end{aligned}
\]
the formula for $\mathrm{d}D$ becomes
\[
\mathrm{d}D=\frac{Mp}{Tr^3}\cos(G-g+P)
\]
It follows that $\mathrm{d}D$, for $G=g-P$ or for $G=180^0+g-P$, reaches its greatest value $\frac{Mp}{Tr^3}$ with a positive or negative sign, whereas it vanishes for $G=90^0+g-P$ and for $G=270^0+g-P$. In the same way, if we set
\[
\begin{aligned}
q\cos Q&=(3\cos f^2-1)\cos(D+g)\\
q\sin Q&=\sin(D+g)
\end{aligned}
\]
we obtain
\[
\frac{\mathrm{d}T}{T}=-\frac{Mq}{Tr^3}\cos(G-g-Q)
\]
from which we can similarly determine its maximum value and when it vanishes.

\Article{6}
The arrangements here offer several opportunities to apply these instructions, both in determining the mutual effects of the bars of the unifilar and bifilar magnetometers on one another and in determining the effects of both bars at a third site, where magnetic observations are made outdoors from time to time with other instruments on a fixed stone pier. The absolute coordinates of these three sites, expressed in metres and referred to the centre
\SourceLeaf{439}of the axis of \textsc{Reichenbach}’s meridian circle and, for the third coordinate, to the floor of the observatory, are as follows:

(I) Centre of the twenty-five-pound bar magnet of the bifilar magnetometer, for which, with the metre taken as the unit of length, $\frac{M}{T}=2.63318$,
\[
x=-3.391,\qquad y=+6.708,\qquad z=+0.661
\]
(II) Centre of the four-pound bar magnet of the unifilar magnetometer, for which $\frac{M}{T}=0.48592$
\[
x=-23.618,\qquad y=+69.206,\qquad z=-2.235
\]
(III) Centre of the stone pier and, as regards height, the position occupied by the centre of the needle of a \textsc{Robinson} dip circle,
\[
x=-21.546,\qquad y=+56.979,\qquad z=-1.665
\]
Only the final results of a calculation for four cases are given here. The values used for $D$ and $i$ are $18^0 11'54''$ and $67^0 36'$. For the present purpose the variation of these quantities, as well as of the values of $\frac{M}{T}$ for the two bar magnets, need not be considered.

(1) and (4) Effects of the bar magnet of the unifilar magnetometer, the former at site (III) and the latter at site (I).

(2) and (3) Effects of the bar magnet of the bifilar magnetometer at sites (III) and (II), assuming that bar to be in the transverse position with its north pole to the west.
\[
\begin{array}{c|r|r|r|r}
&\mathrm{d}D&\mathrm{d}T&\mathrm{d}i&\mathrm{d}U\\\hline
(1)&+64''72&-0.0000884\,T&+6''91&-0.0000071\,U\\
(2)&+3.04&+0.0000250\,T&-1.76&+0.0000043\,U\\
(3)&+1.82&+0.0000132\,T&-0.93&+0.0000023\,U\\
(4)&+0.50&+0.0000001\,T&-0.00&+0.0000001\,U
\end{array}
\]
The numbers for (2) and (3) merely change sign when the bar in the bifilar magnetometer is in the transverse position with its north pole to the east. The total disturbance at site III from both instruments is therefore
\SourceLeaf{440}
\[
\begin{array}{c|r|r}
&\multicolumn{2}{c}{\text{North pole in the bifilar magnetometer.}}\\
&\text{West}&\text{East}\\\hline
\mathrm{d}D&+67''76&+61''68\\
\mathrm{d}T&-0.0000634\,T&-0.0001134\,T\\
\mathrm{d}i&+5''15&+8''67\\
\mathrm{d}U&-0.0000028\,U&-0.0000114\,U
\end{array}
\]

\Article{7}
Finally, we shall show the connection between the formulas given in Article 2 for the effect of a bar magnet at a distance and a simple construction already mentioned in volume 2 of the \textit{Resultate} [1837. II.]. The reader can easily draw a figure from the instructions below or consult it in the place cited.

Let $A$ be the centre of the bar magnet, $n$ any other point on its magnetic axis through $A$ on the side of the magnetic north pole, $s$ a similar point on the side of the south pole, and $C$ the point at which we are to determine the magnetic effect of the bar on the unit of northern magnetic fluid imagined to be concentrated there. According to Article 2, the component forces $\xi,\eta,\zeta$ are expressed by the formulas
\[
\begin{aligned}
\xi&=\frac{3Mkx}{r^4}-\frac{MA}{r^3}\\
\eta&=\frac{3Mky}{r^4}-\frac{MB}{r^3}\\
\zeta&=\frac{3Mkz}{r^4}-\frac{MC}{r^3}
\end{aligned}
\]
where, as is easy to see, $k$ equals the cosine of the angle between $An$ and $AC$. The first parts of $\xi,\eta,\zeta$ evidently combine into a single force $\frac{3Mk}{r^3}$, which acts repulsively in the direction of the straight line $AC$ when $k$ is positive and attractively, or in the opposite direction $CA$, when $k$ is negative. Likewise the second parts of $\xi,\eta,\zeta$ combine into a single force $\frac{M}{r^3}$ whose direction is always parallel to $ns$. In the special case in which $AC$ makes a right angle with the magnetic axis, so that $k=0$, the first force vanishes and the second alone gives the
\SourceLeaf{441}entire effect. In every other case, in the plane containing $n,A,s,C$, let $CB$ be a perpendicular to $CA$, $B$ its intersection with the magnetic axis, and [$D$ the point on the straight line $AB$ for which] $AD=\tfrac13AB$. In the case of the figure in volume 2 of the \textit{Resultate}, where $AC$ makes an obtuse angle with $An$, so that $D$ and $B$ lie on the side of the south pole, the two forces given above are evidently proportional to the straight lines $CA$ and $AD$. The direction of the first coincides with $CA$, and the direction of the other is parallel to $AD$. The direction of their resultant will therefore be $CD$ and its magnitude $=\frac{CD}{AD}.\frac{M}{r^3}$. In the other case, which is absent from the figure in the place cited, $AC$ makes an acute angle with $An$, so that $B$ and $D$ lie on the side of the north pole. The same result holds with the sole difference that the direction of the angle of the bar magnet on an element of northern fluid is not expressed by $CD$, but by $DC$. This must therefore still be added in the place cited for completeness.
%
\clearpage
\fancyhead[L]{\small DETERMINING ABSOLUTE DECLINATION.}
\SourceLeaf{442}\pdfbookmark[0]{On using the magnetometer to determine absolute declination.}{en-absolute-declination-title}\hypertarget{en-absolute-declination-title}{}\zlabel{en-absolute-declination-title}
\begin{center}
{\Large\bfseries ON USING THE MAGNETOMETER\par\medskip TO DETERMINE ABSOLUTE DECLINATION.}
\par\bigskip
Resultate aus den Beobachtungen des magnetischen Vereins. 1841. I.
\end{center}
I do not intend to treat the subject named in the title in full once again. A very detailed paper on it has already appeared in volume 2 of the \textit{Resultate} [1837. VII.]. I shall limit myself here to a single main problem for which the treatment given there on pp. 121—124 seems inadequate. The problem is to determine the azimuth of the vertical plane containing the optical axis of the observing telescope.

The vertical plane in question is fixed by the mark and a fixed point on the scale, which is determined by the plumb line hanging above the centre of the objective of the observing telescope. A distant object whose azimuth is already known from other sources must be visible from the position of the observing telescope. The first task is therefore to determine the angle between this object and the mark, projected onto the horizontal plane. I assume that a theodolite of the familiar design introduced by \textsc{Reichenbach} is used for this task. This leaves open whether the same theodolite is used for the magnetic observations, for which a separate reading telescope can readily be used.

Such theodolites are ordinarily used to measure an\-gles between objects at such great distances that a slight
\expandafter\def\csname HistoricalNoteText443\endcsname{About 20 millimetres in the observations to be given below.}%
\SourceLeaf{443}departure in the actual construction from several of the conditions on which the design is based cannot produce an appreciable error. Indeed, absolute perfection is unattainable in any mechanical work. But when the objects (or one of them, as in the present case) are comparatively very close, these departures do require closer attention, and the following circumstances in particular must be considered.

I. The vertical axis of rotation, the horizontal axis of rotation and the optical axis of the telescope should intersect at a single point. Insofar as this condition is imperfectly met, there will be a threefold departure. Let $A,B$ be the two points on the vertical and horizontal axes of rotation, respectively, where these axes are closest to each other. Similarly, let $C,D$ be the corresponding points on the horizontal axis of rotation and the optical axis. Denote the distances $AB,BC,CD$ by $\alpha,\beta,\gamma$, with any convention for their signs. For example, one may take $\alpha$ as positive if $A$ is on the same side of the horizontal axis of rotation as the telescope’s eyepiece, $\beta$ as positive if $C$ lies to the right of $B$ for the observer at the eyepiece, and $\gamma$ as positive if $D$ lies above $C$.

II. The optical axis of the telescope should be perpendicular to the horizontal axis of rotation. This condition can be satisfied with all the required precision. However, to see a nearby object clearly after observing a distant one, the eyepiece tube must be drawn farther\HistoricalNote{443} out, giving the crosshairs a different position relative to the objective. We therefore have no grounds for assuming that the two positions of the eyepiece tube correspond to the same optical axis and must allow for the adjustment made for one position to be lost in the other. For greater generality, we may suppose that the adjustment has been made exactly for neither position and denote the collimation error by $c$ for the first position and by $c'$ for the second. These errors may be taken as positive when the optical axis makes an acute angle with the arm of the horizontal axis that lies to the observer’s right.

\SourceLeaf{444}Clearly, if the quantities $\beta,\gamma$ belong to the first eyepiece position, somewhat different values will take their place in the second position. We may denote these by $\beta',\gamma'$.

It is easy to express the effect of all these deviations on the measurement of both the horizontal angle between the two objects and their angles of elevation (if the theodolite also has a vertical circle) in exact equations, from which the results would be obtained by means of an equation of the fourth degree. But since all seven quantities $\alpha,\beta,\gamma,\beta',\gamma',c,c'$ can only be very small, we can safely neglect all quantities. that are of second or higher order in relation to them and express the result of their influence in a very simple form. We can dispense even with this calculation here. It is easy to see that if the telescope is reversed in the proper way, all seven deviations simply take the opposite signs while retaining their magnitudes. The same will therefore be true of the errors in the measurements made with the telescope seated in the two different ways. The mean of these two measurements is thus automatically free of the influence of these errors, without any need to know their separate components. We thereby obtain the true value of the angle between the two vertical planes that intersect in the vertical axis of the instrument and contain the two objects. The same is true of the elevations, which then refer to the point $A$, but are unnecessary for our present purpose.

The reversal must be carried out so that the pivots return to the same bearings, while the upper side of the telescope becomes the lower side and the objective takes the place of the eyepiece. This reversal thus amounts to a half-turn about the horizontal axis, for which the supports are simply too low. If instead the telescope were reversed by placing the pivots in the opposite bearings while keeping the objective end on the same side (which geometrically amounts to a half-turn about the axis of the telescope), the seven quantities $\alpha,\beta,\gamma,\beta',\gamma',c,c'$ would no longer all simply take the opposite signs. Only $\gamma,\gamma',c,c'$ would simply change sign. There is no assurance that the supports are \textit{exactly}
\expandafter\def\csname HistoricalNoteText445\endcsname{This tower is indicated on the first plate of the first volume of the \textit{Resultate} [1836. I.], roughly as it appears from the theodolite station with the window closed. From the position of the eye on which the perspective drawing is actually based, the tower is hidden by the wall to the left of the window.}%
\SourceLeaf{445}equidistant from the vertical axis, and hence. after such a reversal, the point $B$ might be different from the one before, so $\beta$ and $\beta'$ could also take different values. The fact that $\alpha$ keeps exactly its former value instead of changing sign is immaterial here, since $\alpha$ does not occur at all in the linear expression for the error in the measurement of the horizontal angle.

The simplest way to show how such an angle measurement can be used for the intended purpose is by an example. For this I choose the most recent application of the procedure, carried out on 11 March of this year.

At the local magnetic observatory, a church tower in the town is used to tie the observations to the true astronomical meridian. The tower’s finial rod is clearly visible from the station of the observing telescope through the open north window\HistoricalNote{445}, from the centre of the pier that has stood since July 1837 in place of the wooden tripod formerly used, at an azimuth of $173^0 35'25''5$. This azimuth was found by setting up a theodolite at another point in the room, with its vertical axis exactly in line with the centre of the pier and the church tower, and measuring the angles between that tower and two other church towers visible from there. The positions of these towers relative to the zero point at the astronomical observatory were known precisely from earlier measurements tied to the arc survey, so the azimuth in question could easily be calculated from those angle measurements.

An eight-inch \textsc{Ertel} repeating theodolite was then set up on the pier with its vertical axis passing as nearly as possible through the centre of the pier. The horizontal angle between the mark and the tower’s finial rod was measured with the telescope seated in the two ways described above, by 25 repetitions in each case. In the first position the angle was found to be
\[
=11^0 40'54''50
\]
\SourceLeaf{446}in the second
\[
=11^0 41'36''18
\]

The true value of the angle, with its vertex placed in the vertical axis of the theodolite, is therefore
\[
=11^0 41'15''34
\]
and the azimuth of the vertical plane through this vertical axis and the mark is consequently
\[
=161^0 54'10''16
\]

Another operation was carried out in conjunction with this one to find the point where this vertical plane cuts the scale.

A ring is fitted over the objective end of the theodolite telescope. On its front face it has two fine, diametrically opposite notches, with two corresponding small hooks on the rounded outer surface. A fine gold thread with a weight attached is hung from one or the other hook, depending on the position of the telescope. The ring is turned so that the diameter through the notches is perpendicular to the horizontal axis of rotation of the telescope. We can tell that this condition is met when the plumb line lying in the upper notch also aligns exactly with the lower one. To check this, the telescope must be set nearly horizontal, inclined downwards just enough for the thread still to hang freely in front of the ring. The coincidence is checked with a magnifying glass. The plumb line hangs a very short distance in front of the scale. The task is now to record the corresponding points on the scale in the two different positions of the telescope, with the telescope directed each time at the mark, or more precisely in its vertical plane. Strictly speaking, these are the points on the scale that lie in the vertical plane through the mark and the plumb line. They can be seen directly in the magnetometer mirror when the theodolite itself is to serve as the reading telescope, so that the scale is at a height suited to that use. It is hardly necessary to point out that in this case it may be necessary first to bring the bar magnet
\SourceLeaf{447}of the magnetometer into a position in which the relevant scale point appears near the crosshairs of the theodolite telescope, by means of a deflecting bar acting from a distance. At the local magnetic observatory, magnetic observations are now made with a separate reading telescope, which is lower above the pier than the theodolite telescope. Through the latter, the image of the scale in the magnetometer mirror is not visible because the scale is set at a height suited to the position of the reading telescope. To determine the scale point corresponding to the plumb line hanging from the theodolite telescope, I therefore used the reading telescope itself, set up for this purpose close to the mark in the vertical plane in question. There is clearly no need to be overly scrupulous about this last condition, since the plumb line, as already mentioned, hangs only a short distance from the scale. The plumb line was thus found to correspond
\begin{quote}
to scale point $850.8$ in the theodolite telescope’s first position, and

 to point $849.4$ in the second position,
\end{quote}
from which we may conclude that the vertical plane passing through the mark and the vertical axis of the theodolite, whose azimuth was determined above, cuts the scale at point $850.1$.

Determining the azimuth of the vertical plane containing the optical axis of the observing telescope now presents no further difficulty. If the plumb line hanging in front of the centre of its objective corresponds to scale point $850{,}1+n$, it suffices (since the scale is assumed to be set perpendicular to that plane) to divide the product $n.206265''$ by the horizontal distance of the scale from the mark, expressed in scale divisions, and to add the quotient with its sign to $161^0 54'10''16$. At present that distance is $=9638.7$. If the theodolite itself were used for observing, in the first position of the telescope this azimuth would be
\[
=161^0 54'25''1
\]
and in the second position
\[
=161^0 53'55''2
\]
\SourceLeaf{448}But, as already noted, a separate reading telescope is used for observing. After the preceding operations it was set up so that, with the optical axis directed at the vertical through the mark, the plumb line corresponded to point $850.0$. The required azimuth is therefore
\[
=161^0 54'8''0
\]

A few remarks about the procedure discussed here may be added.

I. If the horizontal axis has some play along its length in its bearings, care must be taken that it always has the same position relative to the supports in the individual angle measurements. One way is to take up the play on one side each time by pressing lightly against the end of a particular pivot. Without this precaution, one could not count on the quantity denoted above by $\beta$ retaining the same value in all repetitions in the first position of the telescope and always having exactly the opposite value in the second.

II. The operations described here do not require the optical axis of the theodolite telescope to be adjusted precisely for one of the two eyepiece positions, that is, to be perpendicular to the horizontal axis of rotation. If the theodolite also serves as a reading telescope, however, this adjustment must certainly be made before it is used in that way. It must be made for the position of the eyepiece tube used for observing, when the mark and the reflected image of the scale appear clearly. As is well known, the perpendicularity of the optical axis to the horizontal axis of rotation is checked by reversing the telescope, and specifically by the reversal that could \textit{not} be used in the angle measurements above [p. 439 of this volume], namely by putting the pivots in the opposite bearings without changing the direction in which the telescope points. Such a check usually concerns the eyepiece-tube position in which very distant objects can be seen clearly. and in this case it is indeed enough for such an object to appear on the crosshairs both before and after reversal. In the present case, however, if the plumb line hanging in front of the centre of the objective is in a different position after reversal, a second aiming point must be used next to the first, displaced by the same amount. Clearly, a separate reading telescope used in place of the theodo%
\SourceLeaf{449}%
lite must undergo the same adjustment and must therefore be mounted suitably for it. The horizontal axis of rotation must, of course, also be properly levelled. The two reading telescopes used with the local magnetometers, though of considerably greater optical power than is usual for theodolite telescopes, are mounted in almost exactly the same way as theodolites, only without graduated circles.

It may also be noted that the \textit{effect} of a collimation error on the azimuth of the optical axis is only a very small fraction of the collimation error itself. That fraction is determined by the difference between the secants of the two inclinations when the telescope is directed first at the mark and then at the mirror. In the local unifilar magnetometer these inclinations are $1^0 55'$ and $5^0 16'$. The difference between the azimuths of the optical axis when directed at the mark and at the mirror is therefore only $\frac{1}{272}$ of the collimation error itself. In similar circumstances it will therefore usually suffice to adjust the collimation using a distant object. For unless this adjustment has moved the crosshairs far from the centre of the eyepiece tube, drawing the tube farther out can hardly produce a collimation error of more than a small fraction of a minute of arc, so its effect remains quite imperceptible.

III. The purpose of leaving the plumb line permanently hanging from the observing telescope is to make any accidental displacement of the scale immediately apparent. If this occurs, one may either return the scale to its former position or count in the calculation from the point on the scale that corresponds to the plumb line after the change, in the same way as one previously counted from the former point. With the way the scale is now fastened to the pier at the magnetic observatory, however, accidental displacements no longer occur at all.

%
\clearpage
\fancyhead[L]{\small OBSERVATIONS OF MAGNETIC INCLINATION.}
\SourceLeaf{450}\pdfbookmark[0]{Observations of magnetic inclination in Göttingen.}{en-inclination-observations-title}\hypertarget{en-inclination-observations-title}{}\zlabel{en-inclination-observations-title}
\begin{center}
{\Large\bfseries OBSERVATIONS\par\medskip OF MAGNETIC INCLINATION IN GÖTTINGEN.}
\par\bigskip
Resultate aus den Beobachtungen des magnetischen Vereins. 1841. II.
\end{center}
\begingroup
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{#1.}{en-inclination-observations-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}%
\Article{1}
The dip circle used for the observations reported here is by \textsc{Robinson}. It was the last instrument of this kind supplied by that distinguished instrument maker.

The vertical circle has a clear diameter of $241.169$ millimetres and is graduated at intervals of ten minutes. The distance between the inner ends of two graduation marks is therefore $0.351$ millimetres. The marks look very elegant even under considerable magnification in the microscope. From measurements on several of them I found their width to be $=0.024$ millimetres, so that one mark covers nearly $41$ seconds of arc.

The diameter of the horizontal circle, measured where the end of the index line meets the graduation marks, is $148$ millimetres. The divisions are in half degrees and the vernier gives single minutes. Only one reading is taken.

The degrees on the vertical circle are numbered from both ends of a horizontal diameter, upwards and downwards to $90$. This arrangement may perhaps seem convenient in ordinary observations, but it easily causes confusion when a deliberately weighted needle is used and consequently moves into another quadrant, or when observations are also made in a vertical plane perpendicular to the magnetic meridian. At any rate, in such ca%
\SourceLeaf{451}%
ses the arrangement makes it necessary to keep a somewhat more laborious and less clearly arranged record. I would therefore prefer a continuous graduation in the same direction from $0$ to $360^0$, or twice from $0$ to $180^0$. I have made it a habit, in the lower quadrant on the left or the upper quadrant on the right, to write down at once the supplement to $180^0$ in place of the engraved reading. All the readings in this paper are given in that form. On the horizontal circle the numbers run twice in the same direction from $0$ to $180^0$. It would be more natural and convenient to number continuously up to $360^0$, and I have set down the readings that occur here in that form.

On the spirit level a deflection of one millimetre corresponds to an inclination of $9$ seconds of arc.

\Article{2}
The instrument has four needles, which I distinguish by the numbers $1,2,3,4$. The last two have rotatable axes, an arrangement I shall return to below. Microscope measurements revealed no difference in thickness among all eight pivots. I found this thickness to be $=0.590$ millimetres. Needles $1$ and $2$ weigh $16.5$ grams each, and the other two $20.5$ grams each.

There are small differences in the lengths of the individual needles. The measurements give
\begin{center}
\begin{tabular}{crcrl}
for &$1$&$.\quad.\quad.\quad.\quad.\quad.$&$240.931$&millimetres\\
&$2$&$.\quad.\quad.\quad.\quad.\quad.$&$240.866$&—\\
&$3$&$.\quad.\quad.\quad.\quad.\quad.$&$240.938$&—\\
&$4$&$.\quad.\quad.\quad.\quad.\quad.$&$240.954$&—
\end{tabular}
\end{center}
Thus the shortest needle is only $0.303$ millimetres shorter than the clear diameter of the circle, and the longest only $0.215$ millimetres shorter. This helps make the readings more precise, but it also means that even a very small eccentricity can impede the free motion of the needle. It is therefore difficult to adjust the parts of the instrument whose positions determine the eccentricity in an entirely satisfactory way, especially since their positions must also meet four other conditions, making \textit{six} in all.

\SourceLeaf{452}\Article{3}
These six conditions are as follows.

The two agate plates, on whose upper edges the pivots of the needle rest during observations, must be adjusted by the two pairs of screws that support them so that

1) their upper edges lie in a single plane,

2) this plane is perpendicular to the plane of the vertical circle, and

3) it lies below the centre of that circle at a distance equal to half the thickness of a pivot,

4) the line of intersection of those two planes makes a right angle with the vertical axis.

The cups by which the needle is lifted off the agate plates and set back on them, and which are screwed to the lifting frame with some freedom to shift. must also be adjusted so that after the needle is set down

5) its axis is perpendicular to the line of intersection last mentioned (in 4), and hence, in conjunction with condition 2, also perpendicular to the plane of the vertical circle, and at the same time

6) it meets the vertical diameter of the circle.

Conditions 1, 2, 4 together take the place of a single condition. When the upright axis of rotation is exactly vertical, a horizontal plane should touch the edges of both agate plates along their lengths, or along two lines. This assumes that the plane of the vertical circle is parallel to that axis of rotation and thus is also vertical with it. This can be regarded as the seventh condition. It is usually assumed tacitly, in reliance on the skill of the instrument maker. The instrument as it stands provides no means of testing it or, if necessary, correcting it.

\Article{4}
In making the observations to be given in this paper, I proceeded as follows to test the stated conditions, for lack of other means.

\SourceLeaf{453}To test the \textit{first} condition I used the flat glass of a so-called artificial horizon. After the frame with the cups had been removed, the glass was placed on the agate bearings with its ground, matt rear face turned upwards. If the condition is unmet, only \textit{one} agate plate will be touched along its whole length and the other at one endpoint. One can see this. if the error is not very small, with the naked eye. A spirit level placed on the glass gives greater precision and certainty by showing whether the glass has two different positions of contact or just one. It is easy to see that once the first condition is met, this spirit level can also be used to test the \textit{second} and \textit{fourth}.

To test the \textit{fifth} condition, the needle must be brought into two different positions of equilibrium. In both, the pivots have the same position on the bearings (or the same face of the needle is at the front), and the needle has only a moderate inclination to the horizontal line, but the end that was on the left in one position is on the right in the other. The most convenient way to obtain these two positions is to weight the needle suitably. The condition in question is met if the edge at each end of the needle projects just as far in front of the rim of the circle in one position as in the other. In regions where the inclination is only moderate, the two positions could already be obtained simply by turning the instrument through half a revolution, so that the plane of the circle is near the magnetic meridian in both cases.

A similar test can also be used for the \textit{second} condition, except that two opposite, nearly vertical positions of the needle must be produced. One arises on its own when the plane of the circle is brought nearly perpendicular to the magnetic meridian, and the other is obtained either by suitable weighting or by reversing the poles. It is easy to see, however, that this procedure is equivalent to the one mentioned above using the spirit level only if the seventh condition is met. Combining both methods thus gives a kind of test of that condition itself. It can, of course, be only very imperfect, since one can judge only by estimation whether the edge of the needle projects equally far in front of the rim of the circle.

\expandafter\def\csname HistoricalNoteText454\endcsname{Except for those of 23 September.}%
\SourceLeaf{454}The same combined positions of the needle also serve to test the other two conditions. The \textit{sixth} condition is met if each end of the needle is as far from the inner face of the circle in the first nearly horizontal position as in the second. The same applies to the \textit{third} condition in the nearly vertical positions. If the two halves of the needle were exactly equal in length, it would clearly suffice to compare the distances of both ends of the needle from the inner face of the circle with one another in one nearly horizontal and one nearly vertical position. But with our instrument, where the clearances are so very small in general, this is insufficient, and even a very slight inequality between the two halves of the needle becomes apparent.

\Article{5}
How difficult it is to meet all the conditions at once in this way is clear from the fact that the two screws on which each agate plate rests are only eight millimetres apart. Since the pitch of a screw thread is $0.283$ millimetres, half a turn of one screw already turns the corresponding agate plate by one degree.

The task is made much easier by a special device that I had made only later, which brings the edges of the agate plates into a single plane and makes that plane horizontal. I shall pass over its description for now, since it could not yet be used for the observations reported here\HistoricalNote{454}. A second device, likewise completed only after the observations ended, serves to determine precisely the deviation of the main circle from the vertical. It gave a deviation of \textit{ten minutes}, but removing the deviation will first require an alteration to the instrument. In any event, its effect on the inclinations cannot amount even to one second of arc.

In general, I must point out that small errors in the various adjustments can have only a barely perceptible effect on the determination of inclina%
\SourceLeaf{455}%
tion. The effect that some of the errors have on the position of the needle is only of second order in those errors. The effect of the others, notably eccentricity and a tilt of the plane touching the agate plates in the direction parallel to the plane of the circle (errors with respect to conditions 3, 6 and 4), is completely eliminated by combining the individual observations. I therefore cannot agree with \textsc{Horner}'s view that one should attend \textit{above all} to removing this last error (Physik. Wörterb., vol. 5, p. 759). I regard it as the error whose complete removal matters least.

\Article{6}
The inclination observations to be given here were all made outdoors at the site described in the \textit{Resultate} 1840. II. [p. 433 of this volume]. A shelter kept the sun's rays off the instrument. It was set up on the stone so that the straight line through the points of two feet was nearly perpendicular to the magnetic meridian. The places of all three feet were marked for that position. The instrument was oriented precisely with respect to the magnetic meridian by an auxiliary needle supplied with it, which is suspended from a point by means of a small agate cap. The support for that point has two short cylindrical side arms that are placed in the two cups. The point then stands vertical of its own accord under the weight of the freely hanging part of the support. I have often used this method of orientation together with the usual method of taking corresponding inclinations in two positions of the vertical circle nearly perpendicular to the magnetic meridian. I have always found only quite negligible differences, which shows that the auxiliary needle is sufficiently sensitive and introduces no constant deviation. Incidentally, a slight departure of the vertical plane in which one observes from the magnetic meridian, which is itself not entirely constant during the observations, has only a second-order effect on the tilt of the dip needle, which can be regarded as quite imperceptible.

\SourceLeaf{456}\Article{7}
Even the most skilled instrument makers can make the centre of gravity of a needle coincide with the axis of rotation only approximately. There is almost always some remaining offset. Its effect on the position in which the needle settles is to be determined or eliminated by combining observations made under several different sets of conditions. Reversing the poles of the needle is an essential part of varying those conditions. Other things being equal, the more weakly the needle is magnetised, the stronger that effect. But one is not entitled to assume. that the needle will have the same magnetic strength after its poles have been reversed as it did before. An exact reduction of the observations therefore depends on knowing the ratio of these quantities. This can be found by observing the swing duration of the needle. For several reasons, however, I preferred \textit{horizontal} swings, and to observe them I used a special apparatus made by Inspector \textsc{Meyerstein}. The needle swings in a wooden box with glazed lids. It rests on a light yoke suspended by a silk thread $270$ millimetres long, protected from draughts by a glass tube. As the needle swings, its ends move along two graduated arcs, each spanning $40$ degrees and divided into half degrees, so that $5$ minutes can be estimated with confidence. Each needle's swing duration was determined before and after it was stroked to reverse its poles, each time from $150$ swings divided into three sets. After proper reduction to infinitely small arcs, the sets always give results in excellent agreement. The observations usually began with an arc of swing of about $36$ degrees. It is worth noting here that, in contrast to the experience with heavier bars mentioned in the \textit{Resultate} 1837. IV [p. 385 of this volume], the arc of swing decreased at nearly the same rate on all days and for all needles. The time in which the arc fell to a quarter of its original value was thus $14$ minutes, with slight variations. These observations of swings were always made on a stone pedestal in the observatory, since the ratio matters here more than the absolute duration. The small external influences that might be present there cannot affect the ratio appreciably.

\expandafter\def\csname HistoricalNoteText457\endcsname{The most striking example of this kind is given on p. 142 of the \textit{Fifth Report of the British association for the advancement of Science}. The eight needles with which Captain Ross determined the inclination in London gave differences of up to 41 minutes, even though the observations with each individual needle were numerous and agreed well with one another. In England this unusual occurrence, about which no further details are given, was attributed to the pivots not being perfectly cylindrical, and it was for this very reason that rotatable pivots were tried.}%
\SourceLeaf{457}\Article{8}
In the inclination observations made in the summer of 1842, I in\-tended both to establish the magnetic inclination for that time and to determine what degree of accuracy can be achieved with the instrument in use. It seemed insufficient to me to estimate the reliability of the final results, which are influenced by many different circumstances, from the differences in the needle's settling positions when it is repeatedly lifted \textit{by means of the cup lever}. Nor can that purpose be served by merely comparing the inclination results obtained from observations on different days, since the random observational errors attributable to the instrument are then mixed with actual fluctuations in the inclination itself. I was also eager to find out whether my four needles would give results that agreed, or whether they would give distinctly and substantially different results, as has happened to some observers\HistoricalNote{457}.

These considerations led me to arrange the observations somewhat differently from usual. The essential difference will be clear from what follows.

The position of the needle, that is, the position of both tips with respect to the graduations on the circle, is usually observed in four different combinations of the position of the circle and the way the needle is placed in it. The graduated face of the circle and the marked face of the needle can face east or west, in the same or in opposite directions. The same combinations are repeated after reversing the poles, giving $16$ readings in all. Their simple arithmetic mean is taken as the inclination provided they do not differ greatly as a result of a large offset of the needle's centre of gravity from its pivot axis. In the opposite case a more elaborate calculation is used. It goes without saying that each of the $16$ readings
\SourceLeaf{458}may itself already be the mean of a smaller or larger number of settling positions obtained by repeatedly lifting the needle in each combination.

My procedure differs in that I observed with two needles on each day, without reversing their poles between the observations. The poles were reversed between two successive observations, and always on just one needle, alternating between the two. It is clear that in this way the observations of four days cover all combinations of the different polarisations of the two needles, as happened with needles 1 and 3 from 6 to 9 July and with needles 2 and 4 from 17 to 20 July. Continuing these similarly combined alternations over eight days of observation, as was done with needles 1 and 2 from 20 May to 5 June and with needles 3 and 4 from 8 to 25 June, thus gave each combination of polarisations twice. Each day's observations were arranged so that the results from both needles would be as nearly simultaneous as possible. To achieve this, the four combinations mentioned above were first observed in full with one needle, each with the needle laid back four times. The corresponding combinations were then observed with the second needle, with the needle laid back eight times. Finally the same combinations were observed again with the first needle, but in reverse order and with the needle laid back four times.

With this arrangement, a single day's observations by themselves do not yet give a determination of the inclination. But if they are combined with the following day's observations, the needle whose magnetisation was left unchanged clearly shows how much the inclination differed on the two days. The observations made with the other needle in only one polarisation can then be reduced to a single time and thus made complete. For a more rigorous treatment covering all the observations of all 24 days, however, the relation of the partial results to one another must first be discussed in more detail.

\Article{9}
The most convenient way to begin this development, which is important in more than one respect, is with an example taken from an observation made in the cus%
\SourceLeaf{459}%
tomary way. I made such observations on several days as well.

For this purpose I choose the observation with needle 1 on the morning of 23 September 1842, from $8\frac{1}{2}$ to $11$ o'clock. The magnetic orientation was obtained with the auxiliary needle in the way described in Article 6. The index of the azimuth circle, whose degrees increase from left to right and which I count from $0$ to $360^0$, as noted above, indicated $90^0\ 5'$ when the vertical circle was in the meridian with its graduated side facing east.

Besides the usual eight combinations in the magnetic meridian, I made just as many in the vertical plane perpendicular to it on that day. I include these observations here, since they give occasion for several matters to discuss. The needle, like the other three, is marked on one side with the letters $A$, $B$ at its ends, so that the polarisation and the way it is placed can easily be distinguished. In each of the $16$ combinations the needle was laid on the agate plates five times by means of the cup lever. In the following overview, however, I give only the mean values of the corresponding settling positions.

\begin{center}
\textit{Needle end $B$ north pole.}\par\smallskip
{\fontsize{9}{11}\selectfont
\begin{tabular}{c||cc||cc}
Azimuth&\multicolumn{4}{c}{Marked face of the needle}\\
circle&\multicolumn{2}{c||}{front}&\multicolumn{2}{c}{back}\\
&below&above&below&above\\\hline
$90^0\ 5'$&$67^0\ 27'\ 54''$&$67^0\ 29'\ 36''$&$67^0\ 45'\ 39''$&$67^0\ 44'\ 51''$\\
$180\ 5$&$89\ 52\ 39$&$89\ 52\ 51$&$90\ 12\ 30$&$90\ 10\ 30$\\
$270\ 5$&$112\ 18\ 39$&$112\ 16\ 45$&$112\ 38\ 51$&$112.\ 33\ 54$\\
$0\ 5$&$89\ 58\ 33$&$89\ 57\ 48$&$90\ 13\ 27$&$90\ 10\ 54$
\end{tabular}}
\par\medskip
\textit{Needle end $A$ north pole.}\par\smallskip
{\fontsize{9}{11}\selectfont
\begin{tabular}{c||cc||cc}
$90^0\ 5'$&$68^0\ 2'\ 51''$&$68^0\ 2'\ 33''$&$67^0\ 35'\ 15''$&$67^0\ 37'\ 0''$\\
$180\ 5$&$90\ 14\ 48$&$90\ 12\ 21$&$89\ 51\ 12$&$89\ 51\ 36$\\
$270\ 5$&$112\ 27\ 21$&$112\ 22\ 33$&$112\ 7\ 6$&$112\ 5\ 33$\\
$0\ 5$&$90\ 16\ 15$&$90\ 14\ 0$&$89\ 53\ 54$&$89\ 54\ 18$
\end{tabular}}
\end{center}

\Needspace{6\baselineskip}
\SourceLeaf{460}The duration of a horizontal swing was found to be
\begin{center}
\begin{tabular}{lll}
before the observations&$.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.$&$5''83555$\\
after the observations&$.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.$&$5.87416$
\end{tabular}
\end{center}

\Article{10}
I turn first to the differences between the readings of the lower and upper tips. These differences depend on the fact that the pivot axis passes neither through the centre of the graduations nor through the straight line joining the two tips of the needle. Let $x$, $y$ denote the coordinates of the intersection of the pivot axis with the plane of the circle, measured from the centre of the graduations in divisions of arc along the inner circumference. Let $x$ be parallel to the diameter through the two zero points and positive to the right, and $y$ parallel to the diameter through the two $90^0$ points and positive upwards. Further, let $180^0-z$ be the angle between the two planes drawn through the pivot axis and the tips $A$ and $B$, with the convention that, if the needle is imagined horizontal with its marked side facing upwards, the angle is counted from $A$ to $B$ from left to right. Finally, let $l$ be the mean of the two readings. Their difference, understood as the lower reading subtracted from the upper, is then
\[
=2x\sin l+2y\cos l\pm z
\]
where the upper sign applies when the marked face is at the front and the upper tip is $A$ (the south pole here), or when that face is at the back and $B$ is uppermost. The lower sign applies in the other two cases.

The observations above thus give $16$ equations, from which the method of least squares gives
\[
\begin{aligned}
x&=-38''3\\
y&=+153.2\\
z&=+75.4
\end{aligned}
\]
\Needspace{20\baselineskip}
The comparison then gives the following when the results are arranged by the magnitude of $l$
\SourceLeaf{461}\begin{center}
{\fontsize{9}{11}\selectfont
\begin{tabular}{c|r|r|r}
$l$&Observation&Calculation&Error\\\hline
$67^0\ 28'\ 45''$&$+102''$&$+122''$&$-20''$\\
$67\ 36\ 7$&$+105$&$+121$&$-16$\\
$67\ 45\ 15$&$-48$&$-30$&$-18$\\
$68\ 2\ 42$&$-18$&$-32$&$+14$\\
$89\ 51\ 24$&$+24$&$0$&$+24$\\
$89\ 52\ 45$&$+12$&$-1$&$+13$\\
$89\ 54\ 6$&$+24$&$-1$&$+25$\\
$89\ 58\ 10$&$-45$&$-1$&$-44$\\
$90\ 11\ 30$&$-120$&$-153$&$+33$\\
$90\ 12\ 10$&$-153$&$-153$&$0$\\
$90\ 13\ 34$&$-147$&$-153$&$+6$\\
$90\ 15\ 7$&$-135$&$-153$&$+18$\\
$112\ 6\ 19$&$-93$&$-111$&$+18$\\
$112\ 17\ 42$&$-114$&$-112$&$-2$\\
$112\ 24\ 57$&$-288$&$-264$&$-24$\\
$112\ 36\ 22$&$-297$&$-264$&$-33$
\end{tabular}}
\end{center}

The sum of the squares of the remaining errors is $7924$, from which it is inferred that the mean error of the difference of two means of five readings can be taken as
\[
=\BareRoot{\frac{7924}{13}}=24''7
\]
and the mean error of a single reading of one tip as
\[
=\BareRoot{\frac{5}{2}.\frac{7924}{13}}=39''0
\]
This is indeed a very satisfactory accuracy, which a similar analysis of the observations from other days confirms and sometimes even surpasses. It may be worth noting, however, that achieving such agreement depends essentially on lifting the needle only when it is at rest or close to its resting position. Without this precaution, the needle, whose swing consists in the pivots rolling on the bearing, would come to rest at a different place on the bearing from where it is laid down. The eccentricity component $x$ would then be variable.

The method described here does yield the values of the eccentricity components $x$ and $y$ with considerable accuracy, but these values
\SourceLeaf{462}cannot directly tell us whether, and by how much, the bearings and cups still have to be moved to meet conditions 3 and 6 in Article 3. The conditions refer to the centre of the inner circle, whereas the values refer to the centre of the graduations. These centres may differ slightly, and they actually do differ in the instrument in question. In fact, before the observations given here, the relevant adjustments had been made with every possible care.

The quantity denoted by $z$ is evidently constant for each needle, and a similar treatment of the observations from other days has given nearly the same value For the other three needles I found
\begin{center}
\begin{tabular}{crll}
for needle&$2$&$.\quad.\quad.\quad.\quad.\quad.\quad.\quad.$&$+3'\ 18''$\\
&$3$&$.\quad.\quad.\quad.\quad.\quad.\quad.\quad.$&$-1\ 4$\\
&$4$&$.\quad.\quad.\quad.\quad.\quad.\quad.\quad.$&$+1\ 2$
\end{tabular}
\end{center}

Although knowing these values is of no particular practical interest, their smallness does credit to the care the distinguished instrument maker devoted to making the needles.

\Article{11}
The mean of the readings at the two tips gives us the inclination of the straight line joining those tips, or of a line parallel to it, to the diameter of the vertical circle marked $0$. I set out these $16$ means here in pairs.
\begin{center}
\textit{Needle end $B$ north pole}\par\smallskip
{\fontsize{9}{11}\selectfont
\begin{tabular}{c|c||c|c}
Azim.&Marked needle face&Azim.&Marked needle face\\
circle&front&circle&back\\\hline
$90^0\ 5'$&$67^0\ 28'\ 45''$&$270^0\ 5'$&$112^0\ 36'\ 23''$\\
$180\ 5$&$89\ 52\ 45$&$0\ 5$&$90\ 12\ 11$\\
$270\ 5$&$112\ 17\ 43$&$90\ 5$&$67\ 45\ 15$\\
$0\ 5$&$89\ 58\ 10$&$180\ 5$&$90\ 11\ 30$
\end{tabular}}
\par\medskip
\textit{Needle end $A$ north pole}\par\smallskip
{\fontsize{9}{11}\selectfont
\begin{tabular}{c|c||c|c}
$90^0\ 5'$&$68^0\ 2'\ 42''$&$270^0\ 5'$&$112^0\ 6'\ 20''$\\
$180\ 5$&$90\ 13\ 34$&$0\ 5$&$89\ 54\ 6$\\
$270\ 5$&$112\ 24\ 57$&$90\ 5$&$67\ 36\ 7$\\
$0\ 5$&$90\ 15\ 8$&$180\ 5$&$89\ 51\ 24$
\end{tabular}}
\end{center}

\SourceLeaf{463}The settings placed side by side here are those in which the pivot axis had the same orientation relative to the points of the compass while the vertical circle was in opposite positions. The relation between two such numbers $l$ and $l'$ is very simple if the bearings have been adjusted so that a plane perpendicular to the vertical axis of rotation touches them. On that assumption the pivot axis lies in a horizontal plane in both settings, so the needle plainly comes to rest in the same position. That is, if by $L$ we mean the inclination of the straight line drawn from the upper tip to the lower tip to the horizontal radius of the circle that lies on the right of the marked face of the needle in each setting, then $L$ has the same value in both settings. The inclination is given by
\[
\begin{aligned}
\text{in the first setting }&=l-\alpha\\
\text{and in the second }&=180^0-(l'-\alpha)
\end{aligned}
\]
if $\alpha$ denotes the error of the zero point, that is, the reading at the radius of the circle that makes a right angle with the vertical axis. Under the assumption above we therefore have
\[
\alpha=\tfrac{1}{2}(l+l')-90^0,\qquad L=\tfrac{1}{2}(l+180^0-l')
\]
From the observations on 23 September, when this adjustment had been made with the greatest care using the device mentioned in Article 5, we thus obtain eight different determinations of $\alpha$
\begin{center}
\begin{tabular}{r}
$+2'\ 34''$\\
$2\ 28$\\
$1\ 29$\\
$4\ 50$\\
$4\ 31$\\
$3\ 50$\\
$0\ 32$\\
$3\ 16$
\end{tabular}
\end{center}

The sum of the squares of the deviations, expressed in seconds, from the mean $2'56''$ is found to be $=57214$. If these deviations are treated as entirely random, they therefore give the mean error of the
\SourceLeaf{464}result from a pair of corresponding settings as $=\BareRoot{\frac{57214}{7}}=90''4$. We see that with this instrument the anomalies in the settings are much larger than the errors of reading alone.

\Article{12}
The situation is different, however, if the bearings have not been adjusted as precisely as assumed. Suppose that their edges do lie in a single plane, but that this plane is not perpendicular to the vertical axis. The plane then tilts in opposite directions relative to the horizontal plane in the two settings. Only its tilt along the bearing edges, or parallel to the plane of the circle, matters here, since a slight tilt across them, or along the axis of the needle, has no perceptible effect on the position in which the needle comes to rest. Let $L$ denote the inclination of the needle, in the same sense as above, that would occur if it rested on a perfectly horizontal bearing. Let $\delta$ denote the corresponding directive force, that is, the coefficient by which the sine of a deflection from the resting position must be multiplied to express the torque of the force driving the needle back to that position. Finally, let $L+\beta$ be the inclination that actually occurs on the tilted bearing in the first setting. It is then easy to show that
\[
\delta\sin\beta=p\rho\sin\gamma
\]
where $p$ denotes the weight of the needle, $\rho$ the radius of the pivots, and $\gamma$ the tilt of the bearing to the horizontal. The last quantity is taken positive when the bearing is lower on the right of the marked face of the needle. In the second setting, however, we must evidently put $-\gamma$ in place of $\gamma$, which changes $\beta$ to $-\beta$, so the inclination of the needle in this second setting becomes $L-\beta$. We therefore have
\[
l-\alpha=L+\beta,\qquad180^0-(l'-\alpha)=L-\beta
\]
and hence, just as in the preceding article,
\[
\tfrac{1}{2}(l+180^0-l')=L
\]
while in place of the other equation there we now have
\[
\tfrac{1}{2}(l+l')-90^0=\alpha+\beta
\]

\expandafter\def\csname HistoricalNoteText465\endcsname{Strictly speaking, it is the sum of the moments of inertia of the needle and the yoke. Separating the two is partly impracticable and partly unnecessary, since this yoke is used only for horizontal swings.}
\SourceLeaf{465}But if the edges of the agate plates do not lie in a single plane at all, these same two formulas will still be sufficiently accurate if we take $\gamma$ to be the mean of the inclinations of the two edges, provided that the centre of gravity of the needle is nearly equidistant from the two bearing points of the pivots. Strictly speaking, a small modification is still required because the straight line joining the two points of contact between the pivots and the bearings does not have quite the same azimuth in the two settings. But the effect of this circumstance on the position of the needle may be regarded as quite imperceptible even where it is strongest, namely in observations in the plane perpendicular to the magnetic meridian.

\Article{13}
Since it is of some interest to see how much the tilt of the bearings affects the setting of the needle when the bearings have not been adjusted, I add here what is needed to determine this for the needle used on 23 September. To determine its moment of inertia, I had previously observed its horizontal swings both without and with a ring resting on it. The moment of inertia of the ring itself could be calculated with sufficient precision from its weight and dimensions. On 21 September the figures were
\begin{center}
{\fontsize{9}{11}\selectfont
\begin{tabular}{llrl}
Swing duration without ring&$.\quad.\quad.\quad.$&$5''88431$&\\
\hspace{2em}---\quad with ring&$.\quad.\quad.\quad.$&$7.32835$&\\
Weight of the ring&$.\quad.\quad.\quad.\quad.\quad.\quad.$&$19.2385$&grams\\
Inner diameter&$.\quad.\quad.\quad.\quad.\quad.$&$75.525$&millimetres\\
Outer diameter&$.\quad.\quad.\quad.\quad.\quad.$&$79.767$&---
\end{tabular}}
\end{center}

\Needspace{6\baselineskip}
Taking the gram and millimetre as units, we obtain
\begin{center}
\begin{tabular}{llr}
Moment of inertia of the ring&$.\quad.\quad.\quad.$&$29019$\\
\hspace{2em}---\quad of the needle\footnotemark&$.\quad.\quad.\quad.$&$52662$
\end{tabular}
\end{center}
\footnotetext{\csname HistoricalNoteText465\endcsname}

\SourceLeaf{466}Combining this with the swing durations given above in Article 9 for 23 September, and taking the length of the simple seconds pendulum at Göttingen to be $994.126$ millimetres, we obtain in the usual way
\begin{center}
\begin{tabular}{llr}
\multicolumn{3}{l}{horizontal magnetic directive force}\\
\quad before restroking&$.\quad.\quad.\quad.$&$1.5556$\\
\quad after restroking&$.\quad.\quad.\quad.$&$1.5352$
\end{tabular}
\end{center}

Strictly speaking. these numbers apply in the first instance only to the place where the swings were observed and thus include any local influences present there. This effect, which in any case is only small, is immaterial for the present purpose.

With an inclination of $67^0\ 40'\ 54''$ we further obtain
\begin{center}
\begin{tabular}{llr}
\multicolumn{3}{l}{total magnetic directive force,}\\
\quad before restroking&$.\quad.\quad.\quad.$&$4.0965$\\
\quad after restroking&$.\quad.\quad.\quad.$&$4.0429$\\
\multicolumn{3}{l}{vertical magnetic directive force}\\
\quad before restroking&$.\quad.\quad.\quad.$&$3.7897$\\
\quad after restroking&$.\quad.\quad.\quad.$&$3.7401$
\end{tabular}
\end{center}

If we disregard the small modification of the needle's magnetic directive force caused by the eccentricity of its centre of gravity, these four numbers can be taken as the values of $\delta$, according as the observation was made in the magnetic meridian or in the plane perpendicular to it. Since $\beta$ and $\gamma$ are always small enough that these quantities themselves can be used in place of their sines, so that
\[
\beta=\frac{p\rho}{\delta}.\gamma
\]
we obtain the following, according as the strength of magnetisation before or after restroking is taken as the basis.

For observations in the magnetic meridian
\[
\beta=1{,}1882\gamma\quad\text{or}\quad\beta=1{,}2039\gamma
\]
For observations in the plane perpendicular to the magnetic meridian
\[
\beta=1{,}2844\gamma\quad\text{or}\quad\beta=1{,}3014\gamma
\]

\SourceLeaf{467}The relations between the individual observations considered so far are of course not essential if all we want is to derive the magnetic inclination from them all. But they are of some importance in testing and confirming the result, since genuine confidence in the whole can arise only from a clear understanding of the satisfactory agreement among the parts.

\Article{14}
The observations have now been reduced to the eight values of $L$. These can be understood as the inclinations, in equilibrium, of the straight line drawn from the south pole tip of the needle to the north pole tip, to the horizontal radius of the circle on the right of the marked face of the needle. This assumes that the pivots rest on a horizontal surface, or, what is evidently the same from the standpoint of statics, that the needle can turn only about the axis of its pivots. In other words, the values of $L$ are the corrected values of the numbers listed in Article 11 under the heading \textit{Marked needle face at the front}. They are free of the effects of the zero-point error and the departure of the bearings from the horizontal
\begin{center}
\textit{Values of $L$.}\par\smallskip
\begin{tabular}{c|c|c}
Az. circle&$B$ north pole&$A$ north pole\\\hline
$90^0\ 5'$&$67^0\ 26'\ 11''$&$67^0\ 58'\ 11''$\\
$180\ 5$&$89\ 50\ 17$&$90\ 9\ 44$\\
$270\ 5$&$112\ 16\ 14$&$112\ 24\ 25$\\
$0\ 5$&$89\ 53\ 20$&$90\ 11\ 52$
\end{tabular}
\end{center}

To express in an equation how the values of $L$ depend on the elements that determine them, I use the following notation.

$V$\quad Position of the azimuth circle for the observation.

$V^0$\quad Position of the azimuth circle at which the vertical circle is in the magnetic meridian and its graduated side faces east.

$i$\quad Magnetic inclination.

\SourceLeaf{468}$m$\quad The product of the magnetic moment of the needle and the total intensity of the Earth's magnetic force, taking gravity as the unit of accelerating forces.

$q$\quad The weight of the needle multiplied by the distance of its centre of gravity from the pivot axis.

$c$\quad The acute angle between the straight line joining the tips of the needle and its magnetic axis, positive if the latter lies to the right when the needle is imagined horizontal with its marked face upwards.

$Q$\quad The angle between the straight line from the south pole tip of the needle to the north pole tip and the straight line from the pivot axis to the centre of gravity, reckoned from the first line, from left to right, with the needle in the same position as for $c$.

$\delta$\quad The directive force.

Resolving the Earth's magnetic force into a vertical and a horizontal component, we get from the first the torque, taken positive in the direction of increasing $L$,
\[
m\sin i\cos(L+c)
\]
and from the other
\[
-m\cos i\cos(V-V^0)\sin(L+c)
\]
Gravity, on the other hand, produces the torque
\[
q\cos(L+Q)
\]
Since $L$ specifies the equilibrium position, the sum of these three torques is $=0$. This gives us the main equation
\[
-\sin i\cos(L+c)+\cos i\cos(V-V^0)\sin(L+c)=\frac{q}{m}.\cos(L+Q)
\]
If we write $L+z$ in place of $L$ in the sum of the three torques, we get the torque that occurs at a deflection $z$ from equilibrium. If this expression is expanded in two parts with the factors $\cos z$ and $\sin z$, the first vanishes by the main equation, and the second is $=-\delta\sin z$ by the definition of the directive force.
\SourceLeaf{469}We thus have the general formula for $\delta$
\[
\delta=m\sin i\sin(L+c)+m\cos i\cos(V-V^0)\cos(L+c)+q\sin(L+Q)
\]
For the three principal cases this gives the following.

I.\quad For $V=V^0$
\[
\begin{aligned}
\sin(L+c-i)&=\frac{q}{m}\cos(L+Q)\\
\delta&=m\cos(L+c-i)+q\sin(L+Q)\\
&=\frac{m\cos(Q+i-c)}{\cos(L+Q)}=\frac{q\cos(Q+i-c)}{\sin(L+c-i)}
\end{aligned}
\]

II.\quad For $V=V^0+180^0$
\[
\begin{aligned}
\sin(L+c+i)&=-\frac{q}{m}\cos(L+Q)\\
\delta&=-m\cos(L+c+i)+q\sin(L+Q)\\
&=-\frac{m\cos(Q-c-i)}{\cos(L+Q)}=\frac{q\cos(Q-c-i)}{\sin(L+c+i)}
\end{aligned}
\]

III.\quad The same for $V=V^0+90^0$ and $V=V^0+270^0$
\[
\begin{aligned}
\sin i\cos(L+c)&=-\frac{q}{m}\cos(L+Q)\\
\delta&=m\sin i\sin(L+c)+q\sin(L+Q)\\
&=-\frac{m\sin i\sin(Q-c)}{\cos(L+Q)}=\frac{q\sin(Q-c)}{\cos(L+c)}
\end{aligned}
\]

In our example the values of $L$ in the last two cases differ instead of agreeing, by $3'\ 3''$ and $2'\ 8''$ respectively. These differences are due partly to random errors of observation and partly to several circumstances acting together. The initial magnetic orientation is slightly uncertain. The magnetic declination, and therefore the value of $V^0$, varies over the course of the observations. The horizontal circle has a slight eccentricity that cannot be checked in the absence of a double reading. Finally, setting the needle down with the cups can make the pivot axis perpendicular to the plane of the circle only imperfectly. We reduce the effects of all these circumstances as far as possible by taking the means of the two settings and using the following values

\SourceLeaf{470}\begin{center}
\begin{tabular}{llr}
for $B$ north pole&$.\quad.\quad.\quad.\quad.$&$L=89^0\ 51'\ 49''$\\
for $A$ north pole&$.\quad.\quad.\quad.\quad.$&$L=90\ 10\ 48$
\end{tabular}
\end{center}
Even so, because of these circumstances the result for the setting perpendicular to the magnetic meridian must always be regarded as slightly less reliable than the results for the positions in the meridian itself, where the effect of those causes may be regarded as imperceptible.

\Article{15}
Let the six remaining numbers of the original $32$ be denoted from now on as follows.
\begin{center}
\begin{tabular}{l|l}
Values of $L$&for $V-V^0=$\\\hline
$f,\ f'$&$0$\\
$180^0-g,\ 180^0-g'$&$180^0$\\
$h,\ h'$&$90^0$ and $270^0$
\end{tabular}
\end{center}
The unprimed symbols refer to $B$ as north pole, and the primed symbols to $A$ as north pole. It is clear that, for the positions in the magnetic meridian, $f,f',g,g'$ are all inclinations of the straight line drawn from the south pole tip of the needle to the north pole tip below the northern horizontal line. The first two are for the position in which the marked face of the needle faces east, and the other two for the opposite position. For the positions in the plane perpendicular to the magnetic meridian, $h,h'$ are instead the inclinations of that same straight line to the eastern or western horizontal line, according as the marked face of the needle faces south or north.

Of the elements on which these six quantities depend, $q$ is entirely constant, and $i$ must be taken to be the same for all, since we cannot account for the small fluctuations that may occur over the course of the observations. But $Q,m,c$ change their values after restroking. In particular $Q$ changes by exactly $180^0$, while $m$ and $c$ change without any definite relation to their former values beyond the following. If the poles are reversed by a uniform stroking procedure using str\SourceLeaf{471}ong stroking bars, we can be sure that the difference, and in the case of $c$ also the absolute values, cannot be very considerable. If I now let the unprimed symbols $Q,m,c$ denote the particular values for the observations with $B$ as north pole, and, for the observation with $A$ as north pole, put $Q+180^0,m',c'$ in their place, the general equations of the preceding article become the following six
\[
\begin{array}{lll}
\sin(f+c-i)=\frac{q}{m}\cos(f+Q)&.\ .\ .\ .\ .\ .\ .&(1)\\[4pt]
\sin(g-c-i)=\frac{q}{m}\cos(g-Q)&.\ .\ .\ .\ .\ .\ .&(2)\\[4pt]
\sin i\cos(h+c)=-\frac{q}{m}\cos(h+Q)&\phantom{.}\ .\ .\ .\ .\ .\ .&(3)\\[4pt]
\sin(f'+c'-i)=-\frac{q}{m'}\cos(f'+Q)&\phantom{.}\ .\ .\ .\ .\ .\ .&(4)\\[4pt]
\sin(g'-c'-i)=-\frac{q}{m'}\cos(g'-Q)&\phantom{.}\ .\ .\ .\ .\ .\ .&(5)\\[4pt]
\sin i\cos(h'+c')=\frac{q}{m'}\cos(h'+Q)&.\ .\ .\ .\ .\ .\ .\ .&(6)
\end{array}
\]

\Article{16}
In theory these six equations suffice to determine the six unknown quantities $c,c',\frac{q}{m},\frac{q}{m'},Q,i$. The solution may be given here, although it has no practical value at all, since the enormous effect of the unavoidable observational errors on the final results makes the method quite unusable.

Multiplying equations $1,2,3$ respectively by
\[
\sin(g+h),\quad\sin(f-h),\quad\sin(f+g)
\]
and adding, we obtain after a few easy reductions
\[
\sin(f+c).\sin(g+h)=\sin(g-c).\sin(h-f)
\]
from which $c$ is easily determined, most conveniently by the formula
\[
\operatorname{tang}(c+\tfrac{1}{2}f-\tfrac{1}{2}g)=-\operatorname{tang}\tfrac{1}{2}(f+g)^2.\operatorname{cotang}(h-\tfrac{1}{2}f+\tfrac{1}{2}g)
\]
Similarly, from equations $4,5,6$ we obtain
\[
\operatorname{tang}(c'+\tfrac{1}{2}f'-\tfrac{1}{2}g')=-\operatorname{tang}\tfrac{1}{2}(f'+g')^2.\operatorname{cotang}(h'-\tfrac{1}{2}f'+\tfrac{1}{2}g')
\]
\SourceLeaf{472}The numbers in our example are
\[
\begin{array}{ll}
f=67^0\ 26'\ 11''&f'=67^0\ 58'\ 11''\\
g=67\ 43\ 46&g'=67\ 35\ 35\\
h=89\ 51\ 49&h'=90\ 10\ 48
\end{array}
\]
from which the formulas above give
\[
c=+12'\ 21''\qquad c'=-14'\ 18''
\]
These values are already so large as to be scarcely plausible. Their unreliability is evident when one works out how small errors in the numbers on which they are based affect them. The differential formula for this purpose can be given in several forms. One is the following.
\[
\begin{aligned}
\mathrm{d}c={}&-\frac{\sin(g-c).\sin(h+c)}{\sin(h-f).\sin(f+g)}\mathrm{d}f\\
&+\frac{\sin(f+c).\sin(h+c)}{\sin(g+h).\sin(f+g)}.\mathrm{d}g
+\frac{\sin(f+c).\sin(g-c)}{\sin(h-f).\sin(h+g)}.\mathrm{d}h
\end{aligned}
\]
The same formula holds for $\mathrm{d}c'$ if we simply replace $f,g,h$ by $f',g',h'$. Applied to our calculation, the formulas give
\[
\begin{aligned}
\mathrm{d}c&=-3{,}435\mathrm{d}f+3{,}441\mathrm{d}g+5{,}876\mathrm{d}h\\
\mathrm{d}c'&=-3{,}499\mathrm{d}f'+3{,}494\mathrm{d}g'+5{,}993\mathrm{d}h'
\end{aligned}
\]
If we consider, then, that the values of $h$ and $h'$ are themselves less reliable and may well contain errors of one or a couple of minutes, it is clear that the values found for $c$ and $c'$ deserve no confidence

For completeness, I give next the way in which the other unknown quantities can be found.

Combining equations $(1)$ and $(2)$ gives
\[
\cos i=-\frac{q}{m}.\frac{\sin(f+g)\sin(Q-c)}{\sin(2c+f-g)}\quad.\ .\ .\ .\ .\ .\ .\quad(7)
\]
and hence, using equation $(3)$ as well,
\[
\operatorname{tang}i=\frac{\sin(2c+f-g)}{\sin(f+g).\cos(h+c)}.\frac{\cos(Q+h)}{\sin(Q-c)}
\]
In much the same way equations $4$---$6$ give
\expandafter\def\csname HistoricalNoteText473\endcsname{All the calculations in this paper were carried out with the greatest precision, but the fractions of seconds were left out in printing. Anyone who continues the calculation with the shortened intermediate numbers will therefore sometimes find slightly different results.}
\SourceLeaf{473}\[
\operatorname{tang}i=\frac{\sin(2c'+f'-g')}{\sin(f'+g').\cos(h'+c')}.\frac{\cos(Q+h')}{\sin(Q-c')}
\]
Consequently, if for brevity we write
\[
\frac{\sin(2c'+f'-g').\sin(f+g).\cos(h+c)}{\sin(2c+f-g).\sin(f'+g').\cos(h'+c')}=k
\]
we have
\[
\cos(Q+h).\sin(Q-c')=k\cos(Q+h').\sin(Q-c)
\]
If we put
\[
\begin{aligned}
\cos(h-c')-k\cos(h'-c)&=A\sin B\\
\sin(h-c')-k\sin(h'-c)&=A\cos B\\
\frac{\sin(h+c')-k\sin(h'+c)}{A}&=C
\end{aligned}
\]
this equation takes the simple form
\[
\cos(2Q-B)=C
\]
which determines $Q$. Then $i$ is found from either of the two equations for $\operatorname{tang}i$. Finally, $\frac{q}{m}$ and $\frac{q}{m'}$ are found from $(1)$ or $(2)$ and from $(4)$ or $(5)$. The following points about these calculations are worth noting.

I.\quad To carry out the numerical calculation with precision using the formulas above, $c$ and $c'$ must be computed to much greater accuracy than their absolute unreliability warrants in itself. Otherwise the two determinations of $i,\frac{q}{m},\frac{q}{m'}$ would agree poorly\HistoricalNote{473}. Other, somewhat less simple formulas can be substituted for those above and avoid this drawback. I give them here, omitting the derivation, which is not difficult.
\[
\begin{aligned}
\operatorname{tang}i&=-\frac{2\sin(f+c).\sin(g-c)}{\sin(f+g).\sin(h+c)}.\frac{\cos(Q+h)}{\sin(Q-c)}\\
&=-\frac{2\sin(f'+c').\sin(g'-c')}{\sin(f'+g').\sin(h'+c')}.\frac{\cos(Q+h')}{\sin(Q-c')}
\end{aligned}
\]
\[
k=\frac{\sin(f+g).\sin(f'+c').\sin(g'-c').\sin(h+c)}{\sin(f'+g').\sin(f+c).\sin(g-c).\sin(h'+c')}
\]

\SourceLeaf{474}II.\quad The equation $\cos(2Q-B)=C$, except in the special case $C=\pm1$, always has four distinct solutions, or values between $0$ and $360^0$ for $Q$, differing in pairs by $180^0$. The two values of $Q$ in any such pair correspond to the same value of $i$, but to values of $\frac{q}{m},\frac{q}{m'}$ that agree in magnitude and are opposite in sign. Since these latter quantities must be positive by their nature, one value of $Q$ in each pair is automatically excluded. But if a value of $Q$ gives $\frac{q}{m},\frac{q}{m'}$ opposite signs to each other, the whole pair must plainly be rejected. If that should happen for both pairs, we can conclude only that the observational errors make the combination of equations $1$---$6$ quite unsuitable for determining the unknown quantities. In our example the calculation gives the following. two systems of values
\Needspace{13\baselineskip}
\begin{center}First system\end{center}
\[
\begin{aligned}
Q&=\left\{\begin{array}{rrr}12^0&44'&41''\\192&44&41\end{array}\right.\\
i&=\phantom{\{}\begin{array}{rrr}67&41&33\end{array}\\
\frac{q}{m}&=\mp0.0051395\\
\frac{q}{m'}&=\mp0.0042073
\end{aligned}
\]
\begin{center}Second system\end{center}
\[
\begin{aligned}
Q&=\left\{\begin{array}{rrr}179^0&57'&42''\\359&57&42\end{array}\right.\\
i&=\phantom{\{}\begin{array}{rrr}60&2&11\end{array}\\
\frac{q}{m}&=\mp0.3443905\\
\frac{q}{m'}&=\pm0.3563855
\end{aligned}
\]

Here the second system must plainly be rejected in its entirety, as must the upper value of $Q$ in the first. The value $Q=192^0\ 44'\ 41''$ is thus the only admissible one. It is only by a chance compensation of the observational errors that this gives quite a good value of $i$, and that the ratio of the values of $\frac{q}{m}$ and $\frac{q}{m'}$ deviates so greatly, yet no more greatly, from the ratio of the squares of the swing durations (Article\ 9), to which those values ought to be proportional. Indeed, merely increasing the value of $h'$ by one minute, with the values
\SourceLeaf{475}of the other five quantities $f,g,h,f',g'$ unchanged, produces quite unusable results. The calculation by the method above yields two systems of solutions, in which the inclination is $68^0\ 17'\ 40''$ and $66^0\ 23'\ 12''$ respectively, while in both systems the values of $\frac{q}{m},\frac{q}{m'}$ have opposite signs. This is a striking proof that the calculation must not be based on such combinations.

\Article{17}
If we now set aside the observations in the plane perpendicular to the magnetic meridian, they must either be replaced by other data, or we must make certain arbitrary assumptions that are not strictly correct and content ourselves with the accuracy this affords. In all my observations, a new datum can be obtained from the swing durations determined before and after the poles are reversed. Their squares may be regarded as proportional to the quantities $\frac{q}{m},\frac{q}{m'}$. The same apparatus used to observe these swing durations can also serve to determine $c$ and $c'$ directly. One places the needle in the yoke twice, once with the marked face up and once with it down, observes the positions of the tips relative to the graduated arc, and accounts for any changes in declination by making simultaneous observations with the unifilar magnetometer. The readings that apparatus allows are, however, less precise than \textit{this} application would require (it was not designed for this purpose). But if such an apparatus had much finer graduations, were mounted so that it could not shift, and were read with microscopes, for example, it would indeed be possible to determine $c$ and $c'$ directly with all the precision one could wish for. We would then even have one more datum than necessary, so that a suitable adjustment could further improve the accuracy of the result.

For the time being, then, I replace the missing datum by assuming that the magnetic axis of the needle is unchanged by the reversal of the poles, or that $c'=c$. All observers who have tried to determine the inclination by a more rigorous calculation than the otherwise generally used formula $i=\frac14(f+g+f'+g')$ have made
\SourceLeaf{476}this assumption. There is indeed reason to believe that it is unlikely to be \textit{far} wrong if the stroking is always done with great care, using the same stroking bars and keeping the needle in the same position in a suitably constructed trough. My own experience shows, however, that appreciable differences in the position of the magnetic axis of the needle can occur despite this precaution, and clear signs of them are often recognisable in the reports of other observers as well. (For example, \textsc{Erman}'s observations of 13 October 1829, treated according to his own principles, give a deviation of the magnetic axis of $36'\ 24''$ for one of the needles, whereas at other times it seems to have been very small). Fortunately, under circumstances like those here, even a considerable error in that assumption can have only a very slight effect on the result.

\Article{18}
On this basis the problem can be solved as follows. With equation $(7)$, already used above,
\[
\frac{\cos i.\sin(2c+f-g)}{\sin(f+g)}=-\frac{q}{m}.\sin(Q-c)
\]
I combine the equation obtained in much the same way from $(4)$ and $(5)$, writing $c$ in place of $c'$ and $\frac{\lambda q}{m}$ in place of $\frac{q}{m'}$,
\[
\frac{\cos i.\sin(2c+f'-g')}{\sin(f'+g')}=-\frac{\lambda q}{m}.\sin(Q-c)\quad.\ .\ .\ .\ .\ .\quad(8)
\]
and so
\[
\lambda\sin(f'+g')\sin(2c+f-g)=\sin(f+g).\sin(2c+f'-g')
\]
which determines $c$, most conveniently by means of formula $(9)$
\[
\operatorname{tang}(2c-\tfrac12(g+g'-f-f'))=\frac{\lambda\sin(f+g)-\sin(f'+g')}{\lambda\sin(f+g)+\sin(f'+g')}.\operatorname{tang}(f-g-f'+g')
\]

It follows further from $(1)$ and $(2)$ that
\[
2\cos i.\sin(f+c)\sin(g-c)-\sin i.\sin(f+g)=\frac{q}{m}.\cos(Q-c)
\]
and hence, on combining this with $(7)$,
\[
\operatorname{cotang}(Q-c)=\frac{\sin(f+g)}{\sin(2c+f-g)}.\operatorname{tang}i-\frac{2\sin(f+c).\sin(g-c)}{\sin(2c+f-g)}
\]
\SourceLeaf{477}In much the same way, from $(4)$, $(5)$ and $(8)$ one obtains
\[
\operatorname{cotang}(Q-c)=\frac{\sin(f'+g')}{\sin(2c+f'-g')}.\operatorname{tang}i-\frac{2\sin(f'+c).\sin(g'-c)}{\sin(2c+f'-g')}
\]
If for brevity we write
\[
\begin{array}{ll}
\operatorname{cotang}(f+c)=F&\operatorname{cotang}(f'+c)=F'\\
\operatorname{cotang}(g-c)=G&\operatorname{cotang}(g'-c)=G'
\end{array}
\]
the two equations take the form
\[
\begin{aligned}
\operatorname{cotang}(Q-c)&=\frac{G+F}{G-F}.\operatorname{tang}i-\frac{2}{G-F}\\
\operatorname{cotang}(Q-c)&=\frac{G'+F'}{G'-F'}.\operatorname{tang}i-\frac{2}{G'-F'}
\end{aligned}
\]
from which we finally obtain
\[
\begin{aligned}
\operatorname{tang}i&=\frac{G'-F'-G+F}{G'F-GF'}\\
\operatorname{cotang}(Q-c)&=\frac{G'+F'-G-F}{G'F-GF'}
\end{aligned}
\]
Once $i$ and $Q$ have been found, $\frac{m}{q}$ can be determined from any of equations $1,2,4,5,7,8$.

In our example we have
\[
\lambda=\left(\frac{5{,}87416}{5{,}83555}\right)^2
\]
and the rest of the calculation gives
\[
\begin{array}{rl}
c=&-0^0\ 1'\ 13''\\
i=&67\ 40\ 54\\
Q-c=&145\ 17\ 10\\
Q=&145\ 15\ 57\\
\dfrac{q}{m}=&0.0055111\\[4pt]
\dfrac{q}{m'}=&0.0055843
\end{array}
\]
The values of $h,h'$ \textit{calculated} from these elements are
\[
\begin{array}{rl}
h=&89^0\ 49'\ 30''\\
h'=&90\ 12\ 59
\end{array}
\]
so the observed values differ from these by $+2'\ 19''$ and $-2'\ 11''$.

\SourceLeaf{478}\Article{19}
In the absence of a direct determination of the ratio between $\frac{q}{m},\frac{q}{m'}$, one has to make two arbitrary assumptions in place of one. Observers have used the following two sets of assumptions.

I.\quad Both $c=0$ and $c'=0$ are assumed. This gives us the formula for $i$
\[
\operatorname{tang}i=\frac{\operatorname{cotg}g'-\operatorname{cotg}f'-\operatorname{cotg}g+\operatorname{cotg}f}{\operatorname{cotg}g'\operatorname{cotg}f-\operatorname{cotg}f'\operatorname{cotg}g}
\]
This is the usual procedure when, following \textsc{Mayer}'s example, the needle has deliberately been loaded with a small side weight. This makes the needle settle at quite different points on the graduated circle from those it would reach without the weight. If no substantially different results are obtained, this gives some assurance that no parts of the graduated circle have magnetism of their own. It is advisable, however, to keep the load moderate. With a heavier load, observational errors would have an unduly large effect on the result, and neglecting $c,c'$ would still have an appreciable adverse effect.

II.\quad The assumption here is that $m=m'$ and $c=c'$. This is evidently a special case of the one treated in the preceding article, so its formulas can be applied directly by setting $\lambda=1$. Formula $(9)$ for $c$ then takes a somewhat simpler form
\[
\operatorname{tang}(2c-\tfrac12(g+g'-f-f'))=\frac{\operatorname{tang}\frac12(f+g-f'-g').\operatorname{tang}\frac12(f-g-f'+g')}{\operatorname{tang}\frac12(f+g+f'+g')}
\]
When $c$ is not required and the aim is only to determine $i$, an elegant procedure for the calculation can be found in \textsc{Erman}'s Reise, part 2, volume 2, p.\ 22.

\Article{20}
The relations developed so far between the observations and the inclination and the other elements hold generally, whether the offset of the centre of gravity from the pivot axis is large or small. The latter will always be the case with needles made by a skilled instrument maker, as long as they are not al\SourceLeaf{479}tered by outside causes (for example, rust spots, grinding, removal of the pivots or weights deliberately added). The formulas then admit a very substantial simplification. As long as $\frac{q}{m}$ or $\frac{q}{m'}$ does not exceed $0.03$, the difference between the sines of $f+c-i,\ g-c-i,\ f'+c'-i,\ g'-c'-i$ and the arcs themselves cannot reach one second. Given the moderate degree of precision attainable in observations with the dip circle, one may therefore safely interchange arc and sine even at considerably larger values of $\frac{q}{m},\frac{q}{m'}$. For the four needles of the \textsc{Robinson} dip circle the values lie within much narrower limits. I will therefore use such a shortened procedure for the observations to be reported here, after first applying it to the example we have been considering.

\Article{21}
If for brevity we set
\[
\begin{aligned}
\frac{206265''q\cos Q}{m}&=t\\
\frac{206265''q\sin Q}{m}&=u
\end{aligned}
\]
then, provided that
\[
f+c-i,\quad g-c-i,\quad f'+c'-i,\quad g'-c'-i
\]
are small enough to be interchanged with their sines, equations $1,2,4,5$ of Article 15 take the following form
\[
\begin{aligned}
i&=f+c-t\cos f+u\sin f\\
i&=g-c-t\cos g-u\sin g\\
i&=f'+c'+\lambda t\cos f'-\lambda u\sin f'\\
i&=g'-c'+\lambda t\cos g'+\lambda u\sin g'
\end{aligned}
\]
The five unknown quantities $i,c,c',t,u$ cannot be determined by four equations, but they can be expressed in terms of one quantity that remains undetermined. If we choose $c'-c$ for that purpose, this shows very clearly to what extent we are justified in neglecting it. In each individual case the elimination itself is most conveniently carried out after substituting the numerical values of the observational data.

\SourceLeaf{480}In our example the four equations become
\[
\begin{aligned}
i&=67^0\ 26'\ 11''+c-0{,}3837t+0{,}9234u\\
i&=67\ 43\ 46-c-0{,}3790t-0{,}9254u\\
i&=67\ 58\ 11+c'+0{,}3801t-0{,}9393u\\
i&=67\ 35\ 35-c'+0{,}3862t+0{,}9368u
\end{aligned}
\]
from which one finds by elimination
\[
\begin{aligned}
i&=67^0\ 41'\ 54''-0{,}0006(c'-c)\\
t&=-934+0{,}0002(c'-c)\\
u&=+648+0{,}5369(c'-c)\\
\tfrac12(c'+c)&=-73+0{,}0037(c'-c)
\end{aligned}
\]

This shows that the arbitrary assumption that $c$ and $c'$ are equal makes a reliable determination of $u$ impracticable. It has no appreciable effect on the values of $i$ and $t$, and even in determining the mean of $c$ and $c'$ its effect is only slight.

The mean of the four equations is
\[
i=67^0\ 40'\ 56''+0{,}0009t-0{,}0011u
\]
where the constant term is the simple mean of $f,g,f',g'$, and could therefore have been taken directly as the inclination. This is indeed the usual procedure, and it may always be used without concern in cases where the values of $f,g,f',g'$ show no great differences.

\Article{22}
Before leaving the example we have been considering, I should add that equations $3$ and $6$ admit much the same simplification as the others. We may put
\[
\begin{aligned}
c&=90^0-h+\frac{\cos h}{\sin i}.t-\frac{\sin h}{\sin i}.u\\
c'&=90^0-h'-\frac{\lambda\cos h'}{\sin i}.t+\frac{\lambda\sin h'}{\sin i}.u
\end{aligned}
\]
In the numerical calculation we may safely substitute for $i$ the value
\SourceLeaf{481}$\frac14(f+g+f'+g')$, which puts these equations in the following form in our example
\[
\begin{aligned}
c&=+491''+0{,}0026t-1{,}0810u\\
c'&=-648+0{,}0034t+1{,}0953u
\end{aligned}
\]
The values of $h$ and $h'$ are based on twice as many settings as the values of $f,g,f',g'$. If only the number of settings mattered, each of these equations would therefore have to be given the weight $2\sin i^2$, with the weight of each of the four equations of the preceding article set $=1$. However, for the reasons given above (Article 14), the determinations of $h,h'$ are considerably less reliable. To simplify the calculation, we may therefore take all six equations to have the same weight. Calculating the five unknown quantities from them in this way by the method of least squares gives
\[
\begin{array}{rl}
i=&67^0\ 40'\ 55''\\
t=&-934\\
u=&-211\\
c=&+719\\
c'=&-880
\end{array}
\]
These values satisfy all the equations to within $1''$ and $2''$. This degree of agreement must, of course, be regarded as a matter of chance, since the data themselves are much less reliable. Nor do the values of $u,c,c'$ deserve confidence. In general, at inclinations as large as those in our regions, the data are quite unsuitable for distinguishing those quantities with even moderate reliability.

\Article{23}
After this review of the various methods of calculation, I turn to the main subject and first tabulate the observations made in the manner described in Article 8. I give here only the quantities denoted by $f,g,f',g'$, leaving out the partial results from which they were derived by the procedure given in Articles $11$---$13$. This is partly to save space and partly because the elements to which they are related,
\SourceLeaf{482}owing to frequent changes to the bearings and cups, had different values on different days. Most of the observations were made between 8 and 11 in the morning. On 16, 22 and 25 June and 17 and 20 July, however, they were made between 4 and 6 in the afternoon.

The columns give the designation of the north-pole end of the needle, the values of $f$ and $g$ or of $f'$ and $g'$ according as $B$ or $A$ was the north pole, and the duration of the horizontal swing.

\Needspace{16\baselineskip}
\begin{center}
\textit{Observations with needle} 1.

\begin{tabular}{rr|c|rrr|rrr|l}
May&20&$B$&$67^0$&$11'$&$0''$&$67^0$&$58'$&$46''$&$5''87152$\\
&21&$A$&&$57$&$1$&&$35$&$14$&$5.81508$\\
&22&$A$&&$56$&$29$&&$36$&$45$&$5.82044$\\
&24&$B$&&$16$&$45$&&$45$&$48$&$5.81557$\\
&31&$B$&&$18$&$1$&&$49$&$41$&$5.82075$\\
June&2&$A$&&$53$&$55$&&$33$&$9$&$5.85778$\\
&4&$A$&&$56$&$38$&&$32$&$10$&$5.86442$\\
&5&$B$&&$24$&$13$&&$46$&$44$&$5.83615$\\
July&6&$A$&&$59$&$41$&&$35$&$21$&$5.83716$\\
&7&$A$&&$58$&$7$&&$37$&$51$&$5.83818$\\
&8&$B$&&$20$&$8$&&$44$&$47$&$5.89602$\\
&9&$B$&&$20$&$43$&&$44$&$25$&$5.90035$
\end{tabular}
\end{center}

\Needspace{16\baselineskip}
\begin{center}
\textit{Observations with needle} 2.

\begin{tabular}{rr|c|rrr|rrr|l}
May&20&$A$&$67^0$&$40'$&$57''$&$67^0$&$20'$&$37''$&$5''72416$\\
&21&$A$&&$41$&$8$&&$21$&$5$&$5.72453$\\
&22&$B$&&$43$&$28$&&$50$&$45$&$5.65355$\\
&24&$B$&&$41$&$43$&&$54$&$32$&$5.66875$\\
&31&$A$&&$43$&$34$&&$18$&$29$&$5.67439$\\
June&2&$A$&&$41$&$46$&&$18$&$12$&$5.67665$\\
&4&$B$&&$42$&$42$&&$46$&$57$&$5.68010$\\
&5&$B$&&$44$&$53$&&$50$&$24$&$5.68890$\\
July&17&$B$&&$45$&$20$&&$50$&$17$&$5.70183$\\
&18&$A$&&$40$&$26$&&$22$&$50$&$5.68692$\\
&19&$A$&&$40$&$21$&&$22$&$10$&$5.69677$\\
&20&$B$&&$40$&$40$&&$54$&$19$&$5.66585$
\end{tabular}
\end{center}

\SourceLeaf{483}\Needspace{16\baselineskip}
\begin{center}
\textit{Observations with needle} 3.

\begin{tabular}{rr|c|rrr|rrr|l}
June&8&$B$&$67^0$&$47'$&$58''$&$67^0$&$48'$&$52''$&$6''17149$\\
&9&$B$&&$40$&$55$&&$42$&$28$&$6.18077$\\
&11&$A$&&$30$&$58$&&$32$&$35$&$6.18080$\\
&16&$B$&&$40$&$0$&&$42$&$40$&$6.17046$\\
&18&$B$&&$43$&$13$&&$47$&$40$&$6.18005$\\
&22&$A$&&$27$&$33$&&$39$&$19$&$6.16591$\\
&23&$A$&&$29$&$46$&&$41$&$8$&$6.16948$\\
&25&$A$&&$29$&$3$&&$41$&$7$&$6.17663$\\
July&6&$A$&&$32$&$38$&&$40$&$37$&$6.18305$\\
&7&$B$&&$45$&$56$&&$42$&$12$&$6.17982$\\
&8&$B$&&$46$&$59$&&$43$&$37$&$6.18339$\\
&9&$A$&&$30$&$42$&&$39$&$42$&$6.23905$
\end{tabular}
\end{center}

\Needspace{16\baselineskip}
\begin{center}
\textit{Observations with needle} 4.

\begin{tabular}{rr|c|rrr|rrr|l}
June&8&$A$&$67^0$&$45'$&$9''$&$67^0$&$27'$&$3''$&$5''96200$\\
&9&$B$&&$22$&$56$&$68$&$8$&$28$&$5.91653$\\
&11&$B$&&$23$&$16$&&$7$&$48$&$5.94665$\\
&16&$A$&&$49$&$54$&$67$&$12$&$8$&$6.01785$\\
&18&$B$&&$27$&$48$&$68$&$8$&$45$&$5.93204$\\
&22&$B$&&$26$&$46$&&$3$&$56$&$5.94065$\\
&23&$A$&&$50$&$19$&$67$&$15$&$37$&$5.93939$\\
&25&$A$&&$50$&$4$&&$15$&$22$&$5.94731$\\
July&17&$A$&&$50$&$13$&&$15$&$43$&$5.96850$\\
&18&$A$&&$49$&$57$&&$14$&$48$&$5.96931$\\
&19&$B$&&$22$&$43$&$68$&$9$&$18$&$5.92673$\\
&20&$B$&&$22$&$41$&&$10$&$19$&$5.92783$
\end{tabular}
\end{center}

\Article{24}
In calculating from these observations I shall introduce slightly modified auxiliary quantities in place of $t,u$, used above (Articles 21 and 22). If for one of the needles we denote the duration of a horizontal swing by $n$, the sum of the moments of inertia of the needle and the yoke about the axis of rotation, which is vertical during these swings, by $k$, and the length of the simple seconds pendulum by $l$. then, as is well known,
\[
lmnn\cos i=k
\]
\SourceLeaf{484}Choose a reference swing duration $N$ and a reference inclination about midway among the observed values of $n$ and $i$, respectively, and denote the corresponding value of $m$ by $M$, so that
\[
lMNN\cos I=k
\]
Finally, let
\[
\begin{aligned}
x&=\frac{q\cos Q.\cos I.206265''}{M}\\
y&=\frac{q\sin Q.\sin I.206265''}{M}
\end{aligned}
\]
These quantities are therefore constant for all observations with this needle. The equations then become
\[
\begin{aligned}
i&=f+c-\frac{nn\cos f}{NN\cos I}.\frac{\cos i}{\cos I}.x+\frac{nn\sin f}{NN\sin I}.\frac{\cos i}{\cos I}.y\\
i&=g-c-\frac{nn\cos g}{NN\cos I}.\frac{\cos i}{\cos I}.x-\frac{nn\sin g}{NN\sin I}.\frac{\cos i}{\cos I}.y
\end{aligned}
\]
when $B$ is the north pole. When $A$ is the north pole, we need only reverse the signs of the terms containing $x$ and $y$.

This form has the advantage that the coefficients of $x$ and $y$ always differ little from unity. Indeed, with so small an offset of the centre of gravity in the four needles in question, and with such moderate fluctuations in $n$, we can properly put unity in place of those coefficients. I call this the abbreviated calculation. I nevertheless took the trouble to calculate the $192$ coefficients more precisely, leaving out only the factor $\frac{\cos i}{\cos I}$, although the main benefit of doing so is to show more clearly that the abbreviated calculation is permissible. From now on the unprimed letters $N,x,y$ will refer to needle $1$. The values for the other three needles will be distinguished in order by one, two and three primes. The values chosen for the present calculation are
\[
\begin{aligned}
I&=67^0\ 40'\ 0''\\
N&=5''847785\\
N'&=5.686867\\
N''&=6.181742\\
N'''&=5.949567
\end{aligned}
\]
\expandafter\def\csname HistoricalNoteText485\endcsname{It hardly needs saying that such an error, if it is real at all, can be attributed only to a departure of the pivots from a cylindrical shape. It is constant only insofar as the pivots always rest on the same spots, so at a quite different inclination it could have quite a different value.}
\SourceLeaf{485}To save space, I shall give only as much of the calculations themselves as is needed to follow the procedure in outline. The coefficients that differ most from unity are $0.96895$ and $1.04324$, which occur on 9 and 16 June for needle 4.

\Article{25}
The observations with one needle on each day give two equations. Taking half their sum and half their difference gives two further equations, which we may label I and II. This gives $48$ equations I and just as many equations II. I give the first of each as an example. The original equations from the observations of 20 May with needle 1 are
\[
\begin{aligned}
i&=67^0\ 11'\ 0''+c-1{,}02880x+1{,}00460y\\
i&=67\ 58\ 46-c-0{,}99473x-1{,}01038y
\end{aligned}
\]
and from these we obtain
\[
\begin{aligned}
i&=67^0\ 34'\ 53''-1{,}01176x-0{,}00289y\quad.\ .\ .\ .\ .\ .\quad\text{(I)}\\
c&=+1433''+0{,}01703x-1{,}00749y\quad.\ .\ .\ .\ .\ .\quad\text{(II)}
\end{aligned}
\]
To carry out the test indicated in Article 8, however, I have added a term to equations I by writing $i+e$ in place of $i$, so that $e$ denotes any constant\HistoricalNote{485} error of needle 1. For needles 2, 3 and 4 the presumed constant errors are to be denoted by $e',e'',e'''$.

In this way the $48$ equations I contain altogether $36$ unknown quantities, namely the inclinations on the 24 observation days and the $12$ quantities $x,y,e,x',y',e',x''$, and so on. It must first be noted, however, that the terms containing $y,y',y'',y'''$ all have very small coefficients and are absent altogether from the abbreviated calculation. The largest of these $48$ coefficients is the very $0.00289$ in the example above. If we do wish
\expandafter\def\csname HistoricalNoteText486\endcsname{The observation of 23 September is the one used above as an example in Articles $9$–$22$. The other two are given below in Article $30$.}
\SourceLeaf{486}to allow for the small effect, amounting to only a few seconds, we must first derive the values of $y,y',y'',y'''$ from elsewhere. Even rough approximations are in any case sufficient for this purpose.

\Article{26}
For this derivation only equations II are available to us. But in the $12$ equations of this group that refer to any one needle, the letter $c$ represents different values, since its value can change each time the needle is restroked. It is easy to see, then, that these values of $c$ cannot be eliminated from the equations and that we are therefore \textit{forced} to resort to a somewhat precarious hypothesis. My hypothesis is as follows. Despite all the considerable fluctuations in $c$, using the same stroking procedure throughout will yield a mean value of $c$. I therefore assume that this mean is the same for both arrangements of the poles. Of course, only very imperfect cancellation can be expected if the needle has been restroked only a few times, so the value of $y$ derived in this way will be rather uncertain. This uncertainty is unavoidable unless the values of $c$ are determined with a special apparatus (see Article 17 above). To apply this principle, for each needle we first separate the equations II referring to $B$ as north pole from those for which $A$ was the north pole. We then divide each set into as many groups as there were distinct magnetic states in that set. We take the mean of the equations belonging to each group (if it contains more than one) and then the mean of these partial means. Equating the resulting mean values gives the equation that determines $y$. To illustrate, I give the \textit{abbreviated} calculation for needle 1. \textit{For this purpose} I used, in addition to the $12$ observations above, three further observations\HistoricalNote{486}, on 1 August, 7 August and 23 September. Over the entire peri\SourceLeaf{487}od the needle was restroked nine times, giving ten distinct states, five for each arrangement of the poles.

\Needspace{16\baselineskip}
\begin{center}\textit{Needle} 1, $B$ \textit{north}\end{center}
\[
\begin{array}{rr|l}
&&\qquad c+y=\\\hline
\text{May}&20&.\ .\ .\quad+1433''\\
&\begin{array}{r}24\\31\end{array}&\left.\begin{array}{r}+871''\\+950\end{array}\right\}+910\\
\text{June}&5&.\ .\ .\quad+675\\
\begin{array}{r}\text{July}\\\phantom{\text{July}}\\\text{Aug.}\end{array}&\begin{array}{r}8\\9\\1\end{array}&\left.\begin{array}{r}+739\\+711\\+720\end{array}\right\}+723\\
\begin{array}{r}\phantom{\text{Aug.}}\\\text{Sept.}\end{array}&\begin{array}{r}7\\23\end{array}&\left.\begin{array}{r}+584\\+528\end{array}\right\}+556\\\cline{3-3}
\multicolumn{2}{r}{\text{Mean}}&c+y=+859''
\end{array}
\]
\Needspace{16\baselineskip}
\begin{center}\textit{Needle} 1, $A$ \textit{north}\end{center}
\[
\begin{array}{rr|l}
&&\\\hline
\text{May}&\begin{array}{r}21\\22\end{array}&\left.\begin{array}{r}-653''\\-592\end{array}\right\}-623''\\
\text{June}&\begin{array}{r}2\\4\end{array}&\left.\begin{array}{r}-623\\-734\end{array}\right\}-678\\
\text{July}&\begin{array}{r}6\\7\end{array}&\left.\begin{array}{r}-730\\-608\end{array}\right\}-669\\
\text{Aug.}&\begin{array}{r}1\\7\end{array}&\left.\begin{array}{r}-720\\-785\end{array}\right\}-752\\
\text{Sept.}&23&.\ .\ .\quad-680\\\cline{3-3}
\multicolumn{2}{r}{\text{Mean}}&c-y=-680
\end{array}
\]
from which $y=+769''$ follows. The full calculation gave
\[
\begin{aligned}
\text{with }B\text{ north},\quad c&=+859+0.00102x-1.00290y\\
\text{with }A\text{ north},\quad c&=-680+0.00082x+0.99915y
\end{aligned}
\]
from which
\[
y=+769''+0.00097x
\]
follows. In the same way we find for the other three needles
\SourceLeaf{488}\[
\begin{aligned}
y'&=+456''-0.00192x'\\
y''&=-101+0.00134x''\\
y'''&=+1107+0.00224x'''
\end{aligned}
\]
For needle 1, the fluctuations in the values of $c$ reach $14\frac12$ minutes. For needles 2 and 3 they reach $4\frac12$ minutes, and for needle 4, $10$ minutes. So that no special significance is attached to the fact that the value for needle 1 that differs most occurs on the very first day of observation, I should add that, for this needle and for the others, the poles had already been reversed often before the observations reported here, always with the same care and using the same means of stroking.

\Article{27}
After substituting the values of $y,y',y'',y'''$ in equations I, we are left with $32$ unknown quantities. If we then always subtract the two equations for observations on the same day from one another, we obtain $24$ new equations containing only the eight unknown quantities $x,x',x'',x''',e,e',e'',e'''$. The last four occur only in pairwise differences, so if we set
\[
\begin{aligned}
e'-e&=d'\\
e''-e&=d''\\
e'''-e&=d'''
\end{aligned}
\]
only seven unknown quantities remain. The coefficients of $d',d'',d'''$ in these equations are all $+1$ or $-1$, and the coefficients of $x,x',x'',x'''$ all differ very little from $+1$ or $-1$. To find the seven unknown quantities by the method of least squares, we can safely omit multiplication by the respective coefficients when forming the normal equations for $x,x',x'',x'''$. Simple addition is therefore all that is needed to form all seven normal equations. This gives the following normal equations
\SourceLeaf{489}\[
\begin{aligned}
0&=+4804''+12.00266x-0.00708x'+0.01900x''\\
0&=-5806+0.01559x+12.01005x'-0.00072x'''\\
0&=-3228+0.00145x+12.00544x''+0.04561x'''\\
0&=-5267+0.01786x'-0.00489x''+12.00343x'''\\
0&=-297+0.02717x+0.11088x'-0.04723x'''\\
 &\qquad-12d'+4d'''\\
0&=-241+0.06326x+0.05839x''-0.08085x'''\\
 &\qquad-12d''+8d'''\\
0&=+254-0.02682x'-0.02676x''+0.12808x'''\\
 &\qquad+4d'+8d''-12d'''
\end{aligned}
\]
and from them the values
\[
\begin{aligned}
x&=-400''\\
x'&=+484\\
x''&=+267\\
x'''&=+438\\
d'&=-22\\
d''&=-23\\
d'''&=+1
\end{aligned}
\]
In place of the last three we may also set
\[
\tfrac14(e+e'+e''+e''')=\varepsilon
\]
and write
\[
\begin{aligned}
e&=+11''+\varepsilon\\
e'&=-11+\varepsilon\\
e''&=-12+\varepsilon\\
e'''&=+12+\varepsilon
\end{aligned}
\]
The common part $\varepsilon$ clearly cannot be determined from the available data. Substituting the values found for $x,e,x',e'$ and so on in equations I (from which $y,y'$ and so on have already been removed) and leaving out $\varepsilon$ now gives us the following $48$ inclinations
\SourceLeaf{490}\Needspace{29\baselineskip}
\begin{center}
\begin{tabular}{rr|c|rrr||c|rrr}
&&Needle&&&&Needle&&&\\\hline
May&20&$1$&$67^0$&$41'$&$25''$&$2$&$67^0$&$39'$&$12''$\\
&21&&&$39$&$21$&&&$39$&$31$\\
&22&&&$39$&$51$&&&$39$&$22$\\
&24&&&$37$&$43$&&&$40$&$21$\\
&31&&&$40$&$17$&&&$39$&$17$\\
June&2&&&$36$&$39$&&&$38$&$16$\\
&4&&&$37$&$31$&&&$37$&$0$\\
&5&&&$41$&$56$&&&$39$&$48$\\
&8&$3$&&$44$&$12$&$4$&&$43$&$14$\\
&9&&&$37$&$27$&&&$38$&$15$\\
&11&&&$36$&$27$&&&$38$&$1$\\
&16&&&$37$&$6$&&&$38$&$17$\\
&18&&&$41$&$12$&&&$40$&$48$\\
&22&&&$38$&$5$&&&$37$&$51$\\
&23&&&$40$&$6$&&&$40$&$2$\\
&25&&&$39$&$45$&&&$39$&$49$\\
July&6&$1$&&$40$&$42$&$3$&&$41$&$17$\\
&7&&&$41$&$11$&&&$39$&$49$\\
&8&&&$39$&$5$&&&$41$&$3$\\
&9&&&$39$&$12$&&&$39$&$57$\\
&17&$2$&&$39$&$55$&$4$&&$40$&$7$\\
&18&&&$39$&$56$&&&$39$&$31$\\
&19&&&$39$&$35$&&&$38$&$32$\\
&20&&&$39$&$43$&&&$39$&$1$
\end{tabular}
\end{center}

\Article{28}
The discrepancies between the two determinations of the inclination on each day must now give us a measure of the uncertainty of the observations themselves. The largest discrepancy (on 24 May) is $2'\ 38''$, and the sum of the squares of all $24$ differences, taking the second as the unit, is $124389$. It is easy to deduce from the principles of probability that, if we assign equal reliability to observations with each of the four needles (and there is no reason to depart from this assumption), the mean uncertainty of a value of $\tfrac12(f+g)$ or $\tfrac12(f'+g')$ obtained from the observations and used as the basis of our calculations, as far as can be judged from our figures, must be taken to be
\[
=\BareRoot{\frac{124389}{34}}=60''5
\]
\SourceLeaf{491}insofar as we are dealing only with chance or irregular errors of observation. The mean of two such figures based on independent observations will therefore have a mean unreliability of
\[
=\BareRoot{\frac{124389}{68}}=42''8
\]
and this can also be taken as the mean error of an inclination determined in the usual way (that is, with one needle but in \textit{both} arrangements of the poles), provided that the small correction to $\tfrac14(f+g+f'+g')$ is either considered quite imperceptible or can be based on an already established determination of $u$ or $y$ (see Article 21). It goes without saying that this error estimate applies in the first instance only to this instrument and to observations made under circumstances closely similar to those of the observations on which it rests. With fewer than eight settings in each combination, reliability would be lower, although I would hesitate to claim that the mean error of the final result varies exactly inversely as the square root of the number of settings multiplied by the use of cups. On the other hand, I should point out that throughout the observations above the bearings could not be adjusted as perfectly as I wished and as I actually achieved later by using the apparatus mentioned above (Article 5). The figure above thus already includes any increase in observational errors that may result from imperfect bearing adjustment. An effect of constant magnitude is all the less likely here, since the bearings were altered very often. I therefore have reason to expect that future observations with the same instrument will, if anything, show still smaller errors.

A separate investigation, whose details I pass over here, also showed that the mean uncertainty of the $48$ inclinations given in the preceding article differs little from the mean uncertainty of $\tfrac12(f+g)$, and that the means of each corresponding pair, to be given together in Article 30, should be assigned nearly twice the weight, and hence the mean error $42''8$.

\SourceLeaf{492}\Article{29}
A particularly striking and welcome result is how small the values found for $e,e',e'',e'''$ are, or, more precisely at this stage, how small their differences from their mean $\varepsilon$ are. A separate investigation showed that the weight of these determinations is $\frac{96}{11}$ times that of $\tfrac12(f+g)$, so that their mean uncertainty is $=60''5\BareRoot{\frac{11}{96}}=20''5$. This shows that even the existence of differences between $e,e',e'',e'''$ remains quite doubtful. It is extremely unlikely that four needles should have constant errors of almost exactly the same magnitude. We are therefore justified in assuming that they have either no constant errors or only quite imperceptible ones. It might thus seem almost unnecessary to make further tests by taking advantage of the fact that the axes of two of them can be turned.

Some earlier observations do in fact strengthen this conclusion for one of the needles, namely No.\ 4. On four days from 15 to 19 May, observations had been made with needles 3 and 4 in combinations like those used later from 8 to 25 June, with the sole difference that each partial result was based on four settings instead of eight. The pivots of needle 3 were in the same position as later, but those of needle 4 were in a different position, since they were turned by about a quadrant after 19 May. The observations, written as in Article 23, are as follows

\Needspace{8\baselineskip}
\begin{center}\textit{Observations with needle} 3.

\begin{tabular}{rr|c|rrr|rrr|l}
May&15&$B$&$67^0$&$41'$&$26''$&$67^0$&$44'$&$53''$&$6''16166$\\
&17&$B$&&$43$&$52$&&$45$&$52$&$6.20333$\\
&18&$A$&&$33$&$56$&&$39$&$15$&$6.17781$\\
&19&$A$&&$36$&$8$&&$37$&$8$&$6.19566$
\end{tabular}
\end{center}
\Needspace{8\baselineskip}
\begin{center}\textit{Observations with needle} 4.

\begin{tabular}{rr|c|rrr|rrr|l}
May&15&$A$&$67^0$&$14'$&$28''$&$67^0$&$47'$&$49''$&$5''94332$\\
&17&$B$&$68$&$5$&$39$&&$36$&$36$&$5.92034$\\
&18&$B$&&$3$&$30$&&$36$&$13$&$5.94235$\\
&19&$A$&$67$&$3$&$4$&&$59$&$47$&$5.94663$
\end{tabular}
\end{center}

All the observations were made in the morning.

\SourceLeaf{493}
For needle $3$, the values of $x'',y'',e''$ found above were used in the calculation. For needle $4$, however, the values of $x''',y''',e'''$ had to be derived as well as possible from these observations themselves, giving
\[
\begin{aligned}
y'''&=-1103''\\
x'''&=+556''\\
e'''-\varepsilon&=+24''
\end{aligned}
\]
The determination of $y'''$ is certainly very uncertain, since it is based on so few observations. Its effect on the reduction of $\tfrac12(f+g)$ remains quite insignificant, however, since the largest coefficient of $y'''$ in equations I is only $0.00341$. The results for $i$ are then as follows
\begin{center}
\begin{tabular}{rr||rrr||rrr}
\multicolumn{2}{c||}{}&\multicolumn{3}{c||}{Needle $3$}&\multicolumn{3}{c}{Needle $4$}\\\hline
May&15&$67^0$&$38'$&$57''$&$67^0$&$40'$&$0''$\\
&17&&$40$&$36$&&$41$&$36$\\
&18&&$41$&$15$&&$40$&$15$\\
&19&&$41$&$19$&&$40$&$16$
\end{tabular}
\end{center}
The weight of the determination of $e'''-\varepsilon$ is here only twice that of $\tfrac12(f+g)$. Since the observations themselves are considerably less precise than the later ones, it is clear that the value found here gives as little support for the existence of a constant error as the value derived from the later observations.

The large differences between the values of $x'''$ and $y'''$ and those found above (Articles 26 and 27) prove only that the rotatable part of the needle, considered by itself, does not have its centre of gravity on the pivot axis. This is of little consequence anyway.

\Article{30}
I now give the final results for the inclination from all the observations considered. I also include the results of the observations already mentioned for 1 and 7 August, which were made with needle 1 in exactly the same way as on 23 September. The observations themselves were as follows
\SourceLeaf{494}
\begin{center}
\begin{tabular}{r||rrr||rrr}
&\multicolumn{3}{c||}{August $1$}&\multicolumn{3}{c}{August $7$}\\\hline
$f$&$67^0$&$20'$&$12''$&$67^0$&$22'$&$41''$\\
$g$&&$44$&$11$&&$42$&$8$\\
$f'$&&$59$&$53$&$68$&$1$&$56$\\
$g'$&&$35$&$53$&$67$&$35$&$46$
\end{tabular}
\end{center}
\Needspace{20\baselineskip}
\begin{center}\textit{Inclination determinations}

\begin{tabular}{rrr|rrr||rr|rrr}
1842&May&15&$67^0$&$39'$&$28''$&June&18&$67^0$&$41'$&$0''$\\
&&17&&$41$&$6$&&22&&$37$&$58$\\
&&18&&$40$&$45$&&23&&$40$&$4$\\
&&19&&$40$&$47$&&25&&$39$&$47$\\
&&20&&$40$&$18$&July&6&&$41$&$0$\\
&&21&&$39$&$26$&&7&&$40$&$30$\\
&&22&&$39$&$36$&&8&&$40$&$4$\\
&&24&&$39$&$2$&&9&&$39$&$34$\\
&&31&&$39$&$47$&&17&&$40$&$1$\\
&June&2&&$37$&$27$&&18&&$39$&$44$\\
&&4&&$37$&$15$&&19&&$39$&$4$\\
&&5&&$40$&$52$&&20&&$39$&$22$\\
&&8&&$43$&$43$&Aug.&1&&$39$&$57$\\
&&9&&$37$&$51$&&7&&$40$&$26$\\
&&11&&$37$&$14$&Sept.&23&&$40$&$54$\\
&&16&&$37$&$42$&&&&&
\end{tabular}
\end{center}
The mean of all $31$ determinations, with no distinction between their weights, is
\[
67^0\;39'\;44''
\]
and may be taken as valid for 21 June. The mean of the $24$ determinations from 20 May to 20 July alone, with 19 June as the corresponding mean date, is
\[
67^0\;39'\;31''
\]
\Article{31}
The differences between the inclinations for the individual $31$ days and their mean are made up of the remaining effect of observational errors and the actual variations in the inclination itself. For the
\SourceLeaf{495}individual days these components cannot be separated, but with so many observations in the series it may be worth trying to estimate the mean of the actual fluctuations. With this in mind, I first reduced the inclinations, on the assumption of a regular annual decrease of $3$ minutes, to 21 June, and then added the squares of the differences from the mean. Dividing this sum, $220184$, by $30$ gives $7339.5$ as the square of the mean error to which we would be exposed if we chose one of those $31$ inclinations at random and took it as the mean inclination for the time of the observations. If the unequal reliability of the three groups of observations is to be taken into account, the principles of probability give the following equation, where we denote the mean error for the first four observations by $m'$, that for the last three by $m''$, that for the remaining $24$ by $m$, and the mean fluctuation of the inclination itself by $M$
\[
7339{,}5=\frac{24mm+4m'm'+3m''m''}{31}+MM
\]
For $mm$ we found the value $1829.25$ above, or at least we may regard this number as a sufficient approximation. For the other seven observations, in the absence of a reliable measure, we may take as a basis the number of settings from which the results were derived, and thus set
\[
m'm'=2mm,\qquad m''m''=\tfrac85mm
\]
This gives
\[
MM=7339{,}5-\tfrac{184}{155}.1829{,}25=5168
\]
and $M=71''9$.

\Article{32}
I had already made a series of inclination observations with the same instrument and at the same site in the previous year. I give only the final results here.
\SourceLeaf{496}
\begin{center}
\begin{tabular}{rrrcrrr}
1841&Sept.&22&$.\quad.\quad.$&$67^0$&$40'$&$20''$\\
&&24&&&$40$&$53$\\
&&27&&&$46$&$41$\\
&Oct.&2&&&$42$&$57$\\
&&7&&&$42$&$14$\\
&&10&&&$42$&$40$\\
&&12&&&$43$&$15$\\
&&20&&&$44$&$2$\\
&&20&&&$42$&$5$\\
&&22&&&$42$&$52$\\\hline
Mean,&Oct.&8&&$67^0$&$42'$&$48''$
\end{tabular}
\end{center}
The first eight observations were made in much the same way as this year's. On each day two needles (Nos.\ 1 and 2) were used without reversing the poles between observations. The last two observations were made in the usual way, the second on 20 October with needle 4 and the one on 22 October with needle 3. On 27 September and 10 October the observations were made between $3$ and $5$ in the afternoon, and on all other days in the morning. Each of these $10$ inclinations was based on $16$ settings. For this reason they should be assigned a proportionately smaller weight than the inclinations of $1842$, which were based on $32$, $64$ and $40$ settings respectively.

\Article{33}
All the inclinations given so far still require a small common correction for the effect at the observation site of the bar magnets of the magnetometers in the astronomical observatory and in the magnetic observatory. To remove this effect from the results, $5''15$ must be subtracted throughout (see \textit{Resultate} for 1840. II. Article 6) [p.\ 433 of this volume]

The \textit{absolute} reliability of the inclination determinations still depends on the correctness of the assumption that the instrument itself contains no parts that can exert a magnetic effect on the needle. The instrument I used gives no grounds for such a concern. Some observations I made with a weighted needle in the manner mentioned in Article 18 always showed only discrepan\SourceLeaf{497}cies of a couple of minutes. These can readily be explained by the unavoidable chance errors of observation and the actual anomalies of the inclination itself. The sufficiently close agreement of the values found in Article 11 for the quantity there denoted by $\alpha$ also weighs against the presence of such disturbances. Tests of this kind are of course unsuitable for detecting very small effects, and I must therefore leave further testing to more searching methods.

\Article{34}
To close, I bring together my results and some earlier determinations.
\[
\begin{array}{r|l}
\begin{array}{rrr}1805&\text{Dec.}&\\1826&\text{Sept.}&\end{array}&
\left.\begin{array}{rrr}69^0&29'&\\68&29&26''\end{array}\right\}\ \text{\textsc{von Humboldt}}\\
\begin{array}{rrr}1837&\text{July}&1\\&\text{—}&\text{—}\end{array}&
\left.\begin{array}{rrr}67&47&0\\67&53&30\end{array}\right\}\ \text{\textsc{Forbes}}\\
\begin{array}{rrr}1841&\text{Oct.}&8\\1842&\text{June}&21\end{array}&
\begin{array}{rrr}67&42&43\\67&39&39\end{array}
\end{array}
\]
I took the first two observations from the \textit{Additions} to volume XIII of the \textit{Voyage aux régions équinoxiales} (p.\ 152). The first was made with a dip circle by \textsc{Lenoir}, the second with an instrument by \textsc{Gambey}. The second is based on observations with two needles. Their results are given there as $68^0\;30'\;7''$ and $68^0\;28'\;15''$, with which the mean given in the same place does not agree. A printing error has probably made the figure for the second needle $30''$ too small. I do not know where the observation in $1805$ was made. In $1826$ the site was in an open field a few hundred paces east of the observatory.

\textsc{Forbes}'s observations are printed in the \textit{Transactions of the Royal Society of Edinburgh}, vol.\ XV, part 1, pp.\ 31 and 32. They were made in the observatory garden with a \textsc{Robinson} instrument smaller than the one here, using two needles $6$ English inches long. The observer himself regards the second needle as the better one.

I chose to leave out the observations that \textsc{Mayer} made in March 1814 and that the \textit{Commentationes recent. Soc. Gotting.}, vol.\ III, pp.\ 36 and 37, re\SourceLeaf{498}ports, since they deserve no confidence at all. The test he himself gives on p.\ 35 shows how imperfect the instrument \textsc{Mayer} used was. With the instrument in a fixed position, ten repeated settings gave differences of more than one degree. His results for the inclination itself, obtained on two different days, differ by half a degree.

My own observation of 23 June 1832, given in \textit{Intens. vis magneticae terrestris}, Article 27, equally deserved no place here, both because of the imperfection of the instrument and because of the room in the observatory. The ironwork nearby was bound to affect the result considerably and can be shown to have necessarily increased the inclination.

\Needspace{11\baselineskip}
The inclinations given can be reconciled very well by assuming a uniform annual decrease of $3$ minutes, or more precisely $3'\;2''3$, if we use the result of the second needle in \textsc{Forbes}'s observations. The only discrepancies left may properly be attributed to observational errors and fluctuations in the inclination acting together. According to \textsc{Hansteen}'s investigations of observations at other European sites, however, the annual decrease has gradually slowed. We should therefore take the figure given only as a mean value valid around $1829$, and look to future observations to confirm the departure from uniformity and determine it more precisely.

\par\endgroup
\clearpage
\SourceLeaf{499}\pdfbookmark[0]{Papers on Various Topics in Mathematical Physics.}{en-various-physics-title}\hypertarget{en-various-physics-title}{}\zlabel{en-various-physics-title}
\thispagestyle{empty}
\vspace*{0.23\textheight}
\begin{center}
{\Large PAPERS\par}
\vspace{2\baselineskip}
{\large ON VARIOUS TOPICS\par}
\vspace{2\baselineskip}
{\Large\bfseries IN MATHEMATICAL PHYSICS.\par}
\end{center}
\clearpage
%
\fancyhead[L]{\small FUNDAMENTAL EQUATIONS.}
\SourceLeaf{501}\pdfbookmark[0]{Fundamental Equations for the Motion of Heavy Bodies on the Rotating Earth.}{en-rotating-earth-title}\hypertarget{en-rotating-earth-title}{}\zlabel{en-rotating-earth-title}
\begin{center}
{\large\bfseries FUNDAMENTAL EQUATIONS\par\medskip FOR THE MOTION OF HEAVY BODIES\par\medskip ON THE ROTATING EARTH.\par}
\bigskip
\textsc{Benzenberg}. Versuche über das Gesetz des Falls. 1804.
\par\bigskip
{\large\itshape Letter from Gauss to Benzenberg.\par}
\end{center}
\begin{flushright}Braunschweig, 1803. 2 February.\end{flushright}
—\quad—\quad—\quad There is an assumption in our friend \textsc{Olbers}'s theory that seems inadmissible to me. Namely, \textit{that the body remains in one plane during its fall.} In my opinion, one may \textit{not} assume this when taking air resistance into account, which is \textit{essential} here because the inferred southward deflection depends entirely on it. A simple consideration shows that the plane $(\mathrm{A})$ in which the body first begins to move passes through the centre of the Earth (or, more generally, the centre of attraction) and is perpendicular to the plane $(\mathrm{B})$ in which the meridian of the observation site lay at the start of the fall. But one can easily see that the particles of air pass obliquely through the plane $\mathrm{A}$ at every point except along the straight line where $\mathrm{A}$ is intersected by $\mathrm{B}$. The air therefore opposes the body's motion in a direction outside this plane $\mathrm{A}$ and drives it out of the plane to the north. It seemed to me that the effect would be just large enough to cancel the southward deflection inferred from the delay in the fall.

Your last letter prompted me to think about this again. In a spare half-hour I looked at the matter in quite a different way and derived the analytical equations,
\SourceLeaf{502}which describe the body's motion relative to the moving surface of the Earth, from the first principles of dynamics. To my surprise I found

1) the southward deflection again $0$ or quite imperceptible.

2) the eastward deflection only $\tfrac23$ of what Dr.\ \textsc{Olbers} found. In Dr.\ \textsc{Olbers}'s notation, if air resistance is neglected, it is
\[
=\frac{\tfrac43\pi\cos\psi.at}{86164}
\]
or, if air resistance is taken into account, to an approximation sufficient here,
\[
=\frac{\tfrac43\pi\cos\psi.t}{86164}(\tfrac32a'-\tfrac12a)
\]
where $a$ is the height through which the body would fall in time $t$ in a vacuum, and thus $=\tfrac12g'tt$ [where $\psi$ denotes the polar altitude of the observation site and $a'$ the actual height of fall].

On this basis, for your experiments, taking the length of the pendulum for Hamburg $=440.75$ lines (which makes $g'$ come out almost as Dr.\ \textsc{Olbers} takes it), I find \textit{the eastward deflection} to be $3.951$ \textit{Paris lines}. This agreed very closely with your experiments, — whereas the southward deflection does not agree with my results.

\begin{center}\resizebox{!}{58mm}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (395,752);
\begin{pgfinterruptboundingbox}
\draw[line width=2.3bp] (75,215) .. controls (140,109) and (253,62) .. (326,56);
\draw[line width=1.8bp] (75,215) -- (327,218);
\draw[line width=1.7bp] (327,56) -- (327,85);
\draw[line width=1.7bp] (327,106) -- (326,257);
\draw[line width=1.7bp] (326,270) -- (324,316);
\draw[line width=1.7bp] (324,326) -- (323,411);
\draw[line width=1.7bp] (323,438) -- (317,684);
\node[inner sep=0pt,outer sep=0pt] at (315,37) {\scalebox{3.8}{\ensuremath{m}}};
\node[inner sep=0pt,outer sep=0pt] at (45,201) {\scalebox{3.8}{\ensuremath{M}}};
\node[inner sep=0pt,outer sep=0pt] at (347,207) {\scalebox{3.8}{\ensuremath{R}}};
\node[inner sep=0pt,outer sep=0pt] at (316,708) {\scalebox{3.8}{\ensuremath{C}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}\end{center}
This difference in the eastward deflection — led me to examine Dr.\ \textsc{Olbers}'s conclusions about it more closely and to trace its cause. As it seems to me, the cause is that Dr.\ \textsc{Olbers} derives the body's actual eastward motion \textit{solely} from its initial tangential velocity, and subtracts from the resulting motion the simultaneous motion of the foot of the tower to obtain the apparent eastward motion. — But if the surface of the paper represents the plane $\mathrm{A}$ above, $\mathrm{C}$ the centre of the Earth, and $\mathrm{mM}$ the body's actual motion, then in my opinion we must bear in mind that the attraction towards $\mathrm{C}$ itself is not parallel to $\mathrm{mC}$ during the motion. Just for that rea\SourceLeaf{503}son the eastward velocity really decreases, so that when the body reaches $\mathrm{M}$ it has not gone as far east as it would have at its initial velocity. A calculation of this also shows me that taking this into account does indeed reduce the apparent eastward motion by one third.

\Needspace{7\baselineskip}
\begin{center}{\large\itshape Letter from Gauss to Benzenberg.}\end{center}
\begin{flushright}Braunschweig, 1803. 8 March.\end{flushright}
—\quad—\quad—\quad—\quad Eight days ago I sent our friend \textsc{Olbers} a short paper on the deflection of falling bodies. Today I receive his reply:

1) the eastward deflection is only $\tfrac23$ of the one he had calculated.

2) he has no objection to my conclusions that the southward deflection is $=0$. But he would like to know \textit{where} exactly \textit{his} reasoning goes wrong.

I would add the following.

Assuming my conclusions on the southward deflection are certain, it still seems to me that the deflection Dr.\ \textsc{Olbers} obtained comes from his assumption that, even with air resistance, the body \textit{remains} in the plane perpendicular to the meridian and passing through the centre of the Earth. It seems to me that this assumption needs to be justified, but I doubt it can be. As soon as the Earth has moved out of its initial position, the conical motion of the air makes the particles of air surrounding the body cross that plane at an angle that cannot be neglected. As a result, the body, whose motion the air does not oppose along that plane, leaves the plane towards the north. I still think this completely offsets the deflection due to the delay. It also seems likely to me that this is just what \textsc{Guglielmini} meant, and that he failed to win \textsc{Olbers}'s agreement only because he did not express himself precisely enough. I am confident, however, that either I shall come entirely round to Dr.\ \textsc{Olbers}'s view or Dr.\ \textsc{Olbers} will come entirely round to mine. —\quad—\quad—

\SourceLeaf{504}\Needspace{8\baselineskip}
\begin{center}{\large\itshape Fundamental Equations for the Motion of Heavy Bodies\par on the Rotating Earth.}\end{center}
The position of a point is determined in two ways.

\textit{First}, by its perpendicular distances $X,Y,Z$ from three mutually perpendicular \textit{fixed} planes. We place the common point of intersection of these planes, $C$, at any point on the Earth's axis. We set the plane for $Z$ parallel to the equator, the plane for $Y$ in the meridian that contains the body's initial position, and finally the plane for $X$ in the meridian perpendicular to the preceding one. The $Z$ distances are positive on the north side. The $X$ distances are positive on the side containing the body's initial position, and the $Y$ distances on the side towards which the rotation carries that initial position.

\textit{Second}, by its perpendicular distances $x,y,z$ from three mutually perpendicular \textit{moving} planes, that is, planes at rest relative to the Earth and rotating with it. It is most convenient to place their common point of intersection at the body's initial position. We set the plane for $z$ perpendicular to the apparent direction of gravity and the plane for $y$ in the meridian. This determines the plane for $x$, which is perpendicular to both. The poles of these three planes are thus the apparent zenith, the east point and the south point, respectively. \textit{These} poles also designate the sides of the planes on which the distances $z,y,x$ are taken as positive.

Now let $C$ have $x=a$, $(y=0)$, $z=-c$. Let the (apparent, northern) polar altitude of the observation site be $\varphi$ and the angle through which the Earth has moved eastward after time $t$ be $\theta$. Under these assumptions, the following equations are readily obtained.
\[
\left.\begin{aligned}
x&=X\sin\varphi\cos\theta+Y\sin\varphi\sin\theta-Z\cos\varphi+a\\
y&=-X\sin\theta+Y\cos\theta\\
z&=X\cos\varphi\cos\theta+Y\cos\varphi\sin\theta+Z\sin\varphi-c
\end{aligned}\right\}\quad.\quad.\quad.\quad.\quad.\quad[1]
\]
\[
\left.\begin{aligned}
X&=(x-a)\sin\varphi\cos\theta-y\sin\theta+(z+c)\cos\varphi\cos\theta\\
Y&=(x-a)\sin\varphi\sin\theta+y\cos\theta+(z+c)\cos\varphi\sin\theta\\
Z&=-(x-a)\cos\varphi+(z+c)\sin\varphi
\end{aligned}\right\}\quad.\quad.\quad.\quad[2]
\]

\SourceLeaf{505}The coordinates $X,Y,Z$ can be regarded either as functions of $t$ alone or as functions of the four variables $\theta,x,y,z$. Viewed in the second way, they therefore have four partial differentials. Thus
\[
\begin{aligned}
\mathrm{d}X&=(\tfrac{\mathrm{d}X}{\mathrm{d}t})\mathrm{d}t=(\tfrac{\mathrm{d}X}{\mathrm{d}\theta})\mathrm{d}\theta+(\tfrac{\mathrm{d}X}{\mathrm{d}x})\mathrm{d}x+(\tfrac{\mathrm{d}X}{\mathrm{d}y})\mathrm{d}y+(\tfrac{\mathrm{d}X}{\mathrm{d}z})\mathrm{d}z\\
\mathrm{d}Y&=\mathrm{etc.}
\end{aligned}
\]
The body's velocity, like its motion, can be resolved into three component velocities perpendicular to the planes for $X,Y,Z$. These components are therefore $(\tfrac{\mathrm{d}X}{\mathrm{d}t})$, $(\tfrac{\mathrm{d}Y}{\mathrm{d}t})$, $(\tfrac{\mathrm{d}Z}{\mathrm{d}t})$. The corresponding velocities of the element of air in which the body happens to be, with respect to the same planes, are evidently $(\tfrac{\mathrm{d}X}{\mathrm{d}\theta})\tfrac{\mathrm{d}\theta}{\mathrm{d}t}$, $(\tfrac{\mathrm{d}Y}{\mathrm{d}\theta})\tfrac{\mathrm{d}\theta}{\mathrm{d}t}$, $(\tfrac{\mathrm{d}Z}{\mathrm{d}\theta})\tfrac{\mathrm{d}\theta}{\mathrm{d}t}$. The body's \textit{relative} velocities in these three directions are consequently
\[
\begin{aligned}
(\tfrac{\mathrm{d}X}{\mathrm{d}x})\tfrac{\mathrm{d}x}{\mathrm{d}t}+(\tfrac{\mathrm{d}X}{\mathrm{d}y})\tfrac{\mathrm{d}y}{\mathrm{d}t}+(\tfrac{\mathrm{d}X}{\mathrm{d}z})\tfrac{\mathrm{d}z}{\mathrm{d}t}&=\xi=\sin\varphi\cos\theta\tfrac{\mathrm{d}x}{\mathrm{d}t}-\sin\theta\tfrac{\mathrm{d}y}{\mathrm{d}t}+\cos\varphi\cos\theta\tfrac{\mathrm{d}z}{\mathrm{d}t}\\
(\tfrac{\mathrm{d}Y}{\mathrm{d}x})\tfrac{\mathrm{d}x}{\mathrm{d}t}+(\tfrac{\mathrm{d}Y}{\mathrm{d}y})\tfrac{\mathrm{d}y}{\mathrm{d}t}+(\tfrac{\mathrm{d}Y}{\mathrm{d}z})\tfrac{\mathrm{d}z}{\mathrm{d}t}&=\eta=\sin\varphi\sin\theta\tfrac{\mathrm{d}x}{\mathrm{d}t}+\cos\theta\tfrac{\mathrm{d}y}{\mathrm{d}t}+\cos\varphi\sin\theta\tfrac{\mathrm{d}z}{\mathrm{d}t}\\
(\tfrac{\mathrm{d}Z}{\mathrm{d}x})\tfrac{\mathrm{d}x}{\mathrm{d}t}+(\tfrac{\mathrm{d}Z}{\mathrm{d}y})\tfrac{\mathrm{d}y}{\mathrm{d}t}+(\tfrac{\mathrm{d}Z}{\mathrm{d}z})\tfrac{\mathrm{d}z}{\mathrm{d}t}&=\zeta=-\cos\varphi\tfrac{\mathrm{d}x}{\mathrm{d}t}+\sin\varphi\tfrac{\mathrm{d}z}{\mathrm{d}t}
\end{aligned}
\]
The total relative speed is consequently $=\BareRoot(\xi\xi+\eta\eta+\zeta\zeta)=u$. As one readily sees by expanding the expressions above, this becomes $=\BareRoot(\tfrac{\mathrm{d}x^2}{\mathrm{d}t^2}+\tfrac{\mathrm{d}y^2}{\mathrm{d}t^2}+\tfrac{\mathrm{d}z^2}{\mathrm{d}t^2})$. Air resistance is proportional to its square, so we set it $=Muu$ and resolve it along the three directions above into $Mu\xi$, $Mu\eta$, $Mu\zeta$.

We regard the Earth here as a spheroid of revolution. The direction of gravity therefore passes through the Earth's axis. Let the point where it meets that axis lie a distance $q$ above $C$, so that for that point $Z=q$.

If we further set the strength of gravitation $=p$ and put
\[
XX+YY+(Z-q)^2=rr
\]
then the principles of dynamics give
\SourceLeaf{506}\[
\left.\begin{aligned}
0&=\frac{\mathrm{dd}X}{\mathrm{d}t^2}+\frac{pX}{r}+Mu\xi\\
0&=\frac{\mathrm{dd}Y}{\mathrm{d}t^2}+\frac{pY}{r}+Mu\eta\\
0&=\frac{\mathrm{dd}Z}{\mathrm{d}t^2}+\frac{p(Z-q)}{r}+Mu\zeta
\end{aligned}\right\}\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad[3]
\]
From the above values of $X,Y,Z$ in [2], the following equations result when the constant $\tfrac{\mathrm{d}\theta}{\mathrm{d}t}$ is written as $n$.
\[
\begin{aligned}
\frac{\mathrm{dd}X}{\mathrm{d}t^2}={}&\sin\varphi\cos\theta\frac{\mathrm{dd}x}{\mathrm{d}t^2}-\sin\theta\frac{\mathrm{dd}y}{\mathrm{d}t^2}+\cos\varphi\cos\theta\frac{\mathrm{dd}z}{\mathrm{d}t^2}\\
&-2n\sin\varphi\sin\theta\frac{\mathrm{d}x}{\mathrm{d}t}-2n\cos\theta\frac{\mathrm{d}y}{\mathrm{d}t}-2n\cos\varphi\sin\theta\frac{\mathrm{d}z}{\mathrm{d}t}-nnX\\[5pt]
\frac{\mathrm{dd}Y}{\mathrm{d}t^2}={}&\sin\varphi\sin\theta\frac{\mathrm{dd}x}{\mathrm{d}t^2}+\cos\theta\frac{\mathrm{dd}y}{\mathrm{d}t^2}+\cos\varphi\sin\theta\frac{\mathrm{dd}z}{\mathrm{d}t^2}\\
&+2n\sin\varphi\cos\theta\frac{\mathrm{d}x}{\mathrm{d}t}-2n\sin\theta\frac{\mathrm{d}y}{\mathrm{d}t}+2n\cos\varphi\cos\theta\frac{\mathrm{d}z}{\mathrm{d}t}-nnY\\[5pt]
\frac{\mathrm{dd}Z}{\mathrm{d}t^2}={}&-\cos\varphi\frac{\mathrm{dd}x}{\mathrm{d}t^2}+\sin\varphi\frac{\mathrm{dd}z}{\mathrm{d}t^2}
\end{aligned}\quad[4]
\]
First multiply the three equations [3] by $\sin\varphi\cos\theta$, $\sin\varphi\sin\theta$, $-\cos\varphi$, respectively, and add the products. Then multiply the same equations by $-\sin\theta$, $\cos\theta$, $0$, and in a third step by $\cos\varphi\cos\theta$, $\cos\varphi\sin\theta$, $\sin\varphi$, adding the products in each case. After substituting for $\tfrac{\mathrm{dd}X}{\mathrm{d}t^2}$, $\tfrac{\mathrm{dd}Y}{\mathrm{d}t^2}$, $\tfrac{\mathrm{dd}Z}{\mathrm{d}t^2}$ their values from [4], for $X,Y,Z$ their values from [2], and for $\xi$, $\eta$, $\zeta$ their respective expressions, one obtains the following three new equations.
\[
\begin{aligned}
0&=\tfrac{\mathrm{dd}x}{\mathrm{d}t^2}-2n\sin\varphi\tfrac{\mathrm{d}y}{\mathrm{d}t}+(x-a)(\tfrac pr-nn)+\cos\varphi(\tfrac{pq}{r}-nnZ)+Mu\tfrac{\mathrm{d}x}{\mathrm{d}t}\\
0&=\tfrac{\mathrm{dd}y}{\mathrm{d}t^2}+2n\sin\varphi\tfrac{\mathrm{d}x}{\mathrm{d}t}+2n\cos\varphi\tfrac{\mathrm{d}z}{\mathrm{d}t}+y(\tfrac pr-nn)+Mu\tfrac{\mathrm{d}y}{\mathrm{d}t}\\
0&=\tfrac{\mathrm{dd}z}{\mathrm{d}t^2}-2n\cos\varphi\tfrac{\mathrm{d}y}{\mathrm{d}t}+(z+c)(\tfrac pr-nn)-\sin\varphi(\tfrac{pq}{r}-nnZ)+Mu\tfrac{\mathrm{d}z}{\mathrm{d}t}
\end{aligned}
\]
If the body is thus at rest relative to the Earth, or $\mathrm{d}x=\mathrm{d}y=\mathrm{d}z=0$, it appears to be acted on, perpendicularly to the planes for $x,y,z$, by the forces
\SourceLeaf{507}\[
\begin{gathered}
(x-a)(\tfrac pr-nn)+\cos\varphi(\tfrac{pq}{r}-nnZ)\\
y(\tfrac pr-nn)\\
(z+c)(\tfrac pr-nn)-\sin\varphi(\tfrac{pq}{r}-nnZ)
\end{gathered}
\]
A body already in motion, however, is affected differently. Air resistance drives it along these directions like forces of magnitude $Mu\tfrac{\mathrm{d}x}{\mathrm{d}t}$, $Mu\tfrac{\mathrm{d}y}{\mathrm{d}t}$, $Mu\tfrac{\mathrm{d}z}{\mathrm{d}t}$, and therefore acts on the rotating Earth exactly as it would on an Earth at rest. In addition to that resistance, the three further forces
\[
-2n\sin\varphi\frac{\mathrm{d}y}{\mathrm{d}t},\quad 2n\sin\varphi\frac{\mathrm{d}x}{\mathrm{d}t}+2n\cos\varphi\frac{\mathrm{d}z}{\mathrm{d}t},\quad -2n\cos\varphi\frac{\mathrm{d}y}{\mathrm{d}t}
\]
act in those directions, and it is these alone that make the Earth's rotation visible in falling bodies. The reasoning and conclusions so far are strictly and generally valid.

In \textit{experiments} made with this in view, the body's motion always takes place within so small a region that one can take the strength of the apparent gravity acting on bodies at rest there to be constant $=g$, and its direction to be everywhere parallel, and hence perpendicular to the plane for $z$. One may therefore freely replace the three quantities above,
\[
\begin{gathered}
(x-a)(\tfrac pr-nn)+\cos\varphi(\tfrac{pq}{r}-nnZ)\\
y(\tfrac pr-nn)\\
(z+c)(\tfrac pr-nn)-\sin\varphi(\tfrac{pq}{r}-nnZ)
\end{gathered}
\]
by $0,0,g$, respectively. The three fundamental equations then become
\[
\begin{aligned}
0&=\frac{\mathrm{dd}x}{\mathrm{d}t^2}-2n\sin\varphi\frac{\mathrm{d}y}{\mathrm{d}t}+Mu\frac{\mathrm{d}x}{\mathrm{d}t}\\
0&=\frac{\mathrm{dd}y}{\mathrm{d}t^2}+2n\sin\varphi\frac{\mathrm{d}x}{\mathrm{d}t}+2n\cos\varphi\frac{\mathrm{d}z}{\mathrm{d}t}+Mu\frac{\mathrm{d}y}{\mathrm{d}t}\\
0&=\frac{\mathrm{dd}z}{\mathrm{d}t^2}-2n\cos\varphi\frac{\mathrm{d}y}{\mathrm{d}t}+g+Mu\frac{\mathrm{d}z}{\mathrm{d}t}
\end{aligned}
\]
\SourceLeaf{508}These equations are easy to integrate if air resistance is neglected, or $M=0$ is set. One finds
\[
\begin{aligned}
x&=\mathfrak{A}-\mathfrak{D}\cos\varphi.t+\tfrac{1}{2n}\mathfrak{E}\sin\varphi\cos(2nt+\mathfrak{F})+\tfrac12\sin\varphi\cos\varphi.gtt\\
y&=\mathfrak{B}-\tfrac{1}{2n}\mathfrak{E}\sin(2nt+\mathfrak{F})+\tfrac{1}{2n}\cos\varphi.gt\\
z&=\mathfrak{C}+\mathfrak{D}\sin\varphi.t+\tfrac{1}{2n}\mathfrak{E}\cos\varphi\cos(2nt+\mathfrak{F})-\tfrac12\sin\varphi^2.gtt
\end{aligned}
\]
It is also easy to derive the following values of the arbitrary quantities if we assume that the body initially has no apparent velocity at all.
\[
\begin{array}{lll}
\mathfrak{A}=-\tfrac{g}{4nn}\cos\varphi\sin\varphi,&\mathfrak{B}=0,&\mathfrak{C}=-\tfrac{g}{4nn}\cos\varphi^2\\
\mathfrak{D}=0,&\mathfrak{E}=\tfrac{g}{2n}\cos\varphi,&\mathfrak{F}=0
\end{array}
\]
Thus
\[
\begin{aligned}
x&=\tfrac{g}{2n}\cos\varphi\sin\varphi(ntt-\tfrac{1}{2n}+\tfrac{1}{2n}\cos2nt)\\
y&=\tfrac{g}{2n}\cos\varphi(t-\tfrac{1}{2n}\sin2nt)\\
z&=-\tfrac12gtt+\tfrac{g}{2n}\cos\varphi^2(ntt-\tfrac{1}{2n}+\tfrac{1}{2n}\cos2nt)
\end{aligned}
\]
This integration is of course not \textit{generally} permissible, since the above assumption is allowed only so long as the body does not move far from its initial apparent position. In this case, however, we can expand the trigonometric functions in series, so that
\[
\begin{aligned}
x&=\tfrac16\cos\varphi\sin\varphi.gnnt^4\quad.\quad.\quad.\\
y&=\tfrac13\cos\varphi.gnt^3\quad.\quad.\quad.\\
z&=-\tfrac12gtt+\tfrac16\cos\varphi^2.gnnt^4\quad.\quad.\quad.
\end{aligned}
\]
Since the fall lasts only a few seconds, and $nt$ therefore amounts to at most a few minutes of arc, and since (with radius $=1$) $1'=\tfrac{1}{3438}$, $x$ and the second part of $z$ are quite imperceptible, so $y=-\tfrac23z\cos\varphi.nt$. In Dr.\ \textsc{Benzenberg}'s experiment in the tower of St. Michael's, $z=-235$ feet, $\varphi=53^0\,33'$, and $t=4''$ of solar time, so $nt=\tfrac{366}{365}$ minutes of arc. This gives $y=3{,}91$ lines.

\SourceLeaf{509}If we want to take air resistance into account when integrating the above equations, we shall have to be content with approximations. It is then very easy to expand the values of $x,y,z$ in series in powers of $n$ and $M$. The highest term of $x$ is again $=\tfrac16\cos\varphi\sin\varphi.gnnt^4$, as before, and is therefore of no significance at all. For $y$ and $z$, neglecting the squares and higher powers of $n$ and $M$, one finds the following values.
\[
\begin{aligned}
y&=\tfrac13\cos\varphi.gnt^3-\tfrac{1}{12}\cos\varphi.Mggnt^5\\
z&=-\tfrac12gtt+\tfrac{1}{12}Mggt^4.
\end{aligned}
\]
Let us therefore put $-z$, the actual distance fallen, $=f$, and $\tfrac12gtt$, or the distance fallen in a vacuum, $=f+\delta$. Then
\[
y=\tfrac23\cos\varphi.nt(f+\delta)-\cos\varphi.nt\delta=\tfrac23\cos\varphi.nt(f-\tfrac12\delta)
\]
For the experiments at St.\ Michael's, where $f+\delta=241{,}47$ feet, we thus obtain the eastward deflection $y=3{,}86$ lines.

%
\fancyhead[L]{\small ACHROMATIC DOUBLET OBJECTIVES.}
\SourceLeaf{510}\pdfbookmark[0]{On Achromatic Doublet Objectives}{en-achromatische_doppelobjective}\hypertarget{en-achromatische_doppelobjective}{}\zlabel{en-achromatische_doppelobjective}
\begin{center}
{\Large ON ACHROMATIC DOUBLET OBJECTIVES\par}
\vspace{6mm}
{\large WITH PARTICULAR REGARD TO\par}
\vspace{4mm}
{\large THE COMPLETE ELIMINATION OF COLOUR DISPERSION.\par}
\vspace{7mm}\hrule\vspace{2mm}
Zeitschrift für Astronomie und verwandte Wissenschaften\par
edited by B.\ von \textsc{Lindenau} and \textsc{Bohnenberger}. Vol.\ IV. No.\ XXX. December 1817.
\vspace{2mm}\hrule\vspace{5mm}
\end{center}
Professor \textsc{Bohnenberger}'s fine paper on achromatic objectives in the first volume of this journal has the merit of being the first to raise a point important to this theory. It has prompted me to take up some earlier investigations again and develop them further. I shall report the results here.

Until now, in doublet objectives, it was considered sufficient to eliminate colour dispersion for rays infinitely close to the axis and spherical aberration for rays of intermediate refrangibility. This can still leave some colour dispersion for the marginal rays. With this arrangement, calculating an achromatic objective is an indeterminate problem. That is, for any crown-glass lens with a positive focal length, whatever the ratio of the radii of its surfaces, a flint-glass lens can be calculated that, when combined with the crown-glass lens, gives an objective that is achromatic in the sense just described. As far as I know, all opticians have so far assumed both surfaces of the crown-glass lens to be convex. Theorists, however, have proposed very different values for the ratio of the two radii, depending on the principle they started from. If, with \textsc{Euler}, one wishes to make the aberration due to the shape of the crown-glass lens as small as possible, the ratio of the radii must be about
\SourceLeaf{511}1 to 7. The radii must be equal if one wants the smallest possible curvatures, as \textsc{Klügel} does in his analytical dioptrics. If the refractions themselves are to be as small as possible, as the same writer intends in a later paper, they must be equal, and the radii must be in a ratio close to 1 to 3. It does not seem that all these different proposals are sufficiently justified. \textsc{Klügel}'s main concern was spherical aberration, which, as is well known, cannot be eliminated with mathematical exactness for \textit{all} rays. In \textsc{Euler}'s treatment of these calculations, this aberration is really eliminated only for the rays nearest the axis. The remaining aberration is very nearly proportional to the fourth power of the distance from the axis, and is therefore most noticeable for the marginal rays. Or if one follows \textsc{Klügel} and does the calculation so that the aberration vanishes for the marginal rays, it reappears for the intermediate rays, most noticeably for those whose distance from the axis is nearly $\tfrac{7}{10}$ of the aperture radius. In choosing the ratio of the first two radii, \textsc{Klügel}'s aim was to make this unavoidable residual aberration due to shape as harmless as possible. It is not clear enough, however, that the chosen ratio really achieves this aim best, or that the aim is important enough to give it priority as the sole basis for determining the ratio. For if such an objective has \textit{other} imperfections substantially greater than those due to the aberration arising from shape that cannot be eliminated entirely, it is evidently more important to take the former into account than the latter.

For this reason it will be better to use the freedom we have in determining the ratio of the first two radii to reduce or eliminate colour dispersion for the marginal rays. Professor \textsc{Bohnenberger} has in fact shown by calculation that in this respect the ratio of 2 to 3 is preferable to that of 1 to 3. The first produces considerably less colour dispersion for the marginal rays without making the remaining spherical aberration appreciable. Nevertheless, Professor \textsc{Bohnenberger}'s arrangement also leaves some colour dispersion for the marginal rays,
\SourceLeaf{512}which it would be very desirable to reduce further or eliminate altogether. According to his statement on p.\ 392, Professor \textsc{Bohnenberger}'s experiments for this purpose were unsuccessful and might seem to warrant the supposition that this was impossible. This prompted me to investigate the matter separately, and I found the opposite, which seems to me quite remarkable.

Complete elimination of colour dispersion for the marginal rays and those nearest the axis is indeed possible. More precisely, an objective can be calculated that brings all rays of two specified colours to one and the same point, both those that strike it at a specified distance from the axis and those that strike it infinitely close to it, parallel to the axis as is always assumed here. This gives the objective a shape quite different from those used exclusively up to now. Both lenses are convex-concave, with their convex surfaces facing the object. Although this results in greater refractions than in other arrangements, the unavoidable aberration due to shape that remains is still very slight. As a result, \textit{all} rays that strike the objective parallel to the axis are brought together more perfectly than in any other arrangement. It would therefore be well worth having skilled lens makers try this new shape. There may still be \textit{practical} difficulties at present. One of them will be that the pieces of glass from which the lenses are to be ground will have to be thicker. But with the continual improvement of the technical side of dioptrics, one can hope that such difficulties will be overcome. It will then be up to mathematics to give the ideal shape for bringing the rays together as perfectly as possible.

I give my calculation solely as an example to confirm what I have said. I am not asking lens makers to follow these dimensions exactly. It is essential first to determine the ratios of refraction and dispersion for the kinds of glass from which a perfect objective is to be ground, separately and as accurately as possible, and then to calculate the dimensions of the objective anew accordingly. My calculation used exactly the same figures as
\SourceLeaf{513}\expandafter\def\csname HistoricalNoteText513\endcsname{[Thickness of the first lens $=200$, of the second $=80$ distance between the two lenses $=50$. Values of the refractive ratios for crown glass and flint glass respectively]
\[
\left\{\begin{array}{lll}
1.525976&1.62173&\text{viol. rays}\\
1.515162&1.60177&\text{interm.}\quad\text{—}\\
1.504348&1.58181&\text{red}\quad\text{—}
\end{array}\right\}
\]
}Professor \textsc{Bohnenberger}'s. I also kept the same lens thicknesses and separation\HistoricalNote{513}. But in the new arrangement, the convex surface of the flint-glass lens has a stronger curvature than the concave surface of the crown-glass lens, so the two lenses can be brought closer together (which will also be advantageous in another respect that I will leave aside here). Indeed, if the lens makers have no other objections, the gap can be dispensed with altogether, or the lenses can touch on the axis. Of course, this will entail some modification of the radii of curvature.

I do not intend to develop the mathematical part of this investigation here. I only observe that if the aberration due to shape is treated in \textsc{Euler}'s manner and the thickness and separation of the glass lens are set aside, the problem leads to an equation of degree four with two real roots. The approximate solution obtained from it serves as the basis for an indirect calculation that brings everything into exact agreement. This indication will suffice for mathematicians. One of the real roots of that equation must be discarded, because it entails excessive curvatures of the glass surfaces and would make the incomplete elimination of the aberration due to shape too noticeable.

The result of my calculation is as follows.

If the radii are taken in order as
\[
+3415{,}287;\quad -10133{,}007;\quad +4207{,}421;\quad -2807{,}320
\]
then the red and violet rays, both those that strike infinitely close to the axis and those that strike at a distance of $1083{,}687$, all meet at one point on the axis, whose distance from the last surface is $=28293{,}3$. If the distance from the axis at which the angle of incidence is $18^0\,30'$ is taken as the aperture radius, the diameter of the aperture is very nearly $\tfrac{1}{13}$ of the focal length. To ascer\SourceLeaf{514}tain how large the residual aberration due to shape is for rays between the edge and the axis, I calculated the distances at which the rays meet for an angle of incidence of $13^0$ and found
\[
\begin{array}{ll}
28289{,}3&\text{for the red}\\
28290{,}0&\text{for the violet rays.}
\end{array}
\]

I cannot help adding a remark here on a statement by Professor \textsc{Bohnenberger} in the paper mentioned above. I believe that it is best to eliminate the aberration due to shape exactly for the marginal rays. On p.\ 279 Professor \textsc{Bohnenberger} criticizes this procedure, wrongly in my view. He says that if the aberration were eliminated exactly for the marginal rays, one could enlarge the aperture without impairing clarity up to the point where the aberration again equalled the greatest aberration of the intermediate rays. He therefore favours eliminating the aberration for rays between the edge and the axis instead of for the marginal rays. This would indeed be true if the remaining aberration on either side of the distance at which it is eliminated had \textit{the same sign}, but that is not the case. One might object, with some appearance of plausibility, that the sign of the longitudinal aberration makes no difference at all and that positive and negative aberrations produce one and the same blur in the eye. But that would evidently assume, without saying so, that the eyepiece is always set to show clearly the very image produced by the rays nearest the axis. That assumption cannot be granted. We may call this image the principal image. It coincides with the image produced by the marginal rays if their aberration is eliminated. All the other images then lie, generally speaking, beyond or short of the principal image. Since the eyepiece is always set to make the blur as small as possible, one sees. the principal image least clearly of all, and any enlargement of the aperture also increases the blur. A fuller discussion of this point would take me too far afield here.
%
\fancyhead[L]{\small LETTER TO BRANDES.}
\SourceLeaf{515}\pdfbookmark[0]{Letter from Gauss to Brandes}{en-brief_brandes}\hypertarget{en-brief_brandes}{}\zlabel{en-brief_brandes}
\expandafter\def\csname HistoricalNoteText515\endcsname{[On Achromatic Doublet Objectives, with Particular Regard to the Complete Elimination of Colour Dispersion.]}
\begin{center}
\hrule\vspace{2mm}
\textsc{Gehler's} Physikalisches Wörterbuch. 1831. Article:\par
Lenses, Calculations on Achromatic and Aplanatic Objectives Made of Two Glass Lenses.
\vspace{2mm}\hrule\vspace{5mm}
{\large\itshape Letter from Gauss to Brandes.\par}
\end{center}
Your letter prompted me to spend a spare hour on the point briefly mentioned at the end of that paper\HistoricalNote{515}. The real meaning of the remark there does not seem to have been understood quite correctly by everyone, and my own statement also needs a slight modification. I now find, through a \textit{more searching} investigation, that the blur which depends on the fourth power of the distance of the incident rays from the axis in the expression for longitudinal aberration has the smallest possible overall effect if the objective is constructed so that the rays that strike infinitely close to the axis and those that would strike it at a distance $=R.\BareRoot{\tfrac65}$ (where $R=$ the radius of the objective) meet at \textit{one} point $A$. The eyepiece is then set to give a clear view of the point on the axis where all the rays that struck at distances $=(\tfrac35-\tfrac{\BareRoot{6}}{10})R$ and $=(\tfrac35+\tfrac{\BareRoot{6}}{10})R$ from the axis meet. Imagine a plane through this point perpendicular to the axis. The image is then the less clear, the larger the circle around $A$ filled by the rays that strike the objective from a point of the object, provided that the intensity of the rays at each place in the circle is also taken into account. There is some arbitrariness here. I think it best to proceed on the same principles that underlie the method of least squares. If $\mathrm{d}s$ is an element of this circle, $\rho$ the distance of the element from $A$, and $i$ the intensity of the rays there, I assume that $\int i\rho\rho\,\mathrm{d}s$ can be taken as the measure of the total blur\SourceLeaf{516} and minimize it. I find the following results. 1. Suppose the objective is constructed so that the term in the longitudinal aberration that depends on the square of the distance from the axis becomes $=0$, and the eyepiece is set so. that $A$ lies where the rays infinitely close to the axis intersect it. Let the value of this integral be $=E$. 2. If, however, \textit{with the same arrangement}, the eyepiece is set to make the integral as small as possible for that arrangement (in which case $A$ will be the point where the rays striking at a distance $=R\BareRoot[4]{\tfrac12}$ meet), the integral is $=\tfrac14E$. 3. With the arrangement described above and the best setting of the eyepiece, by contrast, the integral is $=\tfrac{1}{100}E$, the absolute minimum. The result above, that a merely \textit{hypothetical} image (from rays farther from the axis than the radius of the objective) should be made to coincide with the point where the rays infinitely close to the axis meet, is at first very surprising and seems paradoxical. On closer consideration, however, the actual reason is easy to see. That first \textit{so-called} principal image (from rays very close to the axis) is, so to speak, the least important here because of its low intensity. It is much more important to keep the rays from the rings nearer the edge of the objective closer to \textit{one another}, which that arrangement does best. I regret that the limits of a letter do not allow me to go into more detail now. There is no disputing a precise calculation, and in vague reasoning one easily overlooks an essential point. These hints will suffice for a reader familiar with the subject.

In general I find that, \textit{with the best setting of the eyepiece}, the integral is always $=\tfrac14E(1-\tfrac85\mu\mu+\tfrac23\mu^4)$ if the objective is constructed so that the rays at a distance $\mu R$ from the axis meet at one point with the image called the principal image above. It is a minimum for $\mu=\BareRoot{\tfrac65}$ and is then $=\tfrac{1}{100}E$. For $\mu=1$ it would only be $=\tfrac{1}{60}E$, and for $\mu=$ infinitely small, $=\tfrac14E$. It follows that \textsc{Bohnenberger} was mistaken and that I too was mistaken at the time, in that I had still not departed far enough from \textsc{Bohnenberger}. I had then considered only the \textit{overall size} of the blurred image, without taking into account the unequal intensity of its individual parts.

%
\fancyhead[L]{\small ADJUSTING THE KNIFE EDGES OF A BALANCE.}
\SourceLeaf{517}\pdfbookmark[0]{Adjusting the Knife Edges of a Balance}{en-schneiden_waage}\hypertarget{en-schneiden_waage}{}\zlabel{en-schneiden_waage}
\begin{center}
{\Large [ADJUSTING THE KNIFE EDGES OF A BALANCE.]\par}
\vspace{7mm}\hrule\vspace{2mm}
Göttingische gelehrte Anzeigen. 1837, 13 March.
\vspace{2mm}\hrule\vspace{5mm}
\end{center}
At the meeting of the Royal Society of Sciences on 28 January, Court Councillor \textsc{Gauss} was prompted by Professor \textsc{Weber}'s lecture, reported in issue 22 of this journal, to give a talk on a closely related subject. We give its main points here.

It concerns a new method of adjustment for meeting an essen\-tial requirement in finer beam balances, whose importance so far seems to have been insufficiently appreciated. Such balances have three prismatic knife edges. The one facing down at the centre of the beam rests on a hard horizontal bearing of stone or steel and serves as the axis of rotation as the beam moves. The other two, at the ends of the beam, face up. On each of them rests the support from which the corresponding pan hangs. The supports themselves are made of hardened steel, and their lower surfaces, which rest on the knife edges, are perfectly flat and highly polished.

An essential requirement is that these two outer knife edges be parallel to the central one. Indeed. since the balance is arrested before each exchange of weights in a pan, and the support is thereby lifted off the knife edge, one can never count on the support settling back on the knife edge in \textit{exactly} the same position after the arrest is released. This is harmless if the knife edge concerned is parallel to the central one, but it changes the moment if the knife edges diverge. Imperfect adjustment in this respect is a principal reason why repeated weighings sometimes show considerably greater discrepancies in the results than one
\SourceLeaf{518}would otherwise expect from the excellent workmanship and sensitivity of a balance.

The methods instrument makers have generally used so far to make the knife edges parallel cannot give all the precision one could wish for. Moreover, with fine balances as with astronomical instruments, the finest adjustment is the responsibility of the person who uses the balance. It cannot be demanded of the maker.

The procedure that Court Councillor \textsc{Gauss} has used with the greatest success for this adjustment rests on the following considerations.

As the beam oscillates, the outer knife edge being tested changes its position in space. If this edge is parallel to the (stationary) central one, it remains parallel to itself in all these positions. Things are different if the outer knife edge is out of parallel with the central one. To make the situation easier to picture, let us assume that the outer and central knife edges lie in the same plane, but that their directions diverge away from the observer. In this case, as the beam moves, the outer knife edge will move over a conical surface. Its far end will rise or fall relative to the nearer end as the lever arm on which it lies rises or falls. The same will hold for the support that remains in contact with the knife edge.

It is possible to tell which of these two cases occurs by attaching a plane mirror to the support. The best position for the mirror is with its plane nearly perpendicular to the knife edge, though there is no need to be too particular about this. In the first case the mirror remains parallel to itself as the beam moves. In the second it does not. In the first case, then, the image of an object placed a suitable distance in front of the mirror will remain stationary. In the second it will rise or fall with the lever arm in question, as one readily sees. The reverse would happen if the two knife edges converged away from the observer. The image would then fall when the beam arm rose, and vice versa.

With a very good mirror, even an
\SourceLeaf{519}extremely small shift of the image can be seen reliably and sharply through a telescope. Court Councillor \textsc{Gauss} used as the object a scale graduated in millimetres and set upright about 5 metres in front of the mirror. The telescope, which magnified 35 times, was placed at nearly the same distance. The image of one millimetre thus appeared about 20 seconds of arc across, and tenths of that can still be estimated. As long as the knife edge was short of perfect adjustment, the image of the scale moved up and down quite regularly at the crosshair of the telescope as the beam oscillated.

For readers trained in mathematics it is enough to point out that this method reveals both the direction of the divergence and, with sufficient precision, its magnitude. This information, together with the pitch of the threads of the adjustment screws, makes it possible to carry out the adjustment reliably.

For completeness, a couple of other points may be mentioned here.

When using a fairly large mirror (the one Court Councillor \textsc{Gauss} used was 75 millimetres high and was fastened to the support with a special fixture), the pans must be loaded with sufficiently heavy weights. Otherwise the support would tip sideways.

\Needspace{15\baselineskip}
It was assumed above that the outer knife edge under test lies in the same plane as the central one. Thus if the central edge has been set exactly horizontal and the beam is horizontal, the outer edge is horizontal as well, with at most a sideways divergence. In practice this assumption will generally hold only approximately. In that position the outer edge may be slightly inclined, or one end may be a little higher than the other. In the test described above, this is apparent when the image in the mirror also moves sideways as the beam arm rises, and to the opposite side as it falls. It should be noted, however, that if this error is present in a balance made by a skilled instrument maker, it will in any case be far too small to cause any appreciable error in the results of the weighings. This is why even the best balances have no means of adjustment to eliminate this component of the departure from parallelism.

\clearpage
\fancyhead[L]{}
\SourceLeaf{521}\pdfbookmark[0]{Physical Observations}{en-physikalische_beobachtungen}\hypertarget{en-physikalische_beobachtungen}{}\zlabel{en-physikalische_beobachtungen}
\thispagestyle{empty}
\begin{center}
\vspace*{44mm}
{\LARGE PHYSICAL\par}
\vspace{24mm}
{\LARGE OBSERVATIONS.\par}
\end{center}
\clearpage
%
\fancyhead[L]{\small MAGNETIC OBSERVATIONS.}
\SourceLeaf{523}\pdfbookmark[0]{Northern Lights on 7 January 1831}{en-nordlicht_1831_januar}\hypertarget{en-nordlicht_1831_januar}{}\zlabel{en-nordlicht_1831_januar}
\begin{center}
\hrule\vspace{2mm}
Göttingische gelehrte Anzeigen. 1831. February 28.
\vspace{2mm}\hrule\vspace{5mm}
\end{center}
Professor \textsc{Gerling} in Marburg has submitted a note to the Royal Society on his observation
\begin{center}\itshape of the northern lights seen on 7 January this year\end{center}
\noindent which broadly agrees with reports already received from other places, but also touches on a point that deserves particular attention and seems to have received too little notice so far. We therefore give an extract from it here.

The phenomenon had been seen in Marburg from as early as 6 o'clock. Mr \textsc{Gerling}, however, was informed of it only at 8 o'clock, and by then there was nothing unusual to be seen anywhere in the northern sky, down to the lowest point visible from the windows of his home. Around 9 o'clock, however, conspicuous red streaks appeared again in the northern sky, and Mr \textsc{Gerling} immediately went to the Schlossberg, which commands an unobstructed view, so that he could still see as much of the phenomenon as possible.

At first only red streaks and patches were visible in the sky, across a span of about 50—60 degrees between northeast and northwest. They extended discontinuously along the stated arc in azimuth and reached up to about 45 degrees in elevation on average. In the middle of that arc in azi\SourceLeaf{524}muth, around the meridian and across an estimated span of about 30—40 degrees in azimuth, black patches appeared in the otherwise clear sky. In appearance they resembled nothing but small black clouds. These patches gradually increased in number and finally merged to form the dark segment that, by all accounts, seems characteristic of the northern lights. At the same time the red patches mentioned first grew more intense and arranged themselves in rays pointing towards the black segment. White and yellowish rays then also appeared from it between the red rays. They may have reached an elevation of about 50 degrees without any strikingly sudden upward shooting.

‘So far, Mr \textsc{Gerling} continues, this observation seems to agree entirely with what others saw at the same time and on earlier occasions of northern lights. It would therefore scarcely be worth mentioning if I had not noticed something that, to my knowledge, has come up neither in connection with this display nor anywhere else, as far as I have been able to find. The stars of Cygnus across which the intense white and red rays passed, and the star $\alpha$ in Lyra, \textit{which lay deep within the black segment}, all remained just as visible and appeared just as bright, with no perceptible loss at all. On the puzzling question of what exactly the dark segment is, this fact seems to yield at least the negative conclusion that it is \textit{no ordinary cloud}, since such a cloud could not let starlight through.’

As early as the northern lights of 22 October 1804, \textsc{Wrede} remarked, without giving this reason, that the dark segment was \textit{wrongly} called a cloud. \textsc{Gilbert} defends the expression and adds that he noticed nothing in the dark segment that would have led him to think that what he saw there was anything other than a dark cloud. The opinion of \textsc{Mayer} in his handbook of physical astronomy, that the denser air at the horizon, laden with vapours, suffices to explain the dark segment, also seems hard to reconcile with the fact noted by Mr \textsc{Gerling}.

Mr \textsc{Gerling} adds that in the earlier hours, when the segment, which varied in extent, reached very high, a credi\SourceLeaf{525}ble witness had seen the star $\alpha$ in Lyra shining \textit{within the segment} as brightly as at any other time. Another, at a time when the dark segment had yet to reach that star, had seen \textit{other stars within the segment}.

Mr \textsc{Gerling} also attached an extract from his meteorological journal for 5—9 January. It shows nothing remarkable apart from a rise in the barometer of three quarters of an inch from the afternoon of 6 January to the evening of 7 January. On 7 January the wind was from the north.

The observations that Professor \textsc{Harding} made here in Göttingen of these northern lights agree in essentials with those reported from other places. It is worth mentioning, however, that while the phenomenon lasted the magnetic needle moved about three quarters of a degree northwards from its usual position and had returned to that position by the following morning.

\bigskip
%
\pdfbookmark[0]{Magnetic Observatory. 1834}{en-magnetisches_observatorium_1834}\hypertarget{en-magnetisches_observatorium_1834}{}\zlabel{en-magnetisches_observatorium_1834}
\begin{center}
\hrule\vspace{2mm}
Göttingische gelehrte Anzeigen. 1834. 9 August.
\vspace{2mm}\hrule\vspace{5mm}
\end{center}
Thanks to the favour of our government, we have a new institution devoted to an important branch of the natural sciences, an observatory built specifically
\begin{center}\itshape for magnetic observations and measurements\normalfont.\end{center}

Although construction was completed last autumn and the interior arrangements have been far enough along since the beginning of this year for daily observations to have been made since the early months, we have so far held back from reporting on it in these pages. We wanted to be able to include some results of the observations. We previously described in detail in these pages [Notice of \textit{Intensitas v.\,m.}] the magnetic instruments built on new principles and installed in the astronomical observatory here in 1832. The precision they can
\SourceLeaf{526}achieve is clear enough from what we said there. But to attain that precision \textit{in full}, the apparatus had to be built on a larger scale, and to obtain results entirely free from outside influences, a separate iron-free building was indispensable.

The magnetic observatory stands on an open site about a hundred paces west of the astronomical observatory. It is a precisely aligned oblong rectangle, 32 Paris feet long and 15 feet wide, with two projections on the longer sides. The western projection forms the entrance and also serves as an extension of the main hall for certain observations. The eastern projection is entirely separate from the main hall and provides a place for the astronomical observatory’s night watchman to stay. Throughout the building, without exception, everything for which iron is ordinarily used, including locks, door hinges, window fittings and nails, is made of copper. Every effort has been made to keep out draughts. The hall is a little over 10 feet high.

The magnetic apparatus is essentially the same as the instruments mentioned above, so we shall describe only the differences. The magnetic bar is made of cast steel from Uslar, which is excellently suited to magnetic experiments. Different bars are used in turn from time to time. They are all nearly the same size, namely 610 millimetres long, 37 wide and 10 thick. The weight is about four pounds. The mirror is 75 millimetres wide and 50 high. The bar hangs from the centre of the hall ceiling on an untwisted 200-strand silk thread 7 feet long. The torsion circle, however, is at the lower end of the thread instead of the upper end as before, and is joined to the cradle carrying the bar so that it can turn. As Court Councillor \textsc{Gauss} has already noted in his treatise (\textit{Intensitas vis magneticae terrestris}, Article 9), silk suspension threads have the great advantage over metal ones that their torsional force is very small. With the present suspension thread it is only one nine-hundredth of the horizontal directing force of the magnetic bar, whereas the torsional force of a metal thread with the same load-bearing capacity would be about ten times as great. Silk threads, on the other hand, especially when their load-bearing capacity is not much greater than the weight hanging from them, have the drawback that they lengthen considerably in the first weeks or when the load is substantially increased. Here this drawback is remedied by the ingenious ceiling-mounted suspension apparatus
\SourceLeaf{527}devised by Professor \textsc{Weber}. It lets the thread be wound up again as much as necessary without moving it from its place. The apparatus itself can just as easily be shifted along the ceiling when the change in magnetic declination makes this necessary over time. For the present, the theodolite stands on a very solidly built wooden tripod over its own stone foundation. From that position one of the town towers, whose azimuth has been determined with the utmost precision, can be seen through the north window. A fine vertical line on the opposite north wall is the only reference mark used to check that the theodolite has not shifted. The scale in ordinary use is 4 feet long and graduated in millimetres. For some observations it is replaced by one two metres long. One scale division corresponds to $21''3$. Until now the scale has been lit by large wax candles for night observations. In future \textsc{Argand} lamps will be used.

One of the main uses of the apparatus is to determine magnetic declination precisely and to measure how it varies at different hours of the day, in different months and in different years. Readings are recorded twice every day at fixed hours. The hours chosen were 8 in the morning and 1 in the afternoon. When the daily variations follow their regular course, the smallest and largest declinations coincide approximately with these times, at least in the early months of the year. For important reasons that cannot be set out here, recording the readings at exactly the same times on every occasion had to be given unconditional preference over waiting each time for the minimum and maximum. The records began on 1 January. At first, however, a weaker suspension thread was used. It gradually lengthened and had to be wound up frequently, causing appreciable changes in the torsion zero point that initially received too little attention. It was therefore thought better to exclude the first two and a half months. The mean values obtained since then for the westward declination of the magnetic needle were as follows.
\SourceLeaf{528}
\begin{center}
\begin{tabular}{l|rrr|rrr}
 & \multicolumn{3}{c|}{8 a.m.} & \multicolumn{3}{c}{1 p.m.}\\\hline
March, second half & $18^0$ & $38'$ & $16''0$ & $18^0$ & $46'$ & $40''4$\\
April & & $36$ & $6.9$ & & $47$ & $3.8$\\
May & & $36$ & $28.2$ & & $47$ & $15.4$\\
June & & $37$ & $40.7$ & & $47$ & $59.5$\\
July & & $37$ & $57.5$ & & $48$ & $19.0$
\end{tabular}
\end{center}

On certain fixed days of the year, changes in declination are also observed without interruption for 44 hours at short intervals. The days chosen are the same ones that Mr von \textsc{Humboldt} fixed several years ago and on which similar readings are already being recorded by arrangement in many places, some very far away, with \textsc{Gambey} instruments. So far the observations have been made here three times, on 20 and 21 March, 4 and 5 May, and 21 and 22 June. In addition to Court Councillor \textsc{Gauss}, the participants were Professors \textsc{Weber} and \textsc{Ulrich}, Dr \textsc{Weber}, Dr \textsc{Goldschmidt}, Dr \textsc{Listing}, and Messrs \textsc{Sartorius}, \textsc{Deahna} and \textsc{Wilh.\ Gauss}. These observations have two aims. The first is to learn ever more fully about the regular course of the variations. The second is to investigate, by comparing simultaneous observations at different places, the nature of the extraordinary anomalies that so often interrupt that course and can sometimes be remarkably large, especially during displays of the northern lights. Here readings were recorded from 20-minute mark to 20-minute mark in March, and sometimes at half those intervals, from 10-minute mark to 10-minute mark in May, and sometimes twice as frequently, and from 5-minute mark to 5-minute mark throughout June. A couple of strikingly large anomalies were seen here on the night of 20 to 21 March. Very considerable and numerous ones were seen on the nights of 4 and 5 May. Some were distinctly noticeable on 21 June, although they were not large, while the course was exceedingly regular throughout 22 June. As for the corresponding observations that, as already mentioned, were prompted by Mr von \textsc{Humboldt}, the only ones we have heard of so far are those made in Berlin on 20 and 21 March. They were recorded only once an hour and could therefore yield no particular results, although they did show a trace of the anomalies observed and followed in Göttingen. Mr \textsc{Sartorius}, on the other hand, used a smaller instrument built on the same principles as the one
\SourceLeaf{529}here to make very complete corresponding observations on 4 and 5 May at an estate in Bavaria, a few Meilen south of Meiningen. These show a truly remarkable agreement with the large anomalies observed here, in their timing, magnitude and changes. In the graphs one would almost take one for a copy of the other, with all the bizarre shapes formed by the anomalies. The result on 21 and 22 June was just as fine. Corresponding observations were made in Berlin for the first time with an instrument like ours, though smaller, by Professor \textsc{Encke} with the help of Messrs \textsc{Poggendorff}, \textsc{Mädler} and \textsc{Wolfers}. There too the only anomalies were the ones observed here, reproduced almost exactly. The observations Mr \textsc{Sartorius} made on that occasion at Frankfurt am Main showed just the same thing. These results can already be regarded as a fine outcome of the coordinated observations. They show with the greatest clarity that the smaller and larger anomalies of the magnetic needle, which sometimes change within fairly short intervals, must have powerful causes whose effects reach far beyond any one locality. This had been noted before for very large irregularities associated with the northern lights. As participation in these coordinated observations continues to spread in future, using instruments as convenient as they are precise, for which the prospects are already excellent, we are sure to gain a much fuller understanding of these most remarkable and puzzling phenomena.

Observations of this kind are also frequently made here outside the fixed times, and quite striking anomalies have occasionally turned up. For example, on 14 January in the evening between 8 and 9 o’clock, the declination decreased by 13 minutes of arc within a single quarter of an hour with the greatest regularity, and then gradually returned to its previous position. Such observations can yield no further results, however, since corresponding observations can very rarely be expected without prior arrangement.

From time to time the absolute intensity of the Earth’s magnetism will also be determined again at the magnetic observatory here. Since various arrangements first had to be made to carry out this operation with the utmost precision, the first determination could only be made
\SourceLeaf{530}in July. Three determinations with different bars gave
\begin{center}
\begin{tabular}{rllllllr}
17 July & . & . & . & . & . & & $1.7743$\\
20. \enspace „ & . & . & . & . & . & & $1.7740$\\
21. \enspace „ & . & . & . & . & . & & $1.7761$
\end{tabular}
\end{center}
as the value of the horizontal force. The units used are the second of time, the millimetre and the milligram, just as in the earlier determinations with smaller bars. One will note with pleasure how little those results differ from the present ones.

As with the earlier apparatus installed in the astronomical observatory, provision has now been made for electromagnetic experiments and measurements with the present apparatus in the magnetic observatory. The suspended magnetic bar is surrounded by a multiplier coil of 200 turns, designed to allow the use of wire without a covering. The wire is 1100 feet long. By means of a very simply built commutator the observer can reverse the direction of the galvanic current or cut it off altogether at any moment without taking their eye from the telescope.

Here we must mention an impressive installation, so far unique of its kind, closely connected with the arrangements described. We owe it to our Professor \textsc{Weber}. Last year he had already run a double wire connection from the physics cabinet over the houses in town to the astronomical observatory. It has now been extended from there to the magnetic observatory. This makes a large galvanic circuit in which the galvanic current has to travel through nearly nine thousand feet of wire, counting the multiplier coils at both ends. The wire in the circuit is mostly copper wire sold as No. 3, of which one metre weighs eight grams. The wire in the multiplier coil in the magnetic observatory is silver-plated copper wire No. 14, of which there are 2,6 metres to a gram. The installation is well suited to providing opportunities for a great many of the most interesting experiments. One cannot help admiring how putting in a single pair of plates at the far end
\SourceLeaf{531}sets the magnetic bar in motion at once, with a deflection that rises to well over a thousand scale divisions. Even more striking, at least at first, is that a very small pair of plates, for instance a single inch in diameter, using only well water or even distilled water, produces an effect not much smaller than that of a very large pair of plates with strong acid. Yet on closer consideration this is entirely as it should be and only confirms anew the beautiful theory first proposed by \textsc{Ohm}. Increasing the number of pairs of plates, by contrast, increases the effect, and almost in proportion to their number. The ease and certainty with which the commutator controls the direction of the current and the resulting motion of the needle had already prompted trials last year of its use for telegraphic signalling. These were entirely successful even with whole words and short phrases. There is no doubt that it would be possible to establish a direct telegraphic connection in a similar way between two places a considerable number of Meilen apart. But this is naturally no place to develop ideas on the subject any further.

\bigskip
%
\pdfbookmark[0]{Observations of Magnetic Variation. 1834}{en-variation_1834_october}\hypertarget{en-variation_1834_october}{}\zlabel{en-variation_1834_october}
\begin{center}\itshape
Observations of Magnetic Variation in Göttingen and Leipzig\\
on 1 and 2 October 1834.
\end{center}
\begin{center}
\hrule\vspace{2mm}
\textsc{Poggendorff}. Annalen der Physik und Chemie. 1834. Vol.\ 33.
\vspace{2mm}\hrule\vspace{5mm}
\end{center}
The observations of magnetic variation on the agreed days that I mentioned in my article on the magnetic observatory here have since been made here on two more occasions, on 6 and 7 August and on 23 and 24 September. Some quite strong and remarkable anomalies occurred during the first session. It is all the more regrettable that chance circumstances prevented corresponding observations elsewhere. The September observations, on the other hand, were also made in full
\SourceLeaf{532}in Leipzig and Berlin and almost in full in Braunschweig. Half of them were made in Copenhagen as well, where observations were mistakenly made on 24 and 25 September instead of 23 and 24 September. Publishing these observations in full would be of less interest, however, since the course of variation on those two days was very regular, although several very small anomalies in the first 24 hours showed an admirable agreement at all four sites. It remains remarkable, however, that according to a newspaper report, a very strong display of the northern lights was seen in Glasgow on the evening of 23 September. One can therefore say with certainty that any effect it had on the magnetic needle did not reach as far as northern Germany.

Professor \textsc{Weber}’s presence in Leipzig meanwhile prompted us to set a few extra hours for simultaneous observations in Göttingen and Leipzig. On 1 and 2 October the times chosen were $7\tfrac12$ to $8\tfrac12$ in the morning, $12\tfrac12$ to $1\tfrac12$ at midday, and 8 to 10 in the evening. Apart from a few minor omissions, both places followed this schedule. My son, \textsc{Wilhelm Gauss}, observed at the magnetic observatory here, and Professor \textsc{Weber}, Professor \textsc{Möbius} and Dr \textsc{Thieme} observed in Leipzig. — — — One will note with pleasure the close agreement in the large movements on the evening of 1 October and in almost all the small ones. This shows unmistakably that they arise from forces that act over great distances, although they remain very puzzling at present. In Leipzig the anomalies were generally a little smaller than in Göttingen. The seat of the forces at work will therefore have been nearer Göttingen. I will only add that during part of those hours I myself made observations with a second instrument installed in the astronomical observatory here. I intend to describe the instrument more fully soon. These observations showed an almost perfect parallelism with those of the magnetic observatory here, in larger and smaller movements alike. A similar result was obtained on 23 and 24 September, as well as in many other trials. On several occasions the clocks at the two sites have thus been compared to within a small fraction of a minute of time by means of the magnetic phenomena alone. The same can be done using
\SourceLeaf{533}the larger movements on 1 and 2 October between Göttingen and Leipzig, where at both places the clocks differed by only a few seconds from local mean time.

These experiences now make even the small fluctuations of the magnetic needle that change over very short intervals of the greatest interest. One must hope that they too will be followed closely by observations at many places far apart. It will therefore be essential to make all observations at quite short intervals. Up to now we have observed from 5-minute mark to 5-minute mark. Yet even this interval is almost too long, and in future we intend always to determine the position of the magnetic needle from 3-minute mark to 3-minute mark on the agreed days. I should mention here that we used the procedure explained by the editor of these Annals (Vol.\ XXXII, pp.\ 569 to 572) only at first, and have long since replaced it with a slightly modified one. To obtain the position of the magnetic needle at a particular instant, we observe it at six different instants, always separated by the duration of one swing, so that the desired instant falls in the middle. In place of the exact duration of a swing we choose the nearest whole number of seconds, or more precisely of clock beats, for example $20''$ in place of $20''4$ at the magnetic observatory. The observations on 2 October for $8^{\mathrm h}\,15'$ in the evening therefore ran as follows.
\begin{center}
\begin{tabular}{rrr|r}
$8^{\mathrm h}$ & $14'$ & $10''$ & $672.6$\\
 & & $30$ & $672.3$\\
 & & $50$ & $671.3$\\
 & $15$ & $10$ & $671.8$\\
 & & $30$ & $669.9$\\
 & & $50$ & $670.8$
\end{tabular}
\end{center}
\Needspace{13\baselineskip}
This gives five means, which actually correspond to the times given alongside them.
\begin{center}
\begin{tabular}{rrr|r}
$8^{\mathrm h}$ & $14'$ & $20''$ & $672.45$\\
 & & $40$ & $671.80$\\
 & $15$ & $0$ & $671.55$\\
 & & $20$ & $670.85$\\
 & & $40$ & $670.35$
\end{tabular}\\[2mm]
\begin{tabular}{lrr}
and from them the mean for & $8^{\mathrm h}\,15'$ & $671.40$
\end{tabular}
\end{center}

\SourceLeaf{534}I deliberately chose this example, in which the needle showed rapid changes. Which stand out this clearly even from 20-second mark to 20-second mark. We have plenty of cases where a similar result occurs even at intervals half as long. I must reserve for another occasion the explanation of certain variations on this method of observation, which we often use, and the justification of the way of taking the mean, which was chosen after careful consideration. But I must mention, since the editor of these Annals did not explicitly say so in the passage cited above, that an essential condition for all these methods of observation to be admissible is that the needle first be brought as nearly to rest as possible, so that its swings amount to only a few scale divisions. Here at the magnetic observatory, it is rarely necessary to settle the needle in this way, or at least to do so again in the course of an observation. But anyone observing in a less favourable place must be sure to do so in the interval, as often as necessary, by the known means.

Shorter intervals now appear necessary, making the observations much more laborious than before, when a record was required only from hour to hour. There have therefore been several calls for somewhat fewer and shorter observation sessions in future. — — —

Göttingen, 5 November 1834.

%
\expandafter\def\csname HistoricalNoteText536\endcsname{This has recently been replaced by a steel wire.}

%
\begin{samepage}
\bigskip
\pdfbookmark[0]{Magnetic Observations. 1835}{en-magnetische_beobachtungen_1835}\hypertarget{en-magnetische_beobachtungen_1835}{}\zlabel{en-magnetische_beobachtungen_1835}
\begin{center}
\hrule\vspace{2mm}
Göttingische gelehrte Anzeigen. 7 March 1835.
\vspace{2mm}\hrule\vspace{5mm}
\end{center}
At the meeting of the Royal Society on 14 February, Court Councillor \textsc{Gauss} reported on the observations made at the magnetic observatory and on related observations made elsewhere. We give an extract from that report here, which may be taken as
\begin{center}\itshape a continuation of the notice given on 9 August 1834.\end{center}
\end{samepage}

\Needspace{13\baselineskip}
\SourceLeaf{535}The twice-daily records of the position of the needle have continued without interruption and now cover nearly a full year. The monthly means since July of last year were:
\begin{center}
\begin{tabular}{rl|rrr|rrr}
 & & \multicolumn{3}{c|}{8 a.m.} & \multicolumn{3}{c}{1 p.m.}\\\hline
1834 & August & $18^0$ & $38'$ & $48''1$ & $18^0$ & $49'$ & $11''0$\\
 & September & & $36$ & $58.4$ & & $46$ & $32.3$\\
 & October & & $37$ & $18.4$ & & $44$ & $47.2$\\
 & November & & $37$ & $38.4$ & & $43$ & $4.3$\\
 & December & & $37$ & $54.8$ & & $41$ & $32.7$\\
1835 & January & & $37$ & $51.5$ & & $42$ & $14.4$
\end{tabular}
\end{center}

The observations agreed upon for specified days at short, uninterrupted intervals have been carried out on four principal occasions since the last notice, apart from a few special additional occasions. In recent months, some changes to the arrangements for these observations have been made and announced elsewhere. Participation has already spread and will soon spread further. Some very remarkable results have already come from these observations, similar to those mentioned in the earlier report. A graph showing the agreement among the observations of 1 and 2 October and of 29 and 30 November in Göttingen, Leipzig and Berlin will appear shortly in \textsc{Poggendorff}'s Annalen der Physik. Even more remarkable, however, is the agreement between the observations of 5 and 6 November in Copenhagen and Milan in all the numerous and strikingly large fluctuations. A drawing of these will also be given elsewhere. Here we enter a world of mysterious forces of nature, whose wonderfully changing play reveals itself in the same way, at the same instant and down to the smallest nuances, across half the breadth of Europe. This baseline still seems far too short to measure the range of their action.

The facilities here for magnetic observations have meanwhile been substantially extended in several ways. In some observations, when great precision is required, it is essential to use a second apparatus at some distance from the main one, so that hourly changes in the magnetic force can be taken into account. For this purpose, a large magnetic bar has hung in the astronomical observatory since August of last year, after the instruments used in 1832 \SourceLeaf{536}were handed over to the physics cabinet. Its other fittings are very much like those of the bar in the magnetic observatory. The magnetic bar in the astronomical observatory is likewise made of Uslar cast steel. It is 4 feet long, nearly three inches wide and over half an inch thick, and weighs 25 pounds. It hangs from a 16-foot silk thread of a thousand strands\HistoricalNote{536}, fixed above the ceiling of the room and passing freely through a small opening made in the ceiling. The immediate reason for choosing so heavy a bar was to make it immune to drafts. These cannot always be kept entirely out of this room and have often interfered with the smaller apparatus, despite the box enclosing and protecting it. The result met \textit{this} expectation and far exceeded the others as regards the accuracy of all observations that can be made with it. Of course, the iron present in many parts of the astronomical observatory rules out absolute observations of declination and intensity with this instrument.

The greatest swing the box enclosing the bar allows is about 27 degrees. The greatest that can still be measured directly on the scale is 9 to 10 degrees, because with larger swings the telescope’s line of sight no longer meets the mirror, which is nearly four inches wide. Once the bar is set oscillating, the oscillations decrease in geometric progression so slowly that it often takes 10 hours or more for them to fall to half their size. Sometimes this happens much sooner, as we will discuss specifically below. The bar now suspended is the strongest of a larger number made for the physics cabinet. One oscillation takes a little over 42 seconds. This duration undergoes some very small changes owing to temperature and the variability of the Earth’s magnetism (and the strength of the bar itself may perhaps also change in time, although no change has yet been perceptible at all). A few oscillations suffice to determine the duration so precisely that one can leave the bar for 8 hours or more and afterwards be certain how many oscillations it has completed in the interval.

\Needspace{18\baselineskip}
\SourceLeaf{537}The electrodynamic experiments that can be made with this apparatus are just as interesting as the purely magnetic observations. For this purpose the bar is surrounded by a multiplier coil like that of the bar in the magnetic observatory, except that this coil is larger and has 2700 feet of wire in 270 turns. This multiplier coil has been connected to the large wire circuit mentioned in the earlier report, which connects the astronomical observatory, the magnetic observatory and the physics cabinet. In this circuit the galvanic current has to pass through a total wire length of 11000 feet, or nearly half a geographical mile, and then acts on three magnetic instruments at once, namely
\begin{list}{}{\setlength{\leftmargin}{2em}\setlength{\labelwidth}{2em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}}
\item[I.] the 25-pound bar in the astronomical observatory,
\item[II.] the 4-pound bar in the magnetic observatory\newline (multiplier coil of 200 turns)
\item[III.] the one-pound bar in the physics cabinet\newline (multiplier coil of 160 turns).
\end{list}
\noindent Individual parts of the circuit can easily be cut out at will in many different combinations.

Of the numerous experiments already made with these instruments, we give only a few here.

When a galvanic current is connected to the circuit, the magnetic bars in the three instruments begin to move so promptly that the start of their motion can be observed to within a small fraction of a second of time. Comparing the clocks at the three instruments gives results in such perfect agreement, whether the current is generated at one end, the other end or in the middle, that it fully confirms that the time the current takes to travel half a mile is too short to measure. Such a result might of course already have been anticipated from the interesting experiments of \textsc{Wheatstone}, recently published in the \textit{Philosophical Transactions} for 1834, according to which the electric current in metal seems to travel faster than light in space. Even so, those experiments did not warrant an unqualified inference about the behaviour of a \textit{galvanic} current and its effect on the magnetic needle.

The intensity of a galvanic current is measured or determined by the deflection of the magnetic needle, and thus in the first instance by scale divisions, though
\SourceLeaf{538}obviously in different units in the three instruments, depending on the dimensions of the multiplier coils and the value of the scale divisions in seconds of arc. Numerous experiments now show that the deflections produced in the three instruments by the same current at the same instant always stand in an exactly constant ratio, whether the current is generated at one end, at the other end or in the middle. This gives the important result that the current has the same intensity throughout its length, or at least loses none that can be detected. In future, particular attention will be paid to whether this result continues to hold under special circumstances, especially during heavy rain.

At all three instruments, commutators (gyrotropes) are connected to the circuit, making it easy to reverse the direction of the current. Court Councillor \textsc{Gauss} gave the commutator in the astronomical observatory a special design, so that a single press of the finger reverses the current quite instantaneously. Repeating this reversal at intervals always equal to the duration of one oscillation of one of the bars makes the oscillations of that bar grow larger and larger. This was used in an experiment that produces a striking mechanical effect. Professor \textsc{Weber} had a light release mechanism for an alarm clock or a pendulum clock fitted beside the magnetic bar in the physics cabinet. Each time, the current sent from the astronomical observatory operates the release perfectly after a couple of oscillations. It is obvious that the 25-pound bar could produce a much stronger mechanical effect.

These instruments are especially valuable in investigating the mathematical laws that govern the production and action of the magneto-electric induction discovered by \textsc{Faraday}, and in reducing it to absolute measures. Court Councillor \textsc{Gauss} will publish the results of his investigations on this subject elsewhere in due course. Of the devices used, we mention only one here, with which this induction can be produced in a way that is both simple and precisely measurable. A covered wire is wound around a wooden spool in 1050 turns, with its ends connected to the circuit through the commutator\SourceLeaf{539}. This spool can be slipped over the free half of a strong magnetic bar. Each time this is done, a galvanic current passes through the circuit, either strong and brief or weaker and longer-lasting, according as the operation is performed more quickly or more slowly, so that the total effect of sliding the spool on once is independent of the speed of the operation. The current itself always lasts only as long as the spool is moving. Pulling the spool off produces a current in the opposite direction, as does slipping it on with the opposite end first. If the movement is very quick, the effect of the current on the magnetic needle in one of the multiplier coils connected to the circuit can be treated as an instantaneous impulse of a definite strength. Pulling the spool off and putting it back on the other way round thus gives the magnetic needle two impulses in the same direction. Pulling it off again and then slipping it back on the other way round would give two impulses equal to each other and opposite to the preceding ones. If the commutator is reversed in between, however, the latter two effects are also in the same direction as the first two. One complete cycle of this kind (pulling the spool off, putting it back on the other way round and reversing the commutator) can easily be done in two seconds. During one oscillation of the large magnetic bar one can therefore, if desired, easily complete 21 cycles at a steady pace and set the bar moving so strongly that the whole scale passes out of the telescope’s field of view. This brief indication will suffice to show how the strength of the galvanic current produced by this kind of induction can be measured precisely. Its strength also depends, however, on the resistance offered by the circuit itself, and increases more or less as more or fewer sections of the circuit are cut out. In this way the ratios of the resistances in the individual parts of the circuit and in the multiplier coils have been determined with great precision. A wide variety of combinations have also given the fullest confirmation of the beautiful law stated by \textsc{Ohm}, which governs the intensity of a current when it divides. Nearly the same results have also been found with hydrogalvanic currents. These are less suited to such determinations because their strength varies, and in any event this still calls for special precautions in the experiments. It may be of some interest to note
\SourceLeaf{540}that the total resistance of the double wire connection carried through the air between the astronomical observatory and the physics cabinet, in a wire length of more than 6000 feet, is only about half the resistance the current encounters in the multiplier coil of the magnetic observatory alone (wire length 1100 feet), or only one sixth of the resistance in the whole circuit. The difference in wire thickness readily accounts for this, and all experiments confirm that for wires of the same metal the resistance is always directly proportional to the length and inversely proportional to the \textit{area} of the cross-section.

We mentioned above that the decrease in the arc of oscillation of the large needle was very unequal at different times. Similar differences had already appeared in 1832 with the small instruments, and later with the needle in the magnetic observatory. These differences always remain within far narrower limits, however, than in the case of the bar in the astronomical observatory. There the decrease in the arc from one oscillation to the next varied between $\frac{1}{5000}$ and $\frac{1}{50}$ in different series of experiments. This remarkable phenomenon drew the particular attention of Court Councillor \textsc{Gauss}. It seems to result from the concurrence of \textit{several} causes, some of which remain puzzling even now. In the meantime, Court Councillor \textsc{Gauss} has managed to identify the cause with by far the strongest influence. He observed that the arc of oscillation always decreased much faster when the circuit was closed than when it was open. It was then easy to recognise the cause of the rapid decrease as the reaction of a galvanic current produced in the circuit by induction through the oscillation of the needle itself. The current has the opposite direction in the next return swing and always acts to reduce the arc of oscillation. The explanation was fully confirmed. The arc decreased most slowly with the circuit open, more rapidly with the circuit closed but complete, still more rapidly when individual sections of the circuit were cut out, and most rapidly of all (so that the arc of oscillation fell to half in half an hour) when the circuit was closed immediately beyond the large bar’s multiplier coil. Indeed, these differences followed exactly the size of the part of the circuit left in operation.

\SourceLeaf{541}Once this explanation had been found, it was easy to foresee the outcome of some experiments that may well rank among the most striking in electromagnetism, and even to calculate the quantitative relations of the phenomena in advance. Repeated experiments confirmed them fully every time. They are as follows.

If the magnetic bar in the astronomical observatory (I) is set oscillating, with swings about as large as the box permits, these oscillations have no effect at all on the needles in the magnetic observatory (II) or in the physics cabinet (III). They \textit{remain} at rest if they were previously at rest, provided the circuit is open or at least the multiplier coils surrounding these latter needles are cut out of it. But the moment the circuit is closed, or, for example, the multiplier coil of II is brought into the closed circuit, needle II immediately begins to oscillate along with I. If needle II was already oscillating, its oscillations take on the distinctive character of \textit{mixed} oscillations. One depends on the initial state and has the same period as this needle’s oscillations under the influence of the Earth’s magnetism alone ($20''$), while the other follows a period of $42''$ (like the large needle I), and its size is proportional to the arc of oscillation of I (about $\frac{1}{200}$ when the circuit is cut off beyond the multiplier coil of II). This agrees completely with the results of theory. So does the circumstance, always confirmed exactly, that the oscillations of I and the induced oscillations of II, although they have periods of equal duration, do not begin together, but invariably differ in this respect by half an oscillation time ($21''$), and in the direction predicted by theory under the given circumstances. What has been said here by way of example about needle II occurs in a very similar way with needle III, whose natural oscillation time is $14''$, and which under the action of induction follows compound oscillations with periods of $14''$ and $42''$.

According to theory, the result must be quite different when a second needle with a multiplier coil is in the circuit in which the large bar oscillates, and the natural oscillation time of the second needle is exactly the same as that of the large magnetic bar. This second needle, which is quite still
\SourceLeaf{542}while the circuit is open, likewise begins to oscillate along with the bar the instant the circuit is closed. Its oscillations, of the same duration as the natural ones, increase steadily in size until (only after a very long time) they reach a maximum at which the resistance of the air balances the increase due to the force of induction. To carry out this remarkable experiment in practice (since it was impracticable at the time to suspend a large bar for lack of a second multiplier coil to suit it), the one-pound bar in the physics cabinet was made astatic in the usual way by coupling it with a similar, slightly less strongly magnetised bar. More precisely, it was made into a double needle whose natural oscillation time was brought to exactly $42''3$. The experiment succeeded perfectly with this arrangement. The bar oscillating in the astronomical observatory transmitted its oscillations to the double needle in the physics cabinet the moment the circuit was closed, as if by a wonderful sympathy, so that each successive oscillation was about 50 scale divisions or half a degree larger than the preceding one. Soon the entire image of the scale passed out of the field. Yet the increasing speed at which it passed through the field of view still made it possible to see the increase in the arc of oscillation. This wonderful play of sympathetic motion was observed for over an hour.

\Needspace{8\baselineskip}
It scarcely needs to be said that the four-pound bar in the magnetic observatory also induces a current in the closed circuit. Its existence is unmistakable from the rapid decrease in the arc of oscillation. It must therefore also act on the other two bars in a way similar to the effects shown by the first experiment. Calculation shows, however, and experience confirms, that these effects are too small to be perceptible. The weakest of the three bars would therefore be still less able to produce perceptible effects of this kind.

\clearpage
%
\expandafter\def\csname HistoricalNoteText544\endcsname{In volume 9 of the Astronomische Nachrichten, this distinguished naturalist has also given us a general map of the \textit{total} intensity. Much as we must acknowledge this fine work with gratitude, I cannot refrain from remarking that a general map of the \textit{horizontal} intensity would be far more useful in \textit{many} respects, especially together with a reliable general map of declination, in laying a thorough foundation for a general theory. For \textit{this} purpose, specifying the magnetic force by giving the total intensity, inclination and declination (which are generally regarded as the simplest choice of elements) is precisely the least useful way to determine it. I must reserve a fuller development of this claim, which may seem paradoxical to some, for another place. I can only hope that this naturalist will soon give us what is needed from the abundance of treasures he has collected.}

%
\SourceLeaf{543}
\pdfbookmark[0]{Magnetic Needle in Copenhagen and Milan. 1834}{en-copenhagen_mailand_1834}\hypertarget{en-copenhagen_mailand_1834}{}\zlabel{en-copenhagen_mailand_1834}
\begin{center}\itshape
Observations of Variations of the Magnetic Needle in Copenhagen and Milan\\
on 5 and 6 November 1834.
\end{center}
\begin{center}
\hrule\vspace{2mm}
\textsc{Schumacher}. Astronomische Nachrichten No.\ 276. 21 March 1835.
\vspace{2mm}\hrule\vspace{5mm}
\end{center}
Since the completion of the magnetic observatory here, variations in magnetic declination have been observed regularly, among other things, at short intervals without interruption on certain days fixed in advance. Initially the dates chosen were the same as those that Mr \textsc{von Humboldt} had arranged several years earlier. Since last spring, quite a number of astronomers and physicists have acquired instruments similar to ours, which I have described in sufficient detail elsewhere, and are taking part in the agreed observations. The very first simultaneous observations obtained in this way, on 4 and 5 May in Göttingen and Waltershausen (an estate near Schweinfurt, where Mr \textsc{Sartorius} observed with a small instrument otherwise very like ours), showed a striking degree of agreement in the way the variations repeatedly jumped back and forth, in the smaller movements as well as the larger ones. Similar results have often been obtained since then at later sessions in which Leipzig, Berlin, Braunschweig and Copenhagen took part. Some examples have been published as graphs in \textsc{Poggendorff}'s Annalen.

As participation in these agreed observations continues to spread, we can naturally expect increasingly interesting and fruitful results. I therefore repeat the announcement already made elsewhere. Since it has become so clear that observations must be made at \textit{very} short intervals, we have found it necessary to change the schedule. We have reduced the number of sessions from 8 to 6 per year and their duration from 44 to 24 hours. The current arrangement is the last Saturday of every odd-numbered month, from noon at Göttingen to noon the following day. Two additional sessions accompany each of these principal sessions, on
\SourceLeaf{544}the following Tuesday and Wednesday evenings from 8 to 10 o'clock. A more detailed account, including the method of observation, can be found in \textsc{Poggendorff}'s Annalen, vol.\ 33. [p.\ 528 of this volume.]

The most remarkable result obtained so far comes from the simultaneous observations at Copenhagen and Milan on 5 and 6 November of this year. This was a session under the earlier arrangement, and the observers at those places had yet to receive notice of the change. In Copenhagen, where a magnetic observatory very like ours has now been established under the direction of State Councillor \textsc{Oersted}, a needle of the same strength as ours was used (weighing four pounds). In Milan, Mr \textsc{Sartorius} and Dr \textsc{Listing} observed at the local astronomical observatory with the smaller needle mentioned above, assisted by Mr \textsc{Kreil}, a pupil at the observatory. I admit that even after the many earlier experiences of a similar kind, I was surprised at the degree of agreement between two places more than 150 miles apart. The accompanying graph speaks for itself. I add only a few explanations and remarks.

At first I did not know the value of the scale divisions in Copenhagen, so I drew the graph to a scale that made the anomalies appear about equally large. I achieved this by making the side of each square in the grid correspond to nine scale divisions for the Copenhagen observations and three for the Milan observations. In fact one scale division in Copenhagen amounts to $21''576$ and one in Milan to $29''341$. Measured as angles, the movements in Copenhagen were therefore about $2{,}2$ times as large as those in Milan. To infer the ratio of the forces at work, one must bear in mind that these phenomena are to be regarded only as disturbances of the horizontal force of the Earth's magnetism at the two places. The same disturbing force must produce greater changes where the horizontal force is smaller than where it is greater. From \textsc{Hansteen}'s fine map in volume 7 of the Astronomische Nachrichten\HistoricalNote{544}, I estimated the ratio of the horizontal force of the Earth's magnetism in Copenhagen and Milan as
\SourceLeaf{545}1 to $1{,}23$. On that basis, the ratio of the disturbing forces that produced the most considerable anomalies at Copenhagen and Milan on those days could be estimated at about $1{,}8$ to 1. How much better we will be able to judge such puzzling forces of nature when we have similar simultaneous observations at many places far apart.

Alongside the surprisingly close agreement in the course of the anomalies, we certainly notice differences as well. Yet what seems surprising is how small those differences are in comparison. We still know nothing of the causes of these phenomena. In view of their varied interplay, it seems unnatural to suppose that all the causes acted from a single point. Some may have been situated here and others there, and during the 44 hours forces from quite different regions may well have come into play in quite a different ratio at the two places. The curve for Milan generally looks much more jagged than the one for Copenhagen. This is readily explained by the fact that observations were made every 5 minutes at the former place and every 10 minutes at the latter. At the longer intervals some of the smaller and more rapidly changing anomalies must therefore have gone unnoticed.

These investigations hardly need anything to make them more interesting, but I believe I must point out one circumstance of particular concern to astronomers. We do not yet know whether the forces acting in these movements take a measurable time to propagate over great distances. This interesting question will doubtless be answered in
\SourceLeaf{546}the future. If the time is too small to measure, observations of such rapid rising and falling movements can serve to determine longitudes. Under favourable circumstances these determinations may hold their own even against the more precise determinations of longitude. From movements observed in Göttingen and Leipzig I have already several times been able, on that assumption, to deduce the difference in longitude correctly to within half a minute of time. Sometimes, however, the movements are so rapid that time can be determined with much greater precision. The strongest movements I have encountered so far occurred on 7 February of this year, when the needle was extremely restless all day. I observed movements of 17 scale divisions or 6 minutes of arc in one minute of time. They continued steadily for several minutes, then gradually slowed and afterwards went in the opposite direction. If such phenomena were followed carefully at two places with good instruments (giving an accuracy of a few seconds of arc even in individual observations), they could give the difference in longitude to within one second of time, provided the forces act in a time too small to measure. In any event, to clarify the matter it will clearly be important for all observers who have the means to make sure that their time determinations are always accurate.

Finally, I note that on 2 November the observers in Milan used a \textsc{Lenoir} inclinometer to find the local inclination $=63^0\,55'\,26''$.

%
\Needspace{31\baselineskip}\vspace{6mm}
\pdfbookmark[1]{Letter from Gauss to Schumacher. 1836}{en-letter546}
\begin{center}
{\large\itshape Letter from Gauss to Schumacher.\par}
\vspace{5mm}\hrule\vspace{2mm}
{\small \textsc{Schumacher}. Astronomische Nachrichten No.\ 310. 11 June 1836.\par}
\vspace{2mm}\hrule\vspace{5mm}
\end{center}
\begin{flushright}Göttingen. 23 April 1836.\end{flushright}
The magnetic needle made extraordinary movements this morning, greater even than those on 7 February 1835. This prompted me to take a few sets of readings at the astronomical observatory while Dr \textsc{Goldschmidt} recorded them at the magnetic \SourceLeaf{547}observatory. The uniform course of the movement was confirmed so beautifully here that I ventured to deduce the difference between the two clock readings from it.

\Needspace{9\baselineskip}
\begin{center}\small
\begin{tabular}{@{}p{0.82\linewidth}r@{}}
From a rapid rise, Campa was found to be ahead of Shelton by & $4'\,41''1$\\
From a fall a few minutes later & $4\quad42.4$\\\cline{2-2}
\multicolumn{1}{r}{Mean} & $4'\,41''7$
\end{tabular}
\end{center}
A direct comparison of the clocks gave
\begin{center}\small
\begin{tabular}{@{}lll@{}}
1) by a signal at the window & . . . . . . . . . . & $4'\,41''5$\\
2) by an induction pulse & . . . . . . . . . . & $4\quad41.5$
\end{tabular}
\end{center}
A splendid confirmation, then, of what I said in Astronomische Nachrichten No.\ 276 [p.\ 539 of this volume].

\clearpage
%
\expandafter\def\csname HistoricalNoteText550\endcsname{At times (though extremely rarely) we have indeed encountered exceptions, in which traces of acceleration or retardation of the change could unmistakably be detected even in intervals this short. This subject will be dealt with at length in the future,}
\expandafter\def\csname HistoricalNoteText559\endcsname{A few further remarks may be made here about this arrangement. A reference mark for the check just mentioned must be regarded as indispensable to the reliability of the observations, so due provision must be made for it when a new building is erected. Before our magnetic observatory was built, consideration was also given to whether it would be better to place this mark on a pedestal of its own with a separate foundation inside the hall, rather than on the wall exposed to the weather on the outside. The latter arrangement was chosen, since otherwise one would have had to reduce the observer’s distance from the needle, give up the advantage of seeing the mark and the scale clearly at the same eyepiece setting, or make the hall still longer. which would not even have been possible on the designated site. The use of an artificial substitute in place of a mark was rejected for several reasons. The concern that the absolute position of the mark might change perceptibly because of the effect of the weather on the wall was also considered of little consequence, given solid construction and the very small height of the mark above the foundation wall, especially since the angle between the mark and the church tower visible through the north window can be measured again whenever one wishes. Three years of experience now speak in favour of this view.}
%
\pdfbookmark[1]{The procedure to be used in the scheduled observations.}{en-verfahren547}
\begin{center}
{\large\itshape The procedure to be used in the scheduled observations.\par}
\vspace{5mm}\hrule\vspace{2mm}
{\small Results of the Observations of the Magnetic Association. 1836. II.\par}
\vspace{2mm}\hrule\vspace{5mm}
\end{center}
The six sessions scheduled each year fall towards the end of January, March, May, July, September and November. They begin at noon, Göttingen mean time, on the last Saturday of each of these months and end at noon the following day. The supplementary sessions previously added to each main session (from 8 to 10 p.m. on Tuesday and Wednesday of the following week) will be discontinued.

As a rule, the position of the magnetic needle is determined every five minutes during each session, giving 289 results per session. In Göttingen, the clock is set exactly to mean time before each session begins. Since it is highly desirable for the individual determinations at the different observing sites to be nearly simultaneous, the observers at most other sites also make a habit of setting their clocks to Göttingen mean time. Where this cannot readily be done, it is advisable to observe at the whole minutes on the clock nearest to the Göttingen observation times. Suppose, for example, that before
\SourceLeaf{548}the session began, the clock to be used for the observations had been found to be $13'\,48''$ ahead of Göttingen mean time. The needle positions would then have to be determined at clock times $0^{\mathrm h}\,14'\,.....\,0^{\mathrm h}\,19'\,.....\,0^{\mathrm h}\,24'\,.....\,0^{\mathrm h}\,29'$ and so on. In any case, it is advisable to choose \textit{whole} minutes, as this makes it easier to perform the individual operations mechanically.

The position of the magnetic needle to be determined at each instant means the position the suspended bar magnet would have if it (or, more precisely, its magnetic axis) were exactly in the magnetic meridian at that instant, as distinct from its actual position at the time. This distinction was unnecessary as long as the only needles in use were incapable of very high accuracy. It sufficed to see that the needle was making no discernible oscillation around the time of observation, and this yielded the desired result directly. With the much greater demands on the accuracy of the determinations that the instruments now introduced allow and require, such a direct determination is out of the question. It is beyond our power to bring the magnetometer needle to such perfect rest that no discernible oscillatory motion remains. At least, this cannot be achieved reliably without taking time, and it cannot be maintained. Direct observation will therefore have to give way to indirect determinations that do not require the needle to be brought to perfect rest.

The first method that suggests itself is to observe the needle deliberately while it is oscillating, record two successive extreme positions on the scale (a minimum and a maximum), and take their mean. This procedure is sound in itself, but it needs to be modified when the oscillations are of considerable size, and when they are small it is permissible only under a limiting condition. In the first case, the successive decrease in the arc of oscillation will be perceptible even from one oscillation to the next. The departure from the true meridian on the maximum side will thus already be smaller than it was at the preceding minimum on the opposite \SourceLeaf{549}side. Consequently, the mean of this minimum and the following maximum will be too small. For the same reason, the mean of this maximum and the following minimum will give too large a result. But since the decrease in the arc of oscillation remains nearly uniform over several oscillations, the mean of two such means can be taken as sufficiently accurate and as applying to the instant of the second elongation. Or, to express this by a formula, if $a,b,c$ are the readings at three successive elongations (whether the first and third are minima and the second a maximum, or the other way round), then $\tfrac14(a+2b+c)$ represents the position of the magnetic meridian at the instant of elongation $b$.

For small oscillations, this procedure is permissible only if the declination undergoes no perceptible changes in a short time. In that case, even the mean of two successive elongations may be taken as valid for the instant midway between them. In the opposite case, that is, when the declination is undergoing rapid and considerable changes, the procedure may become entirely unusable.

The method of determining the position of the magnetic meridian from observed elongations always has the drawback that the instants to which the result applies differ from the instants for which the position is wanted, or coincide with them only by chance. This may be of little consequence in most cases. Even so, preference clearly belongs to another procedure that is free from that drawback, combines convenience, uniformity and all the precision one could wish for, and is therefore followed by all participants in the scheduled observations.

This procedure rests on the proposition that the mean of two positions of the needle at instants separated by exactly the duration of one swing agrees with the position of the magnetic meridian at the midpoint of those times, whatever parts of the oscillation period those times fall in. This proposition would be mathematically exact if, on the one hand, no external causes (such as air resistance and the like) acted to bring about a gradual decrease in the arc of \SourceLeaf{550}oscillation. and if, on the other hand, any change in the position of the magnetic meridian during that brief interval could be treated as \textit{uniform}. The first circumstance has no perceptible influence if the procedure is applied only to very small oscillatory movements. As for the second, the changes in declination during so brief an interval are generally scarcely perceptible in themselves, and there is all the more reason at least to allow that the changes during this short time are uniform\HistoricalNote{550}.

This solves the problem at once. To find the position of the needle that corresponds to the declination at time $T$, one need only observe its actual positions at times $T-\tfrac12t$ and $T+\tfrac12t$ and take their mean, after reducing its movements to very small ones beforehand by suitable means of damping, if necessary. Here $t$ is the swing duration. For greater accuracy and certainty, however, one goes further and makes a few similar determinations for a couple of instants shortly before $T$ and as many shortly after, always at equal intervals. Under this arrangement, insofar as the change in declination during this time may be regarded as uniform, the mean of all these results will be the \textit{final result} for time $T$ and will be more reliable than the single determination for $T$ itself.

If, for example, the final result is to be based on five partial results, the simplest way to do this is to record the actual position of the needle at the six times
\[
T-\tfrac52t,\quad T-\tfrac32t,\quad T-\tfrac12t,\quad T+\tfrac12t,\quad T+\tfrac32t,\quad T+\tfrac52t
\]
If the recorded numbers are $a,b,c,d,e,f$, then $\tfrac12(a+b)$ is the result for time $T-2t$. Similarly,
\[
\tfrac12(b+c),\quad\tfrac12(c+d),\quad\tfrac12(d+e),\quad\tfrac12(e+f)
\]
are the results for the times $T-t$, $T$, $T+t$, $T+2t$. The mean of these partial
\SourceLeaf{551}results, or one fifth of their sum, is to be taken as the corrected final result for time $T$.

\Needspace{15\baselineskip}
As an example, here are the details of the observation at Göttingen on 17 August 1836 for $15^{\mathrm h}\,30'$. The observer was Dr.~\textsc{Wappäus}. The value assumed for $t$ was $20''$.
\[
\begin{array}{rrr|r|}
15^{\mathrm h}&29'&10''&865.2\\
&&30&867.5\\
&&50&866.2\\
&30&10&868.0\\
&&30&867.3\\
&&50&868.5
\end{array}
\quad
\left.\begin{array}{r}866.35\\866.85\\867.10\\867.65\\867.90\end{array}\right\}867.16
\]
Here the first column contains the observation times, the second the recorded scale divisions, and the third the mean of each pair of successive readings, hence the partial results for
\[
15^{\mathrm h}\,29'\,20'',\quad15^{\mathrm h}\,29'\,40'',\quad15^{\mathrm h}\,30'\,0'',\quad15^{\mathrm h}\,30'\,20'',\quad15^{\mathrm h}\,30'\,40''
\]
with the final result for $15^{\mathrm h}\,30'\,0''$ alongside. The continual change in declination during the observations is evident in this example and is confirmed by the preceding and following results. The results were
\[
\begin{array}{lrrll}
\text{for}&15^{\mathrm h}&25'\,0''&.\ .\ .\ .\ .\ .&862.82\\
&&35\quad0&.\ .\ .\ .\ .\ .&872.32
\end{array}
\]
It is more usual, however, for the declination to remain nearly stationary for the duration of a set of observations than for it to undergo changes of this size. In such cases the smaller or larger fluctuations in the partial results serve as a measure of how reliable the observations themselves are, whether their reliability depends on the observer’s skill and attentiveness, the quality of the instrument itself, or more or less favourable external conditions.

The procedure described is the one followed by most participants in the scheduled observations. It presupposes knowledge of the needle’s swing duration. As is well known, that duration depends both on the strength of the needle’s
\SourceLeaf{552}magnetisation and on the intensity of the horizontal component of the Earth’s magnetic force, so strictly speaking it is not quite the same at different times. Instructions for determining the swing duration precisely will be given later [p.~374 of this volume]. For the present purpose, however, very accurate knowledge of it is unnecessary, so that one can disregard the small changes to which it is subject and may even substitute the nearest whole second for the exact value. This ensures that the instants when the observer has to pinpoint the place in the image of the scale that appears under the vertical thread of the telescope always fall on whole seconds. This happens of itself if the integer nearest to the true swing duration is even. If it is odd, to retain this convenience. one can choose among the following three means.

I. One can still use the nearest even number. The less its difference from the true value exceeds half a unit, the greater the swing duration in general, and the more nearly at rest one can keep the needle at all times, the more justified this is. For example, the needle in the magnetic observatory at Göttingen currently has a swing duration of $20''64$. Although 21 is the nearest number here, in the conditions prevailing here, where the arc of oscillation rarely exceeds a couple of scale divisions, one can generally use the more convenient number 20 without concern. It is easy to show that the error \textit{resulting from this} in a partial result cannot exceed one twentieth of the arc of oscillation and the error in the final result cannot exceed one hundredth of it. An observer whose needle had a swing duration of $10''64$, on the other hand, would be advised to choose the number 11 and one of the following modifications, especially if it were beyond their power to bring the needle to an equally complete rest.

II. One can choose the odd number and take the observations that would fall on half seconds according to the above formula either all half a second later or all half a second earlier. Evidently the only difference is that all final results now apply half a second after or before the full minute of clock time.

\SourceLeaf{553}III. One can base the final result on an even number of partial results. The procedure developed above uses an odd number. The observation times then fall on whole seconds of themselves, whether the nearest integer taken in place of the true swing duration is even or odd. If, for example, the final result is to depend on six partial results, the observation times are
\[
T-3t,\quad T-2t,\quad T-t,\quad T,\quad T+t,\quad T+2t,\quad T+3t
\]

In this procedure, the effect on the final result of the fraction dropped from the swing duration is eliminated even more completely than in the procedure described earlier. It is especially to be recommended to observers using smaller instruments or needles with a comparatively short swing duration.

It may also be noted that placing a small weight on the needle increases its swing duration. By choosing the weight and where to place it appropriately, one can bring the swing duration extremely close to a whole number of seconds. This expedient has probably been used by some observers who did not have sufficient control. to prevent somewhat larger oscillations of their needles. Even so, it remains a very inadequate expedient. For although the proposition above holds with full precision in such circumstances, the results will always be far less accurate. When the needle is moving quite visibly, it is impossible to pinpoint the scale division and fraction of a division corresponding to a given tick of the clock with the same precision as when it moves so slowly that a change in one second is scarcely perceptible. Keeping the needle properly damped at all times is therefore a rule whose importance cannot be stressed enough.

For precisely this reason, it is important always to leave enough time between two successive sets of observations to damp the needle if necessary. For the needle at the Göttingen magnetic observatory, this interval is $3'\,20''$ using the first method and would be $2'\,54''$ using the second. In both cases there is enough time for a practised observer to do what was just described. Observers usually use the interval (as
\SourceLeaf{554}damping is very rarely needed) to make a clean copy of the observations and calculate the final result. Where the needle has a much longer swing duration, however, and therefore the interval between two sets of observations is much shorter, a modification of the methods above that remedies this drawback is preferable.

The modification is to space the individual observation times by one of several equal parts of the duration of a swing (a half or a third), in place of a whole swing. Besides the advantage of completing the readings for each set in less time and thus gaining more time between sets, it avoids the inconvenience of the earlier procedure, in which the observer has nothing to do for most of the interval between two readings. More practised observers are therefore glad to use the modified procedure even where the swing duration is not particularly long. At our observatory several observers record their readings at intervals of $10''$ (half of $20''$), or even of $7''$ (one third of $21''$). A few examples will best illustrate what else is worth noting about this.

\Needspace{15\baselineskip}
\begin{center}\textit{Observation on} 17 \textit{August} 1836, \textit{for} $10^{\mathrm h}\,20'$ \textit{by Professor Ulrich.}\end{center}
\[
\begin{array}{rrr|r|}
10^{\mathrm h}&19'&30''&869.9\\
&&40&871.3\\
&&50&871.7\\
&20&0&870.8\\
&&10&871.0\\
&&20&872.4\\
&&30&872.9
\end{array}\quad
\left.\begin{array}{r}870.80\\871.05\\871.35\\871.60\\871.95\end{array}\right\}871.35
\]
The second column contains the individual readings and the third the partial results. Thus $870.80$ is the mean of the first and third readings and so applies to $10^{\mathrm h}\,19'\,40''$, and so on. It is a pleasure to see in this example, chosen from a period of rapid change in declination, how reliably a practised observer can detect changes in 10 seconds.

\SourceLeaf{555}\Needspace{16\baselineskip}
\begin{center}\textit{Observation on} 25 \textit{March} 1837, \textit{for} $0^{\mathrm h}\,5'$ \textit{by Dr. Goldschmidt.}\end{center}
\[
\begin{array}{rrr|r|}
0^{\mathrm h}&4'&32''&847.3\\
&&39&847.2\\
&&46&847.8\\
&&53&848.7\\
&5&0&848.9\\
&&7&848.1\\
&&14&847.0\\
&&21&846.9\\
&&28&847.3
\end{array}\quad
\left.\begin{array}{r}848.00\\848.05\\847.95\\847.85\\847.90\\847.70\end{array}\right\}847.91
\]
The first partial result here comes from combining the first and fourth readings, the second from the second and fifth, and so on.

In these examples the aliquot part of the approximate swing duration used was an integer. Where this is not the case, the swing duration must be divided into unequal parts. This is no disadvantage as long as the observations are arranged so that the interval between the readings to be combined is always the \textit{same} approximate swing duration and, if it is thought worth the trouble, the time to which the final result corresponds is recorded in the extract from the log with its fractional part. For example, with the 25-pound bar at the astronomical observatory, whose swing duration is now $43''14$, if one wishes to divide the approximate value $43''$ to be used in its place into four parts and to base the final result on five partial results, the observations are made according to the following scheme
\[
\begin{array}{rrr|}
0^{\mathrm h}&4'&17''\\
&&28\\
&&39\\
&&49\\
&5&0\\
&&11\\
&&22\\
&&32\\
&&43
\end{array}\quad
\left.\begin{array}{rrr}0^{\mathrm h}&4'&38''5\\&&49.5\\&5&0.5\\&&10.5\\&&21.5\end{array}\right\}0^{\mathrm h}\,5'\,0''1
\]
\par\Needspace{9\baselineskip}\noindent
Here the first column contains the times when the readings are taken and the second the times to which the partial results actually apply. Of course, in this case
\SourceLeaf{556}it is quite immaterial that, strictly speaking, the final result falls at $0^{\mathrm h}\,5'\,0''1$. If the final result is to be based on six partial results, the following scheme is used
\[
\begin{array}{rrr|}
0^{\mathrm h}&4'&12'\\
&&22\\
&&33\\
&&44\\
&&55\\
&5&5\\
&&16\\
&&27\\
&&38\\
&&48
\end{array}\quad
\left.\begin{array}{rrr}0^{\mathrm h}&4'&33''5\\&&43.5\\&&54.5\\&5&5.5\\&&16.5\\&&26.5\end{array}\right\}0^{\mathrm h}\,5'\,0''
\]

The advantage of the modified method is clearest when the course of the magnetic declination is to be followed at intervals shorter than five minutes. Although five minutes suffice for the usual course of changes in declination, these intervals are still too long to capture the larger and more rapidly varying changes fully. Shorter intervals could hardly be made the general and consistent rule for the twenty-four-hour sessions. This very consideration led to the scheduling of the supplementary sessions, in which observations were to be made every three minutes for two hours each time. At some sites, however, there have been difficulties in holding these supplementary sessions, and as it happened substantial movements have so far occurred in only a few of them. It has therefore been decided to discontinue them from now on, especially as the same important purpose can be achieved in another and even better way. Five-minute intervals remain the rule. But whenever a rapid change in declination is noticed, the sets of observations are made at $2\frac12$-minute intervals for as long as appears necessary, each set $2\frac12$ minutes after the last. In view of what has been explained above, it will suffice, by way of further illustration, to add the observation immediately following the example of 17 August above [p.~548].
\SourceLeaf{557}
\[
\begin{array}{rrr|r|}
10^{\mathrm h}&22'&0''&875.0\\
&&10&874.8\\
&&20&876.0\\
&&30&877.1\\
&&40&876.8\\
&&50&876.1\\
&23&0&877.1
\end{array}\quad
\left.\begin{array}{r}875.50\\875.95\\876.40\\876.60\\876.90\end{array}\right\}876.27\quad\text{for }10^{\mathrm h}\,22'\,30''
\]

All participants at other sites are asked to follow the same practice when such cases arise. There can be no doubt that for all larger movements there will then always be many observations that correspond in close detail and will shed interesting light on the relationships involved in these remarkable phenomena.

No special instructions should be needed for anyone using a clock that beats at intervals other than seconds, instead of a seconds-pendulum clock. One then counts the beats of the clock in place of the seconds and arranges the work in exactly the same way so that all observations are made at specified beats. It takes somewhat more attention, however, to count the beats of a chronometer correctly each time than to count those of a pendulum clock, especially if the chronometer’s hand is somewhat eccentric and consequently does not jump exactly onto the second marks at all the places on the dial where it should.

Some general precautions deserve mention here, though they concern what may seem like trifles in some cases. A beginning observer might easily overlook them at first without having had their attention drawn to them in advance.

The very first requirement is that the needle be able to oscillate quite freely. Naturally, any observer will know how to remove on their own any obstacles to free movement that are immediately obvious. There are others, however, that are almost imperceptible to the eye yet can spoil the observations entirely.

In the warmer season a spider will sometimes get into the box (most readily if the side opening in front of the mirror is left open all the time), spin a web or a single thread between the bar magnet or its fittings and the box, and in this way impede the free movement of the
\SourceLeaf{558}bar magnet. It is therefore wise to check shortly before each session that the inside of the box is clean. If the lid is glazed, larger insects or webs can already be detected from outside. Even so, be sure to lift the lid and look more closely. Indeed, seeing no thread should give no reassurance, since repeated experience has shown that even the finest thread, invisible to the unaided eye or visible only under very particular lighting, suffices to impede free movement and spoil the observations. To guard against this enemy, all the more dangerous for being invisible, pass a finger, a small stick or the like around the bar magnet on all sides, right and left, front and back, above and below. This breaks any such thread that may be present. Almost as surely, one can achieve the same effect by setting the bar into very large oscillations. It is also worth noting that these and similar obstacles to free movement always shorten the needle’s swing duration. Even extremely fine spider threads shorten it very considerably, as a remarkable example below will show.

For observations at night it is necessary to illuminate the scale. At Göttingen this is done with two \textsc{Argand} lamps during the scheduled observations. Warmed air always rises above the flame. If one of the lamps is almost directly beneath the telescope, this flow of air in front of the objective makes it harder to see clearly. The scale marks appear to quiver or ripple. This trouble occurred often in the first observations at Göttingen, but has ceased altogether since each lamp was fitted with a chimney of sheet copper bent to one side.

Since the work of the scheduled observations always has to be shared among a greater or smaller number of people, their range of clear vision usually differs considerably. Yet perfectly clear vision is an absolutely essential requirement for good observations. If a long-sighted observer, for whose eye the telescope was set to give perfectly clear vision, is relieved by a short-sighted observer, the latter would be unable to make any usable observations
\SourceLeaf{559}without adjusting the telescope. Adding a concave lens would be inconvenient, and the considerable loss of light also makes it inadvisable. Merely pushing in the eyepiece tube is insufficient. Although it brings the image of the scale into focus, the crosshairs would remain blurred and show parallax relative to the image of the object. With the usual construction of telescopes used for these observations, the inner sleeve carrying the crosshairs would therefore also have to be moved within the eyepiece tube and brought closer to the eyepiece lens. This takes a practised hand and costs time, and for other reasons as well it is inadvisable in the present case. The need can be met very simply by making the following procedure a rule. Before the observations begin, the eyepiece tube in the telescope and the crosshairs inside it are set so that the most short-sighted of the observers sees both the crosshairs and the scale image perfectly clearly at the same time. Whenever it is a long-sighted observer’s turn, they need only screw the lens nearest the eye out far enough to see the crosshairs perfectly sharply, leaving the eyepiece tube and the crosshairs inside it undisturbed. The scale image will then automatically be perfectly clear as well. A short-sighted observer taking over later need only screw this lens in again as far as their eye requires.

\Needspace{18\baselineskip}
To check that the telescope has remained in position, a reference mark is placed at a distance such that it too appears clearly at the eyepiece setting needed to see the scale image clearly. In the Göttingen magnetic observatory it consists simply of a fine vertical line on the north wall\HistoricalNote{559}.

\SourceLeaf{560}Before the observations begin, the telescope is to be aimed at the mark. The check is then to be repeated from time to time, and as soon as any deviation is found, the optical axis of the telescope is to be brought back into its previous vertical plane. If graduations have also been provided on either side of the mark, they show the amount of correction required. It should be recalled, however, that even if those divisions are millimetres like the scale divisions, strictly speaking their value in seconds of arc will not be quite the same. Without these auxiliary graduations one can, however, make do with estimating by eye the deviation found, in scale divisions as they appear.

The observations are made at the vertical crosshair, while the horizontal crosshair serves only to mark approximately the middle of the vertical one. To ensure that it makes no difference whether the scale divisions appear a little higher or lower in the field of view, the crosshairs must be set so that the image of a fixed object at their intersection stays exactly on the vertical crosshair when the telescope is moved slightly up and down. The reference mark serves for this adjustment too, which seldom needs repeating if the position of the eyepiece tube is kept unchanged.

The plumb line hanging down from the middle of the objective is so close to the scale that the images of the two appear equally clear in the telescope. One can therefore see very precisely which graduation the line covers. The scale is mounted so that this point is at its centre or at a graduation chosen arbitrarily for the purpose. During the observations one must check from time to time that the scale has not moved. If a small change is found, however, the scale need not be returned to its previous position. It is enough to record in the log which graduation corresponds to the plumb line.

\SourceLeaf{561}In this connection it may be worth drawing particular attention to a couple of small points.

It is assumed that the magnetometer and telescope are set up so that the mean position of the magnetic declination corresponds roughly to the centre of the scale. During considerable variations, however, the centre not infrequently passes entirely out of the field of view, so the above check cannot be made. If there is occasion to make the check at such a time, the damping magnet must be made to serve a purpose directly opposite to its usual one. It must be used to set the magnetometer needle oscillating far enough to reach the point sought or to pass a little beyond it. This allows the plumb line to be seen in the middle of the field of view, at a point in an oscillation period when the movement is slow and therefore does not prevent the corresponding graduation from being read precisely. If this happens in the course of the observations, one must immediately proceed to damp the needle again so as, if possible, not to miss the next set of observations. It is clear, then, how useful it is to be thoroughly familiar with using the damping magnet.

In the opposite case, whenever the declination comes near the centre of the scale, inexperienced observers need another warning. They should take care not to confuse the plumb line with the vertical crosshair of the telescope. On our instrument the two look so much alike that when the needle is very still they might well be confused were it not for a couple of small sticks attached to the latter thread. Indeed, at another site an observer once found the needle entirely stationary for half an hour while observing the wrong thread the whole time. Since observation is always a little harder when the two threads come very close to one another, it is best in such a case to remove the plumb line for a time.

As to the form of reporting, some observers usually send their observations \textit{in extenso}, others send the partial and final results, and several send only the final results. Provided that the calculations have first been checked and the figures reported have been compared with the originals, this extract may suffice. The observations themselves will nevertheless have to be kept in case one needs.
\SourceLeaf{562}to consult them. For periods in which unusually large movements occur, however, it is still desirable to send a full report immediately. The observation figures are to be accompanied by the other circumstances connected with them, the value of the scale divisions (or the measurements on which its determination rests), the swing duration, the setting and rate of the clock, the names of the observers, explanations of any observations marked doubtful, and the like. Finally, it hardly needs saying that the reports should always be sent \textit{promptly}.

%
\pdfbookmark[1]{Extract from three years of daily observations of magnetic declination at Göttingen.}{en-dreijaehrige-declination}
\begin{center}\large\textit{Extract from three years of daily observations of magnetic declination at Göttingen.}\end{center}
\begin{center}\small Results of the Observations of the Magnetic Association.\quad 1836.\quad III.\end{center}

Amid the incessant succession of smaller and larger fluctuations in magnetic declination, which we call irregular insofar as their occurrence follows no rule of timing, the only way to separate out what is regular is to make a great many observations according to a definite plan, to continue them with persistent consistency for a long time, and to derive means by combining them suitably. In those means the influence of the anomalies that always affect individual observations disappears as far as possible. During the morning hours the declination usually increases in our region, but by a great deal one day and by little the next. Sometimes (though rarely) one even observes a smaller declination at the hour when it is usually greatest than in the early hours of the same day. The cause of the morning increase may well be active every day, but its effect is sometimes increased, sometimes diminished, and sometimes completely obscured by other forces that intervene irregularly. How much effect the regular cause actually has, and how its effect differs from one season to another, can be
\SourceLeaf{563}ascertained only from means taken over very many days. A single day or a few days do not suffice. The case is similar for the gradual changes that progress in the same direction for at least a very long time. We call these secular changes because it takes a long series of years for them to add up to many degrees. Individual observations only a few years apart cannot give us any reliable information about this yet, even if they are made on the same day of the month and at the same hour. But means obtained consistently already allow us after a few years to anticipate what could otherwise be established with some approximation only after several decades.

With this in mind, from the outset I included among the observations to be made at our magnetic observatory the daily determination of absolute declination, always at the same hours. Work of this kind derives its value from being continued for a long time without interruption. To make it easier to count on being able to do so, I preferred to start with a limited plan and avoid trying to cover too much at once. Hence only two determinations are made daily, at 8 in the morning and 1 in the afternoon, mean time. Besides fitting most easily around other duties, these hours had the advantage that, when magnetic movements follow their regular course, the position of the needle at 1 in the afternoon is always close to the maximum declination, while at 8 in the morning it is close to the minimum for most of the year. Observing at fixed hours of \textit{true} solar time would in itself have been somewhat more natural. Here, however, where what mattered above all was consistent application of the same principle, the far greater convenience of an arrangement based on mean time had to prevail.

These regular records began on the first of January 1834. The first two and a half months have been excluded from the extract below, however. During that time the suspension thread often had to be wound up, which changed the torsion zero point in ways that received too little attention at first. From 17 March onward a stronger suspension thread (of two hundred strands) was used, after its torsion zero point had first been adjusted precisely. Whenever a change was subsequently made to this thread or to any other circumstance affecting the
\SourceLeaf{564}reduction elements, the necessary corrections or changes to the reduction elements were made on each occasion. In the first months several sufficiently practised observers shared the observations with me. From 1 October 1834 onward they have been made regularly by Dr.~\textsc{Goldschmidt}, with other skilled observers taking his place only when he is prevented from doing so.

I have already reported the monthly means of these determinations through January 1835 in the \textit{Göttingische gelehrte Anzeigen} for 1834 and 1835 [pp.~519 and 528 of this volume]. The means for three full years now follow.

\Needspace{31\baselineskip}
\begin{center}\textit{Mean westward magnetic declination at Göttingen.}\end{center}
\begin{center}\small
\begin{tabular}{rl|rrr|rrr}
&&\multicolumn{3}{c|}{8 a.m.}&\multicolumn{3}{c}{1 p.m.}\\\hline
1834&March, second half&$18^0$&$38'$&$16''0$&$18^0$&$46'$&$40''4$\\
&April&&36&6.9&&47&3.8\\
&May&&36&28.2&&47&15.4\\
&June&&37&40.7&&47&59.5\\
&July&&37&57.5&&48&19.0\\
&August&&38&48.1&&49&11.0\\
&September&&36&58.4&&46&32.3\\
&October&&37&18.4&&44&47.2\\
&November&&37&38.4&&43&4.3\\
&December&&37&54.8&&41&32.7\\[4pt]
1835&January&&37&51.5&&42&14.4\\
&February&&37&3.5&&42&29.4\\
&March&&34&47.5&&44&55.2\\
&April&&32&57.7&&46&31.6\\
&May&&32&13.4&&45&17.1\\
&June&&32&56.4&&44&41.3\\
&July&&34&8.0&&44&42.8\\
&August&&34&12.4&&46&56.8\\
&September&&33&21.2&&44&27.6\\
&October&&33&23.0&&43&5.3\\
&November&&36&15.3&&43&49.5\\
&December&&35&25.9&&40&19.1\\[4pt]
1836&January&&35&2.4&&40&34.6\\
&February&&33&26.7&&41&15.2\\
&March&&31&1.4&&43&16.4\\
&April&&26&32.9&&43&42.6\\
&May&&28&0.8&&44&37.2
\end{tabular}
\end{center}
\SourceLeaf{565}\Needspace{15\baselineskip}
\begin{center}\small
\begin{tabular}{rl|rrr|rrr}
&&\multicolumn{3}{c|}{8 a.m.}&\multicolumn{3}{c}{1 p.m.}\\\hline
1836&June&$18^0$&$27'$&$35''1$&$18^0$&$42'$&$52''4$\\
&July&&26&54.2&&42&26.0\\
&August&&25&42.4&&41&45.0\\
&September&&26&14.6&&40&59.6\\
&October&&27&34.0&&40&32.8\\
&November&&29&21.0&&36&54.3\\
&December&&29&13.7&&35&46.8\\[4pt]
1837&January&&27&35.3&&37&46.2\\
&February&&27&35.6&&36&28.3\\
&March&&25&44.2&&39&4.2
\end{tabular}
\end{center}

A few combinations of these observations may now be given.

The difference between morning and afternoon declination has the same sign throughout the mean values. The following table shows how the size of the difference depends on the season.
\begin{center}\small
\begin{tabular}{l||rr|rr|rr||rr}
&\multicolumn{2}{c|}{1834. 1835}&\multicolumn{2}{c|}{1835. 1836}&\multicolumn{2}{c||}{1836. 1837}&\multicolumn{2}{c}{Mean}\\\hline\hline
April&$10'$&$56''9$&$13'$&$33''9$&$17'$&$9''7$&$13'$&$53''5$\\
May&10&47.2&13&3.7&16&36.4&13&29.1\\
June&10&18.8&11&44.9&15&17.3&12&27.0\\
July&10&21.5&10&34.8&15&31.8&12&9.4\\
August&10&22.9&12&44.4&16&2.6&13&3.3\\
September&9&33.9&11&6.4&14&45.0&11&48.4\\
October&7&28.8&9&42.3&12&58.8&10&3.3\\
November&5&25.9&7&34.2&7&33.3&6&51.1\\
December&3&37.9&4&53.2&6&33.1&5&1.4\\
January&4&22.9&5&32.2&10&10.9&6&42.0\\
February&5&25.9&7&48.5&8&52.7&7&22.4\\
March&10&7.7&12&15.0&13&20.0&11&54.2\\\hline\hline
Mean&$8'$&$14''2$&$10'$&$2''8$&$12'$&$54''3$&$10'$&$23''8$
\end{tabular}
\end{center}
We see that the difference was smallest in December, both in the means and in each individual year. This seems quite natural, since changes that vary with the time of day must necessarily be attributed to an effect of the Sun, even though we do not yet know \textit{how} that effect comes about. What may at first seem surprising, on the other hand, is that the much larger differences in the summer months were not greatest around the
\SourceLeaf{566}solstice and were smaller in June and July than in April, May and August. This is especially so since the agreement of all three individual years in this respect gives reason to suppose that it is no accident. It must be borne in mind, however, that in the months nearest the solstice the minimum declination occurs at an earlier hour, so the total increase would be appreciably greater than the movement reckoned from 8 o’clock.

It is also striking that the difference was greater in every month of the second year than in the first, and again greater in the third than in the second. The differences are far too large to be taken as evidence of a secular increase. Rather, if the observations are continued for several years, fluctuations in either direction are to be expected. In any event, we learn from this that one year may stand out from another in the Sun’s effect on terrestrial magnetism, much as a whole summer or a whole winter differs considerably from others in its weather. For that very reason it will take several years of observations to determine the mean values accurately.

It has already been noted above that on individual days the difference between morning and afternoon declination can exceptionally have the opposite sign. The rarity of these exceptions is clear from the fact that only fourteen such cases occurred in three years of observations, or an average of one in 79 days. I list them here, together with the amount by which the declination at 8 in the morning exceeded that at 1 in the afternoon on each occasion.
\begin{center}\small
\begin{tabular}{rlr|rr||rlr|rr}
1834&August&15&$6'$&$8''0$&1835&November&8&$3'$&$42''2$\\
&December&24&3&43.0&&December&8&18&35.6\\
&December&25&0&38.2&1836&January&20&0&46.3\\
&December&26&2&20.3&&July&20&5&8.8\\
1835&January&30&0&23.8&&November&9&11&9.5\\
&February&7&0&32.5&1837&February&13&4&1.0\\
&October&4&0&43.1&&March&14&1&22.6
\end{tabular}
\end{center}
It is quite natural that twelve of these fourteen exceptions fall in the winter months and only two in the summer months. An anomalous movement can more readily outweigh the small
\SourceLeaf{567}regular effect of the Sun in the former than the much larger effect in the latter.

To see how far the secular change can already be discerned from the observations at hand, the monthly means of the first year have been compared with the corresponding means of the second, and those of the second likewise with those of the third. Of the 48 comparisons obtained in this way (the incomplete month of March 1834 is excluded from this and the other combinations), 47 give a decrease. Only one gives an increase, and it is therefore marked with a minus sign in the following table.
\Needspace{17\baselineskip}
\begin{center}\small\setlength{\tabcolsep}{3pt}
\textit{Annual decrease in declination.}\par\smallskip
\begin{tabular}{l||rr|rr||rr|rr||rr}
&\multicolumn{4}{c||}{First year}&\multicolumn{4}{c||}{Second year}&\multicolumn{2}{c}{Mean}\\
&\multicolumn{2}{c|}{8 a.m.}&\multicolumn{2}{c||}{1 p.m.}&\multicolumn{2}{c|}{8 a.m.}&\multicolumn{2}{c||}{1 p.m.}&&\\\hline\hline
April&$3'$&$9''2$&$0'$&$32''2$&$6'$&$24''8$&$2'$&$49''0$&$3'$&$13''8$\\
May&4&14.8&1&58.3&4&12.6&0&39.9&2&46.4\\
June&4&44.3&3&18.2&5&21.3&1&48.9&3&48.1\\
July&3&49.5&3&36.2&7&13.8&2&16.8&4&14.1\\
August&4&35.7&2&14.2&8&30.0&5&11.8&5&7.9\\
September&3&37.2&2&4.7&7&6.6&3&28.0&4&4.1\\
October&3&55.4&1&41.9&5&49.0&2&32.5&3&29.6\\
November&1&23.1&$-0$&45.2&6&54.3&6&55.2&3&36.8\\
December&2&28.9&1&13.6&6&12.2&4&32.3&3&36.7\\
January&2&49.1&1&39.8&7&27.1&2&48.4&3&41.1\\
February&3&36.8&1&14.2&5&51.1&4&46.9&3&52.2\\
March&3&46.1&1&38.8&5&17.2&4&12.2&3&43.6\\\hline\hline
Mean&3&30.8&1&42.2&6&21.7&3&20.2&3&46.2
\end{tabular}
\end{center}
That the comparison of the morning means usually gives a larger decrease here than the comparison of the afternoon means is simply another way of expressing what was observed above, that the daily changes were found to be smaller in the first year than in the second, and smaller in the second than in the third. The difference should therefore be regarded as due to chance rather than real, and if observations are continued for longer, a difference in the opposite direction is also to be expected. Insofar, then, as there is no sufficient reason to prefer one result to the other, all that remains is to take the mean of
\SourceLeaf{568}the two. This mean is $2'36''5$ for the first year and $4'55''9$ for the second, and one might be tempted to take this as proof that the decrease in declination is accelerating. That, however, would be no more than a poor argument for a claim that is true in itself. It is known that the declination, which increased throughout Europe during the preceding century, reached its maximum in the present century and has been falling again ever since. The nature of the case requires this turning point to produce a decrease that is imperceptible at first and becomes gradually stronger. For lack of earlier observations, the year when the turning point occurred for Göttingen cannot be specified with certainty. But from the observations known from other places, that year must be taken to lie considerably further back than those two numbers would imply if they were regarded as pure effects of the slow movement we call secular motion. Likewise, in the light of all other experience, a change as great as $2'19''4$ is quite inadmissible as a regular increase over one year. We therefore regard this difference as largely due to chance as well. For the time being, until more extensive experience is available, the mean $3'46''2$ must accordingly be taken as the annual decrease in declination for 1834---1837.

Since the difference between the declinations at the morning and afternoon hours varies so clearly with the season, the question arises whether only one of the two, or one in particular, or both together take part in a change that depends on the season, and what laws underlie it. To determine these laws, a longer series of years will be even more necessary than it is for the difference in declination alone. In the meantime, however, it is worth seeing what the observations to date can tell us within their limits.

For this purpose the means over twelve months have first been calculated for each of the three years of observation. They are given below.
\begin{center}\small
\begin{tabular}{l|rrr|rrr}
&\multicolumn{3}{c|}{8 a.m.}&\multicolumn{3}{c}{1 p.m.}\\\hline
1834---1835&$18^0$&$37'$&$12''5$&$18^0$&$45'$&$27''0$\\
1835---1836&&33&42.0&&43&44.8\\
1836---1837&&27&20.3&&40&14.6
\end{tabular}
\end{center}

\SourceLeaf{569}These means are to be regarded as applying to the middle day of each year of calculation, the first pair thus applying to 1 October 1834, and so on.

Comparing each month of each year with the corresponding annual mean gives the following differences.
\begin{center}\small
\textit{Declination at 8 a.m.}\par\smallskip
\begin{tabular}{l|rr|rr|rr||rr}
&\multicolumn{2}{c|}{First year}&\multicolumn{2}{c|}{Second year}&\multicolumn{2}{c||}{Third year}&\multicolumn{2}{c}{Mean}\\\hline
April&$-1'$&$5''9$&$-0'$&$44''3$&$-0'$&$47''4$&$-0'$&$52''5$\\
May&$-0$&44.6&$-1$&28.6&$+0$&40.5&$-0$&30.9\\
June&$+0$&27.9&$-0$&45.6&$+0$&14.8&$-0$&1.0\\
July&$+0$&44.7&$+0$&26.0&$-0$&26.1&$+0$&14.9\\
August&$+1$&35.3&$+0$&30.4&$-1$&37.9&$+0$&9.3\\
September&$-0$&14.4&$-0$&20.8&$-1$&5.7&$-0$&33.6\\
October&$+0$&5.6&$-0$&19.0&$+0$&13.7&$-0$&0.1\\
November&$+0$&25.6&$+2$&33.3&$+2$&0.7&$+1$&39.9\\
December&$+0$&42.0&$+1$&43.9&$+1$&53.4&$+1$&26.4\\
January&$+0$&38.7&$+1$&20.4&$+0$&15.0&$+0$&44.7\\
February&$-0$&9.3&$-0$&15.3&$+0$&15.3&$-0$&3.1\\
March&$-2$&25.3&$-2$&40.6&$-1$&36.1&$-2$&14.0
\end{tabular}
\end{center}
\Needspace{16\baselineskip}
\begin{center}\small
\textit{Declination at 1 p.m.}\par\smallskip
\begin{tabular}{l|rr|rr|rr||rr}
&\multicolumn{2}{c|}{First year}&\multicolumn{2}{c|}{Second year}&\multicolumn{2}{c||}{Third year}&\multicolumn{2}{c}{Mean}\\\hline
April&$+1'$&$36''8$&$+2'$&$46''8$&$+3'$&$28''0$&$+2'$&$37''2$\\
May&$+1$&48.4&$+1$&32.3&$+4$&22.6&$+2$&34.4\\
June&$+2$&32.5&$+0$&56.5&$+2$&37.8&$+2$&2.3\\
July&$+2$&52.0&$+0$&58.0&$+2$&11.4&$+2$&0.5\\
August&$+3$&44.0&$+3$&12.0&$+1$&30.4&$+2$&48.8\\
September&$+1$&5.3&$+0$&42.8&$+0$&45.0&$+0$&51.0\\
October&$-0$&39.8&$-0$&39.5&$+0$&18.2&$-0$&20.4\\
November&$-2$&22.7&$+0$&4.7&$-3$&20.3&$-1$&52.8\\
December&$-3$&54.3&$-3$&25.7&$-4$&27.8&$-3$&55.9\\
January&$-3$&12.6&$-3$&10.2&$-2$&28.4&$-2$&57.1\\
February&$-2$&57.6&$-2$&29.6&$-3$&46.3&$-3$&4.5\\
March&$-0$&31.8&$-0$&28.4&$-1$&10.4&$-0$&43.5
\end{tabular}
\end{center}
As means over three years, the numbers in the last column have been freed to some extent, though still very imperfectly, from the influence of irregular anomalies. They are evidently still affected by the secular change. To remove it, its amount between the
\SourceLeaf{570}middle of each month and 1 October must still be applied with a negative sign for the first six months and with a positive sign for the last six. Using the twelve-month value $3'46''2$ determined above as the basis, we obtain the following results.
\begin{center}\small
\begin{tabular}{l|rr|rr||rr}
&\multicolumn{2}{c|}{8 a.m.}&\multicolumn{2}{c||}{1 p.m.}&\multicolumn{2}{c}{Mean}\\\hline
April&$-2'$&$35''6$&$+0'$&$54''2$&$-0'$&$50''7$\\
May&$-1$&55.3&$+1$&10.0&$-0$&22.6\\
June&$-1$&6\phantom{.}6&$+0$&56.7&$-0$&4.9\\
July&$-0$&32.0&$+1$&13.6&$+0$&20.8\\
August&$-0$&18.8&$+2$&20.7&$+1$&0.9\\
September&$-0$&43.0&$+0$&41.6&$-0$&0.7\\
October&$+0$&9.3&$-0$&11.0&$-0$&0.8\\
November&$+2$&8.0&$-1$&24.7&$+0$&21.6\\
December&$+2$&13.3&$-3$&9.0&$-0$&27.8\\
January&$+1$&50.3&$-1$&51.5&$-0$&0.6\\
February&$+1$&21.3&$-1$&40.1&$-0$&9.4\\
March&$-0$&30.9&$+0$&59.6&$+0$&14.3
\end{tabular}
\end{center}
These results already show as much regularity as could be expected from only three years of observations. The first column shows how much the morning declination in each month differs from the mean morning declination. Likewise, the second column gives the difference between the afternoon declination in each month and the mean afternoon declination. It must be remembered that the latter itself is $10'23''8$ greater than the mean morning declination.

It seems remarkable that in all twelve months the morning and afternoon declinations fluctuate \textit{on opposite sides} of their mean values. In the five winter months from October to February the morning declination is greater than its mean and the afternoon declination smaller, so both circumstances contribute \textit{at the same time} to bringing the total difference below its mean value in that season. The exact opposite occurs in the other seven months. Moreover, these opposite fluctuations are on average nearly equal in size. As a result they almost cancel in their mean, given in the last column. In other words, the mean of the magnetic declinations at 8 in the morning and 1 in the afternoon
\SourceLeaf{571}contains, besides the irregular anomalies and the secular decrease, no appreciable fluctuations depending on the season. At least no difference between the summer and winter months emerges with certainty.

The mean value itself, derived from all three years of observations, would be written for 1 October 1835 as follows
\[
=18^0\;37'\;56''9
\]
It goes without saying, of course, that the mean here is taken only over the hours chosen for our observations. The mean over \textit{all} the hours of the day might differ somewhat from it, though probably only slightly. But the investigations so far show amply that nothing can be settled with certainty on that score without very prolonged work.

So far we have dealt only with the monthly means. Printing all the individual observations was deemed unnecessary for the time being, because as long as they come from only one place their interest would lie solely in what they reveal about the irregular jumps back and forth. A systematic combination of the numbers serves this purpose better than merely looking at them. It reduces the extent of the fluctuations to a definite measure and makes it possible to compare the general character of different periods precisely as to whether fluctuations were greater or smaller during them. For brevity, by a fluctuation of magnetic declination I mean here the difference from its value on the preceding day at the same hour. By the mean fluctuation during any period (by analogy with the so-called mean errors of observation) I mean the square root of the mean of the squares of the individual fluctuations. Note that if several periods that are equal or treated as equal are subsequently to be combined into a single period, one may not take the arithmetic mean of their separate mean fluctuations to determine the overall mean. One must first go back to the squares of the separate means, find their arithmetic mean and take its square root. The results of calculating in this way from the three years of
\SourceLeaf{572}observations are given in the following table, in seconds of arc.
\Needspace{19\baselineskip}
\begin{center}\small
\textit{Mean fluctuation of magnetic declination during the three years}\par
1834---1837.\par\smallskip
\begin{tabular}{l|r|r|r||r||r|r|r||r}
&\multicolumn{4}{c||}{8 a.m.}&\multicolumn{4}{c}{1 p.m.}\\\cline{2-9}
&I&II&III&Mean&I&II&III&Mean\\\hline
April&74&126&205&147&129&101&264&180\\
May&192&124&277&207&158&183&210&185\\
June&172&171&199&181&95&151&217&162\\
July&213&243&287&250&119&184&252&193\\
August&264&253&269&262&175&165&307&225\\
September&162&325&207&241&172&143&161&159\\
October&116&296&216&222&182&202&242&210\\
November&79&205&308&218&170&173&126&158\\
December&132&324&71&206&184&206&154&182\\
January&146&274&138&196&174&212&154&181\\
February&116&146&164&143&178&183&129&165\\
March&100&109&366&228&127&153&246&183\\\hline
Mean&157&229&238&211&156&174&213&183
\end{tabular}
\end{center}

Among the individual observations, the \textit{largest} fluctuations that occurred in the morning and afternoon declinations over the three years may also be given here. The morning declination on 8 October 1835 was $20'1''$ greater than on 7 October, and the afternoon declination on 24 April 1836 was $13'0''$ greater than on the preceding day. On the other hand, the morning or afternoon declinations on two consecutive days have often been exactly equal as well. In the monthly mean fluctuations these extremes naturally come much closer together. Even so, the large differences between the individual months in this respect remain quite remarkable. According to the table above, the mean fluctuation in morning declination in March 1837 was $6'6''$, while in December 1836 it was only $1'11''$.

The results for our two hours do not yet allow us to decide with certainty whether larger fluctuations generally prevail at one time of day than at another. The two means are
\SourceLeaf{573}nearly equal in the first year. In the other two years the morning fluctuations predominate, but the difference between the final results for all three years, $3'31''$ and $3'3''$, is too small to be regarded as established by so few years, although in the means for the individual months in the fourth and eighth columns ten months gave a difference in the same direction.

Combining the morning and afternoon observations gives the following mean fluctuations.
\begin{center}\small
\begin{tabular}{l|r|r|r||r}
&Year I&Year II&Year III&Mean\\\hline
April&108&114&237&164\\
May&176&156&245&196\\
June&139&161&208&172\\
July&173&215&270&223\\
August&224&214&289&244\\
September&167&251&185&204\\
October&152&254&229&216\\
November&133&190&235&191\\
December&160&271&120&195\\
January&160&245&146&189\\
February&150&166&148&155\\
March&114&133&312&206
\end{tabular}
\end{center}
\Needspace{7\baselineskip}
\begin{center}\small
\textit{Mean values.}\par\smallskip
\begin{tabular}{l|r|r|r||r}
&Year I&Year II&Year III&Mean\\\hline
July---December&170&234&228&213\\
Other months&143&167&223&181\\
Whole year&158&204&226&198
\end{tabular}
\end{center}

According to the numbers in the fourth column, the fluctuations are somewhat larger from July to December than in the other six months. The means $3'33''$ and $3'1''$ are probably too close, however, to conclude with certainty that this season is more conducive to larger fluctuations, especially since the difference was pronounced in this way mainly in the one year 1835---1836.

The difference in variability when the three individual years are compared is quite clear, on the other hand. The mean for the third year is nearly half as large again as the mean for the first. The overall
\SourceLeaf{574}mean from all the observations so far, $3'18''$, might therefore still change considerably if the observations were continued for longer.

These are the results that can be drawn from the daily records of magnetic declination so far. It is very desirable that similar work be carried out at several places, and it has already begun recently at some of them. If the observations are made exactly at the same time as ours instead of by local time, as is done in Milan, the comparison of individual days offers opportunities for other combinations, which. once they can cover a fairly considerable length of time, will be of great interest. Observers who follow a similar practice, that is, who make their records at times that agree with ours, are therefore asked to report the results of each day separately. It is enough, however, to give them only in scale divisions, so that conversion into divisions of arc can be dispensed with, provided that the necessary reduction elements are noted as well.

%
\pdfbookmark[1]{Explanations of the plots and numerical readings for the scheduled observations.}{en-erlaeuterungen-termine}
\begin{center}\large\textit{Explanations of the plots and numerical readings for the scheduled observations.}\par
[\textit{An excerpt.}]\end{center}
\begin{center}\small Results from the Observations of the Magnetic Association.\quad 1836.\quad V.\end{center}

Here ---\quad---\quad---\quad---\quad--- are plots of the observations of magnetic variation made in six scheduled sessions, forty-six curves in all from fourteen different observing sites: Berlin, Breda, Breslau, Catania, Freiberg, Göttingen, The Hague, Leipzig, Milan, Marburg, Messina, Munich, Palermo and Uppsala.
\begin{center}\small
---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---
\end{center}
On 28 November 1835 and during the following night, an exceedingly violent sirocco seriously disrupted the observations in Palermo. At one point they even had to be interrupted for an hour and a half:
\SourceLeaf{575}for many sets of readings, only isolated, unreliable determinations could be obtained. There is reason to suppose, therefore, that many of the resulting fluctuations were not genuinely magnetic movements. Even so, we did not want to leave out this curve. Its last part, from the morning of 29 November, when the storm had largely subsided, agrees quite satisfactorily with the records from the northern observing sites.

It may be worth noting here. that, according to all other experience, even the fiercest gales have no effect at all on the magnetic needle, provided that the observing room and the case are well enough sealed to keep out their direct mechanical influence. At the Göttingen magnetic observatory, the needle has very often been observed to remain extremely still, or the variation to proceed very steadily, while a storm of the greatest violence raged outside. But anyone who, on the basis of such experience, was inclined to suppose the very opposite, that storms in the atmosphere acted to paralyze the magnetic forces, would be proved wrong by what happened during the January session of 1836. A very violent storm prevailed in Göttingen and at several other observing sites during that session. When they sent in their results, several observers elsewhere expressed concern that this time the storm might mean that there would be little agreement in the extraordinarily strong movements. Yet during this session, as the plot ---\quad---\quad---\quad--- shows, the curves from the different observing sites agreed so perfectly that one would have to call the agreement astonishing, had so much experience not made it familiar. In several instances here and elsewhere, thunderstorms, even nearby ones, have shown as little discernible effect on the magnetic needle as gales have\expandafter\def\csname HistoricalNoteText575\endcsname{Of course, this does not refer to the case in which atmospheric electricity is conducted to earth by a lead passing through a multiplier surrounding the needle.}\HistoricalNote{575}.

A letter received from Mr.\ von \textsc{Humboldt} in August 1836 reported that from 10---18 August, at Reykjavík in Iceland, an experienced French astronomer, Mr.\ \textsc{Lottin}, would observe magnetic variation with an instrument by \textsc{Gambey}, without interruption, at quarter-hour intervals. The letter expressed the wish that corresponding observations with magnetometers be
\SourceLeaf{576}made on one or several of those days. Accordingly, an extraordinary session was arranged for 17---18 August, and members of our association elsewhere were invited to take part as far as the short notice allowed. This extraordinary session was held in Uppsala, The Hague, Göttingen, Berlin, Leipzig and Munich in exactly the manner introduced for the regular sessions. And while the observations plotted ---\quad---\quad---\quad---\quad--- show some quite interesting movements, we can only regret that the space ---\quad---\quad---\quad--- set aside for the French observations in Iceland had to be left empty, since we were unable to learn anything about the outcome of those French observations.

The September session offers an experience worth mentioning here in some detail, since it confirms in an instructive way the observation made above [p.\ 552 of this volume]. The Marburg observations on that occasion were made in Professor \textsc{Gerling}’s absence, without his personal participation. The record gives only a thoroughly erratic series of numbers for $12^{\mathrm h}5'$, yielding no result at all. At $12^{\mathrm h}10'$ a number suddenly appears that is $30{,}54$ scale divisions higher than the one at $12^{\mathrm h}0'$. ---\quad---\quad---\quad---\quad---\quad---\quad---\quad---\quad---\quad---\quad---\quad--- This led to the conjecture that around $12^{\mathrm h}5'$ a spider had hindered the free movement of the needle by attaching a thread. The conjecture was made still more probable by the fact that, from $12^{\mathrm h}10'$ to the end, the needle’s movements were quite similar to those shown by observations elsewhere, yet proportionally much smaller than one would have had to expect from experience at other sessions. Professor \textsc{Gerling} was therefore asked to inspect the apparatus carefully on his return to Marburg. The result may be added here from a letter from Professor \textsc{Gerling} dated 12 November.

The inspection was made on 5 November. Until then, no one had been back in the observing room since the September session. The position of the needle was determined first and found to be
\begin{center}
\begin{tabular}{rrc l}
$3^{\mathrm h}$&$33'$&.\quad.\quad.\quad.\quad.\quad.&$445{,}63$ scale divisions\\
&35&.\quad.\quad.\quad.\quad.\quad.&$445{,}73$\\
&37&.\quad.\quad.\quad.\quad.\quad.&$445{,}71$
\end{tabular}
\end{center}

\SourceLeaf{577}The needle was then set into moderate oscillation with the aid of the so-called damping rod. This gave a swing duration of 17 seconds, nine seconds less than the previously known swing duration. When the lid of the case was then carefully lifted off, a very small live spider was seen on its underside. A thread, though barely perceptible, also seemed to be hanging from it. A number of small black specks were also found in the case. Under the microscope they proved to be the remains of gnats. Finally, in one corner of the case, there was a full, intact web, so fine that it would hardly have been visible without the reflection of the lights. In view of all the circumstances, one could only suppose that the spider had been living in the case for some time.

After a finger had also been passed around the magnet bar on all sides, new observations of the swing duration gave exactly the old value of 26 seconds again. The position was again found to be considerably lower than before, namely
\begin{center}
\begin{tabular}{rrc l}
$4^{\mathrm h}$&$43'$&.\quad.\quad.\quad.\quad.\quad.&$431{,}15$ scale divisions\\
&45&.\quad.\quad.\quad.\quad.\quad.&$431{,}46$\\
&47&.\quad.\quad.\quad.\quad.\quad.&$431{,}12$
\end{tabular}
\end{center}
Of course, these position readings cannot tell us exactly how much the obstruction that had now been removed had distorted the position, since any change in declination during the interval of more than an hour remained unknown.

This may be a good occasion to mention a second incident of a similar kind. The swing duration of the magnet bar in Breslau, which in March 1836 had been nearly 32 seconds, had increased very gradually from then until November, gaining about $0''4$ in all over that time. This is quite as it should be, since all magnet bars lose some of their strength over time, though in very different proportions, depending on how much the steel is hardened and on other circumstances. Yet from November 1836 to January 1837\expandafter\def\csname HistoricalNoteText577\endcsname{Presumably the swing duration was not determined in the \textit{intervening time}.}\HistoricalNote{577}, on the contrary, there had been a
\SourceLeaf{578}decrease in swing duration of $1''27$. And Professor von \textsc{Boguslawski}, who reported this striking circumstance to me in a letter of 5 March, seemed inclined to attribute it partly to an increase in the intensity of the Earth’s magnetism. To me, however, there seemed no doubt that the cause of this phenomenon had to be sought in the immediate surroundings of the magnet bar, probably in some restriction on its freedom of movement, although the experience at Marburg suggested that a spider’s thread would have had a considerably stronger effect. Mr.\ von \textsc{Boguslawski} also found this conjecture confirmed. On 21 March he replied: ‘You have guessed the cause of the change in swing duration correctly. The case had been accidentally shifted a little to one side, so that the edge of the small hole through which the thread enters from above had come close to the thread, though the two had by no means come into contact. Nevertheless, some fine fibres must have reached the edge, for since the thread has passed through the middle of the hole again, the swing duration has also been nearly the same as before.’

A few remarks may be added here about the movements themselves, as shown for six sessions.

In the three summer sessions ---\quad---\quad---\quad---\quad---\quad---\quad---, the regular daily movement can still be seen through all the large anomalies, in that the curves rise in the afternoon hours and fall during the following morning. In the three winter sessions, however, ---\quad---\quad---\quad---\quad---\quad---\quad---, scarcely anything of that movement can still be discerned. In all our experience it is indeed very common for the irregular movement to overshadow the regular movement or swallow it up altogether. Yet in 1834 and 1835 there were also a few sessions in which no larger anomalies obscured the regular course, though small ones were never absent.

What makes the anomalous movements so remarkable, though, is their extraordinary agreement at different sites, indeed usually at every site, extending as a rule to the smallest nuances, with only the relative magnitudes differing. It would be quite unnecessary to demonstrate this agreement in detail. The plots of our six sessions speak sufficiently for themselves.

\SourceLeaf{579}It cannot yet be our task to decipher this enigmatic hieroglyphic script of nature. For the time being we must confine our efforts to collecting copies of what presents itself and making them ever more reliable, faithful and varied. We may confidently hope that with a wealth of material, decipherment too will come one day. In the meantime we may be allowed to add a few remarks that could contribute to a sounder judgment.

First of all, we must remember that all such anomalies are comparatively slight alterations of or additions to the great magnetic force of the Earth (or, strictly speaking, to its horizontal component), that we must carefully distinguish the anomalies from that force, and that, as things stand, nothing compels us to attribute both to the same or similar causes. One may well consider it probable --- a question we leave entirely open --- that these anomalies could be effects of electric currents or processes of equalization, perhaps far outside the atmosphere. That need not make us abandon the older view that the main force has its seat in the solid part of the Earth itself, or rather that it is the combined effect of all the magnetized parts of the Earth. If, in the view of some naturalists, the interior of the Earth were still liquid, the continuing solidification and consequent thickening of the solid crust would offer the most natural explanation of the secular changes in the magnetic force.

But we would rather leave the unsteady ground of hypotheses and return to the facts. By far the greater number of anomalies are, we find, smaller at the more southerly observing sites and larger at the more northerly ones. For example, the remarkable rise on 30 January 1836 between $9^{\mathrm h}25'$ and $9^{\mathrm h}40'$, reduced to angular units, amounts to 6 in Catania, 12 in Milan, $13\frac12$ in Munich, 16 in Leipzig, 20 in Marburg, 26 in Göttingen and 29 in The Hague, in minutes of arc. Something must indeed be allowed for in this inequality, since at the more northerly points, where the horizontal component of the Earth’s magnetic force itself has a lower intensity than at the more southerly ones, equal disturbing forces must have a greater effect than at the latter. Yet the difference in intensity from The Hague to Catania is only small compared with the observed inequalities. It is therefore certain that
\SourceLeaf{580}the strength of the disturbing force on that occasion was lower the farther south we follow its effect. However little we know about the nature of such disturbing forces, we cannot doubt that each must have its source at a definite place somewhere in space. And just as we must suppose that the source of the force that produced the phenomena just mentioned lay north or northwest of the observing sites (without venturing on a more precise determination from so few data), so in general the farthest northern regions seem to be the chief seat from which the most numerous and greatest effects proceed, insofar as conclusions of this kind can already be based on experience from a region small in comparison with the entire surface of the Earth.

On closer examination of the material available so far, however, one finds considerable differences in the relative magnitudes at different sites of movements that occur in succession, even where the resemblance is otherwise quite unmistakable. Often, for example, of two peaks that follow each other closely, the first is the larger at one site, while the reverse holds at another. We are thus compelled to suppose that on the same day and in the same hour many forces are active at once, that they may be quite independent of one another and have very different seats, and that their effects can mingle in very unequal proportions at different observing sites according to position and distance, or overlap as one force starts to act before another has ceased. It will undoubtedly be very difficult to unravel the complications this introduces into the phenomena at each individual site. Even so, we may confidently hope that these difficulties will not always remain insurmountable once participation in simultaneous observations has spread much more widely. It will be the triumph of science if we one day succeed in bringing order to the varied tangle of phenomena, separating the \textit{individual} forces whose combined result they are, and establishing the seat and magnitude of each.

It is also far from rare to find a small upsurge at one site for which no counterpart can be discerned at the other sites. It would be too bold, however, to declare such a thing at once to be a merely local magnetic
\SourceLeaf{581}effect. With such a large mass of numbers, an error may indeed occur now and then. We have often come across cases in which looking back at the original observations, when we had them in hand, revealed an error in the calculation of the reduction or an obvious slip in writing. In similar cases where we had only an extract of the observations, bringing such a suspicion to the sender’s attention has sometimes had the same result. Since it is impracticable, however, always to discuss all such cases by correspondence first, participants who do not send the original observations themselves may take such points in the curves showing their observations as an occasion to check the originals, as at Leipzig on 26 November 1836 at $6^{\mathrm h}15'$ Göttingen time. Any corrections found in this way will then be announced afterwards. Even then, however, there is still no complete certainty about points of this kind that rest on just one set of observations, even if the original papers fail to establish an error. For even an observer with some practice may occasionally write down the wrong tens digits of the scale readings repeatedly in the same set. Such a conjecture, admittedly a somewhat daring one, would, for example, let us bring the figure of $11.69$ mentioned above down to $6.69$ and so bring it into line with the others.

Even where the fact itself is beyond doubt, such an isolated upsurge still could not be regarded as local in the \textit{strictest} sense. Since the source of every anomaly must have its seat somewhere, the seat of one or another may on occasion be near one of the observing sites itself. If such a force is weak in itself, its effect at the nearest site may be conspicuous precisely because of its proximity, and vanishing (that is, no longer discernible to us) at all the other sites \textit{where observations are made}, precisely because they are already \textit{too} far away. So far at least, therefore, there seems to be no reason at all to suppose that the anomalies differ in anything but quantity. At the same time it follows that in many cases it can be very useful to have two or more observing sites only a moderate distance apart. For example, it would have been very desirable if Augsburg (which now regularly takes part in the scheduled observations) had already observed the September session of
\SourceLeaf{582}1836. Very probably it would then have been possible to judge with greater certainty than we can now the movement at $2^{\mathrm h}10'$, which can be faintly made out at most sites but is strikingly greater in Munich.
\begin{center}\small
---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---
\end{center}

%
\pdfbookmark[1]{Explanations of the plots and numerical readings for the scheduled observations. 1837.}{en-erlaeuterungen-termine-1837}
\begin{center}\large\textit{Explanations of the plots and numerical readings for the scheduled observations.}\par
[\textit{An excerpt.}]\end{center}
\begin{center}\small Results from the Observations of the Magnetic Association.\quad 1837.\quad VIII.\end{center}

Seven twenty-four-hour sessions were held in 1837, since an extraordinary one on 31 August was added to the six regular ones. The numbers given in the ---\quad---\quad--- tables contain 80 series of observations of declination changes from 16 different observing sites, namely Altona, Augsburg, Berlin, Breda, Breslau, Copenhagen, Dublin, Freiberg, Göttingen, Leipzig, Milan, Marburg, Munich, St Petersburg, Stockholm and Uppsala. We also received some other series of observations that arrived too late to be printed with the rest.
\begin{center}\small
---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---
\end{center}
The extraordinary session on 31 August was arranged on receiving news that Professor \textsc{Parrot} would be observing variations in magnetic declination at the North Cape that day (and on some preceding days). An invitation to take part was therefore circulated as far as the short notice allowed. This brought in some quite interesting series of observations, but we have yet to learn of the observations from the North Cape itself. ---\quad---\quad---\quad---\quad---\quad---\quad---

For the November session the usual arrangement was changed and the session moved to the 13th. This followed a conversation with Mr.\ von \textsc{Humboldt} about the possibility that unusual magnetic movements might also occur on the days of the month that in several earlier years had been marked by an extraordinary number of shooting
\SourceLeaf{583}stars. This expectation was not borne out, however, in that the magnetic movements during those twenty-four hours, though very considerable, were no greater than in many earlier sessions at any other time of year. On the preceding and the following evening, by contrast, very strong and rapidly changing anomalies in magnetic declination were observed at several sites. But we have no grounds for assuming a connection between those anomalies and the shooting stars, since the anomalies are simply the usual accompaniments of the northern lights, and very brilliant northern lights did indeed occur on both those nights\expandafter\def\csname HistoricalNoteText583\endcsname{We have received the magnetic observations for 12 November from Uppsala, Leipzig, Breslau and Milan, and for 14 November from Uppsala, Dublin, Berlin, Breslau and Milan. At some points the resemblance between the movements is unmistakable, while in others it is only faintly discernible. Here, however, a point already noted on another occasion bears repeating. Under such circumstances the movements change far too rapidly for observations taken at five-minute intervals, let alone at still longer intervals, to give a faithful picture of them.}\HistoricalNote{583}.
\begin{center}\small
---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---
\end{center}
In the July, August and November sessions the variations in intensity at Göttingen were now also observed in full with the bifilar magnetometer. The tables do not give the directly observed scale readings themselves. but their differences from the largest value that occurred in each session. Since the transverse position used in the first two sessions was the one in which increasing scale readings correspond to decreasing intensities, the numbers here indicate by how much each intensity exceeded the smallest intensity of the session, measured in units of which the smallest intensity itself amounted to 22000 in the July session. For the time being, as long as such observations are made at only one site, there is no need to give the \textit{absolute} value of the scale divisions with the utmost precision. For the August session, therefore, no new determinations were made for that purpose. They were made before the November session, however. The change in the absolute number is connected with the loss of magnetism the bar suffered in the four months. It must be noted, though, that in the November session the numbers mean
\SourceLeaf{584}how much smaller each intensity is than the largest, the latter itself being taken as $=18290$. For in that session the bar was in the opposite transverse position, in which intensity and scale readings increase together. To give the numbers a consistent meaning, the individual scale readings observed directly would therefore have had to be compared with the minimum rather than with the maximum. This was overlooked by mistake.

The observed changes in intensity are plotted in the plates ---\quad---\quad---\quad---. They are shown first in one curve, below which the curve for the simultaneous changes in declination at Göttingen is repeated. This makes the observation made above [p.\ 365 of this volume] evident to the eye, namely that when there are strong disturbances of declination there are usually also strong anomalies in intensity. Second, the course of the changes in both elements is also combined in one curve, which gives a visual picture of the changes in the horizontal component of the Earth’s magnetic force during each session. To avoid confusion from the many crossings, however, the movements of the July and August sessions had to be drawn in two pieces and those of the November session in three. For greater ease of inspection, one half of each piece is drawn with solid lines and the other half with dots. After what was already said above [p.\ 366 of this volume], these plots will require no further explanation.

Only a few further remarks on the results themselves can find a place here. The extraordinarily close resemblance of the simultaneous declination movements at different sites, usually down to the finest shades of difference, is confirmed again here just as beautifully as in the previous year’s observations. Yet considerable differences can now also be discerned here and there, especially in the sessions in which the observations cover a still wider area, although that area still seems too small and the number of sites far apart too few to warrant any conclusions yet about where the causes of the individual movements are located. A closer examination of some individual movements, especially from sessions in which changes in intensity were observed at Göttingen at the same time, could indeed give rise
\SourceLeaf{585}to all sorts of remarks and even general reflections. We would, however, leave these to our readers and add this reminder instead. Where any dissimilarities appear, the external circumstances must first be considered carefully before the dissimilarities are made the basis of daring conjectures. One example is the small rise noticed in the plots of the August session ---\quad---\quad---\quad--- at $18^{\mathrm u}5'$ at most of the observing sites, most strongly at the northernmost, Uppsala. Its absence at Dublin, or the fact that only a faint trace of it can be seen there, is indeed remarkable, since there is no reason to doubt the correctness of the observation itself. It would give us occasion for interesting reflections, especially when considered together with its full manifestation at Göttingen ---\quad---, if it were at all appropriate to go into such matters already here. But the fact that this rise is also absent at Copenhagen has absolutely no significance, because observations in Copenhagen were made only every 10 minutes in this session, so there was no observation at all at $18^{\mathrm u}5'$.

We refrain here from commenting on the labyrinthine forms that the magnetic observations present when the movements of declination and intensity are combined in one curve ---\quad---\quad---\quad---\quad---, solely because there is good reason to hope that much richer material will soon be available. Anyone who would like to consider them independently in the meantime need at least feel no hesitation on account of doubts about the reality of the movements of intensity indicated by the bifilar magnetometer. Indeed, such doubts have become quite untenable. As early as the March session of the present year, 1838, the simultaneous movements of intensity were observed with similar bifilar instruments at \textit{three other sites} as well as in Göttingen, and they showed an agreement just as admirable as the one we have been accustomed to finding for four years in the movements of declination. Further details, however, will have to wait for the publication of the results of the observations of 1838.

%
\SourceLeaf{586}\pdfbookmark[1]{Astronomische Nachrichten No. 417. 1841. February 9.}{en-nachrichten-417}
\begin{center}\small\textsc{Schumacher}.\quad Astronomische Nachrichten No.\ 417.\quad 1841.\quad February 9.\end{center}

I recently read in a newspaper that the American naval captain \textsc{Wilkes} had come fairly close to
\begin{center}\textit{the magnetic south pole}\end{center}
and that at $67^0\;4'$ south latitude and $147^0\;30'$ longitude (doubtless east of Greenwich) he had found the magnetic declination to be $12^0\;35'$ east and the inclination $87^0\;30'$. On this basis, and after a quick calculation, I would provisionally place the actual pole
\begin{center}at $70^0\;21'$ south latitude,\qquad $146^0\;17'$ longitude.\end{center}
This position is much nearer the one my theory gave [p.\ 163 of this volume] than I myself had expected. The actual pole, as I had supposed there, farther north than the one calculated from the theory. But the difference in latitude amounts to only one third of the difference I was prepared for after looking at the observations from Hobarttown. The actual pole likewise lies farther west than the one calculated from the theory, and here the difference is almost exactly the size I had presumed in that passage. It is unnecessary to remark that at these high latitudes a difference of six degrees of longitude amounts to only as much as two degrees of latitude.

%
\clearpage
\SourceLeaf{587}\pdfbookmark[0]{Reviews of Works by Other Authors.}{en-anzeigen-nicht-eigner}\hypertarget{en-anzeigen-nicht-eigner}{}\zlabel{en-anzeigen-nicht-eigner}
\thispagestyle{empty}
\vspace*{35mm}
\begin{center}
{\LARGE REVIEWS}\par\vspace{16mm}
{\large OF WORKS BY}\par\vspace{16mm}
{\LARGE OTHER AUTHORS.}
\end{center}
\clearpage
\SourceLeaf{589}\fancyhead[L]{\small REVIEWS OF WORKS BY OTHER AUTHORS.}
\pdfbookmark[1]{On Dalton’s Theory. 1830.}{en-daltonsche-theorie}
\begin{center}\small Göttingische gelehrte Anzeigen.\quad 1830 December 11.\end{center}

\textit{On \textup{\textsc{Dalton}}’s Theory, by \textup{J. F.\ \textsc{Benzenberg}.} Düsseldorf, \textup{1830.} Published by J. E.\ Schaub.} (192 pages in 8vo, with three lithographed plates).

Few physicists have so far accepted the hypothesis put forward by \textsc{Dalton}, that the different gases composing atmospheric air exert no pressure at all on one another but constitute as many atmospheres, as it were independent of one another. Among those who have accepted it, however, Mr.\ \textsc{Benzenberg} stands out particularly for the tireless and heartfelt zeal with which he has defended that hypothesis for nearly twenty years. In particular, he found an important argument \textit{for} \textsc{Dalton}’s hypothesis in \textsc{Daubuisson}’s trigonometric and barometric measurement of the height of Monte Gregorio. Clearly, if \textsc{Dalton}’s hypothesis is true, barometric measurements of heights must be calculated differently than under the usual theory. For Monte Gregorio, which is 5260 feet high, Mr.\ \textsc{Benzenberg} found that the first calculation gave a result 16 feet smaller than the other one. The latter result exceeded that of the trigonometric measurement by very nearly the same amount. Thus, according to Mr.\ \textsc{Benzenberg}’s calculation, adopting \textsc{Dalton}’s hypothesis would remove the difference almost entirely. Mr.\ \textsc{Benzenberg} first published these calculations in \textsc{Gilbert}’s Annalen der Physik in 1812 and subsequently
\SourceLeaf{590}presented them repeatedly elsewhere. Mr.\ \textsc{Benzenberg} also discussed other branches of physics connected with \textsc{Dalton}’s way of thinking, such as acoustics and eudiometry. His aim was less to seek arguments \textit{for} the hypothesis there than to combat the arguments that can be, and have been, drawn from them against it. All of this is presented together again in the present work.

The recognition. that these efforts have received from physicists and mathematicians seems to have fallen short, at least where those abroad are concerned. Mr.\ \textsc{Benzenberg} relates in his preface that during his stay in Paris in 1815 he could find no copy of \textsc{Gilbert}’s Annalen at the library of the Institute, and that the copy at the great Royal Library was uncut. He says that he spoke with \textsc{Laplace} about his theory for calculating barometer heights under \textsc{Dalton}’s hypothesis, but that this great geometer was already old at the time.

German physicists, however, cannot fairly be accused of having ignored the subject. In the article Atmosphere in the new edition of the dictionary of physics, we read that ‘Mr.\ \textsc{Benzenberg} is the most distinguished, thorough and zealous defender of \textsc{Dalton}’s theory, that heights are calculated more accurately with its application than without it, and that this provides strong evidence that the theory is correct.’

But the author of this article seems never to have \textit{checked} \textsc{Benzenberg}’s calculations. All the numbers were simply copied from \textsc{Gilbert}’s Annalen. The same applies to what is said of those calculations in the article Measurement of Heights in the dictionary just mentioned. Perhaps the authors of both articles regarded checking as less essential because, as they placed less trust than Mr.\ \textsc{Benzenberg} in barometric measurements of heights generally, they did not in the end acknowledge the force of his calculations as evidence. The author of the first article, to be sure, thereby partly retracts what was quoted above.

The present review cannot aim to develop our own view of whether \textsc{Dalton}’s hypothesis itself is tenable. Instead we confine ourselves to what Mr.\
\SourceLeaf{591}\textsc{Benzenberg} has put forward again in the present work in support of it, and in particular to his calculation of barometric measurements of heights.

First of all, it seemed necessary to check whether \textsc{Benzenberg}’s calculation itself was correct. To our surprise, it turned out that the calculation is wrong, and that a correctly performed calculation gives exactly the opposite result.

We shall have to demonstrate this in some detail here and far enough to enable everyone to judge for themselves, all the more because the issue is less an error of calculation in the strict sense than an error in reasoning.

On the second and third pages of the book we find two tables, each of three columns, which we must examine one by one. (The same tables appear in \textsc{Gilbert}’s Annalen der Physik, vol.\ 42, pp.\ 163 and 164.)

The first column gives, according to \textsc{Dalton}, the amounts in 100 parts of dry atmospheric air:
\begin{center}
\begin{tabular}{lclrl}
Nitrogen & .\quad .\quad . & as & $78.93$ & parts\\
Oxygen & . & — & $21.00$ & —\\
Carbon dioxide & & — & $0.07$ & —
\end{tabular}
\end{center}
all by volume. (The book itself has $21.90$ in place of the second number, which is an obvious printing error.)

The second column gives the specific gravities
\begin{center}
\begin{tabular}{lcr}
of nitrogen & .\quad .\quad . & $0.9691$\\
of oxygen & .\quad . & $1.1148$\\
of carbon dioxide & & $1.5000$
\end{tabular}
\end{center}
with that of ordinary atmospheric air taken as unity. The first and third numbers are taken from \textsc{Biot}. As he says himself, Mr.\ \textsc{Benzenberg} calculated the second ‘so that the mixture has exactly the weight of dry atmospheric air given by \textsc{Biot}, namely $\frac{1}{10493}$ of that of mercury at $0^0$ Réaumur and at a pressure of 28 inches.’ We can see that Mr.\ \textsc{Benzenberg} had not made clear to himself what he actually meant to calculate here, since what he has just stated is extraneous to \textit{this} calculation. Clearly the sole aim was to give
\SourceLeaf{592}the mixture a specific gravity of 1. In any case, this lack of clarity has no further effect here. The calculation, however, was not performed very accurately. The stated data give a specific gravity for oxygen gas different from $1.1148$, namely $1.11447$. This error. is, however, quite insignificant.

The third column gives the parts by \textit{weight} of the individual gases contained in 100 parts of dry air, namely
\begin{center}\begin{tabular}{lcrl}
Nitrogen & .\quad .\quad . & $76.49$ & parts\\
Oxygen & . & $23.41$ & —\\
Carbon dioxide & & $0.10$ & —
\end{tabular}\end{center}
These numbers are obviously just the products of the numbers in the first column and the corresponding numbers in the second.

The fourth column gives the height at which each individual atmosphere would hold the barometer (assuming \textsc{Dalton}’s hypothesis is correct), or the share of the total pressure, with the latter taken as a mercury column of $27.76$ inches for dry air. Mr.\ \textsc{Benzenberg}’s numbers are
\begin{center}\begin{tabular}{llcrl}
for the & nitrogen atmosphere & .\quad .\quad . & $21.2326$ & inches\\
—\quad — & oxygen atmosphere & . & $6.4986$ & —\\
—\quad — & carbon dioxide atmosphere & & $0.0278$ & —
\end{tabular}\end{center}
We shall return to the calculation of this column in a moment.

The fifth column gives the specific gravities of the gases relative to mercury at the freezing point and at a pressure of 28 inches of mercury. These numbers, namely $\frac{1}{10830}$, $\frac{1}{9414}$ and $\frac{1}{6997}$ respectively, are simply the products of the numbers in the second column and $\frac{1}{10495}$.

The sixth column is headed only \textit{Constant Number.} But we can see that what is meant is the so-called subtangent, or the height a hypothetical atmosphere of uniform density equal to that of the actual atmosphere at the bottom would have to reach to exert the same pressure. For ordinary dry air this number is therefore the product of 10495 and 28 inches, or $24488\frac{1}{3}$ feet. For the three separate atmospheres as \textsc{Dalton} conceives them, the numbers will likewise be the products of 28 inches and the denominators of the fractions in the fifth column. More simply, they can be found by dividing $24488.33$ feet by the numbers in the second column. We set out these numbers here,
\SourceLeaf{593}both as Mr.\ \textsc{Benzenberg} gives them and as they follow from a more precise calculation
\begin{center}\begin{tabular}{lcrlrl}
& & \multicolumn{2}{c}{from Mr.\ \textsc{Benz}.} & \multicolumn{2}{c}{from more precise calc.}\\
Nitrogen & .\quad . & $25270$ & feet & $25269.15$ & feet\\
Oxygen & . & $21966$ & — & $21973.01$ & —\\
Carbon dioxide & & $16326$ & — & $16325.56$ & —
\end{tabular}\end{center}

None of the objections raised so far against Mr.\ \textsc{Benzenberg} is of any consequence. We now come to the essential point, the way the fourth column was calculated. Mr.\ \textsc{Benzenberg} gives no explanation at all of \textit{how} he made the calculation. He merely says that these are examples of partnership arithmetic. It is easy to see, however, that he simply made the numbers in the fourth column proportional to those in the third, or derived the former from the product of $27.76$ inches and the following numbers.
\begin{center}\begin{tabular}{rl}
$0.7649$ & for nitrogen\\
$0.2341$ & for oxygen\\
$0.0010$ & for carbon dioxide
\end{tabular}\end{center}

And this is incorrect.

For in \textsc{Dalton}’s hypothesis, the total pressure of the nitrogen atmosphere relative to that of the oxygen atmosphere follows the \textit{compound} ratio of the shares by weight that the two gases have in the lowest cubic foot of mixed air and of their respective subtangents. The shares by weight alone would give the wrong ratio. The pressures must therefore be proportional to the \textit{products} of the numbers in the third and sixth columns, or equivalently to the quotients obtained by dividing the numbers in the third column by those in the second, hence simply to the numbers in the first column.

A little reflection makes this clear in itself, for the meaning of the numbers in the first column can also be expressed as follows. The nitrogen contained in a volume of 100 parts of ordinary dry air at the bottom of the atmosphere would, taken on its own at the same pressure as that air, occupy a space of only $76.93$ parts, and the same
\SourceLeaf{594}holds for the other gases. Thus, with each of these three gases now spread throughout the space of 100 parts and regarded as independent of the others, the mercury pressures that they each balance are in the following ratio
\begin{center}\begin{tabular}{rl}
$78.93$ & for nitrogen\\
$21.00$ & for oxygen\\
$0.07$ & for carbon dioxide.
\end{tabular}\end{center}

We can see, then, that in his fourth column Mr.\ \textsc{Benzenberg} apportioned the total pressure of $27.76$ inches incorrectly. The correct numbers are
\begin{center}\begin{tabular}{rlll}
$21.9110$ & inches & for & nitrogen\\
$5.8296$ & — & — & oxygen\\
$0.0194$ & — & — & carbon dioxide.
\end{tabular}\end{center}
The numbers in the fourth and sixth columns are the quantities from which the pressure of the atmosphere at any height must be calculated under \textsc{Dalton}’s hypothesis. Naturally, the corrected values therefore give different results.

\Needspace{10\baselineskip}
We have taken the trouble to carry out this calculation for several heights. The following table gives the results.
\begin{center}\begin{tabular}{r|r|r|r}
& \multicolumn{3}{c}{Barometer height in inches}\\
\multicolumn{1}{c|}{Height} & \multicolumn{1}{c|}{under usual} & \multicolumn{2}{c}{under \textsc{Dalton}’s hypothesis}\\
\multicolumn{1}{c|}{feet} & \multicolumn{1}{c|}{theory} & \multicolumn{1}{c|}{our calc.} & \multicolumn{1}{c}{Mr.\ \textsc{Benz}.’s calc.}\\\hline
$5000$ & $22.6332$ & $22.6350$ & $22.6179$\\
$10000$ & $18.4532$ & $18.4589$ & $18.4314$\\
$15000$ & $15.0452$ & $15.0555$ & $15.0221$\\
$20000$ & $12.2666$ & $12.2814$ & $12.2458$
\end{tabular}\end{center}

For the barometer heights under the usual theory we have used the numbers from our own calculation here. The values Mr.\ \textsc{Benzenberg} calculated for the same heights, also under the usual theory (p.\ 12), differ somewhat in some cases. We can vouch for the correctness of our calculation.

Thus the barometer heights under \textsc{Dalton}’s hypothesis differ from those under the usual theory by the following amounts.
\SourceLeaf{595}\begin{center}\begin{tabular}{rl|rl|rl}
& & \multicolumn{4}{c}{Difference in barometer height}\\
\multicolumn{2}{c|}{Height} & \multicolumn{2}{c|}{our calc.} & \multicolumn{2}{c}{Mr.\ \textsc{Benz}.’s calc.}\\\hline
$5000$ & feet & $+0.0018$ & inches & $-0.0153$ & inches\\
$10000$ & — & $+0.0057$ & — & $-0.0218$ & —\\
$15000$ & — & $+0.0103$ & — & $-0.0231$ & —\\
$20000$ & — & $+0.0148$ & — & $-0.0208$ & —
\end{tabular}\end{center}

At a given height, \textsc{Dalton}’s hypothesis therefore gives a higher barometer reading than the usual theory, contrary to Mr.\ \textsc{Benzenberg}’s view that it gives a lower one. Correspondingly, a given barometer reading yields a greater height under that hypothesis, whereas his conclusion gives a smaller one. For Monte Gregorio he gives a difference of $-16$ feet. The correct difference is $+2$ feet. At lower heights the difference is very nearly proportional to the square of the height. A straightforward consideration could easily have predicted this \textit{a priori}, but for brevity we shall leave it undeveloped here. Mr.\ \textsc{Benzenberg}’s differences, by contrast, are nearly proportional to the heights themselves when these are small. That alone was enough to show that they were incorrect. The numerical calculation above, moreover, was carried out for dry air only. Taking water vapour into account would change the relative differences very little.

We add a few remarks to this account.

I.\quad Our result is that the difference between the barometer height under \textsc{Dalton}’s hypothesis and that calculated in the usual way is \textit{positive} and, at moderate heights, becomes nearly proportional to their squares. This is a general result and is independent of the assumed specific gravities of the individual gases that make up the mixed air. It would therefore be futile to expect a more favourable result from other values of these specific gravities.

II.\quad As early as 1807, \textsc{Tralles} gave a correct account of how to calculate barometer heights under \textsc{Dalton}’s hypothesis. Even a cursory look shows that his result agrees fully with ours in essentials. It is therefore surprising that the author of one of the articles in the dictionary of physics mentioned above claims that \textsc{Tralles} finds very nearly the same difference as Mr.\ \textsc{Benzenberg}. In fact, it differs both in sign and in the law it follows. At moderate
\SourceLeaf{596}heights the proportionality is to the square of the height. It does not hold for the height itself. Perhaps this oversight is due to a misprint, though one easily recognised as such. In \textsc{Tralles}’s paper (\textsc{Gilbert}’s Annalen, vol.\ 27, p.\ 445), $\frac{B}{b+\beta}$ appears once in place of $\frac{b+\beta}{B}$. Yet the fraction is given correctly again where it is applied to a specific example (same page, bottom line), and the difference is entered with the correct sign on the following page. Still more surprising is that Mr.\ \textsc{Benzenberg} failed to compare the result of his predecessor, known as a thorough mathematician, with his own, to which it is entirely opposed. One would indeed suppose that Mr.\ \textsc{Benzenberg} did not know the paper at all, were it not for his explicit mention of it, though he merely dismisses it on p.\ 15. ‘Mr.\ \textsc{Tralles} used algebraic calculation. This is unnecessary. If you picture four barometers, you can do it by the rule of three, and you need no learning at all’. This principle, which Mr.\ \textsc{Benzenberg} has loudly professed on many occasions — we shall leave aside whether they were always the right ones — may be granted in the present case, and our account itself may then serve to confirm it, if we have managed to make it sufficiently clear.

III.\quad Trying to remove the discrepancy between the barometric and trigonometric measurements of Monte Gregorio by means of \textsc{Dalton}’s hypothesis is futile (under it the discrepancy even increases by two feet). It is thus an established fact that one or both measurements lack the accuracy Mr.\ \textsc{Benzenberg} thought he could ascribe to them. In our view, all three possible sources of error may have played a part. First, the fluctuations in the measured barometer heights themselves. Second, the constant used in the calculation, which Mr.\ \textsc{Benzenberg} had based on \textsc{Biot}’s weighing of atmospheric air. It can probably be determined much more reliably by making appropriate use of numerous mountain heights measured both barometrically and trigonometrically. Third, the trigonometric measurement of Monte Gregorio itself may also have contributed to the discrepancy, since we cannot fully agree with Mr.\ \textsc{Benzenberg}’s judgment that its accuracy is unsurpassable. The determination of the dist\SourceLeaf{597}ance from the summit to the station at the foot of the mountain was based on only a short baseline. Its length (670 metres) does seem to have been measured with great care (four days were spent on it), but the angle opposite it (only $6^0\;14'$) was obtained solely by inference from the other two angles, with no measurement of its own. Such a procedure always requires great caution even when excellent instruments are used. Yet \textsc{Daubuisson}’s angle-measuring instrument, a \textsc{Lenoir} repeating circle eight inches in diameter, seems to have been a very mediocre one. We see that among the ten repetitions that make up the angle measurements at each of the two stations, the individual pairs on one occasion give differences of more than a minute for the single angle. Nor does \textsc{Daubuisson} say anything about the nature of the signals he used as targets, so we cannot judge how precisely they could be sighted for the intersection or whether there might have been an unfavourable phase of illumination. An error of half a minute in the inferred third angle would already change the measured height by seven feet. — We may leave the matter there, for the explanation of the discrepancy is quite immaterial to the present question. It is enough that \textsc{Dalton}’s hypothesis can contribute nothing to it.

%
\Needspace{22\baselineskip}\vspace{6mm}
\pdfbookmark[1]{Practical Instructions for Making Artificial Magnets.}{en-fischer-magnete}
\begin{center}\small Göttingische gelehrte Anzeigen.\quad 1832.\quad September 10.\end{center}

\textit{Practical instructions for making and assembling artificial magnets to best advantage, especially horseshoes, straight bars, compass needles and other needles, together with the latest discovery for giving them the greatest attractive force, for naturalists, physicians, seafarers, technicians and all other kinds of metalworkers, by \textup{\textsc{Friedrich Fischer}}, teacher and practising technician. Heilbronn.\ \textup{1833.} At Class’s bookshop.} (58 pages in 8vo. With two lithographed plates.)

Of the many phenomena exhibited by magnetic force, artificial magnets carrying heavy loads especially excite the admira\SourceLeaf{598}tion of enthusiasts, the magnets weighing only a very small fraction of their loads. It is of only secondary scientific interest, however, and barely rates a few words in the most comprehensive recent work on physics. Designing the artificial magnets in horseshoe form best suited to that purpose is therefore seen less as the physicist’s business than as a matter for people who make a living from it and sometimes offer for sale supposedly new methods of their own under a seal of secrecy. A recent case of this kind prompted the author of the present short work to make experiments of his own, and it is to his credit that he publishes the results without reserve or secretiveness. By far the greater part of the work is devoted to artificial horseshoe magnets. Their most advantageous proportions, the selection and treatment of the steel, and the stroking methods to be used are described in an intelligible way. Enthusiasts can be assured that by following the instructions they can always obtain such magnets with a very high load-bearing capacity.

The reviewer would confine himself to recommending the present work were it not that the very stroking methods used by the author prompt a few remarks of his own. These methods are presumably what is meant by the latest discovery mentioned in the title, although the author himself admits that they may already be known elsewhere. The remarks may be regarded as a supplement of some importance to \textsc{Coulomb}’s experiments on the methods of \textsc{Knight}, \textsc{Duhamel}, \textsc{Michell}, \textsc{Canton} and \textsc{Aepinus}, all well known to physicists.

To induce magnetism in a horseshoe magnet that is being made, the author uses an existing magnet of the same shape. His procedure consists of two operations performed in succession, in both of which the two poles always stroke at the same time. In the first, one pole of the stroking magnet follows the other along its path. In the second, one pole is guided along one arm and the other along the other, from the bend towards the end. There is no need to specify the requisite arrangement of the poles here. Before the second operation the author also advises warming the magnet to be stroked and continuing the work until it has cooled.

\SourceLeaf{599}It is easy to see that the first operation is exactly the double touch invented by \textsc{Michell}. The second operation, by contrast, agrees in essentials with \textsc{Duhamel}’s procedure, except that the separate straight bars (or bundles of bars) used by \textsc{Duhamel} for stroking offer some advantages for producing stronger magnetism that are lost when a single horseshoe magnet is used (especially because one cannot start at the middle of the bend). As is well known, \textsc{Canton}’s method consists solely of combining the methods of \textsc{Michell} and \textsc{Duhamel}. The author’s procedure is thus essentially \textsc{Canton}’s with the modifications that naturally come with using a horseshoe-shaped stroking magnet. Its only genuinely new feature is the preliminary warming, whose effectiveness will probably need further confirmation. In some experiments of his own, the reviewer found no particular effect from it at all.

What especially deserves notice here, however, is that physicists, following \textsc{Coulomb}’s lead, do not consider \textsc{Canton}’s method any improvement at all. In that celebrated physicist’s judgment the intensity of the magnetism induced is always determined solely by the method applied last, so preceding it with \textsc{Michell}’s way of stroking is entirely superfluous. On the other hand, it is clear from our author’s remarks that he regards the combination of his two operations as essential. The reviewer readily acknowledges that these remarks, which bear the stamp of an unassuming devotion to truth, first led him to doubt the general validity of the principle underlying \textsc{Coulomb}’s judgment. A great many experiments using distinctive means of testing, which afford the greatest precision and will be described elsewhere, have fully justified this doubt.

As is well known, the improvement to \textsc{Michell}’s stroking method that we owe to \textsc{Aepinus} is by far the most effective. With somewhat thicker pieces of steel, every other method, including \textsc{Duhamel}’s, falls well short of it. \textsc{Coulomb}’s experiments have put this beyond all doubt. Physicists therefore use \textsc{Aepinus}’s method exclusively to magnetise such pieces of steel as strongly as possible. The result consistently obtained in the reviewer’s experiments mentioned above is therefore striking, and unexpected on the assump\SourceLeaf{600}tions accepted until now. Steel magnetised as strongly as possible by \textsc{Aepinus}’s method invariably gains considerable strength when it is \textit{afterwards} stroked repeatedly by \textsc{Duhamel}’s procedure, even though the latter alone can produce considerably less strength than \textsc{Aepinus}’s method. The reviewer confines himself here to reporting the fact and leaves aside the attempt at an explanation, which in any case suggests itself fairly readily. Although these observations were made directly only in magnetising straight bars, there can be no doubt that the combination of \textsc{Aepinus}’s and \textsc{Duhamel}’s methods must likewise induce the strongest possible magnetism in horseshoe-shaped laminations. Some special arrangements are then needed if the combination is to be carried out conveniently in its unmodified form. Anyone who is unwilling to make those arrangements or has no suitable straight bars at hand will still obtain very great strength, even with somewhat thicker laminations, by using a horseshoe-shaped stroking magnet as the author directs. The strength will fall short of the maximum attainable. The magnet is also quite easy to handle.

What the author says about magnetising straight bars is limited to the operations to be performed if one wants to stroke them with a horseshoe magnet. This gives considerable strength, though the sequence of \textsc{Aepinus}’s and \textsc{Duhamel}’s methods mentioned above gives still greater strength and leaves nothing to be desired in ease of use either.

The author recommends storing magnetised straight bars by laying them on top of one another with like poles together. This is entirely inadvisable if they are to retain as much of their strength as possible. It is best to lay them side by side in pairs a short distance apart, with unlike poles adjacent, and to place keepers of very soft iron of suitable length against them.

%
\SourceLeaf{601}\Needspace{22\baselineskip}\vspace{6mm}
\pdfbookmark[1]{Results of the Observations of the Magnetic Association in 1836.}{en-resultate-1836-anzeige}
\begin{center}\small Gottingische gelehrte Anzeigen.\quad 1837.\quad June 29.\end{center}

\textit{Results of the observations of the Magnetic Association in the year \textup{1836.} Edited by \textup{\textsc{Carl Friedrich Gauss}} and \textup{\textsc{Wilhelm Weber}}. Göttingen \textup{1838.} Published by Dieterich’s bookshop.} (124 pages in 8vo, with 10 lithographed plates.)

The title of this work identifies only part of its contents, namely the part that gave rise to the work in the first place. These pages have already mentioned several times the association that has formed over the past several years to observe some of the most interesting phenomena of terrestrial magnetism simultaneously at specified times agreed in advance (1834.\ Aug.\ 9. and 1835.\ March 7.\ [pp.\ 518, 529 of this volume]). There is therefore no need to repeat what is known. A large number of places within and outside Germany already take part in this association, and the number continues to increase. The ever more abundant results could no longer be communicated solely by private correspondence. Publication in print had become a necessity for those taking part directly. It was also needed so the results could become the common property of all who take an interest in the natural sciences. At the same time, publication offers the most suitable opportunity to discuss subjects gradually in separate shorter and longer papers issued with it. These include matters directly related to the immediate subject, or indirectly related, such as the instruments, their adjustment and use. as well as other matters that may contribute in any way to a more rigorous scientific foundation for the theory of magnetism and galvanism.

The present first instalment contains graphical representations of the observations of magnetic variation at six scheduled times on just as many lithographed plates, with 46 curves in all from fourteen different observing sites, and the numerical observations themselves for the last three scheduled times. Apart from a historical introduction, however, the larger part of the work consists of the
\SourceLeaf{602}following papers. I. Remarks on the design of magnetic observatories and a description of the instruments to be installed in them. Many readers will be pleased to find that the costs and prices are given too. II. The procedure to be used at the scheduled observation times. III. Extract from three years of observations of magnetic declination at Göttingen. IV. Description of a small apparatus for travellers to measure the intensity of terrestrial magnetism in absolute measure. V. Explanations of the plots (provided here) and numerical readings for the scheduled observations.

The other four lithographed plates give a site plan of the Göttingen magnetic observatory, a perspective view of the observation hall and the instruments installed in it, its floor plan, and accurate illustrations of all the individual parts of the magnetometer.

%
\Needspace{20\baselineskip}\vspace{6mm}
\pdfbookmark[1]{The New Arrangements at the Mathematical and Physical Institute in Marburg.}{en-gerling-institut-1842}
\begin{center}\small Göttingische gelehrte Anzeigen.\quad 1842.\quad April 4.\end{center}

Professor \textsc{Gerling} in Marburg, a correspondent of the Royal Society of Sciences, wrote to Privy Councillor \textsc{Gauss} with a report on
\begin{center}\textit{the new arrangements at the mathematical and physical institute there.}\end{center}
We are all the more pleased to give an extract from that report here because the arrangements take account of the ordinary needs of teaching as well as of science itself, and the premises offer several distinctive features.

Since last autumn the institute has occupied a state building known as the Dörnberger Hof, which was remodelled and assigned to the university by order of His Highness the Electoral Prince and Co-Regent. In addition to the lecture hall, the second floor has four well-lit halls, a smaller room that can be darkened for optical experiments, and two separate workrooms. The instruments are set out with ample space so that each one can be used directly in its place without preventing or
\SourceLeaf{603}interfering with the simultaneous use of others, and so that students who are so inclined and sufficiently prepared can carry out exercises of their own conveniently. The institute already has a substantial stock of physical apparatus, which is further completed and enlarged every year. With the connecting doors open, these rooms provide an unobstructed straight line 150 feet long, an advantage of real value for a variety of purposes.

The director’s official residence is on the third floor. The institute also has its own workshop and forge, which have been placed on the ground floor.

For experiments that must be carried out in the open air, there is ample opportunity both around the building and on the platform of a tower founded on the rock and directly connected to it. The tower also offers an extremely valuable resource for certain kinds of physical work, namely an unobstructed drop of about 80 feet. To obtain this, square openings have been made in the floors of the three storeys of the tower and in the floor above the cellar (formerly a dungeon). On the upper platform, which is reached from the roof of the building by a spiral staircase, there is also an octagonal pavilion 15 feet in diameter, with a similar opening in its floor. which can be covered with a trapdoor or surrounded by a gallery, as circumstances require. The tower also contains a very solid wall nearly 20 feet high, which may offer important advantages on some occasions.

These arrangements also met a need that is felt particularly at a university with no observatory. Until now, for example, the time determinations that have become indispensable for so many kinds of physical work could there be obtained only by the time-consuming method of corresponding altitudes of the Sun. All that was needed was to arrange the doors and windows of the pavilion appropriately, so that all the required observations could be made there with the movable astronomical instruments, some of which the institute had long possessed. An \textsc{Ertel} portable transit instrument, for example, has a completely unobstructed range from its usual station, from horizon to horizon in the meridian, and from the western horizon to an easterly zenith distance of about 11 degrees in the prime vertical. The position of this site
\SourceLeaf{604}was determined by Professor \textsc{Gerling}’s trigonometrical survey of the Electorate, linked to the Hanoverian arc survey. We look forward eagerly to the publication of its details. The latitude is $50^0\;48'\;46''9$, and the longitude from Ferro $26^0\;26'\;2''3$.

Finally, one more arrangement deserves mention. It was considered essential to completing the whole plan. However exceptionally well the main building suited all the other purposes, it had the drawback that it was least suited, relatively speaking, to meteorological observations, since the considerably higher Schlossberg towers over it. Besides, for various purposes it remains very desirable to have two sites quite far apart yet accessible from each other. Both needs were met by converting an old turret on the highest point of the Schlossberg, 1900 feet away in a straight line and about 100 feet higher, into a meteorological tower. This made it possible, among other things, to set up a lightning conductor for observations away from the town and thus to eliminate every conceivable danger. It also made it possible, for example, to carry out experiments there in the near future relating to magnetic telegraphy.

%
\clearpage
\SourceLeaf{605}\pdfbookmark[0]{Manuscript Papers.}{en-handschriftlicher-nachlass}\hypertarget{en-handschriftlicher-nachlass}{}\zlabel{en-handschriftlicher-nachlass}
\thispagestyle{empty}
\vspace*{35mm}
\begin{center}
{\large MANUSCRIPT}\par\vspace{20mm}
{\LARGE PAPERS.}
\end{center}
\clearpage
\SourceLeaf{607}\fancyhead[L]{\small MANUSCRIPT PAPERS.}
\pdfbookmark[1]{On the Mathematical Theory of Electrodynamic Effects.}{en-electrodynamische-wirkungen}
\begin{center}
{\large ON THE MATHEMATICAL THEORY}\par\vspace{3mm}
{\large OF ELECTRODYNAMIC EFFECTS.}
\end{center}
\begin{center}[1.]\end{center}
The general fundamental law for the \textit{intensity in the individual parts of a galvanic current system} can be reduced to the following conception.

It is enough to consider wires of equal thickness, since differences in thickness can be accounted for by using different numbers of wires. For example, if a wire were of thickness $=2$ in one part and $=3$ in another, one could substitute the system
\begin{center}\resizebox{.62\linewidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (1254,184);
\begin{pgfinterruptboundingbox}
\draw[line width=2bp] (30,65) -- (43,65);
\draw[line width=2bp] (396,65) -- (407,65);
\draw[line width=2bp] (422,65) -- (440,65);
\draw[line width=2bp] (477,65) -- (493,65);
\draw[line width=2bp] (498,65) -- (517,65);
\draw[line width=2bp] (30,118) -- (48,118);
\draw[line width=2bp] (61,118) -- (80,118);
\draw[line width=2bp] (88,118) -- (110,118);
\draw[line width=2bp] (134,118) -- (168,118);
\draw[line width=2bp] (174,118) -- (202,118);
\draw[line width=2bp] (218,118) -- (243,118);
\draw[line width=2bp] (257,118) -- (270,118);
\draw[line width=2bp] (280,118) -- (535,118);
\draw[line width=3bp] (566,37) -- (585,37);
\draw[line width=3bp] (630,37) -- (1217,38);
\draw[line width=3bp] (569,93) -- (1221,94);
\draw[line width=3bp] (550,150) -- (1221,151);
\draw[line width=2.1bp,dash pattern=on 9bp off 6bp] (550,39) -- (550,145);
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}\end{center}
shown here.

The question, then, is the intensity at each point in a system of lines joined into a network like this.
\begin{center}\resizebox{.63\linewidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (1170,421);
\begin{pgfinterruptboundingbox}
\draw[line width=2.2bp] (262,367) -- (58,208) -- (260,60) -- (407,210) -- (262,367);
\draw[line width=2.2bp] (260,60) -- (262,367);
\draw[line width=2.2bp] (260,60) -- (1104,206) -- (407,210);
\draw[line width=2.2bp] (262,367) -- (706,339) -- (1104,206);
\draw[line width=4bp] (691,307) -- (707,369);
\draw[line width=4bp] (701,305) -- (718,365);
\node[inner sep=0pt,outer sep=0pt] at (259,390) {\scalebox{3.9}{\ensuremath{1}}};
\node[inner sep=0pt,outer sep=0pt] at (37,206) {\scalebox{3.9}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt] at (258,39) {\scalebox{3.9}{\ensuremath{3}}};
\node[inner sep=0pt,outer sep=0pt] at (416,187) {\scalebox{3.9}{\ensuremath{4}}};
\node[inner sep=0pt,outer sep=0pt] at (1122,201) {\scalebox{3.9}{\ensuremath{5}}};
\node[inner sep=0pt,outer sep=0pt] at (736,355) {\scalebox{3.9}{\ensuremath{0}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}\end{center}
In place of all these locations, one need consider only the points where more than 2 lines meet and the seats of force. At each point in the system the intensity has \textit{one} value, and at the seats of force it has \textit{two}.

\SourceLeaf{608}The general fundamental law is as follows. Suppose $A$ is an arbitrary point, $A',\ A'',\ A'''\,.\,.$ are points each joined to $A$ by a simple connection, and there is no point $B$ for which $AB$ is part of none of $AA',\ AA'',\ AA'''\,.\,.$ and contains none of them. For each point one must then assume something analogous to a height, with $a$ at point $A$, $a'$ at point $A'$, and so on. Then the following always holds
\[
0=\frac{a'-a}{AA'}+\frac{a''-a}{AA''}+\frac{a'''-a}{AA'''}+\,.\,.
\]
and the individual terms of this sum always express the current intensity in the individual parts.

\vspace{3mm}
The general solution to the preceding problem is as follows. Let $A^0,\ A^{n+1}$ be the two poles, $A',\ A'',\ A'''$ etc.\ $A^n$ the individual junctions of the system, and $\frac{1}{f^{\alpha,\beta}}$ the total resistance along the simple path from $A^\alpha$ to $A^\beta$. The denominator is thus to be set $=0$ when there is no direct connection between the points. Determine from the equations
\[
\begin{aligned}
(f^{1,0}+f^{1,2}+f^{1,3}+\,.\,.)p'-f^{1,0}p^0-f^{1,2}p''-f^{1,3}p'''-\text{etc.}&=0\\
(f^{2,0}+f^{2,1}+f^{2,3}+\,.\,.)p''-f^{2,0}p^0-f^{2,1}p'-f^{2,3}p'''-\text{etc.}&=0\\
(f^{3,0}+f^{3,1}+f^{3,2}+\,.\,.)p'''-f^{3,0}p^0-f^{3,1}p'-f^{3,2}p''-\text{etc.}&=0
\end{aligned}
\]
and so on,\quad together with the following
\[
p^0\ \text{arbitrary},\quad p^{n+1}=p^0+k,\quad k\ \text{denoting the generating force},
\]
the quantities $p',p'',p'''\,.\,.$. The strength of the current between $A^\alpha$ and $A^\beta$ is then
\[
=f^{\alpha,\beta}(p^\beta-p^\alpha)
\]

\vspace{3mm}
The fundamental principle can be stated even more simply as follows.

At every point there is a \textit{definite} pressure as soon as its value at \textit{one} point has been chosen arbitrarily. Two statements then suffice to express everything in equations.

I.\quad Let $A,\ B$ be two points with no junction between them, $P$ the sum of the forces between these points reckoned in the direction from $A$ to $B$, $\rho$ the total resistance between them, and $a,\ b$ the pressure values at those points. Then $\frac{a-b+P}{\rho}=$ the intensity of the current in the direction from $A$ to $B$.

\SourceLeaf{609}II.\quad The sum of the intensities of all the currents reckoned outward from one point (more than two at a junction) is $=0$.

\begin{center}[2.]\end{center}
In the diagram, let $a,b,c,d,e,f$ be the resistances in the marked sections, with the source of the current in $a$. Further, let
\begin{center}\resizebox{.28\linewidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (588,535);
\begin{pgfinterruptboundingbox}
\draw[line width=3bp] (321,38) .. controls (448.60,38) and (553,142.40) .. (553,270) .. controls (553,397.60) and (448.60,502) .. (321,502) .. controls (193.40,502) and (89,397.60) .. (89,270) .. controls (89,142.40) and (193.40,38) .. (321,38);
\draw[line width=2.5bp] (216,64) -- (320,266);
\draw[line width=2.5bp] (325,267) -- (553,273);
\draw[line width=2.5bp] (317,275) -- (189,452);
\draw[line width=2.5bp] (72,263) -- (109,265);
\draw[line width=2.2bp] (49,345) .. controls (29,284) and (40,210) .. (62,155);
\draw[line width=2.2bp] (47,178) -- (62,155) -- (60,185);
\node[inner sep=0pt,outer sep=0pt] at (55,261) {\scalebox{3.8}{\ensuremath{\mathrm{a}}}};
\node[inner sep=0pt,outer sep=0pt] at (460,56) {\scalebox{3.8}{\ensuremath{\mathrm{b}}}};
\node[inner sep=0pt,outer sep=0pt] at (275,147) {\scalebox{3.8}{\ensuremath{\mathrm{o}}}};
\node[inner sep=0pt,outer sep=0pt] at (467,473) {\scalebox{3.8}{\ensuremath{\mathrm{d}}}};
\node[inner sep=0pt,outer sep=0pt] at (262,375) {\scalebox{3.8}{\ensuremath{\mathrm{e}}}};
\node[inner sep=0pt,outer sep=0pt] at (430,248) {\scalebox{3.8}{\ensuremath{\mathrm{f}}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}\end{center}
\[
\begin{aligned}
(b+c)(d+e)+f(b+d+c+e)&=p\\
bcde\left(\frac{1}{b}+\frac{1}{c}+\frac{1}{d}+\frac{1}{e}\right)+f(b+d)(c+e)&=q
\end{aligned}
\]
Then the total resistance of the system without section $a$
\[
=\frac{q}{p}
\]
and the intensity is
\[
\begin{aligned}
A&=\frac{(b+c)(d+e)+f(b+c+d+e)}{ap+q}=\frac{p}{ap+q}\\[4pt]
B&=\frac{cd+ce+cf+ef}{ap+q}\\[4pt]
C&=\frac{bd+be+bf+df}{ap+q}\\[4pt]
D&=\frac{be+ce+cf+ef}{ap+q}\\[4pt]
E&=\frac{bd+cd+bf+df}{ap+q}\\[4pt]
F&=\frac{be-cd}{ap+q}
\end{aligned}
\]
The fundamental principle also leads to the conclusion that
\[
\sum rii
\]
must be a minimum, where $r$ denotes the resistance corresponding to an element and $i$ the intensity of the current. More simply still,
\[
\sum\varepsilon vv
\]
must attain a minimum, where $\varepsilon$ denotes an element of the moving fluid and $v$ the velocity.

\SourceLeaf{610}If 0, 1, 2, etc. are the junctions in a network of conductors, with
\begin{center}\begin{tabular}{rl}
$r^{01}$ & the resistance\\
$i^{01}$ & the strength of the current from 0 to 1\\
$p^{01}$ & the motive force from 0 to 1 in the connecting section 01\\
$q^0$ & the pressure at 0\quad and so on, then
\end{tabular}\end{center}
\[
\begin{aligned}
\text{I.}\quad q'-q^0&=p^{01}-i^{01}r^{01}\\
\text{II.}\quad 0&=i^{01}+i^{02}+i^{03}+\text{etc.}
\end{aligned}
\]
From this, if all the $p$ and $r$ are given, all the $q$ and $i$ can be determined.

Let $\Omega=\sum pi$ over all combinations. Since it follows from II that
\[
\sum(q'-q^0)i^{01}=0
\]
one obtains
\[
\Omega=\sum iir
\]
If one considers a second system of values in which the $p$ remain unchanged and the $r$ change by an infinitesimal amount, then
\[
\begin{aligned}
\mathrm d\Omega&=\sum ii\,\mathrm dr+2\sum ir\,\mathrm di=-\sum ii\,\mathrm dr+2\sum i\,.\,\mathrm dir\\
&=-\sum ii\,\mathrm dr-2\sum i^{01}(\mathrm dq'-\mathrm dq^0)=-\sum ii\,\mathrm dr
\end{aligned}
\]
Thus any decrease in one $r$, with the others unchanged, increases $\Omega$.

\begin{center}[3.]\end{center}
The action of \textit{two galvanic current elements} 0, 1 \textit{on each other}, according to my conception, which, incidentally, still needs further examination, is as follows.

Let the coordinates of the two current elements be $x,y,z$ and $x',y',z'$, distance $=r$. For the current elements themselves, $\mathrm dx=\xi$, $\mathrm dy=\eta$, $\mathrm dz=\zeta$, $\mathrm dx'=\xi'$, etc. For the action experienced by the second, $\delta\xi'=X'$, $\delta\eta'=Y'$, etc. Then
\[
\begin{aligned}
r^3X'&=\xi\{(y'-y)\eta'+(z'-z)\zeta'\}-(x'-x)(\eta\eta'+\zeta\zeta')\\
r^3Y'&=\eta\{(z'-z)\zeta'+(x'-x)\xi'\}-(y'-y)(\zeta\zeta'+\xi\xi')\\
r^3Z'&=\zeta\{(x'-x)\xi'+(y'-y)\eta'\}-(z'-z)(\xi\xi'+\eta\eta')
\end{aligned}
\]

%
\SourceLeaf{611}\begin{center}[4.]\end{center}
After a hundred and fifty years, we still know next to nothing about \textit{Geometria Situs} and have scarcely anything to show for it. \textsc{Leibnitz} had an inkling of it, and just two geometers, \textsc{Euler} and \textsc{Vandermonde}, were afforded a faint glimpse into it.

One of the chief problems in the \textit{borderland} between \textit{Geometria Situs} and \textit{Geometria Magnitudinis} will be to count how often two closed or infinite lines wind around each other.

Take $x,y,z$ as the coordinates of an unspecified point on the first line and $x',y',z'$ as those on the second, and set
\[
\int\int\frac{\begin{gathered}
(x'-x)(\mathrm dy\,\mathrm dz'-\mathrm dz\,\mathrm dy')\\
+(y'-y)(\mathrm dz\,\mathrm dx'-\mathrm dx\,\mathrm dz')\\
+(z-z')(\mathrm dx\,\mathrm dy'-\mathrm dy\,\mathrm dx')
\end{gathered}}{[(x'-x)^2+(y'-y)^2+(z'-z)^2]^{\frac{3}{2}}}=V
\]
Then, integrating along both lines, the value of the integral is
\[
=4m\pi
\]
where $m$ counts the turns of the two lines around each other.

The value is symmetric. Interchanging the two lines leaves it unchanged.\quad 1833.\ Jan.\ 22.

\begin{center}[5.]\par\medskip\textit{Law of the Galvanic Current:}\end{center}
1.\quad The positive current is the one that flows, at the point of contact with the water, in the direction zinc, water, copper.

2.\quad Let $RR'$ be a current element in which the positive current runs from $R$ to $R'$, and let $P$ be a point containing an element of positive northern magnetic fluid.

The current element $RR'=\mu$ then exerts a force on $P$ of magnitude
\[
=\frac{\mu\,.\,\sin R'RP}{(RR')^2}
\]
Its direction $PQ$ is perpendicular to the plane through $P,R,R'$ and points downward if $P$ lies to the right of $RR'$ or $R'$ lies to the right of $PR$.
\par
\SourceLeaf{612}
3.\quad The action of a closed current $RR'R''R$ can be matched by magnetic action in the following way. Let $RR'R''R$ bound an arbitrary surface, and imagine northern magnetism spread over it in any distribution, with density $=\delta$. At each point of the surface erect an infinitesimal normal, directly proportional to the intensity of the current and inversely proportional to $\delta$. Let it point upward or downward according as the current, in going around the surface, has it on its right or its left. The endpoints of these normals lie on a second surface. Spread over it and over its parts exactly as much southern magnetism as there is on the other surface and its corresponding parts. These two magnetic surfaces are equivalent to that galvanic current at every point outside them.

%
\begin{center}[6.]\par\medskip\textit{On the Mathematical Theory of Electrodynamic Effects.}\end{center}
1.\quad \textsc{Ampère} expresses the mutual action of two current elements $\mathrm ds,\mathrm ds'$, with the current intensities denoted by $i,i'$, by the formula
\[
ii'(\sin\theta\sin\theta'\cos\omega+k\cos\theta\cos\theta')r^n\mathrm ds\,.\,\mathrm ds'
\]
He assumes that the action takes place along the straight line joining the elements. Positive and negative signs indicate attraction and repulsion, respectively. Here $r$ denotes the distance between the elements, $\theta$ and $\theta'$ the angles the elements $\mathrm ds,\mathrm ds'$ make with $r$, this line being taken in the same direction for both, and finally $\omega$ the angle between the planes through $r$ and $\mathrm ds$ on the one hand and $r$ and $\mathrm ds'$ on the other. From his experiments \textsc{Ampère} concluded that one must set $n=-2$, $k=-\frac{1}{2}$. The mutual attraction is therefore measured by
\[
\frac{ii'(\sin\theta\sin\theta'\cos\omega-\frac{1}{2}\cos\theta\cos\theta')\mathrm ds\,.\,\mathrm ds'}{rr}
\]
A negative value of this expression indicates repulsion.

2.\quad We also use $a,a'$ for the full lengths of the currents, $\rho$ for the square root of $r$, $x,y,z$ for the coordinates of any point in $s$, $x',y',z'$ for the coordinates of any point in $s'$, and $\varepsilon$ for the
\SourceLeaf{613}angle between two current elements $\mathrm ds,\mathrm ds'$. We distinguish partial differentiations with respect to $s$ and $s'$ by the symbols $\mathrm d,\mathrm d'$ and partial integrations by the signs $\int,\int'$. We have
\[
\begin{gathered}
\mathrm dr=2\rho\,\mathrm d\rho=\cos\theta\,.\,\mathrm ds,\qquad \mathrm d'r=2\rho\,\mathrm d'\rho=-\cos\theta'\,.\,\mathrm ds'\\
\rho^4=(x'-x)^2+(y'-y)^2+(z'-z)^2\\
2\rho^3\mathrm d\rho=-(x'-x)\mathrm dx-(y'-y)\mathrm dy-(z'-z)\mathrm dz\\
\begin{aligned}
6\rho\rho\,\mathrm d\rho\,.\,\mathrm d'\rho+2\rho^3\mathrm d\mathrm d'\rho
&=-\mathrm dx\,.\,\mathrm d'x'-\mathrm dy\,.\,\mathrm d'y'-\mathrm dz\,.\,\mathrm d'z'\\
&=-\cos\varepsilon\,.\,\mathrm ds\,.\,\mathrm ds'\\
2\rho^3\mathrm d\mathrm d'\rho&=(-\cos\varepsilon+\tfrac{3}{2}\cos\theta\,.\,\cos\theta')\mathrm ds\,.\,\mathrm ds'\\
&=-(\sin\theta\sin\theta'\,.\,\cos\omega-\tfrac{1}{2}\cos\theta\,.\,\cos\theta')\mathrm ds\,.\,\mathrm ds'
\end{aligned}
\end{gathered}
\]
\textsc{Ampère}’s expression above thus becomes
\[
-\frac{2ii'\mathrm d\mathrm d'\rho}{\rho}
\]

3.\quad We use the symbol $\delta$ before a quantity to denote its infinitesimal variations in so far as they depend on infinitesimal virtual displacements of points of the conductors $s,s'$. Virtual displacements are any imagined displacements compatible with the conditions imposed by the nature of the conductors and their external circumstances.

4.\quad The full action of the currents on each other is to be regarded as known if one can specify other forces acting at finitely or infinitely many individual points of the currents and equivalent to their forces, in the sense that the opposites of the specified forces balance them. Let $W$ be the sum of the latter forces, each multiplied by its virtual motion. Then, by the principle of virtual motions,
\[
W+\int\int'\delta r\,.\,\frac{2ii'\mathrm d\mathrm d'\rho}{\rho}=W+4ii'\int\int'\mathrm d\mathrm d'\rho\,.\,\delta\rho
\]
must be $=0$, or at least cannot be positive, for each system of virtual motions of the conductors that is compatible with the conditions in force. The current forces alone, on the other hand, hold the conductors in equilibrium if $\int\int'\delta\rho\frac{\mathrm d\mathrm d'\rho}{\rho}$ is $=0$ or negative for all virtual motions. The integrations here are to be taken from $s=0$ to $s=a$ and from $s'=0$ to $s'=a'$.

\SourceLeaf{614}5.\quad To see the nature of this integral, we expand the variation of $\int\int'\mathrm d\rho\,.\,\mathrm d'\rho$. We have
\[
\begin{aligned}
\delta\int\int'\mathrm d\rho\,.\,\mathrm d'\rho&=\int\int'\delta(\mathrm d\rho\,.\,\mathrm d'\rho)\\
&=\int\int'\delta\mathrm d\rho\,.\,\mathrm d'\rho+\int\int'\delta\mathrm d'\rho\,.\,\mathrm d\rho
\end{aligned}
\]
Now
\[
\mathrm d\int'\mathrm d'\rho\delta\rho=\int'\mathrm d\delta\rho\,.\,\mathrm d'\rho+\int'\delta\rho\,.\,\mathrm d\mathrm d'\rho
\]
or, on integrating from $s=0$ to $s=a$ and writing the values of $\int'\mathrm d'\rho\,.\,\delta\rho$ at $s=0$ and $s=a$ as $F',G'$,
\[
-F'+G'=\int\int'\mathrm d\delta\rho\,.\,\mathrm d'\rho+\int\int'\delta\rho\,.\,\mathrm d\mathrm d'\rho
\]
and likewise, writing the values of $\int\mathrm d\rho\,.\,\delta\rho$ at $s'=0$ and $s'=a'$ as $F,G$,
\[
-F+G=\int\int'\mathrm d'\delta\rho\,.\,\mathrm d\rho+\int\int'\delta\rho\,.\,\mathrm d\mathrm d'\rho
\]
Consequently
\[
\begin{aligned}
-F-F'+G+G'&=\int\int'\mathrm d\delta\rho\,.\,\mathrm d'\rho+\int\int'\mathrm d'\delta\rho\,.\,\mathrm d\rho\\
&\qquad+2\int\int'\delta\rho\,.\,\mathrm d\mathrm d'\rho\\
&=\delta\int\int'\mathrm d\rho\,.\,\mathrm d'\rho+2\int\int'\delta\rho\,.\,\mathrm d\mathrm d'\rho
\end{aligned}
\]

The virtual moment of the mutual action of the current sections $s,s'$ is therefore
\[
\begin{aligned}
V=4ii'\int\int'\mathrm d\mathrm d'\rho\,.\,\delta\rho&=-2ii'\delta\int\int'\mathrm d\rho\,.\,\mathrm d'\rho\\
&\qquad+2ii'(G+G'-F-F')
\end{aligned}
\]

6.\quad A current exerts a current-generating or electromotive force only when it arises or moves. The electromotive force of a current element $i\,\mathrm ds$ acts at every point with a magnitude inversely proportional to the distance $r$ and directly proportional to the current element projected onto this line. It acts along the line $r$ itself, but always in the opposite sense. It follows readily that the virtual moment of the electromotive force of the element $i\,\mathrm ds$ can be expressed by
\[
+\frac{i\,\mathrm ds}{r}\,.\,\frac{\mathrm dr}{\mathrm ds}\,.\,\delta r
\]
or by
\SourceLeaf{615}\[
4i\,\mathrm d\rho\,.\,\delta\rho
\]

In the conductor element $\mathrm ds'$ the electromotive force of the current element $i\,\mathrm ds$ is therefore
\[
=4i\,\mathrm d\rho\,.\,\frac{\mathrm d\rho}{\mathrm ds'}\,.\,\mathrm ds'=4i\,\mathrm d\rho\,.\,\mathrm d'\rho
\]

The double integral $4i\int\int'\mathrm d\rho\,.\,\mathrm d'\rho$ is therefore the total electromotive force exerted in the conductor section from $s'=0$ to $s'=a'$ by the current section $is$, from $s=0$ to $s=a$. We denote this force by $A$. Furthermore, the virtual moment of the electromotive force that the same current section exerts at a given point is
\[
=4i\int\mathrm d\rho\,.\,\delta\rho\qquad\text{from }s=0\text{ to }s=a
\]
If this at the beginning of the conductor section $s'$ is $=B$ and at its end $=C$, then
\[
B=4iF,\qquad C=4iG
\]
If $B',C'$ likewise denote the virtual moments of the electromotive force exerted by a current section $i's'$ from $s'=0$ to $s'=a'$ at the beginning and end points of $s$, then $B'=4i'F'$, $C'=4i'G'$.

We therefore have
\[
V=-\tfrac{1}{2}i'\delta A-\tfrac{1}{2}i'B+\tfrac{1}{2}i'C-\tfrac{1}{2}iB'+\tfrac{1}{2}iC'
\]

%
\begin{center}[7.]\par\medskip\textit{The Law of Induction.}\par\medskip
{\small (Found 1835. January 23. At $7^{\mathrm u}$ in the morning, before getting up.)}
\end{center}
I.\quad The current-generating force produced at a point $P$ by a conductor element $\gamma$ whose distance from $P$ is $=r$ is, during the time element $\mathrm dt$, the difference of the two values of $\frac{\gamma}{r}$ corresponding to the instants $t$ and $t+\mathrm dt$, divided by $\mathrm dt$. Here $\gamma$ must be taken into account in both magnitude and direction. The expression
\[
-\frac{\mathrm d\dfrac{\gamma}{r}}{\mathrm dt}
\]
states this briefly and clearly.

\SourceLeaf{616}II.\quad The strength of a generated current is
\[
=\frac{\int p\,\mathrm ds}{\theta}
\]
where $p$ is the current-generating force in each element $\mathrm ds$ of the conductor and $\theta$ is the total resistance.

\begin{center}[8.]\end{center}
Let $s,s'$ be two closed conductors, $r$ the distance between two points in $s$ and $s'$, $r=\rho\rho$, and $\theta$ the total resistance in $s'$.

The two fundamental laws are as follows.

I.\quad If galvanic currents in $s$ and $s'$ have intensities $\varepsilon,\varepsilon'$, taken as positive when they run through the conductors in the direction chosen for the elements $\mathrm ds,\mathrm ds'$, then the repulsive force of the elements is
\[
=+\frac{\varepsilon\varepsilon'}{\rho}\,.\,\frac{\mathrm d\mathrm d\rho}{\mathrm ds\,.\,\mathrm ds'}\,.\,\mathrm ds\,.\,\mathrm ds'
\]
or, if $\mathrm d,\mathrm d'$ denote the partial differentiations with respect to the two currents,
\[
=+\frac{\varepsilon\varepsilon'}{\rho}\,.\,\mathrm d\mathrm d'\rho
\]
This force acts along the straight line $r$.

\vspace{3mm}
II.\quad If, during the very short time $\delta t$, the current arises in $s$, this is accompanied at every point by a current-generating force of the kind noted above. Its measure for the element $\mathrm ds'$ is
\[
=-\frac{\varepsilon\,\mathrm ds\,.\,\mathrm ds'}{\delta t\,.\,r}\cos u
\]
where $u$ denotes the angle between the directions $\mathrm ds,\mathrm ds'$.

If $z$ denotes the projection of $r$ onto the direction of $\mathrm ds'$, then $\mathrm ds\,.\,\cos u=\mathrm dz$, so the formula becomes
\[
=-\frac{\varepsilon\,\mathrm dz}{\delta t\,.\,r}\,.\,\mathrm ds'
\]
or the total current-generating force induced by $is$ in $\mathrm ds'$ is
\SourceLeaf{617}\[
=-\frac{\varepsilon\,.\,\mathrm ds'}{\delta t}\int\frac{\mathrm dz}{r}
\]

Since $\frac{\mathrm dz}{r}-\frac{z\,\mathrm dr}{rr}$ is an exact differential and its integral along the closed conductor $s$ is therefore $=0$, the integral above is also
\[
=-\frac{\varepsilon\,\mathrm ds'}{\delta t}\int\frac{z\,\mathrm dr}{rr}
\]
or, since $-\frac{z}{r}\,.\,\mathrm ds'=\mathrm d'r$,
\[
=+\frac{\varepsilon}{\delta t}\int\frac{\mathrm dr\,.\,\mathrm d'r}{r}=+\frac{4\varepsilon}{\delta t}\int\mathrm d\rho\,.\,\mathrm d'\rho
\]
so the total current-generating force is $=\frac{4\varepsilon}{\delta t}\int\int'\mathrm d\rho\,.\,\mathrm d'\rho$. Consequently, the current in $s'$ during the time $\delta t$ has intensity
\[
\frac{4\varepsilon}{\theta\delta t}\,.\,\int\int'\mathrm d\rho\,.\,\mathrm d'\rho
\]
for which one can evidently also write
\[
-\frac{4\varepsilon}{\theta\delta t}\,.\,\int\int'\rho\,\mathrm d\mathrm d'\rho
\]
Indeed, $\int\,.\,\int'\mathrm d\rho\,.\,\mathrm d'\rho=\int\rho\,\mathrm d\rho-\int\int'\rho\,\mathrm d\mathrm d'\rho$ and $\int\rho\,\mathrm d\rho=0$ since the integral is taken along the entire current line $s$.

%
\begin{center}[9.]\par\medskip\textit{Induction by Motion.}\end{center}
I.\quad Take any point in space with coordinates $x,y,z$. Let $V$ denote the solid angle that a current $S'$ subtends at that point.

$V=\text{Const.}$ thus determines a surface whose tangent plane and normal are what \textsc{Ampère} calls the Plan directeur. and Directrice.

II.\quad In every moving material molecule $\mu$ with velocity components $\frac{\mathrm dx}{\mathrm dt},\frac{\mathrm dy}{\mathrm dt},\frac{\mathrm dz}{\mathrm dt}$, an electrodynamic \textit{force} arises. Let $\xi,\eta,\zeta$ be its components. Then
\[
\begin{aligned}
\xi&=\left(\frac{\mathrm dV}{\mathrm dy}\,.\,\frac{\mathrm dz}{\mathrm dt}-\frac{\mathrm dV}{\mathrm dz}\,.\,\frac{\mathrm dy}{\mathrm dt}\right)\mu\\[4pt]
\eta&=\left(\frac{\mathrm dV}{\mathrm dz}\,.\,\frac{\mathrm dx}{\mathrm dt}-\frac{\mathrm dV}{\mathrm dx}\,.\,\frac{\mathrm dz}{\mathrm dt}\right)\mu\\[4pt]
\zeta&=\left(\frac{\mathrm dV}{\mathrm dx}\,.\,\frac{\mathrm dy}{\mathrm dt}-\frac{\mathrm dV}{\mathrm dy}\,.\,\frac{\mathrm dx}{\mathrm dt}\right)\mu
\end{aligned}
\]

\SourceLeaf{618}III.\quad If, on the other hand, an element $\mathrm ds$ of a current-carrying body passes through that point, $S$ acts on the body. If the component forces are $\xi,\eta,\zeta$ and $i$ is the current intensity, then
\[
\begin{aligned}
\xi&=\left(\frac{\mathrm dV}{\mathrm dy}\,.\,\frac{\mathrm dz}{\mathrm ds}-\frac{\mathrm dV}{\mathrm dz}\,.\,\frac{\mathrm dy}{\mathrm ds}\right)i\,\mathrm ds\\
&\text{etc.}
\end{aligned}
\]

Also,
\[
\begin{aligned}
V&=\int\frac{z'(x'\mathrm dy'-y'\mathrm dx')}{r'(x'x'+y'y')}=\int\frac{x'(y'\mathrm dz'-z'\mathrm dy')}{r'(y'y'+z'z')}\\
&=\int\frac{y'(z'\mathrm dx'-x'\mathrm dz')}{r'(z'z'+x'x')}
\end{aligned}
\]
where $x',y',z'$ refer to the \textit{acting} current $S'$. It follows that
\[
\frac{\mathrm dV}{\mathrm dz}=\int\frac{x'\mathrm dy'-y'\mathrm dx'}{r'^3}
\]
which is \textsc{Ampère}’s expression. For the indefinite integral one has
\[
\int\left\{\frac{z(x\mathrm dy-y\mathrm dx)}{r(xx+yy)}-\frac{y(z\mathrm dx-x\mathrm dz)}{r(xx+zz)}\right\}=\text{Arc.}\,\operatorname{tg}\frac{yz}{xr}
\]
This is proved most simply by writing it in the form
\[
\frac{-yzrr\,\mathrm dx-xyzx\,\mathrm dx+xzrr\,\mathrm dy-xyzy\,\mathrm dy+xyrr\,\mathrm dz-xyzz\,\mathrm dz}{r(xx+yy)(xx+zz)}
\]

\vspace{4mm}
The total current-producing force arising from the \textit{formation of a current} at any point in space, for example at the point whose coordinates are all $=0$, is resolved into three component forces, namely
\[
\begin{aligned}
X&=\int\frac{\mathrm dx'}{r}&\quad\text{so }\frac{\mathrm dV}{\mathrm dx}&=\frac{\mathrm dZ}{\mathrm dy}-\frac{\mathrm dY}{\mathrm dz}\\[4pt]
Y&=\int\frac{\mathrm dy'}{r}&\frac{\mathrm dV}{\mathrm dy}&=\frac{\mathrm dX}{\mathrm dz}-\frac{\mathrm dZ}{\mathrm dx}\\[4pt]
Z&=\int\frac{\mathrm dz'}{r}&\frac{\mathrm dV}{\mathrm dz}&=\frac{\mathrm dY}{\mathrm dx}-\frac{\mathrm dX}{\mathrm dy}
\end{aligned}
\]

(February 4.) [Later addition:] (1836 April 7.)

(For a plane curve, $z'$ is constant, so $Z=0$. Let
\[
\int r\frac{(x'-x)\mathrm dy'-(y'-y)\mathrm dx'}{(x'-x)^2+(y'-y)^2}=U
\]
\[
U=\int r\,\mathrm d'\lambda=(z'-z)\int\frac{\mathrm d'\lambda}{\sin\beta}\quad\text{if}\quad z'-z=r\sin\beta,\quad\frac{y'-y}{x'-x}=\operatorname{tg}\lambda
\]
\SourceLeaf{619}then one obtains
\[
\begin{aligned}
X&=\frac{\mathrm dU}{\mathrm dy}\\[4pt]
Y&=-\frac{\mathrm dU}{\mathrm dx}
\end{aligned}
\]

Thus the direction of the force with components $X,Y,Z$ always lies in the surface on which $U=\text{const.}$ and at the same time in the plane on which $z$ is constant. This line therefore closes on itself.)

One has
\[
\begin{aligned}
\xi&=\frac{\mathrm dV}{\mathrm dy}\,.\,\mathrm dz-\frac{\mathrm dV}{\mathrm dz}\,.\,\mathrm dy\\[4pt]
&=\int'\frac{\begin{gathered}((z'-z)\mathrm dx'-(x'-x)\mathrm dz')\mathrm dz\\-((x'-x)\mathrm dy'-(y'-y)\mathrm dx')\mathrm dy\end{gathered}}{r^3}\\[4pt]
&=\int'\left\{\begin{gathered}\frac{\mathrm dx'[(x'-x)\mathrm dx+(y'-y)\mathrm dy+(z'-z)\mathrm dz]}{r^3}\\-\frac{(x'-x)(\mathrm dx\,\mathrm dx'+\mathrm dy\,\mathrm dy'+\mathrm dz\,\mathrm dz')}{r^3}\end{gathered}\right\}
\end{aligned}
\]
hence
\[
\begin{aligned}
\xi\delta x+\eta\delta y+\zeta\delta z&=-\int'\frac{\mathrm dr}{rr}(\mathrm dx'\,.\,\delta x+\mathrm dy'\,.\,\delta y+\mathrm dz'\,.\,\delta z)\\
&\qquad+\int'\frac{\delta r}{rr}(\mathrm dx'\,.\,\mathrm dx+\mathrm dy'\,.\,\mathrm dy+\mathrm dz'\,.\,\mathrm dz)\\
&=-\int'\delta\,.\,\frac{\mathrm dx\,.\,\mathrm dx'+\mathrm dy\,.\,\mathrm dy'+\mathrm dz\,.\,\mathrm dz'}{r}\\
&\qquad+\int'\left(\mathrm dx'\,.\,\frac{\delta\mathrm dx}{r}+\mathrm dy'\,.\,\frac{\delta\mathrm dy}{r}+\mathrm dz'\,.\,\frac{\delta\mathrm dz}{r}\right)\\
&\qquad-\int'\left(\mathrm dx'\,.\,\frac{\delta x\,.\,\mathrm dr}{rr}+\mathrm dy'\,.\,\frac{\delta y\,.\,\mathrm dr}{rr}+\mathrm dz'\,.\,\frac{\delta z\,.\,\mathrm dr}{rr}\right)
\end{aligned}
\]
The last two parts become
\[
\int'\mathrm dx'\,.\,\mathrm d\frac{\delta x}{r}+\mathrm dy'\,.\,\mathrm d\frac{\delta y}{r}+\mathrm dz'\,.\,\mathrm d\frac{\delta z}{r}
\]
which vanishes when integrated over all of $S$. Thus
\[
\int\xi\delta x+\eta\delta y+\zeta\,\mathrm dz=-\delta\int\int'\frac{\mathrm dx\,.\,\mathrm dx'+\mathrm dy\,.\,\mathrm dy'+\mathrm dz\,.\,\mathrm dz'}{r}
\]

A shorter proof proceeds as follows. One has
\[
\begin{aligned}
\text{1)}\qquad\delta\int\int\rho\,\mathrm d\mathrm d'\rho&=\int\int\delta\rho\,.\,\mathrm d\mathrm d'\rho+\int\int\rho\delta\mathrm d\mathrm d'\rho\\[4pt]
\text{2)}\qquad\int\int\rho\,\mathrm d'\mathrm d\delta\rho+\int\int\mathrm d'\rho\,.\,\mathrm d\delta\rho&=\int\int\mathrm d'(\rho\,\mathrm d\delta\rho)=0\\[4pt]
\text{3)}\qquad0=\int\int\mathrm d(\delta\rho\,.\,\mathrm d'\rho)&=\int\int\mathrm d'\rho\,.\,\mathrm d\delta\rho+\int\int\mathrm d\mathrm d'\rho\,.\,\delta\rho
\end{aligned}
\]
\SourceLeaf{620}so by addition
\[
\delta\int\int\rho\,\mathrm d\mathrm d'\rho=2\int\int\delta\rho\,.\,\mathrm d\mathrm d'\rho=\int\int\delta r\,.\,\frac{\mathrm d\mathrm d'\rho}{\rho}
\]

The double integral under the variation sign can be expressed in various ways
\[
\begin{aligned}
\int\int\rho\,\mathrm d\mathrm d'\rho&=-\int\int\mathrm d\rho\,.\,\mathrm d'\rho\\
&=\int\int\frac{1}{4r}\cos\theta\,.\,\cos\theta'\,.\,\mathrm ds\,.\,\mathrm ds'\\
&=\int\int\frac{1}{4r}(\cos\theta\,.\,\cos\theta'+\sin\theta\sin\theta'\cos\omega)\mathrm ds\,.\,\mathrm ds'\\
&=\frac{1}{m}\,.\,\frac{1}{2-m}\int\int\rho^{2-m}\mathrm d\mathrm d'\rho^m\\
&=-\frac{1}{mm}\int\int\rho^{2-2m}\mathrm d\rho^m\,.\,\mathrm d'\rho^m
\end{aligned}
\]

%
\begin{center}[10.]\par\medskip\textit{Simplest Expressions for the Effects of Galvanic Currents.}\end{center}
The fundamental plane passes through the acting current element $AB$ and the point $C$ on which it acts.

Let the complex quantities denoting the positions $B,C$ relative to $A$ be $\beta,\gamma$, and let $r$ be the modulus of $\beta$. Finally, if there is already a current at $C$ with element $CD$, let $\gamma+\delta+i'\zeta$ be the complex quantity denoting the position of $D$ relative to $A$. Then one has

I.\quad if there is a current at $C$, for the force that $AB$ exerts on the material carrier of that current,
\[
\frac{\delta}{r}\quad\mathrm{Im.}\quad\frac{\beta}{\gamma}
\]

II.\quad if there is no current at $C$ but there is motion at $C$, denoted by $\varepsilon$ in the plane through $BC$, for the electromotive force,
\[
\frac{\beta}{r}\quad\mathrm R\quad\frac{\varepsilon}{\gamma}
\]
or in clearer notation
\SourceLeaf{621}\[
\begin{gathered}
G\quad\text{acting current element}\\[4pt]
\left.\begin{gathered}g\\m\end{gathered}\right\}\quad
\left.\begin{gathered}\text{existing current element}\\\text{existing motion}\end{gathered}\right\}\quad
\begin{gathered}\text{at the point}\\\text{acted upon}\end{gathered}\\[4pt]
\left.\begin{gathered}\gamma\\\mu\end{gathered}\right\}\quad
\text{force for producing}\Bigg\}\quad
\begin{gathered}\text{a current}\\\text{a motion}\end{gathered}\\[4pt]
r\quad\text{distance as the modulus of the complex quantity }l
\end{gathered}
\]
\[
\begin{aligned}
\text{1)}\qquad r\mu&=g\,.\,\mathrm{J.}\,\frac{G}{l}\\[4pt]
\text{2)}\qquad r\gamma&=G\,.\,\mathrm{R.}\,\frac{m}{l}
\end{aligned}
\]

\begin{center}[11.]\par\medskip\textit{Polygons with Straight Sides.}\end{center}
Let the point acted on be the origin. Then
\[
\text{I. For}\qquad X=\int\frac{\mathrm dx}{r}
\]
the contribution from the first side $PP'$ is
\[
\frac{x'-x}{r}\log\frac{\operatorname{cotg}\tfrac{1}{2}\theta'}{\operatorname{cotg}\tfrac{1}{2}\theta}
\]
where $\theta,\theta'$ are the angles between $PP'$ and $0P,0P'$, taking $PP'$ in the same direction. The quantity following the symbol log.\ is
\[
\begin{aligned}
&=\frac{r'+\dfrac{(x'-x)x'+(y'-y)y'+(z'-z)z'}{PP'}}{r+\dfrac{(x'-x)x+(y'-y)y+(z'-z)z}{PP'}}\\[6pt]
&=\frac{PP'\,.\,r'+r'r'-(r',PP')}{PP'\,.\,r-rr+(r,PP')}
\end{aligned}
\]

II.\quad For $V$, the contribution from the angle at $P'$ is the difference between the angle formed by the planes $0PP',0P'P''$ and $180^0$. If the area of a spherical triangle with sides $a,b,c$ is set $=\omega$, then
\[
\sin\tfrac{1}{2}\omega=\frac{6\text{ pyramid }0PP'P''}{4rr'r'\cos\tfrac{1}{2}a\,.\,\cos\tfrac{1}{2}b\,.\,\cos\tfrac{1}{2}c}
\]
\SourceLeaf{622}
\begin{center}[12.]\end{center}
\noindent$g$\quad Intensity of a galvanic current\par
\noindent$\mu$\quad Density of magnetism on a surface bounded by the rheophore\par
\noindent$\rho$\quad Distance of this surface from a second, negatively magnetized one
\[
\text{1.}\qquad g=\mu\rho
\]

2.\quad Action of one electric element on another. The position of the first relative to the second is specified by the complex quantity $u$ at time $t$, with distance $=r$.
\[
-\frac{u}{r^3}-\frac{\alpha}{ur}\left(\frac{\mathrm du}{\mathrm dt}\right)^2-\frac{\beta}{r}\frac{\mathrm d\mathrm du}{\mathrm dt^2}
\]

3.\quad Mutual action between an electric element and a magnetic element with relative velocity $v$
\[
\frac{\gamma v}{rr}
\]

4.\quad In a galvanic current of intensity $g$, during time $t$ the positive electricity $\varepsilon gt$ passes through every cross-section in one direction, and the negative electricity $-\varepsilon gt$ in the other.

5.\quad The aim is to determine the relations between $\alpha,\beta,\gamma,\varepsilon$. The relation $\gamma=2\beta\varepsilon$ follows from induction as a current forms over the time $\theta$, and for as long as the current is forming, the force becomes —
\[
\begin{gathered}
=\frac{\gamma\pi hhg}{\theta RR}=\frac{2\beta\pi hh\varepsilon g}{\theta RR}\\[6pt]
\gamma=4\alpha\varepsilon,\qquad\frac{\gamma\pi hhgv}{R^3}=\frac{4\alpha\pi hh\varepsilon gv}{R^3}\\[6pt]
2\gamma\varepsilon=1,\qquad\alpha=\frac{1}{8\varepsilon\varepsilon}=\tfrac{1}{2}\gamma\gamma,\qquad\beta=\frac{1}{4\varepsilon\varepsilon}=\gamma\gamma
\end{gathered}
\]

%
\begin{center}[13.]\par\medskip\textit{Fundamental Law Governing All Interactions of Galvanic Currents.}\par\smallskip(Found in July 1835.)\end{center}
Two elements of electricity that move relative to each other attract or repel each other differently than when they are at rest relative to each other.
\SourceLeaf{623}\[
\begin{gathered}
\begin{aligned}
e,x,y,z&\qquad\text{Element and its coordinates}\\
e',x',y',z'&
\end{aligned}\\[4pt]
(x'-x)^2+(y'-y)^2+(z'-z)^2=rr
\end{gathered}
\]
Interaction (repulsion)
\[
=\frac{ee'}{rr}\left\{1+k\left(\begin{gathered}
\left(\frac{\mathrm d(x'-x)}{\mathrm dt}\right)^2+\left(\frac{\mathrm d(y'-y)}{\mathrm dt}\right)^2\\
+\left(\frac{\mathrm d(z'-z)}{\mathrm dt}\right)^2-\tfrac{3}{2}\left(\frac{\mathrm dr}{\mathrm dt}\right)^2
\end{gathered}\right)\right\}
\]
where $\BareRoot{\frac{1}{k}}$ stands for a definite velocity.

\begin{center}[14.]\end{center}
In \textit{another} form, the \textit{fundamental law} reads as follows.

Let $P$ and $P'$ be points in two currents, with $x,y,z$ and $x',y',z'$ their coordinates and $r$ their distance apart. Let $\mathrm ds,\mathrm ds'$ be two current elements starting at those points.
\[
\begin{array}{rllll}
u&\text{Angle}&\text{between}&\mathrm ds\text{ and }\mathrm ds'\\
q&\text{-}&\text{-}&\mathrm ds\text{ and }PP'\\
q'&\text{-}&\text{-}&\mathrm ds'\text{ and }P'P
\end{array}
\]

If the factors that depend on the intensities of the currents are omitted, the elements $\mathrm ds,\mathrm ds'$ exert a mutual attraction that can be measured by
\[
\frac{\mathrm ds\,.\,\mathrm ds'\,.\,(\cos u+\tfrac{3}{2}\cos q\,.\,\cos q')}{rr}
\]

If we set $\mathrm dx=\mathrm dy=0$, this force is
\[
=\frac{\mathrm ds\,.\,\mathrm dz'}{rr}-\tfrac{3}{2}\,.\,\frac{z'-z}{r^3}\mathrm ds\,.\,\mathrm ds'\,.\,\left(\frac{\mathrm dr}{\mathrm ds'}\right)
\]
or, in terms of the component forces acting on $\mathrm ds$ parallel to the coordinate axes,
\[
\begin{gathered}
\mathrm ds\,.\,\left\{\frac{(x'-x)\mathrm dz'}{r^3}-\frac{3(x'-x)(z'-z)\mathrm d'r}{2r^4}\right\}\\[4pt]
\mathrm ds\,.\,\left\{\frac{(y'-y)\mathrm dz'}{r^3}-\frac{3(y'-y)(z'-z)\mathrm d'r}{2r^4}\right\}\\[4pt]
\mathrm ds\,.\,\left\{\frac{(z'-z)\mathrm dz'}{r^3}-\frac{3(z'-z)(z'-z)\mathrm d'r}{2r^4}\right\}
\end{gathered}
\]
\SourceLeaf{624}or, if one adds the forces
\[
\begin{gathered}
-\mathrm ds\,.\,\mathrm d'\frac{(x'-x)(z'-z)}{2r^3}\\[4pt]
-\mathrm ds\,.\,\mathrm d'\frac{(y'-y)(z'-z)}{2r^3}\\[4pt]
-\mathrm ds\,.\,\mathrm d'\frac{(z'-z)(z'-z)}{2r^3}
\end{gathered}
\]
which is permissible insofar as $\mathrm ds'$ is an element of a closed current, the components become
\[
\begin{gathered}
\frac{\mathrm ds}{2r^3}((x'-x)\mathrm dz'-(z'-z)\mathrm dx')\\[4pt]
\frac{\mathrm ds}{2r^3}((y'-y)\mathrm dz'-(z'-z)\mathrm dy')\\[4pt]
\frac{\mathrm ds}{2r^3}((z'-z)\mathrm dz'-(z'-z)\mathrm dz')
\end{gathered}
\]
The last is clearly $=0$. The following forces are clearly equivalent to these as far as the action on $\mathrm ds$ is concerned.
\[
\begin{aligned}
\text{1. In the direction }PP'\; .\;.\;.\;.\;.\quad&\frac{\mathrm ds\,.\,\mathrm dz'}{2rr}=\frac{\mathrm ds\,.\,\mathrm ds'}{2rr}\cos u\\[4pt]
\text{2. in the direction parallel to }\mathrm ds'\; .\;.\;.\;.\;.\quad&-\frac{\mathrm ds\,.\,\mathrm ds'}{2rr}\,.\,\cos q
\end{aligned}
\]
to which one may also add
\[
\text{3. in the direction }\mathrm ds\; .\;.\;.\;.\;.\;.\quad+\frac{\mathrm ds\,.\,\mathrm ds'}{2rr}\,.\,\cos q'
\]
while three forces exactly opposite to these will then act on $\mathrm ds'$.

Let $x,y,z$ be the coordinates of the acting current element and $0,0,0$ those of the element acted on. If the direction and strength of the first and second elements, resolved along the coordinate axes, are $\xi',\eta',\zeta';\ \xi,\eta,\zeta$, then according to \textsc{Ampère} the total force of attraction is
\[
\frac{\xi\xi'+\eta\eta'+\zeta\zeta'}{rr}-\tfrac{3}{2}\frac{(x\xi+y\eta+z\zeta)(x\xi'+y\eta'+z\zeta')}{r^4}
\]
so one component of the force is
\[
\begin{aligned}
&\frac{x}{r^3}(\xi'\mathrm dx+\eta'\mathrm dy+\zeta'\mathrm dz)-\frac{3x}{2r^4}(x\xi'+y\eta'+z\zeta')\mathrm dr\\[5pt]
&=\tfrac{1}{2}\xi'\mathrm d\frac{xx}{r^3}+\tfrac{1}{2}\eta'\mathrm d\frac{xy}{r^3}+\tfrac{1}{2}\zeta'\mathrm d\frac{xz}{r^3}\\
&\qquad+\frac{\eta'}{2r^3}(x\mathrm dy-y\mathrm dx)+\frac{\zeta'}{2r^3}(x\mathrm dz-z\mathrm dx)
\end{aligned}
\]
\SourceLeaf{625}or, since one can omit exact differentials,
\[
\frac{\eta'(x\eta-y\xi)+\zeta'(x\zeta-z\xi)}{2r^3}=\frac{x(\eta\eta'+\zeta\zeta')-y\xi\eta'-z\xi\zeta'}{2r^3}
\]
Here one may also add or omit
\[
\frac{x\xi\xi'+y\eta\xi'+z\zeta\xi'}{2r^3}
\]
which makes the formula symmetric in the two elements. If we choose the latter, we obtain the force
\[
\frac{x(-\xi\xi'+\eta\eta'+\zeta\zeta')-y(\xi\eta'+\eta\xi')-z(\xi\zeta'+\zeta\xi')}{2r^3}
\]
This is explained by a force that depends on the \textit{relative} motions $\alpha,\beta,\gamma$
\[
=-\frac{x(\alpha\alpha+\beta\beta+\gamma\gamma)-2\alpha(x\alpha+y\beta+z\gamma)}{2r^3}
\]

Here we can make do with a single additional force. It acts along $\mathrm{eb}$ with strength $\frac{vv}{kk}ee$ if $\mathrm{ea}$ is the direction of the relative motion $v$.
\[
\mathrm{aeb}=180^0-\mathrm{aeE},\qquad\mathrm{eE}\text{ positive}
\]
\begin{center}
\begin{tikzpicture}[x=.115mm,y=.115mm,line width=.65pt,>=stealth]
  \coordinate (E) at (0,0);
  \coordinate (e) at (551,0);
  \coordinate (back) at (434,-77);
  \coordinate (a) at (780,138);
  \coordinate (b) at (685,222);
  \draw (E)--(e);
  \draw[->] (back)--(e)--(a);
  \draw[dash pattern=on 3pt off 2.4pt,->] (e)--(b);
  \filldraw[fill=white] (E) circle[radius=2.1pt];
  \filldraw[fill=white] (e) circle[radius=2.1pt];
  \node[left=3pt,inner sep=0pt] at (E) {\bfseries E};
  \node[anchor=north west,yshift=-3pt,inner sep=0pt] at (e) {\bfseries e};
  \node[above=2pt,inner sep=0pt] at (a) {\bfseries a};
  \node[above=2pt,inner sep=0pt] at (b) {\bfseries b};
\end{tikzpicture}
\end{center}

The law can be stated even more simply and in full generality as follows.
\begin{center}
\begin{tikzpicture}[x=.115mm,y=.115mm,line width=.65pt,>=stealth]
  \coordinate (E) at (0,0);
  \coordinate (A) at (428,139);
  \coordinate (B) at (796,17);
  \coordinate (C) at (433,-124);
  \draw (E)--(B);
  \draw[->] (E)--(A);
  \draw[dash pattern=on 3pt off 2.4pt,->] (E)--(C);
  \filldraw[fill=white] (E) circle[radius=2.1pt];
  \node[anchor=south east,xshift=-3pt,inner sep=0pt] at (E) {\bfseries E};
  \node[above=2pt,inner sep=0pt] at (A) {\bfseries A};
  \node[right=4pt,inner sep=0pt] at (B) {\bfseries B};
  \node[below=2pt,inner sep=0pt] at (C) {\bfseries C};
\end{tikzpicture}
\end{center}

If an electric element $\mathrm E$ is acted on by another with a force in the direction $\mathrm{EA}$ and of strength $p$ when the two are at rest relative to one another, then in the case of relative motion whose direction%
\SourceLeaf{626}%
 with respect to $\mathrm E$ is the straight line $\mathrm{EB}$ and whose velocity is $=v$, a second force is added to the first, with
\[
\text{Strength}\quad=\frac{pvv}{kk},\qquad\text{Direction}\quad=\mathrm{EC}
\]
where $\mathrm{EA,EB,EC}$ lie in a single plane and $\mathrm{EB}$ is midway between $\mathrm{EA}$ and $\mathrm{EC}$.

%
\begin{center}[15.]\par\medskip\textit{The Surface of a Sphere.}\end{center}
Let $x,y,z$ be the coordinates of a point on a line that lies on the surface of the sphere and closes on itself. $xx+yy+zz=rr$

The integral
\[
\int\frac{z(x\mathrm dy-y\mathrm dx)}{r(xx+yy)}=V
\]
is to be taken over the full length of the line.

This line separates the surface of the sphere into two or more regions $A,B,C$ and so on.

Then
\[
V=\alpha A+\beta B+\gamma C+\,.\,.
\]
where the coefficients $\alpha,\beta,\gamma,\,.\,.$ meet the following two conditions.

1.\quad The coefficients of any two neighboring regions differ by one unit. The lower coefficient is assigned to the region that is situated with respect to the dividing line as the positive pole of $z$ is situated with respect to the great circle drawn from the pole of $x$ to the pole of $y$.

2.\quad For the regions containing the two poles of $z$, the sum of their coefficients is $=0$.

This is readily proved by drawing infinitely many semicircles from the negative to the positive pole of $z$.

The nature of the integral automatically rules out the case in which either pole lies on the line itself.

\SourceLeaf{627}
\begin{center}[16.]\par\medskip\textit{Electromotive Force Produced by the Formation of a Current.}\end{center}
\begin{center}
\begin{tikzpicture}[x=.105mm,y=.105mm,line width=.65pt]
  \coordinate (origin) at (0,0);
  \coordinate (P) at (0,114);
  \coordinate (A) at (239,0);
  \coordinate (B) at (1027,0);
  \draw[dash pattern=on 2.5pt off 2pt] (P)--(origin)--(A);
  \draw (A)--(B);
  \fill (P) circle[radius=2pt];
  \node[above=3pt,inner sep=0pt] at (P) {\bfseries P};
  \node[below=3pt,inner sep=0pt] at (origin) {\bfseries O};
  \node[below=3pt,inner sep=0pt] at (A) {\bfseries A};
  \node[right=4pt,inner sep=0pt] at (B) {\bfseries B};
\end{tikzpicture}
\end{center}
Electromotive force at $P$ due to the formation of the current in $A\, .\, .\, .\, B$
\[
=\log\frac{x'+\BareRoot{(x'x'+yy)}}{x^0+\BareRoot{(x^0x^0+yy)}},\quad\text{if}\quad0A=x^0,\quad0B=x',\quad0P=y
\]

\Needspace{12\baselineskip}
Electromotive force at $P$ due to the formation of a current through the circle
\begin{center}
\begin{tikzpicture}[x=.12mm,y=.12mm,line width=.65pt]
  \coordinate (center) at (0,0);
  \coordinate (P) at (-249,-2);
  \coordinate (A) at (-213,-1);
  \coordinate (B) at (-167,132);
  \coordinate (c) at (213,2);
  \draw (center) circle[radius=25.56mm];
  \draw (P)--(A);
  \draw[dash pattern=on 3pt off 2pt] (A)--(c) (B)--(center);
  \fill (P) circle[radius=2pt];
  \node[left=4pt,inner sep=0pt] at (P) {\bfseries P};
  \node[anchor=north west,xshift=2pt,yshift=-2pt,inner sep=0pt] at (A) {\bfseries A};
  \node[anchor=south east,xshift=-2pt,inner sep=0pt] at (B) {\bfseries B};
  \node[right=3pt,inner sep=0pt] at (c) {\bfseries c};
  \node[below=2pt,inner sep=0pt] at (-233,0) {$a$};
  \node[below=2pt,inner sep=0pt] at (-62,0) {$r$};
  \node[above=1pt,inner sep=0pt] at (-67,17) {$\varphi$};
\end{tikzpicture}
\end{center}
\[
\begin{aligned}
&\text{1) through the portion }AB\,.\,.\text{ approximately }\log\frac{2r\sin\varphi}{a}\\
&\text{2) through the portion }BC\text{ approximately }-2-\log\operatorname{tg}\tfrac14\varphi\\
&\text{Combined}\quad\log\frac{8r\varphi}{a}-2=\log\frac{8r\varphi}{aee}\\
&\text{Through the entire circle}\quad2\log\frac{8r}{aee}
\end{aligned}
\]

\begin{center}[17.]\end{center}
Let a circle of radius $=\rho$ revolve about an axis in its plane, the center of the circle being at a distance $=R$ from the axis. Let the resulting ring-shaped solid region be filled uniformly with a rheophore circuit. Let the number of turns be $M$. Assume that $\rho$ is very small compared with $R$. The aim is to find the electromotive effect of the ring on a point either inside it or very close to it.
\begin{center}
\begin{tikzpicture}[x=.12mm,y=.12mm,line width=.65pt]
  \coordinate (center) at (0,0);
  \coordinate (axisMid) at (525,0);
  \coordinate (axisTop) at (525,190);
  \coordinate (axisBottom) at (525,-167);
  \draw (center) circle[radius=16.32mm];
  \draw[dash pattern=on 3pt off 2pt] (center)--(axisMid) (axisTop)--(axisBottom);
\end{tikzpicture}
\end{center}

Let $a$ be the distance from the point to the centerline of the ring. The required effect is then
\[
\begin{aligned}
2M\log\frac{8R}{aee}&=2M\left\{\log\frac{8R}{a}-2\right\}\quad\text{if}\quad a>\rho\\
2M\left(\log\frac{8R}{\rho}-\tfrac32-\frac{aa}{2\rho\rho}\right)&\quad\text{if}\quad a<\rho
\end{aligned}
\]

\SourceLeaf{628}
The mean value for all points distributed uniformly \textit{inside} the ring is
\[
2M\left\{\log\frac{8R}{\rho}-\tfrac74\right\}
\]
or the total electromotive force experienced by a ring with $m$ turns, of the same shape as the inducing ring and acted on by it, is
\[
=4\pi mMR\left\{\log\frac{8R}{\rho}-\tfrac74\right\}=E
\]

For a given supply of wire for each circuit, $mR,MR$ and $\dfrac{m}{\rho\rho}$ are given. Since
\[
E=16\pi.\ MR.\ (mR)^{\frac23}.\ \left(\frac{m}{\rho\rho}\right)^{\frac13}.\ \left(\frac{8R}{\rho}\right)^{-\frac23}\left(\log\frac{8R}{\rho}-\tfrac74\right)
\]
for $E$ to reach \textit{a maximum},
\[
\left(\frac{8R}{\rho}\right)^{-\frac23}\left(\log\frac{8R}{\rho}-\tfrac74\right)
\]
must reach a maximum. Equivalently, with $\left(\dfrac{8R}{\rho}\right)^{\frac23}=x$,
\[
\frac{\log x^{\frac32}-\tfrac74}{x}=\tfrac32\left\{\frac{\log x-\tfrac76}{x}\right\}
\]
must reach a maximum.

This occurs when $\log x=\tfrac{13}{6}$
\[
\begin{aligned}
&\text{or}\quad\log\frac{8R}{\rho}=\tfrac{13}{4}\quad\text{is obtained}\\
&\text{or}\quad\log\operatorname{Brigg}\frac{8R}{\rho}=1{,}4114580\\
&\text{or}\quad\frac{8R}{\rho}=25{,}79\\
&\hphantom{\text{or}\quad}R=3{,}22\rho
\end{aligned}
\]

%
\begin{center}[18.]\end{center}
If one adds to \textit{the masses inside a solid region} the surface masses that are equivalent to them in the exterior, with opposite signs, one obtains a body carrying positive and negative masses. Together these exert no attractive force at all on any point in the exterior.

\SourceLeaf{629}
It is easy to prove

1.\quad that this body also remains in equilibrium as a result of the reaction of external masses

2.\quad that if the masses in question are magnetic fluids, the body also exerts no force at all on a rheophore.

It is harder to prove

3.\quad that the body also remains in equilibrium despite the reaction of the rheophore.

The last point rests on the following considerations.

Let $\mathrm dm$ be an element of the body with coordinates $x,y,z$. The symbol $\int$ refers to all $\mathrm dm$. Let $\mathrm ds$ be an element of a galvanic current, with $a,b,c;\ a+\mathrm da,\ b+\mathrm db,\ c+\mathrm dc$ the coordinates of its endpoints. Thus $a,b,c$ are functions of $s$. The current intensity is $=1$. The symbol $S$ denotes summation with respect to $\mathrm ds$.

If $X,Y,Z$ are the components of the total accelerating force acting on $\mathrm dm$, then, as is well known, the conditions for equilibrium are
\[
\begin{gathered}
\int X\mathrm dm,\int Y\mathrm dm,\int Z\mathrm dm,\int(zY-yZ)\mathrm dm,\\
\int(xZ-zX)\mathrm dm,\int(yX-xY)\mathrm dm\text{ all }=0
\end{gathered}
\]

Put $(x-a)^2+(y-b)^2+(z-c)^2=rr$ (positive $x,y,z$ point forward, to the right, and upward, respectively).
\[
\begin{aligned}
X&=S\frac{(y-b)\mathrm dc-(z-c)\mathrm db}{r^3},\\
Y&=S\frac{(z-c)\mathrm da-(x-a)\mathrm dc}{r^3},\\
Z&=S\frac{(x-a)\mathrm db-(y-b)\mathrm da}{r^3}
\end{aligned}
\]
\[
\text{therefore}\qquad\int X\mathrm dm=S(\eta\mathrm dc-\zeta\mathrm db)
\]
\[
\begin{aligned}
&\int(yX-xY)\mathrm dm\\
&=SV\mathrm dc+S\{(\xi c-\zeta a)\mathrm da+(\eta c-\zeta b)\mathrm db+(a\xi+b\eta+c\zeta)\mathrm dc\}\\
&\qquad-\int z\mathrm dmS\frac{\mathrm d\frac1r}{\mathrm ds}\mathrm ds
\end{aligned}
\]
[Here $\displaystyle\int\frac{\mathrm dm}{r}=V,\quad\int\frac{x-a}{r^3}\mathrm dm=\xi$ and so forth. All these quantities vanish.]

\medskip
1836 February 18.

The derivation is much simpler in the following form.

If $x,y,z;\ x+\mathrm dx,\ y+\mathrm dy,\ z+\mathrm dz$ are the coordinates of any two points infinitely close to each other, then the variation of
\[
\mathrm dx^2+\mathrm dy^2+\mathrm dz^2
\]
\SourceLeaf{630}
must, regardless of the values of $\mathrm dx,\mathrm dy,\mathrm dz,$ become $=0$. For brevity we denote $\delta x,\delta y,\delta z$ by $\alpha\xi,\alpha\eta,\alpha\zeta$, where $\alpha$ denotes a constant infinitesimal coefficient. Thus
\[
\begin{aligned}
\delta(\mathrm dx^2+\mathrm dy^2+\mathrm dz^2)&=2\alpha(\mathrm dx.\mathrm d\xi+\mathrm dy.\mathrm d\eta+\mathrm dz.\mathrm d\zeta)\\
&=2\alpha\Big\{\frac{\mathrm d\xi}{\mathrm dx}.\mathrm dx^2+\frac{\mathrm d\eta}{\mathrm dy}.\mathrm dy^2+\frac{\mathrm d\zeta}{\mathrm dz}.\mathrm dz^2\\
&\quad+\left(\frac{\mathrm d\xi}{\mathrm dy}+\frac{\mathrm d\eta}{\mathrm dx}\right)\mathrm dx\mathrm dy+\left(\frac{\mathrm d\xi}{\mathrm dz}+\frac{\mathrm d\zeta}{\mathrm dx}\right)\mathrm dx\mathrm dz\\
&\quad+\left(\frac{\mathrm d\eta}{\mathrm dz}+\frac{\mathrm dz}{\mathrm dy}\right)\mathrm dy\mathrm dz\Big\}
\end{aligned}
\]
Clearly, then, the following must hold.
\[
\begin{aligned}
1.\quad0&=\frac{\mathrm d\xi}{\mathrm dx}\\
2.\quad0&=\frac{\mathrm d\eta}{\mathrm dy}\\
3.\quad0&=\frac{\mathrm d\zeta}{\mathrm dz}\\
4.\quad\frac{\mathrm d\xi}{\mathrm dy}&=-\frac{\mathrm d\eta}{\mathrm dx}=r\\
5.\quad\frac{\mathrm d\zeta}{\mathrm dx}&=-\frac{\mathrm d\xi}{\mathrm dz}=q\\
6.\quad\frac{\mathrm d\eta}{\mathrm dz}&=-\frac{\mathrm d\zeta}{\mathrm dy}=p
\end{aligned}
\]
From (6) (4) (5) (6), from (6) (2), and from (6) (3), one obtains
\[
\begin{aligned}
\frac{\mathrm dp}{\mathrm dx}&=\frac{\mathrm dd\eta}{\mathrm dx\mathrm dz}=-\frac{\mathrm dd\xi}{\mathrm dz\mathrm dy}=\frac{\mathrm dd\zeta}{\mathrm dy\mathrm dx}=-\frac{\mathrm dp}{\mathrm dx}=0\\
\frac{\mathrm dp}{\mathrm dy}&=\frac{\mathrm dd\eta}{\mathrm dy\mathrm dz}=0\\
\frac{\mathrm dp}{\mathrm dz}&=-\frac{\mathrm dd\zeta}{\mathrm dz\mathrm dy}=0
\end{aligned}
\]
so $p$ is constant.

Likewise, it follows that $q,r$ are constant,

and therefore
\[
\begin{aligned}
\xi&=a+ry-qz\\
\eta&=b+pz-rx\\
\zeta&=c+qx-py
\end{aligned}
\]

\begin{center}[19.]\par\medskip\textit{Proof of} \textsc{Ampère’s} \textit{fundamental theorem.}\end{center}
Let positive magnetic fluid be distributed uniformly over a bounded surface (I), with $x,y,z$ the coordinates of an arbitrary point on it, so that the amount of magnetic fluid per unit area is $=k$.

Let an element of a galvanic current of intensity $i$ extend from $0,0,0$ to $0,0,\zeta$.

\SourceLeaf{631}
For brevity, write
\[
r=\BareRoot{(xx+yy+zz)}
\]

An element $\omega$ of the $x,y$ coordinate plane corresponds to the element of surface (I) $\, .\, .\, .\,\omega\BareRoot{\left(1+\left(\dfrac{\mathrm dz}{\mathrm dx}\right)^2+\left(\dfrac{\mathrm dz}{\mathrm dy}\right)^2\right)}$ and to the amount of magnetic fluid $k\omega\BareRoot{\left(1+\left(\dfrac{\mathrm dz}{\mathrm dx}\right)^2+\left(\dfrac{\mathrm dz}{\mathrm dy}\right)^2\right)}$. The action of this fluid on the current element $i\zeta$ thus resolves into three component forces
\[
\begin{gathered}
ik\zeta\omega.\frac{y}{r^3}\BareRoot{\left(1+\left(\frac{\mathrm dz}{\mathrm dx}\right)^2+\left(\frac{\mathrm dz}{\mathrm dy}\right)^2\right)}\\
-ik\zeta\omega.\frac{x}{r^3}\BareRoot{\left(1+\left(\frac{\mathrm dz}{\mathrm dx}\right)^2+\left(\frac{\mathrm dz}{\mathrm dy}\right)^2\right)}\\
0
\end{gathered}
\]

Let us now take a second surface (II) parallel to (I), an infinitesimal distance $\varepsilon$ below it. That is, to each point $x,y,z$ in (I) there corresponds in II the point given by
\[
\begin{gathered}
x+\frac{\varepsilon}{\BareRoot{\left(1+\left(\frac{\mathrm dz}{\mathrm dx}\right)^2+\left(\frac{\mathrm dz}{\mathrm dy}\right)^2\right)}}.\left(\frac{\mathrm dz}{\mathrm dx}\right)\\
y+\frac{\varepsilon}{\BareRoot{\left(1+\left(\frac{\mathrm dz}{\mathrm dx}\right)^2+\left(\frac{\mathrm dz}{\mathrm dy}\right)^2\right)}}.\left(\frac{\mathrm dz}{\mathrm dy}\right)\\
z-\frac{\varepsilon}{\BareRoot{\left(1+\left(\frac{\mathrm dz}{\mathrm dx}\right)^2+\left(\frac{\mathrm dz}{\mathrm dy}\right)^2\right)}}
\end{gathered}
\]

Let negative magnetic fluid be distributed over this second surface in such a way that each part of II contains just as much negative fluid as the corresponding part of I contains positive fluid. The combined effect of the fluids carried by the corresponding elements of I and II is therefore given by
\[
\begin{aligned}
\frac{\varepsilon ik\zeta.\omega}{r^5}\left\{3xy.\left(\frac{\mathrm dz}{\mathrm dx}\right)+(3yy-rr)\left(\frac{\mathrm dz}{\mathrm dy}\right)-3yz\right\}&=X\omega\\
-\frac{\varepsilon ik\zeta.\omega}{r^5}\left\{(3xx-rr)\left(\frac{\mathrm dz}{\mathrm dx}\right)+3xy\left(\frac{\mathrm dz}{\mathrm dy}\right)-3xz\right\}&=Y\omega\\
0&=Z\omega
\end{aligned}
\]

Let us begin by transforming $\omega X$, which we first put in the form
\SourceLeaf{632}
\[
\begin{aligned}
\omega X&=\frac{\varepsilon ik\zeta\omega}{r^5}\left\{3xy\left(\frac{\mathrm dz}{\mathrm dx}\right)+(2rr-3xx-3zz)\left(\frac{\mathrm dz}{\mathrm dy}\right)-3yz\right\}\\
&=\frac{\varepsilon ik\zeta\omega}{r^5}\Big\{\left(x\frac{\mathrm ddz}{\mathrm dx\mathrm dy}+\frac{\mathrm dz}{\mathrm dy}\right)rr-3\left(x+z\frac{\mathrm dz}{\mathrm dx}\right)x\frac{\mathrm dz}{\mathrm dy}\\
&\quad-\left(x\frac{\mathrm ddz}{\mathrm dx\mathrm dy}-\frac{\mathrm dz}{\mathrm dy}\right)rr+3\left(y+z\frac{\mathrm dz}{\mathrm dy}\right)\left(x\frac{\mathrm dz}{\mathrm dx}-z\right)\Big\}\\
&=\varepsilon ik\zeta\omega\left\{\frac{\mathrm d\dfrac{x\left(\frac{\mathrm dz}{\mathrm dy}\right)}{r^3}}{\mathrm dx}-\frac{\mathrm d\dfrac{x\left(\frac{\mathrm dz}{\mathrm dx}\right)-z}{r^3}}{\mathrm dy}\right\}
\end{aligned}
\]

To determine the total effect parallel to the $x$-axis, we call the projection of I onto the $x,y$-plane, or the collection of all $\omega$, III. We then have to find the integral $\int\omega X$ taken over all $\omega$. In other words, if we write $\mathrm dx\mathrm dy$ in place of $\omega$, we have to carry out the double integration of $X\mathrm dx\mathrm dy$.

Here one must consider
\[
\varepsilon ik\zeta\mathrm dy.\left\{\frac{\mathrm d\dfrac{x\left(\frac{\mathrm dz}{\mathrm dy}\right)}{r^3}}{\mathrm dx}.\mathrm dx\right\}
\]
and
\[
\varepsilon ik\zeta\mathrm dx.\left\{\frac{\mathrm d\dfrac{x\left(\frac{\mathrm dz}{\mathrm dx}\right)-z}{r^3}}{\mathrm dy}.\mathrm dy\right\}
\]
separately. For the first expression, one divides III into infinitely many infinitely narrow strips parallel to the $x$-axis. For the second, one divides it into similar strips parallel to the $y$-axis. It then follows very easily that the total is
\[
\varepsilon ik\zeta\int\frac{x\mathrm dz-z\mathrm dx}{r^3}=\varepsilon ik\zeta\int\frac{x\dfrac{\mathrm dz}{\mathrm ds}-z\dfrac{\mathrm dx}{\mathrm ds}}{r^3}.\mathrm ds
\]
with the integration extending over the entire boundary of III, traversed in the direction that keeps III on the right.

In a similar way, one obtains for the sum of all $Y\omega$
\[
\varepsilon ik\zeta\int\frac{y\mathrm dz-z\mathrm dy}{r^3}=\varepsilon ik\zeta\int\frac{y\dfrac{\mathrm dz}{\mathrm ds}-z\dfrac{\mathrm dy}{\mathrm ds}}{r^3}.\mathrm ds
\]
This, together with [No. 14], proves \textsc{Ampère}’s law.

%
\SourceLeaf{633}
\begin{center}[20]\par\medskip[\textit{C. F. Gauss to W. Weber.}]\end{center}
My esteemed friend,

Ever since the year began, demands of many different kinds have kept taking up and fragmenting my time, and my health has been so ill suited to sustained work that I have had no opportunity to go through the short paper you kindly sent me two months ago. Only now have I managed a cursory reading. It has shown me that the subject belongs to the same inquiries I worked on at considerable length about 10 years ago (especially in 1834–1836, I mean). Reading \textit{your paper} alone would be insufficient for a thorough and complete judgment on it. I would first have to immerse myself again in my own work from that period. That would take all the longer because a trial search through my papers has so far turned up only a few bits and pieces, though much more probably survives, even if it is not fully in order.

If I may venture a judgment from memory, after being away from these subjects for several years, I would think that \textsc{Ampère}, were he still alive, would object firmly from the outset if you were to use the formula
\[
-\frac{\alpha\alpha'}{rr}ii'\sin\theta\sin\theta'\cos\varepsilon\tag*{(I)}
\]
to express his fundamental law. His law is quite different, as the formula
\[
-\frac{\alpha\alpha'}{rr}ii'\left(\tfrac12\cos\theta\cos\theta'+\sin\theta\sin\theta'\cos\varepsilon\right)\tag*{(II)}
\]
shows. I also doubt that \textsc{Ampère} would be satisfied by the additional note you mention in a later letter. You present the difference there by saying that \textsc{Ampère}’s formula is a \textit{more general} one, of the form \mbox{$-\dfrac{\alpha\alpha'}{rr}(F\cos\theta\cos\theta'+G\sin\theta\sin\theta'\cos\varepsilon)$}. In your account, \textsc{Ampère} derived $F=\tfrac12G$ from experiments, while you think you can claim the value $F=0$ with equal justification because his experiments lack precision. In any other case I would concede that a third person might put the disagreement between you and \textsc{Ampère} somewhat as follows.

\SourceLeaf{634}
Whether one regards this (as you do) as only a modification of \textsc{Ampère}’s law, or

whether it amounts (as I believe \textsc{Ampère} would have to see it) to completely overturning his fundamental formula and putting a substantially different one in its place

would, when it comes down to it, be little more than an idle dispute over words. As I said, I would gladly concede this in any other case, since no one can be \textit{in verbis facilior} than I am. Here, though, it is a question of survival. \textsc{Ampère}’s whole theory of the interchangeability of magnetism and galvanic currents stands entirely on the correctness of formula II and would be lost altogether if another were chosen in its place.

I cannot take issue with you when you say that \textsc{Ampère}’s experiments are less than conclusive, especially since I do not have his classic paper to hand and cannot remember at all how he conducted the experiments. Even if he were to acknowledge their shortcomings himself, though, I doubt he would grant anyone the right to adopt a wholly different formula (I), which would bring his entire theory down, until that other formula had been borne out by \textit{truly decisive} experiments. You must have misunderstood the reservations that, according to your second letter, I myself expressed. I became convinced early on, and have remained so, that the interchangeability mentioned above \textit{necessarily} calls for \textsc{Ampère}’s formula II and allows only formulas that become identical to it for a closed current, \textit{if the action is to take place along the straight line joining the two current elements}. If that condition is dropped, one can indeed choose any of countless other forms, though for a closed current they must always lead to the same final result as his formula. One might add that, since for those purposes we are only ever concerned with effects at measurable distances, nothing would prevent us from supposing that there might also be other terms in the formula that take effect only at distances too small to measure (as molecular attraction comes in alongside gravitation). This might remove the difficulty posed by the repulsion of two successive elements of the same current.

\SourceLeaf{635}
To avoid misunderstanding, let me also point out that formula II above can be written as
\[
-\frac{\alpha\alpha'}{rr}ii'\left(-\tfrac12\cos\theta\cos\theta'+\sin\theta\sin\theta'\cos\varepsilon\right)
\]
and that I do not know whether \textsc{Ampère} (whose memoir, as I said, I do not have to hand) used the first notation or the second. The two mean the same thing. One writes the first form when measuring the angles $\theta$, $\theta'$ from the same (bounded) straight line, taking that line in the opposite direction as the side of the second angle. One writes the other form when considering a straight line of unspecified length and using it in the same direction both times to measure the angles $\theta$, $\theta'$. Likewise, one can replace the $-$ sign in front of the whole formula with a $+$ sign if attraction is counted as a positive effect instead of repulsion.

Perhaps I can get a little further back into these matters, which now feel so unfamiliar to me, before you give me the pleasure of a visit at the end of April or the beginning of May, as you have led me to hope. I would certainly have made my investigations known long ago had the thing I regarded as their very keystone not been missing when I broke them off
\begin{center}\textit{Nil actum reputans si quid superesset agendum}\end{center}
namely, \textit{the derivation} of the additional forces (which are added to the mutual action of portions of electricity at rest when those portions are in relative motion) \textit{from an action that is not instantaneous}, but propagates over time (in a similar way to light). I had been unable to do this at the time. As far as I can recall, I left the investigation without entirely losing hope that it might succeed later, although I held the subjective conviction, if I remember rightly, that one would first have to form a constructible conception of \textit{how} the propagation takes place.
\begin{center}—\quad —\quad —\quad —\quad —\quad —\quad —\quad —\quad —\quad —\quad —\quad —\quad —\quad —\quad —\quad —\end{center}
\noindent\begin{minipage}{\linewidth}
With warm greetings to your siblings and to Professor \textsc{Möbius}

Göttingen, 19 March 1845.\hfill always yours
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}
\end{minipage}

\SourceLeaf{636}
\begin{center}[21.]\end{center}
\noindent Linear quantity $=$ resistance of a given wire $=r$\par
\noindent Time quantity $=t$\par
\noindent Velocity $=\dfrac rt$\par
\noindent Density $=\dfrac1{tt}=\dfrac p{r^3}$, the density of water is approximately $\dfrac1{15\,000\,000(1'')^2}$\par
\noindent Expansibility of the liquid $=\dfrac{rr}{t^4}=\dfrac p{rtt}$\par
\noindent Specific elasticity at a given temperature $=\dfrac{rr}{tt}$\par
\noindent Accelerating force $=\dfrac r{tt}$\par
\noindent Mass $=\dfrac{r^3}{tt}=p$\par
\noindent Pressure $=\dfrac{r^4}{t^4}=\dfrac{pr}{tt}$\par
\noindent Effect $=$ vis viva $=$ torque $=\dfrac{r^5}{t^4}=\dfrac{prr}{tt}$\par
\noindent Power $=\dfrac{r^5}{t^5}=\dfrac{prr}{t^3}$\par
\noindent Terrestrial magnetism $=\BareRoot{\dfrac p{rtt}}$\par
\noindent Free magnetism $=$ intensity of an entire current $=\BareRoot{\dfrac{pr^3}{tt}}$\par
\noindent Specific intensity of a galvanic current $=\BareRoot{\dfrac{pr}{tt}}$\par
\noindent Exciting force of copper: zinc $=\BareRoot{\dfrac{pr^3}{t^4}}$\par
\noindent Conducting power of a given metal $=\dfrac t{rr}$\par

%
\begin{center}SPHERICAL HARMONICS.\end{center}
\begin{center}[1.]\end{center}
The following procedure decomposes $P$, \textit{a homogeneous function} of $x,y,z$ of order $i$, into \textit{pure spherical harmonics}.

Set
\[
\frac{\mathrm d\mathrm dP}{\mathrm dx^2}+\frac{\mathrm d\mathrm dP}{\mathrm dy^2}+\frac{\mathrm d\mathrm dP}{\mathrm dz^2}=P'=fP,\quad fP'=P'',\quad fP''=fP''',\ \text{etc.}
\]
and write $xx+yy+zz=\rho$ for brevity. One then puts $P$ in the form
\[
P=A+\rho B+\rho\rho C+\rho^3D+\text{and so on}
\]
with $A$, $B$, $C$, $D$, etc., as pure spherical harmonics. The following equations give this form
\SourceLeaf{637}
\[
\begin{aligned}
P&=A+\rho B+\rho\rho C+\rho^3D+\rho^4E+\text{and so on}\\
P'&=2(2i-1)B+4(2i-3)\rho C+6(2i-5)\rho\rho D\\
&\qquad+8(2i-7)\rho^3E+\text{and so on}\\
P''&=2.4(2i-3)(2i-5)C+4.6(2i-5)(2i-7)\rho D\\
&\qquad+6.8(2i-7)(2i-9)\rho\rho E+\text{and so on}\\
P'''&=2.4.6(2i-5)(2i-7)(2i-9)D\\
&\qquad+4.6.8(2i-7)(2i-9)(2i-11)\rho E+\text{and so on}\\
P''''&=2.4.6.8(2i-7)(2i-9)(2i-11)(2i-13)E+\text{and so on}
\end{aligned}
\]

One can also represent these equations by making the replacement indicated by $\rho\, .\, .\, .\,RR$ and treating only $R$ as variable in the differentiations.
\[
\frac{\mathrm d\mathrm d.R^{-i}P}{\mathrm dR^2}+R^{-i}.P'=i(i+1).R^{-i-2}P
\]

\begin{center}[2.]\\\textit{Geometric meaning of the spherical harmonics.}\end{center}
$P$ is the variable point.

$A$, $B$, $C$, $D$, etc., are fixed points.

First-order spherical harmonic $\alpha\cos PA$

Second order
\[
\alpha\cos PA.\cos PC+\beta\cos PB.\cos PD
\]
where $A$, $B$, $C$, $D$ refer to four faces of a regular octahedron.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,line width=.42pt,inner sep=1pt]
  \coordinate (A) at (-1.38,0);
  \coordinate (B) at (0,1.39);
  \coordinate (C) at (1.35,0);
  \coordinate (D) at (0,-1.42);
  \draw (A) .. controls (-1.06,.56) and (-.57,1.07) .. (B)
            .. controls (.52,1.12) and (1.06,.57) .. (C)
            .. controls (1.09,-.51) and (.55,-1.10) .. (D)
            .. controls (-.59,-1.11) and (-1.10,-.52) .. (A) -- cycle;
  \draw[dash pattern=on 1.4pt off .75pt] (A) -- (C) (B) -- (D);
  \node[left]  at (A) {$\mathrm A$};
  \node[above] at (B) {$\mathrm B$};
  \node[right] at (C) {$\mathrm C$};
  \node[below] at (D) {$\mathrm D$};
  \node[anchor=west]  at (.035,.72)  {\scriptsize $45^\circ$};
  \node[anchor=west]  at (.035,-.61) {\scriptsize $45^\circ$};
  \node[anchor=north] at (-.66,-.05) {\scriptsize $45^\circ$};
  \node[anchor=north] at (.65,-.05)  {\scriptsize $45^\circ$};
  \node[anchor=west]  at (.78,.89)   {\scriptsize $60^\circ$};
\end{tikzpicture}
\end{center}
Third order
\[
\alpha\cos PA.\cos PB.\cos PC+\beta\cos PA'.\cos PB'.\cos PC'
\]
where $A$, $B$, $C$ lie on one great circle and $A'$, $B'$, $C'$ on another, so that $AB=BC=CA=A'B'=B'C'=C'A'=120^0$ and the two circles intersect at right angles.

Fourth order. A sum of three products, each of four cosines. The three great circles intersect at right angles.

Fifth order. A sum of three products, each of five cosines. The three great circles intersect in a single point.

%
\SourceLeaf{638}
\begin{center}ON USING THE COMPARATOR.\end{center}
\begin{center}[1.]\end{center}
Three microscopes set at nearly equal distances apart are placed in succession over intervals of a scale that are nearly equal to those distances.

In these successive trials, the graduation marks on the scale fall beyond the lines of sight of the microscopes by the following amounts
\[
\begin{array}{ccc}
a^0&b^0&c^0\\
a'&b'&c'\\
a''&b''&c''\\
a'''&b'''&c'''\\
&\text{etc.}&
\end{array}
\]
We denote the errors in these quantities by $x^0,y^0,z^0;\ x',y',z';\ x''$, etc. If one sets
\[
\begin{aligned}
a'-a''-b^0+b''+c^0-c'&=e^0\\
a''-a'''-b'+b'''+c'-c''&=e'
\end{aligned}
\]
and so on, the error equations are
\[
\begin{aligned}
x'-x''-y^0+y''+z^0-z'&=e^0\\
x''-x'''-y'+y'''+z'-z''&=e'\ \text{and so on}
\end{aligned}
\]
It follows that the most plausible values of the errors take the form
\[
\begin{array}{lll}
x^0=0&y^0=-h^0&z^0=h^0\\
x'=h^0&y'=-h'&z'=h'-h^0\\
x''=h'-h^0&y''=-h''+h^0&z''=h''-h'\\
x'''=h''-h'&y'''=-h'''+h'&z'''=h'''-h''\\
\text{and so on}&&
\end{array}
\]
\SourceLeaf{639}
and the auxiliary quantities $h^0,h'$, etc., depend on the equations
\[
\begin{aligned}
6h^0-2h'-h''&=e^0\\
-2h^0+6h'-2h''-h'''&=e'\\
-h^0-2h'+6h''-2h'''-h''''&=e''\\
-h'-2h''+6h'''-2h''''-h^{\mathrm V}&=e'''\\
-h''-2h'''+6h''''-2h^{\mathrm V}-h^{\mathrm {VI}}&=e''''\\
\text{etc.}&
\end{aligned}
\]

\par\Needspace{5\baselineskip}
\begin{center}[2.]\end{center}
Arrangement of the length comparisons for determining an interval on a graduated scale in units of the entire scale.

\textit{Example.} The graduation marks on the scale were numbered from 0 to 840. The aim was to determine the interval from 0 to 87 in units of the whole scale from 0 to 840. — As an abbreviation, let
\[
0\ .\ 87\ .\ 174=\alpha
\]
mean that comparison of the length from 0 to 87 with the length from 87 to 174 showed the former to exceed the latter by $\alpha$ divisions of the micrometer, and so on.
\begin{center}Arrangement:\end{center}
\[
\begin{array}{rcrcrcl}
0&.&87&.&174&=&\alpha\\
0&.&174&.&348&=&\beta\\
0&.&348&.&696&=&\gamma\\
840&.&696&.&552&=&\delta\\
840&.&552&.&264&=&\varepsilon\\
0&.&264&.&528&=&\zeta\\
840&.&528&.&216&=&\eta\\
0&.&216&.&432&=&\theta\\
840&.&432&.&24&=&\iota\\
0&.&24&.&48&=&\kappa\\
0&.&48&.&96&=&\lambda\\
0&.&96&.&192&=&\mu\\
0&.&192&.&384&=&\nu\\
0&.&384&.&768&=&\pi\\
840&.&768&.&696&=&\rho
\end{array}
\]

\SourceLeaf{640}
\textit{Calculation.} Denote the full length of the scale by $840'$, the length sought (from 0 to 87) by $87'$, the length from 87 to 174 by $174'-87'$, and so on. This gives the following equations:
\[
\begin{aligned}
2\ .\ 87'-\alpha&=174'\\
2\ .\ 174'-\beta&=348'\\
2\ .\ 348'-\gamma&=696'\\
2\ .\ 696'-840'+\delta&=552'\\
2\ .\ 552'-840'+\varepsilon&=264'\\
2\ .\ 264'-\zeta&=528'\\
2\ .\ 528'-840'+\eta&=216'\\
2\ .\ 216'-\theta&=432'\\
2\ .\ 432'-840'+\iota&=24'\\
2\ .\ 24'-\kappa&=48'\\
2\ .\ 48'-\lambda&=96'\\
2\ .\ 96'-\mu&=192'\\
2\ .\ 192'-\nu&=384'\\
2\ .\ 384'-\pi&=768'\\
2\ .\ 768'-840'+\rho&=696'
\end{aligned}
\]
The result is
\[
\begin{aligned}
696'&=-840'+\rho-64.840'+64\iota-256.840'+256\eta-1024.840'\\
&\quad-2\pi-128\theta-512\zeta+1024\varepsilon\\
&\quad-4\nu-2048.840'\\
&\quad-8\mu+2048\delta\\
&\quad-16\lambda+4096.696'\\
&\quad-32\kappa
\end{aligned}
\]
Thus, if $840'=L$, $696'=y$, $87'=z$,
\SourceLeaf{641}
\[
\begin{aligned}
3393L&=4095y+\rho\\
&\qquad-2\pi\\
&\qquad-4\nu\\
&\qquad-8\mu\\
&\qquad-16\lambda\\
&\qquad-32\kappa\\
&\qquad+64\iota\\
&\qquad-128\theta\\
&\qquad+256\eta\\
&\qquad-512\zeta\\
&\qquad+1024\varepsilon\\
&\qquad+2048\delta
\end{aligned}
\]
\[
z=\tfrac18y+\tfrac12\alpha+\tfrac14\beta+\tfrac18\gamma
\]
Thus the required value of $z=87'$ in units of the full scale $L=840'$ is obtained if the micrometer is checked and the value of its divisions is thereby found to be uniform and is given in units of the distance between two graduation marks of the scale set according to the arrangement above (for example, in units of the length from 87 to 96).

%
\begin{center}GENERAL FORMULAS FOR THE EFFECT OF A LUMINOUS POINT $P$ ON A POINT $p$.\end{center}
I. Let $P$ be separated from $p$ by a surface that is either closed or infinite, and call its open part $s$. Let $\mathrm ds$ be an element of $s$ and $R,r$ its distances from $P,p$, respectively. Let $\rho$ be an unspecified normal to $\mathrm ds$ pointing toward the side on which $p$ lies, $\lambda$ a wavelength, $\dfrac{2\pi i}{\lambda}=\alpha$, and $w$ the angle between $R$ and $r$. The state of vibration at $p$ is then expressed by
\[
\int\frac{\mathrm ds}{Rr}\left(\frac{\partial R}{\partial\rho}+\frac{\partial r}{\partial\rho}\right)\frac{e^{\alpha(R+r)}}{\sin w}
\]
with the integral taken over all parts of $s$. Here $\dfrac{\partial R}{\partial\rho},-\dfrac{\partial r}{\partial\rho}$ are evidently the sines of the angles that $R$ and $r$ make with $\mathrm ds$.
\SourceLeaf{642}

II. Let the surface region $s$ be bounded by the line $u$. Let $\mathrm du$ be an. element of $u$ and $R,r$ its distances from $P$ and $p$. Let $w$ be the angle between $R$ and $r$, and $v$ the angle between $u$ and the plane through $R,r$.

Then the state of vibration at $p$ is
\[
=\int\frac{\mathrm du.\sin v}{Rr.\sin w}e^{\alpha(R+r)}
\]
More briefly

Let $x,y,z$ be the coordinates of each point in space, with
\[
\begin{array}{lccc}
P\, .\, .\, .&0,&0,&0\\
p\, .\, .\, .&0,&0,&h
\end{array}
\]
The state of vibration at $p$ is then
\[
=\int\frac{x\mathrm dy-y\mathrm dx}{xx+yy}.e^{\alpha(R+r)}:h
\]
with the integral taken along the boundary. Or, more briefly, if $\dfrac yx=\operatorname{tg}\theta$,
\[
=\int e^{\alpha(R+r)}\mathrm d\theta:h
\]

%
\par\nopagebreak[4]\medskip\noindent\makebox[\linewidth][c]{\rule{.20\linewidth}{.35pt}}\par
%
\SourceLeaf{643}
\section*{REMARKS.}
\addcontentsline{toc}{section}{Remarks}
\par\nopagebreak[4]\smallskip\noindent\makebox[\linewidth][c]{\rule{.08\linewidth}{.35pt}}\par

The investigations collected here in 21 numbered items were recorded in fragments and date from periods quite far apart. Nos. 1 and 2 occur in a diary among records of observations made in March, June and July 1833 on the galvanic currents induced by magnets. Nos. 6, 12, 18 and 21 are on separate sheets. They cannot be dated precisely, except for No. 18, which bears a date. The remaining items, excluding the letter [20.], are reproduced here in the order in which they appear in a notebook, where numerous developments on quite different subjects occur between them. The last of these items, containing the proof of \textsc{Ampère}'s fundamental theorem, was entered only after 1843. The others appear to belong to the period from 1833 to 1836.

All the different forms adopted here for the law of interaction between galvanic current elements follow from the principle that magnetism and galvanic currents are interchangeable, which is emphasized especially in No. 20. The investigations by \textsc{Wilhelm Weber} mentioned in this letter laid the groundwork for a theory set out in its completed form in 1846 in the first paper on electrodynamic measurements. In that theory, the total interaction between two particles of electricity (with the corresponding signs assigned to $e$, $e'$), at a distance $r$ from each other, is measured by
\[
ee'\left(\frac1{rr}-\frac1{cc}\frac1{rr}\frac{\mathrm dr^2}{\mathrm dt^2}+\frac2{cc}\frac1r\frac{\mathrm ddr}{\mathrm dt^2}\right)
\]
A positive value of this quantity signifies repulsion and a negative value signifies attraction. In the expression, $t$ denotes time and $c$ a speed. In their investigations (1855) into expressing measurements of current intensity in mechanical units, \textsc{Kohlrausch} and \textsc{Weber} found this speed to be $439450.10^6\,\dfrac{\text{millimeter}}{\text{second}}$.

\SourceLeaf{644}

The theorem in No. 4 has been given a purely geometric form. I felt I had to give it this place because of its importance for the theory of galvanic currents. Consider the integral that determines how many times the closed curve $s$ links the system of closed curves $s'$. If the elements of all the closed galvanic currents present in space are substituted for $\mathrm ds'$, this integral gives the algebraic sum of the intensities of those currents that pierce a surface bounded by $s$ and otherwise chosen arbitrarily. With this interpretation of $\mathrm ds'$, the integral itself equals $\dfrac1{4\pi}\int\dfrac{\mathrm dV}{\mathrm ds}\mathrm ds$ if $V$ denotes the potential function for the magnetic effects of the currents $s'$, as in No. 9. The theorem thus corresponds to the one stated by \textsc{Gauss} in his treatise on the attraction of ellipsoids. That theorem determines the mass enclosed by a closed surface $(\omega)$ from the inward normal forces of its attraction $\left(\dfrac{\mathrm dV}{\mathrm dN}\right)$ at the surface, by means of $\dfrac1{4\pi}\int\dfrac{\mathrm dV}{\mathrm dN}\mathrm d\omega$.

One way to obtain the indicated value of the integral above, $\dfrac1{4\pi}\allowbreak\int\dfrac{\mathrm dV}{\mathrm ds}\mathrm ds$, is to convert the integral expressions for the derivatives of $V$ with respect to the coordinates into integrals over surfaces bounded by the individual current conductors $s'$, with the surfaces $\omega$ chosen arbitrarily. A theorem indicated in Art. 38 of the general theory of terrestrial magnetism gives the difference between the values of the potential function at corresponding points on the two sides of a surface suitably covered with opposite magnetic fluids. By that theorem, the form thus obtained for the derivative of $V$ with respect to $s$ shows immediately that the required integral equals the algebraic sum of the intensities of the currents flowing along the boundaries of the surfaces that the curve $s$ pierces, namely the surfaces $\omega'$.

Integrals over a closed curve $s$ can be converted into integrals over a surface bounded by $s$, denoted by $\omega$. The following theorem gives this conversion. Take any orthogonal rectilinear or curvilinear coordinates $\xi,\eta,\zeta$, so that the square of the length element is given in general by an expression of the form
\[
\xi'\xi'\mathrm d\xi^2+\eta'\eta'\mathrm d\eta^2+\zeta'\zeta'\mathrm d\zeta^2
\]
and suppose that, at the points of the surface $\omega$, the arbitrary functions $\lambda,\mu,\nu$ of the coordinates $\xi,\eta,\zeta$ vary continuously together with their first derivatives. Then the identity
\[
\begin{aligned}
&\int\left(\lambda\frac{\mathrm d\xi}{\mathrm ds}+\mu\frac{\mathrm d\eta}{\mathrm ds}+\nu\frac{\mathrm d\zeta}{\mathrm ds}\right)\mathrm ds\\
&=\int\left\{\left(\frac{\mathrm d\mu}{\mathrm d\zeta}-\frac{\mathrm d\nu}{\mathrm d\eta}\right)\frac{\xi'}{\eta'\zeta'}\frac{\mathrm d\xi}{\mathrm dn}+\left(\frac{\mathrm d\nu}{\mathrm d\xi}-\frac{\mathrm d\lambda}{\mathrm d\zeta}\right)\frac{\eta'}{\zeta'\xi'}\frac{\mathrm d\eta}{\mathrm dn}\right.\\
&\qquad\left.+\left(\frac{\mathrm d\lambda}{\mathrm d\eta}-\frac{\mathrm d\mu}{\mathrm d\xi}\right)\frac{\zeta'}{\xi'\eta'}\frac{\mathrm d\zeta}{\mathrm dn}\right\}\mathrm d\omega
\end{aligned}
\]
always holds when $\xi,\eta,\zeta$ in the first integral are the coordinates of a point of the length element $\mathrm ds$, and $\xi,\eta,\zeta$ in the second are the coordinates of a point of the surface element $\mathrm d\omega$, with $n$ the normal to that surface element. The positive direction of the normal must be chosen as follows. Let $\mathrm dt$ be the first element of a curve that starts at a point of $\mathrm ds$, is normal to that element, and lies in the surface $\omega$. It must be possible, by continuously moving the coordinate system in space, to bring the positive directions of $\xi'\mathrm d\xi$, $\eta'\mathrm d\eta$, $\zeta'\mathrm d\zeta$ into coincidence, in that order, with the positive directions of $\mathrm dn$, $\mathrm ds$, $\mathrm dt$.

\SourceLeaf{645}

Repeated application of this theorem also proves \textsc{Ampère}'s fundamental theorem in the general form that directly reduces the potential function for the interaction between surfaces covered in a specified way with magnetic fluid to the potential function for the interaction between galvanic currents whose positions and intensities are determined by those surfaces and the magnetization.

The proof in No. 9 that the different expressions for the potential function $V$ have equal values can be given a symmetric form by introducing the function $R$
\[
\begin{aligned}
={}&xx\operatorname{arctang}\frac{yz}{xr}+yy\operatorname{arctang}\frac{zx}{yr}+zz\operatorname{arctang}\frac{xy}{zx}\\
&+2yzi\operatorname{arctang}\frac{xi}r+2zxi\operatorname{arctang}\frac{yi}r+2xyi\operatorname{arctang}\frac{zi}r
\end{aligned}
\]
where $i$ stands for $\BareRoot{-1}$, and noting that the equations
\[
\begin{array}{ll}
\dfrac{\mathrm ddR}{\mathrm dx^2}=2\operatorname{arctang}\dfrac{yz}{xr},&\dfrac{\mathrm ddR}{\mathrm dy\mathrm dz}=2i\operatorname{arctang}\dfrac{xi}r\\[5pt]
\dfrac{\mathrm ddR}{\mathrm dy^2}=2\operatorname{arctang}\dfrac{zx}{yr},&\dfrac{\mathrm ddR}{\mathrm dz\mathrm dx}=2i\operatorname{arctang}\dfrac{yi}r\\[5pt]
\dfrac{\mathrm ddR}{\mathrm dz^2}=2\operatorname{arctang}\dfrac{xy}{zr}.&\dfrac{\mathrm ddR}{\mathrm dx\mathrm dy}=2i\operatorname{arctang}\dfrac{zi}r
\end{array}
\]
\[
\frac{\mathrm ddR}{\mathrm dx^2}+\frac{\mathrm ddR}{\mathrm dy^2}+\frac{\mathrm ddR}{\mathrm dz^2}=(2m+1)\pi,\qquad\frac{\mathrm d^3R}{\mathrm dx\mathrm dy\mathrm dz}=-2\frac1r
\]
hold. The derivatives of the function $R(x,y,z)$ also give finite expressions for the potential functions for the magnetic effect of galvanic currents whose conductors consist of straight segments parallel to the axes of a rectangular coordinate system.

We owe our knowledge of the arrangement of length comparisons that \textsc{Gauss} used to determine an interval of a graduated scale in units of the whole scale to a note that Privy Court Councillor \textsc{Weber} made for himself in 1839 or 1840.

The theoretical investigations into diffraction phenomena were probably prompted by the work on that subject published by \textsc{F. M. Schwerd} in 1835. The two general formulas for the effect of a luminous point $P$ on a point $p$ are different. Consider surface integrals whose elements do not depend on the position of the plane passing through a point of the corresponding surface element $\mathrm ds$ and through the points $P$ and $p$. In the corresponding curve integrals, the elements likewise do not depend on the position of the plane through a point of the corresponding element of the boundary line $u$ and through the points $P$ and $p$. Their differentials, however, represent a change only in the angle $\theta$ between that plane and a fixed plane through $P$ and $p$. The general conversion of the surface integrals into the curve integrals follows from the equation
\SourceLeaf{646}
\[
\begin{aligned}
\int Q\mathrm d\theta=\int\frac{h.Q.\sin v.\mathrm du}{rR\sin w}
={}&\int\frac h{rR}.\frac1{2\sin\frac12w^2}.\frac{\mathrm dQ}{\mathrm d(R-r)}\frac{\mathrm d(R+r)}{\mathrm d\rho}.\mathrm ds\\
&-\int\frac h{rR}.\frac1{2\cos\frac12w^2}.\frac{\mathrm dQ}{\mathrm d(R+r)}.\frac{\mathrm d(R-r)}{\mathrm d\rho}\,\mathrm ds
\end{aligned}
\]
This equation is a special case of the theorem mentioned in the preceding remark, provided that $Q$ denotes a quantity depending only on $R$ and $r$ and varying continuously, together with its partial derivatives with respect to $R+r$ and $R-r$, at the points of the surface $s$. In addition, $w$ is defined more precisely than in the text. It denotes the angle between $R$ and $r$ enclosed by the positive directions of those lines, taken to agree with the directions in which the light ray travels.

\begin{flushright}\textsc{Schering.}\end{flushright}

\par\nopagebreak[4]\medskip\noindent\makebox[\linewidth][c]{\rule{.20\linewidth}{.35pt}}\par
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Copperplate from the 1835 first printing. Copenhagen and Milan}{en-copenhagen-milan-copperplate}\hypertarget{en-copenhagen-milan-copperplate}{}\zlabel{en-copenhagen-milan-copperplate}
\begin{center}
{\Large\bfseries Observed Variations of the Magnetic Needle in Copenhagen and Milan\par}
\smallskip 5 and 6 November 1834\par
\medskip
\begingroup
\def\GaussCopenhagenPlateMarkers{\node[anchor=west,font=\tiny,fill=white,inner sep=.5pt] at (1244,385) {5 Nov. a.m.};
\node[anchor=west,font=\tiny,fill=white,inner sep=.5pt] at (1659,385) {p.m.};
\node[anchor=west,font=\tiny,fill=white,inner sep=.5pt] at (2277,385) {6 Nov. a.m.};
\node[anchor=west,font=\tiny,fill=white,inner sep=.5pt] at (2894,385) {p.m.};}


\endgroup
\end{center}
\noindent Note. The upper line, the scale key on the left and the clock times above refer to Copenhagen. The lower line and the scale divisions on the right refer to Milan. The Milan clock times are 15 minutes less than the times in the heading.
\par\medskip
\noindent AI-produced editable redrawing of the copperplate in Heinrich Christian Schumacher’s \textit{Astronomische Nachrichten}, vol.~12, no.~276 (1835). The curves follow the engraved lines.
\par\medskip
\noindent\href{https://www.digitale-sammlungen.de/view/bsb10049437?page=231}{First printing, copperplate}\par
\noindent\href{https://www.digitale-sammlungen.de/view/bsb11040033?page=277}{Schumacher’s yearbook for 1836, reprinted plate}\par
\clearpage
%
\SourceLeaf{647}
\section*{CONTENTS.}
\addcontentsline{toc}{section}{Contents}
\begin{center}\bfseries GAUSS’S WORKS, VOLUME V.\par MATHEMATICAL PHYSICS.\end{center}
\par\nopagebreak[4]\smallskip\noindent\makebox[\linewidth][c]{\rule{.075\linewidth}{.35pt}}\par
\begingroup\fontsize{9}{11}\selectfont\raggedright
\par\Needspace{5\baselineskip}\medskip\noindent\textit{Papers}\par\smallskip
\noindent\hangindent=1em Theory of the Attraction of Homogeneous Ellipsoidal Bodies \unskip\hspace{1em plus 1fill}\mbox{1813 March . .\quad Page 1}\par\smallskip
\noindent\hangindent=1em On a New General Fundamental Law of Mechanics \unskip\hspace{1em plus 1fill}\mbox{1829\quad — 23}\par\smallskip
\noindent\hangindent=1em General Principles of the Theory of the Figure of Fluids in Equilibrium . . .\unskip\hspace{1em plus 1fill}\mbox{1829 Sept. . .\quad — 29}\par\smallskip
\noindent\hangindent=1em The Intensity of the Earth’s Magnetic Force Reduced to Absolute Measure . . .\unskip\hspace{1em plus 1fill}\mbox{1832 Dec. . .\quad — 79}\par\smallskip
\noindent\hangindent=1em General Theory of Terrestrial Magnetism . . . .\unskip\hspace{1em plus 1fill}\mbox{1838\quad 119}\par\smallskip
\noindent\hangindent=1em General Theorems on Attractive and Repulsive Forces That Act Inversely as the Square of the Distance \unskip\hspace{1em plus 1fill}\mbox{1839\quad — 195}\par\smallskip
\noindent\hangindent=1em Dioptrical Investigations . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1840 Dec. . .\quad — 243}\par\smallskip
\par\Needspace{5\baselineskip}\medskip\noindent\textit{Notices of the Author’s Own Papers.}\par\smallskip
\noindent\hangindent=1em Theory of the Attraction of Homogeneous Ellipsoidal Bodies .\unskip\hspace{1em plus 1fill}\mbox{1813 April . .\quad — 279}\par\smallskip
\noindent\hangindent=1em General Principles of the Theory of the Figure of Fluids in Equilibrium . . . .\unskip\hspace{1em plus 1fill}\mbox{1829 Oct. . .\quad — 287}\par\smallskip
\noindent\hangindent=1em The Intensity of the Earth’s Magnetic Force Reduced to Absolute Measure . . .\unskip\hspace{1em plus 1fill}\mbox{1832 Dec. . .\quad — 293}\par\smallskip
\noindent\hangindent=1em General Theorems Relating to the Inverse Ratio, etc. \unskip\hspace{1em plus 1fill}\mbox{1840 March .\quad — 305}\par\smallskip
\noindent\hangindent=1em Dioptrical Investigations . . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1841 Jan. . .\quad — 309}\par\smallskip
\par\Needspace{5\baselineskip}\medskip\noindent\textit{Miscellaneous Papers on Magnetism.}\par\smallskip
\noindent\hangindent=1em Terrestrial Magnetism and Magnetometers . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1836\quad — 315}\par\smallskip
\noindent\hangindent=1em Introduction to the Journal Results, etc. . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1836\quad — 345}\par\smallskip
\noindent\hangindent=1em A New Aid for Magnetic Observations . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1837 Oct\quad — 352}\par\smallskip
\noindent\hangindent=1em On a New Instrument Intended Primarily for Direct Observation of Changes in the Intensity of the Horizontal Component of Terrestrial Magnetism . . . . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1837\quad — 357}\par\smallskip
\noindent\hangindent=1em Instructions for Determining the Period of Oscillation of a Magnetic Needle . .\unskip\hspace{1em plus 1fill}\mbox{1837\quad — 374}\par\smallskip
\noindent\hangindent=1em On a Way to Make Deflections Easier to Observe . .\unskip\hspace{1em plus 1fill}\mbox{1839\quad — 395}\par\smallskip
\noindent\hangindent=1em On Determining the Constants of the Bifilar Magnetometer . . . . .\unskip\hspace{1em plus 1fill}\mbox{1840\quad — 404}\par\smallskip
\noindent\hangindent=1em Instructions for Determining the Magnetic Effect of a Bar Magnet at a Distance . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1840\quad — 427}\par\smallskip
\SourceLeaf{648}
\noindent\hangindent=1em On the Use of the Magnetometer to Determine Absolute Declination . . . . . . . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1841\quad Page 436}\par\smallskip
\noindent\hangindent=1em Observations of Magnetic Inclination in Göttingen . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1841\quad — 444}\par\smallskip
\par\Needspace{5\baselineskip}\medskip\noindent\textit{Papers on Various Topics in Mathematical Physics.}\par\smallskip
\noindent\hangindent=1em Fundamental Equations for the Motion of Heavy Bodies on the Rotating Earth . . . . . . . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1803\quad — 495}\par\smallskip
\noindent\hangindent=1em On Achromatic Doublet Objectives, Especially with a View to More Completely Eliminating Chromatic Dispersion . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1817 Dec. . .\quad — 504}\par\smallskip
\noindent\hangindent=1em Letter to \textsc{Brandes} on the Same Subject . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1831\quad — 509}\par\smallskip
\noindent\hangindent=1em Adjusting the Position of the Knife Edges of a Balance . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1837 March . .\quad — 511}\par\smallskip
\par\Needspace{5\baselineskip}\medskip\noindent\textit{Physical Observations.}\par\smallskip
\noindent\hangindent=1em Northern Lights on 7 January 1831 . . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1831 Feb. . .\quad — 517}\par\smallskip
\noindent\hangindent=1em Magnetic Observatory in Göttingen . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1834 Aug. . .\quad — 519}\par\smallskip
\noindent\hangindent=1em Observations of Magnetic Variation in Göttingen and Leipzig . .\unskip\hspace{1em plus 1fill}\mbox{1834 Oct. . .\quad — 523}\par\smallskip
\noindent\hangindent=1em Magnetic Observatory in Göttingen . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1835 March . .\quad — 528}\par\smallskip
\noindent\hangindent=1em Observations of Magnetic Variation in Copenhagen and Milan .\unskip\hspace{1em plus 1fill}\mbox{1835 March . .\quad — 537}\par\smallskip
\noindent\hangindent=1em Magnetic Observatory in Göttingen . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1836 June . .\quad — 540}\par\smallskip
\noindent\hangindent=1em Procedure to Be Followed at the Scheduled Observations . . . . .\unskip\hspace{1em plus 1fill}\mbox{1836\quad — 541}\par\smallskip
\noindent\hangindent=1em Extract from Three Years of Daily Observations of Magnetic Declination in Göttingen . . . . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1836\quad — 556}\par\smallskip
\noindent\hangindent=1em Explanations of the Plots and Numerical Readings for the Scheduled Observations .\unskip\hspace{1em plus 1fill}\mbox{1836\quad — 568}\par\smallskip
\noindent\hangindent=1em Explanations of the Plots and Numerical Readings for the Scheduled Observations .\unskip\hspace{1em plus 1fill}\mbox{1837\quad — 576}\par\smallskip
\noindent\hangindent=1em The Earth’s Magnetic South Pole . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1841\quad — 580}\par\smallskip
\par\Needspace{5\baselineskip}\medskip\noindent\textit{Reviews of Works by Other Authors.}\par\smallskip
\noindent\hangindent=1em \textsc{Benzenberg.} On \textsc{Dalton}'s Theory . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1830 Dec. . .\quad — 583}\par\smallskip
\noindent\hangindent=1em \textsc{Fischer.} Artificial Magnets . . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1832 Sept. .\quad — 591}\par\smallskip
\noindent\hangindent=1em Results of the Observations of the Magnetic Association . . . . .\unskip\hspace{1em plus 1fill}\mbox{1837 June . .\quad — 595}\par\smallskip
\noindent\hangindent=1em \textsc{Gerling.} Organization of the Mathematical and Physical Institute . . .\unskip\hspace{1em plus 1fill}\mbox{1842 April .\quad — 596}\par\smallskip
\par\Needspace{17\baselineskip}\medskip\noindent\textit{Posthumous Papers.}\par\smallskip
\noindent\hangindent=1em On Electrodynamics . . . . . . . . . . . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{\quad — 601}\par\smallskip
\noindent\hangindent=1em On Spherical Harmonics . . . . . . . . . . . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{\quad — 630}\par\smallskip
\noindent\hangindent=1em On Using the Comparator . . . . . . . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{\quad — 632}\par\smallskip
\noindent\hangindent=1em General Formulas for the Effect of a Luminous Point $P$ on a Point $p$ . .\unskip\hspace{1em plus 1fill}\mbox{\quad — 635}\par\smallskip
\noindent\hangindent=1em Remarks . . . . . . . . . . . . . . . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{\quad — 637}\par\smallskip
\par\medskip\noindent Lithographic plate for the theory of terrestrial magnetism, page 176.
\endgroup

\par\nopagebreak[4]\medskip\noindent\makebox[\linewidth][c]{\rule{.15\linewidth}{.35pt}}\par\nopagebreak[4]
\bigskip
\begin{center}
GÖTTINGEN,\par
\small PRINTED AT DIETERICH’S UNIVERSITY PRESS\par
W. FR. KAESTNER.
\end{center}
\clearpage
\pdfbookmark[0]{Edition and sources}{en-edition-notes}\hypertarget{en-edition-notes}{}\zlabel{en-edition-notes}
\begin{center}\Large\textbf{Edition and sources}\end{center}
\begingroup\small
\medskip
\noindent The complete treatise includes all fourteen articles, the historical note and the addendum. The volume title pages are included. The source is the Latin text in Carl Friedrich Gauss, \textit{Werke}, volume V, edited by the Royal Society of Sciences at Göttingen (1867), pp.~3--22, with the original title matter. The title-page vignette is reproduced from the second printing (Göttingen, 1877) digitized by the \href{https://archive.org/details/Werkecarlf05gausrich/page/n8/mode/1up}{University of California Libraries}.
\par\medskip
\noindent \href{https://github.com/KokunoYumeto/gauss-collected-works/releases/tag/gauss-original-language-2026-10-24}{Original-language edition}
\par\medskip
\noindent\textbf{Historical versions and related exposition}\par\smallskip
\noindent The 1813 German version in \textit{Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde}, vol.~28, pp.~37--41, and the German version in Albert Wangerin (ed.), \textit{Ueber die Anziehung homogener Ellipsoide} (Leipzig, 1890), pp.~50--74, were consulted. Arthur Cayley’s \textit{On Gauss’s Method for the Attraction of Ellipsoids} (1857), as reprinted in \textit{Collected Mathematical Papers}, vol.~III (1890), pp.~25--28, is a separate exposition.
\par\medskip
\noindent \href{https://www.digitale-sammlungen.de/de/view/bsb10538617?page=43}{1813}\quad\href{https://archive.org/details/ueberdieanziehu00wanggoog}{1890}\quad\href{https://rcin.org.pl/dlibra/publication/184416/edition/170906/on-gauss-method-for-the-attraction-of-ellipsoids-cayley-arthur-1821-1895?language=en}{Cayley}
\par\medskip
\noindent\textbf{Mechanics}\par\smallskip
\noindent The complete 1829 paper, including both of Gauss’s notes, is AI-translated from German. It appeared in \textit{Journal für die reine und angewandte Mathematik}, vol.~4 (1829), pp.~232--235, and is included here from \textit{Werke}, volume V, pp.~25--28, with its title page. For comparison, D. H. Delphenich’s English translation is available as a standalone PDF and in his \textit{Selected Papers on Gauss’s Principle of Least Constraint} (Neo-Classical Press, 2020).
\par\medskip
\noindent \href{https://doi.org/10.1515/crll.1829.4.232}{1829 original}\quad\href{https://www.neo-classical-physics.info/uploads/3/4/3/6/34363841/gauss_-_princ_least_constraint.pdf}{Delphenich}\quad\href{https://www.neo-classical-physics.info/uploads/3/4/3/6/34363841/selecta_on_least_constraint.pdf#page=95}{2020 collection}
\par\medskip
\Needspace{4\baselineskip}
\noindent\textbf{Fluid equilibrium}\par\smallskip
\noindent The complete Latin treatise is AI-translated with all 34 articles and Gauss’s four notes, from \textit{Werke}, volume V, pp.~31--77, with its 1830 title page. Rudolf Heinrich Weber’s 1903 German translation, edited by Heinrich Weber in Ostwald’s series (no.~135), is a separate historical version.
\par\smallskip
\noindent \href{https://archive.org/details/allgemeinegrund00gausgoog}{Weber’s German edition (1903)}
\par\endgroup
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Terrestrial magnetism}{en-magnetism-source-notice}\hypertarget{en-magnetism-source-notice}{}\zlabel{en-magnetism-source-notice}
\begin{center}\Large\textbf{Terrestrial magnetism}\end{center}
The complete Latin treatise is AI-translated from \textit{Werke}, volume V (1867), pp.~79--118. It includes the 1832 presentation and 1841 publication title, the repeated title, the introduction, all 28 articles and Gauss’s six historical notes.

The German version by Dr.~Kiel, edited by E.~Dorn (Wilhelm Engelmann, Leipzig, 1894, \textit{Ostwald’s Klassiker}, no.~53), and Susan P.~Johnson’s July 1995 English draft translated from Kiel’s German are separate translations consulted for comparison.

\noindent\href{https://archive.org/details/dieintensittde00gausuoft}{Kiel and Dorn (1894)}\quad
\href{https://21sci-tech.com/translations/gaussMagnetic.pdf}{Johnson (1995)}

\noindent
The formal title in the source reads \textit{ad mensuram ACSOLUTAM revocata}. The repeated title before the introduction reads \textit{ad mensuram ABSOLUTAM revocata}.

\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{General Theory of Terrestrial Magnetism: Edition and sources}{en-erdmagnetismus-source-notice}\hypertarget{en-erdmagnetismus-source-notice}{}\zlabel{en-erdmagnetismus-source-notice}
\begin{center}\Large\textbf{General Theory of Terrestrial Magnetism}\end{center}

AI-translated from the German text in Carl Friedrich Gauss, \textit{Werke}, volume V (Göttingen, 1867), pp.~119--193, with AI-produced typesetting. The edition contains both titles, the introduction, all 41 articles and eight historical notes, the addendum with its historical editorial passages, and the comparison and auxiliary tables. The two diagrams on the historical plate are reproduced as editable traces, with approximate hatching and stroke weights.

The separate historical map of \(V/R\) named in the text is outside the available editable source. The three divisions of the chart described in Article 30 can be consulted in the reproductions from the 1839 annex in Glassmeier and Tsurutani’s edition.

Elizabeth Juliana Sabine’s English translation, revised by Sir John Herschel, appeared in Richard Taylor’s \textit{Scientific Memoirs}, volume 2 (1841), pp.~184--251. It and the revised translation by K.-H.~Glassmeier and B.~T.~Tsurutani in \textit{History of Geo- and Space Sciences} 5 (2014), pp.~11--62, were consulted for comparison.

\noindent\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{German source (1867)}\quad
\href{https://en.wikisource.org/wiki/Scientific_Memoirs/2/General_Theory_of_Terrestrial_Magnetism?oldid=4352379}{Sabine and Herschel (1841)}\quad
\href{https://doi.org/10.5194/hgss-5-11-2014}{Glassmeier and Tsurutani (2014)}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{General Theorems on Forces of Attraction and Repulsion. Edition and sources}{en-lehrsaetze-source-notice}\hypertarget{en-lehrsaetze-source-notice}{}\zlabel{en-lehrsaetze-source-notice}
\begin{center}\Large\textbf{General Theorems on Forces of Attraction and Repulsion}\end{center}

AI-translated from the German text in Carl Friedrich Gauss, \textit{Werke}, volume V (Göttingen, 1867), pp.~195--242, with AI-produced typesetting. The edition contains the formal title and historical imprint, the repeated heading, all 37 articles and Gauss's note to Article 12. The original paper appeared in \textit{Resultate aus den Beobachtungen des magnetischen Vereins im Jahre 1839}, edited by Gauss and Weber (Leipzig, 1840).

An English version in Richard Taylor (ed.), \textit{Scientific Memoirs}, volume III, part X, Article VII (1843), pp.~153--196, was used for comparison. A.~K.~T.~Assis's edited and annotated opening excerpt, posted in October 2024, was also consulted. For modern German terminology, the comparison included Alexander Mirlin's \textit{Skript Elektrodynamik}, Chapter I, \textit{Elektrostatik}, at KIT.

\noindent\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{German source (1867)}\quad
\href{https://archive.org/details/scientificmemoir03memo/page/153/mode/1up}{English version (1843)}\quad
\href{https://www.ifi.unicamp.br/~assis/Gauss-1840.pdf}{Assis's opening excerpt (2024)}\quad
\href{https://www.tkm.kit.edu/downloads/ws2012_theoc/Kapitel-I-Elektrostatik.pdf}{Mirlin, Elektrostatik}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Dioptrical Investigations. Edition and sources}{en-dioptrische-source-notice}\hypertarget{en-dioptrische-source-notice}{}\zlabel{en-dioptrische-source-notice}
\begin{center}\Large\textbf{Dioptrical Investigations}\end{center}

AI-translated from the German text in Carl Friedrich Gauss, \textit{Werke}, volume V (Göttingen, 1867), native leaves 249--282. This edition contains the formal title and imprint, repeated heading, introduction and all 22 articles, with AI-produced typesetting. The work was presented on 10 December 1840. Its title gives the first volume of the Göttingen society's transactions and the Göttingen imprint of 1843. The example in Article 19 retains the original units and decimal commas.

Bernard Rosett's English typescript \textit{Optical Investigations}, dated July 1941, was consulted for its title page, translator's note, introduction and Articles 1--22. Rosett also wrote the separate appendix. An opening excerpt of the English abstract in Richard Taylor (ed.), \textit{Scientific Memoirs}, vol.~III (1843), Art.~XIX, pp.~490--498, communicated by W.~H.~Miller, was also consulted. The Karlsruhe Institute of Technology's articles \textit{Brechung} and \textit{Linsen} provided modern German optics terminology.

\noindent\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{German source (1867)}\quad
\href{https://wp.optics.arizona.edu/jsasian/wp-content/uploads/sites/33/2016/02/Gauss.pdf}{Rosett (1941)}\quad
\href{https://archive.org/details/scientificmemoir03memo/page/490/mode/1up}{English abstract (1843)}\quad
\par\smallskip\noindent\href{https://labs.physik.kit.edu/prakt-klass-physik-manuals/P1/Geometrische_Optik/doc/Hinweise-Brechung/}{KIT: Brechung}\quad
\href{https://labs.physik.kit.edu/prakt-klass-physik-manuals/P1/Geometrische_Optik/doc/Hinweise-Linsen/}{KIT: Linsen}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Notices of the Author’s Own Papers. Edition and sources}{en-anzeigen-source-notice}\hypertarget{en-anzeigen-source-notice}{}\zlabel{en-anzeigen-source-notice}
\begin{center}\Large\textbf{Notices of the Author’s Own Papers}\end{center}

AI-translated from German, with AI-produced typesetting. The German source is Carl Friedrich Gauss, \textit{Werke}, volume V (Göttingen, 1867), division title and the notice from the \textit{Göttingische gelehrte Anzeigen} of April 5, 1813, native leaves 283--291. The notice discusses Gauss’s memoir on the attraction of homogeneous ellipsoids.

\noindent\textbf{Translation of Lagrange’s French quotation}\par\smallskip
\noindent Their solutions can only be regarded as masterpieces of analysis, but one may still wish for a more direct and simpler solution, and the continual advances in analysis give reason to hope for one.

\medskip\noindent\textbf{Related exposition}\par\smallskip
\noindent Isaac Todhunter discusses the Latin memoir in \textit{A History of the Mathematical Theories of Attraction and the Figure of the Earth}, vol.~II (1873), §§~1162--1175. He also identifies the historical German notice and its reprint.

\medskip\noindent\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{German source (1867)}\quad
\href{https://www.gutenberg.org/ebooks/69832}{Todhunter (1873)}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Magnetic Association, 1836. Edition and sources}{en-einleitung-1836-sources}\hypertarget{en-einleitung-1836-sources}{}\zlabel{en-einleitung-1836-sources}
\begin{center}
\Large\textbf{Introduction to the Magnetic Association's 1836 Observations}
\end{center}

Carl Friedrich Gauss wrote this introduction for the first volume of the \textit{Resultate aus den Beobachtungen des magnetischen Vereins}, edited by Gauss and Wilhelm Weber (Göttingen, 1837), pp.~3--12. The English text is AI-translated, with AI-produced typesetting, from the collected German edition, \textit{Werke}, volume V (Göttingen, 1867), pp.~345--351. The historical place names and the distance unit \textit{Meilen} follow that text.

\medskip\noindent\textbf{Historical English translation}\par\smallskip
\noindent W.~Francis translated the introduction for Richard Taylor's \textit{Scientific Memoirs}, vol.~II (London, 1841), Article~II, pp.~20--25. Professor Lloyd and Major Sabine revised the translation. The historical English text also appears with editorial notes in André Koch Torres Assis (ed.), \textit{Wilhelm Weber's Main Works on Electrodynamics Translated into English}, vol.~I (Montreal, 2021), ch.~8, pp.~81--84.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Collected German text (1867)}\quad
\href{https://archive.org/details/ResultateausdenBd1Gaus/page/n9/mode/2up}{First printing (1837)}\par\smallskip\noindent
\href{https://archive.org/details/s1id11857360/page/n82/mode/2up}{Francis (1841)}\quad
\href{https://www.ifi.unicamp.br/~assis/Weber-in-English-Vol-1.pdf\#page=84}{Assis (2021)}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{A New Aid for Magnetic Observations. Edition and sources}{en-anzeige-1837-10-30-sources}\hypertarget{en-anzeige-1837-10-30-sources}{}\zlabel{en-anzeige-1837-10-30-sources}
\begin{center}\Large\textbf{A New Aid for Magnetic Observations}\end{center}

This notice of Carl Friedrich Gauss's lecture of 19 September 1837 appeared in the \textit{Göttingische gelehrte Anzeigen} on 30 October 1837. The text is AI-translated from the collected German edition, \textit{Werke}, volume V (Göttingen, 1867), pp.~352--356, with AI-produced typesetting. The lengths and the weight of the magnet retain the historical units \textit{Meile}, \textit{Fuß} and \textit{Pfund}.

\medskip\noindent
Gauss's separate treatise on the same instrument appeared in the volume of the \textit{Resultate} for 1837, published in 1838. William Francis translated that treatise for Richard Taylor's \textit{Scientific Memoirs}, vol.~II (1841), pp.~252--267, with revisions by Major Sabine and Professor Lloyd. The opening of that translation was consulted in André Koch Torres Assis (ed.), \textit{Wilhelm Weber's Main Works on Electrodynamics Translated into English}, vol.~I (2021), ch.~11.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Collected German text (1867)}\quad
\href{https://www.ifi.unicamp.br/~assis/Weber-in-English-Vol-1.pdf\#page=126}{Separate treatise in English}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{A New Instrument for Measuring Changes in Magnetic Intensity. Edition and sources}{en-instrument-1837-sources}\hypertarget{en-instrument-1837-sources}{}\zlabel{en-instrument-1837-sources}
\begin{center}\Large\textbf{A New Instrument for Measuring Changes in Magnetic Intensity}\end{center}

This treatise by Carl Friedrich Gauss appeared in the \textit{Resultate aus den Beobachtungen des magnetischen Vereins} for 1837, edited by Gauss and Wilhelm Weber and published in Göttingen in 1838. The full text and all five historical notes are AI-translated from the collected German edition in \textit{Werke}, volume V (Göttingen, 1867), the unnumbered opening and pp.~358--373, with AI-produced typesetting. Measurements retain the original historical units \textit{Meile}, \textit{Fuß}, \textit{Zoll} and \textit{Pfund}. Here the duration of a swing is the time between successive extreme positions.

\medskip\noindent
William Francis translated the treatise for Richard Taylor's \textit{Scientific Memoirs}, vol.~II (1841), part VI, article VI, pp.~252--266, with revisions by Major Sabine and Professor Lloyd. Taylor's separate editorial appendix extends through p.~267. André Koch Torres Assis's 2021 edition, \textit{Wilhelm Weber's Main Works on Electrodynamics Translated into English}, vol.~I, ch.~11, pp.~123--134, presents the Francis translation and distinguishes notes by Gauss, Taylor and Assis. For German instrument terminology, see Julia Bloemer and Benjamin Mirwald (eds.), Deutsches Museum, \textit{Messingstab mit Magnet}, no.~1125, version of 24 August 2016.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Collected German text (1867)}\par
\noindent\href{https://archive.org/details/s1id11857360}{Francis translation in \textit{Scientific Memoirs} (1841)}\par
\noindent\href{https://www.ifi.unicamp.br/~assis/Weber-in-English-Vol-1.pdf\#page=126}{Assis edition of the Francis translation (2021)}\par
\noindent\href{https://digital.deutsches-museum.de/projekte/gruendungssammlung/detail/1125/}{Deutsches Museum, instrument catalogue}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Instructions for Determining the Duration of a Magnetic Needle’s Swing. Edition and sources}{en-magnetic-needle-swing-sources}\hypertarget{en-magnetic-needle-swing-sources}{}\zlabel{en-magnetic-needle-swing-sources}
\begin{center}\Large\textbf{Instructions for Determining the Duration of a Magnetic Needle’s Swing}\end{center}

Carl Friedrich Gauss’s instructions appeared in the \textit{Resultate aus den Beobachtungen des magnetischen Vereins} for 1837, article IV. This AI translation and AI-produced typesetting follow the complete German text in \textit{Werke}, vol.~V (Göttingen, 1867), the unnumbered opening and pp.~375--394, including the five historical notes. A swing here runs from one extreme position to the next. The observations and formulas retain their historical notation and units.

\smallskip\noindent
For terminology on passage instruments and timing, see the Deutsches Museum catalogue entry \textit{Passageinstrument}, edited by Julia Bloemer and Benjamin Mirwald, no.~701, version of 24 August 2016, and its glossary entries \textit{Auge-Ohr-Methode} and \textit{Fadenkreuz}. For modern German terminology on damped oscillations, see the Karlsruhe Institute of Technology physics laboratory manuals linked below.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Collected German edition (1867)}\par
\noindent\href{https://digital.deutsches-museum.de/projekte/gruendungssammlung/detail/701/}{Passage instrument catalogue entry}\par
\noindent\href{https://digital.deutsches-museum.de/projekte/gruendungssammlung/glossar/}{Deutsches Museum glossary}\par
\noindent\href{https://labs.physik.kit.edu/prakt-klass-physik-manuals/P1/Resonanz/doc/Hinweise-Schwingung/}{KIT Classical Physics Laboratory, notes on oscillations}\par
\noindent\href{https://labs.physik.kit.edu/prakt-nebenfach-manuals/Experiments/Erzwungene_Schwingungen/}{KIT Physics Laboratory, forced oscillations}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{On a Way to Make Deflections Easier to Observe. Edition and sources}{en-deflection-1839-sources}\hypertarget{en-deflection-1839-sources}{}\zlabel{en-deflection-1839-sources}
\begin{center}\Large\textbf{On a Way to Make Deflections Easier to Observe}\end{center}

Carl Friedrich Gauss’s work appeared in the \textit{Resultate aus den Beobachtungen des magnetischen Vereins} for 1839, article II. The complete eight articles and historical note are AI-translated from the German text in \textit{Werke}, vol.~V (Göttingen, 1867), pp.~395--403, with AI-produced typesetting. A swing runs from one extreme position to the next. The notation, numerical table and historical units follow the German edition.

\medskip\noindent
For the instrument terminology, see the Deutsches Museum catalogue entry \textit{Kommutator}, edited by Julia Bloemer and Benjamin Mirwald, no.~1062, version of 24 August 2016.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Collected German edition (1867)}\par
\noindent\href{https://digital.deutsches-museum.de/projekte/gruendungssammlung/detail/1062/}{Deutsches Museum, commutator catalogue entry}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{On Determining the Constants of the Bifilar Magnetometer. Edition and sources}{en-bifilar-constants-1840-sources}\hypertarget{en-bifilar-constants-1840-sources}{}\zlabel{en-bifilar-constants-1840-sources}
\begin{center}\Large\textbf{On Determining the Constants of the Bifilar Magnetometer}\end{center}

Carl Friedrich Gauss’s paper appeared in the \textit{Resultate aus den Beobachtungen des magnetischen Vereins} for 1840, article I. All fourteen articles and the historical note are AI-translated from the German text in \textit{Werke}, vol.~V (Göttingen, 1867), pp.~404--426, with AI-produced typesetting. The formulas, numerical values and historical units follow the German edition.

\medskip\noindent
For related instrument terminology, see the Wiechert’sche Erdbebenwarte Göttingen’s account of the Göttingen Magnetic Club and the Deutsches Museum catalogue entry on the mirror mount for bar magnets, edited by Julia Bloemer and Benjamin Mirwald, no.~1117, version of 24 August 2016. The museum entry describes a unifilar instrument.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Collected German edition (1867)}\par
\noindent\href{https://www.erdbebenwarte.de/en/goettinger-magnetischer-verein/}{Wiechert’sche Erdbebenwarte, Göttingen Magnetic Club}\par
\noindent\href{https://digital.deutsches-museum.de/projekte/gruendungssammlung/detail/1117/}{Deutsches Museum, mirror mount catalogue entry}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Instructions for Determining the Magnetic Effect Exerted by a Bar Magnet at a Distance. Edition and sources}{en-magnetic-effect-at-distance-1840-sources}\hypertarget{en-magnetic-effect-at-distance-1840-sources}{}\zlabel{en-magnetic-effect-at-distance-1840-sources}
\begin{center}\Large\textbf{Instructions for Determining the Magnetic Effect Exerted by a Bar Magnet at a Distance}\end{center}

Carl Friedrich Gauss’s paper appeared in the \textit{Resultate aus den Beobachtungen des magnetischen Vereins} for 1840, article II. All seven articles and the introduction are AI-translated from the German text in \textit{Werke}, vol.~V (Göttingen, 1867), pp.~427--435, with AI-produced typesetting. The coordinates, signs, historical units and both numerical tables follow that edition.

\medskip\noindent
For related terminology, see the U.S. Geological Survey’s introduction to geomagnetism and the GFZ Helmholtz Centre for Geosciences’ overview of the Earth's magnetic field. The coordinates in this paper follow Gauss’s conventions.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Collected German edition (1867)}\par
\noindent\href{https://doi.org/10.1007/978-3-642-49319-5_20}{German reprint (1877)}\par
\noindent\href{https://www.usgs.gov/programs/geomagnetism/introduction-geomagnetism}{U.S. Geological Survey, Introduction to Geomagnetism}\par
\noindent\href{https://www.gfz.de/sektion/geomagnetismus/daten-produkte-dienste/haeufig-gestellte-fragen-zum-thema-erdmagnetismus}{GFZ, frequently asked questions about geomagnetism}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{On Using the Magnetometer to Determine Absolute Declination. Edition and sources}{en-absolute-declination-1841-sources}\hypertarget{en-absolute-declination-1841-sources}{}\zlabel{en-absolute-declination-1841-sources}
\begin{center}\Large\textbf{On Using the Magnetometer to Determine Absolute Declination}\end{center}

Carl Friedrich Gauss’s paper appeared in the \textit{Resultate aus den Beobachtungen des magnetischen Vereins} for 1841, article I. The full paper and both historical notes are AI-translated from the German text in \textit{Werke}, vol.~V (Göttingen, 1867), pp.~436--443, with AI-produced typesetting. The geometrical argument, observation records and numerical notation follow that edition.

\medskip\noindent
For related theodolite terminology, see Helmut Fuchs and Tatjana Koukal, \textit{Vermessungskunde für Forstwirte}, pp.~91--92, Universität für Bodenkultur. Gauss’s instrument geometry and conventions govern the translation.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Collected German edition (1867)}\par
\noindent\href{https://doi.org/10.1007/978-3-642-49319-5_21}{German reprint (1877)}\par
\noindent\href{https://boku.ac.at/fileadmin/data/H03000/H85000/H85700/skripten/857143/Vermessungskunde-FW.pdf}{Fuchs and Koukal, Vermessungskunde für Forstwirte}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Observations of Magnetic Inclination in Göttingen. Edition and sources}{en-inclination1841-edition}\hypertarget{en-inclination1841-edition}{}\zlabel{en-inclination1841-edition}
\begin{center}\Large\textbf{Observations of Magnetic Inclination in Göttingen}\end{center}

Carl Friedrich Gauss’s paper appeared in the \textit{Resultate aus den Beobachtungen des magnetischen Vereins} for 1841, article II. All 34 articles and six historical notes are AI-translated from the German text of \textit{Werke}, vol.~V (Göttingen, 1867), pp.~444--492, with AI-produced typesetting. The observations, tables and numerical notation follow that edition.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Collected German edition (1867)}\par
\noindent\href{https://doi.org/10.1007/978-3-642-49319-5_22}{German reprint (1877)}\par
\noindent\href{https://collections.whipplemuseum.cam.ac.uk/objects/12342/}{Related Robinson dip circle, Whipple Museum, accession 3781}

\medskip\noindent
Sources cited by Gauss include Johann Caspar Horner’s \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10131088_00105/full/1500,/0/default.jpg}{article on the dip circle}, the report by Humphrey Lloyd, Edward Sabine and James Clarke Ross on \href{https://archive.org/download/reportofbritisha05unse/page/n207.jpg}{magnetic observations in Ireland}, and Adolph Erman’s \href{https://resolver.sub.uni-goettingen.de/purl?PPN329604732}{physical observations}. The closing comparison cites \href{https://books.google.com/books?id=O_kOAAAAQAAJ&pg=PA152}{Alexandre de Humboldt’s Göttingen entries}, \href{https://doi.org/10.1017/S008045680002980X}{James D. Forbes’s measurements} and \href{https://gdz.sub.uni-goettingen.de/id/PPN35283028X_0003_2NS}{Johann Tobias Mayer’s dip-needle study}.
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Fundamental Equations for the Motion of Heavy Bodies on the Rotating Earth. Edition and sources}{en-rotating-earth-edition}\hypertarget{en-rotating-earth-edition}{}\zlabel{en-rotating-earth-edition}
\begin{center}\Large\textbf{Fundamental Equations for the Motion of Heavy Bodies on the Rotating Earth}\end{center}

The two letters from Carl Friedrich Gauss to Johann Friedrich Benzenberg, dated 2 February and 8 March 1803, and the complete derivation are AI-translated from the German text of \textit{Werke}, vol.~V (Göttingen, 1867), pp.~495--503. The typesetting is AI-produced, including the editable diagram. The equations and reported numerical values follow the collected edition.

The letters and derivation also appeared in Johann Friedrich Benzenberg’s \textit{Dr. Benzenbergs Versuche über die Umdrehung der Erde} (Dortmund, bey Mallinkrodt, 1804), pp.~349--353 and 363--371, respectively. The copy linked here is held by ETH-Bibliothek Zürich (Rar 1913). S. Draszow and U. Backhaus give a separate modern account of fall experiments in \textit{Dreht sich die Erde wirklich?} (Augsburg, 2003).

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Collected German edition (1867)}\par
\noindent\href{https://doi.org/10.3931/e-rara-14813}{Benzenberg’s book (1804)}\par
\noindent\href{https://doi.org/10.1007/978-3-642-49319-5_23}{German reprint (1877)}\par
\noindent\href{https://www.didaktik.physik.uni-due.de/backhaus/publicat/FallversucheDPG.pdf}{Draszow and Backhaus (2003)}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{On Achromatic Doublet Objectives. Edition and sources}{en-doublet-edition}\hypertarget{en-doublet-edition}{}\zlabel{en-doublet-edition}
\begin{center}\Large\textbf{On Achromatic Doublet Objectives}\end{center}

Carl Friedrich Gauss’s paper on achromatic doublet objectives and the elimination of colour dispersion is AI-translated from the German text of \textit{Werke}, vol.~V (Göttingen, 1867), pp.~504--508, with AI-produced typesetting. The complete paper includes the bracketed historical note and both editable tables.

The paper appeared in the November--December 1817 issue of \textit{Zeitschrift für Astronomie und verwandte Wissenschaften}, edited by B.~von Lindenau and J.~G.~F. Bohnenberger, vol.~4, pp.~345--351. The historical journal and the collected edition are separately linked. Gauss cites Bohnenberger’s related 1816 paper in vol.~1, pp.~279 and 392.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Collected German edition (1867)}\par
\noindent\href{https://www.digitale-sammlungen.de/view/bsb10061006?page=345}{Original journal article (1817)}\par
\noindent\href{https://www.digitale-sammlungen.de/view/bsb10061006?page=390}{Journal errata}\par
\noindent\href{https://www.digitale-sammlungen.de/view/bsb10061003?page=287}{Bohnenberger, p.~279}\quad
\href{https://www.digitale-sammlungen.de/view/bsb10061003?page=400}{p.~392}\par
\noindent\href{https://doi.org/10.1007/978-3-642-49319-5_24}{German reprint (1877)}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Letter from Gauss to Brandes. Edition and sources}{en-brandes-edition}\hypertarget{en-brandes-edition}{}\zlabel{en-brandes-edition}
\begin{center}\Large\textbf{Letter from Gauss to Brandes}\end{center}

Carl Friedrich Gauss’s letter to Heinrich Wilhelm Brandes is AI-translated from the German text in \textit{Werke}, vol.~V (Göttingen, 1867), pp.~509--510, with AI-produced typesetting. The complete letter and the collected edition’s bracketed note are included.

Brandes quotes the letter in his article \textit{Linsenglas} in Johann Samuel Traugott Gehler’s \textit{Physikalisches Wörterbuch}, vol.~6, part~1 (Leipzig, E.~B. Schwickert, 1831), pp.~437--439. The title page credits Brandes, Gmelin, Horner, Muncke and Pfaff with preparing this revised edition. The linked copy is held by ETH-Bibliothek Zürich (Rar 8737: 6/1).

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Collected German edition (1867)}\par
\noindent\href{https://www.e-rara.ch/zut/content/titleinfo/2538108}{Gehler’s dictionary (1831)}\quad
\href{https://www.e-rara.ch/i3f/v20/2538554/full/1300,/0/default.jpg}{Letter opening, p.~437}\par
\noindent\href{https://doi.org/10.1007/978-3-642-49319-5_25}{German reprint (1877)}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Adjusting the Knife Edges of a Balance. Edition and sources}{en-balance-edition}\hypertarget{en-balance-edition}{}\zlabel{en-balance-edition}
\begin{center}\Large\textbf{Adjusting the Knife Edges of a Balance}\end{center}

The complete report on Carl Friedrich Gauss’s method for adjusting the knife edges of a beam balance is AI-translated from the German text in \textit{Werke}, vol.~V (Göttingen, 1867), pp.~511--513, with AI-produced typesetting.

The report appeared in \textit{Göttingische gelehrte Anzeigen}, issue~41, 13 March 1837, pp.~401--405. The reprint in \textit{Astronomische Nachrichten}, vol.~14, no.~327 (1837), cols.~241--244, attributes it to Gauss. The text speaks of Gauss in the third person and reports on his talk at the Royal Society of Sciences.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Collected German edition (1867)}\par
\noindent\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538714_00407/full/1150,/0/default.jpg}{Original journal issue, p.~401}\par
\noindent\href{https://mctoon.net/wp-content/uploads/2019/12/astronomische-nachrichten-313-336.pdf\#page=141}{Astronomische Nachrichten reprint (1837)}\par
\noindent\href{https://doi.org/10.1007/978-3-642-49319-5_26}{German reprint (1877)}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Northern Lights on 7 January 1831. Edition and sources}{en-aurora-1831-edition}\hypertarget{en-aurora-1831-edition}{}\zlabel{en-aurora-1831-edition}
\begin{center}\Large\textbf{Northern Lights on 7 January 1831}\end{center}

The complete report on the northern lights, including the extract from Professor Gerling’s account in Marburg and the notice of Professor Harding’s observations in Göttingen, is AI-translated from the German in Carl Friedrich Gauss’s \textit{Werke}, vol.~V (Göttingen, 1867), pp.~517--519, with AI-produced typesetting. It appeared in the \textit{Göttingische gelehrte Anzeigen} on 28 February 1831.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Collected German edition (1867)}\par
\noindent\href{https://doi.org/10.1007/978-3-642-49319-5_27}{German reprint (1877)}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Magnetic Observatory in Göttingen. August 1834. Edition and sources}{en-observatory-1834-edition}\hypertarget{en-observatory-1834-edition}{}\zlabel{en-observatory-1834-edition}
\begin{center}\Large\textbf{Magnetic Observatory in Göttingen}\end{center}

The complete August 1834 report on the Göttingen magnetic observatory, including both tables, is AI-translated from the German in Carl Friedrich Gauss’s \textit{Werke}, vol.~V (Göttingen, 1867), pp.~519--525, with AI-produced typesetting. It describes the observatory’s building and instruments, coordinated observations of magnetic declination, measurements of the Earth’s magnetic intensity and Wilhelm Weber’s wire connection for galvanic experiments and telegraphic signalling.

The report appeared in the \textit{Göttingische gelehrte Anzeigen}, no.~128, 9 August 1834, pp.~1265--1274. An abridgement appeared in \textit{Polytechnisches Journal}, vol.~55 (1835), miscellany, p.~393 onwards. An abridged English excerpt of the telegraph passage appeared in the unsigned \textit{Sketch of William Edward Weber} in \textit{Popular Science Monthly}, vol.~40, February 1892.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Collected German edition (1867)}\par
\noindent\href{https://doi.org/10.1007/978-3-642-49319-5_28}{German reprint (1877)}\par
\noindent\href{https://dingler.bbaw.de/articles/mi055069_1.html}{German abridgement (1835)}\par
\noindent\href{https://en.wikisource.org/w/index.php?title=Popular_Science_Monthly/Volume_40/February_1892/Sketch_of_William_Edward_Weber\&oldid=8847389}{English excerpt (1892)}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Observations of Magnetic Variation in Göttingen and Leipzig. Edition and sources}{en-oct1834-edition}\hypertarget{en-oct1834-edition}{}\zlabel{en-oct1834-edition}
\begin{center}\Large\textbf{Observations of Magnetic Variation\\in Göttingen and Leipzig}\end{center}

The complete collected version of Carl Friedrich Gauss’s report on the observations of 1 and 2 October 1834 is AI-translated from the German in \textit{Werke}, vol.~V (Göttingen, 1867), pp.~525--528, with AI-produced typesetting. It includes the worked example with the six readings, the five intermediate means and the final mean.

The journal version appeared as article XLII in Johann Christian Poggendorff’s \textit{Annalen der Physik und Chemie}, vol.~33 (109), 1834, pp.~426--433. The journal’s two larger observation tables, plate reference, editorial notes and extended schedule belong to that version. The collected text follows its own readings and scope.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Collected German edition (1867)}\par
\noindent\href{https://www.digitale-sammlungen.de/view/bsb10130346?page=440}{Original journal article (1834)}\par
\noindent\href{https://doi.org/10.1007/978-3-642-49319-5_29}{German reprint (1877)}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Magnetic Observations. March 1835. Edition and sources}{en-march1835-edition}\hypertarget{en-march1835-edition}{}\zlabel{en-march1835-edition}
\begin{center}\Large\textbf{Magnetic Observations\\March 1835}\end{center}

This is an AI translation into English, with AI-produced typesetting, of the complete March 1835 report on Carl Friedrich Gauss’s magnetic observations, as collected in \textit{Werke}, vol.~V (Göttingen, 1867), pp.~528--536. It includes the six-row table of monthly means and the footnote on the suspension of the bar. The report gives an extract from Gauss’s account to the Royal Society at Göttingen and refers to him in the third person.

The first printing appeared in the \textit{Göttingische gelehrte Anzeigen}, no.~36, 7 March 1835, pp.~345--357. Johann Christian Poggendorff’s journal reprinted it as article XVI in the \textit{Annalen der Physik und Chemie}, vol.~34 (110), 1835, pp.~546--556, with its own editorial notes and references.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Collected German edition (1867)}\par
\noindent\href{https://www.digitale-sammlungen.de/view/bsb10538708?page=351}{First printing (1835)}\par
\noindent\href{https://www.digitale-sammlungen.de/view/bsb10130347?page=558}{Journal reprint (1835)}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Magnetic Needle in Copenhagen and Milan. Edition and sources}{en-copenhagen-milan-edition}\hypertarget{en-copenhagen-milan-edition}{}\zlabel{en-copenhagen-milan-edition}
\begin{center}\Large\textbf{Magnetic Needle in Copenhagen and Milan\\5 and 6 November 1834}\end{center}

This AI translation into English, with AI-produced typesetting, presents Carl Friedrich Gauss’s complete text as printed in \textit{Werke}, vol.~V (Göttingen, 1867), pp.~537--540, including his footnote on Christopher Hansteen’s maps of magnetic intensity.

The first printing appeared in Heinrich Christian Schumacher’s \textit{Astronomische Nachrichten}, vol.~12, no.~276, 21 March 1835, cols.~185--188. The copperplate referred to in the text accompanies that printing. Its upper curve shows Copenhagen and its lower curve Milan, with separate scale keys.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Collected German edition (1867)}\par
\noindent\href{https://www.digitale-sammlungen.de/view/bsb10049437?page=103}{First printing (1835)}\par
\noindent\href{https://www.digitale-sammlungen.de/view/bsb10049437?page=231}{Original copperplate (Bayerische Staatsbibliothek)}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Letter from Gauss to Schumacher. Edition and sources}{en-schumacher1836-edition}\hypertarget{en-schumacher1836-edition}{}\zlabel{en-schumacher1836-edition}
\begin{center}\Large\textbf{Letter from Gauss to Schumacher\\23 April 1836}\end{center}

This AI translation into English, with AI-produced typesetting, presents the letter extract printed in \textit{Werke}, vol.~V (Göttingen, 1867), pp.~540--541. It includes both comparisons of the Campa and Shelton clocks.

Heinrich Christian Schumacher published the extract in the miscellaneous news column of \textit{Astronomische Nachrichten}, vol.~13, no.~310, 11 June 1836, col.~359. The translation follows the wording and notation of the collected edition.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Collected German edition (1867)}\par
\noindent\href{https://www.digitale-sammlungen.de/view/bsb10049438?page=188}{First printing (1836)}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Procedure for scheduled observations. Edition and sources}{en-verfahren-edition}\hypertarget{en-verfahren-edition}{}\zlabel{en-verfahren-edition}
\begin{center}\Large\textbf{Procedure for Scheduled Observations}\end{center}

This AI translation into English, with AI-produced typesetting, presents Carl Friedrich Gauss’s article as collected in \textit{Werke}, vol.~V (Göttingen, 1867), pp.~541--556. It includes both authorial notes, the worked observations and the observation schedules.

The article first appeared as section II of \textit{Resultate aus den Beobachtungen des magnetischen Vereins im Jahre 1836}, edited by Carl Friedrich Gauss and Wilhelm Weber (Göttingen, Dieterichsche Buchhandlung, 1837), pp.~34--50. The translation follows the wording and numerical notation of the collected edition.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Collected German edition (1867)}\par
\noindent\href{https://archive.org/details/ResultateausdenBd1Gaus/page/n39/mode/2up}{First printing (1837), Smithsonian Libraries copy}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Three years of daily declination observations. Edition and sources}{en-daily-declination-edition}\hypertarget{en-daily-declination-edition}{}\zlabel{en-daily-declination-edition}
\begin{center}\Large\textbf{Three Years of Daily Declination Observations}\end{center}

This AI translation into English, with AI-produced typesetting, presents Carl Friedrich Gauss’s article as collected in \textit{Werke}, vol.~V (Göttingen, 1867), pp.~556--568. It includes the monthly means, the comparisons of morning and afternoon observations, and the tables of fluctuations.

The article first appeared as section III of \textit{Resultate aus den Beobachtungen des magnetischen Vereins im Jahre 1836}, edited by Carl Friedrich Gauss and Wilhelm Weber (Göttingen, Dieterichsche Buchhandlung, 1837), pp.~50--62. The translation follows the wording and numerical notation of the collected edition.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Collected German edition (1867)}\par
\noindent\href{https://archive.org/details/ResultateausdenBd1Gaus/page/n55/mode/2up}{First printing (1837), Smithsonian Libraries copy}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Scheduled Observations of 1836. Edition and sources}{en-explanations1836-edition}\hypertarget{en-explanations1836-edition}{}\zlabel{en-explanations1836-edition}
\begin{center}\Large\textbf{Plots and Numerical Readings for the Scheduled Observations of 1836}\end{center}

This AI translation into English, with AI-produced typesetting, presents the entire excerpt from Carl Friedrich Gauss’s explanations of the plots and numerical readings for the scheduled observations, as collected in \textit{Werke}, vol.~V (Göttingen, 1867), pp.~568--576. It includes both notes and the two tables of readings at Marburg. The omission marks belong to the collected excerpt.

The full original article appeared as section V of \textit{Resultate aus den Beobachtungen des magnetischen Vereins im Jahre 1836}, edited by Carl Friedrich Gauss and Wilhelm Weber (Göttingen, Dieterichsche Buchhandlung, 1837), pp.~90--103. The translation follows the collected excerpt.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Collected German edition (1867)}\par
\noindent\href{https://archive.org/details/ResultateausdenBd1Gaus/page/n95/mode/2up}{First printing (1837), Smithsonian Libraries copy}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Scheduled Observations of 1837. Edition and sources}{en-explanations1837-edition}\hypertarget{en-explanations1837-edition}{}\zlabel{en-explanations1837-edition}
\begin{center}\Large\textbf{Plots and Numerical Readings for the Scheduled Observations of 1837}\end{center}

This AI translation into English, with AI-produced typesetting, presents the entire excerpt from Carl Friedrich Gauss’s explanations of the plots and numerical readings for the scheduled observations, as collected in \textit{Werke}, vol.~V (Göttingen, 1867), pp.~576--579. It includes Gauss’s note on the November observations. The omission marks belong to the collected excerpt.

The full original article appeared as section VIII of \textit{Resultate aus den Beobachtungen des magnetischen Vereins im Jahre 1837}, edited by Carl Friedrich Gauss and Wilhelm Weber (Göttingen, Dieterichsche Buchhandlung, 1838), pp.~130--137. The translation follows the collected excerpt.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Collected German edition (1867)}\par
\noindent\href{https://archive.org/details/ResultateausdenBd2Gaus/page/n137/mode/2up}{First printing (1838), Smithsonian Libraries copy}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{The Magnetic South Pole. Edition and sources}{en-wilkes1841-edition}\hypertarget{en-wilkes1841-edition}{}\zlabel{en-wilkes1841-edition}
\begin{center}\Large\textbf{On Wilkes’s Observations near the Magnetic South Pole}\end{center}

This AI translation into English, with AI-produced typesetting, presents the entire excerpt from Carl Friedrich Gauss’s letter to Heinrich Christian Schumacher in \textit{Werke}, vol.~V (Göttingen, 1867), p.~580. It records Gauss’s provisional estimate of the pole’s position based on Wilkes’s reported measurements.

Gauss dated the letter 9 February 1841 in Göttingen. The full letter appeared in \textit{Astronomische Nachrichten}, edited by Heinrich Christian Schumacher, vol.~18, no.~417, cols.~143--144 (Altona, 4 March 1841). The translation follows the wording and numerical notation of the collected excerpt.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Collected German edition (1867)}\par
\noindent\href{https://archive.org/details/astronomischena00berlgoog/page/n80/mode/2up}{Original letter printing (1841)}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{On Dalton’s Theory. Edition and sources}{en-dalton1830-edition}\hypertarget{en-dalton1830-edition}{}\zlabel{en-dalton1830-edition}
\begin{center}\Large\textbf{Review of Benzenberg’s \textit{On Dalton’s Theory}}\end{center}

This AI translation into English, with AI-produced typesetting, presents Carl Friedrich Gauss’s complete review of Johann Friedrich Benzenberg’s book in \textit{Werke}, vol.~V (Göttingen, 1867), pp.~583--591, and the preceding section title, Reviews of Works by Other Authors. Gauss examines how Benzenberg applied Dalton’s hypothesis to barometric height measurements.

The review first appeared in \textit{Göttingische gelehrte Anzeigen}, no.~196, 11 December 1830, pp.~1945--1956. The translation follows the collected edition’s text, numerical notation and ten tables.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Collected German edition (1867)}\par
\noindent\href{https://gdz.sub.uni-goettingen.de/id/PPN385030444_1830_3}{Original review in the Göttingische gelehrte Anzeigen (1830)}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[1]{Fischer on Artificial Magnets. Edition and sources}{en-fischer1832-edition}
\begin{center}\Large\textbf{Review of Fischer’s Instructions for Making Artificial Magnets}\end{center}

This AI translation into English, with AI-produced typesetting, presents Carl Friedrich Gauss’s complete review of Friedrich Fischer’s book in \textit{Werke}, vol.~V (Göttingen, 1867), pp.~591--594. Gauss describes methods of magnetising straight bars and horseshoe magnets and reports his own experiments.

The review first appeared in \textit{Göttingische gelehrte Anzeigen}, no.~145, 10 September 1832, pp.~1441--1445. The reviewed book bears the imprint Heilbronn, 1833.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Collected German edition (1867)}\par
\noindent\href{https://gdz.sub.uni-goettingen.de/id/PPN385030444_1832_2}{Original review in the Göttingische gelehrte Anzeigen (1832)}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[1]{The Magnetic Association’s 1836 Results. Edition and sources}{en-resultate-1836-anzeige-edition}
\begin{center}\Large\textbf{Review of the Magnetic Association’s 1836 Results}\end{center}

This AI translation into English, with AI-produced typesetting, presents Carl Friedrich Gauss’s complete notice of the first volume of results edited by Gauss and Wilhelm Weber, as collected in \textit{Werke}, vol.~V (Göttingen, 1867), pp.~595--596. The notice describes the volume’s five articles and ten lithographed plates.

The notice first appeared in \textit{Göttingische gelehrte Anzeigen}, nos.~102--103, 29 June 1837, pp.~1021--1023. The journal gives the book imprint as 1837. The collected notice gives 1838, which is retained in the translation.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Collected German edition (1867)}\par
\noindent\href{https://gdz.sub.uni-goettingen.de/id/PPN385030444_1837_1}{Original notice in the Göttingische gelehrte Anzeigen (1837)}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[1]{The Marburg Institute. Edition and sources}{en-gerling-institut-edition}
\begin{center}\Large\textbf{The Mathematical and Physical Institute in Marburg}\end{center}

This AI translation into English, with AI-produced typesetting, presents Carl Friedrich Gauss’s complete notice about the new arrangements at the Marburg institute as collected in \textit{Werke}, vol.~V (Göttingen, 1867), pp.~596--598. The notice draws on a report that Christian Ludwig Gerling sent to Gauss.

The notice first appeared in \textit{Göttingische gelehrte Anzeigen}, no.~54, 4 April 1842, pp.~537--540. The translation follows the collected text and its coordinate notation.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Collected German edition (1867)}\par
\noindent\href{https://gdz.sub.uni-goettingen.de/id/PPN385030444_1842_1}{Original notice in the Göttingische gelehrte Anzeigen (1842)}
\clearpage
%
\clearpage
\fancyhead[L]{\small ELECTRODYNAMICS.}
\thispagestyle{empty}
\pdfbookmark[1]{Electrodynamics. Edition and source}{en-electrodynamics-edition}
\begin{center}\Large\textbf{On the Mathematical Theory of Electrodynamic Effects}\end{center}

This AI translation into English, with AI-produced typesetting, presents the title of the manuscript division and sections [1]--[21] of Carl Friedrich Gauss’s work in \textit{Werke}, vol.~V (Göttingen, 1867), pp.~601--630. Sections [1]--[3] concern current intensity in a network, the resistance and intensities in a particular circuit, and the action of two current elements on each other. Sections [4] and [5] concern the linking of two lines and the law of the galvanic current. Section [6] treats the force between current elements and the electromotive force. Sections [7] and [8] set out the law of induction and the laws for two closed conductors. Section [9] concerns induction by motion. Sections [10]--[12] give expressions for the effects of galvanic currents, treat polygons with straight sides, and relate electrical and magnetic quantities. Sections [13] and [14] present two formulations of the fundamental law for galvanic currents. Sections [15]--[17] concern the surface of a sphere, the electromotive force produced by a newly formed current, and the effect of a wound ring. Section [18] treats equilibrium and the action of a galvanic current on a body carrying positive and negative masses. Section [19] gives Gauss’s proof of Ampère’s fundamental theorem. Section [20] is Gauss’s letter to Wilhelm Weber of 19 March 1845. Section [21] lists relations among physical quantities. The diagrams are drawn in editable \LaTeX{}.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Collected German edition (1867)}

The 1833 note on linking also appears in English translation in Renzo L. Ricca and Bernardo Nipoti, \textit{Gauss’ Linking Number Revisited}, Fig.~1(b), p.~1327, and in Martin Mathieu’s translation in Charles Nash, \textit{Topology and Physics---a Historical Essay}, §~1, pp.~3--4, note~3. The text and formula here follow the collected German edition.

\medskip\noindent
\href{https://webhomes.maths.ed.ac.uk/~v1ranick/papers/ricca.pdf#page=3}{Ricca and Nipoti (2011)}\quad
\href{https://arxiv.org/abs/hep-th/9709135v3}{Mathieu’s translation in Nash (1997)}
\par\medskip\noindent Clemens Schaefer gives the expanded wording of the discovery time in the dated note to section [7] in \href{https://www.nature.com/articles/128339a0}{\textit{Gauss’s Investigations on Electrodynamics}} (1931), p.~341, note~2.
\par\medskip\noindent The \href{https://archive.org/details/Werkecarlf05gausrich/page/615/mode/1up}{second printing of \textit{Werke}, vol.~V (Göttingen, 1877), p.~615}, gives the symbol key in section [10] and the logarithmic expressions in section [11].
\par\medskip\noindent A.~K.~T. Assis translated section [13] in \href{https://www.ifi.unicamp.br/~assis/Weber-in-English-Vol-4.pdf#page=14}{\textit{Wilhelm Weber’s Main Works on Electrodynamics Translated into English}, vol.~IV (Apeiron, 2021), chapter~3, p.~11}. James Clerk Maxwell quotes the opening sentence in English in \href{https://en.wikisource.org/wiki/Page:A_Treatise_on_Electricity_and_Magnetism_-_Volume_2.djvu/461}{\textit{A Treatise on Electricity and Magnetism}, vol.~II (1873), §~851, p.~429}.
\par\medskip\Needspace{4\baselineskip}\noindent An English translation of section [15] by user2554 is available in the \href{https://hsm.stackexchange.com/questions/7503/several-questions-about-gausss-contributions-to-electromagnetism}{15 August 2025 revision of a History of Science and Mathematics Stack Exchange question}. The diagrams of sections [16] and [17] also appear in the \href{https://archive.org/details/Werkecarlf05gausrich/page/621/mode/1up}{second printing of \textit{Werke}, vol.~V (1877), p.~621}. Maxwell cites the result of section [17] in \href{https://en.wikisource.org/wiki/Page:A_Treatise_on_Electricity_and_Magnetism_-_Volume_2.djvu/344}{\textit{A Treatise on Electricity and Magnetism}, vol.~II (1873), §~706, p.~312}.
\par\medskip\noindent Susan P. Johnson’s English translation of the letter in section [20] appears in \href{https://21sci-tech.com/articles/Atomic_Science.pdf#page=22}{\textit{Text of the Gauss-Weber 1845 Correspondence}}, edited by Laurence Hecht, \textit{21st Century Science \& Technology} 9(3), Fall 1996, pp.~42--43. Hecht wrote the accompanying article. The editorial note on p.~41 credits Karl Krause and Alexander Hartmann for transcribing the three adjacent letters from Weber to Gauss.
\par\smallskip\noindent In Gauss’s letter, \textit{in verbis facilior} means “more accommodating about wording,” and \textit{Nil actum reputans si quid superesset agendum} means “counting nothing as done while anything remained to be done.”
\par\smallskip\noindent Section [21] also appears in the \href{https://archive.org/download/Werkecarlf05gausrich/page/n641}{second printing of \textit{Werke}, vol.~V (1877), p.~630}.
\clearpage
%
\clearpage
\pdfbookmark[1]{Spherical Harmonics}{en-spherical-harmonics}
\begin{center}\textbf{Spherical Harmonics}\end{center}
\noindent This AI translation is based on the German text \textit{Kugelfunctionen} in Carl Friedrich Gauss, \textit{Werke}, vol.~V, pp.~630--631, edited by the Royal Society of Sciences in Göttingen. See the \href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Göttingen digitization} and the second printing (1877), \href{https://archive.org/download/Werkecarlf05gausrich/page/n641}{p.~630} and \href{https://archive.org/download/Werkecarlf05gausrich/page/n642}{p.~631}. The diagram is drawn in editable TikZ.
\par\smallskip\noindent For related terminology, see T. M. Dunster, \href{https://dlmf.nist.gov/14.30.iv}{NIST Digital Library of Mathematical Functions, §14.30(iv)}, version 1.2.8, 15 September 2026, and Jens Wirth, \href{https://pnp.mathematik.uni-stuttgart.de/iadm/Wirth/Skripte/HarmonischeAnalysis/}{\textit{Harmonische Analysis}}, §4.4, examples 4.27--4.28, Universität Stuttgart.
\clearpage
%
\clearpage
\pdfbookmark[1]{On Using the Comparator}{en-using-the-comparator}
\begin{center}\textbf{On Using the Comparator}\end{center}
\noindent This AI translation is based on the German text \textit{Zum Gebrauch des Comparators} in Carl Friedrich Gauss, \textit{Werke}, vol.~V, pp.~632--635, edited by the Royal Society of Sciences in Göttingen. See the \href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Göttingen digitization} and the \href{https://archive.org/download/Werkecarlf05gausrich/page/n643}{second printing (1877)}.
\par\smallskip\noindent For related metrological terminology, see John S. Beers and William B. Penzes, \href{https://nvlpubs.nist.gov/nistpubs/jres/104/3/html/j43bee.htm#c1pz3}{\textit{The NIST Length Scale Interferometer}}, \textit{Journal of Research of the National Institute of Standards and Technology} 104(3), May--June 1999, §§1.3--1.4, and the Physikalisch-Technische Bundesanstalt, \href{https://oar.ptb.de/files/download/460.2016.pdf}{\textit{Jahresbericht 2016}}, pp.~18--19.
\clearpage
%
\clearpage
\pdfbookmark[1]{Effect of a Luminous Point}{en-luminous-point}
\begin{center}\textbf{Effect of a Luminous Point}\end{center}
\noindent This AI translation is based on the German text \textit{Allgemeine Formeln für die Wirkung eines leuchtenden Punkts \(P\) auf einen Punkt \(p\)} in Carl Friedrich Gauss, \textit{Werke}, vol.~V, pp.~635--636, edited by the Royal Society of Sciences in Göttingen. See the \href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Göttingen digitization} and the second printing (1877), \href{https://archive.org/download/Werkecarlf05gausrich/page/n646}{p.~635} and \href{https://archive.org/download/Werkecarlf05gausrich/page/n647}{p.~636}.
\par\smallskip\noindent For related optical terminology, see J. A. Fleming, \href{https://www.gutenberg.org/ebooks/71757}{\textit{Waves and Ripples in Water, Air, and Æther}}, second issue, revised, London 1912, ch.~III, pp.~105--106, and Marcel Indlekofer, Thomas Lauermann, Vincent Peikert and Raphael Straub, \href{https://theorie.physik.uni-konstanz.de/lsfuchs/lectures/ik30405/ik3optik1802.pdf#page=97}{\textit{Integrierter Kurs III -- Optik}}, Universität Konstanz, §1.10.2, p.~97. The latter records lectures by Georg Maret and Matthias Fuchs in winter 2004/2005.
\clearpage
%
\clearpage
\pdfbookmark[1]{Schering’s Remarks}{en-schering-remarks}
\begin{center}\textbf{Schering’s Remarks}\end{center}
\noindent This AI translation of Ernst Schering’s \textit{Bemerkungen} is based on the German text in Carl Friedrich Gauss, \textit{Werke}, vol.~V, pp.~637--640, edited by the Royal Society of Sciences in Göttingen. See the \href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Göttingen digitization} and the \href{https://archive.org/download/Werkecarlf05gausrich/page/n648}{second printing (1877)}.
\par\smallskip\noindent D. H. Delphenich’s separate English translation, \href{https://neo-classical-physics.info/uploads/3/4/3/6/34363841/schering_-_remarks_on_gauss.pdf}{\textit{Remarks}}, is based on the Göttingen edition of 1867, pp.~637--640.
\par\smallskip\noindent The work on diffraction mentioned by Schering is F. M. Schwerd, \href{https://doi.org/10.3931/e-rara-16523}{\textit{Die Beugungserscheinungen aus den Fundamentalgesetzen der Undulationstheorie}}, Mannheim, Schwan \& Goetz, 1835. The digitized copy is held by the ETH Library, Zürich, Rar 2268.
\clearpage
%
\clearpage
\fancyhead[L]{\small CONTENTS.}
\pdfbookmark[1]{Historical Contents and Imprint}{en-historical-contents}
\begin{center}\textbf{Historical Contents and Imprint}\end{center}
\noindent This AI translation presents the historical contents and printer’s imprint of Carl Friedrich Gauss, \textit{Werke}, vol.~V, edited by the Royal Society of Sciences in Göttingen. The page numbers refer to the historical edition. See the \href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Göttingen digitization} and the \href{https://archive.org/download/Werkecarlf05gausrich/page/n652}{contents of the second printing (1877)}.
\par\medskip
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[1]{Pages 292--350 (translated 15 December 2026)}{en-notices-292-350}
\begin{center}\Large\textbf{Notices of the Author's Own Papers and Terrestrial Magnetism and the Magnetometer, pages 292--350}\end{center}
The pages 292--350 of the volume (the scan pages of the Göttingen copy, Werke V, 1867) were AI-translated from German on 15 December 2026 by Anthropic Claude Opus 5.5 at effort high, over the Anthropic Message Batches API: Gauss's manuscript note to the notice of 1813 (scan page 292); his notices of the \textit{Principia generalia theoriae figurae fluidorum in statu aequilibrii} (293--298), of the \textit{Intensitas vis magneticae terrestris ad mensuram absolutam revocata} (299--310), of the \textit{Allgemeine Lehrsätze} (311--314) and of the \textit{Dioptrische Untersuchungen} (315--318); the title of the \textit{Verschiedene Aufsätze über Magnetismus} (319--320) and \textit{Erdmagnetismus und Magnetometer} (321--350). The German source is our original-language edition of 9 December 2026 (\nolinkurl{original-language/volume-V/edition-20261209} in the repository gauss-collected-works), translated line for line, with its formulas, tables and page marks as they stand there. This is a draft translation: the transcription it follows has not yet been read a second time against the scans, and the translation was checked by script (each line keeps the LaTeX commands, dollar signs, braces, footnote marks and numbers of its source line). The original work is in the public domain; our translation and typesetting were produced by AI, and where any right of ours exists in them, it is dedicated to the public domain under CC0 1.0. The blank leaves 3, 124, 182 and 200 of the original are marked in this edition with their page marks.
\clearpage

\clearpage
\endgroup
\clearpage
\markboth{}{}
\pagenumbering{arabic}
\renewcommand{\EdPrefix}{de-}
\pdfbookmark[-1]{Part III. Modern German translation}{de-edition}
\hypertarget{part-de}{}\zlabel{part-de}
\begingroup
\selectlanguage{ngerman}
\setlength{\parindent}{1.2em}\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small THEORIE DER ANZIEHUNG}
\fancyfoot[C]{\thepage}\GaussNewcommand{\headrulewidth}{.25pt}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}\label{\EdPrefix native-#1}}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{\EdPrefix attractionis-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\thefootnote}{*)}
\GaussNewcommand{\HistoricalNote}[1]{\footnote{\csname HistoricalNoteText#1\endcsname}}
\GaussNewcommand{\BareRoot}[2][]{\mathord{{}^{#1}\!\surd}#2}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\raggedbottom
\ifdefined\GaussVSourceHeadBox\else\newsavebox{\GaussVSourceHeadBox}\fi
\GaussNewcommand{\GaussVSourceFitHead}[1]{%
  \sbox{\GaussVSourceHeadBox}{\small #1}%
  \ifdim\wd\GaussVSourceHeadBox>.80\headwidth
    \resizebox{.80\headwidth}{!}{\usebox{\GaussVSourceHeadBox}}%
  \else
    \usebox{\GaussVSourceHeadBox}%
  \fi
}
\GaussNewcommand{\GaussVSourceGathering}[1]{\gdef\GaussVSourceGatheringText{#1}}
\GaussNewcommand{\GaussVSourceFoot}{%
  \fancyfoot[R]{\small \GaussVSourceGatheringText\hspace{.10\headwidth}}%
  \GaussNewcommand{\headrulewidth}{0pt}%
}
\GaussNewcommand{\GaussVSourceFolio}[3]{%
  \GaussVSourceGathering{}%
  \fancypagestyle{GaussVSource#1}{%
    \fancyhead{}%
    \fancyhead[C]{\GaussVSourceFitHead{#3}}%
    \fancyhead[#2]{\small #1}%
    \GaussVSourceFoot
  }%
  \thispagestyle{GaussVSource#1}%
}
\fancypagestyle{GaussVSourceTitle}{\fancyhead{}\GaussVSourceFoot}
\GaussNewcommand{\GaussVSourceUnnumbered}{%
  \GaussVSourceGathering{}\thispagestyle{GaussVSourceTitle}%
}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}
\OmitOtherRightstrue


\frontmatter
\thispagestyle{empty}
\pdfbookmark[0]{Titelblatt}{de-edition-title}\hypertarget{de-edition-title}{}\zlabel{de-edition-title}
\begin{center}
\textsc{Carl Friedrich Gauss}\par\medskip
{\Large Theorie der Anziehung homogener elliptischer sphäroidischer Körper\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Über ein neues allgemeines Grundgesetz der Mechanik\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Allgemeine Grundsätze der Theorie der Gestalt von Flüssigkeiten im Gleichgewicht\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Die Intensität der erdmagnetischen Kraft in absoluten Einheiten\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Allgemeine Theorie des Erdmagnetismus\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Allgemeine Lehrsätze über Anziehungs- und Abstoßungskräfte\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Dioptrische Untersuchungen\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Anzeigen eigener Abhandlungen\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Einleitung zu den Beobachtungen des Magnetischen Vereins von 1836\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Ein neues Hilfsmittel für die magnetischen Beobachtungen\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Ein neues Instrument zur Messung von Intensitätsänderungen\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Anleitung zur Bestimmung der Schwingungsdauer einer Magnetnadel\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Über ein Mittel, die Beobachtung von Ablenkungen zu erleichtern\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Zur Bestimmung der Konstanten des Bifilarmagnetometers\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Vorschriften zur Bestimmung der magnetischen Wirkung, die ein Magnetstab in der Ferne ausübt\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Über die Anwendung des Magnetometers zur Bestimmung der absoluten Deklination\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Beobachtungen der magnetischen Inklination in Göttingen\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Fundamentalgleichungen für die Bewegung schwerer Körper auf der rotierenden Erde\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Über achromatische Doppelobjektive\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Brief von Gauss an Brandes\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Berichtigung der Schneiden einer Waage\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Physikalische Beobachtungen\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Nordlicht am 7. Januar 1831\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Magnetisches Observatorium in Göttingen (August 1834)\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Beobachtungen der magnetischen Variation in Göttingen und Leipzig\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Magnetische Beobachtungen (März 1835)\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Magnetnadel in Kopenhagen und Mailand\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Brief von Gauss an Schumacher (1836)\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Verfahren bei den Beobachtungsterminen\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Dreijährige tägliche Deklinationsbeobachtungen\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Terminszeichnungen und Beobachtungszahlen von 1836\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Terminszeichnungen und Beobachtungszahlen von 1837\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Zu Wilkes’ Beobachtungen in der Nähe des magnetischen Südpols\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Besprechung von Benzenbergs Über die Daltonsche Theorie\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Besprechung von Fischers Anleitung zur Herstellung künstlicher Magnete\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Besprechung der Ergebnisse des Magnetischen Vereins für 1836\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Das mathematisch-physikalische Institut in Marburg\par}
\vspace{0pt}{\fontsize{10.75}{10.7}\selectfont Zur mathematischen Theorie der elektrodynamischen Wirkungen, §§ 1–21, Kugelfunktionen, Zum Gebrauch des Komparators, Wirkung eines leuchtenden Punkts, Scherings Bemerkungen, Historisches Inhaltsverzeichnis und Druckvermerk\par}
\smallskip
KI-Übersetzung aus dem Lateinischen und Übertragung in modernes Deutsch mit KI-erstelltem Satz.\\Deutsche Ausgabe
\end{center}
\clearpage
%
\thispagestyle{empty}\SourceLeaf{2}
\pdfbookmark[0]{Carl Friedrich Gauss, Werke. Band V}{de-volume-title}\hypertarget{de-volume-title}{}\zlabel{de-volume-title}
\vspace*{1.8in}
\begin{center}
{\fontsize{18}{23}\selectfont CARL FRIEDRICH GAUSS WERKE\par}
\vspace{.5in}
{\Large BAND V.\par}
\end{center}
\clearpage
\thispagestyle{empty}\SourceLeaf{3}\SourceLeaf{4}
\begin{center}
{\Large CARL FRIEDRICH GAUSS\par}
\vspace{.3in}
{\Huge WERKE\par}
\vspace{.3in}
{\large FÜNFTER BAND\par}
\vspace{.35in}
\includegraphics[height=2.2in]{en_gauss_portrait_native004.png}\par
\vspace{.35in}
{\normalsize HERAUSGEGEBEN\par}
\medskip
{\small VON DER\par}
\medskip
{\normalsize KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN\par}
\medskip
{\small ZU\par}
\medskip
{\Large GÖTTINGEN\par}
\medskip
{\large 1867.\par}
\end{center}
\clearpage
\thispagestyle{empty}\SourceLeaf{5}
\pdfbookmark[0]{Theorie der Anziehung. Titel}{de-attractionis-title}\hypertarget{de-attractionis-title}{}\zlabel{de-attractionis-title}
\begin{center}
\vspace*{.45in}
{\large THEORIE DER ANZIEHUNG\par}
\bigskip
{\Large HOMOGENER ELLIPTISCHER\par}
\bigskip
{\large SPHÄROIDISCHER KÖRPER\par}
\bigskip
{\normalsize NACH EINER NEUEN METHODE BEHANDELT\par}
\vspace{.5in}
{\small VON\par}
\vspace{.5in}
{\large CARL FRIEDRICH GAUSS\par}
\vspace{.55in}
{\small DER KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN AM 18. MÄRZ 1813 VORGELEGT.\par}
\vfill
\rule{.8\textwidth}{.3pt}\par
\medskip
{\small Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol.~\textsc{ii}\par}
\smallskip
Göttingen \textsc{mdcccxiii}.\par
\medskip
\rule{.8\textwidth}{.3pt}\par
\end{center}
\clearpage
\mainmatter
\pdfbookmark[0]{Theorie der Anziehung homogener elliptischer sphäroidischer Körper}{de-attractionis}\hypertarget{de-attractionis}{}\zlabel{de-attractionis}
\SourceLeaf{7}
\begin{center}
THEORIE DER ANZIEHUNG\par
\bigskip
HOMOGENER ELLIPTISCHER SPHÄROIDISCHER KÖRPER\par
\bigskip
NACH EINER NEUEN METHODE BEHANDELT.\par
\medskip
\rule{.16\textwidth}{.3pt}
\end{center}
\Article{1}
\par
Es ist wohlbekannt, dass die genaue Bestimmung der Anziehung, die ein homogener elliptischer Sphäroidkörper auf einen beliebigen Punkt ausübt, zu den schwierigsten Aufgaben der physikalischen Astronomie gehört. Seit \textsc{Newton}s Zeiten haben sich mehrere Geometer wiederholt mit großem Eifer damit befasst. Zunächst war die Untersuchung auf ein Sphäroid beschränkt, das durch Drehung einer halben Ellipse um eine ihrer beiden Achsen entsteht. Der große \textsc{Newton} selbst zeigte, wie man die Anziehung findet, die ein Punkt auf der Achse erfährt. Zugleich gab er den Zusammenhang zwischen den Anziehungen an, die Punkte im Innern des Sphäroids auf demselben Durchmesser erfahren (\textit{Princip. Lib.} I. \textit{Prop.} XCI). Danach bestimmte der scharfsinnige \textsc{Mac Laurin} mit einer überaus eleganten Synthese die Anziehung auf Punkte, die auf der Oberfläche des Sphäroids oder in der Fortsetzung seiner Äquatorebene liegen. Damit war zugleich die Theorie der Anziehung auf Punkte im Innern des Sphäroids vollständig abgeschlossen, denn nach \textsc{Newton}s Lehrsatz ließ sich deren Fall leicht auf die Anziehung auf Punkte der Oberfläche zurückführen (De caussa physica fluxus et refluxus maris, in \textit{Recueil des pièces qui ont remporté les prix de l’acad. roi. des sc. T.} IV; \textit{Treatise of fluxions B.} I. \textit{Ch.} 14). Der bedeutende \textsc{Lagrange} zeigte später nicht minder elegant, wie sich das, was \textsc{Mac Laurin} durch Synthese herausgearbeitet hatte, durch Analysis gewinnen lässt. Zuvor waren ihr derartige Fragen unzugänglich erschienen. Damit war der Weg für weitere Fortschritte eröffnet (\textit{Nouv. Mém. de l’Acad. de Berlin} 1773). Es blieb nämlich noch die Anziehung auf Punkte außerhalb des Sphäroids zu bestimmen, die weder in der Verlängerung der Achse noch in der Fortsetzung des Äquators liegen,
%
\SourceLeaf{8}
und dem bedeutenden \textsc{Legendre} gelang es, diesen schwierigsten Teil der Aufgabe zu lösen (\textit{Recherches sur l’attraction des sphéroïdes homogènes, Mémoires présentés à l’acad. roi. des sc. T.} X.)

\textsc{Mac Laurin} hatte bereits die allgemeinste Untersuchung über die Anziehung von Sphäroiden begonnen, die nicht durch Drehung entstehen, sondern deren Schnitte mit jeder beliebigen Ebene Ellipsen sind. Er war jedoch bei der Anziehung auf Punkte stehen geblieben, die auf einer der drei Achsen liegen. Den Hauptsatz, auf dem die allgemeinste Lösung der Aufgabe vor allem beruht, hatte der bedeutende \textsc{Legendre} in der eben angeführten Abhandlung bereits durch Induktion vermutet. Doch erst dem bedeutenden \textsc{Laplace} gelang es, alles streng zu beweisen und damit die Lösung in jeder Hinsicht vollständig zu machen (\textit{Hist. de l’acad. roi. des sc. de Paris} 1782; dieselbe Lösung findet sich erneut in \textit{Théorie du mouvement et de la figure elliptique des planètes} und \textit{Mécanique céleste} Vol. 2).

\expandafter\def\csname HistoricalNoteText008\endcsname{Der bedeutende \textsc{Lagrange} urteilt zum Beispiel über diese beiden Lösungen folgendermaßen. \textit{Man kann ihre Lösungen nur als Meisterwerke der Analysis ansehen. Doch kann man sich noch eine direktere und einfachere Lösung wünschen, und die stetigen Fortschritte der Analysis geben Anlass, auf eine solche zu hoffen.} Nouv. Mém. de l’acad. de Berlin 1793. p. 263.}
Jeder wird gewiss die herausragende Eleganz und den feinen Scharfsinn dieser Lösung des bedeutenden \textsc{Laplace} bewundern. Doch gerade der Scharfsinn und die bewundernswerte Kunst, mit denen er die erheblichen Schwierigkeiten überwand, ließen bei den Geometern den Wunsch nach einer einfacheren, weniger verwickelten und direkteren Lösung zurück. Auch der bedeutende \textsc{Legendre} erfüllte diesen Wunsch durch seinen neuen Beweis des Hauptsatzes (\textit{Hist. de l’acad. roi. des sc.} 1788, \textit{Sur les intégrales doubles}) nicht ganz, obwohl seine außerordentliche analytische Kunst mit Recht die Anerkennung aller Geometer fand\HistoricalNote{008}. Später versuchte der angesehene \textsc{Biot}, die eine Lösung zu vereinfachen, und der angesehene \textsc{Plana} die andere (\textit{Mém. de l’institut T.} VI, \textit{Memorie di matematica e di fisica della società italiana T.} XV). Auch so wird jeder leicht zugestehen, dass beide Lösungen zu den verwickeltsten Anwendungen der Analysis gehören.

Wir hoffen daher, dass Analytiker und Astronomen eine neue Lösung dieser überaus berühmten Aufgabe willkommen heißen werden, die einen ganz anderen Weg einschlägt und, wenn wir uns nicht täuschen, so einfach ist, dass nichts weiter zu wünschen bleibt.

Unsere Lösung selbst wird nur sehr wenige Seiten einnehmen. Bevor wir uns jedoch der Aufgabe selbst zuwenden, der diese Abhandlung gewidmet ist, halten wir es für lohnend, einige Voruntersuchungen etwas allgemeiner durchzuführen und ausführlicher zu erläutern, als unser Vorhaben für sich genommen verlangen würde. Sie können auch bei anderen Gelegenheiten zweckmäßig angewandt werden.
%
\SourceLeaf{9}
\Article{2}
\par
Wir betrachten ganz allgemein einen endlichen Körper von beliebiger Gestalt, der vom übrigen unendlichen Raum durch eine zusammenhängende Fläche oder durch mehrere zusammenhängende, voneinander getrennte Flächen abgegrenzt ist (wenn der Körper einen oder mehrere Hohlräume einschließt). Die Gesamtheit dieser Flächen nennen wir einfach die Oberfläche des Körpers. Man denke sich diese Oberfläche in unendlich viele Elemente $\mathrm{d}s$ zerlegt. Es sei $P$ ein Punkt des Elements $\mathrm{d}s$, dessen Koordinaten, bezogen auf drei paarweise senkrechte Ebenen, mit $x,y,z$ bezeichnet werden. Es seien $PX,PY,PZ$ Geraden, die zu den jeweiligen Koordinatenachsen parallel und nach den Seiten gerichtet sind, zu denen die Koordinaten der Annahme nach positive Zuwächse erfahren. Ferner sei $PQ$ die nach außen gerichtete Normale der Oberfläche. Es sei $M$ der beliebig gelegene angezogene Punkt, seine Koordinaten seien $a,b,c$, und der Abstand $PM$ (stets positiv zu nehmen) sei $=r$. Die Winkel, die die Gerade $PM$ mit $PX,PY,PZ$ bildet, bezeichnen wir mit $MX,MY,MZ$ und die Winkel zwischen $PQ$ und $PX,PY,PZ,PM$ mit $QX,QY,QZ,QM$. All dies bezieht sich auf Punkte der Oberfläche im Allgemeinen. Wenn es sich um mehrere bestimmte Punkte der Oberfläche handelt, verwenden wir dieselben Zeichen mit unterschiedlichen Strichen.

\Article{3}
\par
Man denke sich eine Ebene senkrecht zur $x$-Koordinatenachse, und zwar so gelegen, dass, wenn man ihre Gleichung als $x=\alpha$ schreibt, $\alpha$ kleiner ist als der kleinste Wert der Koordinate $x$ auf der Oberfläche des Körpers. Die Projektion des Körpers auf diese Ebene ergibt dort eine endliche Figur, die wir uns in unendlich viele Elemente $\mathrm{d}\Sigma$ zerlegt denken. Im Element $\mathrm{d}\Sigma$ errichte man in einem Punkt $\Pi$ eine Senkrechte (also parallel zur $x$-Koordinatenachse), die den Körper in den Punkten $P',P'',P'''$ usw. schneidet. Die Zahl dieser Punkte ist offenbar gerade. Man errichte auch in jedem Randpunkt des Elements $\mathrm{d}\Sigma$ eine Senkrechte zur Ebene. Diese Senkrechten bilden eine Zylinderfläche im weiteren Sinne und schneiden aus der Oberfläche des Körpers die Elemente $\mathrm{d}s',\mathrm{d}s'',\mathrm{d}s'''$ usw. aus. Das Element $\mathrm{d}\Sigma$ ist die Projektion jedes einzelnen der Elemente $\mathrm{d}s',\mathrm{d}s'',\mathrm{d}s'''$ usw. Daraus folgt $\mathrm{d}\Sigma=\pm\mathrm{d}s'.\cos QX'=\pm\mathrm{d}s''.\cos QX''=\pm\mathrm{d}s'''.\cos QX'''$ usw., wobei das obere beziehungsweise untere Vorzeichen gilt, je nachdem, ob der Kosinus zu einem spitzen oder einem stumpfen Winkel gehört. Da aber die Senkrechte offenbar in $P'$ in den Körper eintritt, in $P''$ aus ihm austritt, in $P'''$ erneut eintritt und so weiter, sieht man leicht, dass $QX'$ stumpf, $QX''$ spitz, $QX'''$ stumpf ist und so weiter. Somit gilt
%
\SourceLeaf{10}
\[
\mathrm{d}\Sigma=-\mathrm{d}s'.\cos QX'=+\mathrm{d}s''.\cos QX''=-\mathrm{d}s'''.\cos QX'''\text{ etc.}
\]
und daher, da die Anzahl der Teile gerade ist,
\[
\mathrm{d}s'.\cos QX'+\mathrm{d}s''.\cos QX''+\mathrm{d}s'''.\cos QX'''+\text{ etc.}=0
\]
\par
Behandeln wir alle übrigen Elemente $\mathrm{d}\Sigma$ auf dieselbe Weise und summieren, so erhalten wir
\par\medskip\Needspace{4\baselineskip}
\begin{center}ERSTER LEHRSATZ.\end{center}
\par
\textit{Das über die ganze Oberfläche des Körpers erstreckte Integral $\int\mathrm{d}s\cos QX$ ist $=0$.}
\par
Allgemeiner ergibt sich auf dieselbe Weise, dass das Integral
\[
\int(T\cos QX+U\cos QY+V\cos QZ)\mathrm{d}s
\]
verschwindet, wenn $T,U,V$ rationale Funktionen allein von $y,z$, allein von $x,z$ beziehungsweise allein von $x,y$ bezeichnen.

\Article{4}
\par
Da die Volumina der Zylinderabschnitte von unserer Ebene bis zu den Punkten $P',P'',P'''$ und so weiter der Reihe nach $=\mathrm{d}\Sigma.(x'-\alpha)$, $\mathrm{d}\Sigma.(x''-\alpha)$, $\mathrm{d}\Sigma.(x'''-\alpha)$ usw. sind, ergibt sich für den innerhalb des Zylinders liegenden Teil des Körpervolumens
\[
\begin{aligned}
&=-x'\mathrm{d}\Sigma+x''\mathrm{d}\Sigma-x'''\mathrm{d}\Sigma+\text{ etc.}\\
&=\mathrm{d}s'.x'\cos QX'+\mathrm{d}s''.x''\cos QX''+\mathrm{d}s'''.x'''\cos QX'''+\text{ etc.}
\end{aligned}
\]
und durch Summation über alle $\mathrm{d}\Sigma$ erhalten wir
\par\medskip\Needspace{4\baselineskip}
\begin{center}ZWEITER LEHRSATZ.\end{center}
\par
\textit{Das gesamte Volumen des Körpers wird durch das über die ganze Oberfläche erstreckte Integral $\int\mathrm{d}s.x\cos QX$ ausgedrückt.}
\par
Offenbar lässt sich dasselbe Volumen auch durch $\int\mathrm{d}s.y\cos QY$ oder durch $\int\mathrm{d}s.z\cos QZ$ ausdrücken.

\Article{5}
\par
Man denke sich zunächst den ganzen Zylinder mit Materie von gleichmäßiger Dichte gefüllt. Sehen wir nun, wie stark jedes seiner Elemente den Punkt $M$ \SourceLeaf{11}anzieht. Man zerlege den Zylinder durch Ebenen, die einander unendlich nahe und zur Grundfläche parallel sind, in Elementarzylinder. Ein solcher Elementarzylinder am Punkt mit den Koordinaten $\xi,\eta,\zeta$ lässt sich durch $\mathrm{d}\Sigma.\mathrm{d}\xi$ ausdrücken. Sein Abstand vom Punkt $M$ ist
\[
=\BareRoot{((a-\xi)^2+(b-\eta)^2+(c-\zeta)^2)}=\rho
\]
Damit lässt sich die Anziehung, die er auf den Punkt $M$ ausübt, durch $\mathrm{d}\Sigma.\mathrm{d}\xi.f\rho$ ausdrücken, wobei die Funktion $f\rho$ das Anziehungsgesetz bezeichnet. Da im ganzen Zylinder nur $\xi$ als veränderlich anzusehen ist, gilt $\rho\mathrm{d}\rho=-(a-\xi)\mathrm{d}\xi$. Die Anziehung des Elements ist daher $=-\frac{\rho f\rho.\mathrm{d}\rho.\mathrm{d}\Sigma}{(a-\xi)}$. Zerlegt man diese Anziehung in drei Komponenten, die zu den Koordinatenachsen $x,y,z$ parallel und ihnen entgegengerichtet sind, so ist die erste $=-f\rho.\mathrm{d}\rho.\mathrm{d}\Sigma$. Bezeichnet man nun das Integral $\int f\rho.\mathrm{d}\rho$ mit $F\rho$, so ist die Anziehung, die der von der Grundfläche $\mathrm{d}\Sigma$ bis zum Punkt mit erster Koordinate $=\xi$ reichende Zylinder auf den Punkt $M$ längs der $x$-Koordinatenachse ausübt, $=-(F\rho-\mathrm{Const.})\mathrm{d}\Sigma=-(F\rho-FR)\mathrm{d}\Sigma$, wenn $R$ den Abstand der Grundfläche $\mathrm{d}\Sigma$ vom Punkt $M$ bezeichnen soll. Folglich ist dieselbe Komponente der Anziehung aller innerhalb des Zylinders liegenden Teile des Körpers
\[
\begin{aligned}
&=(Fr'-Fr''+Fr'''-\text{ etc.})\mathrm{d}\Sigma\\
&=-Fr'.\mathrm{d}s'.\cos QX'-Fr''.\mathrm{d}s''.\cos QX''-Fr'''.\mathrm{d}s'''.\cos QX'''-\text{ etc.}
\end{aligned}
\]
\par
Wenden wir diese Überlegung auf alle Elemente $\mathrm{d}\Sigma$ an, so erhalten wir
\par\medskip\Needspace{4\baselineskip}
\begin{center}DRITTER LEHRSATZ.\end{center}
\par
{\rightskip=0pt plus 3em \textit{Die Anziehung, die der Körper auf den Punkt $M$ in der zur $x$-Koordinatenachse parallelen und ihr entgegengesetzten Richtung ausübt, wird durch das über die ganze Oberfläche erstreckte Integral $-\int Fr.\mathrm{d}s.\cos QX$ ausgedrückt.}\par}
\par
{\rightskip=0pt plus 3em Ganz entsprechend wird die Anziehung längs der beiden anderen Hauptrichtungen offenbar durch die Integrale $-\int Fr.\mathrm{d}s.\cos QY$, $-\int Fr.\mathrm{d}s.\cos QZ$ ausgedrückt.\par}

\Article{6}
\par
Nun gehen wir die Sache auf einem anderen Weg an. Man denke sich eine Kugeloberfläche mit Radius $=1$ um den Mittelpunkt $M$ beschrieben und in unendlich kleine Elemente zerlegt. Es sei $\Pi$ ein Punkt dieser Oberfläche, der zu dem kleinen Flächenstück $\mathrm{d}\Sigma$ auf ihr gehört. Man ziehe den Radius $M\Pi$ und verlängere ihn nötigenfalls unbegrenzt über die Kugeloberfläche hinaus. Es seien $P',P'',P''$ usw. die Punkte, in denen dieser Radius nacheinander die Oberfläche unseres Körpers schneidet. Dabei wird der Punkt $M$ selbst ausgeschlossen, falls er auf der Oberfläche liegt. Die Zahl dieser
%
\SourceLeaf{12}
Punkte ist also gerade oder ungerade, je nachdem, ob $M$ außerhalb oder innerhalb des festen Teils des Körpers liegt. Offenbar ist der Fall, in dem $M$ auf der Oberfläche des Körpers selbst liegt, dem ersten oder dem zweiten Fall zuzurechnen, je nachdem, ob der Radius $M\Pi$ sich anfangs vom festen Teil des Körpers entfernt oder in ihn eintritt. Man denke sich ferner Geraden von $M$ zum Rand des kleinen Flächenstücks $\mathrm{d}\Sigma$ gezogen. Sie bilden eine Kegelfläche (im weiteren Sinne) und begrenzen auf der Oberfläche unseres Körpers an den Punkten $P',P'',P'''$ usw. der Reihe nach die kleinen Flächenstücke $\mathrm{d}s',\mathrm{d}s'',\mathrm{d}s'''$ usw. Schließlich beschreibe man durch die Punkte $P',P'',P'''$ usw. kleine Stücke von Kugeloberflächen um den Mittelpunkt $M$ mit den Radien
\[
MP'=r',\quad MP''=r'',\quad MP'''=r'''\text{ etc.}
\]
{\rightskip=0pt plus 3em Die kleinen Flächenstücke, die der Kegel daraus ausschneidet, seien $\mathrm{d}\sigma',\mathrm{d}\sigma'',\mathrm{d}\sigma'''$ usw. Wir betrachten alle diese kleinen Flächenstücke $\mathrm{d}\Sigma,\mathrm{d}s',\mathrm{d}\sigma'$ usw. als positiv. Damit haben wir
\[
\mathrm{d}\Sigma=\frac{\mathrm{d}\sigma'}{r'r'}=\frac{\mathrm{d}\sigma''}{r''r''}=\frac{\mathrm{d}\sigma'''}{r'''r'''}\text{ etc.}
\]
Das kleine Flächenstück $\mathrm{d}\sigma'$ lässt sich als Projektion des kleinen Flächenstücks $\mathrm{d}s'$ auf eine Ebene betrachten, auf der die Gerade $P'M$ senkrecht steht. Daher gilt $\mathrm{d}\sigma'=\pm\mathrm{d}s'.\cos MQ'$, wobei das obere oder das untere Vorzeichen zu nehmen ist, je nachdem, ob $MQ'$ spitz oder stumpf ist. Der erste Fall tritt ein, wenn die von $P'$ nach $M$ gezogene Gerade sich vom Körper entfernt, also wenn $M$ außerhalb des Körpers liegt. Der zweite tritt ein, wenn die Gerade $P'M$ bei $P'$ in den Körper eintritt, also wenn $M$ innerhalb des Körpers liegt. Entsprechend gilt $\mathrm{d}\sigma''=\mp\mathrm{d}s''\cos MQ''$, $\mathrm{d}\sigma'''=\pm\mathrm{d}s'''.\cos MQ'''$ usw. Daraus folgt
\par}
I.\quad Liegt $M$ außerhalb des Körpers, so gilt
\[
\begin{aligned}
\mathrm{d}s'.\cos MQ'&=+r'r'\mathrm{d}\Sigma\\
\mathrm{d}s''.\cos MQ''&=-r''r''\mathrm{d}\Sigma\\
\mathrm{d}s'''.\cos MQ'''&=+r'''r'''\mathrm{d}\Sigma\\
&\text{etc.}
\end{aligned}
\]
\par
II.\quad Liegt $M$ dagegen innerhalb des Körpers, so gilt
\[
\begin{aligned}
\mathrm{d}s'.\cos MQ'&=-r'r'\mathrm{d}\Sigma\\
\mathrm{d}s''.\cos MQ''&=+r''r''\mathrm{d}\Sigma\\
\mathrm{d}s'''.\cos MQ'''&=-r'''r'''\mathrm{d}\Sigma\\
&\text{etc.}
\end{aligned}
\]
\par
Im Fall I gilt also (weil die Zahl der Gleichungen gerade ist)
%
\SourceLeaf{13}
\[
\frac{\mathrm{d}s'.\cos MQ'}{r'r'}+\frac{\mathrm{d}s''.\cos MQ''}{r''r''}+\frac{\mathrm{d}s'''.\cos MQ'''}{r'''r'''}+\text{ etc.}=0
\]
im Fall II dagegen (weil die Zahl der Gleichungen ungerade ist)
\[
\frac{\mathrm{d}s'.\cos MQ'}{r'r'}+\frac{\mathrm{d}s''.\cos MQ''}{r''r''}+\frac{\mathrm{d}s'''.\cos MQ'''}{r'''r'''}+\text{ etc.}=-\mathrm{d}\Sigma
\]
\par
Behandeln wir alle Elemente $\mathrm{d}\Sigma$ auf dieselbe Weise und summieren, so erhalten wir links offenbar das über die ganze Oberfläche des Körpers erstreckte Integral $\int\frac{\mathrm{d}s.\cos MQ}{rr}$. Rechts erhalten wir im ersten Fall $0$ und im zweiten den gesamten Flächeninhalt der Kugeloberfläche mit Radius $=1$ mit negativem Vorzeichen, also $-4\pi$, wobei $\pi$ den halben Umfang eines Kreises mit Radius $=1$ bezeichnet.

Der Fall, in dem $M$ auf der Oberfläche des Körpers selbst liegt, ist gesondert zu behandeln. Man denke sich die Tangentialebene an die Oberfläche des Körpers im Punkt $M$. Sie teilt die Kugeloberfläche in zwei gleiche Halbkugelflächen. Die eine liegt auf derselben Seite der Ebene wie der feste Teil des Körpers bei $M$, die andere auf der gegenüberliegenden Seite. Für alle Elemente $\mathrm{d}\Sigma$ auf der ersten Halbkugelfläche ist der Punkt $M$ als innerer Punkt anzusehen, für die übrigen als äußerer. Daraus folgt, dass die Summe aller Ausdrücke
\[
\frac{\mathrm{d}s'.\cos MQ'}{r'r'}+\frac{\mathrm{d}s''.\cos MQ''}{r''r''}+\frac{\mathrm{d}s'''.\cos MQ'''}{r'''r'''}+\text{ etc.}
\]
nur den halben Flächeninhalt der Kugeloberfläche mit negativem Vorzeichen ergibt. Damit zeigen wir
\par\medskip\Needspace{4\baselineskip}
\begin{center}VIERTER LEHRSATZ.\end{center}
\par
\textit{Das über die ganze Oberfläche des Körpers erstreckte Integral $\int\frac{\mathrm{d}s.\cos MQ}{rr}$ ist $=0$, $=-2\pi$ oder $=-4\pi$, je nachdem, ob $M$ außerhalb des Körpers, auf seiner Oberfläche oder in seinem Inneren liegt.}
\par
{\rightskip=0pt plus 1em\noindent\hspace*{\parindent}Mit derselben Überlegung lässt sich ferner zeigen, dass das Integral $\int\frac{P\mathrm{d}s.\cos MQ}{rr}$ im ersten Fall allgemein verschwindet, wenn $P$ eine beliebige rationale Funktion der Größen $\cos MX$, $\cos MY$, $\cos MZ$ bezeichnet.\par}

\Article{7}
\par
Die Volumina des Kegelraums vom Scheitel bis zu den jeweiligen Punkten $P',P'',P'''$ usw. sind
\[
=\tfrac13r'\mathrm{d}\sigma',\quad\tfrac13r''\mathrm{d}\sigma'',\quad\tfrac13r'''\mathrm{d}\sigma'''\text{ etc.}
\]
oder
\[
=\pm\tfrac13r'\mathrm{d}s'.\cos MQ',\quad\mp\tfrac13r''\mathrm{d}s''.\cos MQ'',\quad\pm\tfrac13r'''\mathrm{d}s'''.\cos MQ'''\text{ etc.}
\]
%
\SourceLeaf{14}
Dabei gelten die oberen oder die unteren Vorzeichen, je nachdem, ob $M$ außerhalb oder innerhalb des Körpers liegt. Im ersten Fall bilden die Kegelabschnitte von $P'$ bis $P''$, von $P'''$ bis $P''''$ und so weiter einen Teil des festen Körpers, im zweiten die Abschnitte von $M$ bis $P'$, von $P''$ bis $P'''$ und so weiter. In beiden Fällen ergibt sich daher für den Teil des Körpers, der im Inneren des Kegels auf der Grundfläche $\mathrm{d}\Sigma$ liegt
\[
=-\tfrac13(r'\mathrm{d}s'.\cos MQ'+r''\mathrm{d}s''.\cos MQ''+r'''\mathrm{d}s'''.\cos MQ'''+\text{ etc.})
\]
Behandeln wir alle Elemente $\mathrm{d}\Sigma$ auf dieselbe Weise und summieren, so erhalten wir
\par\medskip\Needspace{4\baselineskip}
\begin{center}FÜNFTER LEHRSATZ.\end{center}
\par
\textit{Das Volumen des ganzen Körpers ist gleich dem über die gesamte Oberfläche des Körpers erstreckten Integral $-\tfrac13\int r\mathrm{d}s.\cos MQ$.}

\Article{8}
\par
Nehmen wir nun an, der Körper habe gleichmäßige Dichte und jedes seiner Elemente übe auf den Punkt $M$ eine Anziehung aus, die einer Funktion des Abstands proportional ist. Bezeichnet $\rho$ den Abstand des Elements vom angezogenen Punkt, so wird die Anziehung durch das mit $f\rho$ multiplizierte Volumen des Elements ausgedrückt. Man denke sich zunächst unseren Kegel auf der Grundfläche $\mathrm{d}\Sigma$ vollständig mit Materie gefüllt und durch Kugeloberflächen, die einander unendlich nahe sind und um den Mittelpunkt $M$ beschrieben werden, in unendlich viele Elemente zerlegt. Ein solches Element an der Kugel mit Radius $=\rho$ wird durch $\rho\rho\mathrm{d}\rho.\mathrm{d}\Sigma$ ausgedrückt, also die Kraft, mit der es auf $M$ wirkt, durch $\mathrm{d}\Sigma.\rho\rho f\rho.\mathrm{d}\rho$. Bezeichnen wir daher das Integral $\int\rho\rho f\rho.\mathrm{d}\rho$ mit $\Phi\rho$, so ist klar, dass $\mathrm{d}\Sigma.(\Phi\rho-\Phi0)$ die Anziehung des vom Scheitel bis zum Abstand $\rho$ reichenden Kegelabschnitts auf den Punkt $M$ ausdrückt oder, allgemeiner, dass $\mathrm{d}\Sigma.(\Phi\rho'-\Phi\rho)$ die Anziehung des Kegels zwischen den Abständen $\rho$ und $\rho'$ vom Scheitel ausdrückt. Alle innerhalb des Kegels liegenden Teile unseres Körpers ziehen daher den Punkt $M$ in Richtung $M\Pi$ mit einer Kraft an, die ausgedrückt wird durch
\[
\mathrm{d}\Sigma.(-\Phi r'+\Phi r''-\Phi r'''+\text{ etc.})
\]
wenn $M$ außerhalb des Körpers liegt, oder durch
\[
\mathrm{d}\Sigma.(-\Phi0+\Phi r'-\Phi r''+\Phi r'''-\text{ etc.})
\]
wenn $M$ innerhalb des Körpers liegt, oder gleichwertig
\par
im ersten Fall durch
%
\SourceLeaf{15}
\[
-\frac{\mathrm{d}s'.\Phi r'.\cos MQ'}{r'r'}-\frac{\mathrm{d}s''.\Phi r''.\cos MQ''}{r''r''}-\frac{\mathrm{d}s'''.\Phi r'''.\cos MQ'''}{r'''r'''}-\text{ etc.}
\]
\par
und im zweiten Fall durch dieselbe Formel mit dem zusätzlichen Glied
\[
-\mathrm{d}\Sigma.\Phi0
\]
\par
Multiplizieren wir diesen Ausdruck mit $\cos MX$, so erhalten wir die Kraft, mit der die innerhalb des Kegels liegenden Teile des Körpers den Punkt in der zur $x$-Koordinatenachse parallelen und ihr entgegengesetzten Richtung anziehen. Die Kraft, mit der der ganze Körper in derselben Richtung wirkt, wird daher durch das über die ganze Oberfläche des Körpers erstreckte Integral $-\int\frac{\mathrm{d}s.\Phi r.\cos MQ.\cos MX}{rr}$ ausgedrückt, sofern der angezogene Punkt außerhalb des Körpers liegt. Doch ist auch das über die ganze Kugeloberfläche erstreckte Integral $-\Phi0.\int\mathrm{d}\Sigma.\cos MX$ hinzuzufügen, wenn $M$ innerhalb des Körpers liegt. Man sieht ferner leicht, dass, wenn $M$ auf der Oberfläche des Körpers liegt, zwar dasselbe Integral $-\Phi0.\int\mathrm{d}\Sigma.\cos MX$ hinzuzufügen ist, aber nur über die halbe Kugeloberfläche erstreckt. Es wird über die Halbkugelfläche erstreckt, die durch die Tangentialebene an die Oberfläche des Körpers in $M$ begrenzt wird und auf derselben Seite der Ebene wie der feste Teil des Körpers beim Punkt $M$ liegt. Um den Wert dieses Integrals zu bestimmen, denken wir uns den von dieser Halbkugelfläche und der Ebene eingeschlossenen Körper. Es bezeichne $\theta$ allgemein den Winkel zwischen einer nach außen gerichteten Normalen zur Oberfläche dieses Körpers und einer Geraden parallel zur $x$-Koordinatenachse. Nach dem ersten Lehrsatz verschwindet das über die \textit{ganze} Oberfläche des Körpers erstreckte Integral $\int\mathrm{d}s.\cos\theta$. Setzt man daher das nur über den ebenen Teil der Oberfläche erstreckte Integral $=J$, so muss das über den gekrümmten Teil der Oberfläche erstreckte Integral $=-J$ sein. Auf dem gekrümmten Teil stimmt aber $\mathrm{d}s$ mit unserem $\mathrm{d}\Sigma$ überein, und $\theta$ ist $=180^0-MX$. Für das über die Halbkugelfläche erstreckte Integral $-\int\mathrm{d}\Sigma.\cos MX$ erhält man daher $=-J$. Auf dem ebenen Teil der Oberfläche ist $\theta$ dagegen offenbar konstant und gleich dem Wert von $QX$ im Punkt $M$. Also ist $J$ gleich dem Produkt aus dem Kosinus dieses Winkels und dem Flächeninhalt des ebenen Stücks, der $=\pi$ ist. Daraus ergibt sich für das über die oben bestimmte Halbkugelfläche erstreckte Integral $-\Phi0.\int\mathrm{d}\Sigma.\cos MX$ der Wert $=-\pi\Phi0.\cos QX$, wobei für $QX$ der Wert im Punkt $M$ zu nehmen ist. Ganz ebenso findet man für das über die andere Halbkugelfläche erstreckte Integral $-\Phi0.\int\mathrm{d}\Sigma.\cos MX$ den Wert $=+\pi\Phi0.\cos QX$, sodass das Integral über die ganze Kugel $=0$ ist. Aus all dem erhalten wir
%
\SourceLeaf{16}
\par\medskip\Needspace{4\baselineskip}
\centerline{SECHSTER LEHRSATZ.}\medskip
\par
{\itshape\rightskip=0pt plus 3em Die Anziehung, die der Körper auf den Punkt $M$ in der zur $x$-Koordinatenachse parallelen und ihr entgegengesetzten Richtung ausübt, wird durch das Integral
\[
-\int\frac{\mathrm{d}s.\Phi r.\cos MQ.\cos MX}{rr}
\]
über die ganze Oberfläche ausgedrückt, gleichviel, ob $M$ außerhalb oder innerhalb des Körpers liegt. Das Glied $-\pi\Phi0.\cos QX$ ist hinzuzufügen, wenn $M$ auf der Oberfläche selbst liegt, wobei für $QX$ der bestimmte Wert in $M$ einzusetzen ist.\par}\par
Offenbar werden die Kräfte in den zu den Koordinatenachsen $y,z$ parallelen und ihnen entgegengesetzten Richtungen ebenso durch die Integrale ausgedrückt
\[
-\int\frac{\mathrm{d}s.\Phi r.\cos MQ.\cos MY}{rr},\quad-\int\frac{\mathrm{d}s.\Phi r.\cos MQ.\cos MZ}{rr}
\]
Zu ihnen sind $-\pi\Phi0.\cos QY$, $-\pi\Phi0.\cos QZ$ hinzuzufügen (mit den bestimmten Werten der Winkel in $M$), wenn $M$ auf der Oberfläche des Körpers liegt.

Ferner sieht man leicht, dass die drei Kräfte
\[
-\pi\Phi0.\cos QX,\quad-\pi\Phi0.\cos QY,\quad-\pi\Phi0.\cos QZ
\]
einer einzigen Kraft $=-\pi\Phi0$ gleichwertig sind, die senkrecht auf der Oberfläche selbst steht und nach innen gerichtet ist.

Offenbar hätten wir die Auswertung des Integrals $-\Phi0.\int\mathrm{d}\Sigma.\cos MX$ übergehen können, wenn die Funktion $f$ die passende Form hätte. Sie müsste es erlauben, $\Phi0=0$ zu setzen. Wir wollten die Untersuchung aber lieber in voller Allgemeinheit durchführen. Nimmt man an, dass die Anziehung der dritten oder einer höheren Potenz des Abstands umgekehrt proportional ist, so ist das offenbar unmöglich, und es gilt notwendig $\Phi0=-\infty$. Unter dieser Annahme wird also ein auf der Oberfläche des Körpers gelegener Punkt mit unendlicher Kraft gegen den festen Körper gedrückt.

\Article{9}
\par
Die betrachteten Integrale wären über das ganze Volumen des Körpers zu erstrecken gewesen (Dreifachintegrale). Mit den bisher erläuterten Methoden haben wir sie auf zweierlei Weise auf Integrale zurückgeführt, die nur über die Oberfläche des Körpers zu erstrecken sind. Die Gestalt der Oberfläche wird durch eine Gleichung zwischen den Koordinaten $x,y,z$ ausgedrückt, also durch die Gleichung $W=0$. Dabei bezeichnet $W$ eine Funktion der Variablen $x,y,z$, die man als frei von irrationalen Ausdrücken voraussetzen darf. Die Differentiation der Funktion $W$ ergebe
\[
\mathrm{d}W=T\mathrm{d}x+U\mathrm{d}y+V\mathrm{d}z
\]
%
\SourceLeaf{17}
und bekanntlich sind $T,U,V$ der Reihe nach proportional zu den Kosinus der Winkel, die eine Normale zur Oberfläche mit den zu den Koordinatenachsen $x,y,z$ parallelen Geraden bildet, also der Winkel $QX,QY,QZ$. Daraus ergibt sich
\[
\begin{aligned}
\cos QX&=\frac{\pm T}{\BareRoot{(TT+UU+VV)}}\\
\cos QY&=\frac{\pm U}{\BareRoot{(TT+UU+VV)}}\\
\cos QZ&=\frac{\pm V}{\BareRoot{(TT+UU+VV)}}
\end{aligned}
\]
Es bleibt aber unklar, ob die oberen oder die unteren Vorzeichen zu nehmen sind. Um dies zu entscheiden, wählen wir auf der Geraden $PQ$, die in $P$ normal zur Oberfläche und \textit{nach außen} gerichtet ist, einen Punkt $P'$, der $P$ unendlich nahe liegt. Der Abstand sei $PP'=\mathrm{d}w$. Die Koordinaten des Punkts $P'$ sind dann der Reihe nach
\[
\begin{aligned}
x+\mathrm{d}w.\cos QX&=x+\mathrm{d}x\\
y+\mathrm{d}w.\cos QY&=y+\mathrm{d}y\\
z+\mathrm{d}w.\cos QZ&=z+\mathrm{d}z
\end{aligned}
\]
und daher ist der Zuwachs des Werts der Funktion $W$ vom Punkt $P$ (wo er $=0$ ist) bis zum Punkt $P'$
\[
\begin{aligned}
&=\mathrm{d}w.(T\cos QX+U\cos QY+V\cos QZ)\\
&=\pm\mathrm{d}w.\BareRoot{(TT+UU+VV)}
\end{aligned}
\]
Daraus folgt, dass die oberen Vorzeichen gelten, wenn die Funktion $W$ beim Verlassen des festen Teils des Körpers einen positiven und daher beim Eintritt in ihn einen negativen Wert annimmt. Im umgekehrten Fall gelten die unteren Vorzeichen. Unsere Oberfläche trennt nämlich den festen Teil des Körpers vom übrigen leeren Raum und zugleich die Raumteile, in denen $W$ einen positiven Wert annimmt, von denen, in denen die Funktion $W$ einen negativen Wert annimmt. Im Allgemeinen ist der Wert der Funktion $W$ \textit{entweder} außerhalb des Körpers positiv und innerhalb negativ, und dann sind die oberen Vorzeichen zu nehmen, \textit{oder} die Funktion $W$ ist außerhalb des Körpers negativ und innerhalb positiv, und dann gelten die unteren Vorzeichen.

Die Kosinus der übrigen Winkel, die wir in unseren Formeln benötigen, ergeben sich noch leichter. Wir haben nämlich
\[
\begin{aligned}
a&=x+r\cos MX\\
b&=y+r\sin MY\\
c&=z+r\sin MZ
\end{aligned}
\]
%
\SourceLeaf{18}
woraus $r=\BareRoot{((a-x)^2+(b-y)^2+(c-z)^2)}$ folgt
\[
\begin{aligned}
\cos MX&=\frac{a-x}{r}\\
\cos MY&=\frac{b-y}{r}\\
\cos MZ&=\frac{c-z}{r}
\end{aligned}
\]
Schließlich gilt nach einem wohlbekannten Lehrsatz
\[
\cos MQ=\cos MX.\cos QX+\cos MY.\cos QY+\cos MZ.\cos QZ
\]
oder
\[
\cos MQ=\pm\frac{T(a-x)+U(b-y)+V(c-z)}{r\BareRoot{(TT+UU+VV)}}
\]

\Article{10}
\par
Um die Differentialausdrücke über die ganze Oberfläche integrieren zu können, müssen wir sie nun so umformen, dass sie nur zwei Variablen enthalten. Dies ist zwar möglich, indem man eine der Variablen $x,y,z$ mithilfe der Gleichung $W=0$ eliminiert, doch sind die so gewonnenen Formeln meist schwieriger zu handhaben. Daher ist es besser, zwei neue Unbestimmte $p,q$ einzuführen und sowohl $x$ als auch $y$ und $z$ als Funktionen dieser Unbestimmten anzusehen.

\begingroup\rightskip=0pt plus 1em
Sobald man also $p,q$ bestimmte Werte gibt, sind auch $x,y,z$ bestimmt. Diesen Werten entspricht also ein bestimmter Punkt auf der Oberfläche des Körpers. Diese wechselseitige Zuordnung wird deutlicher, wenn wir uns eine unbegrenzte Ebene denken, deren Punkte durch rechtwinklige Koordinaten $p,q$ gegeben sind. Jedem Punkt der Ebene entspricht dann ein Punkt auf der Oberfläche des Körpers, und zwar genau einer, wenn die Zuordnung so eingerichtet ist, dass $x,y,z$ eindeutige Funktionen der Unbestimmten $p,q$ sind. Wenn umgekehrt durch $x,y,z$ auch $p$ und $q$ vollständig und eindeutig bestimmt sind, entspricht offenbar jedem Punkt der Körperoberfläche genau ein Punkt der Ebene. In diesem Fall muss sich die Ebene nach allen Seiten ins Unendliche erstrecken, damit sie die gesamte Körperoberfläche erfasst. Andernfalls brauchen wir nur einen Teil der Ebene zu betrachten, der durch endliche oder unendliche Grenzen bestimmt ist und die Oberfläche des Körpers gewissermaßen darstellt. Man denke sich die Ebene durch unendlich viele Geraden, die teils parallel zur Abszissenachse und teils senkrecht zu ihr verlaufen,
%
\SourceLeaf{19}
in rechteckige Elemente zerlegt. Ein solches Element liegt zwischen den Punkten mit den Koordinaten
\[
\begin{array}{ll}
p,&q\\
p+\mathrm{d}p,&q\\
p,&q+\mathrm{d}q\\
p+\mathrm{d}p,&q+\mathrm{d}q
\end{array}
\]
Sein Flächeninhalt ist $=\mathrm{d}p.\mathrm{d}q$, und ihm entspricht auf der Körperoberfläche ein parallelogrammförmiges Element zwischen vier Punkten, deren Koordinaten der Reihe nach lauten
\[
\begin{array}{rlll}
\mathrm{I.}&x,&y,&z\\
\mathrm{II.}&x+\lambda\mathrm{d}p,&y+\mu\mathrm{d}p,&z+\nu\mathrm{d}p\\
\mathrm{III.}&x+\lambda'\mathrm{d}q,&y+\mu'\mathrm{d}q,&z+\nu'\mathrm{d}q\\
\mathrm{IV.}&x+\lambda\mathrm{d}p+\lambda'\mathrm{d}q,&y+\mu\mathrm{d}p+\mu'\mathrm{d}q,&z+\nu\mathrm{d}p+\nu'\mathrm{d}q
\end{array}
\]
wenn wir annehmen, dass Folgendes gilt
\[
\begin{aligned}
\mathrm{d}x&=\lambda\mathrm{d}p+\lambda'\mathrm{d}q\\
\mathrm{d}y&=\mu\mathrm{d}p+\mu'\mathrm{d}q\\
\mathrm{d}z&=\nu\mathrm{d}p+\nu'\mathrm{d}q
\end{aligned}
\]
Die Projektionen dieser Fläche, deren Inhalt wir $=\mathrm{d}s$ setzen, auf die drei zu den Koordinatenachsen $x,y,z$ senkrechten Ebenen ergeben sich leicht der Reihe nach zu $=$
\[
\begin{aligned}
&\pm(\mu\nu'-\nu\mu')\mathrm{d}p.\mathrm{d}q\\
&\pm(\nu\lambda'-\lambda\nu')\mathrm{d}p.\mathrm{d}q\\
&\pm(\lambda\mu'-\mu\lambda')\mathrm{d}p.\mathrm{d}q
\end{aligned}
\]
Nach einem wohlbekannten Lehrsatz ergibt sich daraus für den Flächeninhalt des Elements selbst
\[
=\mathrm{d}p.\mathrm{d}q.\BareRoot{((\mu\nu'-\nu\mu')^2+(\nu\lambda'-\lambda\nu')^2+(\lambda\mu'-\mu\lambda')^2)}
\]
\par\endgroup
\par
Daraus folgt, dass sich jedes der in unseren sechs Lehrsätzen angegebenen Integrale auf die Form $\int S\mathrm{d}p.\mathrm{d}q$ bringen lässt, wobei $S$ explizit oder implizit eine Funktion der beiden Unbestimmten $p,q$ ist. Die Integration ist entweder über die gesamte unendliche Ebene oder über den Teil der Ebene zu erstrecken, der gewissermaßen die ganze Oberfläche unseres Körpers darstellt. Die Integration selbst lässt sich bald mit diesem, bald mit jenem Kunstgriff durchführen. Allgemeine Regeln dafür lassen sich nicht angeben.
%
\SourceLeaf{20}
\par
Wir bemerken noch, dass, wenn man für $x,y,z$ ihre durch $p,q$ ausgedrückten Werte einsetzt, die Funktion $W$ notwendig identisch $=0$ sein muss. Daher muss auch das Folgende identisch gelten, also unabhängig von den Werten von $\mathrm{d}p,\mathrm{d}q$.
\[
0=(\lambda T+\mu U+\nu V)\mathrm{d}p+(\lambda'T+\mu'U+\nu'V)\mathrm{d}q
\]
Gleichwertig damit ist
\[
\begin{aligned}
\lambda T+\mu U+\nu V&=0\\
\lambda'T+\mu'U+\nu'V&=0
\end{aligned}
\]
Daraus folgt, dass die Größen $\mu\nu'-\nu\mu'$, $\nu\lambda'-\lambda\nu'$, $\lambda\mu'-\mu\lambda'$ der Reihe nach zu $T,U,V$ beziehungsweise zu den Kosinus der Winkel $QX,QY,QZ$ proportional sind. Das hätte man bereits aus dem Vorangegangenen schließen können, wobei die Vorzeichen noch unbestimmt geblieben wären.

\Article{11}
\par
Von diesen allgemeinen Untersuchungen gehen wir zu den elliptischen Sphäroidkörpern über, für die wir sie unternommen haben. Legt man den Koordinatenursprung in den Mittelpunkt des Körpers und bezeichnet die Halbachsen mit $A,B,C$, so lautet die Gleichung der Oberfläche
\[
\frac{xx}{AA}+\frac{yy}{BB}+\frac{zz}{CC}=1
\]
\par
Wir setzen daher $W=\frac{xx}{AA}+\frac{yy}{BB}+\frac{zz}{CC}-1$. Offenbar nimmt $W$ in allen Punkten innerhalb des Körpers negative und in allen Punkten außerhalb positive Werte an. Ferner gilt $T=\frac{2x}{AA}$, $U=\frac{2y}{BB}$, $V=\frac{2z}{CC}$. Setzen wir also
\[
\BareRoot{(\frac{xx}{A^4}+\frac{yy}{B^4}+\frac{zz}{C^4})}=\psi
\]
so erhalten wir
\[
\cos QX=\frac{x}{\psi AA},\quad\cos QY=\frac{y}{\psi BB},\quad\cos QZ=\frac{z}{\psi CC}
\]
\[
\cos QM=\frac{1}{\psi r}(\frac{(a-x)x}{AA}+\frac{(b-y)y}{BB}+\frac{(c-z)z}{CC})
\]

\Article{12}
\par
Führen wir nun zwei Unbestimmte $p,q$ so ein, dass gilt
\[
\begin{aligned}
x&=A\cos p\\
y&=B\sin p.\cos q\\
z&=C\sin p.\sin q
\end{aligned}
\]
%
\SourceLeaf{21}
\par
Man sieht leicht, dass so die gesamte Oberfläche des Sphäroids erfasst wird, wenn $p$ von $0$ bis $180^0$ und $q$ von $0$ bis $360^0$ läuft. Ferner erhalten wir
\[
\begin{aligned}
\lambda&=-A\sin p, &\quad\lambda'&=0\\
\mu&=B\cos p.\cos q, &\quad\mu'&=-B\sin p.\sin q\\
\nu&=C\cos p.\sin q, &\quad\nu'&=C\sin p.\cos q
\end{aligned}
\]
\[
\begin{aligned}
\mu\nu'-\nu\mu'&=BC\cos p.\sin p=ABC\sin p.\frac{x}{AA}\\
\nu\lambda'-\lambda\nu'&=AC\sin p^2.\cos q=ABC\sin p.\frac{y}{BB}\\
\lambda\mu'-\mu\lambda'&=AB\sin p^2.\sin q=ABC\sin p.\frac{z}{CC}
\end{aligned}
\]
\par
Da $\sin p$ innerhalb der hier betrachteten Grenzen überall positiv ist, ist also zu setzen
\[
\mathrm{d}s=\mathrm{d}p.\mathrm{d}q.ABC.\psi.\sin p
\]
\par
Wenden wir diese Formeln auf den zweiten Lehrsatz an, so ergibt sich das Volumen des Körpers oder (wenn wir die Dichte $=1$ setzen) seine Masse
\[
=\int\!\int\mathrm{d}p.\mathrm{d}q.ABC.\cos p^2.\sin p
\]
oder, wenn man zuerst nach $q$ integriert,
\[
=2\pi\int\mathrm{d}p.ABC.\cos p^2.\sin p=\tfrac12\pi ABC\int\mathrm{d}p.(\sin p+\sin3p)
\]
Dieses Integral ist von $p=0$ bis $p=180^0$ zu erstrecken. Daraus ergibt sich $\tfrac43\pi ABC$, wie auch anderweitig bekannt ist.

\Article{13}
\par
Um die Anziehung zu bestimmen, die das Sphäroid auf einen beliebigen Punkt ausübt, nehmen wir an, dass die Anziehung jedes Elements dem Quadrat seines Abstands vom angezogenen Punkt umgekehrt proportional ist. Dann gilt $fr=\frac{1}{rr}$, $Fr=-\frac{1}{r}$, $\Phi r=r$. Die Anziehung des gesamten Sphäroids in der zur $x$-Koordinatenachse parallelen und ihr entgegengesetzten Richtung sei $=X$, und wir setzen $X=ABC\xi$. Nach dem dritten Lehrsatz gilt also
\[
X=\int\!\int\mathrm{d}p.\mathrm{d}q\frac{BCx\sin p}{rA}=\int\!\int\mathrm{d}p.\mathrm{d}q\frac{BC\cos p.\sin p}{r}
\]
und folglich
%
\SourceLeaf{22}
\[
[1]\qquad \xi=\int\!\int\frac{\mathrm{d}p.\mathrm{d}q.\cos p.\sin p}{Ar}
\]
\par
Ebenso erhalten wir nach dem sechsten Lehrsatz
\[
\begin{aligned}
[2]\qquad \xi&=-\int\!\int\frac{\mathrm{d}p.\mathrm{d}q.\sin p}{r^3}.(a-x)\bigl(\frac{(a-x)x}{AA}+\frac{(b-y)y}{BB}+\frac{(c-z)z}{CC}\bigr)
\end{aligned}
\]
\par
Schließlich liefert uns der vierte Lehrsatz
\[
\begin{aligned}
[3]\qquad &\int\!\int\frac{\mathrm{d}p.\mathrm{d}q.\sin p}{r^3}\bigl(\frac{(a-x)x}{AA}+\frac{(b-y)y}{BB}+\frac{(c-z)z}{CC}\bigr)=0\\
&\hspace{6em}\text{oder }=-\frac{4\pi}{ABC}
\end{aligned}
\]
je nachdem, ob der Punkt $M$ außerhalb oder innerhalb des Körpers liegt.

Wir betrachten nun die Größen $A,B,C$ als besondere Werte dreier Variablen $\alpha,\beta,\gamma$, die folgendermaßen gewählt sind. Die Differenzen $\alpha\alpha-\beta\beta$ und $\alpha\alpha-\gamma\gamma$ sollen konstant sein. So lässt sich $\xi$ als Funktion der Variablen $\alpha,\beta,\gamma$ oder vielmehr einer von ihnen ansehen. Die gleichzeitigen Änderungen der Größen $\xi,\alpha,\beta,\gamma$ bezeichnen wir durch das Zeichen $\delta$. Aus Gleichung $[1]$ folgt leicht, dass bei unbegrenztem Wachstum von $\alpha,\beta,\gamma$ die Größe $\xi$ über alle Grenzen hinaus abnimmt, da offenbar selbst der kleinste Wert von $r$ über alle Grenzen hinaus wächst. Wir müssen also $\xi=0$ für $\alpha=\infty$ setzen. Differenziert man Gleichung $[1]$ in der Form
\[
\alpha\xi=\int\!\int\frac{\mathrm{d}p.\mathrm{d}q.\cos p.\sin p}{r}
\]
mit dem Zeichen $\delta$ für die Variation, so ergibt sich
\[
\alpha\delta\xi+\xi\delta\alpha=-\int\!\int\frac{\mathrm{d}p.\mathrm{d}q.\cos p.\sin p.\delta r}{rr}
\]
Nun gilt
\[
\begin{aligned}
r\delta r&=-(a-x)\delta x-(b-y)\delta y-(c-z)\delta z\\
&=-(a-x)\cos p.\delta\alpha-(b-y)\sin p.\cos q.\delta\beta-(c-z)\sin p\sin q.\delta\gamma\\
&=-(a-x)x.\frac{\delta\alpha}{\alpha}-(b-y)y.\frac{\delta\beta}{\beta}-(c-z)z.\frac{\delta\gamma}{\gamma}\\
&=-\alpha\delta\alpha.\bigl(\frac{(a-x)x}{\alpha\alpha}+\frac{(b-y)y}{\beta\beta}+\frac{(c-z)z}{\gamma\gamma}\bigr)
\end{aligned}
\]
wegen $\alpha\delta\alpha-\beta\delta\beta=0$, $\alpha\delta\alpha-\gamma\delta\gamma=0$. Daraus ergibt sich
\[
\alpha\delta\xi+\xi\delta\alpha=\delta\alpha.\int\!\int\frac{\mathrm{d}p.\mathrm{d}q.x\sin p}{r^3}\bigl(\frac{(a-x)x}{\alpha\alpha}+\frac{(b-y)y}{\beta\beta}+\frac{(c-z)z}{\gamma\gamma}\bigr)
\]
\par
Zieht man hiervon Gleichung $[2]$, mit $\delta\alpha$ multipliziert, ab, nachdem man $A,B,C$ durch $\alpha,\beta,\gamma$ ersetzt hat, so ergibt sich
%
\SourceLeaf{23}
\[
\alpha\delta\xi=\delta\alpha.\int\!\int\frac{\mathrm{d}p.\mathrm{d}q.a\sin p}{r^3}\bigl(\frac{(a-x)x}{\alpha\alpha}+\frac{(b-y)y}{\beta\beta}+\frac{(c-z)z}{\gamma\gamma}\bigr)
\]
Nach Gleichung $[3]$ ist die rechte Seite dieser Gleichung entweder $=0$ oder $=-\frac{4\pi a\delta\alpha}{\alpha\beta\gamma}$, je nachdem, ob $M$ außerhalb oder innerhalb des Körpers liegt. Im ersten Fall gilt also
\[
[4]\qquad\delta\xi=0
\]
und im zweiten Fall
\[
[5]\qquad\delta\xi=-\frac{4\pi a\delta\alpha}{\alpha\alpha\beta\gamma}
\]
\par
Gleichung $[4]$ zeigt sofort, dass $\xi$ konstant ist oder dass die Anziehung $X$ der Masse proportional ist, und zwar für alle Ellipsoide, bei denen $\alpha\alpha-\beta\beta$ und $\alpha\alpha-\gamma\gamma$ konstant sind, deren drei Hauptschnitte also Ellipsen mit denselben Brennpunkten sind, solange der angezogene Punkt außerhalb des Sphäroids liegt. Da dieser Schluss auch dann streng gültig ist, wenn die Oberfläche des Sphäroids dem angezogenen Punkt beliebig nahe kommt, muss er sich auch auf das Sphäroid selbst erstrecken lassen, dessen Oberfläche durch den angezogenen Punkt geht.

Die Aufgabe, die Anziehung eines Sphäroids auf einen beliebigen äußeren Punkt zu bestimmen, lässt sich also auf zwei andere Aufgaben zurückführen. Zuerst sind die Abmessungen eines anderen Sphäroids zu bestimmen, das dieselben Brennpunkte wie das gegebene hat und durch den angezogenen Punkt geht. Sodann ist die Anziehung eines Sphäroids auf einen Punkt seiner Oberfläche zu bestimmen. Die erste Aufgabe hängt von der Lösung einer kubischen Gleichung ab. Es lässt sich leicht zeigen, dass sie stets genau eine reelle Wurzel hat, und es scheint überflüssig, hier bei ihr zu verweilen. Um aber die zweite Aufgabe zu lösen, betrachten wir den zweiten Fall, in dem der angezogene Punkt innerhalb des Körpers liegt. Da $\beta\beta=\alpha\alpha+BB-AA$, $\gamma\gamma=\alpha\alpha+CC-AA$ gilt, setzen wir diese Werte in Gleichung $5$ ein und setzen zugleich $\frac{A}{\alpha}=t$. Daraus ergibt sich
\[
\delta\xi=\frac{4a\pi tt\delta t}{A^3\BareRoot{((1-(1-\frac{BB}{AA})tt)(1-(1-\frac{CC}{AA})tt)}}
\]
oder, wenn wir wieder das Differentialzeichen $\mathrm{d}$ verwenden und integrieren,
\[
\xi=\frac{4a\pi}{A^3}\int\frac{tt\mathrm{d}t}{\BareRoot{((1-(1-\frac{BB}{AA})tt)(1-(1-\frac{CC}{AA})tt)}}
\]
Das Integral ist so zu nehmen, dass es für $t=0$ verschwindet, und dann für das bestimmte Sphäroid mit den Halbachsen $A,B,C$ bis $t=1$ zu erstrecken. Wir erhalten also
%
\SourceLeaf{24}
\[
[6]\qquad X=\frac{4a\pi BC}{AA}\int\frac{tt\mathrm{d}t}{\BareRoot{((1-(1-\frac{BB}{AA})tt)(1-(1-\frac{CC}{AA})tt)}}
\]
wobei von $t=0$ bis $t=1$ integriert wird. Die zu den Koordinatenachsen $y,z$ parallelen Anziehungen ergeben sich daraus offenbar unmittelbar, wenn $a,A$ mit $b,B$ oder mit $c,C$ vertauscht wird.

Diese Formel liefert also die Anziehung auf alle Punkte im Inneren des Sphäroids. Da sie streng gilt, wie nahe der angezogene Punkt der Oberfläche des Sphäroids auch kommt, gilt sie auch für Punkte auf der Oberfläche. Die Anziehung auf äußere Punkte ist bereits auf die Anziehung auf Punkte dieser Oberfläche zurückgeführt worden, sodass die Aufgabe nun vollständig gelöst ist.

Gleichung $[6]$ zeigt ferner, dass für einen inneren Punkt die Anziehung aller ähnlichen und ähnlich gelegenen Sphäroide genau gleich ist. Man denke sich daher ein solches Sphäroid in mehrere Schichten geteilt, deren innere und äußere Flächen der Oberfläche des Sphäroids ähnlich sind und ähnlich liegen. Die einzelnen Schichten, die den angezogenen Punkt umgeben, tragen offenbar nichts zur Anziehung auf diesen Punkt bei, sodass nur die Anziehung des inneren Kerns übrig bleibt. Seine Oberfläche geht durch den Punkt selbst.

\Article{14}
\par
Die Integration der Formel $[6]$ selbst braucht nicht ausführlich erörtert zu werden. Bekanntlich hängt sie von höheren transzendenten Funktionen als Kreisfunktionen und Logarithmen ab, wenn $A,B,C$ alle ungleich sind. In diesem Fall greifen wir daher zu Reihen, die umso schneller konvergieren, je weniger das Sphäroid von der Kugel abweicht. Sind aber zwei der Größen $A,B,C$ gleich, beispielsweise $A=B$, sodass das Sphäroid durch Drehung um die Achse $=2C$ entsteht, so gilt
\[
\begin{aligned}
X&=\frac{4\pi aC}{A}\int\frac{tt\mathrm{d}t}{\BareRoot{(1-(1-\frac{CC}{AA})tt)}}\\
&=\frac{2\pi a\cos\varphi}{\sin\varphi^3}(\varphi-\tfrac12\sin2\varphi)
\end{aligned}
\]
wenn man $\frac{C}{A}=\cos\varphi$ oder $\BareRoot{(1-\frac{CC}{AA})}=\sin\varphi$ setzt, falls $C<A$, oder
\[
X=\frac{2\pi aCC}{CC-AA}-\frac{2\pi aAAC}{(CC-AA)^{\frac32}}\log\frac{C+\BareRoot{(CC-AA)}}{A}
\]
falls $C>A$.
%
\SourceLeaf{25}
\par
Die Anziehung in der zur $y$-Koordinatenachse parallelen und ihr entgegengesetzten Richtung ergibt sich, wenn man in diesen Formeln $a$ durch $b$ ersetzt. Diese beiden Kräfte sind demnach einer einzigen Kraft gleichwertig, deren Richtung senkrecht zur Achse $2C$ ist und deren Stärke man erhält, wenn man in der eben angegebenen Formel $a$ durch den Abstand des angezogenen Punkts von dieser Achse ersetzt.

Schließlich ergibt sich die Anziehung in der zur $z$-Koordinatenachse parallelen und ihr entgegengesetzten Richtung, also senkrecht zum Äquator, im Fall $B=A$ zu
\[
=\frac{4\pi cAA}{CC}\int\frac{tt\mathrm{d}t}{1-(1-\frac{AA}{CC})tt}
\]
woraus sich, falls $C<A$, mit der obigen Setzung $\frac{C}{A}=\cos\varphi$ ergibt
\[
=\frac{4\pi c\cos\varphi}{\sin\varphi^3}(\operatorname{tang}\varphi-\varphi)
\]
falls aber $C>A$, ergibt sich
\[
\frac{4\pi cAAC}{(CC-AA)^{\frac32}}\log\frac{C+\BareRoot{(CC-AA)}}{A}-\frac{4\pi cAA}{CC-AA}
\]
Sind zuletzt alle drei $A,B,C$ gleich, ist der Körper also eine Kugel, so ergeben sich für die Anziehungen in den drei Hauptrichtungen
\[
\tfrac43\pi a,\quad\tfrac43\pi b,\quad\tfrac43\pi c
\]
Sie stimmen also mit den Anziehungen überein, die ein kugelförmiger Kern, auf dessen Oberfläche der angezogene Punkt liegt, ausüben würde, wenn seine Masse im Mittelpunkt konzentriert wäre. Daraus folgt unmittelbar, dass \textit{äußere} Punkte von einer Kugel so angezogen werden, als läge ihre gesamte Masse im Mittelpunkt, wie \textsc{Newton} zuerst gezeigt hat.

\par\bigskip\Needspace{6\baselineskip}
\pdfbookmark[1]{Zusatz}{de-attractionis-additamentum}
\centerline{ZUSATZ.}\medskip
\par
Nachdem dies bereits niedergeschrieben war, wurde durch einen Hinweis des bedeutenden \textsc{Laplace} eine hervorragende Abhandlung des angesehenen \textsc{Ivory} in den \textit{Philosophical Transactions} für 1809 bekannt. Darin wird derselbe Gegenstand nach einer Methode behandelt, die sich von denen des bedeutenden \textsc{Laplace} und \textsc{Legendre} völlig unterscheidet. Mit größter Eleganz zeigte jener Geometer, wie die Anziehung auf einen äußeren Punkt auf die Anziehung auf einen inneren Punkt zurückgeführt werden kann, wie sich also der stets für schwieriger gehaltene Teil der Aufgabe auf den leichteren zurückführen lässt. Die Methode aber, nach der
%
\SourceLeaf{26}
er diesen zweiten Teil behandelte, ist weitaus verwickelter. Zum Teil stützt sie sich, wie die Methode, die der bedeutende \textsc{Laplace} für äußere Punkte verwendet hatte, auf die Betrachtung unendlicher Reihen, die nicht immer konvergieren. Das hätte sich gewiss vermeiden lassen. Bei näherer Prüfung wird sich im Übrigen zeigen, dass diese Lösung des angesehenen \textsc{Ivory}, die bei flüchtiger Betrachtung eine gewisse Ähnlichkeit mit unserer zu haben scheinen könnte, auf \textit{völlig anderen} Grundsätzen beruht. Beide Lösungen haben kaum etwas gemeinsam außer der Verwendung der von uns mit $p,q$ bezeichneten Unbestimmten.
%
\clearpage
\thispagestyle{empty}\SourceLeaf{27}
\pdfbookmark[0]{Über ein neues allgemeines Grundgesetz der Mechanik. Titel}{de-mechanik-title}\hypertarget{de-mechanik-title}{}\zlabel{de-mechanik-title}
\begin{center}
\vspace*{1.2in}
{\large ÜBER EIN NEUES\par}
\bigskip
{\Large ALLGEMEINES GRUNDGESETZ\par}
\bigskip
{\Large DER MECHANIK.\par}
\vfill
\rule{.8\textwidth}{.3pt}\par
\medskip
{\small Journal für die reine und angew. Mathematik, herausgegeben von \textsc{Crelle}. Band \textsc{iv}.\par}
\smallskip
1829.\par
\medskip
\rule{.8\textwidth}{.3pt}\par
\end{center}
\clearpage
%
\SourceLeaf{29}
\fancyhead[L]{\small ALLGEMEINES GRUNDGESETZ DER MECHANIK.}
\pdfbookmark[0]{Über ein neues allgemeines Grundgesetz der Mechanik}{de-mechanik}\hypertarget{de-mechanik}{}\zlabel{de-mechanik}
\begin{center}
ÜBER EIN NEUES\par
\bigskip
ALLGEMEINES GRUNDGESETZ DER MECHANIK.\par
\medskip
\rule{.16\textwidth}{.3pt}
\end{center}
\expandafter\def\csname HistoricalNoteText2\endcsname{Ich möchte hier jedoch bemerken, dass ich die Art, wie ein anderer großer Geometer versucht hat, \textsc{Huyghens}’ Gesetz für die außerordentliche Brechung des Lichts in doppelbrechenden Kristallen mithilfe des Prinzips der kleinsten Wirkung zu beweisen, nicht befriedigend finde. Ob dieses Prinzip anwendbar ist, hängt in der Tat wesentlich vom Prinzip der Erhaltung der lebendigen Kräfte ab. Danach sind die Geschwindigkeitsbeträge der bewegten materiellen Punkte allein durch ihre Orte bestimmt, ohne dass die Bewegungsrichtung darauf Einfluss haben kann. Ein solcher Einfluss wird aber in dem erwähnten Versuch vorausgesetzt. Mir scheint, dass im Rahmen der Emissionstheorie alle Bemühungen, die Erscheinungen der Doppelbrechung mit den allgemeinen Gesetzen der Dynamik zu verbinden, so lange erfolglos bleiben müssen, wie man die Lichtteilchen lediglich als Punkte betrachtet.}
\par
Bekanntlich macht das Prinzip der virtuellen Geschwindigkeiten die gesamte Statik zu einer mathematischen Aufgabe, und \textsc{d’Alembert}s Prinzip für die Dynamik führt diese wiederum auf die Statik zurück. Es liegt daher in der Natur der Sache, dass es kein neues Grundprinzip für die Lehre von Bewegung und Gleichgewicht geben \textit{kann}, das seinem Inhalt nach nicht schon in diesen beiden enthalten und aus ihnen ableitbar wäre. Trotzdem scheint dieser Umstand noch nicht jedes neue Prinzip wertlos zu machen. Es wird stets interessant und lehrreich bleiben, den Naturgesetzen einen neuen, günstigen Blickwinkel abzugewinnen, sei es, weil sich aus diesem Blickwinkel die eine oder andere Aufgabe leichter lösen lässt, oder weil sich eine besondere Angemessenheit zeigt. Der große Geometer, der das Gebäude der Mechanik so glänzend auf dem Fundament des Prinzips der virtuellen Geschwindigkeiten errichtet hat, hat es nicht verschmäht, \textsc{Maupertuis}’ Prinzip der kleinsten Wirkung präziser und allgemeiner zu fassen. Dieses Prinzip lässt sich bisweilen mit großem Vorteil anwenden\HistoricalNote{2}.
%
\par\SourceLeaf{30}
{\rightskip=0pt plus 1em Das Besondere am Prinzip der virtuellen Geschwindigkeiten ist, dass es eine allgemeine Formel zur Lösung aller statischen Aufgaben liefert und damit alle anderen Prinzipien vertritt. Es weist seine Berechtigung dazu jedoch nicht so unmittelbar aus, dass es schon durch seine bloße Formulierung von sich aus plausibel erscheint.\par}

In \textit{dieser} Hinsicht scheint das Prinzip, das ich hier aufstellen werde, diesen Vorzug zu haben. Es hat aber auch einen zweiten Vorzug, indem es das Gesetz von Bewegung und Ruhe auf genau dieselbe Weise und in größter Allgemeinheit umfasst. Bei der allmählichen Entwicklung der Wissenschaft und beim Lernen des Einzelnen ist es durchaus angemessen, dass das Leichtere dem Schwereren, das Einfachere dem Verwickelteren und das Besondere dem Allgemeinen vorausgeht. Ist der Geist aber erst einmal auf dem höheren Standpunkt angelangt, verlangt er den umgekehrten Gang, bei dem die ganze Statik nur als ein ganz spezieller Fall der Mechanik erscheint. Selbst der oben erwähnte Geometer scheint darauf Wert zu legen. Er sieht es als Vorzug des Prinzips der kleinsten Wirkung an, dass es Gleichgewicht und Bewegung zugleich umfasst, wenn man das Gleichgewicht so ausdrückt, dass die lebendigen Kräfte in beiden Fällen Minimalwerte annehmen. Diese Bemerkung scheint aber eher geistreich als wahr, denn das Minimum tritt in beiden Fällen in ganz verschiedener Hinsicht auf.

Das neue Prinzip lautet nun wie folgt.

\textit{Ein System materieller Punkte, die auf beliebige Weise miteinander verbunden sind und deren Bewegungen zugleich beliebigen äußeren Beschränkungen unterliegen, bewegt sich in jedem Augenblick in größtmöglicher Übereinstimmung mit der freien Bewegung oder unter kleinstmöglichem Zwang. Als Maß für den Zwang, dem das ganze System in jedem Zeitabschnitt unterliegt, gilt dabei die Summe der Produkte aus dem Quadrat der Abweichung jedes Punkts von seiner freien Bewegung und seiner Masse.}

Es seien $m,m',m''$ usw. die Massen der Punkte, $a,a',a''$ usw. ihre Orte zur Zeit $t$ und $b,b',b''$ usw. die Orte, die sie nach dem unendlich
%
\SourceLeaf{31} kleinen Zeitabschnitt $\mathrm{d}t$ einnehmen würden, wenn sie alle vollkommen frei wären, und zwar infolge der während dieser Zeit auf sie wirkenden Kräfte und der zur Zeit $t$ erreichten Geschwindigkeiten und Richtungen. Die tatsächlichen Orte $c,c',c''$ usw. sind dann unter allen mit den Bedingungen des Systems vereinbaren Orten diejenigen, für die $m(bc)^2+m'(b'c')^2+m''(b''c'')^2$ usw. ein Minimum wird.

Das Gleichgewicht ist offenbar nur ein einzelner Fall des allgemeinen Gesetzes. Die Bedingung dafür ist, dass
\[
m(ab)^2+m'(a'b')^2+m''(a''b'')^2\ \text{u. s. w.}
\]
selbst ein Minimum ist oder dass das Verbleiben des Systems im Ruhezustand der freien Bewegung der einzelnen Punkte näher kommt als jedes mögliche Verlassen dieses Zustands.

Unser Prinzip lässt sich aus den oben genannten Prinzipien leicht auf folgende Weise ableiten.

Die auf den materiellen Punkt $m$ wirkende Kraft setzt sich offenbar aus zwei Kräften zusammen. Die erste führt ihn zusammen mit der zur Zeit $t$ bestehenden Geschwindigkeit und Richtung in der Zeit $\mathrm{d}t$ von $a$ nach $c$. Die zweite würde ihn in derselben Zeit aus der Ruhe in $c$ entlang $cb$ führen, wenn man den Punkt als frei betrachtet. Dasselbe gilt für die anderen Punkte. Nach dem Prinzip von \textsc{d’Alembert} müssen demnach die Punkte $m,m',m''$ usw. allein unter der Wirkung der zweiten, entlang $cb,c'b',c''b''$ usw. gerichteten Kräfte an den Orten $c,c',c''$ usw. aufgrund der Bedingungen des Systems im Gleichgewicht sein.

\expandafter\def\csname HistoricalNoteText3\endcsname{Die übliche Formulierung setzt stillschweigend Bedingungen voraus, unter denen zu jeder möglichen Bewegung auch die entgegengesetzte möglich ist. Ein Punkt kann zum Beispiel gezwungen sein, auf einer bestimmten Fläche zu bleiben, oder der Abstand zwischen zwei Punkten kann unveränderlich sein und dergleichen. Diese Einschränkung ist aber unnötig und der Natur nicht immer angemessen. Die Oberfläche eines undurchdringlichen Körpers zwingt einen auf ihr befindlichen materiellen Punkt nicht, dort zu bleiben. Sie verhindert lediglich, dass er auf die eine Seite übertritt. Ein gespannter, nicht dehnbarer, aber biegsamer Faden zwischen zwei Punkten macht nur eine Vergrößerung ihres Abstands unmöglich und lässt eine Verkleinerung zu, usw. Warum sollten wir also das Gesetz der virtuellen Geschwindigkeiten nicht lieber gleich zu Beginn so formulieren, dass es \textit{alle} Fälle umfasst?}
Nach dem Prinzip der virtuellen Geschwindigkeiten erfordert dieses Gleichgewicht, dass die Summe der Produkte aus je drei Faktoren, nämlich aus den Massen $m,m',m''$ usw., den Strecken $cb,c'b'\ c''b''$ usw. und beliebigen mit den Bedingungen des Systems vereinbaren Bewegungen dieser Punkte, jeweils auf die entsprechende Strecke projiziert, immer $=0$ ist, wie man es gewöhnlich ausdrückt\HistoricalNote{3}
%
\SourceLeaf{32} oder, genauer gesagt, dass diese Summe niemals positiv werden kann. Sind also $\gamma,\gamma',\gamma''$ usw. von $c,c',c''$ usw. verschiedene, aber mit den Bedingungen des Systems vereinbare Orte und $\theta,\theta';\theta''$ usw. die Winkel, die $c\gamma,c'\gamma',c''\gamma''$ usw. mit $cb,c'b',c''b''$ usw. bilden, so ist $\Sigma m.cb.c\gamma.\cos\theta$ stets entweder $0$ oder negativ. Da nun
\[
\gamma b^2=cb^2+c\gamma^2-2cb.c\gamma.\cos\theta
\]
gilt, ist klar, dass
\[
\Sigma m.\gamma b^2-\Sigma m.cb^2=\Sigma m.c\gamma^2-2\Sigma m.cb.c\gamma.\cos\theta
\]
folglich immer positiv ist. Also ist $\Sigma m.\gamma b^2$ immer größer als $\Sigma m.cb^2$, das heißt, $\Sigma m.cb^2$ ist ein Minimum. W. Z. B. W.

Es ist sehr bemerkenswert, dass die Natur die freien Bewegungen, wenn sie mit den notwendigen Bedingungen nicht vereinbar sind, auf genau dieselbe Weise verändert, wie der rechnende Mathematiker nach der Methode der kleinsten Quadrate Beobachtungen ausgleicht, die sich auf Größen beziehen, die durch eine notwendige Abhängigkeit miteinander verbunden sind. Diese Analogie ließe sich noch weiter verfolgen, was jedoch nicht zu meiner gegenwärtigen Absicht gehört.
\par\medskip\centerline{\rule{.3\textwidth}{.3pt}}
%
\clearpage
\thispagestyle{empty}\SourceLeaf{33}
\pdfbookmark[0]{Allgemeine Grundsätze der Theorie der Gestalt von Flüssigkeiten im Gleichgewicht. Titel}{de-fluidorum-title}\hypertarget{de-fluidorum-title}{}\zlabel{de-fluidorum-title}
\begin{center}
\vspace*{.7in}
{\large ALLGEMEINE GRUNDSÄTZE\par}
\bigskip
{\Large DER THEORIE DER GESTALT VON FLÜSSIGKEITEN\par}
\bigskip
{\Large IM GLEICHGEWICHT\par}
\vspace{.6in}
{\small VON\par}
\bigskip
CARL FRIEDRICH GAUSS\par
\bigskip
{\small DER KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN AM 28. SEPTEMBER 1829 VORGELEGT.\par}
\vfill
\rule{.8\textwidth}{.3pt}\par
\medskip
{\small Commentationes societatis regiae scientiarum Gottingensis recentiores. Bd. \textsc{vii}.\par}
Göttingen \textsc{mdcccxxx}.\par
\medskip
\rule{.8\textwidth}{.3pt}\par
\end{center}
\clearpage
%
\SourceLeaf{35}
\fancyhead[L]{\small Allgemeine Grundsätze der Theorie der Gestalt von Flüssigkeiten}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{de-fluidorum-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\pdfbookmark[0]{Allgemeine Grundsätze der Theorie der Gestalt von Flüssigkeiten im Gleichgewicht}{de-fluidorum-body}\hypertarget{de-fluidorum-body}{}\zlabel{de-fluidorum-body}
\par\medskip
\centerline{ALLGEMEINE GRUNDSÄTZE}
\centerline{DER THEORIE DER GESTALT VON FLÜSSIGKEITEN}
\centerline{IM GLEICHGEWICHT.}
\medskip
\expandafter\def\csname HistoricalNoteText4\endcsname{Es steht fest, dass sich die größte Anziehung, die eine gegebene homogene Masse nach jenem Gesetz auf einen gegebenen Punkt ausüben kann, zu der Anziehung, die dieselbe zu einer Kugel geformte Masse auf einen Punkt an ihrer Oberfläche ausübt, wie $3$ zu $\BareRoot[3]{25}$ verhält. Die letztere Anziehung lässt sich leicht mit der Schwerkraft vergleichen.}
\expandafter\def\csname HistoricalNoteText5\endcsname{So sind die meisten Einwände zu beurteilen, die in der Zeitschrift von Pavia (Giornale di fisica etc. T. 9) vorgebracht wurden. Der angesehene \textsc{Petit} hat ihnen in den Annales de chimie et de physique T. 4 treffend geantwortet.}
Der scharfsinnige \textsc{Clairaut} hat als Erster mit Scharfblick und Genauigkeit die Kräfte aufgezählt, die den Anstieg oder das Absinken von Flüssigkeiten in Kapillarröhren bestimmen. Da er das Gesetz dieser Kräfte aber völlig unberührt ließ, konnte diese Aufzählung nichts zur mathematischen Erklärung der Erscheinungen beitragen. Die gewöhnliche Anziehung, die dem Quadrat der Entfernung umgekehrt proportional ist und alle Himmelsbewegungen so erfolgreich erklärt, ist für die Erklärung der Kapillarerscheinungen sowie der Adhäsions- und Kohäsionserscheinungen unbrauchbar. Eine richtig durchgeführte Rechnung zeigt leicht, dass nach diesem Gesetz die Anziehung jedes Körpers, mit dem sich Experimente anstellen lassen, dessen Größe also gegenüber der ganzen Erde als verschwindend gelten kann, an einem beliebigen Punkt gegenüber der Schwerkraft verschwindet, selbst wenn der Punkt den Körper berührt\HistoricalNote{4}. Daraus ist mit Recht zu schließen, dass dieses Anziehungsgesetz bei kleinsten Entfernungen mit der Natur nicht mehr übereinstimmt und eine gewisse Abänderung verlangt. Gleichbedeutend ist, dass die Teilchen der Körper neben jener Anziehungskraft eine weitere Kraft ausüben, die nur bei kleinsten Entfernungen merklich wird. Alle Erscheinungen deuten übereinstimmend darauf hin, dass dieser zweite Anteil der Anziehungskraft (die \textit{Molekular\SourceLeaf{36}anziehung}) selbst bei den kleinsten messbaren Entfernungen unmerklich ist, während er bei unmerklich kleinen Entfernungen den ersten, dem Quadrat der Entfernung umgekehrt proportionalen Anteil weit übertreffen kann.

Der bedeutende \textsc{Laplace} ging von dieser einzigen Annahme über die Natur der Molekularkräfte aus und ließ das Gesetz ihrer Abnahme bei zunehmenden Entfernungen im Übrigen völlig unbestimmt. Als Erster berechnete er genau, wie diese Kräfte die Gestalt der Oberfläche von Flüssigkeiten beeinflussen. Nachdem er eine allgemeine Gleichung für die Gleichgewichtsgestalt aufgestellt hatte, versuchte er daraus sowohl die Kapillarerscheinungen im eigentlichen Sinn als auch viele verwandte Erscheinungen zu erklären. Die erstaunliche Übereinstimmung mit sorgfältigen Experimenten hat diese Untersuchungen durchweg bestätigt. Sie zählen zu den schönsten Fortschritten der Naturwissenschaft, die wir jenem großen Geometer verdanken. Die Einwände einiger Autoren gegen diese Untersuchungen sind größtenteils von geringer oder gar keiner Bedeutung\HistoricalNote{5}.

In den Rechnungen des bedeutenden \textsc{Laplace} finden sich allerdings einige Stellen, die mit einer strengen Beweisführung nicht ganz vereinbar sind. In der früheren Abhandlung \textit{théorie de l’action capillaire} bezeichnet $\varphi f$ die Stärke der Anziehung in der Entfernung $f$. Das Integral $\int\varphi f.\mathrm{d}f$ wird von $f=x$ bis $f=\infty$ erstreckt und $=\Pi x$ gesetzt. Dann wird das Integral $\int\Pi f.f\mathrm{d}f$ von $f=x$ bis $f=\infty$ genommen und $=\Psi x$ gesetzt. Schließlich werden die Werte der Integrale $2\pi\int\Psi f.\mathrm{d}f$, $2\pi\int\Psi f.f\mathrm{d}f$ von $f=0$ bis $f=\infty$ der Reihe nach $=K$ und $=H$ gesetzt, wobei $\pi$ den halben Umfang eines Kreises mit Radius $=1$ bezeichnet. Die Beschaffenheit der Funktion $\varphi f$ bleibt völlig offen, sofern sie für alle merklichen Werte von $f$ unmerklich ist. Aus dieser Annahme \textit{allein} würde aber keineswegs folgen, dass auch $\Pi f,\Psi f$ für merkliche Werte von $f$ notwendig unmerklich werden. Ebenso wenig darf man daraus schließen, dass sich die Integrale $2\pi\int\Psi f.\mathrm{d}f$, $2\pi\int\Psi f.f\mathrm{d}f$, erstreckt von $f=0$ bis zu einem merklichen \textit{endlichen} Wert von $f$, nur unmerklich von $K,H$ unterscheiden, wie es in jener Abhandlung heißt. Denn es ließen sich unendlich viele Formen der Funktion $\varphi f$ denken, die der Grundannahme genügen und für die diese Schlüsse falsch wären. Nimmt man sogar an, dass $\varphi f$ die gesamte Anziehung ausdrückt, so enthält die Funktion tatsächlich auch einen Anteil der Form $\frac{a}{ff}$, von dem die gewöhnliche Anziehung abhängt. Selbst wenn aber dieser Term als unmerklich gelten muss, solange die Ab\SourceLeaf{37}messungen der anziehenden Körper, wie sie in Experimenten vorkommen können, gegenüber der ganzen Erde unmerklich sind, würde bereits die zweite Integration bei einer Erstreckung ins Unendliche einen unendlichen Term in die Funktion $\Psi f$ einführen.

Wenn sich in diesen und ähnlichen Punkten eine leichte Nachlässigkeit anzudeuten scheint, so betrifft sie gewiss eher die Art der Darstellung als die Sache selbst. Aus der zweiten Abhandlung \textit{Supplément à la théorie de l’action capillaire} geht nämlich hervor, dass der bedeutende \textsc{Laplace} unter $\varphi f$ stillschweigend nur den Anteil verstand, der zur gewöhnlichen Anziehung hinzukommt, und nicht die gesamte Anziehung. Die gewöhnliche Anziehung kann, wie leicht einzusehen ist, in unseren Experimenten keine merkliche Veränderung bewirken. Er deutet sogar an, dass er die Funktion $\varphi f$ nach Art der Exponentialfunktion $e^{-if}$ betrachtet, wobei $i$ einen sehr großen Wert oder vielmehr $\frac{1}{i}$ eine sehr kleine Länge bezeichnet. Es ist aber nicht einmal nötig, die Allgemeinheit so stark einzuschränken. Wer auf die Sache und weniger auf die Worte achtet, sieht leicht, dass es genügt, diese Integrationen nur bis zu einer beliebigen merklichen Entfernung statt bis ins Unendliche zu erstrecken, oder, wenn man so will, bis zu einer endlichen Entfernung, die größer ist als die in den Experimenten vorkommenden Abmessungen.

Diese Theorie leidet aber an einem anderen, weit schwerwiegenderen Mangel, den ihre Kritiker, soweit wir wissen, nicht einmal bemerkt haben. Die Theorie besteht aus zwei Teilen. Der eine stellt für die freie Flüssigkeitsoberfläche eine allgemeine Gleichung zwischen den partiellen Differenzialen der Koordinaten auf. Die Gleichung hängt von der molekularen Anziehungskraft ab, die die Flüssigkeitsteilchen gegenseitig aufeinander ausüben. Dieser Teil der Theorie ist so vollständig ausgearbeitet, dass nichts Wesentliches zu wünschen übrig bleibt. Eine solche Gleichung zwischen partiellen Differenzialen, deren Integration, wenn die Analysis sie leisten könnte, willkürliche Funktionen einführen würde, genügt aber nicht, um die Gestalt der Oberfläche \textit{vollständig} zu bestimmen. Dazu muss eine \textit{neue} Bedingung für die Beschaffenheit der Gestalt an den Grenzen hinzukommen und eine solche Bedingung stellt der zweite Teil der Theorie auf. Danach muss der Winkel zwischen der Tangentialebene an die freie Flüssigkeitsoberfläche am Rand des Gefäßes, genauer an der Grenze der merklichen Anziehungskraft der Gefäßwand, und der Tangentialebene an die Gefäßwand an derselben Stelle \textit{konstant} sein. Bestimmt wird dieser Winkel durch die Beziehung zwischen den Stärken der Molekularkräfte des Gefäßes und der Flüssigkeit, sofern die Gestalt des Gefäßes am Rand der freien Flüssigkeitsoberfläche stetig ist. Doch der bedeutende \textsc{Laplace} hat nicht einmal versucht, diesen zentralen Satz der ganzen Theorie durch Rechnung zu beweisen. Die hierzu auf S. 5 der früheren Abhandlung vorge\SourceLeaf{38}brachten Überlegungen liefern nur eine vage Argumentation und setzen bereits voraus, was zu beweisen war. Die auf S. 44 und den folgenden Seiten angestellten Rechnungen bleiben ohne Ergebnis. In der zweiten Abhandlung wird zwar der Anstieg der Flüssigkeit in Kapillarröhren nach einer anderen Methode behandelt. Vergleicht man ihr Ergebnis mit dem der früheren Methode, so erhält man eine Formel für jenen Winkel zwischen den Tangentialebenen, und zwar eine richtige. Es ist aber zu beachten, dass hier streng genommen die Konstanz des Winkels bereits \textit{vorausgesetzt} wird. Außerdem ist die an sich wenig befriedigende Methode auf den sehr speziellen Fall eines prismatischen Gefäßes mit senkrechten Wänden beschränkt. Angesichts dessen muss man einräumen, dass die vom bedeutenden \textsc{Laplace} aufgestellte Theorie in wesentlichen Punkten noch Mängel aufweist und unvollständig ist.

Wir werden daher die Theorie der Gleichgewichtsgestalt von Flüssigkeiten unter der Wirkung der Schwerkraft sowie der Molekularkräfte der Flüssigkeit selbst und des Gefäßes von Grund auf neu entwickeln. Dabei werden wir einer ganz anderen, aus den ersten Prinzipien der Dynamik gewonnenen Methode folgen und von Anfang an die größtmögliche Allgemeinheit wählen. Diese Untersuchung wird zu einem bemerkenswerten neuen Satz führen, der die vollständige Theorie in einer einzigen, überaus einfachen Formel zusammenfasst. Aus ihm ergeben sich beide Teile der Theorie des bedeutenden \textsc{Laplace} von selbst.
\par\medskip\centerline{\rule{.3\textwidth}{.3pt}}

%
\SourceLeaf{39}\Article{1}
Zur Aufstellung der Gleichgewichtsgleichung eines Systems aus beliebig vielen materiellen Punkten, deren Bewegungen beliebigen Bedingungen unterliegen, eignet sich am besten das Prinzip der virtuellen Bewegungen. Wir formulieren es wie folgt.

Das System bestehe aus materiellen Punkten $m,m',m''$ usw., in denen wir uns die mit denselben Buchstaben bezeichneten Massen konzentriert denken. Es sei $P$ eine der beschleunigenden Kräfte, die auf den Punkt $m$ wirken. Wir denken uns, dass das System eine beliebige unendlich kleine, mit seinen Bedingungen vereinbare Bewegung ausführt, also eine virtuelle Bewegung. Dabei sei $\mathrm{d}p$ die Bewegung des Punkts $m$ in der Projektion auf die Richtung der Kraft $P$, also die Bewegung multipliziert mit dem Kosinus des Winkels, den sie mit der Richtung der Kraft $P$ bildet. Schließlich sei $\Sigma P\mathrm{d}p$ die Summe aller derartigen Produkte für alle auf den Punkt $m$ wirkenden Kräfte. Ebenso bezeichne $P'$ allgemein die auf den Punkt $m'$ wirkenden Kräfte und $\mathrm{d}p'$ die auf deren jeweilige Richtung projizierten Bewegungen des Punkts $m'$, und entsprechend für die übrigen Punkte. Mit diesen Bezeichnungen besteht die Gleichgewichtsbedingung des Systems darin, dass die Summe
\[
m\Sigma P\mathrm{d}p+m'\Sigma P'\mathrm{d}p'+m''\Sigma P''\mathrm{d}p''+\ \text{etc.}
\]
für jede virtuelle Bewegung $=0$ wird, wie das Prinzip der virtuellen Bewegungen gewöhnlich formuliert wird. Genauer gesagt kann diese Summe für keine virtuelle Bewegung einen positiven Wert annehmen.

\Article{2}
Die hier zu betrachtenden Kräfte lassen sich in drei Klassen einteilen.

I. Die Schwerkraft. Man darf annehmen, dass ihre Stärke für alle Punkte dieselbe ist und ihre Richtungen parallel sind. Ihre Stärke bezeichnen wir mit $g$.

\SourceLeaf{40}II. Die Anziehungskräfte, welche die Punkte $m,m',m''$ usw. aufeinander ausüben. Es wird angenommen, dass die Stärke der Anziehung proportional zu einer Funktion der Entfernung ist, oder, anders ausgedrückt, dass sie gleich dem Produkt dieser mit dem Zeichen $f$ bezeichneten Funktion und der im anziehenden Punkt konzentrierten Masse ist.

III. Die Kräfte, durch welche die Punkte $m,m',m''$ usw. von beliebig vielen festen Punkten angezogen werden. Für diese Kräfte verwenden wir entsprechend das der Entfernung vorangestellte Zeichen $F$ und bezeichnen mit $M,M',M''$ usw. sowohl die festen Punkte als auch die Massen, die wir uns in ihnen konzentriert denken.

Bezeichnen wir nun den Abstand der beiden Punkte $m,m'$ mit $(m,m')$ und ebenso mit $(m,M)$ den Abstand der Punkte $m,M$ usw., ferner mit $z,z',z''$ usw. die Höhen der Punkte $m,m',m''$ usw. über einer beliebigen horizontalen Ebene $H$, so erhalten wir für den Ausdruck $\Sigma P\mathrm{d}p$ die folgenden Bestandteile:
\par\begingroup\small
\[
\begin{aligned}
&-g\mathrm{d}z\\
&-m'f(m,m')\mathrm{d}(m,m')-m''f(m,m'')\mathrm{d}(m,m'')-m'''f(m,m''')\mathrm{d}(m,m''')-\ \text{etc.}\\
&-MF(m,M)\mathrm{d}(m,M)-M'F(m,M')\mathrm{d}(m,M')-M''F(m,M'')\mathrm{d}(m,M'')-\ \text{etc.}
\end{aligned}
\]
\endgroup
wobei die Differenziale $\mathrm{d}(m,m'),\mathrm{d}(m,m'')$ usw. partiell sind, da sie sich nur auf die virtuelle Bewegung des Punkts $m$ beziehen.

Anstelle der Funktion $f$ wollen wir nun diejenige Funktion einführen, aus der sie durch Differenziation entsteht. Wir setzen also $-fx.\mathrm{d}x=\mathrm{d}\varphi x$ oder $\int fx.\mathrm{d}x=-\varphi x$. Die Integrationskonstante lässt sich nach Belieben wählen. Wenn man will und wenn es die Sache zulässt, kann man sie so bestimmen, dass $\varphi\infty=0$ gilt. In diesem Fall stellt $\varphi t$ das Integral $\int fx.\mathrm{d}x$ von $x=t$ bis $x=\infty$ dar. Ganz entsprechend wird anstelle der Funktion $F$ eine andere Funktion $\Phi$ eingeführt, für die $-Fx.\mathrm{d}x=\mathrm{d}\Phi x$ gilt. Damit wird der Ausdruck $\Sigma P\mathrm{d}p$ zu $=$
\[
\begin{aligned}
&-g\mathrm{d}z\\
&+m'\mathrm{d}\varphi(m,m')+m''\mathrm{d}\varphi(m,m'')+m'''\mathrm{d}\varphi(m,m''')+\ \text{etc.}\\
&+M\mathrm{d}\Phi(m,M)+M'\mathrm{d}\Phi(m,M')+M''\mathrm{d}\Phi(m,M'')+\ \text{etc.}
\end{aligned}
\]
Dabei ist zu beachten, dass die Differenziale in der zweiten Zeile partiell sind und sich nur auf die Bewegung des Punkts $m$ beziehen.

Offenbar hat aber jedes dieser partiellen Differenziale seine Ergänzung in einem anderen Ausdruck. So enthalten sowohl der Ausdruck $m\Sigma P\mathrm{d}p$ als auch der Ausdruck $m'\Sigma P'\mathrm{d}p'$ das partielle Differenzial $mm'\mathrm{d}\varphi(m,m')$. Im ersten bezieht es sich nur auf die Bewegung von $m$, im zweiten nur auf die von $m'$. Daraus geht hervor, dass die in Artikel 1 angegebene Sum\SourceLeaf{41}me tatsächlich ein vollständiges Differenzial ist, und zwar $=\mathrm{d}\Omega$, wenn wir setzen $\Omega=$
\[
\begin{aligned}
&-gmz-gm'z'-gm''z''-\ \text{etc.}\\
&+mm'\varphi(m,m')+mm''\varphi(m,m'')+mm'''\varphi(m,m''')+\ \text{etc.}\\
&\phantom{+mm'\varphi(m,m')}+m'm''\varphi(m',m'')+m'm'''\varphi(m',m''')+\ \text{etc.}\\
&\phantom{+mm'\varphi(m,m')+mm''\varphi(m,m'')}+m''m'''\varphi(m'',m''')+\ \text{etc.}\\
&\phantom{+mm'\varphi(m,m')+mm''\varphi(m,m'')+mm'''\varphi(m,m''')}+\ \text{etc.}\\
&+mM\Phi(m,M)+mM'\Phi(m,M')+mM''\Phi(m,M'')+\ \text{etc.}\\
&+m'M\Phi(m',M)+m'M'\Phi(m',M')+m'M''\Phi(m',M'')+\ \text{etc.}\\
&+m''M\Phi(m'',M)+m''M'\Phi(m'',M')+m''M''\Phi(m'',M'')+\ \text{etc.}\\
&+\ \text{etc.}
\end{aligned}
\]
Die Gleichgewichtsbedingung besteht also darin, dass der Wert der Funktion $\Omega$ durch keine virtuelle Bewegung einen positiven Zuwachs erhalten kann, oder, was dasselbe ist, \textit{dass $\Omega$ ein Maximum ist}.

Die Funktion $\Omega$ lässt sich auch folgendermaßen darstellen:
\[
\begin{aligned}
\Omega=\Sigma m\{&-gz+\tfrac12m'\varphi(m,m')+\tfrac12m''\varphi(m,m'')+\tfrac12m'''\varphi(m,m''')+\ \text{etc.}\\
&+M\varphi(m,M)+M'\Phi(m,M')+M''\Phi(m,M'')+\ \text{etc.}\}
\end{aligned}
\]
Das Zeichen $\Sigma$ steht für die Summe aus dem daneben geschriebenen Ausdruck und allen Ausdrücken, die daraus hervorgehen, wenn $m$ nacheinander mit $m',m'',m'''$ usw. vertauscht wird.

%
\Article{3}
Nehmen wir anstelle der diskreten Punkte $M,M',M''$ usw. einen kontinuierlichen Körper an, der einen Raumbereich $S$ mit gleichmäßiger Dichte $=C$ ausfüllt, so geht die Summe
\[
M\Phi(m,M)+M'\Phi(m,M')+M''\Phi(m,M'')+\ \text{etc.}
\]
in das Integral $C\int\mathrm{d}S.\Phi(m,\mathrm{d}S)$ über, das sich über den ganzen Raumbereich $S$ erstreckt. Entsprechend bezeichnen wir mit $(m,\mathrm{d}S)$ den Abstand des Punkts $m$ von einem beliebigen Element des Raumbereichs $S$, das mit $\mathrm{d}S$ bezeichnet wird.

Betrachten wir darüber hinaus anstelle der diskreten Punkte $m,m',m''$ usw. einen kontinuierlichen Körper, der einen Raumbereich $s$ mit gleichmäßiger Dichte $=c$ ausfüllt, so erfordert die Berechnung von $\Omega$ eine doppelte Integration. Sie ist so auszuführen, dass zunächst für einen unbestimmten Punkt $\mu$ der Wert des Ausdrucks
\SourceLeaf{42}
\[
-gz+\tfrac12c\int\mathrm{d}s.\varphi(\mu,\mathrm{d}s)+C\int\mathrm{d}S.\Phi(\mu,\mathrm{d}S)
\]
ermittelt wird. Dabei ist $z$ die Höhe des Punkts $\mu$ über der Ebene $H$. Das erste Integral ist über den ganzen Raumbereich $s$, das zweite über den ganzen Raumbereich $S$ zu erstrecken. Dieser Wert hängt allein von der Lage des Punkts $\mu$ ab. Bezeichnet man ihn mit $[\mu]$, so ergibt sich
\[
\Omega=c\int\mathrm{d}s.[\mathrm{d}s]
\]
wobei sich die Integration über den ganzen Raumbereich $s$ erstreckt.

Kürzer lässt sich das so ausdrücken:
\[
\Omega=-gc\int z\mathrm{d}s+\tfrac12cc\int\int\mathrm{d}s.\mathrm{d}s'.\varphi(\mathrm{d}s,\mathrm{d}s')+cC\int\int\mathrm{d}s.\mathrm{d}S.\Phi(\mathrm{d}s,\mathrm{d}S)
\]
Dabei bezeichnen $s,s'$ eigentlich ein und denselben vom beweglichen Körper ausgefüllten Raumbereich, der jedoch für die doppelte Integration zweimal in seine Elemente zerlegt werden muss.

\Article{4}
Das Kennzeichen fluider Körper ist die vollkommene Beweglichkeit selbst ihrer kleinsten Teile, sodass sie jede Gestalt annehmen können und selbst der geringsten Kraft nachgeben, die ihre Gestalt zu verändern sucht. Bei nicht ausdehnbaren Fluiden, also Flüssigkeiten, denen unsere Untersuchung gewidmet ist, muss das Volumen jedes Teilchens bei allen Gestaltänderungen konstant bleiben. Betrachten wir daher einen fluiden Körper, dessen Bewegung durch einen unbeweglichen festen Körper, ein Gefäß, begrenzt wird. Auf seine Teilchen wirken unserer Annahme nach außer der Schwerkraft sowohl die gegenseitige Anziehung der Teilchen als auch die Anziehung der Gefäßteile. Der Gleichgewichtszustand erfordert, dass der Wert von $\Omega$ ein Maximum ist, das heißt, dass keine unendlich kleine Umlagerung der Flüssigkeitsteile $\Omega$ einen positiven Zuwachs geben kann. Der Wert von $\Omega$ kann sich offenbar nur ändern, soweit sich die Gestalt des von der ganzen Flüssigkeit ausgefüllten Raumbereichs ändert. Eine Bewegung allein im Inneren der Flüssigkeit kann ihn nicht ändern. Gleichgewicht liegt demnach vor, wenn $\Omega$ bei keiner unendlich kleinen, mit der Gestalt des Gefäßes vereinbaren Änderung jener Gestalt bei konstant bleibendem Volumen zunehmen kann. Daraus folgt unmittelbar, dass jene auf die Flüssigkeit wirkenden Kräfte keine innere Bewegung der Flüssigkeit hervorrufen können und sich gegenseitig im Gleichgewicht halten, wenn die Gestalt sich überhaupt nicht ändern kann, weil das Gefäß die Flüssigkeit von allen Seiten umschließt und berührt.

\Article{5}
Wir gehen zur genaueren Untersuchung des Ausdrucks $\Omega$ über, der als Grundlage der Theorie des Gleichgewichts von Flüssigkeiten anzusehen ist. Beginnen wir \SourceLeaf{43}mit dem ersten Term, so ist unmittelbar klar, dass $\int z\mathrm{d}s$ das Produkt aus dem Volumen des Raumbereichs $s$ und der Höhe seines Schwerpunkts über der Ebene $H$ darstellt. Die Produkte derselben Höhe mit der Masse beziehungsweise mit dem Gewicht der Flüssigkeit sind demnach $c\int z\mathrm{d}s$ und $gc\int z\mathrm{d}s$. Wären also die Teile der Flüssigkeit außer der Schwerkraft keiner weiteren Kraft ausgesetzt, so müsste die Höhe des Schwerpunkts im Gleichgewicht so klein wie möglich sein. Daraus lässt sich leicht schließen, dass der freie Teil der Oberfläche oder ihre freien Teile in ein und derselben horizontalen Ebene liegen müssen, welche die Flüssigkeit von oben begrenzt.

\Article{6}
Die Entwicklung des zweiten und dritten Terms betrifft zwei Sonderfälle einer allgemeinen Aufgabe. Sind zwei beliebige Raumbereiche gegeben, so ist jedes Element des ersten mit jedem Element des zweiten zu paaren, und die Produkte aus je drei Faktoren sind zu summieren. Die Faktoren sind das Volumen des Elements aus dem ersten Raumbereich, das Volumen des Elements aus dem zweiten und eine gegebene Funktion ihres gegenseitigen Abstands. Der zweite Term betrifft den Fall, in dem beide Raumbereiche identisch sind, der dritte den Fall, in dem der eine ganz außerhalb des anderen liegt. Die vollständige Aufgabe umfasst zwei weitere Fälle, in denen der eine Raumbereich ein Teil des anderen ist oder beide einen Teil gemeinsam haben. Die ersten beiden Fälle könnten zwar für unser Vorhaben genügen und die beiden übrigen ließen sich leicht auf sie zurückführen. Dennoch lohnt es sich, die schon für sich genommen bemerkenswerte Aufgabe in voller Allgemeinheit zu behandeln. Bei dieser allgemeinen Untersuchung bezeichnen wir die Raumbereiche mit $s,S$ und die Funktion des Abstands mit dem Zeichen $\varphi$. Bei der Anwendung auf den zweiten Term ist anstelle von $S$ der Raumbereich $s$ selbst und bei der Anwendung auf den dritten Term anstelle der Funktion $\varphi$ die Funktion $\Phi$ selbst einzusetzen. Es geht also um das Integral
\[
\int\int\mathrm{d}s.\mathrm{d}S.\varphi(\mathrm{d}s,\mathrm{d}S)
\]
das wie eine doppelte Integration aussieht. Tatsächlich hängen die Elemente jedes der beiden Raumbereiche von drei Variablen ab, sodass es eine sechsfache Integration umfasst, die wir nun auf eine vierfache zurückführen werden.

%
\Article{7}
Wir beginnen mit der Auswertung des Integrals $\int\mathrm{d}s.\varphi(\mu,\mathrm{d}s)$ über alle Teile des Raumbereichs $s$. Dabei bezeichnet $\mu$ einen bestimmten Punkt außerhalb oder innerhalb des Raumbereichs $s$. Man denke sich eine Kugeloberfläche vom Radius $=1$ um den Mittelpunkt $\mu$ be\SourceLeaf{44}schrieben und in unendlich kleine Elemente zerlegt. Es sei $\mathrm{d}\Pi$ ein solches Element, und eine Gerade von $\mu$ zu einem Punkt dieses Elements schneide die Oberfläche des Raumbereichs $s$ der Reihe nach in den Punkten $p',p'',p'''$ usw. Ihre Anzahl ist gerade oder ungerade, je nachdem, ob $\mu$ außerhalb oder innerhalb des Raumbereichs $s$ liegt. Die Abstände $\mu p',\mu p'',\mu p'''$ usw. bezeichnen wir mit $r',r'',r'''$ usw. Ziehen wir ferner von $\mu$ zu jedem Punkt des Randes des Elements $\mathrm{d}\Pi$ eine Gerade, so entsteht ein pyramidenförmiger Raumbereich. Die Geraden schneiden aus der Oberfläche des Raumbereichs $s$ bei den Punkten $p',p'',p'''$ usw. Elemente heraus, die wir der Reihe nach mit $\mathrm{d}t',\mathrm{d}t'',\mathrm{d}t'''$ usw. bezeichnen. Schließlich sei $q'$ der Winkel zwischen der Geraden $p'\mu$ und der nach außen gerichteten Normalen auf dem Element $\mathrm{d}t'$. Ebenso seien $q'',q'''$ usw. die Neigungen der entsprechenden Normalen bei den Punkten $p'',p'''$ usw. gegen die nach $\mu$ gezogene Gerade. Damit gilt offenbar
\[
\mathrm{d}\Pi=\pm\frac{\mathrm{d}t'.\cos q'}{r'r'}=\mp\frac{\mathrm{d}t''.\cos q''}{r''r''}=\pm\frac{\mathrm{d}t'''.\cos q'''}{r'''r'''}\ \text{etc.}
\]
wobei die oberen oder unteren Vorzeichen gelten, je nachdem, ob $\mu$ außerhalb oder innerhalb des Raumbereichs $s$ liegt.

Ferner ist klar, dass das Integral $\int\mathrm{d}s.\varphi(\mu,\mathrm{d}s)$ über die in jenem pyramidenförmigen Raumbereich enthaltenen Teile des Raumbereichs $s$ durch das Integral $\mathrm{d}\Pi.\int rr\varphi r.\mathrm{d}r$ gegeben ist. Es wird von $r=r'$ bis $r=r''$, dann von $r=r'''$ bis $r=r''''$ usw. genommen, wenn $\mu$ außerhalb des Raumbereichs $s$ liegt, oder von $r=0$ bis $r=r'$, dann von $r=r''$ bis $r=r'''$ usw., wenn $\mu$ innerhalb des Raumbereichs $s$ liegt. Setzen wir also für das unbestimmte Integral
\[
\int rr\varphi r.\mathrm{d}r=-\psi r
\]
mit beliebig gewählter Integrationskonstante, so ergibt sich für das Integral $\int\mathrm{d}s.\varphi(\mu,\mathrm{d}s)$, soweit es über die innerhalb jenes pyramidenförmigen Raumbereichs liegenden Teile des Raumbereichs $s$ erstreckt wird,
\[
\begin{aligned}
&=\mathrm{d}\Pi.(\psi r'-\psi r''+\psi r'''-\ \text{etc.})\\
&=\frac{\mathrm{d}t'.\cos q'.\psi r'}{r'r'}+\frac{\mathrm{d}t''.\cos q''.\psi r''}{r''r''}+\frac{\mathrm{d}t'''.\cos q'''.\psi r'''}{r'''r'''}+\ \text{etc.}
\end{aligned}
\]
wenn $\mu$ außerhalb des Raumbereichs $s$ liegt, dagegen
\[
\begin{aligned}
&=\mathrm{d}\Pi.(\psi0-\psi r'+\psi r''-\psi r'''+\ \text{etc.})\\
&=\mathrm{d}\Pi.\psi0+\frac{\mathrm{d}t'.\cos q'.\psi r'}{r'r'}+\frac{\mathrm{d}t''.\cos q''.\psi r''}{r''r''}+\frac{\mathrm{d}t'''.\cos q'''.\psi r'''}{r'''r'''}+\ \text{etc.}
\end{aligned}
\]
wenn $\mu$ innerhalb des Raumbereichs $s$ liegt.

Wird nun über alle Teile der Kugeloberfläche summiert, so ergibt sich für das vollständige Integral $\int\mathrm{d}s.\varphi(\mu,\mathrm{d}s)$
\SourceLeaf{45}
\[
\begin{aligned}
\text{im ersten Fall}\qquad&=\int\frac{\mathrm{d}t.\cos q.\psi r}{rr}\\
\text{im zweiten Fall}\qquad&=4\pi\psi0+\int\frac{\mathrm{d}t.\cos q.\psi r}{rr}
\end{aligned}
\]
wobei $\mathrm{d}t$ allgemein die Elemente der Oberfläche des Raumbereichs $s$ bezeichnet. Für diese Elemente bezeichnen $q,r$ dieselben Größen wie zuvor die mit Strichen versehenen Buchstaben für bestimmte Elemente. Schließlich bezeichnet $\pi$ den halben Umfang eines Kreises vom Radius $=1$.

Man sieht ferner leicht, dass für einen Punkt $\mu$, der weder außerhalb noch innerhalb des Raumbereichs $s$, sondern auf seiner Oberfläche liegt, die zweite Formel gilt, wenn der Faktor $4\pi$ durch $2\pi$ ersetzt wird und die Oberfläche bei $\mu$ weder eine Spitze noch eine Kante aufweist. Für unseren Zweck brauchen wir diesen Fall aber nicht zu betrachten.

\Article{8}
Nach der Untersuchung des vorigen Artikels führt die Auswertung des Integrals $\int\int\mathrm{d}s.\mathrm{d}S.\varphi(\mathrm{d}s,\mathrm{d}S)$ auf
\[
4\pi\sigma\psi0+\int\int\mathrm{d}t.\mathrm{d}S.\frac{\cos q.\psi(\mathrm{d}t,\mathrm{d}S)}{(\mathrm{d}t,\mathrm{d}S)^2}
\]
wenn wir mit $\sigma$ das Volumen des Raumbereichs bezeichnen, den beide Raumbereiche $s,S$ gemeinsam haben. Der erste Teil $4\pi\sigma\psi0$ fällt damit weg, wenn die Raumbereiche $s,S$ einander ausschließen. Es bleibt ein neues Integral übrig, das weiterhin doppelt erscheint, tatsächlich aber fünffach ist. Um es auf ein vierfaches Integral zurückzuführen, betrachten wir das Integral
\[
\int\mathrm{d}S.\frac{\cos q.\psi(\mu,\mathrm{d}S)}{(\mu,\mathrm{d}S)^2}
\]
über alle Elemente des Raumbereichs $S$. Wieder bezeichnet $\mu$ einen bestimmten Punkt und $q$ den Winkel zwischen zwei von diesem Punkt ausgehenden Geraden, von denen die eine zum Element $\mathrm{d}S$ hin verläuft und die andere fest ist. Wir werden nun auf zwei ganz verschiedene Arten zeigen, wie sich dieses scheinbar einfache, tatsächlich dreifache Integral auf ein wirklich doppeltes Integral zurückführen lässt.

Die durch den Punkt $\mu$ gehende, auf jener festen Geraden senkrechte Ebene bezeichnen wir mit $\Pi$. Man denke sich den Teil dieser Ebene, den die Projektion des Raumbereichs $S$ erreicht, in unendlich kleine Elemente $\mathrm{d}\Pi$ zerlegt. Durch einen Punkt eines solchen Elements $\mathrm{d}\Pi$ ziehe man eine Gerade senkrecht zur Ebene $\Pi$. Sie schneide die Oberfläche des Raumbereichs $S$ beim Fortschreiten in der zur festen Geraden parallelen Richtung der Reihe nach in den Punkten $P',P'',P'''$ usw. Deren Abstände vom Punkt $\mu$ seien der Reihe nach $R',R'',R'''$ usw. Entsprechende Geraden durch alle Punkte des Randes des Ele\SourceLeaf{46}ments $\mathrm{d}\Pi$, rechtwinklig zur Ebene gezogen, bilden einen prismenförmigen Raumbereich. Bei den Punkten $P',P'',P'''$ usw. schneiden sie aus der Oberfläche des Raumbereichs $S$ Elemente heraus, die wir mit $\mathrm{d}T',\mathrm{d}T'',\mathrm{d}T'''$ usw. bezeichnen. Schließlich sei $\chi'$ der Winkel zwischen zwei vom Punkt $P'$ ausgehenden Geraden, von denen die eine die nach außen gerichtete Normale auf dem Element $\mathrm{d}T'$ und die andere zur festen Geraden parallel ist. Die entsprechenden Winkel bei den Punkten $P'',P'''$ usw. seien $\chi'',\chi'''$ usw. Damit gilt offenbar
\[
\mathrm{d}\Pi=-\mathrm{d}T'.\cos\chi'=+\mathrm{d}T''.\cos\chi''=-\mathrm{d}T'''.\cos\chi'''\ \text{etc.}
\]
Man zerlege den prismenförmigen Raumbereich in unendlich kleine Elemente $\mathrm{d}\Pi.\mathrm{d}z$. Dabei bezeichnet $z$ den Abstand eines beliebigen Punkts von der Ebene $\Pi$, positiv auf der Seite gerechnet, nach der die feste Gerade weist. Bezeichnen wir den Abstand desselben Punkts vom Punkt $\mu$ mit $r$, so gilt $z=r\cos q$ und, da $rr-zz$ konstant ist, auch $z\mathrm{d}z=r\mathrm{d}r$ oder $\mathrm{d}\Pi.\mathrm{d}z.\cos q=\mathrm{d}\Pi.\mathrm{d}r$. Daraus folgt, dass unser Integral $\int\mathrm{d}S.\frac{\cos q.\psi(\mu,\mathrm{d}S)}{(\mu,\mathrm{d}S)^2}$ über die im prismenförmigen Raumbereich enthaltenen Teile des Raumbereichs $S$ durch das Integral $\mathrm{d}\Pi.\int\frac{\mathrm{d}r.\psi r}{rr}$ gegeben ist, wenn es von $r=R'$ bis $r=R''$, dann von $r=R'''$ bis $r=R''''$ usw. erstreckt wird. Setzen wir also für das unbestimmte Integral
\[
\int\frac{\mathrm{d}r.\psi r}{rr}=-\vartheta r
\]
mit beliebig gewählter Integrationskonstante, so ergibt sich für unser Integral über die innerhalb des prismenförmigen Raumbereichs liegenden Teile des Raumbereichs $S$
\[
\begin{aligned}
&=\mathrm{d}\Pi.(\vartheta R'-\vartheta R''+\vartheta R'''-\ \text{etc.})\\
&=-\mathrm{d}T'.\cos\chi'.\vartheta R'-\mathrm{d}T''.\cos\chi''.\vartheta R''-\mathrm{d}T'''.\cos\chi'''.\vartheta R'''-\ \text{etc.}
\end{aligned}
\]
Fassen wir diese Summen über die zu sämtlichen Elementen $\mathrm{d}\Pi$ gehörenden Prismen zusammen, so sind offenbar alle Elemente der Oberfläche des Raumbereichs $S$ erfasst, und wir erhalten das vollständige Integral
\[
\int\mathrm{d}S.\frac{\cos q.\psi(\mu,\mathrm{d}S)}{(\mu,\mathrm{d}S)^2}=-\int\mathrm{d}T.\cos\chi.\vartheta R
\]
wobei $\mathrm{d}T$ ein beliebiges Element der Oberfläche des Raumbereichs $S$, $R$ seinen Abstand vom Punkt $\mu$ und $\chi$ den Winkel zwischen der nach außen gerichteten Normalen auf dem Element $\mathrm{d}T$ und einer zur festen Geraden parallelen Geraden bezeichnet.

Auf diese Weise ist das Integral $\int\int\mathrm{d}s.\mathrm{d}S.\varphi(\mathrm{d}s,\mathrm{d}S)$ auf die Form
\[
4\pi\sigma\psi0-\int\int\mathrm{d}t.\mathrm{d}T.\cos\chi.\vartheta(\mathrm{d}t,\mathrm{d}T)
\]
zurückgeführt. \SourceLeaf{47}Dabei bezeichnet $\chi$ offenbar die Neigung der Elemente $\mathrm{d}t,\mathrm{d}T$ gegeneinander, gemessen an der Neigung ihrer bezüglich der Raumbereiche $s,S$ jeweils nach außen gerichteten Normalen gegeneinander. Die Integrationen sind über die vollständigen Oberflächen beider Raumbereiche zu erstrecken.

%
\Article{9}
Wie das vorige Verfahren auf der Zerlegung des Raumbereichs $S$ in prismenförmige Elemente beruht, so geht das zweite von der Zerlegung desselben Raumbereichs in pyramidenförmige Elemente aus. Man denke sich eine Kugeloberfläche vom Radius $=1$ um den Mittelpunkt $\mu$ beschrieben und in unendlich kleine Elemente zerlegt. Zu einem Punkt eines solchen Elements $\mathrm{d}\Pi$ ziehe man eine Gerade vom Punkt $\mu$ aus. Sie schneide die Oberfläche des Raumbereichs $S$ der Reihe nach in den Punkten $P',P'',P'''$ usw. Die Abstände dieser Punkte von $\mu$ seien mit $R',R'',R'''$ usw. bezeichnet. Die von $\mu$ zu allen Punkten des Randes des Elements $\mathrm{d}\Pi$ gezogenen Geraden bilden einen pyramidenförmigen Raumbereich und schneiden bei den Punkten $P',P'',P'''$ usw. Elemente aus der Oberfläche des Raumbereichs $S$ heraus, die wir mit $\mathrm{d}T',\mathrm{d}T'',\mathrm{d}T'''$ usw. bezeichnen. Schließlich sei $Q'$ der Winkel zwischen der Geraden $P'\mu$ und der nach außen gerichteten Normalen auf dem Element $\mathrm{d}T'$. Ebenso seien $Q'',Q'''$ usw. die Neigungen der entsprechenden Normalen bei den Punkten $P'',P'''$ usw. gegen die nach $\mu$ gezogene Gerade. Dann gilt
\[
\mathrm{d}\Pi=\pm\frac{\mathrm{d}T'.\cos Q'}{R'R'}=\mp\frac{\mathrm{d}T''.\cos Q''}{R''R''}=\pm\frac{\mathrm{d}T'''.\cos Q'''}{R'''R'''}\ \text{etc.}
\]
wobei die oberen oder unteren Vorzeichen gelten, je nachdem, ob $\mu$ außerhalb oder innerhalb des Raumbereichs $S$ liegt. Der Fall, dass $\mu$ auf der Oberfläche des Raumbereichs $S$ selbst liegt, ist zum ersten oder zum zweiten Fall zu rechnen, je nachdem, ob die Gerade $\mu P'$ außerhalb oder innerhalb des Raumbereichs $S$ verläuft.

Ferner ist klar, dass für alle Teile des Raumbereichs $S$ innerhalb jenes pyramidenförmigen Raumbereichs der Winkel $q$ konstant ist. Ähnlich wie in Artikel 7 folgern wir daher, dass, wenn für das unbestimmte Integral
\[
\int\psi r.\mathrm{d}r=-\theta r
\]
mit beliebig gewählter Integrationskonstante gesetzt wird, das Integral
\[
\int\frac{\mathrm{d}S.\cos q.\psi(\mu,\mathrm{d}S)}{(\mu,\mathrm{d}S)^2}
\]
über alle Teile des Raumbereichs $S$ innerhalb jenes pyramidenförmigen Raumbereichs im ersten Fall
\SourceLeaf{48}
\[
=\cos q.\left(\frac{\mathrm{d}T'.\cos Q'.\theta R'}{R'R'}+\frac{\mathrm{d}T''.\cos Q''.\theta R''}{R''R''}+\frac{\mathrm{d}T'''.\cos Q'''.\theta R'''}{R'''R'''}+\ \text{etc.}\right)
\]
wird, während im zweiten Fall zu derselben Formel noch der Term $\mathrm{d}\Pi.\cos q.\theta0$ hinzukommt.

Summieren wir nun über alle Elemente der Kugeloberfläche, so ergibt sich für das vollständige Integral
\[
\int\frac{\mathrm{d}S.\cos q.\psi(\mu,\mathrm{d}S)}{(\mu,\mathrm{d}S)^2}
\]

I. im Fall, dass der Punkt $\mu$ außerhalb des Raumbereichs $S$ liegt,
\[
=\int\frac{\mathrm{d}T.\cos q.\cos Q.\theta R}{RR}
\]
wobei $\mathrm{d}T$ allgemein die Elemente der Oberfläche des Raumbereichs $S$ bezeichnet und $Q,R$ für diese Elemente dieselben Größen bezeichnen wie zuvor die mit Strichen versehenen Buchstaben für bestimmte Elemente. Schließlich bezeichnet $q$ die Neigung der vom Punkt $\mu$ zum Element $\mathrm{d}T$ gezogenen Geraden gegen unsere feste Gerade.

II. Im Fall, dass der Punkt $\mu$ innerhalb des Raumbereichs $S$ liegt, ist der Term
\[
\theta0.\int\mathrm{d}\Pi.\cos q
\]
hinzuzufügen. Dabei ist $q$ die Neigung der von $\mu$ zu $\mathrm{d}\Pi$ gezogenen Geraden gegen die feste Gerade, und die Integration ist über die gesamte Kugeloberfläche zu erstrecken. Man sieht jedoch leicht, dass dieses Integral über die Halbkugel, für die $q$ spitz ist, den Wert $=+\pi$ und über die andere Halbkugel den Wert $=-\pi$ hat. Daher verschwindet das vollständige Integral, und für diesen zweiten Fall gilt genau dieselbe Formel, die wir für den ersten angegeben haben. Anders verhält es sich im dritten Fall.

III. Wenn der Punkt $\mu$ auf der Oberfläche des Raumbereichs $S$ selbst liegt. Auch hier ist der Term
\[
\theta0.\int\mathrm{d}\Pi.\cos q
\]
hinzuzufügen, doch wird nur über diejenigen Teile der Kugeloberfläche integriert, für die das Anfangsstück der von $\mu$ zu $\mathrm{d}\Pi$ gezogenen Geraden innerhalb des Raumbereichs $S$ liegt. Sofern die Oberfläche des Raumbereichs $S$ am Punkt $\mu$ weder eine Spitze noch eine Kante aufweist, sind dies die Teile, für die diese Gerade mit der nach außen gerichteten Normalen auf der Oberfläche des Raumbereichs $S$ am Punkt $\mu$ einen stumpfen Winkel bildet. Es bleibt also, das in diesem Sinn verstandene Integral zu bestimmen.

\SourceLeaf{49}Diese Normale und die feste Gerade mögen die Kugeloberfläche jeweils in den Punkten $G,H$ schneiden. Es sei der Bogen $GH=k$ und der Bogen zwischen $G$ und einem beliebigen Punkt der Kugeloberfläche $=v$. Schließlich sei $w$ der sphärische Winkel zwischen den Bögen $k,v$. Damit gilt $\cos q=\cos k.\cos v+\sin k.\sin v.\cos w$, und für $\mathrm{d}\Pi$ ist das Element $\sin v.\mathrm{d}v.\mathrm{d}w$ einzusetzen. Das Integral $\int\mathrm{d}\Pi.\cos q$
\[
=\int\int(\cos k.\cos v+\sin k.\sin v.\cos w)\sin v.\mathrm{d}v.\mathrm{d}w
\]
ist von $w=0$ bis $w=360^0$ und von $v=90^0$ bis $v=180^0$ zu erstrecken. So liefert die erste Integration
\[
\int2\pi\cos k.\cos v.\sin v.\mathrm{d}v
\]
und die zweite dann $-\pi\cos k$.

Für unseren Zweck kommt dieser dritte Fall nur insofern in Betracht, als die Oberflächen der Raumbereiche $s,S$ einen gewissen endlichen Teil gemeinsam haben. Liegt der Punkt $\mu$ auf diesem Teil, so gilt entweder $k=0$ oder $=180^0$. Das Integral $\int\mathrm{d}\Pi.\cos q$ ist damit entweder $=-\pi$ oder $=+\pi$, je nachdem, ob beim Punkt $\mu$ die Raumbereiche $s,S$ auf derselben Seite oder auf entgegengesetzten Seiten der beiden Oberflächen gemeinsamen Tangentialebene liegen.

Wenden wir dies auf unser ursprüngliches Integral $\int\int\mathrm{d}s.\mathrm{d}S.\varphi(\mathrm{d}s,\mathrm{d}S)$ an, so ergibt sich sein Wert

I. wenn die Oberflächen der Raumbereiche $s,S$ keinen endlichen Teil gemeinsam haben,
\[
=4\pi\sigma\psi0+\int\int\frac{\mathrm{d}t.\mathrm{d}T.\cos q.\cos Q.\theta(\mathrm{d}t,\mathrm{d}T)}{(\mathrm{d}t,\mathrm{d}T)^2}
\]

II. wenn die Oberflächen der Raumbereiche $s,S$ einen endlichen Teil $=\tau$ gemeinsam haben,
\[
=4\pi\sigma\psi0\mp\pi\tau\theta0+\int\int\frac{\mathrm{d}t.\mathrm{d}T.\cos q.\cos Q.\theta(\mathrm{d}t,\mathrm{d}T)}{(\mathrm{d}t,\mathrm{d}T)^2}
\]
wobei das obere oder untere Vorzeichen gilt, je nachdem, ob die Raumbereiche $s,S$ auf derselben Seite oder auf entgegengesetzten Seiten der gemeinsamen Oberfläche $\tau$ liegen.

III. Wenn die Oberflächen der Raumbereiche $s,S$ mehrere getrennte endliche Teile gemeinsam haben, sei $\tau$ die Summe der Teile, an die die Raumbereiche $s,S$ von derselben Seite her angrenzen, und $\tau'$ die Summe der Teile, an die diese Raumbereiche von entgegengesetzten Seiten her angrenzen. Unser Integral wird dann
\SourceLeaf{50}
\[
=4\pi\sigma\psi0+\pi(\tau'-\tau)\theta0+\int\int\frac{\mathrm{d}t.\mathrm{d}T.\cos q.\cos Q.\theta(\mathrm{d}t,\mathrm{d}T)}{(\mathrm{d}t,\mathrm{d}T)^2}
\]
Diese dritte Formel lässt sich als Zusammenfassung aller Fälle ansehen. Das doppelte Integral ist über sämtliche Elemente beider Oberflächen zu erstrecken. Dabei bezeichnen $q,Q$ die Winkel, die die Verbindungslinie der beiden Elemente $\mathrm{d}t,\mathrm{d}T$ mit den nach außen gerichteten Normalen auf diesen Elementen bildet. Für den ersten Winkel wird die Richtung dieser Linie von $\mathrm{d}t$ nach $\mathrm{d}T$ genommen, für den zweiten von $\mathrm{d}T$ nach $\mathrm{d}t$.

\Article{10}
Die beiden in den Artikeln 8 und 9 entwickelten Umformungen des Integrals $\int\mathrm{d}s.\mathrm{d}S.\varphi(\mathrm{d}s,\mathrm{d}S)$ zeichnen sich durch beinahe dieselbe Eleganz aus, doch eignet sich die zweite besser für unseren Zweck. Die allgemeine Aufgabe lässt sich nur weiter reduzieren, wenn wir bestimmte Annahmen über die Raumbereiche $s,S$ oder über die Funktion $\varphi$ treffen. Da die Funktion $\varphi$ aus der Funktion $f$ hervorgeht, legen wir der weiteren Untersuchung dieselbe Hypothese zugrunde, von der der bedeutende \textsc{Laplace} ausgegangen ist, nämlich dass molekulare Anziehungskräfte nur bei unmerklichen Entfernungen merklich sind. Da dieser Ausdruck etwas unbestimmt bleibt, solange keine Einheit angegeben ist, bemerken wir zunächst, dass die Anziehungskraft $fr$, als Funktion der Entfernung $r$ ausgedrückt, erst mit einer Masse multipliziert werden muss, damit sie dieselbe Dimension wie die Schwerkraft $g$ hat. Die Annahme besagt dann Folgendes. Bezeichnet $M$ eine Masse, wie sie in Experimenten vorkommen kann und gegenüber der ganzen Erde als verschwindend gelten darf, so muss $Mfr$ gegenüber der Schwerkraft stets unmerklich bleiben, solange $r$ einen noch so kleinen, unseren Messungen zugänglichen Wert hat. Nichts schließt jedoch aus, dass der Wert von $Mfr$ bei unmerklichen Entfernungen merklich wird und bei abnehmendem $r$ sogar alle Grenzen überschreitet. Wir stellen gewiss nicht ohne Bewunderung fest, welch gewichtige Ergebnisse von ganz eigenem mathematischem Charakter sich aus dieser einen Hypothese gewinnen lassen, obwohl das Gesetz der Funktion $fr$ im Übrigen als völlig unbekannt gilt. Zwar können sie unter diesen Umständen keine absolute mathematische Genauigkeit beanspruchen, doch besitzen sie mit Sicherheit eine solche Genauigkeit, dass kein Experiment irgendeine Abweichung von der absoluten Wahrheit feststellen kann. Denn sobald es gelänge, eine solche Abweichung einer Messung zu unterwerfen, wäre die Annahme selbst hinfällig.

\SourceLeaf{51}\Article{11}
Wir dürfen annehmen, dass die Funktion $fr$, ebenso wie die Funktion $Fr$, die Anziehung unter Auslassung desjenigen Anteils bezeichnet, der zu $rr$ umgekehrt proportional ist und zur Erklärung der astronomischen Erscheinungen dient. Denn dieser Anteil kann, wie auch immer die Flüssigkeit und das Gefäß geformt sind, an jedem Punkt nur eine unmerkliche Änderung der Schwerkraft bewirken. Wächst also $r$ von einem merklichen Wert ins Unendliche, so ist $fr$ an sich unmerklich und nimmt außerdem schneller ab als $\frac{1}{rr}$. Daraus folgt leicht, dass auch das Integral $\int fr.\mathrm{d}r$, von einem beliebigen merklichen Wert bis ins Unendliche erstreckt, unmerklich ist. Deshalb nehmen wir an, dass die Integrationskonstante in $\int fr.\mathrm{d}r=-\varphi r$ so gewählt ist, dass $\varphi\infty=0$ gilt, oder dass $\varphi r$ der Wert des Integrals $\int fx.\mathrm{d}x$ von $x=r$ bis $x=\infty$ selbst ist. Auf diese Weise bezeichnet $\varphi r$ für jede Entfernung $r$ eine positive Größe, die unmerklich ist, solange $r$ merklich ist. Bei einem unmerklichen Wert von $r$ kann sie dagegen merklich werden und bei stetig abnehmender Entfernung $r$ sogar alle Grenzen überschreiten. In der üblichen Ausdrucksweise steht also nichts im Wege, dass $\varphi0=\infty$ gilt.

%
\Article{12}
Da die Funktion $\varphi r$ für jeden merklichen Wert von $r$ unmerklich ist und mit wachsendem $r$ stetig abnimmt, folgt unmittelbar, dass das Integral $\int rr\varphi r.\mathrm{d}r$, von einem merklichen Wert bis zu einem größeren erstreckt, ebenfalls unmerklich bleibt, sofern der größere Wert in dem Bereich liegt, in dem wir Versuche anstellen können. Aus dieser Eigenschaft allein dürften wir jedoch keineswegs schließen, dass das Integral bei der Ausdehnung der Integration auf ein beliebig großes Intervall unmerklich bleibt. Die Rechnungen des berühmten \textsc{Laplace} sind zwar so formuliert, dass sie eine solche Annahme einschließen. Solange aber die Natur der Funktion $\varphi r$ unbekannt ist, scheint es ratsamer, auf alle hypothetischen Annahmen zu verzichten, die wir entbehren können. Da uns also die Wahl der Integrationskonstanten in $\int rr\varphi r.\mathrm{d}r=-\psi r$ freisteht, genügt es anzunehmen, dass sie so gewählt ist, dass $\psi r=0$ für einen beliebigen merklichen Wert von $r$ innerhalb des Bereichs der Abmessungen von Körpern, an denen wir Versuche anstellen können. Auf diese Weise ist $\psi r$ für jeden anderen derartigen Wert stets unmerklich (positiv für einen kleineren, negativ für einen größeren). Das schließt jedoch keineswegs aus, dass sie für einen unmerklichen Wert von $r$ merklich werden kann. Hinzuzufügen ist allerdings, dass zur Erklärung der Erscheinungen bei unbegrenzt abnehmendem Abstand $r$ der Wert von $\psi r$ stets endlich bleiben muss, dass also $\psi0$ eine endliche Größe sein muss. Übri%
\GaussNewcommand{\NearTau}{\mathord{\text{τ}}}%
\expandafter\def\csname HistoricalNoteText6\endcsname{Wenn man die Erklärung der Lichterscheinungen nach der Emissionstheorie gelten lässt, hängt die Brechung von der molekularen Anziehung ab, die die Teilchen des durchsichtigen Körpers auf die Lichtteilchen ausüben, und das Brechungsverhältnis vom Wert von $\psi0$, sodass gilt
\[
\frac{c\psi0}{g}=\frac{(nn-1)kk}{8\pi^3l}
\]
wobei $l$ die Länge eines Pendels bezeichnet, das für einen Schwung eine Sekunde braucht, $k$ den Weg des Lichts im Vakuum in einer Sekunde und $n$ das Verhältnis des Sinus des Einfallswinkels zum Sinus des Brechungswinkels. Damit ist für Wasser $\frac{c\psi0}{g}$ zweitausendmal so groß wie der mittlere Abstand der Sonne von der Erde.}%
\SourceLeaf{52}gens hat $\frac{c\psi r}{r}$ offenbar dieselbe Dimension wie die Schwerkraft $g$, oder anders gesagt, $\frac{c\psi r}{g}$ ist eine Länge. Damit ist $\frac{c\psi0}{g}$ eine bestimmte Länge (je nach der Natur der Körper, auf deren Anziehungskräfte sich die Funktion $fr$ bezieht). Man darf zwar vermuten, dass sie ungeheuer groß ist, kann sie aber in bestimmten Fällen kaum auch nur näherungsweise angeben, jedenfalls nur unter hypothetischen Annahmen\HistoricalNote{6}.

\Article{13}
Ganz entsprechend nehmen wir bei der Integration $\int\psi r.\mathrm{d}r=-\theta r$ an, dass die Konstante so gewählt ist, dass $\theta r=0$ für einen beliebigen Wert von $r$ innerhalb des Bereichs der Werte, für die wir Versuche anstellen können. Auf diese Weise ist $\theta r$ für jeden derartigen merklichen Wert von $r$ unmerklich, auch wenn sie für einen unmerklichen Wert merklich werden kann. Offenbar gibt $\frac{c\theta r}{g}$ die Fläche einer zweidimensionalen Figur an und somit $\frac{\theta r}{\psi r}$ eine Länge. Nun muss aber $\frac{\theta0}{\psi0}$ eine Länge von unmerklicher Größe sein, wie wir folgendermaßen zeigen. Da $\psi r$ von $r=0$ an stetig abnimmt, und zwar so rasch, dass sie bereits unmerklich geworden ist, sobald $r$ einen merklichen Wert erreicht, muss derjenige Wert von $r$, für den $\psi r=\frac12\psi0$ gilt, unmerklich sein. Bezeichnen wir ihn mit $\rho$. Betrachten wir das Integral $\int(\psi0-\psi r)\mathrm{d}r$, das bei Ausdehnung von $r=0$ bis $r=R$ den Wert $=R\psi0-\theta0+\theta R$ annimmt. Dieses Integral ist offenbar größer als dasselbe von $r=\rho$ bis $r=R$ erstreckte Integral, und dieses wiederum größer als das Integral $\int(\psi0-\psi\rho)\mathrm{d}r$ zwischen denselben Grenzen. Da das letzte Integral den Wert $=(\psi0-\psi\rho)(R-\rho)=\frac12\psi0.(R-\rho)$ annimmt, gilt allgemein für jeden Wert von $R$ (größer als $\rho$)
\[
R\psi0-\theta0+\theta R>\frac12\psi0.(R-\rho)
\]
Setzen wir nun für $R$ den Wert des Bruchs $\frac{\theta0}{\psi0}$ ein, so ergibt diese Beziehung
\[
\theta R>\frac12\psi0.(R-\rho)
\]
was absurd wäre, wenn $R$ eine merkliche Größe wäre.

\SourceLeaf{53}Trotz der ungeheuren Größe von $\psi0$ steht also nichts dem entgegen, dass $\theta0$ eine recht mäßige Größe sein kann, die mit den Abmessungen der in den Versuchen verwendeten Körper vergleichbar ist.

\Article{14}
Es bleibt zu untersuchen, was aus dieser Eigenschaft der Funktion $\theta$ für das Integral (I)
\[
\int\int\frac{\mathrm{d}t.\mathrm{d}T.\cos q.\cos Q.\theta(\mathrm{d}t,\mathrm{d}T)}{(\mathrm{d}t,\mathrm{d}T)^2}
\]
folgt. Diese Untersuchung muss mit einer einfacheren beginnen. Wir betrachten auf einer der beiden Flächen einen bestimmten Punkt $\mu$ und werten das Integral (II)
\[
\int\frac{\mathrm{d}t.\cos q.\cos Q.\theta(\mu,\mathrm{d}t)}{(\mu,\mathrm{d}t)^2}
\]
aus, das über die ganze Fläche $t$ zu erstrecken ist. Dabei bezeichnet $Q$ den Winkel zwischen zwei vom Punkt $\mu$ ausgehenden Geraden, von denen die eine auf das Element $\mathrm{d}t$ gerichtet und die andere fest ist. Dagegen bezeichnet $q$ den Winkel zwischen zwei vom Punkt des Elements $\mathrm{d}t$ ausgehenden Geraden, von denen die eine auf den Punkt $\mu$ gerichtet ist und die andere senkrecht zum Element nach außen weist.

Zunächst bemerken wir, dass, wenn der Punkt $\mu$ in merklichem Abstand von der Fläche $t$ liegt, die Werte aller $\theta(\mu,\mathrm{d}t)$ unmerklich sind. In diesem Fall ist also das ganze Integral (II) unmerklich. Dieses Integral kann daher nur insoweit einen merklichen Wert annehmen, als die Fläche $t$ Teile aufweist, die in unmerklichem Abstand vom Punkt $\mu$ liegen. Offenbar genügt es, das Integral (II) über diese Teile zu erstrecken und alle Teile in merklichen Abständen zu vernachlässigen.

Ferner ersetzen wir $\frac{\mathrm{d}t.\cos q}{(\mu,\mathrm{d}t)^2}$ durch $\pm\mathrm{d}\Pi$. Dabei bezeichnet $\mathrm{d}\Pi$ auf der Kugelfläche mit Radius $=1$ um den Mittelpunkt $\mu$ dasjenige Element, auf das das Element $\mathrm{d}t$ vom Punkt $\mu$ aus gesehen projiziert wird. Es gilt das obere beziehungsweise das untere Vorzeichen, je nachdem, ob das Element $\mathrm{d}t$ dem Punkt $\mu$ seine Außen- oder seine Innenseite zuwendet. Auf diese Weise erhält das Integral (II) die Form
\[
\int\pm\mathrm{d}\Pi.\cos Q.\theta(\mu,\mathrm{d}t)
\]
und es ist ersichtlich, dass der Wert dieses Integrals nur insoweit merklich werden kann, als die Elemente $\mathrm{d}\Pi$, die zu unmerklichen Abständen $(\mu,\mathrm{d}t)$ gehören, auf der Kugelfläche ein Gebiet von merklicher Größe ausfüllen.

Daraus lässt sich leicht schließen, dass unser Integral im Allgemeinen auch dann unmerklich bleibt, wenn der Punkt $\mu$ auf der Fläche $t$ selbst liegt. Denn offenbar liegen die Pro\SourceLeaf{54}jektionen aller Elemente $\mathrm{d}t$ in unmerklichem Abstand vom Punkt $\mu$ ihrerseits in unmerklichem Abstand von dem Großkreis, den die Tangentialebene an die Fläche $t$ im Punkt $\mu$ auf der Kugelfläche bildet. Drei Fälle sind auszunehmen.

1) Die Krümmungsradien der Fläche $t$ im Punkt $\mu$ sind von unmerklicher Größe.

2) Die Stetigkeit der Krümmung ist im Punkt $\mu$ oder in unmerklichem Abstand von ihm unterbrochen (vgl.\ \textit{Disquiss. gen. circa superficies curvas} Art.\ 3).

3) Die Fläche $t$ weist einen anderen Teil in unmerklichem Abstand vom Punkt $\mu$ auf, etwa wenn die Dicke des Raumbereichs $s$ in der Nähe dieses Punktes unmerklich ist. Diesen Fall kann man übrigens zu demjenigen rechnen, den wir im nächsten Artikel behandeln.

%
\Article{15}
Es bleibt noch der Fall, dass der Punkt $\mu$ nicht auf der Fläche $t$ selbst liegt, sich aber in unmerklichem Abstand von ihr befindet. In diesem Fall kann unser Integral durchaus einen merklichen Wert haben, den wir jetzt genauer untersuchen wollen.

Die vom Punkt $\mu$ senkrecht zur Fläche $t$ gezogene Gerade und die vom selben Punkt ausgehende feste Gerade mögen die Kugeloberfläche in den Punkten $G$ beziehungsweise $H$ schneiden. Der Bogen sei $GH=k$, der Bogen zwischen $G$ und einem beliebigen Punkt der Kugeloberfläche sei $=v$. Schließlich sei $w$ der sphärische Winkel zwischen den Bögen $k$, $v$. Für das Element $\mathrm{d}\Pi$ können wir damit das Produkt $\sin v.\mathrm{d}v.\mathrm{d}w$ einsetzen. Schreiben wir der Kürze halber $r$ für $(\mu,\mathrm{d}t)$, so wird das Integral (II) zu
\[
=\int\int\pm(\cos k.\cos v+\sin k.\sin v.\cos w)\theta r.\sin v.\mathrm{d}v.\mathrm{d}w
\]
Diese Integration braucht nur über diejenigen Teile der Kugeloberfläche erstreckt zu werden, auf die die unmerklichen Abstände $r$ projiziert werden. Diese entsprechen dem unmerklichen Teil der Fläche $t$. Wenn wir ihn als \textit{eben} behandeln und den kleinsten Abstand, der zum Punkt $G$ oder zum Wert $v=0$ gehört, mit $\rho$ bezeichnen, ergibt sich $r=\frac{\rho}{\cos v}$, also unabhängig von $w$. Nach der Integration bezüglich der Variablen $w$, etwa von $w=0$ bis $w=360^0$, ergibt sich für das Integral
\[
=\pm\int2\pi\theta r.\cos k.\cos v.\sin v.\mathrm{d}v=\pm\int\frac{2\pi\cos k.\rho\rho\theta r.\mathrm{d}r}{r^3}
\]
Diese Integration ist von $r=\rho$ bis zu einem beliebigen, noch so kleinen merklichen Wert zu erstrecken. Setzen wir also allgemein
\[
2rr\int\frac{\theta r.\mathrm{d}r}{r^3}=-\theta'r
\]
\SourceLeaf{55}und wählen die Integrationskonstante so, dass $\int\frac{\theta r.\mathrm{d}r}{r^3}=0$ für einen beliebigen merklichen Wert in dem Bereich gilt, in dem wir Versuche anstellen können, so ergibt sich für das Integral (II) unter Vernachlässigung unmerklicher Größen
\[
=\pm\pi\cos k.\theta'\rho
\]

Erscheint es zweifelhaft, ob wir den Teil der Fläche $t$, der in unmerklichem Abstand vom Punkt $\mu$ liegt, als eben behandeln dürfen, so betrachten wir stattdessen eine Kugelfläche. Dabei sei $R$ der Abstand des Kugelmittelpunkts vom Punkt $\mu$, positiv oder negativ gerechnet, je nachdem, ob der Mittelpunkt in Richtung auf $G$ oder in der entgegengesetzten Richtung liegt. Dann gilt
\[
\begin{gathered}
\cos v=\frac{\rho}{r}(1-\frac{\rho}{2R})+\frac{r}{2R}\\
\sin v.\mathrm{d}v=[\frac{\rho}{rr}(1-\frac{\rho}{2R})-\frac{1}{2R}]\mathrm{d}r
\end{gathered}
\]
Daraus folgt leicht, dass sich das Integral in diesem Fall um keine merkliche Größe vom zuvor gefundenen Wert $\pm\pi\cos k.\theta'\rho$ unterscheidet, sofern $R$ eine merkliche Größe ist. Wie auch immer die Fläche $t$ im fraglichen Teil gekrümmt ist, lassen sich stets, sofern die Krümmungsradien merklich sind, zwei Kugelflächen angeben, die die Fläche $t$ an dem $\mu$ nächstgelegenen Punkt berühren, zwischen denen $t$ liegt und deren Radien von merklicher Größe sind. Offenbar liegt unser Integral dann zwischen den auf diese beiden Flächen bezogenen Integralen und wird somit ohne merklichen Fehler durch dieselbe Formel ausgedrückt. Eine Ausnahme tritt nur ein, wenn die Fläche $t$ in unmerklichem Abstand vom Punkt $\mu$ entweder eine Krümmung mit unmerklichem Radius, eine Kante oder eine Spitze aufweist.

\Article{16}
Gehen wir nun von der Integration (II) zum Integral (I) über, so wird dieses offenbar in zwei Fällen unmerklich. Der erste liegt vor, wenn jene für \textit{keinen} Punkt der Fläche $T$ einen merklichen Wert ergeben hat. Der zweite liegt vor, wenn die Gesamtheit der Elemente der Fläche $T$, für deren Punkte das Integral (II) merklich geworden ist, nur eine Fläche von unmerklicher Größe bildet. Bei genauer Betrachtung zeigt sich, dass das Integral (I) nur insoweit einen merklichen Wert annehmen kann, als die Fläche $T$ einen oder mehrere Teile von merklicher Größe enthält, die in unmerklichem Abstand von der Fläche $t$ liegen. Da solche Teile von der Parallelität zur Fläche $t$ nicht merklich abweichen können, wird sich für jeden ihrer Punkte $\cos k$ nicht merk\SourceLeaf{56}lich von $+1$ beziehungsweise $-1$ unterscheiden, je nachdem, ob die Fläche $T$ der Fläche $t$ ihre Außen- oder ihre Innenseite zuwendet. Bezeichnen wir also mit $\NearTau$, $\NearTau'$ diejenigen Teile der Fläche $T$, die in unmerklichem Abstand von der Fläche $t$ liegen, und zwar mit $\NearTau$ diejenigen, bei denen die Außenseite der einen Fläche der Innenseite der anderen zugewandt ist, und mit $\NearTau'$ diejenigen, bei denen gleichartige Seiten einander zugewandt sind, und bezeichnen wir schließlich mit $\rho$ den kleinsten Abstand eines beliebigen Elements $\mathrm{d}\NearTau$ oder $\mathrm{d}\NearTau'$ von der Fläche $t$, so wird unser Integral (I) unter Vernachlässigung unmerklicher Größen zu
\[
=-\int\pi\theta'\rho.\mathrm{d}\NearTau+\int\pi\theta'\rho.\mathrm{d}\NearTau'
\]
Offenbar macht es hier keinen Unterschied, ob die Teile $\NearTau$, $\NearTau'$ auf die Fläche $T$ oder auf $t$ bezogen werden.

Damit haben wir das in Artikel 6 gestellte Problem für diejenige Beschaffenheit der Funktion $\varphi$ vollständig gelöst, auf der unsere Hauptuntersuchung über die Gleichgewichtsform von Flüssigkeiten beruht. Wir erhalten
\[
\int\int\mathrm{d}s.\mathrm{d}S.\varphi(\mathrm{d}s,\mathrm{d}S)=4\pi\sigma\psi0-\pi\tau\theta0+\pi\tau'\theta0-\pi\int\mathrm{d}\NearTau.\theta'\rho+\pi\int\mathrm{d}\NearTau'.\theta'\rho
\]

\Article{17}
Wie die Funktion $\theta'$ entsteht, lässt sich durch die Gleichung
\[
\frac{\theta'r}{rr}=\int\frac{2\theta x.\mathrm{d}x}{x^3}
\]
ausdrücken, wobei das Integral von $x=r$ bis zu einem beliebigen konstanten merklichen Wert genommen wird, den wir hier mit $R$ bezeichnen. Offenbar ist dieses Integral kleiner als $\int\frac{2\theta r.\mathrm{d}x}{x^3}$ zwischen denselben Grenzen, dessen Wert $=\frac{\theta r}{rr}-\frac{\theta r}{RR}$ ist, und daher erst recht kleiner als $\frac{\theta r}{rr}$. Da aber für das unbestimmte Integral
\[
\int\frac{2\theta x.\mathrm{d}x}{x^3}=-\frac{\theta x}{xx}+\int\frac{\mathrm{d}\theta x}{xx}=-\frac{\theta x}{xx}-\int\frac{\psi x.\mathrm{d}x}{xx}
\]
gilt, erhalten wir
\[
\frac{\theta'r}{rr}=\frac{\theta r}{rr}-\frac{\theta R}{RR}-\int\frac{\psi x.\mathrm{d}x}{xx}
\]
wobei das Integral zwischen denselben Grenzen genommen wird. Dieses ist kleiner als das Integral $\int\frac{\psi r\mathrm{d}x}{xx}$ und daher auch kleiner als $\frac{\psi r}{r}$. Deshalb ist der Wert von $\frac{\theta'r}{rr}$ größer als
\[
\frac{\theta r}{rr}-\frac{\theta R}{RR}-\frac{\psi r}{r}
\]
\SourceLeaf{57}Somit liegt $\theta'r$ zwischen den Grenzen
\[
\theta r\quad\text{und}\quad\theta r-rr.\frac{\theta R}{RR}-r\psi r
\]
deren Unterschied bei unbegrenzt abnehmendem $r$ offenbar kleiner als jede angebbare Größe werden kann, da wir selbst $\psi0$ als endlich voraussetzen. Daraus schließen wir, dass $\theta'0=\theta0$ zu setzen ist. In der Formel, zu der wir im vorigen Artikel gelangt sind, lässt sich daher offenbar der Term $-\pi\tau\theta0$ als im Term $-\pi\int\mathrm{d}\NearTau.\theta'\rho$ enthalten ansehen und der Term $\pi\tau'\theta0$ als im Term $\pi\int\mathrm{d}\NearTau'.\theta'\rho$ enthalten, wenn wir den Unterschied zwischen einem unmerklichen Abstand und dem Abstand null aufheben und die Teile $\tau$, $\tau'$ jeweils zu den Teilen $\NearTau$, $\NearTau'$ hinzurechnen. Obwohl die Lösung dadurch im mathematischen Sinne eleganter würde, ist es für unseren Zweck jedoch besser, den Unterschied beizubehalten.

%
\Article{18}
Wenden wir die vorangegangene Untersuchung auf die Auswertung des zweiten Terms des Ausdrucks $\Omega$ in Artikel 3 an, so ist der zweite, seit Artikel 6 mit $S$ bezeichnete Raumbereich mit dem ersten identisch. Was also in Artikel 16 $\sigma$, $\tau$, $\tau'$ war, ist hier $s$, $t$, $0$, wenn $t$ die ganze Oberfläche des von der Flüssigkeit erfüllten Raumbereichs $s$ bezeichnet. Enthält dieser Raumbereich weder Teile von merklicher Ausdehnung und unmerklicher Dicke noch Zwischenräume (Spalten) solcher Art, so ergibt sich für den zweiten Teil des Ausdrucks $\Omega$
\[
=\frac12\pi cc(s\psi0-t\theta0)
\]

Es gibt also zwei Ausnahmen.

1) Enthält der Raumbereich $s$ einen Teil von unmerklicher Dicke, so weist dessen Oberfläche zwei Teile auf, die sich in ihrer Größe nicht merklich unterscheiden. Bezeichnen wir einen von beiden mit $t'$ und die Dicke des Raumbereichs bei einem beliebigen Element $\mathrm{d}t'$ allgemein mit $\rho$, so kommt zum vorigen Ausdruck der Term
\[
\pi cc\int\theta'\rho.\mathrm{d}t'
\]
hinzu.

2) Enthält der Raumbereich $s$ einen Hohlraum von unmerklicher Dicke, so kommt ein ähnlicher Term hinzu, nämlich $\pi cc\int\theta'\rho.\mathrm{d}t''$. Dabei bezeichnet $t''$ einen der beiden an den Spalt grenzenden Teile der Oberfläche $t$ und $\rho$ allgemein die Dicke des Spalts an einem beliebigen Punkt.

Bei der Auswertung des dritten Terms des Ausdrucks $\Omega$ behalten wir das Zeichen $S$ für den vom Gefäß eingenommenen Raumbereich bei. An die Stelle des Funktionszeichens $f$ muss jedoch $F$ \SourceLeaf{58}für die Anziehungskraft der Moleküle des Gefäßes treten. Ebenso verwenden wir anstelle der mit $\varphi$, $\psi$, $\theta$, $\theta'$ bezeichneten Funktionen andere, die wir mit $\Phi$, $\Psi$, $\Theta$, $\Theta'$ bezeichnen und von denen wir annehmen, dass sie ebenso von $F$ abhängen wie jene von $f$. Was in der allgemeinen Untersuchung $\sigma$, $\tau'$ war, ist hier offenbar $0$. Für $\tau$ verwenden wir hier einfach den Buchstaben $T$, um von der Oberfläche des Raumbereichs $S$ nur den Teil zu bezeichnen, der an die Flüssigkeit grenzt. Damit ergibt sich für den dritten Teil des Ausdrucks $\Omega$ im Allgemeinen
\[
=\pi cCT\Theta0
\]
wobei auch hier zwei Fälle auszunehmen sind.

3) Hat die Flüssigkeit an einem merklich großen Teil $T'$ der Oberfläche $T$ eine unmerkliche Dicke, die allgemein durch $\rho$ bezeichnet werde, so kommt der Term
\[
-\pi cC\int\Theta'\rho.\mathrm{d}T'
\]
hinzu.

4) Weist die Oberfläche des Gefäßes neben dem an die Flüssigkeit grenzenden Teil $T$ einen weiteren Teil $T''$ auf, der zwar in einem gewissen, aber unmerklichen Abstand von der Flüssigkeit liegt, so kommt, wenn $\rho$ allgemein diesen Abstand für einen beliebigen Punkt bezeichnet, der Term
\[
+\pi cC\int\Theta'\rho.\mathrm{d}T''
\]
hinzu. Es wäre überflüssig, bei der ersten Ausnahme, soweit sie in der dritten nicht enthalten ist, oder bei der zweiten oder vierten zu verweilen. Ein Gleichgewicht der Flüssigkeit könnte zwar in gewissen hierher gehörenden, doch höchst besonderen Fällen vorkommen, aber ein solches Gleichgewicht könnte weder stabil noch Versuchen zugänglich sein. Dagegen ist der erste Ausnahmefall, soweit er im dritten enthalten ist, durchaus wesentlich für die Theorie. Er wird hier dennoch eine Weile beiseitegelassen, damit wir die Bedingungen für ein Gleichgewicht untersuchen können, soweit es ohne eine am Gefäß haftende unmerkliche Flüssigkeitshaut bestehen kann.

Lassen wir also alle diese Ausnahmen beiseite, so lautet der Ausdruck, dessen Wert im Gleichgewichtszustand ein Maximum sein muss,
\[
-gc\int z\mathrm{d}s+\frac12ccs\psi0-\frac12\pi cct\theta0+\pi cCT\Theta0
\]
und da das Volumen $s$ bei allen Veränderungen, die die Gestalt der Flüssigkeit erfahren kann, unverändert bleibt, muss der folgende Ausdruck
\[
\int z\mathrm{d}s+\frac{\pi c\theta0}{2g}.t-\frac{\pi C\Theta0}{g}.T
\]
im Gleichgewichtszustand ein \textit{Minimum} sein.

\SourceLeaf{59}Wir haben bereits darauf hingewiesen, dass $\frac{c\theta0}{g}$ einen zweidimensionalen Bereich darstellt. Dasselbe gilt für $\frac{C\Theta0}{g}$. Setzen wir also
\[
\frac{\pi c\theta0}{2g}=\alpha\alpha,\qquad\frac{\pi C\Theta0}{2g}=\beta\beta
\]
so sind $\alpha$, $\beta$ konstante Längen, die vom Verhältnis der Schwerkraft zur Stärke der Kräfte abhängen, die die Teile der Flüssigkeit aufeinander und die Moleküle des Gefäßes auf sie ausüben. Bezeichnen wir ferner den freien Teil der Flüssigkeitsoberfläche, also den Teil, der nicht an das Gefäß grenzt, mit $U$, sodass $t=T+U$ gilt, so muss der folgende, von nun an mit $W$ bezeichnete Ausdruck im Gleichgewichtszustand ein Minimum sein
\[
\int z\mathrm{d}s+(\alpha\alpha-2\beta\beta)T+\alpha\alpha U
\]

\Article{19}
Bevor wir die Folgerungen aus diesem wichtigen Satz allgemein und vollständig herleiten, lohnt es sich zu zeigen, wie leicht sich die Haupterscheinung in Kapillarröhren daraus ergibt.

Betrachten wir eine Flüssigkeit im Gleichgewicht in einem Gefäß mit zwei Schenkeln, wobei ein Teil der freien Oberfläche der Flüssigkeit im ersten Schenkel und ein anderer Teil im zweiten liegt. Wir nehmen an, dass die Gefäßwände dort, wo sie an diese Teile grenzen, senkrecht sind. Es sei $a$ der Flächeninhalt des inneren horizontalen Querschnitts des ersten Schenkels (oder genauer der horizontalen Projektion der freien Flüssigkeitsoberfläche im ersten Schenkel), $b$ sein Umfang und schließlich $ah$ das Volumen der Flüssigkeit in diesem Schenkel, wenn die senkrechte Wand nach unten bis zu der Ebene fortgesetzt wird, von der aus die Abstände $z$ gemessen werden. Gleichbedeutend damit ist $h$ die mittlere Höhe der Flüssigkeit über dieser Ebene. Die entsprechenden Größen für den zweiten Schenkel seien mit $a'$, $b'$, $h'$ bezeichnet. Denken wir uns, dass der Zustand der Flüssigkeit eine unendlich kleine Änderung erfährt, bei der beide Teile der freien Oberfläche ihre Gestalt behalten, so ist die Variation des ersten Teils des Ausdrucks $W$, nämlich des Integrals $\int z\mathrm{d}s$, offenbar
\[
=ah\mathrm{d}h+a'h'\mathrm{d}h
\]
die Variation von $T$ dagegen
\[
=b\mathrm{d}h+b'\mathrm{d}h'
\]
und schließlich gilt nach Voraussetzung $\mathrm{d}U=0$. Daraus folgt
\[
\mathrm{d}W=ah\mathrm{d}h+a'h'\mathrm{d}h'-(2\beta\beta-\alpha\alpha)(b\mathrm{d}h+b'\mathrm{d}h')
\]
\SourceLeaf{60}Da ferner das Gesamtvolumen der Flüssigkeit unverändert bleibt, gilt
\[
a\mathrm{d}h+a'\mathrm{d}h'=0
\]
und daher
\[
\mathrm{d}W=\mathrm{d}h[a(h-h')-(2\beta\beta-\alpha\alpha)(b-\frac{ab'}{a'})]
\]
Die Bedingung, dass $W$ im Gleichgewichtszustand ein Minimum ist, führt also zu der Gleichung, die die Haupterscheinung in Kapillarröhren erfasst
\[
h-h'=(2\beta\beta-\alpha\alpha)(\frac{b}{a}-\frac{b'}{a'})
\]
und man sieht unmittelbar, dass dieser Gleichung tatsächlich ein \textit{Minimum} von $W$ entspricht, denn $\frac{\mathrm{d}\mathrm{d}W}{\mathrm{d}h^2}$ hat den Wert $=a+\frac{aa}{a'}$, der seiner Natur nach positiv ist.

Der zweite Schenkel heißt weiter als der erste, wenn $\frac{a'}{b'}$ größer als $\frac{a}{b}$ ist. Die Flüssigkeit ist also im engeren Schenkel stärker abgesenkt oder angehoben als im weiteren, je nachdem, ob das Quadrat $\beta\beta$ kleiner oder größer als $\frac12\alpha\alpha$ ist. Sollte sich $\beta\beta=\frac12\alpha\alpha$ ergeben, so wäre die Höhe in beiden Schenkeln gleich. Ist der zweite Schenkel so weit, dass $\frac{b'}{a'}$ gegenüber $\frac{b}{a}$ vernachlässigt werden kann, so gilt näherungsweise
\[
h-h'=(2\beta\beta-\alpha\alpha)\frac{b}{a}
\]
In zylindrischen Kapillarröhren ist demnach die Absenkung oder der Anstieg der Flüssigkeit umgekehrt proportional zum Durchmesser der Röhre. All dies stimmt sowohl mit der Erfahrung als auch mit dem überein, was der berühmte \textsc{Laplace} theoretisch zu begründen versucht hat.

Hat das Gefäß mehrere senkrechte Schenkel, die miteinander in Verbindung stehen, so mögen $a''$, $b''$, $h''$ für den dritten und $a'''$, $b'''$, $h'''$ für den vierten usw. dasselbe bezeichnen wie $a$, $b$, $h$ für den ersten. Dann gilt auch
\[
\begin{gathered}
h-h''=(2\beta\beta-\alpha\alpha)(\frac{b}{a}-\frac{b''}{a'})\\
h-h'''=(2\beta\beta-\alpha\alpha)(\frac{b}{a}-\frac{b'''}{a'''})
\end{gathered}
\]
Gefälliger lassen sich diese Gleichungen folgendermaßen schreiben
\[
\begin{aligned}
h-(2\beta\beta-\alpha\alpha)\frac{b}{a}&=h'-(2\beta\beta-\alpha\alpha)\frac{b'}{a'}\\
&=h''-(2\beta\beta-\alpha\alpha)\frac{b''}{a''}=h'''-(2\beta\beta-\alpha\alpha)\frac{b'''}{a'''}\text{etc.}
\end{aligned}
\]
Da die horizontale Ebene, von der aus die Höhen gemessen werden, beliebig ist, gilt, wenn wir sie so wählen, dass
\[
h=(2\beta\beta-\alpha\alpha)\frac{b}{a}
\]
\SourceLeaf{61}offenbar auch in den übrigen Schenkeln
\[
\begin{gathered}
h'=(2\beta\beta-\alpha\alpha)\frac{b'}{a'},\qquad h''=(2\beta\beta-\alpha\alpha)\frac{b''}{a''},\\
h'''=(2\beta\beta-\alpha\alpha)\frac{b'''}{a'''}\quad\text{etc.}
\end{gathered}
\]
Diese Ebene, deren Begriff wir weiter unten allgemeiner bestimmen werden, kann normale Horizontalebene (plan de niveau) heißen. Denken wir uns die senkrechten Wände der einzelnen Schenkel nötigenfalls bis zu dieser Ebene verlängert, so geben $ah$, $a'h'$, $a''h''$ usw. für $2\beta\beta>\alpha\alpha$ die Mengen der in den einzelnen Schenkeln über diese Ebene gehobenen Flüssigkeit an, für $2\beta\beta<\alpha\alpha$ dagegen die in den einzelnen Schenkeln unterhalb dieser Ebene fehlenden Flüssigkeitsmengen. Diese Mengen sind also gleich den Produkten aus der konstanten Fläche $2\beta\beta-\alpha\alpha$ und den Umfängen $b$, $b'$, $b''$, $b'''$ usw.

%
\Article{20}
Es bleibt nun, aus dem Satz in Artikel 18 die Beschaffenheit der Gleichgewichtsform zu bestimmen. Dabei kommt es vor allem darauf an, allgemein die Variation des Ausdrucks $W$ herzuleiten, wenn die Gestalt des von der Flüssigkeit erfüllten Raumbereichs eine beliebige unendlich kleine Änderung erfährt. Da aber die Variationsrechnung für Doppelintegrale bisher wenig entwickelt ist, wenn auch die Grenzen als veränderlich anzusehen sind, müssen wir dieser schwierigen Frage etwas tiefer nachgehen.

Von der Oberfläche, die den Raumbereich $s$ vom übrigen Raum trennt, betrachten wir den Teil $U$ und setzen voraus, dass jeder seiner Punkte durch drei Koordinaten $x$, $y$, $z$ bestimmt ist, von denen die dritte den Abstand von einer beliebigen horizontalen Ebene angibt. Somit lässt sich $z$ als Funktion der unbestimmten Größen $x$, $y$ auffassen. Ihre partiellen Differenziale bezeichnen wir in der üblichen Weise, jedoch ohne die Klammern, mit
\[
\frac{\mathrm{d}z}{\mathrm{d}x}.\mathrm{d}x,\qquad\frac{\mathrm{d}z}{\mathrm{d}y}.\mathrm{d}y
\]
In jedem Punkt der Oberfläche denken wir uns eine Gerade, die senkrecht zur Oberfläche steht und in Bezug auf den Raumbereich $s$ nach außen gerichtet ist. Die Kosinus der Winkel zwischen dieser Normalen und den zu den Koordinatenachsen $x$, $y$, $z$ parallelen Geraden bezeichnen wir mit $\xi$, $\eta$, $\zeta$. Damit gilt
\[
\begin{gathered}
\xi\xi+\eta\eta+\zeta\zeta=1\\
\frac{\mathrm{d}z}{\mathrm{d}x}=-\frac{\xi}{\zeta},\qquad\frac{\mathrm{d}z}{\mathrm{d}y}=-\frac{\eta}{\zeta}
\end{gathered}
\]
Die Grenze der Oberfläche $U$ ist eine in sich geschlossene Linie, die wir mit $P$ bezeichnen. Wir denken sie uns in einer stetigen Bewegung \SourceLeaf{62}durchlaufen und nehmen ihre Elemente $\mathrm{d}P$ ebenso wie die Oberflächenelemente $\mathrm{d}U$ stets positiv. Die Kosinus der Winkel, welche die Richtung des Elements $\mathrm{d}P$ mit den Koordinatenachsen $x,y,z$ bildet, bezeichnen wir mit $X,Y,Z$. Damit der Sinn dieser Richtung eindeutig ist, legen wir ihn so fest, dass die Richtung selbst an erster Stelle steht. An zweiter Stelle steht die zum Element $\mathrm{d}P$ senkrechte Richtung, die die Oberfläche $U$ berührt und in Bezug auf sie nach innen weist. An dritter Stelle steht schließlich die Normale zur Oberfläche, die in Bezug auf den Raumbereich $s$ nach außen weist. In dieser Reihenfolge bilden die drei Geraden ein System mit derselben Orientierung wie die Koordinatenachsen $x,y,z$. Man sieht leicht (vgl. \textit{Disquiss. gen. circa superficies curvas} Art. 2), dass die Kosinus der Winkel zwischen jener zweiten Richtung und den Koordinatenachsen $x,y,z$ der Reihe nach
\[
\eta^0Z-\zeta^0Y,\qquad \zeta^0X-\xi^0Z,\qquad \xi^0Y-\eta^0X
\]
sind, wenn $\xi^0,\eta^0,\zeta^0$ die Werte von $\xi,\eta,\zeta$ am Punkt des Elements $\mathrm{d}P$ sind.

\Article{21}
Nach diesen Vorbereitungen nehmen wir an, dass die Oberfläche $U$ eine beliebige unendlich kleine Änderung erfährt. Genügte es, nur solche Änderungen zu betrachten, bei denen die Grenze $P$ stets unverändert bliebe oder wenigstens auf derselben senkrechten Fläche läge, so brauchten wir offenbar nur die dritte Koordinate $z$ zu variieren, wodurch die Aufgabe viel einfacher würde. Da wir sie aber in größtmöglicher Allgemeinheit behandeln müssen, würde es bei einem solchen Vorgehen zu umständlichen Verwicklungen kommen, die der Eleganz der Untersuchung schadeten, sobald wir die Veränderlichkeit der Grenzen berücksichtigen. Daher ist es besser, von Anfang an alle drei Koordinaten zu variieren. Wir stellen uns also vor, dass wir jeden Punkt der Oberfläche mit den Koordinaten $x,y,z$ durch einen anderen mit den Koordinaten $x+\delta x$, $y+\delta y$, $z+\delta z$ ersetzen. Dabei lassen sich $\delta x,\delta y,\delta z$ als unbestimmte Funktionen von $x,y$ auffassen, deren Werte jedoch unendlich klein bleiben. Untersuchen wir nun die Variationen der einzelnen Elemente des Ausdrucks $W$, beginnend mit der Variation des Elements $\mathrm{d}U$.

Denken wir uns ein dreieckiges Element der Oberfläche $U$, bezeichnet mit $\mathrm{d}U$, zwischen den Punkten mit den Koordinaten
\[
\begin{array}{lll}
x,&y,&z\\
x+\mathrm{d}x,&y+\mathrm{d}y.&z+\frac{\mathrm{d}z}{\mathrm{d}x}.\mathrm{d}x+\frac{\mathrm{d}z}{\mathrm{d}y}.\mathrm{d}y\\
x+\mathrm{d}'x,&y+\mathrm{d}'y,&z+\frac{\mathrm{d}z}{\mathrm{d}x}.\mathrm{d}'x+\frac{\mathrm{d}z}{\mathrm{d}y}.\mathrm{d}'y
\end{array}
\]
\SourceLeaf{63}Nach bekannten Grundsätzen ergibt sich für den doppelten Flächeninhalt dieses Dreiecks
\[
=(\mathrm{d}x.\mathrm{d}'y-\mathrm{d}y.\mathrm{d}'x)\BareRoot{[1+(\frac{\mathrm{d}z}{\mathrm{d}x})^2+(\frac{\mathrm{d}z}{\mathrm{d}y})^2]}
\]
wenn wir, was zulässig ist, voraussetzen, dass $\mathrm{d}x.\mathrm{d}'y-\mathrm{d}y.\mathrm{d}'x$ eine positive Größe ist.

Auf der variierten Oberfläche haben wir anstelle jener Punkte drei andere. Für ihre Koordinaten erhalten wir
\[
\begin{array}{ll}
\text{des ersten Punktes}&x+\delta x,\quad y+\delta y,\quad z+\delta z
\end{array}
\]
des zweiten Punktes
\[
\begin{gathered}
x+\mathrm{d}x+\delta x+\frac{\mathrm{d}\delta x}{\mathrm{d}x}.\mathrm{d}x+\frac{\mathrm{d}\delta x}{\mathrm{d}y}.\mathrm{d}y\\
y+\mathrm{d}y+\delta y+\frac{\mathrm{d}\delta y}{\mathrm{d}x}.\mathrm{d}x+\frac{\mathrm{d}\delta y}{\mathrm{d}y}.\mathrm{d}y\\
z+\frac{\mathrm{d}z}{\mathrm{d}x}.\mathrm{d}x+\frac{\mathrm{d}z}{\mathrm{d}y}.\mathrm{d}y+\delta z+\frac{\mathrm{d}\delta z}{\mathrm{d}x}.\mathrm{d}x+\frac{\mathrm{d}\delta z}{\mathrm{d}y}.\mathrm{d}y
\end{gathered}
\]
des dritten Punktes
\[
\begin{gathered}
x+\mathrm{d}'x+\delta x+\frac{\mathrm{d}\delta x}{\mathrm{d}x}.\mathrm{d}'x+\frac{\mathrm{d}\delta x}{\mathrm{d}y}.\mathrm{d}'y\\
y+\mathrm{d}'y+\delta y+\frac{\mathrm{d}\delta y}{\mathrm{d}x}.\mathrm{d}'x+\frac{\mathrm{d}\delta y}{\mathrm{d}y}.\mathrm{d}'y\\
z+\frac{\mathrm{d}z}{\mathrm{d}x}.\mathrm{d}'x+\frac{\mathrm{d}z}{\mathrm{d}y}.\mathrm{d}'y+\delta z+\frac{\mathrm{d}\delta z}{\mathrm{d}x}.\mathrm{d}'x+\frac{\mathrm{d}\delta z}{\mathrm{d}y}.\mathrm{d}'y
\end{gathered}
\]
Für den doppelten Flächeninhalt des Dreiecks zwischen diesen Punkten ergibt sich nach derselben Methode
\[
=(\mathrm{d}x.\mathrm{d}'y-\mathrm{d}y.\mathrm{d}'x)\BareRoot{N}
\]
wenn der Kürze halber mit $N$ die Summe
\[
\begin{aligned}
&[(1+\frac{\mathrm{d}\delta x}{\mathrm{d}x})(1+\frac{\mathrm{d}\delta y}{\mathrm{d}y})-\frac{\mathrm{d}\delta x}{\mathrm{d}y}.\frac{\mathrm{d}\delta y}{\mathrm{d}x}]^2\\
+&[(1+\frac{\mathrm{d}\delta x}{\mathrm{d}x})(\frac{\mathrm{d}z}{\mathrm{d}y}+\frac{\mathrm{d}\delta z}{\mathrm{d}y})-\frac{\mathrm{d}\delta x}{\mathrm{d}y}(\frac{\mathrm{d}z}{\mathrm{d}x}+\frac{\mathrm{d}\delta z}{\mathrm{d}x})]^2\\
+&[(1+\frac{\mathrm{d}\delta y}{\mathrm{d}y})(\frac{\mathrm{d}z}{\mathrm{d}x}+\frac{\mathrm{d}\delta z}{\mathrm{d}x})-\frac{\mathrm{d}\delta y}{\mathrm{d}x}(\frac{\mathrm{d}x}{\mathrm{d}y}+\frac{\mathrm{d}\delta z}{\mathrm{d}y})]^2
\end{aligned}
\]
bezeichnet wird. Durch Ausmultiplizieren und Weglassen der Größen zweiter Ordnung erhalten wir
\[
\BareRoot{N}=\BareRoot{[1+(\frac{\mathrm{d}z}{\mathrm{d}x})^2+(\frac{\mathrm{d}z}{\mathrm{d}y})^2]}.\left[1+\frac{L}{1+(\frac{\mathrm{d}z}{\mathrm{d}x})^2+(\frac{\mathrm{d}z}{\mathrm{d}y})^2}\right]
\]
wenn der Kürze halber mit $L$ die Summe
\SourceLeaf{64}\[
\begin{aligned}
&\frac{\mathrm{d}\delta x}{\mathrm{d}x}[1+(\frac{\mathrm{d}z}{\mathrm{d}y})^2]-\frac{\mathrm{d}\delta x}{\mathrm{d}y}.\frac{\mathrm{d}z}{\mathrm{d}x}.\frac{\mathrm{d}z}{\mathrm{d}y}-\frac{\mathrm{d}\delta y}{\mathrm{d}x}.\frac{\mathrm{d}z}{\mathrm{d}x}.\frac{\mathrm{d}z}{\mathrm{d}y}\\
&+\frac{\mathrm{d}\delta y}{\mathrm{d}y}[1+(\frac{\mathrm{d}z}{\mathrm{d}x})^2]+\frac{\mathrm{d}\delta z}{\mathrm{d}x}.\frac{\mathrm{d}z}{\mathrm{d}x}+\frac{\mathrm{d}\delta z}{\mathrm{d}y}.\frac{\mathrm{d}z}{\mathrm{d}y}
\end{aligned}
\]
bezeichnet wird. Das erste Dreieck verhält sich also zum zweiten wie $1$ zu
\[
1+\frac{L}{1+(\frac{\mathrm{d}z}{\mathrm{d}x})^2+(\frac{\mathrm{d}z}{\mathrm{d}y})^2}
\]
und dieses Verhältnis ist daher von der Gestalt des Dreiecks $\mathrm{d}U$ unabhängig. Damit ergibt sich
\[
\delta\mathrm{d}U=\frac{L\mathrm{d}U}{1+(\frac{\mathrm{d}z}{\mathrm{d}x})^2+(\frac{\mathrm{d}z}{\mathrm{d}y})^2}
\]
oder in ausgeschriebener Form
\[
\begin{aligned}
\delta\mathrm{d}U=\mathrm{d}U\big(&\frac{\mathrm{d}\delta x}{\mathrm{d}x}(\eta\eta+\zeta\zeta)-\frac{\mathrm{d}\delta x}{\mathrm{d}y}.\xi\eta-\frac{\mathrm{d}\delta y}{\mathrm{d}x}.\xi\eta\\
&+\frac{\mathrm{d}\delta y}{\mathrm{d}y}(\xi\xi+\zeta\zeta)-\frac{\mathrm{d}\delta z}{\mathrm{d}x}.\xi\zeta-\frac{\mathrm{d}\delta z}{\mathrm{d}y}.\eta\zeta\big)
\end{aligned}
\]

%
\Article{22}
Die Variation der ganzen Oberfläche $U$ erhalten wir, indem wir diesen Ausdruck über alle Elemente $\mathrm{d}U$ integrieren. Zu diesem Zweck behandeln wir die beiden Teile des Integrals getrennt, nämlich
\[
\int\mathrm{d}U.((\eta\eta+\zeta\zeta)\frac{\mathrm{d}\delta x}{\mathrm{d}x}-\xi\eta\frac{\mathrm{d}\delta y}{\mathrm{d}x}-\xi\zeta\frac{\mathrm{d}\delta z}{\mathrm{d}x})=A
\]
und
\[
\int\mathrm{d}U(-\xi\eta\frac{\mathrm{d}\delta x}{\mathrm{d}y}+(\xi\xi+\zeta\zeta)\frac{\mathrm{d}\delta y}{\mathrm{d}y}-\eta\zeta\frac{\mathrm{d}\delta z}{\mathrm{d}y})=B
\]

Man denke sich eine zur Koordinatenachse $y$ senkrechte Ebene, deren fester Wert von $y$ im Bereich zwischen den Extremwerten von $y$ auf der Oberfläche $U$ liegt. Diese Ebene schneidet die Begrenzungslinie $P$ in zwei, vier, sechs usw. Punkten, deren erste Koordinaten der Reihe nach $x^0,x',x''$ usw. seien. Die übrigen zu diesen Punkten gehörigen Größen unterscheide man durch entsprechende Indizes. Ebenso werde die Oberfläche von einer anderen Ebene geschnitten, die der ersten unendlich nahe und zu ihr parallel ist und deren zweite Koordinate $y+\mathrm{d}y$ lautet. Zwischen diesen Ebenen liegen die Elemente $\mathrm{d}P^0$, $\mathrm{d}P'$, $\mathrm{d}P''$ usw. der Begrenzungslinie. Wie man leicht sieht, gilt
\[
\mathrm{d}y=-Y^0\mathrm{d}P^0=+Y'\mathrm{d}P'=-Y''\mathrm{d}P''=+Y'''\mathrm{d}P'''\quad\text{etc.}
\]
\SourceLeaf{65}Denken wir uns ferner unendlich viele zur Koordinatenachse $x$ senkrechte Ebenen, so entspricht jedem Element $\mathrm{d}x$ zwischen $x^0$ und $x'$ oder zwischen $x''$ und $x'''$ usw. ein Element $\mathrm{d}U=\frac{\mathrm{d}x.\mathrm{d}y}{\zeta}$. Daraus geht hervor, dass sich der Teil des Integrals $A$, der dem zwischen den Ebenen $y,y+\mathrm{d}y$ liegenden Teil der Oberfläche entspricht, durch die Integration
\[
\mathrm{d}y\int\mathrm{d}x.(\frac{\eta\eta+\zeta\zeta}{\zeta}.\frac{\mathrm{d}\delta x}{\mathrm{d}x}-\frac{\xi\eta}{\zeta}.\frac{\mathrm{d}\delta y}{\mathrm{d}x}-\xi\frac{\mathrm{d}\delta z}{\mathrm{d}x})
\]
ergibt, die von $x=x^0$ bis $x=x'$ und dann von $x=x''$ bis $x=x'''$ usw. erstreckt wird. Das unbestimmte Integral lautet
\[
\begin{aligned}
&(\frac{\eta\eta+\zeta\zeta}{\zeta}.\delta x-\frac{\xi\eta}{\zeta}.\delta y-\xi\delta z)\mathrm{d}y\\
&-\mathrm{d}y\int(\delta x.\frac{\mathrm{d}\frac{\eta\eta+\zeta\zeta}{\zeta}}{\mathrm{d}x}-\delta y.\frac{\mathrm{d}\frac{\xi\eta}{\zeta}}{\mathrm{d}x}-\delta z.\frac{\mathrm{d}\xi}{\mathrm{d}x})\mathrm{d}x
\end{aligned}
\]
woraus sich für unseren Fall
\[
\begin{aligned}
&(\frac{\eta^0\eta^0+\zeta^0\zeta^0}{\zeta^0}.\delta x^0-\frac{\xi^0\eta^0}{\zeta^0}.\delta y^0-\xi^0\delta z^0)Y^0\mathrm{d}P^0\\
+&(\frac{\eta'\eta'+\zeta'\zeta'}{\zeta'}.\delta x'-\frac{\xi'\eta'}{\zeta'}.\delta y'-\xi'\delta z')Y'\mathrm{d}P'\\
+&(\frac{\eta''\eta''+\zeta''\zeta''}{\zeta''}.\delta x''-\frac{\xi''\eta''}{\zeta''}.\delta y''-\xi''\delta z'')Y''\mathrm{d}P''\\
+&\text{etc.}\\
-&\int\zeta\mathrm{d}U.(\delta x.\frac{\mathrm{d}\frac{\eta\eta+\zeta\zeta}{\zeta}}{\mathrm{d}x}-\delta y.\frac{\mathrm{d}\frac{\xi\eta}{\zeta}}{\mathrm{d}x}-\delta z.\frac{\mathrm{d}\xi}{\mathrm{d}x})
\end{aligned}
\]
oder, was dasselbe ist,
\[
\begin{aligned}
&\Sigma(\frac{\eta\eta+\zeta\zeta}{\zeta}.\delta x-\frac{\xi\eta}{\zeta}.\delta y-\xi\delta z)Y\mathrm{d}P\\
&-\int\zeta\mathrm{d}U.(\delta x.\frac{\mathrm{d}\frac{\eta\eta+\zeta\zeta}{\zeta}}{\mathrm{d}x}-\delta y.\frac{\mathrm{d}\frac{\xi\eta}{\zeta}}{\mathrm{d}x}-\delta z.\frac{\mathrm{d}\xi}{\mathrm{d}x})
\end{aligned}
\]
ergibt. Dabei ist die Summe über alle Elemente $\mathrm{d}P$ und das Integral über alle Elemente $\mathrm{d}U$ zwischen den Ebenen $y$ und $y+\mathrm{d}y$ zu erstrecken.

Die gesamte Größe $A$ wird also durch
\[
\begin{aligned}
&\int(\frac{\eta\eta+\zeta\zeta}{\zeta}.\delta x-\frac{\xi\eta}{\zeta}.\delta y-\xi\delta z)Y\mathrm{d}P\\
&-\int\zeta\mathrm{d}U(\delta x.\frac{\mathrm{d}\frac{\eta\eta+\zeta\zeta}{\zeta}}{\mathrm{d}x}-\delta y.\frac{\mathrm{d}\frac{\xi\eta}{\zeta}}{\mathrm{d}x}-\delta z.\frac{\mathrm{d}\xi}{\mathrm{d}x})
\end{aligned}
\]
ausgedrückt, wobei die erste Integration über die ganze Begrenzungslinie $P$, die zweite über die ganze Oberfläche $U$ zu erstrecken ist.

\SourceLeaf{66}\Article{23}
Durch ganz entsprechende Überlegungen finden wir
\[
\begin{aligned}
B={}&\int(\frac{\xi\eta}{\zeta}.\delta x-\frac{\xi\xi+\zeta\zeta}{\zeta}.\delta y+\eta\delta z)X\mathrm{d}P\\
&+\int\zeta\mathrm{d}U(\delta x.\frac{\mathrm{d}\frac{\xi\eta}{\zeta}}{\mathrm{d}y}-\delta y.\frac{\mathrm{d}\frac{\xi\xi+\zeta\zeta}{\zeta}}{\mathrm{d}y}+\delta z.\frac{\mathrm{d}\eta}{\mathrm{d}y})
\end{aligned}
\]
Setzen wir also für einen beliebigen Punkt der Begrenzungslinie $P$
\[
\begin{aligned}
&[X\xi\eta+Y(\eta\eta+\zeta\zeta)]\delta x-[X(\xi\xi+\zeta\zeta)+Y\xi\eta]\delta y\\
&+(X\eta\zeta-Y\xi\zeta)\delta z=\zeta Q
\end{aligned}
\]
und für einen beliebigen Punkt der Oberfläche $U$
\[
\begin{aligned}
&(\frac{\mathrm{d}\frac{\xi\eta}{\zeta}}{\mathrm{d}y}-\frac{\mathrm{d}\frac{\eta\eta+\zeta\zeta}{\zeta}}{\mathrm{d}x})\zeta\delta x+(\frac{\mathrm{d}\frac{\xi\eta}{\zeta}}{\mathrm{d}x}-\frac{\mathrm{d}\frac{\xi\xi+\zeta\zeta}{\zeta}}{\mathrm{d}y})\zeta\delta y\\
&+(\frac{\mathrm{d}\xi}{\mathrm{d}x}+\frac{\mathrm{d}\eta}{\mathrm{d}y})\zeta\delta z=V
\end{aligned}
\]
so ergibt sich schließlich
\[
\delta U=\int Q\mathrm{d}P+\int V\mathrm{d}U
\]
wobei die erste Integration über die ganze Begrenzungslinie $P$ und die zweite über die ganze Oberfläche $U$ zu erstrecken ist.

\Article{24}
Die eben angegebenen Formeln für $Q$ und $V$ lassen sich erheblich verkürzen. Mithilfe der Gleichung $X\xi+Y\eta+Z\zeta=0$ nimmt $Q$ sofort die folgende symmetrische Form an.
\[
Q=(Y\zeta-Z\eta)\delta x+(Z\xi-X\zeta)\delta y+(X\eta-Y\xi)\delta z
\]

Um auch den für $V$ erhaltenen Ausdruck in eine übersichtlichere Form zu bringen, bemerken wir, dass aus den Formeln
\[
\frac{\mathrm{d}z}{\mathrm{d}x}=-\frac{\xi}{\zeta},\qquad \frac{\mathrm{d}z}{\mathrm{d}y}=-\frac{\eta}{\zeta}
\]
folgt
\[
\frac{\mathrm{d}\frac{\xi}{\zeta}}{\mathrm{d}y}=\frac{\mathrm{d}\frac{\eta}{\zeta}}{\mathrm{d}x}
\]
Daraus ergibt sich
\[
\frac{\mathrm{d}\frac{\xi\eta}{\zeta}}{\mathrm{d}y}=\frac{\xi}{\zeta}.\frac{\mathrm{d}\eta}{\mathrm{d}y}+\eta\frac{\mathrm{d}\frac{\xi}{\zeta}}{\mathrm{d}y}=\frac{\xi}{\zeta}.\frac{\mathrm{d}\eta}{\mathrm{d}y}+\eta\frac{\mathrm{d}\frac{\eta}{\zeta}}{\mathrm{d}x}
\]
\SourceLeaf{67}Ferner leiten wir aus $\xi\xi+\eta\eta+\zeta\zeta=1$ ab
\[
\xi\frac{\mathrm{d}\xi}{\mathrm{d}x}+\eta\frac{\mathrm{d}\eta}{\mathrm{d}x}+\zeta\frac{\mathrm{d}\zeta}{\mathrm{d}x}=0
\]
und daraus
\[
\frac{\mathrm{d}\frac{\eta\eta+\zeta\zeta}{\zeta}}{\mathrm{d}x}=\eta\frac{\mathrm{d}\frac{\eta}{\zeta}}{\mathrm{d}x}+\frac{\eta}{\zeta}.\frac{\mathrm{d}\eta}{\mathrm{d}x}+\frac{\mathrm{d}\zeta}{\mathrm{d}x}=\eta\frac{\mathrm{d}\frac{\eta}{\zeta}}{\mathrm{d}x}-\frac{\xi}{\zeta}.\frac{\mathrm{d}\xi}{\mathrm{d}x}
\]
Setzen wir diese Werte in den Koeffizienten von $\delta x$ im Ausdruck für $V$ ein, so ergibt sich für ihn
\[
=\xi(\frac{\mathrm{d}\xi}{\mathrm{d}x}+\frac{\mathrm{d}\eta}{\mathrm{d}y})
\]
Ganz entsprechend geht der Koeffizient von $\delta y$ in demselben Ausdruck über in
\[
\eta(\frac{\mathrm{d}\xi}{\mathrm{d}x}+\frac{\mathrm{d}\eta}{\mathrm{d}y})
\]
Damit erhalten wir
\[
V=(\xi\delta x+\eta\delta y+\zeta\delta z)(\frac{\mathrm{d}\xi}{\mathrm{d}x}+\frac{\mathrm{d}\eta}{\mathrm{d}y})
\]

%
\Article{25}
Bevor wir weitergehen, wollen wir die geometrische Bedeutung der gewonnenen Ausdrücke verdeutlichen. Um die verschiedenen Richtungen anschaulicher zu machen, folgen wir dem Verfahren, das wir in Disquiss. gen. circa superficies curvas eingeführt haben. Wir ordnen ihnen Punkte auf einer um einen beliebigen Mittelpunkt beschriebenen Kugeloberfläche vom Radius $=1$ zu. Zuerst bezeichnen wir also die Richtungen der Koordinatenachsen $x,y,z$ durch die Punkte $(1)$, $(2)$, $(3)$, dann die Richtung der auf der Oberfläche senkrechten und in Bezug auf den Raumbereich $s$ nach außen gezogenen Normalen durch den Punkt $(4)$ und schließlich die Richtung der Geraden, die von einem beliebigen Punkt der Oberfläche zu seiner Lage nach der Variation gezogen wird, durch den Punkt $(5)$. Die Ortsänderung selbst, also die stets positiv zu nehmende Größe $\BareRoot{(\delta x^2+\delta y^2+\delta z^2)}$, bezeichnen wir der Kürze halber mit $\delta e$. Den Bogen zwischen zwei Punkten der Kugel, etwa $(1)$ und $(5)$, oder den Winkel, der diesen Bogen misst, schreiben wir als $(1,5)$. Damit gilt
\[
\delta x=\delta e.\cos(1,5),\quad \delta y=\delta e.\cos(2,5),\quad \delta z=\delta e.\cos(3,5)
\]

Dies gilt für jeden Punkt der Oberfläche. An ihrer Grenze, der Begrenzungslinie $P$, kommen zwei weitere Richtungen hinzu. Zuerst die Richtung des Elements $\mathrm{d}P$, der der
\SourceLeaf{68}Punkt $(6)$ entspreche, und dann die Richtung der zu diesem Element senkrechten Geraden, die die Oberfläche berührt und in Bezug auf sie nach innen gezogen wird. Ihr entspreche der Punkt $(7)$. Nach unserer Annahme liegen die Punkte $(6)$, $(7)$, $(4)$ in derselben Anordnung wie $(1)$, $(2)$, $(3)$. Zu beachten ist ferner, dass $(4,6)$, $(4,7)$, $(6,7)$ Quadranten oder rechte Winkel darstellen. Damit ergeben sich die bereits in Artikel 20 angegebenen Gleichungen
\[
\begin{gathered}
\eta Z-\zeta Y=\cos(1,7),\qquad \zeta X-\xi Z=\cos(2,7),\\
\xi Y-\eta X=\cos(3,7)
\end{gathered}
\]
und die Formeln des vorigen Artikels nehmen die folgenden Formen an.
\[
\begin{aligned}
Q&=-\delta e.\cos(5,7)\\
V&=\delta e.\cos(4,5).(\frac{\mathrm{d}\xi}{\mathrm{d}x}+\frac{\mathrm{d}\eta}{\mathrm{d}y})
\end{aligned}
\]
Somit gibt $Q$ für einen beliebigen Punkt der Begrenzungslinie $P$ die Verschiebung gegenüber der Ebene an, die diese Linie berührt und senkrecht zur Oberfläche $U$ steht. Sie wird auf der von dieser Oberfläche abgewandten Seite positiv gerechnet. Der Faktor von $V$, nämlich $\delta e.\cos(4,5)$, gibt offenbar die Verschiebung eines beliebigen Punkts der Oberfläche $U$ von ihrer Tangentialebene an, positiv gerechnet auf der vom Raumbereich $s$ abgewandten Seite.

Auch der andere Faktor von $V$ lässt sich durch seine geometrische Bedeutung erklären. Es gilt nämlich
\[
\begin{gathered}
\xi=-\zeta.\frac{\mathrm{d}z}{\mathrm{d}x},\qquad \eta=-\zeta.\frac{\mathrm{d}z}{\mathrm{d}y}\\
\frac{1}{\zeta\zeta}=1+(\frac{\mathrm{d}z}{\mathrm{d}x})^2+(\frac{\mathrm{d}z}{\mathrm{d}y})^2
\end{gathered}
\]
Daraus ergibt sich
\[
\begin{aligned}
\mathrm{d}\zeta&=\xi\zeta\zeta\mathrm{d}\frac{\mathrm{d}z}{\mathrm{d}x}+\eta\zeta\zeta\mathrm{d}\frac{\mathrm{d}z}{\mathrm{d}y}\\
\frac{\mathrm{d}\xi}{\mathrm{d}x}&=-\zeta\frac{\mathrm{dd}z}{\mathrm{d}x^2}-\frac{\mathrm{d}z}{\mathrm{d}x}.\frac{\mathrm{d}\zeta}{\mathrm{d}x}\\
&=-\zeta\frac{\mathrm{dd}z}{\mathrm{d}x^2}+\xi\xi\zeta\frac{\mathrm{dd}z}{\mathrm{d}x^2}+\xi\eta\zeta\frac{\mathrm{dd}z}{\mathrm{d}x.\mathrm{d}y}\\
&=-\zeta(\eta\eta+\zeta\zeta)\frac{\mathrm{dd}z}{\mathrm{d}x^2}+\xi\eta\zeta\frac{\mathrm{dd}z}{\mathrm{d}x.\mathrm{d}y}\\
\frac{\mathrm{d}\eta}{\mathrm{d}y}&=-\zeta\frac{\mathrm{dd}z}{\mathrm{d}y^2}+\eta\eta\zeta\frac{\mathrm{dd}z}{\mathrm{d}y^2}+\xi\eta\zeta\frac{\mathrm{dd}z}{\mathrm{d}x.\mathrm{d}y}\\
&=-\zeta(\xi\xi+\zeta\zeta)\frac{\mathrm{dd}z}{\mathrm{d}y^2}+\xi\eta\zeta\frac{\mathrm{dd}z}{\mathrm{d}x.\mathrm{d}y}
\end{aligned}
\]
und somit
\[
\begin{aligned}
\frac{\mathrm{d}\xi}{\mathrm{d}x}+\frac{\mathrm{d}\eta}{\mathrm{d}y}=-\zeta^3\big\{&\frac{\mathrm{dd}z}{\mathrm{d}x^2}[1+(\frac{\mathrm{d}z}{\mathrm{d}y})^2]-\frac{2\mathrm{dd}z}{\mathrm{d}x.\mathrm{d}y}.\frac{\mathrm{d}z}{\mathrm{d}x}.\frac{\mathrm{d}z}{\mathrm{d}y}\\
&+\frac{\mathrm{dd}z}{\mathrm{d}y^2}[1+(\frac{\mathrm{d}z}{\mathrm{d}x})^2]\big\}
\end{aligned}
\]
\SourceLeaf{69}Der Wert dieses Ausdrucks ist bekanntlich
\[
=\frac{1}{R}+\frac{1}{R'}
\]
wobei $R,R'$ die extremen Krümmungsradien im betrachteten Punkt bezeichnen und positiv zu rechnen sind, wenn die Oberfläche ihre konvexe Seite nach außen kehrt.

\Article{26}
Bei genauer Prüfung unserer Rechnung von Artikel 22 an wird eine stillschweigende Annahme sichtbar, die ihr zugrunde liegt. Beliebigen Werten der Koordinaten $x,y$ entspricht nur ein einziger Wert von $z$, und der Wert von $\zeta$ ist überall auf der ganzen Oberfläche $U$ positiv. Gleichwohl gilt der Satz, zu dem die Rechnung am Ende geführt hat, nämlich (I),
\[
\delta U=-\int\delta e.\cos(5,7).\mathrm{d}P+\int\delta e.\cos(4,5).(\frac{1}{R}+\frac{1}{R'})\mathrm{d}U
\]
allgemein und ist von dieser Annahme unabhängig. Hätten wir diese Allgemeinheit von Anfang an einbeziehen wollen, so hätten wir entweder einige Umständlichkeiten in Kauf nehmen oder ein etwas anderes Verfahren wählen müssen. Zum selben Ziel gelangen wir aber auch leicht durch die folgenden Überlegungen.

Unsere Rechnung ist offenbar unabhängig von der Annahme, dass die Koordinatenachse $z$ senkrecht steht. Vielmehr bleibt die Lage der Achsen darin völlig beliebig. Die Gültigkeit des Satzes steht für alle Oberflächen fest, für die sich die Gesamtheit der Punkte $(4)$ in eine einzige Halbkugel einschließen lässt. Es genügt, den Mittelpunkt (Pol) einer solchen Halbkugel als $(3)$ zu wählen.

Ist dagegen eine Oberfläche gegeben, die diese Bedingung nicht erfüllt, so lässt sie sich gewiss in zwei oder mehr Teile zerlegen, von denen jeder eine solche Bedingung erfüllt. Es ist leicht zu sehen, dass bei der Zerlegung einer Oberfläche in zwei Teile die Gültigkeit des Satzes für die ganze Figur unmittelbar aus seiner Gültigkeit für die einzelnen Teile folgt. Die Figur $U$ bestehe aus den Teilen $U',U''$, und $P'$ sei die Begrenzungslinie der Figur $U'$, $P''$ die der Figur $U''$. Ferner mögen $P',P''$ einen gemeinsamen Teil $P'''$ haben, sodass $P'$ aus $P'''$ und $P''''$ und $P''$ aus $P'''$ und $P'''''$ besteht. Offenbar hat dann die ganze Figur $U$ die Begrenzungslinie $P$, die sich aus $P''''$ und $P'''''$ zusammensetzt. Damit gilt zwar
\[
\begin{aligned}
\int\delta e.\cos(5,7)\mathrm{d}P'&=\int\delta e.\cos(5,7)\mathrm{d}P'''+\int\delta e.\cos(5,7)\mathrm{d}P''''\\
\int\delta e.\cos(5,7)\mathrm{d}P''&=\int\delta e.\cos(5,7)\mathrm{d}P'''+\int\delta e.\cos(5,7)\mathrm{d}P'''''
\end{aligned}
\]
\SourceLeaf{70}doch ist genau zu beachten, dass der Wert des Integrals $\int\delta e.\cos(5,7)\mathrm{d}P'''$, soweit es Teil des ersten Integrals ist, genau das Negative des Werts desselben Integrals ist, soweit es Teil des zweiten Integrals ist. Denn jedem Punkt der in beiden Fällen in entgegengesetzter Richtung durchlaufenen Linie $P'''$ entsprechen entgegengesetzte Lagen des Punkts $(7)$ und damit entgegengesetzte Werte des Faktors $\cos(5,7)$. Bei der Addition heben sich diese Teile also auf, und es ergibt sich
\[
\int\delta e.\cos(5,7)\mathrm{d}P'+\int\delta e.\cos(5,7)\mathrm{d}P''=\int\delta e.\cos(5,7)\mathrm{d}P
\]
Da $\delta U=\delta U'+\delta U''$ gilt, ergibt sich der Wert von $\delta U$ im Einklang mit der angegebenen Formel (I) unmittelbar, wenn angenommen wird, dass diese Formel mit den Werten der Variationen $\delta U',\delta U''$ übereinstimmt.

Schließlich bemerken wir, dass sich die Gültigkeit des Satzes (I) auch aus geometrischen Überlegungen hätte gewinnen lassen, und zwar leichter als auf dem analytischen Weg. Diesen haben wir hier dennoch vorgezogen, um die Gelegenheit zu nutzen, etwas Licht auf die Variationsrechnung für Doppelintegrale mit veränderlichen Grenzen zu werfen, die bisher wenig entwickelt ist. Das andere, geometrische Verfahren, das recht naheliegt, überlassen wir dem erfahrenen Leser.

\Article{27}
Es bleibt, die Variationen zu bestimmen, die die übrigen Elemente des Ausdrucks $W$ bei einer Änderung der Gestalt des Raumbereichs $s$ erfahren. Zuerst behandeln wir die Variation des Volumens des Raumbereichs $s$.

Nehmen wir die beiden in Artikel 21 betrachteten Dreiecke wieder auf und verbinden entsprechende Punkte ihrer Seiten durch Geraden, sodass ein Körper entsteht. An seine Stelle können wir ein Prisma mit der Grundfläche $\mathrm{d}U$ und der Höhe $\xi\delta x+\eta\delta y+\zeta\delta z=\delta e.\cos(4,5)$ setzen. Dieser Ausdruck liefert die Höhe positiv oder negativ, je nachdem, ob das verschobene Dreieck und damit der ganze Körper außerhalb oder innerhalb des Raumbereichs $s$ liegt. Damit haben wir (II)
\[
\delta s=\int\mathrm{d}U.\delta e.\cos(4,5)
\]
Weiter folgt daraus für die Variation des Integrals $\int z\mathrm{d}s$ die Formel (III)
\[
\delta\int z\mathrm{d}s=\int z\mathrm{d}U.\delta e.\cos(4,5)
\]

Was die Variation der Größe $T$ betrifft, so bemerken wir zunächst, dass $P$ die gemeinsame Grenze der Oberflächen $T,U$ bezeichnet. Die Verschiebungen der
\SourceLeaf{71}Punkte der Begrenzungslinie $P$ müssen also die Bedingung erfüllen, dass die neuen Lagen auf der Oberfläche des Raumbereichs $S$ bleiben. Durch die Verschiebung des Elements $\mathrm{d}P$ erfährt die Oberfläche $T$ also offenbar die Änderung $\pm\mathrm{d}P.\delta e.\sin(5,6)$. Man sieht leicht, dass das positive oder negative Vorzeichen im Allgemeinen vom Vorzeichen der Größe $\cos(4,5)$ abhängt. Diese Variation lässt sich aber übersichtlicher ausdrücken, wenn wir eine neue Richtung einführen. Sie liegt in der Tangentialebene an die Oberfläche des Raumbereichs $S$, steht senkrecht auf der Linie $P$ und weist in Bezug auf den Raumbereich $s$ nach außen. Bezeichnen wir den zu dieser Richtung gehörenden Punkt mit $(8)$, so beträgt die Variation der Oberfläche $T$, die durch die Verschiebung des Elements $\mathrm{d}P$ entsteht, $\mathrm{d}P.\delta e.\cos(5,8)$, oder (IV)
\[
\delta T=\int\mathrm{d}P.\delta e.\cos(5,8)
\]
wobei das Vorzeichen des Faktors $\cos(5,8)$ von selbst bestimmt, ob die Änderung eine Zunahme oder eine Abnahme ist.

Da der Punkt $(6)$ der Pol des durch die Punkte $(7)$, $(8)$ gezogenen Großkreises ist und der Punkt $(5)$ auf dem durch die Punkte $(6)$, $(8)$ gezogenen Großkreis liegt, bilden die Punkte $(5)$, $(7)$, $(8)$ ein bei $(8)$ rechtwinkliges Dreieck. Somit gilt $\cos(5,7)=\cos(5,8).\cos(7,8)$. Der Bogen $(7,8)$ misst aber den Winkel zwischen den beiden Ebenen, die die Oberflächen der Raumbereiche $s,S$ in ihrer Schnittlinie $P$ berühren, und zwar zwischen denjenigen Seiten dieser Ebenen, die den leeren Raum einschließen. Diesen Winkel bezeichnen wir mit $i$. Dann ist $180^0-i$ der Winkel zwischen den Seiten der Ebenen, die den Raumbereich $s$ enthalten, und unsere Formel (V) lautet
\[
\cos(5,7)=\cos(5,8).\cos i.
\]

%
\Article{28}
Aus der Verbindung der Formeln I....IV ergibt sich die Variation des Ausdrucks $W$
\[
\begin{aligned}
\delta W={}&\int\mathrm{d}U.\delta e.\cos(4,5).[z+\alpha\alpha(\frac{1}{R}+\frac{1}{R'})]\\
&-\int\mathrm{d}P.\delta e.\cos(5,8).(\alpha\alpha\cos i-\alpha\alpha+2\beta\beta)
\end{aligned}
\]
wobei das erste Integral über alle Elemente $\mathrm{d}U$ des freien Teils der Oberfläche des Raumbereichs $s$ zu erstrecken ist, oder über die der freien Teile, falls mehrere getrennte Teile vorhanden sind. Das zweite Integral ist über alle Elemente $\mathrm{d}P$ der Linie oder der Linien zu erstrecken, die den freien Teil oder die freien Teile von den übrigen, an den Raumbereich $S$ grenzenden Teilen trennen.

Nun muss der Wert von $W$ im Gleichgewichtszustand ein Minimum sein und darf daher bei keiner unend%
\SourceLeaf{72}lich kleinen Änderung der Gestalt der Flüssigkeit, bei der das Volumen $s$ unverändert bleibt, eine negative Änderung erfahren. Bei einer solchen Gestaltänderung verschwindet also
\[
\delta s=\int\mathrm{d}U.\delta e.\cos(4,5)
\]
und man sieht leicht, dass die Oberfläche $U$ im Gleichgewichtszustand so geformt sein muss, dass in allen ihren Punkten dieses Element der Variation $\delta W$
\[
\mathrm{d}U.\delta e.\cos(4,5).\bigl[z+\alpha\alpha(\tfrac1R+\tfrac1{R'})\bigr]
\]
dem Element der Variation $\delta s$, also der Größe $\mathrm{d}U.\delta e.\cos(4,5)$, proportional ist. Gleichbedeutend damit ist
\[
z+\alpha\alpha(\tfrac1R+\tfrac1{R'})=\mathrm{Const.}
\]
Wäre diese Proportionalität nicht gegeben, so ließe sich der Wert von $W$ durch eine geeignete Änderung der Gestalt der Oberfläche $U$ offenbar vermindern, selbst wenn die Grenze $P$ unverändert bliebe. Die Gleichung gilt übrigens für die \textit{ganze} Oberfläche $U$, auch wenn sie aus mehreren getrennten Teilen besteht, sofern die Flüssigkeit selbst zusammenhängt.

Diese Gleichung bildet den ersten grundlegenden Satz in der Theorie des Gleichgewichts von Flüssigkeiten. Der berühmte \textsc{Laplace} hat ihn bereits auf einem ganz anderen Weg als dem unseren gewonnen.

Wählen wir die Ebene, für die $z$ gleich der Konstanten in der Gleichung ist und die wir normale Horizontalebene (plan de niveau) nennen können, anstelle der Ebene, von der aus die Koordinaten $z$ gemessen wurden, so gilt
\[
z=-\alpha\alpha(\tfrac1R+\tfrac1{R'})
\]
und daraus ergeben sich unmittelbar die folgenden Folgerungen.

I. Schneidet die Normalebene irgendwo die freie Oberfläche $U$, so ist die Oberfläche in jedem Punkt der Schnittlinie notwendig konkav-konvex, und der größte Radius der Konvexität ist dem größten Radius der Konkavität gleich.

II. Oberhalb der Normalebene ist die Oberfläche entweder konkav-konkav oder, wo sie konkav-konvex ist, überwiegt die konkave Krümmung die konvexe.

III. Unterhalb der Normalebene ist die Oberfläche entweder konvex-konvex oder, wo sie konkav-konvex ist, überwiegt die konvexe Krümmung die konkave.

IV. Die freie Oberfläche $U$ kann nur dann einen ebenen Teil von endlicher Ausdehnung haben, wenn er horizontal ist und mit der Normalebene zusammenfällt.

\SourceLeaf{73}\Article{29}
Gilt die soeben aufgestellte Gleichung, so reduziert sich die Variation des Werts von $W$ auf
\[
\delta W=-\int\mathrm{d}P.\delta e.\cos(5,8)(\alpha\alpha\cos i-\alpha\alpha+2\beta\beta)
\]
Führen wir also einen Winkel $A$ so ein, dass
\[
\cos A=\frac{\alpha\alpha-2\beta\beta}{\alpha\alpha}\qquad\text{oder}\qquad\sin\tfrac12 A=\frac\beta\alpha
\]
so erhalten wir
\[
\delta W=\alpha\alpha\int\mathrm{d}P.\delta e.\cos(5,8).(\cos A-\cos i)
\]
wobei die Integration über die ganze Linie $P$ erstreckt wird. Wir müssen beachten, dass der Faktor $\cos(5,8)$ gleich $\sin(5,6)$ mit positivem oder negativem Vorzeichen ist, je nachdem, ob wir uns vorstellen, dass die Flüssigkeit bei ihrer virtuellen Bewegung am Element $\mathrm{d}P$ über die Grenze $P$ hinausfließt oder sich diesseits der Grenze zurückzieht. Daraus schließen wir leicht, dass im Gleichgewichtszustand im Allgemeinen überall $i=A$ gelten muss. Wäre nämlich auf einem Teil der Linie $P$ die Beziehung $i<A$ erfüllt, so würde eine virtuelle Bewegung der ersten Art auf diesem Teil bei unverändertem restlichen Teil der Grenze $P$ offenbar eine negative Variation von $W$ hervorrufen. Ebenso ergäbe sich eine negative Variation von $W$ durch eine virtuelle Bewegung der Flüssigkeit der zweiten Art, wenn auf irgendeinem Teil der Linie $P$ die Beziehung $i>A$ bestünde. Beide Annahmen widersprechen also der Bedingung des Minimums im Gleichgewicht.

Dies ist der zweite grundlegende Satz. Er geht auch in die Untersuchungen des berühmten \textsc{Laplace} ein, doch finden wir dort keine Herleitung aus dem Prinzip der Molekularkräfte.

%
\Article{30}
Der Satz des vorigen Artikels bedarf in einem besonderen Fall, den wir nicht stillschweigend übergehen dürfen, einer gewissen Abänderung. Wir haben nämlich stillschweigend vorausgesetzt, dass die Oberfläche des Gefäßes längs der ganzen Grenze $P$ stetig gekrümmt ist, sodass es in jedem Punkt dieser Grenze \textit{genau eine} Tangentialebene an die Gefäßoberfläche gibt. Wird die Stetigkeit der Krümmung an einem einzelnen Punkt der Linie $P$ unterbrochen, sei es durch eine Spitze an diesem Punkt oder durch eine Kante, die die Linie $P$ kreuzt, so sieht man leicht, dass unsere Folgerung dadurch unverändert bleibt. Anders verhält es sich, wenn die Stetigkeit der Krümmung auf einem endlichen Teil der Linie $P$ unterbrochen ist, also wenn die Gefäßoberfläche auf einem endlichen Teil der Linie $P$ oder sogar längs dieser ganzen Linie eine Kante aufweist. In jedem Punkt eines solchen Teils gibt es dann zwei Ebenen,
\SourceLeaf{74}die die Gefäßoberfläche berühren. Die eine gehört zum freien Teil der Gefäßoberfläche, die andere zum Teil $T$. Behalten wir also das Zeichen $i$ für den Winkel zwischen der ersten Ebene und der Tangentialebene an die Oberfläche $U$ bei und bezeichnen mit $k$ den Winkel zwischen dieser Tangentialebene und der zweiten Ebene, so gilt nicht mehr $i+k=180^0$. Die Summe ist größer oder kleiner, je nachdem, ob die Kante konvex oder konkav ist. Das Element der Variation $\delta W$ wird bei einer virtuellen Bewegung, bei der die Flüssigkeit über die Grenze $P$ hinausfließt, weiterhin ausgedrückt durch
\[
\alpha\alpha\mathrm{d}P.\delta e.\sin(5,6).(\cos A-\cos i)
\]
bei einer virtuellen Bewegung, bei der sich die Flüssigkeit diesseits der Grenze $P$ zurückzieht, ist das Element dieser Variation nun
\[
-\alpha\alpha\mathrm{d}P.\delta e.\sin(5,6).(\cos A+\cos k)
\]
Damit der Wert von $W$ keine negative Variation erfahren kann, darf der Wert von $\cos A-\cos i$ nicht negativ und der von $\cos A+\cos k$ nicht positiv sein. Es muss also gelten
\[
\begin{aligned}
&\text{entweder}\quad i=A,\qquad\text{entweder}\quad i>A\\
&\text{und entweder}\quad k=180^0-A,\qquad\text{entweder}\quad k>180^0-A
\end{aligned}
\]
Im Gleichgewichtszustand kann daher $i+k<180^0$ nicht eintreten. Gleichbedeutend damit ist, dass \textit{im Gleichgewichtszustand die Grenze der freien Flüssigkeitsoberfläche $U$ nicht über eine endliche Strecke auf einer konkaven Kante der Gefäßoberfläche liegen kann.} Fällt dagegen ein Teil dieser Grenze mit einer konvexen Kante zusammen, so ist für das Gleichgewicht notwendig und hinreichend, dass der Winkel zwischen den Tangentialebenen an die Flüssigkeit und an das Gefäß zwischen $A$ und $A+a$ (einschließlich) liegt, wenn er außerhalb der Flüssigkeit gemessen wird, oder zwischen $180^0-A$ und $180^0-A+a$, wenn er innerhalb der Flüssigkeit gemessen wird. Dabei bezeichnen wir mit $180^0-a$ allgemein den Winkel zwischen den beiden Ebenen, die die Gefäßoberfläche beiderseits der Kante im jeweiligen Punkt berühren, soweit dieser Winkel auf der Gefäßseite gemessen wird.

\Article{31}
Die Konstanten $\alpha\alpha$, $\beta\beta$, deren Verhältnis den Winkel $A$ bestimmt, hängen von den Funktionen $f,F$ ab und lassen sich in gewissem Sinne als Maße für die Stärke der Molekularkräfte auffassen, die die Teilchen der Flüssigkeit und des Gefäßes ausüben. Sind diese Funktionen so beschaffen, dass $fx,Fx$ in einem bestimmten, vom Abstand $x$ unabhängigen Verhältnis stehen, etwa wie $n$ zu $N$, so können wir offenbar setzen
\SourceLeaf{75}$\alpha\alpha:\beta\beta=cn:CN$. Das heißt, die Konstanten $\alpha\alpha$, $\beta\beta$ sind proportional zu den Anziehungskräften, die im gleichen Abstand zwei Moleküle gleichen Volumens ausüben, das eine aus der Flüssigkeit, das andere aus dem Gefäß. Nun wird der Winkel $A$ spitz, gleich einem rechten Winkel, stumpf oder gleich zwei rechten Winkeln, je nachdem, ob $\beta\beta<\frac12\alpha\alpha$, $\beta\beta=\frac12\alpha\alpha$, $\beta\beta>\frac12\alpha\alpha$ aber $<\alpha\alpha$ oder $\beta\beta=\alpha\alpha$ gilt. Unter dieser Annahme, die zwar unbegründet sein mag, aber dem Wahrscheinlichen nicht widerspricht, müssen wir sagen, dass der erste Fall eintritt, wenn die gegenseitige Anziehung der Flüssigkeitsteile größer ist als das Doppelte der Anziehung der Gefäßteile auf die Flüssigkeit. Der zweite Fall tritt ein, wenn die erste Anziehung doppelt so groß ist wie die zweite. Der dritte tritt ein, wenn die erste Anziehung zwar größer als die zweite, aber kleiner als deren Doppeltes ist. Der vierte tritt schließlich ein, wenn beide Anziehungen gleich sind. Ein Beispiel für den ersten Fall ist Quecksilber in Glasgefäßen.

%
\Article{32}
Wie groß ist aber der Winkel $A$, wenn die Anziehung des Gefäßes größer ist als die gegenseitige Anziehung der Flüssigkeitsteile? Der imaginäre Wert, den für $\beta\beta>\alpha\alpha$ die Formel $\sin\frac12 A=\frac\beta\alpha$ dem Winkel $A$ zuweist, zeigt bereits, dass eine der zugrunde liegenden Annahmen in diesem Fall unzulässig ist. Tatsächlich lässt sich, wenn $\beta\beta>\alpha\alpha$, die Annahme einer \textit{Begrenzung} der Oberfläche $T$ mit der Bedingung eines Minimums der Funktion $W$ nicht vereinbaren. Wo man die Grenze auch ansetzt, denke man sich jenseits davon einen sehr dünnen Flüssigkeitsfilm ausgebreitet, sodass $T$ um $T'$ und demnach $U$ um annähernd ebenso viel zunimmt. Der Wert der Funktion $W$ ändert sich dann offenbar um einen Betrag, der der negativen Größe $-(2\beta\beta-2\alpha\alpha)T'$ bis auf einen unmerklichen Unterschied gleich ist. Der Wert von $W$ kann sogar weiter abnehmen, bis $T'$ die ganze übrige Gefäßoberfläche bedeckt. Der Wert $-(2\beta\beta-2\alpha\alpha)T'$ für die Änderung ist umso genauer, je kleiner man die Dicke annimmt. Solange es nur um den Wert des Ausdrucks $W$ geht, spricht nichts dagegen, sich die Dicke bis zum Verschwinden vermindert zu denken. Ein Film von verschwindender Dicke, die man von einer unmerklichen Dicke sorgfältig unterscheiden muss, wäre jedoch eine bloße mathematische Fiktion. Die dieser Fiktion entsprechende Gestalt des Raumbereichs $s$ wäre tatsächlich dieselbe wie diejenige, für die $W$ im Fall $\beta\beta=\alpha\alpha$ einen kleinsten Wert annimmt.

In unserer physikalischen Aufgabe verhält es sich etwas anders. Damit Gleichgewicht möglich ist, muss ein solcher zusätzlicher Film eine bestimmte, wenn auch unmerkliche Dicke haben. Ist ein solcher Teil vorhanden, so ist der Ausdruck $W$ unvollständig, wie wir in Artikel 18 gezeigt haben. Bezeichnen wir den vom Film bedeckten Teil des Gefäßes mit $T'$
\SourceLeaf{76}und seine Dicke in einem beliebigen Punkt mit $\rho$, so sind zum Ausdruck $\Omega$ noch die folgenden Terme hinzuzufügen
\[
\pi cc\int\theta'\rho.\mathrm{d}T'-\pi cC\int\Theta'\rho.\mathrm{d}T'
\]
und damit zum Wert von $W$ diese
\[
\begin{gathered}
\frac{\pi C}g\int\Theta'\rho.\mathrm{d}T'-\frac{\pi c}g\int\theta'\rho.\mathrm{d}T'\\
=\int\mathrm{d}T'.\left(\frac{2\beta\beta}{\Theta0}.\Theta'\rho-\frac{2\alpha\alpha}{\theta0}.\theta'\rho\right)
\end{gathered}
\]
Da also der Wert von $W$ durch das Hinzukommen dieses Films bereits die Änderung $(2\beta\beta-2\alpha\alpha)T'$ erfahren hat, beträgt die gesamte Änderung, die zu dem ohne den Film geltenden Wert von $W$ hinzuzufügen ist,
\[
-2\int\mathrm{d}T'.\left[\beta\beta\left(1-\frac{\Theta'\rho}{\Theta0}\right)-\alpha\alpha\left(1-\frac{\theta'\rho}{\theta0}\right)\right]
\]
Wegen $\theta'0=\theta0$ und $\Theta'0=\Theta0$ wäre diese Änderung bei verschwindender Dicke null. Da aber $\theta'\rho$ und $\Theta'\rho$ bei wachsender Dicke $\rho$ sehr rasch abnehmen und bereits für einen unmerklichen Wert von $\rho$ unmerklich werden, nähert sich diese Änderung sehr rasch dem Wert $-(2\beta\beta-2\alpha\alpha)T'$. Im Gleichgewichtszustand der Flüssigkeit muss sie diesem Wert bis auf einen unmerklichen Unterschied gleich sein, damit der Wert des korrigierten Ausdrucks $W$ keine weitere merkliche Abnahme erfahren kann. Eine vollständige Untersuchung des Gesetzes, dem die Dicke $\rho$ folgen muss, würde eine eingehendere Rechnung erfordern. Dabei verweilen wir hier jedoch nicht, weil sie ohne Kenntnis der Funktionen $f,F$, von denen die Funktionen $\theta',\Theta'$ abhängen, und aus den in Artikel 34 anzugebenden Gründen wenig ergiebig erscheinen könnte. Zur Untersuchung des Hauptteils der Flüssigkeit, also des Teils, dessen Abmessungen sämtlich merklich sind, genügt es in unserem Fall mit $\beta\beta>\alpha\alpha$, sich das Gefäß in der Nähe der Grenze des Hauptteils \textit{benetzt} zu denken. Es ist also von einem Flüssigkeitsfilm bedeckt, dessen Dicke zwar unmerklich ist, aber groß genug, dass $\theta'\rho$ und $\Theta'\rho$ vernachlässigt werden können. Die Funktion, die im Gleichgewichtszustand ein Minimum sein muss, lautet dann
\[
\int z\mathrm{d}s-2(\beta\beta-\alpha\alpha)(T+T')-\alpha\alpha T+\alpha\alpha U
\]
wobei $T,U$ nur auf den Hauptteil der Flüssigkeit bezogen werden. Offenbar stimmt also die Variation dieser Funktion infolge einer virtuellen Änderung der Gestalt des Hauptteils der Flüssigkeit, bei der die Summe $T+T'$ unverändert bleibt, mit der Variation des Ausdrucks
\SourceLeaf{77}%
\[
\int z\mathrm{d}s-\alpha\alpha T+\alpha\alpha U
\]
überein, also genau des Ausdrucks, der im Fall $\beta\beta=\alpha\alpha$ ein Minimum sein muss. Daraus schließen wir, dass die Gleichgewichtsform der Flüssigkeit in einem Gefäß, für das $\beta\beta>\alpha\alpha$ gilt, mit der Gleichgewichtsform derselben Flüssigkeit in einem Gefäß übereinstimmt, für das $\beta\beta=\alpha\alpha$ gilt. Der Unterschied besteht darin, dass sie im ersten Fall im strengen Gleichgewicht in einen Film von unmerklicher Dicke auslaufen muss. Der berühmte \textsc{Laplace} hat übrigens bereits darauf hingewiesen, dass im ersten Fall ein mit einem Flüssigkeitsfilm von unmerklicher Dicke bedecktes Gefäß einem Gefäß gleichwertig ist, dessen Teilchen auf die Flüssigkeit dieselbe Anziehungskraft ausüben wie die Flüssigkeitsteile aufeinander.

Daraus ergibt sich unmittelbar die Änderung, die an den Aussagen in Artikel 18 über den Anstieg von Flüssigkeiten in senkrechten Kapillarröhren vorzunehmen ist. Gilt $\beta\beta>\alpha\alpha$, so ist in den dort angegebenen Formeln $\alpha\alpha$ anstelle von $\beta\beta$ einzusetzen.

\Article{33}
Im Fall $\beta\beta<\alpha\alpha$ kann das Gefäß nicht von einem Flüssigkeitsfilm unmerklicher Dicke benetzt werden, wenn das Gesetz der Funktionen $\theta',\Theta'$ so beschaffen ist, dass der Wert der Funktion
\[
\alpha\alpha\left(1-\frac{\theta'\rho}{\theta'0}\right)-\beta\beta\left(1-\frac{\Theta'\rho}{\Theta'0}\right)
\]
für die wir der Kürze halber $Q\rho$ schreiben, stetig zunimmt, wenn $\rho$ vom Wert $0$ zu einem merklichen Wert fortschreitet. Bei diesem Verhalten der Funktion $Q\rho$ würde das Vorhandensein eines solchen Films offenbar der Bedingung des Minimums widersprechen. Dieses Verhalten ergibt sich unmittelbar aus der in Artikel 31 besprochenen Annahme, nach der $fx,Fx$ in einem bestimmten, von $x$ unabhängigen Verhältnis stehen. Daraus folgt nämlich auch $\frac{\theta'\rho}{\theta'0}=\frac{\Theta'\rho}{\Theta'0}$ und somit $Q\rho=(\alpha\alpha-\beta\beta)(1-\frac{\theta'\rho}{\theta'0})$. Folgten aber die Funktionen $f,F$ verschiedenen Gesetzen, so wäre es nicht unmöglich, dass der Wert von $\frac{\theta'\rho}{\theta'0}$ rascher abnähme als der von $\frac{\Theta'\rho}{\Theta'0}$ und die Funktion $Q\rho$ im Bereich der unmerklichen Werte von $\rho$ zunächst negativ würde und dann, nachdem sie ihren kleinsten Wert, also ihr negatives Extrem, erreicht hätte, durch den Wert $0$ wieder bis zu ihrer positiven Grenze $\alpha\alpha-\beta\beta$ anstiege. In einem solchen Fall würde das Gleichgewicht tatsächlich einen unmerklichen Film erfordern, dessen Dicke im Allgemeinen so groß sein müsste, dass $Q\rho$ sich von seinem kleinsten Wert nicht merklich unterscheidet. Bezeichnen wir diesen Wert mit $-\beta'\beta'$, so gilt $\beta'\beta'<\beta\beta$. Die Gestalt des Hauptteils der Flüssigkeit bestimmt sich dann genauso wie in einem Gefäß, für das anstelle der Größe $\beta\beta$ die Größe $\beta'\beta'$ einzusetzen wäre. Das heißt, der Winkel zwischen der Ebene,
\SourceLeaf{78}die die freie Flüssigkeitsoberfläche an der Grenze des Hauptteils berührt, und der Gefäßwand ist $=2\operatorname{arc.}\sin\frac{\beta'}{\alpha'}$. Da es aber sehr zweifelhaft ist, ob ein solcher Fall in der Natur vorkommt, scheint es überflüssig, länger dabei zu verweilen.

%
\Article{34}
Es würde von unserem gegenwärtigen Vorhaben wegführen, von den hier aufgestellten allgemeinen Grundsätzen zu einzelnen Erscheinungen überzugehen. Das gilt besonders, weil diese Grundsätze ihrem Wesen nach mit der Theorie übereinstimmen, mit der der berühmte \textsc{Laplace} bereits sehr viele Erscheinungen des Flüssigkeitsgleichgewichts mit gleichem Geschick und Erfolg erklärt hat. Es bleibt gewiss ein weites Feld, das eine reiche neue Ernte verspricht. Sie sei jedoch künftigen Arbeiten vorbehalten. Angebracht ist es dagegen, einige Bemerkungen hinzuzufügen, die entweder neues Licht auf den Gegenstand werfen oder eine falsche Deutung verhindern können.

I. Unsere Theorie erhebt keinen Anspruch darauf, die Gleichgewichtsform mathematisch genau zu bestimmen. Sie begnügt sich damit, eine Gestalt zu bestimmen, von der die wahre Gleichgewichtsform nicht um einen merklichen Betrag abweichen kann. Es wäre ein Irrtum, dies einer Unvollkommenheit der Theorie zuzuschreiben. Sie hat vollständig geleistet, was sich leisten lässt, solange das Gesetz der molekularen Anziehung unbekannt ist. Im Gleichgewichtszustand muss die Funktion $\Omega$ genau ein Maximum sein und folglich die Funktion
\[
\frac{2\pi cs\psi0}g-\frac\Omega{gc}
\]
ein Minimum. Wegen der Beschaffenheit der molekularen Anziehung ist diese Funktion zwar nicht genau gleich der Funktion $W$, weicht aber nur unmerklich von ihr ab. Die Gestalt, für die $W$ ein Minimum wird, ist also nicht die genaue Gleichgewichtsform. Der Unterschied muss jedoch unmerklich sein, insofern jede merkliche Änderung dieser Gestalt einen merklich größeren Wert der Funktion $W$ ergeben würde. Damit ist offenbar ein merklicher Unterschied in der Krümmung der Oberfläche möglich, sofern er sich auf einen unmerklichen Teil der Oberfläche beschränkt. Bei der genauen Gleichgewichtsform darf man daher den oben mit $A$ bezeichneten konstanten Winkel nur in einem nicht messbaren Abstand vom Gefäß als Neigung der Flüssigkeitsoberfläche gegen die Gefäßwand auffassen, und nicht unmittelbar an der Berührungsstelle. Anders gesagt, an der Grenze des Bereichs, in dem die Anziehung des Gefäßes merklich ist, stimmt die Neigung bis auf einen unmerklichen Unterschied mit dem Wert von $A$ überein, wie der berühmte \textsc{Laplace} bereits richtig bemerkt hat.

\SourceLeaf{79}II. Man muss die Gleichgewichtsform sorgfältig von der Gestalt im Ruhezustand unterscheiden. Befindet sich eine Flüssigkeit im Gleichgewicht, so wird sie gewiss darin verharren. Weicht ihre Gestalt aber etwas von der Gleichgewichtsform ab, so kann die Flüssigkeit dennoch in Ruhe bleiben oder, wenn sie sich bewegt, schon vor Erreichen des Gleichgewichts zur Ruhe kommen. Ebenso ist beispielsweise ein Würfel, den man einfach auf eine horizontale Ebene setzt, im Gleichgewicht. Er kann aber auch auf einer geneigten Ebene ruhen, wenn Reibung die Bewegung verhindert. Eine Flüssigkeit in einem Zustand, für den $W$ einen kleinsten Wert hat, wird also gewiss ruhen. Befindet sie sich dagegen in einem anderen Zustand, etwa wenn $W$ abnehmen kann, so geht sie aus diesem Zustand nur insoweit in den Gleichgewichtszustand über, als Reibung sie daran nicht hindert. In dieser Hinsicht unterscheiden sich die beiden Gleichgewichtsbedingungen wesentlich. Die erste Grundgleichung (Artikel 28) hängt nicht davon ab, ob sich die Grenze $P$ verschieben kann. Sie ist also auch dann für die Bedingung des Minimums notwendig, wenn man die Grenze als fest voraussetzt. Soweit die Flüssigkeit vollkommen frei fließen kann, sodass ein Teil frei über einen anderen gleiten kann, sobald auch nur die kleinste Kraft eine Bewegung verlangt, wird sie sich dieser Bedingung notwendig anpassen. Beim zweiten Grundsatz (Artikel 29) liegen die Dinge ganz anders. Er hängt wesentlich von der vollkommenen Beweglichkeit der Grenze $P$ auf der Gefäßoberfläche ab. Die Bedingung, dass der Wert von $W$ ein Minimum ist, verlangt durchaus die Gleichung $i=A$. Hat sich aber die Flüssigkeitsoberfläche dem ersten Grundsatz angepasst, ohne dass der Winkel $i$ schon seinen Normalwert und damit $W$ seinen absoluten Kleinstwert erreicht hat, so ist der Übergang zum vollkommenen Gleichgewicht nur durch eine Verschiebung der Grenze $P$ möglich, also durch eine Bewegung der Flüssigkeit an der Berührungsstelle mit dem Gefäß. Einer solchen Bewegung kann die Reibung entgegenstehen. Daraus wird verständlich, warum wir bei Versuchen mit denselben Körpern so große Unterschiede im Wert des Winkels $i$ antreffen. Ebenso wird sich im Fall $\beta\beta>\alpha\alpha$ eine Flüssigkeit in einem Gefäß, dessen Wände bereits benetzt sind, nach dem Gleichgewichtsgesetz einstellen, dem zufolge für den Hauptteil der Flüssigkeit $i=180^0$ gelten muss. Sind dagegen die Gefäßwände außerhalb der Flüssigkeit noch trocken, so kann eine Flüssigkeit, die von einem Zustand außerhalb des Gleichgewichts ausgeht und sich auf den trockenen Gefäßwänden ausbreitet, bereits zur Ruhe kommen, bevor der Winkel $i$ den Wert $180^0$ erreicht hat. Das erklärt zugleich, warum die Kapillarerscheinungen von Flüssigkeiten, die einer Benetzung nicht entgegenstehen, in trockenen Röhren so große Unregelmäßigkeiten zeigen und der Anstieg sehr oft viel geringer ist als in schon benetzten Röhren, in denen wir stets die schönste Übereinstimmung mit der Theorie sehen.

\expandafter\def\csname HistoricalNoteText7\endcsname{Es ist zu beachten, dass die Größe, die der berühmte \textsc{Laplace} mit $H$ bezeichnet, mit unserem $\pi c\theta0$ übereinstimmt. Sein $a$ bezeichnet daher dasselbe, was in unserer Schreibweise $\frac{g}{\pi c\theta0}$ oder $\frac1{2\alpha\alpha}$ ist.}%
\SourceLeaf{80}III. Das Verhältnis der Konstanten $\alpha,\beta$ lässt sich aus den Erscheinungen nicht ableiten, wenn $\beta$ größer als $\alpha$ ist. Denn in diesem Fall unterscheidet sich die Gestalt derselben Flüssigkeit in Gefäßen gleicher Form aus verschiedenen Materialien nur hinsichtlich des nicht messbaren Films, der das Gefäß benetzt. Ist dagegen $\beta$ kleiner als $\alpha$, so lässt sich das Verhältnis dieser Konstanten mithilfe des Winkels $i$ zwar bestimmen, doch ist aus den eben genannten Gründen kaum große Genauigkeit zu erwarten. Für Quecksilber in Glasgefäßen setzte der berühmte \textsc{Laplace} den Winkel $i=43^0\,12'$ an.

Die Konstante $\alpha$ lässt sich viel genauer bestimmen, besonders wenn wir Gefäße verwenden können, die sich benetzen lassen. Für Wasser bei einer Temperatur von $8{,}5$ Grad auf dem hundertteiligen Thermometer ist nach den vom berühmten \textsc{Laplace} angeführten Versuchen anzusetzen\HistoricalNote{7}
\[
\begin{aligned}
\alpha\alpha&=7{,}5675\ \text{Quadratmillimeter, oder}\\
\alpha&=2{,}7509\ \text{Millimeter}
\end{aligned}
\]
Für Weingeist mit dem spezifischen Gewicht $=0{,}81961$ bei derselben Temperatur gilt
\[
\begin{aligned}
\alpha\alpha&=3{,}0441\ \text{Quadratmillimeter, oder}\\
\alpha&=1{,}7447\ \text{Millimeter}
\end{aligned}
\]
Für Terpentinöl bei einer Temperatur von $8$ Grad gilt
\[
\begin{aligned}
\alpha\alpha&=3{,}305\ \text{Quadratmillimeter, oder}\\
\alpha&=1{,}818\ \text{Millimeter}
\end{aligned}
\]
Für Quecksilber bei einer Temperatur von $10$ Grad dürfen wir, bis neue Versuche größere Genauigkeit liefern, ansetzen
\[
\begin{aligned}
\alpha\alpha&=3{,}25\ \text{Quadratmillimeter, oder}\\
\alpha&=1{,}803\ \text{Millimeter}
\end{aligned}
\]
Im Übrigen ist es wahrscheinlich, dass die Temperatur den Wert der Konstanten $\alpha\alpha$ nur insoweit beeinflusst, als die Dichte von ihr abhängt. Nach dieser Annahme ist der Wert von $\alpha\alpha$ also proportional zur Dichte.

\SourceLeaf{81}Diese Werte wurden aus dem Anstieg oder der Absenkung von Flüssigkeiten in Kapillarröhren erschlossen. Es ist jedoch sehr schwierig, die Durchmesser dieser Röhren genau zu messen, und noch schwieriger, sich zu vergewissern, dass ihre Querschnitte kreisförmig sind. Viel größere Genauigkeit versprechen Versuche über Durchmesser und Volumina großer Quecksilbertropfen, die auf einer horizontalen Platte oder auf einer Platte von sehr geringer bekannter Krümmung ruhen. Solche Versuche haben die Physiker \textsc{Segner} und \textsc{Gay-Lussac} bereits angestellt. Dasselbe gilt bei Flüssigkeiten, die Glasgefäße benetzen, für Versuche über die Abmessungen großer Luftblasen in Gefäßen, die oben mit einem benetzten Deckel verschlossen sind, der eben und horizontal oder nach einem bekannten Radius leicht gekrümmt ist. Wir laden die Physiker ein, diese Versuche anzustellen.

IV. Um den dieser Abhandlung gesetzten Rahmen nicht zu überschreiten, mussten wir die Anwendung unserer allgemeinen Grundsätze hier auf den einfachsten Fall beschränken, in dem eine einzige Flüssigkeit in einem starren Gefäß betrachtet wird. Es steht jedoch nichts im Wege, der Theorie ihre volle Allgemeinheit zu geben, sodass sie auch das Problem mehrerer Flüssigkeiten im selben Gefäß und den Fall umfasst, dass außerdem ganz oder teilweise freie starre Körper in die Flüssigkeit eintauchen. Eine ausführlichere Darstellung dieser Fragen müssen wir uns aber für eine andere Gelegenheit vorbehalten.
\fancyhead[L]{\small ERDMAGNETISMUS}
\clearpage
\thispagestyle{empty}\SourceLeaf{83}
\pdfbookmark[0]{Die Intensität der erdmagnetischen Kraft in absoluten Einheiten}{de-magnetism-title}\hypertarget{de-magnetism-title}{}\zlabel{de-magnetism-title}
\begin{center}
\vspace*{.6in}
{\large DIE INTENSITÄT\par}
\bigskip
{\Large DER ERDMAGNETISCHEN KRAFT\par}
\bigskip
{\large IN ABSOLUTEN EINHEITEN.\par}
\vspace{.4in}
ABHANDLUNG\par
\vspace{.4in}
{\small VON\par}
\bigskip
CARL FRIEDRICH GAUSS\par
\vspace{.4in}
{\small VORGETRAGEN IN DER SITZUNG DER GESELLSCHAFT AM 15. DEZEMBER 1832.\par}
\vfill
\rule{.8\textwidth}{.3pt}\par
\medskip
{\small Commentationes societatis regiae scientiarum Gottingensis recentiores. Bd. \textsc{viii}.\par}
Göttingen \textsc{mdcccxli}.\par
\medskip
\rule{.8\textwidth}{.3pt}\par
\end{center}
\clearpage
%
\SourceLeaf{85}
\fancyhead[L]{\small Die erdmagnetische Kraft in absoluten Einheiten}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{de-magnetism-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\pdfbookmark[0]{Die Intensität der erdmagnetischen Kraft in absoluten Einheiten}{de-magnetism-body}\hypertarget{de-magnetism-body}{}\zlabel{de-magnetism-body}
\par\medskip
\centerline{DIE INTENSITÄT}
\centerline{DER ERDMAGNETISCHEN KRAFT}
\centerline{IN ABSOLUTEN EINHEITEN.}
\medskip
Zur vollständigen Bestimmung der erdmagnetischen Kraft an einem gegebenen Ort sind drei Elemente erforderlich. Das erste ist die Deklination, also der Winkel zwischen der Ebene, in der die Kraft wirkt, und der Meridianebene. Das zweite ist die Neigung ihrer Richtung zur Horizontalebene. Das dritte ist die Intensität. Die Deklination ist bei allen Anwendungen in der Schifffahrt und Geodäsie als das wichtigste Element anzusehen. Sie hat die Beobachter und Physiker von Anfang an beschäftigt, und seit einem Jahrhundert widmen sie auch der Inklination unablässig ihre Aufmerksamkeit. Dagegen blieb das dritte Element, die Intensität, bis in die jüngere Zeit völlig unbeachtet, obwohl es wissenschaftlich ebenso sehr der Untersuchung wert ist. Dem bedeutenden \textsc{Humboldt} gebührt neben seinen vielen anderen Verdiensten auch das Verdienst, dass er als einer der Ersten diesem Gegenstand seine Aufmerksamkeit zuwandte. Auf seinen Reisen sammelte er zahlreiche Beobachtungen zur relativen Intensität des Erdmagnetismus, aus denen hervorging, dass diese Intensität auf dem Weg vom magnetischen Äquator zum Pol stetig zunimmt. Sehr viele Physiker sind den Spuren dieses Naturforschers gefolgt und haben bereits so viele Bestimmungen zusammengetragen, dass der hervorragende und um den Erdmagnetismus hochverdiente \textsc{Hansteen} vor Kurzem den Entwurf einer Weltkarte mit isodynamischen Linien veröffentlichen konnte.

Ihr Verfahren besteht darin, die Zeit zu beobachten, in der dieselbe Magnetnadel an verschiedenen Orten dieselbe Anzahl von Schwingungen ausführt, oder die Anzahl der Schwingungen im selben Zeitintervall zu beobachten. Dabei wird die Intensität dem Quadrat der Anzahl der Schwingungen in einer gegebenen Zeit proportional gesetzt. So werden die Gesamtintensitäten miteinander verglichen, wenn eine in ihrem Schwerpunkt aufgehängte Inklinationsnadel um eine zum magnetischen Meridian senkrechte horizontale Achse schwingt. Die Intensitäten der horizontalen Kraft werden verglichen, wenn eine horizontale Nadel um eine \SourceLeaf{86}vertikale Achse schwingt. Die zweite Beobachtungsweise ist genauer, und aus ihren Ergebnissen lassen sich bei bekannten Inklinationen leicht die Gesamtintensitäten ermitteln.

Das Verfahren beruht offensichtlich auf der Annahme, dass die Verteilung des freien Magnetismus in den Teilchen der für einen solchen Vergleich verwendeten Nadel bei den einzelnen Versuchen unverändert geblieben ist. Hätte nämlich die Magnetkraft der Nadel im Laufe der Zeit etwas nachgelassen, so würde die Nadel gerade deshalb später langsamer schwingen. Ein Beobachter, der von dieser Änderung nichts weiß, würde der Intensität des Erdmagnetismus am späteren Ort einen zu kleinen Wert zuschreiben. Erstrecken sich die Versuche über einen mäßig langen Zeitraum und verwendet man eine sorgfältig magnetisierte Nadel aus gut gehärtetem Stahl, so ist eine erhebliche Schwächung kaum zu befürchten. Die Unsicherheit verringert sich zudem, wenn mehrere Nadeln für die Vergleiche verwendet werden. Schließlich gewinnt die Annahme an Glaubwürdigkeit, wenn sich nach der Reise am ersten Ort zeigt, dass sich die Schwingungsdauer der Nadel nicht geändert hat. Doch welche Vorkehrungen man auch trifft, eine allmähliche Schwächung der Magnetkraft der Nadel ist kaum zu vermeiden. Eine solche Übereinstimmung ist daher nach längerer Abwesenheit selten zu erwarten. Beim Vergleich der Intensitäten für weit voneinander entfernte Orte der Erde wird man deshalb meist nicht die Genauigkeit und Sicherheit erreichen, die man anstreben muss.

Dieser Nachteil fällt weniger ins Gewicht, solange es nur um den Vergleich gleichzeitiger oder zeitlich nahe beieinanderliegender Intensitäten geht. Die Erfahrung hat jedoch gezeigt, dass sich Deklination und Inklination an einem gegebenen Ort fortwährend ändern und dass diese Änderungen nach vielen Jahren sehr groß werden. Es kann daher kein Zweifel daran bestehen, dass auch die Intensität des Erdmagnetismus ähnlichen, gleichsam säkularen Änderungen unterliegt. Gerade für \textit{diese} Frage ist das Verfahren offenkundig völlig wirkungslos. Dennoch wäre es für den Fortschritt der Naturwissenschaft höchst wünschenswert, gerade diese sehr wichtige Frage möglichst vollständig zu erhellen. Das kann gewiss nur gelingen, wenn das rein vergleichende Verfahren durch eines ersetzt wird, das von zufälligen Unterschieden der Nadeln völlig unabhängig ist und die Intensität des Erdmagnetismus auf feste Einheiten und absolute Maße zurückführt.

Die theoretischen Grundsätze, auf denen ein solches seit Langem gewünschtes Verfahren beruhen muss, lassen sich leicht aufstellen. Die Anzahl der Schwingungen, die die Nadel in einer gegebenen Zeit ausführt, hängt sowohl von der Intensität des Erdmagnetismus als auch von der Beschaffenheit der Nadel ab, nämlich vom statischen Moment der in ihr enthaltenen Elemente des freien Magnetismus und von ihrem Trägheitsmoment. Da sich dieses Trägheitsmoment \SourceLeaf{87}ohne Schwierigkeit bestimmen lässt, liefert uns die Beobachtung der Schwingungen offenbar das Produkt aus der Intensität des Erdmagnetismus und dem statischen Moment des Magnetismus der Nadel. Die beiden Größen lassen sich nur trennen, wenn wir Beobachtungen anderer Art heranziehen, in denen sie anders miteinander verknüpft sind. Dazu nehme man eine zweite Nadel hinzu und setze sie sowohl der Wirkung des Erdmagnetismus als auch der des Magnetismus der ersten Nadel aus, um das Verhältnis dieser beiden Wirkungen zu ermitteln. Beide Wirkungen hängen zwar von der Verteilung des freien Magnetismus in der zweiten Nadel ab. Die zweite hängt außerdem von der Beschaffenheit der ersten Nadel, vom Abstand der Mittelpunkte, von der Lage ihrer Verbindungslinie gegenüber den magnetischen Achsen beider Nadeln und schließlich vom Gesetz der magnetischen Anziehung und Abstoßung ab. Der unvergessliche \textsc{Tobias Mayer} hatte als Erster vermutet, dass dieses Gesetz insofern mit dem Gravitationsgesetz übereinstimmt, als auch diese Wirkungen umgekehrt proportional zum Quadrat der Entfernung abnehmen. Die Versuche der bedeutenden Physiker \textsc{Coulomb} und \textsc{Hansteen} haben dieser Vermutung große Wahrscheinlichkeit verliehen, und die neuesten Versuche erheben sie über jeden Zweifel. Man muss jedoch sorgfältig darauf achten, dass sich dieses Gesetz auf die einzelnen Elemente des freien Magnetismus bezieht. Die Gesamtwirkung eines magnetisierten Körpers verhält sich ganz anders. Bei sehr großen Entfernungen wird sie, wie sich aus eben diesem Gesetz herleiten lässt, dem Kehrwert der dritten Potenz der Entfernung annähernd proportional. Die mit der dritten Potenz der Entfernung multiplizierte Wirkung der Nadel nähert sich somit bei stetig wachsender Entfernung und sonst gleichen Umständen asymptotisch einem konstanten Wert. Drückt man die Entfernungen mit einer beliebig gewählten Länge als Einheit durch Zahlen aus, so hat dieser Wert dieselbe Dimension wie die Wirkung der Erdkraft und lässt sich mit ihr vergleichen. Der Grenzwert dieses Verhältnisses ist durch geeignete Anordnung und Durchführung der Versuche zu bestimmen. Da er nur das statische Moment des Magnetismus der ersten Nadel enthält, erhält man damit den Quotienten aus diesem Moment und der Intensität der Erdkraft. Vergleicht man ihn mit dem zuvor ermittelten Produkt dieser Größen, so lässt sich das statische Moment eliminieren, und man erhält den Wert der Intensität des Erdmagnetismus.

Um die Wirkungen des Erdmagnetismus und der ersten Nadel auf die zweite Nadel im Versuch zu untersuchen, stehen zwei Wege offen. Wir können die zweite Nadel entweder in Bewegung oder im Gleichgewicht beobachten. Beim ersten Verfahren werden ihre Schwingungen beobachtet, während sich die Wirkung des Erdmagnetismus mit der Wirkung der ersten Nadel verbindet. Die erste Nadel wird in geeignetem Abstand so angebracht, dass ihre Achse in dem magnetischen Meridian liegt, der durch den Mittelpunkt der schwingenden Nadel geht. Die Schwingungen werden so beschleunigt oder verzögert, je nachdem, ob befreundete oder feindliche Pole \SourceLeaf{88}einander zugekehrt sind. Man kann die Schwingungsdauern für die beiden Lagen der ersten Nadel miteinander vergleichen oder die Schwingungsdauer für eine der beiden Lagen mit derjenigen, die sich bei entfernter erster Nadel allein unter der Wirkung des Erdmagnetismus ergibt. Daraus ergibt sich das Verhältnis dieser Kraft zur Wirkung der ersten Nadel. Beim zweiten Verfahren stellt man die erste Nadel so auf, dass die Richtung der Kraft, die sie im Bereich der frei aufgehängten zweiten Nadel ausübt, mit dem magnetischen Meridian einen Winkel, etwa einen rechten, bildet. Die zweite Nadel wird dadurch aus dem magnetischen Meridian abgelenkt, und aus der Größe der Ablenkung lässt sich das Verhältnis der erdmagnetischen Kraft zur Wirkung der ersten Nadel erschließen.

Das erste Verfahren stimmt im Wesentlichen mit dem überein, das der bedeutende \textsc{Poisson} vor einigen Jahren vorgeschlagen hat. Doch die Versuche, die einige Physiker nach seiner Anleitung unternommen haben und die mir bekannt geworden sind, sind entweder ganz fehlgeschlagen oder haben nur eine grobe Annäherung ergeben.

Die Hauptschwierigkeit ergibt sich aus Folgendem. Aus den in mäßigen Entfernungen beobachteten Wirkungen der Nadel muss ein Grenzwert berechnet werden, der sich auf eine gleichsam unendlich große Entfernung bezieht. Je mehr Unbekannte zu eliminieren sind, die von der individuellen Beschaffenheit der Nadeln abhängen, desto mehr werden die dafür erforderlichen Eliminationen durch die kleinsten Beobachtungsfehler gestört, ja sogar unbrauchbar gemacht. Die Anzahl der Unbekannten lässt sich aber nur dann auf sehr wenige verringern, wenn die Wirkungen in Entfernungen beobachtet wurden, die im Verhältnis zur Länge der Nadeln hinreichend groß sind, sodass die Wirkungen selbst schon sehr klein geworden sind. Um so kleine Wirkungen genau zu messen, reichen die bisher verwendeten praktischen Hilfsmittel jedoch nicht aus.

Ich sah daher, dass ich vor allem neue Hilfsmittel entwickeln musste, mit denen ich sowohl die Schwingungsdauern als auch die Richtungen der Nadeln mit weit größerer Genauigkeit als bisher beobachten und messen konnte. Die dazu unternommenen und mehrere Monate fortgesetzten Arbeiten, bei denen mich der hervorragende \textsc{Weber} auf vielfältige Weise unterstützte, führten zum gewünschten Ziel, erfüllten die Erwartungen und übertrafen sie bei Weitem. Um die Genauigkeit der Versuche der Genauigkeit astronomischer Beobachtungen gleichzubringen, fehlt nur noch ein Ort, der vor dem Einfluss von Eisen in der Nähe und vor Luftbewegungen völlig geschützt ist. Es stehen zwei Geräte zur Verfügung, die sich ebenso durch ihre Einfachheit wie durch die Genauigkeit auszeichnen, die sie bieten. Ihre Beschreibung muss ich mir für eine andere Gelegenheit vorbehalten. In dieser Abhandlung lege ich den Physikern die Versuche vor, die wir zur Bestimmung der Intensität des Erdmagnetismus bisher in unserer Sternwarte durchgeführt haben.
%
\SourceLeaf{89}
\Article{1}
Zur Erklärung der magnetischen Erscheinungen setzen wir zwei magnetische Flüssigkeiten voraus. Mit den Physikern nennen wir die eine die nördliche, die andere die südliche. Wir nehmen an, dass die Elemente der einen Flüssigkeit die der anderen anziehen, dass sich dagegen je zwei Elemente derselben Flüssigkeit gegenseitig abstoßen und dass beide Wirkungen umgekehrt proportional zum Quadrat der Entfernung sind. Weiter unten wird sich zeigen, dass unsere eigenen Beobachtungen die Richtigkeit dieses Gesetzes vollständig bestätigen.

Diese Flüssigkeiten treten für sich allein nicht in Erscheinung, sondern nur in Verbindung mit den wägbaren Teilchen von Körpern, die Magnetismus annehmen können. Ihre Wirkungen äußern sich darin, dass sie diese Teilchen zur Bewegung antreiben oder die Bewegung verhindern oder verändern, die andere auf die Teilchen wirkende Kräfte, etwa die Schwerkraft, hervorrufen würden.

Die Wirkung einer gegebenen Menge magnetischer Flüssigkeit auf eine gegebene Menge derselben oder der anderen Flüssigkeit in einer gegebenen Entfernung lässt sich demnach mit einer gegebenen bewegenden Kraft vergleichen, also mit der Wirkung einer gegebenen beschleunigenden Kraft auf eine gegebene Masse. Da wir die magnetischen Flüssigkeiten selbst nur an den Wirkungen erkennen können, die sie hervorrufen, müssen eben diese Wirkungen zu ihrer Messung dienen.

Um dieses Maß auf eindeutige Begriffe zurückzuführen, müssen wir zunächst für drei Arten von Größen Einheiten festlegen, nämlich für Entfernungen, wägbare Massen und beschleunigende Kräfte. Als dritte Einheit kann man die Schwerkraft am Beobachtungsort wählen. Erscheint diese Wahl weniger geeignet, so muss noch eine Zeiteinheit hinzukommen. Dann ist für uns diejenige beschleunigende Kraft $=1$, die in einer Zeiteinheit die Geschwindigkeit eines Körpers, der sich in ihrer Richtung bewegt, um die Einheit der Geschwindigkeit ändert.

\SourceLeaf{90}
Unter diesen Festlegungen ist die Einheitsmenge der nördlichen Flüssigkeit diejenige Menge, deren abstoßende Wirkung auf eine gleich große Menge in der Entfernung $=1$ einer bewegenden Kraft $=1$ entspricht, also der Wirkung einer beschleunigenden Kraft $=1$ auf eine Masse $=1$. Dasselbe gilt für die Einheitsmenge der südlichen Flüssigkeit. Bei dieser Bestimmung muss man sich offenbar sowohl die wirkende Flüssigkeit als auch die Flüssigkeit, auf die sie wirkt, in physischen Punkten konzentriert denken. Außerdem ist anzunehmen, dass die Anziehung zwischen gegebenen Mengen ungleichnamiger Flüssigkeiten in einer gegebenen Entfernung der Abstoßung zwischen jeweils gleich großen Mengen gleichnamiger Flüssigkeiten entspricht. Die Wirkung einer Menge $m$ nördlicher magnetischer Flüssigkeit auf eine Menge $m'$ derselben Flüssigkeit in der Entfernung $r$ wird also, wenn man beide jeweils in einem physischen Punkt konzentriert denkt, durch $\frac{mm'}{rr}$ ausgedrückt. Das entspricht einer bewegenden Kraft $=\frac{mm'}{rr}$, die von der ersten Menge zur zweiten hin wirkt. Diese Formel gilt offenbar allgemein, wenn die Menge der südlichen Flüssigkeit negativ gerechnet wird, wie wir es von nun an stets voraussetzen. Ein negativer Wert der Kraft $\frac{mm'}{rr}$ bedeutet dann Anziehung anstelle von Abstoßung.

Befinden sich also in einem physischen Punkt zugleich gleiche Mengen nördlicher und südlicher Flüssigkeit, so geht davon überhaupt keine Wirkung aus. Sind die Mengen dagegen ungleich, so kommt nur der Überschuss der einen Flüssigkeit in Betracht. Diesen nennen wir \textit{freien} Magnetismus, positiv oder negativ.

\Article{2}
Zu diesen Grundannahmen müssen wir eine weitere hinzufügen, die durch die Erfahrung allenthalben bestätigt wird. Jeder Körper, in dem magnetische Flüssigkeiten vorhanden sind, enthält stets von beiden die gleiche Menge. Die Erfahrung lehrt sogar, dass diese Annahme auch für die einzelnen Teile eines solchen Körpers gilt, wie klein sie auch sein mögen, sofern unsere Sinne sie noch unterscheiden können. Wie wir am Ende des vorigen Artikels bemerkt haben, kann jedoch nur insofern eine Wirkung vorliegen, als eine gewisse Trennung der Flüssigkeiten stattfindet. Wir müssen also annehmen, dass die Abstände, über die sie sich trennen, so klein sind, dass sie sich unserer Messung entziehen.

Einen magnetisierbaren Körper muss man sich daher als Gefüge unzähliger Teilchen vorstellen, von denen jedes eine bestimmte Menge nördlicher und eine gleich große Menge südlicher magnetischer Flüssigkeit enthält. Die Flüssigkeiten sind entweder gleichmäßig vermischt, sodass der Magnetismus verborgen bleibt, oder sie haben sich mehr oder weniger voneinander getrennt, sodass der Magnetismus entwickelt ist. Diese Trennung kann jedoch niemals dazu führen, dass Flüssigkeit von \SourceLeaf{91}einem Teilchen in ein anderes übertritt. Es macht keinen Unterschied, ob man eine stärkere Trennung auf eine größere Menge freigewordener Flüssigkeiten oder auf einen größeren Abstand zwischen ihnen zurückführt. Bei der Größe der Trennung ist offenbar zugleich ihre Richtung zu berücksichtigen. Je nachdem, ob diese Richtungen in den verschiedenen Teilchen des Körpers übereinstimmen oder einander entgegenwirken, kann sich für Punkte außerhalb des Körpers eine größere oder kleinere Gesamtwirkung ergeben.

Wie der freie Magnetismus im Inneren des Körpers auch verteilt sein mag, nach einem allgemeineren Satz lässt sich gemäß einem bestimmten Gesetz stets eine andere, allein auf der Oberfläche des Körpers liegende Verteilung einsetzen, die hinsichtlich der nach außen wirkenden Kräfte der inneren Verteilung genau gleichwertig ist. Ein Element magnetischer Flüssigkeit erfährt dann an jedem Punkt außerhalb des Körpers von der tatsächlichen Verteilung des Magnetismus im Inneren genau dieselbe Anziehung oder Abstoßung wie von der gedachten Verteilung auf der Oberfläche. Dieselbe Fiktion lässt sich auf \textit{zwei} Körper ausdehnen, die durch den in ihnen entwickelten freien Magnetismus aufeinander wirken. Für jeden von beiden kann die gedachte Oberflächenverteilung an die Stelle der tatsächlichen inneren Verteilung treten. Erst auf diese Weise können wir der gewöhnlichen Redeweise, die etwa dem einen Ende einer Magnetnadel nur nördlichen und dem anderen südlichen Magnetismus zuschreibt, einen zutreffenden Sinn geben. Denn offenbar verträgt sich diese Ausdrucksweise nicht mit dem oben ausgesprochenen Grundsatz, den andere Erscheinungen zwingend verlangen. Es genüge, dies hier beiläufig zu bemerken. Auf den Satz selbst werden wir bei anderer Gelegenheit ausführlicher eingehen, da er für unser gegenwärtiges Vorhaben nicht erforderlich ist.

\Article{3}
Der \textit{magnetische Zustand} eines Körpers besteht in der Art, wie der freie Magnetismus in seinen einzelnen Teilchen verteilt ist. Was die Veränderlichkeit dieses Zustands betrifft, beobachten wir einen wesentlichen Unterschied zwischen den magnetisierbaren Körpern. Bei manchen, etwa bei weichem Eisen, ändert sich der Zustand schon durch die geringste Kraft sofort. Sobald die Kraft aufhört zu wirken, kehrt der frühere Zustand zurück. Bei anderen dagegen, insbesondere bei gehärtetem Stahl, muss die Kraft eine bestimmte Intensität erreicht haben, bevor sie eine merkliche Änderung des magnetischen Zustands hervorbringen kann. Hört die Kraft auf zu wirken, so bleibt der Körper entweder in dem erreichten Zustand oder kehrt wenigstens nicht ganz in den früheren zurück. In Körpern der ersten Art stellen sich die Moleküle der magnetischen Flüssigkeit also stets so ein, dass die Kräfte, die sie aufeinander ausüben und die aus äußeren Ursachen hervorgehen, im vollkommenen Gleichgewicht sind, oder sie weichen von einem solchen Gleichgewicht zumindest kaum merklich ab. In Körpern der zweiten Art dagegen kann der \SourceLeaf{92}magnetische Zustand auch ohne vollkommenes Gleichgewicht dieser Kräfte bestehen bleiben, sofern stärkere äußere Kräfte ferngehalten werden. Obwohl die Ursache dieser Erscheinung unbekannt ist, lässt sie sich so vorstellen, als setzten die wägbaren Teile eines Körpers der zweiten Art der Bewegung der mit ihnen verbundenen magnetischen Flüssigkeiten ein der Reibung ähnliches Hindernis entgegen. Bei weichem Eisen fehlt dieser Widerstand oder ist zumindest sehr gering.

In der theoretischen Untersuchung erfordern diese beiden Fälle eine ganz verschiedene Behandlung. In der vorliegenden Abhandlung wird aber nur von Körpern der zweiten Art die Rede sein. Bei den Versuchen, von denen wir sprechen werden, ist die Beständigkeit des magnetischen Zustands in jedem dafür verwendeten Körper eine Grundannahme. Man muss daher bei den Versuchen sorgfältig darauf achten, dass andere Körper, die diesen Zustand verändern könnten, nicht zu nahe kommen.

Es gibt jedoch eine Ursache für Änderungen, der auch Körper der zweiten Art unterliegen, nämlich die Wärme. Die Erfahrung zeigt, dass sich der magnetische Zustand eines Körpers mit seiner Temperatur ändert und dass zunehmende Wärme die Intensität des Magnetismus schwächt. Sofern der Körper nicht übermäßig erwärmt wurde, kehrt mit der früheren Temperatur auch der frühere magnetische Zustand zurück. Diese Abhängigkeit ist durch geeignete Versuche zu bestimmen. Wurden die zu einem Versuch gehörenden Vorgänge bei verschiedenen Temperaturen vorgenommen, müssen sie zunächst auf dieselbe Temperatur zurückgeführt werden.
%
\Article{4}
Neben den magnetischen Kräften, die einzelne Körper, wie wir sehen, bei hinreichender Nähe aufeinander ausüben, wirkt eine weitere Kraft auf die magnetischen Flüssigkeiten. Da sie sich überall auf der Erde zeigt, schreiben wir sie der Erdkugel selbst zu und nennen sie Erdmagnetismus. Diese Kraft äußert sich auf zweierlei Weise. Werden Körper der zweiten Art, in denen der Magnetismus entwickelt ist, in ihrem Schwerpunkt gestützt, so sucht die Kraft sie in eine bestimmte Richtung zu drehen. In Körpern der ersten Art dagegen trennt sie die magnetischen Flüssigkeiten von selbst. Wählt man Körper von geeigneter Gestalt und bringt sie in eine geeignete Lage, so lässt sich diese Trennung sehr deutlich wahrnehmen. Beide Erscheinungen erklären sich, wenn man annimmt, dass diese Kraft an jedem Ort die nördliche magnetische Flüssigkeit in eine bestimmte Richtung und die südliche mit gleicher Intensität in die entgegengesetzte Richtung treibt. Mit der Richtung des Erdmagnetismus meinen wir stets die erstere. Sie ist demnach durch ihre Neigung zur \SourceLeaf{93}Horizontalebene und durch die Abweichung der Vertikalebene, in der sie wirkt, von der Meridianebene bestimmt. Jene Vertikalebene heißt \textit{magnetische Meridianebene}. Die Intensität des Erdmagnetismus ist an der bewegenden Kraft zu messen, die er auf eine Einheit der freien magnetischen Flüssigkeit ausübt.

Diese Kraft ist an verschiedenen Orten der Erde verschieden und ändert sich auch am selben Ort im Lauf der Jahrhunderte und Jahre. Sie ändert sich ferner im Lauf der Sommer und der Tagesstunden. Für die Richtung ist diese Veränderlichkeit seit Langem bekannt. Für die Intensität ließ sie sich bisher nur im Lauf der Tagesstunden beobachten, weil uns für längere Zeiträume geeignete Hilfsmittel fehlten. Die Angabe der Intensität in absoluten Einheiten wird diesem Mangel künftig abhelfen.

\Article{5}
Um die Wirkung des Erdmagnetismus auf magnetische Körper der zweiten Art zu berechnen, die wir von nun an stets voraussetzen, denke man sich einen solchen Körper in unendlich kleine Teile zerlegt. Es sei $\mathrm{d}m$ das Element des freien Magnetismus in einem Teilchen, dessen Koordinaten bezüglich dreier zueinander senkrechter und gegenüber dem Körper fester Ebenen wir mit $x,y,z$ bezeichnen. Die Elemente der südlichen Flüssigkeit rechnen wir negativ. Zunächst ist also klar, dass das über den ganzen Körper, ja über jeden messbaren Teil des Körpers erstreckte Integral $\int\mathrm{d}m$ den Wert $=0$ hat. Setzen wir $\int x\mathrm{d}m=X$, $\int y\mathrm{d}m=Y$, $\int z\mathrm{d}m=Z$. Diese Größen können wir die Momente des freien Magnetismus bezüglich der drei Grundebenen oder bezüglich der darauf senkrechten Achsen nennen. Bezeichnet $a$ eine beliebige Konstante, so gilt $\int(x-a)\mathrm{d}m=X$. Das Moment bezüglich einer gegebenen Achse hängt also nur von ihrer Richtung ab und ist von ihrem Ursprung unabhängig. Ziehen wir durch den Koordinatenursprung eine vierte Achse, die mit den ursprünglichen Achsen die Winkel $A,B,C$ bildet, so ist das Moment des Elements $\mathrm{d}m$ bezüglich dieser Achse $=(x\cos A+y\cos B+z\cos C)\mathrm{d}m$ und damit das Moment des freien Magnetismus im ganzen Körper
\[
=X\cos A+Y\cos B+Z\cos C=V
\]
Man setze
\[
\BareRoot{(XX+YY+ZZ)}=M,\enspace\text{und }X=M\cos\alpha,\enspace Y=M\cos\beta,\quad Z=M\cos\gamma
\]
und ziehe eine fünfte Achse, die mit den drei ursprünglichen die Winkel $\alpha,\beta,\gamma$ und mit der vierten den Winkel $\omega$ bildet. Da bekanntlich gilt
\SourceLeaf{94}
\[
\cos\omega=\cos A\cos\alpha+\cos B\cos\beta+\cos C\cos\gamma,\quad\text{ergibt sich }V=M\cos\omega
\]
Wir nennen diese fünfte Achse einfach die \textit{magnetische Achse} des Körpers und nehmen an, dass ihre \textit{Richtung} dem positiven Wert der Wurzel $\BareRoot{(XX+YY+ZZ)}$ entspricht. Fällt die vierte Achse mit dieser magnetischen Achse zusammen, so wird das Moment $V$ zu $=M$, dem offenbar größten aller Momente. Das Moment bezüglich jeder anderen Achse findet man, indem man dieses größte Moment mit dem Kosinus des Winkels zwischen jener Achse und der magnetischen Achse multipliziert. Wo keine Verwechslung zu befürchten ist, können wir das größte Moment einfach das Moment des Magnetismus nennen. Das Moment bezüglich jeder zur magnetischen Achse senkrechten Achse ist $=0$. Bezüglich jeder Achse, die mit der magnetischen Achse einen stumpfen Winkel bildet, ist es negativ.

Die magnetische Achse ist also keine festgelegte Gerade. Da sie durch jeden beliebigen Punkt gezogen werden kann, legt sie nur eine Richtung fest. Es gibt mithin unendlich viele zueinander parallele magnetische Achsen. Wählen wir eine davon nach Belieben und geben ihr eine bestimmte Länge, so heißen ihre Enden Pole. Die Achse ist vom Südpol zum Nordpol gerichtet.

\Article{6}
Wirkt auf die einzelnen Teilchen der magnetischen Flüssigkeiten eine Kraft von konstanter Intensität und Richtung, so lässt sich die daraus entstehende Gesamtkraft auf den Körper leicht aus den Grundsätzen der Statik ableiten. Bei den hier betrachteten Körpern haben diese Teilchen ihre Fließfähigkeit gewissermaßen verloren und bilden mit dem wägbaren Körper eine einzige starre Masse. Auf ein beliebiges magnetisches Molekül $\mathrm{d}m$ wirke eine bewegende Kraft $=P\mathrm{d}m$ in Richtung $D$. Bei den Molekülen der südlichen Flüssigkeit bedeutet das negative Vorzeichen schon für sich die entgegengesetzte Richtung. Es seien $A,B$ zwei Punkte des Körpers, die in Richtung der magnetischen Achse liegen, und ihr Abstand sei $=r$, positiv gerechnet, wenn die magnetische Achse von $A$ nach $B$ verläuft. Fügt man zu diesen Kräften zwei neue hinzu, jede $=\frac{PM}{r}$, von denen die eine bei $A$ in Richtung $D$ und die andere bei $B$ in der entgegengesetzten Richtung wirkt, so sind leicht ersichtlich alle diese Kräfte im Gleichgewicht. Die ursprünglichen Kräfte sind daher zwei Kräften $=\frac{PM}{r}$ gleichwertig, von denen die eine bei $B$ in Richtung $D$ und die andere bei $A$ in der entgegengesetzten Richtung wirkt. Diese beiden Kräfte lassen sich offenbar nicht zu einer einzigen zusammenfassen.

Wirkt außer der Kraft $P$ eine weitere gleichartige Kraft $P'$ in Richtung $D'$ auf die magnetischen Flüssigkeiten des Körpers, so lassen sich an ihrer Stelle wiederum zwei andere einsetzen. Sie können entweder bei denselben Punkten $A,B$ oder \SourceLeaf{95}allgemeiner bei zwei anderen Punkten $A',B'$ wirken, sofern $A'B'$ ebenfalls eine magnetische Achse ist. Setzt man den Abstand $A'B'=r'$, so müssen diese Kräfte $=\frac{P'M}{r'}$ sein. Bei $B'$ wirkt die Kraft in Richtung $D'$, bei $A'$ in der entgegengesetzten Richtung. Entsprechendes gilt für mehrere Kräfte.

Innerhalb eines so kleinen Raums, wie ihn der für den Versuch bestimmte Körper einnimmt, darf man die Intensität und Richtung der erdmagnetischen Kraft überall als konstant ansehen, auch wenn sie sich mit der Zeit ändern können. Daher lässt sich das eben Gesagte auf diese Kraft anwenden. Es kann jedoch zweckmäßig sein, sie gleich von Anfang an in zwei Kräfte zu zerlegen, eine horizontale $=T$ und eine vertikale $=T'$, die in unseren Gegenden nach unten gerichtet ist. Will man für die letztere zwei andere Kräfte einsetzen, die bei $A',B'$ wirken, so kann man sowohl den Punkt $A'$ als auch den Abstand $A'B'=r'$ beliebig wählen. Wir wählen den Schwerpunkt als $A'$ und bezeichnen das Gewicht des Körpers, also die bewegende Kraft, die die Schwerkraft auf seine Masse ausübt, mit $p$. Dann setzen wir $\frac{T'M}{p}=r'$. So zerfällt die Wirkung der Kraft $T'$ in eine nach oben gerichtete Kraft $=p$ bei $A'$ und eine gleich große, nach unten gerichtete Kraft bei $B'$. Da die Schwerkraft selbst die erstere offenbar aufhebt, läuft die Wirkung der vertikalen erdmagnetischen Kraft einfach darauf hinaus, dass der Schwerpunkt von $A'$ nach $B'$ verlegt wird. In den Gegenden, in denen die erdmagnetische Kraft einen spitzen Winkel mit der Vertikalen bildet, also ihr vertikaler Anteil die nördliche magnetische Flüssigkeit nach oben treibt, findet offenbar eine entsprechende Verlegung des Schwerpunkts auf der magnetischen Achse in Richtung des Südpols statt.

Aus dieser Auffassung ergibt sich unmittelbar, dass man die Inklination aus Versuchen mit einer Magnetnadel in einem \textit{einzigen} magnetischen Zustand allein nicht ableiten kann, gleichgültig, welche Versuche man anstellt. Vielmehr muss die Lage des \textit{wirklichen} Schwerpunkts bereits anderweitig bekannt sein. Gewöhnlich bestimmt man diese Lage, bevor man die Nadel magnetisiert. Dieses Vorgehen ist jedoch wenig zuverlässig, da eine Stahlnadel meist schon bei ihrer Herstellung einen wenn auch schwachen Magnetismus annimmt. Um die Inklination zu bestimmen, muss man daher durch eine geeignete Änderung des magnetischen Zustands der Nadel eine \textit{andere} Verlegung des Schwerpunkts herbeiführen. Damit sie sich möglichst stark von der ersten unterscheidet, muss man die Pole umkehren. Auf diese Weise lässt sich eine doppelte Verschiebung erzielen. Selbst bei Nadeln mit den günstigsten Abmessungen, die bis zur Sättigung magnetisiert sind, kann die Verlegung des Schwerpunkts eine bestimmte Grenze nicht überschreiten. Für eine einfache Verschiebung beträgt sie in unseren Gegenden etwa $0{,}4$ Millimeter und \SourceLeaf{96}bleibt unter $0{,}6$ Millimetern in Gegenden, in denen die vertikale Kraft am größten ist. Daran erkennt man zugleich, wie viel mechanische Präzision bei Nadeln erforderlich ist, die zur Bestimmung der Inklination dienen sollen.

\Article{7}
Ein Punkt $C$ eines magnetischen Körpers sei fest. Für das Gleichgewicht ist notwendig und hinreichend, dass die durch $C$, den Schwerpunkt und die magnetische Achse gelegte Ebene mit der magnetischen Meridianebene zusammenfällt und dass sich außerdem die Momente aufheben, mit denen die erdmagnetische Kraft und die Schwerkraft jene Ebene um $C$ zu drehen suchen. Die zweite Bedingung läuft auf Folgendes hinaus. Bezeichnet $T$ den horizontalen Anteil der erdmagnetischen Kraft und $i$ die Neigung der magnetischen Achse zur Horizontalebene, so muss $TM\sin i$ gleich dem Produkt aus dem Gewicht des Körpers und dem Abstand des verlegten Schwerpunkts $B'$ von der durch $C$ gezogenen Vertikalen sein. Offenbar muss dieser Abstand auf der südlichen beziehungsweise nördlichen Seite liegen, je nachdem, ob $i$ eine Erhebung oder eine Senkung ist. Für $i=0$ liegt $B'$ auf der Vertikalen selbst. Der Körper werde nun um diese Vertikale so gedreht, dass die magnetische Achse in eine Vertikalebene gelangt, deren magnetisches Azimut, also deren Winkel mit dem nördlichen Teil des magnetischen Meridians, $=u$ ist. Dabei darf man Winkel nach Osten oder nach Westen nach Belieben als positiv rechnen. Der Erdmagnetismus übt dann eine Kraft aus, die den Körper um die vertikale Achse zu drehen, also den Winkel $u$ zu verkleinern sucht. Ihr Moment ist $=TM\cos i\sin u$, und der Körper führt um diese Achse Schwingungen aus, deren Dauer sich nach bekannten Methoden berechnen lässt. Bezeichnen wir nämlich mit $K$ das Trägheitsmoment des Körpers bezüglich der Schwingungsachse, also die Summe der wägbaren Moleküle, jeweils mit dem Quadrat ihres Abstands von der Achse multipliziert, und wie üblich mit $\pi$ den halben Umfang eines Kreises vom Radius $=1$, so beträgt die Dauer einer unendlich kleinen Schwingung $=\pi\BareRoot{\frac{K}{TM\cos i}}$. Dabei muss den Größen $T,M$ diejenige Einheit der beschleunigenden Kräfte zugrunde liegen, die in einer Zeiteinheit die Geschwindigkeit $=1$ erzeugt. Die Zurückführung endlicher Schwingungen auf unendlich kleine lässt sich ähnlich berechnen wie bei den Schwingungen eines Pendels. Ergibt sich also aus den Beobachtungen für die Dauer einer unendlich kleinen Schwingung der Wert $=t$, so haben wir $TM=\frac{\pi\pi K}{tt\cos i}$. Ist der Körper nun so aufgehängt, dass die magnetische Achse horizontal liegt, wie wir von nun an stets voraussetzen, so gilt
\[
TM=\frac{\pi\pi K}{tt}
\]
Möchte man lieber die Schwerkraft als Einheit der beschleunigenden Kräfte wählen, so müsste man diesen \SourceLeaf{97}Wert durch $\pi\pi l$ teilen. Dabei bezeichnet $l$ die Länge eines einfachen Pendels, das in einer Zeiteinheit eine Schwingung ausführt. Allgemein ergibt sich damit $TM=\frac{K}{ttl\cos i}$, für unseren Fall also $TM=\frac{K}{ttl}$.
%
\Article{8}
Werden Versuche dieser Art mit Magnetnadeln angestellt, die an einem senkrechten Faden aufgehängt sind, so darf bei genaueren Versuchen die Rückwirkung der Torsion nicht vernachlässigt werden. Wir unterscheiden an einem solchen Faden zwei horizontale Durchmesser. Der eine, $D$, liegt am unteren Ende, wo die Nadel befestigt ist, und verläuft parallel zur magnetischen Achse der Nadel. Der andere, $E$, liegt am oberen Ende, wo der Faden festgehalten wird, und verläuft bei unverdrehtem Faden parallel zu $D$. Wir nehmen an, dass $E$ mit dem magnetischen Meridian den Winkel $v$ bildet und die magnetische Achse oder $D$ mit ihm den Winkel $u$. Nach der Erfahrung ist die Torsionskraft wenigstens annähernd proportional zum Winkel $v-u$. Wir betrachten daher das Moment, mit dem diese Kraft den Winkel $u$ dem Winkel $v$ gleichzumachen sucht. Es ist $=(v-u)\theta$. Das Moment der erdmagnetischen Kraft, die den Winkel $u$ zu verkleinern sucht, ist nun $=TM\sin u$. Die Gleichgewichtsbedingung ist daher in der Gleichung $(v-u)\theta=TM\sin u$ enthalten. Diese lässt umso mehr reelle Lösungen zu, je kleiner $\theta$ im Verhältnis zu $TM$ ist. Da es hier nur um kleine Werte von $u$ geht, kann man sie ohne Bedenken durch $(v-u)\theta=TMu$ ersetzen, also durch $\frac vu=\frac{TM}{\theta}+1$. Bei unseren Apparaten ist das obere Ende des Fadens an einem beweglichen waagerechten Arm befestigt. Der Arm trägt einen Zeiger, der sich am Rand eines in Grade geteilten Kreises bewegt. Selbst wenn der Kollimationsfehler, also der Teilstrich, dem der Wert $v=0$ entspricht, noch nicht genau genug bekannt ist, zeigt der Zeiger den Unterschied zwischen zwei Werten von $v$ an. Ein anderer Teil des Apparats liefert ebenso mit größter Genauigkeit den Unterschied zwischen den zum Gleichgewicht gehörenden Werten von $u$. Offenbar erhält man $\frac{TM}{\theta}+1$, indem man den Unterschied zwischen zwei Werten von $v$ durch den Unterschied zwischen den entsprechenden Werten von $u$ teilt Verstreicht zwischen den hierzu angestellten Versuchen ein etwas längerer Zeitraum, so muss man, sofern höchste Genauigkeit gewünscht ist, die tägliche Änderung der magnetischen Deklination berücksichtigen. Das gelingt leicht mithilfe gleichzeitiger Beobachtungen an einem zweiten Apparat, bei dem das obere Fadenende unberührt bleibt. Es braucht kaum erwähnt zu werden, dass die beiden Apparate so weit voneinander entfernt sein müssen, dass sie sich nicht merklich stören können.

\expandafter\def\csname HistoricalNoteText9\endcsname{Genau genommen sind diese Einzelfäden keine wirklich einfachen Fäden. Es sind lediglich solche, die im Handel als ungesponnen verkauft werden.}
\SourceLeaf{98}
\expandafter\def\csname HistoricalNoteText8\endcsname{Auf beiden Skalen steigen die Teilstrichwerte von links nach rechts.}
Um zu zeigen, welche Genauigkeit derartige Beobachtungen zulassen, führen wir ein Beispiel aus dem Tagebuch an. Am $1832$ Sept $22$ beobachtete man bei unverändert belassenen Kollimationsfehlern die folgenden Deklinationen $u$ und Winkel $v$\HistoricalNote{8}:
\begin{center}
\begin{tabular}{c|c||c|c||c}
&&\multicolumn{2}{c||}{Erste Nadel}&Zweite Nadel\\
Vers.&Zeit&$u$&$v$&$u$\\\hline
I&$9^h33'$ vorm.&$+0^0\ 4'19''5$&$300^0$&$+0^0\ 2'12''1$\\
II&$9\ 57$&$-0\ 0\ 19{,}6$&$240$&$+0\ 1\ 37{,}7$\\
III&$10\ 16$&$-0\ 4\ 40{,}5$&$180$&$+0\ 1\ 18{,}8$
\end{tabular}
\end{center}
Die auf den Stand der ersten Beobachtung zurückgeführten Deklinationen der ersten Nadel sind somit
\begin{center}
\begin{tabular}{crr}
I.&$u=+0^0\ 4'19''5$&$v=300^0$\\
II&$+0\ 0\ 14{,}8$&$240$\\
III&$-0\ 3\ 47{,}2$&$180$
\end{tabular}
\end{center}
Aus der Verbindung der Beobachtungen ergeben sich für den Bruch $\frac{TM}{\theta}$ die folgenden Werte
\begin{center}
\begin{tabular}{cr}
I und II $.\ .\ .\ .\ .$&$881{,}7$\\
II und III $.\ .\ .\ .\ .$&$891{,}5$\\
I und III $.\ .\ .\ .\ .$&$886{,}6$
\end{tabular}
\end{center}

Die täglichen Änderungen der magnetischen Deklination werden durch die Torsion im Verhältnis der Einheit zu $\frac{n}{n+1}$ vermindert, wobei wir $\frac{TM}{\theta}=n$ setzen. Bei Fäden mit so geringer Torsion wie im vorangegangenen Beispiel kann diese Änderung als unmerklich gelten. Was die Dauer der unendlich kleinen Schwingungen betrifft, so lässt sich aus den Grundsätzen der Dynamik leicht folgern, dass sie durch die Torsion im Verhältnis der Einheit zu $\BareRoot{\frac{n}{n+1}}$ vermindert wird. Genau genommen gilt dies für den Fall $v=0$. Allgemein würden die Formeln gelten, wenn wir $\frac{TM\cos u^0}{\theta}=n$ setzten und mit $u^0$ den zum Gleichgewicht gehörenden Wert von $u$ bezeichneten. Der Unterschied wird aber ganz unmerklich sein.

\Article{9}
Der Koeffizient $\theta$ hängt hauptsächlich von der Länge, der Dicke und dem Material des Fadens ab. Bei Metallfäden hängt er außerdem etwas von der Temperatur ab, bei Seidenfäden von der Luftfeuchtigkeit. Dagegen scheint er bei jenen, vielleicht auch bei diesen, \textit{wenn sie einfach sind}, \SourceLeaf{99}überhaupt nicht von dem Gewicht abzuhängen, mit dem sie belastet werden. Anders verhält es sich bei zusammengesetzten Seidenfäden, wie man sie zum Tragen schwererer Nadeln verwenden muss. Bei diesen wächst $\theta$ mit dem angehängten Gewicht. Der Wert bleibt jedoch weit unter dem Wert von $\theta$ für einen Metallfaden gleicher Länge, der dasselbe Gewicht tragen kann. So wurde etwa mit einem Verfahren, das dem im vorigen Artikel beschriebenen ganz ähnlich ist, jedoch mit einem anderen Faden und einer anderen Nadel, der Wert $n=597{,}4$ gefunden, als der Faden die Nadel allein mit ihrem üblichen Zubehör trug und das Gesamtgewicht $496{,}2$ Gramm betrug. Dagegen ergab sich der Wert $=424{,}8$, als das Gewicht auf $710{,}8$ Gramm erhöht wurde. Somit war im ersten Fall $\theta=0{,}0016740\,TM$, im zweiten $\theta=0{,}0023542\,TM$. Der Faden ist $800$ Millimeter lang und aus $32$ einfachen Fäden\HistoricalNote{9} zusammengesetzt. Jeder trägt sicher etwa $30$ Gramm, und sie sind so angeordnet, dass sie alle unter gleicher Spannung stehen. Übrigens ist es wahrscheinlich, dass der Wert von $\theta$ aus einem konstanten und einem zum Gewicht proportionalen Teil besteht und dass der konstante Teil gleich der Summe der Werte von $\theta$ für die einzelnen einfachen Fäden ist. Unter dieser Hypothese, die bisher durch die Versuche noch nicht hinreichend bestätigt ist, ergibt sich für den konstanten Teil im angeführten Beispiel der Wert $=0{,}0001012\,TM$ und damit für den Wert von $\theta$ bei einem einfachen Faden $=0{,}00000316\,TM$. Mithilfe des gleich zu bestimmenden Werts von $TM$ lässt sich aus dieser Hypothese folgern, dass die Rückwirkung eines einfachen Fadens, der um einen dem Radius gleichen Bogen $(57^0\ 18')$ verdreht wird, der Gewichtskraft eines Milligramms entspricht, das auf einen Hebel von etwa $\frac1{17}$ Millimeter Länge drückt.

\Article{10}
Ist der schwingende Körper eine einfache Nadel von regelmäßiger Gestalt und homogener Masse, so lässt sich das Trägheitsmoment $K$ nach bekannten Verfahren berechnen. Ist der Körper zum Beispiel ein rechtwinkliges Parallelepiped mit den Seiten $a,b,c$, der Dichte $=d$ und somit der Masse $q=abcd$, so ist das Trägheitsmoment bezüglich einer durch die Mitte verlaufenden und zur Seite $c$ parallelen Achse $=\frac1{12}(aa+bb)q$. Bei Magnetnadeln dieser Gestalt ist die zur magnetischen Achse parallele Seite $a$ in der Regel viel länger als die Breite $b$, sodass es für weniger genaue Versuche sogar genügt, $K=\frac1{12}aaq$ zu setzen. Bei genaueren Versuchen würden wir jedoch auch bei Verwendung einer einfachen Nadel die unbegründete Annahme einer vollkommen homogenen Masse und einer vollkommen regelmäßigen Gestalt kaum \SourceLeaf{100}zulassen. Bei unseren Versuchen schwingt die Nadel mit einer aufwendigeren Ausstattung, sodass sich die Aufgabe durch eine solche Rechnung überhaupt nicht lösen lässt. Daher mussten wir uns ein anderes Verfahren überlegen, um das Moment $K$ mit größter Genauigkeit zu bestimmen.

Mit der Nadel war ein hölzerner Querstab verbunden, an dem zwei gleiche Gewichte hingen, die über sehr scharfe Spitzen auf die Punkte $A,B$ des Stabs drückten. Diese Punkte lagen auf einer waagerechten Geraden in derselben Vertikalebene wie die Aufhängungsachse und auf beiden Seiten in gleichem Abstand von ihr. Bezeichnet man die Masse jedes der beiden Gewichte mit $p$ und den Abstand $AB$ mit $2r$, so vergrößert sich das Moment $K$ durch Hinzufügen dieser Vorrichtung um $C+2prr$. Dabei ist $C$ die Summe aus dem Trägheitsmoment des Stabs bezüglich der Aufhängungslinie und den Momenten der Gewichte bezüglich der vertikalen Achsen durch ihre Spitzen und Schwerpunkte. Beobachtet man also die Schwingungen der unbelasteten Nadel sowie die der in zwei verschiedenen Abständen belasteten Nadel, etwa für $r=r'$ und $r=r''$, und erhält man für die Schwingungsdauern nach Zurückführung auf unendlich kleine Schwingungen und Ausschaltung der Wirkung der Torsion die Werte $=t,t',t''$ in dieser Reihenfolge, so lassen sich aus der Verbindung der Gleichungen
\[
\begin{aligned}
TMtt&=\pi\pi K\\
TMt't'&=\pi\pi(K+C+2pr'r')\\
TMt''t''&=\pi\pi(K+C+2pr''r'')
\end{aligned}
\]
die drei Unbekannten $TM,K$ und $C$ bestimmen. Noch größere Genauigkeit erreichen wir, wenn wir die Schwingungen für mehrere Werte von $r$, etwa $r=r',r'',r'''$ usw., mit den zugehörigen Schwingungsdauern $t',t'',t'''$ usw. beobachten und die beiden Unbekannten $x,y$ nach der Methode der kleinsten Quadrate so bestimmen, dass die folgenden Gleichungen möglichst genau erfüllt sind
\[
\begin{aligned}
t'&=\BareRoot{\frac{r'r'+y}{x}}\\
t''&=\BareRoot{\frac{r''r''+y}{x}}\\
t'''&=\BareRoot{\frac{r'''r'''+y}{x}}\ \text{usw.}
\end{aligned}
\]
Damit erhalten wir
\[
\begin{aligned}
TM&=2\pi\pi px\\
K+C&=2py
\end{aligned}
\]

\SourceLeaf{101}
Zu diesem Verfahren ist noch Folgendes anzumerken.

I. Verwendet man eine Nadel, die nicht allzu glatt poliert ist, so genügt es, den Holzstab einfach daraufzulegen. Ist die Oberfläche der Nadel aber so glatt, dass die Reibung ein Gleiten des Stabs darauf nicht verhindern kann, muss der Stab fester mit dem übrigen Apparat verbunden werden, damit sich der ganze Apparat wie ein einziger starrer Körper bewegt. In beiden Fällen ist darauf zu achten, dass die Punkte $A,B$ hinreichend genau auf einer waagerechten Geraden liegen.

II. Da eine Reihe solcher Versuche mehrere Stunden beansprucht, darf die Veränderlichkeit der Intensität des Erdmagnetismus in dieser Zeit nicht vernachlässigt werden, wenn höchste Genauigkeit gewünscht ist. Bevor man mit der Elimination beginnt, sind daher die beobachteten Schwingungsdauern auf einen konstanten Wert von $T$ zurückzuführen, etwa auf den Mittelwert für den ersten Versuch. Hierzu sind wie in Artikel 8 gleichzeitige Beobachtungen an einer anderen Nadel erforderlich. Ergeben diese als Dauer einer Schwingung für die mittleren Zeiten der einzelnen Versuche die Werte $=u,u',u'',u'''$ usw. in dieser Reihenfolge, so sind für die Rechnung anstelle der beobachteten Werte $t',t'',t'''$ usw. jeweils folgende Werte zu verwenden
\[
\frac{ut'}{u'},\qquad\frac{ut''}{u''},\qquad\frac{ut'''}{u'''}\quad\text{usw.}
\]

III. Ein entsprechender Hinweis gilt für die Veränderlichkeit von $M$, die sich aus einer etwaigen Temperaturänderung während der Versuche ergibt. Die eben beschriebene Zurückführung enthält diese Korrektur offensichtlich bereits, sofern beide Nadeln derselben Temperaturänderung unterworfen waren und von ihr in gleicher Weise beeinflusst werden.

IV. Wenn nur der Wert von $TM$ zu bestimmen ist, erübrigt sich der erste Versuch offenbar. Dennoch ist es nützlich, an die Versuche mit der belasteten Nadel unmittelbar einen Versuch mit der unbelasteten Nadel anzuschließen. Dadurch erhält man zugleich den Wert von $K$, der späteren Versuchen mit derselben Nadel zugrunde gelegt werden kann. Dieser Wert bleibt offenbar unverändert, auch wenn sich $T$ und $M$ im Laufe der Zeit ändern können.
%
\Article{11}
Zur weiteren Erläuterung dieser Methode führen wir eines ihrer zahlreichen Anwendungsbeispiele an. Die am $1832$ Sept. $11$ angestellten Versuche ergaben folgende Zahlen.
\SourceLeaf{102}
\expandafter\def\csname HistoricalNoteText10\endcsname{So betrug die Schwingungsamplitude der ersten Nadel im ersten Versuch anfangs $0^0\ 37'26''$ und am Ende $0^0\ 28'34''$. Im fünften Versuch betrug sie anfangs $1^0\ 10'21''$, nach $177$ Schwingungen $0^0\ 45'35''$ und nach $677$ Schwingungen $0^0\ 6'44''$.}
\begin{center}
\begin{tabular}{c||c|c||c}
&\multicolumn{3}{c}{Gleichzeitige Schwingungen}\\
Vers.&\multicolumn{2}{c||}{erste Nadel}&zweite Nadel\\\cline{1-4}
&Belastung&eine Schwingung&eine Schwingung\\
I&$r=180^{\mathrm{mm}}$&$24''63956$&$17''32191$\\
II&$r=130$&$20{,}77576$&$17{,}32051$\\
III&$r=80$&$17{,}66798$&$17{,}31653$\\
IV&$r=30$&$15{,}80310$&$17{,}30529$\\
V&ohne Belastung&$15{,}22990$&$17{,}31107$
\end{tabular}
\end{center}

Die Zeiten wurden mit einem Chronometer gemessen, das im Laufe eines Tages mittlerer Zeit um $14''24$ nachging. Jedes der beiden Gewichte $p$ betrug $103{,}2572$ Gramm. Die Abstände $r$ wurden in Millimetern mit mikroskopischer Genauigkeit bestimmt. Die Dauer einer Schwingung wurde aus mindestens $100$ Schwingungen (im fünften Versuch für die erste Nadel sogar aus $677$) ermittelt und bereits auf die Dauer einer unendlich kleinen Schwingung zurückgeführt. Diese Umrechnungen sind übrigens wegen der sehr kleinen Schwingungsamplitude\HistoricalNote{10} unmerklich, die wir bei unseren Apparaten unter Wahrung höchster Genauigkeit verwenden können. Wir führen diese Schwingungszeiten zunächst auf den Mittelwert von $TM$ zurück, der während des fünften Versuchs vorlag, und bedienen uns dabei der Vorschriften des vorangehenden Artikels unter II. Dann führen wir sie durch Multiplikation mit $\BareRoot{\frac{n+1}{n}}$ auf die Werte zurück, die sich ohne Torsion ergeben hätten. Dabei ist $n$ in den ersten vier Versuchen $=424{,}8$, im fünften $=597{,}4$ (vgl. Artikel $9$). Schließlich führen wir sie durch Multiplikation mit $\frac{86400}{86385{,}76}$ auf die mittlere Sonnenzeit zurück. So erhalten wir
\begin{center}
\begin{tabular}{crl}
I.&$24''65717=t'$&für $r'=180^{\mathrm{mm}}$\\
II.&$20{,}79228=t''$&für $r''=130^{\mathrm{mm}}$\\
III.&$17{,}68610=t'''$&für $r'''=80^{\mathrm{mm}}$\\
IV.&$15{,}82958=t''''$&für $r''''=30^{\mathrm{mm}}$\\
V.&$15.24515=t$&für die unbelastete Nadel.
\end{tabular}
\end{center}

Nehmen wir die Sekunde, den Millimeter und das Milligramm als Einheiten für Zeit, Abstand und Masse, sodass $p=103257.2$ ist, so leiten wir aus der Verbindung des ersten mit dem vierten Versuch Folgendes ab.
\SourceLeaf{103}
\[
TM=179641070,\qquad K+C=4374976000
\]
und dann aus dem fünften Versuch
\[
K=4230282000,\quad \text{und}\quad C=144694000
\]
Will man jedoch alle Versuche in die Rechnung einbeziehen, so wendet man die Methode der kleinsten Quadrate am bequemsten folgendermaßen an. Wir gehen von den Näherungswerten der Unbekannten $x,y$ aus, die sich aus der Verbindung des ersten und vierten Versuchs ergeben. Wir bezeichnen die noch hinzuzufügenden Korrekturen mit $\xi,\eta$ und setzen
\[
\begin{aligned}
x&=88{,}13646+\xi\\
y&=21184{,}85+\eta
\end{aligned}
\]
So ergeben sich die berechneten Werte der Zeiten $t'.\ t'',t''',t''''$ mit den naheliegenden Methoden
\[
\begin{aligned}
t'&=24{,}65717-0{,}13988\xi+0{,}00023008\eta\\
t''&=20{,}78731-0{,}11793\xi+0{,}00027291\eta\\
t'''&=17{,}69121-0{,}10036\xi+0{,}00032067\eta\\
t''''&=15{,}82958-0{,}08980\xi+0{,}00035838\eta
\end{aligned}
\]
Ihr Vergleich mit den beobachteten Werten nach der Methode der kleinsten Quadrate liefert
\[
\begin{aligned}
\xi&=-0{,}03230,&\quad\eta&=-12{,}38\\
x&=88{,}10416,&y&=21172{,}47
\end{aligned}
\]

Hieraus ergibt sich schließlich
\[
TM=179575250,\qquad K+C=4372419000
\]
und dann mithilfe des ersten Versuchs
\[
K=4228732400,\qquad C=143686600
\]

Es folgt der Vergleich der aus den korrigierten Werten der Größen $x,y$ berechneten Zeiten mit den beobachteten Zeiten.
\begin{center}
\begin{tabular}{c|r|r|r}
Vers.&Berechnete Zeit&Beobachtete Zeit&Differenz\\\hline
I&$24''65884$&$24''65717$&$+0''00167$\\
II&$20{,}78774$&$20{,}79228$&$-0{,}00454$\\
III&$17{,}69046$&$17{,}68610$&$+0{,}00436$\\
IV&$15{,}82805$&$15{,}82958$&$-0{,}00153$
\end{tabular}
\end{center}

\SourceLeaf{104}
Die Länge des einfachen Pendels in Göttingen setzen wir $=994^{\mathrm{mm}}126$. Damit ist die Schwerkraft, gemessen in der den vorangehenden Rechnungen zugrunde liegenden Einheit der beschleunigenden Kräfte, $=9811{,}63$. Ziehen wir es vor, die Schwerkraft selbst als Einheit zu nehmen, so ergibt sich $TM=18302{,}29$. Diese Zahl gibt an, wie viele Milligramm unter der Wirkung der Schwerkraft auf einen ein Millimeter langen Hebel drücken müssen, um dieselbe Wirkung zu erzielen wie die Kraft, mit der der Erdmagnetismus jene Nadel um die vertikale Achse zu drehen sucht.

\Article{12}
Nachdem wir das Produkt aus der horizontalen erdmagnetischen Kraft $T$ und dem magnetischen Moment $M$ einer gegebenen Nadel bestimmt haben, gehen wir nun zum zweiten Teil der Untersuchung über, zur Bestimmung des Quotienten $\frac MT$. Dazu vergleichen wir die Wirkung dieser Nadel auf eine andere Nadel mit der Wirkung des Erdmagnetismus auf dieselbe Nadel. Wie schon in der Einleitung dargelegt, lässt sich dieser Vergleich sowohl im Zustand der Bewegung als auch im Gleichgewicht anstellen. Wir haben beide Methoden häufig erprobt. Da die letztere der ersteren aus mehreren Gründen bei Weitem vorzuziehen ist, beschränken wir unsere Untersuchung hier auf sie. Dies liegt umso näher, als sich die erstere ohne Schwierigkeit auf ganz dieselbe Weise behandeln lässt.

\Article{13}
Mit dem Prinzip der virtuellen Verschiebungen lassen sich die Gleichgewichtsbedingungen eines beweglichen Körpers, auf den beliebige Kräfte wirken, sehr leicht in einer einzigen Formel zusammenfassen. Für jede Kraft nimmt man die unendlich kleine Verschiebung ihres Angriffspunkts, projiziert sie in die Richtung dieser Kraft und multipliziert sie mit der Kraft. Die Summe dieser Produkte darf bei keiner virtuellen Verschiebung, also bei keiner Verschiebung, die mit den allgemeinen Bedingungen für die Bewegung des Körpers vereinbar ist, einen positiven Wert annehmen. Soweit daher virtuelle Verschiebungen in entgegengesetzten Richtungen überall möglich sind, muss diese Summe, die wir mit $\mathrm{d}\Omega$ bezeichnen, für jede virtuelle Verschiebung $=0$ sein.

Der bewegliche Körper, den wir hier betrachten, ist eine Magnetnadel, deren Punkt $G$ mit einem oben fixierten, tordierbaren Faden verbunden ist. Der Faden verhindert lediglich, dass der Abstand des Punkts $G$ vom festen Fadenende größer als die Fadenlänge wird. Somit hängt auch hier, wie bei einem völlig freien Körper, die Lage des Körpers im Raum von sechs Variablen und sein Gleichgewicht daher von sechs Bedingungen ab. Da die Lösung des Problems hier lediglich zur Bestimmung des Quotienten $\frac MT$ dienen \SourceLeaf{105}soll, genügt es, die virtuelle Verschiebung zu betrachten, die in der Drehung um die vertikale Achse durch $G$ besteht. Offenbar dürfen wir diese Achse als fest und allein den Winkel zwischen der vertikalen Ebene, in der die magnetische Achse der Nadel liegt, und der Ebene des magnetischen Meridians als veränderlich betrachten. Wir zählen diesen Winkel vom nördlichen Teil des Meridians nach Osten und bezeichnen ihn mit $u$.

%
\Article{14}
Denken wir uns das Volumen der beweglichen Nadel in unendlich kleine Elemente zerlegt. Die Koordinaten eines beliebigen Elements seien $x,y,z$, und $e$ sei das darin enthaltene Element des freien Magnetismus. Auf der vertikalen Geraden durch $G$ legen wir den Koordinatenursprung in einen beliebigen Punkt $h$ innerhalb der Nadel. Die Koordinatenachsen $x,y$ sollen horizontal liegen, die erste im magnetischen Meridian nach Norden und die zweite nach Osten gerichtet. Die Koordinate $z$ zählen wir nach oben. Die Wirkung des Erdmagnetismus auf das Element $e$ liefert so zu $\mathrm{d}\Omega$ den Beitrag $Te\mathrm{d}x$.

Ebenso sei das Volumen der zweiten, festen Nadel in unendlich kleine Elemente zerlegt. Einem beliebigen Element entsprechen die Koordinaten $X,Y,Z$ und die Menge an freiem Magnetismus $E$. Schließlich sei $r=\BareRoot{((X-x)^2+(Y-y)^2+(Z-z)^2)}$. Dann liefert die Wirkung des Elements $E$ auf das Element $e$ zur Summe $\mathrm{d}\Omega$ den Beitrag $\frac{eE\mathrm{d}r}{r^n}$, sofern man annimmt, dass diese Wirkung umgekehrt proportional zur Potenz $r^n$ des Abstands $r$ ist.

Bezeichnen wir mit $N$ den Wert von $u$, bei dem der Faden unverdreht ist, so lässt sich das Moment der Torsionskraft des Fadens durch $\theta(N-u)$ ausdrücken. Man kann sich diese Kraft so vorstellen, als wirkte an jedem der beiden Endpunkte des horizontalen Fadendurchmessers am Punkt $G$ eine Tangentialkraft $=\frac{\theta(N-u)}{D}$, wobei $D$ diesen Durchmesser bezeichnet. Daraus ist leicht ersichtlich, dass sich für die Summe $\mathrm{d}\Omega$ der Beitrag $\theta(N-u)\mathrm{d}u$ ergibt.

Die Schwerkraft, die auf die Teilchen der Nadel wirkt, trägt offenbar nichts zur Summe $\mathrm{d}\Omega$ bei, da $u$ die einzige Variable ist. Wir haben daher
\[
\mathrm{d}\Omega=\Sigma Te\mathrm{d}x+\Sigma\frac{eE\mathrm{d}r}{r^n}+\theta(N-u)\mathrm{d}u
\]
wobei im ersten Term über alle Elemente $e$ und im zweiten über alle Paarungen der einzelnen $e$ mit den einzelnen $E$ summiert wird. Die Bedingung für stabiles Gleichgewicht besteht also offenbar darin, dass
\[
\Omega=\Sigma Tex-\Sigma\frac{eE}{(n-1)r^{n-1}}-\tfrac12\theta(N-u)^2
\]
ein Maximum annimmt.

\SourceLeaf{106}
\Article{15}
Für unseren Zweck empfiehlt es sich, die Versuche stets so einzurichten, dass die magnetische Achse jeder der beiden Nadeln horizontal liegt und beide Nadeln sich ungefähr auf derselben Höhe befinden. Auf diese Voraussetzungen beschränken wir daher die weiteren Rechnungen.

Beziehen wir die Koordinaten der Punkte der ersten Nadel auf Achsen, die in dieser Nadel fest sind und sich weiterhin im Punkt $h$ schneiden. Die erste Achse verlaufe in Richtung der magnetischen Achse, die zweite liege horizontal rechts von der ersten und die dritte sei senkrecht nach oben gerichtet. Das Element $e$ habe in Bezug auf diese Achsen die Koordinaten $a,b,c$. Ebenso seien $A,B,C$ die Koordinaten des Elements $E$ in Bezug auf entsprechende Achsen, die in der zweiten Nadel fest sind und sich im Punkt $H$ dieser Nadel schneiden. Wir nehmen an, dass dieser Punkt nahe der Mitte der Nadel und auf derselben Höhe wie der Punkt $h$ gewählt ist.

Ginge es nur um einen Versuch, so ließe sich die Lage des Punkts $H$ am bequemsten durch den Abstand vom Punkt $h$ und die Richtung der Verbindungsgeraden bestimmen. Für unseren Zweck sind jedoch stets mehrere Versuche zu verschiedenen Lagen des Punkts $H$ nötig. Diese Lagen liegen alle auf derselben Geraden, die aber nicht genau durch den Punkt $h$ gehen muss. Daher empfiehlt es sich, die Bezeichnungen von Anfang an so zu wählen, dass eine Reihe solcher Versuche von einer einzigen Variablen abhängt. Wir beziehen daher den Punkt $H$ auf einen beliebigen Punkt $h'$ in derselben horizontalen Ebene nahe bei $h$ mit den Koordinaten $\alpha,\beta,0$ und setzen den Abstand $h'H=R$. Den Winkel zwischen der Geraden $h'H$ und dem magnetischen Meridian setzen wir $=\psi$. Bezeichnen wir nun den Winkel zwischen der magnetischen Achse der zweiten Nadel und dem magnetischen Meridian mit $U$, so erhalten wir
\[
\begin{aligned}
x&=a\cos u-b\sin u\\
y&=a\sin u+b\cos u\\
z&=c\\
X&=\alpha+R\cos\psi+A\cos U-B\sin U\\
Y&=\beta+R\sin\psi+A\sin U+B\cos U\\
Z&=C
\end{aligned}
\]

Damit ist alles zur Entwicklung der Summe $\Omega$ und des Quotienten $\frac{\mathrm{d}\Omega}{\mathrm{d}u}$ vorbereitet, der im Gleichgewicht verschwinden muss.

%
\Article{16}
Zunächst ergibt sich $\Sigma Tex=T\cos u\, .\, \Sigma ae-T\sin u\, .\, \Sigma be=mT\cos u$, wenn wir das \SourceLeaf{107}Moment des freien Magnetismus der ersten Nadel $\Sigma ae$ mit $m$ bezeichnen, denn es gilt bekanntlich $\Sigma be=0$. Der Beitrag zu $\frac{\mathrm{d}\Omega}{\mathrm{d}u}$ aus dem ersten Term von $\Omega$ ist dann $=-mT\sin u$.

Setzen wir der Kürze halber
\[
\begin{aligned}
k={}&\alpha\cos\psi+\beta\sin\psi+A\cos(\psi-U)+B\sin(\psi-U)\\
&-a\cos(\psi-u)-b\sin(\psi-u)\\
l={}&(\alpha\sin\psi-\beta\cos\psi+A\sin(\psi-U)-B\cos(\psi-U)\\
&-a\sin(\psi-u)+b\cos(\psi-u))^2+(C-c)^2
\end{aligned}
\]
so gilt $rr=(R+k)^2+l$.

Da bei brauchbaren Versuchen $R$ viel größer sein muss als die Abmessungen jeder der beiden Nadeln, lässt sich die Größe $\frac1{r^{n-1}}$ in die rasch konvergierende Reihe
\[
\begin{aligned}
&R^{-(n-1)}-(n-1)kR^{-n}+\left(\frac{nn-n}{2}kk-\frac{n-1}{2}l\right)R^{-(n+1)}\\
&\qquad-\left(\tfrac16(n^3-n)k^3-\tfrac12(nn-1)kl\right)R^{-(n+2)}+\text{usw.}
\end{aligned}
\]
entwickeln. Das Bildungsgesetz der Reihe ließe sich leicht angeben, wenn es der Mühe wert wäre. Die einzelnen Terme der Summe $\Sigma\frac{eE}{r^{n-1}}$, die sich nach Einsetzen der Werte von $k,l$ ergeben, enthalten jeweils einen Faktor der Form
\[
\Sigma eEa^\lambda b^\mu c^\nu A^{\lambda'}B^{\mu'}C^{\nu'}
\]
Dieser Faktor ist gleich dem Produkt der Faktoren $\Sigma ea^\lambda b^\mu c^\nu$, $\Sigma EA^{\lambda'}B^{\mu'}C^{\nu'}$, die vom magnetischen Zustand der ersten beziehungsweise der zweiten Nadel abhängen. Was sich in dieser Hinsicht allgemein feststellen lässt, beschränkt sich auf die Gleichungen
\[
\begin{gathered}
\Sigma e=0,\ \Sigma ea=m,\ \Sigma eb=0,\ \Sigma ec=0,\\
\Sigma E=0,\ \Sigma EA=M,\ \Sigma EB=0,\ \Sigma EC=0
\end{gathered}
\]
wobei wir mit $M$ das Moment des freien Magnetismus der zweiten Nadel bezeichnen. Betrachten wir den besonderen Fall, in dem die Form der ersten Nadel und die Verteilung ihres Magnetismus in Längsrichtung symmetrisch sind. Dabei entsprechen sich stets zwei Elemente, für die $a$ und $e$ entgegengesetzte und $b$ und $c$ gleiche Werte haben, und die Mitte fällt mit dem Punkt $h$ zusammen. Dann gilt stets $\Sigma ea^\lambda b^\mu c^\nu=0$ für jeden geraden Wert der Zahl $\lambda+\mu+\nu$. Entsprechendes gilt für die zweite Nadel, wenn ihre Form und die Verteilung ihres Magnetismus bezüglich des Punkts $H$ symmetrisch sind. Allgemein verschwinden daher in der Summe $\Sigma\frac{eE}{r^{(n-1)}}$ die Koeffizienten der Potenzen $R^{-(n-1)}$ und $R^{-n}$. Im besonderen Fall, in dem beide Nadeln symmetrisch geformt und symmetrisch magnetisiert sind, zugleich die Mitte der ersten Nadel mit $h$ und $h'$ zusammenfällt und die Mitte der zweiten mit $H$, verschwinden auch die Koeffizienten der Potenzen $R^{-(n+2)},R^{-(n+4)},R^{-(n+6)}$ usw. Sind jene Bedingungen annähernd \SourceLeaf{108}erfüllt, so müssen diese Koeffizienten wenigstens sehr klein werden. Der Hauptterm, der sich aus der Entwicklung des zweiten Teils von $\Omega$, nämlich von $-\Sigma\frac{eE}{(n-1)r^{(n-1)}}$, ergibt, ist
\[
\begin{aligned}
&=-\tfrac12 R^{-(n+1)}(n\Sigma eEkk-\Sigma eEl)\\
&=mMR^{-(n+1)}(n\cos(\psi-U)\cos(\psi-u)-\sin(\psi-U)\sin(\psi-u))
\end{aligned}
\]

Daraus folgt, dass sich der Teil von $\frac{\mathrm{d}\Omega}{\mathrm{d}u}$, der der Wirkung der zweiten Nadel entspricht, durch eine Reihe der Form
\[
fR^{-(n+1)}+f'R^{-(n+2)}+f''R^{-(n+3)}+\text{usw.}
\]
ausdrücken lässt. Die Koeffizienten sind rationale Funktionen der Kosinus und Sinus der Winkel $\psi,u,U$ und der Größen $\alpha,\beta$. Sie enthalten außerdem konstante Größen, die vom magnetischen Zustand der Nadeln abhängen. Insbesondere gilt
\[
f=mM(n\cos(\psi-U)\sin(\psi-u)+\sin(\psi-U)\cos(\psi-u))
\]
Die vollständige Entwicklung der folgenden Koeffizienten $f',f''$ usw. ist für unseren Zweck nicht nötig. Folgende Beobachtungen genügen.

1) Im eben beschriebenen Fall vollkommener Symmetrie verschwinden die Koeffizienten $f',f'''$ usw.

2) Vergrößert man bei unveränderten übrigen Größen $\psi$ um zwei rechte Winkel (oder, was dasselbe ist, nimmt man den Abstand $R$ auf derselben rückwärts verlängerten Geraden auf der anderen Seite des Punkts $h'$), so behalten die Koeffizienten $f,f'',f''''$ usw. ihre Werte, während $f',f''',f^{\mathrm{v}}$ usw. die entgegengesetzten Werte annehmen. Die Reihe geht also über in
\[
fR^{-(n+1)}-f'R^{-(n+2)}+f''R^{-(n+3)}-\text{usw.}
\]
Das ergibt sich leicht daraus, dass bei dieser Änderung von $\psi$ die Größe $k$ in $-k$ übergeht und $l$ unverändert bleibt.

%
\Article{17}
Die folgende Gleichung fasst somit die Bedingung zusammen, dass die zusammenwirkenden Kräfte die bewegliche Nadel nicht um die vertikale Achse drehen.
\[
0=-mT\sin u+fR^{-(n+1)}+f'R^{-(n+2)}+f''R^{-(n+3)}+\text{usw.}-\theta(u-N)
\]

Der Wert von $N$ lässt sich leicht so einstellen, dass er, wenn er nicht genau $=0$ ist, wenigstens sehr klein bleibt. Auch $u$ bleibt bei den hier betrachteten Versuchen innerhalb enger \SourceLeaf{109}Grenzen. Daher kann man den Term $\theta(u-N)$ ohne Furcht vor einem merklichen Fehler durch $\theta\sin(u-N)$ ersetzen, zumal $\frac{\theta}{mT}$ ein sehr kleiner Bruch ist. Sei $u^0$ der Wert von $u$, der dem Gleichgewicht der ersten Nadel in Abwesenheit der zweiten entspricht. Es gelte also
\[
mT\sin u^0+\theta\sin(u^0-N)=0
\]
Daraus folgt leicht
\[
mT\sin u+\theta\sin(u-N)=(mT\cos u^0+\theta\cos(u^0-N))\sin(u-u^0)
\]
Hier können wir den ersten Faktor unbedenklich durch $mT+\theta$ ersetzen. Unsere Gleichung nimmt damit die Form an
\[
(mT+\theta)\sin(u-u^0)=fR^{-(n+1)}+f'R^{-(n+2)}+f''R^{-(n+3)}+\text{usw.}
\]
Behalten wir hier nur den ersten Term $fR^{-(n+1)}$ bei, so ergibt sich die Lösung unmittelbar. Wir erhalten
\[
\begin{aligned}
&\operatorname{tang}(u-u^0)\\
&=\frac{\begin{gathered}mM(n\cos(\psi-U)\sin(\psi-u^0)\\+\sin(\psi-U)\cos(\psi-u^0))R^{-(n+1)}\end{gathered}}{\begin{gathered}mT+\theta+mM(n\cos(\psi-U)\cos(\psi-u^0)\\-\sin(\psi-U)\sin(\psi-u^0))R^{-(n+1)}\end{gathered}}
\end{aligned}
\]
Mit demselben Recht können wir im Nenner den Teil weglassen, der den Faktor $R^{-(n+1)}$ enthält, oder setzen
\[
\begin{aligned}
\operatorname{tang}(u-u^0)&=\frac{mM}{mT+\theta}(n\cos(\psi-U)\sin(\psi-u^0)\\
&\qquad+\sin(\psi-U)\cos(\psi-u^0))R^{-(n+1)}\\
&=FR^{-(n+1)}
\end{aligned}
\]

Wollen wir dagegen die weiteren Terme berücksichtigen, so ist klar, dass sich $\operatorname{tang}(u-u^0)$ in eine Reihe folgender Form entwickeln lässt
\[
\operatorname{tang}(u-u^0)=FR^{-(n+1)}+F'R^{-(n+2)}+F''R^{-(n+3)}+\text{usw.}
\]
Eine kurze Überlegung zeigt, dass die Koeffizienten $F,F',F''$ usw. bis einschließlich zum Koeffizienten der Potenz $R^{-(2n+1)}$ der Reihe nach aus
\[
\frac{f}{mT+\theta},\quad\frac{f'}{mT+\theta},\quad\frac{f''}{mT+\theta}\quad\text{usw.}
\]
entstehen, indem man $u$ durch $u^0$ ersetzt. Vom nächsten Term an kommen neue Beiträge hinzu, die wir für unseren Zweck jedoch nicht genauer verfolgen müssen. Offenbar lässt sich übrigens $u-u^0$ in eine Reihe ähnlicher Form entwickeln, die sogar bis zur Potenz $R^{-(3n+2}$ mit der Reihe für $\operatorname{tang}(u-u^0)$ übereinstimmt.

%
\SourceLeaf{110}
\Article{18}
Stellt man die zweite Nadel an verschiedenen Punkten derselben Geraden auf, sodass $\psi$ und $U$ unverändert bleiben und sich nur der Abstand $R$ ändert, und beobachtet man die Ablenkungen der beweglichen Nadel aus ihrer Gleichgewichtslage bei Abwesenheit der zweiten Nadel, also die Winkel $u-u^0$, so lassen sich daraus offenbar durch Elimination die Werte der Koeffizienten $F,F',F''$ usw. ermitteln, soweit sie noch merklich ins Gewicht fallen. Damit erhalten wir
\[
\frac MT=\left(1+\frac{\theta}{Tm}\right)\frac{F}{n\cos(\psi-U)\sin(\psi-u^0)+\sin(\psi-U)\cos(\psi-u^0)}
\]
Dabei lässt sich der Wert von $\frac{\theta}{Tm}$ nach dem in Artikel $8$ beschriebenen Verfahren bestimmen. Für eine einfachere praktische Durchführung lohnt es sich, Folgendes zu beachten.

I. Anstelle eines Vergleichs von $u$ mit $u^0$ empfiehlt es sich, zwei entgegengesetzte Ablenkungen miteinander zu vergleichen. Dazu kehrt man die Lage der zweiten Nadel um, lässt also $R$ und $\psi$ unverändert und vergrößert den Winkel $U$ um zwei rechte Winkel. Bezeichnen wir die zu diesen Lagen gehörenden Werte von $u$ mit $u',u''$, so wäre bei vollkommener Symmetrie \textit{genau} $u''=-u'$, sofern zugleich $u^0=0$ wäre. Es ist aber überflüssig, diese Bedingungen peinlich genau einzuhalten. Denn $u'$ und $u''$ werden offenbar durch ähnliche Reihen bestimmt, deren erste Terme \textit{genau} entgegengesetzte Werte haben. Damit werden auch $\tfrac12(u'-u'')$ und $\operatorname{tang}\tfrac12(u'-u'')$ durch eine ähnliche Reihe bestimmt, in der der Koeffizient des ersten Terms \textit{genau} $=F$ ist.

II. Noch besser ist es, stets vier Versuche zusammenzufassen und dabei auch den Winkel $\psi$ um zwei rechte Winkel zu ändern oder den Abstand $R$ auf der anderen Seite zu nehmen. Entsprechen den beiden letzten Versuchen die Werte von $u$, nämlich $u''',u''''$, so wird auch die Differenz $\tfrac12(u'''-u'''')$ durch eine ähnliche Reihe ausgedrückt, deren erster Term ebenfalls den Koeffizienten $=F$ hat. Man beachte, wie sich aus dem Vorangehenden leicht ergibt, dass für ungerades $n$ die Koeffizienten $F,F'',F''''$ usw. in den beiden Reihen für $u'-u^0$ und $u'''-u^0$ bis ins Unendliche genau gleich und die Koeffizienten $F',F''',F^{\mathrm{v}}$ usw. bis ins Unendliche genau entgegengesetzt wären. Entsprechendes würde für $u''-u^0$ und $u''''-u^0$ gelten, sodass in der Reihe für $u'-u''+u'''-u''''$ jeder zweite Term wegfiele. In der Natur, wo $n=2$ ist, gilt diese Beziehung zwischen den Reihen für $u'-u^0$ und $u'''-u^0$ im Allgemeinen jedoch nicht genau. Schon bei der Potenz $R^{-6}$ ergeben sich Koeffizienten, die nicht genau entgegengesetzt sind. Man kann jedoch zeigen, dass auch dieser Term in der Kombination $u'-u''+u'''-u''''$ vollständig wegfällt, sodass $\operatorname{tang}\tfrac14(u'-u''+u'''-u'''')$ die Form hat
\[
LR^{-3}+L'R^{-5}+L''R^{-7}+\text{usw.}
\]
\SourceLeaf{111}oder allgemeiner, wenn wir den Wert von $n$ vorerst offenlassen, die Form
\[
LR^{-(n+1)}+L'R^{-(n+3)}+L''R^{-(n+5)}+\text{usw.}
\]
mit $L=F$.

III. Die Winkel $\psi,U$ wählt man zweckmäßig so, dass kleine Fehler bei ihrer Messung den Wert von $F$ nicht merklich ändern. Dazu muss der Wert von $U$ für einen \textit{gegebenen} Wert von $\psi$ so gewählt werden, dass $F$ ein Maximum annimmt. Es muss also gelten
\[
\operatorname{cotang}(\psi-U)=n\operatorname{tang}(\psi-u^0)
\]
Daraus ergibt sich
\[
F=\pm\frac{mM}{mT+\theta}\BareRoot{(nn\sin(\psi-u^0)^2+\cos(\psi-u^0)^2)}
\]

Der Winkel $\psi$ wiederum muss so gewählt werden, dass dieser Wert von $F$ entweder ein Maximum oder ein Minimum annimmt. Das Maximum tritt bei $\psi-u^0=90^0$ oder $270^0$ ein, wo gilt
\[
F=\pm\frac{nmT}{mT+\theta}
\]
und das Minimum bei $\psi-u^0=0$ oder $180^0$, wo gilt
\[
F=\pm\frac{mM}{mT+\theta}
\]

%
\Needspace{18\baselineskip}
\Article{19}
Damit stehen zwei Methoden zur Verfügung, die sich für die praktische Durchführung besonders gut eignen. Die folgenden Tabellen zeigen die Anordnungen im Einzelnen.

\expandafter\def\csname HistoricalNoteText11\endcsname{Genauer gesagt, senkrecht zur vertikalen Ebene, der der Wert $u=u^0$ entspricht, also zu der Ebene, in der sich die magnetische Achse bei fehlender zweiter Nadel im Gleichgewicht befindet. In der Praxis kann man den Unterschied jedoch stets unbedenklich vernachlässigen, sowohl weil er klein ist als auch aufgrund eben der Überlegung, von der wir im vorangehenden Artikel unter III ausgegangen sind.}
\begin{center}
\textit{Erste Methode.}

Mittelpunkt und Achse der zweiten Nadel liegen beide auf einer Geraden senkrecht zum magnetischen Meridian\HistoricalNote{11}.

\begin{tabular}{c|c|c|l|l}
& & &Mitte&Nordpol\\
Ablenkung&\multicolumn{2}{c|}{Nadellage}&nach&nach\\\hline
$u=u'$&$\psi=90^0$&$U=90^0$&Osten&Osten\\
$u=u''$&$\psi=90^0$&$U=270^0$&Osten&Westen\\
$u=u'''$&$\psi=270^0$&$U=90^0$&Westen&Osten\\
$u=u''''$&$\psi=270^0$&$U=270^0$&Westen&Westen
\end{tabular}
\end{center}
\SourceLeaf{112}
\expandafter\def\csname HistoricalNoteText12\endcsname{Die bei diesen Versuchen verwendeten Nadeln sind etwa $0^{\mathrm m}3$ lang. Hätten wir es gewagt, den Term $R^{-7}$ in die Rechnungen einzubeziehen, wäre die Sicherheit eher gesunken als gestiegen.}
\Needspace{13\baselineskip}
\begin{center}
\textit{Zweite Methode.}\par
Der Mittelpunkt der zweiten Nadel liegt im magnetischen Meridian, ihre Achse steht senkrecht auf ihm.
\begin{tabular}{c|cc|cc}
Ablenkung&\multicolumn{4}{c}{Nadellage}\\
&&&Mitte nach&Nordpol nach\\\hline
$u=u'$&$\psi=0$&$U=270^0$&Norden&Westen\\
$u=u''$&$\psi=0$&$U=270^0$&Norden&Osten\\
$u=u'''$&$\psi=180^0$&$U=90^0$&Süden&Westen\\
$u=u''''$&$\psi=180^0$&$U=90^0$&Süden&Osten
\end{tabular}
\end{center}

Setzen wir dann $\frac14(u'-u''+u'''-u'''')=v$ und
\[
\operatorname{tang}v=LR^{-(n+1)}+L'R^{-(n+3)}+L''R^{-(n+5)}+\text{usw.}
\]
so ergibt sich
\[
\begin{aligned}
\text{erste Methode}\qquad L&=\frac{nmM}{mT+\theta}\\
\text{zweite Methode}\qquad L&=\frac{mM}{mT+\theta}
\end{aligned}
\]
%
\Article{20}
Aus der Theorie der Elimination folgt leicht, dass die unvermeidlichen Beobachtungsfehler die Rechnung unsicherer machen. Je mehr Koeffizienten durch Elimination zu bestimmen sind, desto größer ist die Unsicherheit. Deshalb ist das in Artikel $18$, II. vorgeschriebene Verfahren besonders wertvoll, denn es unterdrückt die Koeffizienten der Potenzen $R^{-(n+2)},R^{-(n+4)}$. Bei vollkommener Symmetrie würden diese Terme zwar von selbst wegfallen, doch wäre es zu unsicher, sich darauf zu verlassen. Eine kleine Abweichung von der Symmetrie fiele bei der ersten Methode weit weniger ins Gewicht als bei der zweiten. Bei der ersten Methode achte man wenigstens auf den Punkt $h'$. Liegt dieser Punkt, von dem aus die Abstände gemessen werden, hinreichend genau im magnetischen Meridian durch $h$, so wird sich zwischen $u'-u''$ und $u'''-u''''$ kaum ein merklicher Unterschied zeigen. Bei der zweiten Methode verhält es sich anders, besonders wenn der Apparat eine exzentrische Aufhängung erfordert. Mit dieser Methode erzielt man stets eine viel geringere Genauigkeit, wenn der Raum keine Beobachtungen von beiden Seiten erlaubt. Die erste Methode ist noch aus einem weiteren Grund vorzuziehen. Da in der Natur $n=2$ ist, liefert sie einen doppelt so großen Wert von $L$ wie die zweite. Will man jedoch bei der zweiten Methode mit exzentrischer Aufhängung den von $R^{-(n+2)}$ abhängigen Term so weit wie möglich beseitigen, \SourceLeaf{113}so muss man den Punkt $h'$ so wählen, dass die Mitte der Nadel (für $u=u^0$) genau zwischen $h$ und $h'$ liegt. Die Rechnung, die dieses Ergebnis geliefert hat, muss hier jedoch der Kürze halber entfallen.

%
\Article{21}
In den vorangehenden Rechnungen haben wir den Exponenten $n$ unbestimmt gelassen. Vom $24$.—$28$. Juni $1832$ führten wir zwei Versuchsreihen durch und dehnten sie auf die größten Abstände aus, die der Raum zuließ. Daraus wird sehr deutlich hervorgehen, welchen Wert die Natur verlangt. In der ersten Reihe wurde die zweite Nadel auf einer Geraden senkrecht zum magnetischen Meridian aufgestellt (nach der ersten Methode in Artikel $19$), in der zweiten lag der Mittelpunkt der Nadel im Meridian selbst. Die Tabelle gibt einen Überblick über die Ergebnisse dieser Versuche. Die Abstände $R$ sind in Bruchteilen eines Meters angegeben, und die Werte des Winkels $\frac14(u-u'+u''-u''')$ werden für die erste Reihe mit $v$, für die zweite mit $v'$ bezeichnet.
\begin{center}
\begin{tabular}{c|rrr|rrr}
$R$&\multicolumn{3}{c|}{$v$}&\multicolumn{3}{c}{$v'$}\\\hline
$1^{\mathrm m}1$&&&&$1^0$&$57'$&$24''8$\\
$1{,}2$&&&&$1$&$29$&$40{,}5$\\
$1{,}3$&$2^0$&$13'$&$51''2$&$1$&$10$&$19{,}3$\\
$1{,}4$&$1$&$47$&$28{,}6$&$0$&$55$&$58{,}9$\\
$1{,}5$&$1$&$27$&$19{,}1$&$0$&$45$&$14{,}3$\\
$1{,}6$&$1$&$12$&$7{,}6$&$0$&$37$&$12{,}2$\\
$1{,}7$&$1$&$0$&$9{,}9$&$0$&$30$&$57{,}9$\\
$1{,}8$&$0$&$50$&$52{,}5$&$0$&$25$&$59{,}5$\\
$1{,}9$&$0$&$43$&$21{,}8$&$0$&$22$&$9{,}2$\\
$2{,}0$&$0$&$37$&$16{,}2$&$0$&$19$&$1{,}6$\\
$2{,}1$&$0$&$32$&$4{,}6$&$0$&$16$&$24{,}7$\\
$2{,}5$&$0$&$18$&$51{,}9$&$0$&$9$&$36{,}1$\\
$3{,}0$&$0$&$11$&$0{,}7$&$0$&$5$&$33{,}7$\\
$3{,}5$&$0$&$6$&$56{,}9$&$0$&$3$&$28{,}9$\\
$4{,}0$&$0$&$4$&$35{,}9$&$0$&$2$&$22{,}2$
\end{tabular}
\end{center}

Schon ein flüchtiger Blick auf diese Zahlen zeigt, dass bei größeren Werten die Zahlen der zweiten Spalte ungefähr doppelt so groß sind wie die der dritten und die Zahlen beider Spalten ungefähr im umgekehrten Verhältnis zum Kubus der Abstände stehen. Somit kann kein Zweifel daran bleiben, dass der Wert $n=2$ richtig ist. Um dieses \SourceLeaf{114}Gesetz in den einzelnen Versuchen noch weiter zu bestätigen, haben wir alle Zahlen nach der Methode der kleinsten Quadrate behandelt und die folgenden Koeffizienten erhalten.
\[
\begin{aligned}
\operatorname{tang}v&=0{,}086870R^{-3}-0{,}002185R^{-5}\\
\operatorname{tang}v'&=0{,}043435R^{-3}+0{,}002449R^{-5}
\end{aligned}
\]

Hier folgt der Vergleich der nach diesen Formeln berechneten Werte mit den beobachteten Werten.
\begin{center}
\textit{Berechnete Werte.}\par
\nopagebreak[4]
\setlength{\tabcolsep}{4pt}
\begin{tabular}{c||rrr|r||rrr|r}
$R$&\multicolumn{3}{c|}{$v$}&Differenz&\multicolumn{3}{c|}{$v'$}&Differenz\\\hline
$1^{\mathrm m}1$&&&&&$1^0$&$57'$&$22''0$&$+2''8$\\
$1{,}2$&&&&&$1$&$29$&$46{,}5$&$-6{,}0$\\
$1{,}3$&$2^0$&$13'$&$50''4$&$+0''8$&$1$&$10$&$13{,}3$&$+6{,}0$\\
$1{,}4$&$1$&$47$&$24{,}1$&$+4{,}5$&$0$&$55$&$58{,}7$&$+0{,}2$\\
$1{,}5$&$1$&$27$&$28{,}7$&$-9{,}6$&$0$&$45$&$20{,}9$&$-6{,}6$\\
$1{,}6$&$1$&$12$&$10{,}9$&$-3{,}3$&$0$&$37$&$15{,}4$&$-3{,}2$\\
$1{,}7$&$1$&$0$&$14{,}9$&$-5.0$&$0$&$30$&$59{,}1$&$-1{,}2$\\
$1{,}8$&$0$&$50$&$48{,}3$&$+4{,}2$&$0$&$26$&$2{,}9$&$-3{,}4$\\
$1{,}9$&$0$&$43$&$14{,}0$&$+7{,}8$&$0$&$22$&$6{,}6$&$+2{,}6$\\
$2{,}0$&$0$&$37$&$5{,}6$&$+10{,}6$&$0$&$18$&$55{,}7$&$+5{,}9$\\
$2{,}1$&$0$&$32$&$3{,}7$&$+0{,}9$&$0$&$16$&$19{,}8$&$+4{,}9$\\
$2{,}5$&$0$&$19$&$2{,}1$&$-10{,}2$&$0$&$9$&$38{,}6$&$-2{,}5$\\
$3{,}0$&$0$&$11$&$1{,}8$&$-1{,}1$&$0$&$5$&$33{,}9$&$-0{,}2$\\
$3{,}5$&$0$&$6$&$57{,}1$&$-0{,}2$&$0$&$3$&$29{,}8$&$-1{,}0$\\
$4{,}0$&$0$&$4$&$39.6$&$-3{,}7$&$0$&$2$&$20{,}5$&$+1{,}7$
\end{tabular}
\end{center}

%
\Article{22}
Die vorangehenden Versuche wurden vor allem unternommen, um das Gesetz der magnetischen Wirkung über jeden Zweifel zu erheben. Außerdem sollten sie zeigen, wie viele Terme der Reihe man berücksichtigen sollte und welche Genauigkeit die Versuche zulassen. Sie haben gezeigt, dass, wenn wir bei den Abständen das Vierfache der Nadellänge nicht \SourceLeaf{115}unterschreiten, zwei Terme der Reihe genügen\HistoricalNote{12}. Die Unterschiede, die sich aus der Rechnung ergeben haben, dürfen übrigens keineswegs bloß als Beobachtungsfehler gelten. Mehrere Vorkehrungen, von deren Anwendung wir eine noch bessere Übereinstimmung erhoffen dürfen, waren damals noch nicht vorbereitet. Dazu gehören Korrekturen wegen der stündlichen Schwankungen der Intensität des Erdmagnetismus. Man muss sie mithilfe einer weiteren Nadel zum Vergleich berücksichtigen, nach dem Vorbild des Verfahrens, das wir in Artikel $10$, II. besprochen haben. Um den Wert des Erdmagnetismus zu bestimmen, soweit er sich aus \textit{diesen} Versuchen ableiten lässt, fügen wir eine Übersicht der übrigen einschlägigen Versuche hinzu.

Der Wert des Bruchs $\frac{\theta}{Tm}$ für die erste Nadel und den Faden, an dem sie hing, wurde nach dem in Artikel $8$ angegebenen Verfahren zu $=\frac{1}{251{,}96}$ bestimmt. Daraus folgt
\[
\frac MT=0{,}0436074
\]
Dieser Zahl liegt der Meter als Einheit der Abstände zugrunde. Ziehen wir als Einheit den Millimeter vor, so müssen wir diese Zahl mit dem Kubus von tausend multiplizieren. Das ergibt
\[
\frac MT=43607400
\]

Für die zweite Nadel ergaben die am $28$. Juni durchgeführten Versuche, die denen für eine andere Nadel in Artikel $11$ ganz entsprachen, das folgende Ergebnis, wenn man den Millimeter, das Milligramm und die Sekunde der mittleren Sonnenzeit als Einheiten nahm.
\[
TM=135457900
\]
Eliminiert man daraus die Größe $M$, so folgt
\[
T=1{,}7625
\]
%
\Article{23}
Bei Versuchen zur Bestimmung des absoluten Werts $T$ des Erdmagnetismus ist es wichtig, alle Versuche innerhalb einer nicht zu langen Zeit abzuschließen, damit keine merkliche Änderung des magnetischen Zustands der verwendeten Nadeln zu befürchten ist. Für die Beobachtung der Ablenkungen der beweglichen Nadel empfiehlt es sich daher, nur die erste Methode aus Artikel $20$ anzuwenden und lediglich \SourceLeaf{116}zwei geeignet gewählte, verschiedene Abstände zu verwenden, sofern zwei Terme der Reihe genügen. Unter mehreren Anwendungen dieser Methode wählen wir hier diejenige als Beispiel, auf die wir die größte Sorgfalt verwendet haben. Die Abstände wurden dabei mit mikroskopischer Genauigkeit gemessen.

Die Versuche wurden am $1832$ Sept. $18$ mit zwei Apparaten durchgeführt, die wir durch die Buchstaben $A,B$ unterscheiden, und mit drei Nadeln, die wir mit den Zahlen $1,2,3$ bezeichnen. Die Nadeln $1,2$ sind dieselben, die in Artikel $11$ als erste und zweite Nadel bezeichnet wurden. Die Versuche gliedern sich in zwei Teile.

Zunächst wurden die gleichzeitigen Schwingungen der Nadel $1$ im Apparat $A$ und der Nadel $2$ im Apparat $B$ beobachtet. Für die Dauer einer Schwingung ergab sich, auf unendlich kleine Amplitude zurückgeführt
\begin{center}
\begin{tabular}{lcl}
Nadel $1$&.\ .\ .\ .\ .\ .&$15''22450$\\
Nadel $2$&.\ .\ .\ .\ .\ .&$17{,}29995$
\end{tabular}
\end{center}
Der erste Wert wurde aus $305$, der zweite aus $264$ Schwingungen ermittelt.

Anschließend wurde Nadel $3$ im Apparat $A$ aufgehängt und Nadel $1$ auf der Geraden senkrecht zum magnetischen Meridian sowohl nach Osten als auch nach Westen, jeweils auf zwei Arten, aufgestellt. Die Ablenkung der Nadel $3$ wurde für jede Lage der Nadel $1$ beobachtet. Die Versuche wurden bei zwei verschiedenen Abständen $R$ wiederholt und ergaben die folgenden Werte des Winkels $v$, der wie in den Artikeln $19$, $21$ zu verstehen ist.
\[
\begin{aligned}
R&=1^{\mathrm m}2,&\qquad v&=3^0\ 42'\ 19''4\\
R'&=1{,}6.&v'&=1\ 34\ 19{,}3
\end{aligned}
\]
Auch während dieser Versuche wurden die Schwingungen der Nadel $2$ im Apparat $B$ beobachtet. Für die mittlere Zeit ergab sich aus $414$ Schwingungen die Dauer einer unendlich kleinen Schwingung $=17''29484$.

Die Zeiten wurden mit einem Chronometer gemessen, dessen täglicher Nachgang $=14''24$ betrug.

Bezeichnen $M,m$ die Momente des freien Magnetismus der Nadeln $1$ und $3$ und $\theta$ die Torsionskonstante des Fadens im Apparat $A$, während er die Nadel $1$ oder $3$ trug (sie haben fast dasselbe Gewicht), so haben wir
\[
\frac{\theta}{TM}=\frac1{597{,}4}
\]
wie in Artikel $11$, und
\[
\frac{\theta}{Tm}=\frac1{721{,}6}
\]
da die Nadel $3$ stärker magnetisiert war als die Nadel $1$.
\par
\SourceLeaf{117}
Das Trägheitsmoment der Nadel $1$ war bereits aus früheren Versuchen bekannt (siehe Artikel $11$). Sie hatten $K=4228732400$ ergeben, mit Millimeter und Milligramm als Einheiten.

Die Thermometeranzeige änderte sich in den beiden Räumen, in denen die Apparate aufgestellt waren, während der gesamten Versuchszeit so wenig, dass man sie nicht berücksichtigen muss.

Gehen wir nun zur Auswertung dieser Versuche über, um daraus die Intensität $T$ des Erdmagnetismus zu bestimmen. Die ungleichen Schwingungszeiten der Nadel $2$ zeigen eine leichte Änderung dieser Intensität. Um einen bestimmten Wert angeben zu können, führen wir daher die beobachtete Schwingungsdauer der Nadel $1$ auf den mittleren Zustand des Erdmagnetismus während des zweiten Teils der Beobachtungen zurück. Diese Zeit erfordert eine weitere Korrektur wegen des Nachgangs des Chronometers und eine dritte wegen der Torsion des Fadens. So ergibt sich für die reduzierte Dauer einer Schwingung der Nadel $1$
\[
\begin{aligned}
&=15{,}22450\times\frac{17{,}29484}{17{,}29995}\mathpunct{.}\frac{86400}{86385{,}76}\mathpunct{.}\BareRoot{\frac{598{,}4}{597{,}4}}\\
&=15''23530=t
\end{aligned}
\]

Daraus ergibt sich der Wert des Produkts $TM=\frac{\pi\pi K}{tt}=179770600$. Der kleine Unterschied zwischen diesem Wert und demjenigen, den wir oben in Artikel $11$ für den $11$. September gefunden haben, ist sowohl der Änderung des Erdmagnetismus als auch der Änderung des magnetischen Zustands der Nadel zuzuschreiben.

Aus den beobachteten Ablenkungen erhalten wir
\[
F=\frac{R'^5\operatorname{tang}v'-R^5\operatorname{tang}v}{R'R'-RR}=113056200
\]
wenn wir den Millimeter als Einheit nehmen. Daraus folgt
\[
\frac MT=\frac12F\left(1+\frac{\theta}{Tm}\right)=56606437
\]
Der Vergleich dieser Zahl mit dem Wert von $TM$ ergibt schließlich
\[
T=1{,}782088
\]
als Wert der Intensität der horizontalen erdmagnetischen Kraft am $18$. September um $5$ Uhr.

%
\SourceLeaf{118}
\Article{24}
Die vorangehenden Versuche wurden auf der Sternwarte durchgeführt. Die Apparate wurden so aufgestellt, dass Eisen möglichst weit von ihnen ferngehalten wurde. Trotzdem ist nicht zu bezweifeln, dass die zahlreichen Eisenmassen in den Wänden, Fenstern und Türen des Gebäudes und selbst die Eisenteile der größeren astronomischen Instrumente, in denen die erdmagnetische Kraft selbst Magnetismus hervorruft, eine merkliche Wirkung auf die aufgehängten Nadeln ausüben. Die daraus entstehenden Kräfte verändern sowohl die Richtung als auch die Intensität des Erdmagnetismus ein wenig. Unsere Versuche liefern daher den am Standort des Apparats $A$ durch diese Störung veränderten Wert der Intensität. Diese Abweichung muss praktisch konstant bleiben, solange die Eisenmassen ihre Lage beibehalten und sich die Elemente des Erdmagnetismus selbst, nämlich Intensität und Richtung, nicht wesentlich ändern. Wie groß die Veränderung ist, ist bisher unbekannt, doch würde ich kaum glauben, dass sie über ein oder zwei Hundertstel des Gesamtwerts hinausgeht. Es dürfte jedoch nicht schwierig sein, ihre Größe wenigstens näherungsweise durch Versuche zu bestimmen. Dazu wären die gleichzeitigen Schwingungen zweier Nadeln zu beobachten, von denen die eine am gewohnten Ort auf der Sternwarte, die andere im Freien in hinreichender Entfernung vom Gebäude oder von anderen störenden Eisenmassen aufgehängt würde. Anschließend müssten die Nadeln ihre Plätze tauschen. Bisher hat sich keine Gelegenheit ergeben, diese Versuche durchzuführen. Die sicherste Abhilfe wird jedoch ein eigenes Gebäude für magnetische Beobachtungen schaffen, das dank königlicher Großzügigkeit bald errichtet werden soll. Bei seinem Bau wird Eisen vollständig ausgeschlossen.

%
\Article{25}
Neben den angeführten Versuchen haben wir viele weitere ähnliche Versuche durchgeführt, die früheren allerdings mit erheblich geringerer Sorgfalt. Dennoch ist es nützlich, ihre Ergebnisse hier zusammenzustellen. Ausgenommen sind die Ergebnisse, die vor der Aufstellung der feineren Apparate mit einfacheren Hilfsmitteln an Nadeln sehr unterschiedlicher Abmessungen gewonnen wurden, obwohl \textit{alle} wenigstens eine Annäherung an den wahren Wert ergaben. Bei den wiederholten Versuchen erhielten wir nacheinander folgende Werte von $T$.
\SourceLeaf{119}
\begin{center}
\begin{tabular}{c|l|l}
Nummer&Datum, $1832$&$T$\\
I&Mai $21$&$1{,}7820$\\
II&Mai $24$&$1{,}7694$\\
III&Juni $4$&$1{,}7713$\\
IV&Juni $24$—$28$&$1{,}7625$\\
V&Juli $23$, $24$&$1{,}7826$\\
VI&Juli $25$, $26$&$1{,}7845$\\
VII&Sept. $9$&$1{,}7764$\\
VIII&Sept. $18$&$1{,}7821$\\
IX&Sept. $27$&$1{,}7965$\\
X&Okt. $15$&$1{,}7860$
\end{tabular}
\end{center}
Die Versuche V—IX wurden alle am selben Ort durchgeführt, die Versuche I—IV dagegen an anderen Orten. Versuch X ist eigentlich ein gemischter Fall, da die Ablenkungen am gewohnten Ort, die Schwingungen dagegen anderswo beobachtet wurden. Bei den Versuchen VII und VIII wurde fast dieselbe Sorgfalt aufgewandt, bei IV, V, VI, X etwas weniger und bei I—III erheblich weniger. Für die Versuche I—VIII wurden verschiedene Nadeln von nahezu gleichem Gewicht und gleicher Länge verwendet (das Gewicht lag zwischen $400$ und $440$ Gramm). Bei Versuch X kam dagegen eine Nadel mit einem Gewicht von $1062$ Gramm und einer Länge von $485$ Millimetern zum Einsatz. Versuch IX wurde nur unternommen, um zu sehen, welcher Grad an Genauigkeit mit einer eher kleinen Nadel erreichbar ist. Die verwendete Nadel wog nur $58$ Gramm, doch wurde im Übrigen nicht weniger Sorgfalt aufgewandt als bei den Versuchen VII und VIII. Zweifellos wird die Genauigkeit der Beobachtungen merklich zunehmen, wenn noch schwerere Nadeln verwendet werden, etwa solche mit einem Gewicht von bis zu $2000$ oder $3000$ Gramm.

%
\Article{26}
Wird die Intensität des Erdmagnetismus $T$ durch eine \textit{Zahl} $k$ ausgedrückt, so liegt dieser Zahl eine bestimmte Einheit $V$ zugrunde, nämlich eine Kraft derselben Art. Ihr Zusammenhang mit den anderen, unmittelbar gegebenen Einheiten ist im Vorangehenden enthalten, allerdings in etwas verwickelter Form. Es lohnt sich daher, diesen Zusammenhang hier erneut darzustellen, damit unmittelbar deutlich wird, wie sich die Zahl $k$ ändert, wenn wir von anderen Grundeinheiten ausgehen.

\SourceLeaf{120}
\expandafter\def\csname HistoricalNoteText13\endcsname{Es wird kaum nötig sein, darauf hinzuweisen, dass die den Buchstaben bisher gegebenen Bedeutungen hier nicht mehr gelten.}
Um die Einheit $V$ festzulegen, mussten wir von der Einheit des freien Magnetismus $M$\HistoricalNote{13} und der Einheit des Abstands $R$ ausgehen. Wir setzten $V$ gleich der Kraft, die $M$ im Abstand $R$ ausübt.

Als Einheit $M$ nahmen wir diejenige Menge magnetischer Flüssigkeit, die auf eine gleich große Menge $M$ im Abstand $R$ eine bewegende Kraft (oder, wenn man will, einen Druck) ausübt, die gleich der als Einheit gewählten Kraft $W$ ist. Sie ist also gleich der Kraft, die die als Einheit gewählte beschleunigende Kraft $A$ auf die als Einheit gewählte Masse $P$ ausübt.

Zur Festlegung der Einheit $A$ gibt es zwei Wege. Man kann sie entweder einer unmittelbar gegebenen gleichartigen Kraft entnehmen, etwa der Schwerkraft am Beobachtungsort, oder aus ihrer Wirkung bei der Bewegung von Körpern bestimmen. Beim zweiten Verfahren, dem wir in unseren Rechnungen gefolgt sind, braucht man zwei neue Einheiten, die Zeiteinheit $S$ und die Geschwindigkeitseinheit $C$. Als Einheit $A$ nimmt man die beschleunigende Kraft, die bei einer Wirkungsdauer $S$ die Geschwindigkeit $C$ hervorbringt. Als diese Geschwindigkeit nimmt man schließlich diejenige der gleichförmigen Bewegung über die Strecke $R$ in der Zeit $S$.

Die Einheit $V$ hängt also offenbar von drei Einheiten ab, entweder von $R,P,A$ oder von $R,P,S$.

Nehmen wir nun an, dass wir die Einheiten $V,R,M,W,A,P,C,S$ durch $V',\allowbreak R',\allowbreak M',\allowbreak W',\allowbreak A',\allowbreak P'.\allowbreak\ C',\allowbreak S'$ ersetzen, die untereinander genauso zusammenhängen wie die bisherigen. In der Einheit $V'$ werde der Erdmagnetismus durch die Zahl $k'$ ausgedrückt. Zu untersuchen ist, wie sie mit $k$ zusammenhängt.

Setzen wir
\[
\begin{aligned}
V&=vV'\\
R&=rR'\\
M&=mM'\\
W&=wW'\\
A&=aA'\\
P&=pP'\\
C&=cC'\\
S&=sS'
\end{aligned}
\]
so sind $v,r,m,w,a,p,c,s$ reine Zahlen, und es gilt
\SourceLeaf{121}
\[
\begin{aligned}
kV&=k'V'\quad\text{oder}\quad kv=k'\\
v&=\frac m{rr}\\
\frac{mm}{rr}&=w=pa\\
a&=\frac cs\\
c&=\frac rs
\end{aligned}
\]
Aus der Verbindung dieser Gleichungen ergibt sich
\[
\begin{aligned}
\text{I.}\qquad k'&=k\BareRoot{\frac p{rss}}\\
\text{II.}\qquad k'&=k\BareRoot{\frac{pa}{rr}}
\end{aligned}
\]
Solange wir bei dem Verfahren bleiben, dem wir in unseren Rechnungen gefolgt sind, müssen wir die erste Formel verwenden. Nehmen wir zum Beispiel Meter und Gramm statt Millimeter und Milligramm als Einheiten, so gilt $r=\frac1{1000}$ und $p=\frac1{1000}$, also $k'=k$. Nehmen wir die Pariser Linie und das Berliner Pfund, so gilt $r=\frac1{2{,}255829}$ und $p=\frac1{467711{,}4}$, also $k'=0{,}002196161k$. Damit ergeben zum Beispiel die Versuche VIII den Wert $T=0{,}0039131$.

Ziehen wir es vor, das andere Verfahren zu wählen und die Schwerkraft als Einheit der beschleunigenden Kräfte zu nehmen, so setzen wir für die Göttinger Sternwarte $a=\frac1{9811{,}63}$. Solange wir Millimeter und Milligramm beibehalten, sind die Zahlen $k$ dann mit $0{,}01009554$ zu multiplizieren. Änderungen dieser Einheiten sind nach Formel II zu behandeln.

%
\Article{27}
Um die absolute Intensität zu erhalten, muss man die Intensität $T$ der horizontalen erdmagnetischen Kraft mit der Sekante der Inklination multiplizieren. Die Beobachtungen des hoch angesehenen \textsc{Humboldt} haben gezeigt, dass sich die Inklination in Göttingen ändert und in unserer Zeit abnimmt. Im Dezember $1805$ fand er $69^0\ 29'$, im September $1826$ dagegen $68^0\ 29'\ 26''$. Ich selbst fand am $23$. Juni $1832$ mit demselben Inklinationsinstrument, das einst der verstorbene \textsc{Mayer} benutzt hatte, $68^0\ 22'\ 52''$. Das scheint darauf hinzudeuten, dass sich die Abnahme verlangsamt. Ich würde dieser Beobachtung jedoch weniger Vertrauen schenken, sowohl wegen des weniger vollkommenen Instruments als auch weil die Beobachtung in der Sternwarte nicht hinreichend vor Störungen durch Eisenmassen geschützt war. Auch dieser Größe wird künftig mehr Aufmerksamkeit gewidmet werden.
%
\SourceLeaf{122}
\Article{28}
In dieser Abhandlung sind wir der allgemein üblichen Erklärung der magnetischen Erscheinungen gefolgt, weil sie diesen Erscheinungen vollständig gerecht wird und mit weit einfacheren Rechnungen auskommt als die Auffassung, die den Magnetismus galvano-elektrischen Kreisen um die Teilchen des magnetischen Körpers zuschreibt. Unser Urteil über diese Auffassung, die sich gewiss in mehrfacher Hinsicht empfiehlt, wollten wir offenlassen. Sie zu bestätigen oder zu verwerfen wäre verfrüht gewesen, da das Gesetz der gegenseitigen Wirkung zwischen den Elementen solcher Kreise noch nicht hinreichend erforscht zu sein scheint. Welche Auffassung von den rein magnetischen und den elektromagnetischen Erscheinungen man künftig auch annimmt, für die rein magnetischen Erscheinungen muss sie überall zum gleichen Ergebnis führen wie die übliche Auffassung. Was wir in dieser Abhandlung auf dieser Grundlage entwickelt haben, kann sich allein in der Form ändern, sein Gehalt bleibt derselbe.
%
\clearpage
\thispagestyle{empty}\SourceLeaf{123}
\pdfbookmark[0]{Allgemeine Theorie des Erdmagnetismus. Titel}{de-erdmagnetismus-title}\hypertarget{de-erdmagnetismus-title}{}\zlabel{de-erdmagnetismus-title}
\begin{center}
\vspace*{1in}
{\Large ALLGEMEINE THEORIE\par}
\bigskip
DES\par
\bigskip
{\Large ERDMAGNETISMUS\par}
\vspace{.5in}
{\small VON\par}
\bigskip
CARL FRIEDRICH GAUSS.\par
\vfill
\rule{.8\textwidth}{.3pt}\par
\medskip
{\small Resultate aus den Beobachtungen des magnetischen Vereins im Jahre 1838.\par
Herausgegeben von \textsc{Gauss} und \textsc{Weber}. Leipzig 1839.\par}
\medskip
\rule{.8\textwidth}{.3pt}\par
\end{center}
\clearpage
%
\SourceLeaf{124}\SourceLeaf{125}
\fancyhead[L]{\small Allgemeine Theorie des Erdmagnetismus}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{de-erdmagnetismus-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\pdfbookmark[0]{Allgemeine Theorie des Erdmagnetismus}{de-erdmagnetismus-body}\hypertarget{de-erdmagnetismus-body}{}\zlabel{de-erdmagnetismus-body}
\par\medskip
\centerline{ALLGEMEINE THEORIE}
\centerline{DES}
\centerline{ERDMAGNETISMUS.}
\medskip
Der unermüdliche Eifer, mit dem man in neuerer Zeit in allen Teilen der Erdoberfläche Richtung und Stärke der magnetischen Kraft der Erde zu erforschen sucht, ist umso erfreulicher, je deutlicher dabei das rein wissenschaftliche Interesse hervortritt. So wichtig die möglichst vollständige Kenntnis der Deklinationslinie für die Schifffahrt auch ist, ihr Bedarf reicht nicht weiter, und was darüber hinausgeht, ist für sie beinahe ohne Belang. Die Wissenschaft fördert zwar gern auch materielle Interessen, lässt sich aber nicht darauf beschränken und verlangt für alle Gegenstände ihrer Forschung die gleiche Anstrengung.

Die Ergebnisse magnetischer Beobachtungen stellt man auf Erdkarten gewöhnlich durch drei Liniensysteme dar, die man als Isogonen, Isoklinen und Isodynamen bezeichnet hat. Form und Lage dieser Linien ändern sich im Laufe der Zeit erheblich, sodass eine einzelne Zeichnung den Zustand der Erscheinung nur für einen bestimmten Zeitpunkt angibt. \textsc{Halley}s Deklinationskarte unterscheidet sich stark von \textsc{Barlow}s Darstellung aus dem Jahr 1833, und \textsc{Hansteen}s Inklinationskarte für 1780 weicht bereits stark von der heutigen Lage der Isoklinen ab. Die Versuche, die Intensität darzustellen, sind noch zu neu, als dass sich bei ihr schon ähnliche Änderungen \SourceLeaf{126}nachweisen ließen. Zweifellos werden sie sich im Laufe der Zeit einstellen. Alle diese Karten sind noch mehr oder weniger lückenhaft oder stellenweise unzuverlässig. Auch wenn sie wegen der Unzugänglichkeit einiger Teile der Erdoberfläche nie ganz vollständig sein können, bleibt zu hoffen, dass sie der Vollständigkeit mit raschen Schritten näherkommen.

Vom höheren Standpunkt der Wissenschaft aus ist diese möglichst vollständige Zusammenstellung der beobachteten Erscheinungen aber noch nicht das eigentliche Ziel. Man hat damit nur Ähnliches getan wie der Astronom, wenn er etwa die scheinbare Bahn eines Kometen auf der Himmelskugel beobachtet hat. Solange man die verwickelten Erscheinungen keinem einheitlichen Prinzip unterstellt hat, besitzt man nur die Bausteine und noch kein Gebäude. Für den Astronomen beginnt die Hauptarbeit erst, nachdem ihm der Himmelskörper aus dem Blick geraten ist. Gestützt auf das Gravitationsgesetz berechnet er aus den Beobachtungen die Elemente der wahren Bahn und kann dadurch sogar den weiteren Lauf mit Sicherheit angeben. Ebenso sollte der Physiker sich die Aufgabe stellen, die Grundkräfte, die die Erscheinungen des Erdmagnetismus hervorbringen, nach ihrer Wirkungsweise und ihren Beträgen zu erforschen, wenigstens soweit es die andersartigen und zum Teil weniger günstigen Umstände erlauben. Er sollte die Beobachtungen, soweit sie reichen, diesen Elementen unterordnen und so die Erscheinungen auch für Gebiete, in die die Beobachtung nicht vordringen konnte, wenigstens mit einer gewissen verlässlichen Annäherung vorwegnehmen. Es ist jedenfalls gut, dieses höchste Ziel vor Augen zu behalten und zu versuchen, die Wege dorthin gangbar zu machen, auch wenn die verfügbaren Daten gegenwärtig so unvollkommen sind, dass man sich dem Ziel selbst nur von Ferne nähern kann.

Ich will hier die früheren erfolglosen Versuche nicht erörtern, bei denen man das große Rätsel ohne jede physikalische Grundlage erraten zu können glaubte. Eine physikalische Grundlage kann man nur solchen Versuchen zugestehen, die die Erde als wirklichen Magneten betrachten und der Rechnung allein die nachgewiesene Fernwirkung eines Magneten zugrunde legen. Alle bisherigen Versuche dieser Art haben jedoch eines gemeinsam. Statt zunächst zu untersuchen, \textit{wie} dieser große Magnet beschaffen sein muss, um den Erscheinungen gerecht zu werden, und sich dabei auf eine \SourceLeaf{127}einfache oder eine sehr komplizierte Beschaffenheit einzustellen, gingen sie von vornherein von einer bestimmten einfachen Beschaffenheit aus und prüften, ob die Erscheinungen mit dieser Hypothese vereinbar waren. Darin wiederholt sich indessen nur, was die Geschichte der Astronomie und der Naturwissenschaften über die Anfänge so vieler unserer Kenntnisse berichtet.

Die einfachste Hypothese dieser Art nimmt einen einzigen sehr kleinen Magneten im Mittelpunkt der Erde an. Genauer gesagt setzt sie, da wohl kaum jemand ernsthaft an die wirkliche Existenz eines solchen Magneten geglaubt hat, voraus, dass der Magnetismus in der Erde so verteilt ist, dass seine Gesamtwirkung nach außen der Wirkung eines gedachten unendlich kleinen Magneten entspricht. Das lässt sich etwa mit der Gravitation zu einer homogenen Kugel vergleichen. Sie entspricht der Anziehung durch eine gleich große, im Mittelpunkt konzentrierte Masse. Unter dieser Voraussetzung sind die beiden Punkte, in denen die verlängerte magnetische Achse dieses Zentralmagneten die Erdoberfläche schneidet, die magnetischen Pole der Erde. Dort steht die Magnetnadel senkrecht, und zugleich ist die Intensität am größten. Auf dem Großkreis in der Mitte zwischen beiden Polen, dem magnetischen Äquator, ist die Inklination $=0$ und die Intensität halb so groß wie an den Polen. Zwischen dem magnetischen Äquator und einem Pol hängen sowohl Inklination als auch Intensität nur vom Abstand von diesem Äquator ab, also von der magnetischen Breite. Dabei ist der Tangens der Inklination gleich dem Doppelten des Tangens dieser Breite. Schließlich fällt die Richtung der horizontalen Nadel überall mit der Richtung eines zum nördlichen magnetischen Pol gezogenen Großkreises zusammen. Mit all diesen notwendigen Folgen der Hypothese stimmt die Natur jedoch nur ungefähr überein. In Wirklichkeit ist die Linie verschwindender Inklination eine doppelt gekrümmte Linie und kein Großkreis. Gleiche Neigungen ergeben keine gleichen Intensitäten. Die Richtungen der horizontalen Nadel laufen längst nicht alle in einem einzigen Punkt zusammen, und so weiter. Schon eine oberflächliche Betrachtung genügt also, um zu zeigen, dass diese Hypothese zu verwerfen ist. Trotzdem verwendet man einen der obigen Sätze noch heute als Näherung, um die Lage der Linie verschwindender Inklination aus Beobachtungen abzuleiten, die in einiger Entfernung von ihr bei mäßigen Inklinationen gemacht wurden.

Von einer ähnlichen Hypothese war bereits vor 80 Jahren \textsc{Tobias Mayer} \SourceLeaf{128}ausgegangen. Er setzte den unendlich kleinen Magneten allerdings in einem Abstand von etwa einem Siebtel des Erdradius vom Mittelpunkt an. Vermutlich wollte er die Rechnung nicht weiter verkomplizieren und behielt daher die an sich völlig willkürliche Einschränkung bei, dass die zur Magnetachse senkrechte Ebene durch den Erdmittelpunkt geht. So fand er, freilich nur für eine sehr kleine Zahl von Orten, eine recht gute Übereinstimmung der beobachteten Deklinationen und Inklinationen mit seiner Rechnung. Eine umfassendere Prüfung hätte aber bald gezeigt, dass sich mit dieser Hypothese die Gesamtheit der Erscheinungen bei diesen beiden Elementen nicht viel besser darstellen lässt als mit der zuerst erwähnten. Intensitätsbestimmungen gab es damals bekanntlich noch gar nicht.

\expandafter\def\csname HistoricalNoteText14\endcsname{Bei der Deklination kommt sogar einmal eine Abweichung von mehr als 29 Grad vor. Gerechterweise sollte man den Rechenfehler aber nach dem tatsächlichen Unterschied zwischen der berechneten und der beobachteten Gesamtrichtung beurteilen. Die Zahl der Deklinationsgrade allein gibt diesen Unterschied nicht an. Am betreffenden Ort beträgt er $11\frac{1}{2}$ Grad.}
\textsc{Hansteen} ist einen Schritt weiter gegangen und hat versucht, die Hypothese \textit{zweier} unendlich kleiner Magnete von ungleicher Lage und Stärke den Erscheinungen anzupassen. Entscheidend für die Zulässigkeit einer Hypothese bleibt immer der Vergleich ihrer Ergebnisse mit der Erfahrung. \textsc{Hansteen} hat seine Hypothese mit Beobachtungen an 48 verschiedenen Orten verglichen, darunter jedoch nur 12, an denen auch die Intensität bestimmt wurde, und überhaupt nur 6, für die alle drei Elemente vorliegen. Wir finden hier noch Abweichungen zwischen Rechnung und Beobachtung, die bei der Inklination auf fast 13 Grad ansteigen\HistoricalNote{14}.

Hält man so große Abweichungen für unvereinbar mit den Anforderungen an eine zufriedenstellende Theorie, so muss man folgern, dass die magnetische Beschaffenheit des Erdkörpers nicht durch eine Konzentration auf einen oder zwei einzelne unendlich kleine Magnete dargestellt werden kann. Damit ist nicht ausgeschlossen, dass man mit einer \textit{größeren} Anzahl solcher gedachten Magnete schließlich eine genügende Übereinstimmung erreichen könnte. Ob eine solche Form der Lösung ratsam wäre, ist aber eine ganz andere Frage. Tatsächlich scheint es, dass die schon bei zwei Magneten so \SourceLeaf{129}überaus mühsamen Rechnungen bei einer erheblich größeren Zahl auf unüberwindliche praktische Schwierigkeiten stoßen würden. Am besten wird es sein, diesen Weg ganz zu verlassen, der unwillkürlich an die Versuche erinnert. die Planetenbewegungen durch immer mehr Epizyklen zu erklären.

In dieser Abhandlung werde ich die allgemeine Theorie des Erdmagnetismus unabhängig von allen besonderen Hypothesen über die Verteilung der magnetischen Flüssigkeit im Erdkörper entwickeln und zugleich die Ergebnisse mitteilen, die ich bei der ersten Anwendung der Methode erhalten habe. So unvollkommen diese Ergebnisse auch sein müssen, können sie doch eine Vorstellung davon geben, was man künftig zu erreichen hoffen darf, wenn erst zuverlässige und vollständige Beobachtungen aus allen Teilen der Erde zur Verfügung stehen, um die Ergebnisse genauer und wiederholt zu verfeinern.

%
\Article{1}
Die Kraft, die einer in ihrem Schwerpunkt aufgehängten Magnetnadel an jedem Ort der Erde eine bestimmte Richtung gibt, nennt man die erdmagnetische Kraft, insofern der Sitz ihrer Ursache nur im Erdkörper selbst zu suchen ist. Dabei setzt man voraus, dass jede fremde äußere Ursache, die auf die Nadel wirken könnte, beseitigt ist, etwa die Nähe eines anderen künstlichen Magneten oder die Nähe des Leiters eines galvanischen Stroms. Allerdings ist fraglich, ob die regelmäßigen und unregelmäßigen stündlichen Änderungen dieser Kraft ihre unmittelbaren Ursachen nicht außerhalb des Erdkörpers haben könnten. Es ist zu hoffen, dass die Aufmerksamkeit, die die Naturforscher diesen Erscheinungen jetzt allgemein widmen, uns darüber künftig bedeutende Aufschlüsse geben wird. Man darf aber nicht vergessen, dass diese Änderungen vergleichsweise sehr klein sind. Es muss also eine viel stärkere, beständig wirkende Hauptkraft geben, deren Sitz wir in der Erde selbst annehmen. Daraus folgt unmittelbar, dass man die tatsächliche Grundlage für die Untersuchung dieser Hauptkraft eigentlich von den erwähnten anomalen Änderungen befreien sollte. Das ist nur durch \SourceLeaf{130}Mittelwerte aus zahlreichen fortgesetzten Beobachtungen möglich. Solange solche von den Änderungen bereinigten Ergebnisse für eine große Zahl von Punkten auf der gesamten Erdoberfläche fehlen, lässt sich höchstens eine Annäherung erreichen, bei der Abweichungen von der Größenordnung dieser Anomalien zurückbleiben können.

\Article{2}
Unseren Untersuchungen liegt die Annahme zugrunde, dass die erdmagnetische Kraft die Gesamtwirkung der magnetisierten Teile des Erdkörpers ist. Wir stellen uns die Magnetisierung als Trennung der magnetischen Flüssigkeit vor. Hat man diese Vorstellung einmal angenommen, dann gehört die Wirkungsweise dieser Flüssigkeiten zu den erwiesenen physikalischen Tatsachen. Gleichnamiges stößt sich ab, Ungleichnamiges zieht sich an, jeweils im umgekehrten Verhältnis zum Quadrat der Entfernung. Würden wir diese Vorstellung durch die von \textsc{Ampère} ersetzen, nach der es keine magnetischen Flüssigkeiten gibt und der Magnetismus allein in beständigen galvanischen Strömen in den kleinsten Teilen der Körper besteht, so änderte sich an den Ergebnissen gar nichts. Dasselbe würde gelten, wenn wir den Erdmagnetismus einer gemischten Ursache zuschrieben, sodass er teils aus der Trennung der magnetischen Flüssigkeiten in der Erde, teils aus galvanischen Strömen in ihr hervorginge. Bekanntlich kann man nämlich an die Stelle eines jeden galvanischen Stroms eine bestimmte Verteilung magnetischer Flüssigkeiten auf einer von der Stromlinie begrenzten Fläche setzen, die in jedem Punkt des äußeren Raums genau dieselbe magnetische Wirkung ausübt wie der galvanische Strom.

\Article{3}
Zur Messung der magnetischen Flüssigkeiten nehmen wir wie in der Schrift \textit{Intensitas vis magneticae} usw. als positive Einheit diejenige Menge nördlicher Flüssigkeit, die auf eine ebenso große Menge derselben Flüssigkeit in der als Einheit angenommenen Entfernung eine bewegende Kraft ausübt, die gleich der als Einheit angenommenen Kraft ist. Wenn wir einfach von der magnetischen Kraft sprechen, die an einem beliebigen Punkt des Raums durch magnetische Flüssigkeit an einem anderen Ort hervorgerufen wird, verstehen wir darunter stets \SourceLeaf{131}die bewegende Kraft, die dort auf eine Einheit der positiven magnetischen Flüssigkeit ausgeübt wird. In diesem Sinne übt also die in einem Punkt konzentriert gedachte magnetische Flüssigkeit $\mu$ in der Entfernung $\rho$ die magnetische Kraft $\frac{\mu}{\rho\rho}$ aus, und zwar abstoßend oder anziehend in Richtung der geraden Linie $\rho$, je nachdem, ob $\mu$ positiv oder negativ ist. Bezeichnen wir mit $a,b,c$ die Koordinaten von $\mu$ in Bezug auf drei einander rechtwinklig schneidende Achsen und mit $x,y,z$ die Koordinaten des Punkts, an dem die Kraft ausgeübt wird, so gilt $\rho=\BareRoot{((x-a)^2+(y-b)^2+(z-c)^2)}$. Zerlegen wir die Kraft parallel zu den Koordinatenachsen, so sind ihre Komponenten
\[
\frac{\mu(x-a)}{\rho^3},\qquad \frac{\mu(y-b)}{\rho^3},\qquad \frac{\mu(z-c)}{\rho^3}
\]
die, wie man leicht sieht, den partiellen Ableitungen von $-\frac{\mu}{\rho}$ nach $x,y$ und $z$ gleich sind.

Wirken außer $\mu$ noch weitere Teile magnetischer Flüssigkeit, $\mu',\mu'',\mu'''$ usw., die in Punkten konzentriert sind, deren Entfernungen vom Wirkungspunkt jeweils $\rho',\rho'',\rho'''$ usw. betragen, so sind die Komponenten der gesamten daraus entstehenden magnetischen Kraft parallel zu den Koordinatenachsen gleich den partiellen Ableitungen von
\[
-\left(\frac{\mu}{\rho}+\frac{\mu'}{\rho'}+\frac{\mu''}{\rho''}+\frac{\mu'''}{\rho'''}+\text{u. s. w.}\right)
\]
nach $x,y$ und $z$.

%
\Article{4}
Daraus lässt sich leicht ersehen, welche magnetische Kraft die Erde in jedem Punkt des Raums ausübt, wie auch immer die magnetischen Flüssigkeiten in ihr verteilt sein mögen. Man denke sich das gesamte Erdvolumen, soweit es freien Magnetismus, das heißt getrennte magnetische Flüssigkeiten, enthält, in unendlich kleine Elemente zerlegt. Mit $\mathrm{d}\mu$ bezeichne man allgemein die in jedem Element enthaltene Menge freier magnetischer Flüssigkeit, wobei südliche Flüssigkeit stets als negativ gilt. Ferner sei $\rho$ die Entfernung des $\mathrm{d}\mu$ von einem beliebigen Punkt des Raums mit den rechtwinkligen Koordinaten $x,y,z$. Schließlich sei $V$ die Summe der Terme $\frac{\mathrm{d}\mu}{\rho}$ mit umgekehrtem Vorzeichen, erstreckt über alle magnetischen Teilchen der Erde. oder es sei
\SourceLeaf{132}
\[
V=-\int\frac{\mathrm{d}\mu}{\rho}
\]
Damit hat $V$ in jedem Punkt des Raums einen bestimmten Wert. Es ist also eine Funktion von $x,y,z$ oder von beliebigen drei anderen veränderlichen Größen, durch die sich die Punkte des Raums unterscheiden lassen. Die magnetische Kraft $\psi$ in jedem Punkt des Raums und die Komponenten $\xi,\eta,\zeta$, die sich aus der Zerlegung von $\psi$ parallel zu den Koordinatenachsen ergeben, erhält man dann aus den Formeln
\[
\xi=\frac{\mathrm{d}V}{\mathrm{d}x},\quad \eta=\frac{\mathrm{d}V}{\mathrm{d}y},\quad \zeta=\frac{\mathrm{d}V}{\mathrm{d}z},\quad \psi=\BareRoot{(\xi\xi+\eta\eta+\zeta\zeta)}
\]

\Article{5}
Zunächst sollen einige allgemeine Sätze hergeleitet werden, die von der Form der Funktion $V$ unabhängig und wegen ihrer Einfachheit und Eleganz bemerkenswert sind.

Das vollständige Differential von $V$ lautet
\[
\begin{aligned}
\mathrm{d}V&=\frac{\mathrm{d}V}{\mathrm{d}x}\cdot\mathrm{d}x+\frac{\mathrm{d}V}{\mathrm{d}y}\cdot\mathrm{d}y+\frac{\mathrm{d}V}{\mathrm{d}z}\cdot\mathrm{d}z\\
&=\xi\,\mathrm{d}x+\eta\,\mathrm{d}y+\zeta\,\mathrm{d}z
\end{aligned}
\]

Bezeichnet man mit $\mathrm{d}s$ den Abstand zwischen den beiden Punkten, auf die sich $V$ und $V+\mathrm{d}V$ beziehen, und mit $\theta$ den Winkel, den die Richtung der magnetischen Kraft $\psi$ mit $\mathrm{d}s$ bildet, so erhält man
\[
\mathrm{d}V=\psi\cos\theta\cdot\mathrm{d}s
\]
denn $\frac{\xi}{\psi},\frac{\eta}{\psi},\frac{\zeta}{\psi}$ sind die Kosinus der Winkel, die die Richtung von $\psi$ mit den Koordinatenachsen bildet, während $\frac{\mathrm{d}x}{\mathrm{d}s},\frac{\mathrm{d}y}{\mathrm{d}s},\frac{\mathrm{d}z}{\mathrm{d}s}$ die Kosinus der Winkel zwischen $\mathrm{d}s$ und denselben Achsen sind. Somit ist $\frac{\mathrm{d}V}{\mathrm{d}s}$ gleich der auf die Richtung von $\mathrm{d}s$ projizierten Kraft. Dasselbe folgt bereits aus der Gleichung $\frac{\mathrm{d}V}{\mathrm{d}x}=\xi$, wenn man bedenkt, dass die Koordinatenachsen beliebig gewählt werden können.

\Article{6}
Verbindet man zwei Punkte im Raum, $P^0,P'$, durch eine beliebige Linie, von der $\mathrm{d}s$ ein beliebiges Element darstellt, und bezeichnet wie zuvor $\theta$ den Winkel zwischen $\mathrm{d}s$ und der Richtung der dort wirkenden \SourceLeaf{133}magnetischen Kraft und $\psi$ deren Intensität, so gilt
\[
\int\psi\cos\theta\cdot\mathrm{d}s=V'-V^0
\]
wenn man die Integration über die gesamte Linie erstreckt und mit $V^0,V'$ die Werte von $V$ an den Endpunkten bezeichnet.

Die folgenden Folgerungen aus diesem fruchtbaren Satz verdienen besondere Erwähnung.

I. Das Integral $\int\psi\cos\theta\cdot\mathrm{d}s$ hat auf jedem Weg von $P^0$ nach $P'$ denselben Wert.

II. Das Integral $\int\psi\cos\theta\cdot\mathrm{d}s$ über die gesamte Länge einer beliebigen in sich zurückkehrenden Linie ist stets $=0$.

III. Auf einer geschlossenen Linie muss, sofern nicht überall $\theta=90^0$ gilt, ein Teil der Werte von $\theta$ kleiner und ein Teil größer als $90^0$ sein.

\Article{7}
\expandafter\def\csname HistoricalNoteText15\endcsname{Könnte die Funktion $V$ jede beliebig gewählte Form haben, so könnte in besonderen Fällen ein Maximum oder Minimum von $V$ einem isolierten Punkt oder einer isolierten Linie entsprechen, wobei ringsum nur kleinere oder nur größere Werte vorkämen. Es könnte auch einer Fläche entsprechen, auf deren \textit{beiden} Seiten zugleich kleinere oder größere Werte vorkämen. Die Bedingungen, denen die Funktion $V$ unterliegt, lassen diese Ausnahmefälle jedoch nicht zu. Eine ausführliche Behandlung dieses Gegenstands ist für unseren gegenwärtigen Zweck entbehrlich und muss einer anderen Gelegenheit vorbehalten bleiben.}
Die Fläche, auf der $V$ in jedem Punkt denselben bestimmten Wert $=V^0$ hat, trennt die Punkte des Raums, in denen $V$ größer als $V^0$ ist, von denen, in denen es kleiner als $V^0$ ist\HistoricalNote{15}. Aus dem Satz in Artikel 5 folgt leicht, dass die magnetische Kraft in jedem Punkt dieser Fläche senkrecht zur Fläche gerichtet ist, und zwar zu der Seite hin, auf der die größeren Werte von $V$ auftreten. Ist $\mathrm{d}s$ eine unendlich kleine, zur Fläche senkrechte Linie und $V^0+\mathrm{d}V^0$ der Wert von $V$ an ihrem anderen Endpunkt, so ist die Intensität der magnetischen Kraft $=\frac{\mathrm{d}V^0}{\mathrm{d}s}$. Die Gesamtheit der Punkte, für die $V=V^0+\mathrm{d}V^0$ gilt, bildet eine zweite, der ersten unendlich nahe Fläche. An den verschiedenen Stellen des gesamten Zwischenraums ist die Intensität der magnetischen Kraft umgekehrt proportional zum Abstand der beiden Flächen. Lässt man $V$ in unendlich kleinen, aber gleichen Schritten variieren, so entsteht ein System \SourceLeaf{134}von Flächen, die den Raum in unendlich dünne Schichten teilen. Die Dicke der Schichten ist dann sowohl an verschiedenen Stellen ein und derselben Schicht als auch in verschiedenen Schichten umgekehrt proportional zur Intensität der magnetischen Kraft.

\Article{8}
Wir wollen nun betrachten, wie sich die Werte von $V$ auf der Erdoberfläche verhalten.

In einem Punkt $P$ der Erdoberfläche seien $\psi$ die Intensität und $PM$ die Richtung der gesamten magnetischen Kraft. Ferner seien $\omega$ die Intensität und $PN$ die Richtung der auf die Horizontalebene projizierten Kraft. Gleichbedeutend damit ist $PN$ die Richtung des magnetischen Meridians, und zwar vom Südpol der Magnetnadel zum Nordpol. Weiter sei $i$ der Winkel zwischen $PM$ und $PN$, also die Inklination, und $\theta,t$ seien die Winkel zwischen dem Element $\mathrm{d}s$ einer auf der Erdoberfläche liegenden Linie und den Richtungen $PM,PN$. Schließlich entsprechen $V$ und $V+\mathrm{d}V$ dem Anfangs- und dem Endpunkt von $\mathrm{d}s$. Folglich gilt
\[
\cos\theta=\cos i\cos t,\qquad \omega=\psi\cos i
\]
und die Gleichung aus Artikel 5 wird zu
\[
\mathrm{d}V=\omega\cos t\cdot\mathrm{d}s
\]

Sind also zwei Punkte $P^0,P'$ auf der Erdoberfläche, in denen $V$ die Werte $V^0,V'$ hat, durch eine ganz auf der Erdoberfläche liegende Linie verbunden, von der $\mathrm{d}s$ ein beliebiges Element bezeichnet, so gilt
\[
\int\omega\cos t\cdot\mathrm{d}s=V'-V^0
\]
wenn die Integration über die gesamte Linie erstreckt wird. Offenbar gelten auch hier drei ganz ähnliche Folgerungen wie in Artikel 6.

I. Das Integral $\int\omega\cos t\,\mathrm{d}s$ hat denselben Wert, auf welchem Weg man auch auf der Erdoberfläche von $P^0$ nach $P'$ gelangt.

II. Das Integral $\int\omega\cos t\cdot\mathrm{d}s$ über die gesamte Länge einer auf der Erdoberfläche liegenden geschlossenen Linie ist stets $=0$.

III. Auf einer solchen geschlossenen Linie muss, falls nicht \SourceLeaf{135}überall $t=90^0$ gilt, ein Teil der Werte von $t$ spitz und ein Teil stumpf sein.

\Article{9}
Die Sätze I und II des vorigen Artikels (eigentlich nur zwei verschiedene Fassungen derselben Sache) lassen sich zumindest näherungsweise anhand tatsächlicher Beobachtungen prüfen. Es sei $P^0P'P''....P^0$ ein Polygon auf der Erdoberfläche, dessen Seiten die kürzesten Linien zwischen ihren Endpunkten sind. Betrachtet man die Erde hier als Kugel, so sind es also Großkreisbögen. Es seien $\omega^0,\omega',\omega''$ usw. die Intensitäten der horizontalen magnetischen Kraft in den Punkten $P^0,P',P''$ usw. Weiter seien $\delta^0,\delta',\delta''$ usw. die Deklinationen, die man wie üblich westlich von Nord als positiv und östlich davon als negativ ansetzen kann. Schließlich sei $(01)$ das Azimut der Linie $P^0P'$ in $P^0$, wie üblich von Süden über Westen gezählt. Ebenso sei $(10)$ das Azimut derselben Linie in umgekehrter Richtung in $P'$ usw.

Man beachte. dass sich $t$ zwar auf jeder Seite des Polygons stetig, an den Eckpunkten dagegen sprunghaft ändert und dort daher zwei verschiedene Werte hat. In $P'$ hat $t$ zum Beispiel

den Wert $(10)+\delta'$, wenn $P'$ der Endpunkt von $P^0P'$ ist,

den Wert $180^0+(12)+\delta'$, wenn $P'$ der Anfangspunkt von $P'P''$ ist.

Als Näherungswert des Integrals $\int\omega\cos t\cdot\mathrm{d}s$ über $P^0P'$ kann man
\[
\tfrac12(\omega^0\cos t^0+\omega'\cos t')\cdot P^0P'
\]
nehmen, wenn $t^0,t'$ die Werte von $t$ in $P^0$ als Anfangspunkt und in $P'$ als Endpunkt von $P^0P'$ bezeichnen. Mehr als diese Näherung lässt sich nicht gewinnen, solange die Werte von $\omega$ und $t$ nur an den Endpunkten $P^0,P'$ vorliegen. Sie ist umso zulässiger, je kürzer die Linie ist. Der angegebene Ausdruck lautet in unserer Bezeichnung
\[
=\tfrac12\{\omega'\cos((10)+\delta')-\omega^0\cos((01)+\delta^0)\}\cdot P^0P'
\]
Entsprechend ist der Näherungswert des Integrals über $P'P''$
\SourceLeaf{136}
\[
=\tfrac12\{\omega''\cos((21)+\delta'')-\omega'\cos((12)+\delta')\}\cdot P'P''
\]
und so fort über das ganze Polygon.

Für ein Dreieck ergibt unser Satz also die näherungsweise richtige Gleichung
\[
\begin{aligned}
&\omega^0\{P^0P'\cos((01)+\delta^0)-P^0P''\cos((02)+\delta^0)\}\\
{}+{}&\omega'\{P'P''\cos((12)+\delta')-P^0P'\cos((10)+\delta')\}\\
{}+{}&\omega''\{P^0P''\cos((20)+\delta'')-P'P''\cos((21)+\delta'')\}\\
={}&0
\end{aligned}
\]

Offenbar sind die Einheiten für die Intensitäten und Abstände in dieser Gleichung beliebig.

%
\Article{10}
Als Beispiel wollen wir die Formel auf die magnetischen Elemente für
\begin{center}
\begin{tabular}{l|l|l|l}
Göttingen&$\delta^0=18^0\ 38'$&$i^0=67^0\ 56'$&$\psi^0=1{,}357$\\
Mailand&$\delta'=18\ 33$&$i'=63\ 49$&$\psi'=1{,}294$\\
Paris&$\delta''=22\ 4$&$i''=67\ 24$&$\psi''=1{,}348$
\end{tabular}
\end{center}
anwenden. Damit erhält man
\[
\begin{aligned}
\omega^0&=0{,}50980\\
\omega'&=0{,}57094\\
\omega''&=0{,}51804
\end{aligned}
\]
Legt man die geografische Lage
\begin{center}
\begin{tabular}{l|l|l}
Göttingen&$51^0\ 32'$ Breite&$9^0\ 58'$ Länge von Greenwich\\
Mailand&$45\ 28$&$9\ 9$\\
Paris&$48\ 52$&$2\ 21$
\end{tabular}
\end{center}
zugrunde und rechnet lediglich wie auf der Kugelfläche, so erhält man
\[
\begin{aligned}
\left.\begin{aligned}(01)&=5^0\ 11'\ 31''\\(10)&=184\ 35\ 35\end{aligned}\right\}&\quad P^0P'=6^0\ 5'\ 20''\\[4pt]
\left.\begin{aligned}(12)&=128\ 47\ 31\\(21)&=303\ 48\ 1\end{aligned}\right\}&\quad P'P''=5\ 44\ 6\\[4pt]
\left.\begin{aligned}(20)&=238\ 20\ 20\\(02)&=64\ 10\ 12\end{aligned}\right\}&\quad P^0P''=5\ 32\ 4
\end{aligned}
\]
\par\SourceLeaf{137}
Setzt man diese Werte und die obigen für $\delta^0,\delta',\delta''$ in unsere Gleichung ein und drückt die Abstände in Bogensekunden aus, so erhält man
\[
0=17556\omega^0+2774\omega'-20377\omega''
\]
oder
\[
\omega''=0{,}86158\omega^0+0{,}13613\omega'
\]
Aus den beobachteten horizontalen Intensitäten in Göttingen und Mailand folgt damit für Paris $\omega''=0{,}51696$, in fast genauer Übereinstimmung mit dem beobachteten Wert $0{,}51804$.

Übrigens sieht man leicht, dass sich die obige Formel unmittelbar durch die geografischen Längen und Breiten der Orte ausdrücken lässt, wenn man die Abstände $P^0P'$ usw. durch ihre Sinus ersetzen will.

%
\Article{11}
Die Linie auf der Erdoberfläche, auf der $V$ in jedem Punkt denselben bestimmten Wert $=V^0$ hat, trennt im Allgemeinen die Teile dieser Fläche, in denen $V$ größer als $V^0$ ist, von denen, in denen es kleiner ist. Die horizontale magnetische Kraft steht in jedem Punkt dieser Linie offenbar senkrecht auf ihr und ist zu der Seite hin gerichtet, auf der die größeren Werte von $V$ auftreten. Ist $\mathrm{d}s$ eine unendlich kleine Linie in dieser Richtung und $V^0+\mathrm{d}V^0$ der Wert von $V$ an ihrem anderen Endpunkt, so ist $\frac{\mathrm{d}V^0}{\mathrm{d}s}$ die Intensität der horizontalen magnetischen Kraft an dieser Stelle. Auch hier bilden alle Punkte, die dem Wert $V=V^0+\mathrm{d}V^0$ entsprechen, eine zweite Linie, die der ersten unendlich nahe liegt. Dadurch wird auf der Erdoberfläche eine \textit{Zone} abgegrenzt, in der die Werte von $V$ zwischen $V^0$ und $V^0+\mathrm{d}V^0$ liegen und die horizontale Intensität umgekehrt proportional zur Breite der Zone ist. Lässt man also $V$ in unendlich kleinen, aber gleichen Schritten vom kleinsten auf der Erdoberfläche vorkommenden Wert bis zum größten anwachsen, so wird die gesamte Erdoberfläche in unendlich viele unendlich schmale Zonen geteilt. Die horizontale magnetische Kraft steht überall senkrecht auf ihren Trennlinien, und ihre Intensität ist umgekehrt proportional zur Breite der Zonen an den jeweiligen Stellen. Den beiden äußersten Werten von $V$ entsprechen dabei zwei von den Zonen eingeschlossene Punkte, an denen die horizontale Kraft $=0$ wird und \SourceLeaf{138}die gesamte magnetische Kraft folglich nur senkrecht sein kann. Diese Punkte heißen die magnetischen Pole der Erde.

Die Trennlinien der Zonen sind die Schnittlinien der in Artikel 7 betrachteten Flächen mit der Erdoberfläche. An den Polen berühren diese Flächen die Erdoberfläche lediglich.

\Article{12}
Die im vorigen Artikel beschriebene Form des Liniensystems ist eigentlich nur der einfachste Typ. Er könnte vielerlei Ausnahmen zulassen, wenn man jede mögliche Verteilung des Magnetismus in der Erde berücksichtigte. Wir werden diesen Gegenstand hier aber nicht erschöpfend behandeln, sondern zur Erläuterung nur einige Bemerkungen über die Ausnahmefälle anfügen. zumal das Liniensystem auf der Erdoberfläche bei der \textit{wirklichen} magnetischen Beschaffenheit der Erde durchaus jene Form hat. Jedenfalls gibt es gewiss keine großräumigen Ausnahmefälle, sondern höchstens vielleicht hier und da einen örtlich begrenzten.

Einige Physiker haben die Ansicht vertreten, dass die Erde zwei magnetische Nordpole und zwei Südpole habe. Die wesentlichste Bedingung scheint aber zuvor unerfüllt geblieben zu sein. Es wurde keine \textit{genaue} Begriffsbestimmung dafür gegeben, was unter einem magnetischen Pol zu verstehen sei. Wir bezeichnen mit diesem Namen jeden Punkt der Erdoberfläche, an dem die horizontale Intensität $=0$ ist. Im Allgemeinen ist dort also die Inklination $=90^0$. Eingeschlossen ist aber auch der Sonderfall, falls er auftreten sollte, in dem die gesamte Intensität $=0$ ist. Wollte man die Stellen als magnetische Pole bezeichnen, an denen die gesamte Intensität einen Höchstwert hat, also größer ist als überall in der unmittelbaren Umgebung, so darf man nicht vergessen, dass dies von jener Begriffsbestimmung ganz verschieden ist. Diese Stellen hängen weder ihrer Lage noch ihrer Anzahl nach notwendig mit jenen Punkten zusammen, und es führt zu Verwirrung, wenn man verschiedenartige Dinge gleich benennt.

Sieht man von der wirklichen Beschaffenheit der Erde ab und fasst die Frage allgemein auf, so können durchaus mehr als zwei magnetische Pole existieren. Es scheint aber bisher unbemerkt geblieben zu sein, dass etwa bei zwei Nordpolen zwischen ihnen noch ein dritter Punkt liegen \SourceLeaf{139}muss, der ebenfalls ein magnetischer Pol ist, eigentlich weder Nordpol noch Südpol, oder, wenn man lieber will, beides zugleich.

Am besten lässt sich dies durch Betrachtung unseres Liniensystems klären.

\expandafter\def\csname HistoricalNoteText16\endcsname{Auch wenn man diese Ringlinien als unendlich klein annimmt, sind sie nicht notwendig kreisrund, sondern im Allgemeinen elliptisch. Daher fällt die zu ihnen senkrechte Richtung der Magnetnadel nur an vier Stellen jedes Rings mit der Richtung nach $P^*$ zusammen. Man kann daher beträchtliche Fehler machen, wenn man den Schnittpunkt zweier aus beträchtlicher Entfernung verlängerter Kompassrichtungen ohne Weiteres für $P^*$ hält.}
\expandafter\def\csname HistoricalNoteText17\endcsname{Wir folgen hier dem üblichen Sprachgebrauch, der den von Kapitän Ross bestimmten Punkt so nennt, obwohl er eigentlich ein Südpol ist, sofern man die Erde selbst als Magneten betrachtet.}
Hat die Funktion $V$ in einem Punkt $P^*$ der Erdoberfläche einen Höchstwert $V^*$, ringsum also kleinere Werte, so entspricht einer Reihe stufenweise abnehmender Werte ein System von Ringlinien. Jede schließt alle vorhergehenden und den Punkt $P^*$ ein. Auf jeder dieser Ringlinien weist die horizontale magnetische Kraft oder der Nordpol der Magnetnadel \textit{nach innen}\HistoricalNote{16}. Dies ist das Kennzeichen eines magnetischen Nordpols{\GaussNewcommand{\thefootnote}{**)}\HistoricalNote{17}}. Offenbar kann man die Ringe so klein wählen oder die zugehörigen Werte der Funktion $V$ so wenig von $V^*$ abweichen lassen, dass jeder andere gegebene Punkt noch außerhalb liegt.

Wir wollen mit $S$ die Gesamtheit aller Punkte der Erdoberfläche bezeichnen, in denen der Wert von $V$ größer ist als eine gegebene Größe $W$. Offenbar bildet $S$ entweder einen einzigen zusammenhängenden Teil der Fläche oder mehrere voneinander getrennte Teile. \textit{Auf} der Begrenzungslinie oder den Begrenzungslinien, die sie von den übrigen Teilen trennen, in denen $V$ kleiner als $W$ ist, gilt $V=W$. Lässt man $W$ ab- oder zunehmen, so weitet sich dieser Flächenbereich aus oder wird enger.

Nehmen wir nun an, $P^{**}$ sei ein zweiter Punkt von gleicher Art wie $P^*$, sodass auch dort $V$ einen Höchstwert $=V^{**}$ hat. Wie bereits bemerkt, kann man der Größe $W$ einen Wert zuweisen, der kleiner als $V^*$ ist und so wenig davon abweicht, dass $P^{**}$ außerhalb desjenigen Teils von $S$ liegt, in dem $P^*$ liegt. Setzt man nun voraus, dass $V^{**}$ nicht kleiner als $V^*$ ist, was zulässig ist, und damit auch größer als $W$, so muss \SourceLeaf{140}auch $P^{**}$ zu einem Teil von $S$ gehören. Folglich liegen $P^*$ und $P^{**}$ beide in $S$, aber in getrennten Teilen von $S$.

Andererseits kann man $W$ offenbar so klein wählen, dass $P^*$ und $P^{**}$ in einem einzigen zusammenhängenden Teil von $S$ liegen. Wählt man nämlich $W$ nur klein genug, so kann $S$ die gesamte Erdoberfläche umfassen.

Lässt man nun $W$ alle Werte vom ersten zum zweiten stufenweise durchlaufen, so muss es darunter einen letzten Wert $V^{***}$ geben, für den $P^*,P^{**}$ noch in getrennten Teilen von $S$ liegen. Sobald $W$ von dort aus weiter abnimmt, fließen diese Teile zu einem zusammen.

Geschieht dieses Zusammenfließen in einem einzigen Punkt $P^{***}$. so hat die Begrenzungslinie, auf der $V=V^{***}$ gilt, die Form einer Acht, die sich in diesem Punkt selbst kreuzt. Man sieht leicht, dass dort die horizontale Intensität $=0$ sein muss. Die Kreuzung erfolgt nämlich entweder unter einem messbaren Winkel oder nicht. Im ersten Fall müsste die horizontale Kraft, falls sie nicht $=0$ wäre, senkrecht auf zwei verschiedenen Tangenten stehen, was widersinnig ist. Im zweiten Fall würden sich die beiden Hälften der Acht in $P^{***}$ berühren oder dieselbe Tangente haben. Die zu dieser Tangente senkrechte Kraft könnte dann nur ins Innere einer der beiden von der Acht umschlossenen Flächenhälften gerichtet sein. Das ist ein Widerspruch, da der Wert von $V$ zu beiden Seiten hin wächst. Damit ist $P^{***}$ nach unserer Definition ein wirklicher magnetischer Pol. In Bezug auf die nächstgelegenen Punkte innerhalb der beiden Schleifen der Acht muss er als Südpol, in Bezug auf die außerhalb liegenden Punkte dagegen als Nordpol betrachtet werden. Figur 1 kann diese Form des Liniensystems veranschaulichen.

Geschieht das Zusammenfließen an zwei verschiedenen Stellen zugleich, so gilt für sie dasselbe, was eben für einen einzelnen Punkt bewiesen wurde. Man sieht leicht, dass sich innerhalb des Bereichs, der $P^*$ und $P^{**}$ einschließt, dann ein inselförmiger Bereich bildet. Bei fortgesetzter Abnahme von $W$ wird er immer enger und muss zuletzt zu einem wirklichen Südpol zusammenschrumpfen.

Ähnliches gilt, wenn das Zusammenfließen zugleich in drei oder mehr einzelnen Punkten stattfindet. Geschieht es aber auf einmal entlang einer ganzen Linie, so muss auch in allen ihren Punkten die horizontale Kaft verschwinden.

\SourceLeaf{141}Übrigens ist unmittelbar klar, dass ebenso die Annahme von zwei \textit{Südpolen} die Existenz eines dritten Polpunkts voraussetzt, der weder Südpol noch Nordpol, oder vielmehr beides zugleich ist.

\Article{13}
Aus dem, was im vorigen Artikel entwickelt wurde, erkennt man nun leicht. wie mehrere denkbare Ausnahmen vom einfachsten Typ unseres Liniensystems zustande kommen können. Die Gesamtheit aller Punkte, denen ein bestimmter Wert von $V$ entspricht, kann eine Linie sein, die aus mehreren Teilen besteht. Jeder von ihnen kehrt in sich zurück, aber alle sind vollständig voneinander getrennt. Es kann eine Linie sein, die sich selbst kreuzt. Schließlich kann es auch eine Linie sein, an die auf beiden Seiten Flächenbereiche grenzen, in denen $V$ größer ist als auf der Linie, oder auf beiden Seiten kleiner.

Wir können behaupten, dass großräumige Abweichungen dieser Art vom einfachsten Typ auf der Erde nicht vorkommen. Örtliche Abweichungen sind aber gut denkbar, wenn sich dicht unter der Erdoberfläche magnetische Massen befinden. In einiger Entfernung üben sie keine merkliche Wirkung mehr aus, in der unmittelbaren Umgebung aber eine so starke, dass sie die regelmäßig verlaufende erdmagnetische Kraft völlig übertreffen und unkenntlich machen. Im einfachsten Fall könnte das Liniensystem in einer solchen Gegend die Form haben, die die $2^{\mathrm{te}}$ Figur veranschaulicht.

%
\Article{14}
Nach dieser geometrischen Darstellung der Verhältnisse der horizontalen magnetischen Kraft entwickeln wir nun ein Verfahren zu ihrer Berechnung. Auf der Erdoberfläche ist $V$ nur noch eine Funktion zweier veränderlicher Größen. Dafür wählen wir die geografische Länge, die wir von einem beliebigen Ausgangsmeridian nach Osten zählen, und den Abstand vom Nordpol. Die Länge bezeichnen wir mit $\lambda$ und den Abstand, das Komplement der geografischen Breite, mit $u$. Betrachten wir die Erde als durch Drehung einer Ellipse mit großer Halbachse $=R$ und kleiner Halbachse $=(1-\varepsilon)R$ um die kleine Halbachse entstanden, so ist die Länge eines Meridianelements
\SourceLeaf{142}
\[
=\frac{(1-\varepsilon)^2R\cdot\mathrm{d}u}{(1-(2\varepsilon-\varepsilon\varepsilon)\cos u^2)^{\frac32}}
\]
und die Länge eines Elements des Breitenkreises
\[
=\frac{R\sin u\cdot\mathrm{d}\lambda}{\BareRoot{(1-(2\varepsilon-\varepsilon\varepsilon)\cos u^2)}}
\]

Zerlegt man die horizontale magnetische Kraft in zwei Teile, von denen der eine, $X$, in Richtung des Erdmeridians und der andere, $Y$, senkrecht dazu wirkt, und nimmt man $X$ als positiv, wenn diese Komponente nach Norden gerichtet ist, und $Y$ als positiv, wenn sie nach Westen gerichtet ist, so erhält man
\[
\begin{aligned}
X&=-\frac{(1-(2\varepsilon-\varepsilon\varepsilon)\cos u^2)^{\frac32}}{(1-\varepsilon)^2}\cdot\frac{\mathrm{d}V}{R\mathrm{d}u}\\
Y&=-\BareRoot{(1-(2\varepsilon-\varepsilon\varepsilon)\cos u^2)}\cdot\frac{\mathrm{d}V}{R\sin u\cdot\mathrm{d}\lambda}
\end{aligned}
\]
Die gesamte horizontale Kraft ist dann
\[
=\BareRoot{(XX+YY)}
\]
und der Tangens der Deklination
\[
=\frac YX
\]

Vernachlässigt man das Quadrat der Abplattung $\varepsilon$, so nehmen diese Ausdrücke die folgende Form an
\[
\begin{aligned}
X&=-(1+(2-3\cos u^2)\varepsilon)\cdot\frac{\mathrm{d}V}{R\mathrm{d}u}\\
Y&=-(1-\varepsilon\cos u^2)\cdot\frac{\mathrm{d}V}{R\sin u\cdot\mathrm{d}\lambda}
\end{aligned}
\]
oder, wenn man die Abplattung ganz außer Betracht lässt,
\[
X=-\frac{\mathrm{d}V}{R\mathrm{d}u}\qquad Y=-\frac{\mathrm{d}V}{R\sin u\cdot\mathrm{d}\lambda}
\]

Die bisher verfügbaren Beobachtungsdaten sind noch viel zu dürftig und größtenteils viel zu ungenau, als dass es schon ratsam wäre, die sphäroidische Gestalt der Erde zu berücksichtigen. Das wäre zwar an sich nicht schwierig, würde aber die Rechnungen ohne jeden Nutzen \SourceLeaf{143}erheblich erschweren. Wir bleiben daher hier bei den zuletzt angeführten Formeln und betrachten die Erde als Kugel mit dem Radius $=R$.

%
\Article{15}
Ist $X$ durch eine gegebene Funktion von $u$ und $\lambda$ ausgedrückt, so lässt sich daraus $Y$ a priori ableiten. Man setze das Integral $\int_0^u X\mathrm{d}u=T$ und halte $\lambda$ bei der Integration konstant. Differenziert man dann auf dieselbe Weise nach $u$, so gilt offenbar $\frac{\mathrm{d}(V+RT)}{\mathrm{d}u}=0$. Damit ist $V+RT$ eine von $u$ unabhängige Größe. Mit anderen Worten ist sie an allen Punkten eines einzelnen Meridians konstant. Sie muss daher auch überall konstant sein, weil alle Meridiane in den Polen zusammenlaufen. Setzt man den Wert von $V$ am Nordpol $=V^*$, so ergibt sich also
\[
T=\frac{V^*-V}{R}
\]
und damit
\[
Y=\frac{\mathrm{d}T}{\sin u\cdot\mathrm{d}\lambda}
\]
Das Ergebnis lässt sich auch so ausdrücken:
\[
Y=\frac{1}{\sin u}\int_0^u\frac{\mathrm{d}X}{\mathrm{d}\lambda}\cdot\mathrm{d}u
\]

\Article{16}
Dieser bemerkenswerte Satz, dass \textit{wenn die nach Norden gerichtete Komponente der horizontalen magnetischen Kraft für die gesamte Erdoberfläche gegeben ist, die nach Westen (oder Osten) gerichtete Komponente von selbst daraus folgt}, gilt umgekehrt nur mit einer Abänderung. Ist nämlich $Y$ durch eine gegebene Funktion von $u$ und $\lambda$ ausgedrückt und bezeichnet man mit $U$ das unbestimmte Integral $\int\sin u\cdot Y\mathrm{d}\lambda$, wobei $u$ bei der Integration als konstant gilt, so ist $\frac{\mathrm{d}(V+RU)}{\mathrm{d}\lambda}=0$. oder $V+RU$ ist eine von $\lambda$ unabhängige Größe, mithin im Allgemeinen eine Funktion von $u$. Also ist auch $\frac{\mathrm{d}(V+RU)}{R\mathrm{d}u}=\frac{\mathrm{d}U}{\mathrm{d}u}-X$ eine solche Funktion. Die Formel $\frac{\mathrm{d}U}{\mathrm{d}u}$ liefert also einen unvollständigen Ausdruck für $X$, weil ein Bestandteil, der nur $u$ enthält, unbestimmt bleibt. Der fehlende Bestandteil lässt sich aber ergänzen, wenn außer dem Ausdruck für $Y$ auch der für $X$ auf irgendeinem bestimmten Meridian oder allgemeiner auf irgendeiner vom \SourceLeaf{144}Nordpol zum Südpol reichenden Linie bekannt ist. Man sieht also, dass \textit{wenn man die nach Westen gerichtete Komponente der horizontalen magnetischen Kraft für die gesamte Erdoberfläche und die nach Norden gerichtete Komponente für alle Punkte irgendeiner vom Nordpol zum Südpol verlaufenden Linie kennt, die letztere Komponente für die gesamte Erdoberfläche von selbst daraus folgt.}

\Article{17}
Die vorangegangenen Untersuchungen betreffen allein den horizontalen Teil der erdmagnetischen Kraft. Um auch den vertikalen Teil zu erfassen, müssen wir die Aufgabe in ihrer ganzen Allgemeinheit betrachten, also $V$ als Funktion von \textit{drei} veränderlichen Größen auffassen, die die Lage eines beliebigen Punkts $O$ im Raum angeben. Wir wählen dazu die Entfernung $r$ vom Erdmittelpunkt, den Winkel $u$, den $r$ mit dem nördlichen Teil der Erdachse bildet, und den Winkel $\lambda$ zwischen der durch $r$ und die Erdachse gelegten Ebene und einem festen Meridian, nach Osten als positiv gezählt.

Die Funktion $V$ sei in eine Reihe nach fallenden Potenzen von $r$ entwickelt, der wir die folgende Form geben
\[
V=\frac{RRP^0}{r}+\frac{R^3P'}{rr}+\frac{R^4P''}{r^3}+\frac{R^5P'''}{r^4}+\text{u. s. w.}
\]
Die Koeffizienten $P^0,P',P''$ usw. sind hier Funktionen von $u$ und $\lambda$. Um zu sehen, wie sie mit der Verteilung der magnetischen Flüssigkeit im Erdinnern zusammenhängen, sei $\mathrm{d}\mu$ ein Element dieser Flüssigkeit und $\rho$ seine Entfernung von $O$. Für $\mathrm{d}\mu$ sollen $r^0,u^0,\lambda^0$ dasselbe bedeuten wie $r,u,\lambda$ für $O$. Damit gilt $V=-\int\frac{\mathrm{d}\mu}{\rho}$, wobei sich die Integration über alle $\mathrm{d}\mu$ erstreckt. Ferner gilt
\[
\rho=\BareRoot{\{rr-2rr^0(\cos u\cos u^0+\sin u\sin u^0\cos(\lambda-\lambda^0))+r^0r^0\}}
\]
und entwickelt man $\frac1\rho$ in die Reihe
\[
\frac1\rho=\frac1r(T^0+T'\cdot\frac{r^0}{r}+T''\cdot\frac{r^0r^0}{rr}+\text{u. s. w.})
\]
so erhält man
\[
\begin{aligned}RRP^0&=-\int T^0\mathrm{d}\mu,\quad R^3P'=-\int T'r^0\mathrm{d}\mu,\\R^4P''&=-\int T''r^0r^0\mathrm{d}\mu\quad\text{u. s. w.}\end{aligned}
\]
Da $T^0=1$ ist, folgt aus der Grundannahme, dass in jedem messbaren Teilchen des Trägers und somit auch in der \textit{ganzen} Erde gleich viel positive wie negative Flüssigkeit vorhanden ist, oder dass $\int\mathrm{d}\mu=0$ gilt,
\SourceLeaf{145}
\[
P^0=0
\]
also fällt das erste Glied unserer Reihe für $V$ weg.

Man sieht ferner, dass $P'$ die Form
\[
R^3P'=\alpha\cos u+\beta\sin u\cos\lambda+\gamma\sin u\sin\lambda
\]
hat, wobei $\alpha=-\int r^0\cos u^0\cdot\mathrm{d}\mu$, $\beta=-\int r^0\sin u^0\cos\lambda^0\mathrm{d}\mu$ und $\gamma=-\int r^0\sin u^0\sin\lambda^0\cdot\mathrm{d}\mu$. Also sind $-\alpha,-\beta,-\gamma$ nach der in Artikel 5 der \textit{Intensitas vis magneticae} gegebenen Definition die Momente des Erdmagnetismus bezüglich dreier rechtwinklig zueinander stehender Achsen. Die erste ist die Erdachse, die zweite und die dritte sind die Äquatorradien für die Längen $0$ und $90^0$.

Die allgemeinen Formeln für alle Koeffizienten der Reihe für $\frac1\rho$ können wir als bekannt voraussetzen. Für unseren Zweck genügt die Bemerkung, dass die Koeffizienten in Bezug auf $u$ und $\lambda$ ganze rationale Funktionen von $\cos u$, $\sin u\cos\lambda$ und $\sin u\sin\lambda$ sind, und zwar $T''$ von zweiter Ordnung, $T'''$ von dritter Ordnung usw. Dasselbe gilt also auch für die Koeffizienten $P'',P'''$ usw.

Die Reihen für $\frac1\rho$ und für $V$ konvergieren, solange $r$ nicht kleiner als $R$ ist, oder genauer, nicht kleiner als der Radius einer Kugel, die sämtliche magnetischen Teile der Erde einschließt.

\Article{18}
Die Funktion $V$ genügt aufgrund ihrer Zusammensetzung aus $-\int\frac{\mathrm{d}\mu}{\rho}$ der folgenden partiellen Differentialgleichung
\[
0=\frac{r\mathrm{d}\mathrm{d}rV}{\mathrm{d}r^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}u^2}+\operatorname{cotg}u\cdot\frac{\mathrm{d}V}{\mathrm{d}u}+\frac1{\sin u^2}\cdot\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}\lambda^2}
\]
die eine Umformung der bekannten Gleichung
\[
0=\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}y^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}z^2}
\]
ist, wobei $x,y,z$ die rechtwinkligen Koordinaten von $O$ bezeichnen. Setzt man in die erstgenannte Gleichung den Wert von $V$
\[
V=\frac{R^3P'}{rr}+\frac{R^4P''}{r^3}+\frac{R^5P'''}{r^4}+\text{u. s. w.}
\]
ein, so zeigt sich, dass für die einzelnen Koeffizienten $P',P'',P'''$ usw. ebenfalls \SourceLeaf{146}partielle Differentialgleichungen gelten, deren allgemeiner Ausdruck lautet
\[
0=n(n+1)P^{\mathrm{n}}+\frac{\mathrm{d}\mathrm{d}P^{\mathrm{n}}}{\mathrm{d}u^2}+\operatorname{cotg}u\frac{\mathrm{d}P^{\mathrm{n}}}{\mathrm{d}u}+\frac1{\sin u^2}\cdot\frac{\mathrm{d}\mathrm{d}P^{\mathrm{n}}}{\mathrm{d}\lambda^2}
\]

Aus dieser Gleichung und der Bemerkung im vorangegangenen Artikel ergibt sich die allgemeine Form von $P^{\mathrm{n}}$. Bezeichnet man nämlich mit $P^{\mathrm{n,m}}$ die folgende Funktion von $u$
\[
\begin{aligned}
\{\cos u^{n-m}&-\frac{(n-m)(n-m-1)}{2(2n-1)}\cos u^{n-m-2}\\
&+\frac{(n-m)(n-m-1)(n-m-2)(n-m-3)}{2\cdot4(2n-1)(2n-3)}\cos u^{n-m-4}\\&-\text{u. s. w.}\}\sin u^m
\end{aligned}
\]
so hat $P^{\mathrm{n}}$ die Form einer Summe aus $2n+1$ Teilen
\[
\begin{aligned}
P^{\mathrm{n}}&=g^{\mathrm{n,0}}P^{\mathrm{n,0}}+(g^{\mathrm{n,1}}\cos\lambda+h^{\mathrm{n,1}}\sin\lambda)P^{\mathrm{n,1}}\\
&\quad+(g^{\mathrm{n,2}}\cos2\lambda+h^{\mathrm{n,2}}\sin2\lambda)P^{\mathrm{n,2}}+\text{etc.}+(g^{\mathrm{n,n}}\cos n\lambda+h^{\mathrm{n,n}}\sin n\lambda)P^{\mathrm{n,n}}
\end{aligned}
\]
wobei $g^{\mathrm{n,0}},g^{\mathrm{n,1}},h^{\mathrm{n,1}},g^{\mathrm{n,2}}$ usw. bestimmte Zahlenkoeffizienten sind.

%
\Article{19}
Zerlegt man die magnetische Kraft im Punkt $O$ in drei zueinander senkrechte Komponenten $X,Y,Z$, von denen die dritte zum Erdmittelpunkt gerichtet ist, so liegen $X$ und $Y$ tangential an der durch $O$ verlaufenden, mit der Erde konzentrischen Kugelfläche. Dabei ist $X$ in der durch $O$ und die Erdachse verlaufenden Ebene nach Norden und $Y$ parallel zum Erdäquator nach Westen gerichtet. Dann gilt
\[
X=-\frac{\mathrm{d}V}{r\mathrm{d}u},\quad Y=-\frac{\mathrm{d}V}{r\sin u\,\mathrm{d}\lambda},\quad Z=-\frac{\mathrm{d}V}{\mathrm{d}r}
\]
und folglich
\[
\begin{aligned}
X&=-\frac{R^3}{r^3}\left(\frac{\mathrm{d}P'}{\mathrm{d}u}+\frac Rr\cdot\frac{\mathrm{d}P''}{\mathrm{d}u}+\frac{RR}{rr}\cdot\frac{\mathrm{d}P'''}{\mathrm{d}u}+\text{u. s. w.}\right)\\
Y&=-\frac{R^3}{r^3\sin u}\left(\frac{\mathrm{d}P'}{\mathrm{d}\lambda}+\frac Rr\cdot\frac{\mathrm{d}P''}{\mathrm{d}\lambda}+\frac{RR}{rr}\cdot\frac{\mathrm{d}P'''}{\mathrm{d}\lambda}+\text{u. s. w.}\right)\\
Z&=\frac{R^3}{r^3}\left(2P'+\frac{3RP''}{r}+\frac{4RRP'''}{rr}+\text{u. s. w.}\right)
\end{aligned}
\]

Auf der Erdoberfläche sind $X,Y$ dieselben horizontalen Komponenten, die oben mit diesen Buchstaben bezeichnet wurden, und $Z$ ist die vertikale Komponente, positiv, wenn sie nach unten gerichtet ist. Die Ausdrücke für diese Kräfte auf der Erdoberfläche lauten also
\SourceLeaf{147}
\[
\begin{aligned}
X&=-\left(\frac{\mathrm{d}P'}{\mathrm{d}u}+\frac{\mathrm{d}P''}{\mathrm{d}u}+\frac{\mathrm{d}P'''}{\mathrm{d}u}+\text{u. s. w.}\right)\\
Y&=-\frac1{\sin u}\left(\frac{\mathrm{d}P'}{\mathrm{d}\lambda}+\frac{\mathrm{d}P''}{\mathrm{d}\lambda}+\frac{\mathrm{d}P'''}{\mathrm{d}\lambda}+\text{u. s. w.}\right)\\
Z&=2P'+3P''+4P'''+\text{u. s. w.}
\end{aligned}
\]

\Article{20}
Verbinden wir nun mit diesen Sätzen das bekannte Theorem, dass jede Funktion von $\lambda$ und $u$, die für alle Werte von $\lambda$ von $0$ bis $360^0$ und von $u$ von $0$ bis $180^0$ einen bestimmten endlichen Wert hat, in eine Reihe der Form
\[
P^0+P'+P''+P'''+\text{u. s. w.}
\]
entwickelt werden kann, deren allgemeines Glied $P^{\mathrm{n}}$ die obige partielle Differentialgleichung erfüllt, dass eine solche Entwicklung nur auf eine bestimmte Weise möglich ist und dass diese Reihe stets konvergiert, so erhalten wir folgende bemerkenswerte Sätze.

I. Die Kenntnis des Werts von $V$ an allen Punkten der Erdoberfläche genügt, um daraus den allgemeinen Ausdruck für $V$ im gesamten unendlichen Raum außerhalb der Erdoberfläche abzuleiten und somit auch die Kräfte $X,Y,Z$ auf der Erdoberfläche und im gesamten unendlichen Raum außerhalb davon zu bestimmen. Offenbar braucht man dazu nur $\frac VR$ nach dem erwähnten Theorem in eine Reihe zu entwickeln.

Im Folgenden ist das Zeichen $V$ daher stets in der auf die Erdoberfläche beschränkten Bedeutung zu verstehen, sofern nicht ausdrücklich das Gegenteil gesagt wird, also als diejenige Funktion von $\lambda$ und $u$, die sich aus dem allgemeinen Ausdruck ergibt, wenn man $r=R$ setzt. Damit gilt
\[
V=R(P'+P''+P'''+\text{u. s. w.})
\]

II. Die Kenntnis des Werts von $X$ an allen Punkten der Erdoberfläche genügt, um alles in I. Genannte zu erhalten. Tatsächlich gilt nach Art. 15 für das Integral $\int_0^u X\mathrm{d}u=\frac{V^0-V}{R}$, wobei $V^0$ den Wert von $V$ am Nordpol bezeichnet. Die Entwicklung von $\int_0^u X\mathrm{d}u$ in eine Reihe der erwähnten Form muss mit
\SourceLeaf{148}
\[
V^0-P'-P''-P'''-\text{u. s. w.}
\]
identisch sein.

III. Ebenso ist mit Bezug auf Art. 16 klar, dass die Kenntnis des Werts von $Y$ auf der ganzen Erde zusammen mit der Kenntnis von $X$ an allen Punkten einer von einem Erdpol zum anderen verlaufenden Linie genügt, um die \textit{vollständige} Theorie des Erdmagnetismus zu begründen.

IV. Schließlich ist klar, dass sich die vollständige Theorie auch allein aus der Kenntnis des Werts von $Z$ auf der gesamten Erdoberfläche ableiten lässt. Entwickelt man nämlich $Z$ in eine Reihe
\[
Z=Q^0+Q'+Q''+Q'''+\text{u. s. w.}
\]
deren allgemeines Glied die mehrfach erwähnte partielle Differentialgleichung erfüllt, so muss notwendigerweise $Q^0=0$ gelten und $P'=\frac12Q'$, $P''=\frac13Q''$, $P'''=\frac14Q'''$ u. s. w sein.

\Article{21}
Weil die einzelnen Kräfte $X,Y,Z$ auf so einfache Weise von einer einzigen Funktion $V$ abhängen und auch untereinander in einem einfachen Zusammenhang stehen, eignen sie sich viel besser als Grundlage der Theorie als die übliche Darstellung der magnetischen Kraft durch die drei Elemente Gesamtintensität, Inklination und Deklination. Oder vielmehr, die letztere Darstellungsart. so natürlich sie an sich erscheint, wenn es nur darauf ankommt, die Tatsachen zu erfassen, kann unmittelbar überhaupt nicht zur Begründung der Theorie, wenigstens nicht zu ihrer ersten Begründung, dienen, bevor sie in die andere Form übertragen worden ist. In dieser Hinsicht wäre daher eine allgemeine grafische Darstellung der horizontalen Intensität sehr wünschenswert. Zum einen kommt diese dem, was für die Theorie brauchbar ist, näher als die Gesamtintensität. Zum anderen ist sie in der weit überwiegenden Zahl der Fälle das, was ursprünglich tatsächlich beobachtet wurde, während die Gesamtintensität nur durch Rechnung mithilfe der Inklination daraus abgeleitet wurde. Die Elemente des horizontalen Magnetismus gesondert zu erhalten, ist umso mehr zu empfehlen, als sie sich mit den gegenwärtigen Hilfsmitteln mit deutlich größerer Genauigkeit bestimmen lassen. Zumindest sollte man niemals die aus der beobachteten horizontalen \SourceLeaf{149}Intensität berechnete Gesamtintensität unter Weglassung des beobachteten Werts bekannt geben, ohne die bei der Rechnung verwendete Inklination mit anzugeben, damit diejenigen, die die Daten für die Theorie nutzen wollen, die ursprünglichen Zahlen unverfälscht wiederherstellen können.

So interessant es auch wäre, die ganze Theorie des Erdmagnetismus allein auf Beobachtungen der horizontalen Nadel zu gründen und damit die vertikale Komponente oder die Inklination vorwegzunehmen, so ist es dafür gegenwärtig doch noch viel zu früh. Die Unzulänglichkeit der jetzt verfügbaren Daten erlaubt es nicht, auf die Mitverwendung der vertikalen Komponente zu verzichten. Im Grunde erfährt die Theorie auch schon dadurch eine Bestätigung, dass sich die Vereinbarkeit sämtlicher Elemente unter einem einzigen Prinzip nachweisen lässt.

%
\Article{22}
Auch wenn wir \textit{a priori} gewiss sind, dass die Reihen für $V,X,Y,Z$ konvergieren, lässt sich im Voraus doch nichts über die Geschwindigkeit der Konvergenz bestimmen. Wären die Orte der magnetischen Kräfte auf einen mäßig großen Raum um den Erdmittelpunkt beschränkt, oder wären die magnetischen Flüssigkeiten in der Erde so verteilt, dass dies jenem Fall gleichkäme, müssten die Reihen sehr schnell konvergieren. Je weiter sich diese Orte dagegen zur Oberfläche hin erstrecken und je unregelmäßiger die Verteilung ist, desto mehr muss man sich auf langsame Konvergenz einstellen.

Bei der praktischen Anwendung ist absolute Genauigkeit unerreichbar. Man verlangt nur einen den Umständen angemessenen Grad der Annäherung. Je langsamer die Konvergenz ist, desto mehr Glieder muss man berücksichtigen, um einen bestimmten Grad der Genauigkeit zu erreichen.

Nun enthält $P'$ drei Glieder und setzt somit die Kenntnis von drei Koeffizienten $g^{1,0},g^{1,1},h^{1,1}$ voraus. $P''$ erfordert fünf Koeffizienten, $P'''$ sieben, $P''''$ neun usw. Betrachten wir also $P',P'',P'''$ usw. als Größen erster, zweiter, dritter Ordnung usw., so ist klar, dass man, wenn die Rechnung bis zu den Größen der Ordnung $n$ einschließlich reichen soll, die Werte von $nn+2n$ \SourceLeaf{150}Koeffizienten bestimmen muss, also zum Beispiel 24, wenn man bis zur vierten Ordnung gehen will.

\expandafter\def\csname HistoricalNoteText18\endcsname{Am wenigsten nachteilig würden sich diese Umstände bei einem solchen Bestimmungsverfahren auswirken, wenn die acht Punkte ganz symmetrisch auf der Erdoberfläche verteilt waren, das heißt, wenn sie mit den Ecken eines der Erdkugel eingeschriebenen Würfels zusammenfielen oder einer solchen Lage doch sehr nahe kämen.}
Jeder gegebene Wert von $X,Y$ oder $Z$ bei gegebenen Werten von $u$ und $\lambda$ liefert uns eine Gleichung zwischen den Koeffizienten. Sind also an einem Ort alle Elemente des Erdmagnetismus bekannt, so liefern sie drei Gleichungen. Dürfte man annehmen, dass nur die Glieder bis zur vierten Ordnung merklich bleiben, so würden theoretisch die vollständigen Beobachtungen an acht verschiedenen Punkten genügen, um alle nötigen Koeffizienten zu bestimmen. Diese Annahme ist jedoch schwerlich zulässig, und die zufälligen Fehler, die allen Beobachtungen anhaften, könnten zusammen mit der Vernachlässigung der Glieder höherer Ordnung die Ergebnisse der Elimination stark verfälschen\HistoricalNote{18}. Um den schädlichen Einfluss dieser Umstände zu mindern, müsste man erheblich mehr beobachtete Größen als Unbekannte zugrunde legen, und zwar von weit auseinanderliegenden Punkten in allen Teilen der Erde, und daraus die unbekannten Größen nach der Methode der kleinsten Quadrate ableiten. So eintönig die Ausführung einer solchen Arbeit auch wäre, da alle Gleichungen linear sind, so könnte doch der außerordentliche Aufwand, der sich aus der großen Zahl der unbekannten Größen und Gleichungen ergibt, selbst den kühnsten Rechner davon abhalten, die Arbeit schon jetzt in dieser Form in Angriff zu nehmen, zumal eingeschlichene unzuverlässige Beobachtungen oder Rechenfehler das Ergebnis ganz verderben könnten.

%
{\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{de-erdmagnetismus-art-#1}\centerline{\textbf{#1}}\nobreak\smallskip}\Article{23}}
Es gibt aber ein anderes Verfahren, das von einem Teil dieser Schwierigkeiten frei ist und für den ersten Versuch besonders geeignet scheint. Wir wollen es hier entwickeln und dabei die Bedenken nennen, denen seine Anwendung unter den gegenwärtigen Umständen noch unterliegt. Dieses Verfahren setzt voraus, dass alle drei Elemente an Punkten bekannt sind, die auf einer hinreichenden Zahl von Breitenkreisen so verteilt sind, \SourceLeaf{151}dass jeder Breitenkreis dadurch in eine hinreichende Zahl gleicher Abschnitte geteilt wird.

Aus den in der üblichen Form gegebenen Elementen sind zuerst die Zahlenwerte von $X,Y$ und $Z$ abzuleiten.

Dann bringt man nach der bekannten Methode die Werte von $X,Y$ und $Z$ auf jedem Breitenkreis in die Form
\[
\begin{aligned}
X&=k+k'\cos\lambda+K'\sin\lambda+k''\cos2\lambda+K''\sin2\lambda\\&\quad+k'''\cos3\lambda+K'''\sin3\lambda+\text{u. s. w.}\\
Y&=l+l'\cos\lambda+L'\sin\lambda+l''\cos2\lambda+L''\sin2\lambda\\&\quad+l'''\cos3\lambda+L'''\sin3\lambda+\text{u. s. w.}\\
Z&=m+m'\cos\lambda+M'\sin\lambda+m''\cos2\lambda+M''\sin2\lambda\\&\quad+m'''\cos3\lambda+M'''\sin3\lambda+\text{u. s. w.}
\end{aligned}
\]
Man erhält also für jeden der Koeffizienten $k,l,m,k'$ usw. so viele Werte, wie Breitenkreise behandelt werden.

Der Theorie zufolge sollte auf jedem Breitenkreis $l=0$ gelten. Die aus der Rechnung hervorgehenden Werte von $l$ geben also bereits eine Art Maßstab dafür, wie unzuverlässig die zugrunde gelegten Zahlen noch sind.

Es gibt doppelt so viele Gleichungen
\[
\begin{aligned}
k&=-g^{1,0}\frac{\mathrm{d}P^{1,0}}{\mathrm{d}u}-g^{2,0}\frac{\mathrm{d}P^{2,0}}{\mathrm{d}u}-g^{3,0}\frac{\mathrm{d}P^{3,0}}{\mathrm{d}u}-\text{u. s. w.}\\
m&=2g^{1,0}P^{1,0}+3g^{2,0}P^{2,0}+4g^{3,0}P^{3,0}+\text{u. s. w.}
\end{aligned}
\]
wie Breitenkreise. Setzt man in $\frac{\mathrm{d}P^{1,0}}{\mathrm{d}u}$ usw. und in $P^{1,0}$ usw. die entsprechenden Zahlenwerte von $u$ ein, so bestimmt man daraus nach der Methode der kleinsten Quadrate von den Koeffizienten $g^{1,0},g^{2,0},g^{3,0}$ usw. so viele, wie berücksichtigt werden sollen.

Ebenso dienen die Gleichungen
\[
\begin{aligned}
-k'&=g^{1,1}\frac{\mathrm{d}P^{1,1}}{\mathrm{d}u}+g^{2,1}\frac{\mathrm{d}P^{2,1}}{\mathrm{d}u}+g^{3,1}\frac{\mathrm{d}P^{3,1}}{\mathrm{d}u}+\text{u. s. w.}\\
L'&=g^{1,1}\frac{P^{1,1}}{\sin u}+g^{2,1}\frac{P^{2,1}}{\sin u}+g^{3,1}\frac{P^{3,1}}{\sin u}+\text{u. s. w.}\\
m'&=2g^{1,1}P^{1,1}+3g^{2,1}P^{2,1}+4g^{3,1}P^{3,1}+\text{u. s. w.}
\end{aligned}
\]
deren Zahl insgesamt dreimal so groß ist wie die Zahl der Breitenkreise, zur Bestimmung der Koeffizienten $g^{1,1},g^{2,1},g^{3,1}$ usw. Die folgenden Gleichungen
\SourceLeaf{152}
\[
\begin{aligned}
-K'&=h^{1,1}\frac{\mathrm{d}P^{1,1}}{\mathrm{d}u}+h^{2,1}\frac{\mathrm{d}P^{2,1}}{\mathrm{d}u}+h^{3,1}\frac{\mathrm{d}P^{3,1}}{\mathrm{d}u}+\text{u. s. w.}\\
-l'&=h^{1,1}\frac{P^{1,1}}{\sin u}+h^{2,1}\frac{P^{2,1}}{\sin u}+h^{3,1}\frac{P^{3,1}}{\sin u}+\text{u. s. w.}\\
M'&=2h^{1,1}P^{1,1}+3h^{2,1}P^{2,1}+4h^{3,1}P^{3,1}+\text{u. s. w.}
\end{aligned}
\]
dienen entsprechend zur Bestimmung der Koeffizienten $h^{1,1}$, $h^{2,1}$, $h^{3,1}$ usw.

Ferner dienen zur Bestimmung der Koeffizienten $g^{2,2}$, $g^{3,2}$, $g^{4,2}$ usw. die Gleichungen
\[
\begin{aligned}
-k''&=g^{2,2}\frac{\mathrm{d}P^{2,2}}{\mathrm{d}u}+g^{3,2}\frac{\mathrm{d}P^{3,2}}{\mathrm{d}u}+g^{4,2}\frac{\mathrm{d}P^{4,2}}{\mathrm{d}u}+\text{u. s. w.}\\
L''&=2g^{2,2}\frac{P^{2,2}}{\sin u}+2g^{3,2}\frac{P^{3,2}}{\sin u}+2g^{4,2}\frac{P^{4,2}}{\sin u}+\text{u. s. w.}\\
m''&=3g^{2,2}P^{2,2}+4g^{3,2}P^{3,2}+5g^{4,2}P^{4,2}+\text{u. s. w.}
\end{aligned}
\]
und auf ähnliche Weise ergeben sich die Koeffizienten der folgenden höheren Ordnungen.

\Article{24}
Der Vorzug dieses Verfahrens gegenüber dem in Artikel 22 angegebenen besteht vor allem darin, dass die unbekannten Größen in Gruppen zerfallen, die jeweils für sich bestimmt werden. Das erleichtert die Rechnung außerordentlich, während beim anderen Verfahren die Vermischung sämtlicher Unbekannten ihre Trennung überaus mühsam macht. Dagegen hat dieses Verfahren den Nachteil, dass es keine unmittelbaren Beobachtungen zur Grundlage hat und seine Grundlagen grafischen Darstellungen entnehmen muss. Selbst dort, wo Beobachtungen vorliegen, können die Darstellungen sie nur grob wiedergeben. In Gegenden, in denen es weit und breit ganz an Beobachtungen fehlt, sind die Darstellungen lediglich aufgrund von Vermutungen und bis zu einem gewissen Grad willkürlich ergänzt und können daher sehr weit von der Wahrheit abweichen. Es bleibt jedoch nur die Wahl, entweder alle Versuche auszusetzen, bis wesentlich vollständigere und zuverlässigere Daten vorliegen, oder mit den derzeit noch so unsicheren Mitteln einen ersten Versuch zu wagen, von dem man wenig mehr als eine grobe Annäherung erwarten darf. Einen sicheren Maßstab für den Wert des Ergebnisses liefert im Nachhinein in jedem Fall der genaue Vergleich mit tatsächlichen Beobachtungen aus allen \SourceLeaf{153}Teilen der Erde. Ergibt diese Prüfung, dass der erste Versuch nicht völlig misslungen ist, so wird er eine große Hilfe dabei sein, künftige Versuche auf dem einen oder dem anderen Weg sinnvoll vorzubereiten.

\Article{25}
Schon vor vielen Jahren hatte ich wiederholt solche Versuche begonnen, musste sie aber immer wieder aufgeben, weil die verfügbaren Daten sich als viel zu spärlich erwiesen. Dennoch wäre ich schon früher geneigt gewesen, einen Versuch zu Ende zu führen, wenn mein mehrfach geäußerter Wunsch in Erfüllung gegangen wäre. dass die horizontalen Intensitäten für sich in einer allgemeinen Karte dargestellt würden, die sich durch eine Verbindung der vorhandenen unvollkommenen Übersichtskarten für die Inklination und die Gesamtintensität nicht ersetzen ließ.

Das Erscheinen der Karte der Gesamtintensität von \textsc{Sabine} (im siebten \textit{Report of the British association for the advancement of science}) hat mich nun veranlasst, einen neuen Versuch zu unternehmen und abzuschließen, der allerdings nur unter dem im vorangegangenen Artikel angegebenen Gesichtspunkt betrachtet werden soll.

Die der Rechnung zugrunde gelegten Daten wurden für die Intensität der genannten Karte entnommen, für die Deklination der Karte von \textsc{Barlow} (\textit{Philosophical Transactions} 1833) und für die Inklination der von \textsc{Horner} entworfenen Karte (Physikalisches Wörterbuch Band 6.), und zwar für jeweils zwölf Punkte auf sieben Breitenkreisen. Die Lücken, die diese Karten in weiten Gebieten lassen, konnten meist nur auf höchst unsichere Weise ergänzt werden.

Im Laufe der Rechnung zeigte sich bald, dass sie mindestens bis zu den Größen vierter Ordnung ausgedehnt werden musste, womit die Zahl der zu bestimmenden Koeffizienten auf 24 steigt. Aller Wahrscheinlichkeit nach werden auch die Glieder fünfter Ordnung noch ins Gewicht fallen. Bei einem ersten Versuch stehen die Werte von $k$, $m$, $k'$ usw. aber noch viel zu sehr unter dem Einfluss der vielen unzuverlässigen Daten, die ein solcher Versuch seiner Natur nach einschließen muss, als dass man eine noch größere Zahl von Unbekannten in die Elimination einbeziehen dürfte.

\SourceLeaf{154}
Es ist noch zu bemerken, dass die Intensitäten in \textsc{Sabine}s Karte in derselben willkürlichen Einheit angegeben sind, die bisher üblicherweise verwendet wurde und in der die Gesamtintensität in London $=1{,}372$ gesetzt wird. Diese Einheit ist hier bei der Berechnung der Koeffizienten ebenso wie in der weiter unten zu erklärenden Hilfstafel so abgeändert worden, dass alle Zahlen tausendmal so groß werden und damit die Intensität für London $=1372$ zugrunde liegt. Im Übrigen kann für die Intensität offenbar jede beliebige Einheit verwendet werden, da man auch die Einheit für $\mu$ als willkürlich ansehen und sie stets entsprechend wählen kann. Will man daraus weitere Folgerungen ziehen, für die $\mu$ in absolutem Maß ausgedrückt sein muss, braucht man nur sämtliche Koeffizienten mit demselben Faktor zu multiplizieren, der nötig ist, um die in jener Einheit ausgedrückten Intensitätszahlen in absolutes Maß umzurechnen.

\Article{26}
Bei der ersten Rechnung werden die Längen $\lambda$ von Greenwich nach Osten gezählt. Sie liefert für die 24 Koeffizienten die folgenden Zahlenwerte.
\[
\begin{array}{r|r}
g^{1,0}=+925{,}782&g^{2,2}=+0{,}493\\
g^{2,0}=-22{,}059&g^{3,2}=-73{,}193\\
g^{3,0}=-18{,}868&g^{4,2}=-45{,}791\\
g^{4,0}=-108{,}855&h^{2,2}=-39{,}010\\
g^{1,1}=+89{,}024&h^{3,2}=-22{,}766\\
g^{2,1}=-144{,}913&h^{4,2}=+42{,}573\\
g^{3,1}=+122{,}936&g^{3,3}=+1{,}396\\
g^{4,1}=-152{,}589&g^{4,3}=+19{,}774\\
h^{1,1}=-178{,}744&h^{3,3}=-18{,}750\\
h^{2,1}=-6{,}030&h^{4,3}=-0{,}178\\
h^{3,1}=+47{,}794&g^{4,4}=+4{,}127\\
h^{4,1}=+64{,}112&h^{4,4}=+3{,}175
\end{array}
\]
Diese Zahlen, die man als die \textit{Elemente der Theorie des Erdmagnetismus} ansehen kann, sind hier genau so eingesetzt und der später zu beschreibenden Hilfstafel zugrunde gelegt, wie die Rechnung sie ergeben hat, einschließlich der Dezimalbrüche. Für jeden, der mit solchen Rechnungen vertraut ist, erübrigt sich der \SourceLeaf{155}Hinweis, dass diese Bruchteile an sich keinen Wert haben, da wir noch weit davon entfernt sind, auch nur die ganzen Einer zuverlässig bestimmen zu können. Es ist aber wichtig, die Beobachtungen mit ein und demselben bestimmten System von Elementen genau zu vergleichen. Es bestand daher kein Grund, das Ergebnis der Rechnung zu ändern, da das Weglassen der Dezimalbrüche die Vergleichsrechnungen überhaupt nicht erleichtert hätte.

\Article{27}
Der nach den obigen Zahlen entwickelte Ausdruck für $V$ ist unten angegeben. Zur Abkürzung steht $e$ für $\cos u$ und $f$ für $\sin u$.
\[
\begin{aligned}
\frac VR={}&-1{,}977+937{,}103e+71{,}245ee-18{,}868e^3-108{,}855e^4\\
&+(64{,}437-79{,}518e+122{,}936ee+152{,}589e^3)f\cos\lambda\\
&+(-188{,}303-33{,}507e+47{,}794ee+64{,}112e^3)f\sin\lambda\\
&+(7{,}035-73{,}193e-45{,}791ee)ff\cos2\lambda\\
&+(-45{,}092-22{,}766e-42{,}573ee)ff\sin2\lambda\\
&+(1{,}396+19{,}774e)f^3\cos3\lambda\\
&+(-18{,}750-0{,}178e)f^3\sin3\lambda\\
&+4{,}127f^4\cos4\lambda\\
&+3{,}175f^4\sin4\lambda
\end{aligned}
\]

Hier sollen auch die vollständig entwickelten Ausdrücke für die drei Komponenten der magnetischen Kraft angegeben werden.
\[
\begin{aligned}
X={}&(937{,}103+142{,}490e-56{,}603ee-435{,}420e^3)f\\
&+(-79{,}518+181{,}435e-298{,}732ee\\
&\qquad-368{,}808e^3+610{,}357e^4)\cos\lambda\\
&+(-33{,}507+283{,}892e+259{,}349ee\\
&\qquad-143{,}383e^3-256{,}448e^4)\sin\lambda\\
&+(-73{,}193-105{,}652e+219{,}579ee+183{,}164e^3)f\cos2\lambda\\
&+(-22{,}766+175{,}330e+68{,}098ee-170{,}292e^3)f\sin2\lambda\\
&+(19{,}774-4{,}188e-79{,}096ee)ff\cos3\lambda\\
&+(-0{,}178+56{,}250e+0{,}716ee)ff\sin3\lambda\\
&-16{,}508ef^3\cos4\lambda\\
&-12{,}701ef^3\sin4\lambda
\end{aligned}
\]
\SourceLeaf{156}
\[
\begin{aligned}
Y={}&(188{,}303+33{,}507e-47{,}794ee-64{,}112e^3)\cos\lambda\\
&+(64{,}437-79{,}518e+122{,}936ee-152{,}589e^3)\sin\lambda\\
&+(90{,}184+45{,}532e-85{,}146ee)f\cos2\lambda\\
&+(14{,}070-146{,}386e-91{,}582ee)f\sin2\lambda\\
&+(56{,}250+0{,}534e)ff\cos3\lambda\\
&+(4{,}188+59{,}322e)ff\sin3\lambda\\
&-12{,}701f^3\cos4\lambda\\
&+16{,}508f^3\sin4\lambda
\end{aligned}
\]
\[
\begin{aligned}
Z={}&-24{,}593+1896{,}847e+400{,}343ee-75{,}471e^3-544{,}275e^4\\
&+(79{,}700-107{,}763e+491{,}744ee-762{,}946e^3)f\cos\lambda\\
&+(-395{,}724-155{,}473e+191{,}176ee+320{,}560e^3)f\sin\lambda\\
&+(34{,}187-292{,}772e-228{,}955ee)ff\cos2\lambda\\
&+(-147{,}439-91{,}064e+212{,}865ee)ff\sin2\lambda\\
&+(5{,}584+98{,}870e)f^3\cos3\lambda\\
&+(-75{,}000-0{,}890e)f^3\sin3\lambda\\
&+20{,}635f^4\cos4\lambda\\
&+15{,}876f^4\sin4\lambda
\end{aligned}
\]

Nachdem diese Komponenten für einen gegebenen Ort berechnet sind, erhält man die Bestimmungsgrößen der magnetischen Kraft in der üblichen Form auf folgende Weise. Es sei $\delta$ die Deklination, $i$ die Inklination, $\psi$ die Gesamtintensität und $\omega$ die horizontale Intensität. Man bestimmt zuerst $\delta$ und $\omega$ mithilfe der Formeln
\[
X=\omega\cos\delta,\qquad Y=\omega\sin\delta
\]
und dann $i$ und $\psi$ mithilfe der folgenden Formeln
\[
\omega=\psi\cos i,\qquad Z=\psi\sin i
\]

%
\Article{28}
Da die Formeln für $X$, $Y$, $Z$ zusammen 71 Glieder enthalten, ist die unmittelbare Rechnung nach diesen Formeln recht mühsam. Sie für eine große Zahl von Orten zu wiederholen, wäre umso abschreckender, als man kaum hoffen könnte, vor möglichen Rechenfehlern geschützt zu
\expandafter\def\csname HistoricalNoteText19\endcsname{Herr Dr. \textsc{Goldschmidt} hat einen Teil dieser Hilfstafel berechnet.}
\SourceLeaf{157}sein, ohne dieselbe Rechnung zweimal auszuführen. Auch würde man wenig gewinnen, wenn man alle Glieder wegließe, deren Koeffizienten weniger als eine Einheit oder sogar weniger als 10 Einheiten betragen, da immer noch 65 Glieder übrig blieben. Da aber der Wert der ganzen Arbeit ungewiss bliebe, wenn man sie nicht anhand einer beträchtlichen Zahl tatsächlicher Beobachtungen prüfte, habe ich die Mühe auf mich genommen, eine Hilfstafel zu berechnen\HistoricalNote{19}. Ihr Gebrauch verkürzt und erleichtert die Arbeit in hohem Maße und verbessert dadurch den Schutz vor Rechenfehlern wesentlich. Ihr Aufbau beruht darauf, dass die Werte der Komponenten in die folgende Form gebracht werden
\[
\begin{aligned}
X={}&a^0+a'\cos(\lambda+A')+a''\cos(2\lambda+A'')\\
&+a'''\cos(3\lambda+A''')+a''''\cos(4\lambda+A'''')\\
Y={}&b'\cos(\lambda+B')+b''\cos(2\lambda+B'')\\
&+b'''\cos(3\lambda+B''')+b''''\cos(4\lambda+B'''')\\
Z={}&c^0+c'\cos(\lambda+C')+c''\cos(2\lambda+C'')\\
&+c'''\cos(3\lambda+C''')+c''''\cos(4\lambda+C'''')
\end{aligned}
\]
Die erste Tafel enthält die von $\lambda$ unabhängigen Teile von $X$ und $Z$. In den vier folgenden findet man die Werte der Hilfswinkel $A'$, $A''$ usw. und der Logarithmen von $a'$, $a''$ usw., jeweils für die einzelnen Grade der Breite $\varphi=90^0-u$. [Die Tafel ist dem vorliegenden Abdruck am Ende dieser Abhandlung in einer wegen des anderen Formats etwas geänderten Anordnung beigefügt.]

Als Beispiel sei hier die Rechnung für Göttingen angeführt.

Für die Breite $+51^0\,32'$ findet man in den Tafeln
\[
\begin{array}{r|r|r}
a^0=+500{,}8&&c^0=+1465{,}2\\
\log a'=2{,}28980&\log b'=2{,}18900&\log c'=2{,}20204\\
\log a''=1{,}79403&\log b''=2{,}03220&\log c''=2{,}12777\\
\log a'''=1{,}32522&\log b'''=1{,}46845&\log c'''=1{,}43199\\
\log a''''=0{,}59391&\log b''''=0{,}70016&\log c''''=0{,}59091\\
A'=249^0\,30'&B'=358^0\,24'&C'=105^0\,44'\\
A''=311\quad45&B''=64\quad50&C''=165\quad15\\
A'''=234\quad10&B'''=318\quad13&C'''=42\quad22\\
A''''=142\quad26&B''''=232\quad26&C''''=322\quad26
\end{array}
\]
\SourceLeaf{158}
und daraus mit der Länge $\lambda=9^0\,56\frac12'$ die Beiträge zu
\[
\begin{array}{r|r|r}
X&Y&Z\\\hline
+500{,}8&&+1465{,}2\\
-35{,}71&+152{,}89&-68{,}99\\
+54{,}76&+9{,}92&-133{,}67\\
-2{,}21&+28{,}77&+8{,}27\\
-3{,}92&+0{,}19&+3{,}90\\\hline
X=+513{,}72&Y=+191{,}77&Z=+1274{,}71
\end{array}
\]
Die weitere Rechnung ergibt dann
\[
\begin{aligned}
\delta&=+20^0\,28'\quad\log\omega=2{,}73907\\
i&=+66\quad43\\
\psi&=1387{,}6\quad\text{oder in der gewöhnlichen Einheit}\\
\psi&=1{,}3876
\end{aligned}
\]

%
\Article{29}
Die folgende Tafel vergleicht unsere Formeln mit Beobachtungen an 91 Punkten aus allen Teilen der Erde. Da die drei Karten, denen die Daten für unsere Rechnung entnommen wurden, den Zustand in der jüngsten Zeit darstellen sollen, wurden in den Vergleich nur Beobachtungen aus dieser Zeit aufgenommen, vorzugsweise von Orten, an denen alle drei Elemente des Magnetismus beobachtet wurden. Genaue Gleichzeitigkeit lässt sich jetzt noch nicht verlangen, ohne unseren Bestand auf eine sehr geringe Zahl von Beobachtungen zu reduzieren.

Zu den hier [am Ende dieses Artikels] zum Vergleich herangezogenen Beobachtungen gebe ich noch die folgenden Quellen an.

Die Intensitätsbestimmungen sind größtenteils \textsc{Sabine}s \textit{Report on the variation of magnetic intensity} entnommen (in dem schon oben erwähnten \textit{Seventh Report of the British Association for the advancement of Science}).

Die große Zahl magnetischer Beobachtungen aus dem Russischen Reich und dem angrenzenden Teil Chinas verdanken wir

\noindent\hspace*{1em}\textsc{Hansteen} (Poggendorffs Annalen).\par
\noindent\hspace*{1em}\textsc{Erman} (\textit{Reise um die Erde} und handschriftliche Mitteilungen).\par
\noindent\hspace*{1em}von \textsc{Humboldt} (\textit{Voyage aux regions équinoxiales} T. 13).\par
\SourceLeaf{159}
\noindent\hspace*{1em}\textsc{Fuss} (\textit{Mémoires de l'Académie des Sciences de St. Pétersbourg, Sixième série}).\par
\noindent\hspace*{1em}\textsc{Fedor} (Handschriftlich mitgeteilt durch v. \textsc{Struve}).\par
\noindent\hspace*{1em}\textsc{Reinke} (\textit{Observations météorologiques et magnétiques faites dans l'étendue de l'empire de Russie, rédigées par} A. T. \textsc{Kupffer}, Nr. II).\par
An den folgenden Orten wurde das Mittel aus den Bestimmungen mehrerer Beobachter genommen, die zum Teil stärker voneinander abweichen. als sich durch die jährlichen Änderungen erklären lässt.

\begin{center}
\begin{minipage}[t]{\linewidth}\centering
(12)\quad\textit{Tobolsk}\par\smallskip
\begin{tabular}{llrr}
Deklination.&Hansteen 1828&.\quad.\quad.&$-9^0\,58'$\\
&Erman 1828&.\quad.\quad.\quad.&$-9\quad47$\\
&Fuss 1830&.\quad.\quad.\quad.\quad.&$-11\quad52$\\
&Fedor 1833&.\quad.\quad.\quad.&$-10\quad20$\\
Inklination.&Erman 1828&.\quad.\quad.\quad.\quad.&$71\quad7$\\
&Von Humboldt 1829&.\quad.&$70\quad56$\\
&Fuss 1830&.\quad.\quad.\quad.\quad.\quad.&$71\quad1$\\
&Fedor 1833&.\quad.\quad.\quad.\quad.&$71\quad2$
\end{tabular}
\end{minipage}\par\medskip
\begin{minipage}[t]{\linewidth}\centering
(16)\quad\textit{Catharinenburg}\par\smallskip
\begin{tabular}{llrr}
Deklination.&Hansteen 1828&.\quad.\quad.&$-6^0\,27'$\\
&Erman 1828&.\quad.\quad.\quad.&$-7\quad23$\\
&Reinke 1836&.\quad.\quad.\quad.&$-5\quad5$\\
Inklination.&Erman 1828&.\quad.\quad.\quad.\quad.&$69\quad24$\\
&Von Humboldt 1829&.\quad.&$69\quad6$\\
&Fuss 1830&.\quad.\quad.\quad.\quad.&$69\quad19$\\
&Fedor 1832&.\quad.\quad.\quad.\quad.&$69\quad15$
\end{tabular}
\end{minipage}\par\medskip
\begin{minipage}[t]{\linewidth}\centering
(17)\quad\textit{Tomsk}\par\smallskip
\begin{tabular}{llrr}
Deklination.&Hansteen 1828&.\quad.\quad.&$-8^0\,32'$\\
&Erman 1829&.\quad.\quad.\quad.&$-8\quad36$\\
Inklination.&Erman 1829&.\quad.\quad.\quad.\quad.&$70\quad59$\\
&Fuss 1830&.\quad.\quad.\quad.\quad.&$70\quad51$
\end{tabular}
\end{minipage}\par\medskip
\begin{minipage}[t]{\linewidth}\centering
(18)\quad\textit{Nishny Nowgorod}\par\smallskip
\begin{tabular}{llrr}
Deklination.&Erman 1828&.\quad.\quad.\quad.&$-0^0\,46'$\\
&Fuss 1830&.\quad.\quad.\quad.\quad.&$-0\quad8$
\end{tabular}
\end{minipage}
\end{center}
\SourceLeaf{160}
\begin{center}
\begin{minipage}[t]{\linewidth}\centering
(19)\quad\textit{Krasnojarsk}\par\smallskip
\begin{tabular}{llrr}
Deklination.&Hansteen 1829&.\quad.\quad.&$-6^0\,43'$\\
&Erman 1829&.\quad.\quad.\quad.&$-6\quad37$\\
&Fedor 1835&.\quad.\quad.\quad.&$-7\quad26$\\
Inklination.&Erman 1829&.\quad.\quad.\quad.\quad.&$70\quad53$\\
&Fedor 1835&.\quad.\quad.\quad.\quad.&$71\quad8$
\end{tabular}
\end{minipage}\par\medskip
\begin{minipage}[t]{\linewidth}\centering
(20)\quad\textit{Kasan}\par\smallskip
\begin{tabular}{llrr}
Inklination.&Erman 1828&.\quad.\quad.\quad.\quad.&$68^0\,21'$\\
&Von Humboldt 1829&.\quad.&$68\quad27$\\
&Fuss 1830&.\quad.\quad.\quad.\quad.&$68\quad26$
\end{tabular}
\end{minipage}\par\medskip
\begin{minipage}[t]{\linewidth}\centering
(21)\quad\textit{Moskwa}\par\smallskip
\begin{tabular}{llrr}
Deklination.&Hansteen 1828&.\quad.\quad.&$+3^0\,3'$\\
&Erman 1828&.\quad.\quad.\quad.&$+3\quad1$\\
Inklination.&Erman 1828&.\quad.\quad.\quad.\quad.&$68\quad58$\\
&Von Humboldt 1829&.\quad.&$68\quad57$
\end{tabular}
\end{minipage}\par\medskip
\begin{minipage}[t]{\linewidth}\centering
(30)\quad\textit{Irkuzk}\par\smallskip
\begin{tabular}{llrr}
Deklination.&Hansteen 1829&.\quad.\quad.&$-1^0\,37'$\\
&Erman 1829&.\quad.\quad.\quad.&$-1\quad52$\\
&Fuss 1830&.\quad.\quad.\quad.&$-1\quad25$\\
Inklination.&Erman 1829&.\quad.\quad.\quad.\quad.&$68\quad7$\\
&Fuss 1830&.\quad.\quad.\quad.\quad.&$68\quad15$\\
&Fuss 1832&.\quad.\quad.\quad.\quad.&$68\quad20$
\end{tabular}
\end{minipage}\par\medskip
\begin{minipage}[t]{\linewidth}\centering
(36)\quad\textit{Orenburg}\par\smallskip
\begin{tabular}{llrr}
Inklination.&Von Humboldt 1829&.\quad.&$64^0\,41'$\\
&Fedor 1832&.\quad.\quad.\quad.\quad.&$64\quad47$
\end{tabular}
\end{minipage}\par\medskip
\begin{minipage}[t]{\linewidth}\centering
(44)\quad\textit{Troizkosawsk}\par\smallskip
\begin{tabular}{llrr}
Deklination.&Hansteen 1829&.\quad.\quad.&$+0^0\,5'$\\
&Erman 1829&.\quad.\quad.&$+0\quad33$\\
&Fuss 1830&.\quad.\quad.\quad.&$-0\quad1$\\
Inklination.&Erman 1829&.\quad.\quad.\quad.\quad.&$66\quad14$\\
&Fuss 1830&.\quad.\quad.\quad.\quad.&$66\quad24$
\end{tabular}
\end{minipage}
\end{center}

\SourceLeaf{161}
Die meisten Bestimmungen auf der Südhalbkugel stammen von den Kapitänen \textsc{King} und \textsc{Fitz Roy} und sind einer kurzen Schrift von \textsc{Sabine} entnommen (\textit{Magnetic Observations made during the voyages of the ships Adventure and Beagle} 1826—1836).

Die Bestimmungen für die übrigen einzelnen Orte sind zum Teil ebenfalls den angeführten Quellen entnommen. Von den anderen erwähne ich noch die folgenden.

(1) Spitzbergen. Beobachter \textsc{Sabine} 1823 (Aus dessen \textit{Account of experiments to determine the figure of the earth}).

(2) Hammerfest. Mittelwerte der Deklination und Inklination nach den Bestimmungen von \textsc{Sabine} 1823 (aus dem angeführten Werk) und von \textsc{Parry} 1827 (aus dessen \textit{Narrative of an attempt to reach the North Pole}).

(3) Magnetischer Pol, nach \textsc{Ross} 1831 (\textit{Philosophical Transactions} 1834).

(4) Reikiavik nach Beobachtungen von \textsc{Lottin} 1836 (\textit{Voyage en Islande}).

(28) Berlin nach \textsc{Encke} 1836 (\textit{Astronomisches Jahrbuch} 1839).

(38) Göttingen. Die Deklination gilt für 1835, den 1. Oktober (\textit{Resultate für} 1836 S. 59). Die Inklination wurde durch Interpolation zwischen von \textsc{Humboldt}s Beobachtung von 1826 und derjenigen von \textsc{Forbes} von 1837 auf dieselbe Epoche bezogen.

(39) London, nach handschriftlich mitgeteilten Beobachtungen von Kapitän \textsc{Ross} für die Deklination und von \textsc{Philips}, \textsc{Fox}, \textsc{Ross}, \textsc{Johnson} und \textsc{Sabine} für die Inklination. Die mittlere Epoche für die Deklination ist April 1838, für die Inklination Mai 1838.

(48) Paris für 1835 aus dem \textit{Annuaire} für 1836:

(54) Mailand 1837, von \textsc{Kreil}, nach dessen handschriftlichen Mitteilungen.

(58) Neapel, 1835, nach Beobachtungen von \textsc{Sartorius} und \textsc{Listing}. Die in absolutem Maß bestimmte Intensität wurde mit dem unten (Art. 31) angegebenen Faktor auf die gewöhnliche Einheit umgerechnet.

(64) Madras 1837 nach \textsc{Taylor}s Beobachtungen, entnommen aus dem \textit{Journal of the Asiatic Society of Bengal}, Mai 1837.
\clearpage
\SourceLeaf{162}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{2.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
\begin{tabular}{rl|r|r||r|r|r}
\hline
&&Breite&Länge&\multicolumn{3}{c}{Deklination}\\
&&&&Berechn.&Beobacht.&Differenz\\\hline
$1$&Spitzbergen&$+79^0\;50'$&$11^0\;40'$&$+26^0\;31'$&$+25^0\;12'$&$+1^0\;19'$\\
$2$&Hammerfest&$70\;40$&$23\;46$&$+12\;23$&$+10\;50$&$+1\;33$\\
$3$&Magn. Pol. n. Ross&$70\;5$&$263\;14$&$-22\;23$&&\\
$4$&Reikiavik&$64\;8$&$338\;5$&$+40\;12$&$+43\;14$&$-3\;2$\\
$5$&Jakutsk&$62\;1$&$129\;45$&$+0\;5$&$+5\;50$&$-5\;45$\\
$6$&Porotowsk&$62\;1$&$131\;50$&$+0\;4$&$+4\;46$&$-4\;42$\\
$7$&Nochinsk&$61\;57$&$134\;57$&$-0\;3$&$+2\;11$&$-2\;14$\\
$8$&Tschernoljes&$61\;31$&$136\;23$&$0\;0$&$+3\;30$&$-3\;30$\\
$9$&Petersburg&$59\;56$&$30\;19$&$+6\;47$&$+6\;44$&$+0\;3$\\
$10$&Christiania&$59\;54$&$10\;44$&$+19\;55$&$+19\;50$&$+0\;5$\\[2pt]
$11$&Ochotsk&$59\;21$&$143\;11$&$-0\;18$&$+2\;18$&$-2\;36$\\
$12$&Tobolsk&$58\;11$&$68\;16$&$-7\;19$&$-10\;29$&$+3\;10$\\
$13$&Tigil Fluss&$58\;1$&$158\;15$&$-4\;20$&$-4\;6$&$-0\;14$\\
$14$&Sitka&$57\;3$&$224\;35$&$-28\;45$&$-28\;19$&$-0\;26$\\
$15$&Tara&$56\;54$&$74\;4$&$-7\;44$&$-9\;36$&$+1\;52$\\
$16$&Catharinenburg&$56\;51$&$60\;34$&$-5\;20$&$-6\;18$&$+0\;58$\\
$17$&Tomsk&$56\;30$&$85\;9$&$-7\;21$&$-8\;34$&$+1\;13$\\
$18$&Nishny Nowgorod&$56\;19$&$43\;57$&$+1\;10$&$-0\;27$&$+1\;37$\\
$19$&Krasnojarsk&$56\;1$&$92\;57$&$-5\;49$&$-6\;40$&$+0\;51$\\
$20$&Kasan&$55\;48$&$49\;7$&$-1\;7$&$-2\;22$&$+1\;15$\\[2pt]
$21$&Moskwa&$55\;46$&$37\;37$&$+4\;26$&$+3\;2$&$+1\;24$\\
$22$&Königsberg&$54\;43$&$20\;30$&$+14\;15$&$+13\;22$&$+0\;53$\\
$23$&Barnaul&$53\;20$&$83\;56$&$-7\;0$&$-7\;25$&$+0\;25$\\
$24$&Uststretensk&$53\;20$&$121\;51$&$+1\;29$&$+4\;21$&$-2\;52$\\
$25$&Gorbizkoi&$53\;6$&$119\;9$&$+1\;5$&$+2\;54$&$-1\;49$\\
$26$&Petropaulowsk&$53\;0$&$158\;40$&$-3\;34$&$-4\;6$&$+0\;32$\\
$27$&Uriupina&$52\;47$&$120\;4$&$+1\;16$&$+4\;4$&$-2\;48$\\
$28$&Berlin&$52\;30$&$13\;24$&$+18\;31$&$+17\;5$&$+1\;26$\\
$29$&Pogromnoi&$52\;30$&$111\;3$&$-0\;38$&$+0\;18$&$-0\;56$\\
$30$&Irkuzk&$52\;17$&$104\;17$&$-2\;27$&$-1\;38$&$-0\;49$\\[2pt]
$31$&Stretensk&$52\;15$&$117\;40$&$+0\;54$&$+2\;52$&$-1\;58$\\
$32$&Stepnoi&$52\;10$&$106\;21$&$-1\;52$&$-1\;8$&$-0\;44$\\
$33$&Tschitanskoi&$52\;1$&$113\;27$&$0\;0$&$+1\;13$&$-1\;13$\\
$34$&Nertschinsk Stadt&$51\;56$&$116\;31$&$+0\;42$&$+2\;53$&$-2\;11$\\
$35$&Werchneudinsk&$51\;50$&$107\;46$&$-1\;26$&$-0\;24$&$-1\;2$\\
$36$&Orenburg&$51\;45$&$55\;6$&$-2\;48$&$-3\;22$&$+0\;34$\\
$37$&Argunskoi&$51\;33$&$119\;56$&$+1\;22$&$+3\;44$&$-2\;22$\\
$38$&Göttingen&$51\;32$&$9\;56$&$+20\;28$&$+18\;38$&$+1\;50$\\
$39$&London&$51\;31$&$359\;50$&$+25\;37$&$+24\;0$&$+1\;37$\\
$40$&Nertschinsk Bergw.&$51\;19$&$119\;37$&$+1\;20$&$+4\;6$&$-2\;46$\\[2pt]
$41$&Tschindant&$50\;34$&$115\;32$&$+0\;34$&$+2\;14$&$-1\;40$\\
$42$&Charazaiska&$50\;29$&$104\;44$&$-2\;9$&$-2\;27$&$+0\;18$\\
$43$&Zuruchaitu&$50\;23$&$119\;3$&$+1\;18$&$+3\;11$&$-1\;53$\\
$44$&Troizkosawsk&$50\;21$&$106\;45$&$-1\;34$&$-0\;12$&$-1\;22$\\
$45$&Abagaitujewskoi&$49\;35$&$117\;50$&$+1\;8$&$+2\;54$&$-1\;46$\\
$46$&Altanskoi&$49\;28$&$111\;30$&$-0\;16$&$+0\;48$&$-1\;4$\\
$47$&Mendschinskoi&$49\;26$&$108\;55$&$-0\;56$&$+0\;12$&$-1\;8$\\
$48$&Paris&$48\;52$&$2\;21$&$+24\;6$&$+22\;4$&$+2\;2$\\
$49$&Chunzal&$48\;13$&$106\;27$&$-1\;30$&$-1\;6$&$-0\;24$\\
$50$&Urga&$47\;55$&$106\;42$&$-1\;26$&$-1\;16$&$-0\;10$\\
\hline
\end{tabular}
\end{center}
\endgroup

\clearpage
\SourceLeaf{163}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{2.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
\begin{tabular}{r||r|r|r||r|r|r}
\hline
&\multicolumn{3}{c||}{Inklination}&\multicolumn{3}{c}{Intensität}\\
&Berechn.&Beobacht.&Differenz&Berechn.&Beobacht.&Differenz\\\hline
$1$&$+82^0\;1'$&$+81^0\;11'$&$+0^0\;50'$&$1.599$&$1.562$&$+0.037$\\
$2$&$77\;19$&$77\;15$&$+0\;4$&$1.545$&$1.506$&$+0.039$\\
$3$&$88\;48$&$90\;0$&$-1\;12$&$1.717$&&\\
$4$&$80\;40$&$77\;0$&$+3\;40$&$1.527$&&\\
$5$&$74\;36$&$74\;18$&$+0\;18$&$1.661$&$1.697$&$-0.036$\\
$6$&$74\;27$&$74\;0$&$+0\;27$&$1.658$&$1.721$&$-0.063$\\
$7$&$74\;12$&$73\;37$&$+0\;35$&$1.653$&$1.713$&$-0.060$\\
$8$&$73\;48$&$73\;8$&$+0\;40$&$1.648$&$1.700$&$-0.052$\\
$9$&$70\;25$&$71\;3$&$-0\;38$&$1.469$&$1.410$&$+0.059$\\
$10$&$72\;4$&$72\;7$&$-0\;3$&$1.456$&$1.419$&$+0.037$\\[2pt]
$11$&$71\;36$&$70\;41$&$+0\;55$&$1.621$&$1.615$&$+0.006$\\
$12$&$70\;13$&$71\;1$&$-0\;48$&$1.575$&$1.557$&$+0.018$\\
$13$&$69\;55$&$68\;28$&$+1\;27$&$1.583$&$1.577$&$+0.006$\\
$14$&$76\;30$&$75\;51$&$+0\;39$&$1.697$&$1.731$&$-0.034$\\
$15$&$69\;46$&$70\;28$&$-0\;42$&$1.586$&$1.575$&$+0.011$\\
$16$&$68\;24$&$69\;16$&$-0\;52$&$1.535$&$1.523$&$+0.012$\\
$17$&$70\;33$&$70\;55$&$-0\;22$&$1.613$&$1.619$&$-0.006$\\
$18$&$67\;9$&$68\;41$&$-1\;32$&$1.469$&$1.442$&$+0.027$\\
$19$&$70\;24$&$71\;0$&$-0\;36$&$1.638$&$1.657$&$-0.019$\\
$20$&$67\;13$&$68\;25$&$-1\;12$&$1.477$&$1.433$&$+0.044$\\[2pt]
$21$&$66\;45$&$68\;57$&$-2\;12$&$1.446$&$1.404$&$+0.042$\\
$22$&$67\;19$&$69\;26$&$-2\;7$&$1.410$&$1.365$&$+0.045$\\
$23$&$67\;50$&$68\;10$&$-0\;20$&$1.591$&$1.605$&$-0.014$\\
$24$&$68\;32$&$68\;11$&$+0\;21$&$1.609$&$1.656$&$-0.047$\\
$25$&$68\;32$&$68\;22$&$+0\;10$&$1.611$&$1.660$&$-0.049$\\
$26$&$65\;31$&$63\;50$&$+1\;41$&$1.521$&$1.489$&$+0.032$\\
$27$&$68\;17$&$67\;53$&$+0\;24$&$1.612$&$1.667$&$-0.055$\\
$28$&$66\;45$&$68\;7$&$-1\;22$&$1.391$&$1.367$&$+0.024$\\
$29$&$68\;25$&$68\;8$&$+0\;17$&$1.616$&$1.640$&$-0.024$\\
$30$&$68\;17$&$68\;14$&$+0\;3$&$1.616$&$1.647$&$-0.031$\\[2pt]
$31$&$67\;55$&$67\;38$&$+0\;17$&$1.606$&$1.649$&$-0.043$\\
$32$&$68\;12$&$68\;10$&$+0\;2$&$1.615$&$1.663$&$-0.048$\\
$33$&$67\;56$&$67\;42$&$+0\;14$&$1.609$&$1.668$&$-0.059$\\
$34$&$67\;43$&$67\;11$&$+0\;32$&$1.604$&$1.635$&$-0.031$\\
$35$&$67\;55$&$68\;6$&$-0\;11$&$1.612$&$1.657$&$-0.045$\\
$36$&$63\;14$&$64\;44$&$-1\;30$&$1.461$&$1.432$&$+0.029$\\
$37$&$67\;10$&$66\;54$&$+0\;16$&$1.595$&$1.655$&$-0.060$\\
$38$&$66\;43$&$67\;56$&$-1\;13$&$1.388$&$1.357$&$+0.031$\\
$39$&$68\;54$&$69\;17$&$-0\;23$&$1.410$&$1.372$&$+0.038$\\
$40$&$66\;59$&$66\;33$&$+0\;26$&$1.593$&$1.617$&$-0.024$\\[2pt]
$41$&$66\;35$&$66\;32$&$+0\;3$&$1.592$&$1.650$&$-0.058$\\
$42$&$66\;45$&$66\;56$&$-0\;11$&$1.599$&$1.643$&$-0.044$\\
$43$&$66\;12$&$66\;13$&$-0\;1$&$1.584$&$1.626$&$-0.042$\\
$44$&$66\;38$&$66\;19$&$+0\;19$&$1.597$&$1.642$&$-0.045$\\
$45$&$65\;33$&$64\;48$&$+0\;45$&$1.577$&$1.583$&$-0.006$\\
$46$&$65\;46$&$65\;20$&$+0\;26$&$1.585$&$1.619$&$-0.034$\\
$47$&$65\;48$&$65\;31$&$+0\;17$&$1.587$&$1.630$&$-0.043$\\
$48$&$66\;45$&$67\;24$&$-0\;39$&$1.389$&$1.348$&$+0.041$\\
$49$&$64\;42$&$64\;29$&$+0\;13$&$1.574$&$1.612$&$-0.038$\\
$50$&$64\;25$&$64\;4$&$+0\;21$&$1.571$&$1.583$&$-0.012$\\
\hline
\end{tabular}
\end{center}
\endgroup

\clearpage
\SourceLeaf{164}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{2.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
\begin{tabular}{rl|r|r||r|r|r}
\hline
&&Breite&Länge&\multicolumn{3}{c}{Deklination}\\
&&&&Berechn.&Beobacht.&Differenz\\\hline
$51$&Astrachan&$+46^0\;20'$&$48^0\;0'$&$+1^0\;40'$&$+1^0\;12'$&$+0^0\;28'$\\
$52$&Chologur&$46\;0$&$110\;34$&$-0\;20$&$+0\;49$&$-1\;9$\\
$53$&Ergi&$45\;32$&$111\;25$&$-0\;6$&$+1\;7$&$-1\;13$\\
$54$&Mailand&$45\;28$&$9\;9$&$+20\;56$&$+18\;33$&$+2\;23$\\
$55$&Sendschi&$44\;45$&$110\;26$&$-0\;20$&$+0\;30$&$-0\;50$\\
$56$&Batchay&$44\;21$&$112\;55$&$+0\;16$&$+0\;59$&$-0\;43$\\
$57$&Scharabudurguna&$43\;13$&$114\;6$&$+0\;32$&$+0\;46$&$-0\;14$\\
$58$&Neapel&$40\;52$&$14\;16$&$+18\;53$&$+15\;20$&$+3\;33$\\
$59$&Chalgan&$40\;49$&$114\;58$&$+0\;42$&$+1\;13$&$-0\;31$\\
$60$&Pekin&$39\;54$&$116\;26$&$+0\;58$&$+1\;48$&$-0\;50$\\[2pt]
$61$&Terceira&$38\;39$&$332\;47$&$+25\;17$&$+24\;18$&$+0\;59$\\
$62$&San Francisco&$37\;49$&$237\;35$&$-16\;22$&$-14\;55$&$-1\;27$\\
$63$&Port Praya&$14\;54$&$336\;30$&$+16\;17$&$+16\;30$&$-0\;13$\\
$64$&Madras&$+13\;4$&$80\;17$&$-4\;1$&&\\
$65$&Galapagos Insel&$-0\;50$&$270\;23$&$-8\;57$&$-9\;30$&$+0\;33$\\
$66$&Ascension&$7\;56$&$345\;36$&$+14\;37$&$+13\;30$&$+1\;7$\\
$67$&Pernambuco&$8\;4$&$325\;9$&$+5\;58$&$+5\;54$&$+0\;4$\\
$68$&Callao&$12\;4$&$282\;52$&$-9\;32$&$-10\;0$&$+0\;28$\\
$69$&Keeling Insel&$12\;5$&$96\;55$&$+0\;23$&$+1\;12$&$-0\;49$\\
$70$&Bahia&$12\;59$&$321\;30$&$+3\;12$&$+4\;18$&$-1\;6$\\[2pt]
$71$&St. Helena&$15\;55$&$354\;17$&$+19\;27$&$+18\;0$&$+1\;27$\\
$72$&Otaheite&$17\;29$&$210\;30$&$-5\;45$&$-7\;54$&$+2\;9$\\
$73$&Mauritius&$20\;9$&$57\;31$&$+11\;9$&$+11\;18$&$-0\;9$\\
$74$&Rio de Janeiro&$22\;55$&$316\;51$&$-1\;11$&$-2\;8$&$+0\;57$\\
$75$&Valparaiso&$33\;2$&$288\;19$&$-13\;45$&$-15\;18$&$+1\;33$\\
$76$&Sydney&$33\;51$&$151\;17$&$-7\;51$&$-10\;24$&$+2\;33$\\
$77$&Vorg. d. g. Hoffn.&$34\;11$&$18\;26$&$+27\;24$&$+28\;30$&$-1\;6$\\
$78$&Monte Video&$34\;53$&$303\;47$&$-11\;23$&$-12\;0$&$+0\;37$\\
$79$&K. Georgs Sund&$35\;2$&$117\;56$&$+5\;12$&$+5\;36$&$-0\;24$\\
$80$&Neu Seeland&$35\;16$&$174\;0$&$-11\;10$&$-14\;0$&$+2\;50$\\[2pt]
$81$&Concepcion&$36\;42$&$286\;50$&$-14\;43$&$-16\;48$&$+2\;5$\\
$82$&Blanco Bay&$38\;57$&$298\;1$&$-12\;57$&$-15\;0$&$+2\;3$\\
$83$&Valdivia&$39\;53$&$286\;31$&$-16\;13$&$-17\;30$&$+1\;17$\\
$84$&Chiloe&$41\;51$&$286\;4$&$-16\;56$&$-18\;0$&$+1\;4$\\
$85$&Hobarttown&$42\;53$&$147\;24$&$-5\;51$&$-11\;6$&$+5\;15$\\
$86$&Port Low&$43\;48$&$285\;58$&$-17\;32$&$-19\;48$&$+2\;16$\\
$87$&Port San Andres&$46\;35$&$284\;25$&$-19\;4$&$-20\;48$&$+1\;44$\\
$88$&Port Desire&$47\;45$&$294\;5$&$-16\;52$&$-20\;12$&$+3\;20$\\
$89$&R. Santa Cruz&$50\;7$&$291\;36$&$-18\;23$&$-20\;54$&$+2\;31$\\
$90$&Falkland Insel&$51\;32$&$301\;53$&$-15\;16$&$-19\;0$&$+3\;44$\\[2pt]
$91$&Port Famine&$-53\;38$&$289\;2$&$-20\;28$&$-23\;0$&$+2\;32$\\[2pt]
$8^{\ast}$&Port Etches&$+60\;21$&$213\;19$&$-28\;33$&$-31\;38$&$+3\;5$\\
$8^{\ast\ast}$&Lerwick&$+60\;9$&$358\;53$&$+27\;10$&$+27\;16$&$-0\;6$\\
$11^{\ast}$&Stockholm&$+59\;20$&$18\;4$&$+15\;22$&$+14\;57$&$+0\;25$\\
$34^{\ast}$&Valentia&$+51\;56$&$349\;43$&$+30\;2$&$+28\;43$&$+1\;19$\\
$40^{\ast}$&Brüssel&$+50\;52$&$4\;50$&$+23\;23$&$+22\;19$&$+1\;4$\\
$54^{\ast}$&Montreal&$+45\;27$&$286\;30$&$+5\;23$&$+7\;30$&$-2\;7$\\
$62^{\ast}$&Oahu&$+21\;17$&$202\;0$&$-12\;19$&$-10\;40$&$-1\;39$\\
$64^{\ast}$&Panama&$+8\;37$&$280\;31$&$-6\;44$&$-7\;37$&$+0\;53$\\
\hline
\end{tabular}
\end{center}
\endgroup

\clearpage
\SourceLeaf{165}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{2.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
\begin{tabular}{r||r|r|r||r|r|r}
\hline
&\multicolumn{3}{c||}{Inklination}&\multicolumn{3}{c}{Intensität}\\
&Berechn.&Beobacht.&Differenz&Berechn.&Beobacht.&Differenz\\\hline
$51$&$+56^0\;59'$&$+59^0\;58'$&$-2^0\;59'$&$1.358$&$1.334$&$+0.024$\\
$52$&$62\;31$&$61\;54$&$+0\;37$&$1.545$&$1.580$&$-0.035$\\
$53$&$61\;58$&$61\;22$&$+0\;36$&$1.539$&$1.559$&$-0.020$\\
$54$&$62\;13$&$63\;48$&$-1\;35$&$1.331$&$1.294$&$+0.037$\\
$55$&$61\;15$&$60\;42$&$+0\;33$&$1.529$&$1.530$&$-0.001$\\
$56$&$60\;46$&$60\;18$&$+0\;28$&$1.520$&$1.553$&$-0.033$\\
$57$&$59\;32$&$59\;3$&$+0\;29$&$1.502$&$1.538$&$-0.036$\\
$58$&$56\;26$&$58\;53$&$-2\;27$&$1.271$&$1.271$&$0.$\\
$59$&$56\;51$&$56\;17$&$+0\;34$&$1.465$&$1.459$&$+0.006$\\
$60$&$55\;43$&$54\;49$&$+0\;54$&$1.448$&$1.453$&$-0.005$\\[2pt]
$61$&$68\;34$&$68\;6$&$+0\;28$&$1.469$&$1.457$&$+0.012$\\
$62$&$64\;14$&$62\;38$&$+1\;36$&$1.592$&$1.591$&$+0.001$\\
$63$&$45\;51$&$46\;3$&$-0\;12$&$1.168$&$1.156$&$+0.012$\\
$64$&$4\;14$&$6\;52$&$-2\;38$&$1.038$&$1.031$&$+0.007$\\
$65$&$13\;24$&$9\;29$&$+3\;55$&$1.085$&$1.069$&$+0.016$\\
$66$&$5\;32$&$1\;39$&$+3\;53$&$0.813$&$0.873$&$-0.060$\\
$67$&$+13\;2$&$+13\;13$&$-0\;11$&$0.909$&$0.914$&$-0.005$\\
$68$&$-4\;39$&$-6\;14$&$+1\;35$&$1.003$&$0.97$&$+0.033$\\
$69$&$-39\;19$&$-38\;33$&$-0\;46$&$1.161$&&\\
$70$&$+3\;59$&$+5\;24$&$-1\;25$&$0.883$&$0.871$&$+0.012$\\[2pt]
$71$&$-14\;52$&$-18\;1$&$+3\;9$&$0.811$&$0.836$&$-0.025$\\
$72$&$-27\;26$&$-30\;26$&$+3\;0$&$1.113$&$1.094$&$+0.019$\\
$73$&$-54\;8$&$-54\;1$&$-0\;7$&$1.060$&$1.144$&$-0.084$\\
$74$&$-14\;49$&$-13\;30$&$-1\;19$&$0.879$&$0.878$&$+0.001$\\
$75$&$-37\;56$&$-39\;7$&$+1\;11$&$1.094$&$1.176$&$-0.082$\\
$76$&$-58\;11$&$-62\;49$&$+4\;38$&$1.667$&$1.685$&$-0.018$\\
$77$&$-51\;4$&$-52\;35$&$+1\;31$&$0.981$&$1.014$&$-0.033$\\
$78$&$-35\;34$&$-35\;40$&$+0\;6$&$1.022$&$1.060$&$-0.038$\\
$79$&$-62\;39$&$-64\;41$&$+2\;2$&$1.658$&$1.709$&$-0.051$\\
$80$&$-54\;46$&$-59\;32$&$+4\;46$&$1.616$&$1.591$&$+0.025$\\[2pt]
$81$&$-42\;49$&$-44\;13$&$+1\;24$&$1.147$&$1.218$&$-0.071$\\
$82$&$-42\;1$&$-41\;54$&$-0\;7$&$1.103$&$1.113$&$-0.010$\\
$83$&$-46\;13$&$-46\;47$&$+0\;34$&$1.145$&$1.238$&$-0.093$\\
$84$&$-48\;14$&$-49\;26$&$+1\;12$&$1.227$&$1.313$&$-0.086$\\
$85$&$-66\;57$&$-70\;35$&$+3\;38$&$1.894$&$1.817$&$+0.077$\\
$86$&$-50\;4$&$-51\;20$&$+1\;16$&$1.257$&$1.326$&$-0.069$\\
$87$&$-53\;0$&$-54\;14$&$+1\;14$&$1.310$&&\\
$88$&$-51\;22$&$-52\;43$&$+1\;21$&$1.263$&$1.359$&$-0.096$\\
$89$&$-53\;49$&$-55\;16$&$+1\;27$&$1.321$&$1.425$&$-0.104$\\
$90$&$-52\;46$&$-53\;25$&$+0\;39$&$1.276$&$1.367$&$-0.091$\\[2pt]
$91$&$-57\;38$&$-59\;53$&$+2\;15$&$1.424$&$1.532$&$-0.108$\\[2pt]
$8^{\ast}$&$+76\;25$&$+76\;3$&$+0\;22$&$1.678$&$1.75$&$-0.072$\\
$8^{\ast\ast}$&$+73\;46$&$+73\;45$&$+0\;1$&$1.469$&$1.421$&$+0.048$\\
$11^{\ast}$&$+70\;52$&$+71\;40$&$+0\;48$&$1.451$&$1.382$&$+0.069$\\
$34^{\ast}$&$+71\;25$&$+70\;52$&$+0\;33$&$1.448$&$1.409$&$+0.039$\\
$40^{\ast}$&$+67\;29$&$+68\;49$&$-1\;20$&$1.393$&$1.369$&$+0.024$\\
$54^{\ast}$&$+77\;24$&$+76\;19$&$+1\;5$&$1.713$&$1.805$&$-0.092$\\
$62^{\ast}$&$+37\;36$&$+41\;35$&$-3\;59$&$1.125$&$1.14$&$-0.015$\\
$64^{\ast}$&$+34\;40$&$+31\;55$&$+2\;45$&$1.238$&$1.19$&$+0.048$\\
\hline
\end{tabular}
\end{center}
\endgroup

\clearpage
%
\expandafter\def\csname HistoricalNoteText20\endcsname{Im vorangegangenen Artikel finden sich bereits einige Beispiele für die beträchtliche Abweichung zwischen verschiedenen Beobachtern an ein und demselben Ort. Einige weitere mögen hier angeführt werden, bei denen die Unterschiede viel größer sind, als sich mit irgendeiner Wahrscheinlichkeit durch regelmäßige jährliche Änderung erklären lässt. In Valparaiso betrug die Inklination 1829 nach \textsc{King} $-40^0\,11'$, 1835 nach \textsc{Fitz Roy} $-38^0\,3'$. Auf der Insel Mauritius betrug die Intensität im Jahr 1818 nach \textsc{Freycinet} $1{,}096$, im Jahr 1836 nach \textsc{Fitz Roy} $1{,}192$. Noch größer ist der Unterschied auf Otaheite, wo \textsc{Erman} 1830 die Intensität $=1{,}172$ fand, \textsc{Fitz Roy} dagegen 1835 $=1{,}017$. Dieser letzte Unterschied an einem für die künftige Verbesserung der Elemente höchst wichtigen Ort ist beträchtlich größer als der größte Unterschied in allen unseren 86 Vergleichen berechneter mit beobachteten Intensitäten.}
\SourceLeaf{166}
\Article{30}
Bei der Beurteilung der Unterschiede zwischen Rechnung und Beobachtung, die sich aus dem vorstehenden tabellarischen Vergleich ergeben, muss man zweierlei berücksichtigen. Einerseits sind fast alle Beobachtungen mit Fehlern bei der Messung und mit zufälligen Anomalien der magnetischen Kraft selbst behaftet und gelten nicht für ein und dasselbe Jahr\HistoricalNote{20}. Andererseits enthalten unsere Formeln nur die Glieder bis zur vierten Ordnung, während die folgenden noch sehr merklich sein können. Die Übereinstimmung zwischen Rechnung und Beobachtung scheint daher allen angemessenen Erwartungen an einen ersten Versuch zu genügen. Unser Ausdruck für $\frac VR$ darf also wohl als der Wahrheit nahe betrachtet werden, zumindest in seinen bedeutenderen Gliedern. Es schien daher die Mühe wert, den Verlauf der Zahlenwerte von $\frac VR$ grafisch zu veranschaulichen. Dies ist mit einer von Herrn Dr. \textsc{Goldschmidt} gezeichneten Karte in drei Teilen geschehen. Der erste stellt in \textsc{Mercator}-Projektion den ganzen Erdgürtel zwischen $70^0$ nördlicher und $70^0$ südlicher Breite dar. Die beiden anderen zeigen in stereografischer Projektion die Polargebiete bis zu $65^0$ Breite. Die Korrekturen und Ergänzungen, die eine erneute Rechnung auf der Grundlage besserer Daten künftig am Ausdruck für $\frac VR$ nötig machen wird, werden ohne Zweifel noch beträchtliche Verschiebungen in diesem Liniensystem hervorrufen, besonders in den hohen südlichen Breiten. Eine wesentliche Änderung der Gesamtgestalt ist aber ohne so große Änderungen im Ausdruck für $\frac VR$ nicht denkbar, dass die Übereinstimmung mit den vorhandenen Beobachtungen verloren gehen müsste. Wir gelangen so zu dem wichtigen Ergebnis, dass das System der
\SourceLeaf{167}
Linien gleicher Werte von $V$ auf der Erdoberfläche tatsächlich dem einfachsten oben in Art. 11 beschriebenen Typ entspricht und dass es auf der Erde somit \textit{nur zwei magnetische Pole} gibt, wenn man vom in Artikel 13 erwähnten Fall einer örtlichen Ausnahme absieht. Ob dieser Fall vorkommt, muss vorerst offenbleiben. Die genaue Berechnung nach unseren Elementen ergibt die Lage dieser beiden Pole

1) bei $73^0\,35'$ nördlicher Breite und $264^0\,21'$ Länge östlich von Greenwich mit einer Gesamtintensität $=1{,}701$ (in der üblichen Einheit).

2) bei $72^0\,35'$ südlicher Breite und $152^0\,30'$ Länge mit einer Gesamtintensität $=2{,}253$.

Im ersten Punkt hat $\frac VR$ seinen größten Wert $=+895{,}86$, im zweiten seinen kleinsten $=-1030{,}24$.

Nach \textsc{Ross}’ Beobachtung liegt der nördliche magnetische Pol um $3^0\,30'$ weiter südlich als nach unserer Rechnung. Wie aus unserer Vergleichstafel ersichtlich ist, ergibt die Rechnung für diesen Ort eine um $1^0\,12'$ fehlerhafte Richtung der magnetischen Kraft. Beim südlichen magnetischen Pol ist eine beträchtlich größere Verschiebung zu erwarten. In Hobarttown, dem nächstgelegenen Beobachtungsort, gibt die Rechnung die Inklination ohne Rücksicht auf das Vorzeichen um $3^0\,38'$ zu klein an, soweit man sich auf die Beobachtung verlassen kann. Der wirkliche südliche magnetische Pol liegt daher wahrscheinlich beträchtlich weiter nördlich, als unsere Rechnung angibt, und wäre etwa in der Gegend von $66^0$ Breite und $146^0$ Länge zu suchen.

\Article{31}
Den beiden Punkten auf der Erdoberfläche, an denen die horizontale Kraft verschwindet und die man die magnetischen Pole nennt, mag man wegen ihres Zusammenhangs mit der Gestalt der Erscheinungen der horizontalen Kraft auf der gesamten Erdoberfläche eine gewisse Bedeutung beimessen. Man muss sich aber davor hüten, diese Bedeutung weiter auszudehnen. Insbesondere ist die Sehne, die diese beiden Punkte verbindet, ohne jede Bedeutung, und es wäre verfehlt, \textit{diese} Gerade als \textit{magnetische Achse} der Erde zu bezeichnen. Die einzige Art, dem Begriff der magnetischen Achse eines Körpers eine
\SourceLeaf{168}
allgemein gültige Bedeutung zu geben, ist die in Artikel 5 der \textit{Intensitas vis magneticae} festgelegte. Danach versteht man darunter eine Gerade, bezüglich deren das Moment des im Körper enthaltenen freien Magnetismus ein Maximum ist. Um die Lage der magnetischen Achse der Erde in diesem Sinn und zugleich das Moment des Erdmagnetismus bezüglich dieser Achse zu bestimmen, braucht man, wie oben in Artikel 17 bereits bemerkt, nur die Glieder erster Ordnung von $V$ zu kennen. Nach unseren Elementen in Artikel 26 ist
\[
P'=+925{,}782\cos u+89{,}024\sin u\cos\lambda-178{,}744\sin u\sin\lambda
\]
Somit sind $-925{,}782R^3$, $-89{,}024R^3$, $+178{,}744R^3$ die Momente des Erdmagnetismus bezüglich der Erdachse und der beiden Erdradien für die Längen $0$ und $90^0$. Bei der Erdachse ist die Richtung zum Nordpol gemeint. Das negative Vorzeichen des entsprechenden Moments zeigt an, dass die magnetische Achse mit ihr einen stumpfen Winkel bildet, das heißt, dass ihr magnetischer Nordpol nach Süden gekehrt ist. Daraus ergibt sich die Richtung der magnetischen Achse parallel zu dem Erddurchmesser, der von $77^0\,50'$ nördlicher Breite und $296^0\,29'$ Länge nach $77^0\,50'$ südlicher Breite und $116^0\,29'$ Länge verläuft. Das magnetische Moment bezüglich dieser Achse ist $=947{,}08R^3$. Dabei ist zu bedenken, dass unseren Elementen eine Intensitätseinheit zugrunde liegt, die ein Tausendstel der üblichen Einheit ist. Für die Umrechnung auf die in der \textit{Intensitas vis magneticae} festgelegte absolute Einheit ist zu beachten, dass dort die horizontale Intensität in Göttingen am 19. Juli 1834 als $=1{,}7748$ bestimmt wurde. Daraus folgt mit der Inklination $68^0\,1'$ die Gesamtintensität $=4{,}7414$, während sie in der oben verwendeten Einheit mit $=1357$ angesetzt wird. Der Umrechnungsfaktor ist also $=0{,}0034941$, und damit ist das magnetische Moment der Erde in der absoluten Einheit
\[
=3{,}3092R^3
\]
Da bei dieser absoluten Einheit für die erdmagnetische Kraft der Millimeter als Längeneinheit gilt, muss auch $R$ in Millimetern angesetzt werden. Da die Elliptizität der Erde hier ohnehin unberücksichtigt bleibt, genügt es, $R$ als Radius eines Kreises mit einem Umfang von $40000$ Millionen Millimetern zu betrachten. Das obige magnetische Moment wird demnach durch
\expandafter\def\csname HistoricalNoteText21\endcsname{Insofern wir nämlich nicht berechtigt sind, bei allen magnetisierten Teilen der Erde durchweg parallele magnetische Achsen vorauszusetzen. Je stärker die Achsen vom Parallelismus abweichen, desto stärker muss die durchschnittliche Magnetisierung der Teile sein, damit dasselbe magnetische Gesamtmoment entsteht.}
\SourceLeaf{169}
eine Zahl ausgedrückt, deren Logarithmus $=29{,}93136$ ist, oder durch $853800$ Quadrillionen. In derselben absoluten Einheit wurde das magnetische Moment eines einpfündigen Magnetstabs in den Versuchen von 1832 als $=100877000$ bestimmt (\textit{Intensitas} Art. 21). Das magnetische Moment der Erde ist also $8464$ Trillionen Mal so groß. Es wären daher $8464$ Trillionen solcher Magnetstäbe mit parallelen magnetischen Achsen erforderlich, um die magnetische Wirkung der Erde im Außenraum zu ersetzen. Bei gleichmäßiger Verteilung über das gesamte Volumen der Erde entspricht das beinahe acht Stäben (genauer $7{,}831$) pro Kubikmeter. So ausgedrückt behält das Ergebnis seine Bedeutung auch dann, wenn man die Erde nicht als wirklichen Magneten auffasst, sondern den Erdmagnetismus allein auf beständige galvanische Ströme in der Erde zurückführt. Betrachten wir die Erde aber als wirklichen Magneten, so müssen wir jedem ihrer Teile von einem Achtel Kubikmeter \textit{im Durchschnitt} wenigstens\HistoricalNote{21} eine ebenso starke Magnetisierung zuschreiben, wie sie jener Magnetstab besitzt. Dieses Ergebnis dürfte die Physiker überraschen.

%
\Article{32}
Wie die magnetischen Flüssigkeiten im Erdinneren tatsächlich verteilt sind, bleibt notwendigerweise unbestimmt. Nach einem allgemeinen Theorem, das bereits in Artikel 2 der \textit{Intensitas} erwähnt wird und bei einer anderen Gelegenheit ausführlich behandelt werden soll, lässt sich nämlich jede beliebige Verteilung der magnetischen Flüssigkeiten innerhalb eines dreidimensionalen Raumes stets durch eine Verteilung auf seiner Oberfläche ersetzen, sodass die Wirkung in jedem Punkt des Außenraums genau dieselbe bleibt. Daraus folgt leicht, dass \textit{ein und dieselbe} Wirkung im gesamten Außenraum aus unendlich vielen \textit{verschiedenen} Verteilungen der magnetischen Flüssigkeiten im Inneren hervorgehen kann.

Wir können dagegen die fiktive Verteilung auf der Erdoberfläche angeben, die der tatsächlichen Verteilung im Inneren hinsichtlich der daraus nach außen entstehenden Kräfte vollkommen gleichwertig ist. Wegen der \SourceLeaf{170}Kugelform der Erde können wir dies sogar auf sehr einfache Weise tun. Die Dichte des magnetischen Fluids in jedem Punkt der Erdoberfläche. das heißt die Menge des Fluids pro Flächeneinheit, wird nämlich durch die Formel
\[
\frac1{4\pi}(\frac VR-2Z)
\]
ausgedrückt oder durch
\[
-\frac1{4\pi}(3P'+5P''+7P'''+9P''''+\text{u. s. w.})
\]
Der Wert dieser Formel wird demnächst durch eine grafische Darstellung veranschaulicht. Hier sei nur bemerkt, dass er auf der nördlichen Hälfte der Erde negativ und auf der südlichen positiv ist, wobei die Trennlinie den Äquator zweimal schneidet (bei $6^0$ und $186^0$ Länge) und sich auf beiden Seiten bis zu etwa $15^0$ nördlicher beziehungsweise südlicher Breite von ihm entfernt. Ferner gibt es auf der nördlichen Hälfte \textit{zwei} Minima und auf der südlichen nur ein Maximum. Nach einer überschlägigen Rechnung ergeben sich für diese Minima und das Maximum
\begin{center}
\begin{tabular}{rlrlrl}
$-209{,}1$&in&$55^0$&N. Breite&$263^0$&Länge\\
$-200{,}0$&in&$71^0$&N. Breite&$116^0$&Länge\\
$+277{,}7$&in&$70^0$&S. Breite&$154^0$&Länge
\end{tabular}
\end{center}
Den Werten selbst liegt die Einheit unserer Elemente zugrunde. Sollen sie in absolutem Maß ausgedrückt werden, müssen sie daher noch mit $0{,}0034941$ multipliziert werden.

\Article{33}
Unsere Elemente sollen, wie oben bereits gesagt wurde, nur als erste Näherung gelten. Als solche stimmen sie nach Artikel 29 hinreichend gut mit den Beobachtungen überein. Es besteht kein Zweifel, dass eine auf diesen Beobachtungen beruhende Verbesserungsrechnung eine viel größere Übereinstimmung erzielen würde. Die einzige Schwierigkeit einer solchen Rechnung wäre ihr Umfang. Dieser bliebe immer noch abschreckend groß, selbst wenn man zur Abkürzung ähnliche Verfahren anwenden wollte, wie sie die Astronomen zur Verbesserung der Bahnelemente von Planeten und Kometen verwenden. Diese Schwierigkeit ließe sich zwar leicht
\SourceLeaf{171}
überwinden, wenn die Arbeit auf mehrere Personen verteilt werden könnte, die die Rechnungen ausführen. Dennoch dürfte es kaum ratsam sein, eine solche Verbesserung schon jetzt vorzunehmen, solange die Daten von so vielen Orten, die man unbedingt einbeziehen müsste, noch so unzuverlässig sind. Am besten wird man vorerst die Elemente weiter mit Beobachtungen vergleichen. So lässt sich ein Weg finden, den allgemeinen Karten eine viel größere Zuverlässigkeit zu geben, als es mit dem bisher ausschließlich empirischen Verfahren möglich war. Es sei uns aber gestattet, einige Blicke auf die künftigen Fortschritte der Theorie zu werfen, deren vollständige Verwirklichung freilich noch in weiter Ferne liegen mag.

\Article{34}
Um die Elemente zufriedenstellend zu verfeinern und zu vervollständigen, müssen die Beobachtungsdaten viel höhere Anforderungen erfüllen als bisher. Sie sollten an allen herangezogenen Punkten eine Genauigkeit aufweisen, die bislang nur an ganz wenigen erreicht wurde. Sie sollten von den unregelmäßigen Bewegungen bereinigt sein und für ein und denselben Zeitpunkt gelten. Es wird noch lange dauern, bis solche Anforderungen erfüllt werden können. Am dringendsten sind zunächst \textit{vollständige} (das heißt alle drei Elemente umfassende) Beobachtungen an dem einen oder anderen Punkt in jenen großen Gebieten, in denen derartige Beobachtungen bislang ganz fehlen. Tatsächlich ist jeder neu hinzukommende Punkt für die allgemeine Theorie umso wichtiger, je weiter er von den anderen Punkten entfernt liegt, über die wir bereits verfügen.

Nach einer hinreichenden Zwischenzeit wird man die Elemente für einen zweiten Zeitpunkt erneut bestimmen und so ihre säkularen Änderungen erhalten. Dazu wird es aber offensichtlich unerlässlich sein, das bisherige Maß für die Intensitäten ganz aufzugeben und durch ein absolutes Maß zu ersetzen.

Im Laufe der kommenden Jahrhunderte werden auch diese Änderungen nicht mehr gleichförmig erscheinen, und die Erforschung des Verlaufs der Elemente wird den Naturforschern unerschöpflichen Stoff für Untersuchungen bieten.

\SourceLeaf{172}
\Article{35}
Die Zukunft wird aber auch Aufschluss über interessante Punkte der Theorie geben.

In unserer Theorie wird angenommen, dass jeder messbare magnetisierte Teil des Erdkörpers genau so viel positives wie negatives Fluid enthält. Hätten die magnetischen Flüssigkeiten keinerlei Wirklichkeit und wären sie nur ein fiktiver Ersatz für galvanische Ströme in den kleinsten Teilen der Erde, so ergäbe sich diese Gleichheit schon daraus, dass diese Ersetzung zulässig ist. Schreibt man den magnetischen Flüssigkeiten hingegen eine wirkliche Existenz zu, könnte man, ohne sich zu widersprechen, die vollkommene Gleichheit der Mengen beider Flüssigkeiten bezweifeln. Bei einzelnen magnetischen Körpern (natürlichen oder künstlichen Magneten) ließe sich durch sehr genaue Versuche leicht entscheiden, ob sie einen merklichen Überschuss der einen oder der anderen Flüssigkeit enthalten. Im ersten Fall müsste ein mit einem solchen Körper belasteter Lotfaden von der Senkrechten abweichen (und zwar in Richtung des magnetischen Meridians). Würden solche Versuche mit vielen künstlichen Magneten an einem hinreichend weit von Eisen entfernten Ort niemals die geringste Abweichung zeigen (was wohl zu erwarten ist), so wäre diese Gleichheit zwar auch für die ganze Erde mit größter Wahrscheinlichkeit anzunehmen, doch bliebe die Möglichkeit einer gewissen Ungleichheit bestehen.

Eine solche Ungleichheit würde in unserer Theorie nur den Unterschied bewirken, dass $P^0$ (Artikel 17) nicht mehr $=0$ sein würde Die Folge wäre, dass im gesamten unendlichen Außenraum dem Ausdruck für $Z$ noch das Glied $\frac{RRP^0}{rr}$ und damit auf der Erdoberfläche das (konstante) Glied $P^0$ hinzugefügt werden müsste, während $X$ und $Y$ davon völlig unberührt blieben. Wenn künftig sehr viel mehr genaue Beobachtungen vorliegen als heute, wird sich tatsächlich ermitteln lassen, ob ihre genaue Darstellung einen von null verschiedenen Wert für $P^0$ erfordert oder nicht. Beim gegenwärtigen Stand der Daten könnte ein solches Unternehmen aber noch gar kein Ergebnis liefern.
%
\SourceLeaf{173}
\Article{36}
Ein weiterer Punkt unserer Theorie, an dem Zweifel bestehen können, ist die Annahme, dass die Ursachen der erdmagnetischen Kraft ausschließlich im Inneren der Erde liegen.

Sollten die unmittelbaren Ursachen ganz oder teilweise außerhalb der Erde zu suchen sein, so können wir. sofern wir haltlose Spekulationen ausschließen und uns nur an wissenschaftlich Bekanntes halten wollen, nur an galvanische Ströme denken. Die Luft der Atmosphäre leitet solche Ströme ebenso wenig wie der leere Raum. Unser Wissen lässt uns also im Stich, wenn wir in den oberen Regionen nach einem Träger für galvanische Ströme suchen. Doch die rätselhaften Erscheinungen des Nordlichts, bei denen allem Anschein nach Elektrizität in Bewegung eine Hauptrolle spielt, verbieten es uns, die Möglichkeit solcher Ströme allein wegen dieses Nichtwissens rundweg zu leugnen. Jedenfalls bleibt es interessant zu untersuchen, welche magnetische Wirkung diese Ströme auf der Erdoberfläche hervorbringen würden.

\Article{37}
Nehmen wir also an, dass in einem Raum $S$, der die Erde wie ein Gewölbe oder eine Schale umschließt, beständige galvanische Ströme fließen. Den gesamten von $S$ eingeschlossenen Raum bezeichnen wir mit $S'$ und den gesamten Außenraum, der $S$ und $S'$ umschließt, mit $S''$. Wie diese galvanischen Ströme auch angeordnet sein mögen, sie lassen sich stets durch eine fiktive Verteilung magnetischer Flüssigkeiten innerhalb des Raumes $S$ selbst ersetzen, die im gesamten übrigen Raum $S'$ und $S''$ genau dieselbe magnetische Wirkung ausübt wie die Ströme. Dieser wichtige, bereits in Artikel 3 erwähnte Satz beruht erstens darauf, dass sich die Ströme in unendlich viele elementare Ströme zerlegen lassen (das heißt in solche, die als linear betrachtet werden dürfen). Zweitens beruht er auf dem bekannten, meines Wissens zuerst von \textsc{Ampère} bewiesenen Theorem, nach dem jeder lineare Strom, der eine beliebige Fläche begrenzt, durch eine Verteilung der magnetischen Flüssigkeiten auf beiden Seiten dieser Fläche in unmessbar kleinen Abständen von ihr mit der genannten Wirkung ersetzt werden kann. Drittens beruht er auf der offensichtlichen Möglichkeit, zu jeder innerhalb von $S$ liegenden geschlossenen Linie eine von ihr begrenzte Fläche anzugeben, die ebenfalls ganz innerhalb von $S$ liegt.

\SourceLeaf{174}
Bezeichnet man nun mit $-v$ die Summe aller Quotienten, die man erhält, wenn man sämtliche Elemente dieses fiktiven magnetischen Fluids jeweils durch ihren Abstand von einem unbestimmten Punkt $O$ in $S'$ oder $S''$ dividiert und dabei die Elemente des südlichen Fluids selbstverständlich als negativ ansetzt, so drücken die partiellen Ableitungen von $v$ (genau wie die von $V$ in unserer obigen Theorie) die Komponenten der magnetischen Kraft aus, die die galvanischen Ströme in $O$ hervorbringen.

\Article{38}
Die ausführliche Entwicklung der Theorie, aus der der im vorigen Artikel verwendete Satz stammt, muss einer anderen Gelegenheit vorbehalten bleiben. Ein wichtiger Punkt dieser Theorie verdient aber noch, hier erwähnt zu werden. Konstruiert man zwei \textit{verschiedene} Flächen $F$, $F'$, die beide von demselben linearen Strom $G$ begrenzt werden, und betrachtet man der Kürze halber nur den einfachsten Fall, in dem die Flächen außer ihrer gemeinsamen Randlinie keinen weiteren Punkt gemein haben, so schließen sie einen dreidimensionalen Raum ein. Liegt $O$ außerhalb dieses Raumes, so erhält man für denjenigen Anteil von $v$, der sich auf $G$ bezieht, \textit{ein und denselben} Wert, ob man die magnetischen Fluide auf $F$ oder auf $F'$ verteilt. Er ist gleich dem Produkt aus der Stärke des galvanischen Stroms $G$ (gemessen in einer geeigneten Einheit) und dem Raumwinkel, dessen Scheitel in $O$ liegt und der von den Geraden von $O$ zu den Punkten von $G$ eingeschlossen wird. Das ist dasselbe wie das Produkt aus der Stromstärke und dem Teil der Kugelfläche mit Radius 1 um $O$, der die gemeinsame Projektion von $F$ und $F'$ ist. Liegt dagegen $O$ innerhalb des von $F$ und $F'$ eingeschlossenen Raumes, so sind die beiden Werte des betreffenden Anteils von $v$ verschieden, je nachdem, ob man die magnetischen Flüssigkeiten auf $F$ oder auf $F'$ verteilt. Ihnen entsprechen nämlich verschiedene Teile der genannten Kugelfläche, die sich zur ganzen Kugelfläche ergänzen. Da die Richtung des galvanischen Stroms gegenüber $F$ und $F'$ entgegengesetzt ist, muss man aber in beiden Fällen der Stromstärke bei der Multiplikation mit den Teilen der Kugelfläche entgegengesetzte Vorzeichen geben. Daraus folgt, dass die algebraische Differenz zwischen den beiden Werten
\SourceLeaf{175}
des betreffenden Anteils von $v$ gleich der Stromstärke multipliziert mit der gesamten Kugelfläche, also mit $4\pi$, ist.

Daraus folgt leicht, dass, wenn $O$ in $S''$ liegt, der Wert von $v$ von der Wahl der Verbindungsflächen ganz unabhängig bleibt. Liegt $O$ dagegen in $S'$, so hängt zwar der absolute Wert von $v$ von dieser Wahl ab, die Differentiale von $v$ bleiben aber davon unabhängig.

Das hier angesprochene, höchst fruchtbare Theorem bedarf in seiner Allgemeinheit noch weiterer Erläuterungen. Ihm zufolge hat für die magnetische Wirkung eines linearen galvanischen Stroms das Produkt aus seiner Stärke und dem Teil der Kugelfläche, den die Projektion der Stromlinie von $O$ aus begrenzt, dieselbe Bedeutung, die für Anziehungs- oder Abstoßungskräfte die durch den Abstand von $O$ dividierten Massenteile haben. Diese Erläuterungen müssen einer ausführlichen Behandlung des Gegenstandes vorbehalten bleiben.
%
\Article{39}
Der Wert von $v$, der im Allgemeinen eine Funktion von $r$, $u$ und $\lambda$ ist, geht auf der Erdoberfläche in eine Funktion allein von $u$ und $\lambda$ über, und
\[
-\frac{\mathrm dv}{R\mathrm du},\qquad -\frac{\mathrm dv}{R\sin u\,\mathrm d\lambda}
\]
sind die horizontalen Komponenten der dort durch die galvanischen Ströme hervorgerufenen magnetischen Kraft, die nach Norden beziehungsweise nach Westen gerichtet sind. Offenbar gelten also die bemerkenswerten, oben in Artikel 15 und 16 angeführten Sätze auch hier. Bei der dritten Komponente, der vertikalen magnetischen Kraft, verhält es sich jedoch etwas anders, wenn die Ursachen oberhalb der Erde liegen, als wenn sie sich in ihrem Inneren befinden. Um die aus den oberhalb liegenden Ursachen entstehende vertikale Kraft zu bestimmen, muss man $v$ zunächst als Funktion aller drei Variablen $r$, $u$ und $\lambda$ betrachten, nach $r$ differenzieren und dann $r=R$ einsetzen. Für den inneren Raum $S'$, zu dem die Erdoberfläche gehört, lässt sich $v$ aber nur in eine Reihe nach steigenden Potenzen von $r$ entwickeln. Setzen wir
\[
\frac vR=p^0+\frac rR\cdot p'+\frac{rr}{RR}\cdot p''+\frac{r^3}{R^3}\cdot p'''+\text{u. s. w.}
\]
so ist $p^0$ eine Konstante, nämlich der Wert von $\frac vR$ im Mittelpunkt der
\SourceLeaf{176}
Erde. Dagegen sind $p'$, $p''$, $p'''$ usw. Funktionen von $u$ und $\lambda$, die dieselben partiellen Differentialgleichungen erfüllen wie oben $P'$, $P''$, $P'''$ usw. Daraus folgt ähnlich wie oben in Artikel 20, dass es genügt, den Wert von $v$ in jedem Punkt der Erdoberfläche zu kennen, um daraus den allgemeinen, im ganzen Raum $S'$ gültigen Ausdruck abzuleiten. Den Wert bis auf einen konstanten Anteil oder, was dasselbe ist, die Koeffizienten $p'$, $p''$, $p'''$ usw. kann man bereits aus den horizontalen Kräften auf der Erdoberfläche bestimmen. Der Wert der vertikalen Kraft auf derselben Oberfläche ist aber nicht
\[
=2p'+3p''+4p'''+\text{u. s. w.}
\]
(wie er es wäre, wenn die Kräfte aus dem Erdinneren wirkten). Er ist vielmehr
\[
=-p'-2p''-3p'''-\text{u. s. w.}
\]

Da nun unsere numerischen Elemente (Artikel 26), die unter der Voraussetzung der ersten Formel bestimmt wurden, die Gesamtheit der Erscheinungen bereits sehr zufriedenstellend darstellen, während diese mit der zweiten Formel völlig unvereinbar wären, ist die Unhaltbarkeit der Hypothese, die die Ursachen des Erdmagnetismus in den Raum außerhalb der Erde verlegt, als erwiesen anzusehen.

\Article{40}
Damit darf jedoch die Möglichkeit, dass ein \textit{Teil} der erdmagnetischen Kraft, wenn auch nur ein vergleichsweise sehr geringer, von oben her erzeugt wird, noch nicht als eindeutig widerlegt gelten. Eine viel vollständigere und viel genauere Kenntnis der Erscheinungen wird künftig über diesen wichtigen Punkt der Theorie Aufschluss geben. Geht man von gemischten Ursachen aus und versteht die Zeichen $V$, $P^0$, $P'$, $P''$ usw., $v$, $p^0$, $p'$, $p''$ in derselben Bedeutung wie oben, sodass sich die ersteren auf die aus dem Inneren und die letzteren auf die aus dem Außenraum wirkenden Ursachen beziehen, und setzt man ferner
\[
V+v=W,\quad P^0+p^0=\Pi^0,\quad P'+p'=\Pi',\quad P''+p''=\Pi''\quad\text{u. s. w.}
\]
\SourceLeaf{177}
so gilt auf der Erdoberfläche
\[
\frac WR=\Pi^0+\Pi'+\Pi''\quad\text{u. s. w.}
\]
wobei $\Pi^{\mathrm n}$ dieselbe partielle Differentialgleichung erfüllt wie $P^{\mathrm n}$ (Artikel 18). Die beiden Komponenten der dort wirkenden horizontalen magnetischen Kraft werden durch
\[
-\frac{\mathrm dW}{R\mathrm du},\qquad-\frac{\mathrm dW}{R\sin u\,\mathrm d\lambda}
\]
ausgedrückt. Die in Artikel 15 und 16 angeführten Sätze bleiben also auch hier gültig. Aus der bloßen Kenntnis der horizontalen Kräfte kann man die Größen $\Pi'$, $\Pi''$, $\Pi'''$ usw. bestimmen, daraus allein aber gar nichts über das Vorliegen gemischter Ursachen schließen. Betrachtet man jedoch die vertikale Kraft für sich und bringt sie in die Form
\[
Q^0+Q'+Q''+Q'''+\text{u. s. w.}
\]
sodass $Q^{\mathrm n}$ die zuvor erwähnte partielle Differentialgleichung erfüllt. so gilt
\[
\begin{gathered}
Q^0=P^0,\quad Q'=2P'-p',\quad Q''=3P''-2p'',\quad Q'''=4P'''-3p'''
\end{gathered}
\]
usw., und folglich
\[
\begin{aligned}
3P'&=\Pi'+Q',&3p'&=2\Pi'-Q'\\
5P''&=2\Pi''+Q'',&5p''&=3\Pi''-Q''\\
7P'''&=3\Pi'''+Q''',&7p'''&=4\Pi'''-Q'''\quad\text{u. s. w.}
\end{aligned}
\]

Verbindet man also die horizontalen Kräfte mit der vertikalen Kraft, so kann man $W$ in seine Bestandteile $V$ und $v$ zerlegen und dadurch erkennen, ob dem letzteren ein merklicher Wert zugeschrieben werden muss. Nur den konstanten Anteil von $v$, nämlich $p^0$, lassen die Beobachtungen völlig unbestimmt. Der Grund dafür ergibt sich aus Artikel 38.

Auch aus diesem interessanten Blickwinkel erscheint es daher wichtig, die horizontale magnetische Kraft für sich zu betrachten. Darin sehen wir einen weiteren Grund, die oben in Artikel 21 empfohlenen Gesichtspunkte zu berücksichtigen.

\SourceLeaf{178}
\Article{41}
Für die im vorigen Artikel angedeutete Untersuchung wird es wahrscheinlich noch lange an ausreichenden Daten fehlen. Es ist aber bemerkenswert, dass sich die Schwankungen der magnetischen Kraft. wie sie sich gleichzeitig an den verschiedenen Punkten der Erdoberfläche zeigen, ganz ähnlich behandeln lassen. Dafür lassen sich vielleicht schon sehr viel früher die unbedingt nötigen Daten zusammentragen. Dies gilt sowohl für die regelmäßigen, mit der Tages- und Jahreszeit wechselnden Änderungen als auch für die unregelmäßigen. Einige allgemeine Hinweise zu diesen künftigen Untersuchungen dürfen hier wohl noch Platz finden.

Nachdem man die beobachteten gleichzeitigen Änderungen für jeden Ort als Änderungen der Komponenten der magnetischen Kraft, $\Delta X$, $\Delta Y$, $\Delta Z$, ausgedrückt hat, muss man zuerst untersuchen, ob sich die Änderungen der beiden horizontalen Komponenten gemäß unserer Theorie verhalten. Ihr zufolge müssen $-\Delta X$ und $-\sin u.\Delta Y$ die Werte der partiellen Ableitungen einer Funktion von $u$ und $\lambda$ nach diesen Variablen sein. Ist das der Fall, so wird man schließen, dass die Ursachen entweder wirkliche galvanische Ströme sind oder doch wenigstens so wirken wie diese oder wie getrennte magnetische Flüssigkeiten. Im entgegengesetzten Fall wäre erwiesen, dass die Ursachen keine galvanischen Ströme sein können. Man sieht, dass schon die Kenntnis solcher Änderungen der horizontalen Kraft allein höchst wichtige Aufschlüsse geben kann, sofern die Beobachtungen hinreichend genau, zahlreich und räumlich verteilt sind. Kennt man darüber hinaus die gleichzeitigen Änderungen der vertikalen Kraft, so wird die Methode des vorigen Artikels \textit{unter der Voraussetzung des ersten Falls} Auskunft darüber geben, ob die Ursachen oberhalb oder unterhalb der Erdoberfläche liegen. Da sich diese Ursachen wahrscheinlich in einer im Vergleich zum ganzen Erdkörper recht dünnen Schicht befinden, wird sich dann sogar ihre räumliche Verteilung wenigstens näherungsweise bestimmen lassen.

Was dagegen den oben als möglich erwähnten zweiten Fall betrifft, so glaube ich ihn für die regelmäßigen, von der Tages- und Jahreszeit abhängigen Änderungen der erdmagnetischen Kraft für wenig wahrscheinlich halten zu dürfen. Bei den unregelmäßigen, in kurzen Zeitabständen wechselnden Änderungen würde ich zurzeit aber kaum wagen, in \SourceLeaf{179}dieser Hinsicht eine Vermutung zu äußern. Sollten sie ihren Ursprung in großen Bewegungen der Elektrizität oberhalb der Atmosphäre haben, so ließen sich diese schwerlich zu den galvanischen Strömen zählen. Denn obwohl alles dafür spricht, galvanischen Strom als Elektrizität in Bewegung anzusehen, ist eine Bewegung der Elektrizität nur dann ein galvanischer Strom, wenn sie einen in sich zurückkehrenden Kreislauf bildet. Da sich nur unter dieser Bedingung, wie mehrfach erwähnt, getrennte magnetische Flüssigkeiten an die Stelle des galvanischen Stroms setzen lassen, würden unsere Beziehungen zwischen den Komponenten unter der genannten Hypothese nicht mehr gelten. Das heißt, der zweite Fall würde tatsächlich eintreten. Diese wichtige Tatsache mit Gewissheit festzustellen, wäre schon an sich von großem Interesse. Doch selbst dann könnte es mit hinreichend weit verteilten und zuverlässigen Beobachtungen in unserer Reichweite liegen, herauszufinden, wo solche Bewegungen auftreten und wie sie sich verhalten.
%
\begin{center}\large\bfseries NACHTRAG.\end{center}
Nach dem Druck wurde in der Vergleichstabelle an zwei Orten ein kleiner Fehler bemerkt. In Callao geht er auf eine falsche Längenangabe in der angeführten Schrift zurück, auf St. Helena auf einen Rechenfehler. Ich nutze diese Gelegenheit, um hier zusammen mit den Ergebnissen einer verbesserten Rechnung auch die Theorie mit den Beobachtungen an acht weiteren Orten zu vergleichen, von denen ich inzwischen erfahren habe. [Die Berichtigungen sind im Wiederabdruck berücksichtigt. Zur besseren Übersicht wurde der Vergleich der Beobachtungen an diesen acht Orten mit denen an den ursprünglich 91 Orten bereits oben zusammengestellt.]
\SourceLeaf{180}
Die Beobachtungen in Stockholm stammen von \textsc{Rudberg}, Intensität und Inklination aus dem Jahr 1832, die Deklination aus dem Jahr 1833 (\textsc{Poggendorff}s Annalen, Band 37). Die Beobachtungen in Brüssel stammen aus dem Jahr 1832. Die Deklination und Inklination wurden von \textsc{Quetelet} bestimmt (Bulletins de l’Académie de Bruxelles, Band VI), die Intensität von \textsc{Rudberg} (die oben [S. 154] angeführte Schrift von \textsc{Sabine}). Der freundlichen Mitteilung \textsc{Sabine}s verdanke ich die Bestimmungen für die übrigen neuen Orte sowie die Bestimmung der Intensität und eine neuere Beobachtung der Inklination in Callao. Die Beobachtungen in Lerwick und Valentia wurden 1838 von Kapitän \textsc{James Ross} angestellt, die in Port Etches, Panama und Oahu 1837 von Kapitän \textsc{Belcher}. die in Callao 1838 von demselben. In Montreal wurden schließlich die Inklination und Intensität 1838 von Major \textsc{Estcourt} beobachtet. Die Deklination stammt dagegen aus dem Jahr 1834, und der Beobachter wird nicht genannt.

Zur Bildtafel, die die in Artikel 12 entwickelten Untersuchungen veranschaulicht, ist hier noch zu bemerken, dass der geschickte Lithograf Herr \textsc{Rittmüller} versucht hat, zugleich die unterschiedliche Intensität darzustellen. Er tat dies auf zwei Arten, durch die unterschiedliche Stärke der Linien und die ungleiche Schattierung der Zwischenräume.

Weil sich der Abschluss des Drucks dieses Bandes verzögert hat, konnten ihm außer der Karte für die Werte von $V$ [siehe Artikel 30] noch zwei weitere Karten beigefügt werden. Die erste, die die nach den Elementen oder aus den Tabellen \textit{berechneten} Werte der Deklination darstellt, verdanken die Leser meinem verehrten Freund und Mitherausgeber der \textit{Resultate}. Um die verwickelte Anordnung des Systems der Linien gleicher Deklination deutlich überblicken zu können, wurden die Punkte, an denen die Deklination einen Maximalwert hat, ebenso wie die Punkte, an denen sich zwei Linien gleicher Deklination kreuzen (oder eine sich selbst kreuzt), mit besonderer Sorgfalt berechnet. Punkte der ersten Art gibt es zwei, Punkte der zweiten Art vier. Diesen Punkten ist gemeinsam, dass an ihnen das erste Differential der Deklination in jeder Richtung verschwindet. Es ist übrigens überflüssig zu bemerken, dass in Gegenden, in denen sich die Deklination in alle Richtungen langsam ändert, wie im südlichen und südöstlichen Asien, schon geringe Änderungen der Deklinationswerte sehr große Änderungen in der Anordnung der Linien bewirken können.
%
\clearpage
\SourceLeaf{181}
\begin{center}
\textit{Fig 1}\par\medskip
\resizebox{!}{.39\textheight}{

}
\end{center}
%
\clearpage
\SourceLeaf{182}\SourceLeaf{183}
Ähnliches gilt für die Karte der Gesamtintensität, die Herr Dr. \textsc{Goldschmidt} nach den Tabellen erstellt hat. Dabei haben sich zwei Maximalpunkte und ein Kreuzungspunkt in der nördlichen Hemisphäre, ein Maximalpunkt in der südlichen Hemisphäre sowie zwei Minimalpunkte und zwei Kreuzungspunkte in der mittleren Zone ergeben.

An ähnlichen, auf der Theorie beruhenden Karten für die Inklination, die horizontale Intensität, die drei Komponenten der erdmagnetischen Kraft und die Verteilung der magnetischen Flüssigkeiten auf der Erdoberfläche. die stellvertretend für die tatsächliche Verteilung im Inneren gelten kann [siehe Artikel 32], wird bereits gearbeitet. Wir hoffen, sie dem nächsten Band der \textit{Resultate} beifügen zu können.

[Alle hier genannten Karten sowie Tabellen mit den von $5$ zu $5^0$ Breite und von $10$ zu $10^0$ Länge berechneten Werten sowohl der in Artikel 27 mit $\dfrac VR$, $X$, $Y$, $Z$ bezeichneten Größen als auch der Deklination, der Inklination, der Gesamtintensität und der horizontalen Intensität wurden unter dem Titel ‘\textit{Atlas des Erdmagnetismus nach den Elementen der Theorie entworfen}’ als Ergänzung zu den Resultaten aus den Beobachtungen des magnetischen Vereins unter Mitwirkung von \textsc{C. W. B. Goldschmidt} von \textsc{Carl Friedrich Gauss} und \textsc{Wilhelm Weber} in Leipzig 1840 herausgegeben. Da von diesem Atlas zurzeit noch genügend Exemplare vorhanden sind, ist dem vorliegenden Wiederabdruck der allgemeinen Theorie des Erdmagnetismus nur die Karte für die Werte von $\dfrac VR$ beigefügt.]

[Zusätzlich zu den in der Abhandlung angegebenen Vergleichen der Formeln mit den Beobachtungen an 99 Orten enthalten die \textit{Resultate} und der genannte \textit{Atlas} die hier zusammengestellten Vergleiche für 44 weitere Orte.

Die Angaben für die Insel Zafarine, für Toulon und für den Ort auf $70^0\;53'$ nördlicher Breite und $170^0$ Länge finden sich im Atlas.

Die übrigen Vergleiche wurden von \textsc{B. Goldschmidt} berechnet. Er hat zu den Beobachtungen die unten folgenden Nachweise in den \textit{Resultaten} für 1840 und 1841 angegeben.]
\clearpage
\SourceLeaf{184}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
\begin{tabular}{rl|r|r||r|r|r}
\hline
&&Breite&Länge&\multicolumn{3}{c}{Deklination}\\
&&&&Berechn.&Beobacht.&Differenz\\\hline
$1$&Auf dem Eise&$+70^0\;53'$&$170^0\;0'$&$-16^0\;47'$&$-18^0\;49'$&$+2^0\;2'$\\
$2$&Turuchansk&$65\;55$&$87\;33$&$-9\;19$&$-15\;0$&$+5\;41$\\
$3$&Drontheim&$63\;26$&$10\;24$&$+20\;17$&$+20\;0$&$+0\;17$\\
$4$&Viluisk&$62\;49$&$119\;27$&$+0\;37$&$+1\;52$&$-1\;15$\\
$5$&Bogoslowskoie&$59\;45$&$60\;7$&$-5\;38$&$-9\;9$&$+3\;31$\\
$6$&Fredriksvarn&$59\;0$&$10\;4$&$+20\;18$&&\\
$7$&Jeniseisk&$58\;27$&$92\;11$&$-6\;33$&$-6\;57$&$+0\;24$\\
$8$&Kodiack&$57\;20$&$207\;9$&$-24\;38$&$-26\;43$&$+2\;5$\\
$9$&Copenhagen&$55\;41$&$12\;34$&$+18\;37$&$+17\;40$&$+0\;57$\\
$10$&Altona&$53\;33$&$9\;56$&$+20\;28$&$+18\;43$&$+1\;45$\\[2pt]
$11$&Semipalatinsk&$50\;24$&$80\;21$&$-6\;50$&$-6\;43$&$-0\;7$\\
$12$&Kremsmünster&$48\;3$&$14\;8$&$+18\;26$&$+15\;46$&$+2\;40$\\
$13$&Baker’s Bay&$46\;17$&$235\;58$&$-20\;46$&$-19\;11$&$-1\;35$\\
$14$&Fort Vancouver&$45\;37$&$237\;24$&$-20\;8$&$-19\;22$&$-0\;46$\\
$15$&Toulon&$43\;6$&$5\;55$&$+22\;26$&$+19\;6$&$+3\;20$\\
$16$&Barcelona&$41\;25$&$2\;15$&$+23\;45$&&\\
$17$&Lissabon&$38\;43$&$350\;58$&$+26\;1$&&\\
$18$&Angra (Terceira)&$38\;39$&$332\;47$&$+25\;17$&$+24\;2$&$+1\;15$\\
$19$&Port Bodega&$38\;18$&$236\;58$&$-16\;41$&$-15\;20$&$-1\;21$\\
$20$&Messina&$38\;11$&$15\;34$&$+19\;16$&&\\[2pt]
$21$&Palermo&$38\;7$&$13\;21$&$+19\;29$&$+16\;3$&$+3\;26$\\
$22$&Algier&$36\;47$&$3\;4$&$+23\;18$&$+19\;25$&$+3\;53$\\
$23$&Monterey&$36\;36$&$238\;7$&$-15\;47$&$-14\;13$&$-1\;34$\\
$24$&Gibraltar&$36\;7$&$354\;41$&$+24\;54$&$+21\;40$&$+3\;14$\\
$25$&Zafarine (Ins.)&$35\;11$&$357\;34$&$+24\;35$&$+21\;7$&$+3.\;28$\\
$26$&Sta Barbara&$34\;24$&$240\;19$&$-14\;40$&$-13\;28$&$-1\;12$\\
$27$&San Pedro&$33\;43$&$241\;45$&$-14\;13$&$-13\;8$&$-1\;5$\\
$28$&San Diego&$32\;41$&$242\;47$&$-13\;42$&$-12\;21$&$-1\;21$\\
$29$&San Quentin&$30\;22$&$244\;2$&$-12\;53$&$-12\;6$&$-0\;47$\\
$30$&San Bartolomeo&$27\;40$&$245\;7$&$-12\;1$&$-10\;46$&$-1\;15$\\[2pt]
$31$&Magdalena Bay&$24\;38$&$247\;53$&$-11\;5$&$-9\;15$&$-1\;50$\\
$32$&Mazatlan&$23\;11$&$253\;36$&$-10\;15$&$-9\;24$&$-0\;51$\\
$33$&San Lucas Bay&$22\;52$&$250\;7$&$-10\;31$&$-8\;37$&$-1\;54$\\
$34$&San Blas&$21\;32$&$254\;44$&$-9\;55$&$-9\;0$&$-0\;55$\\
$35$&Socorro Insel&$18\;43$&$249\;6$&$-9\;55$&&\\
$36$&Clarion Insel&$18\;21$&$245\;19$&$-10\;0$&&\\
$37$&Acapulco&$16\;50$&$260\;5$&$-9\;3$&$-8\;23$&$-0\;40$\\
$38$&Trevandrum&$8\;31$&$77\;0$&$-3\;14$&$-0\;44$&$-2\;30$\\
$39$&Cocos Insel&$+5\;53$&$272\;58$&$-8\;11$&$-8\;24$&$+0\;13$\\
$40$&Puna Insel&$-2\;47$&$280\;5$&$-8\;23$&$-8\;56$&$+0\;33$\\[2pt]
$41$&Martins Insel&$-8\;56$&$220\;20$&$-5\;27$&&\\
$42$&Bow Insel&$-18\;5$&$219\;7$&$-5\;21$&&\\
$43$&Rio Grande&$-32\;2$&$307\;40$&$-7\;29$&&\\
$44$&&$-67\;4$&$147\;30$&$+6\;20$&$-12\;35$&$+18\;55$\\
$14$&Sitka&$+57\;3$&$224\;35$&$-28\;45$&$-29\;32$&$+0\;47$\\
$62$&San Francisco&$+37\;49$&$237\;35$&$-16\;22$&$-15\;20$&$-1\;2$\\
$62^{*}$&Oahu&$+21\;17$&$202\;0$&$-12\;19$&$-10\;40$&$-1\;39$\\
$72$&Otaheite&$-17\;29$&$210\;30$&$-5\;45$&$-6\;30$&$+0\;45$\\
\hline
\end{tabular}
\end{center}
\endgroup
\clearpage
\SourceLeaf{185}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
\begin{tabular}{r||r|r|r||r|r|r}
\hline
&\multicolumn{3}{c||}{Inklination}&\multicolumn{3}{c}{Intensität}\\
&Berechn.&Beobacht.&Differenz&Berechn.&Beobacht.&Differenz\\\hline
$1$&$+79^0\;27'$&$+81^0\;9'$&$-1^0\;42'$&$1.675$&&\\
$2$&$77\;20$&$77\;46$&$-0\;26$&$1.662$&$1.678$&$-0.016$\\
$3$&$74\;7$&$74\;12$&$-0\;5$&$1.483$&$1.415$&$+0.068$\\
$4$&$75\;44$&$76\;46$&$-1\;2$&$1.675$&$1.765$&$-0.090$\\
$5$&$70\;45$&$71\;36$&$-0\;51$&$1.556$&$1.524$&$+0.032$\\
$6$&$71\;37$&$72\;1$&$-0\;24$&$1.450$&$1.436$&$+0.014$\\
$7$&$72\;33$&$73\;24$&$-0\;51$&$1.647$&$1.674$&$-0.027$\\
$8$&$73\;22$&$72\;43$&$+0\;39$&$1.638$&$1.603$&$+0.035$\\
$9$&$68\;52$&$70\;0$&$-1\;8$&$1.419$&$1.372$&$+0.047$\\
$10$&$68\;9$&$69\;2$&$-0\;53$&$1.405$&$1.357$&$+0.048$\\[2pt]
$11$&$64\;44$&$65\;18$&$-0\;34$&$1.551$&$1.560$&$-0.009$\\
$12$&$63\;8$&$64\;34$&$-1\;26$&$1.348$&$1.339$&$+0.009$\\
$13$&$71\;12$&$69\;27$&$+1\;45$&$1.675$&$1.643$&$+0.032$\\
$14$&$70\;56$&$69\;22$&$+1\;34$&$1.676$&$1.657$&$+0.019$\\
$15$&$61\;15$&$62\;58$&$-1\;43$&$1.320$&&\\
$16$&$61\;12$&$62\;15$&$-1\;3$&$1.324$&$1.288$&$+0.036$\\
$17$&$63\;0$&$61\;58$&$+1\;2$&$1.352$&$1.299$&$+0.053$\\
$18$&$68\;34$&$66\;50$&$+1\;44$&$1.469$&$1.449$&$+0.020$\\
$19$&$64\;28$&$62\;53$&$+1\;35$&$1.588$&$1.563$&$+0.025$\\
$20$&$54\;12$&$56\;10$&$-1\;58$&$1.219$&$1.232$&$-0.013$\\[2pt]
$21$&$53\;54$&$57\;16$&$-3\;22$&$1.242$&$1.274$&$-0.032$\\
$22$&$56\;52$&$57\;43$&$-0\;51$&$1.267$&$1.272$&$-0.005$\\
$23$&$63\;10$&$61\;4$&$+2\;6$&$1.579$&$1.531$&$+0.048$\\
$24$&$59\;35$&$59\;40$&$-0\;5$&$1.307$&$1.297$&$+0.010$\\
$25$&$57\;32$&$58\;34$&$-1\;2$&$1.283$&&\\
$26$&$61\;23$&$58\;54$&$+2\;29$&$1.559$&$1.501$&$+0.058$\\
$27$&$60\;56$&$58\;21$&$+2\;35$&$1.556$&$1.480$&$+0.076$\\
$28$&$60\;7$&$57\;6$&$+3\;1$&$1.547$&$1.482$&$+0.065$\\
$29$&$57\;42$&$54\;30$&$+3\;12$&$1.514$&$1.461$&$+0.053$\\
$30$&$54\;43$&$51\;41$&$+3\;2$&$1.475$&$1.432$&$+0.043$\\[2pt]
$31$&$51\;24$&$46\;34$&$+4\;50$&$1.434$&$1.362$&$+0.072$\\
$32$&$50\;35$&$46\;38$&$+3\;57$&$1.429$&$1.370$&$+0.059$\\
$33$&$49\;26$&$45\;39$&$+3\;47$&$1.411$&$1.359$&$+0.052$\\
$34$&$48\;35$&$44\;33$&$+4\;2$&$1.405$&$1.362$&$+0.043$\\
$35$&$43\;11$&$40\;44$&$+2\;27$&$1.331$&$1.307$&$+0.024$\\
$36$&$41\;50$&$37\;3$&$+4\;47$&$1.310$&$1.222$&$+0.088$\\
$37$&$+42\;50$&$+37\;57$&$+4\;53$&$1.335$&$1.316$&$+0.019$\\
$38$&$-7\;15$&$-2\;50$&$-4\;25$&$1.014$&$1.012$&$+0.002$\\
$39$&$+27\;46$&$+22\;56$&$+4\;50$&$1.172$&$1.125$&$+0.047$\\
$40$&$+13\;23$&$+9\;8$&$+4\;15$&$1.062$&$1.024$&$+0.038$\\[2pt]
$41$&$-12\;44$&$-14\;6$&$+1\;22$&$1.026$&$1.024$&$+0.002$\\
$42$&$-28\;46$&$-30\;16$&$+1\;30$&$1.125$&$1.123$&$+0.002$\\
$43$&$-33\;14$&$-30\;4$&$-3\;10$&$0.997$&$0.967$&$+0.030$\\
$44$&$-85\;59$&$-87\;30$&$+1\;31$&$2.248$&&\\
$14$&$+76\;30$&$+75\;49$&$+0\;41$&$1.697$&$1.704$&$-0.007$\\
$62$&$+64\;14$&$+62\;6$&$+2\;8$&$1.592$&$1.540$&$+0.052$\\
$62^{*}$&$+37\;36$&$+41\;17$&$-3\;41$&$1.125$&$1.134$&$-0.009$\\
$72$&$-27\;26$&$-30\;18$&$+2\;52$&$1.113$&$1.133$&$-0.020$\\
\hline
\end{tabular}
\end{center}
\endgroup
\clearpage
\SourceLeaf{186}
\{Die Beobachtungen in Palermo wurden Ende 1835 von Dr. \textsc{Sartorius von Waltershausen} und Professor \textsc{Listing} angestellt.

Die Bestimmungen in Gibraltar sowie die der Inklination und Intensität in Algier wurden 1840 auf einer Expedition der norwegischen Korvette Ornen von den Kapitänen \textsc{Konow} und \textsc{Valeur} vorgenommen und uns von Herrn Professor \textsc{Hansteen} mitgeteilt. Die Deklination in Algier wurde 1832 bestimmt und der Description nautique des côtes de l’Algérie par \textsc{Bérard} (Paris 1839) entnommen.

Die Beobachtung auf $67^0\;4'$ südlicher Breite wurde 1840 vom amerikanischen Flottenkapitän \textsc{Wilkes} angestellt und in den Blättern für literarische Unterhaltung 1841, Nr. 6, mitgeteilt.

Die Beobachtungen in Kodiack, Baker’s Bay, Fort Vancouver, Bodega, Monterey, Sta Barbara, San Pedro, San Diego, San Quentin, San Bartolomeo, Magdalena Bay, Mazatlan, San Lucas Bay, San Blas, Acapulco, Cocos Insel und Puna Insel wurden von Kapitän \textsc{Belcher} in den Jahren 1837–1840 vorgenommen und von \textsc{Sabine} in einer der Königlichen Gesellschaft in London vorgelegten Abhandlung \textit{Contributions to terrestical Magnetism} veröffentlicht. Auf Socorro, Clarion, Martins und Bow Island wurden die Deklinationen ebenfalls bestimmt, aber in der Abhandlung von \textsc{Sabine} noch nicht mitgeteilt. Um die noch bestehende Unsicherheit über die Intensität auf Otaheite zu beseitigen, nahm \textsc{Belcher} seinen Rückweg über Otaheite und bestimmte die Elemente auf Point Venus durch zahlreiche Beobachtungen. Neben diesem Ort waren auch Sitka, San Francisco und Oahu, wo \textsc{Belcher} neue Beobachtungen angestellt hat, bereits auf Grundlage anderer Beobachtungen in der ersten Vergleichstabelle enthalten.

Die Elemente von Kremsmünster wurden von Herrn Professor \textsc{Koller} bestimmt. Die Beobachtungen in Trevandrum, die Herr \textsc{Caldecott}, der Leiter des dortigen magnetischen Observatoriums, angestellt hat, werden in einer kleinen Broschüre von \textsc{Sabine} angeführt, \textit{Observations made at the magnetic observatories of Toronto, Trevandrum and St. Helena during a remarkable magnetic disturbance on the 25th and 26th Sept.} 1841.

Die Mitteilung der Beobachtungen in Turuchansk, Drontheim, Viluisk. Bogoslowskoie, Fredriksvarn, Jeniseisk, Copenhagen, Altona, Semipalatinsk, Barcelona, Lissabon, Angra, Messina und Rio Grande verdanke ich der Güte von Herrn Professor \textsc{Hansteen}.\}
%
\clearpage
\thispagestyle{empty}\SourceLeaf{187}
\pdfbookmark[1]{Hilfstafeln zur Berechnung der Richtung und Stärke der magnetischen Kräfte}{de-erdmagnetismus-huelfstafeln}
\begin{center}
\vspace*{1in}
{\Large HILFSTAFELN\par}
\bigskip
ZUR BERECHNUNG\par
\bigskip
{\large DER RICHTUNG UND STÄRKE\par}
\bigskip
DER MAGNETISCHEN KRÄFTE\par
\bigskip
AUF DER OBERFLÄCHE DER ERDE\par
\bigskip
AUS DEN ELEMENTEN DER THEORIE.\par
\end{center}
\clearpage
\SourceLeaf{188}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
TAFEL ZUR BERECHNUNG DER WERTE VON $X$.\par
\smallskip
\begin{tabular}{r|r|r|r|r|r|r|r|r}
\hline
$\varphi$&$a^0$&$A'$&$\log a'$&$A''$&$\log a''$&$A'''$&$\log a'''$&\shortstack{$A''''=142^0\;26'$\\$\log a''''$}\\\hline
$+90^0$&$+0.0$&$292^0\;9'$&$2.07430$&$347^0\;16'$&$-\infty$&$221^0\;48'$&$-\infty$&$-\infty$\\
$89$&$10.3$&$292\;4$&$2.07444$&$347\;15$&$0.60246$&$221\;48$&$8.41399$&$6.04417$\\
$88$&$20.5$&$291\;50$&$2.07488$&$347\;13$&$0.90273$&$221\;50$&$9.01555$&$6.94686$\\
$87$&$30.8$&$291\;26$&$2.07563$&$347\;8$&$1.07753$&$221\;52$&$9.36689$&$7.47447$\\
$86$&$41.2$&$290\;52$&$2.07669$&$347\;2$&$1.20066$&$221\;54$&$9.61559$&$7.84836$\\[2pt]
$85$&$51.6$&$290\;10$&$2.07811$&$346\;54$&$1.29525$&$221\;58$&$9.80790$&$8.13790$\\
$84$&$62.1$&$289\;19$&$2.07990$&$346\;44$&$1.37159$&$222\;2$&$9.96441$&$8.37399$\\
\hline
\end{tabular}
\end{center}
\endgroup
\clearpage
\SourceLeaf{189}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
TAFEL ZUR BERECHNUNG DER WERTE VON $X$.\par
\smallskip
\begin{tabular}{r|r|r|r|r|r|r|r|r}
\hline
$\varphi$&$a^0$&$A'$&$\log a'$&$A''$&$\log a''$&$A'''$&$\log a'''$&\shortstack{$A''''=142^0\;26'$\\$\log a''''$}\\\hline
$+45^0$&$+605.0$&$246^0\;43'$&$2.29724$&$289^0\;31'$&$1.75115$&$240^0\;21'$&$1.36143$&$0.71661$\\
$44$&$620.7$&$246\;24$&$2.29581$&$285\;30$&$1.74752$&$241\;30$&$1.36365$&$0.73124$\\
$43$&$636.2$&$246\;6$&$2.29367$&$281\;22$&$1.74521$&$242\;43$&$1.36514$&$0.74483$\\
$42$&$651.5$&$245\;49$&$2.29080$&$277\;9$&$1.74436$&$243\;59$&$1.36581$&$0.75740$\\
$41$&$666.6$&$245\;34$&$2.28719$&$272\;54$&$1.74504$&$245\;19$&$1.36574$&$0.76895$\\[2pt]
$40$&$681.5$&$245\;19$&$2.28282$&$268\;38$&$1.74726$&$246\;44$&$1.36494$&$0.77950$\\
$39$&$696.2$&$245\;5$&$2.27770$&$264\;24$&$1.75098$&$248\;13$&$1.36344$&$0.78905$\\
\hline
\end{tabular}
\end{center}
\endgroup
\clearpage
\SourceLeaf{190}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
TAFEL ZUR BERECHNUNG DER WERTE VON $X$.\par
\smallskip
\begin{tabular}{r|r|r|r|r|r|r|r|r}
\hline
$\varphi$&$a^0$&$A'$&$\log a'$&$A''$&$\log a''$&$A'''$&$\log a'''$&\shortstack{$A''''=322^0\;26'$\\$\log a''''$}\\\hline
$0^0$&$+937.1$&$157^0\;9'$&$1.93596$&$162^0\;43'$&$1.88452$&$0^0\;31'$&$1.29611$&$-\infty$\\
$-1$&$934.5$&$155\;7$&$1.96018$&$160\;6$&$1.87966$&$3\;21$&$1.29778$&$9.56033$\\
$2$&$931.5$&$153\;26$&$1.98393$&$157\;25$&$1.87476$&$6\;10$&$1.29918$&$9.86069$\\
$3$&$928.3$&$152\;3$&$2.00702$&$154\;41$&$1.86989$&$8\;58$&$1.30030$&$0.03568$\\
$4$&$924.8$&$150\;55$&$2.02930$&$151\;54$&$1.86509$&$11\;46$&$1.30115$&$0.15908$\\[2pt]
$5$&$921.0$&$150\;0$&$2.05070$&$149\;4$&$1.86042$&$14\;34$&$1.30175$&$0.25400$\\
$6$&$917,0$&$149\;16$&$2.07116$&$146\;11$&$1.85592$&$17\;22$&$1.30211$&$0.33075$\\
\hline
\end{tabular}
\end{center}
\endgroup
\clearpage
\SourceLeaf{191}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
TAFEL ZUR BERECHNUNG DER WERTE VON $X$.\par
\smallskip
\begin{tabular}{r|r|r|r|r|r|r|r|r}
\hline
$\varphi$&$a^0$&$A'$&$\log a'$&$A''$&$\log a''$&$A'''$&$\log a'''$&\shortstack{$A''''=322^0\;26'$\\$\log a''''$}\\\hline
$-45^0$&$+680.2$&$122^0\;10'$&$2.14420$&$48^0\;23'$&$1.69506$&$113^0\;0'$&$1.33262$&$0.71661$\\
$46$&$672.0$&$118\;16$&$2.13005$&$46\;7$&$1.68438$&$114\;15$&$1.32867$&$0.70092$\\
$47$&$663.5$&$113\;56$&$2.11708$&$43\;49$&$1.67335$&$115\;26$&$1.32395$&$0.68415$\\
$48$&$654.8$&$109\;7$&$2.10605$&$41\;29$&$1.66199$&$116\;34$&$1.31844$&$0.66626$\\
$49$&$645.9$&$103\;53$&$2.09781$&$39\;7$&$1.65036$&$117\;39$&$1.31210$&$0.64728$\\[2pt]
$50$&$636.7$&$98\;16$&$2.09320$&$36\;42$&$1.63848$&$118\;40$&$1.30491$&$0.62713$\\
$51$&$627.2$&$92\;24$&$2.09289$&$34\;16$&$1.62640$&$119\;39$&$1.29681$&$0.60579$\\
\hline
\end{tabular}
\end{center}
\endgroup
%
\clearpage
\SourceLeaf{192}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
TAFEL ZUR BERECHNUNG DER WERTE VON $Y$.\par
\smallskip
\begin{tabular}{r|r|r|r|r|r|r|r}
\hline
$\varphi$&$B'$&$\log b'$&$B''$&$\log b''$&$B'''$&$\log b'''$&\shortstack{$B''''=232^0\;26'$\\$\log b''''$}\\\hline
$+90^0$&$22^0\;9'$&$2.07430$&$77^0\;16'$&$-\infty$&$311^0\;48'$&$-\infty$&$-\infty$\\
$89$&$22\;7$&$2.07437$&$77\;16$&$0.60263$&$311\;48$&$8.41408$&$6.04423$\\
$88$&$22\;2$&$2.07458$&$77\;15$&$0.90333$&$311\;49$&$9.01591$&$6.94713$\\
$87$&$21\;54$&$2.07493$&$77\;12$&$1.07889$&$311\;50$&$9.36770$&$7.47507$\\
$86$&$21\;43$&$2.07543$&$77\;9$&$1.20311$&$311\;52$&$9.61702$&$7.84942$\\[2pt]
$85$&$21\;29$&$2.07607$&$77\;5$&$1.29903$&$311\;54$&$9.81013$&$8.13956$\\
$84$&$21\;11$&$2.07686$&$77\;0$&$1.37704$&$311\;57$&$9.96763$&$8.37637$\\
\hline
\end{tabular}
\end{center}
\endgroup
\clearpage
\SourceLeaf{193}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
TAFEL ZUR BERECHNUNG DER WERTE VON $Y$.\par
\smallskip
\begin{tabular}{r|r|r|r|r|r|r|r}
\hline
$\varphi$&$B'$&$\log b'$&$B''$&$\log b''$&$B'''$&$\log b'''$&\shortstack{$B''''=232^0\;26'$\\$\log b''''$}\\\hline
$+45^0$&$354^0\;34'$&$2.22057$&$59^0\;27'$&$2.04545$&$320^0\;50'$&$1\;56254$&$0.86712$\\
$44$&$354\;4$&$2.22512$&$58\;31$&$2.04605$&$321\;17$&$1\;57464$&$0.88947$\\
$43$&$353\;35$&$2.22956$&$57\;33$&$2.04632$&$321\;44$&$1.58619$&$0.91105$\\
$42$&$353\;7$&$2.23389$&$56\;33$&$2.04627$&$322\;13$&$1\;59721$&$0.93189$\\
$41$&$352\;40$&$2.23811$&$55\;30$&$2.04594$&$322\;42$&$1\;60771$&$0.95201$\\[2pt]
$40$&$352\;14$&$2.24221$&$54\;26$&$2.04530$&$323\;13$&$1.61772$&$0.97143$\\
$39$&$351\;50$&$2.24618$&$53\;20$&$2.04441$&$323\;44$&$1\;62725$&$0.99018$\\
\hline
\end{tabular}
\end{center}
\endgroup
\clearpage
\SourceLeaf{194}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
TAFEL ZUR BERECHNUNG DER WERTE VON $Y$.\par
\smallskip
\begin{tabular}{r|r|r|r|r|r|r|r}
\hline
$\varphi$&$B'$&$\log b'$&$B''$&$\log b''$&$B'''$&$\log b'''$&\shortstack{$B''''=232^0\;26'$\\$\log b''''$}\\\hline
$0^0$&$341^0\;7'$&$2.29800$&$351^0\;8'$&$1.96035$&$355^0\;45'$&$1.75132$&$1.31867$\\
$-1$&$340\;40$&$2.29869$&$349\;29$&$1.95846$&$356\;47$&$1.75060$&$1.31847$\\
$2$&$340\;12$&$2.29850$&$347\;50$&$1.95649$&$357\;51$&$1.74976$&$1.31788$\\
$3$&$339\;42$&$2.29836$&$346\;13$&$1.95444$&$358\;54$&$1.74880$&$1.31688$\\
$4$&$339\;11$&$2.29827$&$344\;36$&$1.95228$&$359\;57$&$1.74772$&$1.31549$\\[2pt]
$5$&$338\;38$&$2.29824$&$343\;1$&$1.95002$&$1\;0$&$1.74652$&$1.31370$\\
$6$&$338\;3$&$2.29830$&$341\;26$&$1.94764$&$2\;3$&$1.74520$&$1.31151$\\
\hline
\end{tabular}
\end{center}
\endgroup
\clearpage
\SourceLeaf{195}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
TAFEL ZUR BERECHNUNG DER WERTE VON $Y$.\par
\smallskip
\begin{tabular}{r|r|r|r|r|r|r|r}
\hline
$\varphi$&$B'$&$\log b'$&$B''$&$\log b''$&$B'''$&$\log b'''$&\shortstack{$B''''=232^0\;26'$\\$\log b''''$}\\\hline
$-45^0$&$304^0\;41'$&$2.45804$&$282^0\;7'$&$1.71533$&$34^0\;3'$&$1.52785$&$0.86712$\\
$46$&$304\;1$&$2.46539$&$280\;31$&$1.70636$&$34\;34$&$1.51502$&$0.84398$\\
$47$&$303\;22$&$2.47272$&$278\;56$&$1.69729$&$35\;3$&$1.50161$&$0.82002$\\
$48$&$302\;44$&$2.48003$&$277\;21$&$1.68810$&$35\;32$&$1.48759$&$0.79520$\\
$49$&$302\;8$&$2.48730$&$275\;47$&$1.67880$&$36\;0$&$1.47296$&$0.76950$\\[2pt]
$50$&$301\;33$&$2.49451$&$274\;13$&$1.66937$&$36\;27$&$1.45767$&$0.74287$\\
$51$&$301\;0$&$2.50166$&$272\;40$&$1.65981$&$36\;54$&$1.44170$&$0.71528$\\
\hline
\end{tabular}
\end{center}
\endgroup
\clearpage
\SourceLeaf{196}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
TAFEL ZUR BERECHNUNG DER WERTE VON $Z$.\par
\smallskip
\begin{tabular}{r|r|r|r|r|r|r|r|r}
\hline
$\varphi$&$c^0$&$C'$&$\log c'$&$C''$&$\log c''$&$C'''$&$\log c'''$&\shortstack{$C''''=322^0\;26'$\\$\log c''''$}\\\hline
$+90^0$&$+1652.9$&$172^0\;29'$&$-\infty$&$176^0\;59'$&$-\infty$&$36^0\;0'$&$-\infty$&$-\infty$\\
$89$&$1652.8$&$172\;27$&$0.72139$&$176\;59$&$9.17222$&$36\;0$&$6.83649$&$4.38300$\\
$88$&$1652.7$&$172\;20$&$1.02153$&$176\;58$&$9.77385$&$36\;1$&$7.73926$&$5.58686$\\
$87$&$1652.4$&$172\;8$&$1.19615$&$176\;56$&$0.12532$&$36\;2$&$8.26700$&$6.29078$\\
$86$&$1652.1$&$171\;51$&$1.31904$&$176\;53$&$0.37419$&$36\;4$&$8.64106$&$6.78992$\\[2pt]
$85$&$1651.7$&$171\;30$&$1.41333$&$176\;49$&$0.56672$&$36\;6$&$8.93082$&$7.17676$\\
$84$&$1651.1$&$171\;3$&$1.48952$&$176\;45$&$0.72351$&$36\;8$&$9.16719$&$7.49252$\\
\hline
\end{tabular}
\end{center}
\endgroup
\clearpage
\SourceLeaf{197}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
TAFEL ZUR BERECHNUNG DER WERTE VON $Z$.\par
\smallskip
\begin{tabular}{r|r|r|r|r|r|r|r|r}
\hline
$\varphi$&$c^0$&$C'$&$\log c'$&$C''$&$\log c''$&$C'''$&$\log c'''$&\shortstack{$C''''=322^0\;26'$\\$\log c''''$}\\\hline
$+45^0$&$+1354.1$&$93^0\;56'$&$2.32288$&$159^0\;51'$&$2.18474$&$45^0\;3'$&$1.57728$&$0.81352$\\
$44$&$1334.2$&$92\;34$&$2.34027$&$158\;53$&$2.19069$&$45\;31$&$1.59606$&$0.84332$\\
$43$&$1313.6$&$91\;18$&$2.35721$&$157\;53$&$2.19598$&$46\;0$&$1.61401$&$0.87209$\\
$42$&$1292.1$&$90\;9$&$2.37367$&$156\;50$&$2.20064$&$46\;30$&$1.63116$&$0.89987$\\
$41$&$1270.0$&$89\;5$&$2.38961$&$155\;44$&$2.20468$&$47\;1$&$1.64754$&$0.92670$\\[2pt]
$40$&$1247.1$&$88\;6$&$2.40502$&$154\;36$&$2.20815$&$47\;33$&$1.66317$&$0.95260$\\
$39$&$1223.5$&$87\;12$&$2.41988$&$153\;25$&$2.21106$&$48\;6$&$1.67807$&$0.97759$\\
\hline
\end{tabular}
\end{center}
\endgroup
\clearpage
\SourceLeaf{198}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
TAFEL ZUR BERECHNUNG DER WERTE VON $Z$.\par
\smallskip
\begin{tabular}{r|r|r|r|r|r|r|r|r}
\hline
$\varphi$&$c^0$&$C'$&$\log c'$&$C''$&$\log c''$&$C'''$&$\log c'''$&\shortstack{$C''''=322^0\;26'$\\$\log c''''$}\\\hline
$0^0$&$-24.6$&$78^0\;37'$&$2.60603$&$76^0\;57'$&$2.17998$&$85^0\;45'$&$1.87626$&$1.41558$\\
$-1$&$57.6$&$78\;15$&$2.60347$&$74\;56$&$2.17876$&$87\;3$&$1.87535$&$1.41531$\\
$2$&$90.3$&$77\;50$&$2.60075$&$72\;58$&$2.17733$&$88\;22$&$1.87426$&$1.41452$\\
$3$&$122.8$&$77\;22$&$2.59789$&$71\;1$&$2.17566$&$89\;41$&$1.87301$&$1.41320$\\
$4$&$154.9$&$76\;50$&$2.59491$&$69\;6$&$2.17374$&$91\;0$&$1.87159$&$1.41134$\\[2pt]
$5$&$186.9$&$76\;14$&$2.59185$&$67\;12$&$2.17154$&$92\;19$&$1.87000$&$1.40896$\\
$6$&$218.5$&$75\;34$&$2.58874$&$65\;20$&$2.16905$&$93\;38$&$1.86824$&$1.40604$\\
\hline
\end{tabular}
\end{center}
\endgroup
\clearpage
\SourceLeaf{199}
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\tabcolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.02}
\begin{center}
TAFEL ZUR BERECHNUNG DER WERTE VON $Z$.\par
\smallskip
\begin{tabular}{r|r|r|r|r|r|r|r|r}
\hline
$\varphi$&$c^0$&$C'$&$\log c'$&$C''$&$\log c''$&$C'''$&$\log c'''$&\shortstack{$C''''=322^0\;26'$\\$\log c''''$}\\\hline
$-45^0$&$-1275.1$&$24^0\;19'$&$2.71691$&$349^0\;33'$&$1.80912$&$130^0\;52'$&$1.54115$&$0.81352$\\
$46$&$1299.5$&$23\;37$&$2.72218$&$347\;25$&$1.79558$&$131\;23$&$1.52147$&$0.78266$\\
$47$&$1323.9$&$22\;58$&$2.72698$&$345\;18$&$1.78186$&$131\;54$&$1.50092$&$0.75071$\\
$48$&$1348.1$&$22\;21$&$2.73129$&$343\;13$&$1.76793$&$132\;24$&$1.47945$&$0.71762$\\
$49$&$1372.3$&$21\;47$&$2.73508$&$341\;10$&$1.75376$&$132\;53$&$1.45705$&$0.68335$\\[2pt]
$50$&$1396.2$&$21\;14$&$2.73833$&$339\;10$&$1.73931$&$133\;21$&$1.43365$&$0.64785$\\
$51$&$1420.0$&$20\;44$&$2.74100$&$337\;12$&$1.72452$&$133\;48$&$1.40924$&$0.61107$\\
\hline
\end{tabular}
\end{center}
\endgroup
%
\clearpage
\thispagestyle{empty}\SourceLeaf{200}\SourceLeaf{201}
\pdfbookmark[0]{Allgemeine Lehrsätze über Anziehungs- und Abstoßungskräfte, die umgekehrt proportional zum Quadrat der Entfernung wirken}{de-allgemeine-lehrsaetze-title}\hypertarget{de-allgemeine-lehrsaetze-title}{}\zlabel{de-allgemeine-lehrsaetze-title}
\begin{center}
\vspace*{0.6in}
{\Large ALLGEMEINE LEHRSÄTZE\par}
\bigskip
ÜBER ANZIEHUNGS- UND ABSTOSSUNGSKRÄFTE,\par
\bigskip
DIE UMGEKEHRT PROPORTIONAL ZUM\par
\bigskip
{\Large QUADRAT DER ENTFERNUNG WIRKEN\par}
\vspace{0.5in}
VON\par
\bigskip
{\large CARL FRIEDRICH GAUSS.\par}
\vfill
\rule{0.85\textwidth}{0.3pt}\par
Resultate aus den Beobachtungen des magnetischen Vereins im Jahre 1839.\par
Herausgegeben von \textsc{Gauss} und \textsc{Weber}. Leipzig 1840.\par
\rule{0.85\textwidth}{0.3pt}
\end{center}
\clearpage
\SourceLeaf{203}
\fancyhead[L]{\small Allgemeine Lehrsätze über Anziehungs- und Abstoßungskräfte}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{de-lehrsaetze-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\pdfbookmark[0]{Allgemeine Lehrsätze über Anziehungs- und Abstoßungskräfte}{de-lehrsaetze-body}\hypertarget{de-lehrsaetze-body}{}\zlabel{de-lehrsaetze-body}
\begin{center}
ALLGEMEINE LEHRSÄTZE\\
ÜBER ANZIEHUNGS- UND ABSTOSSUNGSKRÄFTE,\\
DIE UMGEKEHRT PROPORTIONAL ZUM\\
QUADRAT DER ENTFERNUNG WIRKEN.
\end{center}
\Article{1}
In der Natur begegnen uns mancherlei Erscheinungen, die wir durch die Annahme erklären, dass die kleinsten Teilchen der Stoffe Kräfte aufeinander ausüben, die umgekehrt proportional zu den Quadraten ihrer gegenseitigen Entfernungen sind.

Hierher gehört vor allem die allgemeine Gravitation Durch sie übt jedes wägbare Molekül $\mu$ auf ein anderes $\mu'$ eine bewegende Kraft aus. Setzt man die Entfernung $=r$, so wird diese Kraft durch $\frac{\mu\mu'}{rr}$ ausgedrückt und wirkt darauf hin, dass sich die Moleküle entlang der geraden Verbindungslinie einander nähern.

Nimmt man zur Erklärung der magnetischen Erscheinungen zwei magnetische Flüssigkeiten an, von denen die eine als positive Größe und die andere als negative gilt, so üben zwei solche Elemente $\mu$, $\mu'$ ebenfalls eine bewegende Kraft aufeinander aus. Sie wird durch $\frac{\mu\mu'}{rr}$ gemessen und wirkt entlang der geraden Verbindungslinie als Abstoßung, wenn $\mu$, $\mu'$ gleichartig sind, und als Anziehung, wenn sie verschiedenartig sind.

Ganz Ähnliches gilt für die gegenseitige Wirkung der Teilchen der elektrischen Flüssigkeiten.

\SourceLeaf{204}
Das lineare Element $\mathrm{d}s$ eines galvanischen Stroms übt auf ein Element $\mu$ der magnetischen Flüssigkeit (wenn man diese gelten lässt) ebenfalls eine bewegende Kraft aus, die umgekehrt proportional zum Quadrat der Entfernung $r$ ist. aber hier kommt ein ganz anderer Umstand hinzu. Die Kraft wirkt senkrecht zu der Ebene, die durch $\mu$ und die Richtung von $\mathrm{d}s$ gelegt wird, statt entlang der geraden Verbindungslinie, und ihre Stärke hängt außer von der Entfernung auch von dem Winkel ab, den $r$ mit der Richtung von $\mathrm{d}s$ bildet. Nennt man diesen Winkel $\theta$, so misst $\frac{\sin\theta.\mu\mathrm{d}s}{rr}$ die bewegende Kraft, die $\mathrm{d}s$ auf $\mu$ ausübt, und $\mu$ übt auf das Stromelement $\mathrm{d}s$ oder dessen wägbaren Träger eine ebenso große Kraft aus, deren Richtung parallel zur Richtung der ersten Kraft und ihr entgegengesetzt ist.

Nimmt man mit \textsc{Ampère} an, dass zwei Elemente $\mathrm{d}s$, $\mathrm{d}s'$ galvanischer Ströme entlang ihrer geraden Verbindungslinie anziehend oder abstoßend aufeinander wirken, so zwingen uns die Erscheinungen, auch diese Kraft als umgekehrt proportional zum Quadrat der Entfernung anzusetzen, und verlangen zugleich eine etwas kompliziertere Abhängigkeit von der Richtung der Stromelemente.

In dieser Abhandlung werden wir uns auf die ersten drei Fälle beschränken, also auf Kräfte, die entlang der Geraden zwischen dem wirkenden Element und dem Element, auf das es wirkt, auftreten und schlechthin umgekehrt proportional zum Quadrat der Entfernung sind, obwohl sich mehrere Lehrsätze mit kleinen Änderungen auch auf die anderen Fälle anwenden lassen. Deren ausführliche Behandlung muss einer anderen Abhandlung vorbehalten bleiben.

\Article{2}
Wir bezeichnen mit $a$, $b$, $c$ die rechtwinkligen Koordinaten eines materiellen Punktes, von dem eine abstoßende oder anziehende Kraft ausgeht. Die beschleunigende Kraft selbst in einem beliebigen Punkt $O$ mit den Koordinaten $x$, $y$, $z$ bezeichnen wir mit
\[
\frac{\mu}{(a-x)^2+(b-y)^2+(c-z)^2}=\frac{\mu}{rr}
\]
Dabei steht $\mu$ im ersten Fall des vorhergehenden Artikels für die im ersten Punkt
\SourceLeaf{205}
vorhandene wägbare Materie, im zweiten und dritten für die Menge der magnetischen oder elektrischen Flüssigkeit. Zerlegt man diese Kraft parallel zu den drei Koordinatenachsen, so ergeben sich die Komponenten
\[
\frac{\varepsilon\mu(a-x)}{r^3},\qquad \frac{\varepsilon\mu(b-y)}{r^3},\qquad \frac{\varepsilon\mu(c-z)}{r^3}
\]
wobei $\varepsilon=+1$ oder $=-1$ sein soll, je nachdem, ob die Kraft anziehend oder abstoßend wirkt. Das ergibt sich aus der Beschaffenheit dessen, was die Kraft ausübt, und dessen, worauf sie wirkt. Diese Komponenten lassen sich als partielle Ableitungen darstellen
\[
\frac{\mathrm{d}\frac{\varepsilon\mu}{r}}{\mathrm{d}x},\qquad \frac{\mathrm{d}\frac{\varepsilon\mu}{r}}{\mathrm{d}y},\qquad \frac{\mathrm{d}\frac{\varepsilon\mu}{r}}{\mathrm{d}z}
\]
Wirken also auf denselben Punkt $O$ mehrere Kraftquellen $\mu^0$, $\mu'$, $\mu''$ usw. aus den Entfernungen $r^0$, $r'$, $r''$ usw., und setzt man
\[
\frac{\mu^0}{r^0}+\frac{\mu'}{r'}+\frac{\mu''}{r''}+\text{ u. s. f.}=\Sigma\frac{\mu}{r}=V
\]
so werden die Komponenten der gesamten in $O$ wirkenden Kraft durch
\[
\frac{\varepsilon\mathrm{d}V}{\mathrm{d}x},\qquad \frac{\varepsilon\mathrm{d}V}{\mathrm{d}y},\qquad \frac{\varepsilon\mathrm{d}V}{\mathrm{d}z}
\]
dargestellt.

Wenn die Kraftquellen eine Linie, eine Fläche oder ein räumliches Gebiet stetig ausfüllen, statt aus diskreten Punkten zu wirken, tritt an die Stelle der Summation $\Sigma$ eine einfache, doppelte oder dreifache Integration. In der Natur selbst kommt nur der letzte Fall vor. Da man ihn aber unter gewissen Einschränkungen oft durch gedachte Kraftquellen ersetzen kann, die in Punkten konzentriert oder auf Linien oder Flächen stetig verteilt sind, werden wir auch diese Fälle in unsere Untersuchung einbeziehen. Dabei können wir ohne Bedenken von \textit{Massen} sprechen, die auf einer Fläche oder einer Linie verteilt oder in einem Punkt konzentriert sind. Der Ausdruck Masse bezeichnet hier lediglich das, wovon die Anziehungs- oder Abstoßungskräfte ausgehen sollen.

\Article{3}
Wir bezeichnen also für jeden Punkt im Raum mit $x$, $y$, $z$ seine rechtwinkligen Koordinaten und mit $V$ die Summe aller wirkenden Massenteilchen, je\SourceLeaf{206}des geteilt durch seine Entfernung von diesem Punkt. Je nach den Bedingungen der jeweiligen Untersuchung können dabei negative Massenteilchen ausgeschlossen oder zugelassen werden. Damit wird $V$ eine Funktion von $x$, $y$, $z$, und die Erforschung der besonderen Eigenschaften dieser Funktion wird der Schlüssel zur Theorie der Anziehungs- oder Abstoßungskräfte selbst sein. Um die dazu nötigen Untersuchungen leichter handhaben zu können, erlauben wir uns, diesem $V$ eine eigene Bezeichnung zu geben und die Größe das \textit{Potential} der Massen zu nennen, auf die sie sich bezieht. Für unsere jetzige Untersuchung reicht diese engere Begriffsbestimmung aus. Im weiteren Sinn könnte man sowohl bei anderen Anziehungsgesetzen als dem Gesetz der umgekehrten Proportionalität zum Quadrat der Entfernung als auch im vierten in Artikel 1 erwähnten Fall unter Potential die Funktion von $x$, $y$, $z$ verstehen, deren partielle Ableitungen die Komponenten der erzeugten Kraft angeben.

Bezeichnen wir die gesamte im Punkt $x$, $y$, $z$ wirkende Kraft mit $p$ und die Winkel, die ihre Richtung mit den drei Koordinatenachsen bildet, mit $\alpha$, $\beta$, $\gamma$, so sind die drei Komponenten
\[
p\cos\alpha=\varepsilon\frac{\mathrm{d}V}{\mathrm{d}x},\qquad p\cos\beta=\varepsilon\frac{\mathrm{d}V}{\mathrm{d}y},\qquad p\cos\gamma=\varepsilon\frac{\mathrm{d}V}{\mathrm{d}z}
\]
und
\[
p=\BareRoot{((\frac{\mathrm{d}V}{\mathrm{d}x})^2+(\frac{\mathrm{d}V}{\mathrm{d}y})^2+(\frac{\mathrm{d}V}{\mathrm{d}z})^2)}
\]
\Article{4}
Ist $\mathrm{d}s$ das Element einer beliebigen geraden oder gekrümmten Linie, so sind $\frac{\mathrm{d}x}{\mathrm{d}s}$, $\frac{\mathrm{d}y}{\mathrm{d}s}$, $\frac{\mathrm{d}z}{\mathrm{d}s}$ die Kosinus der Winkel, die dieses Element mit den Koordinatenachsen bildet. Bezeichnet also $\theta$ den Winkel zwischen der Richtung des Elements und der Richtung der dort wirkenden resultierenden Kraft, so gilt
\[
\cos\theta=\frac{\mathrm{d}x}{\mathrm{d}s}.\cos\alpha+\frac{\mathrm{d}y}{\mathrm{d}s}.\cos\beta+\frac{\mathrm{d}z}{\mathrm{d}s}.\cos\gamma
\]
Die auf die Richtung von $\mathrm{d}s$ projizierte Kraft ist folglich
\[
p\cos\theta=\varepsilon(\frac{\mathrm{d}V}{\mathrm{d}x}.\frac{\mathrm{d}x}{\mathrm{d}s}+\frac{\mathrm{d}V}{\mathrm{d}y}.\frac{\mathrm{d}y}{\mathrm{d}s}+\frac{\mathrm{d}V}{\mathrm{d}z}.\frac{\mathrm{d}z}{\mathrm{d}s})=\frac{\varepsilon\mathrm{d}V}{\mathrm{d}s}
\]
Legen wir durch alle Punkte, an denen das Potential $V$ einen konstanten Wert hat, eine Fläche, so trennt sie im Allgemeinen die Teile des
\SourceLeaf{207}
Raumes, in denen $V$ kleiner ist als dieser Wert, von denen, in denen $V$ größer ist. Liegt die Linie $s$ in dieser Fläche oder verläuft wenigstens ihr Element $\mathrm{d}s$ tangential zu dieser Fläche, so gilt $\frac{\mathrm{d}V}{\mathrm{d}s}=0$. Wenn sich die Anteile der gesamten Kraft an dieser Stelle gegenseitig aufheben, wenn also $p=0$ wird, kann von einer Richtung der Kraft keine Rede mehr sein. Andernfalls muss $\cos\theta=0$ sein. Daraus schließen wir, dass die resultierende Kraft in jedem Punkt einer solchen Fläche senkrecht zu ihr steht. Sie weist auf die Seite des Raumes, auf der die größeren Werte von $V$ an die Fläche angrenzen, wenn $\varepsilon=+1$ ist, und auf die entgegengesetzte Seite, wenn $\varepsilon=-1$ ist. Wir nennen eine solche Fläche eine \textit{Gleichgewichtsfläche}. Da sich durch jeden Punkt eine solche Fläche legen lässt, trifft die Linie $s$ in jedem ihrer Punkte eine andere Gleichgewichtsfläche, sofern sie nicht ganz in einer einzigen solchen Fläche liegt. Schneidet $s$ alle Gleichgewichtsflächen im rechten Winkel, so gibt eine Tangente an diese Linie überall die Richtung der Kraft an und $\frac{\mathrm{d}V}{\mathrm{d}s}$ ihre Stärke.

Das Integral $\int p\cos\theta.\mathrm{d}s$ über ein beliebiges Stück der Linie $s$ ist offenbar $=\varepsilon(V'-V^0)$, wobei $V^0$, $V'$ die Werte des Potentials am Anfangs- und am Endpunkt bezeichnen. Ist $s$ also eine geschlossene Linie, so ist dieses Integral über die ganze Linie $=0$.

\Article{5}
Es ist klar, dass das Potential in jedem Punkt des Raumes, der \textit{außerhalb} aller anziehenden oder abstoßenden Teilchen liegt, einen angebbaren Wert haben muss. Dasselbe gilt für seine Ableitungen erster wie höherer Ordnung, da sie unter dieser Voraussetzung ebenfalls die Form von Summen angebbarer Teile oder von Integralen über Differentiale annehmen, deren Koeffizienten durchweg angebbare Werte haben. So erhalten wir
\[
\begin{array}{ll}
\displaystyle\frac{\mathrm{d}V}{\mathrm{d}x}=\Sigma\frac{(a-x)\mu}{r^3},&\displaystyle\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}=\Sigma(\frac{3(a-x)^2}{r^5}-\frac{1}{r^3})\mu\\[6pt]
\displaystyle\frac{\mathrm{d}V}{\mathrm{d}y}=\Sigma\frac{(b-y)\mu}{r^3},&\displaystyle\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}y^2}=\Sigma(\frac{3(b-y)^2}{r^5}-\frac{1}{r^3})\mu\\[6pt]
\displaystyle\frac{\mathrm{d}V}{\mathrm{d}z}=\Sigma\frac{(c-z)\mu}{r^3},&\displaystyle\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}z^2}=\Sigma(\frac{3(c-z)^2}{r^5}-\frac{1}{r^3})\mu
\end{array}
\]
\SourceLeaf{208}
Die bekannte Gleichung
\[
\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}y^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}z^2}=0
\]
gilt also für alle Punkte des Raumes, die außerhalb der wirkenden Massen liegen.

\Article{6}
Unter den verschiedenen Fällen, in denen es auf den Wert des Potentials $V$ oder seiner Ableitungen an einem Punkt ankommt, der nicht außerhalb der wirkenden Massen liegt, wollen wir zuerst den in der Natur vorkommenden Fall betrachten. Dabei füllen die Massen ein bestimmtes räumliches Gebiet mit gleichförmiger oder ungleichförmiger, aber überall endlicher Dichte aus.

Es sei $t$ das gesamte Gebiet, das Masse enthält, und $\mathrm{d}t$ ein unendlich kleines Element davon mit den Koordinaten $a$, $b$, $c$ und dem Massenelement $k\mathrm{d}t$. Ferner sei $V$ das Potential im Punkt $O$ mit den Koordinaten $x$, $y$, $z$. Die Entfernung von jenem Element ist also
\[
\BareRoot{((a-x)^2+(b-y)^2+(c-z)^2)}=r
\]
Folglich gilt
\[
V=\int\frac{k\mathrm{d}t}{r}
\]
wobei über das ganze Gebiet $t$ zu integrieren ist, was eine dreifache Integration bedeutet. Man sieht leicht, dass sich die Integration auch dann tatsächlich ausführen lässt, wenn $O$ innerhalb des Gebietes liegt, obwohl $\frac{1}{r}$ dann für die unendlich nahe bei $O$ liegenden Elemente unendlich groß wird. Führt man nämlich statt $a$, $b$, $c$ Polarkoordinaten ein, indem man
\[
a=x+r\cos u,\qquad b=y+r\sin u\cos\lambda,\qquad c=z+r\sin u\sin\lambda
\]
setzt, so ergibt sich $\mathrm{d}t=rr\sin u.\mathrm{d}u.\mathrm{d}\lambda.\mathrm{d}r$ und damit
\[
V=\int\!\int\!\int kr\sin u.\mathrm{d}u.\mathrm{d}\lambda.\mathrm{d}r
\]
Dabei muss die Integration nach $r$ von $r=0$ bis zu dem Wert an der Grenze von $t$ reichen, ferner von $\lambda=0$ bis $\lambda=2\pi$ und von $u=0$ bis $u=\pi$. Damit erhält $V$ notwendig einen bestimmten endlichen Wert.

\SourceLeaf{209}
Man sieht ferner leicht ein, dass man auch hier
\[
\frac{\mathrm{d}V}{\mathrm{d}x}=\int k\mathrm{d}t.\frac{\mathrm{d}\frac{1}{r}}{\mathrm{d}x}=\int\frac{k(a-x)\mathrm{d}t}{r^3}=X
\]
setzen darf. Das ist zulässig, weil sich auch dieser Ausdruck, der bei Verwendung von Polarkoordinaten in
\[
\int\!\int\!\int k\cos u.\sin u.\mathrm{d}u.\mathrm{d}\lambda.\mathrm{d}r
\]
übergeht, tatsächlich integrieren lässt. Also erhält $X$ einen bestimmten endlichen Wert, der sich stetig ändert, weil alle unendlich nahe bei $O$ liegenden Elemente nur einen unendlich kleinen Beitrag dazu liefern. Aus ähnlichen Gründen darf man auch
\[
\begin{array}{l}
\displaystyle\frac{\mathrm{d}V}{\mathrm{d}y}=\int\frac{k(b-y)\mathrm{d}t}{r^3}=Y\\[6pt]
\displaystyle\frac{\mathrm{d}V}{\mathrm{d}z}=\int\frac{k(c-z)\mathrm{d}t}{r^3}=Z
\end{array}
\]
setzen. Diese Größen haben also ebenso wie $V$ innerhalb von $t$ bestimmte Werte, die sich stetig ändern. Dasselbe gilt auch noch an der Grenze von $t$.

\Article{7}
Was nun aber die Ableitungen höherer Ordnung angeht, so muss man für Punkte innerhalb von $t$ anders vorgehen, da man zum Beispiel $\frac{\mathrm{d}X}{\mathrm{d}x}$ nicht in
\[
\int k\mathrm{d}t.\frac{\mathrm{d}\frac{a-x}{r^3}}{\mathrm{d}x}
\]
also in
\[
\int k(\frac{3(a-x)^2-rr}{r^5})\mathrm{d}t
\]
umformen darf. Bei genauer Betrachtung wäre dieser Ausdruck nur ein Zeichen ohne bestimmte, klare Bedeutung. Denn in jedem noch so kleinen Teil von $t$, der den Punkt einschließt, lassen sich Teilgebiete angeben, über die dieses Integral, wenn man es darauf erstreckt, jeden vorgegebenen Wert überschreitet, ob er positiv oder negativ ist. Damit fehlt hier die wesentliche
\SourceLeaf{210}
Bedingung, unter der allein das ganze Integral eine klare Bedeutung erhalten kann, nämlich die Anwendbarkeit der Exhaustionsmethode.

\Article{8}
Bevor wir diese Untersuchung in ihrer Allgemeinheit durchführen, ist es zur Klärung der Vorstellungen nützlich, einen sehr einfachen besonderen Fall zu betrachten.

Es sei $t$ eine Kugel mit dem Radius $=R$, deren Mittelpunkt mit dem Koordinatenursprung zusammenfällt. Die Dichte der Masse, die die Kugel ausfüllt, sei konstant $=k$, und den Abstand des Punktes $O$ vom Mittelpunkt bezeichnen wir mit $\rho=\BareRoot{(xx+yy+zz)}$. Bekanntlich hat das Potential zwei verschiedene Ausdrücke, je nachdem, ob $O$ innerhalb oder außerhalb der Kugel liegt. Im ersten Fall gilt
\[
V=2\pi kRR-\tfrac{2}{3}\pi k\rho\rho=2\pi kRR-\tfrac{2}{3}\pi k(xx+yy+zz)
\]
im zweiten dagegen
\[
V=\frac{4\pi kR^3}{3\rho}
\]
Auf der Kugeloberfläche ergeben beide Ausdrücke denselben Wert $\tfrac{4}{3}\pi kRR$, und das Potential ändert sich daher im ganzen Raum stetig.

Für die Ableitungen erhalten wir im Inneren
\[
\begin{array}{l}
\displaystyle\frac{\mathrm{d}V}{\mathrm{d}x}=X=-\tfrac{4}{3}\pi kx\\[6pt]
\displaystyle\frac{\mathrm{d}V}{\mathrm{d}y}=Y=-\tfrac{4}{3}\pi ky\\[6pt]
\displaystyle\frac{\mathrm{d}V}{\mathrm{d}z}=Z=-\tfrac{4}{3}\pi kz
\end{array}
\]
im Äußeren dagegen
\[
\begin{array}{l}
\displaystyle X=-\frac{4\pi kR^3x}{3\rho^3}\\[6pt]
\displaystyle Y=-\frac{4\pi kR^3y}{3\rho^3}\\[6pt]
\displaystyle Z=-\frac{4\pi kR^3z}{3\rho^3}
\end{array}
\]
Auch hier ergeben die letzteren Formeln auf der Oberfläche dieselben Werte wie die ersteren, sodass sich auch $X$, $Y$, $Z$ im ganzen Raum stetig ändern.

\SourceLeaf{211}
Mit den Ableitungen dieser Größen verhält es sich dagegen anders. Im Inneren haben wir
\[
\frac{\mathrm{d}X}{\mathrm{d}x}=-\tfrac{4}{3}\pi k,\qquad \frac{\mathrm{d}Y}{\mathrm{d}y}=-\tfrac{4}{3}\pi k,\qquad \frac{\mathrm{d}Z}{\mathrm{d}z}=-\tfrac{4}{3}\pi k
\]
im Äußeren dagegen
\[
\begin{array}{l}
\displaystyle\frac{\mathrm{d}X}{\mathrm{d}x}=\frac{4\pi kR^3(3xx-\rho\rho)}{3\rho^5}\\[6pt]
\displaystyle\frac{\mathrm{d}Y}{\mathrm{d}y}=\frac{4\pi kR^3(3yy-\rho\rho)}{3\rho^5}\\[6pt]
\displaystyle\frac{\mathrm{d}Z}{\mathrm{d}z}=\frac{4\pi kR^3(3zz-\rho\rho)}{3\rho^5}
\end{array}
\]
Auf der Oberfläche sind diese Werte jeweils um
\[
\frac{4\pi kxx}{RR},\qquad \frac{4\pi kyy}{RR},\qquad \frac{4\pi kzz}{RR}
\]
größer als die vorherigen. Die genannten Ableitungen ändern sich also im ganzen Inneren und im ganzen Äußeren stetig, aber beim Übergang von einem zum anderen sprunghaft. Auf der Trennfläche selbst muss man ihnen zwei Werte zuordnen, je nachdem, ob $\mathrm{d}x$, $\mathrm{d}y$, $\mathrm{d}z$ als positiv oder als negativ betrachtet werden.

Ähnliches gilt für die sechs übrigen Ableitungen
\[
\frac{\mathrm{d}X}{\mathrm{d}y},\qquad \frac{\mathrm{d}X}{\mathrm{d}z},\qquad \frac{\mathrm{d}Y}{\mathrm{d}x},\qquad \frac{\mathrm{d}Y}{\mathrm{d}z},\qquad \frac{\mathrm{d}Z}{\mathrm{d}x},\qquad \frac{\mathrm{d}Z}{\mathrm{d}y}
\]
die im Inneren der Kugel alle $=0$ sind und beim Durchgang durch die Kugeloberfläche sprunghaft die Änderungen
\[
\frac{4\pi kxy}{RR},\qquad \frac{4\pi kxz}{RR}\text{ u. s. f.}
\]
erfahren.

Die Summe $\frac{\mathrm{d}X}{\mathrm{d}x}+\frac{\mathrm{d}Y}{\mathrm{d}y}+\frac{\mathrm{d}Z}{\mathrm{d}z}$ oder $\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}y^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}z^2}$ wird im Inneren der Kugel $=-4\pi k$ und im Äußeren $=0$. Auf der Oberfläche selbst verliert sie jedoch ihre einfache Bedeutung. Genau genommen kann man nur sagen, dass sie eine Summe aus drei Teilen ist, von denen jeder zwei verschiedene Werte hat. Damit gibt es eigentlich acht Kombinationen. Eine davon stimmt mit dem Wert auf der Innenseite und eine andere mit dem Wert auf der Außenseite überein, während die übrigen sechs ohne jede Bedeutung bleiben. Die Ana%
\SourceLeaf{212}lyse, durch die einige Geometer auf der Kugeloberfläche den Wert $-2\pi k$ oder den Mittelwert zwischen dem inneren und dem äußeren Wert erhalten haben, kann ich nicht als zulässig anerkennen, sofern der Begriff des Differentialquotienten in seiner mathematischen Reinheit aufgefasst wird.

\Article{9}
Das Ergebnis des vorhergehenden Beispiels ist nur ein besonderer Fall des allgemeinen Satzes, nach dem, wenn der Punkt $O$ im Inneren der wirkenden Masse liegt, der Wert von $\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}y^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}z^2}$ gleich dem Produkt aus $-4\pi$ und der Dichte in $O$ wird. Die folgende Begründung dieses wichtigen Satzes scheint die befriedigendste zu sein.

Wir nehmen an, dass sich die Dichte $k$ innerhalb von $t$ nirgends sprunghaft ändert, oder dass sie eine mit $f(a,b,c)$ bezeichnete Funktion von $a$, $b$, $c$ ist, deren Wert sich innerhalb von $t$ überall stetig ändert und außerhalb von $t$ $=0$ wird.

Es sei $t'$ das Gebiet, in das $t$ übergeht, wenn die erste Koordinate jedes Punktes der Grenzfläche um $e$ vermindert wird, oder, was dasselbe ist, wenn man die Grenzfläche parallel zur ersten Koordinatenachse um $e$ zurückbewegt. Es bestehe $t$ aus den Gebieten $t^0$ und $\theta$ und $t'$ aus $t^0$ und $\theta'$, sodass $t^0$ das gesamte Gebiet ist, das $t$ und $t'$ gemeinsam bleibt. Wir betrachten die drei Integrale
\[
\begin{array}{ll}
\displaystyle\int\frac{f(a,b,c)(a-x)\mathrm{d}t}{((a-x)^2+(b-y)^2+(c-z)^2)^{\frac{3}{2}}}&.\ .\ .\ .\ .\ .\ .\ .\quad(1)\\[8pt]
\displaystyle\int\frac{f(a,b,c)(a-x-e)\mathrm{d}t}{((a-x-e)^2+(b-y)^2+(c-z)^2)^{\frac{3}{2}}}&.\ .\ .\ .\ .\ .\ .\quad(2)\\[8pt]
\displaystyle\int\frac{f(a+e,b,c)(a-x)\mathrm{d}t}{((a-x)^2+(b-y)^2+(c-z)^2)^{\frac{3}{2}}}&.\ .\ .\ .\ .\ .\ .\ .\quad(3)
\end{array}
\]
Dabei ist das Integral (1), über das ganze Gebiet $t$ erstreckt, der Wert von $\frac{\mathrm{d}V}{\mathrm{d}x}$ oder $X$ im Punkt $O$. Das Integral (2), ebenfalls über ganz $t$ erstreckt, ist der Wert von $\frac{\mathrm{d}V}{\mathrm{d}x}$ in dem Punkt mit den Koordinaten $x+e$, $y$, $z$. Diesen Wert wollen wir mit $X+\xi$ bezeichnen. Mit diesem Integral ist offenbar das Integral (3), über das ganze Gebiet $t'$ erstreckt, völlig identisch. Ist also
\SourceLeaf{213}%
\[
\begin{array}{rlcl}
\text{das Integral (1), erstreckt über}&t^0&.\ .\ .\ .\ .\ .\ .\ .&l\\
\text{über}&\theta&.\ .\ .\ .\ .\ .\ .\ .&\lambda\\
\text{das Integral (3), erstreckt über}&t^0&.\ .\ .\ .\ .\ .\ .\ .&l'\\
\text{über}&\theta'&.\ .\ .\ .\ .\ .\ .\ .&\lambda'
\end{array}
\]
so gilt $X=l+\lambda$, $X+\xi=l'+\lambda'$.

Setzen wir $f(a+e,b,c)-f(a,b,c)=\Delta k$, so ist das Integral
\[
\int\frac{\frac{\Delta k}{e}(a-x)\mathrm{d}t}{((a-x)^2+(b-y)^2+(c-z)^2)^{\frac{3}{2}}}\quad .\ .\ .\ .\ .\ .\ .\ .\quad(4)
\]
über $t^0$ erstreckt $=\frac{l'-l}{e}$.

Die bisherigen Ergebnisse gelten allgemein für jede Lage von $O$. Für die weitere Entwicklung schließen wir den Fall aus, dass $O$ auf der Oberfläche selbst liegt, oder nehmen an, dass $O$ in messbarer Entfernung von der Oberfläche innerhalb oder außerhalb von $t$ liegt.

Lassen wir nun $e$ unendlich klein werden, so sind die Gebiete $\theta$, $\theta'$ zwei unendlich schmale Raumschichten, die an der Oberfläche von $t$ anliegen. Zerlegen wir diese Oberfläche in Elemente $\mathrm{d}s$ und bezeichnen mit $\alpha$ den Winkel, den eine in $\mathrm{d}s$ nach außen errichtete Normale mit der ersten Koordinatenachse bildet, so ist $\alpha$ offenbar überall dort spitz, wo die Oberfläche von $t$ an $\theta$ grenzt, und dort stumpf, wo sie an $\theta'$ grenzt. Die Elemente von $\theta$ werden also durch $e\cos\alpha\mathrm{d}s$ ausgedrückt, die Elemente von $\theta'$ dagegen durch $-e\cos\alpha\mathrm{d}s$. Daraus lässt sich leicht schließen, dass $\frac{\lambda-\lambda'}{e}$ in das Integral
\[
\int\frac{f(a,b,c)(a-x)\cos\alpha.\mathrm{d}s}{((a-x)^2+(b-y)^2+(c-z)^2)^{\frac{3}{2}}}
\]
übergeht, oder, was dasselbe ist, in
\[
\int\frac{k(a-x)\cos\alpha.\mathrm{d}s}{r^3}
\]
über die ganze Oberfläche. Dabei bedeutet $k$ die Dichte am Element $\mathrm{d}s$.

Für einen unendlich kleinen Wert von $e$ geht ferner $\frac{\Delta k}{e}$ in den Wert der partiellen Ableitung $\frac{\mathrm{d}f(a,b,c)}{\mathrm{d}a}$ oder $\frac{\mathrm{d}k}{\mathrm{d}a}$ über und der Wert des Integrals (4) oder $\frac{(l'-l)}{e}$ in das Integral
\SourceLeaf{214}%
\[
\int\frac{\frac{\mathrm{d}k}{\mathrm{d}a}.(a-x)\mathrm{d}t}{r^3}
\]
über das ganze Gebiet $t$.

Schließlich ist für ein unendlich kleines $e$ der Ausdruck $\frac{l'-l}{e}-\frac{\lambda-\lambda'}{e}$ oder $\frac{\xi}{e}$ gerade der Wert der partiellen Ableitung $\frac{\mathrm{d}X}{\mathrm{d}x}$ oder $\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}$. Damit haben wir das einfache Ergebnis
\[
\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}=\frac{\mathrm{d}X}{\mathrm{d}x}=\int\frac{\frac{\mathrm{d}k}{\mathrm{d}a}.(a-x)\mathrm{d}t}{r^3}-\int\frac{k(a-x)\cos\alpha.\mathrm{d}s}{r^3}
\]
wobei die erste Integration über das ganze Gebiet $t$ und die zweite über dessen ganze Oberfläche zu erstrecken ist.

Dieses Ergebnis gilt, wie nahe $O$ auch auf der inneren oder äußeren Seite der Oberfläche liegen mag, sofern es nicht auf der Oberfläche selbst liegt. Dort hat $\frac{\mathrm{d}X}{\mathrm{d}x}$ vielmehr zwei verschiedene Werte. Das erste Integral ändert sich beim Durchgang durch die Oberfläche stetig. Dagegen ändert sich $-\int\frac{k(a-x)\cos\alpha\mathrm{d}s}{r^3}$ nach einem weiter unten zu beweisenden Satz beim Übergang von einem der Oberfläche unendlich nahen inneren Punkt zu einem äußeren um die endliche Größe $4\pi k\cos\alpha$. Dabei beziehen sich $k$ und $\alpha$ auf die Durchgangsstelle. Ebenso groß ist der Unterschied der beiden dort geltenden Werte von $\frac{\mathrm{d}X}{\mathrm{d}x}$.

\Article{10}
Auf ähnliche Weise erhalten wir, wenn $\beta$ und $\gamma$ in Bezug auf die zweite und dritte Koordinatenachse dieselbe Bedeutung haben wie $\alpha$ in Bezug auf die erste und für die Lage von $O$ dieselbe Einschränkung gilt wie zuvor,
\[
\begin{aligned}
\frac{\mathrm{d}Y}{\mathrm{d}y}&=\int\frac{\frac{\mathrm{d}k}{\mathrm{d}b}(b-y)\mathrm{d}t}{r^3}-\int\frac{k(b-y)\cos\beta.\mathrm{d}s}{r^3}\\
\frac{\mathrm{d}Z}{\mathrm{d}z}&=\int\frac{\frac{\mathrm{d}k}{\mathrm{d}c}(c-z)\mathrm{d}t}{r^3}-\int\frac{k(c-z)\cos\gamma.\mathrm{d}s}{r^3}
\end{aligned}
\]
Bedenken wir nun, dass
\[
\frac{\mathrm{d}k}{\mathrm{d}a}.\frac{a-x}{r}+\frac{\mathrm{d}k}{\mathrm{d}b}.\frac{b-y}{r}+\frac{\mathrm{d}k}{\mathrm{d}c}.\frac{c-z}{r}
\]
\SourceLeaf{215}%
gerade der Wert der Ableitung $\frac{\mathrm{d}k}{\mathrm{d}r}$ ist, sofern bei dieser Differentiation nur die Länge von $r$ als veränderlich und die Richtung als konstant betrachtet wird, und ferner, dass
\[
\frac{a-x}{r}.\cos\alpha+\frac{b-y}{r}.\cos\beta+\frac{c-z}{r}.\cos\gamma=\cos\psi
\]
gilt, wenn $\psi$ den Winkel zwischen der nach außen gerichteten Normalen in $\mathrm{d}s$ und der verlängerten Geraden $r$ bezeichnet, so folgt, dass, wenn das Integral
\[
\int\frac{\frac{\mathrm{d}k}{\mathrm{d}r}}{rr}.\mathrm{d}t
\]
über das ganze Gebiet $t$ mit $M$ und das Integral
\[
\int\frac{k\cos\psi}{rr}.\mathrm{d}s
\]
über die ganze Oberfläche von $t$ mit $N$ bezeichnet wird,
\[
\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}y^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}z^2}=M-N
\]
gilt.

Um die erste Integration auszuführen, beschreiben wir um den Mittelpunkt $O$ eine Kugelfläche mit dem Radius $1$ und zerlegen sie in Elemente $\mathrm{d}\sigma$. Die von $O$ durch alle Punkte des Randes von $\mathrm{d}\sigma$ gezogenen und unbegrenzt verlängerten Geraden bilden eine Kegelfläche (im weiteren Sinn des Wortes). Sie schneidet aus dem ganzen $t$ ein Gebiet heraus, das je nach den Umständen aus mehreren getrennten Stücken bestehen kann und dessen allgemeines Element $rr\mathrm{d}\sigma.\mathrm{d}r$ ist. Der Teil von $M$, der zu diesem Gebiet gehört, wird daher durch $\mathrm{d}\sigma.\int\frac{\mathrm{d}k}{\mathrm{d}r}.\mathrm{d}r$ ausgedrückt, wenn die Integration über alle in $t$ liegenden Teile einer durch $O$ und einen Punkt von $\mathrm{d}\sigma$ gehenden Geraden $r$ erstreckt wird, die so weit wie nötig verlängert ist. Nehmen wir nun an, diese Gerade schneide die Oberfläche von $t$ der Reihe nach in $O'$, $O''$, $O'''$, $O''''$ usw. Bezeichnen wir mit $r'$, $r''$, $r'''$, $r''''$ usw. die Werte von $r$ an diesen Punkten, mit $\mathrm{d}s'$, $\mathrm{d}s''$, $\mathrm{d}s'''$, $\mathrm{d}s''''$ usw. die entsprechenden Elemente, die der Elementarkegel aus der Oberfläche von $t$ herausschneidet, mit $k'$, $k''$, $k'''$, $k''''$ usw. die Werte von $k$ und mit $\psi'$, $\psi''$, $\psi'''$, $\psi''''$ usw. die Werte von $\psi$ an diesen Elementen, so sieht man leicht, dass
\SourceLeaf{216}%

I. im Fall, dass $O$ innerhalb von $t$ liegt, die Anzahl jener Punkte ungerade ist und die Integration $\int\frac{\mathrm{d}k}{\mathrm{d}r}.\mathrm{d}r$ von $r=0$ bis $r=r'$, dann von $r=r''$ bis $r=r'''$ usw. auszuführen ist. Bezeichnet man also die Dichte in $O$ mit $k^0$, so folgt
\[
\int\frac{\mathrm{d}k}{\mathrm{d}r}.\mathrm{d}r=-k^0+k'-k''+k'''-k''''+\text{ u. s. f.}
\]
Da die Winkel $\psi'$, $\psi''$, $\psi'''$, $\psi''''$ usw. offenbar abwechselnd spitz und stumpf sind, gilt
\[
\begin{aligned}
\mathrm{d}s'.\cos\psi'&=+r'r'\mathrm{d}\sigma\\
\mathrm{d}s''.\cos\psi''&=-r''r''\mathrm{d}\sigma\\
\mathrm{d}s'''.\cos\psi'''&=+r'''r'''\mathrm{d}\sigma\\
\mathrm{d}s''''.\cos\psi''''&=-r''''r''''\mathrm{d}\sigma
\end{aligned}
\]
usw. und damit
\[
\begin{aligned}
\mathrm{d}\sigma\int\frac{\mathrm{d}k}{\mathrm{d}r}.\mathrm{d}r&=-k^0\mathrm{d}\sigma+\frac{k'\cos\psi'}{r'r'}\mathrm{d}s'+\frac{k''\cos\psi''}{r''r''}\mathrm{d}s''+\frac{k'''\cos\psi'''}{r'''r'''}+\text{ u. s. f.}\\
&=-k^0\mathrm{d}\sigma+\sum\frac{k\cos\psi}{rr}\mathrm{d}s
\end{aligned}
\]
wobei über alle $\mathrm{d}s$ summiert wird, die dem Element $\mathrm{d}\sigma$ entsprechen. Durch Integration über sämtliche $\mathrm{d}\sigma$ erhält man also
\[
M=-4\pi k^0+\int\frac{k\cos\psi}{rr}\mathrm{d}s
\]
wobei das Integral über die ganze Oberfläche zu erstrecken ist, oder $M=-4\pi k^0+N$. Folglich gilt
\[
\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}y^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}z^2}=-4\pi k^0
\]

II. Im Fall, dass $O$ außerhalb von $t$ liegt, sind nur diejenigen $\mathrm{d}\sigma$ zu berücksichtigen, für die die Gerade durch $O$ und einen Punkt von $\mathrm{d}\sigma$ das Gebiet $t$ tatsächlich trifft. Die Anzahl der Punkte $O'$, $O''$, $O'''$ usw. ist hier stets gerade, und die Winkel $\psi'$, $\psi''$, $\psi'''$ usw. sind abwechselnd stumpf und spitz, also
\[
\begin{aligned}
\mathrm{d}s'.\cos\psi'&=-r'r'\mathrm{d}\sigma,\\
\mathrm{d}s''.\cos\psi''&=+r''r''\mathrm{d}\sigma,\\
\mathrm{d}s'''\cos\psi'''&=-r'''r'''\mathrm{d}\sigma\text{ u. s. f.}
\end{aligned}
\]
Da hier die Integration $\int\frac{\mathrm{d}k}{\mathrm{d}r}.\mathrm{d}r$ von $r=r'$ bis $r=r''$, dann von $r=r'''$
\SourceLeaf{217}%
bis $r=r''''$ usw. auszuführen ist, ergibt sich
\[
\begin{aligned}
\mathrm{d}\sigma.\int\frac{\mathrm{d}k}{\mathrm{d}r}.\mathrm{d}r&=\frac{k'\cos\psi'}{r'r'}.\mathrm{d}s'+\frac{k''\cos\psi''}{r''r''}.\mathrm{d}s''\\
&\quad{}+\frac{k'''\cos\psi'''}{r'''r'''}.\mathrm{d}s'''+\text{u. s. f.}\\
&=\sum\frac{k\cos\psi}{rr}\mathrm{d}s
\end{aligned}
\]
und nach der zweiten Integration über alle in Betracht kommenden $\mathrm{d}\sigma$
\[
M=\int\frac{k\cos\psi}{rr}\mathrm{d}s=N
\]
also, wie ohnehin bekannt ist,
\[
\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}y^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}z^2}=0
\]

\Article{11}
Obwohl unsere Beweisführung voraussetzt, dass sich die Dichte im \textit{ganzen} Gebiet $t$ stetig ändert, ist diese Bedingung für die Gültigkeit unseres Ergebnisses nicht notwendig. Es genügt, dass sich die Dichte im Punkt $O$ nach allen Richtungen stetig ändert oder dass $O$ innerhalb eines noch so kleinen Gebietes liegt, das diese Bedingung erfüllt. Setzen wir das Potential der in \textit{diesem} Gebiet enthaltenen Masse $=V'$ und das Potential der übrigen, außerhalb davon liegenden Massen $=V''$, so ist das gesamte Potential $V=V'+V''$. Da nach dem vorhergehenden Artikel
\[
\begin{aligned}
\frac{\mathrm{d}\mathrm{d}V'}{\mathrm{d}x^2}+\frac{\mathrm{d}\mathrm{d}V'}{\mathrm{d}y^2}+\frac{\mathrm{d}\mathrm{d}V'}{\mathrm{d}z^2}&=-4\pi k^0\\
\frac{\mathrm{d}\mathrm{d}V''}{\mathrm{d}x^2}+\frac{\mathrm{d}\mathrm{d}V''}{\mathrm{d}y^2}+\frac{\mathrm{d}\mathrm{d}V''}{\mathrm{d}z^2}&=0
\end{aligned}
\]
gilt, folgt
\[
\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}y^2}+\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}z^2}=-4\pi k^0
\]
Fehlt dagegen diese Bedingung im Punkt $O$ und liegt er also auf der Trennfläche zwischen zwei Gebieten, in denen sich die Dichte jeweils für sich stetig ändert, beim Übergang von einem zum anderen aber sprunghaft, so haben dort im Allgemeinen $\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}x^2}$, $\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}y^2}$, $\frac{\mathrm{d}\mathrm{d}V}{\mathrm{d}z^2}$ jeweils zwei verschiedene Werte. Für die Summe dieser Größen gilt dasselbe, was am Ende des 8. Artikels bemerkt wurde.
\SourceLeaf{218}%
\Article{12}
Wie bereits oben bemerkt, beziehen wir auch den idealen Fall in unsere Untersuchungen ein, bei dem die Anziehungs- oder Abstoßungskräfte von den Teilen einer \textit{Fläche} ausgehen sollen. Dabei erlauben wir uns die Darstellung, dass eine wirkende Masse auf der Fläche verteilt sei. Unter der Dichte in einem beliebigen Punkt der Fläche verstehen wir in diesem Fall den Quotienten aus der Masse, die in einem Flächenelement enthalten ist, dem dieser Punkt angehört, und diesem Element. Diese Dichte kann gleichförmig, also in allen Punkten gleich, oder ungleichförmig sein. Im letzteren Fall kann sie sich auf der ganzen Fläche stetig ändern, also in je zwei unendlich nahen Punkten nur unendlich wenig unterscheiden. Oder die Fläche kann in zwei oder mehr Stücke zerfallen, in denen jeweils eine stetige Änderung stattfindet, während sich die Dichte beim Übergang von einem Stück zum anderen sprunghaft ändert. Man kann sich auch eine Verteilung vorstellen, bei der die Dichte in einzelnen Punkten oder Linien unendlich groß wird, obwohl die gesamte Masse endlich bleibt. Der Fläche selbst wird, sofern sie keine Ebene ist, im Allgemeinen eine stetige Krümmung zugeschrieben, wobei Unterbrechungen in einzelnen Punkten (Ecken) oder Linien (Kanten) zugelassen bleiben.

\expandafter\def\csname HistoricalNoteText22\endcsname{Dass das Integral, das das Potential ausdrückt, endlich ist, erkennt man leicht, indem man die Fläche auf ähnliche Weise in Elemente zerlegt, wie es im 15. Artikel geschehen wird. Zugleich wird daraus ersichtlich, dass die Teile der Fläche, die den beiden fraglichen Punkten unendlich nahe liegen, zum ganzen Integral nur unendlich wenig beitragen. Daraus lässt sich das oben Gesagte leicht beweisen.}%
Unter diesen Voraussetzungen erhält das Potential auch in jedem Punkt der Fläche selbst, in dem die Dichte nicht unendlich groß ist, einen bestimmten endlichen Wert. Von diesem kann sich der Wert in einem zweiten Punkt, der ihm auf der Fläche oder außerhalb davon unendlich nahe liegt, nur unendlich wenig unterscheiden\HistoricalNote{22}. Mit anderen Worten ändert sich das Potential entlang jeder Linie stetig, ob sie auf der Fläche selbst liegt oder diese kreuzt.

\Article{13}
Bezeichnet man mit $k$ die Dichte im Flächenelement $\mathrm{d}s$, mit
\SourceLeaf{219}%
$a$, $b$, $c$ die Koordinaten eines zu ihm gehörenden Punktes, mit $r$ dessen Abstand von einem Punkt $O$ mit den Koordinaten $x$, $y$, $z$ und mit $V$ das Potential der in der Fläche enthaltenen Masse am Punkt $O$, so ist $V=\int\frac{k\mathrm{d}s}{r}$, wobei sich das Integral über die ganze Fläche erstreckt. Bezeichnet man schließlich mit $X$, $Y$, $Z$ die ebenso verstandenen Integrale
\[
\int\frac{k(a-x)\mathrm{d}s}{r^3},\quad\int\frac{k(b-y)\mathrm{d}s}{r^3},\quad\int\frac{k(c-z)\mathrm{d}s}{r^3}
\]
so sind $X$, $Y$, $Z$ zwar ganz gleichbedeutend mit $\frac{\mathrm{d}V}{\mathrm{d}x}$, $\frac{\mathrm{d}V}{\mathrm{d}y}$, $\frac{\mathrm{d}V}{\mathrm{d}z}$, solange $O$ außerhalb der Fläche liegt. Genau genommen gilt dies aber nicht mehr, wenn $O$ ein Punkt der Fläche selbst ist. Der Unterschied nimmt je nach dem Winkel, den die Flächennormale mit der betreffenden Koordinatenachse bildet, verschiedene Formen an. Es reicht offensichtlich aus, hier nur das Verhalten in Bezug auf die erste Koordinatenachse anzugeben.

I. Ist dieser Winkel $=0$, so hat in $O$ das Integral $X$ einen bestimmten Wert, $\frac{\mathrm{d}V}{\mathrm{d}x}$ dagegen zwei verschiedene Werte, je nachdem, ob man $\mathrm{d}x$ als positiv oder negativ betrachtet.

II. Ist der Winkel ein rechter, so lässt der Ausdruck für $X$ eine wirkliche Integration nicht zu (da dann eine ähnliche Bemerkung wie in Artikel 7 gilt), während $\frac{\mathrm{d}V}{\mathrm{d}x}$ nur einen bestimmten Wert hat.

III. Ist der Winkel spitz, so verhält sich $X$ wie im zweiten Fall und $\frac{\mathrm{d}V}{\mathrm{d}x}$ wie im ersten.

Weitere besondere Abwandlungen treten ein, wenn die Stetigkeit in $O$ entweder hinsichtlich der Dichte oder der Krümmung unterbrochen ist. Für unseren Hauptzweck ist es jedoch nicht nötig, solche Ausnahmefälle, die nur in einzelnen Linien oder Punkten auftreten können, ausführlich zu behandeln. Bei der näheren Untersuchung werden wir daher annehmen, dass im fraglichen Punkt eine bestimmte endliche Dichte und eine bestimmte Tangentialebene vorliegen.

\Article{14}
Bevor wir die Untersuchung in ihrer Allgemeinheit durchführen, wird es nützlich sein, einen einfachen besonderen Fall zu betrachten. Die Fläche sei ein Stück $A$ einer Kugelfläche, und die Dichte darin sei gleichförmig oder $k$ konstant. Es sind also $V$, $X$ die Werte der Integrale
\SourceLeaf{220}%
\[
\int\frac{k\mathrm{d}s}{r},\quad\int\frac{k(a-x)\mathrm{d}s}{r^3}
\]
über $A$. Bezeichnen wir mit $V'$, $X'$ dieselben Integrale über den übrigen Teil der Kugelfläche $B$ und mit $V^0$, $X^0$ die Integrale über die ganze Kugelfläche, so gilt $V=V^0-V'$, $X=X^0-X'$. Wir wollen außerdem den Radius der Kugel mit $R$ bezeichnen, den Koordinatenursprung in den Mittelpunkt der Kugel legen und $\BareRoot{(xx+yy+zz)}$, also den Abstand des Punktes $O$ vom Mittelpunkt der Kugel, $=\rho$ setzen.

Bekanntlich gilt $V^0=4\pi kR$, wenn $O$ innerhalb der Kugel liegt, dagegen $V^0=\frac{4\pi kRR}{\rho}$, wenn $O$ außerhalb liegt. Auf der Kugelfläche selbst fallen beide Werte zusammen. Der Differentialquotient $\frac{\mathrm{d}V^0}{\mathrm{d}x}$ ist daher innerhalb der Kugel $=0$ und außerhalb $=-\frac{4\pi kRRx}{\rho^3}$. Auf der Kugelfläche selbst gelten jedoch beide Werte zugleich, je nach dem Vorzeichen von $\mathrm{d}x$. Diese beiden Werte sind nur dann gleich, wenn $x=0$ ist, was dem Fall II des vorhergehenden Artikels entspricht.

Der Ausdruck für $X^0$, der innerhalb und außerhalb der Kugel mit $\frac{\mathrm{d}V^0}{\mathrm{d}x}$ gleichbedeutend ist, wird auf der Oberfläche zu einem leeren Zeichen, insofern eine wirkliche Integration unzulässig ist. Ausgenommen ist allein der Fall, in dem für die unendlich nahe liegenden Flächenelemente $a-x$ unendlich klein von höherer Ordnung als $r$ wird, nämlich wenn $y=0$, $z=0$. $x=\pm R$, für welchen Fall die Integration $X^0=\mp2\pi k$ ergibt, also keinen der Werte von $\frac{\mathrm{d}V^0}{\mathrm{d}x}$, sondern deren Mittelwert. Dieser Fall gehört offenbar zu I im vorhergehenden Artikel.

Bedenkt man nun, dass für einen Punkt $O$ auf der Kugeloberfläche innerhalb von $A$ die Größen $X'$ und $\frac{\mathrm{d}V'}{\mathrm{d}x}$ gleichbedeutend sind und bestimmte, sich stetig ändernde Werte haben, so wird deutlich, dass sich $X^0-X'$ und $\frac{\mathrm{d}V^0}{\mathrm{d}x}-\frac{\mathrm{d}V'}{\mathrm{d}x}$, also $X$ und $\frac{\mathrm{d}V}{\mathrm{d}x}$, zueinander genauso verhalten wie $X^0$ und $\frac{\mathrm{d}V^0}{\mathrm{d}x}$. Daraus folgen die im vorhergehenden Artikel aufgestellten Sätze von selbst.

\Article{15}
Für die allgemeinere Untersuchung ist es vorteilhaft, den Koordinatenursprung in einen Punkt $P$ auf der Fläche selbst zu legen und die erste Koordinatenachse senkrecht zur Tangentialebene in $P$ zu wählen.
\SourceLeaf{221}%

Bezeichnen wir mit $\psi$ den Winkel zwischen der Normalen auf ein beliebiges Flächenelement $\mathrm{d}s$ und der ersten Koordinatenachse, so ist $\cos\psi.\mathrm{d}s$ die Projektion von $\mathrm{d}s$ auf die Ebene von $b$ und $c$. Setzen wir
\[
\BareRoot{(bb+cc)}=\rho,\quad b=\rho\cos\theta,\quad c=\rho\sin\theta
\]
so stellt $\rho\mathrm{d}\rho.\mathrm{d}\theta$ ein beliebiges Element dieser Ebene dar, und das entsprechende Flächenelement ist $\mathrm{d}s=\frac{\rho\mathrm{d}\rho.\mathrm{d}\theta}{\cos\psi}$. Das darin enthaltene Massenelement ist also $=h\rho\mathrm{d}\rho.\mathrm{d}\theta$, wenn wir zur Abkürzung $h$ für $\frac{k}{\cos\psi}$ schreiben.

Wir wollen nun untersuchen, inwieweit sich der Wert von $X$ sprunghaft ändert, wenn der Punkt $O$ auf der ersten Koordinatenachse von einer Seite der Fläche auf die andere übergeht oder $x$ von einem negativen zu einem positiven Wert wechselt. Für diese Frage ist es offensichtlich gleichgültig, ob wir die ganze Fläche betrachten oder nur einen beliebig kleinen Teil, der den Punkt $P$ einschließt, da sich der Beitrag des übrigen Flächenteils zum Wert von $X$ stetig ändert. Wir dürfen daher $\rho$ nur von $0$ bis zu einem beliebig kleinen Grenzwert $\rho'$ laufen lassen und voraussetzen, dass sich innerhalb der so begrenzten Fläche $h$ und $\frac{a}{\rho}$ überall stetig ändern. Setzen wir für jeden bestimmten Wert von $\theta$ den Wert des Integrals $\int\frac{h(a-x)\rho\mathrm{d}\rho}{r^3}$ von $\rho=0$ bis $\rho=\rho'$ $=Q$, so wird $X=\int Q\mathrm{d}\theta$, wobei die Integration von $\theta=0$ bis $\theta=2\pi$ zu erstrecken ist.

Nun sind die Werte von $X$ für $x=0$, für ein unendlich kleines positives $x$ und für ein unendlich kleines negatives miteinander zu vergleichen (wobei die beiden anderen Koordinaten $y$, $z$ stets $=0$ angenommen werden). Wir bezeichnen diese drei Werte von $X$ mit $X^0$, $X'$, $X''$ und die entsprechenden Werte von $Q$ mit $Q^0$, $Q'$, $Q''$.

Da $r=\BareRoot{((a-x)^2+\rho\rho)}$, erhält man bei konstantem $\theta$
\[
\mathrm{d}\frac{h(a-x)}{r}=-\frac{h(a-x)\rho\mathrm{d}\rho}{r^3}+\frac{\mathrm{d}h}{\mathrm{d}\rho}.\frac{a-x}{r}.\mathrm{d}\rho+\frac{\mathrm{d}a}{\mathrm{d}\rho}.\frac{h\rho\rho}{r^3}.\mathrm{d}\rho
\]
und folglich
\[
Q=\int\frac{\mathrm{d}h}{\mathrm{d}\rho}.\frac{a-x}{r}.\mathrm{d}\rho+\int\frac{\mathrm{d}a}{\mathrm{d}\rho}.\frac{h\rho\rho}{r^3}.\mathrm{d}\rho-\frac{h'(a'-x)}{r'}+\text{Const.}
\]
wobei beide Integrationen von $\rho=0$ bis $\rho=\rho'$ reichen und die Werte
\SourceLeaf{222}%
von $h,a,r$ für $\rho=\rho'$ mit $h',a',r'$ bezeichnet sind. Als Konstante ist der Wert von $\frac{h(a-x)}{r}$ für $\rho=0$ zu nehmen. Bezeichnet man die Dichte in $P$ mit $k^0$, so ist dieser Wert $=-k^0$ für ein positives $x$ und $=+k^0$ für ein negatives, da für $\rho=0$ offensichtlich $a=0$, $\psi=0$, $h=k^0$, $x=\pm r$ gilt. Im Fall $x=0$ ist dagegen als Konstante der Grenzwert von $\frac{ha}{r}$ bei unendlich abnehmendem $\rho$ zu nehmen. Er ist $=0$, weil $a$ unendlich klein von höherer Ordnung als $r$ wird.

Der Wert des Integrals $\int\frac{\mathrm dh}{\mathrm d\rho}.\frac{a-x}{r}.\mathrm d\rho$ bleibt bis auf einen unendlich kleinen Unterschied derselbe, ob man $x=0$ oder unendlich klein $=\pm\varepsilon$ setzt. Zerlegt man nämlich dieses Integral in
\[
\int_0^\delta\frac{\mathrm dh}{\mathrm d\rho}.\frac{a-x}{r}.\mathrm d\rho+\int_\delta^{\rho'}\frac{\mathrm dh}{\mathrm d\rho}.\frac{a-x}{r}.\mathrm d\rho
\]
so gilt die Behauptung offensichtlich für den ersten Teil, wenn $\delta$ unendlich klein ist, und für den zweiten, wenn $\frac{\delta}{\varepsilon}$ unendlich groß ist, also für das Ganze, wenn $\delta$ unendlich klein von niedrigerer Ordnung als $\varepsilon$ ist.

Ein ähnlicher Schluss gilt auch für das Integral $\int\frac{\mathrm da}{\mathrm d\rho}.\frac{h\rho\rho}{r^3}.\mathrm d\rho$, wenn die Punkte der Fläche, die einem bestimmten Wert von $\theta$ entsprechen, eine Kurve mit messbarer Krümmung in $P$ bilden, sodass $\frac{a}{\rho\rho}$ im hier betrachteten Gebiet einen endlichen, sich stetig ändernden Wert hat. Bezeichnet man diesen Wert mit $A$, so wird
\[
\frac{\mathrm da}{\mathrm d\rho}=2A\rho+\frac{\mathrm dA}{\mathrm d\rho}.\rho\rho
\]
und das Integral zerfällt in die folgenden zwei
\[
\int\frac{2\rho^3Ah\mathrm d\rho}{r^3}+\int\frac{\mathrm dA}{\mathrm d\rho}.\frac{\rho^4}{r^3}h\mathrm d\rho
\]
für die beide die Gültigkeit der obigen Schlussweise unmittelbar einleuchtet.

Schließlich sind auch die Werte von $\frac{h'(a'-x)}{r'}$ für alle drei Werte von $x$ bis auf unendlich kleine Unterschiede offensichtlich gleich.

Daraus folgt also, dass $Q'+k^0$, $Q^0$, $Q''-k^0$ bis auf unendlich kleine Unterschiede gleich sind. Dasselbe gilt demnach auch für
\[
\int(Q'+k^0)\mathrm d\theta,\quad\int Q^0\mathrm d\theta,\quad\int(Q''-k^0)\mathrm d\theta
\]
oder für die Größen
\[
X'+2\pi k^0,\quad X^0,\quad X''-2\pi k^0
\]

\SourceLeaf{223}%
Diesen wichtigen Satz kann man auch so ausdrücken. Der Grenzwert von $X$ bei unendlich abnehmendem positivem $x$ ist $X^0-2\pi k^0$, bei unendlich abnehmendem negativem $x$ dagegen $X^0+2\pi k^0$. Mit anderen Worten, $X$ ändert sich zweimal sprunghaft um $-2\pi k^0$, wenn $x$ von einem negativen zu einem positiven Wert übergeht, das erste Mal, wenn $x$ den Wert $0$ erreicht, und das zweite Mal, wenn es ihn überschreitet.

\Article{16}
Im Beweis des vorhergehenden Artikels wird vorausgesetzt, dass die Schnitte der Fläche mit den durch die erste Koordinatenachse gelegten Ebenen in $P$ eine messbare Krümmung haben. Unser Ergebnis gilt aber mit einer einzigen Ausnahme auch dann noch, wenn die Krümmung in $P$ unendlich groß ist. Dass $\frac a\rho$ für unendlich kleines $\rho$ selbst unendlich klein werden muss, folgt schon aus der Voraussetzung, dass die Fläche in $P$ eine bestimmte Tangentialebene hat. Die beiden Größen sind jedoch nur dann von gleicher Ordnung, wenn der Krümmungsradius endlich ist. Bei einem unendlich kleinen Krümmungsradius ist $\frac a\rho$ dagegen von niedrigerer Ordnung als $\rho$. Wir werden nun zeigen, dass unsere Ergebnisse auch im letzteren Fall gültig bleiben, sofern die Ordnungen beider Größen \textit{vergleichbar} sind.

Nehmen wir also an, dass $\frac a\rho$ von derselben Ordnung ist wie $\rho^\mu$, wobei $\mu$ einen endlichen positiven Exponenten bezeichnet. Dann ist $\frac{a}{\rho^{1+\mu}}$ eine endliche Größe, die sich im betrachteten Gebiet stetig ändert und die wir mit $B$ bezeichnen wollen. Das Integral $\int\frac{\mathrm da}{\mathrm d\rho}.\frac{h\rho\rho}{r^3}\mathrm d\rho$ zerfällt also in die folgenden beiden Integrale
\[
\int\frac{(1+\mu)\rho^{2+\mu}hB\mathrm d\rho}{r^3}+\int\frac{\rho^{3+\mu}}{r^3}.\frac{\mathrm dB}{\mathrm d\rho}.h\mathrm d\rho
\]
Auf das zweite Integral lassen sich die Schlüsse des vorhergehenden Artikels unmittelbar anwenden, auf das erste nach einer kleinen Umformung. Setzt man nämlich $\frac1\mu=m$, $\rho^\mu=\sigma$ oder $\rho=\sigma^m$, so wird dieses Integral
\[
=(m+1)\int\frac{Bh\sigma^{3m}\mathrm d\sigma}{(\sigma^{2m}+(a-x)^2)^{\frac32}}
\]
Auch dieses Integral hat offensichtlich nur einen unendlich kleinen Wert, solange die Integration nur von $0$ bis zu einem unendlich kleinen Wert von $\sigma$ reicht. Für jeden endlichen Wert von $\sigma$ hingegen hat der Koeffizient
\SourceLeaf{224}%
von $\mathrm d\sigma$ bis auf einen unendlich kleinen Unterschied denselben Wert, ob man $x=0$ oder unendlich klein annimmt. Das gilt also auch für das ganze Integral, wenn man von $\sigma=0$ bis $\sigma=\BareRoot[m]{\rho'}$ integriert.

Unsere Schlüsse verlieren nur in einem einzigen Fall ihre Gültigkeit, nämlich wenn $\frac a\rho$ mit keiner Potenz von $\rho$ mehr von gleicher Ordnung ist, etwa wenn $\frac a\rho$ von derselben Ordnung wäre wie $\frac{1}{\log\frac1\rho}$. In diesem Fall würde $Q$ bei unendlicher Annäherung des Punktes $O$ an die Fläche über jede Grenze wachsen. Dasselbe würde auch für $X$ gelten, wenn dieses Verhalten bei allen Werten von $\theta$ aufträte und nicht nur bei einem oder einigen. Wir brauchen das hier jedoch nicht weiter auszuführen, da wir diesen singulären Fall ohne Nachteil ganz aus unserer Untersuchung ausschließen können.

\Article{17}
Wir betrachten nun unter denselben Voraussetzungen und mit denselben Bezeichnungen wie in Artikel 15 die Größe $Y$, von der $\frac{hb\mathrm db.\mathrm dc}{r^3}$ ein beliebiges Element ist. Da $r=\BareRoot{(bb+cc+(a-x)^2)}$, gilt
\[
\frac{\mathrm d\frac hr}{\mathrm db}=-\frac{hb}{r^3}+\frac1r.\frac{\mathrm dh}{\mathrm db}-\frac{h(a-x)}{r^3}.\frac{\mathrm da}{\mathrm db}
\]
wenn $c$ konstant gehalten wird. Die erste Integration unter dieser Voraussetzung ergibt daher
\[
\int\frac{hb\mathrm db}{r^3}=\frac{h^*}{r^*}-\frac{h^{**}}{r^{**}}+\int\frac1r.\frac{\mathrm dh}{\mathrm db}.\mathrm db-\int\frac{h(a-x)}{r^3}.\frac{\mathrm da}{\mathrm db}.\mathrm db
\]
wobei die Integrationen vom kleinsten bis zum größten Wert von $b$ für jeden bestimmten Wert von $c$ reichen und mit $h^*,r^*,h^{**},r^{**}$ die zu diesen Grenzen gehörenden Werte von $h$ und $r$ bezeichnet sind, Schreiben wir zur Abkürzung
\[
\frac{h^*}{r^*}-\frac{h^{**}}{r^{**}}=T,\quad\frac\rho r.\frac{\mathrm dh}{\mathrm db}-\frac{h(a-x)\rho}{r^3}.\frac{\mathrm da}{\mathrm db}=U
\]
so ergibt sich
\[
Y=\int T\mathrm dc+\iint\frac U\rho.\mathrm db.\mathrm dc
\]
\SourceLeaf{225}%
wobei die Integration nach $c$ vom kleinsten Wert dieser Koordinate auf der Fläche bis zum größten reichen muss. Im Doppelintegral stellt $\mathrm db.\mathrm dc$ die Projektion eines beliebigen Flächenelements auf die Ebene der Koordinaten $b,c$ dar. Man kann dafür also auch $\rho\mathrm d\rho.\mathrm d\theta$ schreiben. Damit ergibt sich
\[
Y=\int T\mathrm dc+\iint U\mathrm d\rho.\mathrm d\theta
\]
wobei im Doppelintegral von $\rho=0$ bis $\rho=\rho'$ und von $\theta=0$ bis $\theta=2\pi$ zu integrieren ist. Mit ähnlichen Überlegungen wie in Artikel 15 erkennt man leicht, dass dieser Ausdruck bis auf unendlich kleine Unterschiede denselben Wert annimmt, ob man $x=0$ oder unendlich klein ansetzt. Mit anderen Worten hat der Wert von $Y$ bei unendlich klein werdenden positiven und negativen Werten von $x$ denselben Grenzwert. Das ist genau der Wert der obigen Formel, wenn man darin $x=0$ setzt. Entsprechend wollen wir diesen Wert mit $Y^0$ bezeichnen. Dabei ist jedoch zu beachten, dass man ihn nicht \textit{den} Wert von $\int\frac{kb\mathrm ds}{r^3}$ für $x=0$ nennen darf (da dieser Ausdruck für $x=0$ keine wirkliche Integration zulässt). Es ist nur \textit{ein} Wert dieses Integrals, nämlich derjenige, der sich bei der oben verwendeten Reihenfolge der Integration ergibt.

Dieses Ergebnis bedarf ähnlich wie in Artikel 16 einer Einschränkung im singulären Fall, dass die Krümmungsradien im Punkt $P$ unendlich klein sind, ebenso wenn dort $\frac{\mathrm dh}{\mathrm db}$ unendlich groß wird. Für unseren Zweck ist es jedoch nicht nötig, diese Ausnahmefälle eigens zu betrachten. Sie können nur in einzelnen Punkten oder Linien auftreten (also nicht innerhalb von Teilen der Fläche, sondern nur an deren Grenzen).

Schließlich ist unmittelbar klar, dass sich die Größe $Z$ oder das Integral $\int\frac{kc\mathrm ds}{r^3}$ genauso verhält wie $Y$. Nähert sich der Punkt $O$ auf der ersten Koordinatenachse dem Punkt $P$ bis auf einen unendlich kleinen Abstand, so hat dieses Integral denselben Grenzwert $Z^0$, ob die Annäherung von der positiven oder der negativen Seite erfolgt. Dieser Grenzwert ist zugleich der Wert von $\iint\frac{hc\mathrm dc.\mathrm db}{r^3}$ für $x=0$, wenn man zuerst nach $c$ integriert.

\SourceLeaf{226}%

\Article{18}
Bedenken wir nun, dass die Größen $\frac{\mathrm dV}{\mathrm dx}$, $\frac{\mathrm dV}{\mathrm dy}$, $\frac{\mathrm dV}{\mathrm dz}$ an allen Punkten des Raumes außerhalb der Fläche selbst uneingeschränkt mit $X,Y,Z$ übereinstimmen und dass sich $V$ überall stetig ändert. Dann folgt aus den Ergebnissen des vorhergehenden Artikels leicht, dass sich in unendlich kleinem Abstand von $P$, also für unendlich kleine Werte von $x,y,z$, der Wert von $V$ bis auf unendlich kleine Größen höherer Ordnung ausdrücken lässt durch
\[
V^0+x(X^0-2\pi k^0)+yY^0+zZ^0
\]
wenn $x$ positiv ist, oder durch
\[
V^0+x(X^0+2\pi k^0)+yY^0+zZ^0
\]
wenn $x$ negativ ist. Dabei bezeichnet $V^0$ den Wert von $V$ im Punkt $P$ selbst, also für $x=0$, $y=0$, $z=0$. Betrachten wir also die Werte von $V$ auf einer Geraden durch $P$, die mit den drei Koordinatenachsen die Winkel $A,B,C$ bildet. Wir bezeichnen mit $t$ ein beliebiges Stück dieser Geraden und mit $t^0$ den Wert von $t$ im Punkt $P$. Ist $t-t^0$ unendlich klein, so gilt bis auf eine unendlich kleine Größe höherer Ordnung
\[
V=V^0+(t-t^0)(X^0\cos A+Y^0\cos B+Z^0\cos C\mp2\pi k^0\cos A)
\]
wobei das obere Zeichen für positive und das untere für negative Werte von $(t-t^0)\cos A$ gilt. Anders gesagt hat $\frac{\mathrm dV}{\mathrm dt}$ im Punkt $P$ für einen spitzen Winkel $A$ zwei verschiedene Werte, nämlich
\[
\begin{gathered}
X^0\cos A+Y^0\cos B+Z^0\cos C-2\pi k^0\cos A\text{ und}\\
X^0\cos A+Y^0\cos B+Z^0\cos C+2\pi k^0\cos A
\end{gathered}
\]
je nachdem, ob man $\mathrm dt$ als positiv oder negativ ansieht. Ist $A$ ein rechter Winkel, sodass die Gerade die Fläche nur berührt, so fallen beide Ausdrücke zusammen, und es ergibt sich
\[
\frac{\mathrm dV}{\mathrm dt}=Y^0\cos B+Z^0\cos C
\]
\begin{center}*\qquad\qquad*\\{}*\end{center}

\SourceLeaf{227}%
Die bisher vorgetragenen Sätze sind ihrem wesentlichen Inhalt nach zwar nicht neu, durften aber um des Zusammenhangs willen. als notwendige Vorbereitungen für die folgenden Untersuchungen nicht übergangen werden, in. denen eine Reihe neuer Lehrsätze entwickelt werden wird.

\Article{19}
Es sei $V$ das Potential eines Systems von Massen $M',M'',M'''\ldots$ in den Punkten $P',P'',P'''\ldots$. Ferner sei $v$ das Potential eines zweiten Systems von Massen $m',m'',m'''\ldots$ in den Punkten $p',p'',p'''\ldots$. Es seien weiter $V',V'',V'''\ldots$ die Werte von $V$ in den letzteren Punkten und $v',v'',v'''\ldots$ die Werte von $v$ in den Punkten $P',P'',P'''\ldots$ Dann gilt die Gleichung
\[
M'v'+M''v''+M'''v'''+\text{u. s. f.}=m'V'+m''V''+m'''V'''+\text{u. s. f.}
\]
die sich auch als $\sum Mv=\sum mV$ schreiben lässt, wobei $M$ eine beliebige Masse des ersten und $m$ eine beliebige Masse des zweiten Systems bezeichnet. Tatsächlich ist sowohl $\sum Mv$ als auch $\sum mV$ die Summe aller Kombinationen $\frac{Mm}{\rho}$, wenn $\rho$ den Abstand zwischen den Punkten bezeichnet, in denen sich die betreffenden Massen $M,m$ befinden.

Sind die Massen des einen Systems oder beider Systeme stetig auf Linien, auf Flächen oder in räumlichen Gebieten verteilt und nicht an einzelnen Punkten konzentriert, so bleibt die obige Gleichung gültig, wenn man an die Stelle der Summe das entsprechende Integral setzt.

Ist also zum Beispiel das zweite Massensystem so auf einer Fläche verteilt, dass auf das Flächenelement $\mathrm ds$ die Masse $k\mathrm ds$ entfällt, so gilt $\sum Mv=\int kV\mathrm ds$. Gilt Entsprechendes auch für das erste System, sodass das Flächenelement $\mathrm dS$ die Masse $K\mathrm dS$ enthält, so ergibt sich $\int Kv\mathrm dS=\int kV\mathrm ds$. Für den letzten Fall ist es wichtig zu beachten, dass diese Gleichung auch dann noch gilt, wenn beide Flächen zusammenfallen. Der Kürze wegen wollen wir hier nur die wesentlichen Schritte andeuten, mit denen sich diese Erweiterung des Satzes streng begründen lässt. Es ist nämlich nicht schwer zu zeigen, dass diese beiden Integrale, soweit sie sich auf ein und dieselbe Fläche beziehen, die Grenzwerte der Integrale für zwei getrennte Flächen
\SourceLeaf{228}%
sind, wenn man deren Abstand unendlich klein werden lässt. Dazu braucht man die beiden Flächen nur gleich und parallel anzunehmen. Unmittelbar einleuchtend ist dieses Beweisverfahren allerdings nur, wenn die gegebene Fläche so beschaffen ist, dass die Normalen in allen ihren Punkten mit ein und derselben Geraden spitze Winkel bilden. Bei einer Fläche, die diese Bedingung nicht erfüllt (wie stets bei einer geschlossenen Fläche), muss man die Fläche zunächst in zwei oder mehrere Teile zerlegen, die diese Bedingung jeweils erfüllen. So lässt sich dieser Fall leicht auf den vorherigen zurückführen.

\Article{20}
Wenden wir den Satz des vorhergehenden Artikels auf den Fall an, dass das zweite Massensystem mit gleichmäßiger Dichte $k=1$ auf einer Kugelfläche mit Radius $=R$ verteilt ist. Dann ist das daraus entstehende Potential $v$ im Inneren der Kugel konstant $=4\pi R$. An jedem Punkt außerhalb der Kugel mit Abstand $=r$ vom Mittelpunkt gilt $v=\frac{4\pi RR}{r}$. Das ist ebenso groß wie das Potential im Mittelpunkt, das von einer in jenem Punkt angenommenen Masse $4\pi RR$ herrührt. Auf der Kugeloberfläche fallen beide Werte von $v$ zusammen. Liegt also das erste Massensystem ganz im Inneren der Kugel, so ist $\sum Mv$ äqual dem Produkt aus der Gesamtmasse dieses Systems und $4\pi R$. Liegt jenes Massensystem ganz außerhalb der Kugel, so ist $\sum Mv$ äqual dem Produkt aus dem Potential dieser Masse im Kugelmittelpunkt und $4\pi RR$. Ist schließlich das erste Massensystem stetig auf der Kugeloberfläche verteilt, so kann man für $\int Kv\mathrm dS$ beide Ausdrücke gleichermaßen verwenden. Daraus folgt der folgende Lehrsatz.

\textsc{Lehrsatz.} Bezeichnet $V$ das Potential einer beliebig verteilten Masse in einem Element einer Kugelfläche mit Radius $R$, das wir mit $\mathrm ds$ bezeichnen, so ergibt die Integration über die ganze Kugelfläche
\[
\int V\mathrm ds=4\pi(RM^0+RRV^0)
\]
wenn $M^0$ die gesamte im Inneren der Kugel befindliche Masse und $V^0$ das Potential der außerhalb liegenden Masse im Kugelmittelpunkt bezeichnet. Dabei kann man die Massen, die etwa stetig auf der Kugeloberfläche verteilt sind, nach Belieben den äußeren oder den inneren Massen zuordnen.

\SourceLeaf{229}%
\Article{21}
\textsc{Lehrsatz.} Das Potential $V$ von Massen, die sämtlich außerhalb eines zusammenhängenden Gebiets liegen, kann nicht in einem Teil dieses Gebiets einen konstanten Wert und zugleich in einem anderen Teil desselben Gebiets einen anderen Wert haben.

\textit{Beweis.} Nehmen wir an, das Potential sei in jedem Punkt des Gebiets $A$ konstant $=a$ und in jedem Punkt eines anderen, an $A$ grenzenden und keine Masse enthaltenden Gebiets $B$ (algebraisch) größer als $a$. Man konstruiere eine Kugel, die zu einem Teil in $B$ und mit ihrem übrigen Teil samt dem Mittelpunkt in $A$ liegt. Eine solche Konstruktion ist stets möglich. Ist nun $R$ der Radius dieser Kugel und $\mathrm ds$ ein beliebiges Element ihrer Oberfläche, so gilt nach dem Lehrsatz des vorhergehenden Artikels $\int V\mathrm ds=4\pi RRa$ und $\int(V-a)\mathrm ds=0$. Das ist unmöglich, denn für den in $A$ liegenden Teil der Oberfläche gilt $V-a=0$, und für den übrigen Teil ist die Differenz nach Voraussetzung nicht $=0$, sondern positiv.

Ganz entsprechend sieht man, dass es unmöglich ist, dass in allen Punkten eines an $A$ grenzenden Gebiets $V$ kleiner als $a$ ist.

Mindestens einer dieser beiden Fälle müsste aber offenbar eintreten, wenn unser Lehrsatz falsch wäre.

Dieser Lehrsatz enthält die folgenden beiden Aussagen.

I. Umschließt das Gebiet, in dem sich die Massen befinden, schalenförmig ein massenleeres Gebiet und hat das Potential in einem Teil dieses eingeschlossenen Gebiets einen konstanten Wert, so gilt dieser Wert für alle Punkte des gesamten eingeschlossenen Gebiets.

II. Hat das Potential der in einem endlichen Gebiet eingeschlossenen Massen in irgendeinem Teil des äußeren Gebiets einen konstanten Wert, so gilt dieser Wert für das gesamte unendliche äußere Gebiet.

Zugleich sieht man leicht, dass der konstante Wert des Potentials in diesem zweiten Fall nur $0$ sein kann. Bezeichnet man nämlich mit $M$ die Summe aller Massen, wenn sie sämtlich dasselbe Vorzeichen haben, oder andernfalls nur die Summe der positiven oder der negativen Massen, je nachdem, welche von beiden überwiegen, so ist das Potential in einem Punkt mit Abstand $=r$ vom nächsten Massenelement jedenfalls, abso%
\SourceLeaf{230}%
lut genommen, kleiner als $\frac Mr$. Dieser Bruch kann im äußeren Gebiet offenbar kleiner als jede vorgegebene Größe werden.

\Article{22}
\textsc{Lehrsatz.} Es sei $\mathrm ds$ das Element einer Fläche, die ein zusammenhängendes endliches Gebiet begrenzt, und $P$ die Kraft, die beliebig verteilte Massen in $\mathrm ds$ in der zur Fläche normalen Richtung ausüben. Dabei gilt eine nach innen oder außen gerichtete Kraft als positiv, je nachdem, ob anziehende oder abstoßende Massen als positiv gelten. Dann ist das über die ganze Fläche erstreckte Integral $\int P\mathrm ds$ $=4\pi M+2\pi M'$, wobei $M$ die Summe der im Inneren des Gebiets befindlichen Massen bezeichnet und $M'$ die Summe der stetig auf der Oberfläche verteilten Massen.

\textit{Beweis.} Bezeichnet man mit $U\mathrm d\mu$ den Anteil von $P$, der vom Massenelement $\mathrm d\mu$ herrührt, mit $r$ den Abstand des Elements $\mathrm d\mu$ von $\mathrm ds$ und mit $u$ den Winkel, den die nach innen gerichtete Normale in $\mathrm ds$ mit $r$ bildet, so gilt $U=\frac{\cos u}{rr}$. Für jedes bestimmte $\mathrm d\mu$ gilt aber nach einem in Artikel 6 der \textit{Theoria Attractionis corporum sphaeroidicorum ellipticorum} bewiesenen Lehrsatz $\int\frac{\cos u}{rr}.\mathrm ds=0$, $2\pi$ oder $4\pi$, je nachdem, ob $\mathrm d\mu$ außerhalb des von der Fläche begrenzten Gebiets, in der Fläche selbst oder innerhalb jenes Gebiets liegt. Da nun $\int P\mathrm ds$ die Summe aller Beiträge $\mathrm d\mu.\int U\mathrm ds$ ist, folgt unser Lehrsatz unmittelbar.

Zu dem hier verwendeten Hilfssatz ist noch zu bemerken, dass er in der Form, in der er an der angeführten Stelle ausgesprochen ist, für einen besonderen Fall einer Abänderung bedarf. Es bezeichnet nämlich $r$ den Abstand eines \textit{gegebenen Punktes} vom Element $\mathrm ds$. Liegt dieser Punkt in der Fläche selbst, so gilt die Formel $\int\frac{\cos u}{rr}.\mathrm ds=2\pi$ nur, wenn die Krümmung der Fläche in diesem Punkt stetig ist. Diese Stetigkeit ist jedoch unterbrochen, wenn der Punkt auf einer Kante oder an einer Ecke liegt. Dann ist anstelle von $2\pi$ der Flächeninhalt der Figur einzusetzen, die alle von diesem Punkt ausgehenden und die Fläche berührenden Geraden aus einer Kugeloberfläche mit Radius $1$ um diesen Punkt als Mittelpunkt ausschneiden. Da solche Ausnahmefälle jedoch nur Linien oder Punkte betreffen, also keine \textit{Teile} der Fläche, sondern nur Scheidungs%
\SourceLeaf{231}%
grenzen zwischen Teilen, hat dies auf die hier gemachte Anwendung des Hilfssatzes offenbar keinerlei Einfluss.

\Article{23}
Wir legen durch jeden Punkt der Fläche eine Normale und bezeichnen mit $p$ den Abstand eines beliebigen Punktes auf dieser Normalen von ihrem in der Fläche selbst liegenden Ursprung. Auf der inneren Seite der Fläche gilt der Abstand als positiv. Das Potential $V$ der Massen lässt sich als Funktion von $p$ und zwei weiteren veränderlichen Größen auffassen, die die einzelnen Punkte der Fläche auf irgendeine Weise voneinander unterscheiden. Ebenso verhält es sich mit der partiellen Ableitung $\frac{\mathrm dV}{\mathrm dp}$, deren Wert hier aber nur für Punkte in der Fläche selbst, also für $p=0$, betrachtet werden soll. Diese Ableitung ist mit $P$ völlig gleichbedeutend, wenn sich Massen nur im inneren Gebiet, nur im äußeren oder in beiden befinden und keine Masse auf der Fläche selbst verteilt ist. Dann gilt
\[
\int\frac{\mathrm dV}{\mathrm dp}.\mathrm ds=4\pi M
\]
Ist dagegen die ganze Masse allein auf der Fläche selbst verteilt, sodass das Element $\mathrm ds$ die Masse $k\mathrm ds$ enthält, so sind $\frac{\mathrm dV}{\mathrm dp}$ und $P$ nicht mehr gleichbedeutend. Die letztere Größe hat hier in Bezug auf $p$ offenbar dieselbe Bedeutung wie $X^0$ in Bezug auf $x$ in Artikel 15. Die Ableitung $\frac{\mathrm dV}{\mathrm dp}$ hat dagegen zwei verschiedene Werte, nämlich $P-2\pi k$ und $P+2\pi k$, je nachdem, ob $\mathrm dp$ als positiv oder negativ betrachtet wird. Nun ist $\int k\mathrm ds$ offensichtlich gleich der gesamten auf der Fläche verteilten Masse $M'$, und nach dem Lehrsatz des vorhergehenden Artikels gilt $\int P\mathrm ds=2\pi M'$. Damit erhält man
\[
\int\frac{\mathrm dV}{\mathrm dp}.\mathrm ds=0\quad\text{oder}\quad\int\frac{\mathrm dV}{\mathrm dp}.\mathrm ds=4\pi M'
\]
je nachdem, ob man für $\frac{\mathrm dV}{\mathrm dp}$ überall den auf der inneren oder den auf der äußeren Seite der Fläche geltenden Wert versteht. Das Integral $\int\frac{\mathrm dV}{\mathrm dp}.\mathrm ds$ verhält sich also im ersten Fall genauso, als gehörte die Masse $M'$ zum äußeren Gebiet, und im zweiten Fall, als gehörte sie zum inneren.

Bei beliebig verteilten Massen gilt daher die Gleichung
\[
\int\frac{\mathrm dV}{\mathrm dp}.\mathrm ds=4\pi M
\]
\SourceLeaf{232}allgemein in dem Sinne, dass $M$ die im inneren Gebiet enthaltene Masse bezeichnet. Dabei sind Massen, die etwa auf der Oberfläche selbst stetig verteilt sind, zu den inneren Massen zu zählen oder von ihnen auszuschließen, je nachdem, ob man für $\frac{\mathrm dV}{\mathrm dp}$ den auf die Außenseite oder den auf die Innenseite bezogenen Wert gewählt hat.

Sind demnach im Inneren des Gebiets gar keine Massen enthalten und versteht man unter $\frac{\mathrm dV}{\mathrm dp}$ stets den auf die Innenseite bezogenen Wert, so gilt
\[
\int\frac{\mathrm dV}{\mathrm dp}.\mathrm ds=0
\]
\Article{24}
Wir gehen von denselben Voraussetzungen aus wie am Ende des vorhergehenden Artikels und bezeichnen das betrachtete Gebiet mit $T$. In seinem Element $\mathrm dT$ bezeichnen wir die gesamte Kraft, die von Massen außerhalb des Gebiets oder von stetig auf der Oberfläche verteilten Massen herrührt, mit $q$. Damit erhalten wir den folgenden wichtigen Lehrsatz.

\textsc{Lehrsatz.} Es gilt
\[
\int V\frac{\mathrm dV}{\mathrm dp}.\mathrm ds=-\int qq\,\mathrm dT
\]
wenn das erste Integral über die ganze Fläche und das zweite über das ganze Gebiet $T$ erstreckt wird.

\textit{Beweis.} Wir führen rechtwinklige Koordinaten $x,y,z$ ein und betrachten zunächst eine zur $x$-Achse parallele Gerade, die das Gebiet $T$ schneidet. Dabei haben $y,z$ konstante Werte. Aus der Identität
\[
\frac{\mathrm d}{\mathrm dx}(V\frac{\mathrm dV}{\mathrm dx})=(\frac{\mathrm dV}{\mathrm dx})^2+V\frac{\mathrm d\mathrm dV}{\mathrm dx^2}
\]
folgt, dass das Integral
\[
\int((\frac{\mathrm dV}{\mathrm dx})^2+V\frac{\mathrm d\mathrm dV}{\mathrm dx^2})\,\mathrm dx
\]
über das innerhalb von $T$ liegende Stück der Geraden gleich der Differenz der beiden Werte von $V\frac{\mathrm dV}{\mathrm dx}$ am Anfangs- und Endpunkt ist, sofern die Gerade die Grenzfläche nur zweimal schneidet. Allgemein ist es $=\sum\varepsilon V\frac{\mathrm dV}{\mathrm dx}$, wobei für $V\frac{\mathrm dV}{\mathrm dx}$ die einzelnen Werte an den ver\SourceLeaf{233}schiedenen Schnittpunkten einzusetzen sind und $\varepsilon$ an den ungeraden Schnittpunkten (am ersten, dritten usw.) $=-1$ und an den geraden $=+1$ ist. Betrachten wir weiter längs dieser Geraden das prismatische Gebiet, dessen Querschnitt das Rechteck $\mathrm dy.\mathrm dz$ und dessen Element somit $\mathrm dx.\mathrm dy.\mathrm dz$ ist, so ist das Integral
\[
\int((\frac{\mathrm dV}{\mathrm dx})^2+V\frac{\mathrm d\mathrm dV}{\mathrm dx^2})\,\mathrm dT
\]
über den in diesem Prisma liegenden Teil von $T$ $=\sum\varepsilon V\frac{\mathrm dV}{\mathrm dx}.\mathrm dy.\mathrm dz$. Dieses Prisma schneidet aus der Grenzfläche zwei oder allgemein eine gerade Anzahl von Stücken aus. Bezeichnen wir jedes dieser Stücke mit $\mathrm ds$ und mit $\xi$ den Winkel zwischen der $x$-Achse und der nach innen gerichteten Normalen auf $\mathrm ds$, so gilt $\mathrm dy.\mathrm dz=\pm\cos\xi.\mathrm ds$, wobei das obere Zeichen für die ungeraden und das untere für die geraden Schnittpunkte genommen wird. Das obige Integral wird folglich
\[
=-\sum V\frac{\mathrm dV}{\mathrm dx}.\cos\xi.\mathrm ds
\]
wobei sich die Summe über sämtliche betreffenden Flächenelemente erstreckt. Zerlegt man nun das ganze Gebiet $T$ in solche prismatischen Elemente, so füllen auch alle zugehörigen Stücke der Fläche diese ganz aus. Somit gilt
\[
\int((\frac{\mathrm dV}{\mathrm dx})^2+V\frac{\mathrm d\mathrm dV}{\mathrm dx^2})\,\mathrm dT=-\int V\frac{\mathrm dV}{\mathrm dx}.\cos\xi.\mathrm ds
\]
wobei sich die erste Integration über das ganze Gebiet $T$ und die zweite über die ganze Fläche erstreckt. Offenbar ist nun $\cos\xi$ gleich der partiellen Ableitung $\frac{\mathrm dx}{\mathrm dp}$, denn $p$ hat die in Artikel 23 festgelegte Bedeutung, und $x$ lässt sich als Funktion von $p$ und zwei weiteren veränderlichen Größen auffassen, die die einzelnen Punkte der Fläche voneinander unterscheiden. Folglich gilt
\[
\int((\frac{\mathrm dV}{\mathrm dx})^2+V\frac{\mathrm d\mathrm dV}{\mathrm dx^2}).\mathrm dT=-\int V\frac{\mathrm dV}{\mathrm dx}.\frac{\mathrm dx}{\mathrm dp}.\mathrm ds
\]
Es ist außerdem unmittelbar klar, dass, wenn die Fläche selbst Massen enthält und $\frac{\mathrm dV}{\mathrm dx}$ somit zwei verschiedene Werte hat, hier immer der auf das innere Gebiet bezogene Wert gemeint ist.

Mit ganz ähnlichen Überlegungen findet man
\SourceLeaf{234}\[
\begin{gathered}
\int((\frac{\mathrm dV}{\mathrm dy})^2+V\frac{\mathrm d\mathrm dV}{\mathrm dy^2})\,\mathrm dT=-\int V\frac{\mathrm dV}{\mathrm dy}.\frac{\mathrm dy}{\mathrm dp}.\mathrm ds\\
\int((\frac{\mathrm dV}{\mathrm dz})^2+V\frac{\mathrm d\mathrm dV}{\mathrm dz^2})\,\mathrm dT=-\int V\frac{\mathrm dV}{\mathrm dz}.\frac{\mathrm dz}{\mathrm dp}.\mathrm ds
\end{gathered}
\]

Addiert man nun diese drei Gleichungen und beachtet, dass im Gebiet $T$
\[
\begin{gathered}
\frac{\mathrm d\mathrm dV}{\mathrm dx^2}+\frac{\mathrm d\mathrm dV}{\mathrm dy^2}+\frac{\mathrm d\mathrm dV}{\mathrm dz^2}=0\\
(\frac{\mathrm dV}{\mathrm dx})^2+(\frac{\mathrm dV}{\mathrm dy})^2+(\frac{\mathrm dV}{\mathrm dz})^2=qq
\end{gathered}
\]
und an der Grenzfläche
\[
\frac{\mathrm dV}{\mathrm dx}.\frac{\mathrm dx}{\mathrm dp}+\frac{\mathrm dV}{\mathrm dy}.\frac{\mathrm dy}{\mathrm dp}+\frac{\mathrm dV}{\mathrm dz}.\frac{\mathrm dz}{\mathrm dp}=\frac{\mathrm dV}{\mathrm dp}
\]
gilt, so erhält man $\int qq\,\mathrm dT=-\int V.\frac{\mathrm dV}{\mathrm dp}.\mathrm ds$, also unseren Lehrsatz selbst. Zieht man auch den letzten Satz des vorhergehenden Artikels heran, lässt er sich noch allgemeiner so ausdrücken
\[
\int qq\,\mathrm dT=\int(A-V)\frac{\mathrm dV}{\mathrm dp}.\mathrm ds
\]
wobei $A$ eine beliebige Konstante bezeichnet.

\Article{25}
\textsc{Lehrsatz.} Hat das Potential $V$ unter denselben Voraussetzungen wie im vorhergehenden Artikel an allen Punkten der Grenzfläche des Gebiets $T$ denselben Wert, so gilt dieser Wert auch für sämtliche. Punkte des Gebiets selbst, und die Kräfte heben sich im ganzen Gebiet vollständig auf.

\textit{Beweis.} Setzt man im erweiterten Lehrsatz des vorhergehenden Artikels für $A$ den konstanten Randwert des Potentials ein, so gilt offenbar $\int qq\,\mathrm dT=0$. Daher gilt notwendig $q=0$ an jedem Punkt des Gebiets $T$ und somit auch $\frac{\mathrm dV}{\mathrm dx}=0$, $\frac{\mathrm dV}{\mathrm dy}=0$, $\frac{\mathrm dV}{\mathrm dz}=0$. Folglich ist $V$ im ganzen Gebiet $T$ konstant.

\Article{26}
\textsc{Lehrsatz.} Liegen Massen ausschließlich innerhalb des endlichen Gebiets $T$ oder sind sie auch ganz oder teilweise stetig auf des%
\SourceLeaf{235}%
sen Oberfläche $S$ verteilt und hat ihr Potential in allen Punkten von $S$ einen konstanten Wert $=A$, so ist das Potential in jedem Punkt $O$ des unendlichen äußeren Gebiets $T'$

\noindent erstens, wenn $A=0$ gilt, ebenfalls $=0$,

\noindent zweitens, wenn $A$ nicht $=0$ ist, kleiner als $A$ und hat dasselbe Vorzeichen wie $A$.

\textit{Beweis.} I. Zunächst ist zu zeigen, dass das Potential in $O$ keinen Wert außerhalb der Grenzen $0$ und $A$ annehmen kann. Nehmen wir an, das Potential habe in $O$ einen solchen Wert $B$, und bezeichnen wir mit $C$ eine beliebige Größe, die sowohl zwischen $B$ und $0$ als auch zwischen $B$ und $A$ liegt. Lässt man von $O$ in alle Richtungen gerade Linien ausgehen, so gibt es auf jeder einen Punkt $O'$, in dem das Potential $=C$ wird, wobei die ganze Linie $OO'$ im Gebiet $T'$ liegt. Das folgt unmittelbar daraus, dass sich das Potential stetig ändert. Setzt man die gerade Linie hinreichend weit fort, so geht es entweder von $B$ in $A$ über oder nimmt unendlich ab, je nachdem, ob die Linie die Fläche $S$ trifft oder nicht (siehe die Bemerkung am Ende des 21.\ Artikels). Die Gesamtheit aller Punkte $O'$ bildet dann eine geschlossene Fläche. Da das Potential auf ihr konstant $=C$ ist, muss es nach dem Lehrsatz des vorhergehenden Artikels in allen Punkten des von dieser Fläche eingeschlossenen Gebiets denselben Wert haben. In $O$ hat es aber den von $C$ verschiedenen Wert $B$. Die Annahme führt daher notwendig zu einem Widerspruch.

Für den Fall $A=0$ ist unser Lehrsatz damit vollständig bewiesen. Für den zweiten Fall, in dem $A$ nicht $=0$ ist, folgt daraus, dass das Potential in keinem Punkt von $T'$ größer als $A$ sein oder das entgegengesetzte Vorzeichen haben kann.

II. Um unseren Beweis für den zweiten Fall zu vervollständigen, beschreiben wir um $O$ als Mittelpunkt eine Kugeloberfläche mit Radius $R$, der kleiner ist als der geringste Abstand des Punkts $O$ von $S$. Wir zerlegen die Oberfläche in Elemente $\mathrm ds$ und bezeichnen das Potential in jedem Element mit $V$. Das Potential in $O$ bezeichnen wir wieder mit $B$. Nach dem Lehrsatz des 20.\ Artikels ergibt sich dann für das Integral über die ganze Kugeloberfläche
\[
\int V\mathrm ds=4\pi RRB,\quad\text{und folglich}\quad\int(V-B)\mathrm ds=0
\]
\SourceLeaf{236}Diese Gleichheit kann aber nur gelten, wenn entweder $V$ in allen Punkten der Kugeloberfläche konstant $=B$ ist oder $V$ in verschiedenen Teilen der Kugeloberfläche in entgegengesetztem Sinn von $B$ abweicht. Im ersten Fall müsste das Potential nach Art.\ 25 im ganzen Inneren der Kugel und daher nach Art 21 im gesamten unendlichen Gebiet $T'$ konstant und $=0$ sein. Das widerspricht der Annahme, dass es am Rand dieses Gebiets, auf der Fläche $S$, von $0$ verschieden ist, denn von dort aus kann es sich nicht sprunghaft ändern. Der zweite Fall hingegen würde dem unter I: Bewiesenen widersprechen, wenn $B$ entweder $=0$ oder $=A$ wäre. Daher muss $B$ notwendigerweise \textit{zwischen} $0$ und $A$ liegen.

\Article{27}
\textsc{Lehrsatz.} Im Lehrsatz des vorhergehenden Artikels kann der erste Fall, also der Wert $0$ für das konstante Potential $A$, nur eintreten, wenn die Summe aller Massen selbst $=0$ ist. Der zweite Fall kann nur eintreten, wenn diese Summe nicht $=0$ ist.

\textit{Beweis.} Sei $\mathrm ds$ ein Element der Oberfläche einer beliebigen Kugel, die das Gebiet $T$ einschließt, $R$ ihr Radius, $M$ die Summe aller Massen und $V$ ihr Potential in $\mathrm ds$. Nach dem Lehrsatz des 20.\ Artikels gilt für das Integral $\int V\mathrm ds=4\pi RM$. Nach dem vorhergehenden Lehrsatz ist im ersten Fall, also für $A=0$, das Potential $V$ in allen Punkten der Kugeloberfläche $=0$. Im zweiten Fall ist es hingegen kleiner als $A$ und hat dasselbe Vorzeichen. Somit gilt im ersten Fall $4\pi RM=0$, also $M=0$. Im zweiten Fall hingegen müssen $4\pi RM$ und damit auch $M$ dasselbe Vorzeichen wie $A$ haben. Zugleich ergibt sich, dass in diesem zweiten Fall $4\pi RM$ kleiner ist als $\int A\mathrm ds$ oder $4\pi RRA$, mithin $M$ kleiner als $RA$ oder $A$ größer als $\frac{M}{R}$.

Der zweite Teil dieses Lehrsatzes lässt sich zusammen mit dem Lehrsatz des vorhergehenden Artikels offenbar auch folgendermaßen ausdrücken.

Sind Massen in einem von einer geschlossenen Fläche begrenzten Gebiet enthalten oder auch teilweise stetig auf der Fläche selbst verteilt, ist ihre algebraische Summe $=0$ und hat ihr Potential in allen Punkten der Fläche einen konstanten Wert, so muss dieser Wert selbst $=0$
\SourceLeaf{237}sein und zugleich im gesamten unendlichen äußeren Gebiet gelten. Folglich hebt sich die Wirkung der von diesen Massen ausgehenden Kräfte im ganzen äußeren Gebiet vollständig auf.

\Article{28}
Man sieht leicht, dass sämtliche Schlüsse der beiden vorhergehenden Artikel gültig bleiben, wenn $S$ eine nicht geschlossene Fläche ist und die Massen ausschließlich auf ihr liegen. Hier fällt das Gebiet $T$ ganz weg. Alle Punkte, die nicht auf der Fläche selbst liegen, gehören zum unendlichen äußeren Gebiet. Hat das Potential auf der Fläche überall einen konstanten, von $0$ verschiedenen Wert $A$, so hat es außerhalb der Fläche überall einen kleineren Wert mit demselben Vorzeichen.

Die Aussage zum ersten Fall, $A=0$, gilt auch hier, ist aber inhaltsleer. Denn in diesem Fall ist das Potential $V$ in allen Punkten des Raumes $=0$. Daher gilt auch überall $\frac{\mathrm dV}{\mathrm dt}=0$, wenn $t$ eine beliebige gerade Linie bezeichnet. Daraus folgt nach Art.\ 18 leicht, dass die Dichte auf der Fläche überall $=0$ sein muss, die Fläche also überhaupt keine Masse enthalten kann.

Diese letzte Bemerkung gilt übrigens allgemein, wenn die Massen nur auf der Fläche selbst liegen sollen, auch wenn sie geschlossen ist. Denn nach dem Lehrsatz des 25.\ Artikels ist der Wert des Potentials in diesem Fall offenbar auch im ganzen inneren Gebiet $=0$.

\Article{29}
Bevor wir zu den folgenden Untersuchungen übergehen, in denen stetig auf einer Fläche verteilte Massen eine Hauptrolle spielen, ist ein wesentlicher Unterschied zwischen den Verteilungen hervorzuheben. Entweder werden nur Massen mit einem einzigen Vorzeichen zugelassen (die wir der Kürze wegen immer als positiv betrachten werden), oder auch Massen mit entgegengesetzten Vorzeichen. Ist eine Masse $M$ so auf einer Fläche verteilt, dass auf jedes Flächenelement $\mathrm ds$ die Masse $m\mathrm ds$ entfällt, so heißt $m$ wie bisher die Dichte, und $\int m\mathrm ds$ über die ganze Fläche erstreckt ist $=M$. Wir nennen dies eine \textit{gleichartige} Verteilung, wenn $m$ überall positiv oder wenigstens nirgends negativ ist. Ist dagegen $m$ an einigen Stellen positiv, an anderen negativ, so soll die Vertei%
\SourceLeaf{238}%
lung \textit{ungleichartig} heißen. Dabei ist $M$ nur die algebraische Summe der Massenanteile oder der absolute Unterschied zwischen den positiven und den negativen Massen. Ein ganz besonderer Fall einer ungleichartigen Verteilung liegt vor, wenn $M=0$. Dann mag es freilich befremdlich erscheinen, weiterhin davon zu sprechen, die Masse $0$ sei über die Fläche verteilt.

\Article{30}
Wie auch immer eine Masse $M$ \textit{gleichartig} über eine Fläche verteilt sein mag, so ist doch klar, dass das daraus entstehende, überall positive Potential $V$ in jedem Punkt der Fläche größer als $\frac{M}{r}$ ist, wobei $r$ den größten Abstand zweier Punkte der Fläche bezeichnet. Genau diesen Wert könnte das Potential nur an einem Endpunkt der Strecke $r$ annehmen, wenn die gesamte Masse im anderen Endpunkt konzentriert wäre. Dieser Fall kommt hier gar nicht in Betracht, da nur von stetiger Verteilung die Rede sein soll, bei der jedem Flächenelement $\mathrm ds$ nur eine unendlich kleine Masse $m\mathrm ds$ entspricht. Das über die ganze Fläche erstreckte Integral $\int Vm\mathrm ds$ ist also in jedem Fall größer als $\int\frac{M}{r}m\mathrm ds$ oder $\frac{MM}{r}$, und daher muss es eine gleichartige Verteilung geben, für die dieses Integral einen Minimalwert annimmt. Hier lässt sich vorab eines der Ziele der folgenden Untersuchungen nennen. Es soll bewiesen werden, dass bei einer solchen Verteilung, bei der $\int Vm\mathrm ds$ seinen Minimalwert annimmt, das Potential $V$ in jedem Punkt der Fläche denselben Wert hat, dass dabei kein Teil der Fläche unbelegt bleiben kann und dass es nur eine einzige solche Verteilung gibt. Der Kürze wegen wollen wir die Untersuchung aber von Anfang an in einer allgemeineren Form durchführen.

\Article{31}
Es sei $U$ eine Größe, die in jedem Punkt der Fläche einen bestimmten endlichen Wert hat, der sich stetig ändert. Das Integral
\[
\Omega=\int(V-2U)m\mathrm ds
\]
über die ganze Fläche kann dann je nach der gleichartigen Verteilung der Masse $M$ sehr unterschiedliche Werte haben. Offenbar
\SourceLeaf{239}muss es jedoch eine solche Verteilung geben, für die dieses Integral einen Minimalwert annimmt. Nun soll der folgende

\textsc{Lehrsatz} bewiesen werden. Bei einer solchen Verteilung

1. hat die Differenz $V-U=W$ überall auf der Fläche, wo diese tatsächlich mit Anteilen von $M$ belegt ist, einen konstanten Wert,

2. muss, wenn Teile der Fläche unbelegt bleiben, $W$ dort größer als jener konstante Wert sein oder kann wenigstens nicht kleiner sein.

I. Zunächst ist zu beweisen, dass, wenn man eine Verteilung durch eine andere ersetzt, die sich unendlich wenig von ihr unterscheidet, indem man $m+\mu$ an die Stelle von $m$ setzt, die daraus entstehende Variation von $\Omega$ durch $2\int W\mu\mathrm ds$ ausgedrückt wird.

Bezeichnen wir die Variationen von $\Omega$ und $V$ mit $\delta\Omega$ und $\delta V$, so gilt nämlich
\[
\delta\Omega=\int\delta V.m\mathrm ds+\int(V-2U)\mu\mathrm ds
\]
Zugleich gilt aber $\int\delta V.m\mathrm ds=\int V\mu\mathrm ds$, wie leicht aus dem Lehrsatz des 19.\ Artikels folgt. Denn $\delta V$ ist das Potential derjenigen Massenverteilung, bei der $\mu$ die Dichte in jedem Flächenelement angibt. Was hier $V,m,\delta V,\mu$ ist, lässt sich also dort für $V,K,v,k$ einsetzen, ebenso $\mathrm ds$ sowohl für $\mathrm dS$ als auch für $\mathrm ds$. Folglich gilt
\[
\delta\Omega=\int(2V-2U)\mu\mathrm ds=2\int W\mu\mathrm ds
\]

II. Die Variationen $\mu$ müssen offenbar allgemein die Bedingung $\int\mu\mathrm ds=0$ erfüllen. Für die vorliegende Untersuchung gilt außerdem eine zweite Bedingung. In den unbelegten Teilen der Fläche, falls solche vorhanden sind, darf $\mu$ nicht negativ sein, da die Verteilung sonst aufhören würde, gleichartig zu sein.

III. Nehmen wir nun an, dass bei einer bestimmten Verteilung von $M$ die Größe $W$ in verschiedenen Teilen der Fläche ungleiche Werte hat. Sei $A$ eine Größe zwischen den ungleichen Werten von $W$. Sei $P$ das Stück der Fläche, in dem die Werte von $W$ größer, und $Q$ dasjenige, in dem sie kleiner sind als $A$. Ferner seien $p,q$ gleich große Stücke der Fläche, das erste zu $P$ und das zweite zu $Q$ gehörig. Unter diesen Voraussetzungen geben wir der Variation
\SourceLeaf{240}von $m$ überall in $p$ den konstanten negativen Wert $\mu=-\nu$, überall in $q$ hingegen den positiven Wert $\mu=\nu$ und in allen übrigen Teilen der Fläche den Wert $0$. Damit ist offenbar die erste Bedingung in II erfüllt. Die zweite verlangt außerdem, dass $p$ keine unbelegten Teile enthält. Das lässt sich immer erreichen, sofern nicht das ganze Stück $P$ unbelegt ist.

Das Ergebnis ist jedoch, dass $\delta\Omega$ einen negativen Wert erhält. Dies sieht man leicht, wenn man diese Variation in der Form $2\int(W-A)\mu\mathrm ds$ schreibt.

Daraus folgt, dass bei einer gegebenen Verteilung, wenn entweder im belegten Teil der Fläche ungleiche Werte von $W$ auftreten oder bei gleichen Werten im belegten Teil kleinere Werte im unbelegten Teil vorkommen, eine Änderung der Verteilung eine Verringerung von $\Omega$ ermöglicht. Beim Minimalwert müssen daher die im obigen Lehrsatz ausgesprochenen Bedingungen erfüllt sein.

\Article{32}
Verbinden wir nun in unserem besonderen Fall (Art.\ 30), in dem $U=0$ gilt, also $W$ das bloße Potential der auf die Fläche verteilten Masse und $\Omega$ das Integral $\int Vm\mathrm ds$ bezeichnet, den Lehrsatz des vorhergehenden Artikels mit dem im 28.\ Artikel angeführten, so folgt unmittelbar, dass beim Minimalwert von $\int Vm\mathrm ds$ die Fläche überhaupt keine unbelegten Teile haben kann. Andernfalls wäre, selbst wenn die ganze Fläche geschlossen ist, der belegte Teil als nicht geschlossene Fläche und der unbelegte Teil ihr gegenüber als zum äußeren Gebiet gehörig zu betrachten. Dort müsste also nach Art.\ 28 das Potential einen kleineren Wert als auf der belegten Fläche haben, während der Lehrsatz des vorhergehenden Artikels einen kleineren Wert ausschließt.

Damit ist bewiesen, dass es eine gleichartige Verteilung einer gegebenen Masse über die ganze Fläche gibt, bei der kein Teil leer bleibt und die in allen Punkten der Fläche dasselbe Potential hervorbringt. Zum vollständigen Beweis des im 30.\ Artikel aufgestellten Lehrsatzes fehlt nun noch der Nachweis, dass es nur eine einzige solche Verteilung geben kann. Dieser wird weiter unten als Teil eines allgemeineren Lehrsatzes folgen.

Dass kein Teil der Fläche unbelegt bleiben darf, wenn $\int Vm\mathrm ds$ seinen Minimalwert annehmen soll, lässt sich offenbar auch folgendermaßen ausdrücken.
\SourceLeaf{241}Bei jeder Verteilung, bei der ein endliches Stück der Fläche leer bleibt, übersteigt das Integral $\int Vm\mathrm ds$ seinen Minimalwert um eine endliche Differenz.

\Article{33}
Der eigentliche Lebensnerv der im 31.\ Artikel entwickelten Beweisführung liegt darin, dass die Existenz eines Minimalwerts für $\Omega$ unmittelbar einleuchtet, solange man sich auf die gleichartigen Verteilungen einer gegebenen Masse beschränkt. Wäre sie ohne diese Beschränkung ebenso einleuchtend, so würden die dortigen Schlüsse unmittelbar zu dem Ergebnis führen, \textit{dass es stets, wenn nicht eine gleichartige, so doch eine ungleichartige Verteilung der gegebenen Masse gibt, bei der $W=V-U$ in allen Punkten der Fläche einen konstanten Wert hat}, da dann die zweite Bedingung (Art.\ 31.\ II) entfällt. Sobald wir aber die Beschränkung auf gleichartige Verteilungen aufgeben, geht jene unmittelbare Einsicht verloren. Deshalb müssen wir den strengen Beweis dieses wichtigsten Satzes unserer gesamten Untersuchung auf einem etwas künstlicheren Weg suchen. Der folgende scheint am einfachsten zum Ziel zu führen.

Wir betrachten zunächst drei verschiedene Massenverteilungen, bei denen wir anstelle der allgemeinen Zeichen für die Dichte $m$ und das Potential $V$ die folgenden besonderen Zeichen verwenden.
\[
\begin{array}{rll}
\mathrm{I.}&m=m^0,&V=V^0\\
\mathrm{II.}&m=m',&V=V'\\
\mathrm{III.}&m=\mu,&V=v
\end{array}
\]
Verteilung I ist diejenige gleichartige Verteilung der positiven Masse $M$, für die $\int Vm\mathrm ds$ seinen Minimalwert annimmt.

II. ist die gleichartige Verteilung derselben Masse $M$, für die $\int(V-2\varepsilon U)m\mathrm ds$ seinen Minimalwert annimmt, wobei $\varepsilon$ einen beliebigen konstanten Koeffizienten bezeichnet.

III. hängt so von I und II ab, dass $\mu=\frac{m'-m^0}{\varepsilon}$, und ist alo eine ungleichartige Verteilung, in der die Gesamtmasse $=0$ ist.

Nach dem im 31.\ Artikel Bewiesenen ist nun $V^0$ konstant auf der ganzen
\SourceLeaf{242}Fläche; $V'-\varepsilon U$ ist konstant auf der Fläche, soweit sie bei der zweiten Verteilung belegt ist, und daher auf demselben Stück der Fläche auch $v-U$, denn $v=\frac{V'-V^0}{\varepsilon}$.

Ob bei der zweiten Verteilung die ganze Fläche belegt ist oder ein größeres oder kleineres Stück unbelegt bleibt, hängt vom Koeffizienten $\varepsilon$ ab. Da die zweite Verteilung in die erste übergeht, wenn $\varepsilon=0$ gilt, wird im Allgemeinen das für einen bestimmten Wert von $\varepsilon$ unbelegt gebliebene Stück der Fläche kleiner werden, wenn $\varepsilon$ abnimmt, und sich schon ganz füllen, bevor $\varepsilon$ den Wert $0$ erreicht. In Ausnahmefällen kann es sich jedoch auch so verhalten, dass stets ein Stück unbelegt bleibt, solange $\varepsilon$ von $0$ verschieden ist und nicht das entgegengesetzte Vorzeichen annimmt. Für unseren Zweck genügt es, $\varepsilon$ unendlich klein anzunehmen. Dann lässt sich leicht zeigen, dass jedenfalls kein endliches Flächenstück unbelegt bleiben kann. Andernfalls müsste nach der Schlussbemerkung von Art.\ 32 das Integral $\int V'm'\mathrm ds$ um eine endliche Differenz größer sein als $\int V^0m^0\mathrm ds$. Bezeichnen wir diese Differenz mit $e$, so ist die Differenz der beiden Integrale
\[
\int(V'-2\varepsilon U)m'\mathrm ds-\int(V^0-2\varepsilon U)m^0\mathrm ds=e-2\varepsilon\int U(m'-m^0)\mathrm ds
\]
die für ein unendlich kleines $\varepsilon$ positiv bleibt. Das widerspricht der Voraussetzung, dass $\int(V-2\varepsilon U)m\mathrm ds$ bei der zweiten Verteilung seinen Minimalwert hat.

Daraus folgt, dass, wenn man in der dritten Verteilung für $\mu$ den Grenzwert von $\frac{m'-m^0}{\varepsilon}$ bei unendlicher Abnahme von $\varepsilon$ nimmt, $v-U$ auf der ganzen Fläche einen konstanten Wert hat.

Bilden wir nun eine vierte Verteilung, indem wir $m=m^0+\mu$ setzen, sodass die Gesamtmasse $=M$ bleibt, so ist das daraus entstehende Potential $=V^0+v$. Es übertrifft daher auf der ganzen Fläche die Größe $U$ um die konstante Differenz $V^0+v-U$. Damit ist der oben ausgesprochene Lehrsatz bewiesen.

\Article{34}
Es bleibt noch zu beweisen, dass es nur eine Verteilung einer gegebenen Masse $M$ geben kann, bei der $V-U$ auf der ganzen Fläche konstant ist. Gäbe es zwei verschiedene Verteilungsar%
\SourceLeaf{243}%
ten mit dieser Eigenschaft und bezeichneten wir $m$ und $V$ bei der ersten mit $m'$, $V'$, bei der zweiten mit $m''$, $V''$, so hätte eine dritte Massenverteilung, bei der $m=m'-m''$ gesetzt wird, das Potential $=V'-V''$, das somit konstant wäre, und die Gesamtmasse $=0$. Dieses konstante Potential müsste daher nach Art.\ 27 notwendig $=0$ sein. Folglich müsste nach Art.\ 28 auch $m'-m''=0$ gelten, die beiden Verteilungen wären also identisch.

Schließlich ist noch zu erwähnen, dass es stets eine Massenverteilung gibt, bei der die Differenz $V-U$ einen \textit{gegebenen} konstanten Wert annimmt. Bezeichnet $\alpha$ einen beliebigen konstanten Koeffizienten und behalten wir die Bezeichnungen für die erste und dritte Verteilung des vorhergehenden Artikels bei, so ist das Potential der Verteilung, bei der $m=\alpha m^0+\mu$ gesetzt wird, $=\alpha V^0+v$. Der konstanten Differenz $\alpha V^0+v-U$ lässt sich durch geeignete Wahl des Koeffizienten $\alpha$ jeder beliebige Wert geben. Die Gesamtmasse dieser Verteilung ist dann aber nicht mehr beliebig, sondern $=\alpha M$. Auf dieselbe Weise wie zuvor sieht man, dass auch diese Verteilungsbedingung nur auf eine einzige Art erfüllt werden kann.

\Article{35}
Die tatsächliche Bestimmung der Massenverteilung auf einer gegebenen Fläche für jede vorgeschriebene Form von $U$ übersteigt in den meisten Fällen das, was die Analysis auf ihrem gegenwärtigen Stand leisten kann. Der einfachste Fall, in dem sie uns möglich ist, ist eine ganze Kugeloberfläche. Wir wollen jedoch gleich den allgemeineren Fall behandeln, in dem die Fläche nur sehr wenig von einer Kugeloberfläche abweicht und Größen höherer Ordnung als die Abweichung selbst vernachlässigt werden dürfen.

Es sei $R$ der Radius der Kugel, $r$ der Abstand eines beliebigen Punkts im Raum von ihrem Mittelpunkt, $u$ der Winkel zwischen $r$ und einer festen Geraden und $\lambda$ der Winkel zwischen der durch diese Gerade und $r$ gelegten Ebene und einer festen Ebene. Der Abstand eines beliebigen Punkts auf der gegebenen geschlossenen Fläche vom Mittelpunkt der Kugel sei $=R(1+\gamma z)$, wobei $\gamma$ ein sehr kleiner konstanter Faktor ist, dessen höhere Potenzen vernachlässigt werden, während $z$ ebenso wie $U$ eine Funktion von $u$ und $\lambda$ ist.

\SourceLeaf{244}Das Potential $V$ der auf der Kugeloberfläche verteilten Masse wird in jedem Punkt des äußeren Gebiets durch eine nach Potenzen von $r$ fallende Reihe ausgedrückt, der wir die Form geben
\[
A^0\frac Rr+A'\left(\frac Rr\right)^2+A''\left(\frac Rr\right)^3+\text{u.\,s.\,f.}
\]
in jedem Punkt des inneren Gebiets dagegen durch die steigende Reihe
\[
B^0+B'\frac rR+B''\left(\frac rR\right)^2+B'''\left(\frac rR\right)^3+\text{u.\,s.\,f.}
\]
Die Koeffizienten $A^0,A',A''$ usw. sind Funktionen von $u$ und $\lambda$, die bekannten partiellen Differentialgleichungen genügen, \textit{Allg.\ Th.\ d.\ Erdm.}\ Art.\ 18. Dasselbe gilt für $B^0,B',B''$ usw. Auf der gegebenen Fläche soll nun das Potential einer gegebenen Funktion von $u$ und $\lambda$ gleich sein, nämlich $V=U$, also
\[
\left(\frac rR\right)^{\frac12}V=(1+\gamma z)^{\frac12}U
\]
Nehmen wir daher an, $(1+\gamma z)^{\frac12}U$ sei in eine Reihe
\[
P^0+P'+P''+P'''+\text{u.\,s.\,w.}
\]
entwickelt, deren einzelne Glieder $P^0$, $P'$, $P''$, $P'''$ usw. ebenfalls den genannten Differentialgleichungen genügen. Berücksichtigen wir, dass die beiden obigen Reihen für das Potential bis zur Fläche selbst gültig bleiben müssen, so folgt
\[
\begin{aligned}
&P^0+P'+P''+P'''+\text{u.\,s.\,f.}\\
&\qquad=A^0(1+\gamma z)^{-\frac12}+A'(1+\gamma z)^{-\frac32}+A''(1+\gamma z)^{-\frac52}+\text{u.\,s.\,f.}\\
&\qquad=B^0(1+\gamma z)^{\frac12}+B'(1+\gamma z)^{\frac32}+B''(1+\gamma z)^{\frac52}+\text{u.\,s.\,f.}
\end{aligned}
\]
Daraus folgt bei Vernachlässigung von Größen der Ordnung $\gamma$
\[
P^0+P'+P''+\text{u.\,s.\,f.}=A^0+A'+A''+\text{u.\,s.\,f.}
\]
und damit (da sich eine Funktion von $u$, $\lambda$ nur auf eine Art in eine Reihe entwickeln lässt, deren Glieder den genannten Differentialgleichungen genügen)
\[
P^0=A^0,\qquad P'=A',\qquad P''=A''\quad\text{u.\,s.\,f.}
\]
Ebenso ergibt sich bei Vernachlässigung von Größen der Ordnung $\gamma$
\[
P^0=B^0,\qquad P'=B',\qquad P''=B''\quad\text{u.\,s.\,f.}
\]

\SourceLeaf{245}Setzt man daher (I)
\[
\begin{aligned}
A^0&=P^0+\gamma a^0,& B^0&=P^0-\gamma b^0\\
A'&=P'+\gamma a',& B'&=P'-\gamma b'\\
A''&=P''+\gamma a'',& B''&=P''-\gamma b''\\
A'''&=P'''+\gamma a''',& B'''&=P'''-\gamma b'''\\
&\text{u.\,s.\,f.}
\end{aligned}
\]
wobei offenbar auch $a^0,a',a'',a'''$ usw. sowie $b^0,b',b'',b'''$ usw. den genannten Differentialgleichungen genügen, und setzt diese Werte in die obigen Gleichungen ein, wobei Größen der Ordnung $\gamma\gamma$ vernachlässigt werden, so ergibt sich nach Division durch $\gamma$ bis auf Fehler der Ordnung $\gamma$ genau
\[
\begin{aligned}
a^0+a'+a''+a'''+\text{u.\,s.\,f.}&=\tfrac12 z(P^0+3P'+5P''+7P'''+\text{u.\,s.\,f.})\\
b^0+b'+b''+b'''+\text{u.\,s.\,f.}&=\tfrac12 z(P^0+3P'+5P''+7P'''+\text{u.\,s.\,f.})
\end{aligned}
\]
Somit gilt bis auf Fehler der Ordnung $\gamma$ genau
\[
b^0=a^0,\qquad b'=a',\qquad b''=a''\quad\text{u.\,s.\,f.}
\]
und folglich bis auf Fehler der Ordnung $\gamma\gamma$ genau (II)
\[
B^0=P^0-\gamma a^0,\qquad B'=P'-\gamma a',\qquad B''=P''-\gamma a''\quad\text{u.\,s.\,f.}
\]

Der Differentialquotient $\frac{\mathrm dV}{\mathrm dr}$ hat auf der Fläche selbst zwei verschiedene Werte. Der zu einem negativen $\mathrm dr$ oder zur inneren Seite gehörige Wert übertrifft den auf der äußeren Seite geltenden um $4\pi m\cos\theta$, wenn $m$ die Dichte am Schnittpunkt und $\theta$ den Winkel zwischen $r$ und der Normalen bezeichnet (Art.\ 13, wo $t,A,k^0$ dasselbe bedeuten wie hier $r,\theta,m$). Man findet diese beiden Werte, indem man die im inneren und äußeren Gebiet geltenden Ausdrücke für $V$ nach $r$ differenziert und dann $r=R(1+\gamma z)$ setzt. Der erste ist also
\[
=\frac1R\{B'+2B''(1+\gamma z)+3B'''(1+\gamma z)^2+\text{u.\,s.\,f.}\}
\]
und der zweite
\[
-\frac1R\{A^0(1+\gamma z)^{-2}+2A'(1+\gamma z)^{-3}+3A''(1+\gamma z)^{-4}+\text{u.\,s.\,f.}\}
\]

\SourceLeaf{246}Multiplizieren wir die Differenz mit $R(1+\gamma z)^{\frac32}$, so erhalten wir
\[
\begin{aligned}
&4\pi mR\cos\theta.(1+\gamma z)^{\frac32}\\
&\quad=\phantom{{}+{}}A^0(1+\gamma z)^{-\frac12}+2A'(1+\gamma z)^{-\frac32}+3A''(1+\gamma z)^{-\frac52}+\text{u.\,s.\,f.}\\
&\qquad+B'(1+\gamma z)^{\frac32}+2B''(1+\gamma z)^{\frac52}+3B'''(1+\gamma z)^{\frac72}+\text{u.\,s.\,f.}
\end{aligned}
\]
Setzen wir hier für $A^0,A'$ usw. die Werte aus I und für $B^0,B'$ u.\,s.\,w.\ die Werte aus II ein und lassen Größen der Ordnung $\gamma\gamma$ weg, so ergibt sich
\[
\begin{aligned}
4\pi mR\cos\theta.(1+\gamma z)^{\frac32}&=P^0+3P'+5P''+7P'''+\text{u.\,s.\,f.}\\
&\quad+\gamma(a^0+a'+a''+a'''+\text{u.\,s.\,f.})\\
&\quad-\tfrac12\gamma z(P^0+3P'+5P''+\text{u.\,s.\,f.})
\end{aligned}
\]
und folglich, da die beiden letzten Reihen einander bis auf Größen der Ordnung $\gamma\gamma$ aufheben,
\[
m=\frac{(1+\gamma z)^{-\frac32}}{4\pi R\cos\theta}.(P^0+3P'+5P''+7P'''+\text{u.\,s.\,f.})
\]
Damit ist die Aufgabe gelöst. Statt $(1+\gamma z)^{-\frac32}$ kann man auch $1-\frac32\gamma z$ schreiben und den Divisor $\cos\theta$ weglassen, insofern, wenigstens im Allgemeinen, $\theta$ von der Ordnung $\gamma$ ist und daher $\cos\theta$ von $1$ nur um eine Größe der Ordnung $\gamma\gamma$ abweicht.

Für eine Kugel, bei der $\gamma=0$ gilt, erhält man exakt
\[
m=\tfrac1{4\pi R}(P^0+3P'+5P''+7P'''+\text{u.\,s.\,f.})
\]
wobei $P^0+P'+P''+P'''+\text{u.\,s.\,f.}$ die Entwicklung von $U$ selbst darstellt.

\Article{36}
Die Größe $U$ wurde in den bisherigen Untersuchungen unbestimmt gelassen. Die Anwendung dieser Untersuchungen auf den Fall, in dem für $U$ das Potential eines gegebenen Massensystems genommen wird, führt uns nun zu dem folgenden wichtigen

\textsc{Lehrsatz.} Jede gegebene Massenverteilung $D$, die entweder ausschließlich auf das von einer geschlossenen Fläche $S$ begrenzte innere Gebiet oder ausschließlich auf das äußere Gebiet beschränkt ist, lässt sich durch eine Massenverteilung $E$ allein auf der Fläche selbst ersetzen, sodass die
\SourceLeaf{247}Wirkung von $E$ der Wirkung von $D$ gleich ist, im ersten Fall in allen Punkten des äußeren Gebiets und im zweiten in allen Punkten des inneren Gebiets.

Dazu ist nur erforderlich, dass, wenn man das Potential von $D$ in jedem Punkt von $S$ mit $U$ und das Potential von $E$ mit $V$ bezeichnet, auf der ganzen Fläche im ersten Fall $V-U=0$ gilt, im zweiten dagegen die Differenz nur konstant wird. Denn $-U$ ist das Potential einer Verteilung $D'$, die $D$ entgegengesetzt ist (jeder Massenanteil wird durch einen entgegengesetzten ersetzt). Somit ist $V-U$ das Potential der gleichzeitig bestehenden Verteilungen $D'$ und $E$. Deren Wirkungen heben sich daher im ersten Fall im gesamten äußeren Gebiet, im zweiten im gesamten inneren Gebiet auf (Artt.\ 27 und 25). Die Wirkungen von $D$ und $E$ sind also in den jeweiligen Gebieten gleich. Außerdem ist im ersten Fall die Gesamtmasse in $E$ gleich der Masse in $D$, während sie im zweiten beliebig bleibt.

Der in der \textit{Intensitas vis magneticae}, Art.\ 2, angekündigte und auch in der \textit{Allgemeinen Theorie des Erdmagnetismus} an verschiedenen Stellen angeführte Lehrsatz erscheint nun als besonderer Fall des hier Bewiesenen.

\Article{37}
Obwohl, wie schon im 35.\ Artikel bemerkt, die tatsächliche vollständige Bestimmung der Verteilung $E$ in den meisten Fällen unüberwindliche Schwierigkeiten bietet, gibt es doch einen Fall, in dem sie sich sehr leicht durchführen lässt und der hier besondere Erwähnung verdient. Das ist der Fall, in dem $U$ konstant, also $S$ eine Gleichgewichtsfläche für das gegebene Massensystem $D$ ist. Man sieht leicht, dass hier nur der Fall zu betrachten ist, in dem $D$ im inneren Gebiet liegt und die Gesamtmasse nicht $=0$ ist. Andernfalls gäbe es überhaupt keine Wirkung, die durch eine Massenverteilung auf $S$ ersetzt werden müsste.

Es sei $O$ ein Punkt der Fläche $S$ und $r$ eine Gerade, die dort die Fläche rechtwinklig schneidet und in der Richtung von innen nach außen als wachsend betrachtet wird. Ferner sei $-C$ der Wert des Differentialquotienten $\frac{\mathrm dU}{\mathrm dr}$ in $O$ und $m$ die Dichte, die bei der Massenverteilung $E$ in $O$ vorliegt. Der Differentialquotient $\frac{\mathrm dV}{\mathrm dr}$ hat in $O$ zwei verschiedene Werte. Der auf die äußere Seite bezogene Wert ist,
\SourceLeaf{248}weil auf der Fläche und im gesamten äußeren Gebiet $V=U$ gilt, gleich dem Differentialquotienten $\frac{\mathrm dU}{\mathrm dr}$, also $=-C$. Der auf die innere Seite bezogene Wert ist dagegen $=0$, weil $V$ auf der Fläche und im gesamten inneren Gebiet konstant ist. Da nun der zweite Wert um $4\pi m$ größer als der erste ist, gilt $4\pi m=C$ oder $m=\frac C{4\pi}$. Offenbar ist $C$ die aus der Massenverteilung $D$ entstehende Kraft und hat dasselbe Vorzeichen wie die Gesamtmasse.

%
\clearpage
\thispagestyle{empty}\SourceLeaf{249}
\pdfbookmark[0]{Dioptrische Untersuchungen}{de-dioptrische-title}\hypertarget{de-dioptrische-title}{}\zlabel{de-dioptrische-title}
\begin{center}
\vspace*{0.6in}
{\Large DIOPTRISCHE UNTERSUCHUNGEN\par}
\vspace{0.6in}
VON\par
\vspace{0.5in}
{\large CARL FRIEDRICH GAUSS\par}
\vspace{0.4in}
DER KÖNIGLICHEN GESELLSCHAFT VORGELEGT MDCCCXL DEZEMBER X.\par
\vfill
\rule{0.85\textwidth}{0.3pt}\par
Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen, Band I.\par
Göttingen \textsc{mdcccxliii}.\par
\rule{0.85\textwidth}{0.3pt}
\end{center}
\clearpage
\SourceLeaf{251}
\fancyhead[L]{\small Dioptrische Untersuchungen}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{de-dioptrische-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\pdfbookmark[0]{Dioptrische Untersuchungen}{de-dioptrische-body}\hypertarget{de-dioptrische-body}{}\zlabel{de-dioptrische-body}
\begin{center}
DIOPTRISCHE UNTERSUCHUNGEN.
\end{center}
\medskip
Die Betrachtung des Weges, den Lichtstrahlen durch Glaslinsen nehmen, wenn sie gegen deren gemeinsame Achse sehr wenig geneigt sind, und der davon abhängigen Erscheinungen liefert sehr elegante Ergebnisse. Durch die Arbeiten von \textsc{Cotes}, \textsc{Euler}, \textsc{Lagrange} und \textsc{Möbius} könnten diese Ergebnisse erschöpft scheinen, doch bleibt noch manches zu wünschen übrig. Ein wesentlicher Mangel der von diesen Mathematikern aufgestellten Sätze ist, dass sie die Dicke der Linsen vernachlässigen. Dadurch erhalten die Sätze einen ungenauen und naturwidrigen Charakter, der ihren Wert stark mindert. Ohne zu bestreiten, dass es für manche anderen dioptrischen Untersuchungen, insbesondere solche, die die sogenannte Abweichung wegen der Kugelgestalt der Linsenflächen berücksichtigen, sehr nützlich, ja notwendig ist, die Dicke der Linsen zunächst zu vernachlässigen, um einfachere und handlichere Regeln für Überschläge und erste Näherungen zu gewinnen, wird man doch gern auf eine solche Preisgabe aller Genauigkeit verzichten, wo dies ohne jeden oder ohne erheblichen Verlust an Einfachheit der Ergebnisse möglich ist. Auf einen Mangel an Präzision, der das mathematische Empfinden unangenehm berührt, stoßen wir zum Teil schon bei den ersten Begriffsbestimmungen der Dioptrik. Die Begriffe der Achse und des Brennpunkts einer Linse sind zwar genau bestimmt; das gilt aber nicht für
\SourceLeaf{252}die Brennweite, die die meisten Autoren als den Abstand des Brennpunkts der Linse von ihrem Mittelpunkt definieren. Dabei setzen sie von vornherein entweder stillschweigend voraus oder erklären ausdrücklich, dass die Dicke der Linse als unendlich klein anzusehen sei. Für wirkliche Linsen behält die Brennweite dadurch eine Unbestimmtheit von der Größenordnung der Linsendicke. Wo man es genauer nimmt, misst man jenen Abstand bald von der dem Brennpunkt nächsten Linsenfläche, bald vom sogenannten optischen Mittelpunkt der Linse, bald von dem Punkt, der genau zwischen ihrer Vorder- und Hinterfläche liegt. Von all diesen Bestimmungen unterscheidet sich wiederum der Wert, der dem Vergleich der Bildgröße eines unendlich entfernten Gegenstands mit dessen scheinbarer Größe zugrunde liegen muss. Diese letzte Bestimmung ist tatsächlich die einzig zweckmäßige.

Ich habe es daher nicht für überflüssig gehalten, diesen an sich ganz elementaren Untersuchungen einige Seiten zu widmen, vor allem um zu zeigen, dass sich bei den oben erwähnten eleganten Sätzen die Dicke der Linsen ohne Verlust an Einfachheit mitberücksichtigen lässt. Beibehalten werden soll hier nur die Beschränkung auf Strahlen, die gegen die Achse unendlich wenig geneigt sind, oder die Abweichung wegen der Kugelgestalt soll außer Betracht bleiben.

\Article{1}
Die Lage aller in dieser Untersuchung vorkommenden Punkte wird durch rechtwinklige Koordinaten $x,y,z$ bestimmt. Dabei wird vorausgesetzt, dass die Mittelpunkte der verschiedenen brechenden Flächen auf der $x$-Achse liegen, und es werden nur Lichtstrahlen betrachtet, die mit dieser Achse einen sehr kleinen Winkel bilden: Bei völlig beliebigem Ursprung werden die Koordinaten $x$ in Richtung der Lichtstrahlen als wachsend angenommen.

Zunächst betrachten wir die Wirkung einer einzigen Brechung auf den Weg eines Lichtstrahls. Das Brechungsverhältnis beim Übergang aus dem ersten Medium in das zweite sei wie $\frac1n$ zu $\frac1{n'}$ oder wie $n'$ zu $n$. Mit $M$ bezeichnen wir den Mittelpunkt der kugelförmigen Grenzfläche zwischen den beiden Medien, mit $N$ den Schnittpunkt dieser Fläche mit der ersten Koordinatenachse; zugleich sollen dieselben Buchstaben auch die diesen Punkten zugehörigen
\SourceLeaf{253}Werte von $x$ bezeichnen. So soll es im Folgenden auch bei anderen Punkten der ersten Koordinatenachse gehalten werden. Ferner sei $r=M-N$, also $r$ der Radius der Grenzfläche, positiv oder negativ, je nachdem das erste Medium auf der konvexen oder auf der konkaven Seite liegt; $P$ sei der Punkt, in dem der Lichtstrahl die Grenzfläche trifft, und $\theta$ der (spitze) Winkel zwischen $MP$ und der $x$-Achse.

Die Gerade, die ein Lichtstrahl vor der Brechung beschreibt, wird durch zwei Gleichungen bestimmt, denen wir folgende Form geben:
\[
\begin{aligned}
y&=\frac\beta n(x-N)+b\\
z&=\frac\gamma n(x-N)+c
\end{aligned}
\]
Ebenso seien die Gleichungen der Geraden, die derselbe Lichtstrahl nach der Brechung beschreibt,
\[
\begin{aligned}
y&=\frac{\beta'}{n'}(x-N)+b'\\
z&=\frac{\gamma'}{n'}(x-N)+c'
\end{aligned}
\]
Es kommt also darauf an, die Abhängigkeit der vier Größen $\beta',\gamma',b',c'$ von $\beta,\gamma,b,c$ zu bestimmen. Für den Punkt $P$ gilt
\[
x=N+r(1-\cos\theta)
\]
Da für diesen Punkt sowohl die ersten als auch die zweiten Gleichungen gelten, folgt
\[
\frac\beta n.r(1-\cos\theta)+b=\frac{\beta'}{n'}.r(1-\cos\theta)+b'
\]
und damit, weil $\beta,\beta',\theta$ als unendlich kleine Größen erster Ordnung gelten, bis auf Größen dritter Ordnung genau
\[
b'=b\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\qquad(1)
\]
und ebenso
\[
c'=c\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\qquad(1)
\]

Eine durch $M$ senkrecht zur $x$-Achse gelegte Ebene schneide den ersten, nötigenfalls verlängerten Weg des Lichtstrahls in $Q$, den zweiten in $Q'$. Da $PQ'$ mit $PQ$ und $PM$ in einer Ebene liegt, liegen $M,Q,Q'$ auf einer Geraden. Bezeichnet man mit $\lambda,\lambda'$ die Winkel dieser Geraden mit $PQ,PQ'$, so sind offenbar
\SourceLeaf{254}$MQ.\sin\lambda,MQ'.\sin\lambda'$ gleich den Produkten aus dem positiv genommenen Radius der Kugelfläche und den Sinuswerten des Einfalls- und des Brechungswinkels, also den Zahlen $n',n$ proportional. Somit gilt
\[
MQ'=\frac{n.MQ.\sin\lambda}{n'\sin\lambda'}
\]
Da nun für den Punkt $Q$
\[
\begin{aligned}
y&=b+\frac{\beta r}n\\
z&=c+\frac{\gamma r}n
\end{aligned}
\]
und für den Punkt $Q'$ dagegen
\[
\begin{aligned}
y&=b'+\frac{\beta'r}{n'}\\
z&=c'+\frac{\gamma'r}{n'}
\end{aligned}
\]
gilt und sich die beiden letzteren Koordinaten zu den beiden ersteren wie $MQ'$ zu $MQ$ verhalten, erhält man
\[
\begin{aligned}
b'+\frac{\beta'r}{n'}&=\frac{n\sin\lambda}{n'\sin\lambda'}.\left(b+\frac{\beta r}n\right)\\
c'+\frac{\gamma'r}{n'}&=\frac{n\sin\lambda}{n'\sin\lambda'}.\left(c+\frac{\gamma r}n\right)
\end{aligned}
\]
oder
\[
\begin{aligned}
\beta'&=\frac{nb+\beta r}{r}.\frac{\sin\lambda}{\sin\lambda'}-\frac{n'b'}r\\
\gamma'&=\frac{nc+\gamma r}{r}\raisebox{0.55em}{.}\frac{\sin\lambda}{\sin\lambda'}-\frac{n'c'}r
\end{aligned}
\]
Diese Ausdrücke sind streng richtig; da sich aber $\lambda,\lambda'$ vom rechten Winkel um Größen erster Ordnung und ihre Sinuswerte daher von eins um Größen zweiter Ordnung unterscheiden, gilt bis auf Größen dritter Ordnung genau
\[
\left.\begin{aligned}
\beta'&=\beta-\frac{n'-n}r.b=\beta+\frac{n'-n}{N-M}.b\\
\gamma'&=\gamma-\frac{n'-n}r.c=\gamma+\frac{n'-n}{N-M}.c
\end{aligned}\right\}\quad .\quad .\quad .\quad .\quad .\quad .\qquad(2)
\]
Diese Gleichungen (1), (2) enthalten die Lösung unserer Aufgabe.

Es verdient Beachtung, dass sich dieselben Formeln auch unmittelbar auf einen reflektierten Strahl anwenden lassen, wenn man nur $-n$ für $n'$ einsetzt. Mit diesem Verfahren lassen sich auch sämtliche folgenden Untersuchungen sehr leicht auf den Fall erweitern, dass an die Stelle der Brechungen eine oder mehrere Reflexionen treten.

\SourceLeaf{255}
\Article{2}
Um die allgemeine Aufgabe zu lösen, den Weg eines Lichtstrahls nach $(\mu+1)$ aufeinanderfolgenden Brechungen zu bestimmen, wollen wir folgende Bezeichnungen verwenden.

$N^0,N',N''\, .\, .\, .\, .\, .\, N^{(\mu)}$ sind die Punkte, in denen die brechenden Flächen die $x$-Achse schneiden.

$M^0,M',M''\, .\, .\, .\, .\, M^{(\mu)}$ sind die auf dieser Achse liegenden Mittelpunkte der brechenden Flächen

$n':n^0,\ n'':n',\ n''':n''\, .\, .\, .\, .\, .\, n^{(\mu+1)}:n^{(\mu)}$ sind die Brechungsverhältnisse beim Übergang aus dem ersten Medium (vor $N^0$) in das zweite (zwischen $N^0$ und $N'$), aus dem zweiten in das dritte und so weiter. In der Emanationstheorie sind also die Zahlen $n^0,n',n''$ und so weiter den Ausbreitungsgeschwindigkeiten des Lichts in den einzelnen Medien direkt, in der Wellentheorie umgekehrt proportional. Ist das letzte Medium dasselbe wie das erste, so gilt $n^{(\mu+1)}=n^0$.

Die Gleichungen für den Weg des Lichtstrahls vor der ersten Brechung seien
\[
\begin{aligned}
y&=\frac{\beta^0}{n^0}(x-N^0)+b^0\\
z&=\frac{\gamma^0}{n^0}(x-N^0)+c^0
\end{aligned}
\]
und die Gleichungen für seinen Weg nach der ersten Brechung
\[
\begin{aligned}
y&=\frac{\beta'}{n'}(x-N^0)+b^0\\
z&=\frac{\gamma'}{n'}(x-N^0)+c^0
\end{aligned}
\]
oder, statt auf $N^0$ auf $N'$ bezogen,
\[
\begin{aligned}
y&=\frac{\beta'}{n'}(x-N')+b'\\
z&=\frac{\gamma'}{n'}(x-N')+c'
\end{aligned}
\]
ebenso die Gleichungen für den Weg nach der zweiten Brechung
\[
\begin{aligned}
y&=\frac{\beta''}{n''}(x-N')+b'\\
z&=\frac{\gamma''}{n''}(x-N')+c'
\end{aligned}
\]
oder
\[
\begin{aligned}
y&=\frac{\beta''}{n''}(x-N'')+b''\\
z&=\frac{\gamma''}{n''}(x-N'')+c''
\end{aligned}
\]
\SourceLeaf{256}und so weiter. Bezeichnen wir also die letzten Glieder in den Folgen der $\beta,\gamma,n,N,b,c$, nämlich $\beta^{(\mu+1)},\gamma^{(\mu+1)},n^{(\mu+1)},N^{(\mu)},b^{(\mu)},c^{(\mu)}$, zur Kennzeichnung als letzte Glieder mit $\beta^*,\gamma^*,n^*,N^*,b^*,c^*$, so lauten die Gleichungen für den letzten Weg des Lichtstrahls
\[
\begin{aligned}
y&=\frac{\beta^*}{n^*}(x-N^*)+b^*\\
z&=\frac{\gamma^*}{n^*}(x-N^*)+c^*
\end{aligned}
\]
Schließlich setzen wir zur Abkürzung
\[
\left.\begin{aligned}
\frac{N'-N^0}{n'}&=t',&\frac{N''-N'}{n''}&=t'',&\frac{N'''-N''}{n'''}&=t'''\ \text{u. s. f.}\\
\frac{n'-n^0}{N^0-M^0}&=u^0,&\frac{n''-n'}{N'-M'}&=u',&\frac{n'''-n''}{N''-M''}&=u''\ \text{u. s. f.}
\end{aligned}\right\}\quad .\quad .\qquad (3)
\]
und entsprechend für die letzten Glieder dieser Folgen
\[
t^{(\mu)}=t^*,\qquad u^{(\mu)}=u^*
\]
Nach dem vorhergehenden Artikel gilt demnach
\[
\begin{aligned}
\beta'&=\beta^0+u^0b^0\\
b'&=b^0+t'\beta'\\
\beta''&=\beta'+u'b'\\
b''&=b'+t''\beta''\\
\beta'''&=\beta''+u''b''\\
b'''&=b''+t'''\beta'''
\end{aligned}
\]
und so weiter. Daraus wird ersichtlich, dass $b^*,\beta^*$ linear durch $b^0$ und $\beta^0$ bestimmt werden und dass, wenn man
\[
\left.\begin{aligned}
b^*&=gb^0+h\beta^0\\
\beta^*&=kb^0+l\beta^0
\end{aligned}\right\}\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\qquad (4)
\]
setzt, in der von \textsc{Euler} (\textit{Comment. Nov. Acad. Petropol.} T. IX) eingeführten Bezeichnung gilt
\[
\left.\begin{aligned}
g&=(u^0,t',u',t'',u''\ .\ .\ .\ .\ .\ t^*)\\
h&=(t',u',t'',u''\ .\ .\ .\ .\ .\ t^*)\\
k&=(u^0,t',u',t'',u''\ .\ .\ .\ .\ .\ .\ u^*)\\
l&=(t',u',t'',u''\ .\ .\ .\ .\ .\ .\ u^*)
\end{aligned}\right\}\quad .\quad .\quad .\quad .\quad .\quad .\quad .\qquad (5)
\]
\SourceLeaf{257}Diese Bezeichnung bedeutet bekanntlich: Bildet man aus einer gegebenen Folge von Größen $a,a',a'',a'''$ und so weiter nach dem folgenden Algorithmus eine andere Folge, $A,A',A'',A'''$ und so weiter,
\[
A=a,\quad A'=a'A+1,\quad A''=a''A'+A,\quad A'''=a'''A''+A'\quad\text{u. s. f.}
\]
so schreibt man
\[
A=(a),\quad A'=(a,a'),\quad A''=(a,a',a''),\quad A'''=(a,a',a'',a''')\quad\text{u. s. f.}
\]
Ferner ist unmittelbar klar, dass in den Gleichungen für die dritte Koordinate $z$ die Konstanten für den letzten Weg aus denen für den ersten genauso hergeleitet werden wie in den Gleichungen für $y$, oder dass gilt
\[
\left.\begin{aligned}
c^*&=gc^0+h\gamma^0\\
\gamma^*&=kc^0+l\gamma^0
\end{aligned}\right\}\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\qquad (4)
\]
Die Gleichungen (3), (5), (4) enthalten die vollständige Lösung unserer Aufgabe.

\Article{3}
\textsc{Euler} hat an der genannten Stelle die wichtigsten Beziehungen zu dem erwähnten Algorithmus hergeleitet. Hier sollen nur zwei davon in Erinnerung gerufen werden.

Erstens gilt stets
\[
(a,a',a''\ldots a^{(\lambda)})(a',a''\ldots a^{(\lambda+1)})-(a,a',a''\ldots a^{(\lambda+1)})(a',a''\ldots a^{(\lambda)})=\pm1
\]
wobei das obere oder das untere Zeichen gilt, je nachdem die Gesamtzahl aller Elemente $a,a',a''\ldots a^{(\lambda+1)}$, also die Zahl $\lambda+2$, ungerade oder gerade ist.

Zweitens darf man die Reihenfolge der Elemente umkehren; es gilt nämlich
\[
(a,a',a''\ldots a^{(\lambda)})=(a^{(\lambda)},\ldots a'',a'\ a)
\]
Wendet man den ersten dieser Sätze auf die Größen $g,h,k,l$ an, so folgt
\[
gl-hk=1
\]
Die Gleichungen (4) lassen sich daher auch folgendermaßen darstellen:
\SourceLeaf{258}
\[
\begin{aligned}
b^0&=lb^*-h\beta^*\\
\beta^0&=-kb^*+g\beta^*\\
c^0&=lc^*-h\gamma^*\\
\gamma^0&=-kc^*+g\gamma^*
\end{aligned}
\]

\Article{4}
Es sei $P$ ein gegebener Punkt auf der Geraden, die den ersten Weg des Lichtstrahls darstellt und nötigenfalls verlängert wird, und $\xi,\eta,\zeta$ seien seine Koordinaten. Es gilt also
\[
n^0\eta=\beta^0(\xi-N^0)+n^0b^0
\]
oder, wenn man für $\beta^0,b^0$ die am Schluss des vorhergehenden Artikels angegebenen Ausdrücke einsetzt,
\[
n^0\eta=(g\beta^*-kb^*)(\xi-N^0)-n^0(h\beta^*-lb^*)
\]
und folglich
\[
b^*=\frac{n^0\eta+(n^0h-g(\xi-N^0))\beta^*}{n^0l-k(\xi-N^0)}
\]
Setzt man diesen Wert in die erste Gleichung für den Weg des Lichtstrahls nach der letzten Brechung ein, also in
\[
y=\frac{\beta^*}{n^*}(x-N^*)+b^*
\]
und schreibt zur Abkürzung
\[
\begin{aligned}
N^*-\frac{n^0h-g(\xi-N^0)}{n^0l-k(\xi-N^0)}.n^*&=\xi^*\\
\frac{n^0\eta}{n^0l-k(\xi-N^0)}&=\eta^*
\end{aligned}
\]
so wird diese Gleichung zu
\[
y=\eta^*+\frac{\beta^*}{n^*}(x-\xi^*)
\]
Auf genau dieselbe Weise wird, wenn man außerdem
\[
\frac{n^0\zeta}{n^0l-k(\xi-N^0)}=\zeta^*
\]
setzt, die zweite Gleichung für den Weg des Lichtstrahls nach der letzten Brechung zu
\SourceLeaf{259}
\[
z=\zeta^*+\frac{\gamma^*}{n^*}(x-\xi^*)
\]
Der Punkt $P^*$ mit den Koordinaten $\xi^*,\eta^*,\zeta^*$ liegt also auf der Geraden, die diesen letzten Weg darstellt und nötigenfalls rückwärts verlängert wird. Da seine Koordinaten von $\beta^0,b^0,\gamma^0,c^0$ unabhängig sind, ist zugleich klar, dass dieser Punkt für \textit{alle} einfallenden Strahlen, die durch $P$ gehen, derselbe ist. Man kann den Punkt $P$ als einen Gegenstand und $P^*$ als sein Bild betrachten; der Gegenstand kann aber nur dann reell sein, wenn $P$ im ersten Medium liegt oder $\xi-N^0$ negativ ist, und ebenso ist das Bild nur dann reell, wenn $P^*$ im letzten Medium liegt oder $\xi^*-N^*$ positiv ist. In den entgegengesetzten Fällen sind Gegenstand oder Bild nur virtuell.

Die Punkte $P,P^*$ liegen mit der $x$-Achse in einer Ebene. Ihre Abstände von dieser Achse verhalten sich wie eins zu der Zahl $\frac{n^0}{n^0l-k(\xi-N^0)}$, deren positives oder negatives Vorzeichen angibt, ob die Punkte auf derselben Seite der Achse oder auf entgegengesetzten Seiten liegen. Ein System von Punkten in derselben Ebene senkrecht zur $x$-Achse kann als zusammengesetzter Gegenstand betrachtet werden. Dessen zusammengesetztes Bild liegt ebenfalls in einer Ebene senkrecht zur $x$-Achse und ist dem Gegenstand ähnlich, sodass das lineare Verhältnis entsprechender Teile durch die Zahl
\[
\frac{n^0}{n^0l-k(\xi-N^0)}=g+\frac{k}{n^*}(\xi^*-N^*)
\]
ausgedrückt wird, deren Vorzeichen die aufrechte oder umgekehrte Lage unterscheidet.

\Article{5}
Das bisher Entwickelte enthält die gesamte Theorie der Veränderungen, die der Weg der Lichtstrahlen durch Brechungen erfährt. Es lässt sich leicht auch auf den Fall ausdehnen, dass Brechungen mit einer oder mehreren Reflexionen verbunden sind; dieser Fall soll hier jedoch nicht im Einzelnen ausgeführt werden. Es ist aber nicht überflüssig, die Ergebnisse in eine andere Form zu bringen, indem man sie statt auf die erste und letzte Fläche oder auf die Punkte $N^0,N^*$ auf zwei andere Punkte $Q,Q^*$ bezieht. Es seien
\[
\begin{aligned}
y&=\frac{\beta^0}{n^0}(x-Q)+B\\
z&=\frac{\gamma^0}{n^0}(x-Q)+C
\end{aligned}
\]
\SourceLeaf{260}die Gleichungen für den ersten und
\[
\begin{aligned}
y&=\frac{\beta^*}{n^*}(x-Q^*)+B^*\\
z&=\frac{\gamma^*}{n^*}(x-Q^*)+C^*
\end{aligned}
\]
die Gleichungen für den letzten Weg des Lichtstrahls, und man setze
\[
\frac{N^0-Q}{n^0}=\theta,\qquad \frac{Q^*-N^*}{n^*}=\theta^*
\]
Wir erhalten also
\[
\begin{aligned}
b^0&=B+\theta\beta^0,&c^0&=C+\theta\gamma^0\\
B^*&=b^*+\theta^*\beta^*,&C^*&=c^*+\theta^*\gamma^*
\end{aligned}
\]
Zusammen mit den Gleichungen (4) folgt daraus leicht, dass, wenn man
\[
\begin{aligned}
G&=g+\theta^*k\\
H&=h+\theta g+\theta\theta^*k+\theta^*l\\
K&=k\\
L&=l+\theta k
\end{aligned}
\]
setzt,
\[
\begin{aligned}
B^*&=GB+H\beta^0,&C^*&=GC+H\gamma^0\\
\beta^*&=KB+L\beta^0,&\gamma^*&=KC+L\gamma^0
\end{aligned}
\]
gilt. Die Koeffizienten $G,H,K,L$, die auf diese Weise an die Stelle von $g,h,k,l$ treten, erfüllen auch die Gleichung
\[
GL-HK=1
\]

\Article{6}
Andere Punkte einzuführen, auf die man die Lage des einfallenden und des austretenden Strahls bezieht, hat den Zweck, die Abhängigkeit der letzteren Lage von der ersteren einfacher darzustellen. Dafür eignen sich besonders zwei Punktpaare, die mit $E,E^*$ und $F,F^*$ bezeichnet werden sollen. Die Werte der dabei auftretenden Größen lassen sich bequem in einer Tabelle überblicken.
\SourceLeaf{261}
\[
\GaussNewcommand{\arraystretch}{1.8}
\begin{array}{l|l|l}
&\multicolumn{1}{c|}{\mathrm{I}}&\multicolumn{1}{c}{\mathrm{II}}\\\cline{2-3}
\theta&\dfrac{1-l}{k}&-\dfrac{l}{k}\\
\theta^*&\dfrac{1-g}{k}&-\dfrac{g}{k}\\
Q&E=N^0-\dfrac{n^0(1-l)}{k}&F=N^0+\dfrac{n^0l}{k}=E+\dfrac{n^0}{k}\\
Q^*&E^*=N^*+\dfrac{n^*(1-g)}{k}&F^*=N^*-\dfrac{n^*g}{k}=E^*-\dfrac{n^*}{k}\\
G&1&0\\
H&0&-\dfrac1k\\
K&k&k\\
L&1&0
\end{array}
\]
Bringt man also die Gleichungen für den einfallenden Strahl in die Form
\[
\begin{aligned}
y&=\frac{\beta^0}{n^0}(x-E)+B\\
z&=\frac{\gamma^0}{n^0}(x-E)+C
\end{aligned}
\]
oder in die folgende Form (wobei wir die konstanten Teile zur Unterscheidung von denen der ersten Form mit Strichen bezeichnen),
\[
\begin{aligned}
y&=\frac{\beta^0}{n^0}(x-F)+B'\\
z&=\frac{\gamma^0}{n^0}(x-F)+C'
\end{aligned}
\]
so lauten die Gleichungen für den austretenden Strahl
\[
\begin{aligned}
y&=\frac{\beta^0+kB}{n^*}.(x-E^*)+B\\
z&=\frac{\gamma^0+kC}{n^*}.(x-E^*)+C
\end{aligned}
\]
oder
\[
\begin{aligned}
y&=\frac{kB'}{n^*}.(x-F^*)-\frac{\beta^0}k\\
z&=\frac{kC'}{n^*}.(x-F^*)-\frac{\gamma^0}k
\end{aligned}
\]

\SourceLeaf{262}\Article{7}
Mithilfe der Punkte $E,E^*$ lässt sich die Abhängigkeit des letzten Weges des Lichtstrahls vom ersten einfach so ausdrücken: Der letzte Weg hat relativ zum Punkt $E^*$ dieselbe Lage, die der nur einmal gebrochene Lichtstrahl relativ zu $E$ hätte, wenn sich in $E$ eine brechende Fläche mit dem Radius $\frac{n^0-n^*}{k}$ befände, durch die der Lichtstrahl aus dem ersten Medium unmittelbar in das letzte überginge. Dies gilt für den Fall, dass das erste und das letzte Medium verschieden sind. Sind sie dagegen gleich, oder gilt $n^*=n^0$, wie bei der Brechung durch eine oder mehrere Glaslinsen, so hat der letzte Weg relativ zu $E^*$ dieselbe Lage, die er relativ zu $E$ durch die Brechung an einer in $E$ befindlichen unendlich dünnen Linse mit der Brennweite $-\frac{n^0}k$ hätte. Mit anderen Worten: Man darf den Übergang aus dem ersten Medium in das letzte durch mehrere Brechungen je nachdem, ob das erste und das letzte Medium verschieden oder gleich sind, durch eine einzige Brechung oder durch eine einzige Linse von unendlich kleiner Dicke ersetzen. Dabei gibt man im ersten Fall der brechenden Fläche den Radius $\frac{n^0-n^*}{k}$, im zweiten der Linse die Brennweite $-\frac{n^0}k$, nimmt die brechende Fläche oder die Linse in $E$ an und verschiebt in beiden Fällen die Lage des austretenden Strahls um die Entfernung des Punktes $E^*$ von $E$. Das Vorzeichen des Radius der brechenden Fläche ist dabei wie oben in Artikel 1 zu verstehen, das Vorzeichen der Brennweite so, wie weiter unten in Artikel 9 angegeben werden wird.

Wegen dieser Bedeutung scheinen die Punkte $E,E^*$ durchaus eine eigene Bezeichnung zu verdienen: Ich werde sie die \textit{Hauptpunkte} des Systems von Medien, der Linse oder des Linsensystems nennen, auf das sie sich beziehen; $E$ den ersten und $E^*$ den zweiten Hauptpunkt. Unter den Ebenen der Hauptpunkte werden die durch sie senkrecht zur $x$-Achse gelegten Ebenen verstanden werden,

\Article{8}
Für die Punkte $F,F^*$ zeigen die Formeln des Artikels 6, dass allen einfallenden Lichtstrahlen, die durch den Punkt $F$ gehen, austretende Strahlen parallel zur Achse entsprechen; einfallenden Strahlen parallel zur Achse dagegen solche austretenden Strahlen, die sich im Punkt $F^*$ schneiden; für
\SourceLeaf{263}Strahlen, die von der entgegengesetzten Seite kommen, vertauschen diese Punkte ihre Funktionen. Erweitern wir also den für einzelne Linsen bestehenden Sprachgebrauch, so können $F,F^*$ die Brennpunkte des Systems von Medien oder Linsen genannt werden, auf das sie sich beziehen, $F$ der erste und $F^*$ der zweite; die durch diese Punkte senkrecht zur $x$-Achse gelegten Ebenen können Brennpunktebenen heißen. Jene Formeln des Artikels 6 zeigen zugleich, dass allen Strahlen, die sich in irgendeinem anderen Punkt der ersten Brennpunktebene schneiden, austretende Strahlen entsprechen, die gegen die Achse geneigt, aber untereinander parallel sind. Umgekehrt entsprechen allen einfallenden Strahlen, die untereinander, aber nicht zur Achse parallel sind, solche austretenden Strahlen, die sich in einem von $F^*$ verschiedenen Punkt der zweiten Brennpunktebene schneiden.

\Article{9}
Mithilfe dieser vier Ebenen erhalten wir eine sehr einfache Konstruktion für die Lage des austretenden Strahls.

Der einfallende Strahl schneide die erste Brennpunktebene im Punkt $(1)$ und die erste Hauptebene im Punkt $(2)$; eine Parallele zu $(1)(2)$ durch $F$ treffe die erste Hauptebene in $(3)$; eine Parallele zur Achse durch $(2)$ treffe die zweite Hauptebene in $(4)$; schließlich treffe eine Parallele zur Achse durch $(3)$ die zweite Brennpunktebene in $(5)$. Dann gibt $(4)(5)$ oder $(5)(4)$ die Lage des austretenden Strahls an. Die Koordinaten haben nämlich die Werte
\[
\GaussNewcommand{\arraystretch}{1.25}
\begin{array}{c||c|c|c}
\text{für}&x&y&z\\\hline
(1)&F&B'&C'\\
(2)&E&B&C\\
F&F&0&0\\
(3)&E&B-B'&C-C'\\
(4)&E^*&B&C\\
(5)&F^*&B-B'&C-C'
\end{array}
\]
Aus den Formeln des Artikels 6 folgt also, dass der austretende Strahl durch $(4)$ und $(5)$ geht; das Erste folgt unmittelbar, das Zweite daraus, dass
\SourceLeaf{264}
\[
\begin{aligned}
B-B'&=\frac{\beta^0}{n^0}(E-F)=-\frac{\beta^0}k\\
C-C'&=\frac{\gamma^0}{n^0}(E-F)=-\frac{\gamma^0}k
\end{aligned}
\]

Im häufigsten Fall, dass $n^*=n^0$ und damit $F^*-E^*=E-F$ gilt, wird die Konstruktion noch einfacher, weil der Punkt $(3)$ überflüssig ist; man muss nur $(1),(2),(4)$ wie zuvor bestimmen und $(4)(5)$ parallel zu $(1)E$ ziehen.

Geht die Richtung des einfallenden Strahls durch $E$, so geht die Richtung des austretenden Strahls stets durch $E^*$ und ist im Fall $n^*=n^0$ zugleich zur ersteren parallel. Bei einfachen Linsen nennt man einen solchen Strahl gewöhnlich einen Hauptstrahl.

Die Entfernungen der zweiten Brennpunktebene von der zweiten Haupt\-ebene und der ersten Hauptebene von der ersten Brennpunktebene, also die Größen $-\frac{n^*}k,-\frac{n^0}k$, könnte man die \textit{Brennweiten} des Systems von Medien nennen, wenn es nicht angemessener schiene, diese Bezeichnung auf den Fall zu beschränken, dass das letzte Medium dasselbe wie das erste ist und diese Entfernungen somit gleich sind. Um dem üblichen Sprachgebrauch zu entsprechen, sehen wir die Brennweite als positiv an, wenn dem ersten Hauptpunkt eine größere Koordinate entspricht als dem ersten Brennpunkt, sodass die Brennweite stets durch $-\frac{n^0}k=-\frac{n^*}k$ ausgedrückt wird.

\Article{10}
In den oben in Artikel 4 angegebenen Formeln für die Lage des Bildes darf man, wie leicht zu sehen ist, anstelle von $N^0,N^*$ andere Punkte einsetzen, sofern man zugleich $g,h,k,l$ durch die entsprechenden $G,H,K,L$ ersetzt. Wählen wir dazu die Hauptpunkte, so erhalten wir die folgenden Ausdrücke:
\[
\begin{aligned}
\xi^*&=E^*-\frac{n^*(E-\xi)}{n^0+k(E-\xi)}\\
\eta^*&=\frac{n^0\eta}{n^0+k(E-\xi)}\\
\zeta^*&=\frac{n^0\zeta}{n^0+k(E-\xi)}
\end{aligned}
\]
Die erste Formel kann man auch in die folgende Form bringen
\[
\frac{n^*}{\xi^*-E^*}+\frac{n^0}{E-\xi}=-k
\]
\SourceLeaf{265}Wählen wir die Brennpunkte, so erhalten wir
\[
\begin{aligned}
\xi^*&=F^*+\frac{n^0n^*}{kk(F-\xi)}\\
\eta^*&=\frac{n^0\eta}{k(F-\xi)}\\
\zeta^*&=\frac{n^0\zeta}{k(F-\xi)}
\end{aligned}
\]

Da die Formeln häufig gebraucht werden, mögen sie hier auch in der Form stehen, die sie annehmen, wenn das erste und das letzte Medium gleich sind und die Brennweite mit $\varphi$ bezeichnet wird.
\[
\begin{gathered}
\frac1{\xi^*-E^*}+\frac1{E-\xi}=\frac1\varphi\\
(\xi^*-F^*)(F-\xi)=\varphi\varphi\\
\eta^*=-\frac{\varphi\eta}{F-\xi}=-\frac{\eta(\xi^*-F^*)}{\varphi}\\
\zeta^*=-\frac{\varphi\zeta}{F-\xi}=-\frac{\zeta(\xi^*-F^*)}{\varphi}
\end{gathered}
\]

\Article{11}
Die vier Hilfspunkte $E,E^*,F,F^*$ sind im besonderen Fall $k=0$ nicht mehr anwendbar. Diese Punkte wären dann als unendlich weit von den brechenden Flächen entfernt zu betrachten. In diesem Fall kann man unmittelbar die oben zur Lösung der Hauptaufgaben angegebenen allgemeinen Formeln verwenden. Sie nehmen hier die folgende Form an.

Werden die Gleichungen für den einfallenden Strahl so geschrieben
\[
\begin{aligned}
y&=\frac{\beta^0}{n^0}(x-N^0)+b^0\\
z&=\frac{\gamma^0}{n^0}(x-N^0)+c^0
\end{aligned}
\]
so lauten die Gleichungen für den austretenden Strahl
\[
\begin{aligned}
y&=\frac{l\beta^0}{n^*}.(x-N^*)+gb^0+h\beta^0\\
z&=\frac{l\gamma^0}{n^*}.(x-N^*)+gc^0+h\gamma^0
\end{aligned}
\]
Setzt man zur Abkürzung
\[
N^*-\frac{hn^*}{l}=N^{**}
\]
oder, was wegen $gl=1$ dasselbe ist,
\SourceLeaf{266}
\[
N^*-ghn^*=N^{**}
\]
so nehmen diese Formeln eine noch einfachere Form an, nämlich
\[
\begin{aligned}
y&=\frac{l\beta^0}{n^*}.(x-N^{**})+gb^0\\
z&=\frac{l\gamma^0}{n^*}.(x-N^{**})+gc^0
\end{aligned}
\]
Für die Lage des Bildes des Punktes mit den Koordinaten $\xi,\eta,\zeta$ erhalten wir die Koordinaten
\[
\begin{aligned}
\xi^*&=N^*-ghn^*-\frac{n^*}{n^0}gg(N^0-\xi)\\
&=N^{**}-\frac{n^*}{n^0}gg(N^0-\xi)\\
\eta^*&=g\eta\\
\zeta^*&=g\zeta
\end{aligned}
\]
Daraus geht hervor, dass der Punkt auf der $x$-Achse, der nach der von uns durchgehend verwendeten Bezeichnungsweise mit $N^{**}$ zu bezeichnen ist, das Bild des Punktes $N^0$ darstellt und dass das lineare Größenverhältnis der Teile eines zusammengesetzten Bildes zum Gegenstand konstant ist, nämlich $g$ zu $1$ oder $1$ zu $l$.

\Article{12}
Der im vorigen Artikel betrachtete Fall tritt bei einem Fernrohr auf, dessen Linsen für ein weitsichtiges Auge und für deutliches Sehen unendlich weit entfernter Gegenstände eingestellt sind. Aus den obigen Formeln geht hervor, dass die Richtung des austretenden Strahls allein von der Richtung des einfallenden abhängt. Untereinander parallelen einfallenden Strahlen entsprechen also ebenfalls parallele austretende Strahlen, und die Tangente des Neigungswinkels der einfallenden Strahlen zur Achse verhält sich zur Tangente des Neigungswinkels der austretenden wie $1$ zu $l$. Die Zahl $l=\frac1g$ ist also das, was man die Vergrößerung des Fernrohrs nennt. Ihr positives oder negatives Vorzeichen gibt an, ob die Gegenstände aufrecht oder umgekehrt erscheinen. Vertauscht man die Funktionen der einfallenden und der austretenden Strahlen, indem man den Gegenständen die Okularseite zuwendet. so erscheinen sie im selben Verhältnis verkleinert, und darauf beruht das ebenso bequeme wie genaue Verfahren zur Bestimmung der Vergrößerung eines Fern\SourceLeaf{267}rohrs, das ich 1823 im 2. Band der \textit{Astronomischen Nachrichten} mitgeteilt habe.

Eine andere Methode zur Bestimmung der Vergrößerung beruht darauf, einen Gegenstand mit seinem Bild anhand des linearen Größenverhältnisses zu vergleichen. \textsc{Ramsdens} Dynameter ist nichts anderes als eine Vorrichtung, mit der sich der Durchmesser des in $N^{**}$ entstehenden Bildes der kreisrunden Begrenzung des Objektivs messen lässt. Dabei muss man sich natürlich zuerst vergewissern, dass dieses Bild tatsächlich erscheint und nicht etwa durch eine innere Blende verdeckt wird. Das Bild muss auch reell sein, wozu $ghn^*$ negativ sein muss. Bei einem \textsc{Galileis}chen Fernrohr, bei dem dieses Bild nur virtuell ist, ließe sich ein genaues Ergebnis nur mit einem mikrometrischen Mikroskop erzielen. Ein solches Mikroskop würde auch in \textit{allen} Fällen. in denen eine höhere Genauigkeit gewünscht ist, den Vorzug verdienen. Aus dem vorherigen Artikel geht außerdem hervor, dass man ebenso gut einen geeigneten, vom Objektiv entfernten Gegenstand verwenden kann, solange die Entfernung nur nicht so groß wird, dass das Bild nicht mehr reell oder mit dem Mikroskop nicht mehr erreichbar ist. Schließlich sei noch bemerkt, dass $N^{**}$ der Punkt ist, der in der Theorie der Fernrohre als \textit{Ort des Auges} bezeichnet wird.

\Article{13}
Um die allgemeinen Regeln des Artikels 2 auf eine einfache Glaslinse anzuwenden, bezeichnen wir das Brechungsverhältnis beim Übergang von Luft in Glas mit $n:1$, die Radien der ersten und zweiten Fläche mit $(n-1)f$ und $(n-1)f'$ und die Dicke der Linse mit $ne$. Anstelle der dortigen Bezeichnungen haben wir also
\[
\begin{array}{ccc}
n^0&\mathit{hier}&1\\
n'&.\,.\,.\,.&n\\
n''&.\,.\,.\,.&1\\
t'&.\,.\,.\,.&e\\
u^0&.\,.\,.\,.&-\dfrac1f\\\noalign{\vskip 4pt}
u'&.\,.\,.\,.&-\dfrac1{f'}
\end{array}
\]
und folglich
\SourceLeaf{268}
\[
\begin{aligned}
g&=1+u^0t'=\frac{f-e}{f}\\
h&=t'=e\\
k&=u^0+u'+t'u^0u'=-\frac{f+f'-e}{ff'}\\
l&=1+u't'=\frac{f'-e}{f'}
\end{aligned}
\]
Für die Brennweite $\varphi$ erhalten wir also nach Artikel 9
\[
\varphi=\frac{ff'}{f+f'-e}
\]
für die beiden hier mit $E,E'$ zu bezeichnenden Hauptpunkte nach Artikel 6
\[
\begin{aligned}
E&=N^0+\frac{ef}{f+f'-e}=N^0+\frac{e\varphi}{f'}\\
E'&=N'-\frac{ef'}{f+f'-e}=N'-\frac{e\varphi}{f}
\end{aligned}
\]
und für die beiden Brennpunkte $F,F'$
\[
\begin{aligned}
F&=E-\varphi=N^0-\frac{f(f'-e)}{f+f'-e}\\
F'&=E'+\varphi=N'+\frac{f'(f-e)}{f+f'-e}
\end{aligned}
\]
Für den Schnittpunkt der Geraden, die ein Hauptstrahl im Inneren der Linse beschreibt, mit der Achse findet man leicht den folgenden Ausdruck, wobei die Gerade nötigenfalls vorwärts oder rückwärts verlängert wird
\[
x=N^0+\frac{nef}{f+f'}=N'-\frac{nef'}{f+f'}
\]
Diesen Punkt, der also von der Neigung des Hauptstrahls unabhängig ist, nennen manche Autoren den optischen Mittelpunkt der Linse. Diese Auszeichnung dürfte der Punkt, der sonst gar keine bemerkenswerten Eigenschaften hat, kaum verdienen. Die Bezeichnung scheint hier und da zu dem Irrtum verleitet zu haben, die einfachen Beziehungen zwischen Bild und Gegenstand, die bei einer unendlich dünnen Linse gelten, ließen sich allein durch den Bezug auf jenen Mittelpunkt auf eine Linse endlicher Dicke übertragen. Wie oben gezeigt, gilt diese Übertragung jedoch nur dann, wenn der Gegenstand auf den ersten und das Bild auf den zweiten Hauptpunkt bezogen wird. Bei einem System aus mehreren Linsen, also schon bei einem achromatischen Doppelobjektiv, kann ohnehin von einem Mittelpunkt in jenem Sinne gar keine Rede sein. Will man die Bezeichnung beibehalten, so würde ich es für angemessener halten, sie dem Punkt zu geben, der genau zwischen den beiden
\SourceLeaf{269}Hauptpunkten (und damit auch zwischen den beiden Brennpunkten) liegt und mit jenem Punkt nur dann zusammenfällt, wenn die Linse gleichseitig ist. Dieser Punkt hat die praktisch nützliche Eigenschaft, dass man ihn durch Umwenden der Linse leicht und genau bestimmen kann. Denn offenbar muss gerade dieser Punkt beim Umwenden wieder seinen früheren Platz einnehmen, wenn die Lage des Bildes eines festen Gegenstands unverändert bleiben soll.

Hier sei noch bemerkt, dass der Abstand der beiden Hauptpunkte
\[
E'-E=ne-\frac{e(f+f')}{f+f'-e}=(n-1)e-\frac{ee}{f+f'-e}
\]
beträgt und sich daher, insofern $e$ gegenüber $f+f'-e$ gewöhnlich sehr klein ist, von $(n-1)e$ oder von der mit $\frac{n-1}{n}$ multiplizierten Dicke der Linse kaum merklich unterscheidet.

\Article{14}
Für ein System von Linsen auf einer gemeinsamen Achse lassen sich die allgemeinen Formeln des Artikels 2, mit denen aus dem Weg des einfallenden Lichtstrahls der Weg des austretenden bestimmt wird, durch bequemere ersetzen. Dazu führt man anstelle der Radien der einzelnen brechenden Flächen und ihrer gegenseitigen Abstände die Brennweiten der einzelnen Linsen und die Abstände ihrer zweiten Hauptpunkte von den ersten Hauptpunkten der folgenden Linsen ein. Die neuen Formeln sind denen des Artikels 2 sehr ähnlich, enthalten aber nur halb so viele Elemente. Da sie sich sehr leicht aus dem Vorhergehenden ableiten lassen, genügt es, sie hier in unmittelbar verwendbarer Form anzugeben.

Wir bezeichnen die Brennweiten der einzelnen aufeinanderfolgenden Linsen mit $\varphi^0,\varphi',\varphi''$ usw. Für ihre Hauptpunkte weichen wir hier von der bisherigen Bezeichnungsweise ab. Wir bezeichnen die ersten mit $E^0,E',E''$ usw. und die zweiten mit $I^0,I',I''$ usw. Zur Abkürzung schreiben wir
\[
\begin{aligned}
-\frac1{\varphi^0}&=u^0,&-\frac1{\varphi'}&=u',&-\frac1{\varphi''}&=u''\quad\text{usw.}\\
E'-I^0&=t',&E''-I'&=t'',&E'''-I''&=t'''\quad\text{usw.}
\end{aligned}
\]
Die letzten Glieder in diesen Reihen können als solche durch ein Sternchen gekennzeichnet werden.

\SourceLeaf{270}Bringt man nun die Gleichungen für den einfallenden Strahl in die Form
\[
\begin{aligned}
y&=\beta^0(x-E^0)+b^0\\
z&=\gamma^0(x-E^0)+c^0
\end{aligned}
\]
und die für den austretenden Strahl in die folgende Form
\[
\begin{aligned}
y&=\beta^*(x-I^*)+b^*\\
z&=\gamma^*(x-I^*)+c^*
\end{aligned}
\]
so erhält man, wenn die vier Größen $g,h,k,l$ durch Formeln bestimmt werden, die mit den in Artikel 2 als (5) bezeichneten völlig übereinstimmen,
\[
\begin{aligned}
b^*&=gb^0+h\beta^0,&c^*&=gc^0+h\gamma^0\\
\beta^*&=kb^0+l\beta^0,&\gamma^*&=kc^0+l\gamma^0
\end{aligned}
\]
Für die beiden Hauptpunkte des Linsensystems als Ganzes erhält man
\[
\begin{aligned}
\text{für den ersten}\quad x&=E^0-\frac{1-l}{k}\\
\text{für den zweiten}\quad x&=I^*+\frac{1-g}{k}
\end{aligned}
\]
Ferner erhält man für die beiden Brennpunkte des Linsensystems
\[
\begin{aligned}
\text{für den ersten}\quad x&=E^0+\frac{l}{k}\\
\text{für den zweiten}\quad x&=I^*-\frac{g}{k}
\end{aligned}
\]
\[
\text{die Brennweite selbst ist}\quad=-\frac1k
\]

Die Formeln für den Fall, dass das System nur aus zwei Linsen besteht, verdienen es, eigens angegeben zu werden. Man erhält nämlich
\[
\begin{aligned}
g&=\frac{\varphi^0-t'}{\varphi^0}\\
h&=t'\\
k&=-\frac{\varphi^0+\varphi'-t'}{\varphi^0\varphi'}\\
l&=\frac{\varphi'-t'}{\varphi'}
\end{aligned}
\]
Die Werte von $x$ für die beiden Hauptpunkte sind
\SourceLeaf{271}
\[
E^0+\frac{t'\varphi^0}{\varphi^0+\varphi'-t'}\quad\text{und}\quad I'-\frac{t'\varphi'}{\varphi^0+\varphi'-t'}
\]
und die Brennweite ist
\[
=\frac{\varphi^0\varphi'}{\varphi^0+\varphi'-t'}
\]
Man sieht, dass diese Formeln denen ganz entsprechen, die in Artikel 13 zur Bestimmung der Hauptpunkte und der Brennweite einer einfachen Linse angegeben wurden. An die Stelle der dortigen $f^0,f',e$ treten hier die Größen $\varphi^0,\varphi',t'$.

Der Abstand der beiden Hauptpunkte beträgt im Fall zweier Linsen
\[
\begin{aligned}
&=I'-E^0-\frac{t'(\varphi^0+\varphi')}{\varphi^0+\varphi'-t'}\\
&=I^0-E^0+I'-E'-\frac{t't'}{\varphi^0+\varphi'-t'}
\end{aligned}
\]
Ist $t'$ sehr klein, wie es bei achromatischen Doppellinsen der üblichen Bauart immer der Fall ist, so wird das letzte Glied unbedeutend. Der Abstand der beiden Hauptpunkte einer solchen Doppellinse als Ganzes ist daher fast genau gleich der Summe der beiden Werte, die dieser Abstand in den einzelnen Linsen hat.

Es ist übrigens unmittelbar klar, dass sich sämtliche in diesem Artikel angegebenen Formeln ohne jede Änderung auf den Fall übertragen lassen, dass statt einfacher Linsen Teilsysteme von Linsen zu einem Gesamtsystem vereinigt werden sollen.

\Article{15}
Die optischen Erscheinungen bei einer einfachen Linse wie auch bei einem System mehrerer Linsen auf einer gemeinsamen Achse hängen, wie wir gezeigt haben, von drei Elementen ab. Diese werden durch das Brechungsverhältnis (oder durch die Brechungsverhältnisse, wenn sie für die verschiedenen Linsen verschieden sind) sowie durch die Lagen und Radien der brechenden Flächen bestimmt. Da diese Größen gewöhnlich nicht unmittelbar bekannt sind, bleibt noch einiges über die Methode zu sagen, mit der man umgekehrt jene drei Elemente aus beobachteten Erscheinungen ableiten kann. Wir bezeichnen die verschiedenen dabei in Frage kommenden Punkte der Achse wie folgt:
\SourceLeaf{272}$\xi$ ist ein Gegenstand und $\xi'$ sein Bild. $F$ und $F'$ sind der erste und der zweite Brennpunkt, $E$ und $E'$ der erste und der zweite Hauptpunkt, und schließlich ist $D$ ein Punkt, der mit der Linse (oder dem Linsensystem) fest verbunden ist. Dieselben Buchstaben bezeichnen wie immer die Koordinaten dieser Punkte in jedem Versuch. Wir setzen ferner die Brennweite $=f$ und schreiben für die Abstände des Punktes $D$ von den Brennpunkten $D-F=p$ und $F'-D=q$. Die drei Größen $f,p,q$ kann man als die Elemente der Linse betrachten. Zu ihrer Bestimmung sind daher immer drei Versuche erforderlich. Man muss bei drei verschiedenen Lagen des Gegenstands und seines Bildes relativ zur Linse deren Abstände vom Punkt $D$ messen. Diese Aufgabe wollen wir zunächst ganz allgemein lösen.

Die Werte von $D-\xi$ und $\xi'-D$ seien in einem Versuch $a,b$, in einem zweiten $a',b'$ und in einem dritten $a'',b''$. Die allgemeine Gleichung
\[
(F-\xi)(\xi'-F')=ff
\]
liefert uns demnach
\[
\begin{aligned}
(a-p)(b-q)&=ff\\
(a'-p)(b'-q)&=ff\\
(a''-p)(b''-q)&=ff
\end{aligned}
\]
woraus man durch Elimination leicht erhält
\[
\begin{aligned}
p&=a-\frac{(a'-a)(a''-a)(b'-b'')}{R}\\
q&=b-\frac{(b-b')(b-b'')(a''-a')}{R}\\
ff&=\frac{(a'-a)(a''-a)(a''-a')(b-b')(b-b'')(b'-b'')}{RR}
\end{aligned}
\]
wobei zur Abkürzung
\[
(a''-a)(b-b')-(a'-a)(b-b'')=R
\]
geschrieben wird. Man kann $R$ auch in die folgende Form bringen
\[
\begin{aligned}
R&=(a''-a')(b-b')-(a'-a)(b'-b'')\\
&=(a''-a')(b-b'')-(a''-a)(b'-b'')
\end{aligned}
\]
und $p$ und $q$ in die folgenden Formen
\SourceLeaf{273}
\[
\begin{aligned}
p&=a'-\frac{(a'-a)(a''-a')(b-b'')}{R}\\
&=a''-\frac{(a''-a)(a''-a')(b-b')}{R}\\
q&=b'-\frac{(b-b')(b'-b'')(a''-a)}{R}\\
&=b''-\frac{(b-b'')(b'-b'')(a'-a)}{R}
\end{aligned}
\]

\Article{16}
Der im vorigen Artikel angegebenen allgemeinen Lösung sind noch einige Bemerkungen hinzuzufügen.

I. Es wird vorausgesetzt, dass der Gegenstand in allen drei Versuchen auf derselben Seite der Linse liegt. Hält man es für zweckmäßig, die Linse in einem der Versuche umzukehren, so kann man sich diesen Versuch so vorstellen, als wäre das Bild der Gegenstand und der Gegenstand das Bild. Dadurch wird dieser Fall auf den vorigen zurückgeführt.

II. Für sich genommen lässt die Formel für $ff$ offen, ob $f$ positiv oder negativ anzusetzen ist. Dies entscheidet sich aber bereits daran, ob das Bild aufrecht oder umgekehrt ist, da $\xi'-F'$ und $f$ im ersten Fall entgegengesetzte und im zweiten gleiche Vorzeichen haben müssen. Dabei ist zu beachten, dass die praktische Anwendung bei aller Allgemeingültigkeit der analytischen Lösung auf reelle Bilder (also bei einzelnen Linsen auf positive Brennweiten) beschränkt bleibt, sofern man keine besonderen Hilfsmittel zur Bestimmung der Lage virtueller Bilder heranzieht.

III. Da die Versuche immer nur einen begrenzten Grad an Genauigkeit zulassen, hängt die Zuverlässigkeit der Ergebnisse sehr davon ab, welche Kombinationen man wählt. Im Allgemeinen kann als Regel gelten, dass sich durch drei Versuche, von denen zwei unter Umständen, die sich nur wenig voneinander unterscheiden, ausgeführt werden, jedenfalls nicht alle drei Elemente genau bestimmen lassen.

\Article{17}
Bei einer einfachen Linse ebenso wie bei einer Linse aus zwei oder mehr sehr nahe beieinanderliegenden Linsen (wie bei achromatischen Objektiven üblicher Bauart) haben die beiden Haupt\SourceLeaf{274}punkte einen geringen Abstand voneinander. Könnte man diesen Abstand $E'-E=\lambda$ als bekannte Größe betrachten, so würden \textit{zwei} Versuche genügen, da die Gleichung
\[
p+q=2f+\lambda
\]
an die Stelle des dritten Versuchs tritt. Verbindet man mit ihr die beiden anderen Gleichungen
\[
\begin{aligned}
(a-p)(b-q)&=ff\\
(a'-p)(b'-q)&=ff
\end{aligned}
\]
so erhält man nach der Elimination von $p$ und $q$ zur Bestimmung von $f$ die Gleichung
\[
\begin{aligned}
\frac{(a'+b'-a-b)^2}{(a'-a)(b-b')}.ff+2(a+b+a'+b'-2\lambda)f\\
{}-(a+b'-\lambda)(a'+b-\lambda)=0
\end{aligned}
\]
Diese quadratische Gleichung wird linear, wenn $a'+b'-a-b=0$ gilt, das heißt, wenn die beiden Versuche so angeordnet sind, dass der Abstand des Bildes vom Gegenstand in beiden derselbe bleibt, während die Linse zwei verschiedene Positionen einnimmt. Dieser Abstand sei $=c$, also $a=c-b$ und $a'=c-b'$. Daraus ergibt sich
\[
4(c-\lambda)f=(c-\lambda+b'-b)(c-\lambda-b'+b)
\]
oder
\[
f=\tfrac14(c-\lambda)-\frac{(b'-b)^2}{4(c-\lambda)}
\]
Für jeden vorgegebenen Wert von $c$ muss $F-\xi$ der Gleichung
\[
F-\xi+\frac{ff}{F-\xi}=F-\xi+\xi'-F'=c-2f-\lambda
\]
genügen. deren zwei Wurzeln
\[
\begin{aligned}
F-\xi&=\tfrac12(c-2f-\lambda)+\tfrac12\BareRoot{(c-4f-\lambda)(c-\lambda)}\\
F-\xi&=\tfrac12(c-2f-\lambda)-\tfrac12\BareRoot{(c-4f-\lambda)(c-\lambda)}
\end{aligned}
\]
reell und verschieden sind, wenn $c$ größer als $4f+\lambda$ ist. Dann gibt es für einen festen Gegenstand $\xi$ immer zwei verschiedene Positionen der Linse, bei denen das Bild mit dem Punkt $\xi+c$ zusammenfällt. Das Produkt dieser beiden Werte von $F-\xi$, also $(a-p)(a'-p)$, ist $=ff$, woraus zugleich hervorgeht,
\SourceLeaf{275}dass $a'-p=b-q$ und $b'-q=a-p$ gelten, folglich
\[
\begin{aligned}
p&=\tfrac12(2f+c+\lambda-b-b')\\
q&=\tfrac12(2f-c+\lambda+b+b')\\
E&=D+\tfrac12(b+b'-c)-\tfrac12\lambda\\
E'&=D+\tfrac12(b+b'-c)+\tfrac12\lambda
\end{aligned}
\]

\Article{18}
In der Stellung der Linse, in der $F-\xi=f$ gilt, ist $\xi'-\xi=4f+\lambda$, oder das Bild hat den kleinsten Abstand vom Gegenstand. Es entfernt sich von ihm, sobald man die Linse aus dieser Stellung nach der einen oder anderen Seite verschiebt, anfangs aber offenbar sehr langsam. Wird für $c$ ein Wert gewählt, der $4f+\lambda$ nur wenig übersteigt, so lassen die Versuche zur Bestimmung der beiden erforderlichen Linsenstellungen oder der Werte von $b$ und $b'$ folglich nur eine vergleichsweise geringe Genauigkeit zu. Diese Unsicherheit wirkt sich in vollem Umfang auf die Bestimmung von $E$ und $E'$ aus. Zu \textit{diesem} Zweck ist das Verfahren unter solchen Umständen daher kaum brauchbar. Anders verhält es sich, wenn es nur um die Bestimmung der Brennweite geht. Die Genauigkeit nimmt durch jenen Umstand überhaupt nicht ab, da in den Ausdruck für $f$ nur das Quadrat von $b'-b$ eingeht. Das Verfahren ist in diesem Fall zudem bequemer durchzuführen, da außer dem Abstand $c$ nur die Verschiebung der Linse um $b'-b$ gemessen werden muss. Die absoluten Werte von $b$ und $b'$ sind also nicht nötig.

\Article{19}
Vernachlässigt man $\lambda$ ganz und setzt also
\[
f=\tfrac14c-\frac{(b'-b)^2}{4c}
\]
so stimmt das beschriebene Verfahren mit dem überein, das \textsc{Bessel} im 17. Band der Astronomischen Nachrichten vorgeschlagen und zur Bestimmung der Brennweite des Objektivs des Königsberger Heliometers angewandt hat. Die exakte Formel zeigt, dass man bei Vernachlässigung von $\lambda$ die Brennweite um
\SourceLeaf{276}
\[
\tfrac14\lambda+\frac{\lambda(b'-b)^2}{4c(c-\lambda)}
\]
zu groß erhält. Das zweite Glied kann unter den genannten Umständen als unmerklich betrachtet werden. Für ein Ergebnis, das der mit dem Verfahren an sich möglichen Genauigkeit entspricht, muss man $\lambda$ daher unbedingt berücksichtigen. Diese Größe genau zu bestimmen ist allerdings mit einigen Schwierigkeiten verbunden. Bei einer einfachen Linse genügt es, aus ihrer gemessenen Dicke und dem ungefähr bekannten Brechungsverhältnis den in Artikel 13 angegebenen Näherungswert für $\lambda$ zu berechnen. Auch bei einer achromatischen Doppellinse kann man gegebenenfalls den in Artikel 14 genannten Näherungswert verwenden, sofern man die Dicke jedes einzelnen Bestandteils genau bestimmen kann. Um wenigstens eine ungefähre Vorstellung davon zu bekommen, welchen Einfluss die Vernachlässigung von $\lambda$ haben kann, betrachten wir als Beispiel ein Objektiv, bei dem die Kronglaslinse 7 Linien und die Flintglaslinse 3 Linien dick ist. Für die erste nehmen wir ein Brechungsverhältnis von 1,528 an und für die zweite eines von 1,618. Damit beträgt der Abstand der beiden Hauptpunkte näherungsweise
\[
\begin{array}{lr}
\text{für die Kronglaslinse}&2{,}42\\
\text{für die Flintglaslinse}&1{,}15\\
\text{und für die zusammengesetzte Linse}&3{,}57\ \text{Linien}
\end{array}
\]
sodass die Brennweite um 0,89 Linien zu groß ausfällt. Bei einem Objektiv mit 8 Fuß Brennweite und den vorausgesetzten Abmessungen würde der Fehler also etwa $\frac1{1300}$ des Ganzen betragen.

\Article{20}
Kann man das im vorigen Artikel angegebene Verfahren zur Bestimmung von $\lambda$ nicht anwenden oder will man sich damit nicht begnügen, so scheint der folgende Weg am besten geeignet, um die Größe durch unmittelbare Versuche zu bestimmen.

Man bestimme die Lage des Bildes eines sehr weit entfernten Gegenstands (so gut wie möglich auf der Achse der Linse) relativ zum Punkt $D$. Soweit man die Entfernung des Gegenstands als unendlich groß betrachten kann, fällt das Bild
\SourceLeaf{277}in $F'$, und der gemessene Abstand $F'-D$ ergibt somit unmittelbar $q$. Man wiederhole den Versuch mit umgekehrter Linse. Das Bild fällt dann in $F$, und sein Abstand von $D$ ergibt den Wert von $p$. Für den dritten Versuch bringe man den Gegenstand (auf der Seite von $F$) möglichst nahe an die Linse. Man bestimme den Abstand des Bildes von diesem Gegenstand $=\xi'-\xi$ und zugleich den Abstand $D-\xi=a''$ und setze $\xi'-D=\xi'-\xi-a''=b''$. Man erhält also
\[
(p-a'')(q-b'')=ff
\]
oder
\[
\lambda=p+q-2\BareRoot{(p-a'')(q-b'')}
\]
Konnte man die Messungen in allen drei Versuchen mit größter Genauigkeit durchführen, so sind allein dadurch alle drei Elemente $p,q,f$ hinreichend genau bestimmt, und es sind keine weiteren Versuche nötig. Möchte man aber $f$ noch genauer erhalten, so sind diese Versuche nur als Vorbereitung auf das Verfahren des Artikels 18 zu betrachten. Diese Vorbereitung liefert den Wert von $\lambda$. Um klarer zu sehen, wovon die Genauigkeit der so erhaltenen Bestimmung von $\lambda$ hauptsächlich abhängt, bringen wir die obige Formel für $\lambda$ in die folgende Form
\[
\lambda=a''+b''+\frac{(p-a''-\BareRoot{(p-a'')(q-b'')})^2}{p-a''}
\]
und beachten, dass $p-a''-\BareRoot{(p-a'')(q-b'')}$ den Abstand des Gegenstands im dritten Versuch vom ersten Hauptpunkt darstellt, $p-a''$ hingegen den Abstand dieses Gegenstands vom ersten Brennpunkt. Daraus geht hervor, dass das letzte Glied der Formel für $\lambda$ unter den gegebenen Umständen sehr klein wird und sein berechneter Wert durch kleine Ungenauigkeiten in den Werten von $p,q,a'',b''$ nur wenig beeinflusst wird. Die Genauigkeit der Bestimmung von $\lambda$ hängt daher hauptsächlich von der Genauigkeit ab, mit der $\xi'-\xi=a''+b''$ gemessen wird.

\Article{21}
Zum Verfahren des vorigen Artikels verdienen hier noch einige Bemerkungen Platz.

I. Für den dritten Versuch, bei dem das Bild nur virtuell ist, reichen die sonst brauchbaren Mittel nicht aus. Das folgende Verfahren verei\SourceLeaf{278}nt jedoch einfache Handhabung und Genauigkeit. Auf einer ebenen Fläche zeichnet man einen Kreis, der ebenso groß oder etwas größer ist als der vorspringende Rand der Linsenfassung, und kennzeichnet den Mittelpunkt durch zwei feine, sich kreuzende Linien. Man legt die Linse mit ihrer Fassung so auf die Fläche, dass die Fassung konzentrisch zum Kreis liegt. Dann stellt man ein zusammengesetztes Mikroskop mit Fadenkreuz auf einem festen Stativ senkrecht darüber und verschiebt es in seiner Hülse, bis das Bild des Linienkreuzes genau mit dem Fadenkreuz zusammenfällt. Schließlich nimmt man die Linse weg und nähert das Mikroskop durch Verschieben in der Hülse der Ebene, bis das Bild des Linienkreuzes wieder mit dem Fadenkreuz des Mikroskops zusammenfällt. Diese letzte Verschiebung lässt sich mit irgendeinem geeigneten Mittel leicht genau messen. Sie entspricht dem Abstand des Gegenstands (des Linienkreuzes) von seinem durch die Glaslinie erzeugten Bild $=\xi'-\xi$. Den Punkt auf der Linsenachse, der in der den vorspringenden Rand der Fassung berührenden Ebene liegt, kann man als festen Punkt $D$ selbst wählen. In diesem Fall gilt $a''=0$, $b''=\xi'-\xi$. Hat man einen anderen Punkt $D$ gewählt, kann man ihn mit jenem Punkt durch naheliegende Mittel vergleichen, um $a''$ zu finden.

II. Ist die Entfernung des für den ersten und zweiten Versuch benutzten Gegenstands zwar groß, aber nicht groß genug, um sein Bild als genau mit dem Brennpunkt zusammenfallend anzusehen, so ist eine Korrektur nötig. Man erhält sie, indem man das Quadrat der Brennweite durch die Entfernung des Gegenstands teilt. Diese Korrektur zieht man von den Abständen des Bildes vom Punkt $D$ ab, um die Größen $q$ und $p$ genau zu erhalten. Dafür braucht man offenbar nur eine grobe Näherung für die Brennweite und die Entfernung, sofern letztere sehr groß ist. Ebenso leicht lässt sich diese Korrektur jedoch durch direkte, streng exakte Formeln bestimmen. Für den ersten Versuch sei $a$ der Wert von $D-\xi$ und $b$ der Wert von $\xi'-D$. Für den zweiten Versuch hingegen, bei dem die Linse in umgekehrter Stellung verwendet wird, bezeichne man den Abstand $D-\xi$ mit $b'$ und $\xi'-D$ mit $a'$. Dieses Vorgehen läuft auf dasselbe hinaus wie das in Artikel 16, I, angegebene und bietet uns den Vorteil, dass die Gleichungen für die drei Versuche
\SourceLeaf{279}
\[
\begin{aligned}
(a-p)(b-q)&=ff\\
(b'-q)(a'-p)&=ff\\
(a''-p)(b''-q)&=ff
\end{aligned}
\]
mit denen übereinstimmen, von denen wir in Artikel 15 ausgingen. Damit bleiben auch die durch Elimination daraus gewonnenen Formeln gültig. Ist man beim zweiten Versuch so vorgegangen, dass das Bild im Raum dieselbe Lage hat wie im ersten (was leicht zu erreichen ist, obwohl sich das Ergebnis bei der vorausgesetzten großen Entfernung des Gegenstands nicht merklich ändert, wenn man es damit nicht so genau nimmt), so gilt $a+b=b'+a'$. Bezeichnen wir diese Größe mit $c$, so vereinfachen sich dadurch die Formeln aus Artikel 15 noch etwas. Aus der zweiten Formel für $p$ und der ersten für $q$ ergibt sich nämlich
\[
\begin{aligned}
p&=a'-\frac{(a'-a'')(b-b'')}{c-a''-b''}\\
q&=b-\frac{(a'-a'')(b-b'')}{c-a''-b''}
\end{aligned}
\]

III. Auch wenn man das Verfahren aus Artikel 20 nicht zur vollständigen Bestimmung der Elemente verwenden, sondern die genaueste Bestimmung der Brennweite der Methode aus Artikel 17 vorbehalten möchte, bleibt das Verfahren aus Artikel 20 doch am besten geeignet, die Lage der beiden Hauptpunkte festzulegen. Es ergibt sich nämlich
\[
\begin{aligned}
E&=D+\tfrac12(q-p)-\tfrac12\lambda=D+\tfrac12(b-a')-\tfrac12\lambda\\
E'&=D+\tfrac12(q-p)+\tfrac12\lambda=D+\tfrac12(b-a')+\tfrac12\lambda
\end{aligned}
\]

\Article{22}
Einer einfachen Linse und, allgemeiner gesprochen, auch einem Linsensystem kann man nur dann eine bestimmte Brennweite und bestimmte Lagen der Haupt- und Brennpunkte zuordnen, wenn es um Lichtstrahlen mit bestimmter Brechbarkeit geht. Bei Strahlen anderer Brechbarkeit liegen diese Punkte anders, und die Brennweite hat einen anderen Wert. Nicht homogenes Licht von Gegenständen wird daher beim Durchgang durch Gläser farblich zerstreut. Diese Farbzerstreuung lässt sich durch die Kombination von zwei oder
\SourceLeaf{280}mehr Linsen aus verschiedenen Glasarten aufheben. Ein vollkommen achromatisches Objektiv setzt jedoch voraus, dass sich parallele Strahlen unabhängig von ihrer Farbe in einem einzigen Punkt vereinigen. Das gilt sowohl für achsenparallele als auch für schräg zur Achse einfallende Strahlen. Anders gesagt, die verschiedenfarbigen Bilder eines ausgedehnten, als unendlich weit entfernt betrachteten Gegenstands müssen in derselben Ebene liegen und gleich groß sein. Die erste Bedingung beruht darauf, dass der zweite Brennpunkt für verschiedenfarbige Strahlen derselbe ist, die zweite darauf, dass die Brennweiten gleich sind. Da die Brennweite der Abstand des zweiten Brennpunkts vom zweiten Hauptpunkt ist, kann man die beiden Bedingungen auch so ausdrücken, dass beide Punkte für rote und violette Strahlen dieselben sein müssen. Ist nur die erste Bedingung erfüllt, so liefern die zur Achse geneigten Strahlen kein reines Bild. Ein \textit{sehr} kleiner Unterschied zwischen den Brennweiten für verschiedenfarbige Strahlen darf jedoch stets als völlig unschädlich gelten.

In der Theorie der achromatischen Objektive berücksichtigt man gewöhnlich nur die erste Bedingung. Bei der üblichen Bauart dieser Objektive berühren sich die beiden Linsen jedoch oder liegen äußerst dicht beieinander. Die unterschiedliche Brechbarkeit der Lichtstrahlen beeinflusst daher die Lage der Hauptpunkte so wenig, dass die zweite Bedingung von selbst erfüllt ist. Auch wenn sie nicht genau erfüllt ist, ist die Annäherung so gut, dass daraus keine merkliche Unvollkommenheit entstehen kann. Hält man es für der Mühe wert, so kann man außerdem die Dicken der Linsen so berechnen, dass der zweite Hauptpunkt für Strahlen unterschiedlicher Brechbarkeit genau derselbe ist.

Anders verhält es sich, wenn die konvexe Kronglaslinse von der konkaven Flintglaslinse durch einen beträchtlichen Abstand getrennt ist. Es lässt sich leicht zeigen, dass bei Werten für diesen Abstand und die Brennweiten der einzelnen Linsen, für die der zweite Brennpunkt des Linsensystems bei verschiedenfarbigen Strahlen derselbe bleibt, die Brennweite des Systems für violette Strahlen zwangsläufig größer ist als für rote. Der Unterschied hat dieselbe Größenordnung wie der bei einfachen Linsen, aber die umgekehrte Richtung. Das gilt auch dann noch, wenn man, wie bei den sogenannten dialytischen Fernrohren, die zweite Linse durch
\SourceLeaf{281}eine Kombination aus einer Flintglaslinse und einer Kronglaslinse ersetzt, die sich berühren oder in sehr geringem Abstand voneinander liegen. Auf diese Weise bleibt es stets unmöglich, von einem ausgedehnten Gegenstand ein vollkommen farbreines Bild zu erzeugen. Soll das violette Bild in derselben Entfernung vom Linsensystem liegen wie das rote, so ist es zwangsläufig größer als dieses.

Man darf daraus keineswegs schließen, dass \textit{Fernrohre} der zuletzt beschriebenen Bauart hinsichtlich der Achromasie unvollkommener bleiben müssen als Fernrohre mit achromatischen Objektiven herkömmlicher Bauart, die ein vollkommen farbreines Bild erzeugen. Vielmehr lässt sich gerade das Gegenteil behaupten. Bei einer gut berechneten Anordnung der Okulare können jene Fernrohre dem Auge das farbreinere Bild liefern.

Tatsächlich kann ein vom Objektiv erzeugtes vollkommen farbreines Bild, ob reell oder virtuell, dem \textit{Auge} wegen der von den Okularlinsen verursachten Farbzerstreuung nicht vollkommen rein \textit{erscheinen}. Durch eine besondere Anordnung der Okulare verhindert man zwar den sogenannten farbigen Rand, kann damit aber die Längenabweichung nicht beseitigen. Diese wird noch dadurch vergrößert, dass das menschliche Auge selbst nicht achromatisch ist. Man erreicht nur, dass die letzten Bilder, das rote und das violette, scheinbar gleich groß sind. Man erreicht damit weder, dass sie in gleicher Entfernung liegen, noch, dass sie \textit{zugleich} scharf erscheinen.

Die ungleiche Größe der ersten Bilder, des roten und des violetten, ist bei dialytischen Objektiven unvermeidlich. Durch eine geeignete Gestaltung der Okulare lässt sie sich aber sehr gut ausgleichen, sodass der sichtbare farbige Rand ebenso gut beseitigt wird wie bei Fernrohren üblicher Bauart. Die eben erwähnte zweite Unvollkommenheit bleibt auch hier bestehen, solange das erste rote und das erste violette Bild in gleicher Entfernung vom Objektiv liegen.

Es ist also klar, dass zur Erzeugung eines vollkommen farbreinen Bildes \textit{im Auge} das erste Bild eine gewisse Längenabweichung haben \textit{muss}. Diese Abweichung hängt von den Eigenschaften der Okulare und von der fehlenden Achromasie des menschlichen Auges ab. Theoretisch lässt sich auch ein Objektiv üblicher Bauart so berechnen, dass eine vorgegebene Längenabweichung entsteht. Abgesehen von der Schwierigkeit, bei der Herstellung die ganze
\SourceLeaf{282}Genauigkeit zu erreichen, die zur Erzeugung so sehr kleiner Unterschiede nötig ist, würde diese Längenabweichung aber immer nur für ein bestimmtes Okular passen. Bei der dialytischen Bauart lässt sich dagegen die Doppellinse, die den zweiten Teil des Objektivs bildet, gegen den ersten Teil verschieben. So erhält man die für jedes Okular erforderliche Längenabweichung, während das Okular so gestaltet werden kann, dass der farbige Rand in der nötigen Weise beseitigt wird. Im Übrigen muss ich mich hier auf diesen kurzen Hinweis beschränken und eine ausführlichere Behandlung dieses interessanten Gegenstands einer anderen Gelegenheit vorbehalten.

%
\clearpage
\thispagestyle{empty}\SourceLeaf{283}
\pdfbookmark[0]{Anzeigen eigener Abhandlungen}{de-anzeigen-title}\hypertarget{de-anzeigen-title}{}\zlabel{de-anzeigen-title}
\begin{center}
\vspace*{2in}
{\Large ANZEIGEN\par}
\vspace{0.5in}
EIGENER\par
\vspace{0.5in}
{\Large ABHANDLUNGEN.\par}
\end{center}
\clearpage
\SourceLeaf{285}
\fancyhead[L]{\small Anzeigen eigener Abhandlungen}
\pdfbookmark[1]{Göttingische gelehrte Anzeigen. 5. April 1813.}{de-anzeige-1813-april5}
\begin{center}
\rule{0.85\textwidth}{0.3pt}\par
Göttingische gelehrte Anzeigen. 5. April 1813.\par
\rule{0.85\textwidth}{0.3pt}
\end{center}
\medskip
Am 18. März reichte Professor \textsc{Gauss} bei der Königlichen Sozietät einen Vortrag mit dem folgenden Titel ein:
\begin{center}
\textit{Theoria attractionis corporum sphaeroidicorum ellipticorum homogeneorum, methodo nova tractata.}
\end{center}
Bekanntlich haben sich seit \textsc{Newton}s Zeiten die bedeutendsten Geometer mit dieser berühmten Aufgabe beschäftigt, beinahe im Wettstreit miteinander. \textsc{Newton} tat den ersten Schritt, indem er zeigte, wie sich die Anziehung auf einen Punkt auf der Achse eines Rotationssphäroids bestimmen lässt. Außerdem zeigte er, in welchem einfachen Verhältnis die Anziehungen auf alle Punkte stehen, die im Innern des Sphäroids auf ein und demselben Durchmesser liegen. Danach gelang es \textsc{Maclaurin}, in seiner berühmten Preisschrift über Ebbe und Flut die Anziehung auf alle Punkte der Oberfläche des Sphäroids zu bestimmen. Nach \textsc{Newton}s Lehrsatz ließen sich auch die Anziehungen im Innern darauf zurückführen, sodass nur noch die Anziehung auf die äußeren Punkte zu bestimmen war. Das war freilich der schwierigste Teil der Aufgabe. Auch hier tat \textsc{Maclaurin} bereits einen Schritt. Er bestimmte die Anziehung auf die Punkte in der Verlängerung des Äquators und der Achse. \textsc{Maclaurin}s Entdeckungen wurden allgemein als Meisterwerke der Synthese bewundert und eine Zeit lang als Beweise dafür angesehen, dass es Fälle gibt, in denen die synthetische Methode einen entschiedenen Vorzug vor
\SourceLeaf{286}der analytischen hat. \textsc{Lagrange} verhalf der analytischen Methode wieder zu ihrem Recht, indem er mit ihr eine Aufgabe löste, die nur der Synthese zugänglich erschienen war, und mit der ihm eigenen Gewandtheit zeigte, wie sich alle Entdeckungen \textsc{Maclaurin}s auf analytischem Weg gewinnen lassen. Obwohl dies in der Sache selbst keinen neuen Fortschritt brachte, musste es doch als höchst wichtige Vorbereitung für die späteren Arbeiten gelten. \textsc{Legendre} gelang es, die Theorie der Anziehung von Rotationssphäroiden zu vollenden, indem er den schönen Lehrsatz fand und bewies. Haben die beiden erzeugenden Ellipsen denselben Brennpunkt, so hat die Anziehung eines Sphäroids auf einen äußeren Punkt dieselbe Richtung wie die Anziehung auf denselben Punkt durch ein zweites Sphäroid, dessen Oberfläche durch diesen Punkt geht. Die erste Anziehung verhält sich zur zweiten wie die Masse des ersten Sphäroids zur Masse des zweiten.

All dies bezieht sich auf Sphäroide, die durch Drehung einer halben Ellipse um die eine oder die andere Achse entstehen. Nun blieb aber noch die weit schwierigere Aufgabe, die Anziehung eines Ellipsoids zu bestimmen, bei dem auch der Äquator elliptisch ist, also eines Körpers, dessen jeder Schnitt mit einer Ebene eine Ellipse ergibt. Die Bestimmung der Anziehung auf Punkte in Richtung der drei Hauptachsen hatte bereits \textsc{Maclaurin} angedeutet, und \textsc{d'Alembert} und \textsc{Lagrange} hatten dafür analytische Beweise gegeben. Außerdem hatte \textsc{Legendre} durch Induktion die allgemeine Gültigkeit seines eben angeführten schönen Lehrsatzes vermutet, ohne einen strengen Beweis finden zu können. Es blieb \textsc{Laplace} vorbehalten, diese Lücke zu füllen und die Lösung der Aufgabe in ihrer ganzen Allgemeinheit zu vollenden (1782). Damit, könnte man glauben, war die Untersuchung abgeschlossen. Doch schon der Umstand, dass sich seitdem mehrere Geometer erneut mit demselben Gegenstand beschäftigt haben, zeigt, dass noch viel zu wünschen übrig blieb. Das Erste und Wesentlichste bei einer Aufgabe ist immer, dass sie überhaupt gelöst wird. Zum selben Ziel führen aber oft mehrere Wege. Nicht selten gelangt man zunächst auf einem langen, dornigen Umweg ans Ziel. Der kürzeste, wahre, echte Weg wird erst viel später entdeckt. \textsc{Laplace}s Lösung ist ein schönes Zeugnis feinster analytischer Kunst. Doch der Weg, auf dem er zu ihr gelangt. ist lang und beschwerlich, und gewiss sind ihm nur wenige Geometer und
\SourceLeaf{287}Astronomen auf diesem Weg gefolgt. Auch der Gebrauch unendlicher Reihen, deren Konvergenz nicht bewiesen ist, beeinträchtigt die Klarheit und Schlüssigkeit des Beweises ein wenig. \textsc{Legendre} hat zwar 1788 eine andere Lösung gegeben, für die jedoch fast dasselbe gilt, was wir gegen die Lösung \textsc{Laplace}s eingewandt haben. Ein sachkundiger Richter, \textsc{Lagrange}, fällt über die Lösungen jener beiden großen Analytiker das folgende Urteil (in den \textit{Nouv. Mém. de l'Acad. de Berlin} 1793): ‘\textit{On ne peut regarder leurs solutions que comme des chefs-d'oeuvre d'analyse, mais on peut désirer encore une solution plus directe et plus simple: et les progrès continuels de l'analyse donnent lieu de l'espérer.}’ Seitdem haben auch \textsc{Biot} und \textsc{Plana} versucht, jene beiden Beweise zu verbessern und zu vereinfachen. So wertvoll diese Arbeiten sind, muss man diese Lösungen doch noch immer zu den verwickeltsten und subtilsten Anwendungen der Analysis rechnen.

Der Verfasser der vorliegenden Abhandlung war seit Langem davon überzeugt, dass die \textit{echte} Methode zur Lösung jener berühmten Aufgabe erst noch gefunden werden musste. Vor einem halben Jahr erhielt er Anlass, sich näher mit ihr zu beschäftigen. Er schlug einen von den bisherigen ganz verschiedenen Weg ein und hatte das Vergnügen, eine so überraschend kurze und einfache Lösung zu finden, dass sich das Wesentliche auf zwei Seiten darstellen ließ. Freilich hat er sie hier etwas ausführlicher vorgetragen. Zum einen wollte er sie auch weniger geübten Lesern verständlich machen, denen diese für die Gestalt der Erde so interessanten Untersuchungen bisher völlig unzugänglich waren. Dafür, dass sich die neue Lösung dazu uneingeschränkt eignet, hat er bereits mehrere Beweise. Zum anderen schien es der Mühe wert, die Gründe, auf denen sie beruht und die sich auch bei anderen Gelegenheiten oft mit Vorteil anwenden lassen, etwas ausführlicher darzulegen, als es für den unmittelbaren Zweck erforderlich gewesen wäre.

Wir wollen nun die Hauptpunkte der ganzen Lösung so kurz wie möglich darstellen, dabei aber so vollständig, wie es für Kenner nötig ist. Wir müssen hier darauf verzichten, auch für Leser, die mit Untersuchungen dieser Art noch nicht vertraut sind, ganz verständlich zu sein. Diese müssen wir auf die ausführliche Abhandlung selbst verweisen, die bereits gedruckt ist und in Kürze im zweiten Band der \textit{Commentationes recentiores} der Sozietät erscheinen wird.

\SourceLeaf{288}Der Verfasser beginnt damit, sechs verschiedene allgemeine Lehrsätze zu begründen, mit deren Hilfe sich dreifache Integrale über einen räumlichen Bereich auf zweifache Integrale allein über die Oberfläche des Körpers zurückführen lassen. Wir geben hier nur drei dieser Lehrsätze an, da die anderen für die vorliegende Untersuchung nicht nötig sind.

Es sei $\mathrm{d}s$ ein Element der Oberfläche eines Körpers von beliebiger Gestalt. Es seien $PQ,PM,PX,PY,PZ$ die Geraden, die von einem Punkt $P$ dieses Elements senkrecht zur Oberfläche nach außen, zum angezogenen Punkt $M$ und parallel zu den drei Koordinatenachsen gezogen werden. Ferner sei $r$ der Abstand des Punktes $M$ von $P$, $MQ$ der Winkel zwischen $PM$ und $PQ$, $MX$ der Winkel zwischen $PM$ und $PX$ und $QX$ der Winkel zwischen $PQ$ und $PX$. Schließlich bezeichne $\pi$ das Verhältnis des Kreisumfangs zum Durchmesser und $X$ die Anziehung, die der ganze Körper auf den Punkt $M$ parallel zur Koordinatenachse $x$ ausübt. Dann gilt
\[
\text{I.}\qquad \int\frac{\mathrm{d}s.\cos MQ}{rr}=0\text{ oder }=-4\pi
\]
je nachdem, ob $M$ außerhalb oder innerhalb des Körpers liegt, und
\[
\begin{aligned}
\text{II.}\qquad &\int\frac{\mathrm{d}s.\cos QX}{r}=X\\
\text{III.}\qquad &\int\frac{\mathrm{d}s.\cos MQ.\cos MX}{r}=-X
\end{aligned}
\]
wobei die Integrale über die ganze Oberfläche des Körpers zu erstrecken sind. Wir übergehen hier die Beweise dieser Lehrsätze und bemerken nur, dass die ersten beiden auf der Zerlegung des Körpers in Kegelelemente mit der Spitze in $M$ beruhen, der dritte hingegen auf der Zerlegung in prismatische Elemente parallel zur Koordinatenachse $x$.

Für die Oberfläche eines Ellipsoids mit den drei Halbachsen $A,B,C$ gilt zwischen den Koordinaten $x,y,z$ die Gleichung
\[
\frac{xx}{AA}+\frac{yy}{BB}+\frac{zz}{CC}=1
\]
Ferner gilt $\cos QX=\frac{x}{AA\rho}$, wenn man der Kürze halber setzt
\[
\BareRoot{(\frac{xx}{A^4}+\frac{yy}{B^4}+\frac{zz}{C^4})}=\rho
\]
Bezeichnen $a,b,c$ die Koordinaten des Punktes $M$, so gilt
\SourceLeaf{289}
\[
\begin{aligned}
r&=\BareRoot{[(a-x)^2+(b-y)^2+(c-z)^2]}\\
\cos MX&=\frac{a-x}{r}\\
\cos MQ&=\frac{1}{\rho r}(\frac{(a-x)x}{AA}+\frac{(b-y)y}{BB}+\frac{(c-z)z}{CC})
\end{aligned}
\]
Nun werden zwei neue Veränderliche $p,q$ eingeführt, von denen $x,y,z$ folgendermaßen abhängen.
\[
\begin{aligned}
x&=A\cos p\\
y&=B\sin p\cos q\\
z&=C\sin p\sin q
\end{aligned}
\]
Um also die ganze Oberfläche des Ellipsoids zu erfassen, muss man $p$ von $0$ bis $180^0$ und $q$ von $0$ bis $360^0$ laufen lassen. Schließlich setze man noch $X=ABC\xi$. Aus bekannten Gründen ergibt sich $\mathrm{d}s=\mathrm{d}p.\mathrm{d}q.ABC\rho\sin p$. Die drei obigen Lehrsätze nehmen damit die folgende Gestalt an, wenn man der Kürze halber
\[
\frac{(a-x)x}{AA}+\frac{(b-y)y}{BB}+\frac{(c-z)z}{CC}=\psi
\]
setzt.
\[
\begin{aligned}
[1]\qquad &\int\int\frac{\mathrm{d}p.\mathrm{d}q.\sin p.\psi}{r^3}=0\text{ oder }=-\frac{4\pi}{ABC}\\
[2]\qquad &\int\int\frac{\mathrm{d}p.\mathrm{d}q.\cos p.\sin p}{r}=A\xi\\
[3]\qquad &\int\int\frac{\mathrm{d}p.\mathrm{d}q.\sin p.\psi(a-x)}{r^3}=-\xi
\end{aligned}
\]
Man betrachte nun $A,B,C$ als bestimmte einzelne Werte dreier Veränderlicher $\alpha,\beta,\gamma$, die jedoch so miteinander verbunden sind, dass $\alpha\alpha-\beta\beta$ und $\alpha\alpha-\gamma\gamma$ konstant bleiben. Aus Formel [1] folgt leicht, dass bei unbegrenzt wachsendem $\alpha$ die Größe $\xi$ unbegrenzt abnimmt. Differenziert man [2] nach den Veränderlichen $\alpha,\beta,\gamma$ und verwendet dabei das Variationszeichen $\delta$, so erhält man
\[
\begin{aligned}
\alpha\delta\xi+\xi\delta\alpha&=-\int\int\frac{\mathrm{d}p.\mathrm{d}q.\cos p.\sin p.\delta r}{rr}\\
&=\delta\alpha.\int\int\frac{\mathrm{d}p.\mathrm{d}q.\sin p.x\psi}{r^3}
\end{aligned}
\]
\SourceLeaf{290}oder, wenn man hier für $\xi$ seinen Wert aus [3] einsetzt,
\[
\alpha\delta\xi=\delta\alpha.\int\int\frac{\mathrm{d}p.\mathrm{d}q.\sin p.a\psi}{r^3}
\]

Der Vergleich mit [1] ergibt
\[
[4]\qquad\delta\xi=0
\]
wenn der Punkt $M$ außerhalb des Ellipsoids liegt, und
\[
[5]\qquad\delta\xi=-\frac{4\pi a\delta\alpha}{\alpha\alpha\beta\gamma}
\]
wenn $M$ innerhalb liegt.

Aus [4] folgt, dass $\xi$ konstant ist oder dass die Anziehung der Masse proportional ist, und zwar für alle Sphäroide, deren Hauptschnitte Ellipsen mit denselben Brennpunkten sind, solange $M$ nicht innerhalb liegt. Die Bestimmung der Anziehung eines Sphäroids auf einen äußeren Punkt führt also auf die Bestimmung der Anziehung eines anderen Sphäroids zurück, das aus denselben Brennpunkten beschrieben wird und durch den angezogenen Punkt geht. Um diese Anziehung zu bestimmen, betrachte man den anderen Fall, in dem der angezogene Punkt innerhalb liegt. Setzt man
\[
\begin{aligned}
\beta\beta&=\alpha\alpha-AA+BB\\
\gamma\gamma&=\alpha\alpha-AA+CC
\end{aligned}
\]
in Gleichung [5] ein, setzt zugleich $\frac{A}{\alpha}=t$ und verwendet anstelle des Zeichens $\delta$ wieder das gewöhnliche $d$, so erhält man
\[
\xi=\frac{4\pi a}{A^3}\int\frac{tt\mathrm{d}t}{\BareRoot{[(1-(1-\frac{BB}{AA})tt)(1-(1-\frac{CC}{AA})tt)]}}
\]
wobei das Integral so festgelegt werden muss, dass es für $t=0$ verschwindet und dann für das \textit{bestimmte} Sphäroid bis $t=1$ zu erstrecken ist. Man erhält also im selben Sinne
\[
[6]\qquad X=\frac{4\pi aBC}{AA}\int\frac{tt\mathrm{d}t}{\BareRoot{[(1-(1-\frac{BB}{AA})tt)(1-(1-\frac{CC}{AA})tt)]}}
\]
Diese Formel gibt die Anziehung für alle Punkte an, die nicht außerhalb liegen. Da sie bis zur Oberfläche selbst gelten muss und die Anziehung äuße\SourceLeaf{291}rer Punkte bereits auf die Anziehung der Punkte auf der Oberfläche zurückgeführt wurde, ist die Aufgabe damit vollständig gelöst. (Es braucht kaum erwähnt zu werden, dass sich die Anziehung parallel zu den beiden anderen Hauptachsen jeweils einfach durch Vertauschen von $A,a$ mit $B,b$ oder mit $C,c$ ergibt.)

Gleichung [6] zeigt ferner, dass für einen inneren Punkt die Anziehung aller Sphäroide, die einander ähnlich sind und ähnlich liegen, dieselbe ist. Denkt man sich also ein solches Sphäroid in Schichten unterteilt, die durch ähnliche ellipsoidische Flächen begrenzt sind, so ist klar, dass alle außerhalb des angezogenen Punktes liegenden Schichten überhaupt nichts zur Anziehung beitragen und nur die Anziehung des sphäroidischen Kerns übrig bleibt, dessen Oberfläche durch den angezogenen Punkt geht.

Zum Schluss erwähnt der Verfasser noch die neueste Arbeit über denselben Gegenstand von Herrn \textsc{Ivory} in den \textit{Philos. Transact.} von 1809. Herr Graf \textsc{Laplace} machte ihn darauf aufmerksam, und der Verfasser lernte sie erst kennen, als seine eigene Abhandlung bereits ganz abgeschlossen war. Mit einem sehr glücklichen Einfall hat Herr \textsc{Ivory} die Anziehung auf einen äußeren Punkt auf die Anziehung auf einen inneren Punkt zurückgeführt. Die Art, wie er die Anziehung auf innere Punkte selbst bestimmt, ist zwar voller Scharfsinn und Kunstfertigkeit, beruht aber, ebenso wie \textsc{Laplace}s Lösung für äußere Punkte, zum Teil auf der Betrachtung unendlicher, nicht überall konvergierender Reihen und bleibt weit hinter der Einfachheit zurück, die man sich hätte wünschen können. Daher ist \textsc{Ivory}s Lösung der Aufgabe im Ganzen betrachtet im Grunde nicht viel weniger kunstvoll und verwickelt als die Lösungen von \textsc{Laplace} und \textsc{Legendre}. Im Übrigen beruhen jene Lösung und die hier besprochene auf ganz verschiedenen Grundlagen und haben gar nichts gemeinsam außer dem Gebrauch der zwei Veränderlichen, die oben mit $p,q$ bezeichnet sind.

\bigskip
\begin{center}
[\textit{Handschriftliche Bemerkung.}]
\end{center}
\medskip
Mit einer Methode, die der hier vorgetragenen ähnlich ist, bestimmt man auch die Funktion $V$, das heißt die Summe aller Teilchen eines Körpers, jedes geteilt durch seinen Abstand vom angezogenen Punkt.
\begingroup
\fancyhead{}
\clearpage
\SourceLeaf{292}
\GaussVSourceFolio{286}{L}{ANZEIGEN.}

Man findet nämlich allgemein
\[
V=-\tfrac12\int \mathrm{d}s\,.\cos QM
\]
also beim Ellipsoid, wenn $V=ABC.w$ gesetzt wird,
\[
\begin{aligned}
w&=\int\frac{\mathrm{d}p.\mathrm{d}q.\sin p}{2r}
 \left(\frac{x(x-a)}{AA}+\frac{y(y-b)}{BB}+\frac{z(z-c)}{CC}\right)\\
 &=-\tfrac12a\xi-\tfrac12b\eta-\tfrac12c\zeta
   +\int\frac{\mathrm{d}p.\mathrm{d}q.\sin p}{2r}
\end{aligned}
\]
Folglich
\[
\begin{aligned}
\delta w&=0 &&\text{für äußere Punkte}\\
\delta w&=-\left(1-\frac{aa}{\alpha\alpha}
 -\frac{bb}{\beta\beta}-\frac{cc}{\gamma\gamma}\right)
 \frac{2\alpha\delta\alpha.\pi}{\alpha\beta\gamma}
 &&\text{für innere Punkte}
\end{aligned}
\]

Für \textit{innere} Punkte wird demnach (I)
\[
\begin{aligned}
W={}&\frac{2\pi}{A}\int
 \frac{\mathrm{d}t}{\BareRoot{[(1-(1-\frac{BB}{AA})tt)(1-(1-\frac{CC}{AA})tt)]}}\\
&-\frac{2\pi aa}{A^3}\int
 \frac{tt\mathrm{d}t}{\BareRoot{[(1-(1-\frac{BB}{AA})tt)(1-(1-\frac{CC}{AA})tt)]}}\\
&-\frac{2\pi bb}{B^3}\int
 \frac{tt\mathrm{d}t}{\BareRoot{[(1-(1-\frac{CC}{BB})tt)(1-(1-\frac{AA}{BB})tt)]}}\\
&-\frac{2\pi cc}{C^3}\int
 \frac{tt\mathrm{d}t}{\BareRoot{[(1-(1-\frac{AA}{CC})tt)(1-(1-\frac{BB}{CC})tt)]}}
\end{aligned}
\]
wobei die Integrationen von $t=0$ bis $t=1$ erstreckt werden.

Für \textit{äußere} Punkte bestimmt man zuerst $A',B',C'$ mittels der Gleichungen
\[
\begin{gathered}
\frac{aa}{A'A'}+\frac{bb}{A'A'-AA+BB}+\frac{cc}{A'A'-AA+CC}=1,\\
B'B'=A'A'-AA+BB\\
C'C'=A'A'-AA+CC
\end{gathered}
\]
und substituiert diese Größen anstelle von $A,B,C$ in der Formel I.
%
\clearpage
\SourceLeaf{293}
\GaussVSourceUnnumbered
\pdfbookmark[1]{Göttingische gelehrte Anzeigen. 1829 October 12.}{de-anzeigen-1829-october-12}
\begin{center}
\rule{.70\linewidth}{.4pt}\\[.7\baselineskip]
Göttingische gelehrte Anzeigen. 1829 October 12.\\[.7\baselineskip]
\rule{.70\linewidth}{.4pt}
\end{center}

Am 28. September übergab Hofrat \textsc{Gauss} der Königlichen Sozietät eine Vorlesung:
\begin{center}
\textit{Principia generalia theoriae figurae fluidorum in statu aequilibrii,}
\end{center}
\noindent
über die wir hier Bericht zu erstatten haben. Ihr Gegenstand gehört in dasjenige
Gebiet der mathematischen Physik, das \textsc{Laplace} durch seine beiden in den
Jahren 1806 und 1807 erschienenen, in dieser Wissenschaft Epoche machenden
Abhandlungen, \textit{Théorie de l'action capillaire}, und \textit{Supplément à la théorie
de l'action capillaire} auf so glänzende Weise eröffnet hat. Zur Erklärung der
Gesetze, nach denen wir die Himmelskörper sich bewegen sehen, ist die Annahme
einer allgemeinen gegenseitigen Anziehung alles Materiellen, deren Stärke dem
Quadrat der Entfernung umgekehrt proportional ist, sowohl notwendig als auch
hinreichend. Die Schwere der Körper an der Oberfläche der Erde ist ebenfalls
nichts weiter als eine Wirkung dieser allgemeinen Kraft. Doch die vielfältigen
Erscheinungen, die Körper bei der Berührung darbieten, das Aufsteigen einiger
Flüssigkeiten in sehr engen Röhren, das Absinken anderer, die Adhäsion der Flüssigkeiten
an einigen festen Körpern, ihre Tropfengestalt auf anderen, die Kohäsion
usw., lassen sich aus einer Anziehung, die jenes Gesetz befolgt, nicht erklären,
da eine richtig durchgeführte Rechnung leicht zeigt, dass ein einzelner Körper, dessen
Abmessungen gegenüber denen der ganzen Erde verschwinden, auf einen beliebig
gelegenen Punkt nach jenem Gesetz
\clearpage
\SourceLeaf{294}
\GaussVSourceFolio{288}{L}{ANZEIGEN.}
\noindent
nur eine gegenüber der Schwere unmerkliche Anziehung ausüben kann. Man ist daher
gezwungen, das Gesetz der allgemeinen Anziehung für sehr kleine Entfernungen zu
modifizieren oder, was dasselbe ist, neben jener dem Quadrat der Entfernung
umgekehrt proportionalen Anziehung noch eine andere anzunehmen, deren eigentliches
Gesetz genau auszudrücken uns zwar die Mittel fehlen, die aber, wie die Erscheinungen
lehren, in jeder für uns messbaren Entfernung unmessbar klein, in unmessbar
kleinen Entfernungen dagegen nicht nur merklich, sondern sogar überaus groß
sein muss. Man nennt diese Kraft Molekularanziehung, eine Benennung, die freilich
eigentlich nichts Kennzeichnendes hat, während der von einigen deutschen Physikern
gebrauchte Ausdruck Flächenkraft etwas anderes bezeichnet als das, was hier bezeichnet
werden soll.

\textsc{Laplace} hat als Erster diese Vorstellung von der bei jenen Phänomenen wirksamen
Kraft in Bezug auf die Gleichgewichtsfigur der liquiden Flüssigkeiten der
Rechnung unterworfen, durch eine schöne Analyse die in jedem Punkt der Oberfläche
der Flüssigkeit für das Gleichgewicht notwendige Gleichung gefunden und nicht
nur die eigentlich so genannten Kapillarphänomene, sondern eine Menge anderer
damit verwandter Erscheinungen daraus erklärt. Diese Untersuchungen, durchweg
durch eine überraschend genaue Übereinstimmung mit der Erfahrung bestätigt,
gehören zu den schönsten Arbeiten jenes großen Geometers. Zwar hat es nicht an
Gegnern dieser Theorie gefehlt; man findet jedoch nicht, dass bisher irgendetwas
Erhebliches dagegen vorgebracht worden wäre, und die Schwäche der bekannt gewordenen
Einwände, die höchstens einige Nachlässigkeiten in der Darstellung, nicht aber
die Sache selbst treffen, ist leicht nachzuweisen, wie z. B. \textsc{Petit} die von
\textsc{Brunacci} erhobenen Einwendungen siegreich widerlegt hat.

Umso mehr muss man sich wundern, dass ein wirklicher und wesentlicher
Mangel dieser Theorie bisher ganz übersehen worden ist. Das Wesen dieser
Theorie beruht nämlich, genau betrachtet, auf zwei Hauptsätzen. Der eine besteht
in der vorhin erwähnten Gleichung, die in jedem Punkt der freien Oberfläche
der Flüssigkeit beim Gleichgewicht gelten muss und deren Begründung, wie
\textsc{Laplace} sie gegeben hat, nichts Wesentliches zu wünschen übrig lässt.
Diese Gleichung ist eine partielle Differentialgleichung, die für sich allein die
Gestalt der Oberfläche nicht vollständig bestimmen kann, da ihre Integration,
wenn sie allgemein möglich wäre, noch zwei willkürliche Funktionen einführen würde,
\clearpage
\SourceLeaf{295}
\GaussVSourceFolio{289}{R}{ALLGEMEINE GRUNDLAGEN DER THEORIE DER GESTALT VON FLÜSSIGKEITEN IM GLEICHGEWICHTSZUSTAND.}
\GaussVSourceGathering{37}
\noindent
deren Bestimmung anderswoher genommen werden muss. Die Stelle dieses Erfordernisses
vertritt nun der zweite Hauptsatz, nach dem im Zustand des Gleichgewichts
die freie Oberfläche der Flüssigkeit dort, wo sie durch das Gefäß begrenzt wird,
mit der Wand des Gefäßes einen bestimmten konstanten Winkel bilden muss, der
nur vom Verhältnis der Molekularanziehungen abhängt, welche die Teile der
Flüssigkeit einerseits voneinander und andererseits von den Teilen des Gefäßes
erfahren. Dieser höchst wichtige Satz, ohne den die Theorie nur zur Hälfte
vollendet wäre, gehört ebenfalls \textsc{Laplace} an und ist in dessen
Theorie von Anfang bis Ende verwoben; doch vergeblich sucht man in beiden
angeführten Schriften eine befriedigende, allein auf die Natur der Molekularanziehung
gestützte Begründung desselben. Was in der ersten Abhandlung S. 5 oben steht,
setzt das, was bewiesen werden sollte, schon voraus, und die Rechnungen in derselben
Abhandlung S. 44 u. f. führen zu gar keinem Ergebnis. Was sonst noch hierüber zu
sagen ist, muss hier der Kürze wegen übergangen und demnächst in der vorliegenden
Abhandlung selbst nachgelesen werden.

Dieser Umstand war einer der Anlässe, die Hofrat
\textsc{Gauss} bewogen haben, diese Untersuchung von Neuem aufzunehmen, und zwar
auf einem eigenen Weg, der von dem von \textsc{Laplace} benutzten völlig
verschieden ist, wenngleich jener und dieser von derselben Grundvoraussetzung in
Bezug auf die Natur der Molekularanziehung ausgehen und am Ende zum selben
Ziel führen. \textsc{Laplace} hat die erwähnte Gleichung für das Gleichgewicht
auf zweifache Weise begründet: in der ersten Abhandlung mithilfe des Prinzips
des Gleichgewichts in unendlich engen Kanälen, in der zweiten mittels des
Satzes, dass die Gesamtkraft, die auf irgendeinen Punkt der freien Oberfläche
der Flüssigkeit wirkt, beim Gleichgewicht auf der Oberfläche senkrecht steht. Die
vorliegende neue Bearbeitung der Theorie der Gleichgewichtsgestalt der Flüssigkeiten
geht dagegen vom Prinzip der virtuellen Bewegungen aus.

Wir müssten die dieser Anzeige gesetzten Grenzen weit überschreiten,
wenn wir hier dem Gang der Untersuchungen im Einzelnen folgen wollten. Doch
verweilen müssen wir bei einem neuen Theorem, das einen Hauptabschnitt darin
bildet und in einer einzigen Formel die Lösung der Aufgabe in
größter Einfachheit und Klarheit darstellt. Es lautet folgendermaßen:

Wenn man mit $s$ das Volumen der Flüssigkeit, mit $h$ die Höhe ihres
Schwerpunkts über einer beliebigen horizontalen Ebene, mit $T$ den Inhalt
\clearpage
\SourceLeaf{296}
\GaussVSourceFolio{290}{L}{ANZEIGEN.}
\noindent
desjenigen Teils der Oberfläche der Flüssigkeit, der das Gefäß berührt,
und mit $U$ den Inhalt des anderen (freien) Teils dieser Oberfläche bezeichnet,
so ist im Zustand des Gleichgewichts das Aggregat
\[
sh+(\alpha\alpha-2\beta\beta)T+\alpha\alpha U
\]
ein Minimum, wobei $\alpha\alpha$ und $\beta\beta$ gewisse Konstanten bedeuten,
die vom Verhältnis der Schwere zur Intensität der Molekularanziehung
der Teile der Flüssigkeit gegeneinander und der Teile des Gefäßes gegen
die Flüssigkeit abhängen.

Wir sehen hier also als Frucht einer schwierigen und subtilen Untersuchung
einen Ausdruck für das Gesetz des Gleichgewichts hervorgehen, der, selbst dem
gewöhnlichen Verstand begreiflich, die Vermittlung des Konflikts zwischen den
verschiedenen hier ins Spiel kommenden Kräften klar vor Augen führt. Wäre die
Schwere die einzige wirkende Kraft, so würde beim Gleichgewicht der Schwerpunkt
der ganzen Flüssigkeit so tief wie möglich liegen, also $h$ ein Minimum sein
müssen. Lässt man dagegen die Schwere und die Anziehung des Gefäßes ganz außer
Acht, sodass nur die gegenseitige Anziehung der Teile der Flüssigkeit selbst
in Betracht kommt, so muss diese eine sphärische Gestalt annehmen, also $T+U$
ein Minimum sein. Wären schließlich weder Schwere noch gegenseitige Anziehung der
Flüssigkeitsteile vorhanden, so würde sich die Flüssigkeit über die ganze
Oberfläche des Gefäßes ausbreiten, also $T$ ein Maximum oder $-T$ ein Minimum
sein müssen. Man findet es begreiflich, dass beim Zusammenwirken der drei Kräfte
ein aus jenen drei Größen Zusammengesetztes ein Kleinstes werden soll, obwohl
es sich von selbst versteht, dass die eigentliche feste Begründung jenes Lehrsatzes
nur auf die vollständigen strengen mathematischen Schlussketten gestützt werden
kann, die wesentlich von der Natur der Molekularanziehung abhängen.

Mit großer Leichtigkeit leitet man aus dieser Formel die Erscheinungen des
Steigens oder Fallens der Flüssigkeit in Haarröhrchen mit vertikalen inneren
Seitenwänden ab: Hier beschränken wir uns auf eine kurze Andeutung und auf den
Fall, in dem die Weite des Haarröhrchens gegenüber der Weite des Gefäßes an der Oberfläche
der Flüssigkeit, in die jenes eingetaucht ist, als verschwindend betrachtet
werden kann, mithin das Fallen oder Steigen der Flüssigkeit im Gefäß, das
mit dem Steigen oder Fallen im Haarröhrchen zusammenhängt,
\clearpage
\SourceLeaf{297}
\GaussVSourceFolio{291}{R}{PRINCIPIA GENERALIA THEORIAE FIGURAE FLUIDORUM IN STATU AEQUILIBRII.}
\GaussVSourceGathering{37*}
\noindent
vernachlässigt werden darf. Da dieses obige Aggregat seinen kleinsten Wert für
die Gleichgewichtsgestalt der Flüssigkeit hat, unter \textit{allen} anderen Gestalten,
die diese annehmen kann, so ist jener Wert auch der kleinste unter denen,
die bei bloß veränderter Höhe der Flüssigkeit im Haarröhrchen ohne Veränderung
der Figur der freien Oberfläche in ihr hervorgehen. Bezeichnet man nun
mit $h^0,T^0,U^0$ die Werte von $h,T,U$, wenn die Flüssigkeit im Haarröhrchen
ebenso hoch steht wie im Gefäß (oder genau, wenn sie im Mittel ebenso
hoch steht, insofern die freie Oberfläche in jenem keine horizontale Ebene
bildet), ferner mit $a$ und $b$ den Flächeninhalt und den Umfang eines inneren
Querschnitts des Haarröhrchens, so wird man allgemein, der (mittleren) Höhe im
Haarröhrchen über dem Niveau im Gefäß $=z$ entsprechend, haben
\[
\begin{aligned}
sh&=sh^0+\tfrac12azz\\
T&=T^0+bz\\
U&=U^0
\end{aligned}
\]
also das obige Aggregat
\[
=sh^0+(\alpha\alpha-2\beta\beta)T^0+\alpha\alpha U^0
 +\tfrac12azz+(\alpha\alpha-2\beta\beta)bz
\]
das offenbar ein Minimum wird für
\[
z=\frac{(2\beta\beta-\alpha\alpha)b}{a}
\]
Die Flüssigkeit wird also im Haarröhrchen höher oder tiefer stehen als im
Gefäß, je nachdem $\beta\beta$ größer oder kleiner ist als $\frac12\alpha\alpha$,
und der Unterschied des Standes wird bei bestimmter Flüssigkeit und einem Haarröhrchen
aus bestimmtem Material dem Umfang des inneren Querschnitts direkt und
dessen Flächeninhalt umgekehrt proportional sein.

Von größerer Wichtigkeit als die Erledigung dieser zwar besonders ins
Auge fallenden, aber doch nur ganz speziellen Erscheinung ist die
\textit{allgemeine} Entwicklung der Folgen des obigen Satzes. Es ist klar,
dass diese Arbeit der Variationsrechnung angehört, aber einem Teil derselben,
der bisher noch wenig oder gar nicht bearbeitet ist, wo nämlich von der
Variation doppelter Integrale mit veränderlichen Grenzen die Rede ist.
In dieser Hinsicht werden die hier eröffneten Wege auch ein rein mathematisches
Interesse bieten: In dieser Anzeige können wir nur die Resultate anführen.
Diese bestehen erstens
\clearpage
\SourceLeaf{298}
\GaussVSourceFolio{292}{L}{ANZEIGEN.}
\noindent
in einer Gleichung für jeden Punkt der freien Oberfläche der Flüssigkeit,
die vollständig mit der oben erwähnten \textsc{Laplace}schen Gleichung übereinstimmt;
zweitens, für die Grenzen dieser Fläche, in der Gleichung
$\sin\frac12 i=\frac{\beta}{\alpha}$, wenn man mit $i$ den Neigungswinkel
zwischen den Ebenen, welche die freie Oberfläche der Flüssigkeit und die Oberfläche des
Gefäßes berühren, und zwar außerhalb der Flüssigkeit gemessen,
bezeichnet; dies ist gerade der zweite, von \textsc{Laplace} ohne Begründung
gebrauchte Hauptsatz.

In einer Anzeige, wie sie diese Blätter gestatten, konnten nur Hauptpunkte
der vorliegenden Arbeit berührt werden; vieles andere, was diese umfasst,
übergehen wir hier ganz oder deuten es nur kurz an. Dazu gehören die
Modifikationen, die notwendig werden, wenn ein Teil der Flüssigkeit als
ein Häutchen von unmessbar kleiner Dicke an der Gefäßwand anliegt (diese
benetzt), welcher Fall eintritt, wenn $\beta$ größer ist als $\alpha$, wobei
die Gleichung $\sin\frac12 i=\frac{\beta}{\alpha}$ eine scheinbare Ungereimtheit
enthält; die Folgen des Umstandes, dass die Kenntnis des Gesetzes der
Molekularanziehung in unmessbar kleinen Distanzen (deren Begriff ganz verschieden
ist von verschwindenden oder von unendlich kleinen Distanzen) uns unzugänglich
bleibt; die Unterscheidung zwischen dem Zustand des wahren Gleichgewichts und
dem wegen der Reibung an den Gefäßwänden auch außerhalb desselben möglichen
Zustand der Ruhe; die Betrachtung der Diskontinuität der Gestalt der
Gefäßwände (einwärts oder auswärts gehender Winkel) usw.

Der eigentliche Zweck der vorliegenden Arbeit bestand darin, eine feste allgemeine
mathematische Begründung der Hauptprinzipien dieser Lehre zu geben: Es lag
vorerst außerhalb des Plans, spezielle Phänomene zu erklären, worin
ohnehin \textsc{Laplace} schon so viel geleistet hat. Der hier gewählte Weg
ist nicht der einzige: Der Verf. hat während der Ausarbeitung noch einen ganz
anderen, nicht weniger bemerkenswerten Weg zu demselben Ziel, und namentlich zu
dem schwer zugänglichen zweiten Hauptsatz gefunden, dessen Darstellung
sowie die weitere Ausdehnung der Prinzipien auf die zusammengesetzten Fälle,
in denen mehrere Flüssigkeiten in einem Gefäß, eingetauchte ganz oder zum Teil
freie feste Körper u. dgl. mit in Betracht kommen, er sich für eine andere
Gelegenheit vorbehält.
%
\clearpage
\SourceLeaf{299}
\GaussVSourceUnnumbered
\pdfbookmark[1]{Göttingische gelehrte Anzeigen. 1832 December 24.}{de-anzeigen-1832-december-24}
\begin{center}
\rule{.70\linewidth}{.4pt}\\[.7\baselineskip]
Göttingische gelehrte Anzeigen. 1832 December 24.\\[.7\baselineskip]
\rule{.70\linewidth}{.4pt}
\end{center}

In der Sitzung der Königlichen Sozietät am 15. Dezember wurde von
Hrn. Hofr. \textsc{Gauss} ein Vortrag gehalten:
\begin{center}
\textit{Intensitas vis magneticae terrestris ad mensuram absolutam revocata,}
\end{center}
\noindent
über dessen Gegenstand hier ein Bericht zu geben ist.

Dass von den drei die Äußerung des Erdmagnetismus an einem gegebenen Ort
bestimmenden Elementen, Deklination, Inklination und Intensität, das erste am
frühesten, viel später das zweite und das dritte erst in neuester Zeit
Gegenstand der Beobachtungen und Forschungen geworden ist, erklärt sich
hauptsächlich aus dem Umstand, dass die Deklination für Seefahrer und Geodäten
das unmittelbarste Interesse bietet und die Inklination ihr näher verwandt
erschienen sein mag als die Intensität. Für den Naturforscher als solchen
ist das Interesse an allen drei Elementen ganz gleich: Unsere Kenntnis vom
Erdmagnetismus im Ganzen muss so lange unvollkommenes Stückwerk bleiben, wie
nicht alle ihre Zweige mit gleicher Liebe gepflegt werden.

Die ersten Aufschlüsse über die Intensität des Erdmagnetismus verdanken wir
Herrn \textsc{von Humboldt}, der auf allen seinem Reisen ein Hauptaugenmerk
darauf gerichtet und eine sehr große Menge von Beobachtungen geliefert hat,
aus denen sich die allmähliche Abnahme dieser Intensität vom magnetischen
Äquator der Erde zu den magnetischen Polen hin ergeben hat. Sehr
\clearpage
\SourceLeaf{300}
\GaussVSourceFolio{294}{L}{ANZEIGEN.}
\noindent
viele Beobachter sind seitdem in die Fußstapfen jenes großen Naturforschers
getreten, und ein Schatz von Beobachtungen aus fast allen Teilen der
Erdoberfläche, wohin in neuester Zeit wissenschaftliche Reisende gekommen sind,
liegt vor, auf den der um die Kenntnis des Erdmagnetismus hochverdiente
\textsc{Hansteen} bereits den Versuch einer allgemeinen isodynamischen Karte
hat gründen können.

Die bei allen diesen Beobachtungen angewandte Methode besteht darin, dass
man an den Orten, für die man die Intensität des Erdmagnetismus untereinander
vergleichen will, ein und dieselbe Magnetnadel Schwingungen ausführen lässt
und deren Dauer genau misst. Diese Dauer ist zwar bei sonst gleichen
Umständen von der Größe des Schwingungsbogens abhängig, jedoch so, dass sie,
wie klein der Bogen auch wird, nur einer bestimmten Grenze immer näher kommt,
die man schlechthin die Schwingungsdauer nennt und auf die die tatsächlich
beobachtete mithilfe der Kenntnis des Schwingungsbogens leicht reduziert
werden kann. Die Intensität des Erdmagnetismus ist so dem Quadrat der
Schwingungsdauer ein und derselben Nadel umgekehrt oder dem Quadrat der
Anzahl der Schwingungen in einer gegebenen Zeit direkt proportional, und das
Resultat bezieht sich auf die ganze Kraft oder auf ihren horizontalen Teil,
je nachdem man die Nadel in der Ebene des magnetischen Meridians
um eine horizontale oder in einer horizontalen Ebene um eine vertikale Achse
hat schwingen lassen.

Offenbar hängt die Zulässigkeit dieses Verfahrens gänzlich von der Voraussetzung
des unveränderten magnetischen Zustands der verwendeten Nadel ab.
Wenn eine zweckmäßig magnetisierte und sorgfältig aufbewahrte Nadel aus gut
gehärtetem Stahl für diese Versuche verwendet wird und diese selbst keinen
zu langen Zeitraum umfassen, wird freilich die Gefahr einer bedeutenden
Veränderung im Zustand der Nadel selbst nicht sehr groß sein, und man
kann sich darüber umso mehr beruhigen, wenn man nach der Rückkehr an
den ersten Ort dort dieselbe Schwingungsdauer wiederfindet: Allein selbst
die Erfahrung lehrt, dass man auf einen solchen Erfolg nicht leicht rechnen
darf, und genau genommen enthält selbst jene Beruhigung einen logischen
Zirkel. Tatsächlich ist längst bekannt, dass sowohl die Deklination als auch die
Inklination an einem bestimmten Ort keineswegs unveränderlich ist; beide
erleiden im Lauf der Zeit sehr große fortschreitende sowie daneben nach
den Tages- und Jahreszeiten
\clearpage
\SourceLeaf{301}
\GaussVSourceFolio{295}{R}{INTENSITAS VIS MAGNETICAE TERRESTRIS AD MENSURAM ABSOLUTAM REVOCATA.}
\noindent
für feinere Beobachtungen sehr merkliche periodische Veränderungen; es lässt
sich daher nicht bezweifeln, dass auch das dritte Element, die Intensität,
ähnlichen Änderungen unterworfen sein wird; ja, die periodischen Änderungen
zu verschiedenen Tageszeiten lassen sich in feineren Beobachtungen bestimmt
nachweisen. Wenn man daher auch nach längerer Zeit am selben Ort dieselbe
Schwingungszeit wiederfindet, so hat man doch durchaus keine Gewähr,
dass dies nicht einer zufälligen Kompensation der Veränderungen, die
die Intensität des Erdmagnetismus an diesem Ort und der magnetische Zustand
der Nadel selbst inzwischen erlitten haben, zuzuschreiben ist. Auch wenn man
zugibt, dass durch diesen Umstand die Sicherheit der vergleichenden Methode,
sofern nur mäßige Zwischenzeiten vorkommen, nur etwas vermindert, nicht
ganz aufgehoben wird, so ist doch klar, dass diese Methode jede Brauchbarkeit
verliert, wenn die Frage lautet, welche Veränderung die Intensität des
Erdmagnetismus an einem bestimmten Ort während eines sehr langen Zeitraums
erfährt, und dass diese in wissenschaftlicher Hinsicht doch höchst
interessante Frage ganz unbeantwortet bleibt, wenn man nicht an die Stelle
jener bloß vergleichenden Methode eine andere setzen kann, welche die
Intensität des Erdmagnetismus auf ganz bestimmte, für sich feststehende,
jederzeit mit größter Genauigkeit wieder nachzuweisende und von der Individualität
der verwendeten Nadeln ganz unabhängige Einheiten zurückführt.

Es ist nicht schwer, die theoretischen Grundsätze, auf denen eine solche
selbstständige Methode beruhen muss, anzugeben. Die Schwingungsdauer einer
bestimmten Nadel hängt von drei Größen ab: der Intensität des Erdmagnetismus,
dem statischen Moment des freien Magnetismus in der Nadel und dem
Trägheitsmoment der Nadel. Letzteres kann leicht durch geeignete Methoden
ermittelt werden, und so ergibt sich aus der beobachteten Schwingungsdauer
nicht die Größe der Intensität des Erdmagnetismus, sondern das Produkt dieser
Größe mit dem statischen Moment des freien Magnetismus der Nadel. Allein es
ist unmöglich, diese beiden Faktoren voneinander zu trennen, wenn nicht
Beobachtungen ganz anderer Art hinzukommen, die eine andere
Kombination derselben beinhalten: Diesen Zweck erreichen wir, wenn wir eine
zweite Nadel hinzuziehen und sie sowohl der Einwirkung des Erdmagnetismus
als auch der der ersten Nadel unterwerfen, um das Verhältnis dieser Kräfte
ausfindig zu machen. Diese beiden Wirkungen hängen zwar auch von dem
magnetischen Zustand der
\clearpage
\SourceLeaf{302}
\GaussVSourceFolio{296}{L}{ANZEIGEN.}
\noindent
zweiten Nadel ab, allein eine geeignete Einrichtung der Versuche verschafft
uns die Möglichkeit, diesen zu eliminieren, indem das \textit{Verhältnis}
beider Wirkungen desto mehr davon abhängig wird, je größer die Entfernung
der beiden Nadeln voneinander angenommen wird. Offenbar werden aber dabei
zugleich die Lage der magnetischen Achsen der beiden Nadeln und der ihre
Mittelpunkte verbindenden geraden Linie gegen den magnetischen Meridian
und der magnetische Zustand der ersten Nadel zu berücksichtigen sein,
und all dies wird nicht der Rechnung unterworfen werden können, ohne
das Gesetz der Kraft zu kennen, die zwei Elemente freien Magnetismus
aufeinander ausüben, d. h. mit der sie sich, je nachdem sie gleichnamig oder
ungleichnamig sind, gegenseitig abstoßen oder anziehen. Schon
\textsc{Tobias Mayer} hatte die Vermutung aufgestellt, dass dieses Gesetz
dasselbe sei wie das der allgemeinen Gravitation, d. h. dass jene Kraft
im umgekehrten Verhältnis zum Quadrat der Entfernung stehe; \textsc{Coulomb}
und \textsc{Hansteen} haben diese Vermutung durch Versuche zu bestätigen
versucht: Durch die in der vorliegenden Abhandlung enthaltenen Versuche ist
sie außer jeden Zweifel gestellt. Dieses Gesetz bezieht sich aber nur
auf die Elementarwirkung; die Berechnung der Gesamtwirkung eines
magnetischen Körpers auf einen anderen wird zu einer rein mathematischen
Aufgabe, sobald die Art der Verteilung des freien Magnetismus in diesen
Körpern vollständig bekannt ist, und bleibt daher von deren zufälliger
Individualität abhängig; doch je größer der Abstand wird, desto
geringer wird der Einfluss dieser Individualität, und bei sehr großen
Entfernungen kann man (wie eben aus jenem Grundgesetz von selbst folgt)
die Gesamtwirkung unter sonst gleichen Umständen dem Kubus der Entfernung
umgekehrt proportional setzen. Das Produkt dieses Kubus mit dem Bruch,
der das Verhältnis der Wirkung der ersten Nadel und der Wirkung des
Erdmagnetismus auf die zweite Nadel ausdrückt, wird sich daher bei immer
wachsenden Entfernungen einer bestimmten Grenze nähern; eine zweckmäßige
Kombination von Beobachtungen in verschiedenen geeignet gewählten
Entfernungen wird, mathematisch behandelt, die Grenze kennen lehren,
aus der sich das \textit{Verhältnis} derjenigen beiden Größen
herleiten lässt, deren Produkt aus den beobachteten Schwingungszeiten
abgeleitet worden war: Die Verbindung beider Resultate liefert dann offenbar
diese beiden Größen selbst.

Die Versuche zum Vergleich der Wirkungen des Erdmagnetismus und der
ersten Nadel auf die an einem Faden aufzuhängende zweite können auf
\clearpage
\SourceLeaf{303}
\GaussVSourceFolio{297}{R}{DIE INTENSITÄT DER ERDMAGNETISCHEN KRAFT, AUF ABSOLUTES MASS ZURÜCKGEFÜHRT.}
\GaussVSourceGathering{38}
\noindent
zweifache Art eingerichtet werden, indem letztere entweder im Zustand der
Bewegung oder der Ruhe beobachtet werden kann. Das Erstere geschieht am
vorteilhaftesten, indem man die erste Nadel in den magnetischen Meridian
der zweiten legt, wodurch die Dauer einer Schwingung der letzteren entweder
größer oder kleiner wird, je nachdem gleichnamige oder ungleichnamige
Pole einander zugekehrt sied: Der Vergleich der so veränderten
Schwingungsdauer mit der durch den bloßen Erdmagnetismus bestimmten,
oder besser der Vergleich einer verlängerten mit einer verkürzten
(bei entgegengesetzten Lagen der ersten Nadel), führt dann leicht zu dem
gesuchten Verhältnis. Die zweite Art besteht darin, dass man die erste
Nadel so legt, dass ihre Einwirkung auf die zweite mit dem Erdmeridian
einen Winkel bildet; der Ablenkungswinkel vom Meridian im Zustand
des Gleichgewichts führt dann gleichfalls zur Kenntnis des verlangten
Verhältnisses, und auch hier ist es vorteilhafter, zwei entgegengesetzte
Ablenkungen bei entgegengesetzten Lagen der ersten Nadel miteinander zu
vergleichen. Die vorteilhafteste Lage dieser Nadel ist auf einer durch
die Mitte der zweiten senkrecht zum magnetischen Meridian gezogenen
geraden Linie. Im Übrigen stimmt die erstere Art im Wesentlichen mit
derjenigen überein, die vor einigen Jahren von \textsc{Poisson}
vorgeschlagen worden ist; doch die bisher bekannt gewordenen Versuche einiger
Physiker, sie anzuwenden, sind entweder ganz misslungen
oder können höchstens als unvollkommene Näherungen betrachtet werden.

Der Verfasser hat beide Arten vielfach angewandt und gefunden, dass
aus mehreren Gründen die zweite der ersten bei Weitem vorzuziehen ist.

Die eigentliche Schwierigkeit liegt darin, dass sich in die beobachteten
Einwirkungen außer dem Grenzwert noch andere Teile einmischen,
die von der Individualität der Nadeln abhängen. Jene Wirkung wird durch
eine Reihe dargestellt, die nach den negativen Potenzen des Abstandes
fortschreitet, beginnend mit der dritten, wobei sich aber die folgenden Glieder
umso merklicher machen, je kleiner der Abstand ist. Man soll also aus
mehreren Beobachtungen diese folgenden Glieder eliminieren; doch bei
einiger Vertrautheit mit der Eliminationstheorie überzeugt man sich
leicht, dass die unvermeidlichen Beobachtungsfehler der Zuverlässigkeit
des Resultats umso gefährlicher werden, je mehr Koeffizienten zu
eliminieren sind, sodass deren Zahl nur sehr mäßig zu sein
braucht, um aus jenem Grund die Rechenergebnisse gänzlich unbrauchbar
\clearpage
\SourceLeaf{304}
\GaussVSourceFolio{298}{L}{ANZEIGEN.}
\noindent
zu machen. Man hat daher keine Genauigkeit in den Resultaten zu erwarten,
wenn man nicht so große Abstände verwendet, dass die Reihe sehr schnell
konvergiert und ein paar ihrer Glieder ausreichen. Dann aber sind
wiederum die Wirkungen selbst sehr klein, also mit den bisherigen
Beobachtungsmitteln nicht scharf zu bestimmen, und so erklärt sich
leicht das Misslingen der bisher angestellten Versuche.

So leicht sich also auch die Methoden, die Intensität des Erdmagnetismus
auf absolute Einheiten zurückzuführen, in der Theorie darstellen, so
misslich ist ihre Anwendung, solange den magnetischen Beobachtungen nicht
eine viel größere Schärfe verschafft wird, als sie bisher besaßen.
Der Verfasser wurde dadurch veranlasst, mehrere auf die Vervollkommnung
der Beobachtungsmittel abzielende, schon vor vielen Jahren gefasste
Ideen auszuführen, in der sicheren Erwartung, dass die
magnetischen Beobachtungen zu einer beinahe, wenn nicht ganz, ebenso
großen Schärfe zu bringen sind wie die feinsten astronomischen.
Der Erfolg hat diese Erwartung nicht getäuscht, und zwei in der
Sternwarte aufgestellte Apparate, die zu den teilweise in der vorliegenden
Abhandlung aufgeführten Versuchen gedient haben, lassen nichts zu
wünschen übrig als einen angemessenen, gegen die Einwirkung von nahem
Eisen und Luftzug völlig geschützten Raum.

Es ist hier nicht der Ort für eine vollständige Beschreibung dieser
Apparate und ihrer Leistungen; wir glauben jedoch, den Naturforschern
durch Mitteilung der wesentlichsten Punkte einen Dienst zu erweisen.

Die vom Verfasser gewöhnlich gebrauchten Nadeln (wenn man prismatische
Stäbe von solcher Stärke noch Nadeln nennen darf) sind fast einen Fuß
lang und haben ein Gewicht von beinahe einem Pfund. Die Aufhängung
erfolgt an einem $2\tfrac12$ Fuß langen ungedrehten Seidenfaden, der,
aus 32 einfachen zusammengesetzt, selbst das doppelte Gewicht noch
sicher trägt; das obere Ende des Fadens ist drehbar, und die Drehung
wird an einem geteilten Kreis gemessen. Die Nadel trägt an ihrem
südlichen oder nördlichen Ende (je nachdem die Örtlichkeit das eine oder
das andere bequemer macht) einen Planspiegel, dessen Ebene zur
magnetischen Achse der Nadel durch zwei Korrekturschrauben so genau,
wie man will, senkrecht gestellt werden kann, obwohl es unnötig ist,
hierauf eine sehr ängstliche Sorgfalt zu verwenden, da man das, was daran
fehlt, durch die Beobachtungen selbst aufs Schärfste messen
und als Kollimations-
\clearpage
\SourceLeaf{305}
\GaussVSourceFolio{299}{R}{DIE INTENSITÄT DER ERDMAGNETISCHEN KRAFT, AUF ABSOLUTES MASS ZURÜCKGEFÜHRT.}
\GaussVSourceGathering{38*}
\noindent
fehler in Rechnung stellen kann.
Die so frei schwebende Nadel befindet sich in einem hölzernen
zylindrischen Kasten, der außer der kleinen Öffnung im Deckel,
durch die der Faden geht, noch eine größere an der Seite hat,
die nur wenig höher und breiter ist als der erwähnte Spiegel.

Dem Spiegel gegenüber ist ein Theodolit aufgestellt; seine vertikale Achse
und der Aufhängungsfaden liegen im selben magnetischen Meridian
und sind etwa 16 Pariser Fuß voneinander entfernt. Die optische Achse des
Fernrohrs am Theodolit ist etwas höher als die Nadel und in der
Vertikalebene des magnetischen Meridians so abwärts geneigt, dass sie
auf die Mitte des Spiegels an der Nadel gerichtet ist.

Am Stativ des Theodoliten ist eine 4 Fuß lange, in einzelne Millimeter
geteilte horizontale Skala befestigt, die mit dem magnetischen Meridian
einen rechten Winkel bildet; derjenige Punkt der Skala, der mit der
optischen Achse des Fernrohrs in derselben Vertikalebene liegt und hier Kürze
wegen der Nullpunkt heißen mag, wird durch einen von der Mitte des
Objektivs herabhängenden, mit einem Gewicht beschwerten feinen Goldfaden
bezeichnet; die Skala befindet sich in einer solchen Höhe, dass das Bild eines
Teils derselben im Spiegel durch das Fernrohr erscheint, dessen Okular
zum deutlichen Sehen auf die Entfernung dieses Bildes eingestellt ist.
Auf der der Nadel entgegengesetzten Seite ist in derselben
Vertikalebene und in einer Entfernung vom Fernrohr, die der jenes
Bildes gleich ist, eine Marke befestigt, die dazu dient, jeden
Augenblick die unveränderte Stellung des Theodoliten prüfen zu können.

Es ist nun leicht ersichtlich, dass, wenn obige Bedingungen genau erfüllt sind,
das Bild des Nullpunktes der Skala genau auf der optischen Achse des
Fernrohrs erscheinen muss und dass man, sofern am Platz des
Theodoliten ein Gegenstand von bekanntem Azimut sichtbar ist,
mithilfe dieses Instruments sogleich die absolute magnetische
Deklination erhalten kann. Fehlt dagegen an jenen Bedingungen etwas,
so wird, allgemein gesprochen, nicht das Bild des Nullpunkts, sondern
das eines anderen Punktes der Skala auf der optischen Achse erscheinen,
und wenn die horizontale Entfernung der Skala vom Spiegel genau
gemessen ist, wird man den Betrag der Skalenteile leicht auf den
entsprechenden Winkel reduzieren und jenes erhaltene Resultat
korrigieren können. Der Betrag des Kollimationsfehlers des
Spiegels kann mit größter Schärfe und Leichtigkeit durch Umlegen
der Nadel in ihrem Träger (sodass die obere Seite zur unteren
\clearpage
\SourceLeaf{306}
\GaussVSourceFolio{300}{L}{ANZEIGEN.}
\noindent
wird) ermittelt werden. Bei den aufgestellten Apparaten beträgt
ein Skalenteil nahezu 22 Sekunden, und ein nur etwas geübtes Auge
teilt ein solches Intervall noch leicht in 10 Teile.

Mit diesen Vorrichtungen bestimmt man also die Richtung der Nadel
und ihre Veränderungen aufs Schärfste. Man hat es gar nicht nötig,
stets zu warten, bis sie zur Ruhe gekommen ist, da sich die beiden
Elongationen rechts und links mit äußerster Schärfe beobachten
lassen und ihre Kombination, gehörig behandelt, den entsprechenden
Ruhepunkt mit derselben Schärfe liefert. In den Vormittagsstunden, wenn
die tägliche Variation am schnellsten ist, kann man diese beinahe
von einer Zeitminute zur anderen verfolgen.

Nicht minder groß ist der Gewinn dieser Einrichtung für die
Beobachtung der Schwingungsdauer. Der Durchgang des Vertikalfadens
im Fernrohr an einem bestimmten Punkt der Skala (eigentlich ist es
umgekehrt) lässt sich, selbst wenn die ganze Auslenkung nur wenige
Minuten beträgt, mit einer solchen Schärfe beobachten, dass man bei
gehöriger Aufmerksamkeit niemals um ein ganzes Zehntel einer
Zeitsekunde ungewiss bleibt. Die beträchtliche Dauer einer Schwingung
(bei den am kräftigsten magnetisierten Nadeln etwa 14 Sekunden) und
die große Langsamkeit, mit der der Schwingungsbogen abnimmt,
gewähren hierbei noch andere höchst schätzbare Vorteile. Man braucht
nur ein paar Schwingungen beobachtet zu haben, um die Dauer einer
Schwingung schon so scharf zu kennen, dass man dann die Nadel sich
selbst überlassen darf und doch, wenn man nach einer oder selbst
mehreren Stunden wiederkommt, über die Anzahl der Schwingungen,
die die Nadel in der Zwischenzeit ausgeführt hat, durchaus nicht
ungewiss ist. Man kann mit so kleinen Schwingungen anfangen (etwa
mit so großen, wie diejenigen sind, bei denen man sonst aufzuhören pflegt),
dass die (übrigens äußerst leicht zu berechnende) Reduktion auf
unendlich kleine Schwingungen fast unmerklich wird, und doch sind
dann nach 6 und mehr Stunden die Schwingungen immer noch groß
genug, um die Antritte mit aller nötigen Schärfe beobachten zu können.

Zeigen sich in den Beobachtungen zuweilen noch Anomalien, die
aber stets so klein sind, dass sie bei den früheren Einrichtungen
gar nicht erkennbar gewesen wären, so sind sie einzig
dem im jetzigen Raum nicht immer \textit{ganz} zu vermeidenden
Luftzug zuzuschreiben. Sie würden fast ganz wegfallen, wenn die
Öffnung des Kastens mit einem Planglas verschlossen würde,
\clearpage
\SourceLeaf{307}
\GaussVSourceFolio{301}{R}{INTENSITAS VIS MAGNETICAE TERRESTRIS AD MENSURAM ABSOLUTAM REVOCATA.}
\noindent
das aber eine sehr große Vollkommenheit haben müsste. Dem
Verfasser stand bisher ein solches nicht zur Verfügung, und jedenfalls
würde damit immer ein unangenehmer Lichtverlust verbunden sein.

Zu den bisher erwähnten Vorteilen dieser Einrichtungen kann man
noch den hinzufügen, dass der Beobachter stets in großer
Entfernung von der Nadel bleibt, während er ihr bei den
früheren Verfahren sehr nahe kommen muss und so, auch wenn
sie ganz in einem Glaskasten eingeschlossen ist, durch seine eigene
Wärme, durch die Wärme einer Beleuchtungslampe oder durch Eisen
oder selbst Messing, das er vielleicht bei sich trägt, Gefahr läuft,
auf die Nadel störend einzuwirken.

Der Vorteil, den starke, schwere Nadeln bieten, deren sich der
Verfasser ausschließlich bedient, ist so einleuchtend,
dass man es unbegreiflich finden muss, dass man sich für die meisten
magnetischen Beobachtungen, namentlich für die Schwingungsdauer,
bisher immer nur äußerst kleiner Nadeln bedient hat. Es wäre
vielmehr vorteilhaft, die vom Verfasser bisher verwendeten
Dimensionen noch weit zu überschreiten, was auch schon eine
versuchsweise gebrauchte Nadel von mehr als zwei Pfund Gewicht
bestätigt hat. Der Verfasser ist überzeugt, dass bei Verwendung
von vier- oder sechspfündigen Nadeln, bei denen kleine Luftbewegungen
keinen merklichen Einfluss mehr haben werden, die magnetischen
Beobachtungen eine Schärfe erhalten können, die der der feinsten
astronomischen Beobachtungen durchaus nicht nachsteht. Freilich
muss man dann noch viel stärkere Aufhängefäden verwenden, deren
Torsion eine größere Reaktion ausüben wird; allein dies ist ganz
und gar kein Grund dagegen, da für feine Resultate die Torsionskraft
des Fadens ohnehin nie ignoriert werden darf, sondern vielmehr, was
auch gar keine Schwierigkeit bereitet, jederzeit genau mit in die Rechnung
einbezogen werden muss.

Die beschriebenen Apparate dienen außer dem Hauptzweck noch
einem anderen, der, obgleich er mit jenem nicht in unmittelbarer
Verbindung steht, hier doch mit einigen Worten erwähnt werden
mag. Sie sind nämlich die schärfsten und bequemsten Galvanometer,
sowohl für die stärksten als auch für die schwächsten Kräfte eines
galvanischen Stroms, und es wird gar keine Schwierigkeit bereiten,
auch diese Messungen auf \textit{absolute} Maße zurückzuführen.
Um die stärksten Kräfte zu messen, braucht man nur den Leitungsdraht
in beträchtlicher Entfernung (wenigstens mehrere Fuß) unterhalb
oder oberhalb der
\clearpage
\SourceLeaf{308}
\GaussVSourceFolio{302}{L}{ANZEIGEN.}
\noindent
Nadel im magnetischen Meridian einfach vorbeizuführen; für sehr schwache
Kräfte verbindet man damit einen Multiplikator, der um den die
Nadel enthaltenden Kasten gewunden ist. Der Verfasser hat einige
Versuche mit einem Multiplikator von 68 Drahtwindungen, die eine
Drahtlänge von 300 Fuß ergeben, gemacht: hier bedarf es keiner großen
Plattenpaare; ein paar kleine Knöpfe, ja selbst die bloßen Enden
von Drähten aus verschiedenem Metall, in angesäuertes Wasser eingetaucht,
bringen einen Strom hervor, der sich in einer Bewegung des
Skalenbildes von vielen hundert Skalenteilen sichtbar macht;
bei Verwendung von ein paar Platten von sehr mäßiger Größe
fliegt hingegen im Augenblick des Schließens der Kette das ganze
Skalenbild pfeilschnell durch das Gesichtsfeld des Fernrohrs.
Man sieht leicht, wie sich mit diesen Mitteln die Messungen
an galvanischen Strömen mit einer Schärfe und Bequemlichkeit
durchführen lassen, von der die bisherigen mühsamen Methoden mittels
beobachteter Schwingungszeiten weit entfernt bleiben; man kann hier
mit buchstäblicher Wahrheit die allmähliche und bekanntlich anfangs
schnelle Abnahme der Stärke eines Stroms von Sekunde zu Sekunde
verfolgen. Will man zudem anstelle einer einfachen Nadel eine doppelte
(astatische) verwenden, so wird keine elektromagnetische Kraft zu
klein sein, um nicht noch mit äußerster Schärfe gemessen werden zu
können. Es eröffnet sich demnach hier dem Naturforscher ein weites,
reiches Feld für die interessantesten Untersuchungen.

Was nun den eigentlichen Hauptinhalt der Abhandlung betrifft, nämlich
die Entwicklung der mathematischen Theorie; verschiedene dem
Verfasser eigentümliche Verfahren, z. B. zur Ermittlung
des Trägheitsmoments der schwingenden Nadel unabhängig von
der Voraussetzung einer regelmäßigen Gestalt; die zur Bestätigung
des oben erwähnten Grundgesetzes für die magnetischen Wirkungen
angestellten Versuche; schließlich die Versuche zur Bestimmung des
Werts der Intensität des Erdmagnetismus am hiesigen Ort, so
müssen wir dafür auf die Abhandlung selbst verweisen. Nur
die Endresultate wollen wir hier noch summarisch anführen.

Schon vor der Einrichtung der beschriebenen Apparate hatte der
Verfasser eine große Menge von Versuchen mit Nadeln der
verschiedensten Dimensionen, bis zu einem Gewicht von einem
halben Lot herab, angestellt, deren Resultate zwar sämtlich
den späteren ziemlich nahekommen, aber, da sie auf viel
unvollkommeneren Hilfsmitteln beruhen und weil es überhaupt
unmöglich ist,
\clearpage
\SourceLeaf{309}
\GaussVSourceFolio{303}{R}{INTENSITAS VIS MAGNETICAE TERRESTRIS AD MENSURAM ABSOLUTAM REVOCATA.}
\noindent
mit kleineren Nadeln eine große Schärfe zu erreichen, nicht mehr
verdienen, aufbewahrt zu werden. Dagegen mögen sämtliche mit
Hilfe der beschriebenen Apparate bisher erhaltenen Resultate
für die Intensität des horizontalen Teils des Erdmagnetismus
hier Platz finden.
\begin{center}
\begin{tabular}{c|l|l}
I    & Mai 21       & 1.7820\\
II   & Mai 24       & 1.7694\\
III  & Jun. 4       & 1.7713\\
IV   & Jun. 24---28 & 1.7625\\
V    & Jul. 23, 24  & 1.7826\\
VI   & Jul. 25, 26  & 1.7845\\
VII  & Sept. 9      & 1.7764\\
VIII & Sept. 18     & 1.7821\\
IX   & Sept. 27     & 1.7965\\
X    & Octob. 15    & 1.7860
\end{tabular}
\end{center}

Als Einheiten liegen hierbei das Millimeter, das Milligramm und die
Zeitsekunde zugrunde: \textit{wie} aber das Maß jener Intensität
durch diese Einheiten bestimmt ist, kann hier nicht entwickelt
werden: übrigens bleiben die Zahlen dieselben, wenn die Raumeinheit
und die Gewichtseinheit (eigentlich Masseneinheit) im gleichen
Verhältnis geändert werden. Diese Versuche unterscheiden sich
teils durch die dabei aufgewandte geringere oder größere Sorgfalt,
teils durch die verwendeten Nadeln, teils durch die Plätze,
auf die sie sich beziehen.

Die Versuche VII. VIII. IX sind in jeder Hinsicht so sorgfältig
ausgeführt, wie es der Apparat in seiner jetzigen Gestalt nur
gestattet, namentlich sind auch die dabei vorkommenden Distanzen
mit mikroskopischer Schärfe gemessen. Bei den Versuchen IV. V. VI. X
sind einige Operationen mit etwas geringerer Sorgfalt ausgeführt,
und die drei ersten Versuche stehen in dieser Hinsicht noch
weiter zurück.

Für die acht ersten Versuche haben zwar verschiedene, aber in
Größe und Gewicht nicht sehr ungleiche Nadeln (Gewicht zwischen
400 und 440 Gramm) gedient; die Hauptnadel im Versuch X wiegt
1062 Gramm; der Versuch IX hingegen ist mit einer sehr viel
kleineren Nadel (Gewicht 55 Gramm) angestellt, bloß um zu sehen,
welche Genauigkeit sich bei Einhaltung jeder sonstigen
\clearpage
\SourceLeaf{310}
\GaussVSourceFolio{304}{L}{ANZEIGEN.}
\noindent
Vorsichtsmaßregel mit einer so kleinen Nadel erreichen
lässt: die Zuverlässigkeit des Resultats aus diesem Versuch
ist demnach den übrigen weit nachzusetzen.

Die Versuche VII\kern.1em.\kern.1em.\kern.1em.\kern.1em X sind
an ein und demselben Platz in der Sternwarte angestellt,
die früheren hingegen an anderen Plätzen, teils in der Sternwarte,
teils in den Wohnräumen des Verfassers. Von allen diesen
Versuchen konnte demnach kein eigentlich reines Resultat erhalten
werden, da das in Gebäuden und vor allem in der Sternwarte selbst
vorhandene Eisen, durch den Erdmagnetismus selbst magnetisch
geworden, auf die Nadel reagiert und seinen Einfluss mit dem
des Erdmagnetismus vermischt. Die Plätze sind übrigens immer
so gewählt, dass weder feste noch bewegliche Eisenmassen in
der \textit{Nähe} waren: allein einflusslos sind auch die
entfernteren gewiss nicht geblieben. Indessen darf man doch
nach bloßer Betrachtung der verschiedenen Resultate vermuten,
dass die von fremdem Einfluss herrührende Modifikation des
Erdmagnetismus an keinem dieser Plätze den hundertsten Teil
des Ganzen übersteigt. Ein eigentlich reines und der Schärfe,
welche die Methode an sich zulässt, angemessenes Resultat
wird man aber nur in einem eigenen Raum, aus dem alles Eisen
gänzlich entfernt ist, erhalten können.

Um die Intensität der \textit{ganzen} Kraft des Erdmagnetismus
zu erhalten, müssen die gefundenen Zahlen noch mit der
Sekante der Inklination multipliziert werden. Der Verfasser
beabsichtigt, auch dieses Element künftig nach eigenen
Methoden zu behandeln: einstweilen hat er am 23. Junius mit
dem Inklinatorium des physikalischen Kabinetts $68^0\,22'\,52''$
gefunden, ein Resultat, das indessen, da die Beobachtung in
der Sternwarte, also nicht frei von fremdem Einfluss,
angestellt ist, leicht um mehrere Minuten dadurch
verändert sein kann.
\begin{center}
\rule{.25\linewidth}{.4pt}
\end{center}
%
\clearpage
\SourceLeaf{311}
\GaussVSourceUnnumbered
\GaussVSourceGathering{39}
\pdfbookmark[1]{Göttingische gelehrte Anzeigen. 1840 März 26.}{de-anzeigen-1840-maerz-26}
\begin{center}
\rule{.70\linewidth}{.4pt}\\[.7\baselineskip]
Göttingische gelehrte Anzeigen. 1840 März 26.\\[.7\baselineskip]
\rule{.70\linewidth}{.4pt}
\end{center}

Der Königlichen Gesellschaft der Wissenschaften ist am 9. März vom Hofrat
\textsc{Gauss} eine Vorlesung mit der Überschrift überreicht worden:
\begin{center}
\textit{Allgemeine Lehrsätze in Beziehung auf die im verkehrten Verhältnisse des Quadrats
der Entfernung wirkenden Anziehungs- und Abstossungskräfte,}
\end{center}
\noindent
deren Gegenstand hier, soweit die Bestimmung dieser Blätter es gestattet, näher
bezeichnet werden soll.

Wenn man zur Erklärung der magnetischen Erscheinungen zwei magnetische
Flüssigkeiten annimmt, deren gleichnamige Teile einander abstoßen, die
ungleichnamigen einander anziehen, so besteht das Magnetisiertsein eines Körpers
in der \textit{Scheidung} der in ihm enthaltenen Flüssigkeiten. Nach dem ersten Eindruck
des sinnlichen Scheins ist man geneigt, sich diese Scheidung an einem Magnetstab
so vorzustellen, dass das eine Ende nur die nördliche Flüssigkeit, das andere
die südliche enthalte; doch eine genauere Überlegung zeigt bald die Unzulässigkeit
einer solchen Vorstellungsweise und die Notwendigkeit, die Scheidung nur in den
kleinsten, für uns unmessbaren Teilen des Trägers der Flüssigkeiten (des Stahls oder
Eisens) anzunehmen, sodass jeder \textit{messbare} Teil des Trägers nach der Scheidung
wie vor ihr stets die gleiche Menge beider Flüssigkeiten enthält. Wenn
nun aber in physikalischen Schriften auf dem einen
\clearpage
\SourceLeaf{312}
\GaussVSourceFolio{306}{L}{ANZEIGEN.}
\noindent
Blatt die richtige Vorstellungsweise gelehrt und doch auf dem folgenden wieder
vom freien nördlichen Magnetismus, der sich in dem einen Ende des Magnetstabs,
und vom südlichen, der sich in dem anderen befinden soll, gesprochen wird,
so scheint eine solche schwankende Sprache die Begriffe zu verwirren und
der wissenschaftlichen Präzision zu entsagen. In diese Unklarheit kann nur Licht
gebracht werden durch ein Theorem, das in der \textit{Intensitas vis magneticae
terrestris} Art. 2 angekündigt ist und darin besteht, dass anstelle irgendeiner
Verteilung der magnetischen Flüssigkeiten innerhalb eines begrenzten körperlichen
Raumes eine ideale Verteilung auf der Oberfläche
dieses Raumes gesetzt werden kann, mit dem Ergebnis, dass von dieser idealen Verteilung in jedem
Punkt des äußeren Raumes genau dieselbe Wirkung ausgeübt wird wie von jener
wirklichen. Auch in der \textit{Allgemeinen Theorie des Erdmagnetismus} (im dritten
Jahrgang der vom Verf. gemeinsam mit Hrn. Prof. \textsc{Weber} herausgegebenen
\textit{Resultate des magnetischen Vereins}) hat sich der Verf. auf dieses
Theorem bezogen, indem er bemerkt hat, dass es zwar unmöglich ist, die wirkliche
Verteilung des Magnetismus im Innern der Erde zu erforschen, dass aber
die äquivalente ideale Verteilung auf der Erdoberfläche in unserem Bereich
liegt; eine graphische Darstellung dieser idealen Verteilung nach der erwähnten
Theorie ist bereits gezeichnet und lithographiert und wird in dem magnetischen
Atlas mit enthalten sein, der in Kürze mit dem vierten Teil der \textit{Resultate}
erscheinen wird.

Was nun die Begründung des in Rede stehenden Theorems betrifft, so
erfordert sie ein ziemlich vielschichtiges mathematisches Rüstzeug; das
Theorem selbst erscheint als Spezialfall eines allgemeineren, das
seinerseits das letzte Glied einer Kette eng zusammenhängender allgemeiner
Lehrsätze bildet. Die vollständige Entwicklung dieser Untersuchungen ist der
Gegenstand der vorliegenden Abhandlung. Es ist jedoch nicht gemeint,
dass die Zwischensätze bloß als Mittel zu dem angeführten Zweck betrachtet
werden sollen, sondern sie nehmen als allgemeine Untersuchungen über die im
umgekehrten Verhältnis des Quadrats der Entfernung wirkenden Kräfte (wovon
die magnetischen nur ein Einzelfall sind) ein eigenständiges Interesse in
Anspruch; doch hier näher auf das Einzelne einzugehen, würde eine größere
Ausführlichkeit erfordern, als der Raum dieser Blätter gestattet. Nur ein paar
der Lehrsätze, die sich ohne große Vorbereitung verständlich machen lassen und mit
\clearpage
\SourceLeaf{313}
\GaussVSourceFolio{307}{R}{ALLGEMEINE LEHRSÄTZE IN BEZIEHUNG AUF DIE IM VERKEHRTEN VERHÄLTNISSE ETC.}
\GaussVSourceGathering{39*}
\noindent
Untersuchungen anderer Mathematiker in gewisser Berührung stehen, mögen hier
als Proben erwähnt werden.

I. Eine Gleichgewichtsfläche in Bezug auf Massen, die anziehende oder
abstoßende Kräfte ausüben, heißt bekanntlich jede Fläche, in deren sämtlichen
Punkten die Resultante der Kräfte entweder normal zur Fläche ist oder
selbst verschwindet. Eines der Theoreme ist nun folgendes: Wenn eine geschlossene
Fläche eine Gleichgewichtsfläche für die Anziehungs- oder Abstoßungskräfte
von Massen ist, die sich sämtlich im äußeren Raum befinden, so ist
die Resultante der Kräfte sowohl in jedem Punkt jener Fläche als auch in
jedem Punkt des ganzen inneren Raumes notwendig \(=0\).

\textsc{Poisson} bemerkt in seiner berühmten Abhandlung über die Verteilung der
Elektrizität an der Oberfläche leitender Körper, dass es zur Erhaltung eines
beständigen elektrischen Zustands eines elektrisierten leitenden Körpers nicht
ausreiche, dass die innere Grenzfläche der freien, an der Oberfläche des
Leiters befindlichen Elektrizität eine Gleichgewichtsfläche sei, sondern es sei noch
außerdem erforderlich, dass diese Elektrizität auch in keinem Punkt des inneren
Raumes Anziehung oder Abstoßung ausübe.

Das oben erwähnte Theorem beweist dagegen, dass tatsächlich die erste
Bedingung allein ausreicht, insofern sie die zweite als notwendige Folge
schon in sich schließt.

II. Ein zweites Theorem bezieht sich auf den anderen Fall, in dem die anziehenden
oder abstoßenden Massen sich innerhalb des von einer geschlossenen
Fläche begrenzten Raumes befinden. Hier wird in jedem Punkt der Fläche,
wenn sie eine Gleichgewichtsfläche ist, die resultierende Kraft nach ein und derselben Seite
gerichtet sein, auch wenn anziehende und abstoßende Massen zugleich vorhanden
sind; je nachdem nämlich die Summe der ersteren oder die der anderen die
größere ist, wird die Resultante in allen Punkten nach innen oder nach außen
gerichtet sein; ist aber die Summe der anziehenden Massen der der abstoßenden
gleich, so wird, wenn es überhaupt eine geschlossene und einschließende
Gleichgewichtsfläche gibt, die Resultante der Kräfte in jedem ihrer Punkte
und zugleich im ganzen unendlichen äußeren Raum \(=0\) sein.

III. In der Abhandlung wird ein strenger Beweis geführt, nicht bloß dafür,
dass auf jeder gegebenen geschlossenen Fläche eine gegebene Gesamtmasse so
stetig verteilt gedacht werden kann, dass in jedem
\clearpage
\SourceLeaf{314}
\GaussVSourceFolio{308}{L}{ANZEIGEN.}
\noindent
Punkt des inneren Raumes die Resultante der Anziehungs- oder Abstoßungskräfte
\(=0\) wird, sondern auch, dass dies stets \textit{nur auf eine einzige Weise} möglich ist.
Gerade das Gegenteil dieses Theorems war unlängst von einem geschickten
Geometer behauptet worden, in einer der Pariser Akademie der Wissenschaften gemachten
Mitteilung (\textit{Comptes rendus} 1839. Nr. 6).
\begin{center}\rule{.26\linewidth}{.4pt}\end{center}
%
\clearpage
\SourceLeaf{315}
\GaussVSourceUnnumbered
\pdfbookmark[1]{Göttingische gelehrte Anzeigen. 1841 Januar 18.}{de-anzeigen-1841-januar-18}
\begin{center}
\rule{.70\linewidth}{.4pt}\\[.7\baselineskip]
Göttingische gelehrte Anzeigen. 1841 Januar 18.\\[.7\baselineskip]
\rule{.70\linewidth}{.4pt}
\end{center}

Am 10. Dezember v. J. ist der Königl. Sozietät von dem Hofrat \textsc{Gauss}
eine Vorlesung mit der Überschrift:
\begin{center}\textit{Dioptrische Untersuchungen}\end{center}
\noindent
überreicht worden, von der hier ein kurzer Bericht zu erstatten ist.

Die Betrachtung des Weges, den durch eine beliebige Anzahl auf einer
gemeinsamen Achse angeordneter Linsengläser solche Lichtstrahlen nehmen, die
gegen die Achse sehr wenig geneigt sind, und der davon abhängenden Erscheinungen
bietet viele durch Allgemeinheit und Eleganz bemerkenswerte Resultate
dar, mit deren Auffindung sich mehrere der ersten Mathematiker beschäftigt
haben. Der von \textsc{Cotes} gefundene Satz wurde seinerzeit mit einer Art
von Bewunderung aufgenommen, und man hat sogar auf ihn (obwohl
vielleicht nur durch ein Missverständnis der sich darauf beziehenden Stelle in \textsc{Smith}s
Optik) den bekannten ehrenden Nachruf bezogen, mit dem \textsc{Newton} den
frühen Tod jenes genialen Geometers beklagte. \textsc{Euler}s Arbeiten umfassten alle
Teile der Dioptrik. Ganz besonders aber gehört hierher die schöne
und prägnante Behandlungsweise des in Rede stehenden Gegenstandes durch \textsc{Lagrange}
in den Schriften der Berliner Akademie der Wissenschaften von 1778,
zu der später noch schätzenswerte Zusätze teils von ihm selbst, teils von \textsc{Piola}
und \textsc{Möbius} hinzugekommen sind. Nach solchen Arbeiten könnte die Ernte
auf diesem Feld abgeschlossen
\clearpage
\SourceLeaf{316}
\GaussVSourceFolio{310}{L}{ANZEIGEN.}
\noindent
scheinen; gleichwohl bleibt noch manches zu wünschen übrig. Allen
jenen Sätzen liegt die Voraussetzung zugrunde, dass die Dicke der Linsen
als unendlich klein betrachtet wird, eine Voraussetzung, an die man so
gewöhnt ist, dass sie meistens, als selbstverständlich, gar nicht erst
erwähnt wird, mit der aber bei der Anwendung auf wirkliche Fälle jene
Sätze nur Annäherungen, zuweilen nur grobe Annäherungen bleiben. Diese
fast allgemeine Vernachlässigung der Dicke der Linsen erstreckt sich zum Teil
selbst auf die ersten Begriffsbestimmungen der Dioptrik, bei denen der mathematische
Sinn von einer schwankenden Unbestimmtheit unangenehm berührt
wird. Wenn von der Brennweite einer Linse ohne nähere Bestimmung geredet
wird, so weiß man noch nicht, ob die Entfernung des Brennpunktes von der
nächsten Oberfläche der Linse oder von ihrem sogenannten optischen Mittelpunkt
oder von dem zwischen beiden Oberflächen in der Mitte liegenden
Punkt oder die von allen diesen Bestimmungen wiederum verschiedene Größe
gemeint ist, die beim Vergleich der scheinbaren Größe eines unendlich
entfernten Gegenstandes mit seinem Bild zugrunde gelegt werden muss.

Es ist nun zwar nicht zu leugnen, dass in sehr vielen Fällen die Vernachlässigung
der Dicke der Linsen zulässig oder nützlich oder sogar notwendig
sein kann, wo entweder an größerer Schärfe nichts gelegen ist oder wo eine
die Dicke der Linsen mitberücksichtigende Schärfe zu unerträglichen Weitläufigkeiten
führen würde oder wo eine scharfe Rechnung durch vorausgehende genäherte
Überschläge erst vorbereitet werden soll; doch ebenso gewiss ist, dass die
Würde der Wissenschaft Präzision in ihren Begriffsbestimmungen erfordert und
dass man sich gern in allen Fällen der Aufopferung der Schärfe enthoben sieht,
in denen dies ohne erheblichen oder ohne jeden Nachteil für die Einfachheit und
Geschmeidigkeit der Resultate möglich ist.

Da die vorliegende Abhandlung zum Hauptzweck haben sollte, zu zeigen,
dass den oben angedeuteten Sätzen eine Erweiterung gegeben werden kann,
in der sie unter strenger Berücksichtigung der Dicke der Linsen gar nichts von
ihrer Einfachheit verlieren, war es notwendig, auf die ersten Grundlehren der
Dioptrik in einer neuen Darstellungsweise zurückzukommen. Dieser und dem
ganzen Inhalt der Abhandlung Schritt für Schritt zu folgen, kann hier nicht
der Ort sein und wäre auch umso überflüssiger, als die Abhandlung selbst bereits
gedruckt ist. Wir beschränken uns daher hier auf den Versuch, anschaulich zu
\clearpage
\SourceLeaf{317}
\GaussVSourceFolio{311}{R}{DIOPTRISCHE UNTERSUCHUNGEN.}
\noindent
machen, wie der Fall eines Systems von Linsen mit endlicher Dicke auf den
Fall eines Systems unendlich dünner Linsen zurückgeführt wird.

Am Weg jedes Lichtstrahls, der durch eine Glaslinse geht, ohne mit
ihrer Achse zusammenzufallen, sind drei Teile zu unterscheiden: der erste vor
dem Eintritt in die Glaslinse, der zweite innerhalb der Linse, der dritte nach
dem Austritt. In jedem System von Lichtstrahlen, die untereinander parallel
oder aus einem Punkt divergierend oder nach einem Punkt hin konvergierend
auf eine Glaslinse fallen, gibt es einen, bei dessen Weg der dritte Teil dem
ersten parallel wird; ein solcher Strahl heißt ein Hauptstrahl. Sämtliche
Hauptstrahlen haben die bemerkenswerte Eigenschaft, dass der zweite Teil ihres
Weges, nötigenfalls vorwärts oder rückwärts geradlinig verlängert, die Achse der
Linse in ein und demselben Punkt trifft; diesen Punkt haben einige Autoren
über Dioptrik den optischen Mittelpunkt der Linse genannt. Er liegt
innerhalb der Linse, wenn sie konvex-konvex oder konkav-konkav ist, in der
gekrümmten Oberfläche, wenn sie plan-konvex oder plan-konkav ist, außerhalb, und
zwar immer auf der Seite der stärkeren Krümmung, wenn die Linse konvex-konkav
oder konkav-konvex ist. Diese Eigenschaft macht den erwähnten Punkt zwar
durchaus bemerkenswert; da er aber sonst gar keine praktisch nützliche Verwendbarkeit
hat, so ist seine Belegung mit einer besonderen Benennung eine
kaum verdiente Auszeichnung, die vielleicht sogar dadurch nachteilig geworden
ist, dass sie, wie es scheint, hier und da zu dem Irrtum verleitet hat, als ob
man die bekannten einfachen Relationen, die zwischen einem Objekt und
seinem Bild für eine Linse von unendlich kleiner Dicke bestehen, auf eine
Linse von endlicher Dicke ohne Weiteres bloß mittels der Beziehung auf
ihren optischen Mittelpunkt übertragen oder, mit anderen Worten, für eine Linse
von endlicher Dicke eine andere von unendlich kleiner Dicke in dem optischen
Mittelpunkt der ersteren substituieren dürfte.

Eine ganz andere Wichtigkeit haben hingegen diejenigen zwei Punkte, an denen
der erste und der dritte Teil des Weges eines Hauptstrahls, nötigenfalls vorwärts
und rückwärts verlängert, die Achse der Linse schneiden. Auch sie haben
die Eigenschaft, für sämtliche Hauptstrahlen dieselben zu sein, und verdienen
es, durch besondere Benennungen ausgezeichnet zu werden: Der Verfasser nennt sie
den \textit{ersten} und den \textit{zweiten Hauptpunkt der Linse}. Sie haben aber zugleich die
wichtige und, wie es scheint, bisher nicht bemerkte Eigenschaft, dass alle austretenden
\clearpage
\SourceLeaf{318}
\GaussVSourceFolio{312}{L}{ANZEIGEN.}
\noindent
Strahlen sich relativ zum zweiten Hauptpunkt genau so verhalten,
wie sie sich zum ersten verhalten würden, wenn die einfallenden Strahlen
anstelle der wirklichen Linse eine andere von unendlich kleiner Dicke und von
derselben Brennweite träfen, die sich im ersten Hauptpunkt befindet. Als Brennweite
der wirklichen Linse gilt hier die Entfernung ihres Brennpunktes, d. h. des Vereinigungspunktes
der parallel zur Achse einfallenden Strahlen, vom zweiten
Hauptpunkt, und eben diese Größe ist es auch, die beim Vergleich der
scheinbaren Größe eines unendlich entfernten Gegenstandes mit der Größe
seines Bildes zugrunde gelegt werden muss. Hierdurch erhält also der Begriff
der Brennweite eine scharf bestimmte Gestalt, und es mag zugleich bemerkt
werden, dass dann die Brennweite \textit{dieselbe} bleibt, ob die Strahlen nun von der
einen oder von der anderen Seite einfallen, nur dass natürlich im zweiten Fall
der vorige erste Hauptpunkt an die Stelle des zweiten tritt. Man darf also,
solange man sich auf die gegen die Achse sehr wenig geneigten Strahlen
beschränkt (oder von der Abweichung wegen der Kugelgestalt absieht), alle
Rechnungen über Linsen von endlicher Dicke ganz ebenso führen, als wäre
die Dicke unendlich klein und der Zwischenraum zwischen den beiden Hauptpunkten,
in deren einem man sich die ideale Linse vorstellt, gleichsam vernichtet.
Übrigens ist dieser Zwischenraum nahezu dem dritten Teil der Dicke der Linse
gleich, wenn sie aus gewöhnlichem Glas besteht, und etwas größer (nahezu \(\frac{5}{13}\) der
Dicke), wenn sie aus Flintglas besteht.

Die Begriffe der Hauptstrahlen und Hauptpunkte und deren Anwendungen
lassen sich auch auf ein System von mehreren Linsen auf gemeinsamer
Achse ausdehnen, während von einem optischen Mittelpunkt in der obigen Bedeutung
dann gar nicht mehr die Rede sein kann. Für ein achromatisches Objektiv,
dessen beide Bestandteile einander beinahe berühren, als Ganzes betrachtet,
wird der Abstand der beiden Hauptpunkte voneinander sehr nahezu der Summe
der beiden jeweiligen Abstände in den einzelnen Linsen gleich.

Über die Methoden, die in der Abhandlung zur Bestimmung der Brennweiten
von Linsengläsern gemäß den obigen Grundlagen entwickelt werden, können
wir uns hier nicht ausführlich äußern. Am Schluss der Abhandlung sind noch Bemerkungen
beigefügt, durch welche die eigentümlichen Vorzüge, die die sogenannten
dialytischen Fernrohre in Bezug auf Farbenreinheit besitzen können, in ihr wahres
Licht gerückt werden.
\begin{center}\rule{.26\linewidth}{.4pt}\end{center}
%
\clearpage
\SourceLeaf{319}
\GaussVSourceUnnumbered
\GaussVSourceGathering{40}
\pdfbookmark[0]{Verschiedene Aufsätze über Magnetismus}{de-verschiedene-aufsaetze-magnetismus}\hypertarget{de-verschiedene-aufsaetze-magnetismus}{}\zlabel{de-verschiedene-aufsaetze-magnetismus}
\vspace*{.6in}
\begin{center}
{\Large VERSCHIEDENE AUFSÄTZE\par}
\vspace{.65in}
ÜBER\par
\vspace{.65in}
{\LARGE\textls[350]{MAGNETISMUS.}\par}
\end{center}
\clearpage
\SourceLeaf{320}
\GaussVSourceUnnumbered
\null
%
\clearpage
\SourceLeaf{321}
\GaussVSourceUnnumbered
\GaussVSourceGathering{40*}
\pdfbookmark[1]{Erdmagnetismus und Magnetometer}{de-erdmagnetismus-und-magnetometer}
\begin{center}
{\large ERDMAGNETISMUS UND MAGNETOMETER.\par}
\bigskip
\rule{.70\linewidth}{.4pt}\\[.5\baselineskip]
{\small Jahrbuch für 1836 herausgegeben von \textsc{Schumacher}. Stuttgart und Tübingen 1836.}\\[.5\baselineskip]
\rule{.70\linewidth}{.4pt}
\end{center}

Zwei große Naturkräfte sind auf der Erde überall und in jedem Augenblick
gegenwärtig: die Schwere und die erdmagnetische Kraft.

Die Wirkungen der Schwerkraft sehen wir uns auf jedem unserer Schritte
begegnen. Die Wirkungen der erdmagnetischen Kraft fallen nicht von selbst in
die Augen, sondern wollen gesucht werden: Jahrtausende vergingen, ohne dass man
auch nur von der Existenz dieser Kraft wusste. Von der ersteren Kraft werden alle Verhältnisse
des physischen Lebens durchdrungen, von der anderen unmittelbar wenig
oder gar nicht berührt.

Beide Kräfte haben gemeinsam, dass sie Bewegungen in bestimmten Richtungen
hervorzubringen streben und dass die Größe dieser Bewegungen bestimmten
Gesetzen unterworfen ist: Aber welche Verschiedenheit, wenn man die
Äußerungen beider Kräfte näher betrachtet!

Zuerst in Bezug auf die Gegenstände der Kräfte. Der Schwere unterworfen
sind alle materiellen Dinge, vielleicht. und auch nur vielleicht, einige
wenige Stoffe ausgenommen, die man Imponderabilien nennt und hypothetisch
annimmt, weil wir mit ihrer Annahme eine Unermesslichkeit von Erscheinungen
erklären und ohne sie nicht erklären können: Unter Erklären versteht aber
der Naturforscher nichts anderes als das Zurückführen auf möglichst wenige und
möglichst einfache Grundgesetze, über die er nicht weiter hinaus kann, sondern
\clearpage
%
\SourceLeaf{322}\GaussVSourceFolio{316}{L}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent sie schlechthin fordern muss, aus ihnen aber die Erscheinungen erschöpfend vollständig als notwendig ableitet.

Dagegen äußert die erdmagnetische Kraft uns. erkennbare Wirkungen nur auf einige Arten von Körpern, nämlich auf diejenigen, auf die durch wirkliche Magnete, natürliche oder künstliche, gewirkt werden kann, also, wenn wir die erst in jüngster Zeit entdeckte Wechselwirkung zwischen Magnetismus und galvanischen Strömen beiseitelassen, auf magnetische oder magnetisierbare Körper. Das weiche Eisen \textit{macht} die erdmagnetische Kraft magnetisch, ohne Beharrlichkeit; einen Körper hingegen, der schon mit beharrlichem Magnetismus versehen ist, sei es ein natürlicher Magnet oder ein künstlicher aus gehärtetem Stahl, \textit{bewegt} die erdmagnetische Kraft nach bestimmten Gesetzen. Von der letzteren Wirkung soll hier allein die Rede sein: Die dieser Wirkung unterworfenen Träger eines beharrlichen Magnetismus, am besten von nadelförmiger oder länglich prismatischer Gestalt, sollen, welche Größe sie auch haben mögen, Magnetnadeln heißen.

Durch die Richtung der Schwerkraft an jedem Ort wird die gerade Linie bestimmt, die wir eine Vertikallinie nennen, und der Gegensatz von Oben und Unten. Die Astronomie lehrt uns, die Lage dieser Linie gegenüber dem Erdäquator und gegenüber einer willkürlich gewählten Meridianebene zu bestimmen, und liefert dadurch die mathematischen Grundlagen der Geographie. Unsere feinsten Beobachtungen vermögen nicht, in der Richtung der Schwerkraft an einem gegebenen Ort auch nur die geringste Veränderung zu erkennen, obwohl wir aus theoretischen Gründen sehr wohl wissen, dass diese Richtung unaufhörlichen Veränderungen unterworfen sein muss. Denn die Schwerkraft ist nur die Gesamtwirkung aller Teile des Erdkörpers, etwas modifiziert durch die Zentrifugalkraft infolge der Rotationsbewegung und durch die fremden Weltkörper: Allein die ganze letztere unmittelbare Wirkung auf die Schwerkraft und die mittelbare, durch die beständigen Bewegungen vieler Kubikmeilen von Wassermassen infolge von Ebbe und Flut, bleibt viel zu klein für das Messvermögen unserer feinsten Instrumente; noch mehr verschwindet also die Wirkung sonstiger Verlagerungen von Massen auf der Erdoberfläche durch andere Natur- oder Menschenkräfte.

Ganz anders verhält es sich in dieser Beziehung mit der Richtung der erdmagnetischen Kraft. Scharf in sich bestimmt ist auch sie an jedem Ort, aber,
\par\clearpage
\SourceLeaf{323}\GaussVSourceFolio{317}{R}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent genau genommen, nur in jedem Augenblick. Wir beziehen diese Richtung an jedem Ort auf die Vertikallinie (oder, was auf dasselbe hinausläuft, auf die zu dieser normale Horizontalebene) und auf die Meridianebene. Den Winkel, den die Richtung der erdmagnetischen Kraft mit der Horizontalebene bildet, nennen wir die Neigung (Inklination) der Magnetnadel; der Winkel zwischen derjenigen Vertikalebene, in der sich jene Richtung befindet, und der Meridianebene ist die Abweichung (Deklination) der Nadel. Diese beiden Elemente bestimmen die Richtung der erdmagnetischen Kraft vollständig: Sie sind an verschiedenen Orten verschieden, aber sie sind an ein und demselben Ort nicht beständig, sondern immerwährenden Veränderungen unterworfen, auf die wir später zurückkommen werden.

Zunächst müssen wir aber die ungleiche Art, \textit{wie} die beiden Kräfte nach ihren Richtungen wirken, näher betrachten. Die Schwerkraft treibt einen Körper, sobald keine Hindernisse im Weg stehen, in ihrer Richtung nach unten, und diese Bewegung wird immer schneller, solange der Körper frei fallen kann. Die Schwerkraft versetzt einen Körper, der sich frei bewegen kann, nur in eine fortschreitende (progressive) Bewegung, nicht in eine drehende (rotatorische).

Mit der erdmagnetischen Kraft verhält es sich gerade umgekehrt: Diese kann den Körpern, die sie in Bewegung setzt, nur eine drehende, nie eine fortschreitende Bewegung erteilen. Wollen wir also die Wirkung der erdmagnetischen Kraft auf einen Körper rein beobachten, so müssen wir zuvor die progressiven Bewegungen, die die Schwere hervorbringen könnte, ausschließen oder unmöglich machen. Eine Magnetnadel, die auf ihrer Unterseite eine kegelförmige Vertiefung (ein Hütchen) hat und damit auf einer feinen Spitze hängt, befindet sich in diesem Fall. Fällt dieser Aufhängepunkt (die Spitze des Hütchens) genau mit dem Schwerpunkt der Nadel zusammen, so ist letztere gegenüber der Schwerkraft ganz indifferent und zeigt sich nun einer Kraft unterworfen, die sie in die Richtung des Erdmagnetismus zu bringen strebt. Ist die Nadel schon anfangs in dieser Lage, so bleibt sie darin; trifft der Erdmagnetismus sie aber anfangs in einer anderen Lage an, so versetzt er sie in eine Bewegung, durch die sie sich jener Lage nähert, und (weil die Schnelligkeit der Bewegung so lange zunimmt, wie jene Lage noch nicht erreicht ist) sogar über sie hinausgeht, wo dann aber die erdmagnetische Kraft, die stets die Nadel der Normalrich-
\par\clearpage
\SourceLeaf{324}\GaussVSourceFolio{318}{L}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent tung näherzubringen strebt, die Schnelligkeit der Bewegung fortwährend wieder vermindert, bis diese vernichtet ist und rückwärts geht. Auf diese Weise führt die Nadel \textit{Schwingungen} aus, desto größere, je mehr die ursprüngliche Lage von der Normalrichtung abwich, und die Normalrichtung liegt in oder nahe der Mitte der Schwingungen. Das Erstere wäre genau der Fall, wenn nicht äußere Hindernisse, der Widerstand der Luft und die Reibung im Hütchen, die Bewegung nach und nach lähmten: Diese Hindernisse vermindern nach und nach die Größe des Schwingungsbogens, bis die Nadel zuletzt in der Richtung der erdmagnetischen Kraft zur Ruhe kommt.

Man pflegt jedoch die Spitze des Hütchens oder den Aufhängepunkt, um den sich die Nadel frei bewegen kann, nicht im Schwerpunkt der Nadel, sondern etwas höher anzubringen, wodurch sich die Erscheinung etwas anders gestaltet. Es entsteht dann ein Konflikt der Schwerkraft mit der erdmagnetischen Kraft, und die Nadel stellt sich nicht mehr genau in die Richtung der letzteren Kraft, aber so nahe an sie, wie es dieser Konflikt gestattet. Die Schwerkraft strebt nämlich, den Schwerpunkt senkrecht unter den Aufhängungspunkt zu bringen; bei einer Stellung der Nadel genau nach der Richtung der erdmagnetischen Kraft würde der Schwerpunkt aber einen etwas höheren Platz erhalten (wenn nicht zufällig die gegenseitige Lage beider Punkte in der Nadel schon die für jene Richtung erforderliche ist): Die Natur, die stets die distributive Gerechtigkeit auf das Strengste verwaltet, erteilt daher der Nadel nach Maßgabe der Stärke beider Kräfte eine vermittelnde Zwischenlage, wobei von der genauen Inklination weniger oder mehr aufgeopfert werden muss, die aber notwendig mit dem magnetischen Meridian, d. h. derjenigen Vertikalebene, in der sich die eigentliche Richtung der erdmagnetischen Kraft befindet, übereinstimmt. Wie allen Geschäften eine verständige Teilung stets zum Vorteil gereicht, so trennt auch der Naturforscher die Ermittlung der Deklination von der der Inklination und hängt, wo es ihm zunächst um die erstere zu tun ist, seine Nadel nicht im Schwerpunkt auf, sondern so, dass gerade die Deklination am besten hervortritt: Er hängt sie so auf, dass sie horizontal schwebt. Der Seefahrer erreicht dies, indem er, wenn er in den Bereich einer beträchtlich veränderten Inklination kommt, seine Nadel auf der einen Seite mit einem leichten, gegenüber dem Magnetismus indifferenten Körperchen, z. B. einem Stückchen Wachs, belastet. Der Naturforscher, der für feinere Zwecke die Nadel gar nicht mit einem Hütchen, sondern an ei-
\par\clearpage
\SourceLeaf{325}\GaussVSourceFolio{319}{R}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent nem feinen Faden aufhängt, legt sie in ein an das untere Ende des Fadens geknüpftes Schiffchen, in dem er sie, so weit es für den obigen Zweck nötig ist, verschiebt, oder belastet sie auch mit einem leichten Laufgewicht.

Die Wirkungsweise unserer beiden Naturkräfte stellt sich hiernach wesentlich verschieden dar. Es wird aber interessant sein zu zeigen, wie die Schwerkraft unter geeigneten Umständen ganz analoge Wirkungen hervorbringen kann. Die Hydrostatik lehrt, dass ein in eine Flüssigkeit eingetauchter Körper so viel an seinem Gewicht verliert, wie das Gewicht der verdrängten Flüssigkeit beträgt. Ein Körper, der spezifisch schwerer ist als Wasser, wird auch im Innern von Wasser noch in der Vertikallinie nach unten getrieben, aber nur mit einer verhältnismäßig geringeren Kraft; ein spezifisch leichterer Körper hingegen wird nach oben getrieben und steht also gleichsam unter dem Einfluss einer negativen Schwere; ein fester Körper schließlich, der genau dasselbe spezifische Gewicht wie Wasser hat, wird weder nach unten noch nach oben getrieben, sondern hält sich in der Höhe, in der er sich einmal in Ruhe befindet. Sind diese Körper homogen, so erhalten sie in den beiden ersten Fällen auch nur fortschreitende Bewegungen (sofern wir vom Widerstand absehen), und im letzten Fall verhält sich der Körper inmitten des Wassers völlig indifferent, als ob die Schwere für ihn gar nicht vorhanden wäre. Anders verhält es sich aber mit einem Körper, der aus Teilen von ungleichem spezifischem Gewicht zusammengesetzt ist. Denken wir uns einen länglichen prismatischen Stab, dessen eine Hälfte aus Elfenbein, die andere aus Kork besteht. Das spezifische Gewicht des Elfenbeins übertrifft das des Wassers um wenig mehr, als das spezifische Gewicht des Korks hinter dem des Wassers zurückbleibt. Wir lassen diese kleine Ungleichheit des Unterschieds hier beiseite oder denken uns anstelle reinen Wassers solches, das so weit mit Salz versetzt ist, dass das spezifische Gewicht der Flüssigkeit genau in der Mitte zwischen den spezifischen Gewichten der beiden festen Teile des Stabs liegt. Dieser Stab wird nun im Innern einer Wassermasse, da sein spezifisches Gewicht im Ganzen dasselbe ist wie das des Wassers, weder nach unten noch nach oben getrieben, wohl aber wird das Elfenbeinende nach unten, das Korkende nach oben getrieben: Der Stab erhält keine fortschreitende, wohl aber eine drehende Bewegung, wenn er sich nicht schon anfangs in senkrechter Lage befand. Dasselbe gilt auch dann noch, wenn dieser Stab mit einer Holzart überzogen ist, die das spezifische Gewicht des Wassers hat, oder auch, wenn in einen Stab aus solchem Holz an dem einen Ende ein Stück El-
\par\clearpage
\SourceLeaf{326}\GaussVSourceFolio{320}{L}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent fenbein, an dem anderen ein ebenso großes Stück Kork eingelegt ist. Wir haben demnach hier das vollständige Gegenstück zur Wirkungsweise der erdmagnetischen Kraft, nur dass an die Stelle der dieser eigentümlichen Richtung jetzt die Vertikallinie getreten ist, und werden dadurch auf eine Vorstellungsweise geführt, die zur Erklärung der Wirkung der erdmagnetischen Kraft auf die Magnetnadel dient. Wir nehmen nämlich zwei Stoffe an, auf die diese Kraft unmittelbar in ähnlicher Weise wirkt wie die Schwerkraft auf alle ponderablen Körper, indem sie bestrebt ist, sie zwar in einer bestimmten geraden Linie, aber in entgegengesetzten Richtungen zu bewegen. Diese beiden Stoffe müssen wir als fest an die Magnetnadel gebunden voraussetzen (weil sonst die erdmagnetische Kraft nur die Stoffe \textit{in} der Nadel, nicht aber die Nadel selbst bewegen würde), den einen an das eine Ende, den anderen an das andere, und die Menge des einen Stoffs muss in jeder Nadel der Menge des anderen genau gleich sein (weil sonst auch eine fortschreitende Bewegung erfolgen müsste). Man nennt diese Stoffe magnetische \textit{Fluida}, um ihre leichte Beweglichkeit in dem weichen Eisen, das sich nicht für eine dauerhafte Magnetisierung eignet, zu bezeichnen, und unterscheidet sie durch die Zusätze nördliches und südliches Fluidum, da dasjenige Ende der Nadel, welches das erstere trägt (der Nordpol), sich an den meisten Orten der Erde nach der Nordseite richtet. Das nördliche Fluidum nennt man auch das positive, das südliche das negative. Der Stahl ist dabei nur der Träger dieser Fluida, wie im vorhergehenden Gleichnis die Holzumhüllung der Träger des Elfenbeins und des Korks, und die erdmagnetische Kraft wirkt auf ihn nur mittelbar.

Diese Vorstellungsweise bedarf aber noch einer Modifikation. Unser Elfenbein-Kork-Stab würde offenbar noch dieselbe Erscheinung (wenn auch in geringerer Stärke) zeigen, wenn er, anstatt ein Stück Elfenbein und ein ebenso großes Stück Kork zu enthalten, aus mehreren, meinetwegen auch sehr vielen, Paaren zusammengesetzt wäre, vorausgesetzt, dass diese Paare in der gehörigen Ordnung liegen. Bei unserer ersten Voraussetzung würde der Stab seine Eigenschaft verlieren, wenn man ihn in der Mitte durchschnitte; bei der anderen hingegen bleibt die Eigenschaft nach jedem Zerschneiden erhalten, sofern nur kein zusammengehöriges Paar getrennt wird.

Die Erfahrung zeigt, dass, wenn ein Magnetstab in der Mitte oder an irgendeiner anderen Stelle durchgebrochen wird, beide Stücke sich sogleich wieder als Magnete erweisen, die von der erdmagnetischen Kraft nur eine drehende, nie
\par\clearpage
\SourceLeaf{327}\GaussVSourceFolio{321}{R}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent eine fortschreitende Bewegung erhalten. Wir sind daher genötigt anzunehmen, dass in der Magnetnadel die magnetischen Fluida zwar getrennt sind, aber nicht so, dass sich das eine Fluidum am einen, das andere am anderen Ende befindet, sondern vielmehr so, dass wir die Nadel als ein Aggregat unzähliger, für uns unmessbar kleiner Stahlteilchen betrachten müssen, von denen jedes ebenso viel nördliches wie südliches Fluidum im getrennten Zustand enthält.

Wir haben den Magneten bisher nur im Hinblick auf diejenige Wirkung betrachtet, welche die erdmagnetische Kraft auf ihn ausübt, weil diese zunächst den Gegenstand des vorliegenden Aufsatzes bildet: Viel länger schon war diejenige Wirkung bekannt, welche zwei Magnete aufeinander ausüben und die in einer gegenseitigen Anziehung der ungleichnamigen Pole und einer Abstoßung der gleichnamigen besteht. Je nach den Umständen können dadurch drehende und fortschreitende Bewegungen hervorgerufen werden. Zur Erklärung dieser Phänomene bedarf es nichts weiter als der zusätzlichen Annahme, dass die magnetischen Fluida aufeinander wirken, die gleichnamigen abstoßend, die ungleichnamigen anziehend, und wir wissen jetzt aus genauen Versuchen, dass die Stärke dieser Abstoßung oder Anziehung zwischen zwei Teilchen solcher Flüssigkeiten ebenso im umgekehrten Verhältnis zum Quadrat der Entfernung steht wie die allgemeine gegenseitige Anziehung aller ponderablen Körper.

Nur kurz erwähnen wir schließlich (da es nicht unmittelbar zu unserem gegenwärtigen Zweck gehört) die Wirkung der Magnete auf nicht magnetisierten Stahl und weiches Eisen, eine Wirkung, die bekanntlich in einer Anziehung besteht. Sie ist eine Folge des eben angeführten Verhaltens der magnetischen Flüssigkeiten, die in allem Stahl und Eisen als schon vorhanden angesehen werden müssen und bei der Annäherung eines Magneten eine Scheidung erfahren, sodass jene Körper dadurch selbst magnetisch werden. Nur ist das weiche Eisen für sich nicht imstande, die Trennung der magnetischen Fluida in seinem Innern dauerhaft aufrechtzuerhalten. Ein Stück weiches Eisen, das mit einem Ende an einem Magneten hängt (oder ihm auch nur nahe gebracht wird), verhält sich so lange selbst wie ein Magnet, verliert aber nach der Trennung oder Entfernung von jenem diese Eigenschaft nach wenigen Augenblicken fast vollständig wieder, während ein Stück gehärteten, aber noch nicht magnetisierten Stahls (in dem die Trennung der magnetischen Flüssigkeiten schwerer erfolgt, aber, einmal erfolgt, viel beständiger ist) teils überhaupt von einem Magneten schwächer angezogen wird als weiches Eisen, teils
\par\GaussVSourceGathering{41}
\par\clearpage
\SourceLeaf{328}\GaussVSourceFolio{322}{L}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent auch nach der Trennung den Grad an Magnetismus, den er in jener Verbindung erhalten hat, für längere Zeit beibehält.

Wir kehren zur erdmagnetischen Kraft zurück, deren Kenntnis erst vollständig wird, wenn man außer ihrer Richtung auch ihre Stärke (Intensität) angeben kann. Um diese zu messen, ist man folgendermaßen vorgegangen.

Wir haben oben gesehen, unter welchen Umständen eine aufgehängte Magnetnadel in Schwingungen versetzt wird: Betrachten wir jetzt genauer, von welchen Umständen \textit{die Dauer} einer Schwingung abhängt.

Zunächst ist diese Dauer, wenn alles Übrige gleich bleibt, von der Größe des Schwingungsbogens abhängig; jene ist umso kleiner, je kleiner dieser ist, jedoch so, dass sich die Dauer bei immer kleiner werdenden Bögen nur immer mehr einem Grenzwert nähert, ohne ihn in mathematischer Strenge erreichen zu können. Das Verhältnis der Schwingungsdauer für jede Größe des Schwingungsbogens zum Grenzwert kann man mit bekannten Formeln berechnen. Für eine Nadel z. B., die einen Schwingungsbogen von 180 Grad in 23.6068 Sekunden beschreibt, beträgt der Grenzwert der Schwingungsdauer 20 Sekunden, und die folgende Übersicht gibt eine Vorstellung von der sukzessiven Annäherung an ihn bei immer kleineren Bögen:

\begin{center}
\GaussNewcommand{\GaussVSourceOscillationRow}[4]{%
  \makebox[2em][r]{#1}\hspace{.4em}\makebox[2.9em][c]{#2}&%
  \makebox[3.6em][l]{#3}\hspace{.4em}\makebox[4.7em][c]{#4}%
}
\begin{tabular}{@{}r@{\hspace{1.2em}}|@{\hspace{1.1em}}l@{}}
\textit{Schwingungsbogen.}&\textit{Schwingungsdauer.}\\
\GaussVSourceOscillationRow{180}{Grad.}{23.6068}{Sekunden.}\\
\GaussVSourceOscillationRow{120}{„}{21.4636}{„}\\
\GaussVSourceOscillationRow{60}{„}{20.3482}{„}\\
\GaussVSourceOscillationRow{30}{„}{20.0860}{„}\\
\GaussVSourceOscillationRow{20}{„}{20.0381}{„}\\
\GaussVSourceOscillationRow{10}{„}{20.0095}{„}\\
\GaussVSourceOscillationRow{8}{„}{20.0061}{„}\\
\GaussVSourceOscillationRow{6}{„}{20.0034}{„}\\
\GaussVSourceOscillationRow{4}{„}{20.0015}{„}\\
\GaussVSourceOscillationRow{2}{„}{20.0004}{„}\\
\GaussVSourceOscillationRow{1}{„}{20.0001}{„}\\
\end{tabular}
\end{center}

Man sieht daraus, dass bei Schwingungsbögen von mäßiger Größe der Unterschied einer Schwingungsdauer vom Grenzwert kaum merklich ist.
\par\clearpage
\SourceLeaf{329}\GaussVSourceFolio{323}{R}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent Dieser Grenzwert ist stets gemeint, wenn man von der Schwingungsdauer schlechthin spricht, und wird in der herkömmlichen mathematischen Sprache als Schwingungsdauer für einen unendlich kleinen Bogen bezeichnet.

Zweitens hängt die Schwingungsdauer einer Nadel von der Stärke ihrer Magnetisierung ab. Behandelt man eine anfangs schwach magnetisierte Nadel mit kräftigeren Streichmitteln, so werden ihre Schwingungen schneller. Es gibt jedoch für jede Nadel einen bestimmten höchsten Grad von Magnetismus, den sie annehmen oder festhalten kann und den man wohl die Sättigung nennt. Es ist aber wichtig, hier zu bemerken, dass die Bestimmung dieses Sättigungspunkts der Erfahrung nach keiner sehr großen Schärfe fähig zu sein scheint. Wenn man ein und dieselbe Nadel in häufigen Wiederholungen auch mit den kräftigsten Mitteln magnetisiert, nachdem man ihr dazwischen den Magnetismus zum Teil wieder entzogen hat, so zeigen die jeweiligen Schwingungszeiten doch keineswegs einen \textit{solchen} Grad von Übereinstimmung, wie man ihn für Normalbestimmungen fordern müsste.

Der dritte Umstand, der die Schwingungsdauer bestimmt, ist die Größe der Nadel. Von zwei ungleich großen Nadeln, die jede in ihrer Art gleich gut magnetisiert sind, wird die größere langsamer schwingen. Größere Dicke und Breite haben dabei, solange diese Dimensionen gegenüber der Länge noch sehr klein bleiben, einen geringeren Einfluss als eine vergrößerte Länge. Eine große, gut magnetisierte Nadel hat zwar einen stärkeren Magnetismus als eine kleinere; ja, wenn beide ähnliche Gestalten haben, wird man sie nur dann in ihrer Art gleich gut magnetisiert nennen können. wenn das Verhältnis des Magnetismus dasselbe ist wie das der Größe (nach Raum oder Gewicht): Dass die größere dann trotzdem langsamer schwingt, ist eine notwendige Folge davon, dass der stärkere Magnetismus nicht bloß größere Masse, sondern diese auch durch größere Räume zu bewegen hat.

Viertens schließlich hängt die Schwingungsdauer von der Stärke der erdmagnetischen Kraft selbst ab. In der Tat muss eine gegebene Nadel, in bestimmter Stärke magnetisiert, schnellere oder langsamere Schwingungen ausführen, je nachdem die auf sie wirkende erdmagnetische Kraft stärker oder schwächer ist, und es bietet sich also ein Mittel, die Stärke dieser Kraft an verschiedenen Orten zu vergleichen, indem man dort \textit{ein und dieselbe} Nadel schwingen lässt. Man weiß, dass eine doppelt so schnelle Schwingung einer vierfach größeren Kraft,
\par\GaussVSourceGathering{41\textsuperscript{*}}
\par\clearpage
\SourceLeaf{330}\GaussVSourceFolio{324}{L}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent eine dreifach so schnelle Schwingung einer neunfach größeren Kraft entspricht usw., sodass das Quadrat der Anzahl der Schwingungen in einer beliebig gewählten Zeit, z. B. in einer Minute, als das Maß der Kraft angesehen werden kann. Übrigens ist hier immer die erdmagnetische Kraft zu verstehen, soweit sie in derjenigen Ebene wirkt, in der die Schwingung geschieht, also die ganze erdmagnetische Kraft, wenn die in ihrem Schwerpunkt aufgehängte Nadel in der Ebene des magnetischen Meridians schwingt, dagegen nur der horizontale Teil der erdmagnetischen Kraft, wenn die Nadel, oberhalb ihres Schwerpunkts aufgehängt, Schwingungen in horizontaler Ebene ausführt. Schwingungen der letzteren Art lassen sich viel bequemer und schärfer beobachten als die der ersteren, und für die Anwendung sind jene ebenso brauchbar, da das Verhältnis der ganzen erdmagnetischen Kraft zu ihrem horizontalen Teil auf bekannte Weise von der Inklination abhängt.

Man hat auf diese Weise die Intensitäten der erdmagnetischen Kraft an vielen Orten der Erde miteinander verglichen, indem man auf Reisen, die zum Teil hauptsächlich zu diesem Zweck unternommen worden waren, eine oder mehrere Nadeln mit sich führte und deren Schwingungsdauer beobachtete: Als Einheit für die Resultate kann man die Stärke der erdmagnetischen Kraft an einem beliebig gewählten Ort annehmen.

Offenbar hängt dieses Verfahren ganz von der Voraussetzung ab, dass der magnetische Zustand der verwendeten Nadeln völlig unverändert bleibt. Es gibt aber mehrere Ursachen, die diesen Zustand verändern können. Zunächst hat die Temperatur einen sehr merklichen Einfluss auf diesen Zustand. Bei größerer Wärme wird der Magnetismus einer Nadel schwächer, kehrt jedoch mit dem früheren Temperaturzustand wieder zu seiner vorigen Stärke zurück, wenn die Wärme innerhalb mäßiger Grenzen geblieben ist. \textit{Diese} Veränderlichkeit kann man daher durch Rechnung berücksichtigen und unschädlich machen; vor zu starker Erhitzung muss man die Nadel aber sorgfältig in Acht nehmen, weil dadurch ihr Magnetismus bleibend geschwächt wird. Ferner darf man die Nadel nicht mit anderen Magneten oder auch mit Eisen in Berührung bringen, weil man sonst nach der Trennung keineswegs damit rechnen kann, den vorigen magnetischen Zustand der Nadel genau wiederzufinden. Aber auch bei aller solcher Vorsicht hat man doch keine Gewähr für eine völlige Unveränderlichkeit dieses Zustandes. Nadeln aus schwach gehärtetem Stahl verlieren schon in kurzer Zeit ei-
\par\clearpage
\SourceLeaf{331}\GaussVSourceFolio{325}{R}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent nen beträchtlichen Teil ihres Magnetismus; gut gehärtete halten ihn besser fest; aber auch bei den bestgehärteten wird man im Laufe der Zeit immer eine gewisse Veränderung befürchten müssen. Man könnte glauben, dass sich diese Veränderung an der veränderten Schwingungsdauer der Nadel an ein und demselben Ort erkennen lasse, und in Bezug auf beträchtliche und schon nach mäßigen Zeitintervallen eingetretene Veränderungen ist dies auch ganz richtig; dieser Schluss wäre aber ganz illusorisch, wenn man ihn auf kleine Veränderungen oder auf sehr lange Zeiträume ausdehnen wollte: Denn so wie der Erfahrung nach die Richtung der erdmagnetischen Kraft an einem Ort sehr großen Veränderungen unterworfen ist, wird dies ohne Zweifel auch bei der Intensität dieser Kraft der Fall sein, weshalb man, wenn man nach einer Reihe von Jahren die Nadel an einem Ort andere Schwingungen ausführen sieht als früher, völlig im Dunkeln bleibt, wie viel Anteil daran die Veränderung der Nadel und wie viel die Veränderung der Stärke des Erdmagnetismus gehabt hat. Das Resultat dieser Betrachtungen ist also, dass die erwähnte komparative Methode sehr nützliche Dienste leistet, wenn man sie nur auf Bestimmungen innerhalb eines mäßigen Zeitraums anwendet und es an der nötigen Vorsicht nicht fehlen lässt; dass jedoch die Zuverlässigkeit und Genauigkeit dieses Verfahrens immer nur beschränkt bleibt und dass die so hochinteressante Frage, welchen Veränderungen die Intensität der erdmagnetischen Kraft an einem Ort im Laufe langer Zeiträume unterworfen sein mag, auf diese Weise überhaupt nicht zu beantworten ist.

Wir befreien uns von jener Unsicherheit und gewinnen das Mittel zur Beantwortung dieser Frage, indem wir an die Stelle der komparativen Methode eine andere setzen, die die Intensität des Erdmagnetismus auf ein von der Individualität der gebrauchten Magnetnadeln ganz unabhängiges absolutes Maß zurückführt, d. h. auf ein solches, das nur auf den für sich feststehenden, jederzeit mit äußerster Schärfe wieder nachzuweisenden Raum-, Zeit- und Gewichtseinheiten beruht.

Zu einer vollkommenen Einsicht in das Wesen dieser Methode wäre eine viel ausführlichere Entwicklung notwendig, als hier Platz finden kann, zumal unter Verzicht auf eine mit wenigem viel sagende mathematische Einkleidung. Indessen wird die folgende Darstellung wenigstens die Möglichkeit verständlich machen, die Stärke der erdmagnetischen Kraft auf absolutes Maß zurückzuführen. Da es nach der schon oben gemachten Bemerkung nur auf
%
\expandafter\def\csname HistoricalNoteText337\endcsname{Sie stehen zu den vorigen in demselben Verhältnis wie die Quadratwurzel aus der Zahl, die die Schwerkraft misst, zu der Zahl Eins.}
\par\clearpage
\SourceLeaf{332}\GaussVSourceFolio{326}{L}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent den horizontalen Teil der erdmagnetischen Kraft ankommt, so werden wir der Kürze halber immer stillschweigend jenen verstehen, wenn von der erdmagnetischen Kraft ohne den Zusatz \textit{ganze} Kraft die Rede sein wird.

Das Quadrat der Anzahl der Schwingungen einer Nadel in einer bestimmten, beliebig gewählten Zeit ist ein von der besonderen Beschaffenheit der Nadel abhängiges Maß der Stärke des Erdmagnetismus. Das Besondere der Nadel kommt hier aber in zweierlei Hinsicht ins Spiel: einmal, insofern der Magnetismus, dessen Träger die Nadel ist, mehr oder weniger stark sein kann, zweitens, insofern die Nadel mehr oder weniger ponderable Masse enthält, und zwar in einer schwerer oder leichter zu bewegenden Gestalt. Die Absonderung des zweiten Teils, des Besonderen der Nadel, ist nun nicht schwer. Der Einfluss des Erdmagnetismus auf die in der Nadel getrennten magnetischen Flüssigkeiten bewirkt eine Drehkraft oder ein Drehmoment, insofern sich die Nadel nicht im magnetischen Meridian befindet; dieses Drehmoment ist umso größer, je mehr die Nadel vom magnetischen Meridian abweicht, und am größten in der zum Meridian rechtwinkligen Stellung. Dieses größte Drehmoment wird immer stillschweigend verstanden, wenn vom Drehmoment schlechthin die Rede ist; es lässt sich durch ein bestimmtes Gewicht angeben, das auf einen Hebelarm von bestimmter Länge wirkt, mithin durch eine Zahl, sobald man Gewichte und Längen nach beliebig gewählten Einheiten durch Zahlen ausdrückt. Nun hängt aber dieses Drehmoment auf eine einfache Weise, die die Dynamik lehrt, mit der Schwingungsdauer mittels einer durch Figur und Gewicht der Nadel bestimmten Zwischengröße zusammen, die man ihr Trägheitsmoment nennt und nach bekannten Regeln berechnen kann. Ist die Nadel nicht genau ein regelmäßiger Körper oder trägt sie, während sie schwingt, noch sonstiges Zubehör, so bedarf es freilich zur Ermittlung des Trägheitsmoments noch besonderer Vorkehrungen, deren Angabe hier zu weitläufig wäre: jedenfalls stehen uns Mittel dazu zur Verfügung. Ist nun dieses Trägheitsmoment bekannt, so kann man aus der beobachteten Schwingungsdauer der Nadel auf das Drehmoment zurückschließen, das der Erdmagnetismus durch seine Einwirkung auf die magnetischen Flüssigkeiten in der Nadel hervorbringt. Übrigens ist es sehr wohl möglich, dieses Drehmoment auch durch direkte Versuche ohne beobachtete Schwingungsdauer zu bestimmen: ein eigentümlicher, dazu dienender, seit Kurzem in der Göttinger Sternwarte aufgestellter Apparat erweist sich jeder nur zu
\par\clearpage
\SourceLeaf{333}\GaussVSourceFolio{327}{R}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent wünschenden Schärfe fähig; für den gegenwärtigen Zweck ist es jedoch unnötig, dabei zu verweilen.

Dieses Drehmoment, das der Erdmagnetismus an einer gegebenen Nadel erzeugt, bietet uns nun eine neue Art der Messung der Stärke der erdmagnetischen Kraft, oder genauer gesagt, eine neue Form der vorigen Messungsart, vor der sie den Vorzug hat, dass der eine Teil der Individualität der Nadel nunmehr abgeschieden ist. Sie bleibt von dieser Individualität nur noch insofern abhängig, als in der Nadel ein stärkerer oder schwächerer Magnetismus entwickelt sein kann, und sobald wir \textit{diesen} auf ein absolutes Maß zurückführen können, wobei das Besondere seines Trägers gar nicht mehr in Frage kommt, wird auch die Stärke des Erdmagnetismus selbst auf ein absolutes Maß zurückgeführt sein, da die Zahl, die das Drehmoment ausdrückt, nur durch die Zahl, die den Magnetismus der Nadel misst, dividiert zu werden braucht. In der Tat ist dann der Messung des Erdmagnetismus als Einheit eine solche, diesem ähnlich gedachte Kraft zugrunde gelegt, deren Wirkung auf eine Einheit des Nadelmagnetismus in einem Drehmoment besteht, das durch den Druck der Gewichtseinheit auf einen Hebelarm von der Länge der Raumeinheit gemessen wird.

Man könnte versucht sein zu glauben, dass die Last, die eine Magnetnadel zu tragen vermag, als Maßstab für die Stärke des darin entwickelten Magnetismus dienen könne. Eine nähere Prüfung ergibt jedoch, dass dieses Mittel für unseren Zweck ganz unbrauchbar ist. Die Bestimmung des Tragvermögens ist überhaupt keiner Schärfe fähig, da wiederholte Versuche sehr verschiedene Ergebnisse dafür liefern können: was aber viel wichtiger ist, dieses Tragvermögen steht mit der Größe der Entwicklung des Magnetismus in der Nadel in dem Sinn, wie sie hier zu verstehen ist, nämlich insofern sie das Drehmoment bestimmt, in gar keinem notwendigen Zusammenhang. Beim Drehmoment kommt der Magnetismus in allen Teilen der Nadel in Betracht, auf die der Erdmagnetismus gleichmäßig und in parallelen Richtungen wirkt; beim Tragvermögen hingegen hauptsächlich der Magnetismus in dem der Last zunächst liegenden Ende, der ohnehin durch die Wechselwirkung des Magnetstabs und des angehängten Eisens augenblicklich modifiziert wird. Für den hier vorliegenden Zweck sind lediglich solche Kraftwirkungen brauchbar, die der Magnetismus aller Teile der Nadel fast gleichmäßig
\par\clearpage
\SourceLeaf{334}\GaussVSourceFolio{328}{L}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent und in fast parallelen Richtungen ausübt, also Wirkungen in beträchtlicher Entfernung.

Eine an einem bestimmten Platz befindliche Magnetnadel übt ihre magnetische Kraft in jedem Punkt des Raumes aus, mit einer Stärke und Richtung, die durch die Entfernung und Lage bestimmt werden. In der Nähe ist diese Kraft stark, aber an verschiedenen Stellen sehr ungleich; in großen Entfernungen zwar schwach, dann aber innerhalb eines mäßigen Raumes an Stärke und Richtung fast gleich. Je größer die Entfernung, desto mehr nähert sich das Gesetz der Kraft einer einfachen Regel, die die Theorie vollständig angibt: hier dürfen wir uns auf die Betrachtung eines Falles beschränken, der für unseren Zweck ausreicht. In einer horizontalen Fläche sei N~S die fest liegende Magnetnadel, deren Kraftäußerung auf eine zweite, an einem Faden aufgehängte n~s hier in Frage steht: beide in einer solchen gegenseitigen Lage, wie sie die Figur hinreichend erklärt.
\begin{center}
\resizebox{.50\textwidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (1000,385);
\begin{pgfinterruptboundingbox}
\draw[line width=2.5bp] (52,65) -- (52,329);
\draw[line width=2.5bp] (672,195) -- (941,192);
\draw[line width=2.3bp] (670,202) .. controls (670,229) and (677,252) .. (690,264);
\draw[line width=2.3bp] (676,255) -- (690,264) -- (685,249);
\draw[line width=2.3bp] (937,182) .. controls (938,158) and (931,139) .. (918,128);
\draw[line width=2.3bp] (923,143) -- (918,128) -- (934,135);
\node[inner sep=0pt,outer sep=0pt] at (52,42) {\scalebox{4.2}{\ensuremath{\mathbf{N}}}};
\node[inner sep=0pt,outer sep=0pt] at (52,352) {\scalebox{4.2}{\ensuremath{\mathbf{S}}}};
\node[inner sep=0pt,outer sep=0pt] at (654,188) {\scalebox{4.2}{\ensuremath{\mathbf{n}}}};
\node[inner sep=0pt,outer sep=0pt] at (954,190) {\scalebox{4.2}{\ensuremath{\mathbf{s}}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}
\end{center}
Die Wirkung der ersteren Nadel auf die andere wird dann in einem Bestreben bestehen, diese zu drehen, und zwar in dem Sinn, den die Pfeile bezeichnen, wenn die Buchstaben N~n gleichnamige Pole, z.~B. die Nordpole, bedeuten, mithin S~s die Südpole. Das Drehmoment wird ganz auf gleiche Weise durch eine Zahl verständlich gemacht wie oben bei der Einwirkung des Erdmagnetismus auf eine frei schwebende Nadel. Die Größe dieses Drehmoments hängt aber von der Entfernung und von der Stärke des Magnetismus in \textit{beiden} Nadeln ab, sodass es z.~B. bei gleicher (als hinreichend groß vorausgesetzter) Entfernung sechsmal stärker ausfällt, wenn die eine Nadel einen doppelt, die andere einen dreifach stärkeren Magnetismus trüge. Mit der Entfernung hängt die Wirkung aber so zusammen, dass bei doppelter Entfernung die Wirkung nur den achten, bei dreifacher nur den siebenundzwanzigsten Teil ihres Wertes bei einfacher Entfernung behält, wobei jedoch zu bemerken ist, dass dieses Gesetz nur für sehr große Entfernungen hinreichend scharf gilt und nicht auf kleine auszudehnen ist. Da nun alle Entfernungen, nachdem für sie einmal ein Maß als Einheit gewählt ist, durch Zahlen ausgedrückt werden, so wird jenes Gesetz auch so aus-
\par\clearpage
\SourceLeaf{335}\GaussVSourceFolio{329}{R}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent gesprochen werden können, dass das Drehmoment, mit dem Kubus der Entfernung multipliziert, für sehr große Entfernungen immer das gleiche Ergebnis liefert, ein Produkt, das man passend das auf die Entfernungseinheit \textit{reduzierte} Drehmoment nennen mag, ohne zu vergessen, dass nach der eben gemachten Bemerkung das in der Entfernungseinheit wirklich auftretende Drehmoment, falls jene klein ist, von dem reduzierten bedeutend verschieden sein kann. Dies hindert aber durchaus nicht, das reduzierte Drehmoment als Maßstab für den Magnetismus der Nadeln zu benutzen und \textit{den Magnetismus derjenigen Nadel als Einheit zu betrachten, die einer anderen, einen ebenso großen Magnetismus tragenden in der bezeichneten Lage ein reduziertes Drehmoment erteilt, das dem Druck der Gewichtseinheit an einem Hebelarm von der Länge der Entfernungseinheit gleichkommt.} Auf diese Weise haben wir also einen völlig klaren, präzisen Begriff für die Messung der magnetischen Kraft einer Magnetnadel gewonnen. Eine Nadel von der doppelten Kraft wird dann einer ihr gleich magnetisierten ein reduziertes Drehmoment $=4$ erteilen usw., und allgemein wird man, sobald man die Zahl für das reduzierte Drehmoment kennt, das eine Nadel einer ihr gleichen erteilt, in der Quadratwurzel aus jener Zahl das absolute Maß für die Stärke des Magnetismus jeder der beiden Nadeln haben.

Es bleibt also, um die Stärke des Erdmagnetismus auf ein absolutes Maß zurückführen zu können, nur noch übrig, ein Verfahren anzugeben, mit dem das Drehmoment, das eine Nadel einer ihr gleichen Nadel in beträchtlicher Entfernung und in der in der Figur dargestellten Lage erteilt, präzise bestimmt werden kann. Bei oberflächlicher Betrachtung des im Vorhergehenden absichtlich noch beiseitegelassenen Umstandes, dass es unmöglich ist, diese so sehr schwache Wirkung der Nadel N~S auf die Nadel n~s (die wir vorläufig als genau ebenso stark magnetisiert wie N~S voraussetzen wollen) für sich allein rein zu beobachten, da sich letztere der überall gegenwärtigen und viel stärker wirkenden erdmagnetischen Kraft nicht entziehen lässt, könnte man diese Aufgabe für sehr schwer halten: gerade umgekehrt aber ergibt sich durch diesen Umstand selbst eine leichte Lösung. Nehmen wir an, dass in unserer Figur die gerade Linie von der Mitte der Nadel N~S durch die Nadel n~s mit dem magnetischen Meridian (von Norden nach Süden) zusammenfällt, so wird in dieser Lage die erdmagnetische Kraft noch gar nicht auf die Nadel n~s wirken; sobald aber die
\GaussVSourceGathering{42}
\par\clearpage
\SourceLeaf{336}\GaussVSourceFolio{330}{L}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent Drehkraft, die N~S auf n~s ausübt, zu wirken beginnt, wird n~s aus ihrer ersten Lage abgelenkt und gerät in Bewegung; doch je mehr sie sich infolge dieser Bewegung von der ersten Richtung entfernt, desto stärker strebt der Erdmagnetismus, sie dorthin zurückzuführen. Die Nadel führt also Schwingungen aus, deren Mitte aber nicht mehr die Lage im magnetischen Meridian selbst ist, sondern eine gegen diesen mehr oder weniger geneigte. Diese Mitte ist zugleich die Gleichgewichtslage der Nadel n~s, die sie annimmt, wenn die Schwingungen zur Ruhe gekommen sind. Offenbar ist ihre Richtung nichts anderes als das Ergebnis der Zusammensetzung der beiden Kräfte, die der Erdmagnetismus und der Magnetismus der Nadel N~S am Ort der Nadel n~s ausüben und die nach unseren Voraussetzungen um einen rechten Winkel verschiedene Richtungen haben. Nach bekannten Lehren der Statik ist also das Verhältnis der Stärke dieser Kräfte, das zugleich das Verhältnis der durch sie erzeugten Drehmomente ist, aus dem Ablenkungswinkel bestimmbar, d. h. aus der Ungleichheit der beiden Ruhelagen von n~s, einmal wenn beide Kräfte wirken, zum anderen wenn N~S ganz entfernt ist. Hier bietet sich nun aber noch eine wichtige Bemerkung an. Der Ablenkungswinkel der Nadel n~s ist nämlich von der Stärke ihrer Magnetisierung ganz unabhängig, da bei verstärkter Magnetisierung offenbar \textit{beide} Drehmomente im gleichen Verhältnis wachsen. Wir werden dadurch der sonst allerdings schwer zu erfüllenden Bedingung, dass n~s einen ebenso starken Magnetismus trage wie N~S, ganz enthoben.

Die Bestimmung der Intensität des Erdmagnetismus reduziert sich also auf zwei Hauptaufgaben.

I.\quad Man beobachtet die Schwingungsdauer einer Nadel N~S und berechnet daraus das Drehmoment, das der Erdmagnetismus auf diese Nadel ausübt.

II.\quad Man hängt eine zweite Nadel n~s auf und beobachtet ihre Einstellung zuerst unter dem reinen Einfluss des Erdmagnetismus und danach, während N~S in beträchtlicher Entfernung, so wie es die Figur zeigt, aufgelegt ist. Aus dem Unterschied beider Stellungen oder der Ablenkung berechnet man, welchen Bruchteil der erdmagnetischen Kraft die Kraft der Nadel N~S in der gewählten Entfernung ausmacht; ein ebenso großer Bruchteil des in I. gefundenen Drehmoments lässt uns das Drehmoment erkennen, das die Nadel N~S in jener Entfernung einer ihr gleichen Nadel erteilen würde; dieses Ergebnis, mit der
\par\clearpage
\SourceLeaf{337}\GaussVSourceFolio{331}{R}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent dritten Potenz der Entfernung multipliziert, ergibt das reduzierte Drehmoment; die Quadratwurzel daraus die Kraft der Nadel N~S im absoluten Maß; schließlich ergibt die in I. gefundene Zahl, durch diese Quadratwurzel dividiert, die Zahl für das absolute Maß des Erdmagnetismus.

Ohne mathematische Zeichen zu gebrauchen, schien diese Darstellung der Möglichkeit, die Stärke des Erdmagnetismus durch eine Zahl auszudrücken, die von der Individualität der benutzten Magnetnadeln völlig unabhängig ist, am leichtesten verständlich: Bei der wirklichen Anwendung erscheint einiges in einer etwas anderen Gestalt, die aber für das Wesen der Methode unerheblich ist; auch sind dann noch manche Nebenumstände zu berücksichtigen. Nur zu ein paar Umständen wollen wir hier noch einiges hinzufügen.

Man hat gesehen, dass die den Messungen zugrunde gelegten Einheiten nur in einer Entfernungseinheit und einer Gewichtseinheit bestanden. Man darf aber nicht übersehen, dass eine Gewichtsgröße, z.~B. ein Gramm, hier nicht die Menge ponderabler Materie bedeutete, die diesen Namen trägt und die überall dieselbe ist, sondern den Druck, den diese Menge Materie unter dem Einfluss der Schwerkraft am Beobachtungsort ausübt. Diese Schwerkraft ist aber bekanntlich an verschiedenen Orten nicht ganz gleich, und wenn wir daher den Druck eines Gramms als Gewichtseinheit wählen, so würde streng genommen die Intensität des Erdmagnetismus an verschiedenen Orten nicht mit gleichem Maß gemessen werden. Bei der großen Schärfe, deren die Messungen gegenwärtig fähig sind, ist es angemessen, diesen Unterschied nicht zu vernachlässigen. Am natürlichsten ist es, ihn dadurch zu berücksichtigen, dass man die Schwerkraft selbst auf ein absolutes Maß zurückführt, indem man als ihr Maß die doppelte Fallhöhe in der gewählten Zeiteinheit, z.~B. in einer Sekunde, annimmt und den Druck durch das Produkt der Masse mit der Zahl ausdrückt, die die Schwerkraft misst. Man sieht leicht ein, dass sich auf diese Weise andere Zahlen sowohl für die Kraft der verwendeten Magnetnadel als auch für die erdmagnetische Kraft ergeben\HistoricalNote{337}, deren Grundlagen anstelle der bisherigen zwei Einheiten jetzt drei sein werden, eine Entfernungseinheit, eine Zeiteinheit und eine Masseneinheit.

\GaussVSourceGathering{42\textsuperscript{*}}
\par\clearpage
\SourceLeaf{338}\GaussVSourceFolio{332}{L}{ERDMAGNETISMUS UND MAGNETOMETER.}
Eine Hauptschwierigkeit bei der Anwendung der Methode liegt noch darin, dass das oben angeführte Gesetz (die umgekehrte Proportionalität der Wirkung einer Magnetnadel zur dritten Potenz der Entfernung) mit hinreichender Schärfe nur für sehr große Entfernungen gilt, in denen die Wirkungen zu klein sind, um unmittelbar mit Schärfe beobachtet werden zu können. In mäßigen Entfernungen werden die Abweichungen vom Gesetz schon sehr merklich: Doch die Theorie lehrt, dass in diesen Abweichungen selbst wiederum eine Gesetzmäßigkeit besteht, und die Mathematik bietet Mittel, durch Kombination \textit{mehrerer} in mäßigen, aber ungleichen Entfernungen ausgeführter Versuche diese Abweichungen zu erkennen und so gut wie ganz zu eliminieren.

Immer aber dürfen, wenn diese Elimination zulässig sein soll, die Versuche nicht bei zu kleinen Entfernungen angestellt werden: Die Wirkungen bleiben daher stets vergleichsweise nur klein, und zu ihrer genauen Messung reichten die früher gebräuchlichen Mittel bei Weitem nicht aus. Gerade dieses Bedürfnis hat den Bau eines neuen Apparats veranlasst, der wohl am passendsten mit dem Namen \textit{Magnetometer} bezeichnet werden kann, da er dazu dient, alle Größenbestimmungen sowohl in Bezug auf die magnetische Kraft der Nadeln als auch in Bezug auf den Erdmagnetismus, wenigstens dessen horizontalen Teil, mit einer Genauigkeit auszuführen, die der Schärfe der feinsten astronomischen Beobachtungen gleichkommt. Man bestimmt damit die Richtung des Erdmagnetismus auf eine oder ein paar Bogensekunden genau; man beobachtet Anfang und Ende einer Schwingung auf einige Hundertstel einer Zeitsekunde sicher, also schärfer als die Antritte der Sterne an den Fäden eines Passageinstruments.

Anstatt eine bereits anderswo gegebene Beschreibung des ohnehin jetzt schon weitverbreiteten Magnetometers zu wiederholen, beschränken wir uns hier nur darauf, auf einige der Eigentümlichkeiten dieses Apparats hinzuweisen.

Die Stellung der an einem Faden oder einem feinen Draht aufgehängten Magnetnadel und die Veränderung dieser Stellung werden nicht, wie sonst, an der Magnetnadel selbst beobachtet, sondern am Spiegelbild einer in kleine Teile geteilten Skala. Der Spiegel ist an der Magnetnadel befestigt, also mit ihr beweglich; die Skala dagegen ist in beträchtlicher Entfernung davon (15 Fuß bei den Magnetometern in Göttingen) horizontal befestigt, und hinter der Skala und etwas höher befindet sich das auf die Mitte des Spiegels ge-
\par\clearpage
\SourceLeaf{339}\GaussVSourceFolio{333}{R}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent richtete Fernrohr, durch das man das 30 Fuß entfernte Spiegelbild der Skala oder eines Stücks davon sieht. Offenbar ist nun jede Veränderung der Stellung der Magnetnadel mit einer verhältnismäßigen Veränderung des Ortes des Spiegelbildes verbunden, und man sieht leicht ein, wie sehr die Feinheit der Beobachtung auf diese Weise gewinnt: In der Tat sind, wenn die Nadel einen Fuß lang ist (und größere hat man sonst fast niemals verwendet), die Bewegungen ihrer Enden nur ein Sechzigstel so groß wie die Bewegungen des Spiegelbildes. Der Vorteil, den außerdem die große Entfernung des Beobachters von der Magnetnadel bei der neuen Methode bietet, ist von selbst einleuchtend, da bei der früheren Art die unmittelbare Nähe des Beobachters sowie auch der für nächtliche Beobachtungen notwendigen Beleuchtungslampe mancherlei Störungen der Nadel hervorrufen konnte.

Im Magnetometer werden als Magnetnadeln große schwere Stäbe verwendet, mit so offensichtlichem Gewinn für die Schärfe der Beobachtungen, dass man sich jetzt nur mit Verwunderung an die äußerst kleinen Nadeln erinnert, die man früher für die meisten magnetischen Beobachtungen zu gebrauchen pflegte. Bei der ersten Ausführung des Magnetometers wurden Stäbe von einem Pfund Gewicht verwendet; im magnetischen Observatorium zu Göttingen ist ein vier Pfund schwerer Stab aufgehängt, und ähnliche Stärke haben die Nadeln der meisten seitdem für andere Orte ausgeführten Apparate; das Magnetometer in der Göttinger Sternwarte hat einen fünfundzwanzig Pfund schweren Magnetstab. Je schwerer ein Magnetstab ist, desto weniger wird er von zufälligen Störungen, kleinen Luftbewegungen u.~dgl. beeinflusst, desto reiner stellen also seine Bewegungen den Stand der auf ihn wirkenden magnetischen Kräfte dar. Allerdings darf man ja nicht vergessen, dass schwere Stäbe diesen hohen Vorrang vor leichten nur dann behaupten, wenn sie auch kräftig magnetisiert sind, und dass sie ohne diese unerlässliche Bedingung nur einem Kind in schwerer Männerrüstung gleichen würden.

Bei der Beobachtung von Schwingungszeiten bieten die schweren Stäbe noch einige besondere, ungemein schätzbare Vorteile, namentlich dass die Dauer einer Schwingung eine beträchtliche Zeit einnimmt und dass die Größe des Schwingungsbogens sich sehr langsam vermindert. Die kleinen Nadeln von weniger als einem halben Lot Gewicht, deren man sich früher zu solchen Zwecken bediente, haben in unseren Gegenden eine Schwingungsdauer von drei bis
\par\clearpage
\SourceLeaf{340}\GaussVSourceFolio{334}{L}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent vier Sekunden; hatte man eine Beobachtung mit Schwingungsbögen von sechzig Grad begonnen, so waren diese nach einer Viertelstunde schon so klein geworden, dass man aufhören musste, und die Schwingungen selbst musste man einzeln zählen. Die vierpfündigen, gut magnetisierten Stäbe machen eine Schwingung in zwanzig, der große fünfundzwanzigpfündige Stab eine in zweiundvierzig Sekunden; beginnt man auch mit Schwingungen, die nur wenige Grad betragen, so bleiben diese doch nach vielen Stunden noch immer groß genug für die feinsten Beobachtungen. Die Beobachtung einer oder einiger weniger Schwingungen liefert die Dauer immer schon mit so großer Schärfe, dass man sich danach entfernen kann und nur von Zeit zu Zeit wieder einige Aufzeichnungen zu machen braucht, wobei man über die Anzahl der Schwingungen, welche die Nadel, die wie eine astronomische Uhr die Zeit gleichmäßig teilt, inzwischen vollendet hat, gar nicht im Ungewissen bleibt. Öfters hat man bei der Beobachtung der Schwingungen der fünfundzwanzigpfündigen Nadel der Göttinger Sternwarte eine Unterbrechung von acht und mehr Stunden eintreten lassen, ohne dass die Ermittlung der Anzahl der inzwischen vollendeten Schwingungen einer Ungewissheit ausgesetzt geblieben wäre.

Eine Hauptbestimmung des Magnetometers ist die Verfolgung des Ganges der magnetischen Deklination. Jedermann weiß, dass diese jetzt in ganz Europa westlich ist und vor zweihundert Jahren östlich war. Sie ist also von Jahr zu Jahr sich anhäufenden Veränderungen unterworfen; aber sie ist auch während eines Jahres je nach den Jahreszeiten ungleich; sie ist nicht an einem Tag wie am anderen, ja sie wechselt an einem Tag von einer Stunde zur anderen. Diese sogenannten stündlichen Änderungen (die aber an feinen Apparaten schon von einer Minute zur anderen, ja oft schon in kürzeren Zeitspannen merklich werden) verdienen nun besondere Aufmerksamkeit und eignen sich auch ganz vorzüglich zu einer ebenso angenehmen wie nützlichen Beschäftigung solcher Besitzer von Magnetometern, denen für absolute Messungen der Deklination und Intensität ein geeigneter Raum oder die sonstigen Ausrüstungen fehlen. Bei diesen stündlichen Veränderungen der Deklination hat man die regelmäßigen Bewegungen von den unregelmäßigen zu unterscheiden. Erstere richten sich nach der Tageszeit, und es steht außer Zweifel, dass der Einfluss der Sonne, wahrscheinlich insofern sie die Erde erwärmt, die Ursache davon ist. Im Allgemeinen besteht ihr Verlauf für Europa darin, dass die Nadel morgens, etwa um 7 oder 8 Uhr, am
\par\clearpage
\SourceLeaf{341}\GaussVSourceFolio{335}{R}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent meisten östlich steht oder die westliche Abweichung am kleinsten ist, dann während der Vormittagsstunden beständig zunimmt und nachmittags etwa um 1 oder 2 Uhr ihren größten Stand erreicht, von dem sie dann allmählich wieder zurückgeht und nach Einbruch der Nacht beinahe oder am anderen Morgen ganz ihren vorigen Stand wieder erreicht. Im Hochsommer beträgt diese Bewegung in unseren Gegenden etwa einen Viertelgrad oder etwas mehr; um die Zeit des kürzesten Tages kaum halb so viel. Diese regelmäßigen Bewegungen folgen mithin der Stunde jedes Ortes und treten also an dem östlicher liegenden Ort tatsächlich früher ein als an dem westlicheren. Doch mischen sich in diese so überaus oft unregelmäßige Bewegungen, dass jene vielleicht niemals ganz rein erscheinen: gar nicht selten sind solche unregelmäßigen Bewegungen, die während einer Stunde oder in noch kleineren Zeiträumen die gewöhnlichen regelmäßigen des ganzen Tages weit überflügeln. Schon vor beinahe hundert Jahren hatte \textsc{Hiorter} in Upsala die Wahrnehmung gemacht, dass gleichzeitig mit Nordlichtern beträchtliche Bewegungen der Magnetnadel einzutreten pflegen: seitdem ist diese Erfahrung vielfach bestätigt worden, und man kann nicht bezweifeln, dass, wenn auch nicht die Nordlichter die Ursachen der Bewegungen der Magnetnadel selbst sind, doch diejenigen (unbekannten) Ursachen, welche die Nordlichter hervorbringen, zugleich auch auf die Magnetnadel wirken oder den Erdmagnetismus modifizieren. \textsc{Arago}, ein fleißiger Beobachter der Magnetnadel, fand in Paris fast immer starke Bewegungen derselben an solchen Tagen, an denen in nördlichen Gegenden Nordlichter bemerkt wurden, woraus man schließen konnte, dass die dabei tätigen Kräfte ihre Wirkungen über große Entfernungen verbreiten. Helleres Licht über diese interessante Erscheinung war nur von verabredeten gleichzeitigen Beobachtungen an vielen voneinander entfernten Orten zu erwarten, und Hr. \textsc{von Humboldt} hat seinen vielen Verdiensten um die Lehre vom Erdmagnetismus auch das hinzugefügt, dass er als Erster schon vor mehreren Jahren eine solche Verabredung unter den Besitzern \textsc{Gambey}scher Nadeln eingeleitet hat, wodurch jene Wahrnehmung schon öfters auffallend bestätigt worden ist.

Die Einführung der Magnetometer bot nun Gelegenheit, diese Erscheinungen mit größter Leichtigkeit und Schärfe zu verfolgen. Schon im Laufe des Jahres 1834 sind an vielen Orten mit ähnlichen Apparaten eine Menge gleichzeitiger Beobachtungen an verabredeten Tagen angestellt worden, woraus sich ergeben hat, dass nicht bloß solche großen Bewegungen wie die vorhin erwähnten, sondern
%
\expandafter\def\csname HistoricalNoteText349\endcsname{Es wird hier stillschweigend der Fall vorausgesetzt, in dem die passive Nadel anfangs in Ruhe oder in sehr schwacher Bewegung ist; träfe aber der Anfang der Induktion die passive Nadel bereits schwingend an, so kann je nach den Stellen der Schwingungsperioden beider Nadeln zur Zeit des Anfangs auch zuerst eine stetige Abnahme des Schwingungsbogens eintreten, und erst wenn dieser dadurch gleichsam absorbiert ist, erfolgt dann die stetige Zunahme.}
\par\clearpage
\SourceLeaf{342}\GaussVSourceFolio{336}{L}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent selbst ganz kleine mit allen ihren in den kürzesten Zeitspannen wechselnden Nuancen, selbst an weit voneinander. entlegenen Orten, eine ganz bewundernswerte. Harmonie zeigen. Davon sind schon mehrere Proben in grafischen Darstellungen bekanntgemacht worden, von denen wir hier nur die am 5. und 6. November in Copenhagen und Mailand während 44 Stunden ununterbrochen verfolgten Beobachtungen und die in zwei Abendstunden des 1. April 1835 in Copenhagen, Altona, Göttingen, Leipzig und Rom angestellten erwähnen wollen. Diesem Verein für magnetische Beobachtungen an jährlich sechs im Voraus festgesetzten Terminen schließen sich schon immer mehr Teilnehmer an; binnen Jahresfrist wird er schon in den entferntesten Teilen des russischen Reichs Mitarbeiter haben. Es ist zu erwarten, dass solche vereinten Bestrebungen uns in Zukunft nähere Aufschlüsse über die rätselhaften Kräfte geben werden, deren Wirkungen sich im gleichen Augenblick über den halben Durchschnitt von Europa verbreiten.

Wir haben hier aus dem reichen Stoff, den die am Magnetometer zu beobachtenden und zu messenden rein magnetischen Erscheinungen darbieten, nur einiges herausgreifen können; jener Apparat ist aber zugleich ein ebenso nützliches Werkzeug für die elektromagnetischen Phänomene. Die glänzenden Entdeckungen \textsc{Oersted}s und \textsc{Faraday}s haben der Naturforschung eine neue Welt geöffnet, deren Zaubergärten uns mit Bewunderung erfüllen; untertan machen können wir uns diese reichen Gebiete nur unter Führung der Messkunst.

Das erste Erfordernis ist ein Mittel, die Stärke eines galvanischen Stroms durch seine elektromagnetische Wirkung mit Leichtigkeit und Schärfe zu messen. Man bedient sich dazu einer Vorrichtung, die man einen Multiplikator nennt. Dies ist ein Metalldraht, der in zahlreichen Umwindungen um einen vierseitigen Rahmen geführt und so in die galvanische Kette gebracht ist, dass er selbst einen Teil des Leitungsdrahts ausmacht. Die einzelnen Windungen dürfen einander nicht metallisch berühren, was man gewöhnlich dadurch verhütet, dass man als Multiplikatordraht solchen verwendet, der mit Seide umsponnen ist. Die einzelnen Umwindungen können hier als untereinander parallele Vierecke betrachtet werden; beim Gebrauch ist der Multiplikator so aufgestellt, dass die Ebene dieser Vierecke vertikal und je nach der Art der Anwendung entweder im magnetischen Meridian oder rechtwinklig dazu steht. Im inneren offenen Raum des Multiplikators befindet sich eine an einem Faden frei
\par\clearpage
\SourceLeaf{343}\GaussVSourceFolio{337}{R}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent schwebende Magnetnadel, deren Stellung oder Bewegung bloß vom Erdmagnetismus geregelt wird, solange den Multiplikatordraht noch kein galvanischer Strom durchläuft. Sobald aber die Kette geschlossen ist, übt der den Multiplikatordraht durchlaufende Strom auf die Nadel eine Kraft aus, deren Richtung immer rechtwinklig zur Fläche des Multiplikators ist; der Sinn dieser Richtung ist aber in Bezug auf die beiden Pole der Nadel entgegengesetzt. Im ersten der beiden vorhin unterschiedenen Fälle zeigt sich daher die Wirkung der Kraft in einer Ablenkung der Nadel vom magnetischen Meridian, deren Größe als Maß der Stärke des Stroms betrachtet werden kann, zumindest davon abhängt. Man hat bisher immer nur äußerst leichte Nadeln verwendet, wobei man zwar große Ablenkungen erhielt, die sich jedoch auf dem angebrachten eingeteilten Kreis nur grob messen ließen. Eine etwas größere Genauigkeit kann man durch die zweite, von \textsc{Fechner} angewandte Einrichtung erhalten, bei der die Richtung der vom galvanischen Strom ausgeübten Kraft im magnetischen Meridian selbst liegt und folglich ihre Wirkung (je nach der Richtung des Stromes im Draht) den Erdmagnetismus entweder verstärkt oder verringert, wodurch also die Schwingungsdauer der Nadel entweder kürzer oder länger wird, als sie unter dem reinen Einfluss des Erdmagnetismus war. Dieses Verfahren hat indessen, abgesehen davon, dass die Schärfe noch immer bei Weitem nicht so groß ist, wie man es wünschen muss, das Unangenehme, dass es sehr mühsam wird, da man zur Bestimmung der Schwingungsdauer eine beträchtliche Anzahl von Schwingungen zu beobachten hat, und dass es, sofern die Stromstärke während der Dauer eines Versuches veränderlich ist, nur eine Art Mittelwert angibt; zur Messung der Stärke solcher Ströme, die wie die durch die sogenannte Induktion hervorgebrachten (von denen später noch die Rede sein wird) nur wenige Augenblicke dauern, ist diese Methode gar nicht anzuwenden.

Man kann nun aber das Magnetometer leicht zu einem ebenso bequemen wie scharfen Galvanometer einrichten, wenn man es mit einem Multiplikator verbindet, dessen Ebene, wie bei der ersten vorhin erwähnten Einrichtung, im magnetischen Meridian liegt. Da im Magnetometer immer große Stäbe verwendet werden, sind sowohl die innere Weite des Multiplikators als auch seine Drahtlänge viel größer als bei den sonst gebräuchlichen Multiplikatoren. Der erstere Umstand trägt dazu bei, die Einwirkung des galvanischen Stroms auf die Nadel, der andere hingegen, die Intensität des galvanischen Stroms selbst schwächer zu
\par\GaussVSourceGathering{43}
\par\clearpage
\SourceLeaf{344}\GaussVSourceFolio{338}{L}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent machen; aus beiden Ursachen finden daher im Allgemeinen keine so großen Ablenkungen der Magnetnadel statt wie bei den anderen Galvanometern. Dagegen kann man hier aber die Größe der mäßigen Ablenkung mit äußerster Schärfe messen. Das Magnetometer der Göttinger Sternwarte hat einen Multiplikator von 270, das des magnetischen Observatoriums einen von 200 Umwindungen; die Drahtlänge des ersteren beträgt 2700, die des anderen 1100 Fuß; beide hängen durch eine 450 Fuß lange Drahtverbindung untereinander und durch eine 6000 Fuß lange noch mit einem Paar ähnlicher, wenn auch etwas kleinerer Apparate in dem eine Viertelstunde davon entfernten physikalischen Kabinett zusammen, sodass ein galvanischer Strom, der durch diese ganze, bisher in ihrer Art einzige Kette getrieben wird, eine Drahtlänge von fast einer halben Meile zu durchlaufen hat. Und doch bewegt ein solcher Strom, nur von einem kleinen Plattenpaar mit bloßem Brunnenwasser erregt, in allen vier Apparaten die Magnetnadeln zu Ausschlägen von vielen hundert Skalenteilen; der Strom durchläuft diese Strecke in einer ganz unmessbar kleinen Zeit, sodass durch Beobachtung des Anfangs der Bewegung der Magnetnadeln die Uhren an den vier Orten schärfer als durch irgendein anderes Mittel miteinander verglichen werden können. Durch eine Vorrichtung. die man einen Kommutator oder Gyrotrop nennt, kann man die Richtung des Stroms augenblicklich in die entgegengesetzte umkehren oder auch den Strom selbst unterbrechen, was dann einen entsprechenden Einfluss auf die Bewegung der Nadeln hat. Man ist durch diese Vorrichtungen so sehr Herr über die Bewegungen, dass man sich ihrer für telegrafische Zeichen bedienen kann, die ganz unabhängig von Tageszeit und Witterung im verschlossenen Zimmer gegeben und ebenso empfangen werden. Wiederholte Versuche, ganze Wörter und kleine Phrasen auf diese Weise zu signalisieren, hatten den vollkommensten Erfolg. Was hier nur ein interessanter physikalischer Versuch ist, ließe sich, wie man mit Zuversicht voraussagen kann, bei einer Ausführung in noch viel größerem Maßstab und unter Anwendung starker galvanischer Säulen oder sonstiger elektrometrischer Kräfte, starker Multiplikatoren und starker Leitungsdrähte für telegrafische Verbindungen auf zehn, zwanzig und mehr Meilen auf einen Schlag benutzen. Es besteht Hoffnung, dass schon in Kürze ein ähnlicher Versuch auf mehrere Meilen Entfernung von einem eifrigen und kenntnisreichen Freund der Naturwissenschaften ausgeführt werden wird. Könnte man, unbeschadet anderer zu nehmender Rücksichten, die einzelnen Schienen der Eisenbahnen sicher
\par\clearpage
\SourceLeaf{345}\GaussVSourceFolio{339}{R}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent und leicht metallisch verbinden, so könnten diese mit Vorteil anstelle der Leitungsdrähte dienen. Überhaupt scheint einer Ausdehnung der elektromagnetischen Telegrafie, selbst auf ungeheure Entfernungen, nichts im Wege zu stehen als das Anwachsen der Kosten, da größere Strecken, die vom galvanischen Strom ohne Zwischenstation zu durchlaufen sind, zugleich dickere Leitungsdrähte erfordern.

Wir haben oben \textsc{Faraday} neben \textsc{Oersted} genannt; die Entdeckungen beider haben in der Naturwissenschaft Epoche gemacht; sie sind auf das Engste miteinander verbunden, ja die eine ist, wie an einem anderen Ort näher nachgewiesen werden soll, als das vollkommene Gegenstück der anderen zu betrachten. \textsc{Oersted} entdeckte die Einwirkung eines schon bestehenden galvanischen Stromes auf die magnetischen Stoffe; \textsc{Faraday} fand, dass, wenn sich die magnetischen Stoffe neben einem Körper bewegen, der einen galvanischen Strom leiten kann, in diesem ein solcher Strom hervorgebracht wird, der aber nur so lange dauert wie eben jene Bewegung der magnetischen Stoffe. Ohne hier auf die genaueren Bedingungen einzugehen, wollen wir nur bemerken, dass gleiche Bewegungen der beiden entgegengesetzten magnetischen Flüssigkeiten entgegengesetzte galvanische Ströme erzeugen, ihre Wirkungen sich also selbst neutralisieren, wenn jene gleichzeitig sind. Daher bringt die Bewegung eines Trägers der magnetischen Flüssigkeiten, in dem sie noch nicht geschieden sind, des Eisens oder des nicht magnetisierten Stahls, keinen galvanischen Strom im benachbarten Metall hervor, wohl aber der Akt der Scheidung selbst, wenn z.~B. weiches Eisen durch plötzliches Anlegen an die Pole eines Hufeisenmagneten oder durch irgendein anderes Mittel plötzlich magnetisch gemacht wird; und ebenso muss wiederum das plötzliche Abreißen, nach dem sich die im Eisen getrennt gewesenen magnetischen Flüssigkeiten wieder vereinigen, einen galvanischen Strom von der der vorigen entgegengesetzten Richtung hervorbringen. Die auf diese Weise erzeugten galvanischen Ströme sind (wie der Akt der Scheidung oder Wiedervereinigung der magnetischen Flüssigkeiten selbst) von äußerst kurzer Dauer, aber, wenn man die übrigen Umstände zweckmäßig anordnet, von großer Intensität, sodass man damit Funken und andere mit starken galvanischen Strömen verbundene Erscheinungen hervorgebracht hat, die das Erstaunen der Liebhaber der Physik erregen. Eine andere Art, den magnetischen Flüssigkeiten ungleiche Bewegungen zu erteilen (was immer die Bedingung dieser Art der Stromerregung bleibt),
\par\GaussVSourceGathering{43\textsuperscript{*}}
\par\clearpage
\SourceLeaf{346}\GaussVSourceFolio{340}{L}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent besteht aber darin, dass man solche Träger derselben, in welchem sie schon geschieden sind (einen Magnetstab oder eine Verbindung mehrerer), entweder selbst auf zweckmäßige Weise relativ zu einem nahen Leiter bewegt oder auch, was in der Wirkung ganz dasselbe ist, jene Träger ruhen lässt und den Leiter bewegt, der den Strom empfangen soll.

Im Wesentlichen sind diese beiden Arten der Stromerregung (Induktion) gar nicht verschieden; die zweite ist aber allein brauchbar für solche Versuche, bei denen es um genaue Kenntnis der Größenverhältnisse geht. Man kann sich dazu eines sehr einfachen Mittels bedienen.

Ebenso wie man zur Verstärkung des von \textsc{Oersted} entdeckten Einflusses des galvanischen Stroms auf die Magnetnadel einen zu zahlreichen Windungen geformten Leitungsdraht (Multiplikator) verwendet, verstärkt man den Strom, den die relative Ortsveränderung des den Strom empfangenden Drahts gegenüber dem Magneten erzeugt, dadurch, dass viele Teile des Drahts auf gleiche Weise beeinflusst werden. Eine dazu dienende Vorrichtung kann man einen Induktions-Multiplikator oder schlechthin einen Induktor nennen. Ein solcher beim Apparat der Göttinger Sternwarte gebrauchter Induktor besteht aus einer zylindrischen Rolle mit beinahe vier Zoll lichter Weite, um deren äußere Fläche ein mit Seide umsponnener Kupferdraht 3537-mal (in einer Länge von etwa 3600 Fuß) gewunden ist, dessen Enden mit der Kette in Verbindung gebracht sind. Zwei starke Magnetstäbe, jeder von 25 Pfund, sind zu einem einzigen kräftigen Magneten verbunden. Das bloße Aufschieben der Rolle auf diesen Magneten bis zu dessen Mitte bewirkt in dem Draht und der ganzen damit verbundenen Kette, mithin auch in den verschiedenen Multiplikatoren, die Teile davon ausmachen, einen kräftigen galvanischen Strom, der also entsprechende Bewegungen in denjenigen Magnetnadeln hervorbringt, die sich in den betreffenden Multiplikatoren befinden, und dessen Stärke durch die Magnetometer scharf gemessen wird. Der Strom dauert immer nur so lange wie die Bewegung der Induktionsrolle. Das Wiederabziehen und ebenso das verkehrte Wiederaufschieben bewirkt einen dem vorigen entgegengesetzten Strom; mithilfe der in der Kette befindlichen Kommutatoren hat man es in der Hand, dem Strom in den Multiplikatoren jedes Mal eine beliebige Richtung zu geben. Es ist hierbei ein höchst wichtiger Umstand, dass, obgleich die Stärke des Stroms von der Geschwindigkeit der Bewegung der Rolle abhängt, dennoch (weil die \textit{Dauer} umso kürzer ist, je schneller man mit
\par\clearpage
\SourceLeaf{347}\GaussVSourceFolio{341}{R}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent der Operation zu Ende kommt) die Gesamtwirkung auf die Bewegung der Magnetnadeln in den Multiplikatoren von der Schnelligkeit der Bewegung fast ganz unabhängig bleibt, sofern diese in einer oder ein paar Sekunden vollendet wird. Beim Gebrauch lässt man gewöhnlich auf ein Abziehen der Induktionsrolle unmittelbar ein verkehrtes Wiederaufschieben folgen, was zusammen ein Wechsel heißen kann. Die Wirkung eines solchen Wechsels ist, auch wenn der Strom durch die ganze, jetzt fast 15000 Fuß lange Kette getrieben wird, so stark, dass die betreffenden Magnetnadeln dadurch Bewegungen erhalten, die viele hundert Skalenteile betragen. Man kann aber in kurzer Zeit sehr viele solche Wechsel eintreten lassen, die sich durch ein entsprechendes Spiel des Kommutators alle gegenseitig verstärken und die Magnetnadeln der Magnetometer in so große Bewegungen versetzen, wie man will. Die Erfahrung zeigt bei solchen Versuchen eine Übereinstimmung in den quantitativen Verhältnissen, die nichts zu wünschen übrig lässt und die Erforschung der Gesetze dieser so höchst interessanten Naturphänomene ebenso sehr gefestigt wie erleichtert hat.

Diese Gesetze, deren Entwicklung hier nicht am Platz ist, bestätigen sich überall so vollkommen, dass man den Ausgang von Versuchen, sobald man die Umstände, von denen sie abhängen, nach ihren Größenverhältnissen kennt, ebenso sicher im Voraus bestimmen kann wie die Erscheinungen am Sternenhimmel. Einen solchen Versuch, der zu den auffallendsten auf dem Gebiet des Elektromagnetismus gehört, wollen wir hier noch anführen.

Ebenso gut, wie durch die relative Bewegung der Induktionsrolle gegenüber dem Hilfsmagneten. im Draht der ersteren, wenn er eine irgendwo geschlossene Kette bildet, ein galvanischer Strom hervorgerufen wird, ist auch, wenn man jenen Induktor ganz beiseitelässt, die Schwingungsbewegung einer Magnetnadel in ihrem Multiplikator, sobald dieser eine geschlossene Kette darstellt oder einen Teil davon ausmacht, von einem galvanischen Strom in dieser begleitet, nur ist dieser den Umständen nach viel schwächer als jener. Betrachten wir z. B. den fünfundzwanzigpfündigen Magnetstab des Magnetometers der Göttinger Sternwarte als schwingend, so ist der durch \textit{seine} Induktionswirkung erzeugte Strom schwächer als der am Induktor hervorgebrachte, erstens weil in jenem Fall nur ein einziger Magnetstab wirksam ist, im anderen zwei von derselben Größe; zweitens weil der Multiplikatordraht, der jenen Strom empfängt, nur 270 Windungen bildet, der Induktordraht aber 3537; drittens weil die Windungen des letzteren viel
\par\clearpage
\SourceLeaf{348}\GaussVSourceFolio{342}{L}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent enger sind als die des ersteren; viertens wegen der äußerst langsamen Schwingungsbewegung der Magnetometernadel, da teils der schmale, den Stab einschließende Kasten nur Schwingungen von mäßiger Größe gestattet, teils jede Schwingung eine so lange Zeit erfordert. Wie schwach aber auch der erstere Strom im Vergleich mit dem anderen ist, so tritt doch seine Existenz sehr bestimmt hervor. Er muss nämlich, gleich jedem anderen, wie auch immer erzeugten Strom, der den Multiplikator durchläuft, auf die im Multiplikator befindliche Nadel wirken, und diese Rückwirkung zeigt sich, ganz der Theorie gemäß, darin, dass der Schwingungsbogen viel rascher abnimmt, als es bloß durch den Widerstand der Luft oder wenn gar kein Strom vorhanden ist, geschehen würde, gleichsam, als schwänge die Nadel in einer vielfach dichteren Flüssigkeit, als die Luft ist. Dies bestätigt die Erfahrung vollkommen. Ja, diese allmähliche Lähmung der Bewegung (wenn wir uns des Ausdrucks bedienen dürfen) ist am stärksten, wenn die Kette gleich hinter dem Multiplikator geschlossen ist, weniger stark, wenn noch eine größere Drahtlänge mit in die Kette gebracht ist, am geringsten, wenn die ganze 15000 Fuß betragende Drahtlänge eine einzige Kette bildet, aber auch dann noch immer sehr beträchtlich; sobald aber die Kette irgendwo geöffnet ist, fällt \textit{dieser} Einfluss ganz weg, und die Abnahme der Größe des Schwingungsbogens reduziert sich sogleich auf den geringen Betrag, der hauptsächlich dem Widerstand der Luft zuzuschreiben ist und auch dann noch bleibt, wenn man den Multiplikator ganz weggenommen hat. Übrigens ist diese Rückwirkung des galvanischen Stroms auf die Nadel, durch deren Schwingung er selbst erzeugt wird, auch schon bei kleineren Nadeln sehr bestimmt zu bemerken, wenn nur der sie eng umgebende Multiplikator viele Windungen hat oder auch, wenn bei weniger Windungen nur der Draht eine beträchtliche Stärke hat, vorausgesetzt, dass in letzterem Fall die Kette gleich hinter dem Multiplikator abgesperrt ist; ja, eigentlich beruhen die ähnlichen Erscheinungen, die \textsc{Arago} schon vor der Entdeckung der Induktion an Magnetnadeln bemerkt hat, die über Metallplatten schwingen, auf demselben Grund.

Doch noch viel deutlicher tritt das Vorhandensein eines auf diese Weise erzeugten galvanischen Stroms hervor, wenn sich, wie bei den Göttinger Einrichtungen, noch andere Magnetometer in der verlängerten Kette befinden. Wenn man den großen Magnetstab des Magnetometers der Sternwarte in einigermaßen beträchtliche Schwingungen versetzt, so nehmen diese, falls die Kette noch nicht geschlossen
\par\clearpage
\SourceLeaf{349}\GaussVSourceFolio{343}{R}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent ist, nur sehr langsam an Größe ab, und die Nadeln der Magnetometer im physikalischen Kabinett und im magnetischen Observatorium bleiben in Ruhe oder in derjenigen regelmäßigen Schwingungsbewegung, die sie gerade haben; doch von dem Augenblick an, in dem die Kette geschlossen wird, beginnen nicht nur die Schwingungsbögen des großen Stabs sofort viel schneller abzunehmen, sondern wie durch eine magische Sympathie geraten auch die anderen Nadeln in Bewegung, falls sie vorher ganz in Ruhe waren, oder, wenn sie sich schon selbst in Bewegung befanden, erhalten ihre Schwingungen einen anderen Charakter, sodass sich gleichsam zweierlei Schwingungen vermischen: die ihnen natürlichen, mit der ihnen zukommenden Schwingungsperiode, und die induzierten, ihnen gleichsam aufgezwungenen, die eine ganz andere Periode haben. Die Periode dieser induzierten Schwingungen ist ihrer Dauer nach der Schwingungsperiode des großen induzierenden Stabs genau gleich (42 Sekunden), doch fallen ihr Anfang und ihr Ende zeitlich nie mit Anfang und Ende einer Schwingung oder Rückschwingung des großen Stabes zusammen, sondern vielmehr mit der Mitte einer solchen. Was schließlich die Größe der vermischten Schwingungen betrifft, so ist die der natürlichen Schwingungen vom Bewegungszustand der Nadel zu Beginn der Induktion abhängig, die Größe der induzierten Schwingungen hingegen ist von diesem Anfangszustand ganz unabhängig und allein durch die Größe der Schwingungen des induzierenden Stabs bestimmt.

Ein fast noch merkwürdigeres Ergebnis tritt aber ein, wenn in einem der anderen Apparate eine Nadel aufgehängt ist, deren natürliche Schwingungsdauer ebenfalls 42 Sekunden beträgt oder, allgemein ausgedrückt, der Schwingungsdauer der induzierenden Nadel genau gleich ist. In diesem Fall behalten die sympathetisch induzierten Schwingungsbewegungen dieselbe Periode, aber sie werden immer größer\HistoricalNote{349}. Schon sehr oft und mit stets gleichem Ergebnis ist dieser interessante Versuch angestellt und das wunderbar erscheinende Schauspiel beobachtet worden, dass ein Magnetstab, lediglich durch einen anderen, in so großer Entfernung schwingenden angeregt, aus seiner Ruhe gerissen und zu immer schnel-\par\clearpage
\SourceLeaf{350}\GaussVSourceFolio{344}{L}{ERDMAGNETISMUS UND MAGNETOMETER.}
\noindent lerer Bewegung angespornt wird. Schon nach wenigen Minuten wurde die Bewegung bei diesen Versuchen so groß, dass die Skala des Magnetometers nicht mehr ausreichte, um sie unmittelbar zu messen; mittelbar aber konnte man sich doch leicht länger als eine Stunde von der beständig fortdauernden Beschleunigung überzeugen, und in der Tat muss die Zunahme der Bewegung so lange fortdauern. bis die anderen Ursachen, die auf eine Schwächung der Bewegung hinwirken, der vergrößernden Ursache das Gleichgewicht halten, von welchem Zeitpunkt an die Bögen dann allmählich wieder kleiner werden.

Wir finden hier im Kleinen eine Art Spiegelung der gegenseitigen Einwirkung der Himmelskörper; der erste Versuch erinnert uns an die periodischen, der andere an die Säkularstörungen, die ein Planet auf einen anderen ausübt. Aber wie diese Störungen in all ihren Verwicklungen als notwendige Folgen aus dem allgemeinen Gravitationsgesetz hervorgehen, so folgen auch die hier geschilderten Erscheinungen von selbst aus einem allgemeinen, sehr einfachen elektromagnetischen Grundgesetz; auch waren sie mit allen begleitenden, hier nur in allgemeinen Umrissen angedeuteten Umständen durch die Theorie im Voraus aus diesem Grundgesetz abgeleitet worden, ehe die Versuche selbst angestellt wurden.

\par\vspace{4.5\baselineskip}\centerline{\rule{.255\linewidth}{.35pt}}\par
\clearpage
\clearpage
\endgroup
\clearpage
\fancyhead[L]{\small EINLEITUNG}
\SourceLeaf{351}
\pdfbookmark[0]{Einleitung zu den Beobachtungen des Magnetischen Vereins von 1836}{de-einleitung-magnetic-association-1836}\hypertarget{de-einleitung-magnetic-association-1836}{}\zlabel{de-einleitung-magnetic-association-1836}
\begin{center}
{\Large EINLEITUNG}\par\medskip
{\small [FÜR DIE ZEITSCHRIFT: RESULTATE AUS DEN BEOBACHTUNGEN DES MAGNETISCHEN VEREINS IM JAHRE 1836. HERAUSGEGEBEN VON C. F. GAUSS UND W. WEBER.]}
\end{center}
\medskip
Die erdmagnetische Kraft äußert sich auf vielfältige Weise. Diese Erscheinungen lassen sich nur durch zahlreiche genaue Beobachtungen ergründen, die an den verschiedensten Punkten der Erdoberfläche fortlaufend angestellt werden. Am meisten bedürfen die \textit{unregelmäßigen Änderungen}, denen diese Kraft, wie wir feststellen, unterliegt, einer streng koordinierten Zusammenarbeit der Beobachter. Es ist hinlänglich bekannt, dass sich die Bestimmungsgrößen der erdmagnetischen Kraft, die Deklination, die Inklination und zweifellos auch die Intensität, fortwährend ändern. Für die Intensität fehlen allerdings noch ausreichende Erfahrungen, da sie erst seit einigen Jahrzehnten untersucht wird. Es gibt säkulare Änderungen, die erst nach längerer Zeit auffallen, im Laufe der Zeit aber sehr beträchtlich werden, und periodische Änderungen, die mit der Jahres- und Tageszeit wechseln. Soweit diese Änderungen regelmäßig verlaufen, ist eine streng koordinierte Zusammenarbeit der Beobachter an verschiedenen Orten zwar höchst wünschenswert, um schneller zu weiteren Erkenntnissen zu gelangen, aber nicht unbedingt nötig. Jeder Beobachter kann auch unabhängig von den anderen nützliche Beiträge leisten.

Anders verhält es sich mit den unregelmäßigen Änderungen, denen man erst in den letzten Jahren größere Aufmerksamkeit zu schenken begonnen hat. Schon vor bei\SourceLeaf{352}nahe hundert Jahren bemerkten \textsc{Hiorter} und \textsc{Celsius}, dass die Magnetnadel bei sichtbarem Nordlicht unregelmäßige und oft sehr große Bewegungen zeigt. Zahlreiche spätere Beobachtungen bestätigten dies. Daraus ließ sich schließen, dass dieselben Kräfte, die ein Nordlicht hervorrufen, zugleich auf die Magnetnadel wirken und dass sich diese Wirkungen über sehr große Entfernungen erstrecken müssen, da Nordlichter gewöhnlich in einem weiten Umkreis sichtbar sind. Eine noch bessere Vorstellung davon, wie weit jene rätselhaften Kräfte wirken, gibt uns die Beobachtung von Herrn \textsc{Arago}. Oft wurden an denselben Tagen, an denen er in Paris starke Störungen der regelmäßigen Bewegung der Magnetnadel beobachtet hatte, an entfernten Orten Nordlichter gesehen, die über dem Horizont von Paris nicht sichtbar waren.

Die Unregelmäßigkeiten in den Erscheinungen des Erdmagnetismus gewannen dadurch ein besonderes Interesse. Gerade auch Herr \textsc{von Humboldt} hatte bei seinen zahlreichen Beobachtungen der täglichen und stündlichen Bewegungen der Magnetnadel bemerkt, wie häufig sie vorkommen. Zwar berechtigten jene Beobachtungen keineswegs dazu, alle unregelmäßigen Bewegungen als gleichzeitig mit Nordlichtern anzusehen. Sie schlossen auch die Möglichkeit nicht aus, dass viele, vielleicht die meisten, allein örtliche Ursachen hatten. Doch ließ sich kaum verkennen, dass dabei nicht selten starke, über weite Entfernungen wirkende Naturkräfte im Spiel sind. Wie diese Kräfte wirken und wie weit sie sich ausbreiten, ist eine lohnende Frage für die Naturforschung, auch wenn ihre Quelle vorerst unbekannt bleibt.

Beiläufig und auf gut Glück gemachte Beobachtungen können uns diesem Ziel nicht näherbringen. Um es zu erreichen, müssen viele solcher Erscheinungen gleichzeitig an vielen Orten im Einzelnen verfolgt und nach Zeit und Größe genau gemessen werden. Dafür sind zuvor genaue Absprachen zwischen Beobachtern nötig, denen geeignete Hilfsmittel zur Verfügung stehen.

Der berühmte Naturforscher, dem unsere Kenntnis des Erdmagnetismus so viel verdankt, hat auch hier zuerst den Weg gebahnt. Gegen Ende des Jahres 1828 errichtete Herr \textsc{von Humboldt} in Berlin eigens für die magnetischen Beobachtungen ein kleines eisenfreies Haus. Er stellte darin einen von \textsc{Gambey} gefertigten Variationskompass auf und vereinbarte mit anderen Be\SourceLeaf{353}sitzern ähnlicher Instrumente an mehreren zum Teil sehr weit entfernten Orten, die magnetische Variation regelmäßig an verabredeten Tagen zu beobachten. Es wurden acht Termine im Jahr, jeder von 44 Stunden. festgesetzt, an denen die magnetische Deklination stündlich aufgezeichnet werden sollte. An einigen Orten beobachtete man in noch kürzeren Abständen, jede halbe Stunde oder alle zwanzig Minuten. Die näheren Bestimmungen findet man im 19. Band von \textsc{Poggendorff}s \textit{Annalen der Physik} auf S.~361. Dort finden sich auch die Beobachtungen, die dieser Vereinbarung gemäß an den Terminen in den Jahren 1829 und 1830 in Berlin, Freiberg, Petersburg, Kasan und Nicolajef angestellt wurden, sowie grafische Darstellungen von dreien davon.

Das hiesige magnetische Observatorium wurde 1833 erbaut. Sein magnetischer Apparat ist ganz anders eingerichtet als die früher benutzten Apparate. Hier wurden die Terminbeobachtungen am 20. und 21. März 1834 zum ersten Mal vollständig angestellt. Entsprechende Beobachtungen wurden nur aus Berlin bekannt. In Göttingen wurde jedoch alle zehn Minuten beobachtet, in Berlin nur stündlich. Gleichwohl zeigten die Berliner Aufzeichnungen mehrere recht beträchtliche Bewegungen, die sich in den Göttinger Beobachtungen wiederfanden. Letztere ließen in den Zwischenzeiten sehr viele andere Bewegungen erkennen, die in Berlin natürlich ganz entgehen mussten. Die Frage, ob ein kleinerer oder größerer Teil der in Göttingen beobachteten Schwankungen nur örtlich gewesen war, blieb daher offen.

Schon der nächste Termin am 4. und 5. Mai brachte jedoch eine Entscheidung. Die Abstände wurden noch weiter verkürzt, und zwar auf fünf Minuten, wodurch die Ergebnisse noch wesentlich deutlicher hervortraten. Entsprechende Beobachtungen mit \textsc{Gambey}schen Apparaten sind weder von diesem noch von einem der späteren Termine bekannt geworden. Herr \textsc{Sartorius} dagegen, der an den Beobachtungen des Märztermins in Göttingen aktiv teilgenommen hatte, hatte sich für eine mehrjährige Reise nach Italien einen Apparat beschafft, der ganz dem Göttinger glich, nur kleiner gebaut war. Damit hatte er den Maitermin in Waltershausen (einem Gut in Bayern, etwa 20 Meilen von Göttingen entfernt) in kurzen Zeitabständen sorgfältig und vollständig beob\SourceLeaf{354}achtet. Es zeigte sich eine wirklich überraschend große Übereinstimmung, sowohl bei den größeren als auch bei fast allen kleineren Schwankungen, die in kurzen Zeitabständen wechselten. Tatsächlich blieb nichts übrig, was man mit Recht örtlichen Ursachen hätte zuschreiben können.

Die drei folgenden Termine im Juni, August und September wurden in Göttingen auf genau dieselbe Weise abgehalten, während die Zahl der auswärtigen Teilnehmer mit ähnlichen oder gleichen Apparaten stetig wuchs. Nachdem Herr Professor \textsc{Encke} die hiesigen Einrichtungen selbst besichtigt hatte, ließ er für Berlin vorläufig einen ähnlichen Apparat in kleinerem Maßstab anfertigen. Herr \textsc{Sartorius} beobachtete mit seinem Apparat an allen Terminen, an denen es die Umstände zuließen (im Juni in Frankfurt, im September in Bramberg im Salzburgischen). In Leipzig, Copenhagen und Braunschweig beobachtete man mit Apparaten, die genau dem hiesigen entsprachen. Das Ergebnis der entsprechenden Beobachtungen ähnelte dem vom Maitermin sehr. Fast alle der zahlreichen in Göttingen beobachteten Schwankungen fanden sich in den Beobachtungen der anderen Orte wieder, wenn auch in anderen Größenverhältnissen, doch in unverkennbarer Übereinstimmung.

Um für dieses bemerkenswerte Ergebnis einen weiteren unwiderlegbaren Beleg zu erhalten, wurden während des damaligen Aufenthalts von Herrn Professor \textsc{Weber} in Leipzig einige besondere gleichzeitige Beobachtungen zwischen Göttingen und Leipzig verabredet. Dafür legte man am 1. und 2. Oktober bestimmte Stunden am Vormittag, mittags und am Abend fest. Diese Beobachtungen wurden von besonders geübten Beobachtern mit größter Sorgfalt durchgeführt. Sie sind in \textsc{Poggendorff}s \textit{Annalen der Physik}, Bd.~33, S.~426, vollständig abgedruckt und durch grafische Darstellungen veranschaulicht.

Damit war sehr deutlich geworden, dass die Erscheinungen in viel kürzeren Zeitabständen verfolgt werden mussten, als Herr \textsc{von Humboldt} sie gewählt hatte. Eine Zeit lang haben wir an den Terminen alle drei Minuten beobachtet, und einige andere Teilnehmer taten dasselbe. Da jedoch ein Teil der auswärtigen Teilnehmer bei Abständen von fünf Minuten blieb, die in den meisten gewöhnlichen Fällen auch ausreichen, haben wir später der Einheitlichkeit halber diese Abstände zur allgemeinen Regel gemacht. Da aber bei so kurzen Zeitabständen die
\SourceLeaf{355}Durchführung der Termine ungleich mühsamer wird als stündliches Aufzeichnen, besonders dort, wo nur wenige Personen sich die Arbeit teilen müssen, so musste. um den Fortbestand des Vereins zu sichern, sowohl die Zahl als auch die Dauer der Termine verringert werden. Seither ist ihre Zahl auf sechs im Jahr und die Dauer jedes Termins auf 24 Stunden festgesetzt. Jedem Haupttermin wurden zwei Nebentermine hinzugefügt. Näheres findet man weiter unten.

Nach dieser Regelung wurden und werden die Beobachtungen in Göttingen und an immer mehr anderen Orten ohne Unterbrechung fortgesetzt. Apparate, die dem Göttinger gleichen oder ähneln, gibt es in Altona, Augsburg, Berlin, Bonn, Braunschweig, Breda, Breslau, Cassel, Copenhagen, Dublin, Freiberg, Göttingen, Greenwich, Halle, Kasan, Krakau, Leipzig, Mailand, Marburg, München, Neapel, Petersburg und Upsala. Von acht dieser Orte sind uns bisher keine Beobachtungen bekannt geworden. An einigen der übrigen Orte ist die Teilnahme an den Beobachtungen aufgrund äußerer Umstände noch nicht regelmäßig und ohne Unterbrechung.

Aus der ersten Zeit dieses Zusammenschlusses wurden einige Termine in \textsc{Schumacher}s \textit{Astronomischen Nachrichten} und \textsc{Poggendorff}s \textit{Annalen der Physik} in grafischer Form veröffentlicht. Da die Teilnahme inzwischen so stark gewachsen war, schien es an der Zeit, für eine regelmäßige Veröffentlichung zu sorgen, um diese Fülle ergiebiger Tatsachen allen zugänglich zu machen, die sich für die Naturforschung interessieren. Was wir jetzt vorlegen, kann als der erste Jahrgang. seitdem der Verein einen gewissen Umfang erreicht hat, gelten. Vom Jahr 1837 an werden die Ergebnisse jedes Termins regelmäßig veröffentlicht, sobald sie in ausreichender Vollständigkeit vorliegen.

Die Beobachtungen und ihre grafischen Darstellungen sollen von Erläuterungen und Bemerkungen begleitet werden, die unmittelbar dazu gehören, und außerdem von weiteren Aufsätzen. Darin sollen Themen aus dem weiten Gebiet des Erdmagnetismus, die dafür verwendeten Instrumente, ihre Justierung und Handhabung und. die vielfältigen Anwendungen dieser Instrumente Platz finden.

\SourceLeaf{356}Zum unmittelbaren Gegenstand der Arbeit unseres Vereins, den Änderungen der magnetischen Deklination, sei noch eine Bemerkung erlaubt. Wenn, wie außer Zweifel steht, die beiden anderen Bestimmungsgrößen der erdmagnetischen Kraft, die Inklination und die Intensität, ähnlichen Änderungen unterliegen, kann man fragen, warum dem ersten Element vorzugsweise oder vorerst ausschließlich so große Sorgfalt gewidmet wird.

Die Kenntnis der Änderungen und Störungen der magnetischen Deklination ist in der Tat von sehr großem praktischem Interesse. Für den Seefahrer, den Geodäten und den Markscheider muss es von größter Bedeutung sein, zu wissen, wie häufig und wie stark eines ihrer wichtigsten Arbeitsmittel unvermeidlich gestört wird, und sei es nur, um abzuschätzen, wie weit sie ihm vertrauen dürfen. Für die beiden zuletzt genannten Anwendungen der Bussole, in der praktischen Geometrie über und unter Tage, können diese Untersuchungen in Zukunft sogar noch viel nützlicher werden. Wenn einmal feststeht, dass die mit der Zeit wechselnden unregelmäßigen Störungen nie oder nur äußerst selten rein örtlich sind, sondern immer oder fast immer über weite Gebiete ganz gleichzeitig und in fast gleicher Stärke auftreten, lassen sie sich fast vollständig unschädlich machen. Der Geodät und der Markscheider brauchen nur bei allen Arbeiten mit der Bussole genau auf die Uhrzeit zu achten und gleichzeitig an einem anderen, nicht allzu weit entfernten Ort Beobachtungen anstellen zu lassen. Durch Vergleich lassen sich diese Störungen ebenso ausschalten, wie reisende Beobachter ihre barometrischen Höhenbestimmungen durch den Vergleich mit Barometerbeobachtungen an einem festen Ort von den unregelmäßigen Schwankungen des Barometerstands unabhängig machen. Es versteht sich von selbst, dass hier keine Störungen gemeint sind, denen die Bussole in eisenhaltigen Gruben ausgesetzt ist.

Der Grund dafür, dass die Deklination den anderen Bestimmungsgrößen des Erdmagnetismus vorgezogen wird, liegt dennoch weniger in diesen praktischen Erwägungen als im gegenwärtigen Stand der Hilfsmittel. Für den Naturforscher hat das Aufsuchen von Gesetzen in den Naturerscheinungen seinen Zweck und Wert in sich selbst, und es liegt ein besonderer Zauber darin, Maß und Harmonie im anschei\SourceLeaf{357}nend völlig Regellosen zu erkennen. Beim Verfolgen des wunderbaren Spiels der ständig wechselnden Änderungen der Deklination lassen die heute verwendeten Apparate an Sicherheit, Genauigkeit und Leichtigkeit der Beobachtungen nichts zu wünschen übrig. Von den bisherigen Beobachtungsmitteln für die beiden anderen Bestimmungsgrößen lässt sich das nicht sagen. Zurzeit ist es deshalb noch zu früh, sie in groß angelegte Untersuchungen einzubeziehen. Sobald aber die Beobachtungsmittel so weit verbessert sind, dass wir die Änderungen, insbesondere die rasch wechselnden Änderungen, bei den anderen Bestimmungsgrößen des Erdmagnetismus sicher erkennen, leicht verfolgen und genau messen können, werden diese Änderungen denselben Anspruch auf die vereinten Anstrengungen der Naturforscher haben wie die Änderungen der Deklination. Man darf hoffen, dass dieser Zeitpunkt nicht mehr allzu fern ist.

%
\clearpage
\fancyhead[L]{\small EIN NEUES HILFSMITTEL.}
\SourceLeaf{358}
\pdfbookmark[0]{Göttingische gelehrte Anzeigen. 30. Oktober 1837.}{de-anzeige-1837-10-30}\hypertarget{de-anzeige-1837-10-30}{}\zlabel{de-anzeige-1837-10-30}
\begin{center}
Göttingische gelehrte Anzeigen. 30. Oktober 1837.
\end{center}

Der Vortrag, den Hofrat \textsc{Gauss} am 19. September in der Sitzung der Königlichen Sozietät hielt, behandelt
\begin{center}
\textit{ein neues Hilfsmittel für die magnetischen Beobachtungen.}
\end{center}

Die magnetische Deklination ist eine der Größen, in denen sich der Erdmagnetismus äußert. Sie hat die Beobachter am frühesten beschäftigt und wird den anderen Größen in mehrfacher Hinsicht weiterhin vorgezogen, seit sich die Aufmerksamkeit der Naturforscher auch diesen zugewandt hat. Eine der interessantesten Untersuchungen auf dem Gebiet des Erdmagnetismus betrifft die erstaunlichen unregelmäßigen Störungen dieser Kraft, die dennoch über einen ganzen Erdteil gleichzeitig und gleichmäßig wirken. Dafür hat sich in den letzten Jahren ein eigener Verein von Beobachtern zusammengeschlossen, und die beiden anderen Größen sind bisher ganz von dieser Untersuchung ausgeschlossen. Der Vorzug der Deklination erklärt sich weniger aus der vielfältigen praktischen Bedeutung ihrer Kenntnis für Seefahrer, Geodäten und Markscheider als aus dem bisherigen Stand der Beobachtungsmittel. Diese lassen für die Deklination nichts zu wünschen übrig, sind aber für die anderen Größen noch viel weniger entwickelt. Das vor einigen Jahren eingeführte Magnetometer dient zwar neben der Bestimmung der Deklination auch zur Ermitt\SourceLeaf{359}lung der horizontalen Intensität. Gerade die Aufgabe, diese auf ein absolutes Maß zurückzuführen, gab den ersten Anlass zu diesem Instrument. Es löst die Aufgabe jedoch noch nicht in \textit{jeder} Hinsicht. Seiner Natur nach kann es nur einen Mittelwert der Intensität über einen gewissen Zeitraum genau angeben. Obwohl dieser Zeitraum. in gewissem Maß nach Belieben gewählt werden kann, darf man ihn nicht zu kurz ansetzen, weil sich sonst mit ihm auch die Genauigkeit und Zuverlässigkeit des Ergebnisses ändern würden. Das Magnetometer eignet sich daher überhaupt nicht dazu, die Intensitätsänderungen in kurzen Zeitabständen zu verfolgen. Der neue Apparat, von dem der Vortrag handelt, soll diese Lücke für die Intensität schließen und die Beobachtung dieser Größe ebenso leicht und zuverlässig machen, wie es das Magnetometer für die Deklination tut.

Der begrenzte Platz in diesen Blättern erlaubt es nicht, den Apparat zu beschreiben, den Hofrat \textsc{Gauss} hat anfertigen lassen. Das ist umso weniger nötig, als der Vortrag selbst bald im Druck erscheinen wird. Das Instrument ist seit einigen Monaten in der hiesigen Sternwarte aufgehängt. Schon bei zwei magnetischen Beobachtungsterminen wurden daran die Änderungen der Intensität jeweils 24 Stunden lang beobachtet. Trägt man die gleichzeitig im magnetischen Observatorium beobachteten Änderungen der Deklination zusammen mit ihnen in eine einzige Zeichnung ein, so tritt das wunderbare Spiel der magnetischen Störungen auf eine neue, eigentümliche Weise sehr anschaulich hervor. Man kann mit Zuversicht erwarten, dass wir bald umfassendere Aufschlüsse darüber gewinnen werden, wo die Ursachen dieser rätselhaften Erscheinungen liegen, sobald an mehreren weit voneinander entfernten Orten auf ähnliche Weise gleichzeitig beobachtet wird. Die Intensität zeigt ebenso häufige und ebenso beträchtliche unregelmäßige Störungen wie die Deklination. Bei beiden treten aber auch regelmäßige Änderungen hervor, die mit der Tageszeit zusammenhängen. Bei der Intensität verlaufen sie etwas anders, soweit sich dies aus täglichen Aufzeichnungen zu bestimmten Stunden während eines Monats erkennen lässt. Die westliche Deklination nimmt nämlich in unseren Gegenden von 7 oder 8 Uhr morgens bis eine oder zwei Stunden nach Mittag zu und geht dann wieder zurück. Die Intensität nimmt dagegen in den ersten Vormittagsstunden ab, erreicht ihr Minimum aber schon eine oder zwei Stunden vor Mittag, wenn die Deklination ge\SourceLeaf{360}rade am schnellsten zunimmt. Es braucht kaum daran erinnert zu werden, dass an einzelnen Tagen die unregelmäßigen Störungen diesen regelmäßigen Verlauf oft völlig verdecken und dass genauere Bestimmungen erst aus lange fortgesetzten Beobachtungen hervorgehen können.

Die Bauart erlaubt es, den Apparat außer für seinen Hauptzweck noch für viele ganz verschiedene Zwecke zu verwenden. Er löst ein Problem, mit dem man sich früher wiederholt, aber ohne Erfolg beschäftigt hat, nämlich die stündlichen und die unregelmäßigen Änderungen der Deklination vergrößert darzustellen. In der gegenwärtigen Anordnung des Apparats beträgt die Vergrößerung das Zehnfache. Eine Änderung der Deklination, die sich am Magnetometer des magnetischen Observatoriums in 50 Skalenteilen zeigt, erscheint hier mit 500 Skalenteilen. Beim letzten magnetischen Beobachtungstermin (30. September) hat sich dies durch 8 Stunden gleichzeitiger Beobachtung an beiden Apparaten aufs Befriedigendste bestätigt.

Bekanntlich ergibt das Magnetometer zusammen mit einem Multiplikator ein sehr empfindliches Galvanometer. Das gilt auch für den neuen Apparat, dessen Empfindlichkeit hierbei aber die des Magnetometers genau in demselben Verhältnis übertrifft, das wir für Deklinationsänderungen angegeben haben. Der neue Apparat dient also zur genauen Messung selbst der schwächsten galvanischen Ströme. Es erregt gewöhnlich Bewunderung, dass diese den 25-pfündigen Magnetstab in dem Apparat in so beträchtliche Bewegungen versetzen. Bei thermogalvanisch erzeugten Strömen widerlegt dies aufs Deutlichste die irrige Meinung vieler Physiker, dass solche Ströme eine Kette von beträchtlicher Länge nicht durchlaufen könnten. Eine noch so lange Kette hebt solche Ströme nicht auf. Sie schwächt sie nur, und zwar genau im selben Verhältnis wie bei anderen Arten der Erregung. Bei einem thermogalvanischen Apparat besonderer Bauart erzeugt schon die Berührung der Verbindungsstellen mit dem Finger einen galvanischen Strom. Selbst wenn dieser eine fast zwei Meilen lange Kette aus größtenteils sehr dünnem Draht durchlaufen muss, bleibt er an sehr beträchtlichen Ausschlägen des Magnetstabs erkennbar.

Lässt man gewöhnliche Reibungselektrizität durch den Multiplikator gehen, so gehören ihre elektromagnetischen Wirkungen zu den schwächsten. Sie sind schwer zu erkennen und noch schwerer zu messen. Bekanntlich wurde das
\SourceLeaf{361}Vorhandensein solcher Wirkungen zuerst von \textsc{Colladon} entdeckt und später. von \textsc{Faraday} bestätigt. Statt wie diese Physiker eine starke elektrische Batterie durch den Leitungsdraht zu entladen, beobachtete Hofrat \textsc{Gauss} die Wirkung der Reibungselektrizität, während eine im physikalischen Kabinett aufgestellte Elektrisiermaschine fortwährend gedreht wurde. Ihr Konduktor und ihr Reibzeug waren mit den Enden der großen, zur Sternwarte führenden Kette verbunden. In dieser Kette lag der Multiplikator, der den Magnetstab des neuen Apparats umgibt. Der Stab wurde dadurch bei einem Ausschlag von 144 Skalenteilen oder 51 Bogenminuten gehalten, positiv oder negativ, je nachdem, in welcher Richtung die Elektrizität den Multiplikator durchlief. Die Drahtlänge der Kette betrug dabei etwa 13000 Fuß. Besonders bemerkenswert ist, dass eine Verlängerung der Kette bis auf fast eine ganze Meile durch Einfügen weiteren Drahts die elektromagnetische Wirkung überhaupt nicht verringerte. In dieser Hinsicht verhält sich die strömende Maschinenelektrizität anders als die galvanischen Ströme, die hydrogalvanisch, thermogalvanisch oder durch Induktion erzeugt werden. Deren durch die magnetische Wirkung gemessene Intensität wird umso schwächer, je länger die schließende Kette ist. Diese Erscheinung beweist keineswegs einen wesentlichen inneren Unterschied zwischen diesen Strömen. Sie bestätigt vielmehr ihre Gleichartigkeit und die Theorie, nach der ungleiche Intensität zweier Ströme nichts anderes bedeutet als eine ungleiche Menge an Elektrizität, die in gegebener Zeit durch jeden Querschnitt der Leitung strömt. Gegebene elektromotorische Kräfte der zuletzt genannten Arten setzen lediglich umso weniger Elektrizität in Bewegung, je größer der Widerstand ist, den die längere Kette entgegensetzt. Bei dem oben angeführten Versuch musste aber \textit{alle} Elektrizität, die von der Maschine in Form von Funken auf den Konduktor übersprang, die ganze Kette durchlaufen, um sich mit der entgegengesetzten Elektrizität des Reibzeugs auszugleichen. Das galt bei kurzer wie bei langer Kette, sofern sie nur hinreichend isoliert war. Die Menge der Elektrizität, die in bestimmter Zeit jeden Querschnitt des Leitungsdrahts durchströmte, hing also überhaupt nicht von der Länge der Kette ab, sondern nur vom Betrieb der Maschine.

Bei den meisten der hier erwähnten Versuche musste der galvanische oder elektrische Strom die große Kette durchlaufen, die im Jahr 1833 zwischen der Sternwarte und dem physikalischen Ka%
\SourceLeaf{362}binett gezogen wurde. Allein ihr in der Luft verlaufender Draht hat eine Länge von fast 7000 Fuß. Der Hauptzweck dieser Anlage besteht zwar darin, die Gesetze der galvanischen Ströme in großem Maßstab physikalisch zu untersuchen. Doch wurde die Gelegenheit von Anfang an auch vielfach zu Versuchen mit elektromagnetischer Telegrafie genutzt, die selbst mit ganzen Wörtern und kurzen Wendungen aufs Befriedigendste gelangen. Das wurde in diesen Blättern schon bei der ersten Nachricht von der Einrichtung des hiesigen magnetischen Observatoriums erwähnt (Gött. gel. Anz. 1834, 9. August). Das zunächst angewandte Verfahren wurde 1835 durch ein anderes ersetzt, auf das Hofrat \textsc{Gauss} durch die Betrachtung der Induktionsgesetze gekommen war und das dem zuerst verwendeten bei Weitem vorzuziehen ist. Gerade bei dieser Art der Telegrafie hat der neue Apparat einen bedeutenden Vorzug vor dem gewöhnlichen Magnetometer. Das veranlasste Hofrat \textsc{Gauss}, dieses bis dahin öffentlich noch nicht erwähnte Verfahren im Vortrag in seinen Hauptzügen zu beschreiben und seine Leistungsfähigkeit anzugeben. Das müssen wir hier aus Platzgründen übergehen. Aus demselben Grund erwähnen wir auch nur kurz eine andere neue Vorrichtung, die jede unzeitige, bei einer bestimmten Arbeit störende Schwingung einer Magnetnadel in kurzer Zeit von selbst zur Ruhe bringen soll. Sie heißt deshalb Dämpfer. Diese Vorrichtung lässt sich beim neuen Apparat ebenso gut einsetzen wie beim Magnetometer und ist sowohl bei der erwähnten Art der Telegrafie als auch bei vielen anderen magnetischen Messarbeiten von wesentlichem Nutzen.

%
\expandafter\def\csname HistoricalNoteText363\endcsname{Dieser Aufsatz enthält den wesentlichen Inhalt des Vortrags, den ich am 19. September 1837 in der öffentlichen Sitzung der Königlichen Sozietät der Wissenschaften gehalten habe.}
\clearpage
\fancyhead[L]{\small ÜBER EIN NEUES INSTRUMENT.}
\SourceLeaf{363}
\pdfbookmark[0]{Über ein neues Instrument. 1837}{de-instrument-1837}\hypertarget{de-instrument-1837}{}\zlabel{de-instrument-1837}
\begin{center}
{\large ÜBER EIN NEUES INSTRUMENT, DAS IN ERSTER LINIE ZUR UNMITTELBAREN BEOBACHTUNG DER ÄNDERUNGEN IN DER INTENSITÄT DES HORIZONTALEN ANTEILS DES ERDMAGNETISMUS BESTIMMT IST\HistoricalNote{363}.}
\par\medskip
Resultate aus den Beobachtungen des magnetischen Vereins. 1837. I.
\end{center}

Zur vollständigen Bestimmung des Erdmagnetismus an einem gegebenen Ort braucht man bekanntlich ein System von \textit{drei} Elementen. Gewöhnlich wählt man dafür die Abweichung, die Neigung und die Stärke. Diese Wahl ist zwar begrifflich die einfachste, doch lässt sich auch eine andere Kombination zugrunde legen, die in mancher Hinsicht sogar vorzuziehen sein kann. Insbesondere ist es sowohl praktisch als auch theoretisch weit vorteilhafter, den horizontalen Anteil der erdmagnetischen Kraft für sich zu betrachten und durch zwei Elemente darzustellen, nämlich durch seine Richtung (Deklination) und seine Stärke. Nimmt man dann entweder die Stärke der vertikalen Kraft oder die Neigung der gesamten Kraft als drittes Element hinzu, ergibt sich daraus bei Bedarf unmittelbar die Stärke der gesamten Kraft.

Was nun die beiden Elemente des horizontalen Erdmagnetismus betrifft, um den es hier allein geht, so hat das seit fünf Jahren eingesetzte Magnetometer alle Aufgaben, die sich bei der Deklination stellen, voll\SourceLeaf{364}ständig gelöst. Es dient zur Bestimmung ihres absoluten Werts ebenso wie zur Verfolgung ihrer regelmäßigen und zufälligen Änderungen von Jahr zu Jahr, von Monat zu Monat, von Stunde zu Stunde, ja selbst von einer Minute zur nächsten, und zwar mit einer Sicherheit, Bequemlichkeit und Genauigkeit, die nichts zu wünschen übrig lassen.

Dasselbe Instrument dient zugleich dazu, die Stärke des horizontalen Erdmagnetismus in absolutem Maß zu bestimmen. Gerade diese Aufgabe hat bekanntlich überhaupt erst zur Einrichtung des Magnetometers Anlass gegeben. Gleichwohl löst es die Aufgabe bei Weitem noch nicht in \textit{jeder} Hinsicht vollständig.

Um deutlich zu machen, was dabei noch zu wünschen bleibt, muss ich zunächst daran erinnern, dass die Anwendung des Magnetometers zur Bestimmung der magnetischen Intensität auf einer Verbindung \textit{mehrerer} Arbeitsschritte beruht. Einer davon besteht darin, die Schwingungsdauer einer Nadel zu beobachten. Diese Beobachtung nimmt ihrer Natur nach eine beträchtliche Zeit in Anspruch, weil die Zahl der Schwingungen, aus denen man auf die Dauer einer einzelnen schließen muss, nicht zu klein sein darf. Bleibt die magnetische Intensität während eines solchen Vorgangs konstant, so entspricht die gefundene Schwingungsdauer tatsächlich \textit{diesem} Wert der Intensität. Hat sie sich inzwischen geändert, entspricht die Schwingungsdauer nur \textit{dem Mittelwert} der Intensität in diesem Zeitraum. Auf diese Weise bleibt uns aber völlig verborgen, ob sich die magnetische Intensität \textit{während} dieser Zeit überhaupt geändert hat und welche Änderungen aufgetreten sind. Das Instrument kann also nur Durchschnittswerte über bestimmte Zeiträume liefern, ohne den vollständigen Verlauf innerhalb dieser Zeiträume getreu wiederzugeben. Wollte man diesem Verlauf näherkommen, indem man kürzere Zeiträume wählte oder die Ergebnisse immer nur auf wenige Schwingungen stützte, so würden die Ergebnisse zu sehr an Genauigkeit und Sicherheit verlieren. Man liefe Gefahr, bloße Beobachtungsfehler für Anomalien der Intensität zu halten.

Je interessanter sich nun gerade die in kurzen Zeitabständen wechselnden Störungen der erdmagnetischen Kraft nach den Erfahrungen der letzten Jahre schon in ihrer einseitigen Erscheinung bei der Deklination gezeigt haben, desto dringender wünschte man sich ein Mittel, mit dem sich auch die nicht \SourceLeaf{365}zu bezweifelnden Wirkungen solcher Störungen auf die Intensität mit derselben Leichtigkeit, Sicherheit und Genauigkeit verfolgen und messen ließen.,

Wie ich eben dargelegt habe, eignen sich die bisherigen Beobachtungsmittel für \textit{diesen} Zweck deshalb nicht, weil sie auf Beobachtungen von Schwingungszeiten beruhen. Solche Beobachtungen dauern ihrer Natur nach jedes Mal zu lange. Die Schwingungsdauer einer Nadel dient hier aber selbst nur dazu, mittelbar das Drehmoment zu bestimmen, das die erdmagnetische Kraft auf die Nadel ausübt, wenn sie sich außerhalb des magnetischen Meridians befindet. Lässt sich dieses Drehmoment also auf direktem Weg, ohne Schwingungen zu beobachten, genau bestimmen und lassen sich seine Änderungen sicher, genau und schnell messen, dann ist unsere Aufgabe im Wesentlichen gelöst. Das Mittel, das ich dafür verwendet habe, beruht auf folgender Grundlage.

Die Bedingungen für das Gleichgewicht eines an zwei Fäden aufgehängten Körpers beliebiger Gestalt lassen sich kurz zusammenfassen, wenn man vorerst annimmt, dass seine Teile nur der Schwerkraft unterliegen und fest miteinander verbunden sind. Die Vertikale durch den Schwerpunkt des Körpers und die durch die Fäden dargestellten Geraden müssen in einer Ebene liegen und zugleich entweder zueinander parallel sein oder sich in einem Punkt schneiden. In der Gleichgewichtsstellung liegen die beiden Fäden und der Schwerpunkt also immer in einer vertikalen Ebene. Um sich das klar vorzustellen, kann man annehmen, dass die beiden Fäden gleich lang sind, ihre oberen Befestigungspunkte auf gleicher Höhe liegen und ebenso weit voneinander entfernt sind wie die beiden unteren, und schließlich, dass die beiden unteren Punkte mit dem Schwerpunkt ein gleichschenkliges Dreieck bilden. Unter diesen Voraussetzungen hängen die beiden Fäden im Gleichgewicht vertikal, und eine dritte, genau in ihrer Mitte gedachte Vertikale geht durch den Schwerpunkt des Körpers. Dreht man den Körper um diese letzte Gerade aus seiner Lage, verlaufen die beiden Fäden weder vertikal noch in einer Ebene, und zugleich wird der Körper etwas angehoben. Dadurch entsteht das Bestreben, in die vorige Lage zurückzukehren, mit einem Drehmoment, das man mit hinreichender Genauigkeit als proportional zum Sinus der Auslenkung aus der Ruhelage ansetzen kann. Es ist also am größten, wenn die Auslenkung 90 Grad beträgt. Dieses größte Drehmoment ist im\SourceLeaf{366}mer stillschweigend gemeint, wenn ohne weitere Bestimmung von einem Drehmoment gesprochen wird. Man kann es auch als Maß einer Kraft ansehen, mit der der Körper aufgrund seiner Aufhängung in seiner Gleichgewichtsstellung gehalten wird. Der Kürze halber will ich sie die durch die Aufhängung entstehende Richtkraft nennen. Ihre Größe hängt 1) von der Länge der Aufhängungsfäden, 2) von ihrem Abstand, 3) vom Gewicht des Körpers ab. Sie ist umgekehrt proportional zur Länge der Fäden, direkt proportional zum Quadrat ihres Abstands und ebenfalls direkt proportional zum Gewicht des Körpers. Treffen die obigen Voraussetzungen nicht genau zu, ist der Ausdruck für die Richtkraft komplizierter. Auch die Reaktion der Fäden auf eine Verdrillung macht noch eine kleine Abänderung nötig. Es gibt jedoch Möglichkeiten, die Größe der Richtkraft durch Versuche mit größter Genauigkeit zu bestimmen. Überlässt man den Körper nach einer kleineren oder größeren Auslenkung aus der Gleichgewichtsstellung sich selbst, so schwingt er mit größter Regelmäßigkeit. Die Mitte seiner Schwingungen fällt mit dieser Stellung zusammen, und ihre Dauer hängt von der Größe der Richtkraft und vom Trägheitsmoment des Körpers ab.

Nehmen wir nun an, dass ein horizontaler Magnetstab einen Teil des aufgehängten Körpers bildet, so kommt eine zweite Richtkraft ins Spiel. Die Erscheinungen hängen dann nach den bekannten Regeln der Statik von der Zusammensetzung der beiden Richtkräfte ab. Dabei sind drei Fälle zu unterscheiden. Die beiden Stellungen, in denen der Körper unter der Wirkung jeweils einer der beiden Kräfte allein im Gleichgewicht wäre, können zusammenfallen, einander entgegengesetzt sein oder einen Winkel miteinander bilden. Man sieht leicht, dass der Unterschied zwischen diesen drei Fällen vom Verhältnis zweier Winkel abhängt. Den einen bildet die Gerade durch die beiden unteren Befestigungspunkte der Fäden mit dem Magnetstab, den anderen die Gerade durch die beiden oberen Befestigungspunkte mit dem magnetischen Meridian. Denkt man sich den Körper in der allein durch die Aufhängung bestimmten Gleichgewichtslage, so muss der Magnetstab im ersten unserer drei Fälle im magnetischen Meridian in seiner natürlichen Lage liegen (der Nordpol auf der Nordseite). Im zweiten Fall muss er in umgekehrter Lage im Meridian liegen und im dritten einen Winkel mit dem magne\SourceLeaf{367}tischen Meridian bilden. Der Kürze halber will ich diese drei möglichen Lagen des Magnetstabs im Apparat die natürliche, die umgekehrte und die transversale nennen.

In der natürlichen Lage ändert die Wirkung des Erdmagnetismus auf den Magnetstab die der Aufhängung entsprechende Gleichgewichtsstellung des Apparats nicht. Der Apparat wird aber mit einer verstärkten Kraft darin gehalten, die der Summe der beiden Richtkräfte entspricht.

Im zweiten Fall, der umgekehrten Lage, bleibt das Gleichgewicht in dieser Stellung ebenfalls bestehen. Es ist aber nur stabil, wenn die magnetische Richtkraft kleiner ist als die Richtkraft der Aufhängung. Der Apparat wird dann nur mit einer Kraft in dieser Stellung gehalten, die der Differenz der beiden Richtkräfte entspricht. Wäre dagegen die magnetische Richtkraft größer, so wäre das Gleichgewicht instabil. Einmal ausgelenkt, würde der Apparat nicht dorthin zurückkehren. Er würde sich immer weiter von dieser Stellung entfernen und erst in der entgegengesetzten Stellung zur Ruhe kommen, in der der Magnetstab seine natürliche Lage im Raum hat, die Aufhängungsfäden einander aber kreuzen.

Im dritten Fall schließlich, in dem die beiden Richtkräfte einen Winkel miteinander bilden, kommt es zwischen ihnen zu einem Ausgleich in einer Zwischenstellung. Dabei liegt weder der Magnetstab im Meridian noch verläuft die Gerade durch die unteren Befestigungspunkte der Fäden parallel zu der durch die oberen. Sowohl diese Zwischenlage als auch die Kraft, mit der der Apparat darin gehalten wird, richten sich nach dem Gesetz der Statik für die Zusammensetzung zweier Kräfte. Nun ist zugleich ersichtlich, dass sich das Verhältnis der beiden beteiligten Richtkräfte berechnen lässt, wenn der Apparat eine Möglichkeit bietet, die Winkel zwischen den drei fraglichen Stellungen zu messen. Folglich kann man die magnetische Richtkraft auch in absolutem Maß angeben, wenn die Richtkraft der Aufhängung in absolutem Maß bekannt ist. Damit ist unsere Aufgabe gelöst. Am vorteilhaftesten ist es übrigens, den Magnetstab im Verhältnis zu den anderen Teilen des Apparats so einzulegen, dass er in der so entstehenden Gleichgewichtsstellung beinahe einen rechten Winkel mit dem magnetischen Meridian bildet. Für diesen Fall ist die Bezeichnung transversale Lage besonders treffend. Zum einen ist dann die Abweichung der Fäden \SourceLeaf{368}von ihrer Lage in einer Ebene am größten, sodass sich das Ergebnis mit der größten Genauigkeit berechnen lässt. Zum anderen hat dann die kleine Änderung der magnetischen Deklination infolge der stündlichen oder zufälligen Schwankungen keinen merklichen Einfluss auf die Stellung. Dagegen beeinflusst jede Änderung der Stärke des Erdmagnetismus die Stellung unmittelbar und lässt sich sogleich mit derselben Leichtigkeit, Schnelligkeit und Genauigkeit erkennen und messen wie das Wechselspiel der Deklinationsänderungen am gewöhnlichen Magnetometer.

Die praktische Anwendbarkeit dieser Idee hatte ich schon vor mehreren Jahren durch vorläufige Versuche mit einer allerdings noch sehr groben Vorrichtung bestätigt gefunden. Darauf habe ich auch in meinem Aufsatz über Erdmagnetismus und Magnetometer hingewiesen [S. 327 dieses Bandes]. Vor Kurzem habe ich jedoch einen vollkommeneren Apparat anfertigen lassen und ihn in der Sternwarte an der Stelle aufgehängt, an der sich bisher das Magnetometer mit dem fünfundzwanzig Pfund schweren Stab befand. Nach den bisherigen Erläuterungen lässt sich dieser Apparat kurz beschreiben.

Er hängt an zwei 17 Fuß langen Stahldrähten, oder genauer gesagt an einem einzigen Draht, dessen Enden unten am Apparat befestigt sind. Seine Mitte läuft oben über zwei Zylinder, die seine beiden Stränge in einem geeigneten Abstand halten (etwa $1\frac{1}{2}$ Zoll). Diese Einrichtung hat zugleich den Vorteil, dass die beiden Stränge von selbst die gleiche Spannung haben. Die Aufhängung liegt oberhalb der Saaldecke, und die Drähte hängen frei durch eine kreisrunde Öffnung von $3\frac{1}{2}$ Zoll Weite in der Decke. Der Abstand zwischen den Drähten kann oben wie unten nach Bedarf vergrößert oder verkleinert werden. Der an den Drähten hängende Apparat selbst besteht aus vier Hauptteilen. Der erste, an dem die Drähte befestigt sind, ist eine horizontale Kreisscheibe von vier Zoll Durchmesser mit einer Einteilung in Viertelgrade auf Silber. Der zweite Teil besteht aus einer Alhidade, die sich konzentrisch auf dem Teilkreisrand drehen lässt und zwei Nonien zum Ablesen einzelner Winkelminuten hat. Mit der Alhidade ist eine recht kräftige Stange fest verbunden, die senkrecht zur Kreisebene steht. An ihr sitzt ein sehr genau kreisrunder Spiegel von $1\frac{1}{2}$ Zoll Durchmesser. Darin sieht man durch ein 16 Fuß entferntes Fernrohr das Bild eines Ausschnitts einer horizontalen, in einzelne Millimeter eingeteilten Skala, die unter dem Fernrohr befestigt ist. Auf diese Weise lässt sich \SourceLeaf{369}also jede Änderung der Lage des Kreises erkennen und messen. Kleine Änderungen misst man unmittelbar und mit größter Genauigkeit an den im Fernrohr sichtbaren Skalenteilen, größere, indem man damit eine Bewegung der Alhidade verbindet und die Nonien abliest. Der dritte Teil ist das Schiffchen unter dem Kreis, ein doppelter Rahmen, durch den der vierte Bestandteil, ein starker, fünfundzwanzig Pfund schwerer Magnetstab, gesteckt wird. Auch dieses Schiffchen ist um den Mittelpunkt des Kreises drehbar. Es hat zwei auf dem Teilkreisrand aufliegende Nonien, mit denen man die Größe der Drehung auf die Winkelminute genau messen kann.

Stellt man nun zunächst das Schiffchen so ein, dass der Apparat dieselbe Gleichgewichtslage behält, ob im Schiffchen der Magnetstab oder ein nichtmagnetischer Körper vom selben Gewicht liegt, so erhält man die erste oder die zweite der zuvor unterschiedenen Hauptlagen, je nachdem, ob der Magnetstab dabei in seiner natürlichen oder in seiner umgekehrten Lage ist. Die erste bietet keine besonders wichtige praktische Anwendung. Die Brauchbarkeit der zweiten hängt davon ab, dass die magnetische Richtkraft etwas kleiner ist als die Richtkraft der Aufhängung. Beim hiesigen Apparat ist das Verhältnis dieser Richtkräfte jetzt nahezu 10 zu 11. Die resultierende Richtkraft beträgt also nur ein Zehntel der magnetischen Richtkraft. Wir haben hier somit ein Gegenstück zu einer astatischen Magnetnadel. Jede äußere Kraft, die die Richtung einer einfachen Nadel stört, hat hier eine zehnmal größere Wirkung als bei der Aufhängung an einem einzigen Faden, und zwar, wie man leicht einsieht, in entgegengesetzter Richtung. Damit ist unter anderem eine Aufgabe gelöst, mit der man sich früher wiederholt ohne Erfolg beschäftigt hat, nämlich die täglichen und stündlichen Schwankungen der magnetischen Deklination vergrößert darzustellen. Wiederholte gleichzeitige Beobachtungen dieser Art mit diesem Apparat und mit dem Magnetometer des magnetischen Observatoriums haben zwar immer höchst befriedigende Ergebnisse geliefert. Inzwischen verliert diese Anwendung jedoch an Bedeutung, weil die gewöhnlichen Magnetometer schon die kleinsten Änderungen mit aller gewünschten Genauigkeit anzeigen und daher eine Vergrößerung nicht mehr nötig ist.

Diese und andere Anwendungen bei umgekehrt eingelegtem Magnetstab, auf \SourceLeaf{370}die ich später noch zurückkommen werde, sind jedoch nur von untergeordneter Bedeutung. Weitaus wichtiger ist die Anwendung des Apparats in der dritten oder \textit{transversalen} Lage für Intensitätsmessungen. Bringt man den Magnetstab ausgehend von der natürlichen Lage durch Drehen des Schiffchens aus dem magnetischen Meridian, muss sich der ganze Apparat bis zum Gleichgewicht um einen bestimmten Winkel zurückdrehen, der dem Verhältnis der beiden Richtkräfte entspricht. Die Differenz der beiden Winkel ist dann die Abweichung des Magnetstabs vom magnetischen Meridian in der Gleichgewichtsstellung. Man kann es leicht so einrichten, dass diese Abweichung beinahe 90 Grad beträgt, und so die bereits genannten Vorteile erzielen. Der Apparat eignet sich dann ganz besonders zur Beobachtung der \textit{Änderungen} der Intensität, die sich unmittelbar an seiner veränderten Stellung zeigen. Bei Änderungen, die sich erst nach längerer Zeit einstellen, müssen der Natur der Sache nach mehrere Umstände berücksichtigt werden. Insbesondere muss von Zeit zu Zeit mit geeigneten (bekannten) Mitteln untersucht werden, ob und in welchem Maß sich die Stärke des Magnetismus im Stab verändert hat. Auch Temperaturänderungen sind zu berücksichtigen, sowohl soweit sie diese Stärke beeinflussen als auch soweit sie den Abstand und die Länge der Aufhängungsdrähte und damit die Richtkraft der Aufhängung beeinflussen. Bei den unregelmäßigen Änderungen der Intensität, die in kurzen Zeitabständen wechseln, leistet der Apparat jedoch genau dasselbe wie das Magnetometer bei ähnlichen Änderungen der Deklination. Auch die Beobachtungsweise ist bei beiden Apparaten genau gleich. Man erhält die Änderungen der Intensität zunächst in Skalenteilen, die sich leicht in Bruchteile der Intensität selbst umrechnen lassen. Unter den gegenwärtigen Verhältnissen des Apparats entspricht einem Skalenteil der 22000\textsuperscript{ste} Teil der gesamten Intensität.

Die bisherigen Erfahrungen mit dem Apparat umfassen zwar erst eine kurze Zeit und sind noch nicht sehr zahlreich, lassen aber schon einige durchaus wichtige Ergebnisse erkennen.

Erstens deuten die bisherigen Beobachtungen auf regelmäßige Änderungen hin, die von der Tageszeit abhängen. Sie mögen sich allerdings ebenso häufig mit unregelmäßigen Änderungen vermischen wie bei der Deklination, und ihre sichere Unterscheidung \SourceLeaf{371}wird jahrelang fortgesetzte Beobachtungen erfordern. Wenn ich bei den wenigen bisherigen Erfahrungen eher eine Vermutung als ein Ergebnis aussprechen darf, scheint der regelmäßige Verlauf darin zu bestehen, dass die Intensität im Laufe des Vormittags abnimmt, schon eine oder zwei Stunden vor Mittag ihr Minimum erreicht und von da an wieder zunimmt. Um wenigstens vorläufig einen Anhaltspunkt für das quantitative Verhältnis zu gewinnen, habe ich im August 1837 an 30 Tagen die Stellung morgens um 10 Uhr und nachmittags um 3 Uhr aufgezeichnet. An 26 Tagen war die Intensität nachmittags größer und nur an 4 Tagen kleiner als vormittags. Der mittlere Unterschied betrug 39 Skalenteile, also etwas mehr als den 600\textsuperscript{sten} Teil der gesamten Intensität. An den meisten dieser Tage wurde der Stand des Apparats auch vormittags um 9 Uhr aufgezeichnet. Unter 28 Tagen waren 23, an denen die Intensität um diese Stunde noch größer war als eine Stunde später. Nur an 5 Tagen war es umgekehrt: Der mittlere Unterschied betrug hier aber nur $11\frac{1}{2}$ Skalenteile, also etwas mehr als den 2000\textsuperscript{sten} Teil der gesamten Intensität.

\expandafter\def\csname HistoricalNoteText371\endcsname{Auf ähnliche Weise und mit demselben Ergebnis wurde später auch beim Beobachtungstermin vom 13.---14. November mit beiden Apparaten beobachtet.}
Zweitens bestätigen mehrere sehr umfangreiche Beobachtungsreihen, dass unregelmäßige, bisweilen sehr beträchtliche und in kurzen Zeitabständen wechselnde Störungen bei der Intensität nicht weniger häufig vorkommen als bei der Deklination, woran man freilich schon aufgrund der Analogie nicht zweifeln konnte. Dreimal wurden bereits über beträchtliche Zeit hinweg mit diesem Intensitätsapparat und gleichzeitig mit dem Magnetometer des magnetischen Observatoriums ununterbrochen Aufzeichnungen gemacht. Das geschah am 15. Juli von morgens 6 Uhr bis abends 6 Uhr, dann beim ordentlichen magnetischen Beobachtungstermin vom 29.---30. Juli und schließlich beim außerordentlichen Termin vom 31. August bis zum 1. September, in den letzten beiden Fällen jeweils 24 Stunden lang. Die Aufzeichnungen erfolgten stets von 5 zu 5 Minuten. Grafische Darstellungen der beiden Termine, in denen Kurven für die Änderungen sowohl der Intensität als auch der Deklination gezeichnet sind, machen dies deutlich. Die beiderseitigen Bewegungen haben zwar, wie sich von selbst versteht, nicht die geringste Ähnlichkeit miteinander. Es ist aber sehr auffällig, dass bei starken Störungen der Deklination meistens auch starke Störungen der Intensität auftraten\HistoricalNote{371}.
\expandafter\def\csname HistoricalNoteText376\endcsname{Die erste öffentliche Erwähnung dieser Versuche findet sich in den Gött. gel. Anz. 1834, Aug. 9. Vgl. \textsc{Schumachers} Jahrbuch für 1836, [S. 339 dieses Bandes].}
\expandafter\def\csname HistoricalNoteText376b\endcsname{Gött. gel. Anz. 1835, März 7. \textsc{Schumachers} Jahrbuch für 1836, [S. 341 dieses Bandes.]}
\par
\SourceLeaf{372}Die Darstellung der Änderungen von Deklination und Intensität in zwei getrennten Kurven gibt übrigens ein bei Weitem weniger anschauliches Bild vom Verlauf der Störungen, als wenn man beide in einer einzigen Kurve zusammenführt. Worauf es dabei ankommt, erkennt man am klarsten auf folgende Weise. Die erdmagnetische Kraft zu einem beliebigen Zeitpunkt lässt sich vollständig durch eine einzige gerade Linie darstellen. Gemeint ist dabei wie immer stillschweigend ihr horizontaler Anteil. Die Länge der Linie ist proportional zur Intensität, und sie bildet mit einer festen Geraden einen Winkel, der der Deklination gleich ist. Will man die Kraft zu mehreren aufeinanderfolgenden Zeitpunkten darstellen, lässt man den Anfangspunkt der verschiedenen Geraden unverändert. Dann kommen nur ihre Endpunkte in Betracht, die man mit den entsprechenden Zeiten bezeichnen und durch eine Linie verbinden kann. Die geraden Radien selbst zeichnet man überhaupt nicht ein. Bei einem auch nur einigermaßen geeigneten Maßstab liegt sogar der gemeinsame Anfangspunkt stets weit außerhalb der Zeichnung. Dieses Vorgehen eröffnet uns zugleich eine neue Sicht auf solche Änderungen der beiden magnetischen Elemente. Sie sind in der Tat nur die beiden horizontalen Komponenten jener vergleichsweise immer sehr kleinen Störkraft, der die mittlere erdmagnetische Kraft in jedem Augenblick unterliegt. Dabei zerlegt man die Störkraft in zwei Richtungen, die eine \textit{im} magnetischen Meridian, die andere senkrecht dazu. Die zweite Komponente liefert unmittelbar das Magnetometer, die erste der neue Apparat. Vor dem Zeichnen müssen lediglich beide auf einen gemeinsamen Maßstab gebracht werden.

Bei der Anwendung dieser an sich so anschaulichen Darstellungsweise muss hier noch ein Umstand erwähnt werden. Wenn häufige, schnell wechselnde Störungen auftreten, lässt sich der Verlauf eines ganzen Tages kaum in einer einzigen Zeichnung übersichtlich darstellen, weil die Kurve dann sehr viele Verschlingungen aufweist. In diesem Fall muss man kürzere Zeitabschnitte einzeln zeichnen.

Vergleichen wir, was der neue Apparat und das Magnetometer leisten, zeigt sich, dass sie sich für \textit{einige} Zwecke gegenseitig ergänzen müssen, während sie sich für andere gleichermaßen einsetzen lassen. Zur Bestimmung der absoluten Deklination eignet sich nur das Magneto\SourceLeaf{373}meter. Die Änderungen der Deklination, insbesondere die schnell wechselnden, lassen sich mit beiden Apparaten verfolgen. Zur Bestimmung der absoluten Intensität eignen sich beide Apparate, obwohl die Anwendung des Magnetometers etwas weniger aufwendig ist, als es der alleinige Einsatz des neuen Apparats wäre. Das Magnetometer für sich genommen kann aber nur den Mittelwert der Intensität über einen bestimmten Zeitraum angeben. Schnell wechselnde Änderungen der Intensität entgehen ihm völlig, während der neue Apparat sie höchst zufriedenstellend nachweist. Für alle anderen Anwendungen sind beide gleich gut brauchbar, etwa um Magnetstäbe hinsichtlich ihrer magnetischen Stärke zu vergleichen oder in Verbindung mit einem Multiplikator für galvanometrische und telegrafische Zwecke. Für die beiden letzten Zwecke hat der neue Apparat sogar einen beträchtlichen Vorteil, weil man ihn, wie schon bemerkt, beliebig nahe an einen astatischen Zustand bringen kann.

Ein paar Beispiele für die Empfindlichkeit des Apparats als Galvanometer dürfen hier wohl angeführt werden. Der Multiplikator um den Magnetstab enthält 610 Windungen aus mit Seide umsponnenem Kupferdraht. Schon in ihm allein muss ein galvanischer Strom mehr als 6000 Fuß Draht durchlaufen. Diese Länge steigt auf 13000 Fuß, wenn der Strom zugleich zum Physikalischen Kabinett fließt. Gewöhnlich werden aber noch andere Apparate in den Stromkreis eingebracht, sodass bei manchen Versuchen die gesamte Drahtlänge 40000 Fuß oder fast zwei Meilen beträgt. Dabei ist noch zu beachten, dass bei Weitem der größte Teil dieses Drahts viel dünner ist. Soweit die Stromstärke von dieser Länge abhängt, entspricht sie etwa 8 Meilen eines Drahts von derselben Dicke wie der Verbindungsdraht zwischen der Sternwarte und dem Physikalischen Kabinett. Trotz des so langen Stromkreises bewirken selbst die schwächsten galvanischen Kräfte am schweren Magnetstab eine Auslenkung, die sich wahrnehmen lässt und für genaue Messungen ausreicht. Das gilt zum Beispiel für den Thermogalvanismus, von dem manche Physiker irrtümlich annehmen, er könne einen sehr langen Stromkreis nicht durchdringen. Bei den hiesigen Vorrichtungen und mit einem thermogalvanischen Apparat besonderer Bauart reicht es aus, die Verbindungsstelle mit dem Finger zu berühren, um diese Wirkung hervorzubringen.

\SourceLeaf{374}Die Anwendung des Apparats auf die gewöhnliche Reibungselektrizität gibt Anlass zu einer weiteren interessanten Beobachtung. Bekanntlich hat \textsc{Colladon} entdeckt, dass sie, durch einen Multiplikator geleitet, die Magnetnadel ganz ähnlich auslenkt wie ein hydrogalvanisch erregter Strom. Seine Versuche wurden anfangs bezweifelt und später von \textsc{Faraday} bestätigt. Dieser Physiker hat als Erster gezeigt, dass selbst in einer sehr starken elektrischen Batterie nicht mehr Elektrizität entwickelt wird, als schon sehr schwache hydrogalvanische Erregungsmittel in wenigen Sekunden durch einen Leitungsdraht von mäßiger Länge treiben. Mit den hiesigen Apparaten war zwar ebenfalls schon vor mehreren Jahren durch Versuche bestätigt worden, dass die elektromagnetische Wirkung der Maschinenelektrizität tatsächlich vorhanden und gering ist. Es schien jedoch der Mühe wert, diese Versuche mit dem neuen, so viel empfindlicheren Apparat zu wiederholen. Statt eine Leidener Flasche oder eine Batterie solcher Flaschen durch den Drahtstromkreis zu entladen (wie es \textsc{Colladon} und \textsc{Faraday} getan hatten), verband man nur den Konduktor und das Reibkissen einer Elektrisiermaschine im Physikalischen Kabinett mit den Enden des zur Sternwarte führenden Drahtstromkreises. Zusammen mit dem Multiplikator war er 13000 Fuß lang. Die Elektrisiermaschine wurde anhaltend mit gleichförmiger Geschwindigkeit gedreht. Bei einer Umdrehung pro Sekunde hielt sie dadurch den fünfundzwanzig Pfund schweren Magnetstab im neuen Apparat in der Sternwarte bei einer Auslenkung von 144 Skalenteilen (etwas über 50 Winkelminuten). Diese war je nach der Richtung, in der die Elektrizität den Multiplikator durchströmte, positiv oder negativ. Die Versuche verliefen mit aller nur wünschenswerten Regelmäßigkeit. Besonders bemerkenswert erscheint dabei, dass die elektromagnetische Wirkung auch dann dieselbe blieb, wenn man den Stromkreis durch Einfügen weiterer Apparate auf eine ganze Meile verlängerte. Das könnte als wesentlicher Unterschied zu anderen, hydrogalvanisch, thermogalvanisch oder durch Induktion erzeugten Strömen erscheinen. Ihre Intensität, die sich in der Größe der elektromagnetischen Wirkungen zeigt, nimmt stets ab, je weiter man die Leitung verlängert. Ich finde darin aber lediglich eine schlagende Bestätigung der Theorie, nach der die ungleiche Intensität zweier galvanischer Ströme, die sich an ihrer ungleichen elektromagnetischen Wirkung zeigt, allein darin besteht, dass in einer bestimmten Zeit ungleiche Mengen Elektrizität durch jeden Querschnitt der Leitung strömen.
\SourceLeaf{375}Bei den anderen Erzeugungsarten entwickelt eine gegebene elektromotorische Kraft in gegebener Zeit umso weniger Elektrizität, je größer der Widerstand ist, den der längere Stromkreis dem Strom entgegensetzt. Bei unserem Versuch hingegen hängt die Menge der bewegten Elektrizität allein vom Betrieb der Maschine ab. \textit{Alle} Elektrizität, die in Form von Funken auf den Konduktor überspringt, muss den ganzen Stromkreis durchlaufen, ob er kurz oder lang ist, um sich mit der entgegengesetzten Elektrizität des Reibkissens auszugleichen.

Um auch den Vorzug des neuen Apparats vor dem Magnetometer bei der elektromagnetischen Telegrafie zeigen zu können, ist zunächst etwas genauer zu betrachten, \textit{wie} telegrafische Zeichen durch galvanische Ströme hervorgebracht werden.

\expandafter\def\csname HistoricalNoteText375\endcsname{Nach einer Mitteilung, die mir Herr von \textsc{Humboldt} zukommen ließ, hatte \textsc{Bétancourt} schon zehn Jahre früher einen Drahtstromkreis von Aranjuez nach Madrid gezogen. Darin sollte die Entladung einer Leidener Flasche zur telegrafischen Übermittlung eines Zeichens dienen. Obwohl nähere Umstände über den Erfolg nicht bekannt zu sein scheinen, kann man am Gelingen eines solchen Versuchs bei zweckmäßiger Ausführung nicht zweifeln. Eine solche Methode müsste sich aber wohl stets darauf beschränken, auf eine oder ein paar vorher vereinbarte Fragen ein Ja oder Nein zu signalisieren.}
Sobald bekannt war, dass sich die Wirkungen einer \textsc{Volta}schen Säule durch einen sehr langen Stromkreis fortpflanzen, lag der Gedanke nahe, diese Naturkräfte zur Telegrafie zu nutzen. Schon vor fast 30 Jahren\HistoricalNote{375}, als man erst einen kleinen Teil der galvanischen Wirkungen kannte, schlug \textsc{Sömmerring} vor, dafür die Gasentwicklung zu nutzen. Für zusammengesetzte Signale eignen sich die erst später bekannt gewordenen magnetischen Wirkungen galvanischer Ströme weitaus besser. Es ist jedoch auffällig, dass nach \textsc{Oersted}s Entdeckung etliche Jahre verstrichen, bevor jemand an diese Verwendung gedacht zu haben scheint. Ein gründliches Urteil über die Anwendbarkeit im großen Maßstab setzt freilich genaue quantitative Kenntnisse darüber voraus, wie die Länge und die Beschaffenheit der Leitungsdrähte galvanische Ströme schwächen. Vor \textsc{Ohm} und \textsc{Fechner} hatte man davon sehr unvollständige und unrichtige Vorstellungen. Im Jahr 1833 wurde zwischen der hiesigen Sternwarte und dem Physikalischen Kabinett eine Drahtverbindung hergestellt. Dies geschah vor allem, um ähnliche Untersuchungen über das Gesetz der Stärke galvanischer Ströme unter verschiedenen Bedingungen in großem Maßstab anstellen zu können. Das Ver\SourceLeaf{376}dienst der sehr schwierigen Ausführung dieser groß angelegten Einrichtung gebührt allein Herrn Professor \textsc{Weber}. Dieser Stromkreis wurde von Anfang an oft für telegrafische Zeichen verwendet, für einfache Zeichen zum täglichen Vergleich der Uhren und versuchsweise auch für zusammengesetzte Zeichen. Die Möglichkeit, Buchstaben, Wörter und ganze Sätze zu signalisieren. wurde dadurch schon damals zu einer offenkundigen Tatsache\HistoricalNote{376}. Bei diesen Versuchen verwendete man einen hydrogalvanischen Strom, der nur mit schwachen Mitteln erregt wurde, nämlich mit einem einfachen oder doppelten Plattenpaar und Wasser ohne Säurezusatz. Ich halte mich hier jedoch nicht mit einer ausführlichen Beschreibung des damals verwendeten Verfahrens auf, da ich es später durch ein ganz anderes ersetzt habe. Jenes Verfahren hatte weiterhin den Nachteil, dass sich mit unserem einfachen Stromkreis und der damaligen Einrichtung der Apparate, bei denen solche Versuche nur eine Nebensache waren, in einer Minute höchstens zwei Buchstaben signalisieren ließen. Auch mit einer abgeänderten, eigens für die Telegrafie bestimmten Einrichtung hätte sich diese Geschwindigkeit kaum steigern lassen, solange man nur einen einfachen Stromkreis benutzte. Die Länge des Stromkreises oder der Abstand seiner Endpunkte hat damit übrigens offensichtlich nichts zu tun. Mit einem mehrfachen Stromkreis wäre dagegen eine erhebliche Steigerung möglich gewesen. Es gab hier aber keinen hinreichenden Grund, einen solchen einzurichten. Zum einen konnte der Erfolg selbst gar nicht zweifelhaft sein, zum anderen hätte der eigentliche wissenschaftliche Nutzen eines solchen mehrfachen Stromkreises in keinem Verhältnis zu den beträchtlichen Kosten gestanden.

Die Theorie der Induktionsgesetze hat mich dagegen auf ein ganz anderes Verfahren geführt. Danach dient ein einfacher Stromkreis schon seit mehr als zwei Jahren mit vollkommenem Erfolg zu einer viel schnelleren Telegrafie. Ich darf wohl umso eher noch etwas dabei verweilen, als ich bisher keine Einzelheiten darüber öffentlich bekannt gemacht habe.

Die Vorrichtung, die ich Induktor nenne, habe ich schon vor mehreren Jahren an anderer Stelle beschrieben{\GaussNewcommand{\thefootnote}{**)}\HistoricalNote{376b}}. Ich muss jedoch darauf hinweisen, dass anstelle des in der ersten Mitteilung beschriebenen Induktors mit 1050 Windun\SourceLeaf{377}gen und des später auf 3537 Windungen verstärkten inzwischen einer mit 7000 Windungen verwendet wird, in dem die Drahtlänge allein mehr als 7000 Fuß beträgt. Durch einen äußerst einfachen Handgriff mit diesem Induktor gehen zwei starke, entgegengesetzte galvanische Ströme rasch nacheinander durch den Leitungsdraht. Jeder dauert nur äußerst kurze Zeit. Man zieht den Induktor rasch von dem doppelten Magnetstab ab, über den er zunächst geschoben ist, und bringt ihn sofort wieder in seine vorige Lage, ohne ihn umzudrehen. Befindet sich irgendwo im Stromkreis eine von einem Multiplikator umgebene Magnetnadel, so erteilen ihr die beiden Ströme für einen Augenblick eine sehr hohe Geschwindigkeit, die dann sofort wieder vollständig aufgehoben wird. Die Nadel macht also eine sehr schnelle, aber nur kleine Bewegung nach rechts oder links, wie man es wünscht, und steht gleich darauf wieder ganz still.

Es versteht sich von selbst, dass sich solche ruckartigen Bewegungen in verschiedener Folge kombinieren und zur Übermittlung von Buchstaben nutzen lassen. Um die Zeichen möglichst schnell und präzise zu geben und sie auf der anderen Seite leicht und schnell zu lesen, ist allerdings eine gewisse Übung nötig. Doch auch ohne besondere Übung lassen sich, wie wiederholte Erfahrungen gezeigt haben, in einer Minute ohne Weiteres etwa sieben Buchstaben signalisieren. Würde man für den Handgriff besondere \textit{mechanische} Vorrichtungen vorsehen, ließen sich Schnelligkeit und Präzision zweifellos noch erheblich steigern.

Gerade bei dieser Art des Telegrafierens hat der neue Apparat aus den folgenden Gründen einen bedeutenden Vorzug vor dem Magnetometer. Die beiden entgegengesetzten Impulse, aus denen ein einfaches Zeichen besteht, sind ihrer \textit{Stärke} nach \textit{genau gleich}. Der zweite hebt daher genau so viel Geschwindigkeit auf, wie der erste erzeugt hat. Dennoch kann die Nadel zwischen den Zeichen nicht vollkommen in Ruhe sein, denn das ist nur in ihrer natürlichen Gleichgewichtsstellung möglich. Selbst wenn sie sich \textit{vor} einem Zeichen in dieser Stellung befindet, wird sie eben \textit{durch} das Zeichen ein wenig daraus ausgelenkt, wenn auch nur geringfügig. Die auf die Nadel wirkende Richtkraft sucht sie dann in diese Stellung zurückzuführen. Auch wenn ein einzelnes Zeichen so nur eine äußerst \SourceLeaf{378}schwache Bewegung hervorrufen kann, kann sich durch die Anhäufung sehr vieler Zeichen eine beträchtliche Entfernung von der natürlichen Gleichgewichtsstellung ergeben. Dadurch kann zwischen den Zeichen so viel Bewegung entstehen, dass die Zeichen etwas an Deutlichkeit verlieren. Wie man bei einigem Nachdenken leicht einsieht, wirkt sich diese Störung unter sonst gleichen Umständen ungünstiger aus, wenn die Nadel, an deren ruckartigen Bewegungen man die Zeichen erkennt, eine kurze Schwingungsdauer hat, als wenn sie eine lange hat. Die Störung macht sich daher am Magnetometer des magnetischen Observatoriums stärker bemerkbar als an dem früher in der Sternwarte aufgehängten Magnetometer mit der fünfundzwanzig Pfund schweren Nadel. Sie macht sich noch weniger am neuen Apparat bemerkbar, der jetzt dessen Stelle einnimmt, wenn sein Magnetstab in umgekehrter Lage als nahezu astatische Nadel eingerichtet ist. Selbst nach einer beträchtlichen Entfernung aus der Gleichgewichtsstellung versetzt die vergleichsweise schwache Richtkraft, die die Nadel dorthin zurücktreibt, sie tatsächlich in keine Bewegung, die die Zeichen erheblich stören würde. Zugleich wirkt der Strom im Multiplikator genauso stark auf sie und ruft daher ebenso große ruckartige Bewegungen hervor, als gehörte sie zu einem gewöhnlichen Magnetometer.

Gegen die Nachteile und Unannehmlichkeiten unerwünschter Schwingungen, sowohl bei dieser Art des Telegrafierens als auch bei manch anderer Anwendung magnetischer Apparate, leistet eine besondere Vorrichtung, die ich vor Kurzem habe anfertigen lassen, äußerst nützliche Dienste. Ich nenne diese Vorrichtung einen \textit{Dämpfer}, da sie Schwingungen, die sonst viele Stunden andauern und dabei nur sehr langsam abnehmen würden, in sehr kurzer Zeit vollständig zum Stillstand bringt. Der zunächst nur für das Magnetometer des magnetischen Observatoriums angefertigte Dämpfer erfüllt diese Aufgabe in so hohem Maß, dass die größten Schwingungen in wenigen Minuten ganz erlöschen. Eine ähnliche Vorrichtung lässt sich bei jeder schwingenden Nadel anbringen, bei einem Magnetometer ebenso wie bei dem neuen Apparat, von dem hier die Rede ist. Bei allen Apparaten, die ernsthaft zum Telegrafieren nach dem hier beschriebenen Verfahren eingesetzt werden sollen, wird sie ein wesentlicher Bestandteil sein müssen. Eine ausführlichere Erklärung dieser Vorrichtung würde jedoch zu weit vom gegenwärtigen Gegenstand wegführen.

\SourceLeaf{379}Der neue Apparat hat bisher keine besondere Bezeichnung erhalten. Nach seiner wichtigsten Anwendung könnte man ihn Intensitätsmesser nennen. Da er aber zu ebenso vielfältigen und genauen magnetischen Messungen dient wie das Magnetometer, könnte er wohl ebenso gut \textit{dieselbe} Bezeichnung beanspruchen. Der wesentlichste Unterschied besteht darin, dass der neue Apparat an \textit{zwei} Fäden aufgehängt ist. Dadurch erhält man eine \textit{neue} Richtkraft, mit der die magnetische Richtkraft kommensurabel ist. Die übrigen Unterschiede, insbesondere die Art der Spiegelbefestigung und die Mittel zur Messung der Drehung der einzelnen Teile gegeneinander, sind notwendige Bedingungen, die sich aus den angestrebten Zwecken von selbst ergeben. Man könnte den neuen Apparat daher ein \textit{Bifilar-} oder \textit{Bipensil-Magnetometer} nennen, um ihn vom älteren Instrument, dem einfachen oder Unifilar-Magnetometer, zu unterscheiden. Ich darf wohl meine Überzeugung aussprechen, dass seiner weiteren Verbreitung und besonders seinem Einsatz bei den Terminbeobachtungen neben dem einfachen Magnetometer an mehreren weit voneinander entfernten Orten bald bedeutende Fortschritte in unserer Kenntnis der wunderbaren Störungen des Erdmagnetismus folgen werden.

%
\clearpage
\fancyhead[L]{\small SCHWINGUNGSDAUER EINER MAGNETNADEL.}
\SourceLeaf{380}
\pdfbookmark[0]{Anleitung zur Bestimmung der Schwingungsdauer einer Magnetnadel. 1837}{de-schwingungsdauer-1837}\hypertarget{de-schwingungsdauer-1837}{}\zlabel{de-schwingungsdauer-1837}
\begin{center}
{\large ANLEITUNG ZUR BESTIMMUNG DER SCHWINGUNGSDAUER EINER MAGNETNADEL.}
\par\medskip
Resultate aus den Beobachtungen des magnetischen Vereins. 1837. IV.
\end{center}

Die Aufgabe, zu deren Lösung hier eine Anleitung gegeben werden soll, ist in mehrfacher Hinsicht von Interesse. Eine gewisse, wenn auch noch nicht sehr genaue Kenntnis der Schwingungsdauer braucht man bereits, um die Anweisungen zur Bestimmung der Ruhelage der Nadel anzuwenden (\textit{Res.} von 1836, II.). Um dagegen die absolute Intensität des Erdmagnetismus zu ermitteln, ist der mit größtmöglicher Genauigkeit bestimmte Wert der Schwingungsdauer ein wesentliches Element. Aber auch für sich genommen kann die Ausführung der Arbeitsschritte zur Bestimmung der Schwingungsdauer als gute Vorbereitung auf astronomische Beobachtungen gelten. Diese Schritte haben besonders große Ähnlichkeit mit den Beobachtungen von Sterndurchgängen am Meridianfernrohr. Sie bieten den Vorteil, dass sie genauer ausgeführt werden können und sich, von ungünstigen Luftverhältnissen ungestört, zu jeder beliebigen Stunde vornehmen lassen. Solche Beobachtungen am Magnetometer scheinen daher auch besonders geeignet, einen noch nicht hinreichend aufgeklärten Gegenstand zu erhellen. Die Ergebnisse verschiedener Beobachter am Meridianfernrohr unterscheiden sich um konstante Beträge. Das kann nur daran liegen, dass die optischen oder akustischen Eindrücke oder beide bei verschiedenen Personen und je nach den Umständen nicht gleichzeitig ins Bewusstsein gelangen.

Die Schwingungsdauer einer Nadel ist die Zeit zwischen zwei aufeinanderfolgenden äußersten Stellungen (Elongationen). Streng genommen \SourceLeaf{381}verweilt die Nadel in keiner Elongation. Da die Bewegungsgeschwindigkeit aber stetig abnimmt, bis sie verschwindet, und von da an ebenso stetig wieder zunimmt, scheint die Nadel für unsere Sinne um den Zeitpunkt der Elongation herum mehr oder weniger lange stillzustehen. Bei kurzen Schwingungszeiten und großen Bögen ist diese scheinbare Ruhezeit freilich kaum als solche erkennbar. In jedem Fall bleibt eine solche unmittelbare Wahrnehmung des Zeitpunkts der Elongation an Genauigkeit weit hinter einer mittelbaren Bestimmung durch einander entsprechende Beobachtungen zurück. Man bildet nämlich den Mittelwert der beiden Zeitpunkte, an denen ein und derselbe Teilstrich der Skala beim Hin- und Rückgang auf dem senkrechten Faden des Fernrohrs erscheint.

Im Allgemeinen wählt man dafür am besten einen Teilstrich in oder nahe der Mitte des Schwingungsbogens. Dort ist die Bewegung am schnellsten, sodass sich der Zeitpunkt selbst am genauesten beobachten lässt. Außerdem werden bei der Beobachtung mehrerer aufeinanderfolgender Schwingungen die Zeitabstände zwischen den Aufzeichnungen dann nahezu gleich. In einzelnen Fällen, namentlich bei sehr langer Schwingungsdauer, kann es allerdings gelegentlich vorteilhaft sein, eine andere oder sogar mehrere verschiedene Stellen der Skala zu verwenden. Das kann hier jedoch außer Betracht bleiben.

Bei kleinen Schwingungen wählt man am besten den Teilstrich, der der Mitte am nächsten liegt. Bei größeren Schwingungen sollte man den leichter zu beobachtenden nächstgelegenen Fünfer- oder Zehnerstrich der Skala vorziehen. Bei sehr großen Schwingungen geht die Mitte der Skala jedoch so schnell durch das Gesichtsfeld, dass man die gewählte Stelle auf der Skala hinreichend auffällig machen muss, etwa durch einen nicht zu feinen schwarzen Faden, den man über die Skala hängt.

Fällt der Durchgang am Faden nicht genau mit einem Sekundenschlag zusammen, so schätzt man den Sekundenbruchteil nach dem Verhältnis der beiden Abstände, in denen die betreffende Stelle der Skala beim vorhergehenden und beim folgenden Sekundenschlag vom Faden erscheint. So sind es auch die meisten Astronomen bei der Beobachtung am Meridianfernrohr gewohnt. Unmittelbar eingeteilt wird also der Raum. Die Zeit wird dabei nur mittelbar eingeteilt.

Die Schwingungsdauer lässt sich aus einer einzigen Schwingung natürlich nur mit sehr begrenzter Genauigkeit bestimmen. Man stützt ihre Bestimmung daher immer auf eine größere Zahl aufeinanderfolgender Schwingungen. Zwar hängt
\expandafter\def\csname HistoricalNoteText391\endcsname{Sind die Teile des schwingenden Apparats nicht fest miteinander verbunden, so nehmen die Schwingungsbögen immer rasch und unregelmäßig ab.}
\expandafter\def\csname HistoricalNoteText382\endcsname{Es braucht kaum erwähnt zu werden, dass bei rasch wechselnden starken Änderungen der Deklination \textit{sehr kleine} Schwingungen (die sich schon für sich genommen wenig zur Bestimmung der Schwingungsdauer eignen) eine ganz entstellte Dauer zeigen können.}
\SourceLeaf{382}die Schwingungsdauer von veränderlichen Elementen ab und ändert sich daher, streng genommen, selbst beständig. Von ganz ungewöhnlichen Fällen abgesehen\HistoricalNote{382}, kann man diese Veränderlichkeit über einen nicht allzu kurzen Zeitraum als völlig unmerklich ansehen. Jedenfalls entspricht die aus einer beträchtlichen Zahl von Schwingungen abgeleitete Dauer einer einzelnen Schwingung den Mittelwerten der einzelnen in Betracht kommenden Elemente während dieser Zeit. Es ist aber offensichtlich überhaupt nicht nötig, den Bewegungen der Nadel während eines solchen Zeitraums ununterbrochen zu folgen. Es genügt, die Zeitpunkte der ersten und der letzten Elongation zu kennen, sobald die Schwingungsdauer näherungsweise so genau bekannt ist, dass über die \textit{Anzahl} der Schwingungen im verstrichenen Zeitraum kein Zweifel mehr bestehen kann. Das wird noch dadurch erleichtert, dass man immer im Voraus weiß, ob diese Anzahl gerade oder ungerade ist. Das ergibt sich daraus, ob die erste und die letzte Elongation gleichnamig oder ungleichnamig sind.

Wenn die Schwingungsdauer nicht allzu kurz ist, können zwischen den Durchgängen auch die Elongationen selbst (nämlich die äußersten Ablesewerte auf der Skala) mit aufgezeichnet werden. So lassen sich daraus die Amplituden ableiten, die man für eine genauere Berechnung der Schwingungsdauer braucht. Ihre fortschreitende Abnahme gibt außerdem für sich genommen Anlass zu bemerkenswerten Überlegungen.

Wie man die Beobachtungen auswertet, um Ergebnisse daraus zu gewinnen, lässt sich am besten an einem Beispiel zeigen. Dafür werden hier Beobachtungen vom 29. November 1835 am Magnetometer der Sternwarte mit fünfundzwanzig Pfund schwerem Stab gewählt. Die folgende Tafel I. enthält zunächst die Rohbeobachtungen.

\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{r|r||r|r||r|r||r|r}
& $1755.1$ && $497.8$ && $645.9$ && $1232.1$ \\[-4pt]
$21^{\mathrm{h}}55'26''9$ && $23^{\mathrm{h}}38'49''2$ && $1^{\mathrm{h}}10'12''6$ && $2^{\mathrm{h}}49'19''7$ & \\[-4pt]
& $266.0$ && $1502.2$ && $1341.5$ && $775.9$ \\[-4pt]
$56\quad8.4$ && $39\quad31.5$ && $54.2$ && $50\quad1.5$ & \\[-4pt]
& $1751.8$ && $500.1$ && $647.3$ && $1231.0$ \\[-4pt]
$51.2$ && $40\quad13.6$ && $11\quad37.0$ && $44.1$ & \\[-4pt]
& $268.5$ && $1499.1$ && $1339.4$ && $776.4$ \\[-4pt]
$57\quad33.0$ && $56.0$ && $12\quad18.4$ && $51\quad25.8$ & \\[-4pt]
& $1748.9$ && $502.6$ && $648.7$ && $1228.7$ \\[-4pt]
$58\quad15.5$ && $41\quad38.1$ && $13\quad1.3$ && $52\quad8.5$ & \\[-4pt]
& $271.6$ && $1496.5$ && $1337.0$ && $778.0$ \\[-4pt]
$57.4$ && $42\quad20.3$ && $43.0$ && $50.0$ & \\[-4pt]
& $1744.2$ && $506.0$ && $650.7$ && $1227.0$
\end{tabular}\endgroup
\end{center}

\SourceLeaf{383}Diese Beobachtungen bestehen, wie man sieht, aus vier Sätzen. Die erste Spalte enthält die Zeitpunkte, zu denen der Skalenpunkt 1000 am Faden vorbeiging, die zweite die Ablesewerte der Elongationen. Diesmal beginnen die Werte mit der Elongation vor dem ersten Durchgang und enden mit der Elongation nach dem letzten Durchgang. Beobachtet man die Elongationen nicht mit, so vermerkt man am besten bei jedem Durchgang, ob zunehmende oder abnehmende Zahlen am Faden vorbeigingen. In Göttingen geht man dabei wie hier gezeigt vor.
\begin{center}
\begin{tabular}{l}
$21^{\mathrm{h}}55'26''9-$ \\
$\phantom{21^{\mathrm{h}}}56\quad8.4+$ \\
und so fort \\
$23^{\mathrm{h}}38'49''2+$ \\
und so weiter
\end{tabular}
\end{center}

Das ist nötig, um unterscheiden zu können, welche der aus den Durchgängen abgeleiteten Elongationszeiten zu Minima und welche zu Maxima gehören. Bei der Nummerierung der Elongationszeiten haben wir es uns zur Gewohnheit gemacht, die ersteren mit geraden und die letzteren mit ungeraden Zahlen zu bezeichnen. Vor die aus den beiden ersten Durchgängen abgeleitete Elongationszeit $21^{\mathrm{h}}55'47''65$ setzt man daher die Zahl 0 und so fort.

Die folgende Tafel II. enthält nun die nächsten aus den unmittelbaren Beobachtungen berechneten Ergebnisse.
\begin{center}
\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|r|r||r|r|r}
0 & $21^{\mathrm{h}}55'47''65$ & $21^{\mathrm{h}}55'47''65$ & 277 & $1^{\mathrm{h}}10'33''40$ & $21^{\mathrm{h}}55'49''54$ \\
1 & $56\quad29.80$ & $47.62$ & 278 & $11\quad15.60$ & $49.56$ \\
2 & $57\quad12.10$ & $47.74$ & 279 & $11\quad57.70$ & $49.48$ \\
3 & $57\quad54.25$ & $47.71$ & 280 & $12\quad39.85$ & $49.45$ \\
4 & $58\quad36.45$ & $47.73$ & 281 & $13\quad22.15$ & $49.57$ \\[7pt]
147 & $23\quad39\quad10.35$ & $21\quad55\quad49.89$ & 418 & $2\quad49\quad40.60$ & $21\quad55\quad49.36$ \\
148 & $39\quad52.55$ & $49.91$ & 419 & $50\quad22.80$ & $49.38$ \\
149 & $40\quad34.80$ & $49.98$ & 420 & $51\quad4.95$ & $49.35$ \\
150 & $41\quad17.05$ & $50.05$ & 421 & $51\quad47.15$ & $49.37$ \\
151 & $41\quad59.20$ & $50.02$ & 422 & $52\quad29.25$ & $49.29$
\end{tabular}\endgroup
\end{center}

Die zweite Spalte enthält hier die sich ergebenden Elongationszeiten. Die Nummerierung in der ersten Spalte ergibt sich für die ersten fünf Elongationen von selbst. Für die späteren findet man sie auf folgende Weise.

\SourceLeaf{384}Der Vergleich der. Elongation 0 mit 4 ergibt als Näherungswert der Schwingungsdauer $42''20$. Teilt man die Zeit zwischen der Elongation 4 und der nächsten, $1^{\mathrm{h}}40'33''90$, durch diesen Wert und bedenkt, dass die Ordnungszahl der nächsten Elongation ungerade sein muss, so lässt der Quotient $142.983$ keinen Zweifel daran, dass zwischen den beiden Elongationen 143 Schwingungen verstrichen sein müssen. Nähme man nämlich 141 oder 145 an, ergäbe sich eine Schwingungsdauer von $42''7936$ beziehungsweise $41''6131$. Beide weichen zu stark vom Näherungswert $42''20$ ab, um zulässig zu sein. Ausgehend von 143 Schwingungen findet man die Schwingungsdauer $42''1951$. Diesen Wert könnte man beim Übergang zu dem folgenden Beobachtungssätzen zugrunde legen, um ihre Nummerierung zu bestimmen. Im vorliegenden Fall, in dem keine \textit{sehr} langen Unterbrechungen vorkommen, reicht allerdings schon der erste Näherungswert überall aus.

Um die Schwingungsdauer genauer zu bestimmen und sogar ihre Veränderlichkeit im Verlauf der ganzen Beobachtungsreihe zu erkennen, kann man zunächst den ersten Satz auf folgende Weise mit dem zweiten vergleichen. Für die Dauer von 147 Schwingungen erhält man
\begin{center}
\begin{tabular}{rcl}
$0\text{—}147$ & $.\ .\ .\ .\ .$ & $1^{\mathrm{h}}43'22''70$\\
$1\text{—}148$ & & $\phantom{1^{\mathrm{h}}43'}22.75$\\
$2\text{—}149$ & & $\phantom{1^{\mathrm{h}}43'}22.70$\\
$3\text{—}150$ & & $\phantom{1^{\mathrm{h}}43'}22.80$\\
$4\text{—}151$ & & $\phantom{1^{\mathrm{h}}43'}22.75$
\end{tabular}
\end{center}
und damit den Mittelwert $1^{\mathrm{h}}43'22''74$. Die Dauer einer Schwingung ist also $=42''19551$. Ebenso erhält man die Schwingungsdauer zwischen dem zweiten und dritten Satz $=42''17654$, zwischen dem dritten und vierten $=42''17879$ und zwischen dem ersten und vierten, also als Mittel der ganzen Reihe, $=42''18344$.

Man kann diese Rechnung auch in etwas abgewandelter Form führen. Das hat zugleich den Vorteil, dass sich der regelmäßige Verlauf aller einzelnen Beobachtungen klar überblicken lässt. Zunächst reduziert man die einzelnen gefundenen Elongationszeiten mit einem Näherungswert der Schwingungsdauer auf dieselbe Epoche. Dazu rechnet man von jeder dieser Zeiten mithilfe des Näherungswerts um die gesamte Dauer der seit dieser Epoche verstrichenen Schwingungen zurück. Man zieht also von jeder Zahl der zweiten
\SourceLeaf{385}Spalte das Produkt aus dem angenommenen Wert und der entsprechenden Zahl der ersten Spalte ab. Wären die Beobachtungen absolut genau und wäre die Schwingungsdauer genau konstant und genau gleich dem angenommenen Wert, müssten sämtliche so reduzierten Zahlen genau gleich ausfallen. Steigen die Zahlen von einem Satz zum nächsten, so erkennt man daran, dass die zugrunde gelegte Schwingungsdauer für diesen Zeitraum zu klein war, und umgekehrt. Das unregelmäßige Schwanken der Ergebnisse innerhalb ein und desselben Satzes bietet dagegen einen Maßstab für die Genauigkeit der Beobachtungen selbst.

In unserem Beispiel ergibt der Vergleich der ersten mit der letzten Elongationszeit die Schwingungsdauer $=42''18389$. Statt dieses Werts wurde bei der Berechnung der Zahlen der dritten Spalte der Näherungswert $42''18$ zugrunde gelegt. Man sieht so auf einen Blick, dass diese Schwingungsdauer für die Zeit vom ersten zum zweiten Satz etwas zu klein ist, dagegen vom zweiten zum dritten. und ebenso vom dritten zum vierten ein wenig zu groß. Um genaue Ergebnisse zu erhalten, bildet man den Mittelwert der Zahlen der dritten Spalte für jeden Satz. Diese Mittelwerte
\begin{center}
\begin{tabular}{r}
$21^{\mathrm{h}}55'47''69$\\
$49.97$\\
$49.52$\\
$49.35$
\end{tabular}
\end{center}
kann man als genauere Werte der reduzierten Zeiten zu den Ordnungszahlen 2, 149, 279, 420 ansehen. Die Beobachtungen haben also vom ersten zum zweiten Satz einen Vorsprung von $2''28$ gegenüber dem für 147 Schwingungen angenommenen Verlauf. Das ergibt für eine Schwingung $0''01551$, sodass der korrigierte Wert $42''19551$ genau mit dem oben gefundenen übereinstimmt. Der Vergleich der folgenden Sätze ergibt dasselbe Resultat.

Schon ein Blick auf die Zahlen, die zu ein und demselben Satz gehören, zeigt die Güte der Beobachtungen. Dennoch seien hier die Regeln angegeben, nach denen sich in geeigneten Fällen der Maßstab für die Genauigkeit genauer ermitteln lässt. Bezeichnen wir den mittleren bei einem Durchgang zu erwartenden Fehler mit $\varepsilon$, die Anzahl der Ergebnisse eines Satzes mit $s$ und die Summe der Quadrate der Abweichungen dieser einzelnen Ergebnisse
\SourceLeaf{386}von ihrem Mittelwert mit $q$, so können wir näherungsweise annehmen
\[
\frac{(s-1)^2\varepsilon\varepsilon}{2s}=q
\]
oder, wenn mehrere Sätze vorliegen,
\[
\varepsilon\varepsilon\sum\frac{(s-1)^2}{2s}=\sum q
\]
also
\[
\varepsilon=\BareRoot{\frac{\sum q}{\sum\frac{(s-1)^2}{2s}}}
\]

In unserem Beispiel betragen die Abweichungen vom Mittelwert beim ersten Satz $0''04$, $0''07$, $0''05$, $0''02$, $0''04$, also ist $q=110$, wenn man eine Hundertstelsekunde als Einheit nimmt. Ferner ist $s=5$, also $\frac{(s-1)^2}{2s}=\frac85$. Für die drei folgenden Sätze gilt beim gleichen Wert von $s$, dass $q=190;\ 110;\ 50$. Wir haben also
\[
\tfrac{32}{5}\varepsilon\varepsilon=460
\]
oder
\[
\varepsilon=8.5,\qquad\text{d. i. }\varepsilon=0''085.
\]

Allerdings ist zu beachten, dass die Gültigkeit dieser Regel von mehreren Bedingungen abhängt, die unser Beispiel nicht hinreichend erfüllt. Erstens muss sich der angenommene Näherungswert der Schwingungsdauer, mit dem die reduzierten Zahlen berechnet wurden, ohne merklichen Fehler für jeden Satz als der wahre Wert ansehen lassen. Zweitens müssen die verschiedenen Sätze, die man zusammenfasst, unter annähernd gleichen Umständen beobachtet worden sein, soweit diese die Genauigkeit der Beobachtung beeinflussen können. Beides trifft in unserem Beispiel nicht zu, und die obige Rechnung ist daher nur als Erläuterung der Formel anzusehen. Will man genauere Bestimmungen, so stellt man am besten zunächst eigens zu diesem Zweck Beobachtungen an. Ohne einer späteren ausführlicheren Behandlung dieses Gegenstands vorzugreifen, sei hier nur bemerkt, dass die Genauigkeit der Beobachtung außer von den Eigenheiten des Apparats und des Beobachters auch von der besseren oder schlechteren Beleuchtung der Skala, der Geschwindigkeit der Schwingungsbewegung und der Beschaffenheit der Uhr abhängt. Sowohl eine allzu schnelle als auch eine allzu langsame Bewegung ist für die Genauigkeit des Be\SourceLeaf{387}obachtens weniger günstig als eine mittlere Geschwindigkeit. Mit einer Sekundenuhr beobachtet man weniger genau als mit einem Chronometer, das kürzere Zeitabschnitte durch Schläge angibt. Unter den günstigsten Umständen übertrifft die Genauigkeit dieser Beobachtungen die der besten Beobachtungen am Meridianfernrohr bei Weitem.

Unter sonst gleichen Umständen ist die Schwingungsdauer bekanntlich umso kürzer, je kleiner der Schwingungsbogen ist. Nähert sich der Bogen immer weiter der Null, so nähert sich die Dauer einem Grenzwert. Bezeichnen wir diesen Grenzwert, oder nach der üblichen Ausdrucksweise die Dauer einer unendlich kleinen Schwingung, mit $T$ und die einem Schwingungsbogen $G$ entsprechende Dauer mit $T'$, so gilt bekanntlich
\[
T'=T(1+\tfrac14\sin\tfrac14G^2+\tfrac14.\tfrac9{16}\sin\tfrac14G^4+\tfrac14.\tfrac9{16}.\tfrac{25}{36}\sin\tfrac14G^6+\text{etc.})
\]

Da man beim Gebrauch des Magnetometers auf kleine Bögen beschränkt ist, kann man die Glieder vierter und höherer Ordnung unbedenklich weglassen und deshalb auch $\frac{g}{8r}$ anstelle von $\sin\tfrac14G$ setzen. Dabei bezeichnet $g$ das dem Bogen $G$ entsprechende Stück der Skala und $r$ die horizontale Entfernung der Skalenmitte vom Spiegel. Wir haben also $T'=T(1+\frac{gg}{256rr})$ oder mit derselben Genauigkeit $T=T'(1-\frac{gg}{256rr})$. In unserem Beispiel ist in Skalenteilen oder Millimetern $r=4775.9$. Der Schwingungsbogen zwischen den Elongationen 0 und 1 ist $=1485.8$. Damit beträgt die Reduktion der Schwingungsdauer auf die einer unendlich kleinen Schwingung $=-0''01595$. Ebenso findet man als Reduktion der zweiten Schwingung $0''01590$, der dritten $0''01584$ und der vierten $0''01577$. Im Mittel aus den vier ersten Schwingungen ergibt sich so für die auf unendlich kleine Schwingungen reduzierte Dauer $=42''18414$.

Dieses Verfahren setzt aber voraus, dass die Elongationen ununterbrochen beobachtet werden. Bei einer Schwingungsreihe, von der nur Anfang und Ende beobachtet wurden, kann man die Reduktion auf unendlich kleine Bögen notfalls mit einem mittleren Wert für die Größe des Schwingungsbogens vornehmen, wenn der Bogen in der Zwischenzeit nur mäßig abgenommen hat. Für die Reduktion einer längeren Reihe solcher Schwingungen, in der der Bogen stark abgenommen hat, braucht man jedoch unbedingt eine wenigstens näherungsweise richtige
\SourceLeaf{388}Kenntnis des Gesetzes, nach dem diese Abnahme erfolgt. Ich gehe daher zur Auswertung der beobachteten Elongationen über, deren erste Ergebnisse die folgende Tafel III. enthält.
\begin{center}
\fontsize{9}{11}\selectfont
$\left.\begin{array}{r|r|r|r}
0&1009.725&1487.45&3.17244\\
1&1009.525&1484.55&3.17160\\
2&1009.425&1481.85&3.17081\\
3&1009.475&1478.85&3.16992\\
4&1009.075&1474.95&3.16878
\end{array}\right\}3.170710$\\[6pt]
$\left.\begin{array}{r|r|r|r}
147&1000.575&1003.25&3.00141\\
148&1000.375&1000.55&3.00024\\
149&1000.225&997.75&2.99902\\
150&1000.200&995.20&2.99791\\
151&1000.400&992.20&2.99660
\end{array}\right\}2.999036$\\[6pt]
$\left.\begin{array}{r|r|r|r}
277&994.050&694.90&2.84192\\
278&993.875&693.15&2.84083\\
279&993.700&691.40&2.83973\\
280&993.450&689.50&2.83853\\
281&993.350&687.30&2.83715
\end{array}\right\}3.839630$\\[6pt]
$\left.\begin{array}{r|r|r|r}
418&1003.725&455.65&2.65863\\
419&1003.575&454.85&2.65787\\
420&1003.125&453.45&2.65653\\
421&1002.950&451.50&2.65466\\
422&1002.925&449.85&2.65307
\end{array}\right\}2.656152$
\end{center}

Die erste Spalte enthält die Ordnungszahl jeder Elongation. Die zweite gibt die entsprechende Ruhelage der Nadel nach der Formel $\tfrac14(a+2b+c)$ an, wobei $b$ die beobachtete Elongation, $a$ und $c$ die vorhergehende und die folgende bezeichnen (vgl. \textit{Resultate} für 1836, II). Die dritte Spalte enthält den doppelten Abstand jeder Elongation von der entsprechenden Ruhelage, also den Bogen, der von dort aus ohne die Ursachen beschrieben worden wäre, die ihn zu verkleinern suchen. Das ist $\tfrac12(a-2b+c)$ oder $\tfrac12(2b-a-c)$, also das Mittel aus dem vorhergehenden und dem folgenden Schwingungsbogen. Die vierte Spalte enthält den Logarithmus dieser Zahl. Daneben steht schließlich der Mittelwert aus den Zahlen der vierten Spalte, die zu einem Satz gehören.

Alle Erfahrungen sprechen dafür, dass man wenigstens während eines mäßig langen Zeitraums die Zahlen der dritten Spalte als in geometrischer
\SourceLeaf{389}und ihre Logarithmen folglich als in arithmetischer Folge abnehmend betrachten oder dies wenigstens als plausibelste Näherung gelten lassen darf. Die kleinen Unregelmäßigkeiten beim Vergleich aufeinanderfolgender Zahlen eines Satzes sind nur den unvermeidlichen kleinen Beobachtungsfehlern oder kleinen zufälligen Störungen zuzuschreiben. Ihren nachteiligen Einfluss verringert man so weit wie möglich, indem man die Mittelwerte der fünften Spalte den entsprechenden mittleren Ordnungszahlen zuordnet und daraus den Verlauf der ganzen Beobachtungsreihe ableitet.

Wir erhalten demnach als Logarithmen der Amplituden zu den Elongationen
\begin{center}
\begin{tabular}{rcl}
$2$ & $.\ .\ .\ .\ .\ .\ .\ .\ .\ .$ & $3.170710$\\
$149$ & $.\ .\ .\ .\ .\ .\ .\ .\ .\ .$ & $2.999036$\\
$279$ & $.\ .\ .\ .\ .\ .\ .\ .\ .\ .$ & $2.839630$\\
$420$ & $.\ .\ .\ .\ .\ .\ .\ .\ .\ .$ & $2.656152$
\end{tabular}
\end{center}

Der Logarithmus hat also vom ersten zum zweiten Satz während 147 Schwingungen um $0.171674$ abgenommen. Gleichmäßig aufgeteilt, ergibt das $0.00116785$ für eine Schwingung. Diesen Quotienten nenne ich das \textit{logarithmische Dekrement}. Vom zweiten zum dritten Satz ergibt es sich $=0.00122620$, vom dritten zum vierten $=0.00130126$. Die Abnahme ist hier also zumindest annähernd gleichförmig. Auf die Veränderlichkeit des logarithmischen Dekrements werde ich weiter unten zurückkommen.

Unter der Voraussetzung, dass die Amplituden während einer Schwingungsreihe in geometrischer Folge abgenommen haben, lassen sich die Schwingungen leicht auf unendlich kleine reduzieren. Ist $g$ die Größe der ersten Schwingung in Skalenteilen, $g^0$ die Größe der letzten und $\theta$ der Exponent der geometrischen Folge, also $g^0=g\theta^\mu$, wobei $\mu$ die Anzahl der Schwingungen bezeichnet, so beträgt die Reduktion der ersten Schwingungsdauer auf die einer unendlich kleinen Schwingung
\[
-\frac{Tgg}{256rr},
\]
die der zweiten
\[
=-\frac{Tgg\theta\theta}{256rr}
\]
und so weiter. Die Summe aller Reduktionen ist also
\[
=-\frac{T(gg-g^0g^0\theta\theta)}{256rr(1-\theta\theta)}
\]

\SourceLeaf{390}Bezeichnen wir die zur Anfangselongation und zur Endelongation gehörenden Amplituden, auf dieselbe Weise berechnet wie in Tafel III, mit $h$ und $h^0$, so ist $h=\tfrac12(\frac{g}{\theta}+g)$, $h^0=\tfrac12(g^0+g^0\theta)$, mithin ist die obige Summe
\[
=-\frac{T(hh-h^0h^0)}{64rr}.\frac{\theta\theta}{(1+\theta)^2(1-\theta\theta)}
\]

In allen hier betrachteten Fällen unterscheidet sich $\theta$ nur wenig von eins. Das mit $\lambda$ bezeichnete logarithmische Dekrement $=\log\frac1\theta$ ist also ein kleiner Bruch. Für den zweiten Faktor in jenem Ausdruck ergibt sich, wenn $m$ den Modul des Logarithmensystems bezeichnet, die Reihe
\[
\frac{\theta\theta}{(1+\theta)^2(1-\theta\theta)}=\frac{m}{8\lambda}-\tfrac5{96}.\frac{\lambda}{m}+\tfrac{37}{2880}(\frac{\lambda}{m})^3\ \text{etc.}
\]
Man kann daher mit hinreichender Genauigkeit diesen Faktor durch das erste Glied $\frac{m}{8\lambda}$ allein ersetzen. Die Reduktion der Gesamtdauer der $\mu$ Schwingungen beträgt also
\[
=-\frac{Tm(hh-h^0h^0)}{512rr\lambda}
\]
und die Reduktion des Mittelwerts für eine Schwingung beträgt
\[
=-\frac{Tm(hh-h^0h^0)}{512rr\lambda\mu}
\]

Aus den oben angeführten Gründen ist es bei diesen Formeln gleichgültig, ob man für $T$ den berichtigten oder den unberichtigten Wert einsetzt. In unserem Beispiel ergeben sich die folgenden Werte für die Reduktion
\begin{center}
\fontsize{9}{11}\selectfont
\begin{tabular}{r|r|r|r}
& \multicolumn{1}{c|}{für die ganze} & \multicolumn{1}{c|}{für eine} & \multicolumn{1}{c}{Reduzierter}\\
& \multicolumn{1}{c|}{Zeit} & \multicolumn{1}{c|}{Schwingung} & \multicolumn{1}{c}{Wert}\\[5pt]
$2\ .\ .\ .\ .\ 149$ & $-1''6111$ & $-0''01096$ & $42''18455$\\
$149\ .\ .\ .\ .\ 279$ & $-0.6624$ & $-0.00510$ & $42.17144$\\
$279\ .\ .\ .\ .\ 420$ & $-0.3285$ & $-0.00233$ & $42.17646$
\end{tabular}
\end{center}

Die Abnahme des Schwingungsbogens ist auch abgesehen von ihrem Zusammenhang mit der genaueren Berechnung der Schwingungsdauer noch in mehreren anderen Hinsichten von Interesse. Zunächst muss man die äußeren Umstände unterscheiden, unter denen die Nadel schwingt.

\SourceLeaf{391}Ist der Apparat zweckmäßig eingerichtet und in vollkommen gutem Zustand\HistoricalNote{391}, und befindet sich in seiner unmittelbaren Umgebung nichts, was eine beträchtliche Dämpfung der Schwingungsbewegung bewirken muss, so nehmen die Schwingungsbögen immer sehr langsam ab. Die Abnahme ist insofern regelmäßig, als sie wenigstens eine mäßig lange Zeit hindurch in geometrischer Folge verläuft, das logarithmische Dekrement also annähernd konstant ist. In unserem Beispiel ändert sich das logarithmische Dekrement während fast sechs Stunden nur von $0.00117$ bis $0.00130$, oder die Abnahme des Bogens von einer Schwingung zur nächsten schwankte zwischen $\tfrac1{371}$ und $\tfrac1{334}$. Doch zeigt die Erfahrung, dass sehr häufig sehr verschiedene Werte des logarithmischen Dekrements vorkommen. Am selben Apparat steigt es mitunter bis gegen $0.00300$ und sinkt zu anderen Zeiten auf $0.00030$, in seltenen Fällen sogar noch tiefer. Nach unseren Erfahrungen treten die Veränderungen jedoch stets nur allmählich ein. Man wird diese Abnahme also kaum allein dem Luftwiderstand zuschreiben dürfen. Die eigentliche Ursache für diese Unterschiede hat sich aber bisher unseren vielfach wiederholten Versuchen entzogen. Wir wünschen daher sehr, dass auch Beobachter an anderen Orten ihre besondere Aufmerksamkeit auf dieses noch immer rätselhafte Phänomen richten. Einen Umstand haben wir bei diesen Versuchen so oft bemerkt, dass wir ihn kaum noch für zufällig halten können, auch wenn ein ursächlicher Zusammenhang ganz unerklärlich bleibt. Die \textit{sehr} kleinen Werte des logarithmischen Dekrements treten immer nur bei bedecktem Himmel ein, die sehr großen dagegen gewöhnlich nur bei heiterem Himmel. Der Vollständigkeit halber sei noch bemerkt, dass der Apparat an einem Metalldraht und nicht an einem Seidenfaden aufgehängt ist und dass diese Versuche immer nur an windstillen Tagen angestellt wurden, folglich in diesem beiden Beziehungen sowohl ein hygrometrischer Einfluss als auch Luftzug ganz außer Frage stehen.

Ist die Nadel dagegen von einem Multiplikator umgeben, der Teil eines geschlossenen Stromkreises ist, so kommt eine weitere Ursache für die Abnahme der Schwingungsbögen hinzu. Die Bewegung der Nadel induziert nämlich in diesem Stromkreis einen galvanischen Strom, dessen Stärke am größten ist, wenn die
\expandafter\def\csname HistoricalNoteText393\endcsname{Welche Mittel man auch dazu einsetzt, man kann doch nicht damit rechnen, im strengen Sinn \textit{reine} Schwingungen um eine vertikale Achse zu erzeugen. Schon deshalb darf man von den Ergebnissen keine Übereinstimmung bis ins Kleinste erwarten, worauf es hier aber auch gar nicht ankommt.}
\expandafter\def\csname HistoricalNoteText392\endcsname{Es ist nicht bei allen Versuchen ganz gleich, da die Wirkung des Multiplikators sich mit einer Größe verbindet, die, wie oben bemerkt, selbst nicht unveränderlich ist. Die Wirkung des Multiplikators selbst hängt zudem von der Leitfähigkeit des Drahts ab, die sich mit der Temperatur ändert.}
\SourceLeaf{392}Schwingungsgeschwindigkeit der Nadel am größten ist und der die entgegengesetzte Richtung annimmt, sobald die Nadel umkehrt. Die Rückwirkung dieses Stroms auf die Nadel besteht aber immer in einer Verminderung ihrer Schwingungsgeschwindigkeit. Aus der Theorie ergibt sich, dass auch dadurch der Schwingungsbogen in nahezu genau geometrischer Folge abnehmen muss. Da aber die Stärke des induzierten Stroms auch durch den Widerstand bestimmt wird, den der \textit{ganze} Stromkreis bietet, ist die vom Multiplikator bewirkte Vergrößerung des logarithmischen Dekrements am stärksten, wenn der Stromkreis unmittelbar hinter ihm geschlossen ist. Sie fällt umso kleiner aus, je größer der hinzukommende Teil des Stromkreises ist. Bei offenem Stromkreis gibt es überhaupt keinen Einfluss, und das logarithmische Dekrement ist dasselbe, als wäre der Multiplikator ganz entfernt. Der Apparat, an dem die obigen Beobachtungen angestellt wurden, hat einen Multiplikator mit 610 Windungen. Wird er ohne weiteren Zusatz geschlossen, so steigt das logarithmische Dekrement auf etwa $0.02400$\HistoricalNote{392}. Der Schwingungsbogen sinkt dadurch schon in etwa 9 Minuten auf die Hälfte, während bei offenem Stromkreis und einem Wert des logarithmischen Dekrements, wie ihn die obigen Beobachtungen ergaben, etwa drei Stunden dafür nötig sind. Bei der vierpfündigen Nadel des magnetischen Observatorium ergibt das Schließen eines Multiplikators mit 536 Windungen ein logarithmisches Dekrement von annähernd gleicher Größe. Da jene Nadel aber eine Schwingungsdauer von $21''6$ hat, sinkt der Schwingungsbogen hier schon nach $4\tfrac12$ Minuten auf die Hälfte. Bei so starker Dämpfung können, wenn die Nadel einmal zur Ruhe gekommen ist, gar keine erhebliche Schwingungen aufkommen, sofern keine außergewöhnlichen Störungen von außen oder ungewöhnlich starke, schnelle Deklinationsänderungen eintreten. Ein so kräftiger Multiplikator hat daher neben seinen zahllosen anderen Anwendungen auch den wichtigen Nutzen, die Terminsbeobachtungen außerordentlich zu erleichtern und alle anderen Mittel zur Beruhigung der Nadel entbehrlich zu machen.

In noch viel höherem Maß leistet dies die oben [S. 372 d. B.] unter dem Namen eines Dämpfers erwähnte Vorrichtung. Der für das Magnetome\SourceLeaf{393}ter des magnetischen Observatoriums angefertigte Dämpfer besteht aus zwei länglichen rechteckigen Kupferrahmen, die je 13 Pfund wiegen. Sie lassen sich wie ein Futter in die Holzrahmen der beiden Multiplikatorhälften einschieben. Da diese Vorrichtung in sehr vielen Fällen überaus nützlich ist und auch schon mehrere von Herrn \textsc{Meyerstein} an auswärtige Beobachter gelieferte Magnetometer mit einem ähnlichen Hilfsapparat ausgestattet wurden, sind einige Bemerkungen dazu hier am Platz.

Wer einen solchen Apparat benutzen will, wird zunächst wissen wollen, wie stark er dämpft, und zwar in Zahlen. Man versetzt die Nadel zuerst in sehr große Schwingungen\HistoricalNote{393} und zeichnet die Elongationen auf, sobald sie innerhalb der Skala liegen und solange der Schwingungsbogen noch beträchtlich ist. Sind $g$, $g'$, $g''$, $g'''$ und so weiter die so erhaltenen Amplituden in Skalenteilen, so erhält man aus den Differenzen ihrer Logarithmen $\log g-\log g'$, $\log g'-\log g''$, $\log g''-\log g'''$ und so weiter ebenso viele Bestimmungen des logarithmischen Dekrements. Ändert sich die Deklination merklich, so lässt sich diese Änderung unter der Voraussetzung, dass sie während der Beobachtungen gleichförmig verläuft, durch die Formeln
\[
\log(g+g')-\log(g'+g''),\quad \log(g'+g'')-\log(g''+g''')\text{ usw.}
\]
eliminieren. Das läuft, wie man leicht sieht, auf dasselbe hinaus wie das oben [S. 383 d. B.] angegebene Verfahren.

Einer der am 9. Januar 1838 angestellten Versuche ergab beispielsweise
\begin{center}
\begin{tabular}{r|r|r|r}
Elongationen&Amplituden&Logarithmen&Differenzen\\
$134.0$&&&\\[-3pt]
&$1057.7$&$3.02436$&\\[-3pt]
$1191.7$&&&$0.31137$\\[-3pt]
&$516.4$&$2.71299$&\\[-3pt]
$675.3$&&&$0.30850$\\[-3pt]
&$253.8$&$2.40449$&\\[-3pt]
$929.1$&&&$0.31141$\\[-3pt]
&$123.9$&$2.09307$&\\[-3pt]
$805.2$&&&
\end{tabular}
\end{center}
\SourceLeaf{394}Das logarithmische Dekrement war also im Mittel $=0.31043$. Die anderen Formeln ergeben
\[
\log\frac{1574.1}{770.2}=0.31043,\quad \log\frac{770.2}{377.7}=0.30945
\]
und damit im Mittel $0.30994$. Bei diesen Versuchen war der Multiplikator nicht geschlossen. Es wirkte also nur der Dämpfer. Bei anderen Versuchen am selben Tag, bei denen der Multiplikator zugleich geschlossen war, ergab sich das logarithmische Dekrement $=0.33570$.

Da Kupfer, wenn es nicht ganz rein ist, einen wenn auch nur sehr schwachen direkten magnetischen Einfluss ausüben kann, empfiehlt es sich, den Dämpfer bei Beobachtungen zur Bestimmung der absoluten Deklination erst dann einzusetzen, wenn man sich davon überzeugt hat, dass kein merklicher Einfluss dieser Art vorliegt. Dazu beobachtet man die Stellung der Nadel abwechselnd mit und ohne Dämpfer und zugleich die Stellung einer zweiten Nadel in angemessener Entfernung, um die während der Beobachtungen auftretenden Deklinationsänderungen berücksichtigen zu können. Steht kein zweites Magnetometer zur Verfügung, kann man diese Änderungen weniger zuverlässig eliminieren, indem man die abwechselnden Bestimmungen in annähernd gleichen Zeitabständen vornimmt und jede Stellung ohne Dämpfer mit dem Mittel der vorangehenden und der folgenden Stellung mit Dämpfer vergleicht, und umgekehrt. Bei der Anfertigung des Dämpfers für das hiesige magnetische Observatorium hat Herr \textsc{Meyerstein} vorsichtshalber nur ganz neue Feilen benutzt. Der fertige Dämpfer wurde anschließend eine beträchtliche Zeit lang in verdünnte Salzsäure gelegt, dann in Lauge und schließlich mit Wasser abgespült. Versuche der beschriebenen Art haben keinen merklichen Einfluss dieses Dämpfers auf die Stellung der Nadel erkennen lassen.

Was bei stets gleich bleibendem Schwingungsbogen streng gelten würde, erfährt unter den tatsächlichen Bedingungen, bei denen der Schwingungsbogen fortwährend abnimmt, mehrere Änderungen. Sie verdienen hier eine etwas genauere Betrachtung, und sei es nur, um genau beurteilen zu können, unter welchen Umständen man sie als unmerklich ansehen darf.

Eine Abnahme des Schwingungsbogens in geometrischer Folge setzt voraus, dass der Bewegung in jedem Augenblick eine Kraft entgegenwirkt, die in einfachem Verhältnis zu
\expandafter\def\csname HistoricalNoteText395\endcsname{\textit{Streng} genommen gilt beides nur für unendlich kleine Schwingungen.}%
\SourceLeaf{395}ihrer Geschwindigkeit steht\HistoricalNote{395}. Die allgemeine Gleichung für die Schwingungsbewegung hat daher, wenn wir die Größen dritter Ordnung bezüglich des Schwingungsbogens vernachlässigen, die Form
\[
0=\frac{\mathrm{d}\mathrm{d}x}{\mathrm{d}t^2}+nn(x-p)+2\epsilon.\frac{\mathrm{d}x}{\mathrm{d}t}
\]
Dabei bezeichnen $x$ den den Stand der Nadel zur Zeit $t$ angebenden und $p$ den der Ruhestellung entsprechenden Skalenteil. $nn$ und $2\epsilon$ bezeichnen dagegen die magnetische Richtkraft und jene verzögernde Kraft, beide geteilt durch das Trägheitsmoment der Nadel. Das vollständige Integral dieser Gleichung ist
\[
x=p+Ae^{-\epsilon t}\sin\BareRoot{(nn-\epsilon\epsilon)}.(t-B)
\]
Dabei ist $e$ die Basis der natürlichen Logarithmen, und $A$ und $B$ sind die beiden durch die Integration eingeführten willkürlichen Konstanten. Ohne die verzögernde Kraft wäre das Integral
\[
x=p+A\sin n(t-B)
\]
Die Nadel schwingt also in jenem wie in diesem Fall periodisch um den Punkt $p$, doch gibt es zwei Unterschiede. Zum einen ist im zweiten Fall die größte Abweichung von der Mitte oder die halbe Amplitude konstant $=A$, während sie im ersten in geometrischer Folge abnimmt. Zum anderen wächst das Argument der periodischen Funktion im ersten Fall langsamer als im zweiten. Setzt man die Schwingungsdauer im zweiten Fall, in dem sie allein von der magnetischen Richtkraft abhängt, $=T$, im ersten $=T'$, so hat man, wenn $\pi$ die übliche Bedeutung hat,
\[
nT=\pi,\quad \BareRoot{(nn-\epsilon\epsilon)}.T'=\pi
\]
Schreibt man also der Kürze halber $n'$ statt $\BareRoot{(nn-\epsilon\epsilon)}$ und führt einen Hilfswinkel $\varphi$ ein, sodass
\[
\sin\varphi=\frac{\epsilon}{n},\quad \cos\varphi=\frac{n'}{n},\quad \operatorname{tang}\varphi=\frac{\epsilon}{n'}
\]
gilt, und bezeichnet man ferner wie oben mit $\lambda$ das logarithmische Dekrement und mit
\SourceLeaf{396}$m$ den Modul des Systems, so erhält man
\[
\begin{gathered}
T'=\frac{T}{\cos\varphi}\\
\frac{\lambda}{m}=\epsilon T'=n'\operatorname{tang}\varphi.T'=\pi\operatorname{tang}\varphi
\end{gathered}
\]
und folglich
\[
\operatorname{tang}\varphi=\frac{\lambda}{m\pi}=\frac{\lambda}{1.364376}
\]
Für $\lambda=0.02400$ und $T=42''18$ ergibt sich nach diesen Formeln $\varphi=1^0\,0'\,28''$ und $T'=42''18653$. Das bloße Schließen des Multiplikators bewirkt also nur eine geringe Verlängerung der Schwingungsdauer. Setzt man $T=20''60$, so liefern dagegen die oben bei der Verwendung des Dämpfers allein oder zusammen mit dem Multiplikator gefundenen Zahlen
\begin{center}
\begin{tabular}{r|r|r}
$\lambda=0.30994$&$\varphi=12^0\,47'\,54''$&$T'=21''12484$\\
$\lambda=0.33570$&$\varphi=13\quad49\quad22$&$T'=21.21439$
\end{tabular}
\end{center}

Die Beobachtungen stimmen mit dieser berechneten Verlängerung der Schwingungsdauer so genau überein, wie man es von der kleinen Zahl von Schwingungen, auf die man sich dabei beschränken muss, nur erwarten kann.

Bei abnehmenden Schwingungsbögen stimmen die wahren Zeiten der Elongationen mit den aus entsprechenden Stellungen abgeleiteten Zeiten nicht genau überein. Bei so großen logarithmischen Dekrementen, wie sie bei der Verwendung eines Dämpfers vorkommen, wird dieser Unterschied ziemlich beträchtlich.

Im oben angegebenen Integral bezeichnet $B$ offenbar den Zeitpunkt eines Durchgangs durch die Ruhestellung $p$. Da es gleichgültig ist, von welchem Augenblick an die Zeit gezählt wird, wollen wir der Einfachheit halber $B=0$ setzen. Unsere Formel lautet dann
\[
x=p+Ae^{-\epsilon t}\sin n't
\]
Der nächste Durchgang durch $p$ nach demjenigen bei $t=0$ findet bei $n't=180^0$ oder $t=T'$ statt. Die aus diesen entsprechenden Beobachtungen unmittelbar abgeleitete Elongationszeit ist also $t=\tfrac12T'$, während der wirkliche Stillstand schon früher eintritt. Für $\frac{\mathrm{d}x}{\mathrm{d}t}=0$ hat man nämlich
\[
0=Ae^{-\epsilon t}(-\epsilon\sin n't+n'\cos n't)
\]
\SourceLeaf{397}Mithin
\[
\operatorname{cotang}n't=\frac{\epsilon}{n'}=\operatorname{tang}\varphi
\]
Daher ist der erste positive Wert $n't=\tfrac12\pi-\varphi$, und es gilt $t=\tfrac12T'-\frac{\varphi T'}{\pi}$ oder, wenn $\varphi$ in Grad ausgedrückt ist,
\[
t=\tfrac12T'-\frac{\varphi}{180^0}.T'
\]

Offenbar ergibt sich dieselbe Differenz bei der nächsten Elongation. Aus den oben angegebenen Zahlen ergibt sie sich $=0''23$ für den fünfundzwanzigpfündigen Stab bei Verwendung des Multiplikators, $=1''50$ für das Magnetometer des M. O., wenn der Dämpfer allein benutzt wird, und $=1''63$, wenn Dämpfer und Multiplikator zugleich verwendet werden.

Die wirklichen Stillstände treten um eine konstante, von der Größe des Schwingungsbogens unabhängige Zeit früher ein als die aus aufeinanderfolgenden Durchgängen durch die Ruhestellung $p$ erschlossenen Zeitpunkte. Man kann diese Zeitpunkte also ohne Weiteres beibehalten, da es bei ihrer Verwendung zur Bestimmung der Schwingungsdauer nur auf die \textit{Unterschiede} der Elongationszeiten ankommt. Man muss nur darauf achten, den Punkt $p$ selbst oder einen sehr nahe gelegenen Punkt zum Beobachten zu wählen. Kleine Schwingungsbögen sind umso mehr auszuschließen, als bei ihnen im Fall großer logarithmischer Dekremente schon eine geringe Abweichung vom richtigen $p$ einen merklichen Fehler verursachen würde. Obwohl diese Bedingung leicht zu erfüllen ist, mag hier doch noch die allgemeine Formel für den Fehler der aus entsprechenden Durchgängen erschlossenen Elongationszeiten Platz finden.

Es sei $u$ die halbe Zeitspanne zwischen zwei entsprechenden Durchgängen durch einen Punkt $x$ und $\tfrac12T'-\delta$ das Mittel der Durchgangszeiten oder die daraus erschlossene Elongationszeit. Die Durchgangszeiten selbst sind also $\tfrac12T'-u-\delta$ und $\tfrac12T'+u-\delta$, und wir haben folglich
\[
\begin{aligned}
x&=p+Ae^{-\epsilon(\tfrac12T'-u-\delta)}\sin n'(\tfrac12T'-u-\delta)\\
x&=p+Ae^{-\epsilon(\tfrac12T'+u-\delta)}\sin n'(\tfrac12T'+u-\delta)
\end{aligned}
\]
woraus wegen $\tfrac12n'T'=\tfrac12\pi$ folgt
\[
e^{2\epsilon u}\cos n'(u+\delta)=\cos n'(u-\delta)
\]
\SourceLeaf{398}und somit
\[
\operatorname{tang}n'\delta=\frac{e^{2\epsilon u}-1}{(e^{2\epsilon u}+1)\operatorname{tang}n'u}
\]

Für $u=\tfrac12T'$ ergibt diese Formel $\delta=0$. Das ist der Fall, in dem die Ruhestellung $p$ selbst für die Durchgänge gewählt ist. Die Annahme eines unendlich kleinen Werts entspricht dagegen dem wirklichen Stillstandspunkt. Die Formel ergibt hier
\[
\operatorname{tang}n'\delta=\frac{\epsilon}{n'}=\operatorname{tang}\varphi
\]
Also $\delta=\frac{\varphi}{n'}=\frac{\varphi T'}{\pi}$, in Übereinstimmung mit dem oben gefundenen Ergebnis.

Schließlich muss man bei abnehmenden Schwingungsbögen auch die Berechnung der Beobachtungen zur Ruhestellung der Nadel ändern. Das macht sich freilich erst bei einer sehr starken Abnahme der Schwingungen bemerkbar.

Die Nadelstellungen $x$, $x'$, die zwei um eine Schwingungsdauer auseinanderliegenden Zeiten $t$, $t+T'$ entsprechen, haben die Werte
\[
\begin{aligned}
x&=p+Ae^{-\epsilon t}\sin n't\\
x'&=p+Ae^{-\epsilon t-\epsilon T'}\sin(n't+n'T')
\end{aligned}
\]
oder, weil $n'T'=\pi$,
\[
x'=p-Ae^{-\epsilon t-\epsilon T'}\sin n't
\]
oder, wenn wir wie oben mit $\theta$ den Bruch bezeichnen, dessen Briggsscher Logarithmus $-\lambda$ und dessen natürlicher Logarithmus daher $\epsilon T'$ ist,
\[
x'=p-\theta Ae^{-\epsilon t}\sin n't
\]

Um $p$ zu finden, darf man also nicht mehr das arithmetische Mittel zwischen $x$ und $x'$ nehmen, sondern muss die Differenz zwischen $x$ und $x$ im Verhältnis von 1 zu $\theta$ aufteilen. Man erhält also
\[
p=\frac{\theta x+x'}{1+\theta}=x+\frac{1}{1+\theta}.(x'-x)=x'-\frac{\theta}{1+\theta}.(x'-x)
\]
Da bei diesen Beobachtungen die Differenz $x'-x$ übrigens immer sehr klein ist, kann man sich die Rechnung erleichtern, indem man statt $\frac{\theta}{1+\theta}$ einen nahe liegenden, durch kleine Zahlen ausdrückbaren Bruch
\SourceLeaf{399}verwendet. So kann man etwa für $\lambda=0.30994$ statt des genaueren Werts $0.3288$ den Näherungswert $\tfrac13$ wählen.

Dabei stellt sich nun die Frage, für welchen Augenblick dieses Ergebnis als gültig anzusehen ist. Wenn die Schwingungsbögen nur sehr langsam abnehmen, nimmt man an, dass das einfache Mittel der Skalenteile dem einfachen Mittel der Zeiten entspricht. Entsprechend könnte es scheinen, als sei bei ungleich aufgeteilter Differenz der Stellungen die Zwischenzeit im selben Verhältnis zu teilen, also die Stellung $x+\frac{x'-x}{1+\theta}$ als für $t+\frac{T'}{1+\theta}$ gültig anzusehen. Das ist aber theoretisch nicht richtig, und eine genauere Erörterung, die in gewöhnlichen Fällen praktisch ganz unerheblich ist, verdient hier vielleicht doch aus theoretischen Gründen ihren Platz.

Offenbar kommt der Gültigkeitszeitpunkt nur insofern in Betracht, als man die magnetische Deklination in der Zwischenzeit zwischen den beiden Aufzeichnungen nicht als konstant ansehen will. Man kann aber immer annehmen, dass sie sich während dieser Zeit gleichförmig ändert, und muss dies auch annehmen, wenn die Rechnung eine bestimmte Grundlage erhalten soll\quad In diesem Fall hat unsere Grundgleichung also die Form
\[
0=\frac{\mathrm{d}\mathrm{d}x}{\mathrm{d}t^2}+nn(x-p-\alpha t)+2\epsilon.\frac{\mathrm{d}x}{\mathrm{d}t}
\]
und ihr vollständiges Integral ist
\[
x=p-\frac{2\alpha\epsilon}{nn}+\alpha t+Ae^{-\epsilon t}\sin n'(t-B)
\]
wenn wie oben $n'$ für $\BareRoot{(nn-\epsilon\epsilon)}$ gesetzt wird. Bezeichnet also $x'$ die Stellung zur Zeit $t+T'$, so erhält man mit $\theta$ in seiner bisherigen Bedeutung
\[
x'=p-\frac{2\alpha\epsilon}{nn}+\alpha t+\alpha T'-\theta Ae^{-\epsilon t}\sin n'(t-B)
\]
und folglich
\[
\frac{\theta x+x'}{1+\theta}=p-\frac{2\alpha\epsilon}{nn}+\alpha t+\frac{\alpha T'}{1+\theta}
\]
Dieses Ergebnis ist demnach die Ruhestellung für die Zeit
\[
t+\frac{T'}{1+\theta}-\frac{2\epsilon}{nn}=t+\frac{T'}{1+\theta}-\frac{\sin2\varphi.T'}{\pi}
\]
Für $\lambda=0.30994$ gilt also das nach der obigen Vorschrift berechnete Ergebnis zur Zeit $=t+0.5337T'$, für $\lambda=0.33570$ dagegen zur Zeit $=t+0.5365T'$.
\SourceLeaf{400}Man sieht also, dass selbst bei so starker Dämpfung der Gültigkeitszeitpunkt nur wenig vom einfachen Mittel der Zeiten abweicht.

Alles bisher Entwickelte beruht auf der Voraussetzung, dass $\epsilon$ kleiner als $n$ ist. Im entgegengesetzten Fall nimmt das Integral der Grundgleichung eine andere Form an. Anstelle des Glieds $Ae^{-\epsilon t}\sin\BareRoot{(nn-\epsilon\epsilon)}.(t-B)$ erhält man, wenn $\epsilon$ größer als $n$ ist, zwei Glieder der Form
\[
Ae^{-(\epsilon+\BareRoot{(\epsilon\epsilon-nn)})t}+Be^{-(\epsilon-\BareRoot{(\epsilon\epsilon-nn)})t}
\]
und wenn $\epsilon=n$ ist, ein Glied der Form
\[
(A+Bt)e^{-\epsilon t}
\]

In beiden Fällen ist die Bewegung also nicht mehr periodisch, und die Stellung nähert sich asymptotisch der Ruhestellung. Für unseren Dämpfer ist $\frac{\epsilon}{n}=0.22152$. Man müsste also einen mehr als $4\tfrac12$-mal so stark wirkenden Dämpfer verwenden, um diese Wirkung zu erzielen. Dazu würde es offenbar nicht genügen, die Metallmenge im selben Verhältnis zu vergrößern, da das zusätzliche Metall außen angebracht werden müsste und die äußeren Schichten des Metallrahmens verhältnismäßig weniger zur Induktionswirkung beitragen als die inneren. Es wäre aber auch nicht ratsam, eine so starke Dämpfung anzuwenden, dass die Bewegung aufhört, periodisch zu sein. Zum einen nähert sich die Stellung der Ruhestellung wieder langsamer, sobald $\epsilon$ den Grenzwert $n$ überschreitet. Zum anderen ginge der wesentliche Vorteil verloren, die Ruhestellung aus zwei beliebigen, um $T'$ auseinanderliegenden Aufzeichnungen bequem berechnen zu können.

%
\clearpage
\fancyhead[L]{\small BEOBACHTUNG VON ABLENKUNGEN.}
\SourceLeaf{401}
\pdfbookmark[0]{Über ein Mittel, die Beobachtung von Ablenkungen zu erleichtern. 1839}{de-ablenkungen-1839}\hypertarget{de-ablenkungen-1839}{}\zlabel{de-ablenkungen-1839}
\begin{center}
{\large ÜBER EIN MITTEL,\par\medskip DIE BEOBACHTUNG VON ABLENKUNGEN ZU ERLEICHTERN.}
\par\medskip
Resultate aus den Beobachtungen des magnetischen Vereins. 1839. II.
\end{center}
\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{1.}{de-ablenkungen-art-1}\centerline{\textbf{1.}}\nobreak\smallskip
Tritt zur erdmagnetischen Kraft eine weitere Kraft hinzu, die stetig auf die Nadel eines Magnetometers wirkt, aber in einer gegen den magnetischen Meridian geneigten Richtung, so nimmt die Nadel eine neue Gleichgewichtsstellung ein. Die Größe der Ablenkung kann zur Messung der Zusatzkraft dienen. Damit sich die Ablenkung messen lässt, muss die neue Gleichgewichtsstellung noch innerhalb der Skala liegen. Kann oder will man den völligen Ruhezustand der Nadel nicht abwarten, dürfen außerdem die noch stattfindenden Schwingungen die Grenzen der Skala nicht überschreiten. War die Nadel in Ruhe, solange der Erdmagnetismus allein auf sie wirkte, und lässt man die Zusatzkraft auf einmal voll wirken, so beginnt die Nadel eine Schwingung, deren Mitte die neue Gleichgewichtsstellung ist. Die vorige Stellung bildet den einen Elongationspunkt, der zweite liegt ebenso weit von der Mitte entfernt auf der gegenüberliegenden Seite. Liegt die neue Gleichgewichtsstellung zwar innerhalb der Skala, aber nahe an ihrer Grenze, so müsste man bei der langsamen Abnahme des Schwingungsbogens ohne künstliche Hilfsmittel lange warten, bis sich dieser Punkt auf diese Weise bestimmen ließe. Dadurch würden aber in allen Fällen schon wegen der stündlichen Änderung der Deklination die Zuverlässigkeit und Brauchbarkeit der Bestimmung stark beeinträchtigt. Fast ganz vereitelt würde die Bestimmung
\expandafter\def\csname HistoricalNoteText404\endcsname{Resultate, 1837. IV. [S. 383. d. B.]}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{#1.}{de-ablenkungen-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}%
\SourceLeaf{402}in Fällen, in denen sich die Stärke der Zusatzkraft schon in kurzer Zeit beträchtlich ändert, wie bei galvanischen Strömen.

\Article{2}
Das folgende einfache Verfahren behebt diesen Nachteil. Man lässt die Zusatzkraft zunächst nur während eines Drittels der Schwingungsdauer wirken. Dann unterbricht man ihre Wirkung für eine ebenso lange Zeit und lässt sie erst danach dauerhaft wirken. Beträgt also etwa die Schwingungsdauer der Magnetometernadel 30 Sekunden und soll die durch einen galvanischen Strom erzeugte Ablenkung gemessen werden, so schließt man den Stromkreis bei einem Sekundenschlag, den man als 0 zählt, öffnet ihn bei $10''$ wieder und schließt ihn schließlich bei $20''$ endgültig. Soll die Ablenkung durch einen Magnetstab erzeugt werden, den man an eine bestimmte Stelle legt, so nähert man sich der zuvor genau und zweckmäßig markierten Stelle mit zunächst senkrecht gehaltenem Magnetstab. Bei $0''$ legt man ihn plötzlich nieder, bei $10''$ richtet man ihn ebenso schnell wieder auf, und bei $20''$ legt man ihn zum zweiten Mal endgültig hin. Das Ergebnis ist, dass sich die Nadel während der ersten 10 Sekunden aus ihrer ursprünglichen Ruhestellung mit zunehmender Geschwindigkeit der Stellung nähert, die der Ablenkung entspricht. Bei $10''$ hat sie genau die Mitte zwischen beiden Stellungen erreicht. Während der zweiten 10 Sekunden durchläuft sie dann die andere Hälfte der Strecke mit verzögerter Bewegung, sodass sie bei 20 Sekunden die neue Stellung erreicht und jede Bewegung verloren haben wird.

Man sieht leicht, dass man die Nadel auf ganz ähnliche Weise von einer ruhenden abgelenkten Stellung in die entgegengesetzte überführen kann, sodass sie dort ohne Bewegung ist. Man lässt dazu die ablenkende Kraft während eines Drittels der Schwingungsdauer in der entgegengesetzten Richtung wirken, dann ebenso lange wieder in der früheren Richtung und wechselt darauf erneut. Bei galvanischen Strömen lässt sich die Richtung mit einem geeigneten Kommutator fast augenblicklich wechseln. Bei ablenkenden Magnetstäben geschieht das durch eine rasche halbe Umdrehung, am bequemsten in der Horizontalen, sodass der Nordpol des Stabs an die Stelle des Südpols kommt.

Schließlich ist klar, dass man die Nadel nach Beobachtung der Ablenkung auf dieselbe Weise wieder im reinen magnetischen Meridian zur Ruhe bringen kann. Man braucht die ablenkende Kraft nur zuerst während eines Drittels der Schwin\SourceLeaf{403}gungsdauer auszusetzen, sie dann noch einmal ebenso lange wirken und schließlich aufhören zu lassen.

\Article{3}
Das beschriebene Verfahren beruht auf der Annahme dass

\textit{erstens} die Nadel so schwingt, dass ihr Abstand von der Mitte der Schwingung, solange diese Mitte selbst nicht verändert wird, dem Sinus eines Winkels proportional bleibt, der sich gleichförmig ändert und während einer Schwingungsdauer um $180^0$ zunimmt, und

\textit{zweitens}, die Zusatzkraft die Schwingungsdauer nicht verändert.

Soweit beide Annahmen nicht \textit{mit absoluter Genauigkeit} gelten und bei der Ausführung weder die Wechsel ganz augenblicklich geschehen noch die vorgeschriebenen Zwischenzeiten absolut genau eingehalten werden können, wird man die Nadel am Ende des Vorgangs tatsächlich selten in vollkommener Ruhe antreffen. Für den praktischen Zweck genügt es aber schon, wenn die verbleibende Bewegung so gering ist, dass man sofort auf die übliche Weise mit der Beobachtung der wahren Gleichgewichtsstellung beginnen kann.

Unter den gegebenen Umständen können diese Annahmen nur sehr wenig von der Wahrheit abweichen. Schon die Anwendbarkeit des Magnetometers setzt voraus, dass die Zusatzkraft nur eine mäßige Ablenkung hervorruft. Dabei gilt das in der ersten Annahme enthaltene Gesetz hinreichend genau, abgesehen von einem Ausnahmefall, der gleich zur Sprache kommt. Die Änderung der Schwingungsdauer durch die ablenkende Kraft ist ganz unmerklich, wenn diese senkrecht zum magnetischen Meridian wirkt, wie es fast immer der Fall ist. Wirkte sie aber auch in einer schrägen Richtung, so bliebe die dadurch bewirkte Änderung der Schwingungsdauer, sofern die Kraft selbst nur ein kleiner Bruchteil der erdmagnetischen Kraft ist, für die kurze Zeit des Vorgangs doch ganz unerheblich.

Nur ein Fall ist auszunehmen, nämlich wenn die Nadel unter dem Einfluss eines Dämpfers schwingt, der den Schwingungsbogen beträchtlich verkleinert. Dann gilt das obige Gesetz nicht mehr, und die genaue Befolgung des beschriebenen Verfahrens würde nicht zum Ziel führen. Auf der anderen Seite ist dann allerdings auch der
\SourceLeaf{404}in Artikel 1 erwähnte Nachteil viel geringer, da ein kräftiger Dämpfer die Nadel von selbst in mäßiger Zeit zur Ruhe bringt. Da das Verfahren in diesem Fall aber nur einer Abänderung bedarf, um denselben Erfolg zu erzielen, und man jeden unnötigen Zeitverlust stets gern vermeiden möchte, lohnt es sich praktisch wie theoretisch. die Frage ganz allgemein zu betrachten.

\Article{4}
Zunächst haben wir folgende allgemeine Aufgabe zu lösen.

Ein Magnetstab schwingt, während die auf ihn wirkenden Kräfte wiederholt verändert werden. Dabei bleiben jedoch die Schwingungsdauer und das logarithmische Dekrement\HistoricalNote{404} unverändert und die Schwingungsbögen klein genug, um Größen dritter Ordnung vernachlässigen zu können. Aus dem anfänglichen Bewegungszustand soll derjenige abgeleitet werden, der nach der letzten Änderung eintritt.

Es sei $T$ die Schwingungsdauer, $\epsilon$ das logarithmische Dekrement, $e$ die Basis der hyperbolischen Logarithmen, $m$ der Modul der Briggsschen Logarithmen und $\pi$ das Verhältnis des Kreisumfangs zum Durchmesser. Man setze
\[
n=\frac{\pi}{T},\qquad \epsilon=\frac{\lambda}{mT}
\]
Unter den obigen Voraussetzungen wird demnach die Stellung $x$ zur Zeit $t$ durch die Formel ausgedrückt
\[
x=p+Ae^{-\epsilon t}\sin(nt-B)
\]
der man auch die Form geben kann
\[
x=p+ae^{-\epsilon t}\cos nt+be^{-\epsilon t}\sin nt
\]
wobei $p$ die Gleichgewichtsstellung bezeichnet und die Koeffizienten $a,b$ so lange konstant bleiben, wie $p$ konstant ist. Daraus ergibt sich die Geschwindigkeit zu
\[
\frac{dx}{dt}=-e^{-\epsilon t}(na\sin nt+\epsilon a\cos nt-nb\cos nt+\epsilon b\sin nt)
\]
oder, wenn man einen Hilfswinkel $\varphi$ so einführt, dass $\frac{\epsilon}{n}=\operatorname{tang}\varphi$ gilt,
\SourceLeaf{405}\[
\frac{dx}{dt}=-\frac{ne^{-\epsilon t}}{\cos\varphi}(a\sin(nt+\varphi)-b\cos(nt+\varphi))
\]
Für $ae^{-\epsilon t}\cos nt+be^{-\epsilon t}\sin nt$ schreiben wir $u$, sodass $x=p+u$ gilt.

Nun seien $t',t'',t'''$ die bestimmten Werte von $t$, zu denen die wirkende Kraft geändert wird. Ferner seien die bestimmten Werte von $p,a,b$ in den verschiedenen Zeitabschnitten die folgenden
\[
\begin{array}{lll}
p^0,\ a^0,\ b^0&\text{vor}&t'\\
p',\ a',\ b'&\text{von}&t'\ \text{bis}\ t''\\
p'',\ a'',\ b''&\text{von}&t''\ \text{bis}\ t'''\\
p''',\ a''',\ b'''&\text{nach}&t'''
\end{array}
\]
Schließlich gehe der allgemeine Ausdruck für $u$, wenn man für $a$ und $b$ die bestimmten Werte einsetzt, in $u^0,u',u'',u'''$ über, sodass vor dem ersten Wechsel $x=p^0+u^0$ gilt, von da bis zum zweiten $x=p'+u'$ und so weiter.

Da der Augenblick $t'$ zugleich der letzte des ersten Zeitabschnitts und der erste des folgenden ist, müssen für $t=t'$ sowohl $x$ als auch $\frac{dx}{dt}$ denselben Wert erhalten, ob man nun in den obigen allgemeinen Ausdrücken für $p,a,b$ die Werte $p^0,a^0,b^0$ oder $p',a',b'$ einsetzt.

Also gilt
\[
\begin{aligned}
0&=p'-p^0+(a'-a^0)e^{-\epsilon t'}\cos nt'+(b'-b^0)e^{-\epsilon t'}\sin nt'\\
0&=(a'-a^0)\sin(nt'+\varphi)-(b'-b^0)\cos(nt'+\varphi)
\end{aligned}
\]
woraus man leicht ableitet
\[
\begin{aligned}
a'-a^0&=-\frac{p'-p^0}{\cos\varphi}.e^{\epsilon t'}\cos(nt'+\varphi)\\
b'-b^0&=-\frac{p'-p^0}{\cos\varphi}.e^{\epsilon t'}\sin(nt'+\varphi)
\end{aligned}
\]
und daraus
\[
u'=u^0-\frac{p'-p^0}{\cos\varphi}.e^{-\epsilon(t-t')}\cos(n(t-t')-\varphi)
\]
Auf dieselbe Weise erhält man
\[
\begin{aligned}
u''&=u'-\frac{p''-p'}{\cos\varphi}.e^{-\epsilon(t-t'')}\cos(n(t-t'')-\varphi)\\
u'''&=u''-\frac{p'''-p''}{\cos\varphi}.e^{-\epsilon(t-t''')}\cos(n(t-t''')-\varphi)
\end{aligned}
\]
und so weiter, wenn sich die bewegenden Kräfte noch öfter ändern.

\SourceLeaf{406}So bestimmt der anfängliche Bewegungszustand jeden nachfolgenden.

\Article{5}
Für den hier untersuchten Fall ist $p''=p^0$ und $p'''=p'$ zu setzen. Dadurch erhält man
\[
\begin{aligned}
u'''={}&u^0-\frac{p'-p^0}{\cos\varphi}.e^{-\epsilon t}.\\
&.\{e^{\epsilon t'}\cos(n(t-t')-\varphi)-e^{\epsilon t''}\cos(n(t-t'')-\varphi)\\
&\qquad+e^{\epsilon t'''}\cos(n(t-t''')-\varphi)\}
\end{aligned}
\]
Setzt man
\[
\begin{aligned}
e^{-\epsilon(t''-t')}\cos n(t''-t')-1+e^{\epsilon(t'''-t'')}\cos n(t'''-t'')&=f\\
e^{-\epsilon(t''-t')}\sin n(t''-t')\phantom{-1}{}-e^{\epsilon(t'''-t'')}\sin n(t'''-t'')&=g
\end{aligned}
\]
so geht diese Formel über in
\[
\begin{aligned}
u'''={}&u^0-\frac{p'-p^0}{\cos\varphi}.e^{-\epsilon(t-t'')}.\{f\cos(n(t-t'')-\varphi)\\
&\qquad-g\sin(n(t-t'')-\varphi)\}
\end{aligned}
\]
Daraus folgt, dass, wenn die Zwischenzeiten $t''-t',t'''-t''$ so bestimmt sind, dass $f=0$ und $g=0$ gilt, allgemein
\[
u'''=u^0
\]
oder $a'''=a^0,b'''=b^0$ gilt.

War also die Nadel vor den Wechseln in $p^0$ in Ruhe, so wird sie nach ihnen in $p'$ in Ruhe sein. Im entgegengesetzten Fall hat die Nadel nach den drei Wechseln in jedem Augenblick genau dieselbe Geschwindigkeit und dieselbe Stellung zum Mittelpunkt ihrer Bewegung $p'$, die sie im selben Augenblick relativ zu $p^0$ hätte, wenn sie ihre ursprüngliche Bewegung ungestört fortgesetzt hätte. Mit einem Wort, nur der Mittelpunkt der Bewegung wird versetzt, und die Bewegung selbst wird überhaupt nicht verändert.

\Article{6}
Es bleibt noch, die Zwischenzeiten so zu bestimmen, dass die Gleichungen $f=0,g=0$ erfüllt sind. Setzt man
\SourceLeaf{407}\[
t''-t'=qT,\qquad t'''-t''=rT
\]
und erinnert sich daran, dass $e=10^m$, so lauten diese Gleichungen
\[
\begin{aligned}
10^{-q\lambda}\cos q\pi+10^{r\lambda}\cos r\pi&=1\\
10^{-q\lambda}\sin q\pi&=10^{r\lambda}\sin r\pi
\end{aligned}
\]
Nimmt der Schwingungsbogen unmerklich ab, so muss man also $\cos q\pi+\cos r\pi=1$ und $\sin q\pi=\sin r\pi$ setzen, und damit
\[
q\pi=r\pi=60^0\ \text{oder}\ =\tfrac{1}{3}\pi,\quad\text{und}\quad t''-t'=t'''-t''=\tfrac{1}{3}T
\]
wie schon in Artikel 2 bemerkt wurde. Bei einem merklichen logarithmischen Dekrement sind diese Gleichungen dagegen auf indirektem Weg zu lösen. Man kann der Rechnung die folgende Form geben.

Aus der Verbindung der Gleichungen folgt
\[
\begin{gathered}
\operatorname{tang}r\pi=\frac{\sin q\pi}{10^{q\lambda}-\cos q\pi},\qquad
10^{2r\lambda}=1-2.10^{-q\lambda}\cos q\pi+10^{-2q\lambda}
\end{gathered}
\]
Durch Elimination von $r$ erhält man also die Gleichung mit einer unbekannten Größe
\[
\frac{\pi}{2\lambda}\log(1-2.10^{-q\lambda}\cos q\pi+10^{-2q\lambda})=\operatorname{Arc.\,tang}\frac{\sin q\pi}{10^{q\lambda}-\cos q\pi}
\]
wobei der Briggssche Logarithmus gemeint ist. Ist diese Gleichung erfüllt, so hat man offenbar zugleich den Wert von $r$.

\Article{7}
Um denen, die das beschriebene Verfahren mit einem Dämpfer ausführen wollen, die im vorigen Artikel erklärte Rechnung zu ersparen, teile ich hier eine im Voraus berechnete Tafel mit. Aus ihr lässt sich für jedes logarithmische Dekrement das Verhältnis der beiden Zwischenzeiten zur Schwingungsdauer sofort ablesen. Man sieht daraus, dass mit zunehmendem logarithmischem Dekrement die erste Zwischenzeit immer größer, die zweite immer kleiner wird. Ihre Summe ist zwar nur für $\lambda=0$ genau gleich zwei Dritteln der Schwingungsdauer, weicht aber viel langsamer davon ab. Dass es bei der praktischen Anwendung genügt, etwa nur die ersten Dezimalstellen der Werte von $q$ und $r$ zu berücksichtigen, braucht kaum erwähnt zu werden.

\Needspace{400pt}\SourceLeaf{408}\begin{center}\textit{\textbf{Tafel.}}\end{center}
\begingroup\fontsize{9}{11}\selectfont
\begin{center}
\begin{tabular}{c|c|c||c|c|c}
$\lambda$&$q$&$r$&$\lambda$&$q$&$r$\\\hline
0&0.33333&0.33333&0.30&0.45921&0.21406\\
0.01&0.33757&0.32911&0.31&0.46322&0.21048\\
0.02&0.34181&0.32489&0.32&0.46721&0.20694\\
0.03&0.34606&0.32068&0.33&0.47118&0.20343\\
0.04&0.35031&0.31648&0.34&0.47513&0.19996\\
0.05&0.35456&0.31229&0.35&0.47906&0.19652\\[3pt]
0.06&0.35882&0.30812&0.36&0.48297&0.19311\\
0.07&0.36308&0.30395&0.37&0.48685&0.18975\\
0.08&0.36734&0.29981&0.38&0.49071&0.18641\\
0.09&0.37160&0.29568&0.39&0.49454&0.18311\\
0.10&0.37585&0.29156&0.40&0.49835&0.17985\\[3pt]
0.11&0.38011&0.28746&0.41&0.50214&0.17663\\
0.12&0.38436&0.28338&0.42&0.50590&0.17344\\
0.13&0.38861&0.27932&0.43&0.50963&0.17029\\
0.14&0.39285&0.27528&0.44&0.51334&0.16718\\
0.15&0.39708&0.27126&0.45&0.51702&0.16411\\[3pt]
0.16&0.40131&0.26727&0.46&0.52067&0.16107\\
0.17&0.40552&0.26329&0.47&0.52430&0.15808\\
0.18&0.40973&0.25934&0.48&0.52790&0.15512\\
0.19&0.41393&0.25542&0.49&0.53147&0.15220\\
0.20&0.41812&0.25152&0.50&0.53501&0.14931\\[3pt]
0.21&0.42230&0.24764&0.51&0.53852&0.14647\\
0.22&0.42646&0.24379&0.52&0.54201&0.14367\\
0.23&0.43061&0.23997&0.53&0.54546&0.14090\\
0.24&0.43474&0.23618&0.54&0.54889&0.13817\\
0.25&0.43886&0.23242&0.55&0.55229&0.13548\\[3pt]
0.26&0.44297&0.22868&0.56&0.55566&0.13283\\
0.27&0.44705&0.22498&0.57&0.55900&0.13022\\
0.28&0.45112&0.22131&0.58&0.56231&0.12765\\
0.29&0.45517&0.21767&0.59&0.56559&0.12511\\
0.30&0.45921&0.21406&0.60&0.56884&0.12261
\end{tabular}
\end{center}\endgroup

\Article{8}
Die unserer Theorie zugrunde liegende Annahme, dass die drei Wechsel augenblicklich geschehen, trifft bei der tatsächlichen Ausführung des Verfahrens niemals in aller Genauigkeit zu, obwohl man bei Ablenkungen durch galvanische Ströme die für jeden Wechsel nötige Zeit als unmerklich betrachten kann. Bei Ablenkungen durch Magnetstäbe ist diese Zeit dagegen je nach Größe und Gewicht der Stäbe mehr oder weniger beträchtlich. Bei fünfundzwanzigpfündigen Stäben braucht man für einen Wechsel stets mehrere Sekunden, besonders wenn es um einen Wechsel zwischen zwei entgegengesetzten La\SourceLeaf{409}gen geht und nicht um einen zwischen senkrechter und waagerechter Lage. Für diesen Fall, der tatsächlich bei Weitem der wichtigste und häufigste ist, lässt sich der Vorgang aber leicht so einrichten, dass das Ergebnis kaum merklich beeinträchtigt wird. Man muss nur darauf achten, dass der zweite und dritte Wechsel auf dieselbe Weise wie der erste geschehen, also auch gleich lange dauern, und dass man diese Zeit von den sonst nötigen Zwischenzeiten abzieht. Beträgt zum Beispiel (wie in \textit{Res.} 1837. IV.) [S. 390. d. B.] das logarithmische Dekrement 0.33570 und die Schwingungsdauer $21''21439$, so ergibt die obige Tafel für die erste Zwischenzeit $=10''04$ und für die zweite $=4''27$. Stellt sich nun heraus, dass man zur Ausführung eines Wechsels drei Sekunden braucht, so \textit{beginnt} man den ersten Wechsel bei $0''$. Von $3''$ bis $10''$. bleibt der Stab in der neuen Lage. Durch den bei $10''$ \textit{beginnenden} neuen Wechsel ist der Stab bei $13''$ in die erste Lage zurückgebracht. Dort bleibt er nur $1\tfrac{1}{4}$ Sekunden liegen, worauf der dritte Wechsel beginnt, sodass der ganze Vorgang erst bei $17\tfrac{1}{4}$ Sekunden abgeschlossen ist. Eine ausführlichere Untersuchung, die hier aus Platzgründen übergangen werden muss, ergibt nämlich, dass, wenn $p^0$ in $p'$ allmählich übergeht statt sprunghaft, ebenso beim zweiten Wechsel $p'$ in $p^0$ und beim dritten wieder $p^0$ in $p'$, das Ergebnis ganz so bleibt, wie es am Schluss von Artikel 5 angegeben ist. Dazu müssen nur die drei Übergangszeiten gleich lang sein, die drei Übergänge selbst in ähnlichen Stufenfolgen verlaufen und die berechneten Zwischenzeiten $qT,rT$ auf die Anfangszeitpunkte der Wechsel bezogen oder, was dasselbe ist, die beiden ersten Übergangszeiten in sie eingerechnet werden.

%
\clearpage
\fancyhead[L]{\small KONSTANTEN DES BIFILARMAGNETOMETERS.}
\SourceLeaf{410}\pdfbookmark[0]{Zur Bestimmung der Konstanten des Bifilarmagnetometers.}{de-bifilarconstanten-title}\hypertarget{de-bifilarconstanten-title}{}\zlabel{de-bifilarconstanten-title}
\begin{center}
{\Large\bfseries ZUR BESTIMMUNG\par\medskip DER KONSTANTEN DES BIFILARMAGNETOMETERS.}
\par\bigskip
Resultate aus den Beobachtungen des magnetischen Vereins. 1840. I.
\end{center}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{#1.}{de-bifilarconstanten-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}%
\Article{1}
Zum richtigen und sicheren Gebrauch des Bifilarmagnetometers muss man die Zahlenwerte gewisser Größen kennen. Sie beziehen sich auf Verhältnisse der Teile des Apparats, die unter bestimmten Bedingungen als konstant betrachtet werden können. Von diesen wesentlichen Größen hängen die Gleichgewichtslagen und Schwingungszeiten ab, die bei verschiedenen Stellungen der beweglichen Teile zu beobachten sind. Es handelt sich um vier Größen.

1) Die Stellung, die der Index der Spiegelalhidade haben muss, damit die Normale zum Spiegel und die optische Achse des Beobachtungsfernrohrs in derselben Vertikalebene liegen, wenn die beiden Aufhängungsdrähte in einer Vertikalebene liegen. Diese Stellung soll mit $P$ bezeichnet werden, wobei die reflektierende Fläche des Spiegels dem Fernrohr zugekehrt ist.

2) Die Stellung, die man bei eben dieser Lage der Aufhängungsdrähte dem Index des Schiffchens geben muss, damit die magnetische Achse des Magnetstabs in ihrer natürlichen Lage im magnetischen Meridian liegt. Ich bezeichne diese Stellung mit $Q$.

Es versteht sich, dass man, wenn jede der beiden Alhidaden mehr als einen Index hat, immer einen davon nach Belieben als Hauptindex wählen muss.

3) Das Verhältnis der magnetischen Richtkraft zu der aus der Art der Aufhängung entstehenden Richtkraft. Diese letztere kann statische Richtkraft heißen. Das Verhältnis soll durch $R:1$ ausgedrückt werden.

\SourceLeaf{411}4) Die statische Schwingungsdauer des Apparats, also diejenige, die sich allein aus der Art der Aufhängung ergeben würde, ohne Einwirkung des Erdmagnetismus auf den Magnetstab. Ich bezeichne das Quadrat dieser Schwingungsdauer mit $S$.

Daraus geht hervor, dass $\frac{S}{R}$ das Quadrat der rein magnetischen Schwingungsdauer ausdrückt, also derjenigen, die sich bei der Aufhängung des Apparats an einem einzigen Faden ohne Torsion ergeben würde.

\Article{2}
Zunächst ist herzuleiten, wie die unmittelbaren Ablesungen am Bifilarmagnetometer mit der Stellung der beiden Alhidaden und diesen vier Größen zusammenhängen.

Steht die Spiegelalhidade auf $A$ und die Alhidade des Schiffchens auf $B$, so bezeichne $t$ die Schwingungsdauer und $p$ den in Bogenteile umgerechneten Abstand des zur Gleichgewichtslage gehörenden Skalenteils von dem Punkt der Skala, der mit der optischen Achse des Beobachtungsfernrohrs in derselben Vertikalebene liegt. Dieser Punkt ist durch den von der Mitte des Objektivs herabhängenden Lotfaden gekennzeichnet. Um die Richtungen eindeutig festzulegen, nehme ich an, dass die Teilungen am Kreis und an der Skala von links nach rechts verlaufen, und rechne $p$ positiv, wenn die am Fadenkreuz des Fernrohrs beobachtete Zahl größer ist als die Zahl am Lotfaden. In dieser Gleichgewichtslage ist das Bifilarmagnetometer also um $A-P-p$ rückwärts, das heißt von rechts nach links, gegenüber der Lage gedreht, in der die Aufhängungsdrähte parallel waren. Anders gesagt ist $A-P-p$ der Winkel zwischen der Geraden durch die beiden unteren Enden der Aufhängungsdrähte und einer Parallelen zu der Geraden, die ihre beiden oberen Enden verbindet. Das durch die Aufhängung hervorgebrachte Drehmoment ist dem Sinus dieses Winkels zwar nicht vollkommen, aber für die praktische Anwendung hinreichend genau proportional. Wir setzen es $=D\sin(A-P-p)$, wobei $D$ die statische Richtkraft bezeichnet. Positive Werte des Drehmoments beziehen sich auf eine Drehung von links nach rechts.

In derselben Lage des Apparats bildet die magnetische Achse des Magnetstabs mit dem magnetischen Meridian den von rechts nach links ge%
\expandafter\def\csname HistoricalNoteText416\endcsname{An der Nadel eines Kompasses auf einer 1709 angefertigten Sonnenuhr der hiesigen Sternwarte ließ sich der Magnetismus 1841 durch erneutes Bestreichen bis zur Sättigung nur auf das Dreifache steigern, bei einer anderen von 1603 nur auf das Fünffache. Unter der sehr wahrscheinlichen Voraussetzung, dass beide seit ihrer Herstellung nie neu bestrichen worden waren, und wenn man zugleich annimmt, dass sie ursprünglich bis zur Sättigung magnetisiert waren und die Kraft allmählich in geometrischer Folge abgenommen hat, beträgt der jährliche Verlust bei der ersten $\frac{1}{120}$, bei der zweiten $\frac{1}{150}$. Er ist noch kleiner, falls die ursprüngliche Magnetisierung die Sättigung nicht erreicht hatte.}%
\SourceLeaf{412}zählten Winkel $A-P-p-B+Q$. Das Drehmoment, das aus der Einwirkung des Erdmagnetismus auf den Magnetstab entsteht und von links nach rechts positiv gerechnet wird, ist $=RD\sin(A-P-p-B+Q)$. Damit haben wir die Gleichung (1)
\[
0=\sin(A-P-p)+R\sin(A-P-p-B+Q)
\]
Dreht man den ganzen Apparat aus der Gleichgewichtslage um den Winkel $z$ von rechts nach links, so wirkt im entgegengesetzten Sinn das Drehmoment
\[
D\sin(z+A-P-p)+DR\sin(z+A-P-p-B+Q)
\]
Entwickelt man die beiden Sinusausdrücke und berücksichtigt Gleichung (1), so ergibt sich
\[
D\sin z(\cos(A-P-p)+R\cos(A-P-p-B+Q))
\]
Dieser Ausdruck ist also dem Sinus von $z$ proportional. Man muss daher
\[
D(\cos(A-P-p)+R\cos(A-P-p-B+Q))
\]
als die Richtkraft ansehen, die sich aus der Verbindung der statischen und der magnetischen Richtkraft ergibt, und wir haben daher (2)
\[
\frac{S}{tt}=\cos(A-P-p)+R\cos(A-P-p-B+Q)
\]
Quadriert man in den beiden Gleichungen (1), (2) jeweils beide Seiten und addiert sie, so findet man (3)
\[
\frac{SS}{t^4}=1+2R\cos(Q-B)+RR
\]
Bezeichnet man mit $e$ die Basis der hyperbolischen Logarithmen und mit $i$ die imaginäre Einheit $\BareRoot{-1}$, so lassen sich die beiden Gleichungen (1), (2) bequem zu einer Gleichung zusammenfassen
\[
\frac{S}{tt}=e^{i(A-P-p)}+Re^{i(A-P-p-B+Q)}
\]
oder noch einfacher zur folgenden Gleichung (4)
\[
1=\frac{S}{tt}e^{i(P+p-A)}-Re^{i(Q-B)}
\]
\SourceLeaf{413}die die beiden Gleichungen
\[
\begin{gathered}
1=\frac{S}{tt}\cos(P+p-A)-R\cos(Q-B)\\
\frac{S}{tt}\sin(P+p-A)=R\sin(Q-B)
\end{gathered}
\]
umfasst.

Für die natürliche Lage, in der $Q=B$ gilt, ergibt sich
\[
tt=\frac{S}{1+R}
\]
für die umgekehrte dagegen, in der $Q=B+180^0$ gilt,
\[
tt=\frac{S}{1-R}
\]

\Article{3}
Die transversale Stellung im engeren Sinn erfordert, dass
\[
A-P-p-B+Q=\pm90^0
\]
gilt, wobei das obere Zeichen für den Fall steht, dass der Nordpol des Magnetstabs westlich des magnetischen Meridians liegen soll, das untere für die östliche Lage. Nach (1) ergibt sich also
\[
\sin(A-P-p)=\mp R
\]
Bezeichnet man demnach mit $\varphi$ den spitzen Winkel, dessen Sinus $=R$ ist, so gilt für die westliche Stellung des Nordpols
\[
A=P+p-\varphi,\quad B=Q-\varphi-90^0
\]
für die östliche dagegen
\[
A=P+p+\varphi,\quad B=Q+\varphi+90^0
\]
Damit die Gleichgewichtslage dem durch den Lotfaden bezeichneten Skalenpunkt selbst entspricht, muss man die Spiegelalhidade im ersten Fall auf $P-\varphi$ und im zweiten auf $P+\varphi$ einstellen.

Für die zur Transversalstellung gehörende Schwingungsdauer ergibt Formel (2) sofort
\SourceLeaf{414}\[
\frac{S}{tt}=\cos\varphi
\]
oder
\[
tt=\frac{S}{\BareRoot{(1-RR)}}
\]
Die Schwingungsdauer in der Transversalstellung ist demnach das geometrische Mittel der Schwingungszeiten in der natürlichen und der umgekehrten Stellung.

\Article{4}
Um klar zu erkennen, inwieweit die Größen veränderlich sind, müssen wir sie auf ihren Ursprung zurückführen.

Die Winkel $P$ und $Q$ setzen sich jeweils aus drei Teilen zusammen. Der erste Teil von $P$ ist der Winkel zwischen dem Radius zum Nullpunkt des Kreises und der Geraden, die die beiden unteren Enden der Aufhängungsdrähte verbindet. Der zweite ist der Winkel zwischen der Geraden, die die beiden oberen Enden der Aufhängungsdrähte verbindet, und der optischen Achse des Fernrohrs (oder vielmehr zwischen den Projektionen dieser Geraden auf eine Horizontalebene, was auch bei allen anderen Winkelschenkeln stillschweigend vorausgesetzt wird, die nicht selbst horizontal sind oder sich nicht unmittelbar schneiden). Der dritte ist der Winkel zwischen der Normalen zum Spiegel und dem Radius zum Hauptindex der Spiegelalhidade.

Der erste Teil von $Q$ stimmt mit dem ersten Teil von $P$ überein. Der zweite ist der Winkel zwischen der Geraden, die die beiden oberen Enden der Aufhängungsdrähte verbindet, und dem magnetischen Meridian. Der dritte ist der Winkel zwischen der magnetischen Achse des im Schiffchen liegenden Magnetstabs und dem Radius zum Hauptindex der Alhidade des Schiffchens.

Alle diese fünf Winkel sind von links nach rechts zu zählen. Aus dieser Zerlegung geht hervor, dass $P$ ganz unveränderlich bleibt, solange die Aufhängung des Instruments, die Verbindung des Spiegels mit seiner Alhidade und die Stellung des Beobachtungsfernrohrs unverrückt bleiben. Wegen seines zweiten Bestandteils erfährt $Q$ aber genau dieselben Änderungen wie die magnetische Deklination, wobei Änderungen von links nach rechts als positiv gelten.

\SourceLeaf{415}Die statische Richtkraft wird durch die Formel
\[
D=\frac{fgG}{4h}
\]
ausgedrückt, wobei $G$ das Gewicht des Apparats (also die mit der Schwerkraft multiplizierte Masse), $f$ den Abstand der Aufhängungsdrähte an den unteren Enden, $g$ ihren Abstand an den oberen Enden und $h$ die Höhe der oberen Befestigung über der unteren bezeichnet. Das gilt zumindest, wenn man die geringe Vergrößerung außer Betracht lässt, die diese Kraft noch durch den Widerstand der einzelnen Aufhängungsdrähte gegen Torsion erfährt. Das kann man hier ohne Weiteres tun, da es zunächst nur um die Veränderlichkeit der gesamten Kraft geht. Bezeichnet man noch das Trägheitsmoment bezüglich der vertikalen Drehachse mit $K$, so ergibt sich mit $\pi$ in der üblichen Bedeutung
\[
S=\frac{\pi\pi K}{D}=\frac{4\pi\pi hK}{fgG}
\]
Es ist nun klar, dass sich die einzelnen Faktoren $f,g,h,K$ infolge von Temperaturänderungen ändern. Diese Änderungen sind teils an sich sehr gering, teils gleichen sie sich, wie weiter unten gezeigt wird, im Wert von $S$ fast vollständig aus. Der Unterschied, der sich aus ungleichem Gewichtsverlust bei ungleicher Luftdichte ergibt, kann als ganz unmerklich gelten.

Die magnetische Richtkraft ist $=TM$, wenn $T$ die Intensität der horizontalen Komponente des Erdmagnetismus und $M$ das magnetische Moment des Magnetstabs bezeichnet. Wir haben demnach
\[
R=\frac{TM}{D}=\frac{4TMh}{fgG}=\frac{STM}{\pi\pi K}
\]

Die Veränderlichkeit von $R$ hat also drei Ursachen.

Erstens die ständige Veränderlichkeit von $T$. Zweitens die Veränderlichkeit der Temperatur, die sowohl die linearen Größen $f,g,h$ als auch den Stabmagnetismus $M$ beeinflusst. Drittens die Veränderlichkeit von $M$ unabhängig von der jeweiligen Temperatur.

Über die dritte Ursache wissen wir bisher noch recht wenig. Bei den im 2. Band der \textit{Resultate} mitgeteilten Versuchen von Professor \textsc{Weber} wurde der durch künstliche Erwärmung erlittene Verlust durch die anschließende Abkühlung niemals vollständig ausgeglichen.
\SourceLeaf{416}Nach Wiederherstellung der anfänglichen Temperatur blieb ein beträchtlicher dauerhafter Verlust. Andererseits zeigt die Erfahrung, dass Magnetnadeln trotz der täglichen und jährlichen Temperaturwechsel ohne erneutes Bestreichen viele Jahre lang einen beträchtlichen Grad an Magnetismus behalten. Daraus muss man auf einen äußerst langsamen fortschreitenden Verlust schließen\HistoricalNote{416}. Es wäre sehr wichtig, die Bedingungen genau zu kennen, unter denen der Temperaturwechsel den kleinstmöglichen dauerhaften Kraftverlust bewirkt. Außer auf die Beschaffenheit und Härtung des Stahls und eine starke anfängliche Magnetisierung kommt es wahrscheinlich vor allem darauf an, dass seit dieser Magnetisierung eine gewisse Zeit vergangen ist, dass die Temperaturänderungen bestimmte Grenzen einhalten und dass sie immer nur sehr langsam und allmählich erfolgen. Unter diesen Bedingungen dürfte man den magnetischen Zustand eines Magnetstabs (wenn wir damit sein auf eine bestimmte Normaltemperatur reduziertes magnetisches Moment bezeichnen) für eine mäßige Zeit, etwa einige Tage, als konstant betrachten. Wird nach längerer Zeit eine deutliche Abnahme festgestellt, darf man für die Zwischenzeit eine stetige Abnahme in geometrischer Folge zugrunde legen. Die Ausführung des einfallsreichen Vorschlags von Professor \textsc{Weber} in dem weiter unten folgenden Aufsatz scheint besonders geeignet, Licht in diese interessante Frage zu bringen.

\Article{5}
Damit die Aufgabe, die Zahlenwerte der Größen eines Bifilarmagnetometers durch Versuche zu bestimmen, eine genaue Bedeutung erhält, verstehen wir unter den gesuchten Werten der veränderlichen Größen diejenigen, die sich auf eine bestimmte Deklination, eine bestimmte horizontale Intensität, eine bestimmte Temperatur und den magnetischen Zustand des
\SourceLeaf{417}Magnetstabs zur Zeit dieser Versuche beziehen. Änderungen, die der Stab nach längerer Zwischenzeit erfahren kann, kommen dabei also gar nicht in Betracht. Wir bezeichnen diese Normalwerte der veränderlichen Größen mit $Q^0,R^0,S^0$ (da $P$ schon für sich konstant ist) und setzen allgemein
\[
Q=Q^0+q,\quad R=rR^0,\quad S=sS^0
\]
Entsprechend mögen $f^0,g^0,h^0,K^0,T^0,M^0$ die Normalwerte der veränderlichen Größen $f,g,h,K,T,M$ bezeichnen. Damit haben wir sofort
\[
s=\frac{f^0g^0hK}{fgh^0K^0},\qquad r=\frac{f^0g^0hMT}{fgh^0M^0T^0}
\]

Um bei der Bestimmung der Größen die Änderungen der Richtung und Stärke der erdmagnetischen Kraft während der dazu nötigen Vorgänge berücksichtigen zu können, muss natürlich ein Hilfsapparat zur Verfügung stehen, am besten ein Unifilarmagnetometer, an dem man Schwingungsdauer und Stellung zugleich beobachtet. Dieses Hilfsmagnetometer dient auch dazu, die zu wählende Normaldeklination und Normalintensität nachweisbar zu machen. Dazu lässt man zunächst die erste einem bestimmten Skalenpunkt und die zweite einer bestimmten Schwingungsdauer bei der Normaltemperatur entsprechen. Damit hat man es auch in der Hand, beide Normalgrößen nach bekannten Methoden in absoluten Maßen auszudrücken. Danach ist $q$ unmittelbar die in Bogenteile umgerechnete Differenz der am Hilfsmagnetometer beobachteten Stellung gegenüber der Normalstellung. Bezeichnet man ferner die Größen, die am Bifilarmagnetometer $M,K,t$ heißen, am Hilfsmagnetometer mit $m,k,\theta$ und ihre Normalwerte mit $m^0,k^0,\theta^0$, so ergibt sich
\[
\frac{\theta\theta}{\theta^0\theta^0}=\frac{km^0T^0}{k^0mT}
\]
und folglich
\[
r=\frac{f^0g^0hkm^0M\theta^0\theta^0}{fgh^0k^0mM^0\theta\theta}=\frac{skK^0m^0M\theta^0\theta^0}{k^0KmM^0\theta\theta}
\]

Von den sieben Faktoren $\frac{f^0}{f},\frac{g^0}{g},\frac{h}{h^0},\frac{k}{k^0},\frac{K^0}{K},\frac{m^0}{m},\frac{M}{M^0}$ in den Ausdrücken für $s$ und $r$ sind die ersten fünf aus der temperaturbedingten Ausdehnung der betreffenden Metalle zu berechnen, die beiden letzten dagegen nach der besten verfügbaren Kenntnis vom Einfluss der Tem\SourceLeaf{418}peratur auf den Stabmagnetismus. Dabei wird das, was wir den magnetischen Zustand genannt haben, bei beiden Magnetstäben während der hier betrachteten Vorgänge als konstant angesehen. Zu dieser Rechnung fügen wir noch einige Ausführungen hinzu.

Wir wählen den Gefrierpunkt als Normaltemperatur und bezeichnen mit $c$ und $c'$ die Temperatur im Kasten des Bifilar- und des Hilfsmagnetometers, mit $c''$ die Temperatur an der oberen Befestigung der Aufhängungsdrähte des ersteren. Für eine Temperaturzunahme um ein Grad bezeichnen wir ferner die Ausdehnung des Stahls mit $\alpha$, die des Messings mit $\beta$ und die Abnahme des Stabmagnetismus für die Stäbe der beiden Apparate mit $\gamma$ und $\gamma'$. Da die Änderung des Trägheitsmoments der beiden Apparate zum weitaus größten Teil von der Ausdehnung der Magnetstäbe selbst herrührt, kann man ohne Bedenken
\[
\frac{K}{K^0}=(1+\alpha c)^2,\qquad \frac{k}{k^0}=(1+\alpha c')^2
\]
setzen. Für die Ausdehnung der Aufhängungsdrähte kann man, wenn sie wie beim hiesigen Apparat aus Stahl bestehen, denselben Koeffizienten $\alpha$ beibehalten und für ihre Temperatur $\tfrac{1}{2}(c+c'')$ annehmen, sodass
\[
\frac{h}{h^0}=1+\tfrac{1}{2}\alpha(c+c'')
\]
gilt. Wir haben somit (1)
\[
s=\frac{(1+\alpha c)^2(1+\tfrac{1}{2}\alpha(c+c''))}{(1+\beta c)(1+\beta c'')}
\]
wofür man auch mit hinreichender Genauigkeit
\[
s=1+(3\alpha-2\beta)c-(\beta-\tfrac{1}{2}\alpha)(c''-c)
\]
setzen kann. Da nun der Erfahrung zufolge sehr nahe $\beta=\tfrac{3}{2}\alpha$ gilt, ergibt sich in sehr guter Annäherung (2)
\[
s=1-\alpha(c''-c)
\]
d i. die Änderung der Größe $S$ hängt nur vom Unterschied zwischen der unteren und der oberen Temperatur ab, sodass $S$ in der Regel als ganz konstant angesehen werden kann.

Wir haben ferner (3)
\[
r=\frac{s\theta^0\theta^0}{\theta\theta}.\frac{1-\gamma c}{1-\gamma'c'}.\left(\frac{1+\alpha c'}{1+\alpha c}\right)^2
\]
\SourceLeaf{419}oder, wenn sich die Temperaturänderungen auf beide Stäbe gleich auswirken, das heißt, wenn $\gamma'=\gamma$ gilt, mit hinreichender Genauigkeit,
\[
r=\frac{s\theta^0\theta^0}{\theta\theta}(1+(\gamma+2\alpha)(c'-c))
\]
oder nach (2) ebenso genau (4)
\[
r=\frac{\theta^0\theta^0}{\theta\theta}(1+(\gamma+2\alpha)(c'-c)-\alpha(c''-c))
\]

Schließlich ist noch zu beachten, dass man aus den Vergleichsbeobachtungen am Unifilarmagnetometer keinen für einen bestimmten Augenblick geltenden Wert von $\frac{T}{T^0}$ ableiten kann, sondern nur den Mittelwert über die ganze Zeit, die die Schwingungsbeobachtungen umfassen. Es versteht sich also von selbst, dass sich auch alle anderen Größen, mit denen diese Schwingungsbeobachtungen als gleichzeitig unmittelbar oder mittelbar verbunden werden sollen, als Mittelwerte auf denselben Zeitraum beziehen müssen.

\Article{6}
Die einfachste Art, die vier Größen zu bestimmen, ist die folgende.

Bei beliebiger Stellung des Schiffchens legt man statt des Magnetstabs einen nichtmagnetischen Stab von ungefähr gleichem Gewicht hinein. Den Spiegel stellt man so ein, dass in der Gleichgewichtslage das Bild irgendeines Skalenpunkts auf dem Fadenkreuz des Beobachtungsfernrohrs erscheint. Nimmt man $A$ und $p$ in der obigen Bedeutung, so ergibt sich $P=A-p$. Um das Ergebnis von einer sehr genauen Kenntnis des Werts der Skalenteile oder von einer sehr genauen Umrechnung in Bogenteile unabhängiger zu machen, kann man den Vorgang, wenn $p$ beim ersten Mal noch sehr groß war, mit einer neuen, der gesuchten sehr nahe kommenden Spiegelstellung wiederholen. Am besten eignet sich dafür ein mit Blei beschwerter Holzstab. Das ungefähr gleiche Gewicht ist nötig, damit eine geringe Torsion, die die Aufhängungsdrähte für sich genommen in der Gleichgewichtslage des Ganzen möglicherweise haben, ohne Wirkung bleibt.

Ohne die Stellung des Spiegels weiter zu verändern, legt man statt der bisherigen Belastung den Magnetstab in das Schiffchen, das dann so eingestellt
\SourceLeaf{420}werden soll, dass der Ruhestellung derselbe Skalenpunkt entspricht wie zuletzt bei der nichtmagnetischen Belastung. Dazu ermittelt man durch Versuche zwei verschiedene Stellungen des Schiffchens, zwischen denen die gesuchte liegt, und wendet auf die jeweiligen Skalenablesungen ein einfaches Interpolationsverfahren an. Man kann dabei den Magnetstab in die natürliche oder in die umgekehrte Lage bringen. Im ersten Fall ergibt sich für $B$ (die Stellung der Alhidade des Schiffchens) der Wert $=Q$, im zweiten $=Q\pm180^0$. Die umgekehrte Lage bietet den Vorteil größerer Genauigkeit, weil einer kleinen Änderung von $B$ eine große Änderung der Skalenablesung entspricht. Die natürliche Lage ist dagegen etwas bequemer, da man das Schiffchen leichter so einstellen kann, dass die Grenzen der Skala eingehalten werden. Um mühsames Herumprobieren zu vermeiden, beginnt man daher am besten mit der natürlichen Lage und betrachtet das Ergebnis nur als Vorbereitung, damit man bei den Versuchen in umgekehrter Lage auf zwei nahe beieinanderliegende Teilstriche einstellen kann.

Das für $Q$ gefundene Ergebnis bezieht sich auf die Lage des magnetischen Meridians während oder zwischen den beiden letzten Versuchen. Ohne einen Hilfsapparat für Vergleichsbeobachtungen kann man keine zuverlässigere Bestimmung als diese schwankende Angabe erwarten. Steht aber ein Hilfsapparat zur Verfügung, so liefern gleichzeitige Stellungsbeobachtungen an ihm die Werte von $q$, die den beiden Beobachtungen entsprechen. Wendet man das obige Interpolationsverfahren auf die beiden Werte von $B-q$ an, so erhält man den Wert von $Q^0$ oder $Q^0\pm180^0$.

Schließlich beobachtet man die Schwingungsdauer sowohl in der natürlichen als auch in der umgekehrten Lage. Dazu stellt man die Alhidade des Schiffchens so genau wie möglich auf den Wert von $Q$ (beziehungsweise von $Q+180^0$) ein, der gerade zu Beginn der Schwingungsbeobachtungen gilt. Die Schwingungsdauer in der natürlichen Lage sei $t'$, in der umgekehrten $t''$. Kann man gleichzeitig Schwingungen am Hilfsmagnetometer beobachten, so erhält man daraus die entsprechenden Werte von $r$, die mit $r',r''$ bezeichnet seien. Will man auch die Veränderlichkeit von $S$ berücksichtigen, so seien $s',s''$ die entsprechenden Werte von $s$. Die kleinen Änderungen der Lage des magnetischen Meridians während der Schwingungsbeobachtungen
\SourceLeaf{421}werden in der Regel keinen merklichen Einfluss auf die Ergebnisse haben. Die beiden Gleichungen am Schluss von Artikel 2 lauten demnach
\[
\begin{aligned}
t't'&=\frac{s'S^0}{1+r'R^0}\\
t''t''&=\frac{s''S^0}{1-r''R^0}
\end{aligned}
\]
woraus durch Elimination folgt
\[
\begin{aligned}
R^0&=\frac{s't''t''-s''t't'}{r''s't''t''+r's''t't'}\\
S^0&=\frac{(r'+r'')t't't''t''}{r''s't''t''+r's''t't'}
\end{aligned}
\]

Nach der Bemerkung in Artikel 5 kann man ohne Weiteres $S$ als konstant betrachten oder $s'=s''=1$ setzen. Damit gehen die Formeln über in
\[
\begin{aligned}
R^0&=\frac{t''t''-t't'}{r''t''t''+r't't'}\\
S&=\frac{(r'+r'')t't't''t''}{r''t''t''+r't't'}
\end{aligned}
\]
Kann man aber keine Vergleichsbeobachtungen an einem Hilfsapparat heranziehen, so bleibt nur, unmittelbar
\[
\begin{aligned}
R&=\frac{t''t''-t't'}{t''t''+t't'}\\
S&=\frac{2t't't''t''}{t''t''+t't'}
\end{aligned}
\]
zu setzen. Der so gefundene Wert von $R$ ist offenbar nur eine Art Mittel zwischen den für die beiden Schwingungssätze geltenden Werten. $S$ bleibt mit einer kleinen Ungenauigkeit behaftet, die von der Ungleichheit dieser Sätze abhängt.

\Article{7}
Die allgemeinere Lösung unserer Aufgabe stützen wir auf gleichzeitige Beobachtungen der Schwingungsdauer und der Gleichgewichtsstellung des Bifilarmagnetometers bei zwei beliebigen verschiedenen Stellungen des Schiffchens. Wir bezeichnen die bestimmten Werte der Größen $A,B,p,Q,R,S,t$

für den ersten Beobachtungssatz mit $A',B',p',Q^0+q',r'R^0,s'S^0,t'$,

für den zweiten mit $A'',B'',p'',Q^0+q'',r''R^0,s''S^0,t''$.

\SourceLeaf{422}Setzt man diese Werte in die beiden Gleichungen (1) und (2) aus Artikel 2 ein, so ergeben sich vier Gleichungen, aus denen sich die unbekannten Größen $P,Q^0,R^0,S^0$ durch Elimination ableiten ließen. Durch Rechnen mit imaginären Größen gelangen wir viel leichter zum selben Ziel. Nach Formel (4) aus Artikel 2 gehen wir von den beiden Gleichungen aus
\[
\begin{aligned}
1&=\frac{s'S^0}{t't'}e^{i(P+p'-A')}-r'R^0e^{i(Q^0+q'-B')}\\
1&=\frac{s''S^0}{t''t''}e^{i(P+p''-A'')}-r''R^0e^{i(Q^0+q''-B'')}
\end{aligned}
\]
die, wenn wir zur Abkürzung
\[
\begin{aligned}
\frac{s'}{t't'}e^{i(p'-A')}&=a'\\
\frac{s''}{t''t''}e^{i(p''-A'')}&=a''\\
r'e^{i(q'-B')}&=b'\\
r''e^{i(q''-B'')}&=b''\\
S^0e^{iP}&=x\\
R^0e^{iQ^0}&=y
\end{aligned}
\]
setzen, übergehen in
\[
\begin{aligned}
1&=a'x-b'y\\
1&=a''x-b''y
\end{aligned}
\]
woraus man
\[
\begin{aligned}
x&=\frac{b''-b'}{a'b''-a''b'}=\frac{\dfrac{b''}{b'}-1}{\dfrac{b''}{b'}-\dfrac{a''}{a'}}.\frac{1}{a'}\\[1ex]
y&=\frac{a''-a'}{a'b''-a''b'}=\frac{\dfrac{a''}{a'}-1}{\dfrac{b''}{b'}-\dfrac{a''}{a'}}.\frac{1}{b'}
\end{aligned}
\]
erhält. Daraus ergeben sich die folgenden ausführlichen Rechenvorschriften. Man setze (I)
\SourceLeaf{423}
\[
\begin{aligned}
\frac{t't'}{s'}.\frac{s''}{t''t''}.\cos(A'-A''-p'+p'')&=\mathfrak{A}\\
\frac{t't'}{s'}.\frac{s''}{t''t''}.\sin(A'-A''-p'+p'')&=\mathfrak{A}_1\\
\frac{r''}{r'}.\cos(B'-B''-q'+q'')&=\mathfrak{B}\\
\frac{r''}{r'}.\sin(B'-B''-q'+q'')&=\mathfrak{B}_1
\end{aligned}
\]
sodass
\[
\begin{aligned}
\frac{a''}{a'}&=\mathfrak{A}+i\mathfrak{A}_1\\
\frac{b''}{b'}&=\mathfrak{B}+i\mathfrak{B}_1
\end{aligned}
\]
gilt. Ferner bestimme man die sechs Größen $u,U,v,V,w,W$ aus den Gleichungen (II)
\[
\begin{aligned}
\mathfrak{A}-1&=u\cos U\\
\mathfrak{A}_1&=u\sin U\\
\mathfrak{B}-1&=v\cos V\\
\mathfrak{B}_1&=v\sin V\\
\mathfrak{B}-\mathfrak{A}&=w\cos W\\
\mathfrak{B}_1-\mathfrak{A}_1&=w\sin W
\end{aligned}
\]
und zwar so, dass $u,v,w$ positiv sind. Dann gilt
\[
\begin{aligned}
\frac{b''}{b'}-1&=ve^{iV}\\
\frac{a''}{a'}-1&=ue^{iU}\\
\frac{b''}{b'}-\frac{a''}{a'}&=we^{iW}
\end{aligned}
\]
und folglich
\[
\begin{aligned}
x&=\frac{t't'}{s'}.\frac{v}{w}e^{i(V-W+A'-p')}\\
y&=\frac{u}{r'w}e^{i(U-W+B'-q')}
\end{aligned}
\]
woraus man leicht schließt, dass (III)
\SourceLeaf{424}
\[
\begin{aligned}
P&=V-W+A'-p'\\
Q^0&=U-W+B'-q'\\
R^0&=\frac{u}{r'w}\\
S^0&=\frac{t't'}{s'}.\frac{v}{w}
\end{aligned}
\]
Die vierzehn Formeln I, II, III enthalten die vollständige Lösung unserer Aufgabe in der einfachsten möglichen Form.

Noch ist zu bemerken, dass für $r'=r''$ (sei es, dass die Vergleichsbeobachtungen diese Gleichheit ergeben, oder dass wir mangels solcher Beobachtungen die Veränderlichkeit von $R$ während der beiden Beobachtungssätze nicht berücksichtigen können)
\[
\begin{aligned}
V&=\tfrac12(B'-B''-q'+q'')\pm90^0\\
v&=\pm2\sin\tfrac12(B'-B''-q'+q'')
\end{aligned}
\]
gilt. Dabei gelten die oberen oder unteren Zeichen, je nachdem, ob
\[
\sin\tfrac12(B'-B''-q'+q'')
\]
positiv oder negativ ist.

\Article{8}
Zur Erläuterung dieser Vorschriften fügen wir die vollständige Berechnung eines Beispiels bei. Die Rechnung ist mit siebenstelligen Logarithmen durchgeführt und damit viel genauer, als es für die praktische Anwendung nötig ist, bei der fünfstellige Logarithmen immer ausreichen.

Am 24. März 1841 wurde die Schwingungsdauer des Bifilarmagnetometers aus Beobachtungen bestimmt, die $1^{St}21'$ umfassten. Nach der gebotenen Reduktion auf unendlich kleine Schwingungen, die sich von selbst versteht, ergab sie sich zu $=28''89071=t'$. Die Stellung der Spiegelalhidade war $154^020'30''=A'$, die der Alhidade des Schiffchens $=27^040'25''=B'$. Im Mittel mehrerer gleichmäßig über diesen Zeitraum verteilter Bestimmungen betrug die Stellung $994.33$ Skalenteile. Da der Lotfaden der Skalenzahl $1000$ entspricht und ein Skalenteil $21''5835$ beträgt, ist $p'=-2'2''38$. Aus genau gleichzeitigen Beobachtungen ergab sich die Schwingungsdauer des Unifilarmagnetometers im magnetischen
\SourceLeaf{425}Observatorium zu $=20''72725$ und die mittlere Stellung zu $=881.80$ Skalenteilen. Als Normalstellung wurde der Mittelwert der täglichen Aufzeichnungen im Februar, $888.40$, gewählt (dem übrigens die absolute Deklination $18^011'54''$ entspricht). Da ein Skalenteil am Unifilarmagnetometer $21''3489$ beträgt, ergibt sich daraus $q'=-2'20''90$.

Der mittlere Thermometerstand (aus Aufzeichnungen unmittelbar vor Beginn und gleich nach dem Ende der Beobachtungen) betrug im Kasten des Bifilarmagnetometers $+6^096$, an der oberen Befestigung der Aufhängungsdrähte $+7^06$ und im Kasten des Unifilarmagnetometers $+7^045$, alles nach Réaumur.

Auf dieselbe Weise ergab sich für einen zweiten Beobachtungssatz am folgenden Tag
\[
\begin{aligned}
t''&=108''17\\
A''&=151^027'30''\\
B''&=185\;59\;35\\
p''&=-24'33''07\\
q''&=+2\;42.04
\end{aligned}
\]
die Schwingungsdauer des Unifilarmagnetometers zu $=20''73117$ und die Thermometerstände in derselben Reihenfolge wie oben zu $+6^036$, $+7^00$, $+7^01$.

Zur Berechnung des Temperatureinflusses setze ich
\[
\alpha=0.000016,\quad\beta=0.000024,\quad\gamma=\gamma'=0.000765
\]
den letzten Wert nach \textsc{Hansteen}, da eigene entscheidende Bestimmungen bisher noch fehlen. Daraus folgt nach den Formeln (1) und (3) von Artikel 5, wenn wir $20''72=\theta^0$ als Normalschwingungsdauer des Unifilarmagnetometers wählen,
\[
\begin{aligned}
\log r'&=-0.0001376\\
\log s'&=-0.0000043\\
\log r''&=-0.0002155\\
\log s''&=-0.0000044
\end{aligned}
\]
Nach den abgekürzten Formeln (2) und (4) derselben Stelle könnte man
\[
\begin{aligned}
\log s&=-\alpha k(c''-c)\\
\log r&=2\log\frac{\theta^0}{\theta}+(\gamma+2\alpha)k(c'-c)-\alpha k(c''-c)
\end{aligned}
\]
\SourceLeaf{426}setzen, wenn $k$ den Modul der Briggsschen Logarithmen bezeichnet, also mit den obigen Werten von $\alpha,\beta,\gamma$
\[
\begin{aligned}
\log s&=0.00000695(c''-c)\\
\log r&=2\log\frac{\theta^0}{\theta}+0.0003461(c'-c)-0.00000695(c''-c)
\end{aligned}
\]
woraus für unsere Beobachtungen folgt
\[
\begin{aligned}
\log r'&=-0.0001386\\
\log s'&=-0.0000044\\
\log r''&=-0.0002169\\
\log s''&=-0.0000044
\end{aligned}
\]
also kaum merklich von den obigen Werten verschieden.

Nach diesen Vorbereitungen sind die Hauptschritte der Rechnung selbst die folgenden
\[
\begin{aligned}
A'-A''-p'+p''&=+2^030'29''31\\
B'-B''-q'+q''&=-158\;14\;7.06\\
\log\frac{t't's''}{s't''t''}&=8.8524525\\
\log\frac{r''}{r'}&=9.9999221
\end{aligned}
\]
Hieraus nach I
\[
\begin{aligned}
\log\mathfrak{A}&=8.8520363\\
\log\mathfrak{A}_1&=7.4935432\\
\log\mathfrak{B}&=9.9678043\,\mathrm{n}\\
\log\mathfrak{B}_1&=9.5690569\,\mathrm{n}
\end{aligned}
\]
woraus ferner folgt
\[
\begin{aligned}
\log(\mathfrak{A}-1)&=9.9679562\,\mathrm{n}\\
\log(\mathfrak{B}-1)&=0.2852304\,\mathrm{n}\\
\log(\mathfrak{B}-\mathfrak{A})&=9.9998589\,\mathrm{n}\\
\log(\mathfrak{B}_1-\mathfrak{A}_1)&=9.5726915\,\mathrm{n}
\end{aligned}
\]
Danach ergeben die Formeln II
\SourceLeaf{427}
\[
\begin{aligned}
U&=179^048'28''15\\
V&=190\;52\;52.91\\
W&=200\;30\;14.79\\
\log u&=9.9679586\\
\log v&=0.2931101\\
\log w&=0.0282829
\end{aligned}
\]
und schließlich die Formeln III
\[
\begin{aligned}
P^0&=144^045'10''50\\
Q^0&=7\;0\;59.26\\
\log R^0&=9.9398133\\
\log S^0&=3.1863476
\end{aligned}
\]

\Article{9}
Die Aufgabe lässt sich noch weiter verallgemeinern, indem man \textit{vier verschiedene} Beobachtungssätze zugrunde legt, zwei für die Stellung und zwei für die Schwingungsdauer. Dabei lässt man die Voraussetzung fallen, dass die einen und die anderen jeweils denselben Werten von $B$ entsprechen. Das hat den Vorteil, dass man die Stellung des Bifilarmagnetometers nach dem in den \textit{Resultaten} für 1836. II. [siehe unten] beschriebenen Verfahren bei beinahe völlig beruhigtem Magnetstab beobachten kann. Dieser Vorteil verliert aber seinen Wert, da man für alle vier Sätze am Hilfsmagnetometer Schwingungsdauer und Stellung zugleich beobachten muss, also letztere doch aus Elongationen bestimmen muss. Diese Methode verursacht demnach offenbar doppelt so viel Arbeit wie die in Artikel 7, die außerdem den Vorteil einer sehr einfachen Rechnung hat. Die unmittelbare Bestimmung der Größen aus vier getrennten Beobachtungssätzen ist dagegen weit umständlicher. Ihre Entwicklung, die mathematisch nicht uninteressant ist, heben wir daher lieber für eine andere Stelle auf.

\Article{10}
Es ist noch zu beachten, dass, wenn man bei der Bestimmung der Stellung aus beobachteten Elongationen das in den [S. unten] \textit{Resultaten} 1836 II
\SourceLeaf{428}angegebene Verfahren ohne Weiteres anwendet, die unterschiedlichen Winkelwerte der Skalenteile einen Fehler verursachen. Er ist umso größer, je weiter die Stellung von der Mitte der Skala entfernt ist. Verlangt man also ganz genaue Ergebnisse, muss man das Verfahren auf die nach einer exakten Formel in Bogenteile umgerechneten Abstände der Elongationen von der Mitte der Skala anwenden, statt unmittelbar auf die bei den Elongationen abgelesenen Skalenteile. Liegt die Stellung nahe bei der Mitte, so ist dieser Fehler allerdings unerheblich. Man wird daher die Stellung des Spiegels oder den Wert von $A$ immer so wählen, dass die Stellung wenig von der Mitte abweicht, oder dass $p$ klein wird. Bei der ersten Bestimmung der Größen ist das freilich nur durch einen vorläufigen Versuch zu erreichen (ähnlich wie in Artikel 6). Kennt man aber die Größen $P,Q,R$ bereits annähernd, so wird man hierzu lieber eine Rechnung verwenden, der man am bequemsten die folgende, aus Artikel 2, Formel (1) oder (4) leicht abzuleitende Form gibt. Man bestimme einen Winkel $\psi$ durch die Formel
\[
\operatorname{tang}\psi=\frac{1-R}{1+R}.\operatorname{tang}\tfrac12(Q-B)=\operatorname{tang}\tfrac12\varphi^2.\operatorname{tang}\tfrac12(Q-B)
\]
und zwar so, dass $\psi$ im selben Quadranten gewählt wird wie $\tfrac12(Q-B)$, und setze dann
\[
A=\psi+P-\tfrac12(Q-B)
\]

\Article{11}
Nun bleibt noch zu zeigen, wie die Beobachtungen mit dem Bifilarmagnetometer in der Transversalstellung mit den Änderungen der Größen zusammenhängen.

Wir setzen voraus, dass sich die nach der Vorschrift in Artikel 3 bestimmte Transversalstellung auf die Normalwerte der Größen bezieht. Das Schiffchen ist also so eingestellt, dass im Ruhezustand die magnetische Achse des Magnetstabs mit dem magnetischen Normalmeridian einen rechten Winkel bildet, wenn sich die magnetische Richtungskraft zur statischen wie $R^0$ zu $1$ verhält. Der Spiegel ist dagegen so eingestellt, dass in jener Stellung das Bild des vom Lotfaden bezeichneten Skalenpunkts auf dem Fadenkreuz des Beobachtungsfernrohrs erscheint. Bezeichnen wir also die Schwingungsdauer unter diesen Umständen mit $t^0$, so gilt
\SourceLeaf{429}
\[
\begin{aligned}
\sin\varphi&=R^0\\
A&=P\mp\varphi\\
B&=Q^0\mp(90^0+\varphi)\\
\frac{S^0}{t^0t^0}&=\cos\varphi
\end{aligned}
\]
wobei sich die doppelten Vorzeichen auf die westliche beziehungsweise östliche Stellung des Nordpols des Magnetstabs beziehen. Behalten wir nun die Zeichen
\[
p,\quad Q=Q^0+q,\quad R=rR^0,\quad S=sS^0,\quad t
\]
in ihrer bisherigen allgemeinen Bedeutung bei, so ergeben die Formeln (1) und (6) des 2. Artikels
\[
\begin{aligned}
\sin(\varphi\pm p)&=rR^0\cos(p-q)\\
\frac{sS^0}{tt}\sin(\varphi\pm p)&=rR^0\cos(\varphi\pm q)
\end{aligned}
\]
oder
\[
\begin{aligned}
r&=\frac{\sin(\varphi\pm p)}{\sin\varphi\cos(p-q)}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\quad(1)\\
\frac{st^0t^0}{tt}&=\frac{\cos(\varphi\pm q)}{\cos\varphi\cos(p-q)}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\quad(2)
\end{aligned}
\]

\Article{12}
Die wichtigste Anwendung des Bifilarmagnetometers ist die Bestimmung der Änderungen der horizontalen Intensität. Mit diesen hängen die Änderungen von $R$ durch die oben (Artikel 5) angegebene Formel
\[
r=\frac{f^0g^0hMT}{fgh^0M^0T^0}
\]
zusammen. Dabei ist zu beachten, dass $T^0$ die anfangs gewählte Normalintensität bezeichnet und $M^0$ das auf die Normaltemperatur reduzierte magnetische Moment des Magnetstabs entsprechend seinem magnetischen Zustand zur Zeit der Bestimmung der Konstanten. Bezeichnen wir das ebenfalls auf die Normaltemperatur reduzierte magnetische Moment zu einer unbestimmten Zeit mit $\mathfrak{M}$ und setzen
\[
\frac{\mathfrak{M}}{M^0}=\lambda,\qquad\frac{T^0}{\lambda}=\mathfrak{T}
\]
so ist $\lambda$ unter den im 4. Artikel besprochenen Bedingungen ein Koeffizient, der für eine mäßig lange
\SourceLeaf{430}Zeit, etwa einen Tag, als konstant angesehen werden kann. Wie dieser zusammen mit $\mathfrak{M}$ nach und nach sehr langsam abnimmt, so nimmt $\mathfrak{T}$ allmählich zu und bezeichnet stets diejenige horizontale Intensität, bei der das Verhältnis der magnetischen zur statischen Richtungskraft bei Normaltemperatur gleich dem Verhältnis $R^0:1$ ist. Die obige Gleichung nimmt nun die Form
\[
T=\frac{\mathfrak{M}fgh^0}{Mf^0g^0h}.r\mathfrak{T}
\]
an. Der erste Faktor $\frac{\mathfrak{M}fgh^0}{Mf^0g^0h}$ hängt allein von der Temperatur ab und lässt sich (wenn wir die Bezeichnungen des 5. Artikels beibehalten) durch
\[
1+(\gamma+2\beta-\alpha)c+(\theta-\tfrac12\alpha)(c''-c)
\]
ausdrücken. Dagegen lässt sich $r$ nach Formel (1) des vorigen Artikels für jeden Augenblick bestimmen, indem man gleichzeitige Standbeobachtungen mit dem Bifilarmagnetometer in der Transversalstellung für $p$ und mit dem Unifilarmagnetometer für $q$ miteinander verbindet. Auf diese Weise lassen sich also die Änderungen der Intensität in den kürzesten Zeitabständen mit größter Genauigkeit verfolgen, solange es nur darauf ankommt, die veränderten Intensitäten über einen mäßig langen Zeitraum \textit{untereinander} zu vergleichen, etwa während eines vierundzwanzigstündigen Beobachtungstermins oder während der Zeit, die für eine absolute Intensitätsbestimmung mit dem Unifilarmagnetometer erforderlich ist. Verwendet man bei einer solchen absoluten Intensitätsbestimmung die gleichzeitigen Beobachtungen mit dem Bifilarmagnetometer, um die einzelnen Operationen auf dieselbe Normalintensität zu reduzieren (vgl. \textit{Intensitas vis magneticae}, Artikel 10 und 22), so erhält man zugleich den für diese Zeit gültigen Wert von $\mathfrak{T}$ in absolutem Maß. Dies ist auch an sich vorteilhafter als der dort empfohlene Gebrauch eines zweiten Unifilarmagnetometers. Wiederholt man solche absoluten Bestimmungen von Zeit zu Zeit, so bleibt man über etwaige allmähliche Änderungen von $\mathfrak{T}$ laufend unterrichtet. Man kann sie für die Zwischenzeit durch Interpolation in geometrischer Folge ohne merklichen Fehler ansetzen und so sämtliche Änderungen der Intensität in all ihren Schwankungen in absolutem Maß angeben. Im Übrigen versteht es sich von selbst, dass man, wenn nach einem längeren Zeitraum infolge der Säkularänderungen der magnetischen Deklination und der horizontalen In%
\SourceLeaf{431}tensität oder einer beträchtlichen Schwächung des Stabmagnetismus $p$ und $q$ nicht mehr innerhalb mäßiger Grenzen bleiben (Fälle großer außerordentlicher Anomalien braucht man dabei nicht mitzuzählen), die Stellung des Schiffchens und des Spiegels und, wenn es ratsam erscheint, auch den Abstand der Aufhängungsdrähte zweckmäßig ändert und so eine neue Beobachtungsreihe mit geänderten Größen beginnt.

\Article{13}
Solange $p$ und $q$ klein sind, kann man für alle Zwecke, die keine höchste Genauigkeit erfordern, anstelle der exakten Formel (1) eine verkürzte verwenden. In ihr fällt $q$ ganz weg, sodass man gleichzeitige Beobachtungen mit dem Unifilarmagnetometer überhaupt nicht braucht. Dies gilt insbesondere für die gewöhnlichen Terminsbeobachtungen. Anstelle jener Formel kann man nämlich setzen
\[
r=1\pm\operatorname{cotang}\varphi.\operatorname{tang}p\quad\text{oder auch}\quad r=1\pm\tfrac12\operatorname{cotang}\varphi.\operatorname{tang}2p
\]
Wenn nun $n$ den Unterschied zwischen dem abgelesenen Skalenteil und demjenigen bezeichnet, auf den sich der Lotfaden bezieht, und $d$ die horizontale Entfernung der Spiegelmitte von diesem letzteren Punkt, gemessen in Skalenteilen, dann gilt
\[
\operatorname{tang}2p=\frac{n}{d}
\]
und die Formel geht über in
\[
r=1\pm\frac{n}{2\operatorname{tang}\varphi.d}
\]
Zugleich erhält man mit hinreichender Genauigkeit
\[
T=\mathfrak{T}(1\pm\frac{n}{2\operatorname{tang}\varphi.d}+(\gamma+2\beta-\alpha)c)
\]
wenn man das geringfügige Glied $(\beta-\tfrac12\alpha)(c''-c)$ weglässt. Beim hiesigen Apparat ist $d=4778{,}3$ Millimeter, und aus den Ergebnissen der in Artikel 8 als Beispiel ausgeführten Rechnung ergibt sich $\varphi=60^031'37''9$, also $2d\operatorname{tang}\varphi=16910$. Mit den dort verwendeten Werten von $\alpha,\beta,\gamma$ erhält man also
\[
T=(1+\frac{n+13{,}65c}{16910})\mathfrak{T}
\]
\SourceLeaf{432}wenn sich der Nordpol des Magnetstabs auf der Westseite befindet, und
\[
T=(1-\frac{n-13{,}65c}{16910})\mathfrak{T}
\]
wenn er sich auf der Ostseite befindet.

Im Übrigen versteht es sich, dass man die Temperatur bei den Terminsbeobachtungen ohne Weiteres ganz außer Acht lassen kann, solange es nur darum geht, die Gestalt der einzelnen, in kurzen Zeitabständen wechselnden Anomalien zu erkennen.

\Article{14}
In der Transversalstellung des Bifilarmagnetometers wirken sich die Änderungen der Intensität in ihrer ganzen Stärke, die der Deklination dagegen kaum merklich auf die Stellung aus. Gerade umgekehrt haben die letzteren Änderungen den größten, die ersteren dagegen nur einen äußerst geringen Einfluss auf die Schwingungsdauer. Sofern $p,q$ und die Abweichung der Größe $S$ vom Normalwert klein sind, kann man ohne erheblichen Fehler anstelle von Formel (2) in Artikel 11
\[
\frac{t^0t^0}{tt}=1\mp q\operatorname{tang}\varphi\quad\text{oder auch}\quad t=t^0(1\pm\tfrac12q\operatorname{tang}\varphi)
\]
setzen, wenn $q$ in Teilen des Halbmessers ausgedrückt ist, und folglich
\[
t=t^0\pm\frac{t^0\operatorname{tang}\varphi}{412530}.q
\]
wenn es in Bogensekunden ausgedrückt ist. Aus den Ergebnissen des oben berechneten Beispiels folgt $t^0=55{,}871$ Zeitsekunden, sodass man in Bogensekunden
\[
q=\pm(t-55{,}871)4172''8
\]
erhält. Die exakte Umformung der Formel (2) zur Berechnung von $q$ lautet
\[
\pm\operatorname{tang}q=\frac{tt-st^0t^0\cos p}{tt\operatorname{tang}\varphi\pm st^0t^0\sin p}
\]
Im Übrigen versteht es sich, dass sich auf diese Weise durch Schwin\-gungsbeobachtungen kein für einen bestimmten Augenblick gültiger Wert von $q$ bestimmen lässt, sondern nur der Mittelwert über die Dauer dieser Beobachtungen.

%
\clearpage
\fancyhead[L]{\small MAGNETISCHE WIRKUNG IN DER FERNE.}
\SourceLeaf{433}\pdfbookmark[0]{Vorschriften zur Bestimmung der magnetischen Wirkung, die ein Magnetstab in der Ferne ausübt.}{de-fernwirkung-title}\hypertarget{de-fernwirkung-title}{}\zlabel{de-fernwirkung-title}
\begin{center}
{\Large\bfseries VORSCHRIFTEN ZUR BESTIMMUNG\par\medskip DER MAGNETISCHEN WIRKUNG,\par\medskip DIE EIN MAGNETSTAB\par\medskip IN DER FERNE AUSÜBT.}
\par\bigskip
Resultate aus den Beobachtungen des magnetischen Vereins. 1840. II.
\end{center}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{#1.}{de-fernwirkung-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}%
Wenn man mehrere magnetische Apparate zugleich aufgestellt hat, muss man ihre gegenseitigen Einwirkungen berücksichtigen. Die Apparate so weit voneinander entfernt aufzustellen, dass man diese Einwirkungen ohne weitere Prüfung als völlig unmerklich ansehen kann, ist ein Ausweg, der sich nicht überall nutzen lässt und jedenfalls den Verzicht auf manche anderen Vorteile und Annehmlichkeiten mit sich bringt. Kann man aber die Wirkungen, die ein Apparat am Standort eines anderen ausübt, durch Rechnung genau bestimmen und so von den Beobachtungen am zweiten Apparat trennen, so hat man bei der Wahl der Standorte alle Freiheit, jedem anderen Gesichtspunkt sein gebührendes Gewicht zu geben. Die Herleitung der Formeln für diese Rechnungen scheint daher hier durchaus einen Platz zu verdienen.

\Article{1}
Die Lage des Punktes, für den die Wirkung eines Magnetstabs berechnet werden soll, sei durch drei rechtwinklige Koordinaten $x,y,z$ bestimmt, deren Ursprung wir hier in den Mittelpunkt des Magnetstabs selbst legen. Um die Vorstellung zu verdeutlichen, nehmen wir an, dass die ersten beiden Koordinatenachsen horizontal sind, und zwar die erste im wahren Meridian, sodass die dritte
\SourceLeaf{434}vertikal ist. Wir zählen $x$ nach Süden, $y$ nach Westen und $z$ nach oben positiv. Zugleich setzen wir
\[
\BareRoot{(xx+yy+zz)}=r,\quad x=r\cos f\cos g,\quad y=r\cos f\sin g,\quad z=r\sin f
\]
sodass $g$ den Azimut der von der Mitte des Stabs zum betreffenden Punkt gezogenen Geraden und $f$ ihre Neigung gegen die Horizontalebene bezeichnet.

Ferner bezeichnen wir mit $M$ das absolute magnetische Moment des Magnetstabs, mit $F$ die Neigung seiner magnetischen Achse, positiv, wenn der Nordpol höher liegt, und mit $G$ den Azimut dieser Achse. Zur Abkürzung schreiben wir
\[
\cos F\cos G=A,\qquad\cos F\sin G=B,\qquad\sin F=C
\]
sodass die magnetischen Momente des Magnetstabs in Bezug auf die drei Koordinatenachsen der Reihe nach $MA,MB,MC$ lauten.

Die vom Magnetstab am Punkt $x,y,z$ ausgeübte magnetische Kraft zerlegen wir parallel zu den drei Koordinatenachsen in die Teilkräfte $\xi,\eta,\zeta$.

Die Gesamtintensität der rein erdmagnetischen Kraft an diesem Ort bezeichnen wir mit $U$, ihren vertikalen Anteil mit $Z$. Den horizontalen Anteil $T$ zerlegen wir parallel zu den ersten beiden Koordinatenachsen in die Teilkräfte $X$ und $Y$. Alle diese Kräfte $\xi,\eta,\zeta,T,U,X,Y,Z$ sind gleichartige Größen.

Schließlich sei $i$ die magnetische Inklination und $D$ die Deklination. Um dem üblichen Gebrauch zu folgen, zählen wir $D$ von Norden nach Westen und betrachten $i$ als positiv, wenn der Nordpol der Magnetnadel nach unten geneigt ist. Demnach gilt
\[
\begin{aligned}
X&=-T\cos D=-U\cos i\cos D\\
Y&=T\sin D=U\cos i\sin D\\
Z&=-T\operatorname{tang}i=-U\sin i
\end{aligned}
\]

\Article{2}
Die Wirkung des Magnetstabs am Punkt $x,y,z$ besteht in kleinen Änderungen der Größen, die die erdmagnetische Kraft bestimmen. Wegen ihrer Kleinheit kann man diese Änderungen unbedenklich nach den Regeln der Differentialrech%
\SourceLeaf{435}nung behandeln. Wir wollen sie durch das vorangestellte Zeichen $\mathrm{d}$ bezeichnen. Da nun
\[
\mathrm{d}X=\xi,\qquad\mathrm{d}Y=\eta,\qquad\mathrm{d}Z=\zeta
\]
gilt, erhält man
\[
\begin{aligned}
\xi&=T\sin D.\mathrm{d}D-\cos D.\mathrm{d}T\\
\eta&=T\cos D.\mathrm{d}D+\sin D.\mathrm{d}T\\
\zeta&=-T\sec i^2\mathrm{d}i-\operatorname{tg}i.\mathrm{d}T
\end{aligned}
\]
und daraus
\[
\begin{aligned}
\mathrm{d}D&=\frac{\sin D}{T}.\xi+\frac{\cos D}{T}.\eta\\
\mathrm{d}T&=-\cos D.\xi+\sin D.\eta\\
\mathrm{d}i&=-\frac{\cos i^2}{T}.\zeta-\frac{\sin2i}{2T}.\mathrm{d}T
\end{aligned}
\]
Schließlich ergibt sich
\[
\mathrm{d}U=\cos i.\mathrm{d}T-\sin i.\zeta
\]
oder
\[
\frac{\mathrm{d}U}{U}=\frac{\cos i^2}{T}.\mathrm{d}T-\frac{\sin2i}{2T}.\zeta=\frac{\mathrm{d}T}{T}+\operatorname{tang}i.\mathrm{d}i
\]

\Article{3}
Das Potential der im Magnetstab enthaltenen magnetischen Flüssigkeiten am Punkt $x,y,z$ lässt sich in eine Reihe nach den Potenzen von $\frac1r$ entwickeln. Für unseren Zweck braucht man nur das Hauptglied beizubehalten, das von der Ordnung $\frac{1}{rr}$ ist. Bezeichnen wir dieses Potential mit $V$, so sieht man leicht, dass unter dieser Einschränkung
\[
V=\frac{M(Ax+By+Cz)}{r^3}
\]
gilt. Bekanntlich erhält man $\xi,\eta,\zeta$ aus den partiellen Ableitungen von $V$ nach $x,y,z$. Es gilt nämlich
\[
\xi=-\frac{\mathrm{d}V}{\mathrm{d}x},\qquad\eta=-\frac{\mathrm{d}V}{\mathrm{d}y},\qquad\zeta=-\frac{\mathrm{d}V}{\mathrm{d}z}
\]
\SourceLeaf{436}und folglich erhält man, wenn man zur Abkürzung
\[
\frac{Ax+By+Cz}{r}=k
\]
setzt und berücksichtigt, dass die partiellen Ableitungen $\frac{\mathrm{d}r}{\mathrm{d}x},\frac{\mathrm{d}r}{\mathrm{d}y},\frac{\mathrm{d}r}{\mathrm{d}z}$ jeweils $=\frac{x}{r},\frac{y}{r},\frac{z}{r}$ sind,
\[
\begin{aligned}
\xi&=\frac{3Mkx}{r^4}-\frac{MA}{r^3}\\
\eta&=\frac{3Mky}{r^4}-\frac{MB}{r^3}\\
\zeta&=\frac{3Mkz}{r^4}-\frac{MC}{r^3}
\end{aligned}
\]
Setzt man also die Werte von $x,y,z,A,B,C$ ein, so erhält man
\[
\begin{aligned}
k&=\cos f\cos F\cos(G-g)+\sin f\sin F\\
\mathrm{d}D&=\frac{M}{Tr^3}(3k\cos f\sin(D+g)-\cos F\sin(D+G))\\
\frac{\mathrm{d}T}{T}&=\frac{M}{Tr^3}(-3k\cos f\cos(D+g)+\cos F\cos(D+G))\\
\mathrm{d}i&=-\tfrac12\sin2i.\frac{\mathrm{d}T}{T}-\frac{M}{Tr^3}.\cos i^2(3k\sin f-\sin F)\\
\frac{\mathrm{d}U}{U}&=\cos i^2.\frac{\mathrm{d}T}{T}-\frac{M}{2Tr^3}.\sin2i(3k\sin f-\sin F)
\end{aligned}
\]
Diese Formeln geben die vollständige Lösung unserer Aufgabe. Man sieht ohne unseren Hinweis, dass $\mathrm{d}D$ und $\mathrm{d}i$ hier in Teilen des Halbmessers ausgedrückt sind. Man muss die Werte also noch mit dem Faktor $206265''$ multiplizieren, um diese Änderungen in Bogenteilen zu erhalten. Den Wert von $\frac{M}{T}$ wird man durch Versuche nach dem in der \textit{Intensitas vis magneticae terrestris} beschriebenen Verfahren bestimmen müssen.

\Article{4}
In der Praxis sind die Fälle am häufigsten, in denen besondere Verhältnisse unsere allgemeinen Formeln erheblich vereinfachen. Insbesondere verdienen hier die beiden folgenden Fälle Beachtung.

I. Steht der Magnetstab vertikal, gilt also $F=\pm90^0$, so nehmen die allgemeinen Formeln folgende Gestalt an:
\SourceLeaf{437}
\[
\begin{aligned}
k&=\pm\sin f\\
\mathrm{d}D&=\pm\frac{3M}{2Tr^3}\sin2f\sin(D+g)\\
\frac{\mathrm{d}T}{T}&=\mp\frac{3M}{2Tr^3}\sin2f\sin(D+g)\\
\mathrm{d}i&=-\tfrac12\sin2i.\frac{\mathrm{d}T}{T}\mp\frac{M}{Tr^3}\cos i^2(3\sin f^2-1)\\
\frac{\mathrm{d}U}{U}&=\cos i^2.\frac{\mathrm{d}T}{T}\mp\frac{M}{2Tr^3}\sin2i(3\sin f^2-1)
\end{aligned}
\]
Liegt der Punkt $x,y,z$ zugleich auf gleicher Höhe mit der Mitte des Magnetstabs, so gilt $z=0,f=0$ und folglich
\[
\begin{aligned}
\mathrm{d}D&=0\\
\mathrm{d}T&=0\\
\mathrm{d}i&=\pm\frac{M}{Tr^3}\cos i^2\\
\frac{\mathrm{d}U}{U}&=\pm\frac{M}{2Tr^3}\sin2i
\end{aligned}
\]
Daraus geht hervor, dass die Beobachtungen an einem Unifilar- oder Bifilarmagnetometer durch einen zweiten Magnetstab im selben Raum überhaupt nicht gestört werden, solange dieser vertikal gehalten wird und seine Mitte auf gleicher Höhe mit dem Stab des Magnetometers bleibt.

II. Liegt der Magnetstab horizontal oder gilt $F=0$, so gehen unsere Formeln in folgende über:
\[
\begin{aligned}
k&=\cos f\cos(G-g)\\
\mathrm{d}D&=\frac{M}{Tr^3}(3\cos f^2\cos(G-g)\sin(D+g)-\sin(D+G))\\
\frac{\mathrm{d}T}{T}&=\frac{M}{Tr^3}(-3\cos f^2\cos(G-g)\cos(D+g)+\cos(D+G))\\
\mathrm{d}i&=-\tfrac12\sin2i.\frac{\mathrm{d}T}{T}-\frac{3M}{2Tr^3}\cos i^2\sin2f\cos(G-g)\\
\frac{\mathrm{d}U}{U}&=\cos i^2.\frac{\mathrm{d}T}{T}-\frac{3M}{4Tr^3}\sin2i\sin2f\cos(G-g)
\end{aligned}
\]
Liegt der Magnetstab zugleich im magnetischen Meridian (also $G=180^0-D$ für die natürliche Lage) oder senkrecht dazu (also $G=90^0-D$ oder $=270^0-D$, je nachdem, ob sich der Nordpol auf der West- oder auf der Ostseite befindet), so erfahren die Formeln für $\mathrm{d}D$ und $\mathrm{d}T$ offenbar eine weitere Ver%
\SourceLeaf{438}einfachung. Diese Fälle treten ein, wenn der Stab, dessen Wirkung in der Ferne gesucht wird, Teil eines Unifilarmagnetometers oder eines Bifilarmagnetometers in Transversalstellung ist.

\Article{5}
Will man die Wirkungen eines Magnetstabs in verschiedenen horizontalen Lagen miteinander vergleichen, so kann man jede der im vorhergehenden Artikel II angegebenen Formeln leicht in eine dafür geeignete Form bringen. Bestimmt man beispielsweise zwei Größen $p,P$ durch die Gleichungen
\[
\begin{aligned}
p\cos P&=(3\cos f^2-1)\sin(D+g)\\
p\sin P&=\cos(D+g)
\end{aligned}
\]
so geht die Formel für $\mathrm{d}D$ in folgende über:
\[
\mathrm{d}D=\frac{Mp}{Tr^3}\cos(G-g+P)
\]
Daraus folgt, dass $\mathrm{d}D$ für $G=g-P$ oder für $G=180^0+g-P$ seinen größten Wert $\frac{Mp}{Tr^3}$ mit positivem oder negativem Vorzeichen erreicht, dagegen für $G=90^0+g-P$ und für $G=270^0+g-P$ verschwindet. Ebenso erhält man, wenn man
\[
\begin{aligned}
q\cos Q&=(3\cos f^2-1)\cos(D+g)\\
q\sin Q&=\sin(D+g)
\end{aligned}
\]
setzt,
\[
\frac{\mathrm{d}T}{T}=-\frac{Mq}{Tr^3}\cos(G-g-Q)
\]
woraus man auf ähnliche Weise bestimmen kann, welches der größte Wert ist und wann der Ausdruck verschwindet.

\Article{6}
Die hiesigen Einrichtungen bieten Gelegenheit, die angegebenen Vorschriften mehrfach anzuwenden. Man kann damit sowohl die gegenseitigen Einwirkungen der Magnetstäbe des Unifilar- und des Bifilarmagnetometers bestimmen als auch die Wirkungen beider Stäbe an einem dritten Ort, an dem von Zeit zu Zeit mit anderen Apparaten auf einem festen Steinpostament magnetische Beobachtungen im Freien vorgenommen werden. Die absoluten Koordinaten dieser drei Orte sind in Metern angegeben und auf die Mitte
\SourceLeaf{439}der Achse des \textsc{Reichenbach}schen Meridiankreises sowie hinsichtlich der dritten Koordinate auf den Fußboden der Sternwarte bezogen. Sie lauten:

(I) Mitte des fünfundzwanzigpfündigen Magnetstabs des Bifilarmagnetometers, für den, wenn man das Meter als Längeneinheit nimmt, $\frac{M}{T}=2.63318$ gilt,
\[
x=-3.391,\qquad y=+6.708,\qquad z=+0.661
\]
(II) Mitte des vierpfündigen Magnetstabs des Unifilarmagnetometers, für den $\frac{M}{T}=0.48592$
\[
x=-23.618,\qquad y=+69.206,\qquad z=-2.235
\]
(III) Mitte des Steinpostaments und, was die Höhe betrifft, der Ort, den die Mitte der Nadel eines \textsc{Robinson}schen Inklinometers einnimmt,
\[
x=-21.546,\qquad y=+56.979,\qquad z=-1.665
\]
Hier sollen nur die Endergebnisse einer Rechnung für vier Fälle angegeben werden. Der Rechnung liegen für $D$ und $i$ die Werte $18^0 11'54''$ und $67^0 36'$ zugrunde. Die Veränderlichkeit dieser Größen sowie der Werte von $\frac{M}{T}$ für die beiden Magnetstäbe kommt für den vorliegenden Zweck nicht in Betracht.

(1) und (4) Wirkungen des Magnetstabs des Unifilarmagnetometers, jene am Ort (III), diese am Ort (I).

(2) und (3) Wirkungen des Magnetstabs des Bifilarmagnetometers an den Orten (III) und (II), wobei man für diesen Stab die Transversalstellung mit dem Nordpol im Westen voraussetzt.
\[
\begin{array}{c|r|r|r|r}
&\mathrm{d}D&\mathrm{d}T&\mathrm{d}i&\mathrm{d}U\\\hline
(1)&+64''72&-0.0000884\,T&+6''91&-0.0000071\,U\\
(2)&+3.04&+0.0000250\,T&-1.76&+0.0000043\,U\\
(3)&+1.82&+0.0000132\,T&-0.93&+0.0000023\,U\\
(4)&+0.50&+0.0000001\,T&-0.00&+0.0000001\,U
\end{array}
\]
Die Zahlen für (2) und (3) ändern nur ihre Vorzeichen, wenn sich der Stab des Bifilarmagnetometers in der Transversalstellung mit dem Nordpol im Osten befindet. Die gesamte Störung am Ort III durch beide Apparate beträgt also
\SourceLeaf{440}
\[
\begin{array}{c|r|r}
&\multicolumn{2}{c}{\text{Nordpol im Bifilarmagnetometer.}}\\
&\text{West}&\text{Ost}\\\hline
\mathrm{d}D&+67''76&+61''68\\
\mathrm{d}T&-0.0000634\,T&-0.0001134\,T\\
\mathrm{d}i&+5''15&+8''67\\
\mathrm{d}U&-0.0000028\,U&-0.0000114\,U
\end{array}
\]

\Article{7}
Schließlich soll hier noch der Zusammenhang der in Artikel 2 für die Wirkung eines Magnetstabs in der Ferne angegebenen Formeln mit einer einfachen Konstruktion gezeigt werden, die bereits in Band 2 der \textit{Resultate} [1837. II.] erwähnt wurde. Eine Figur kann man leicht selbst nach den folgenden Angaben zeichnen oder an der genannten Stelle nachsehen.

Es sei $A$ der Mittelpunkt des Magnetstabs, $n$ ein beliebiger anderer Punkt seiner durch $A$ verlaufenden magnetischen Achse auf der Seite des magnetischen Nordpols, $s$ ein entsprechender Punkt auf der Seite des Südpols und $C$ der Punkt, für den man die magnetische Wirkung des Magnetstabs auf die dort konzentriert gedachte Einheit der nördlichen magnetischen Flüssigkeit bestimmen will. Die Teilkräfte $\xi,\eta,\zeta$ werden nach Artikel 2 durch die Formeln
\[
\begin{aligned}
\xi&=\frac{3Mkx}{r^4}-\frac{MA}{r^3}\\
\eta&=\frac{3Mky}{r^4}-\frac{MB}{r^3}\\
\zeta&=\frac{3Mkz}{r^4}-\frac{MC}{r^3}
\end{aligned}
\]
ausgedrückt. Dabei ist, wie man leicht sieht, $k$ gleich dem Kosinus des Winkels zwischen $An$ und $AC$. Die ersten Teile von $\xi,\eta,\zeta$ vereinigen sich offenbar zu einer einzigen Kraft $\frac{3Mk}{r^3}$, die in Richtung der Geraden $AC$ abstoßend wirkt, wenn $k$ positiv ist, und anziehend oder in der entgegengesetzten Richtung $CA$, wenn $k$ negativ ist. Ebenso setzen sich die zweiten Teile von $\xi,\eta,\zeta$ zu einer einzigen Kraft $\frac{M}{r^3}$ zusammen, deren Richtung immer parallel zu $ns$ ist. In dem besonderen Fall, dass $AC$ mit der magnetischen Achse einen rechten Winkel bildet, also $k=0$ gilt, verschwindet die erste Kraft. Die zweite allein stellt also die
\SourceLeaf{441}ganze Wirkung dar. In jedem anderen Fall sei in der Ebene, in der $n,A,s,C$ liegen, $CB$ eine Senkrechte zu $CA$, $B$ ihr Schnittpunkt mit der magnetischen Achse und [$D$ derjenige Punkt auf der Geraden $AB$, für den] $AD=\tfrac13AB$. Für den Fall, den die Figur in Band 2 der \textit{Resultate} zeigt und in dem $AC$ mit $An$ einen stumpfen Winkel bildet, also $D$ und $B$ auf der Seite des Südpols liegen, sind die beiden oben angegebenen Kräfte offenbar proportional zu den Geraden $CA$ und $AD$. Die Richtung der ersten fällt mit $CA$ zusammen, die der anderen ist parallel zu $AD$. Die Richtung ihrer Resultierenden ist also $CD$ und ihre Stärke $=\frac{CD}{AD}.\frac{M}{r^3}$. Im anderen, in der Figur an der genannten Stelle nicht gezeichneten Fall bildet $AC$ mit $An$ einen spitzen Winkel, sodass $B$ und $D$ auf der Seite des Nordpols liegen. Es gilt dasselbe Ergebnis mit dem einzigen Unterschied, dass die Richtung des Winkels des Magnetstabs auf ein Element der nördlichen Flüssigkeit nicht durch $CD$, sondern durch $DC$ ausgedrückt wird. Das muss daher an der genannten Stelle der Vollständigkeit halber noch hinzugefügt werden.
%
\clearpage
\fancyhead[L]{\small BESTIMMUNG DER ABSOLUTEN DEKLINATION.}
\SourceLeaf{442}\pdfbookmark[0]{Über die Anwendung des Magnetometers zur Bestimmung der absoluten Deklination.}{de-absolute-declination-title}\hypertarget{de-absolute-declination-title}{}\zlabel{de-absolute-declination-title}
\begin{center}
{\Large\bfseries ÜBER DIE ANWENDUNG DES MAGNETOMETERS\par\medskip ZUR BESTIMMUNG DER ABSOLUTEN DEKLINATION.}
\par\bigskip
Resultate aus den Beobachtungen des magnetischen Vereins. 1841. I.
\end{center}
Ich beabsichtige nicht, den in der Überschrift genannten Gegenstand hier noch einmal vollständig zu behandeln. Darüber ist bereits in Band 2 der \textit{Resultate} [1837. VII.] ein sehr ausführlicher Aufsatz erschienen. Ich werde mich hier auf eine einzige Hauptaufgabe beschränken, für die die dort auf S. 121—124 gegebene Herleitung unzureichend erscheint. Es geht um die Bestimmung des Azimuts der Vertikalebene, in der die optische Achse des Beobachtungsfernrohrs liegt.

Die betreffende Vertikalebene ist durch die Marke und einen festen Punkt der Skala festgelegt. Dieser Punkt wird durch den Lotfaden bestimmt, der über der Mitte des Objektivs des Beobachtungsfernrohrs herabhängt. Vom Standort des Beobachtungsfernrohrs aus muss ein entfernter Gegenstand sichtbar sein, dessen Azimut bereits anderweitig bekannt ist. Zunächst ist also der auf die Horizontalebene projizierte Winkel zwischen diesem Gegenstand und der Marke zu bestimmen. Ich nehme an, dass dafür ein Theodolit der bekannten, von \textsc{Reichenbach} eingeführten Bauart verwendet wird. Damit setze ich nicht voraus, dass derselbe Theodolit auch für die magnetischen Beobachtungen verwendet wird. Dafür kann ohne Weiteres ein besonderes Ablesefernrohr dienen.

Solche Theodolite werden gewöhnlich zu Winkel\-messungen zwischen Gegenständen in so großer Entfernung verwendet, dass eine geringe
\expandafter\def\csname HistoricalNoteText443\endcsname{Bei den weiter unten anzuführenden Beobachtungen etwa 20 Millimeter.}%
\SourceLeaf{443}Abweichung bei der Ausführung von mehreren Bedingungen, die dem Entwurf des Instruments zugrunde liegen, keinen merklichen Fehler hervorrufen kann. Tatsächlich lässt sich bei keiner mechanischen Arbeit absolute Vollkommenheit erreichen. Wenn die Gegenstände aber vergleichsweise sehr nahe sind (oder, wie im vorliegenden Fall, einer von ihnen), muss man solche Abweichungen allerdings genauer beachten. Insbesondere sind hier die folgenden Umstände zu berücksichtigen.

I. Die vertikale Drehachse, die horizontale Drehachse und die optische Achse des Fernrohrs sollten sich in einem einzigen Punkt schneiden. Soweit diese Bedingung nicht vollständig erfüllt ist, tritt eine dreifache Abweichung auf. Es seien $A,B$ die beiden Punkte auf der vertikalen beziehungsweise der horizontalen Drehachse, an denen die Achsen einander am nächsten sind. Ebenso seien $C,D$ die entsprechenden Punkte auf der horizontalen Drehachse und der optischen Achse. Man bezeichne die Abstände $AB,BC,CD$ mit $\alpha,\beta,\gamma$ und lege die Vorzeichen nach Belieben fest. Beispielsweise kann man $\alpha$ als positiv ansetzen, wenn $A$ auf derselben Seite der horizontalen Drehachse liegt wie das Okular des Fernrohrs, $\beta$ als positiv, wenn für den Beobachter am Okular $C$ rechts von $B$ liegt, und $\gamma$ als positiv, wenn $D$ oberhalb von $C$ liegt.

II. Die optische Achse des Fernrohrs sollte senkrecht zur horizontalen Drehachse stehen. Diese Bedingung lässt sich zwar mit aller erforderlichen Genauigkeit erfüllen. Um aber nach der Beobachtung eines entfernten Gegenstands einen nahen deutlich sehen zu können, muss man das Okularrohr weiter\HistoricalNote{443} herausziehen und dadurch dem Fadenkreuz eine andere Stellung zum Objektiv geben. Man darf deshalb nicht voraussetzen, dass beiden Stellungen des Okularrohrs dieselbe optische Achse entspricht, und muss damit rechnen, dass die für eine Stellung vorgenommene Berichtigung in der anderen wieder verloren geht. Der größeren Allgemeinheit halber kann man annehmen, dass die Berichtigung für keine der beiden Stellungen genau vorgenommen wurde, und den Kollimationsfehler für die erste Stellung mit $c$, für die zweite mit $c'$ bezeichnen. Man kann die Fehler als positiv ansetzen, wenn die optische Achse mit dem rechts vom Beobachter liegenden Arm der horizontalen Achse einen spitzen Winkel bildet.

\SourceLeaf{444}Gehören die Größen $\beta,\gamma$ zur ersten Okularstellung, so treten bei der zweiten offenbar etwas veränderte Werte an ihre Stelle. Wir können sie mit $\beta',\gamma'$ bezeichnen.

Zwar lässt sich der Einfluss aller dieser Abweichungen auf die Messung sowohl des horizontalen Winkels zwischen den beiden Gegenständen als auch ihrer Höhenwinkel (wenn der Theodolit zugleich einen Höhenkreis hat) leicht in exakten Gleichungen darstellen, aus denen sich die Ergebnisse mithilfe einer Gleichung vierten Grades ableiten ließen. Da aber die sieben Größen $\alpha,\beta,\gamma,\beta',\gamma',c,c'$ alle nur sehr klein sein können, kann man unbedenklich alle Größen. die in Bezug auf diese Größen zweiter oder höherer Ordnung sind, vernachlässigen und das Ergebnis ihres Einflusses in eine sehr einfache Form bringen. Hier können wir aber selbst auf diese Darstellung verzichten. Man sieht nämlich leicht, dass alle sieben Abweichungen lediglich das entgegengesetzte Vorzeichen annehmen, ohne ihren Betrag zu ändern, wenn man das Fernrohr auf die richtige Weise umlegt. Dasselbe gilt demnach auch für die Fehler der Messungen, die man bei den beiden verschiedenen Arten der Lagerung vornimmt. Der Mittelwert dieser beiden Messungen ist folglich von selbst vom Einfluss dieser Fehler frei, ohne dass man ihre einzelnen Anteile zu kennen braucht. So erhält man den wahren Wert des Winkels zwischen den beiden Vertikalebenen, die sich in der Vertikalachse des Instruments schneiden und in denen die beiden Gegenstände liegen. Dasselbe gilt für die Höhenwinkel, die sich dann auf den Punkt $A$ beziehen, für unseren gegenwärtigen Zweck aber nicht nötig sind.

Das Umlegen muss so geschehen, dass die Zapfen wieder in dieselben Lagerpfannen kommen, während die obere Seite des Fernrohrs zur unteren wird und das Objektiv an die Stelle des Okulars tritt. Dieses Umlegen entspricht also einer halben Umdrehung um die horizontale Achse, für deren Ausführung die Stützen lediglich nicht hoch genug sind. Wollte man das Fernrohr stattdessen so umlegen, dass die Zapfen in die jeweils anderen Lagerpfannen gelegt werden, während das Objektivende auf derselben Seite bleibt (was geometrisch einer halben Umdrehung um die Achse des Fernrohrs entspricht), dann würden nicht alle sieben Größen $\alpha,\beta,\gamma,\beta',\gamma',c,c'$ einfach das entgegengesetzte Vorzeichen annehmen. Nur $\gamma,\gamma',c,c'$ würden einfach das entgegengesetzte Vorzeichen annehmen. Es ist nämlich nicht sicher, dass die Stützen \textit{genau}
\expandafter\def\csname HistoricalNoteText445\endcsname{Auf der ersten Tafel des ersten Bandes der \textit{Resultate} [1836. I.] ist dieser Turm angedeutet, ungefähr so, wie er bei geschlossenem Fenster vom Standort des Theodoliten aus erscheint. Von dem Augenpunkt aus, der der perspektivischen Zeichnung eigentlich zugrunde liegt, wird der Turm durch die Wand links vom Fenster verdeckt.}%
\SourceLeaf{445}gleich weit von der Vertikalachse entfernt sind, und daher. könnte der Punkt $B$ nach einem solchen Umlegen ein anderer sein als vorher, sodass auch $\beta$ und $\beta'$ andere Werte annehmen könnten. Dass $\alpha$ dabei das entgegengesetzte Vorzeichen nicht annimmt und genau den vorigen Wert behält, ist hier allerdings unwesentlich, weil $\alpha$ im linearen Ausdruck für den Fehler der horizontalen Winkelmessung überhaupt nicht vorkommt.

Wie sich eine solche Winkelmessung für den beabsichtigten Zweck nutzen lässt, zeigt sich am einfachsten an einem Beispiel. Dafür wähle ich die letzte Anwendung des Verfahrens, die am 11. März dieses Jahres ausgeführt wurde.

Im hiesigen magnetischen Observatorium dient ein Stadtkirchturm dazu, die Beobachtungen an den wahren astronomischen Meridian anzuschließen. Seine Knopfstange ist am Standort des Beobachtungsfernrohrs durch das geöffnete nordliche Fenster frei sichtbar\HistoricalNote{445}, und zwar von der Mitte der Säule aus, die seit Juli 1837 an der Stelle des früher verwendeten hölzernen Stativs steht, im Azimut $173^0 35'25''5$. Dieses Azimut wurde bestimmt, indem man an einer anderen Stelle des Saals einen Theodoliten aufstellte, dessen Vertikalachse genau in der Flucht der Säulenmitte und des Kirchturms lag, und die Winkel zwischen diesem und zwei weiteren von dort sichtbaren Kirchtürmen maß. Die Lage dieser Türme zum Nullpunkt in der Sternwarte war durch frühere, an die Gradmessung angeschlossene Messungen genau bekannt, und das betreffende Azimut ließ sich daher aus jenen Winkelmessungen leicht berechnen.

Nun wurde ein achtzölliger \textsc{Ertel}scher Repetitionstheodolit so auf der Säule aufgestellt, dass seine Vertikalachse möglichst genau durch die Mitte der Säule ging. Der horizontale Winkel zwischen der Marke und der Knopfstange des Turms wurde bei den beiden oben beschriebenen Arten der Lagerung des Fernrohrs durch jeweils 25 Repetitionen gemessen. In der ersten Lage ergab sich der Winkel
\[
=11^0 40'54''50
\]
\SourceLeaf{446}in der zweiten
\[
=11^0 41'36''18
\]

Der wahre Wert des Winkels mit dem Scheitel in der Vertikalachse des Theodoliten ist folglich
\[
=11^0 41'15''34
\]
und damit das Azimut der Vertikalebene durch diese Vertikalachse und die Marke
\[
=161^0 54'10''16
\]

Mit diesem Vorgang war ein weiterer verbunden. Er sollte ergeben, in welchem Punkt diese Vertikalebene die Skala schneidet.

Auf das Objektivende des Theodolitfernrohrs ist ein Ring gesteckt. Er hat auf seiner Vorderfläche zwei feine, einander diametral gegenüberliegende Einschnitte und auf seiner runden Außenfläche zwei entsprechende Häkchen. Je nach Lage des Fernrohrs wird ein feiner, mit einem Gewicht beschwerter Goldfaden in das eine oder andere Häkchen eingehängt. Man dreht den Ring so, dass der Durchmesser durch die Einschnitte senkrecht zur horizontalen Drehachse des Fernrohrs steht. Man erkennt, dass diese Bedingung erfüllt ist, wenn der im oberen Einschnitt liegende Lotfaden zugleich genau auf den unteren ausgerichtet ist. Dazu muss man das Fernrohr nahezu horizontal stellen und es nur so weit nach unten neigen, dass der Faden gerade noch frei vor dem Ring hängt. Die Übereinstimmung prüft man mit einer Lupe. Der Lotfaden hängt in sehr geringer Entfernung vor der Skala. Nun sind die entsprechenden Punkte der Skala in den beiden verschiedenen Lagen des Fernrohrs zu notieren, wobei es jedes Mal auf die Marke oder genauer in deren Vertikalebene gerichtet wird. Genau genommen sind damit die Punkte der Skala gemeint, die in der Vertikalebene durch die Marke und den Lotfaden liegen. Das kann man unmittelbar im Spiegel des Magnetometers erkennen, wenn der Theodolit selbst als Ablesefernrohr dienen soll, die Skala sich also in einer dafür geeigneten Höhe befindet. Es ist wohl überflüssig darauf hinzuweisen, dass es in diesem Fall notwendig werden kann, den Magnetstab
\SourceLeaf{447}des Magnetometers mithilfe eines aus der Ferne wirkenden Ablenkungsstabs erst in eine Stellung zu bringen, in der der betreffende Skalenpunkt nahe am Fadenkreuz des Theodolitfernrohrs erscheint. Im hiesigen magnetischen Observatorium werden die magnetischen Beobachtungen jetzt mit einem besonderen Ablesefernrohr vorgenommen, das sich weniger hoch über der Säule befindet als das Theodolitfernrohr. Mit diesem ist das Bild der Skala im Spiegel des Magnetometers nicht sichtbar, da die Skala in einer der Lage des Ablesefernrohrs entsprechenden Höhe angebracht ist. Zur Bestimmung des Skalenpunkts, der dem vom Theodolitfernrohr herabhängenden Lotfaden entspricht, habe ich daher das Ablesefernrohr selbst verwendet. Es wurde zu diesem Zweck nahe der Marke in der betreffenden Vertikalebene aufgestellt. Dass man es mit dieser letzten Bedingung nicht allzu genau nehmen muss, versteht sich von selbst, da der Lotfaden, wie bereits bemerkt, in geringer Entfernung vor der Skala hängt. Auf diese Weise fand man, dass der Lotfaden
\begin{quote}
bei der ersten Lage des Theodolitfernrohrs dem Skalenpunkt $850.8$ entsprach und

 bei der zweiten Lage dem Punkt $849.4$,
\end{quote}
woraus man schließen darf, dass die Vertikalebene durch die Marke und die Vertikalachse des Theodoliten, deren Azimut oben bestimmt wurde, die Skala im Punkt $850.1$ schneidet.

Die Bestimmung des Azimuts der Vertikalebene, in der die optische Achse des Beobachtungsfernrohrs liegt, bietet nun keine weitere Schwierigkeit. Entspricht der vor der Mitte seines Objektivs herabhängende Lotfaden dem Skalenpunkt $850{,}1+n$, so genügt es (da vorausgesetzt wird, dass die Skala senkrecht zu jener Ebene steht), das Produkt $n.206265''$ durch die horizontale Entfernung der Skala von der Marke, ausgedrückt in Skalenteilen, zu teilen und den Quotienten mit seinem Vorzeichen zu $161^0 54'10''16$ zu addieren. Gegenwärtig ist diese Entfernung $=9638.7$. Diente also der Theodolit selbst zum Beobachten, so wäre dieses Azimut in der ersten Lage des Fernrohrs
\[
=161^0 54'25''1
\]
in der zweiten Lage dagegen
\[
=161^0 53'55''2
\]
\SourceLeaf{448}Zum Beobachten dient aber, wie bereits bemerkt, ein besonderes Ablesefernrohr. Dieses wurde nach Abschluss der obigen Vorgänge so aufgestellt, dass der Lotfaden dem Punkt $850.0$ entsprach, wenn die optische Achse auf die Vertikale durch die Marke gerichtet war. Das gesuchte Azimut ist daher
\[
=161^0 54'8''0
\]

Zu dem hier behandelten Verfahren seien noch ein paar Bemerkungen hinzugefügt.

I. Hat die horizontale Achse in ihren Lagern etwas Spiel in Längsrichtung, muss man dafür sorgen, dass sie bei den einzelnen Winkelmessungen immer dieselbe Lage zu den Stützen hat. Dazu kann man jedes Mal durch leichten Druck gegen das Ende eines bestimmten Zapfens das Spiel auf einer Seite beseitigen. Ohne diese Vorsicht könnte man nicht darauf rechnen, dass die oben mit $\beta$ bezeichnete Größe in der ersten Lage des Fernrohrs bei allen Repetitionen immer denselben Wert und in der zweiten immer genau den entgegengesetzten Wert behält.

II. Für die hier beschriebenen Vorgänge braucht die optische Achse des Theodolitfernrohrs in keiner der beiden Okularstellungen genau justiert zu sein, also senkrecht zur horizontalen Drehachse zu stehen. Dient der Theodolit aber zugleich als Ablesefernrohr, muss diese Justierung vor einem solchen Gebrauch tatsächlich vorgenommen werden, und zwar für die Stellung des Okularrohrs, in der man beobachtet oder in der die Marke und das Spiegelbild der Skala deutlich erscheinen. Bekanntlich prüft man durch Umlegen, ob die optische Achse senkrecht zur horizontalen Drehachse steht. Man benutzt dazu gerade das Umlegen, das bei den obigen Winkelmessungen \textit{nicht} angewandt werden durfte [S. 439 d. B.], indem man die Zapfen in die jeweils gegenüberliegenden Lager legt, ohne die Richtung, in die das Fernrohr zeigt, umzukehren. Gewöhnlich bezieht sich eine solche Prüfung auf die Stellung des Okularrohrs, in der man sehr weit entfernte Gegenstände deutlich sieht. und in diesem Fall ist tatsächlich nichts weiter nötig, als dass ein solcher Gegenstand vor und nach dem Umlegen auf dem Fadenkreuz erscheint. Wenn aber im vorliegenden Fall der vor der Mitte des Objektivs herabhängende Lotfaden nach dem Umlegen eine andere Lage hat als zuvor, muss man neben dem ersten Zielpunkt einen zweiten verwenden, der um denselben Betrag versetzt ist. Offenbar muss auch ein an%
\SourceLeaf{449}%
stelle des Theodoliten verwendetes besonderes Ablesefernrohr derselben Justierung unterzogen werden und dafür geeignet aufgestellt sein. Selbstverständlich muss auch die horizontale Drehachse richtig nivelliert sein. Die beiden bei den hiesigen Magnetometern verwendeten Ablesefernrohre sind fast genauso aufgestellt wie Theodolite, nur ohne geteilte Kreise, und haben eine erheblich stärkere optische Leistung als Theodolitfernrohre gewöhnlich haben.

Es sei noch bemerkt, dass der \textit{Einfluss} eines Kollimationsfehlers auf das Azimut der optischen Achse nur ein sehr kleiner Bruchteil des Kollimationsfehlers selbst ist. Dieser Bruchteil wird durch die Differenz der Sekanten der beiden Neigungen bestimmt, wenn das Fernrohr einmal auf die Marke und dann auf den Spiegel gerichtet ist. Beim hiesigen Unifilarmagnetometer betragen diese Neigungen $1^0 55'$ und $5^0 16'$. Der Unterschied der Azimute der optischen Achse bei der Ausrichtung auf Marke und Spiegel beträgt folglich nur $\frac{1}{272}$ des Kollimationsfehlers selbst. Unter ähnlichen Umständen wird es daher gewöhnlich genügen, die Kollimation an einem entfernten Gegenstand zu justieren. Denn sofern das Fadenkreuz durch diese Justierung nicht weit aus der Mitte des Okularrohrs geraten ist, kann ein weiteres Herausziehen des Okularrohrs kaum einen Kollimationsfehler von mehr als einem kleinen Bruchteil einer Bogenminute erzeugen, sodass dessen Einfluss ganz unmerklich bleibt.

III. Der Lotfaden bleibt ständig am Beobachtungsfernrohr hängen, damit eine unbeabsichtigte Verschiebung der Skala sofort erkennbar wird. Tritt eine solche Verschiebung ein, kann man die Skala entweder wieder in ihre frühere Stellung bringen oder in der Rechnung von dem Punkt der Skala aus zählen, der dem Lotfaden nach der Verschiebung entspricht, und zwar ebenso wie zuvor vom früheren Punkt aus. Bei der gegenwärtigen Art, die Skala im magnetischen Observatorium an der Säule zu befestigen, kommen unbeabsichtigte Verschiebungen allerdings überhaupt nicht mehr vor.

%
\clearpage
\fancyhead[L]{\small BEOBACHTUNGEN DER MAGNETISCHEN INKLINATION.}
\SourceLeaf{450}\pdfbookmark[0]{Beobachtungen der magnetischen Inklination in Göttingen.}{de-inclination-observations-title}\hypertarget{de-inclination-observations-title}{}\zlabel{de-inclination-observations-title}
\begin{center}
{\Large\bfseries BEOBACHTUNGEN\par\medskip DER MAGNETISCHEN INKLINATION IN GÖTTINGEN.}
\par\bigskip
Resultate aus den Beobachtungen des magnetischen Vereins. 1841. II.
\end{center}
\begingroup
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{#1.}{de-inclination-observations-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}%
\Article{1}
Das Inklinometer, mit dem die hier mitzuteilenden Beobachtungen angestellt wurden, stammt von \textsc{Robinson}. Es war das letzte Instrument dieser Art, das der ausgezeichnete Instrumentenbauer geliefert hat.

Der vertikale Kreis hat im Lichten einen Durchmesser von $241.169$ Millimetern und ist in Abständen von zehn Minuten geteilt. Der Abstand zwischen den inneren Enden zweier Teilstriche beträgt daher $0.351$ Millimeter. Die Teilstriche erscheinen auch im Mikroskop bei beträchtlicher Vergrößerung sehr edel. Durch Messungen an mehreren von ihnen habe ich ihre Breite zu $=0.024$ Millimetern bestimmt, sodass ein Teilstrich nahezu $41$ Bogensekunden abdeckt.

Der Durchmesser des horizontalen Kreises, dort gemessen, wo das Ende des Indexstrichs die Teilstriche trifft, beträgt $148$ Millimeter. Die Teilung erfolgt in halben Graden, und der Nonius gibt einzelne Minuten an. Es wird nur eine Ablesung vorgenommen.

Die Grade des Vertikalkreises sind von beiden Endpunkten eines horizontalen Durchmessers nach oben und unten bis $90$ gezählt. Diese Einrichtung mag bei gewöhnlichen Beobachtungen vielleicht bequem erscheinen, führt aber leicht zu Verwirrung, wenn man eine absichtlich belastete Nadel verwendet und diese dadurch in einen anderen Quadranten gerät oder wenn man auch in einer zum magnetischen Meridian senkrechten Vertikalebene beobachtet. Jedenfalls macht diese Einrichtung in sol%
\SourceLeaf{451}%
chen Fällen eine etwas umständlichere und weniger übersichtliche Protokollführung nötig. Ich würde daher eine in derselben Richtung fortlaufende Graduierung von $0$ bis $360^0$ oder zweimal von $0$ bis $180^0$ vorziehen. Ich habe mir angewöhnt, im unteren Quadranten links oder im oberen rechts anstelle der eingravierten Zählung sofort die Ergänzung zu $180^0$ aufzuschreiben. In dieser Form sind alle Ablesungen in diesem Aufsatz angegeben. Auf dem Horizontalkreis laufen die Zahlen zweimal in derselben Richtung von $0$ bis $180^0$. Natürlicher und bequemer wäre eine durchgehende Zählung bis $360^0$, und in dieser Form habe ich die hier vorkommenden Ablesungen angesetzt.

An der Libelle entspricht ein Ausschlag von einem Millimeter einer Neigung von $9$ Bogensekunden.

\Article{2}
Zu dem Instrument gehören vier Nadeln, die ich durch die Zahlen $1,2,3,4$ unterscheide. Die beiden letzten haben drehbare Achsen. Auf diese Einrichtung werde ich weiter unten zurückkommen. Bei der mikroskopischen Messung war an allen acht Zapfen kein Unterschied in der Dicke zu erkennen. Ich habe diese Dicke zu $=0.590$ Millimetern bestimmt. Die Nadeln $1$ und $2$ wiegen je $16.5$ Gramm, die beiden anderen je $20.5$ Gramm.

Die einzelnen Nadeln unterscheiden sich geringfügig in ihrer Länge. Die Messung ergibt
\begin{center}
\begin{tabular}{crcrl}
für &$1$&$.\quad.\quad.\quad.\quad.\quad.$&$240.931$&Millimeter\\
&$2$&$.\quad.\quad.\quad.\quad.\quad.$&$240.866$&—\\
&$3$&$.\quad.\quad.\quad.\quad.\quad.$&$240.938$&—\\
&$4$&$.\quad.\quad.\quad.\quad.\quad.$&$240.954$&—
\end{tabular}
\end{center}
Die kürzeste Nadel ist also nur um $0.303$ und die längste nur um $0.215$ Millimeter kürzer als der lichte Durchmesser des Kreises. Das erleichtert zwar eine genauere Ablesung, hat aber zugleich zur Folge, dass schon eine sehr geringe Exzentrizität die freie Bewegung der Nadel stören kann. Daher ist es schwierig, die Teile des Instruments, von deren Stellung die Exzentrizität abhängt, ganz zufriedenstellend einzustellen, zumal ihre Stellungen noch vier weiteren, insgesamt also \textit{sechs} Bedingungen genügen müssen.

\SourceLeaf{452}\Article{3}
Diese sechs Bedingungen sind die folgenden.

Die beiden Achatplatten, auf deren oberen Kanten die Zapfen der Nadel bei der Beobachtung liegen, sollen durch die beiden Schraubenpaare, auf denen sie ruhen, so eingestellt sein, dass

1) ihre oberen Kanten in einer einzigen Ebene liegen,

2) diese Ebene senkrecht zur Ebene des Vertikalkreises steht und

3) unterhalb der Mitte dieses Kreises liegt, und zwar in einem Abstand gleich der halben Dicke eines Zapfens,

4) die Schnittlinie dieser beiden Ebenen mit der Vertikalachse einen rechten Winkel bildet.

Ferner müssen die Pfannen, mit denen man die Nadel von den Achatplatten abhebt und wieder auflegt und die mit etwas Spielraum zum Verschieben auf den Heberahmen geschraubt sind. so eingestellt sein, dass nach dem Auflegen der Nadel

5) ihre Achse senkrecht zu der zuletzt (in 4) genannten Schnittlinie steht (also zusammen mit Bedingung 2 auch senkrecht zur Ebene des Vertikalkreises) und zugleich

6) den vertikalen Durchmesser des Kreises trifft.

Die Bedingungen 1, 2, 4 zusammengenommen ersetzen eine einzige Bedingung. Bei genau senkrechter Stellung der aufrechten Drehachse soll eine horizontale Ebene die Kanten beider Achatplatten der Länge nach oder in zwei Linien berühren. Das setzt voraus, dass die Ebene des Vertikalkreises parallel zu jener Drehachse ist und daher mit ihr zugleich senkrecht steht. Man kann das als siebte Bedingung betrachten. Im Vertrauen auf die Geschicklichkeit des Instrumentenbauers setzt man sie gewöhnlich stillschweigend voraus. Das Instrument bietet in seiner jetzigen Form keine Mittel, sie zu prüfen und gegebenenfalls zu berichtigen.

\Article{4}
Bei den Beobachtungen, die in diesem Aufsatz angegeben werden, bin ich bei der Prüfung der genannten Bedingungen mangels anderer Mittel folgendermaßen vorgegangen.

\SourceLeaf{453}Zur Prüfung der \textit{ersten} Bedingung benutzte ich das Planglas eines sogenannten künstlichen Horizonts. Nachdem zuvor der Rahmen mit den Pfannen entfernt worden war, legte ich es so auf die Achatlager, dass die matt geschliffene Rückseite nach oben zeigte. Ist die Bedingung nicht erfüllt, wird stets nur \textit{eine} Achatplatte auf ihrer ganzen Länge berührt, die andere an einem Endpunkt. Das erkennt man. wenn der Fehler nicht sehr gering ist, schon mit bloßem Auge. Eine auf die Glasplatte gestellte Libelle bietet größere Genauigkeit und Sicherheit, indem sie zeigt, ob die Glasplatte zwei verschiedene Berührungslagen hat oder nur eine. Man sieht leicht, dass man mithilfe dieser Libelle nach Erfüllung der ersten Bedingung auch die \textit{zweite} und \textit{vierte} prüfen kann.

Zur Prüfung der \textit{fünften} Bedingung muss man die Nadel in zwei verschiedene Gleichgewichtslagen bringen. In beiden haben die Zapfen dieselbe Lage auf den Lagern (oder dieselbe Nadelfläche liegt vorne), und die Nadel ist nur mäßig gegen die Horizontale geneigt. Das Ende, das in der einen Lage links war, liegt aber in der anderen rechts. Am bequemsten erhält man diese beiden Lagen durch geeignete Belastungen der Nadel. Die betreffende Bedingung ist erfüllt, wenn die Schneide jedes Nadelendes in der einen Lage genauso weit vor den Kreisrand tritt wie in der anderen. In Gegenden, in denen die Inklination nur mäßig ist, ließen sich die beiden Lagen bereits durch eine bloße halbe Umdrehung des Instruments herstellen, sodass die Ebene des Kreises in beiden Fällen nahe am magnetischen Meridian liegt.

Eine ähnliche Prüfung lässt sich auch für die \textit{zweite} Bedingung anwenden. Dabei müssen allerdings zwei entgegengesetzte, nahezu vertikale Lagen der Nadel hergestellt werden. Die eine ergibt sich von selbst, wenn man die Kreisebene nahezu senkrecht zum magnetischen Meridian stellt, die andere entweder durch eine geeignete Belastung oder durch Umkehren der Pole. Man sieht aber leicht, dass dieses Verfahren mit dem oben erwähnten Verfahren mithilfe der Libelle nur dann gleichwertig ist, wenn die siebte Bedingung erfüllt ist. Durch Verbindung beider Methoden erhält man somit eine Art Prüfung dieser Bedingung selbst. Sie kann freilich nur sehr unvollkommen sein, da sich nur schätzen lässt, ob die Nadelschneide gleich weit vor den Kreisrand tritt.

\expandafter\def\csname HistoricalNoteText454\endcsname{Mit Ausnahme der vom 23. September.}%
\SourceLeaf{454}Dieselben kombinierten Lagen der Nadel dienen zugleich zur Prüfung der beiden übrigen Bedingungen. Die \textit{sechste} Bedingung ist erfüllt, wenn jedes Nadelende in der ersten nahezu horizontalen Lage genauso weit von der Innenfläche des Kreises entfernt ist wie in der zweiten. Für die \textit{dritte} Bedingung gilt Entsprechendes bei den nahezu vertikalen Lagen. Wenn die beiden Nadelhälften genau gleich lang wären, würde es zur Prüfung offenbar genügen, die Abstände beider Nadelenden von der Innenfläche des Kreises in jeweils einer nahezu horizontalen und einer nahezu vertikalen Lage miteinander zu vergleichen. Bei unserem Instrument, bei dem die Zwischenräume allgemein so klein sind, genügt das aber nicht, und selbst eine sehr geringe Ungleichheit zwischen den beiden Nadelhälften wird dabei schon bemerkbar.

\Article{5}
Wie schwierig es ist, auf diese Weise alle Bedingungen zugleich zu erfüllen, zeigt schon der Umstand, dass die beiden Schrauben, auf denen jede Achatplatte ruht, nur acht Millimeter voneinander entfernt sind. Da die Steigung eines Schraubengewindes $0.283$ Millimeter beträgt, dreht bereits eine halbe Umdrehung einer Schraube die betreffende Achatplatte um einen Grad.

Sehr erleichtert wird die Arbeit jedoch durch eine besondere Vorrichtung, die ich erst später anfertigen ließ und mit der sich die Kanten der Achatplatten in eine einzige Ebene bringen lassen, die dann waagerecht eingestellt wird. Ich halte mich jetzt aber nicht mit ihrer Beschreibung auf, da sie für die hier behandelten Beobachtungen\HistoricalNote{454} noch nicht verwendet werden konnte. Eine zweite Vorrichtung, die ebenfalls erst nach Abschluss der Beobachtungen fertig wurde, dient zur genauen Bestimmung der Abweichung des Hauptkreises von der Vertikalen. Sie ergab eine Abweichung von \textit{zehn Minuten}. Diese zu beseitigen wird jedoch erst eine Änderung am Instrument erfordern. Im Übrigen kann der Einfluss dieser Abweichung auf die Inklinationen nicht einmal eine Bogensekunde betragen.

Überhaupt muss ich darauf hinweisen, dass kleine Fehler in den verschiedenen Justierungen nur einen kaum merklichen Einfluss auf die Inklina%
\SourceLeaf{455}%
tionsbestimmungen haben können. Der Einfluss eines Teils der Fehler auf die Stellung der Nadel ist in Bezug auf diese Fehler nur von zweiter Ordnung. Die Wirkung der übrigen Fehler, insbesondere einer Exzentrizität und einer Neigung der die Achatplatten berührenden Ebene in der Richtung parallel zur Ebene des Kreises (Fehler gegen die Bedingungen 3, 6 und 4), wird durch die Kombination der einzelnen Beobachtungen vollständig beseitigt. Ich kann daher dem Urteil \textsc{Horner}'s, man müsse \textit{vor allem} auf die Beseitigung dieses letzten Fehlers achten (Physik. Wörterb. 5. Band, S. 759), nicht zustimmen. Ich halte diesen Fehler für denjenigen, auf dessen vollständige Beseitigung es am wenigsten ankommt.

\Article{6}
Die hier angegebenen Inklinationsbeobachtungen wurden alle im Freien an dem in den \textit{Resultaten} 1840. II. [S. 433 d. B.] bezeichneten Ort angestellt. Ein Schutzdach hielt die Sonnenstrahlen vom Instrument ab. Das Instrument wurde so auf dem Stein aufgestellt, dass die Gerade durch zwei Fußspitzen nahezu senkrecht zum magnetischen Meridian stand. Für diese Stellung waren die Plätze der drei Füße markiert. Die genaue magnetische Ausrichtung des Instruments wurde mithilfe einer mitgelieferten Hilfsnadel erreicht, die mit einem Achathütchen auf eine Spitze gehängt wird. Der Träger dieser Spitze hat zwei kurze zylindrische Seitenarme, die in die beiden Pfannen eingelegt werden. Durch das Gewicht des frei herabhängenden Teils des Trägers stellt sich die Spitze von selbst senkrecht. Ich habe diese Art der Ausrichtung öfter mit der sonst üblichen Methode der entsprechenden Neigungen in zwei Stellungen des Vertikalkreises kombiniert, in denen er nahezu senkrecht zum magnetischen Meridian steht. Dabei habe ich immer nur ganz unerhebliche Unterschiede gefunden. Daraus geht hervor, dass die Hilfsnadel hinreichend empfindlich ist und keine konstante Abweichung hervorruft. Eine geringe Abweichung der Vertikalebene, in der man beobachtet, vom ohnehin während der Beobachtungen nicht ganz unveränderlichen magnetischen Meridian hat im Übrigen auf die Neigung der Inklinationsnadel nur einen Einfluss zweiter Ordnung, der als ganz unmerklich gelten kann.

\SourceLeaf{456}\Article{7}
Selbst die geschicktesten Instrumentenbauer können den Schwerpunkt einer Nadel nur annähernd mit der Drehachse zur Deckung bringen. Fast immer bleibt eine Abweichung zurück. Ihren Einfluss auf die Einstellung der Nadel soll man durch Kombination von Beobachtungen unter mehrfach veränderten Umständen ermitteln oder beseitigen. Zu diesen Änderungen gehört wesentlich die Umkehrung der Nadelpole. Unter sonst gleichen Umständen ist jener Einfluss umso stärker, je schwächer die Nadel magnetisiert ist. Da man aber nicht berechtigt ist, anzunehmen. dass die Stärke des Nadelmagnetismus nach der Umkehrung der Pole wieder genauso groß ist wie vorher, hängt eine genaue Reduktion der Beobachtungen davon ab, dass man das Verhältnis dieser Stücke kennt. Man ermittelt es durch Beobachtung der Schwingungsdauer der Nadel. Ich habe jedoch aus mehreren Gründen \textit{horizontalen} Schwingungen den Vorzug gegeben und zu ihrer Beobachtung einen besonderen Apparat verwendet, den Herr Inspektor \textsc{Meyerstein} angefertigt hatte. Die Nadel schwingt in einem Holzkasten mit verglasten Deckeln. Dabei ruht sie auf einem leicht gearbeiteten Bügel, der an einem $270$ Millimeter langen, durch eine Glasröhre vor Luftzug geschützten Seidenfaden hängt. Beim Schwingen bewegen sich ihre Enden an zwei Gradbögen entlang, die jeweils $40$ Grad umfassen, in halbe Grade geteilt sind und es erlauben, $5$ Minuten sicher zu schätzen. Die Schwingungsdauer jeder Nadel wurde vor und nach dem Umstreichen jeweils aus $150$ Schwingungen bestimmt, die auf drei Reihen verteilt waren. Nach gehöriger Reduktion auf unendlich kleine Bögen ergeben diese Reihen stets vorzüglich übereinstimmende Resultate. Gewöhnlich begann man mit einem Schwingungsbogen von etwa $36$ Grad. Es verdient hier Beachtung, dass der Schwingungsbogen im Gegensatz zu den in den \textit{Resultaten} 1837. IV [S. 385 d. B.] erwähnten Erfahrungen mit schwereren Stäben an allen Tagen und bei allen Nadeln nahezu gleich schnell abnahm. Die Zeit, in der der Bogen auf seinen vierten Teil zurückging, betrug daher mit geringen Schwankungen $14$ Minuten. Übrigens wurden diese Schwingungsbeobachtungen stets in der Sternwarte auf einem Steinpostament angestellt. Es kommt dabei weniger auf die absolute Dauer an als auf das Verhältnis, das durch die geringen, möglicherweise an diesem Ort auftretenden fremden Einflüsse nicht merklich beeinflusst werden kann.

\expandafter\def\csname HistoricalNoteText457\endcsname{Das auffallendste Beispiel dieser Art wird im \textit{Fifth Report of the British association for the advancement of Science} auf S. 142 angeführt. Die acht Nadeln, mit denen Kapitän Ross in London die Inklination bestimmte, ergaben Unterschiede von bis zu 41 Minuten, obwohl die Beobachtungen mit jeder einzelnen Nadel zahlreich waren und untereinander gut übereinstimmten. Die Ursache dieser sonderbaren Erscheinung, über die keine näheren Einzelheiten mitgeteilt werden, hat man in England der nicht vollkommen zylindrischen Gestalt der Zapfen zugeschrieben. Gerade deshalb versuchte man es mit drehbaren Zapfen.}%
\SourceLeaf{457}\Article{8}
Mit den im Sommer 1842 angestellten Inklinationsbeobachtungen be\-zweckte ich neben der Feststellung der für diese Zeit geltenden magnetischen Inklination auch, den Grad der Genauigkeit zu bestimmen, den man mit dem verwendeten Instrument erreicht. Es schien mir nicht zu genügen, die Zuverlässigkeit der Endresultate, auf die so viele verschiedene Umstände Einfluss haben, anhand der Unterschiede abzuschätzen, die sich in den Einstellungen der Nadel bei wiederholtem Abheben \textit{mit dem Pfannenhebel} ergeben. Ebenso wenig kann dazu der bloße Vergleich der Inklinationsresultate aus Beobachtungen an verschiedenen Tagen dienen, da sich dabei die zufälligen, dem Instrument zuzuschreibenden Beobachtungsfehler mit den wirklichen Schwankungen der Inklination selbst vermischen. Ich war außerdem gespannt, ob meine vier Nadeln übereinstimmende Ergebnisse liefern würden oder ob sie, wie es einigen Beobachtern ergangen ist\HistoricalNote{457}, deutlich und erheblich voneinander abweichen würden.

Diese Überlegungen bewogen mich, die Beobachtungen etwas anders als üblich anzuordnen. Das Wesentliche des Unterschieds ergibt sich aus dem Folgenden.

Gewöhnlich beobachtet man den Stand der Nadel, das heißt die Stellung beider Spitzen gegenüber der Teilung des Kreises, in vier verschiedenen Kombinationen aus der Stellung des Kreises und der Art, wie die Nadel eingelegt ist. Dabei können die geteilte Fläche des Kreises und die markierte Fläche der Nadel nach Osten oder Westen, in dieselbe oder in entgegengesetzte Himmelsrichtungen weisen. Nach der Umkehrung der Pole wiederholt man dieselben Kombinationen, sodass insgesamt $16$ Ablesungen vorliegen. Sofern sich diese infolge einer starken Abweichung des Nadelschwerpunkts von ihrer Zapfenachse nicht erheblich unterscheiden, nimmt man ihr einfaches arithmetisches Mittel als Inklination. Im entgegengesetzten Fall wendet man ein aufwendigeres Rechenverfahren an. Es versteht sich, dass jede der $16$ Zahlen
\SourceLeaf{458}selbst schon das Mittel aus einer kleineren oder größeren Anzahl von Einstellungen sein kann, die man in jeder Kombination durch wiederholtes Abheben erhält.

Das von mir befolgte Verfahren unterscheidet sich davon dadurch, dass ich an jedem Tag mit zwei Nadeln beobachtete, ohne zwischen den Beobachtungen die Pole umzukehren. Die Umkehrung der Pole geschah zwischen zwei aufeinanderfolgenden Beobachtungen, und zwar abwechselnd immer nur an einer Nadel. Man sieht, dass auf diese Weise die Beobachtungen von vier Tagen alle Kombinationen der verschiedenen Polarisierungen beider Nadeln umfassen, wie es bei den Nadeln 1 und 3 vom 6. bis 9. Juli und bei den Nadeln 2 und 4 vom 17. bis 20. Juli der Fall war. Setzte man diese ähnlich kombinierten Wechsel über acht Beobachtungstage fort, wie es mit den Nadeln 1 und 2 vom 20. Mai bis 5 Juni und mit den Nadeln 3 und 4 vom 8. bis 25. Juni geschah, so erhielt man also jede Kombination der Polarisierungen zweimal. Die Beobachtungen wurden an jedem Tag so angeordnet, dass die Ergebnisse beider Nadeln möglichst gleichzeitig gewonnen wurden. Dazu beobachtete man zuerst die vier oben erwähnten Kombinationen an der einen Nadel vollständig, jede mit viermal wiederholtem Auflegen. Dann folgten die entsprechenden Kombinationen an der zweiten Nadel mit achtmal wiederholtem Auflegen. Schließlich beobachtete man an der ersten Nadel erneut dieselben Kombinationen, aber in umgekehrter Reihenfolge und mit viermal wiederholtem Auflegen.

Bei dieser Anordnung liefern die Beobachtungen eines Tages für sich allein noch keine Inklinationsbestimmung. Verbindet man sie jedoch mit den Beobachtungen des folgenden Tages, so zeigt die nicht umgestrichene Nadel offenbar, um wie viel die Inklination an den beiden Tagen verschieden war. Die einseitigen Beobachtungen an der anderen Nadel können danach auf einen einzigen Zeitpunkt reduziert und dadurch vervollständigt werden. Für eine strengere Behandlung, die sämtliche Beobachtungen aller 24 Tage umfasst, muss jedoch zuerst das Verhältnis der Teilergebnisse zueinander näher erörtert werden.

\Article{9}
Diese in mehr als einer Hinsicht wichtige Entwicklung lässt sich am bequemsten an ein Beispiel aus einer auf ge%
\SourceLeaf{459}%
wöhnliche Weise angestellten Beobachtung anknüpfen. Solche Beobachtungen habe ich auch an mehreren Tagen gemacht.

Ich wähle dazu die Beobachtung mit der Nadel 1 vom 23. September 1842 vormittags von $8\frac{1}{2}$ bis $11$ Uhr. Die magnetische Ausrichtung wurde auf die in Artikel 6 angegebene Weise mit der Hilfsnadel erreicht. Der Index des Azimutalkreises, dessen von links nach rechts zunehmende Grade ich, wie schon oben bemerkt, von $0$ bis $360^0$ durchzähle, zeigte bei der Stellung des Vertikalkreises im Meridian mit der geteilten Seite nach Osten $90^0\ 5'$.

Außer den üblichen acht Kombinationen im magnetischen Meridian beobachtete ich an diesem Tag noch ebenso viele in der zu ihm senkrechten Vertikalebene. Ich nehme diese Beobachtungen hier mit auf, da sie Gelegenheit zu mehreren Erörterungen geben. Die Nadel ist wie die drei anderen auf einer Seite an den Enden mit den Buchstaben $A$, $B$ markiert, sodass man ihre Polarisierung und die Art ihrer Einlage leicht unterscheiden kann. In jeder der $16$ Kombinationen wurde die Nadel fünfmal mit dem Pfannenhebel auf die Achatplatten gelegt. In der folgenden Übersicht gebe ich aber nur die Mittelwerte der zusammengehörigen Einstellungen an.

\begin{center}
\textit{Nadelende $B$ Nordpol.}\par\smallskip
{\fontsize{9}{11}\selectfont
\begin{tabular}{c||cc||cc}
Azimutal&\multicolumn{4}{c}{Markierte Nadelfläche}\\
Kreis&\multicolumn{2}{c||}{vorne}&\multicolumn{2}{c}{hinten}\\
&unten&oben&unten&oben\\\hline
$90^0\ 5'$&$67^0\ 27'\ 54''$&$67^0\ 29'\ 36''$&$67^0\ 45'\ 39''$&$67^0\ 44'\ 51''$\\
$180\ 5$&$89\ 52\ 39$&$89\ 52\ 51$&$90\ 12\ 30$&$90\ 10\ 30$\\
$270\ 5$&$112\ 18\ 39$&$112\ 16\ 45$&$112\ 38\ 51$&$112.\ 33\ 54$\\
$0\ 5$&$89\ 58\ 33$&$89\ 57\ 48$&$90\ 13\ 27$&$90\ 10\ 54$
\end{tabular}}
\par\medskip
\textit{Nadelende $A$ Nordpol.}\par\smallskip
{\fontsize{9}{11}\selectfont
\begin{tabular}{c||cc||cc}
$90^0\ 5'$&$68^0\ 2'\ 51''$&$68^0\ 2'\ 33''$&$67^0\ 35'\ 15''$&$67^0\ 37'\ 0''$\\
$180\ 5$&$90\ 14\ 48$&$90\ 12\ 21$&$89\ 51\ 12$&$89\ 51\ 36$\\
$270\ 5$&$112\ 27\ 21$&$112\ 22\ 33$&$112\ 7\ 6$&$112\ 5\ 33$\\
$0\ 5$&$90\ 16\ 15$&$90\ 14\ 0$&$89\ 53\ 54$&$89\ 54\ 18$
\end{tabular}}
\end{center}

\Needspace{6\baselineskip}
\SourceLeaf{460}Für die Dauer einer horizontalen Schwingung ergab sich
\begin{center}
\begin{tabular}{lll}
vor den Beobachtungen&$.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.$&$5''83555$\\
nach den Beobachtungen&$.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.$&$5.87416$
\end{tabular}
\end{center}

\Article{10}
Ich gehe nun zunächst auf die Unterschiede zwischen den Ablesungen an der unteren und der oberen Spitze ein. Sie hängen davon ab, dass die Zapfenachse weder durch den Mittelpunkt der Teilung noch durch die Gerade geht, die die beiden Spitzen der Nadel verbindet. Bezeichnen wir mit $x$, $y$ die Koordinaten des Schnittpunkts der Zapfenachse mit der Kreisebene, bezogen auf den Mittelpunkt der Teilung und ausgedrückt in Bogenteilen des inneren Kreisumfangs. Dabei sei $x$ parallel zum Durchmesser durch die beiden Nullpunkte und nach rechts positiv, $y$ parallel zum Durchmesser durch die beiden $90^0$-Punkte und nach oben positiv. Ferner bezeichne $180^0-z$ den Winkel zwischen den beiden Ebenen, die durch die Zapfenachse und die Spitzen $A$ und $B$ gelegt werden. Denkt man sich die Nadel horizontal und die markierte Seite nach oben gerichtet, so wird der Winkel von $A$ nach $B$ von links nach rechts gezählt. Schließlich sei $l$ das Mittel der beiden Ablesungen. Ihr Unterschied, verstanden als obere Ablesung minus untere Ablesung, ist dann
\[
=2x\sin l+2y\cos l\pm z
\]
Dabei gilt das obere Zeichen, wenn zugleich die markierte Fläche vorne und $A$ oben ist (hier also der Südpol) oder wenn jene Fläche hinten und $B$ oben ist. In den beiden anderen Fällen gilt das untere Zeichen.

Die obigen Beobachtungen ergeben so $16$ Gleichungen, aus denen man nach der Methode der kleinsten Quadrate erhält
\[
\begin{aligned}
x&=-38''3\\
y&=+153.2\\
z&=+75.4
\end{aligned}
\]
\Needspace{20\baselineskip}
Der Vergleich ergibt dann bei Anordnung nach der Größe von $l$
\SourceLeaf{461}\begin{center}
{\fontsize{9}{11}\selectfont
\begin{tabular}{c|r|r|r}
$l$&Beobachtung&Rechnung&Fehler\\\hline
$67^0\ 28'\ 45''$&$+102''$&$+122''$&$-20''$\\
$67\ 36\ 7$&$+105$&$+121$&$-16$\\
$67\ 45\ 15$&$-48$&$-30$&$-18$\\
$68\ 2\ 42$&$-18$&$-32$&$+14$\\
$89\ 51\ 24$&$+24$&$0$&$+24$\\
$89\ 52\ 45$&$+12$&$-1$&$+13$\\
$89\ 54\ 6$&$+24$&$-1$&$+25$\\
$89\ 58\ 10$&$-45$&$-1$&$-44$\\
$90\ 11\ 30$&$-120$&$-153$&$+33$\\
$90\ 12\ 10$&$-153$&$-153$&$0$\\
$90\ 13\ 34$&$-147$&$-153$&$+6$\\
$90\ 15\ 7$&$-135$&$-153$&$+18$\\
$112\ 6\ 19$&$-93$&$-111$&$+18$\\
$112\ 17\ 42$&$-114$&$-112$&$-2$\\
$112\ 24\ 57$&$-288$&$-264$&$-24$\\
$112\ 36\ 22$&$-297$&$-264$&$-33$
\end{tabular}}
\end{center}

Die Summe der Quadrate der verbleibenden Fehler ist $7924$. Daraus schließt man, dass man den mittleren Fehler der Differenz zweier Mittel aus je fünf Ablesungen als
\[
=\BareRoot{\frac{7924}{13}}=24''7
\]
und den mittleren Fehler einer einzelnen Ablesung an einer Spitze als
\[
=\BareRoot{\frac{5}{2}.\frac{7924}{13}}=39''0
\]
annehmen kann. Das ist in der Tat eine sehr befriedigende Genauigkeit, die eine ähnliche Auswertung der Beobachtungen von anderen Tagen nicht nur bestätigt, sondern bisweilen sogar übertrifft. Dabei sei jedoch bemerkt, dass eine solche Übereinstimmung wesentlich davon abhängt, dass man die Nadel immer nur dann abhebt, wenn sie in Ruhe oder ihrer Ruhestellung nahe ist. Ohne diese Vorsicht würde die Nadel, deren Schwingung darin besteht, dass die Zapfen auf dem Lager rollen, an einer anderen Stelle des Lagers zur Ruhe kommen als dort, wo sie aufgelegt wird. Das Exzentrizitätselement $x$ wäre also veränderlich.

Auf die hier beschriebene Weise erhält man die Werte der Exzentrizitätselemente $x$ und $y$ zwar mit großer Genauigkeit, aber diese Werte
\SourceLeaf{462}können uns nicht ohne Weiteres zeigen, ob und um wie viel die Lager und Pfannen noch verschoben werden müssen, um die Bedingungen 3 und 6 in Artikel 3 zu erfüllen. Die Bedingungen beziehen sich nämlich auf den Mittelpunkt des inneren Kreises, die Werte dagegen auf den Mittelpunkt der Teilung. Beide können etwas voneinander abweichen und tun dies bei dem betreffenden Instrument tatsächlich. Vor den hier angeführten Beobachtungen waren die betreffenden Justierungen in der Tat mit aller möglichen Sorgfalt ausgeführt worden.

Die mit $z$ bezeichnete Größe ist offenbar für jede Nadel unveränderlich, und eine ähnliche Auswertung der Beobachtungen von anderen Tagen hat nahezu denselben Wert ergeben Für die drei anderen Nadeln habe ich gefunden
\begin{center}
\begin{tabular}{crll}
für Nadel&$2$&$.\quad.\quad.\quad.\quad.\quad.\quad.\quad.$&$+3'\ 18''$\\
&$3$&$.\quad.\quad.\quad.\quad.\quad.\quad.\quad.$&$-1\ 4$\\
&$4$&$.\quad.\quad.\quad.\quad.\quad.\quad.\quad.$&$+1\ 2$
\end{tabular}
\end{center}

Obwohl die Kenntnis dieser Werte kein besonderes praktisches Interesse hat, zeugt ihre Kleinheit doch in rühmlicher Weise von der Sorgfalt, mit der der ausgezeichnete Instrumentenbauer die Nadeln bearbeitet hat.

\Article{11}
Das Mittel der Ablesungen an den beiden Spitzen gibt uns die Neigung der Geraden, die diese Spitzen verbindet, oder einer Parallelen dazu gegenüber dem mit $0$ bezeichneten Durchmesser des Vertikalkreises. Ich stelle diese $16$ Mittelwerte hier paarweise zusammen.
\begin{center}
\textit{Nadelende $B$ Nordpol}\par\smallskip
{\fontsize{9}{11}\selectfont
\begin{tabular}{c|c||c|c}
Azim.&Bez. Nadelfl.&Azim.&Bez. Nadelfl.\\
Kr.&vorne&Kr.&hinten\\\hline
$90^0\ 5'$&$67^0\ 28'\ 45''$&$270^0\ 5'$&$112^0\ 36'\ 23''$\\
$180\ 5$&$89\ 52\ 45$&$0\ 5$&$90\ 12\ 11$\\
$270\ 5$&$112\ 17\ 43$&$90\ 5$&$67\ 45\ 15$\\
$0\ 5$&$89\ 58\ 10$&$180\ 5$&$90\ 11\ 30$
\end{tabular}}
\par\medskip
\textit{Nadelende $A$ Nordpol}\par\smallskip
{\fontsize{9}{11}\selectfont
\begin{tabular}{c|c||c|c}
$90^0\ 5'$&$68^0\ 2'\ 42''$&$270^0\ 5'$&$112^0\ 6'\ 20''$\\
$180\ 5$&$90\ 13\ 34$&$0\ 5$&$89\ 54\ 6$\\
$270\ 5$&$112\ 24\ 57$&$90\ 5$&$67\ 36\ 7$\\
$0\ 5$&$90\ 15\ 8$&$180\ 5$&$89\ 51\ 24$
\end{tabular}}
\end{center}

\SourceLeaf{463}Nebeneinander stehen hier die Einstellungen, bei denen die Zapfenachse bei entgegengesetzter Lage des Vertikalkreises dieselbe Ausrichtung gegenüber den Himmelsrichtungen hatte. Der Zusammenhang zwischen zwei solchen Zahlen $l$ und $l'$ ist sehr einfach, wenn die Lager so justiert sind, dass eine zur vertikalen Drehachse senkrechte Ebene sie berührt. Unter dieser Voraussetzung liegt die Zapfenachse in beiden Einstellungen auf einer horizontalen Ebene, und die Ruhelage der Nadel ist daher offensichtlich dieselbe. Verstehen wir also unter $L$ die Neigung der Geraden von der oberen zur unteren Spitze gegenüber dem horizontalen Radius des Kreises, der jeweils rechts von der markierten Nadelfläche liegt, so hat $L$ in beiden Einstellungen denselben Wert. Diese Neigung ergibt sich aber zu
\[
\begin{aligned}
\text{in der ersten Einstellung }&=l-\alpha\\
\text{und in der zweiten }&=180^0-(l'-\alpha)
\end{aligned}
\]
wenn $\alpha$ den Fehler des Nullpunkts bezeichnet, also die Ablesung an dem Radius des Kreises, der mit der Vertikalachse einen rechten Winkel bildet. Unter der obigen Voraussetzung gilt daher
\[
\alpha=\tfrac{1}{2}(l+l')-90^0,\qquad L=\tfrac{1}{2}(l+180^0-l')
\]
Aus den Beobachtungen vom 23. September, bei denen diese Justierung mit der in Artikel 5 erwähnten Vorrichtung auf das Sorgfältigste vorgenommen worden war, erhalten wir also acht verschiedene Bestimmungen von $\alpha$
\begin{center}
\begin{tabular}{r}
$+2'\ 34''$\\
$2\ 28$\\
$1\ 29$\\
$4\ 50$\\
$4\ 31$\\
$3\ 50$\\
$0\ 32$\\
$3\ 16$
\end{tabular}
\end{center}

Die Summe der Quadrate der in Sekunden ausgedrückten Abweichungen vom Mittelwert $2'56''$ ergibt sich zu $=57214$. Betrachtet man diese Abweichungen also als rein zufällig, so liefern sie für den mittleren Fehler des
\SourceLeaf{464}Ergebnisses aus einem Paar zusammengehöriger Einstellungen $=\BareRoot{\frac{57214}{7}}=90''4$. Man sieht, dass bei diesem Instrument die Unregelmäßigkeiten beim Einstellen der Nadel viel größer sind als die reinen Ablesefehler.

\Article{12}
Anders verhält es sich jedoch, wenn die vorausgesetzte genaue Justierung der Lager fehlt. Nehmen wir an, dass ihre Kanten zwar in einer einzigen Ebene liegen, diese aber nicht senkrecht zur Vertikalachse steht. Dann ist diese Ebene in den beiden Einstellungen in entgegengesetzter Richtung gegen die Horizontalebene geneigt. Dabei kommt nur die Neigung in Richtung der Lagerkanten oder parallel zur Kreisebene in Betracht, da eine geringe Neigung in Querrichtung oder in Richtung der Nadelachse keinen merklichen Einfluss auf die Ruhelage der Nadel hat. Es bezeichne nun $L$ die Neigung der Nadel im selben Sinne wie oben, die sich beim Aufliegen auf einem vollkommen horizontalen Lager ergäbe. Mit $\delta$ bezeichnen wir die entsprechende Richtkraft, also den Koeffizienten, mit dem der Sinus einer Ablenkung von der Ruhelage multipliziert werden muss, um das Drehmoment der Kraft auszudrücken, die die Nadel in diese Stellung zurücktreibt. Schließlich sei $L+\beta$ die Neigung, die sich in der ersten Einstellung auf dem geneigten Lager tatsächlich ergibt. Dann lässt sich leicht zeigen, dass
\[
\delta\sin\beta=p\rho\sin\gamma
\]
gilt, wobei $p$ das Gewicht der Nadel, $\rho$ den Radius der Zapfen und $\gamma$ die Neigung des Lagers gegen die Horizontale bezeichnen. Die letzte Größe wird positiv genommen, wenn das Lager rechts von der markierten Nadelfläche niedriger ist. Offenbar muss man aber in der zweiten Einstellung $-\gamma$ statt $\gamma$ setzen. Dadurch geht $\beta$ in $-\beta$ über, sodass die Neigung der Nadel in der zweiten Einstellung $L-\beta$ wird. Es gilt also
\[
l-\alpha=L+\beta,\qquad180^0-(l'-\alpha)=L-\beta
\]
und damit ebenso wie im vorhergehenden Artikel
\[
\tfrac{1}{2}(l+180^0-l')=L
\]
während an die Stelle der anderen dortigen Gleichung nun
\[
\tfrac{1}{2}(l+l')-90^0=\alpha+\beta
\]

\expandafter\def\csname HistoricalNoteText465\endcsname{Genau genommen ist es die Summe der Trägheitsmomente der Nadel und des Bügels. Beide voneinander zu trennen ist teils kaum möglich, teils überflüssig, da mit diesem Bügel nur horizontale Schwingungen verwendet werden.}
\SourceLeaf{465}Liegen jedoch die Kanten der Achatplatten überhaupt nicht in einer einzigen Ebene, so bleiben diese beiden Formeln auch dann hinreichend genau gültig, wenn man nur für $\gamma$ das Mittel der Neigungen beider Kanten nimmt. Voraussetzung ist, dass der Schwerpunkt der Nadel von den beiden Auflagepunkten der Zapfen nahezu gleich weit entfernt ist. Genau genommen ergibt sich noch eine kleine Änderung daraus, dass die Gerade durch die beiden Berührungspunkte von Zapfen und Lagern in den beiden Einstellungen nicht ganz denselben Azimut hat. Der Einfluss dieses Umstands auf die Stellung der Nadel darf aber selbst dort als ganz unmerklich gelten, wo er am stärksten ist, nämlich bei Beobachtungen in der zum magnetischen Meridian senkrechten Ebene.

\Article{13}
Da es von Interesse ist zu sehen, in welchem Maße die Neigung der Lager bei fehlender Justierung auf die Einstellung der Nadel wirkt, füge ich hier noch die dafür nötigen Angaben zur am 23. September verwendeten Nadel hinzu. Um ihr Trägheitsmoment zu bestimmen, hatte ich schon früher ihre horizontalen Schwingungen beobachtet, teils ohne, teils mit einem aufgelegten Ring. Dessen eigenes Trägheitsmoment ließ sich aus Gewicht und Abmessungen mit hinreichender Genauigkeit berechnen. Am 21. September ergaben sich
\begin{center}
{\fontsize{9}{11}\selectfont
\begin{tabular}{llrl}
Schwingungsdauer ohne Ring&$.\quad.\quad.\quad.$&$5''88431$&\\
\hspace{2em}---\quad mit Ring&$.\quad.\quad.\quad.$&$7.32835$&\\
Gewicht des Ringes&$.\quad.\quad.\quad.\quad.\quad.\quad.$&$19.2385$&Gramm\\
Innerer Durchmesser&$.\quad.\quad.\quad.\quad.\quad.$&$75.525$&Millimeter\\
Äußerer Durchmesser&$.\quad.\quad.\quad.\quad.\quad.$&$79.767$&---
\end{tabular}}
\end{center}

\Needspace{6\baselineskip}
Daraus folgt, wenn man Gramm und Millimeter als Einheiten annimmt,
\begin{center}
\begin{tabular}{llr}
Trägheitsmoment des Ringes&$.\quad.\quad.\quad.$&$29019$\\
\hspace{2em}---\quad der Nadel\footnotemark&$.\quad.\quad.\quad.$&$52662$
\end{tabular}
\end{center}
\footnotetext{\csname HistoricalNoteText465\endcsname}

\SourceLeaf{466}Verbindet man dies mit den oben in Artikel 9 angegebenen Schwingungszeiten vom 23. September und setzt man die Länge des einfachen Sekundenpendels in Göttingen mit $994.126$ Millimetern an, so erhält man auf bekannte Weise
\begin{center}
\begin{tabular}{llr}
\multicolumn{3}{l}{horizontale magnetische Richtkraft}\\
\quad vor dem Umstreichen&$.\quad.\quad.\quad.$&$1.5556$\\
\quad nach dem Umstreichen&$.\quad.\quad.\quad.$&$1.5352$
\end{tabular}
\end{center}

Diese Zahlen gelten, genau genommen. zunächst nur für den Ort, an dem die Schwingungen beobachtet wurden, und schließen daher die dort möglicherweise auftretenden örtlichen Einflüsse ein. Für den gegenwärtigen Zweck spielt dieser jedenfalls nur geringe Einfluss keine Rolle.

Bei einer Neigung von $67^0\ 40'\ 54''$ ergibt sich daraus ferner
\begin{center}
\begin{tabular}{llr}
\multicolumn{3}{l}{gesamte magnetische Richtkraft,}\\
\quad vor dem Umstreichen&$.\quad.\quad.\quad.$&$4.0965$\\
\quad nach dem Umstreichen&$.\quad.\quad.\quad.$&$4.0429$\\
\multicolumn{3}{l}{vertikale magnetische Richtkraft}\\
\quad vor dem Umstreichen&$.\quad.\quad.\quad.$&$3.7897$\\
\quad nach dem Umstreichen&$.\quad.\quad.\quad.$&$3.7401$
\end{tabular}
\end{center}

Lässt man die kleine Änderung der magnetischen Richtkraft der Nadel durch die Exzentrizität ihres Schwerpunkts außer Betracht, so können diese vier Zahlen als Werte von $\delta$ gelten, je nachdem, ob im magnetischen Meridian oder in der dazu senkrechten Ebene beobachtet wurde. Da $\beta$ und $\gamma$ stets klein genug sind, um diese Größen selbst an die Stelle ihrer Sinus zu setzen, also
\[
\beta=\frac{p\rho}{\delta}.\gamma
\]
ergibt sich daraus, je nachdem, ob man die Stärke der Magnetisierung vor oder nach dem Umstreichen zugrunde legt,

für Beobachtungen im magnetischen Meridian
\[
\beta=1{,}1882\gamma\quad\text{oder}\quad\beta=1{,}2039\gamma
\]
für Beobachtungen in der zum magnetischen Meridian senkrechten Ebene
\[
\beta=1{,}2844\gamma\quad\text{oder}\quad\beta=1{,}3014\gamma
\]

\SourceLeaf{467}Die bisher betrachteten Beziehungen zwischen den einzelnen Beobachtungen sind zwar nicht wesentlich, wenn es allein darum geht, aus ihnen allen die magnetische Inklination abzuleiten. Für die Prüfung und Bestätigung des Ergebnisses sind sie jedoch nicht unwichtig, denn das rechte Vertrauen in das Ganze kann erst aus der klaren Einsicht in die befriedigende Übereinstimmung der Teile erwachsen.

\Article{14}
Die Beobachtungen sind nun auf die acht Werte von $L$ zurückgeführt. Diese lassen sich als die Neigungen der von der Südpolspitze der Nadel zur Nordpolspitze gezogenen Geraden gegenüber dem horizontalen Kreisradius rechts von der markierten Nadelfläche im Gleichgewicht verstehen. Dabei denkt man sich die Nadelzapfen auf einer horizontalen Fläche aufliegend oder nimmt an, dass sich die Nadel nur um die Achsenlinie der Zapfen drehen kann, was in statischer Hinsicht offenbar ganz dasselbe ist. Mit anderen Worten, die Werte von $L$ sind die verbesserten Werte der in Artikel 11 unter der Überschrift \textit{Bezeichnete Nadelfläche vorne} aufgeführten Zahlen. Sie sind vom Einfluss des Nullpunktfehlers und der Abweichung der Lager von der Horizontalen befreit
\begin{center}
\textit{Werte von $L$.}\par\smallskip
\begin{tabular}{c|c|c}
Az. Kr.&$B$ Nordpol&$A$ Nordpol\\\hline
$90^0\ 5'$&$67^0\ 26'\ 11''$&$67^0\ 58'\ 11''$\\
$180\ 5$&$89\ 50\ 17$&$90\ 9\ 44$\\
$270\ 5$&$112\ 16\ 14$&$112\ 24\ 25$\\
$0\ 5$&$89\ 53\ 20$&$90\ 11\ 52$
\end{tabular}
\end{center}

Um nun in einer Gleichung auszudrücken, wie die Werte von $L$ von den sie bestimmenden Größen abhängen, verwende ich die folgenden Bezeichnungen.

$V$\quad Stellung des Azimutalkreises bei der Beobachtung.

$V^0$\quad Stellung des Azimutalkreises, bei der der Vertikalkreis im magnetischen Meridian steht und die geteilte Seite nach Osten zeigt.

$i$\quad Magnetische Inklination.

\SourceLeaf{468}$m$\quad Produkt aus dem magnetischen Moment der Nadel und der gesamten Intensität der erdmagnetischen Kraft, wobei die Schwere als Einheit der beschleunigenden Kräfte angenommen wird.

$q$\quad Gewicht der Nadel, multipliziert mit dem Abstand des Schwerpunkts von der Zapfenachse.

$c$\quad Spitzer Winkel zwischen der Geraden durch die Spitzen der Nadel und ihrer magnetischen Achse, positiv, wenn diese Achse rechts liegt, sofern man sich die Nadel horizontal und mit der markierten Seite nach oben vorstellt.

$Q$\quad Winkel zwischen der Geraden von der Südpolspitze der Nadel zur Nordpolspitze und der Geraden von der Zapfenachse zum Schwerpunkt. Bei derselben Lage der Nadel wie für $c$ zählt man von der ersten Geraden aus von links nach rechts.

$\delta$\quad Richtkraft.

Zerlegt man die erdmagnetische Kraft in einen vertikalen und einen horizontalen Anteil, so ergibt sich aus dem ersten das Drehmoment, positiv in Richtung wachsender $L$ gerechnet,
\[
m\sin i\cos(L+c)
\]
aus dem anderen
\[
-m\cos i\cos(V-V^0)\sin(L+c)
\]
Die Schwere dagegen bewirkt das Drehmoment
\[
q\cos(L+Q)
\]
Da $L$ die Gleichgewichtslage bezeichnet, ist die Summe dieser drei Momente $=0$. Daraus erhalten wir die Hauptgleichung
\[
-\sin i\cos(L+c)+\cos i\cos(V-V^0)\sin(L+c)=\frac{q}{m}.\cos(L+Q)
\]
Schreiben wir in der Summe der drei Momente $L+z$ statt $L$, so erhalten wir das Drehmoment bei einer Ablenkung $z$ aus der Gleichgewichtslage. Entwickelt man diesen Ausdruck in zwei Teile mit den Faktoren $\cos z$ und $\sin z$, so verschwindet der erste aufgrund der Hauptgleichung, und der zweite wird nach dem Begriff der Richtkraft $=-\delta\sin z$.
\SourceLeaf{469}Für $\delta$ gilt also die allgemeine Formel
\[
\delta=m\sin i\sin(L+c)+m\cos i\cos(V-V^0)\cos(L+c)+q\sin(L+Q)
\]
Für die drei besonderen Hauptfälle ergibt sich daraus Folgendes.

I.\quad Für $V=V^0$
\[
\begin{aligned}
\sin(L+c-i)&=\frac{q}{m}\cos(L+Q)\\
\delta&=m\cos(L+c-i)+q\sin(L+Q)\\
&=\frac{m\cos(Q+i-c)}{\cos(L+Q)}=\frac{q\cos(Q+i-c)}{\sin(L+c-i)}
\end{aligned}
\]

II.\quad Für $V=V^0+180^0$
\[
\begin{aligned}
\sin(L+c+i)&=-\frac{q}{m}\cos(L+Q)\\
\delta&=-m\cos(L+c+i)+q\sin(L+Q)\\
&=-\frac{m\cos(Q-c-i)}{\cos(L+Q)}=\frac{q\cos(Q-c-i)}{\sin(L+c+i)}
\end{aligned}
\]

III.\quad Übereinstimmend für $V=V^0+90^0$ und $V=V^0+270^0$
\[
\begin{aligned}
\sin i\cos(L+c)&=-\frac{q}{m}\cos(L+Q)\\
\delta&=m\sin i\sin(L+c)+q\sin(L+Q)\\
&=-\frac{m\sin i\sin(Q-c)}{\cos(L+Q)}=\frac{q\sin(Q-c)}{\cos(L+c)}
\end{aligned}
\]

Unser Beispiel ergibt in den beiden letzten Fällen statt gleicher Werte von $L$ Unterschiede von $3'\ 3''$ beziehungsweise $2'\ 8''$. Sie beruhen teils auf zufälligen Beobachtungsfehlern, teils auf dem Zusammenwirken mehrerer Umstände. Die anfängliche magnetische Ausrichtung ist etwas unsicher. Die magnetische Deklination und damit der Wert von $V^0$ ändern sich im Laufe der Beobachtungen. Der Horizontalkreis hat eine geringe Exzentrizität, die sich mangels doppelter Ablesung nicht überprüfen lässt. Schließlich kann man durch Auflegen mithilfe der Pfannen nur unvollkommen erreichen, dass die Zapfenachse senkrecht zur Kreisebene steht. Alle diese Umstände macht man so weit wie möglich unschädlich, indem man die Mittelwerte aus beiden Einstellungen bildet und also

\SourceLeaf{470}\begin{center}
\begin{tabular}{llr}
für $B$ Nordpol&$.\quad.\quad.\quad.\quad.$&$L=89^0\ 51'\ 49''$\\
für $A$ Nordpol&$.\quad.\quad.\quad.\quad.$&$L=90\ 10\ 48$
\end{tabular}
\end{center}
setzt. Wegen dieser Umstände wird man dem Ergebnis für die Einstellung in einer zum magnetischen Meridian senkrechten Lage stets etwas weniger Zuverlässigkeit beimessen müssen als den Ergebnissen für die Lagen im Meridian selbst, in denen man den Einfluss jener Ursachen als unmerklich ansehen kann.

\Article{15}
Die sechs Zahlen, die uns von den ursprünglich $32$ geblieben sind, seien fortan wie folgt bezeichnet.
\begin{center}
\begin{tabular}{l|l}
Werte von $L$&für $V-V^0=$\\\hline
$f,\ f'$&$0$\\
$180^0-g,\ 180^0-g'$&$180^0$\\
$h,\ h'$&$90^0$ und $270^0$
\end{tabular}
\end{center}
Die Zeichen ohne Strich beziehen sich auf $B$ als Nordpol, die mit Strich auf $A$ als Nordpol. Für die Stellungen im magnetischen Meridian sind $f,f',g,g'$ offenbar sämtlich die Neigungen der von der Südpolspitze der Nadel zur Nordpolspitze gezogenen Geraden unter der nordlichen Horizontallinie. Die ersten beiden gelten für die Stellung, in der die markierte Nadelfläche nach Osten weist, die beiden anderen für die entgegengesetzte. Dagegen sind $h,h'$ für die Stellungen in der zum magnetischen Meridian senkrechten Ebene die Neigungen derselben Geraden zur östlichen oder westlichen Horizontallinie, je nachdem, ob die markierte Nadelfläche nach Süden oder nach Norden weist.

Von den Größen, von denen diese sechs Werte abhängen, ist $q$ ganz konstant. $i$ muss für alle als gleich angenommen werden, soweit wir die kleinen Schwankungen, die im Laufe der Beobachtungen auftreten können, nicht berücksichtigen können. $Q,m,c$ ändern dagegen nach dem Umstreichen ihre Werte. Dabei ändert sich $Q$ genau um $180^0$, während $m$ und $c$ in keinem bestimmten Zusammenhang mit ihren früheren Werten stehen, abgesehen von Folgendem. Wenn man die Pole durch gleichförmiges Streichen mit kräf\SourceLeaf{471}tigen Streichstäben umkehrt, darf man sicher sein, dass der Unterschied und für $c$ auch die absoluten Werte nicht sehr groß sein können. Lasse ich nun die Zeichen ohne Strich $Q,m,c$ die bestimmten Werte für die Beobachtungen mit $B$ als Nordpol bezeichnen und setze für die Beobachtung mit $A$ als Nordpol $Q+180^0,m',c'$ an ihre Stelle, so gehen die allgemeinen Gleichungen des vorhergehenden Artikels in die folgenden sechs über
\[
\begin{array}{lll}
\sin(f+c-i)=\frac{q}{m}\cos(f+Q)&.\ .\ .\ .\ .\ .\ .&(1)\\[4pt]
\sin(g-c-i)=\frac{q}{m}\cos(g-Q)&.\ .\ .\ .\ .\ .\ .&(2)\\[4pt]
\sin i\cos(h+c)=-\frac{q}{m}\cos(h+Q)&\phantom{.}\ .\ .\ .\ .\ .\ .&(3)\\[4pt]
\sin(f'+c'-i)=-\frac{q}{m'}\cos(f'+Q)&\phantom{.}\ .\ .\ .\ .\ .\ .&(4)\\[4pt]
\sin(g'-c'-i)=-\frac{q}{m'}\cos(g'-Q)&\phantom{.}\ .\ .\ .\ .\ .\ .&(5)\\[4pt]
\sin i\cos(h'+c')=\frac{q}{m'}\cos(h'+Q)&.\ .\ .\ .\ .\ .\ .\ .&(6)
\end{array}
\]

\Article{16}
Theoretisch reichen diese sechs Gleichungen aus, um die sechs unbekannten Größen $c,c',\frac{q}{m},\frac{q}{m'},Q,i$ zu bestimmen. Die Lösung dieser Aufgabe mag hier Platz finden, obwohl sie keinerlei praktischen Wert hat. Der enorme Einfluss der unvermeidlichen Beobachtungsfehler auf die Endresultate macht das Verfahren ganz unbrauchbar.

Multipliziert man die Gleichungen $1,2,3$ der Reihe nach mit
\[
\sin(g+h),\quad\sin(f-h),\quad\sin(f+g)
\]
und addiert sie, so erhält man nach einigen einfachen Umformungen
\[
\sin(f+c).\sin(g+h)=\sin(g-c).\sin(h-f)
\]
Daraus lässt sich $c$ leicht bestimmen, am bequemsten mit der Formel
\[
\operatorname{tang}(c+\tfrac{1}{2}f-\tfrac{1}{2}g)=-\operatorname{tang}\tfrac{1}{2}(f+g)^2.\operatorname{cotang}(h-\tfrac{1}{2}f+\tfrac{1}{2}g)
\]
Auf ähnliche Weise erhält man aus den Gleichungen $4,5,6$
\[
\operatorname{tang}(c'+\tfrac{1}{2}f'-\tfrac{1}{2}g')=-\operatorname{tang}\tfrac{1}{2}(f'+g')^2.\operatorname{cotang}(h'-\tfrac{1}{2}f'+\tfrac{1}{2}g')
\]
\SourceLeaf{472}Die Zahlen unseres Beispiels sind
\[
\begin{array}{ll}
f=67^0\ 26'\ 11''&f'=67^0\ 58'\ 11''\\
g=67\ 43\ 46&g'=67\ 35\ 35\\
h=89\ 51\ 49&h'=90\ 10\ 48
\end{array}
\]
woraus sich nach den obigen Formeln ergibt
\[
c=+12'\ 21''\qquad c'=-14'\ 18''
\]
Diese Werte sind schon so groß, dass sie kaum noch plausibel erscheinen. Wie wenig zuverlässig sie sind, wird deutlich, wenn man den Einfluss kleiner Fehler in den ihnen zugrunde liegenden Zahlen ermittelt. Der dazu dienenden Differentialformel kann man mehrere Formen geben. Eine davon lautet
\[
\begin{aligned}
\mathrm{d}c={}&-\frac{\sin(g-c).\sin(h+c)}{\sin(h-f).\sin(f+g)}\mathrm{d}f\\
&+\frac{\sin(f+c).\sin(h+c)}{\sin(g+h).\sin(f+g)}.\mathrm{d}g
+\frac{\sin(f+c).\sin(g-c)}{\sin(h-f).\sin(h+g)}.\mathrm{d}h
\end{aligned}
\]
Für $\mathrm{d}c'$ gilt dieselbe Formel, wenn man nur $f,g,h$ durch $f',g',h'$ ersetzt. Auf unsere Rechnung angewandt, ergeben die Formeln
\[
\begin{aligned}
\mathrm{d}c&=-3{,}435\mathrm{d}f+3{,}441\mathrm{d}g+5{,}876\mathrm{d}h\\
\mathrm{d}c'&=-3{,}499\mathrm{d}f'+3{,}494\mathrm{d}g'+5{,}993\mathrm{d}h'
\end{aligned}
\]
Bedenkt man also, dass die Werte von $h$ und $h'$ selbst weniger zuverlässig sind und durchaus Fehler von einer oder ein paar Minuten enthalten können, so ist klar, dass die gefundenen Werte von $c$ und $c'$ kein Vertrauen verdienen

Der Vollständigkeit halber gebe ich hier noch an, wie sich die übrigen unbekannten Größen finden lassen.

Aus der Verbindung der Gleichungen $(1)$ und $(2)$ folgt
\[
\cos i=-\frac{q}{m}.\frac{\sin(f+g)\sin(Q-c)}{\sin(2c+f-g)}\quad.\ .\ .\ .\ .\ .\ .\quad(7)
\]
und daher unter Hinzunahme von Gleichung $(3)$
\[
\operatorname{tang}i=\frac{\sin(2c+f-g)}{\sin(f+g).\cos(h+c)}.\frac{\cos(Q+h)}{\sin(Q-c)}
\]
Auf ganz ähnliche Weise ergeben die Gleichungen $4$---$6$
\expandafter\def\csname HistoricalNoteText473\endcsname{Alle in diesem Aufsatz vorkommenden Rechnungen sind zwar mit größter Genauigkeit ausgeführt worden, doch wurden beim Druck die Bruchteile der Sekunden weggelassen. Wer also mit den gekürzten Zwischenwerten weiterrechnet, wird bisweilen etwas abweichende Ergebnisse finden.}
\SourceLeaf{473}\[
\operatorname{tang}i=\frac{\sin(2c'+f'-g')}{\sin(f'+g').\cos(h'+c')}.\frac{\cos(Q+h')}{\sin(Q-c')}
\]
Schreibt man folglich zur Abkürzung
\[
\frac{\sin(2c'+f'-g').\sin(f+g).\cos(h+c)}{\sin(2c+f-g).\sin(f'+g').\cos(h'+c')}=k
\]
so gilt
\[
\cos(Q+h).\sin(Q-c')=k\cos(Q+h').\sin(Q-c)
\]
Setzt man
\[
\begin{aligned}
\cos(h-c')-k\cos(h'-c)&=A\sin B\\
\sin(h-c')-k\sin(h'-c)&=A\cos B\\
\frac{\sin(h+c')-k\sin(h'+c)}{A}&=C
\end{aligned}
\]
so nimmt diese Gleichung die einfache Form an
\[
\cos(2Q-B)=C
\]
Dadurch ist $Q$ bestimmt. Dann findet man $i$ aus einer der beiden Gleichungen für $\operatorname{tang}i$ und schließlich $\frac{q}{m}$ und $\frac{q}{m'}$ aus $(1)$ oder $(2)$ und aus $(4)$ oder $(5)$. Zu diesen Rechnungen ist noch Folgendes zu bemerken.

I.\quad Um die Zahlenrechnung nach den obigen Formeln mit Genauigkeit ausführen zu können, muss man $c$ und $c'$ viel genauer berechnen, als es ihre absolute Unzuverlässigkeit an sich rechtfertigt. Andernfalls würden die beiden Bestimmungen von $i,\frac{q}{m},\frac{q}{m'}$ nur schlecht übereinstimmen\HistoricalNote{473}. Für jene Formeln kann man andere einsetzen, die diesen Nachteil vermeiden, aber etwas weniger einfach sind. Ich gebe sie hier an und lasse die nicht schwierige Herleitung weg.
\[
\begin{aligned}
\operatorname{tang}i&=-\frac{2\sin(f+c).\sin(g-c)}{\sin(f+g).\sin(h+c)}.\frac{\cos(Q+h)}{\sin(Q-c)}\\
&=-\frac{2\sin(f'+c').\sin(g'-c')}{\sin(f'+g').\sin(h'+c')}.\frac{\cos(Q+h')}{\sin(Q-c')}
\end{aligned}
\]
\[
k=\frac{\sin(f+g).\sin(f'+c').\sin(g'-c').\sin(h+c)}{\sin(f'+g').\sin(f+c).\sin(g-c).\sin(h'+c')}
\]

\SourceLeaf{474}II.\quad Die Gleichung $\cos(2Q-B)=C$ hat, abgesehen vom Sonderfall $C=\pm1$, stets vier verschiedene Lösungen, also zwischen $0$ und $360^0$ liegende Werte von $Q$, die sich paarweise um $180^0$ unterscheiden. Zwei solche Werte von $Q$ gehören zum selben Wert von $i$, aber zu Werten von $\frac{q}{m},\frac{q}{m'}$, die dem Betrag nach gleich sind und entgegengesetzte Vorzeichen haben. Da diese letzteren Größen ihrer Natur nach positiv sein müssen, entfällt in jedem Paar von selbst ein Wert von $Q$. Liefert aber ein Wert von $Q$ für $\frac{q}{m},\frac{q}{m'}$ untereinander entgegengesetzte Vorzeichen, so muss man offenbar das ganze Paar verwerfen. Sollte das bei beiden Paaren der Fall sein, so lässt sich daraus nur schließen, dass die Beobachtungsfehler die Verbindung der Gleichungen $1$---$6$ zur Bestimmung der unbekannten Größen ganz untauglich machen. In unserem Beispiel ergibt die Rechnung folgende. zwei Systeme von Werten
\begin{center}Erstes System\end{center}
\[
\begin{aligned}
Q&=\left\{\begin{array}{rrr}12^0&44'&41''\\192&44&41\end{array}\right.\\
i&=\phantom{\{}\begin{array}{rrr}67&41&33\end{array}\\
\frac{q}{m}&=\mp0.0051395\\
\frac{q}{m'}&=\mp0.0042073
\end{aligned}
\]
\begin{center}Zweites System\end{center}
\[
\begin{aligned}
Q&=\left\{\begin{array}{rrr}179^0&57'&42''\\359&57&42\end{array}\right.\\
i&=\phantom{\{}\begin{array}{rrr}60&2&11\end{array}\\
\frac{q}{m}&=\mp0.3443905\\
\frac{q}{m'}&=\pm0.3563855
\end{aligned}
\]

Hier muss man offenbar das zweite System ganz verwerfen und im ersten den oberen Wert von $Q$. Somit ist nur der Wert $Q=192^0\ 44'\ 41''$ zulässig. Dass damit ein recht guter Wert von $i$ verbunden ist und dass das Verhältnis der Werte von $\frac{q}{m}$ und $\frac{q}{m'}$ vom Verhältnis der Quadrate der Schwingungszeiten (Artikel\ 9), denen jene Werte proportional sein sollten, schon sehr stark, aber nicht noch viel stärker abweicht, ist bloß einem zufälligen Ausgleich der Beobachtungsfehler zuzuschreiben. Tatsächlich liefert bereits eine bloße Vergrößerung des Werts von $h'$ um eine Minute bei unveränderten Werten
\SourceLeaf{475}der übrigen fünf Größen $f,g,h,f',g'$ ganz untaugliche Ergebnisse. Die Rechnung nach dem obigen Verfahren ergibt zwei Lösungssysteme, in denen die Neigung $68^0\ 17'\ 40''$ beziehungsweise $66^0\ 23'\ 12''$ beträgt, während in beiden Systemen die Werte von $\frac{q}{m},\frac{q}{m'}$ entgegengesetzte Vorzeichen erhalten. Das ist ein schlagender Beweis dafür, dass man die Rechnung nicht auf solche Kombinationen gründen darf.

\Article{17}
Lassen wir nun die Beobachtungen in der zum magnetischen Meridian senkrechten Ebene beiseite, so müssen wir sie entweder durch andere Daten ersetzen oder gewisse willkürliche Annahmen zugrunde legen, die nicht streng richtig sind, und uns mit der so erreichbaren Genauigkeit der Ergebnisse begnügen. Bei meinen Beobachtungen lässt sich durchweg eine neue Angabe aus den vor und nach der Umkehrung der Pole bestimmten Schwingungsdauern gewinnen. Ihre Quadrate können als proportional zu den Größen $\frac{q}{m},\frac{q}{m'}$ betrachtet werden. Derselbe Apparat, mit dem diese Schwingungsdauern beobachtet werden, kann zwar auch zur unmittelbaren Bestimmung von $c$ und $c'$ dienen. Dazu legt man die Nadel zweimal in den Bügel, einmal mit der markierten Seite nach oben und einmal nach unten, beobachtet die Stellung der Spitzen gegenüber dem Gradbogen und berücksichtigt etwaige Änderungen der Deklination durch gleichzeitige Beobachtungen am Unifilarmagnetometer. Der Apparat erlaubt aber keine so genauen Ablesungen, wie sie für \textit{diese} Anwendung erforderlich wären (für die er nicht bestimmt ist). Wäre ein solcher Apparat viel feiner geteilt, wäre für eine unverrückbare Aufstellung gesorgt und würde etwa mit Mikroskopen abgelesen, so ließen sich $c$ und $c'$ allerdings unmittelbar mit aller wünschenswerten Genauigkeit bestimmen. Wir hätten dann sogar eine Angabe mehr als nötig, sodass eine angemessene Ausgleichung die Genauigkeit des Ergebnisses noch erhöhen könnte.

Ich ersetze daher vorerst die fehlende Angabe durch die Annahme, dass sich die magnetische Achse der Nadel durch die Umkehrung der Pole nicht verändert, oder dass $c'=c$. Diese Annahme haben alle Beobachter gemacht, die die Inklination mit einer strengeren Rechnung als nach der sonst allgemein gebräuchlichen Formel $i=\frac14(f+g+f'+g')$ zu bestimmen versucht
\SourceLeaf{476}haben. Man hat allerdings Grund anzunehmen, dass diese Annahme kaum je \textit{weit} von der Wirklichkeit abweicht, wenn man das Streichen immer mit großer Sorgfalt, mit denselben Streichstäben und bei gleicher Lage der Nadel in einem zweckmäßig gebauten Trog ausführt. Meine eigenen Erfahrungen zeigen jedoch, dass trotz dieser Vorsicht nicht unbedeutende Unterschiede in der Lage der magnetischen Achse der Nadel vorkommen können. Auch in den Angaben anderer Beobachter erkennt man oft sichere Spuren davon. (So ergeben zum Beispiel \textsc{Ermans} Beobachtungen vom 13. Oktober 1829, nach seinen eigenen Grundsätzen behandelt, für die eine Nadel eine Abweichung der magnetischen Achse von $36'\ 24''$, während sie zu anderen Zeiten sehr klein gewesen zu sein scheint). Glücklicherweise kann unter Umständen wie den hier vorliegenden selbst ein beträchtlicher Fehler in jener Annahme nur einen sehr geringen Einfluss auf das Ergebnis haben.

\Article{18}
Auf dieser Grundlage lässt sich die Aufgabe wie folgt lösen. Mit der bereits oben verwendeten Gleichung $(7)$
\[
\frac{\cos i.\sin(2c+f-g)}{\sin(f+g)}=-\frac{q}{m}.\sin(Q-c)
\]
verbinde ich die Gleichung, die sich auf ähnliche Weise aus $(4)$ und $(5)$ ergibt. Darin schreibe ich $c$ statt $c'$ und $\frac{\lambda q}{m}$ statt $\frac{q}{m'}$,
\[
\frac{\cos i.\sin(2c+f'-g')}{\sin(f'+g')}=-\frac{\lambda q}{m}.\sin(Q-c)\quad.\ .\ .\ .\ .\ .\quad(8)
\]
also
\[
\lambda\sin(f'+g')\sin(2c+f-g)=\sin(f+g).\sin(2c+f'-g')
\]
wodurch $c$ bestimmt ist, am bequemsten mit der Formel $(9)$
\[
\operatorname{tang}(2c-\tfrac12(g+g'-f-f'))=\frac{\lambda\sin(f+g)-\sin(f'+g')}{\lambda\sin(f+g)+\sin(f'+g')}.\operatorname{tang}(f-g-f'+g')
\]

Ferner folgt aus $(1)$ und $(2)$
\[
2\cos i.\sin(f+c)\sin(g-c)-\sin i.\sin(f+g)=\frac{q}{m}.\cos(Q-c)
\]
und daraus in Verbindung mit $(7)$
\[
\operatorname{cotang}(Q-c)=\frac{\sin(f+g)}{\sin(2c+f-g)}.\operatorname{tang}i-\frac{2\sin(f+c).\sin(g-c)}{\sin(2c+f-g)}
\]
\SourceLeaf{477}Auf ähnliche Weise ergibt sich aus $(4)$, $(5)$ und $(8)$
\[
\operatorname{cotang}(Q-c)=\frac{\sin(f'+g')}{\sin(2c+f'-g')}.\operatorname{tang}i-\frac{2\sin(f'+c).\sin(g'-c)}{\sin(2c+f'-g')}
\]
Schreibt man zur Abkürzung
\[
\begin{array}{ll}
\operatorname{cotang}(f+c)=F&\operatorname{cotang}(f'+c)=F'\\
\operatorname{cotang}(g-c)=G&\operatorname{cotang}(g'-c)=G'
\end{array}
\]
so nehmen diese beiden Gleichungen die Form an
\[
\begin{aligned}
\operatorname{cotang}(Q-c)&=\frac{G+F}{G-F}.\operatorname{tang}i-\frac{2}{G-F}\\
\operatorname{cotang}(Q-c)&=\frac{G'+F'}{G'-F'}.\operatorname{tang}i-\frac{2}{G'-F'}
\end{aligned}
\]
woraus sich schließlich ergibt
\[
\begin{aligned}
\operatorname{tang}i&=\frac{G'-F'-G+F}{G'F-GF'}\\
\operatorname{cotang}(Q-c)&=\frac{G'+F'-G-F}{G'F-GF'}
\end{aligned}
\]
Nachdem $i$ und $Q$ gefunden sind, kann man $\frac{m}{q}$ aus einer beliebigen der Gleichungen $1,2,4,5,7,8$ bestimmen.

In unserem Beispiel haben wir
\[
\lambda=\left(\frac{5{,}87416}{5{,}83555}\right)^2
\]
und die weitere Rechnung ergibt
\[
\begin{array}{rl}
c=&-0^0\ 1'\ 13''\\
i=&67\ 40\ 54\\
Q-c=&145\ 17\ 10\\
Q=&145\ 15\ 57\\
\dfrac{q}{m}=&0.0055111\\[4pt]
\dfrac{q}{m'}=&0.0055843
\end{array}
\]
Die aus diesen Elementen \textit{berechneten} Werte von $h,h'$ sind
\[
\begin{array}{rl}
h=&89^0\ 49'\ 30''\\
h'=&90\ 12\ 59
\end{array}
\]
von diesen weichen die beobachteten Werte also um $+2'\ 19''$ und $-2'\ 11''$ ab.

\SourceLeaf{478}\Article{19}
Wenn das Verhältnis von $\frac{q}{m},\frac{q}{m'}$ nicht unmittelbar bestimmt wurde, muss man statt einer willkürlichen Annahme zwei machen. Die Beobachter haben die folgenden beiden Gruppen von Annahmen verwendet.

I.\quad Man nimmt an, dass zugleich $c=0$ und $c'=0$ gilt. Dann haben wir für $i$ die Formel
\[
\operatorname{tang}i=\frac{\operatorname{cotg}g'-\operatorname{cotg}f'-\operatorname{cotg}g+\operatorname{cotg}f}{\operatorname{cotg}g'\operatorname{cotg}f-\operatorname{cotg}f'\operatorname{cotg}g}
\]
Dies ist das übliche Verfahren, wenn man nach \textsc{Mayers} Vorbild die Nadel absichtlich mit einem kleinen seitlichen Gewicht belastet hat. So erhält man Einstellungen der Nadel an ganz anderen Stellen des Teilkreises als ohne Belastung. Erhält man dabei keine wesentlich abweichenden Ergebnisse, so kann man einigermaßen beruhigt sein, dass der Teilkreis keine Teile mit eigenem Magnetismus enthält. Es ist allerdings ratsam, die Belastung mäßig zu halten. Bei größerer Belastung würden die Beobachtungsfehler einen übermäßig großen Einfluss auf das Ergebnis haben, und auch die Vernachlässigung von $c,c'$ würde noch eine merkliche nachteilige Wirkung haben.

II.\quad Man setzt voraus, dass $m=m'$ und $c=c'$ gilt. Das ist ersichtlich nur ein Sonderfall des im vorhergehenden Artikel behandelten Falls. Man kann die dortigen Formeln also unmittelbar anwenden, indem man $\lambda=1$ setzt. Die Formel $(9)$ für $c$ nimmt dann eine noch etwas einfachere Form an
\[
\operatorname{tang}(2c-\tfrac12(g+g'-f-f'))=\frac{\operatorname{tang}\frac12(f+g-f'-g').\operatorname{tang}\frac12(f-g-f'+g')}{\operatorname{tang}\frac12(f+g+f'+g')}
\]
Wird $c$ nicht verlangt und soll lediglich $i$ bestimmt werden, findet sich eine elegante Rechenvorschrift in \textsc{Ermans} Reise, 2.\ Abteilung, 2.\ Band, S.\ 22.

\Article{20}
Die bisher entwickelten Beziehungen der Beobachtungen zur Inklination und zu den übrigen Elementen gelten allgemein, unabhängig davon, ob die Abweichung des Schwerpunkts von der Zapfenachse groß oder klein ist. Letzteres ist bei Nadeln von einem tüchtigen Instrumentenbauer immer der Fall, solange sie nicht durch äußere Ursachen (zum Beispiel Rostflecken, Abschleifen, Entfernen der Zapfen oder absichtlich angebrachte Zusatzgewichte) verän\SourceLeaf{479}dert werden. Dann lassen sich die Formeln sehr wesentlich vereinfachen. Solange $\frac{q}{m}$ oder $\frac{q}{m'}$ den Wert $0.03$ nicht überschreitet, kann der Unterschied zwischen den Sinuswerten von $f+c-i,\ g-c-i,\ f'+c'-i,\ g'-c'-i$ und den Bögen selbst keine Sekunde erreichen. Angesichts der mäßigen Genauigkeit, die Beobachtungen mit dem Inklinometer erlauben, darf man daher selbst bei erheblich größeren Werten von $\frac{q}{m},\frac{q}{m'}$ Bogen und Sinus bedenkenlos vertauschen. Bei den vier Nadeln des \textsc{Robinson}schen Inklinometers liegen die Werte in noch viel engeren Grenzen. Daher werde ich die hier mitzuteilenden Beobachtungen nach einem solchen verkürzten Verfahren behandeln und es vorher auf das bisher betrachtete Beispiel anwenden.

\Article{21}
Setzen wir zur Abkürzung
\[
\begin{aligned}
\frac{206265''q\cos Q}{m}&=t\\
\frac{206265''q\sin Q}{m}&=u
\end{aligned}
\]
so nehmen unter der Voraussetzung, dass
\[
f+c-i,\quad g-c-i,\quad f'+c'-i,\quad g'-c'-i
\]
klein genug sind, um sie mit ihren Sinuswerten zu vertauschen, die Gleichungen $1,2,4,5$ aus Artikel 15 die folgende Form an
\[
\begin{aligned}
i&=f+c-t\cos f+u\sin f\\
i&=g-c-t\cos g-u\sin g\\
i&=f'+c'+\lambda t\cos f'-\lambda u\sin f'\\
i&=g'-c'+\lambda t\cos g'+\lambda u\sin g'
\end{aligned}
\]
Die fünf unbekannten Größen $i,c,c',t,u$ lassen sich zwar durch vier Gleichungen nicht bestimmen, wohl aber durch eine einzige unbestimmt bleibende Größe ausdrücken. Wählt man dafür $c'-c$, so wird besonders deutlich, in welchem Maß man diese Größe vernachlässigen darf. Die Elimination selbst führt man in jedem Einzelfall am bequemsten erst durch, nachdem man die Zahlenwerte der Beobachtungsdaten eingesetzt hat.

\SourceLeaf{480}In unserem Beispiel lauten die vier Gleichungen dann
\[
\begin{aligned}
i&=67^0\ 26'\ 11''+c-0{,}3837t+0{,}9234u\\
i&=67\ 43\ 46-c-0{,}3790t-0{,}9254u\\
i&=67\ 58\ 11+c'+0{,}3801t-0{,}9393u\\
i&=67\ 35\ 35-c'+0{,}3862t+0{,}9368u
\end{aligned}
\]
woraus man durch Elimination erhält
\[
\begin{aligned}
i&=67^0\ 41'\ 54''-0{,}0006(c'-c)\\
t&=-934+0{,}0002(c'-c)\\
u&=+648+0{,}5369(c'-c)\\
\tfrac12(c'+c)&=-73+0{,}0037(c'-c)
\end{aligned}
\]

Daraus erkennt man, dass die willkürliche Annahme, $c$ und $c'$ seien gleich, eine zuverlässige Bestimmung von $u$ unmöglich macht. Sie hat aber keinen merklichen Einfluss auf die Werte von $i$ und $t$ und selbst auf die Bestimmung des Mittelwerts von $c$ und $c'$ nur einen geringen.

Das Mittel aus den vier Gleichungen ist
\[
i=67^0\ 40'\ 56''+0{,}0009t-0{,}0011u
\]
wobei das absolute Glied das einfache Mittel aus $f,g,f',g'$ ist und daher ohne Weiteres als Inklination hätte angenommen werden können. Das ist tatsächlich das übliche Verfahren. Es ist auch immer unbedenklich, wenn die Werte von $f,g,f',g'$ keine großen Unterschiede aufweisen.

\Article{22}
Bevor ich das bisher behandelte Beispiel verlasse, möchte ich noch bemerken, dass sich die Gleichungen $3$ und $6$ ganz ähnlich vereinfachen lassen wie die anderen. Man kann nämlich setzen
\[
\begin{aligned}
c&=90^0-h+\frac{\cos h}{\sin i}.t-\frac{\sin h}{\sin i}.u\\
c'&=90^0-h'-\frac{\lambda\cos h'}{\sin i}.t+\frac{\lambda\sin h'}{\sin i}.u
\end{aligned}
\]
Bei der Zahlenrechnung kann man hier für $i$ bedenkenlos den Wert
\SourceLeaf{481}$\frac14(f+g+f'+g')$ einsetzen. Damit nehmen diese Gleichungen in unserem Beispiel die folgende Form an
\[
\begin{aligned}
c&=+491''+0{,}0026t-1{,}0810u\\
c'&=-648+0{,}0034t+1{,}0953u
\end{aligned}
\]
Die Werte von $h$ und $h'$ beruhen auf doppelt so vielen Einstellungen wie die Werte von $f,g,f',g'$. Käme es allein auf die Anzahl der Einstellungen an, müsste man daher jeder dieser Gleichungen das Gewicht $2\sin i^2$ geben und das Gewicht jeder der vier Gleichungen des vorhergehenden Artikels $=1$ setzen. Aus den oben (Artikel 14) angeführten Gründen sind die Bestimmungen von $h,h'$ jedoch erheblich weniger zuverlässig. Zur Vereinfachung der Rechnung kann man deshalb für alle sechs Gleichungen dasselbe Gewicht annehmen. Berechnet man aus ihnen auf diese Weise die fünf unbekannten Größen nach der Methode der kleinsten Quadrate, so erhält man
\[
\begin{array}{rl}
i=&67^0\ 40'\ 55''\\
t=&-934\\
u=&-211\\
c=&+719\\
c'=&-880
\end{array}
\]
Diese Werte erfüllen alle Gleichungen bis auf $1''$ und $2''$. Ein solches Maß an Übereinstimmung kann man freilich nur als zufällig ansehen, da die Daten sehr viel unzuverlässiger sind. Auch die Werte von $u,c,c'$ verdienen kein Vertrauen. Denn bei so großen Inklinationen wie im unsern Gegenden eignen sich die Daten überhaupt nicht dazu, diese Größen auch nur einigermaßen zuverlässig voneinander zu unterscheiden.

\Article{23}
Nach dieser Durchsicht der verschiedenen Rechenmethoden gehe ich zum Hauptgegenstand über und stelle zunächst die Beobachtungen tabellarisch zusammen, die auf die in Artikel 8 beschriebene Weise angestellt wurden. Ich führe hier nur die mit $f,g,f',g'$ bezeichneten Größen auf und lasse die Teilergebnisse weg, aus denen sie nach dem in den Artikeln $11$---$13$ angegebenen Verfahren abgeleitet wurden. Das geschieht teils aus Platzgründen, teils weil die Elemente, mit denen sie zusammenhängen,
\SourceLeaf{482}wegen häufiger Änderungen an den Lagern und Pfannen an den verschiedenen Tagen unterschiedliche Werte hatten. Meistens wurden die Beobachtungen vormittags zwischen 8 und 11 Uhr angestellt. Am 16., 22. und 25. Juni und am 17. und 20. Juli wurden sie jedoch nachmittags zwischen 4 und 6 Uhr angestellt.

Die einzelnen Spalten geben das Zeichen des Nordpolendes der Nadel an, die Werte von $f$ und $g$ oder von $f'$ und $g'$, je nachdem, ob $B$ oder $A$ der Nordpol war, sowie die Dauer der horizontalen Schwingung.

\Needspace{16\baselineskip}
\begin{center}
\textit{Beobachtungen mit Nadel} 1.

\begin{tabular}{rr|c|rrr|rrr|l}
Mai&20&$B$&$67^0$&$11'$&$0''$&$67^0$&$58'$&$46''$&$5''87152$\\
&21&$A$&&$57$&$1$&&$35$&$14$&$5.81508$\\
&22&$A$&&$56$&$29$&&$36$&$45$&$5.82044$\\
&24&$B$&&$16$&$45$&&$45$&$48$&$5.81557$\\
&31&$B$&&$18$&$1$&&$49$&$41$&$5.82075$\\
Juni&2&$A$&&$53$&$55$&&$33$&$9$&$5.85778$\\
&4&$A$&&$56$&$38$&&$32$&$10$&$5.86442$\\
&5&$B$&&$24$&$13$&&$46$&$44$&$5.83615$\\
Juli&6&$A$&&$59$&$41$&&$35$&$21$&$5.83716$\\
&7&$A$&&$58$&$7$&&$37$&$51$&$5.83818$\\
&8&$B$&&$20$&$8$&&$44$&$47$&$5.89602$\\
&9&$B$&&$20$&$43$&&$44$&$25$&$5.90035$
\end{tabular}
\end{center}

\Needspace{16\baselineskip}
\begin{center}
\textit{Beobachtungen mit Nadel} 2.

\begin{tabular}{rr|c|rrr|rrr|l}
Mai&20&$A$&$67^0$&$40'$&$57''$&$67^0$&$20'$&$37''$&$5''72416$\\
&21&$A$&&$41$&$8$&&$21$&$5$&$5.72453$\\
&22&$B$&&$43$&$28$&&$50$&$45$&$5.65355$\\
&24&$B$&&$41$&$43$&&$54$&$32$&$5.66875$\\
&31&$A$&&$43$&$34$&&$18$&$29$&$5.67439$\\
Juni&2&$A$&&$41$&$46$&&$18$&$12$&$5.67665$\\
&4&$B$&&$42$&$42$&&$46$&$57$&$5.68010$\\
&5&$B$&&$44$&$53$&&$50$&$24$&$5.68890$\\
Juli&17&$B$&&$45$&$20$&&$50$&$17$&$5.70183$\\
&18&$A$&&$40$&$26$&&$22$&$50$&$5.68692$\\
&19&$A$&&$40$&$21$&&$22$&$10$&$5.69677$\\
&20&$B$&&$40$&$40$&&$54$&$19$&$5.66585$
\end{tabular}
\end{center}

\SourceLeaf{483}\Needspace{16\baselineskip}
\begin{center}
\textit{Beobachtungen mit Nadel} 3.

\begin{tabular}{rr|c|rrr|rrr|l}
Juni&8&$B$&$67^0$&$47'$&$58''$&$67^0$&$48'$&$52''$&$6''17149$\\
&9&$B$&&$40$&$55$&&$42$&$28$&$6.18077$\\
&11&$A$&&$30$&$58$&&$32$&$35$&$6.18080$\\
&16&$B$&&$40$&$0$&&$42$&$40$&$6.17046$\\
&18&$B$&&$43$&$13$&&$47$&$40$&$6.18005$\\
&22&$A$&&$27$&$33$&&$39$&$19$&$6.16591$\\
&23&$A$&&$29$&$46$&&$41$&$8$&$6.16948$\\
&25&$A$&&$29$&$3$&&$41$&$7$&$6.17663$\\
Juli&6&$A$&&$32$&$38$&&$40$&$37$&$6.18305$\\
&7&$B$&&$45$&$56$&&$42$&$12$&$6.17982$\\
&8&$B$&&$46$&$59$&&$43$&$37$&$6.18339$\\
&9&$A$&&$30$&$42$&&$39$&$42$&$6.23905$
\end{tabular}
\end{center}

\Needspace{16\baselineskip}
\begin{center}
\textit{Beobachtungen mit Nadel} 4.

\begin{tabular}{rr|c|rrr|rrr|l}
Juni&8&$A$&$67^0$&$45'$&$9''$&$67^0$&$27'$&$3''$&$5''96200$\\
&9&$B$&&$22$&$56$&$68$&$8$&$28$&$5.91653$\\
&11&$B$&&$23$&$16$&&$7$&$48$&$5.94665$\\
&16&$A$&&$49$&$54$&$67$&$12$&$8$&$6.01785$\\
&18&$B$&&$27$&$48$&$68$&$8$&$45$&$5.93204$\\
&22&$B$&&$26$&$46$&&$3$&$56$&$5.94065$\\
&23&$A$&&$50$&$19$&$67$&$15$&$37$&$5.93939$\\
&25&$A$&&$50$&$4$&&$15$&$22$&$5.94731$\\
Juli&17&$A$&&$50$&$13$&&$15$&$43$&$5.96850$\\
&18&$A$&&$49$&$57$&&$14$&$48$&$5.96931$\\
&19&$B$&&$22$&$43$&$68$&$9$&$18$&$5.92673$\\
&20&$B$&&$22$&$41$&&$10$&$19$&$5.92783$
\end{tabular}
\end{center}

\Article{24}
Bei der Berechnung dieser Beobachtungen werde ich anstelle der oben (Artikel 21 und 22) verwendeten $t,u$ etwas abgeänderte Hilfsgrößen einführen. Bezeichnet man für eine der Nadeln die Dauer einer horizontalen Schwingung mit $n$, die Summe der Trägheitsmomente der Nadel und des Bügels bezüglich der bei diesen Schwingungen vertikalen Drehachse mit $k$ und die Länge des einfachen Sekundenpendels mit $l$. so gilt bekanntlich
\[
lmnn\cos i=k
\]
\SourceLeaf{484}Man wähle eine Normalschwingungsdauer $N$ und eine Normalinklination, die ungefähr in der Mitte der vorgekommenen Werte von $n$ beziehungsweise $i$ liegen, und bezeichne den entsprechenden Wert von $m$ mit $M$, sodass
\[
lMNN\cos I=k
\]
gilt. Schließlich sei
\[
\begin{aligned}
x&=\frac{q\cos Q.\cos I.206265''}{M}\\
y&=\frac{q\sin Q.\sin I.206265''}{M}
\end{aligned}
\]
Diese Größen sind also für alle Beobachtungen mit dieser Nadel konstant. Die Gleichungen lauten dann
\[
\begin{aligned}
i&=f+c-\frac{nn\cos f}{NN\cos I}.\frac{\cos i}{\cos I}.x+\frac{nn\sin f}{NN\sin I}.\frac{\cos i}{\cos I}.y\\
i&=g-c-\frac{nn\cos g}{NN\cos I}.\frac{\cos i}{\cos I}.x-\frac{nn\sin g}{NN\sin I}.\frac{\cos i}{\cos I}.y
\end{aligned}
\]
wenn $B$ der Nordpol ist. Ist $A$ der Nordpol, muss man nur die Vorzeichen der Glieder umkehren, die $x$ und $y$ enthalten.

Diese Form hat den Vorteil, dass die Koeffizienten von $x$ und $y$ immer nur wenig von eins abweichen. Bei einer so geringen Exzentrizität des Schwerpunkts wie bei den vier fraglichen Nadeln und bei so mäßigen Schwankungen von $n$ kann man anstelle jener Koeffizienten ohne Weiteres eins setzen. Das nenne ich die abgekürzte Rechnung. Ich habe mir dennoch die Mühe gemacht, die $192$ Koeffizienten genauer zu berechnen und nur den Faktor $\frac{\cos i}{\cos I}$ wegzulassen, auch wenn der Nutzen hauptsächlich darin besteht, die Zulässigkeit der abgekürzten Rechnung deutlicher zu zeigen. Fortan sollen sich die Buchstaben $N,x,y$ ohne Strich auf Nadel $1$ beziehen. Die Werte für die drei anderen Nadeln werden der Reihe nach durch einen, zwei und drei Striche unterschieden. Für die vorliegende Rechnung sind die folgenden Werte gewählt
\[
\begin{aligned}
I&=67^0\ 40'\ 0''\\
N&=5''847785\\
N'&=5.686867\\
N''&=6.181742\\
N'''&=5.949567
\end{aligned}
\]
\expandafter\def\csname HistoricalNoteText485\endcsname{Es versteht sich, dass ein solcher Fehler, sofern er überhaupt vorliegt, nur auf eine Abweichung der Zapfen von der Zylinderform zurückgeführt werden kann. Er bleibt nur so lange konstant, wie die Zapfen stets an denselben Stellen aufliegen. Bei einer ganz anderen Inklination könnte er also auch einen ganz anderen Wert haben.}
\SourceLeaf{485}Um Platz zu sparen, werde ich die Rechnungen selbst nur so weit mitteilen, wie es nötig ist, um ihrem Gang im Allgemeinen folgen zu können. Am stärksten von eins weichen übrigens die Koeffizienten $0.96895$ und $1.04324$ ab, die am 9. und 16. Juni bei Nadel 4 vorkommen.

\Article{25}
Die Beobachtungen mit einer Nadel liefern an jedem Tag zwei Gleichungen. Halbiert man ihre Summe und ihre Differenz, so erhält man zwei weitere Gleichungen, die mit I und II bezeichnet seien. Es entstehen also $48$ Gleichungen I und ebenso viele Gleichungen II. Die erste von jeder Art gebe ich als Beispiel an. Die ursprünglichen Gleichungen aus den Beobachtungen vom 20. Mai mit Nadel 1 lauten
\[
\begin{aligned}
i&=67^0\ 11'\ 0''+c-1{,}02880x+1{,}00460y\\
i&=67\ 58\ 46-c-0{,}99473x-1{,}01038y
\end{aligned}
\]
Daraus ergeben sich die abgeleiteten Gleichungen
\[
\begin{aligned}
i&=67^0\ 34'\ 53''-1{,}01176x-0{,}00289y\quad.\ .\ .\ .\ .\ .\quad\text{(I)}\\
c&=+1433''+0{,}01703x-1{,}00749y\quad.\ .\ .\ .\ .\ .\quad\text{(II)}
\end{aligned}
\]
Um die in Artikel 8 angedeutete Prüfung vornehmen zu können, habe ich den Gleichungen I jedoch noch ein Glied hinzugefügt, indem ich $i+e$ statt $i$ schreibe. Dabei bezeichnet $e$ den etwaigen konstanten\HistoricalNote{485} Fehler der Nadel 1. Bei den Nadeln 2, 3 und 4 soll der vermutete konstante Fehler mit $e',e'',e'''$ bezeichnet werden.

Auf diese Weise enthalten die $48$ Gleichungen I insgesamt $36$ unbekannte Größen, nämlich die Inklinationen an den 24 Beobachtungstagen und die $12$ Größen $x,y,e,x',y',e',x''$ und so weiter. Zunächst ist jedoch zu bemerken, dass die Glieder, die $y,y',y'',y'''$ enthalten, alle nur sehr kleine Koeffizienten haben und in der abgekürzten Rechnung ganz fehlen. Der größte dieser $48$ Koeffizienten ist gerade $0.00289$ in der obigen Beispielgleichung. Will
\expandafter\def\csname HistoricalNoteText486\endcsname{Die Beobachtung vom 23. September ist diejenige, die oben in den Artikeln $9$–$22$ als Beispiel gedient hat. Die beiden anderen werden unten in Artikel $30$ angeführt.}
\SourceLeaf{486}man den geringen Einfluss von nur wenigen Sekunden doch berücksichtigen, so muss man die Werte von $y,y',y'',y'''$ zuvor auf anderem Wege abgeleitet haben. Für diesen Zweck reichen aber jedenfalls grobe Näherungswerte aus.

\Article{26}
Für diese Ableitung stehen uns nur die Gleichungen II zur Verfügung. In den $12$ Gleichungen dieser Gruppe, die sich auf jeweils eine Nadel beziehen, steht der Buchstabe $c$ aber für unterschiedliche Werte, da sich sein Wert bei jedem Umstreichen ändern kann. Man sieht daher leicht, dass sich diese Werte von $c$ aus den Gleichungen nicht eliminieren lassen und dass man somit \textit{gezwungen} ist, eine etwas gewagte Hypothese zu Hilfe zu nehmen. Meine Hypothese lautet folgendermaßen. Trotz aller erheblichen Schwankungen von $c$ wird sich bei stets gleichem Streichverfahren ein Mittelwert von $c$ ergeben. Ich nehme daher an, dass dieser Mittelwert für beide Pollagen gleich ist. Freilich ist nur ein sehr unvollkommener Ausgleich zu erwarten, wenn die Nadel nur wenige Male umgestrichen wurde. Der so abgeleitete Wert von $y$ wird daher wenig zuverlässig sein. Dieser Unsicherheit kann man nicht entgehen, wenn man die Werte von $c$ nicht mit einem besonderen Apparat ermittelt (siehe oben Artikel 17). Um dieses Prinzip anzuwenden, trennt man für jede Nadel zunächst die Gleichungen II für $B$ als Nordpol von denen, für die $A$ der Nordpol war. Dann teilt man die beiden Mengen jeweils in so viele Gruppen ein, wie es in der jeweiligen Menge verschiedene magnetische Zustände gab. Aus den Gleichungen jeder Gruppe bildet man den Mittelwert (sofern mehrere Gleichungen in dieselbe Gruppe fallen) und aus diesen Teilmitteln wiederum den Mittelwert. Setzt man die so erhaltenen Mittelwerte gleich, so erhält man die Gleichung, die $y$ bestimmt. Zur Erläuterung gebe ich die \textit{abgekürzte} Rechnung für Nadel 1 an, bei der ich \textit{zu diesem Zweck} außer den obigen $12$ Beobachtungen noch drei weitere\HistoricalNote{486} vom 1. August, 7. August und 23. September verwendet habe. Während des ganzen Zeit\SourceLeaf{487}raums wurde die Nadel neunmal umgestrichen, sodass es zehn verschiedene Zustände gab, fünf für jede Pollage.

\Needspace{16\baselineskip}
\begin{center}\textit{Nadel} 1, $B$ \textit{Nord}\end{center}
\[
\begin{array}{rr|l}
&&\qquad c+y=\\\hline
\text{Mai}&20&.\ .\ .\quad+1433''\\
&\begin{array}{r}24\\31\end{array}&\left.\begin{array}{r}+871''\\+950\end{array}\right\}+910\\
\text{Juni}&5&.\ .\ .\quad+675\\
\begin{array}{r}\text{Juli}\\\phantom{\text{Juli}}\\\text{Aug.}\end{array}&\begin{array}{r}8\\9\\1\end{array}&\left.\begin{array}{r}+739\\+711\\+720\end{array}\right\}+723\\
\begin{array}{r}\phantom{\text{Aug.}}\\\text{Sept.}\end{array}&\begin{array}{r}7\\23\end{array}&\left.\begin{array}{r}+584\\+528\end{array}\right\}+556\\\cline{3-3}
\multicolumn{2}{r}{\text{Mittel}}&c+y=+859''
\end{array}
\]
\Needspace{16\baselineskip}
\begin{center}\textit{Nadel} 1, $A$ \textit{Nord}\end{center}
\[
\begin{array}{rr|l}
&&\\\hline
\text{Mai}&\begin{array}{r}21\\22\end{array}&\left.\begin{array}{r}-653''\\-592\end{array}\right\}-623''\\
\text{Juni}&\begin{array}{r}2\\4\end{array}&\left.\begin{array}{r}-623\\-734\end{array}\right\}-678\\
\text{Juli}&\begin{array}{r}6\\7\end{array}&\left.\begin{array}{r}-730\\-608\end{array}\right\}-669\\
\text{Aug.}&\begin{array}{r}1\\7\end{array}&\left.\begin{array}{r}-720\\-785\end{array}\right\}-752\\
\text{Sept.}&23&.\ .\ .\quad-680\\\cline{3-3}
\multicolumn{2}{r}{\text{Mittel}}&c-y=-680
\end{array}
\]
woraus also $y=+769''$ folgt. Die nicht abgekürzte Rechnung ergab
\[
\begin{aligned}
\text{für }B\text{ Nord},\quad c&=+859+0.00102x-1.00290y\\
\text{für }A\text{ Nord},\quad c&=-680+0.00082x+0.99915y
\end{aligned}
\]
woraus
\[
y=+769''+0.00097x
\]
folgt. Auf dieselbe Weise erhält man für die drei anderen Nadeln
\SourceLeaf{488}\[
\begin{aligned}
y'&=+456''-0.00192x'\\
y''&=-101+0.00134x''\\
y'''&=+1107+0.00224x'''
\end{aligned}
\]
Die Schwankungen der Werte von $c$ erreichen bei Nadel 1 $14\frac12$ Minuten, bei den Nadeln 2 und 3 $4\frac12$ Minuten und bei Nadel 4 $10$ Minuten. Damit man dem Umstand, dass bei Nadel 1 gerade am ersten Beobachtungstag der am stärksten abweichende Wert vorkommt, keine besondere Bedeutung beimisst, möchte ich noch bemerken, dass die Pole sowohl dieser Nadel als auch der übrigen Nadeln schon vor den hier mitgeteilten Beobachtungen oft umgekehrt worden waren, stets mit derselben Sorgfalt und denselben Streichmitteln.

\Article{27}
Nachdem die Werte von $y,y',y'',y'''$ in die Gleichungen I eingesetzt sind, bleiben darin noch $32$ unbekannte Größen. Zieht man dann jeweils die beiden Gleichungen, die für die Beobachtungen desselben Tages gelten, voneinander ab, so erhält man $24$ neue Gleichungen, die nur die acht unbekannten Größen $x,x',x'',x''',e,e',e'',e'''$ enthalten. Die letzten vier kommen aber nur in den Differenzen von je zweien vor. Setzt man daher
\[
\begin{aligned}
e'-e&=d'\\
e''-e&=d''\\
e'''-e&=d'''
\end{aligned}
\]
so bleiben nur sieben unbekannte Größen. Die Koeffizienten von $d',d'',d'''$ sind darin alle $+1$ oder $-1$, und die Koeffizienten von $x,x',x'',x'''$ weichen alle nur sehr wenig von $+1$ oder $-1$ ab. Um die Werte der sieben unbekannten Größen nach der Methode der kleinsten Quadrate zu bestimmen, kann man bei der Bildung der Normalgleichungen für $x,x',x'',x'''$ die Multiplikation mit den jeweiligen Koeffizienten bedenkenlos weglassen. Zur Bildung aller sieben Normalgleichungen ist daher nur einfache Addition nötig. Auf diese Weise haben sich die folgenden Normalgleichungen ergeben
\SourceLeaf{489}\[
\begin{aligned}
0&=+4804''+12.00266x-0.00708x'+0.01900x''\\
0&=-5806+0.01559x+12.01005x'-0.00072x'''\\
0&=-3228+0.00145x+12.00544x''+0.04561x'''\\
0&=-5267+0.01786x'-0.00489x''+12.00343x'''\\
0&=-297+0.02717x+0.11088x'-0.04723x'''\\
 &\qquad-12d'+4d'''\\
0&=-241+0.06326x+0.05839x''-0.08085x'''\\
 &\qquad-12d''+8d'''\\
0&=+254-0.02682x'-0.02676x''+0.12808x'''\\
 &\qquad+4d'+8d''-12d'''
\end{aligned}
\]
und daraus die Werte
\[
\begin{aligned}
x&=-400''\\
x'&=+484\\
x''&=+267\\
x'''&=+438\\
d'&=-22\\
d''&=-23\\
d'''&=+1
\end{aligned}
\]
Anstelle der drei letzten kann man auch
\[
\tfrac14(e+e'+e''+e''')=\varepsilon
\]
setzen und schreiben
\[
\begin{aligned}
e&=+11''+\varepsilon\\
e'&=-11+\varepsilon\\
e''&=-12+\varepsilon\\
e'''&=+12+\varepsilon
\end{aligned}
\]
Der gemeinsame Teil $\varepsilon$ lässt sich aus den verfügbaren Daten offenbar nicht bestimmen. Setzt man die gefundenen Werte von $x,e,x',e'$ und so weiter in die (von $y,y'$ und so weiter bereits befreieten) Gleichungen I ein und lässt $\varepsilon$ weg, so erhält man die folgenden $48$ Inklinationen
\SourceLeaf{490}\Needspace{29\baselineskip}
\begin{center}
\begin{tabular}{rr|c|rrr||c|rrr}
&&Nadel&&&&Nadel&&&\\\hline
Mai&20&$1$&$67^0$&$41'$&$25''$&$2$&$67^0$&$39'$&$12''$\\
&21&&&$39$&$21$&&&$39$&$31$\\
&22&&&$39$&$51$&&&$39$&$22$\\
&24&&&$37$&$43$&&&$40$&$21$\\
&31&&&$40$&$17$&&&$39$&$17$\\
Juni&2&&&$36$&$39$&&&$38$&$16$\\
&4&&&$37$&$31$&&&$37$&$0$\\
&5&&&$41$&$56$&&&$39$&$48$\\
&8&$3$&&$44$&$12$&$4$&&$43$&$14$\\
&9&&&$37$&$27$&&&$38$&$15$\\
&11&&&$36$&$27$&&&$38$&$1$\\
&16&&&$37$&$6$&&&$38$&$17$\\
&18&&&$41$&$12$&&&$40$&$48$\\
&22&&&$38$&$5$&&&$37$&$51$\\
&23&&&$40$&$6$&&&$40$&$2$\\
&25&&&$39$&$45$&&&$39$&$49$\\
Juli&6&$1$&&$40$&$42$&$3$&&$41$&$17$\\
&7&&&$41$&$11$&&&$39$&$49$\\
&8&&&$39$&$5$&&&$41$&$3$\\
&9&&&$39$&$12$&&&$39$&$57$\\
&17&$2$&&$39$&$55$&$4$&&$40$&$7$\\
&18&&&$39$&$56$&&&$39$&$31$\\
&19&&&$39$&$35$&&&$38$&$32$\\
&20&&&$39$&$43$&&&$39$&$1$
\end{tabular}
\end{center}

\Article{28}
Die Unterschiede zwischen den beiden Bestimmungen der Inklination an jedem Tag müssen uns nun ein Maß für die Unsicherheit der Beobachtungen selbst geben. Der größte Unterschied (am 24. Mai) beträgt $2'\ 38''$, und die Summe der Quadrate aller $24$ Unterschiede, in Sekunden als Einheit, ist $124389$. Aus den Grundsätzen der Wahrscheinlichkeitsrechnung lässt sich leicht ableiten, dass wir, wenn wir den Beobachtungen mit jeder der vier Nadeln dieselbe Zuverlässigkeit zuschreiben (und es gibt keinen Grund, von dieser Annahme abzugehen), die mittlere Unsicherheit eines aus den Beobachtungen gewonnenen und unseren Rechnungen zugrunde gelegten Werts von $\tfrac12(f+g)$ oder $\tfrac12(f'+g')$, soweit sich das nach unseren Zahlen beurteilen lässt,
\[
=\BareRoot{\frac{124389}{34}}=60''5
\]
\SourceLeaf{491}ansetzen müssen, sofern es nur um die zufälligen oder regellosen Beobachtungsfehler geht. Das Mittel aus zwei solchen Zahlen, die auf voneinander unabhängigen Beobachtungen beruhen, ist daher mit der mittleren Unzuverlässigkeit
\[
=\BareRoot{\frac{124389}{68}}=42''8
\]
behaftet. Dies kann auch als mittlerer Fehler einer auf die übliche Weise bestimmten Inklination gelten (das heißt mit einer Nadel, aber in \textit{beiden} Pollagen), sofern die kleine zu $\tfrac14(f+g+f'+g')$ hinzukommende Korrektur entweder als ganz unmerklich gilt oder auf einer bereits feststehenden Bestimmung von $u$ oder $y$ beruhen kann (siehe Artikel 21). Es versteht sich von selbst, dass diese Fehlerschätzung zunächst nur für dieses Instrument und für Beobachtungen gilt, die unter ganz ähnlichen Umständen gemacht wurden wie die zugrunde liegenden. Bei weniger als acht Einstellungen in jeder Kombination wäre die Zuverlässigkeit geringer, obwohl ich nicht behaupten möchte, dass der mittlere Fehler des Endergebnisses genau umgekehrt proportional zur Quadratwurzel aus der Zahl der mit Pfannen vervielfältigten Einstellungen ist. Andererseits muss ich darauf hinweisen, dass sich die Lager während der gesamten Dauer der obigen Beobachtungen nicht so vollkommen justieren ließen, wie ich es wünschte und wie es mir später mit dem oben (Artikel 5) erwähnten Apparat tatsächlich gelang. Eine mögliche Vergrößerung der Beobachtungsfehler durch unvollkommene Lagerjustierung ist daher in der obigen Zahl bereits enthalten. An einen Einfluss von konstanter Größe ist dabei umso weniger zu denken, als an den Lagern sehr oft Änderungen vorgenommen wurden. Ich habe daher Grund zu erwarten, dass künftige Beobachtungen mit demselben Instrument eher noch kleinere Fehler zeigen werden.

Eine besondere Untersuchung, deren Einzelheiten ich hier übergehe, hat außerdem ergeben, dass sich die mittlere Unsicherheit der im vorhergehenden Artikel angegebenen $48$ Inklinationen von der mittleren Unsicherheit der Werte $\tfrac12(f+g)$ nur wenig unterscheidet. Den in Artikel 30 zusammenzustellenden Mitteln aus jedem zusammengehörenden Paar ist nahezu das doppelte Gewicht und damit der mittlere Fehler $42''8$ beizulegen.

\SourceLeaf{492}\Article{29}
Ein besonders bemerkenswertes und willkommenes Ergebnis ist, wie klein die für $e,e',e'',e'''$ gefundenen Werte sind, oder genauer zunächst ihre Unterschiede vom Mittel $\varepsilon$. Eine besondere Untersuchung hat für diese Bestimmungen das $\frac{96}{11}$-Fache des Gewichts von $\tfrac12(f+g)$ ergeben, also als mittlere Unsicherheit $=60''5\BareRoot{\frac{11}{96}}=20''5$. Daraus geht hervor, dass selbst das Vorliegen von Unterschieden zwischen $e,e',e'',e'''$ ganz zweifelhaft bleibt. Da es höchst unwahrscheinlich ist, dass vier Nadeln konstante Fehler von fast genau gleicher Größe haben, darf man annehmen, dass sie gar keine oder nur ganz unmerkliche konstante Fehler haben. Es mag daher fast unnötig erscheinen, die Drehbarkeit der Achsen an zweien von ihnen für weitere Versuche zu nutzen.

Für eine der Nadeln, nämlich Nr.\ 4, stützen schon einige frühere Beobachtungen diesen Schluss. An vier Tagen vom 15. bis 19. Mai waren mit den Nadeln 3 und 4 Beobachtungen in ähnlichen Kombinationen wie später vom 8. bis 25. Juni gemacht worden. Der einzige Unterschied war, dass jedes Teilergebnis nur auf vier statt auf acht Einstellungen beruhte. An Nadel 3 waren die Zapfen in derselben Lage wie später, an Nadel 4 dagegen in einer anderen, da nach dem 19. Mai eine Drehung um etwa einen Quadranten vorgenommen wurde. In derselben Schreibweise wie in Artikel 23 lauten die Beobachtungen

\Needspace{8\baselineskip}
\begin{center}\textit{Beobachtungen mit Nadel} 3.

\begin{tabular}{rr|c|rrr|rrr|l}
Mai&15&$B$&$67^0$&$41'$&$26''$&$67^0$&$44'$&$53''$&$6''16166$\\
&17&$B$&&$43$&$52$&&$45$&$52$&$6.20333$\\
&18&$A$&&$33$&$56$&&$39$&$15$&$6.17781$\\
&19&$A$&&$36$&$8$&&$37$&$8$&$6.19566$
\end{tabular}
\end{center}
\Needspace{8\baselineskip}
\begin{center}\textit{Beobachtungen mit Nadel} 4.

\begin{tabular}{rr|c|rrr|rrr|l}
Mai&15&$A$&$67^0$&$14'$&$28''$&$67^0$&$47'$&$49''$&$5''94332$\\
&17&$B$&$68$&$5$&$39$&&$36$&$36$&$5.92034$\\
&18&$B$&&$3$&$30$&&$36$&$13$&$5.94235$\\
&19&$A$&$67$&$3$&$4$&&$59$&$47$&$5.94663$
\end{tabular}
\end{center}

Die Beobachtungen wurden alle vormittags gemacht.

\SourceLeaf{493}
Für Nadel $3$ wurden bei der Rechnung die oben gefundenen Werte von $x'',y'',e''$ verwendet. Für Nadel $4$ mussten dagegen die Werte von $x''',y''',e'''$ so gut wie möglich aus diesen Beobachtungen selbst abgeleitet werden. Dabei ergab sich
\[
\begin{aligned}
y'''&=-1103''\\
x'''&=+556''\\
e'''-\varepsilon&=+24''
\end{aligned}
\]
Die auf so wenige Beobachtungen gestützte Bestimmung von $y'''$ ist allerdings sehr unsicher. Ihr Einfluss auf die Reduktion von $\tfrac12(f+g)$ bleibt jedoch ganz unbedeutend, da der größte Koeffizient von $y'''$ in den Gleichungen I nur $0.00341$ beträgt. Für $i$ ergeben sich dann folgende Werte
\begin{center}
\begin{tabular}{rr||rrr||rrr}
\multicolumn{2}{c||}{}&\multicolumn{3}{c||}{Nadel $3$}&\multicolumn{3}{c}{Nadel $4$}\\\hline
Mai&15&$67^0$&$38'$&$57''$&$67^0$&$40'$&$0''$\\
&17&&$40$&$36$&&$41$&$36$\\
&18&&$41$&$15$&&$40$&$15$\\
&19&&$41$&$19$&&$40$&$16$
\end{tabular}
\end{center}
Das Gewicht der Bestimmung von $e'''-\varepsilon$ ist hier nur doppelt so groß wie das Gewicht von $\tfrac12(f+g)$. Da die Beobachtungen selbst erheblich weniger genau sind als die späteren, spricht der jetzt gefundene Wert offenbar ebenso wenig für das Vorliegen eines konstanten Fehlers wie der aus den späteren Beobachtungen abgeleitete.

Die starke Abweichung der Werte von $x'''$ und $y'''$ von den oben (Artikel 26 und 27) gefundenen Werten zeigt nur, dass der drehbare Teil der Nadel für sich genommen seinen Schwerpunkt nicht in der Zapfenachse hat. Daran ist im Übrigen wenig gelegen.

\Article{30}
Ich stelle nun noch die Endergebnisse für die Inklination aus den sämtli\-chen behandelten Beobachtungen zusammen. Dazu nehme ich auch die Ergebnisse der oben bereits erwähnten Beobachtungen vom 1. und 7. August auf, die mit Nadel 1 genau wie am 23. September gemacht wurden. Die Beobachtungen selbst waren folgende
\SourceLeaf{494}
\begin{center}
\begin{tabular}{r||rrr||rrr}
&\multicolumn{3}{c||}{August $1$}&\multicolumn{3}{c}{August $7$}\\\hline
$f$&$67^0$&$20'$&$12''$&$67^0$&$22'$&$41''$\\
$g$&&$44$&$11$&&$42$&$8$\\
$f'$&&$59$&$53$&$68$&$1$&$56$\\
$g'$&&$35$&$53$&$67$&$35$&$46$
\end{tabular}
\end{center}
\Needspace{20\baselineskip}
\begin{center}\textit{Inklinationsbestimmungen}

\begin{tabular}{rrr|rrr||rr|rrr}
1842&Mai&15&$67^0$&$39'$&$28''$&Juni&18&$67^0$&$41'$&$0''$\\
&&17&&$41$&$6$&&22&&$37$&$58$\\
&&18&&$40$&$45$&&23&&$40$&$4$\\
&&19&&$40$&$47$&&25&&$39$&$47$\\
&&20&&$40$&$18$&Juli&6&&$41$&$0$\\
&&21&&$39$&$26$&&7&&$40$&$30$\\
&&22&&$39$&$36$&&8&&$40$&$4$\\
&&24&&$39$&$2$&&9&&$39$&$34$\\
&&31&&$39$&$47$&&17&&$40$&$1$\\
&Juni&2&&$37$&$27$&&18&&$39$&$44$\\
&&4&&$37$&$15$&&19&&$39$&$4$\\
&&5&&$40$&$52$&&20&&$39$&$22$\\
&&8&&$43$&$43$&Aug.&1&&$39$&$57$\\
&&9&&$37$&$51$&&7&&$40$&$26$\\
&&11&&$37$&$14$&Sept.&23&&$40$&$54$\\
&&16&&$37$&$42$&&&&&
\end{tabular}
\end{center}
Das Mittel aus allen $31$ Bestimmungen, ohne einen Unterschied der Gewichte zu berücksichtigen, beträgt
\[
67^0\;39'\;44''
\]
und kann als für den 21. Juni gültig angesehen werden. Das Mittel aus den $24$ Bestimmungen vom 20. Mai bis 20. Juli allein, dem als mittlerer Zeitpunkt der 19. Juni entspricht, beträgt
\[
67^0\;39'\;31''
\]
\Article{31}
Die Unterschiede der Inklinationen für die einzelnen $31$ Tage von ihrem Mittel setzen sich aus der verbleibenden Wirkung der Beobachtungsfehler und den tatsächlichen Schwankungen der Inklination selbst zusammen. Für die
\SourceLeaf{495}einzelnen Tage lassen sich diese Bestandteile zwar nicht voneinander trennen, doch bei einer Reihe mit so vielen Beobachtungen kann man wohl versuchen, den Mittelwert der tatsächlichen Schwankungen abzuschätzen. Dazu habe ich zunächst die Inklinationen unter der Annahme einer regelmäßigen jährlichen Abnahme von $3$ Minuten auf den 21. Juni reduziert und dann die Quadrate der Abweichungen vom Mittelwert addiert. Dividiert man diese Summe $220184$ durch $30$, so ergibt sich $7339.5$ als Quadrat des mittleren Fehlers, den man in Kauf nähme, wenn man aufs Geratewohl eine jener $31$ Inklinationen als die für die Beobachtungszeit gültige mittlere Inklination ansähe. Will man die unterschiedliche Zuverlässigkeit der drei Beobachtungsgruppen berücksichtigen, so liefern die Grundsätze der Wahrscheinlichkeitsrechnung die folgende Gleichung. Dabei bezeichnet man den mittleren Fehler der ersten vier Beobachtungen mit $m'$, den der letzten drei mit $m''$, den der übrigen $24$ mit $m$ und die mittlere Schwankung der Inklination selbst mit $M$
\[
7339{,}5=\frac{24mm+4m'm'+3m''m''}{31}+MM
\]
Für $mm$ wurde oben der Wert $1829.25$ gefunden, oder zumindest kann man diese Zahl als hinreichende Näherung ansehen. Für die sieben anderen Beobachtungen kann man mangels eines sicheren Maßstabs die Zahl der Einstellungen zugrunde legen, aus denen die Ergebnisse abgeleitet wurden, und somit
\[
m'm'=2mm,\qquad m''m''=\tfrac85mm
\]
setzen. Daraus ergibt sich
\[
MM=7339{,}5-\tfrac{184}{155}.1829{,}25=5168
\]
und $M=71''9$.

\Article{32}
Mit demselben Instrument und am selben Ort hatte ich schon im Vorjahr eine Reihe von Inklinationsbeobachtungen gemacht, von denen ich hier nur die Endergebnisse angebe.
\SourceLeaf{496}
\begin{center}
\begin{tabular}{rrrcrrr}
1841&Sept.&22&$.\quad.\quad.$&$67^0$&$40'$&$20''$\\
&&24&&&$40$&$53$\\
&&27&&&$46$&$41$\\
&Okt.&2&&&$42$&$57$\\
&&7&&&$42$&$14$\\
&&10&&&$42$&$40$\\
&&12&&&$43$&$15$\\
&&20&&&$44$&$2$\\
&&20&&&$42$&$5$\\
&&22&&&$42$&$52$\\\hline
Mittel,&Okt.&8&&$67^0$&$42'$&$48''$
\end{tabular}
\end{center}
Die ersten acht Beobachtungen wurden ähnlich wie die diesjährigen angestellt. An jedem Tag kamen zwei Nadeln (Nr.\ 1 und 2) zum Einsatz, ohne dass die Pole zwischen den Beobachtungen umgekehrt wurden. Die beiden letzten Beobachtungen wurden dagegen auf die übliche Weise gemacht, die zweite vom 20. Oktober mit Nadel 4 und die vom 22. mit Nadel 3. Am 27. September und 10. Oktober wurde nachmittags zwischen $3$ und $5$ Uhr beobachtet, an allen übrigen Tagen vormittags. Jede dieser $10$ Inklinationen beruhte auf $16$ Einstellungen. Aus diesem Grund ist ihnen ein entsprechend geringeres Gewicht zuzuerkennen als den Inklinationen von $1842$, die auf $32$, $64$ beziehungsweise $40$ Einstellungen beruhten.

\Article{33}
Alle bisher angegebenen Inklinationen brauchen noch eine kleine gemeinsame Korrektur für den Einfluss, den die Magnetstäbe der Magnetometer in der Sternwarte und im magnetischen Observatorium am Beobachtungsort ausüben. Um die Ergebnisse von diesem Einfluss zu befreien, muss man durchgehend $5''15$ abziehen (siehe \textit{Resultate} für 1840. II. Artikel 6) [S.\ 433 dieses Bandes]

Die \textit{absolute} Zuverlässigkeit der Inklinationsbestimmungen hängt übrigens weiterhin davon ab, ob die Annahme zutrifft, dass das Instrument selbst keine Teile enthält, die magnetisch auf die Nadel wirken können. Bei dem von mir verwendeten Instrument besteht kein Grund zu einer solchen Befürchtung. Einige Beobachtungen, die ich auf die in Artikel 18 erwähnte Weise mit einer belasteten Nadel anstellte, haben immer nur Abweichun\SourceLeaf{497}gen von ein paar Minuten gezeigt. Sie lassen sich ohne Weiteres durch die unvermeidlichen zufälligen Beobachtungsfehler und die tatsächlichen Anomalien der Inklination selbst erklären. Auch die hinreichend gute Übereinstimmung der Werte, die in Artikel 11 für die dort mit $\alpha$ bezeichnete Größe gefunden wurden, spricht gegen solche Störungen. Zum Erkennen sehr kleiner Einflüsse eignen sich solche Prüfungen freilich nicht. Daher muss ich mir die weitere Prüfung mit gründlicheren Mitteln vorbehalten.

\Article{34}
Zum Schluss stelle ich meine Ergebnisse mit einigen älteren Bestimmungen zusammen.
\[
\begin{array}{r|l}
\begin{array}{rrr}1805&\text{Dez.}&\\1826&\text{Sept.}&\end{array}&
\left.\begin{array}{rrr}69^0&29'&\\68&29&26''\end{array}\right\}\ \text{\textsc{von Humboldt}}\\
\begin{array}{rrr}1837&\text{Juli}&1\\&\text{—}&\text{—}\end{array}&
\left.\begin{array}{rrr}67&47&0\\67&53&30\end{array}\right\}\ \text{\textsc{Forbes}}\\
\begin{array}{rrr}1841&\text{Okt.}&8\\1842&\text{Juni}&21\end{array}&
\begin{array}{rrr}67&42&43\\67&39&39\end{array}
\end{array}
\]
Die ersten beiden Beobachtungen habe ich den \textit{Additions} zum XIII. Band der \textit{Voyage aux régions équinoxiales} entnommen (S.\ 152). Die erste wurde mit einem Inklinometer von \textsc{Lenoir}, die zweite mit einem Instrument von \textsc{Gambey} angestellt. Letztere beruht auf Beobachtungen mit zwei Nadeln. Deren Ergebnisse werden dort mit $68^0\;30'\;7''$ und $68^0\;28'\;15''$ angegeben. Damit stimmt das dort angegebene Mittel nicht überein. Vermutlich ist die Zahl für die zweite Nadel durch einen Druckfehler um $30''$ zu klein angegeben. Den Beobachtungsort von $1805$ kenne ich nicht. $1826$ lag er im freien Feld einige hundert Schritte östlich der Sternwarte.

\textsc{Forbes}' Beobachtungen sind in den \textit{Transactions of the Royal Society of Edinburgh}, Bd.\ XV, Teil 1, S.\ 31 und 32 abgedruckt. Sie wurden im Garten der Sternwarte mit einem \textsc{Robinson}schen Instrument angestellt, das kleiner als das hiesige war, und mit zwei Nadeln von $6$ englischen Zoll Länge. Die zweite Nadel hält der Beobachter selbst für die bessere.

Die von \textsc{Mayer} im März 1814 angestellten und in den \textit{Commentationes recent. Soc. Gotting.}, Bd.\ III, S.\ 36 und 37 ange\SourceLeaf{498}führten Beobachtungen wollte ich hier nicht einreihen, da sie überhaupt kein Vertrauen verdienen. Wie unvollkommen das von \textsc{Mayer} verwendete Instrument war, zeigt die von ihm selbst auf S.\ 35 angegebene Probe. Bei unveränderter Stellung des Instruments ergaben zehn wiederholte Einstellungen Unterschiede von mehr als einem Grad. Seine Ergebnisse für die Inklination selbst, die von zwei verschiedenen Tagen stammen, weichen um einen halben Grad voneinander ab.

Ebenso wenig verdiente meine eigene Beobachtung vom 23. Juni 1832, die in der \textit{Intens. vis magneticae terrestris}, Artikel 27, angeführt ist, hier einen Platz. Das liegt sowohl an der Unvollkommenheit des Instruments als auch am Raum in der Sternwarte. Nicht weit entferntes Eisenwerk musste das Ergebnis erheblich beeinflussen und dabei nachweislich eine Zunahme der Inklination bewirken.

Die angeführten Inklinationen lassen sich sehr gut durch die Annahme einer gleichförmigen jährlichen Abnahme von $3$ Minuten oder genauer $3'\;2''3$ in Einklang bringen, wenn man sich bei \textsc{Forbes}' Beobachtungen an das Ergebnis der zweiten Nadel hält. Es bleiben dann nur Abweichungen, die man ohne Weiteres dem Zusammenwirken der Beobachtungsfehler und der Inklinationsschwankungen zuschreiben kann. Da jedoch nach \textsc{Hansteens} Untersuchungen über die Beobachtungen an anderen europäischen Orten die jährliche Abnahme allmählich langsamer geworden ist, wird man die angegebene Zahl nur als einen ungefähr für $1829$ gültigen Mittelwert betrachten können. Die Bestätigung und genauere Bestimmung der Ungleichförmigkeit wird man erst von künftigen Beobachtungen zu erwarten haben.

\par\endgroup
\clearpage
\SourceLeaf{499}\pdfbookmark[0]{Aufsätze über verschiedene Gegenstände der mathematischen Physik.}{de-various-physics-title}\hypertarget{de-various-physics-title}{}\zlabel{de-various-physics-title}
\thispagestyle{empty}
\vspace*{0.23\textheight}
\begin{center}
{\Large AUFSÄTZE\par}
\vspace{2\baselineskip}
{\large ÜBER VERSCHIEDENE GEGENSTÄNDE\par}
\vspace{2\baselineskip}
{\Large\bfseries DER MATHEMATISCHEN PHYSIK.\par}
\end{center}
\clearpage
%
\fancyhead[L]{\small FUNDAMENTALGLEICHUNGEN.}
\SourceLeaf{501}\pdfbookmark[0]{Fundamentalgleichungen für die Bewegung schwerer Körper auf der rotierenden Erde.}{de-rotating-earth-title}\hypertarget{de-rotating-earth-title}{}\zlabel{de-rotating-earth-title}
\begin{center}
{\large\bfseries FUNDAMENTALGLEICHUNGEN\par\medskip FÜR DIE BEWEGUNG SCHWERER KÖRPER\par\medskip AUF DER ROTIERENDEN ERDE.\par}
\bigskip
\textsc{Benzenberg}. Versuche über das Gesetz des Falls. 1804.
\par\bigskip
{\large\itshape Brief von Gauss an Benzenberg.\par}
\end{center}
\begin{flushright}Braunschweig 1803. 2. Februar.\end{flushright}
—\quad—\quad—\quad In der Theorie unseres Freundes \textsc{Olbers} steckt eine Voraussetzung, die mir unzulässig scheint. Nämlich: \textit{dass der Körper während des Falls in einer Ebene bleibt.} Das darf man meiner Meinung nach aber \textit{nicht} voraussetzen, wenn man den Luftwiderstand berücksichtigt. Den muss man hier \textit{unbedingt} berücksichtigen, weil die erschlossene Abweichung nach Süden allein darauf beruht. Eine einfache Überlegung zeigt Folgendes: Die Ebene $(\mathrm{A})$, in der sich der Körper anfangs zu bewegen beginnt, geht durch den Mittelpunkt der Erde (oder allgemeiner durch den Mittelpunkt der Anziehung) und steht senkrecht auf der Ebene $(\mathrm{B})$, in der zu Beginn des Falls der Meridian des Beobachtungsorts lag. Man sieht aber leicht, dass die Luftteilchen an allen Stellen schräg durch die Ebene $\mathrm{A}$ gehen, außer auf der Geraden, auf der $\mathrm{A}$ von $\mathrm{B}$ geschnitten wird. Die Luft wirkt dem Körper daher in einer Richtung außerhalb dieser Ebene $\mathrm{A}$ entgegen und treibt ihn nach Norden aus ihr heraus. Mir schien, dass dieser Effekt gerade groß genug wäre, um die aus der Verzögerung des Falls erschlossene Abweichung nach Süden aufzuheben.

Ihr letzter Brief veranlasste mich, darüber erneut nachzudenken. In einer freien halben Stunde betrachtete ich die Sache auf eine ganz andere Weise und leitete aus den ersten Grundsätzen der Dynamik die analytischen Gleichungen her,
\SourceLeaf{502}die die relative Bewegung des Körpers gegenüber der bewegten Erdoberfläche beschreiben. Dabei fand ich zu meiner Verwunderung

1) die Abweichung nach Süden wieder $0$ oder ganz unmerklich.

2) die Abweichung nach Osten nur $\tfrac23$ von dem, was Dr.\ \textsc{Olbers} gefunden hat. In der Schreibweise von Dr.\ \textsc{Olbers} ist sie, wenn man den Luftwiderstand vernachlässigt,
\[
=\frac{\tfrac43\pi\cos\psi.at}{86164}
\]
oder, wenn man ihn berücksichtigt, mit einer hier ausreichenden Näherung
\[
=\frac{\tfrac43\pi\cos\psi.t}{86164}(\tfrac32a'-\tfrac12a)
\]
wobei $a$ die Höhe ist, die der Körper in der Zeit $t$ im Vakuum durchfallen würde, also $=\tfrac12g'tt$ [wobei ferner $\psi$ die Polhöhe des Beobachtungsorts und $a'$ die tatsächliche Fallhöhe bezeichnet].

Setze ich demnach für Ihre Versuche die Pendellänge für Hamburg $=440.75$ Linien (woraus sich $g'$ fast so ergibt, wie Dr.\ \textsc{Olbers} es annimmt), so finde ich \textit{die Abweichung nach Osten} zu $3.951$ \textit{Pariser Linien}. Das stimmte sehr genau mit Ihren Versuchen überein, — während die Abweichung nach Süden zu meinen Ergebnissen nicht passt.

\begin{center}\resizebox{!}{58mm}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (395,752);
\begin{pgfinterruptboundingbox}
\draw[line width=2.3bp] (75,215) .. controls (140,109) and (253,62) .. (326,56);
\draw[line width=1.8bp] (75,215) -- (327,218);
\draw[line width=1.7bp] (327,56) -- (327,85);
\draw[line width=1.7bp] (327,106) -- (326,257);
\draw[line width=1.7bp] (326,270) -- (324,316);
\draw[line width=1.7bp] (324,326) -- (323,411);
\draw[line width=1.7bp] (323,438) -- (317,684);
\node[inner sep=0pt,outer sep=0pt] at (315,37) {\scalebox{3.8}{\ensuremath{m}}};
\node[inner sep=0pt,outer sep=0pt] at (45,201) {\scalebox{3.8}{\ensuremath{M}}};
\node[inner sep=0pt,outer sep=0pt] at (347,207) {\scalebox{3.8}{\ensuremath{R}}};
\node[inner sep=0pt,outer sep=0pt] at (316,708) {\scalebox{3.8}{\ensuremath{C}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}\end{center}
Dieser Unterschied bei der Abweichung nach Osten — veranlasste mich, die Schlüsse von Dr.\ \textsc{Olbers} dazu genauer durchzugehen und nach der Ursache zu suchen. Sie liegt, wie mir scheint, darin, dass Dr.\ \textsc{Olbers} die wirkliche Bewegung des Körpers nach Osten \textit{allein} aus seiner anfänglichen Tangentialgeschwindigkeit ableitet und von der so entstehenden Bewegung die gleichzeitige Bewegung des Turmfußes abzieht, um die scheinbare Bewegung nach Osten zu erhalten. — Stellt aber die Fläche des Papiers die obige Ebene $\mathrm{A}$ dar, $\mathrm{C}$ den Mittelpunkt der Erde und $\mathrm{mM}$ die wirkliche Bewegung des Körpers, dann darf man meines Erachtens nicht außer Acht lassen, dass selbst die Anziehung nach $\mathrm{C}$ während der Bewegung nicht parallel zu $\mathrm{mC}$ ist. Eben des\SourceLeaf{503}halb wird die Geschwindigkeit nach Osten tatsächlich kleiner, sodass der Körper bei seiner Ankunft in $\mathrm{M}$ weniger weit nach Osten gelangt ist, als er mit der anfänglichen Geschwindigkeit gelangt wäre. Bei meiner Rechnung dazu finde ich auch, dass sich bei dieser Betrachtung die scheinbare Bewegung nach Osten tatsächlich um ein Drittel verringert.

\Needspace{7\baselineskip}
\begin{center}{\large\itshape Brief von Gauss an Benzenberg.}\end{center}
\begin{flushright}Braunschweig 1803. 8. März.\end{flushright}
—\quad—\quad—\quad—\quad Vor acht Tagen habe ich unserem Freund \textsc{Olbers} einen kleinen Aufsatz über die Abweichung fallender Körper geschickt. Heute erhalte ich darauf die Antwort:

1) Die Abweichung nach Osten sei nur $\tfrac23$ so groß wie die von ihm berechnete.

2) Meinen Schlüssen, dass die Abweichung nach Süden $=0$ sei, habe er nichts entgegenzusetzen. Er möchte aber wissen, \textit{worin} eigentlich \textit{sein} Gedankengang fehlerhaft sei.

Dazu bemerke ich noch Folgendes.

Vorausgesetzt, dass meine Schlüsse zur Abweichung nach Süden gewiss sind, scheint mir der Grund für die von Dr.\ \textsc{Olbers} gefundene Abweichung noch immer in seiner Voraussetzung zu liegen, der Körper \textit{bleibe} auch bei Luftwiderstand in der Ebene, die senkrecht zum Meridian steht und durch den Mittelpunkt der Erde geht. Diese Voraussetzung muss meines Erachtens unbedingt gerechtfertigt werden, aber ich bezweifle, dass sie sich rechtfertigen lässt. Durch die kegelförmige Bewegung der Luft gehen die Luftteilchen, in denen sich der Körper befindet, sobald die Erde ihre anfängliche Lage verlassen hat, in einem Winkel durch jene Ebene, den man nicht vernachlässigen darf. Dadurch tritt der Körper, dem die Luft nicht in Richtung dieser Ebene entgegenwirkt, nach Norden aus der Ebene heraus. Ich bin noch immer der Meinung, dass dadurch die Abweichung aus der Verzögerung vollständig ausgeglichen wird. Es scheint mir auch wahrscheinlich, dass \textsc{Guglielmini} genau dies sagen wollte und dass er nur deshalb bei \textsc{Olbers} keine Zustimmung fand, weil er sich nicht bestimmt genug ausdrückte. Ich hoffe jedoch zuversichtlich, dass entweder ich ganz zur Überzeugung von Dr.\ \textsc{Olbers} gelangen werde oder Dr.\ \textsc{Olbers} ganz zu meiner. —\quad—\quad—

\SourceLeaf{504}\Needspace{8\baselineskip}
\begin{center}{\large\itshape Fundamentalgleichungen für die Bewegung schwerer Körper\par auf der rotierenden Erde.}\end{center}
Die Lage eines Punktes wird auf zweierlei Weise bestimmt.

\textit{Erstens} durch seine senkrechten Abstände $X,Y,Z$ von drei zueinander senkrechten \textit{festen} Ebenen. Den gemeinsamen Schnittpunkt dieser Ebenen, $C$, legen wir in einen beliebigen Punkt der Erdachse. Die Ebene der $Z$ legen wir parallel zum Äquator, die Ebene der $Y$ in den Meridian, in dem der Anfangsort des Körpers liegt, und schließlich die Ebene der $X$ in den dazu senkrechten Meridian. Die $Z$ sind auf der Nordseite positiv, die $X$ auf der Seite des Anfangsorts des Körpers und die $Y$ auf der Seite, zu der dieser Anfangsort durch die Drehung geführt wird.

\textit{Zweitens} durch die senkrechten Abstände $x,y,z$ von drei zueinander senkrechten \textit{beweglichen} Ebenen, die also gegenüber der Erde ruhen und sich mit ihr drehen. Am zweckmäßigsten legen wir ihren gemeinsamen Schnittpunkt in den Anfangsort des Körpers. Die Ebene der $z$ legen wir senkrecht zur scheinbaren Richtung der Schwere, die der $y$ in den Meridian. Damit ist die zu beiden senkrechte Ebene der $x$ von selbst bestimmt. Die Pole dieser drei Ebenen sind also der Reihe nach der scheinbare Zenit, der Ostpunkt und der Südpunkt. \textit{Diese} Pole bezeichnen zugleich die Seiten der Ebenen, auf denen die Abstände $z,y,x$ positiv genommen werden.

Für den Punkt $C$ gelte nun $x=a$, $(y=0)$, $z=-c$. Ferner sei die (scheinbare, nördliche) Polhöhe des Beobachtungsorts $\varphi$ und der Winkel, um den sich die Erde nach der Zeit $t$ nach Osten bewegt hat, $\theta$. Unter diesen Voraussetzungen ergeben sich leicht die folgenden Gleichungen.
\[
\left.\begin{aligned}
x&=X\sin\varphi\cos\theta+Y\sin\varphi\sin\theta-Z\cos\varphi+a\\
y&=-X\sin\theta+Y\cos\theta\\
z&=X\cos\varphi\cos\theta+Y\cos\varphi\sin\theta+Z\sin\varphi-c
\end{aligned}\right\}\quad.\quad.\quad.\quad.\quad.\quad[1]
\]
\[
\left.\begin{aligned}
X&=(x-a)\sin\varphi\cos\theta-y\sin\theta+(z+c)\cos\varphi\cos\theta\\
Y&=(x-a)\sin\varphi\sin\theta+y\cos\theta+(z+c)\cos\varphi\sin\theta\\
Z&=-(x-a)\cos\varphi+(z+c)\sin\varphi
\end{aligned}\right\}\quad.\quad.\quad.\quad[2]
\]

\SourceLeaf{505}Die Koordinaten $X,Y,Z$ lassen sich einerseits als Funktionen von $t$ allein, andererseits auch als Funktionen der vier veränderlichen Größen $\theta,x,y,z$ auffassen. In der zweiten Betrachtungsweise haben sie daher vier partielle Differentiale. Es gilt also
\[
\begin{aligned}
\mathrm{d}X&=(\tfrac{\mathrm{d}X}{\mathrm{d}t})\mathrm{d}t=(\tfrac{\mathrm{d}X}{\mathrm{d}\theta})\mathrm{d}\theta+(\tfrac{\mathrm{d}X}{\mathrm{d}x})\mathrm{d}x+(\tfrac{\mathrm{d}X}{\mathrm{d}y})\mathrm{d}y+(\tfrac{\mathrm{d}X}{\mathrm{d}z})\mathrm{d}z\\
\mathrm{d}Y&=\mathrm{etc.}
\end{aligned}
\]
Die Geschwindigkeit des Körpers lässt sich ebenso wie seine Bewegung in drei Komponenten senkrecht zu den Ebenen der $X,Y,Z$ zerlegen. Diese sind demnach $(\tfrac{\mathrm{d}X}{\mathrm{d}t})$, $(\tfrac{\mathrm{d}Y}{\mathrm{d}t})$, $(\tfrac{\mathrm{d}Z}{\mathrm{d}t})$. Die Geschwindigkeiten des Luftelements hingegen, in dem er sich jeweils befindet, sind in Bezug auf dieselben Ebenen offenbar $(\tfrac{\mathrm{d}X}{\mathrm{d}\theta})\tfrac{\mathrm{d}\theta}{\mathrm{d}t}$, $(\tfrac{\mathrm{d}Y}{\mathrm{d}\theta})\tfrac{\mathrm{d}\theta}{\mathrm{d}t}$, $(\tfrac{\mathrm{d}Z}{\mathrm{d}\theta})\tfrac{\mathrm{d}\theta}{\mathrm{d}t}$. Die \textit{relativen} Geschwindigkeiten des Körpers in diesen drei Richtungen sind folglich
\[
\begin{aligned}
(\tfrac{\mathrm{d}X}{\mathrm{d}x})\tfrac{\mathrm{d}x}{\mathrm{d}t}+(\tfrac{\mathrm{d}X}{\mathrm{d}y})\tfrac{\mathrm{d}y}{\mathrm{d}t}+(\tfrac{\mathrm{d}X}{\mathrm{d}z})\tfrac{\mathrm{d}z}{\mathrm{d}t}&=\xi=\sin\varphi\cos\theta\tfrac{\mathrm{d}x}{\mathrm{d}t}-\sin\theta\tfrac{\mathrm{d}y}{\mathrm{d}t}+\cos\varphi\cos\theta\tfrac{\mathrm{d}z}{\mathrm{d}t}\\
(\tfrac{\mathrm{d}Y}{\mathrm{d}x})\tfrac{\mathrm{d}x}{\mathrm{d}t}+(\tfrac{\mathrm{d}Y}{\mathrm{d}y})\tfrac{\mathrm{d}y}{\mathrm{d}t}+(\tfrac{\mathrm{d}Y}{\mathrm{d}z})\tfrac{\mathrm{d}z}{\mathrm{d}t}&=\eta=\sin\varphi\sin\theta\tfrac{\mathrm{d}x}{\mathrm{d}t}+\cos\theta\tfrac{\mathrm{d}y}{\mathrm{d}t}+\cos\varphi\sin\theta\tfrac{\mathrm{d}z}{\mathrm{d}t}\\
(\tfrac{\mathrm{d}Z}{\mathrm{d}x})\tfrac{\mathrm{d}x}{\mathrm{d}t}+(\tfrac{\mathrm{d}Z}{\mathrm{d}y})\tfrac{\mathrm{d}y}{\mathrm{d}t}+(\tfrac{\mathrm{d}Z}{\mathrm{d}z})\tfrac{\mathrm{d}z}{\mathrm{d}t}&=\zeta=-\cos\varphi\tfrac{\mathrm{d}x}{\mathrm{d}t}+\sin\varphi\tfrac{\mathrm{d}z}{\mathrm{d}t}
\end{aligned}
\]
Die gesamte relative Geschwindigkeit ist folglich $=\BareRoot(\xi\xi+\eta\eta+\zeta\zeta)=u$. Wie man durch Entwicklung aus den obigen Werten leicht sieht, wird daraus $=\BareRoot(\tfrac{\mathrm{d}x^2}{\mathrm{d}t^2}+\tfrac{\mathrm{d}y^2}{\mathrm{d}t^2}+\tfrac{\mathrm{d}z^2}{\mathrm{d}t^2})$. Der Luftwiderstand ist ihrem Quadrat proportional. Wir setzen ihn daher $=Muu$ und zerlegen ihn nach den obigen drei Richtungen in $Mu\xi$, $Mu\eta$, $Mu\zeta$.

Wir betrachten hier die Erde als Rotationssphäroid. Die Richtung der Schwere geht daher durch die Erdachse. Der Punkt, an dem sie diese schneidet, liege um $q$ über $C$, sodass für ihn $Z=q$ gilt.

Setzt man nun außerdem die Stärke der Gravitation $=p$ und
\[
XX+YY+(Z-q)^2=rr
\]
so folgt aus den Grundsätzen der Dynamik
\SourceLeaf{506}\[
\left.\begin{aligned}
0&=\frac{\mathrm{dd}X}{\mathrm{d}t^2}+\frac{pX}{r}+Mu\xi\\
0&=\frac{\mathrm{dd}Y}{\mathrm{d}t^2}+\frac{pY}{r}+Mu\eta\\
0&=\frac{\mathrm{dd}Z}{\mathrm{d}t^2}+\frac{p(Z-q)}{r}+Mu\zeta
\end{aligned}\right\}\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad[3]
\]
Aus den obigen Werten von $X,Y,Z$ in [2] findet man, wenn man für $\tfrac{\mathrm{d}\theta}{\mathrm{d}t}$, das konstant ist, $n$ schreibt, die folgenden Gleichungen.
\[
\begin{aligned}
\frac{\mathrm{dd}X}{\mathrm{d}t^2}={}&\sin\varphi\cos\theta\frac{\mathrm{dd}x}{\mathrm{d}t^2}-\sin\theta\frac{\mathrm{dd}y}{\mathrm{d}t^2}+\cos\varphi\cos\theta\frac{\mathrm{dd}z}{\mathrm{d}t^2}\\
&-2n\sin\varphi\sin\theta\frac{\mathrm{d}x}{\mathrm{d}t}-2n\cos\theta\frac{\mathrm{d}y}{\mathrm{d}t}-2n\cos\varphi\sin\theta\frac{\mathrm{d}z}{\mathrm{d}t}-nnX\\[5pt]
\frac{\mathrm{dd}Y}{\mathrm{d}t^2}={}&\sin\varphi\sin\theta\frac{\mathrm{dd}x}{\mathrm{d}t^2}+\cos\theta\frac{\mathrm{dd}y}{\mathrm{d}t^2}+\cos\varphi\sin\theta\frac{\mathrm{dd}z}{\mathrm{d}t^2}\\
&+2n\sin\varphi\cos\theta\frac{\mathrm{d}x}{\mathrm{d}t}-2n\sin\theta\frac{\mathrm{d}y}{\mathrm{d}t}+2n\cos\varphi\cos\theta\frac{\mathrm{d}z}{\mathrm{d}t}-nnY\\[5pt]
\frac{\mathrm{dd}Z}{\mathrm{d}t^2}={}&-\cos\varphi\frac{\mathrm{dd}x}{\mathrm{d}t^2}+\sin\varphi\frac{\mathrm{dd}z}{\mathrm{d}t^2}
\end{aligned}\quad[4]
\]
Multipliziert man die drei Gleichungen [3] der Reihe nach mit $\sin\varphi\cos\theta$, $\sin\varphi\sin\theta$, $-\cos\varphi$ und addiert die Produkte, multipliziert man zweitens dieselben Gleichungen mit $-\sin\theta$, $\cos\theta$, $0$ und drittens mit $\cos\varphi\cos\theta$, $\cos\varphi\sin\theta$, $\sin\varphi$ und addiert beide Male die Produkte, so erhält man drei neue Gleichungen. Dabei setzt man für $\tfrac{\mathrm{dd}X}{\mathrm{d}t^2}$, $\tfrac{\mathrm{dd}Y}{\mathrm{d}t^2}$, $\tfrac{\mathrm{dd}Z}{\mathrm{d}t^2}$ ihre Werte aus [4] ein, für $X,Y,Z$ die Werte aus [2] und für $\xi$, $\eta$, $\zeta$ ihre jeweiligen Ausdrücke.
\[
\begin{aligned}
0&=\tfrac{\mathrm{dd}x}{\mathrm{d}t^2}-2n\sin\varphi\tfrac{\mathrm{d}y}{\mathrm{d}t}+(x-a)(\tfrac pr-nn)+\cos\varphi(\tfrac{pq}{r}-nnZ)+Mu\tfrac{\mathrm{d}x}{\mathrm{d}t}\\
0&=\tfrac{\mathrm{dd}y}{\mathrm{d}t^2}+2n\sin\varphi\tfrac{\mathrm{d}x}{\mathrm{d}t}+2n\cos\varphi\tfrac{\mathrm{d}z}{\mathrm{d}t}+y(\tfrac pr-nn)+Mu\tfrac{\mathrm{d}y}{\mathrm{d}t}\\
0&=\tfrac{\mathrm{dd}z}{\mathrm{d}t^2}-2n\cos\varphi\tfrac{\mathrm{d}y}{\mathrm{d}t}+(z+c)(\tfrac pr-nn)-\sin\varphi(\tfrac{pq}{r}-nnZ)+Mu\tfrac{\mathrm{d}z}{\mathrm{d}t}
\end{aligned}
\]
Ist der Körper also gegenüber der Erde in Ruhe, oder gilt $\mathrm{d}x=\mathrm{d}y=\mathrm{d}z=0$, so scheinen auf ihn senkrecht zu den Ebenen der $x,y,z$ die Kräfte
\SourceLeaf{507}\[
\begin{gathered}
(x-a)(\tfrac pr-nn)+\cos\varphi(\tfrac{pq}{r}-nnZ)\\
y(\tfrac pr-nn)\\
(z+c)(\tfrac pr-nn)-\sin\varphi(\tfrac{pq}{r}-nnZ)
\end{gathered}
\]
zu wirken. Auf einen bereits in Bewegung befindlichen Körper wirken die Kräfte dagegen anders. Der Luftwiderstand treibt den Körper in diesen Richtungen wie Kräfte der Stärke $Mu\tfrac{\mathrm{d}x}{\mathrm{d}t}$, $Mu\tfrac{\mathrm{d}y}{\mathrm{d}t}$, $Mu\tfrac{\mathrm{d}z}{\mathrm{d}t}$ und wirkt auf der rotierenden Erde somit genauso, wie er auf der ruhenden Erde wirken würde. Zu ihm kommen in jenen Richtungen noch die drei Kräfte
\[
-2n\sin\varphi\frac{\mathrm{d}y}{\mathrm{d}t},\quad 2n\sin\varphi\frac{\mathrm{d}x}{\mathrm{d}t}+2n\cos\varphi\frac{\mathrm{d}z}{\mathrm{d}t},\quad -2n\cos\varphi\frac{\mathrm{d}y}{\mathrm{d}t}
\]
hinzu, und allein durch diese wird die Rotation der Erde an fallenden Körpern sichtbar. Die bisherigen Schlüsse und Folgerungen sind streng und allgemein gültig.

Bei \textit{Versuchen}, die in dieser Hinsicht angestellt werden, bewegt sich der Körper stets in einem so kleinen Raum, dass man die Stärke der scheinbaren Schwere, die darin auf ruhende Körper wirkt, als unveränderlich $=g$ annehmen kann. Ihre Richtung kann man überall als parallel und damit als senkrecht zur Ebene der $z$ annehmen. Man darf daher ohne Bedenken anstelle der obigen drei Größen
\[
\begin{gathered}
(x-a)(\tfrac pr-nn)+\cos\varphi(\tfrac{pq}{r}-nnZ)\\
y(\tfrac pr-nn)\\
(z+c)(\tfrac pr-nn)-\sin\varphi(\tfrac{pq}{r}-nnZ)
\end{gathered}
\]
der Reihe nach $0,0,g$ einsetzen. Damit lauten die drei Fundamentalgleichungen
\[
\begin{aligned}
0&=\frac{\mathrm{dd}x}{\mathrm{d}t^2}-2n\sin\varphi\frac{\mathrm{d}y}{\mathrm{d}t}+Mu\frac{\mathrm{d}x}{\mathrm{d}t}\\
0&=\frac{\mathrm{dd}y}{\mathrm{d}t^2}+2n\sin\varphi\frac{\mathrm{d}x}{\mathrm{d}t}+2n\cos\varphi\frac{\mathrm{d}z}{\mathrm{d}t}+Mu\frac{\mathrm{d}y}{\mathrm{d}t}\\
0&=\frac{\mathrm{dd}z}{\mathrm{d}t^2}-2n\cos\varphi\frac{\mathrm{d}y}{\mathrm{d}t}+g+Mu\frac{\mathrm{d}z}{\mathrm{d}t}
\end{aligned}
\]
\SourceLeaf{508}Diese Gleichungen sind leicht zu integrieren, wenn man den Luftwiderstand vernachlässigt oder $M=0$ setzt. Man erhält
\[
\begin{aligned}
x&=\mathfrak{A}-\mathfrak{D}\cos\varphi.t+\tfrac{1}{2n}\mathfrak{E}\sin\varphi\cos(2nt+\mathfrak{F})+\tfrac12\sin\varphi\cos\varphi.gtt\\
y&=\mathfrak{B}-\tfrac{1}{2n}\mathfrak{E}\sin(2nt+\mathfrak{F})+\tfrac{1}{2n}\cos\varphi.gt\\
z&=\mathfrak{C}+\mathfrak{D}\sin\varphi.t+\tfrac{1}{2n}\mathfrak{E}\cos\varphi\cos(2nt+\mathfrak{F})-\tfrac12\sin\varphi^2.gtt
\end{aligned}
\]
Auch die folgenden Werte der willkürlichen Größen lassen sich leicht herleiten, wenn man voraussetzt, dass der Körper anfangs überhaupt keine scheinbare Geschwindigkeit hat.
\[
\begin{array}{lll}
\mathfrak{A}=-\tfrac{g}{4nn}\cos\varphi\sin\varphi,&\mathfrak{B}=0,&\mathfrak{C}=-\tfrac{g}{4nn}\cos\varphi^2\\
\mathfrak{D}=0,&\mathfrak{E}=\tfrac{g}{2n}\cos\varphi,&\mathfrak{F}=0
\end{array}
\]
Also
\[
\begin{aligned}
x&=\tfrac{g}{2n}\cos\varphi\sin\varphi(ntt-\tfrac{1}{2n}+\tfrac{1}{2n}\cos2nt)\\
y&=\tfrac{g}{2n}\cos\varphi(t-\tfrac{1}{2n}\sin2nt)\\
z&=-\tfrac12gtt+\tfrac{g}{2n}\cos\varphi^2(ntt-\tfrac{1}{2n}+\tfrac{1}{2n}\cos2nt)
\end{aligned}
\]
Diese Integration ist freilich nicht \textit{allgemein} zulässig, denn die obige Voraussetzung ist nur erlaubt, solange sich der Körper nicht weit von seinem anfänglichen scheinbaren Ort entfernt. In diesem Fall können wir aber die trigonometrischen Funktionen in Reihen entwickeln. Damit ergibt sich
\[
\begin{aligned}
x&=\tfrac16\cos\varphi\sin\varphi.gnnt^4\quad.\quad.\quad.\\
y&=\tfrac13\cos\varphi.gnt^3\quad.\quad.\quad.\\
z&=-\tfrac12gtt+\tfrac16\cos\varphi^2.gnnt^4\quad.\quad.\quad.
\end{aligned}
\]
Da die Fallzeit nur wenige Sekunden beträgt, also $nt$ höchstens einige Bogenminuten, und da (bei Radius $=1$) $1'=\tfrac{1}{3438}$ gilt, sind $x$ und der zweite Teil von $z$ ganz unmerklich. Also gilt $y=-\tfrac23z\cos\varphi.nt$. Bei Dr.\ \textsc{Benzenbergs} Versuch im Michaelisturm war $z=-235$ Fuß, $\varphi=53^0\,33'$ und $t=4''$ Sonnenzeit, also $nt=\tfrac{366}{365}$ Bogenminuten. Daraus ergibt sich $y=3{,}91$ Linien.

\SourceLeaf{509}Will man bei der Integration der obigen Gleichungen den Luftwiderstand berücksichtigen, so muss man sich mit Näherungen begnügen. Die Werte von $x,y,z$ lassen sich dann sehr leicht in Reihen nach den Potenzen von $n$ und $M$ entwickeln. Das höchste Glied von $x$ wird wie zuvor $=\tfrac16\cos\varphi\sin\varphi.gnnt^4$ und ist daher ganz ohne Bedeutung. Für $y$ und $z$ findet man unter Vernachlässigung der Quadrate und höheren Potenzen von $n$ und $M$ die folgenden Werte.
\[
\begin{aligned}
y&=\tfrac13\cos\varphi.gnt^3-\tfrac{1}{12}\cos\varphi.Mggnt^5\\
z&=-\tfrac12gtt+\tfrac{1}{12}Mggt^4.
\end{aligned}
\]
Setzen wir also $-z$, die wirkliche Fallstrecke, $=f$ und $\tfrac12gtt$, also die Fallstrecke im luftleeren Raum, $=f+\delta$, so gilt
\[
y=\tfrac23\cos\varphi.nt(f+\delta)-\cos\varphi.nt\delta=\tfrac23\cos\varphi.nt(f-\tfrac12\delta)
\]
Für die Versuche in St.\ Michael, wo $f+\delta=241{,}47$ Fuß war, erhalten wir daher die Abweichung nach Osten $y=3{,}86$ Linien.

%
\fancyhead[L]{\small ACHROMATISCHE DOPPELOBJEKTIVE.}
\SourceLeaf{510}\pdfbookmark[0]{Über achromatische Doppelobjektive}{de-achromatische_doppelobjective}\hypertarget{de-achromatische_doppelobjective}{}\zlabel{de-achromatische_doppelobjective}
\begin{center}
{\Large ÜBER DIE ACHROMATISCHEN DOPPELOBJEKTIVE\par}
\vspace{6mm}
{\large BESONDERS IM HINBLICK AUF\par}
\vspace{4mm}
{\large DIE VOLLSTÄNDIGE AUFHEBUNG DER FARBZERSTREUUNG.\par}
\vspace{7mm}\hrule\vspace{2mm}
Zeitschrift für Astronomie und verwandte Wissenschaften\par
herausgegeben von B.\ von \textsc{Lindenau} und \textsc{Bohnenberger}. Bd.\ IV. Nr.\ XXX. Dezember 1817.
\vspace{2mm}\hrule\vspace{5mm}
\end{center}
Der schöne Aufsatz von Professor \textsc{Bohnenberger} über achromatische Objektive im ersten Band dieser Zeitschrift hat das Verdienst, einen für diese Theorie wichtigen Umstand zuerst zur Sprache gebracht zu haben. Er hat mich dazu veranlasst, einige frühere Untersuchungen wieder aufzunehmen und weiterzuführen. Ihre Ergebnisse werde ich hier mitteilen.

Bisher begnügte man sich bei Doppelobjektiven damit, die Farbzerstreuung für die der Achse unendlich nahen Strahlen und die Abweichung durch die Kugelgestalt für Strahlen mittlerer Brechbarkeit aufzuheben. Für die Randstrahlen kann dabei noch eine geringe Farbzerstreuung bleiben. Bei dieser Anordnung ist die Berechnung eines achromatischen Objektivs eine unbestimmte Aufgabe. Zu jeder Kronglaslinse mit positiver Brennweite lässt sich also, unabhängig vom Verhältnis der Radien ihrer Flächen, eine Flintglaslinse berechnen, die mit ihr zusammen ein im obigen Sinn achromatisches Objektiv ergibt. Soweit ich weiß, haben bisher alle Optiker beide Flächen der Kronglaslinse als konvex angenommen. Für das Verhältnis der beiden Radien haben die Theoretiker jedoch sehr unterschiedliche Werte vorgeschlagen, je nachdem, von welchem Prinzip sie ausgegangen sind. Will man mit \textsc{Euler} die durch die Gestalt bedingte Abweichung bei der Kronglaslinse möglichst klein machen, müssen die Radien ungefähr im Verhältnis
\SourceLeaf{511}1 zu 7 stehen. Sie müssen gleich sein, wenn man wie \textsc{Klügel} in seiner analytischen Dioptrik die kleinstmöglichen Krümmungen haben möchte. Sollen die Brechungen selbst so klein wie möglich werden, wie es sich derselbe Verfasser in einer späteren Abhandlung vornimmt, so müssen sie einander gleich sein, und die Radien müssen ungefähr im Verhältnis 1 zu 3 stehen. Es scheint nicht, dass alle diese verschiedenen Vorschläge hinreichend begründet sind. \textsc{Klügels} Augenmerk galt besonders der Abweichung durch die Kugelgestalt, die sich bekanntlich unmöglich für \textit{alle} Strahlen mathematisch exakt aufheben lässt. Bei \textsc{Eulers} Behandlung dieser Rechnungen ist die Abweichung eigentlich nur für die achsennächsten Strahlen aufgehoben. Die verbleibende Abweichung ist der vierten Potenz des Abstands von der Achse sehr nahe proportional und macht sich daher bei den Randstrahlen am stärksten bemerkbar. Oder man führt die Rechnung wie \textsc{Klügel} so, dass die Abweichung für die Randstrahlen verschwindet. Dann zeigt sie sich wieder bei den Strahlen dazwischen, am stärksten bei denen, deren Abstand von der Achse annähernd $\tfrac{7}{10}$ des Öffnungsradius beträgt. \textsc{Klügels} Absicht bei der Wahl des Verhältnisses der beiden ersten Radien war es, diese unvermeidlich verbleibende Abweichung durch die Gestalt möglichst unschädlich zu machen. Es geht jedoch weder klar genug hervor, dass das gewählte Verhältnis diesen Zweck tatsächlich am besten erfüllt, noch, dass dieser Zweck wichtig genug ist, um ihn vorrangig und allein der Bestimmung dieses Verhältnisses zugrunde zu legen. Hat ein solches Objektiv nämlich noch \textit{andere} Unvollkommenheiten, die erheblich größer sind als die durch die nicht ganz aufhebbare Abweichung aufgrund der Gestalt verursachten, dann ist es offensichtlich wichtiger, jene als diese zu berücksichtigen.

Deshalb wird es vorteilhafter sein, die Freiheit bei der Bestimmung des Verhältnisses der ersten beiden Radien zu nutzen, um die Farbzerstreuung bei den Randstrahlen zu verringern oder aufzuheben. Tatsächlich hat Professor \textsc{Bohnenberger} durch Rechnung gezeigt, dass in dieser Hinsicht das Verhältnis 2 zu 3 dem Verhältnis 1 zu 3 vorzuziehen ist. Beim ersten ist die Farbzerstreuung der Randstrahlen beträchtlich kleiner, ohne dass die verbleibende Abweichung durch die Kugelgestalt erheblich wird. Allerdings bleibt auch bei Professor \textsc{Bohnenbergers} Anordnung eine Farbzerstreuung der Randstrahlen zurück,
\SourceLeaf{512}die man sehr gerne weiter verringern oder ganz beseitigen würde. Wie Professor \textsc{Bohnenberger} auf S.\ 392 schreibt, waren seine Versuche zu diesem Zweck erfolglos. Sie könnten die Vermutung nahezulegen scheinen, dies sei unmöglich. Das hat mich zu einer eigenen Untersuchung veranlasst, aus der sich das Gegenteil ergab, was mir sehr bemerkenswert erscheint.

Die Farbzerstreuung bei den Randstrahlen und den achsennächsten Strahlen lässt sich also tatsächlich vollständig aufheben. Genauer gesagt lässt sich ein Objektiv berechnen, das alle Strahlen zweier bestimmter Farben in ein und demselben Punkt vereinigt, sowohl die in einer bestimmten Entfernung von der Achse als auch die unendlich nahe an ihr auftreffenden Strahlen, wobei hier stets vorausgesetzt wird, dass sie parallel zur Achse einfallen. Dieses Objektiv erhält eine Form, die von den bisher ausschließlich verwendeten ganz abweicht. Beide Linsen werden konvex-konkav, und ihre konvexen Flächen sind dem Gegenstand zugewandt. Obwohl dabei größere Brechungen als bei anderen Anordnungen auftreten, bleibt die unvermeidliche Abweichung durch die Gestalt immer noch sehr gering. Daher werden \textit{alle} parallel zur Achse auf das Objektiv einfallenden Strahlen vollkommener vereinigt als bei jeder anderen Anordnung. Es wäre daher wohl der Mühe wert, dass geschickte Optiker diese neue Form erproben. Möglicherweise gibt es dabei derzeit noch \textit{praktische} Schwierigkeiten. Eine davon wird sein, dass die Glasstücke, aus denen die Linsen geschliffen werden sollen, dicker sein müssen. Bei der fortschreitenden Vervollkommnung der technischen Seite der Dioptrik darf man jedoch hoffen, dass sich solche Schwierigkeiten überwinden lassen. Dann ist es an der Mathematik, die ideale Form für die vollkommenste Vereinigung anzugeben.

Meine Rechnung soll lediglich als Beispiel dienen, das Gesagte zu bestätigen. Ich will die Optiker damit keineswegs an diese genauen Maße binden. Für die Glasarten, aus denen ein vollkommenes Objektiv geschliffen werden soll, müssen zunächst die Brechungs- und Zerstreuungsverhältnisse eigens und möglichst genau bestimmt und die Maße des Objektivs danach neu berechnet werden. Meiner Rechnung habe ich genau dieselben Zahlen zugrunde gelegt, mit denen
\SourceLeaf{513}\expandafter\def\csname HistoricalNoteText513\endcsname{[Dicke der ersten Linse $=200$, der zweiten $=80$ Abstand zwischen beiden Linsen $=50$. Exponenten der Brechungsverhältnisse jeweils für Kronglas und Flintglas]
\[
\left\{\begin{array}{lll}
1.525976&1.62173&\text{viol. Strahlen}\\
1.515162&1.60177&\text{mittl.}\quad\text{—}\\
1.504348&1.58181&\text{rote}\quad\text{—}
\end{array}\right\}
\]
}Professor \textsc{Bohnenberger} gerechnet hat. Auch die Dicke und den Abstand der Linsen habe ich beibehalten\HistoricalNote{513}. Da aber bei der neuen Anordnung die konvexe Fläche der Flintglaslinse eine stärkere Krümmung hat als die konkave Fläche der Kronglaslinse, können beide Linsen näher aneinander rücken (was auch in einer anderen, hier nicht weiter auszuführenden Hinsicht vorteilhaft sein wird). Ja, wenn die Optiker sonst keine Bedenken dagegen haben, kann der Zwischenraum ganz wegfallen, oder die Linsen können sich auf der Achse berühren. Das wird selbstverständlich eine gewisse Änderung der Krümmungsradien nach sich ziehen.

Ich beabsichtige nicht, den mathematischen Teil dieser Untersuchung hier auszuführen. Ich bemerke nur, dass die Aufgabe auf eine Gleichung vierten Grades mit zwei reellen Wurzeln führt, wenn man die Abweichung durch die Gestalt nach \textsc{Eulers} Art betrachtet und Dicke und Abstand der Glaslinse außer Betracht lässt. Die daraus gewonnene Näherungslösung dient als Grundlage einer indirekten Rechnung, durch die alles genau in Übereinstimmung gebracht wird. Für Mathematiker wird dieser Hinweis genügen. Die eine reelle Wurzel dieser Gleichung muss übrigens verworfen werden, weil mit ihr zu starke Krümmungen der Glasflächen verbunden sind und die unvollkommene Aufhebung der Abweichung durch die Gestalt zu deutlich spürbar würde.

Das Ergebnis meiner Rechnung lautet wie folgt.

Setzt man die Radien der Reihe nach gleich
\[
+3415{,}287;\quad -10133{,}007;\quad +4207{,}421;\quad -2807{,}320
\]
so vereinigen sich die roten und violetten Strahlen, sowohl die unendlich nahe an der Achse als auch die in der Entfernung $1083{,}687$ einfallenden, alle in einem Punkt der Achse, dessen Abstand von der letzten Fläche $=28293{,}3$ wird. Nimmt man den Abstand von der Achse, bei dem der Einfallswinkel $18^0\,30'$ beträgt, als Öffnungsradius, so beträgt der Durchmesser der Öffnung sehr nahe $\tfrac{1}{13}$ der Brennweite. Um beurtei\SourceLeaf{514}len zu können, wie groß die verbleibende Abweichung durch die Gestalt für die Strahlen zwischen dem Rand und der Achse wird, habe ich die Entfernungen, in denen sich die Strahlen bei einem Einfallswinkel von $13^0$ vereinigen, berechnet und gefunden
\[
\begin{array}{ll}
28289{,}3&\text{für die roten}\\
28290{,}0&\text{für die violetten Strahlen.}
\end{array}
\]

Ich kann nicht umhin, hier noch eine Bemerkung zu einer Äußerung von Professor \textsc{Bohnenberger} in dem erwähnten Aufsatz hinzuzufügen. Ich halte es nämlich für am vorteilhaftesten, die Abweichung durch die Gestalt für die Randstrahlen genau aufzuheben. Professor \textsc{Bohnenberger} hat dieses Verfahren auf S.\ 279, wie mir scheint, zu Unrecht getadelt. Wenn die Abweichung für die Randstrahlen genau aufgehoben sei, könne man, so sagt er, die Öffnung ohne Verlust an Deutlichkeit so weit vergrößern, bis die Abweichung wieder genauso groß werde wie die größte Abweichung der Strahlen dazwischen. Es sei daher am vorteilhaftesten, die Abweichung für Strahlen zwischen dem Rand und der Achse aufzuheben, statt für die Randstrahlen. Das wäre in der Tat richtig, wenn die verbleibende Abweichung jenseits und diesseits der Entfernung, für die sie aufgehoben ist, \textit{dasselbe Vorzeichen} hätte. Das ist jedoch nicht der Fall. Dagegen ließe sich mit einiger Plausibilität einwenden, dass es bei der Längsabweichung auf das Vorzeichen überhaupt nicht ankomme und dass positive und negative Abweichungen im Auge ein und dieselbe Unschärfe hervorriefen. Dabei würde man aber offensichtlich stillschweigend annehmen, dass das Okular stets genau so eingestellt sei, dass man das von den achsennächsten Strahlen erzeugte Bild deutlich sieht. Das lässt sich nicht zugestehen. Man kann dieses Bild immerhin das Hauptbild nennen. Es fällt mit dem von den Randstrahlen erzeugten Bild zusammen, wenn deren Abweichung aufgehoben ist. Alle übrigen Bilder liegen dann, zumindest im Allgemeinen, jenseits oder diesseits des Hauptbildes. Da man das Okular nun immer so einstellt, dass die Unschärfe möglichst klein wird, so sieht. man gerade das Hauptbild am wenigsten deutlich, und jede Vergrößerung der Öffnung vergrößert auch die Unschärfe. Eine ausführlichere Erörterung dieses Umstands würde mich hier zu weit führen.
%
\fancyhead[L]{\small BRIEF AN BRANDES.}
\SourceLeaf{515}\pdfbookmark[0]{Brief von Gauss an Brandes}{de-brief_brandes}\hypertarget{de-brief_brandes}{}\zlabel{de-brief_brandes}
\expandafter\def\csname HistoricalNoteText515\endcsname{[Über die achromatischen Doppelobjektive, besonders im Hinblick auf die vollständige Aufhebung der Farbzerstreuung.]}
\begin{center}
\hrule\vspace{2mm}
\textsc{Gehler's} Physikalisches Wörterbuch. 1831. Artikel:\par
Linsenglas, Berechnungen über achromatische und aplanatische Linsengläser aus zwei Glaslinsen.
\vspace{2mm}\hrule\vspace{5mm}
{\large\itshape Brief von Gauss an Brandes.\par}
\end{center}
Ihr Brief hat mich veranlasst, eine freie Stunde auf den Umstand zu verwenden, der am Ende jenes Aufsatzes\HistoricalNote{515} kurz erwähnt wird. Der eigentliche Sinn der dortigen Bemerkung scheint nicht von allen ganz richtig verstanden worden zu sein, aber auch meine eigene Angabe bedarf einer kleinen Änderung. Ich finde nämlich jetzt durch eine \textit{eingehendere} Untersuchung, dass die Unschärfe, die im Ausdruck für die Längsabweichung von der vierten Potenz des Abstands der einfallenden Strahlen von der Achse abhängt, den kleinstmöglichen Gesamteinfluss hat, wenn man das Objektiv so konstruiert, dass die unendlich nahe an der Achse einfallenden Strahlen und diejenigen, die in einem Abstand $=R.\BareRoot{\tfrac65}$ einfallen würden (wobei $R=$ der Radius des Objektivs ist), sich in \textit{einem} Punkt $A$ vereinigen. Das Okular ist dann so eingestellt, dass man den Punkt der Achse deutlich sieht, in dem sich die Strahlen, die in den Abständen $=(\tfrac35-\tfrac{\BareRoot{6}}{10})R$ und $=(\tfrac35+\tfrac{\BareRoot{6}}{10})R$ von der Achse eingefallen sind, alle vereinigen. Denken Sie sich durch diesen Punkt eine Ebene senkrecht zur Achse. Dann ist das Bild umso unschärfer, je größer der Kreis um $A$ ist, den die von einem Punkt des Gegenstands auf das Objektivglas gefallenen Strahlen ausfüllen. Dabei muss die Intensität der Strahlen an jeder Stelle des Kreises mit berücksichtigt werden. Hier liegt eine gewisse Willkür vor. Ich halte es für am zweckmäßigsten, nach denselben Prinzipien vorzugehen, die der Methode der kleinsten Quadrate zugrunde liegen. Ist $\mathrm{d}s$ ein Element dieses Kreises, $\rho$ der Abstand des Elements von $A$ und $i$ die Intensität der Strahlen an dieser Stelle, so nehme ich an, dass $\int i\rho\rho\,\mathrm{d}s$ als Maß der Gesamtunschär\SourceLeaf{516}fe gelten kann, und mache es zu einem Minimum. Dabei finde ich folgende Ergebnisse. 1. Man konstruiere das Objektiv so, dass das vom Quadrat des Abstands von der Achse abhängige Glied der Längsabweichung $=0$ wird, und stelle das Okular so. dass $A$ dorthin fällt, wo die der Achse unendlich nahen Strahlen diese schneiden. Der Wert dieses Integrals sei dann $=E$. 2. Stellt man dagegen \textit{bei derselben Anordnung} das Okular so ein, dass das Integral so klein wird, wie es bei dieser Anordnung werden kann (wobei $A$ der Vereinigungspunkt der in einem Abstand $=R\BareRoot[4]{\tfrac12}$ einfallenden Strahlen sein wird), so ist das Integral $=\tfrac14E$. 3. Bei der oben beschriebenen Anordnung und der vorteilhaftesten Einstellung des Okulars ist das Integral dagegen $=\tfrac{1}{100}E$, sein absolutes Minimum. Das obige Ergebnis, dass nämlich ein bloß \textit{gedachtes} Bild (von Strahlen aus einem größeren Abstand von der Achse als dem Radius des Objektivs) mit dem Vereinigungspunkt der unendlich achsennahen Strahlen zusammenfallen soll, ist zunächst sehr überraschend und scheint paradox. Bei näherer Betrachtung erkennt man den eigentlichen Grund aber leicht. Jenes erste \textit{sogenannte} Hauptbild (von Strahlen sehr nahe an der Achse) ist dabei wegen seiner geringen Intensität gewissermaßen das Unwichtigste. Viel wichtiger ist, dass die Strahlen von den näher am Rand des Objektivs gelegenen Ringen \textit{untereinander} besser zusammengehalten werden. Das wird bei jener Anordnung am besten erreicht. Ich bedaure, dass die Grenzen eines Briefes jetzt keine ausführlichere Darstellung erlauben. Gegen die genaue Rechnung lässt sich nichts einwenden, und bei einer vagen Überlegung übersieht man leicht einen wesentlichen Umstand. Für den Kenner werden diese Hinweise genügen.

Allgemein finde ich, dass \textit{bei der vorteilhaftesten Einstellung des Okulars} jenes Integral stets $=\tfrac14E(1-\tfrac85\mu\mu+\tfrac23\mu^4)$ wird, wenn das Objektiv so konstruiert ist, dass sich die Strahlen aus dem Abstand $\mu R$ von der Achse mit dem oben so genannten Hauptbild in einem Punkt vereinigen. Das ist ein Minimum für $\mu=\BareRoot{\tfrac65}$ und dann $=\tfrac{1}{100}E$. Für $\mu=1$ wäre es nur $=\tfrac{1}{60}E$ und für $\mu=$ unendlich klein, $=\tfrac14E$. Demnach hat \textsc{Bohnenberger} Unrecht, und auch ich hatte damals Unrecht, insofern als ich noch nicht weit genug von \textsc{Bohnenberger} abgewichen war. Ich hatte damals nur die \textit{gesamte Größe} des unscharfen Bildes berücksichtigt, ohne auf die ungleiche Intensität der einzelnen Teile zu achten.

%
\fancyhead[L]{\small BERICHTIGUNG DER SCHNEIDEN EINER WAAGE.}
\SourceLeaf{517}\pdfbookmark[0]{Berichtigung der Schneiden einer Waage}{de-schneiden_waage}\hypertarget{de-schneiden_waage}{}\zlabel{de-schneiden_waage}
\begin{center}
{\Large [BERICHTIGUNG DER SCHNEIDEN EINER WAAGE.]\par}
\vspace{7mm}\hrule\vspace{2mm}
Göttingische gelehrte Anzeigen. 1837, 13. März.
\vspace{2mm}\hrule\vspace{5mm}
\end{center}
In der Sitzung der Königlichen Gesellschaft der Wissenschaften vom 28. Januar nahm Hofrat \textsc{Gauss} den Vortrag von Professor \textsc{Weber}, über den im 22. Stück dieser Zeitschrift berichtet wurde, zum Anlass, über einen eng verwandten Gegenstand vorzutragen. Wir geben hier den wesentlichen Inhalt seines Vortrags wieder.

Es geht um ein neues Justierverfahren zur Erfüllung einer wesent\-lichen Bedingung bei feineren Hebelwaagen, deren Bedeutung bisher nicht hinreichend gewürdigt worden zu sein scheint. Solche Waagen haben drei prismatische Schneiden. Die mittlere, nach unten gerichtete Schneide ruht auf einem harten horizontalen Lager aus Stein oder Stahl und dient bei der Bewegung des Waagebalkens als Drehachse. Die beiden anderen an den Enden des Waagebalkens sind nach oben gerichtet. Auf jeder von ihnen schwebt das Tragestück, an dem die Waagschale hängt. Die Tragestücke selbst bestehen aus gehärtetem Stahl. Ihre unteren, auf den Schneiden aufliegenden Flächen sind vollkommen eben und hochglanzpoliert.

Eine wesentliche Bedingung ist nun, dass die beiden äußeren Schneiden zur mittleren parallel sein sollen. In der Tat. da man die Waage vor jedem Austausch der Gewichte in einer Schale zunächst arretiert und dabei das Tragestück von der Schneide abhebt, kann man nie damit rechnen, dass das Tragestück nach dem Lösen der Arretierung wieder \textit{genau} so auf der Schneide aufliegt wie zuvor. Das ist unschädlich, wenn die betreffende Schneide zur mittleren parallel ist, führt aber zu einem veränderten Moment, wenn die Schneiden voneinander abweichen. Eine unvollkommene Justierung in dieser Hinsicht ist eine Hauptursache dafür, dass bei oft wiederholten Wägungen die Ergebnisse zuweilen erheblich stärker voneinander abweichen, als man
\SourceLeaf{518}es angesichts der ausgezeichneten Verarbeitung und Empfindlichkeit einer Waage sonst erwarten sollte.

Mit den Mitteln, die Instrumentenbauer bisher gewöhnlich zur parallelen Ausrichtung der Schneiden eingesetzt haben, lässt sich nicht die ganze wünschenswerte Genauigkeit erzielen. Bei feinen Waagen wie bei astronomischen Instrumenten obliegt zudem die feinste Justierung demjenigen, der die Waage benutzt. Vom Hersteller ist sie nicht zu verlangen.

Das Verfahren, das Hofrat \textsc{Gauss} mit bestem Erfolg für diese Justierung eingesetzt hat, beruht auf den folgenden Überlegungen.

Bei den Schwingungen des Waagebalkens ändert die zu prüfende äußere Schneide ihre Lage im Raum. Ist sie zur (ruhenden) mittleren Schneide parallel, so sind alle diese Lagen zueinander parallel. Anders verhält es sich, wenn die äußere Schneide zur mittleren nicht parallel ist. Nehmen wir zur Veranschaulichung an, dass die äußere und die mittlere Schneide in derselben Ebene liegen, ihre Richtungen aber vom Beobachter weg auseinanderlaufen. In diesem Fall bewegt sich die äußere Schneide beim Schwingen des Waagebalkens auf einer Kegelfläche. Ihr vom Beobachter abgewandtes Ende steigt oder sinkt gegenüber dem näheren Ende, je nachdem, ob der Hebelarm, an dem sich die Schneide befindet, steigt oder sinkt. Dasselbe gilt für das Tragestück, das die Schneide ständig berührt.

Welcher der beiden Fälle vorliegt, lässt sich erkennen, wenn man auf dem Tragestück einen Planspiegel befestigt. Am vorteilhaftesten ist es, den Spiegel so anzubringen, dass seine Ebene annähernd senkrecht zur Schneide steht, wobei man es damit nicht zu genau nehmen muss. Im ersten der beiden Fälle bleibt der Spiegel während der Bewegung des Waagebalkens zu sich selbst parallel. Im zweiten Fall gilt das nicht. Das Bild eines Gegenstands, der sich in geeigneter Entfernung vor dem Spiegel befindet, bleibt also im ersten Fall unverrückt. Im zweiten Fall steigt oder sinkt es dagegen, wie man leicht einsieht, mit dem betreffenden Hebelarm. Das Umgekehrte würde eintreten, wenn die beiden Schneiden vom Beobachter weg zusammenliefen. Dann würde das Bild beim Steigen des Waagebalkenarms sinken und umgekehrt.

Bei einem sehr guten Spiegel lässt sich selbst eine
\SourceLeaf{519}äußerst kleine Verschiebung des Bildes mit einem Fernrohr sicher und scharf erkennen. Hofrat \textsc{Gauss} verwendete als Gegenstand eine in Millimeter eingeteilte Skala, die etwa 5 Meter vor dem Spiegel senkrecht aufgestellt war. Das 35-fach vergrößernde Fernrohr stand in annähernd derselben Entfernung. So erschien das Bild eines Millimeters etwa 20 Bogensekunden groß, wovon man noch Zehntel schätzen kann. Solange die Schneide noch nicht vollkommen justiert war, bewegte sich das Bild der Skala am Fadenkreuz des Fernrohrs ganz regelmäßig auf und ab, während der Waagebalken schwang.

Für mathematisch gebildete Leser genügt der Hinweis, dass sich auf diese Weise erkennen lässt, nach welcher Seite die Schneiden voneinander abweichen und, mit hinreichender Genauigkeit, wie groß die Abweichung ist. Kennt man außerdem die Steigung der Gewinde der Justierschrauben, kann man die Justierung sicher durchführen.

Der Vollständigkeit halber seien hier noch ein paar weitere Umstände erwähnt.

Verwendet man einen etwas größeren Spiegel (der von Hofrat \textsc{Gauss} verwendete Spiegel war 75 Millimeter hoch und mit einer besonderen Vorrichtung auf dem Tragestück befestigt), müssen die Schalen mit hinreichend schweren Gewichten belastet werden. Sonst würde das Tragestück seitlich umkippen.

Oben wurde vorausgesetzt, dass die zu prüfende äußere Schneide mit der mittleren in derselben Ebene liegt. Hat man die mittlere genau horizontal eingestellt und steht der Waagebalken horizontal, so liegt auch die äußere Schneide horizontal und kann allenfalls seitlich abweichen. In der Regel trifft diese Voraussetzung jedoch nicht vollkommen genau zu. Die äußere Schneide kann in dieser Stellung etwas geneigt sein, oder eines ihrer Enden kann etwas höher liegen als das andere. Bei dem beschriebenen Prüfverfahren erkennt man dies daran, dass sich das Spiegelbild beim Steigen des Waagebalkenarms zugleich seitwärts und beim Sinken zur entgegengesetzten Seite bewegt. Dabei ist jedoch zu beachten, dass dieser Fehler, wenn er bei einer Waage eines geschickten Instrumentenbauers vorhanden ist, jedenfalls viel zu klein sein wird, um einen merklichen Fehler in den Wägeergebnissen hervorzurufen. Daher gibt es selbst bei den besten Waagen keine Vorrichtungen, mit denen sich dieser Anteil der Abweichung von der Parallelität beseitigen lässt.

\clearpage
\fancyhead[L]{}
\SourceLeaf{521}\pdfbookmark[0]{Physikalische Beobachtungen}{de-physikalische_beobachtungen}\hypertarget{de-physikalische_beobachtungen}{}\zlabel{de-physikalische_beobachtungen}
\thispagestyle{empty}
\begin{center}
\vspace*{44mm}
{\LARGE PHYSIKALISCHE\par}
\vspace{24mm}
{\LARGE BEOBACHTUNGEN.\par}
\end{center}
\clearpage
%
\fancyhead[L]{\small MAGNETISCHE BEOBACHTUNGEN.}
\SourceLeaf{523}\pdfbookmark[0]{Nordlicht vom 7. Januar 1831}{de-nordlicht_1831_januar}\hypertarget{de-nordlicht_1831_januar}{}\zlabel{de-nordlicht_1831_januar}
\begin{center}
\hrule\vspace{2mm}
Göttingische gelehrte Anzeigen. 1831. Februar 28.
\vspace{2mm}\hrule\vspace{5mm}
\end{center}
Professor \textsc{Gerling} in Marburg hat der Königlichen Sozietät eine Notiz über seine Beobachtung
\begin{center}\itshape des am 7. Januar dieses Jahres gesehenen Nordlichts\end{center}
\noindent vorgelegt, die im Allgemeinen mit den bereits von anderen Orten bekannt gewordenen Beobachtungen übereinstimmt. Sie berührt aber auch einen Umstand, der besondere Aufmerksamkeit verdient und bisher, wie es scheint, nicht genügend gewürdigt worden ist. Deshalb teilen wir hier einen Auszug daraus mit.

Das Phänomen wurde in Marburg schon ab 6 Uhr beobachtet. Herr \textsc{Gerling} erfuhr jedoch erst um 8 Uhr davon. Zu diesem Zeitpunkt war am gesamten nördlichen Himmel bis zum tiefsten Punkt, den er aus den Fenstern seiner Wohnung sehen konnte, nichts Ungewöhnliches zu erkennen. Gegen 9 Uhr zeigten sich aber wieder auffallende rote Streifen am nördlichen Himmel. Herr \textsc{Gerling} ging sofort auf den Schlossberg, von dem aus man freie Sicht hat, um noch so viel wie möglich von der Erscheinung wahrzunehmen.

Zunächst waren über eine Ausdehnung von etwa 50—60 Grad zwischen Nordosten und Nordwesten nur rote Streifen und Flecken am Himmel zu sehen. Sie erstreckten sich ohne durchgehenden Zusammenhang über den angegebenen Bogen im Azimut und erreichten im Mittel etwa 45 Grad Höhe. In der Mitte dieses Azimutbo\SourceLeaf{524}gens, um den Meridian herum, zeigten sich am sonst klaren Himmel über eine geschätzte Ausdehnung von etwa 30—40 Grad im Azimut schwarze Flecken. Ihrem Aussehen nach waren sie nur mit kleinen schwarzen Wolken zu vergleichen. Diese Flecken vermehrten sich allmählich und flossen schließlich zu dem dunklen Segment zusammen, das nach allen Beschreibungen für das Nordlicht charakteristisch zu sein scheint. Zugleich nahmen die zuerst erwähnten roten Flecken an Intensität zu und ordneten sich strahlenförmig auf das schwarze Segment hin an. Von diesem gingen dann zwischen den roten Strahlen auch weiße und gelbliche aus, die ohne auffallend plötzliches Emporschießen etwa 50 Grad Höhe erreicht haben mochten.

‘Bis hierher, fährt Herr \textsc{Gerling} fort, scheint diese Beobachtung mit dem, was andere Beobachter zur gleichen Zeit und bei früheren Nordlichtern gesehen haben, ganz übereinzustimmen. Sie wäre daher kaum erwähnenswert, wenn mir dabei kein Umstand aufgefallen wäre, der meines Wissens weder bei diesem Nordlicht noch, soweit ich feststellen konnte, sonst zur Sprache gekommen ist. Die Sterne des Schwans, über die die intensiven weißen und roten Strahlen hinweggingen, und der Stern $\alpha$ in der Leier, \textit{der tief im schwarzen Segment stand}, verloren augenscheinlich überhaupt nichts an Sichtbarkeit und scheinbarer Helligkeit. Diese Tatsache scheint für die rätselhafte Frage, was es mit dem dunklen Segment eigentlich auf sich hat, wenigstens das negative Ergebnis zu liefern, dass es \textit{keine gewöhnliche Wolke} ist. Eine solche könnte das Sternlicht nämlich nicht durchlassen.’

Schon beim Nordlicht vom 22. Oktober 1804 bemerkte \textsc{Wrede}, ohne allerdings diesen Grund anzuführen, dass man das dunkle Segment \textit{zu Unrecht} eine Wolke nenne. \textsc{Gilbert} verteidigt dagegen den Ausdruck und fügt hinzu, er habe im dunklen Segment nichts bemerkt, was ihn auf den Gedanken hätte bringen können, dort etwas anderes als eine dunkle Wolke zu sehen. Auch \textsc{Mayers} Ansicht im Handbuch der physischen Astronomie, dass die dichtere, mit Dünsten erfüllte Luft am Horizont ausreiche, das dunkle Segment zu erklären, scheint sich mit der von Herrn \textsc{Gerling} beobachteten Tatsache nicht vereinbaren zu lassen.

Herr \textsc{Gerling} fügt hinzu, dass in den früheren Stunden, als sich das in seiner Ausdehnung veränderliche Segment sehr hoch erstreckte, ein glaubwür\SourceLeaf{525}diger Zeuge den Stern $\alpha$ der Leier \textit{im Segment} so hell wie zu jeder anderen Zeit habe glänzen sehen. Ein anderer habe zu einer Zeit, als das dunkle Segment noch nicht bis zu diesem Stern reichte, \textit{andere Sterne im Segment} erblickt.

Herr \textsc{Gerling} hat außerdem einen Auszug aus seinem meteorologischen Journal vom 5.—9. Januar beigefügt. Er enthält jedoch außer einem Anstieg des Barometers um drei Viertel Zoll vom Nachmittag des 6. Januar bis zum Abend des 7. Januar nichts Auffallendes. Der Wind kam am 7. Januar aus Norden.

Die Beobachtungen, die Professor \textsc{Harding} hier in Göttingen an diesem Nordlicht gemacht hat, stimmen im Wesentlichen mit den von anderen Orten bekannt gewordenen überein. Erwähnenswert ist jedoch, dass sich die Magnetnadel während des Phänomens von ihrer gewöhnlichen Stellung um etwa drei Viertel Grad nach Norden bewegte und am nächsten Morgen wieder in diese Stellung zurückgekehrt war.

\bigskip
%
\pdfbookmark[0]{Magnetisches Observatorium. 1834}{de-magnetisches_observatorium_1834}\hypertarget{de-magnetisches_observatorium_1834}{}\zlabel{de-magnetisches_observatorium_1834}
\begin{center}
\hrule\vspace{2mm}
Göttingische gelehrte Anzeigen. 1834. 9. August.
\vspace{2mm}\hrule\vspace{5mm}
\end{center}
Wir verdanken dem Wohlwollen unserer Regierung ein neues, einem wichtigen Teil der Naturwissenschaften gewidmetes Institut, ein eigens
\begin{center}\itshape für die magnetischen Beobachtungen und Messungen\end{center}
\noindent errichtetes Observatorium.

Obwohl der Bau bereits im vergangenen Herbst und die Einrichtung im Inneren seit Anfang dieses Jahres so weit abgeschlossen war, dass schon seit den ersten Monaten tägliche Beobachtungen möglich waren, haben wir bisher gezögert, in diesen Blättern darüber zu berichten. Wir wollten erst einige Beobachtungsergebnisse mit dem Bericht verbinden können. Die nach neuen Prinzipien gebauten magnetischen Apparate, die 1832 in der hiesigen Sternwarte aufgestellt wurden, haben wir bereits früher in diesen Blättern [Anzeige der \textit{Intensitas v.\,m.}] ausführlich beschrieben, und die damit
\SourceLeaf{526}erreichbare Genauigkeit geht aus der damaligen Darstellung hinreichend hervor. Um diese Genauigkeit jedoch \textit{voll} zu erreichen, war eine Ausführung in größerem Maßstab nötig. Um die Ergebnisse völlig frei von fremden Einflüssen zu halten, war ein eigenes eisenfreies Gebäude unerlässlich.

Das magnetische Observatorium wurde auf einem freien Platz etwa hundert Schritte westlich der Sternwarte errichtet. Es ist ein genau ausgerichtetes längliches Rechteck von 32 Pariser Fuß Länge und 15 Fuß Breite, mit zwei Vorsprüngen an den Längsseiten. Der westliche Vorsprung bildet den Eingang und dient zugleich bei bestimmten Beobachtungen als Erweiterung des Hauptsaals. Der östliche Vorsprung ist vom Hauptsaal ganz getrennt und dient dem Nachtwächter der Sternwarte als Aufenthaltsraum. Im ganzen Gebäude besteht ausnahmslos alles aus Kupfer, wofür sonst Eisen verwendet wird, etwa Schlösser, Türangeln, Fensterbeschläge und Nägel. Soweit möglich wurde dafür gesorgt, jegliche Zugluft fernzuhalten. Der Saal ist etwas über 10 Fuß hoch.

Der magnetische Apparat stimmt im Wesentlichen mit den oben erwähnten überein. Wir beschränken uns daher darauf, die Unterschiede anzugeben. Der Magnetstab besteht aus Uslarer Gussstahl, der sich ausgezeichnet für magnetische Versuche eignet. Von Zeit zu Zeit werden verschiedene Stäbe eingesetzt, die alle nahezu gleich groß sind, nämlich 610 Millimeter lang, 37 breit und 10 dick. Sie wiegen etwa vier Pfund. Der Spiegel ist 75 Millimeter breit und 50 hoch. Der Stab hängt von der Mitte der Saaldecke an einem 200-fachen, 7 Fuß langen, ungedrehten Seidenfaden. Der Torsionskreis sitzt jedoch anders als früher am unteren Ende des Fadens statt am oberen und ist mit dem Schiffchen, das den Stab trägt, drehbar verbunden. Wie Hofrat \textsc{Gauss} in seiner Abhandlung (\textit{Intensitas vis magneticae terrestris}, Art.\ 9) bereits bemerkt hat, haben seidene Aufhängungsfäden gegenüber metallenen den großen Vorteil, dass ihre Torsionskraft sehr klein ist. Beim gegenwärtigen Tragfaden beträgt sie nur ein Neunhundertstel der horizontalen Richtkraft des Magnetstabs, während die Torsionskraft eines Metallfadens mit gleicher Tragfähigkeit etwa zehnmal so groß wäre. Seidenfäden haben dagegen, besonders wenn ihre Tragfähigkeit das daran hängende Gewicht nicht weit übersteigt, den Nachteil, dass sie sich in den ersten Wochen oder bei erheblich verstärkter Belastung beträchtlich verlängern. Diesem Nachteil hilft hier der sinnreiche, von Professor \textsc{Weber} angege\SourceLeaf{527}bene Aufhängungsapparat an der Decke ab. Mit ihm lässt sich der Faden leicht so weit wie nötig wieder aufwinden, ohne seinen Platz zu verändern. Zugleich lässt sich der Apparat ebenso leicht an der Decke verschieben, wenn die Änderung der magnetischen Deklination dies mit der Zeit nötig macht. Der Theodolit steht bisher auf einem sehr solide gearbeiteten Holzstativ über einem eigenen steinernen Fundament. Von seinem Standort aus ist durch das Nordfenster einer der Stadttürme zu sehen, dessen Azimut mit größter Genauigkeit bestimmt wurde. Zur Kontrolle der unveränderten Stellung des Theodoliten dient allein ein feiner senkrechter Strich an der gegenüberliegenden Nordwand. Für den gewöhnlichen Gebrauch dient eine 4 Fuß lange, in Millimeter geteilte Skala. Bei manchen Beobachtungen wird sie durch eine zwei Meter lange ersetzt. Der Wert eines Skalenteils beträgt $21''3$. Bei nächtlichen Beobachtungen wurde die Skala bisher mit kräftigen Wachskerzen beleuchtet. Künftig werden dazu \textsc{Argand}-Lampen verwendet.

Eine der Hauptanwendungen des Apparats ist die genaue Bestimmung der magnetischen Deklination und ihrer Änderung zu verschiedenen Tagesstunden, in verschiedenen Monaten und Jahren. Jeden Tag wird die Ablesung zweimal zu festen Stunden aufgezeichnet. Gewählt wurden 8 Uhr vormittags und 1 Uhr nachmittags. Bei regelmäßigem Verlauf der täglichen Schwankungen fallen die kleinste und die größte Deklination zumindest in den ersten Monaten des Jahres ungefähr mit diesen Zeiten zusammen. Aus wichtigen Gründen, die hier nicht weiter ausgeführt werden können, musste man unbedingt der Aufzeichnung zu stets derselben Uhrzeit den Vorzug geben, statt jedes Mal das Minimum und das Maximum abzuwarten. Mit diesen Aufzeichnungen wurde zwar schon am 1. Januar begonnen. Zunächst verwendete man jedoch einen schwächeren Aufhängungsfaden, der sich nach und nach verlängerte und daher öfter aufgewunden werden musste. Dabei traten nicht unerhebliche Änderungen des Nullpunkts der Torsion ein, die man anfangs zu wenig beachtete. Man hat es deshalb vorgezogen, die ersten zweieinhalb Monate auszuschließen. Die seither erhaltenen Mittelwerte für die westliche Deklination der Magnetnadel waren folgende.
\SourceLeaf{528}
\begin{center}
\begin{tabular}{l|rrr|rrr}
 & \multicolumn{3}{c|}{8 Uhr vorm.} & \multicolumn{3}{c}{1 Uhr nachm.}\\\hline
März, zweite Hälfte & $18^0$ & $38'$ & $16''0$ & $18^0$ & $46'$ & $40''4$\\
April & & $36$ & $6.9$ & & $47$ & $3.8$\\
Mai & & $36$ & $28.2$ & & $47$ & $15.4$\\
Juni & & $37$ & $40.7$ & & $47$ & $59.5$\\
Juli & & $37$ & $57.5$ & & $48$ & $19.0$
\end{tabular}
\end{center}

Ferner werden an bestimmten Tagen im Jahr 44 Stunden lang ohne Unterbrechung in kurzen Zeitabständen die Änderungen der Deklination beobachtet. Dafür wählte man dieselben Tage, die Herr von \textsc{Humboldt} bereits vor mehreren Jahren festgelegt hatte. An diesen Tagen werden nach Absprache schon an vielen, zum Teil sehr weit entfernten Orten ähnliche Aufzeichnungen mit \textsc{Gambey}-Apparaten gemacht. Bis jetzt wurden diese Beobachtungen hier dreimal angestellt, nämlich am 20. und 21. März, am 4. und 5. Mai und am 21. und 22. Juni. Daran nahmen außer Hofrat \textsc{Gauss} die Herren Professor \textsc{Weber}, Professor \textsc{Ulrich}, Dr.\ \textsc{Weber}, Dr.\ \textsc{Goldschmidt}, Dr.\ \textsc{Listing}, \textsc{Sartorius}, \textsc{Deahna} und \textsc{Wilh.\ Gauss} teil. Die Beobachtungen sollen zum einen den regelmäßigen Verlauf nach und nach immer vollständiger erkennen lassen. Zum anderen soll der Vergleich gleichzeitiger Beobachtungen an verschiedenen Orten zeigen, was es mit den außerordentlichen Anomalien auf sich hat, die so häufig dazwischenkommen und zuweilen, besonders bei Nordlichtern, außerordentlich groß sind. Hier wurde im März von 20 zu 20 Minuten aufgezeichnet, zum Teil in halb so großen Abständen, im Mai von 10 zu 10 Minuten und zum Teil doppelt so häufig, im Juni durchgehend von 5 zu 5 Minuten. Ein paar auffallend große Anomalien wurden hier in der Nacht vom 20. zum 21. März bemerkt. In den Nächten vom 4. und 5. Mai traten sehr erhebliche und zahlreiche auf. Am 21. Juni waren einige zwar nicht groß, traten aber deutlich hervor, während der Verlauf am ganzen 22. Juni überaus regelmäßig war. Von den entsprechenden Beobachtungen, die, wie erwähnt, auf die Anregung von Herrn von \textsc{Humboldt} zurückgehen, sind uns bisher nur die Berliner vom 20. und 21. März bekannt geworden. Sie wurden jedoch nur stündlich aufgezeichnet und konnten daher keine besonderen Ergebnisse liefern, obwohl sich in ihnen die in Göttingen bemerkten und verfolgten Anomalien andeuteten. Herr \textsc{Sartorius} verwendete dagegen einen zwar kleineren, aber nach denselben Prinzipien wie
\SourceLeaf{529}der hiesige gebauten Apparat, um am 4. und 5. Mai auf einem Gut in Bayern, einige Meilen südlich von Meiningen, eine sehr vollständige Reihe entsprechender Beobachtungen anzustellen. Daraus ergibt sich eine wahrhaft bewundernswerte Übereinstimmung mit den hier beobachteten großen Anomalien nach Zeit, Größe und Wechsel. In den grafischen Darstellungen möchte man die eine beinahe für eine Kopie der anderen halten, mit all den bizarren Formen, die durch jene Anomalien hervortreten. Ein ebenso schönes Ergebnis zeigte sich am 21. und 22. Juni. In Berlin stellte Professor \textsc{Encke} mit Unterstützung der Herren \textsc{Poggendorff}, \textsc{Mädler} und \textsc{Wolfers} zum ersten Mal entsprechende Beobachtungen mit einem dem hiesigen ähnlichen, wenn auch kleineren Apparat an. Auch dort gab es keine anderen Anomalien als die hier beobachteten, aber diese waren fast genau wiedergegeben. Genau dasselbe zeigten die Beobachtungen, die Herr \textsc{Sartorius} dieses Mal in Frankfurt am Main machte. Diese Ergebnisse können schon als schöne Frucht der verabredeten Beobachtungen gelten. Aus ihnen geht aufs Klarste hervor, dass kleinere und größere Anomalien der Magnetnadel, die zuweilen in recht kurzen Abständen wechseln, keine örtlichen, sondern kräftige, weithin wirkende Ursachen haben müssen. Das war bereits früher bei sehr großen Unregelmäßigkeiten im Zusammenhang mit Nordlichtern bemerkt worden. Wenn sich die Teilnahme an diesen verabredeten Beobachtungen mit den ebenso genauen wie bequemen Apparaten künftig immer weiter ausbreitet, wofür schon jetzt die besten Aussichten bestehen, werden wir gewiss umfassenden Aufschluss über diese höchst bemerkenswerten und rätselhaften Erscheinungen erhalten.

Solche Beobachtungen werden hier im Übrigen auch außerhalb der festgelegten Zeiten häufig angestellt. Dabei sind zuweilen ganz auffallende Anomalien vorgekommen. So nahm etwa am 14. Januar abends zwischen 8 und 9 Uhr die Deklination innerhalb einer einzigen Viertelstunde mit größter Regelmäßigkeit um 13 Bogenminuten ab und kehrte dann allmählich auf ihren vorigen Stand zurück. Solche Beobachtungen können jedoch keine weiteren Ergebnisse liefern, da ohne Absprache nur äußerst selten entsprechende Beobachtungen zu erwarten sind.

Von Zeit zu Zeit wird im hiesigen magnetischen Observatorium auch die Bestimmung der absoluten Intensität des Erdmagnetismus wiederholt werden. Um diese Messung mit größter Genauigkeit durchzuführen, mussten erst verschie\SourceLeaf{530}dene Vorkehrungen getroffen werden. Deshalb konnte sie zum ersten Mal erst im Juli vorgenommen werden. Drei Bestimmungen mit verschiedenen Stäben ergaben
\begin{center}
\begin{tabular}{rllllllr}
17. Juli & . & . & . & . & . & & $1.7743$\\
20. \enspace „ & . & . & . & . & . & & $1.7740$\\
21. \enspace „ & . & . & . & . & . & & $1.7761$
\end{tabular}
\end{center}
als Wert der horizontalen Kraft. Dabei liegen wie bei den früheren Bestimmungen mit kleineren Stäben die Sekunde als Zeiteinheit, der Millimeter und das Milligramm zugrunde. Man wird mit Freude bemerken, wie wenig die früheren von den gegenwärtigen Ergebnissen abweichen.

Wie beim früheren, in der Sternwarte aufgestellten Apparat hat man nun auch den gegenwärtigen Apparat im magnetischen Observatorium mit Vorrichtungen für elektromagnetische Versuche und Messungen verbunden. Der aufgehängte Magnetstab ist von einem Multiplikator mit 200 Windungen umgeben, dessen Bauart die Verwendung von nicht umsponnenem Draht erlaubte. Die Drahtlänge beträgt 1100 Fuß. Mit einem sehr einfach gebauten Kommutator kann der Beobachter jeden Augenblick die Richtung des galvanischen Stroms umkehren oder den Strom ganz unterbrechen, ohne das Auge vom Fernrohr zu nehmen.

Wir können dabei eine großartige und bisher in ihrer Art einzige Anlage nicht unerwähnt lassen, die mit den beschriebenen Einrichtungen eng verbunden ist und die wir unserem Professor \textsc{Weber} verdanken. Er hatte schon im vergangenen Jahr vom physikalischen Kabinett aus über die Häuser der Stadt hinweg bis zur Sternwarte eine doppelte Drahtverbindung geführt. Sie ist jetzt von der Sternwarte bis zum magnetischen Observatorium verlängert. So entsteht eine große galvanische Kette, in der der galvanische Strom, die Multiplikatoren an beiden Endpunkten mitgerechnet, fast neuntausend Fuß Draht durchlaufen muss. Der Draht der Kette ist größtenteils Kupferdraht der Handelsnummer 3, von dem ein Meter acht Gramm wiegt. Der Draht des Multiplikators im magnetischen Observatorium ist versilberter Kupferdraht Nr.\ 14, von dem 2,6 Meter auf ein Gramm kommen. Diese Anlage eignet sich ausgezeichnet dazu, Gelegenheit zu einer Fülle höchst interessanter Versuche zu geben. Man be\SourceLeaf{531}merkt nicht ohne Bewunderung, wie ein einziges am anderen Ende eingesetztes Plattenpaar den Magnetstab augenblicklich in Bewegung setzt, bis zu einem Ausschlag von weit über tausend Skalenteilen. Noch auffallender findet man zumindest anfangs, dass ein sehr kleines Plattenpaar, zum Beispiel von einem einzigen Zoll Durchmesser, mit bloßem Brunnenwasser oder sogar destilliertem Wasser eine nicht viel kleinere Wirkung hervorbringt als ein sehr großes Plattenpaar mit starker Säure. Bei näherem Nachdenken ist dies jedoch ganz in der Ordnung und bestätigt nur aufs Neue die schöne, zuerst von \textsc{Ohm} aufgestellte Theorie. Erhöht man dagegen die Anzahl der Plattenpaare, so wächst die Wirkung, und zwar fast proportional zu dieser Anzahl. Die Leichtigkeit und Sicherheit, mit der man durch den Kommutator die Stromrichtung und die davon abhängige Bewegung der Nadel beherrscht, hatte schon im vergangenen Jahr Versuche zur telegrafischen Signalübermittlung veranlasst. Diese gelangen auch mit ganzen Wörtern und kurzen Wendungen aufs Vollkommenste. Es besteht kein Zweifel, dass sich auf ähnliche Weise eine unmittelbare telegrafische Verbindung zwischen zwei Orten einrichten ließe, die eine beträchtliche Zahl von Meilen voneinander entfernt sind. Dies ist aber selbstverständlich nicht der Ort, Gedanken darüber weiter auszuführen.

\bigskip
%
\pdfbookmark[0]{Beobachtungen der magnetischen Variation. 1834}{de-variation_1834_october}\hypertarget{de-variation_1834_october}{}\zlabel{de-variation_1834_october}
\begin{center}\itshape
Beobachtungen der magnetischen Variation in Göttingen und Leipzig\\
am 1. und 2. Oktober 1834.
\end{center}
\begin{center}
\hrule\vspace{2mm}
\textsc{Poggendorff}. Annalen der Physik und Chemie. 1834. Bd.\ 33.
\vspace{2mm}\hrule\vspace{5mm}
\end{center}
Die in meinem Aufsatz über das hiesige magnetische Observatorium erwähnten Beobachtungen der magnetischen Variation an den verabredeten Tagen wurden seitdem hier noch zweimal angestellt, am 6. und 7. August und am 23. und 24. September. Beim ersten Termin traten recht starke und bemerkenswerte Anomalien auf. Umso mehr ist zu bedauern, dass zufällige Umstände entsprechende Beobachtungen an anderen Orten verhinderten. Die Septemberbeobachtungen wurden hingegen auch
\SourceLeaf{532}in Leipzig und Berlin ganz vollständig und in Braunschweig beinahe vollständig angestellt. Außerdem wurden sie zur Hälfte in Kopenhagen angestellt, wo man aus Versehen den 24. und 25. September statt des 23. und 24. gewählt hatte. Eine vollständige Veröffentlichung dieser Beobachtungen wäre allerdings weniger interessant, da der Verlauf an diesen beiden Tagen sehr regelmäßig war, obwohl mehrere an sich sehr kleine Anomalien in den ersten 24 Stunden an allen vier Orten eine bewundernswerte Übereinstimmung zeigten. Bemerkenswert bleibt jedoch, dass laut einer Zeitungsmeldung am Abend des 23. September in Glasgow ein sehr starkes Nordlicht gesehen wurde. Es hatte also ganz entschieden zumindest keinen Einfluss auf die Magnetnadel, der bis nach Norddeutschland reichte.

Die Anwesenheit von Professor \textsc{Weber} in Leipzig gab inzwischen Anlass, noch einige zusätzliche Stunden für gleichzeitige Beobachtungen in Göttingen und Leipzig festzulegen. Gewählt wurden am 1. und 2. Oktober morgens $7\tfrac12$ bis $8\tfrac12$, mittags $12\tfrac12$ bis $1\tfrac12$ und abends 8 bis 10 Uhr. Abgesehen von einigen kleinen Versäumnissen wurden diese Stunden an beiden Orten eingehalten. Im hiesigen magnetischen Observatorium beobachtete mein Sohn \textsc{Wilhelm Gauss}, in Leipzig beobachteten Professor \textsc{Weber}, Professor \textsc{Möbius} und Dr.\ \textsc{Thieme}. — — — Man wird mit Vergnügen die große Übereinstimmung sowohl bei den großen Bewegungen am Abend des 1. Oktober als auch bei fast allen kleinen Bewegungen bemerken. Daran ist unzweifelhaft zu erkennen, dass sie von Kräften ausgehen, die über große Entfernungen wirken, derzeit aber noch sehr rätselhaft sind. In Leipzig waren die Anomalien im Allgemeinen etwas kleiner als in Göttingen. Der Herd der wirkenden Kräfte wird also näher bei Göttingen gelegen haben. Ich bemerke nur noch, dass ich während eines Teils dieser Stunden selbst mit einem zweiten, in der hiesigen Sternwarte aufgestellten Apparat beobachtet habe, über den ich bald ausführlicher zu berichten gedenke. Diese Beobachtungen ergaben bei den größeren und kleineren Bewegungen einen fast vollkommenen Gleichlauf mit denen des hiesigen magnetischen Observatoriums. Ein ähnliches Ergebnis zeigte sich auch am 23. und 24. September und bei vielen anderen Versuchen. So konnten die Uhren an beiden Orten schon öfter allein anhand der magnetischen Erscheinungen bis auf einen kleinen Bruchteil einer Zeitminute genau verglichen werden. Dasselbe gelingt mithilfe
\SourceLeaf{533}der größeren Bewegungen am 1. und 2. Oktober zwischen Göttingen und Leipzig, wo die Uhren an beiden Orten nur wenige Sekunden von der mittleren Ortszeit abwichen.

Durch diese Erfahrungen gewinnen nun auch die kleinen, in sehr kurzen Abständen wechselnden Schwankungen der Magnetnadel außerordentliches Interesse. Es ist zu wünschen, dass auch sie durch Beobachtungen an vielen weit voneinander entfernten Orten sorgfältig verfolgt werden. Deshalb ist es unbedingt nötig, alle Beobachtungen in recht kurzen Zeitabständen vorzunehmen. Bisher beobachteten wir von 5 zu 5 Minuten. Aber auch dieses Intervall ist fast noch zu lang, und wir beabsichtigen, an den verabredeten Tagen künftig immer von 3 zu 3 Minuten den Stand der Magnetnadel zu bestimmen. Ich muss dabei erwähnen, dass wir das vom Herausgeber dieser Annalen (Bd.\ XXXII, S.\ 569 bis 572) erläuterte Verfahren nur anfangs gebraucht und schon lange durch ein etwas abgewandeltes ersetzt haben. Um den Stand der Magnetnadel für einen Zeitpunkt zu erhalten, beobachten wir sie zu sechs verschiedenen Zeitpunkten, die jeweils um die Dauer einer Schwingung auseinanderliegen, und zwar so, dass der gewünschte Zeitpunkt in die Mitte fällt. Anstelle der genauen Schwingungsdauer wählen wir die nächstliegende ganze Zahl von Sekunden, genauer von Uhrschlägen, zum Beispiel im magnetischen Observatorium $20''$ statt $20''4$. Die Beobachtungen am 2. Oktober für $8^{\mathrm h}\,15'$ abends lauteten daher wie folgt.
\begin{center}
\begin{tabular}{rrr|r}
$8^{\mathrm h}$ & $14'$ & $10''$ & $672.6$\\
 & & $30$ & $672.3$\\
 & & $50$ & $671.3$\\
 & $15$ & $10$ & $671.8$\\
 & & $30$ & $669.9$\\
 & & $50$ & $670.8$
\end{tabular}
\end{center}
\Needspace{13\baselineskip}
Daraus ergeben sich fünf Mittelwerte, die tatsächlich den daneben angegebenen Zeiten entsprechen.
\begin{center}
\begin{tabular}{rrr|r}
$8^{\mathrm h}$ & $14'$ & $20''$ & $672.45$\\
 & & $40$ & $671.80$\\
 & $15$ & $0$ & $671.55$\\
 & & $20$ & $670.85$\\
 & & $40$ & $670.35$
\end{tabular}\\[2mm]
\begin{tabular}{lrr}
und daraus der Mittelwert für & $8^{\mathrm h}\,15'$ & $671.40$
\end{tabular}
\end{center}

\SourceLeaf{534}Ich habe absichtlich dieses Beispiel gewählt, bei dem die Nadel schnelle Änderungen zeigte. Die selbst von 20 zu 20 Sekunden so deutlich hervortreten. Wir haben genügend Fälle, in denen sich ein ähnliches Ergebnis selbst in halb so großen Zeitabständen zeigt. Die Erklärung bestimmter Abwandlungen dieser Beobachtungsart, die wir öfter anwenden, und die Rechtfertigung dieser mit Bedacht gewählten Art der Mittelbildung muss ich mir für eine andere Gelegenheit vorbehalten. Ich muss aber erwähnen, da der Herausgeber dieser Annalen dies an der angeführten Stelle nicht ausdrücklich bemerkt hat, dass es eine wesentliche Bedingung für die Zulässigkeit all dieser Beobachtungsarten ist, die Nadel zuvor so weit wie möglich zur Ruhe gebracht zu haben, sodass die Schwingungen nur wenige Skalenteile betragen. Im hiesigen magnetischen Observatorium ist es im Laufe der Beobachtung selten nötig, die Nadel auf diese Weise zu beruhigen oder zumindest die Beruhigung zu wiederholen. Wer aber in einem weniger günstigen Raum beobachtet, darf keinesfalls versäumen, dies in der Zwischenzeit mit den bekannten Mitteln zu tun, sooft es nötig wird.

Da die Beobachtungen bei der jetzt als notwendig erkennbaren Verkürzung der Zwischenzeiten sehr viel mühsamer werden als früher, als nur von Stunde zu Stunde aufgezeichnet werden musste, wurde von mehreren Seiten der Wunsch geäußert, künftig sowohl die Anzahl als auch die Dauer der Termine etwas zu verringern. — — —

Göttingen, den 5. November 1834.

%
\expandafter\def\csname HistoricalNoteText536\endcsname{Seit Kurzem ist dieser durch einen Stahldraht ersetzt.}

%
\begin{samepage}
\bigskip
\pdfbookmark[0]{Magnetische Beobachtungen. 1835}{de-magnetische_beobachtungen_1835}\hypertarget{de-magnetische_beobachtungen_1835}{}\zlabel{de-magnetische_beobachtungen_1835}
\begin{center}
\hrule\vspace{2mm}
Göttingische gelehrte Anzeigen. 7. März 1835.
\vspace{2mm}\hrule\vspace{5mm}
\end{center}
In der Sitzung der Königlichen Sozietät am 14. Februar berichtete Hofrat \textsc{Gauss} über die Beobachtungen im magnetischen Observatorium und über die damit verbundenen Beobachtungen an anderen Orten. Wir teilen hier einen Auszug daraus mit, der als
\begin{center}\itshape Fortsetzung der am 9. August 1834 gegebenen Nachricht\end{center}
\noindent betrachtet werden kann.
\end{samepage}

\Needspace{13\baselineskip}
\SourceLeaf{535}Die zweimal täglich vorgenommenen Aufzeichnungen der Nadelstellung wurden ohne Unterbrechung fortgesetzt und umfassen jetzt bereits beinahe ein volles Jahr. Die Monatsmittel seit Juli des vorigen Jahres waren:
\begin{center}
\begin{tabular}{rl|rrr|rrr}
 & & \multicolumn{3}{c|}{8 Uhr vormittags} & \multicolumn{3}{c}{1 Uhr nachmittags}\\\hline
1834 & August & $18^0$ & $38'$ & $48''1$ & $18^0$ & $49'$ & $11''0$\\
 & September & & $36$ & $58.4$ & & $46$ & $32.3$\\
 & Oktober & & $37$ & $18.4$ & & $44$ & $47.2$\\
 & November & & $37$ & $38.4$ & & $43$ & $4.3$\\
 & Dezember & & $37$ & $54.8$ & & $41$ & $32.7$\\
1835 & Januar & & $37$ & $51.5$ & & $42$ & $14.4$
\end{tabular}
\end{center}

Die vereinbarten Beobachtungen an bestimmten Tagen in kurzen, ununterbrochenen Zeitabständen haben seit der letzten Nachricht an vier Hauptterminen stattgefunden, einige außerordentliche Nebentermine nicht mitgerechnet. In den letzten Monaten wurden an der Einrichtung dieser Beobachtungen einige Änderungen vorgenommen und an anderer Stelle bekannt gemacht. Die Teilnahme hat sich bereits ausgeweitet und wird sich bald noch weiter ausweiten. Die Beobachtungen haben auch schon sehr bemerkenswerte Ergebnisse geliefert, ähnlich denen, die im früheren Bericht erwähnt wurden. Eine grafische Darstellung der Übereinstimmung zwischen den Beobachtungen vom 1. und 2. Oktober und vom 29. und 30. November in Göttingen, Leipzig und Berlin wird demnächst in \textsc{Poggendorffs} Annalen der Physik erscheinen. Noch bemerkenswerter ist jedoch die Übereinstimmung der Beobachtungen vom 5. und 6. November in Kopenhagen und Mailand in allen zahlreichen und auffallend großen Schwankungen, von denen ebenfalls an anderer Stelle eine Zeichnung gegeben werden wird. Wir treten hier in eine Welt geheimnisvoller Naturkräfte ein, deren wunderbar wechselndes Spiel sich über die halbe Breite Europas im selben Augenblick und bis in die kleinsten Nuancen auf dieselbe Weise offenbart und für deren Wirkungskreis diese Standlinie noch viel zu kurz erscheint.

Die hiesigen Einrichtungen für magnetische Beobachtungen wurden inzwischen in mehreren wesentlichen Punkten erweitert. Für manche Beobachtungen ist, wenn hohe Genauigkeit gefordert wird, ein zweiter Apparat in einiger Entfernung vom Hauptapparat unerlässlich, damit man die stündlichen Veränderungen der magnetischen Kraft berücksichtigen kann. Zu diesem Zweck hängt seit August des vorigen Jahres ein großer Magnetstab in der Sternwarte, nachdem die im Jahr 1832 ver\SourceLeaf{536}wendeten Apparate an das physikalische Kabinett abgegeben worden waren. Sein übriges Zubehör ist dem des Stabes im magnetischen Observatorium ganz ähnlich. Der Magnetstab in der Sternwarte besteht ebenfalls aus Uslarschem Gussstahl, ist 4 Fuß lang, fast drei Zoll breit und über einen halben Zoll dick und wiegt 25 Pfund. Er hängt an einem 16 Fuß langen Seidenfaden aus tausend Einzelfäden\HistoricalNote{536}, der oberhalb der Saaldecke befestigt ist und frei durch eine kleine Öffnung läuft, die in der Decke angebracht wurde. Der unmittelbare Grund für die Wahl eines so schweren Stabes war die Absicht, den Luftzug unschädlich zu machen. Er lässt sich in diesem Raum nicht immer ganz fernhalten und hat die kleineren Apparate trotz des sie umschließenden Schutzkastens öfter gestört. Das Ergebnis entsprach \textit{dieser} Erwartung und übertraf die übrigen Erwartungen an die Genauigkeit aller damit möglichen Beobachtungen noch bei Weitem. Nur absolute Beobachtungen der Deklination und Intensität bleiben wegen des an vielen Stellen in der Sternwarte vorhandenen Eisens natürlich ausgeschlossen.

Die größte Schwingung, die der den Stab umschließende Kasten zulässt, beträgt etwa 27 Grad. Die größte Schwingung, die sich noch unmittelbar auf der Skala messen lässt, beträgt 9 bis 10 Grad, weil bei größeren Schwingungen die Visierlinie des Fernrohrs den fast vier Zoll breiten Spiegel nicht mehr trifft. Ist der Stab einmal in Schwingung versetzt, so nehmen die Schwingungen in geometrischer Folge so langsam ab, dass sie oft erst nach 10 oder mehr Stunden auf die Hälfte zurückgehen. Zuweilen geschieht das aber auch viel früher, worauf wir unten noch eigens eingehen werden. Der jetzt eingehängte Stab ist der stärkste aus einer größeren Anzahl von Stäben, die für das physikalische Kabinett angefertigt wurden. Eine Schwingung dauert etwas über 42 Sekunden. Diese Dauer unterliegt wegen der Temperatur und der Veränderlichkeit des Erdmagnetismus einigen, wenn auch sehr kleinen Veränderungen (und vielleicht kann sich auch die Kraft des Stabes selbst im Laufe der Zeit ändern, obwohl eine solche Änderung bisher noch gar nicht bemerkbar ist). Sie lässt sich schon aus wenigen Schwingungen so genau bestimmen, dass man den Stab dann 8 oder mehr Stunden sich selbst überlassen kann, ohne hinterher über die Anzahl der inzwischen vollendeten Schwingungen im Zweifel zu sein.

\SourceLeaf{537}Ebenso interessant wie die rein magnetischen Beobachtungen sind die elektrodynamischen Versuche, die sich mit diesem Apparat anstellen lassen. Zu diesem Zweck ist der Stab von einem ähnlichen Multiplikator umgeben wie der Stab im magnetischen Observatorium. Dieser Multiplikator ist jedoch größer und hat eine Drahtlänge von 2700 Fuß in 270 Windungen. Er ist in die große, schon im früheren Bericht erwähnte Drahtkette eingefügt, die die Sternwarte, das magnetische Observatorium und das physikalische Kabinett verbindet. Der galvanische Strom muss darin insgesamt 11000 Fuß Draht, also fast eine halbe geografische Meile, durchlaufen und wirkt dann zugleich auf drei magnetische Apparate, nämlich
\begin{list}{}{\setlength{\leftmargin}{2em}\setlength{\labelwidth}{2em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}}
\item[I.] den 25 Pfund schweren Stab in der Sternwarte,
\item[II.] den 4 Pfund schweren Stab im magnetischen Observatorium\newline (Multiplikator mit 200 Windungen)
\item[III.] den ein Pfund schweren Stab im physikalischen Kabinett\newline (Multiplikator mit 160 Windungen).
\end{list}
\noindent Einzelne Teile der Kette lassen sich nach Belieben in vielen Kombinationen leicht abtrennen.

Von den zahlreichen Versuchen, die mit diesen Apparaten bereits angestellt worden sind, führen wir hier nur einige an.

Wird ein galvanischer Strom mit der Kette verbunden, setzen sich die Magnetstäbe in den drei Apparaten so unmittelbar in Bewegung, dass sich der Beginn ihrer Bewegung bis auf einen kleinen Bruchteil einer Zeitsekunde genau beobachten lässt. Der Vergleich der Uhren bei den drei Apparaten liefert so vollkommen übereinstimmende Ergebnisse, ob der Strom am einen Ende, am anderen oder in der Mitte erzeugt wird, dass dies die Unmessbarkeit der Zeit, in der der Strom eine halbe Meile durchläuft, vollkommen bestätigt. Nach den interessanten Versuchen von \textsc{Wheatstone}, die kürzlich in den \textit{Philosophical Transactions} für 1834 veröffentlicht wurden und nach denen sich der elektrische Strom im Metall anscheinend schneller bewegt als das Licht im Raum, ließ sich ein solches Ergebnis freilich schon vermuten. Auf das Verhalten eines \textit{galvanischen} Stroms und seine Einwirkung auf die Magnetnadel konnte man daraus jedoch nur mit Vorbehalt schließen.

Die Intensität eines galvanischen Stroms wird durch die Ablenkung der Magnetnadel, also zunächst in Skalenteilen, gemessen oder bestimmt, allerdings
\SourceLeaf{538}offenbar in den drei Apparaten mit verschiedenen Einheiten, die von den Abmessungen der Multiplikatoren und dem Wert der Skalenteile in Bogensekunden abhängen. Zahlreiche Versuche zeigen nun, dass zwischen den Ablenkungen, die derselbe Strom im selben Augenblick an den drei Apparaten hervorruft, stets ein genau konstantes Verhältnis besteht, ob der Strom am einen Ende, am anderen oder in der Mitte erzeugt wird. Daraus ergibt sich das wichtige Ergebnis, dass der Strom auf seiner ganzen Länge dieselbe Intensität hat, jedenfalls nichts Merkliches davon verliert. Künftig wird man besonders darauf achten, ob dieses Ergebnis auch unter besonderen Umständen, vor allem bei starkem Regen, gültig bleibt.

Bei allen drei Apparaten sind Kommutatoren (Gyrotrope) mit der Kette verbunden, mit denen sich die Stromrichtung leicht umkehren lässt. Hofrat \textsc{Gauss} hat dem Kommutator in der Sternwarte eine besondere Einrichtung gegeben, sodass ein einziger Fingerdruck den Strom ganz augenblicklich umkehrt. Wiederholt man diese Umkehrung stets in Zeitabständen, die der Dauer einer Schwingung des einen Stabes entsprechen, so werden die Schwingungen dieses Stabes immer größer. Das wurde für einen Versuch genutzt, der eine auffallende mechanische Wirkung hervorbringt. Professor \textsc{Weber} ließ neben dem Magnetstab im physikalischen Kabinett einen leichten Auslösemechanismus für einen Wecker oder eine Pendeluhr anbringen. Der von der Sternwarte aus geleitete Strom betätigt sie nach ein paar Schwingungen jedes Mal vollkommen zuverlässig. Mit dem 25 Pfund schweren Stab ließe sich offensichtlich eine noch viel stärkere mechanische Wirkung erzielen.

Besonders wichtige Dienste leisten diese Apparate bei der Untersuchung der mathematischen Gesetze, nach denen sich die Erzeugung und Wirkung der von \textsc{Faraday} entdeckten magnetoelektrischen Induktion richten, und bei ihrer Zurückführung auf absolute Maße. Hofrat \textsc{Gauss} wird die Ergebnisse seiner Untersuchungen darüber zu gegebener Zeit an anderer Stelle bekannt machen. Von den dabei verwendeten Vorrichtungen erwähnen wir hier nur eine, mit der sich diese Induktion ebenso einfach wie genau messbar hervorrufen lässt. Um eine hölzerne Spule ist ein umsponnener Draht in 1050 Windungen geführt, dessen Enden durch den Kommutator mit der Kette verbunden wer\SourceLeaf{539}den. Die Spule lässt sich über die freistehende Hälfte eines starken Magnetstabes schieben. Dabei fließt jedes Mal ein galvanischer Strom durch die Kette, ein starker von kurzer Dauer oder ein schwächerer von längerer Dauer, je nachdem, ob die Bewegung schneller oder langsamer erfolgt, sodass die Gesamtwirkung eines einzigen Aufschiebens von der Geschwindigkeit der Bewegung unabhängig ist. Der Strom selbst dauert immer nur so lange wie die Bewegung der Spule. Das Abziehen der Spule erzeugt einen entgegengesetzten Strom, ebenso das Aufschieben mit dem entgegengesetzten Ende. Geschieht die Bewegung sehr schnell, so ist die Wirkung des Stroms auf die Magnetnadel in einem der mit der Kette verbundenen Multiplikatoren einem augenblicklichen Stoß von bestimmter Stärke gleichzusetzen. Abziehen und umgekehrtes Wiederaufstecken bewirken also zwei gleichgerichtete Impulse der Magnetnadel. Erneutes Abziehen und wieder umgekehrtes Aufschieben würde daher zwei untereinander gleiche, den vorherigen aber entgegengesetzte Impulse hervorbringen. Wird dazwischen der Kommutator umgestellt, so erfolgen auch die letzten beiden Wirkungen im selben Sinn wie die ersten beiden. Ein solcher vollständiger Wechsel (Abziehen, umgekehrtes Aufstecken und Umstellen des Kommutators) gelingt bequem in zwei Sekunden. Wenn man will, kann man deshalb während einer Schwingung des großen Magnetstabes bequem und im Takt 21 Wechsel ausführen und den Stab dadurch so stark in Bewegung setzen, dass die ganze Skala aus dem Gesichtsfeld des Fernrohrs gerät. Dieser Hinweis wird genügen, um zu erkennen, wie sich die Stärke des durch diese Art der Induktion entstehenden galvanischen Stroms genau messen lässt. Diese Stärke hängt aber zugleich vom Widerstand der Kette selbst ab und nimmt mehr oder weniger zu, je nachdem, ob mehr oder weniger Stücke der Kette abgetrennt werden. Auf diese Weise wurde das Verhältnis der Widerstände in den einzelnen Bestandteilen der Kette und den Multiplikatoren sehr genau bestimmt. Durch vielfältige Kombinationen wurde das schöne, von \textsc{Ohm} aufgestellte Gesetz, dem die Intensität eines Stroms bei einer Teilung folgt, aufs Vollkommenste bestätigt. Nahezu übereinstimmende Ergebnisse wurden auch mit hydrogalvanischen Strömen gefunden. Diese eignen sich allerdings wegen ihrer veränderlichen Stärke weniger für solche Bestimmungen und erfordern bei den Versuchen deshalb jedenfalls noch besondere Vorsichtsmaßnahmen. Vielleicht ist es nicht ohne Interesse, wenn hier bemerkt
\SourceLeaf{540}wird, dass der gesamte Widerstand in der durch die Luft geführten doppelten Drahtverbindung zwischen der Sternwarte und dem physikalischen Kabinett bei einer Drahtlänge von mehr als 6000 Fuß nur etwa halb so groß ist wie der Widerstand, auf den der Strom allein im Multiplikator des magnetischen Observatoriums (Drahtlänge 1100 Fuß) trifft, oder nur ein Sechstel des Widerstands der gesamten Kette beträgt. Das erklärt sich leicht aus der unterschiedlichen Dicke des Drahts. Alle Versuche bestätigen, dass bei Drähten aus demselben Metall der Widerstand immer direkt proportional zur Länge und umgekehrt proportional zur \textit{Fläche} des Querschnitts ist.

Wir haben oben erwähnt, dass die Abnahme des Schwingungsbogens der großen Nadel zu verschiedenen Zeiten sehr unterschiedlich war. Ähnliche Unterschiede hatten sich bereits 1832 an den kleinen Apparaten und später auch an der Nadel im magnetischen Observatorium gezeigt. Diese Unterschiede bleiben aber stets in viel engeren Grenzen als beim Stab der Sternwarte, wo die Abnahme des Schwingungsbogens von einer Schwingung zur nächsten in verschiedenen Versuchsreihen zwischen $\frac{1}{5000}$ und $\frac{1}{50}$ schwankte. Diese bemerkenswerte Erscheinung hat die Aufmerksamkeit von Hofrat \textsc{Gauss} besonders auf sich gezogen. Es scheinen dabei \textit{mehrere} Ursachen zusammenzuwirken, die zum Teil noch heute rätselhaft bleiben. Inzwischen ist es Hofrat \textsc{Gauss} gelungen, die Ursache mit dem weitaus stärksten Einfluss zu ermitteln. Er bemerkte nämlich, dass der Schwingungsbogen bei geschlossener Kette stets viel schneller abnahm als bei offener. So war es leicht, als Ursache dieser schnellen Abnahme die Rückwirkung eines galvanischen Stroms zu erkennen, der durch die Schwingung der Nadel selbst mittels Induktion in der Kette erzeugt wird. Bei der folgenden Rückschwingung hat der Strom die entgegengesetzte Richtung und wirkt stets auf eine Verringerung des Schwingungsbogens hin. Diese Erklärung bestätigte sich vollkommen. Der Schwingungsbogen nahm bei offener Kette am langsamsten ab, bei geschlossener, aber vollständiger Kette schneller, bei abgetrennten einzelnen Stücken der Kette noch schneller und am schnellsten (sodass er in einer halben Stunde auf die Hälfte zurückging), wenn die Kette unmittelbar hinter dem Multiplikator des großen Stabes geschlossen war. Diese Unterschiede richteten sich sogar ganz nach der Größe des wirksam gebliebenen Teils der Kette.

\SourceLeaf{541}Nachdem diese Erklärung gefunden war, ließ sich das Ergebnis einiger Versuche leicht voraussehen, die wohl zu den auffallendsten im Bereich des Elektromagnetismus gerechnet werden dürfen. Selbst die quantitativen Verhältnisse der Erscheinungen ließen sich im Voraus berechnen und wurden bei den wiederholt angestellten Versuchen stets aufs Vollkommenste bestätigt. Es sind die folgenden.

Wird der Magnetstab in der Sternwarte (I) in Schwingungen versetzt, etwa so große, wie der Kasten zulässt, so haben diese gar keinen Einfluss auf die Nadeln im magnetischen Observatorium (II) oder im physikalischen Kabinett (III). Diese \textit{bleiben} in Ruhe, wenn sie vorher in Ruhe waren, vorausgesetzt, dass die Kette offen ist oder wenigstens die Multiplikatoren, die die beiden zuletzt genannten Nadeln umgeben, davon abgetrennt sind. In dem Augenblick aber, in dem die Kette geschlossen oder zum Beispiel der Multiplikator von II in die geschlossene Kette eingefügt wird, beginnt die Nadel II sofort mitzuschwingen. Hat die Nadel II schon vorher geschwungen, so erhalten ihre Schwingungen den besonderen Charakter \textit{gemischter} Schwingungen. Die eine hängt vom Anfangszustand ab und hat dieselbe Periode wie die Schwingungen dieser Nadel unter dem alleinigen Einfluss des Erdmagnetismus ($20''$). Die andere folgt einer Periode von $42''$ (wie die große Nadel I) und ist ihrer Größe nach dem Schwingungsbogen von I proportional (etwa $\frac{1}{200}$, wenn die Kette hinter dem Multiplikator von II abgetrennt ist). Das stimmt vollkommen mit den Ergebnissen der Theorie überein, ebenso wie der stets genau bestätigte Umstand, dass die Schwingungen von I und die induzierten Schwingungen von II bei gleich langen Perioden einen verschiedenen Anfang haben. Sie unterscheiden sich darin stets um eine halbe Schwingungszeit ($21''$), und zwar in dem Sinn, den die Theorie für die gegebenen Umstände vorhersagt. Was hier am Beispiel der Nadel II gesagt wurde, gilt ganz ähnlich für die Nadel III. Ihre natürliche Schwingungsdauer beträgt $14''$, und unter der Wirkung der Induktion führt sie zusammengesetzte Schwingungen mit Perioden von $14''$ und $42''$ aus.

Ein ganz anderes Ergebnis muss nach der Theorie eintreten, wenn sich eine zweite Nadel mit einem Multiplikator in der Kette befindet, in der der große Stab schwingt, und ihre natürliche Schwingungsdauer genau so groß ist wie die des großen Magnetstabes. Diese zweite Nadel, die völlig in Ruhe ist,
\SourceLeaf{542}solange die Kette offen ist, beginnt ebenfalls in dem Augenblick mitzuschwingen, in dem die Kette geschlossen wird. Diese Schwingungen von derselben Dauer wie die natürlichen nehmen aber beständig an Größe zu, bis sie (erst nach sehr langer Zeit) ein Maximum erreichen, bei dem der Luftwiderstand die Zunahme durch die Induktionskraft ausgleicht. Um diesen bemerkenswerten Versuch tatsächlich durchführen zu können, wurde (da sich zu diesem Zeitpunkt mangels eines zweiten passenden Multiplikators kein großer Stab aufhängen ließ) der ein Pfund schwere Stab des physikalischen Kabinetts auf bekannte Weise durch Verbindung mit einem ähnlichen, etwas schwächer magnetisierten Stab astatisch gemacht, oder genauer gesagt, zu einer Doppelnadel, deren natürliche Schwingungsdauer genau auf $42''3$ gebracht wurde. Der Versuch gelang damit aufs Vollkommenste. Der in der Sternwarte schwingende Stab teilte der Doppelnadel im physikalischen Kabinett in dem Augenblick, in dem die Kette geschlossen wurde, wie durch eine wunderbare Sympathie seine Schwingungen mit, und zwar so, dass jede folgende um etwa 50 Skalenteile oder einen halben Grad größer wurde als die vorhergehende. Bald verschwand das gesamte Skalenbild aus dem Gesichtsfeld. An der immer größeren Geschwindigkeit, mit der es das Gesichtsfeld durchlief, konnte man aber weiterhin die Zunahme des Schwingungsbogens erkennen. Über eine Stunde lang wurde dieses wunderbare Spiel der Sympathie beobachtet.

Es braucht kaum bemerkt zu werden, dass auch der vier Pfund schwere Stab im magnetischen Observatorium in der geschlossenen Kette einen Strom induziert, dessen Vorhandensein an der schnellen Abnahme des Schwingungsbogens ganz eindeutig zu erkennen ist. Er muss daher auch auf die beiden anderen Stäbe ähnlich wirken, wie es der erste Versuch gezeigt hat. Die Rechnung ergibt jedoch, und die Erfahrung bestätigt, dass diese Wirkungen zu klein sind, um wahrnehmbar zu sein. Noch weniger könnte also der schwächste der drei Stäbe wahrnehmbare Wirkungen dieser Art erzeugen.

\clearpage
%
\expandafter\def\csname HistoricalNoteText544\endcsname{Im 9. Band der Astronomischen Nachrichten hat uns dieser hochverdiente Naturforscher auch eine allgemeine Karte der \textit{gesamten} Intensität geschenkt. So dankbar man diese schöne Arbeit anerkennen muss, so kann ich doch die Bemerkung nicht unterdrücken, dass eine allgemeine Karte der \textit{horizontalen} Intensität in \textit{vielerlei} Hinsicht noch ungleich nützlicher wäre, insbesondere zusammen mit einer zuverlässigen allgemeinen Deklinationskarte, um eine allgemeine Theorie gründlich zu fundieren. Für \textit{diesen} Zweck ist die Bestimmung der magnetischen Kraft durch Angabe der gesamten Intensität, Inklination und Deklination (die man gewöhnlich als die einfachste Wahl der Elemente betrachtet) gerade am wenigsten brauchbar. Die weitere Ausführung dieser Behauptung, die manchem vielleicht paradox erscheinen könnte, muss ich mir aber für einen anderen Ort vorbehalten. Möge uns jener Naturforscher aus der Fülle seiner gesammelten Schätze bald das schenken, was dafür benötigt wird.}

%
\SourceLeaf{543}
\pdfbookmark[0]{Magnetnadel in Kopenhagen und Mailand. 1834}{de-copenhagen_mailand_1834}\hypertarget{de-copenhagen_mailand_1834}{}\zlabel{de-copenhagen_mailand_1834}
\begin{center}\itshape
Beobachtungen der Schwankungen der Magnetnadel in Kopenhagen und Mailand\\
am 5. und 6. November 1834.
\end{center}
\begin{center}
\hrule\vspace{2mm}
\textsc{Schumacher}. Astronomische Nachrichten Nr.\ 276. 21. März 1835.
\vspace{2mm}\hrule\vspace{5mm}
\end{center}
Seit der Fertigstellung des hiesigen magnetischen Observatoriums werden hier unter anderem an bestimmten, im Voraus festgelegten Tagen die Schwankungen der magnetischen Deklination regelmäßig in kurzen Zeitabständen ohne Unterbrechung beobachtet. Anfangs wurden dafür dieselben Termine gewählt, die Herr \textsc{von Humboldt} schon vor mehreren Jahren angesetzt hatte. Seit dem vergangenen Frühjahr haben sich bereits recht viele Astronomen und Physiker Apparate beschafft, die dem hiesigen ähneln, den ich an anderer Stelle hinreichend beschrieben habe. Sie nehmen an den vereinbarten Beobachtungen teil. Schon die ersten auf diese Weise gewonnenen gleichzeitigen Beobachtungen am 4. und 5. Mai in Göttingen und Waltershausen (einem Gut in der Gegend von Schweinfurt, wo Herr \textsc{Sartorius} mit einem kleinen, sonst aber dem hiesigen ganz ähnlichen Apparat beobachtete) zeigten eine außerordentlich bemerkenswerte Übereinstimmung im vielfach hin und her springenden Verlauf der Schwankungen, bei den kleineren ebenso wie bei den größeren. Ähnliche Ergebnisse haben sich seitdem bei späteren Terminen mit Beteiligung von Leipzig, Berlin, Braunschweig und Kopenhagen vielfach wiederholt. Einige Beispiele sind in \textsc{Poggendorffs} Annalen als grafische Darstellungen veröffentlicht worden.

Je weiter sich die Teilnahme an diesen vereinbarten Beobachtungen ausbreitet, desto interessantere und fruchtbarere Ergebnisse sind natürlich zu erwarten. Ich wiederhole daher hier die bereits an anderer Stelle veröffentlichte Mitteilung. Seit sich so klar gezeigt hat, dass in \textit{sehr} kurzen Zeitabständen beobachtet werden muss, haben wir uns veranlasst gesehen, die Termine zu ändern. Wir haben ihre Anzahl von 8 auf 6 im Jahr und ihre Dauer von 44 auf 24 Stunden verringert. Derzeit ist der letzte Samstag jedes ungeraden Monats festgelegt, von Göttinger Mittag bis zum Mittag des folgenden Tages. Zu jedem dieser Haupttermine kommen zwei Nebentermine hinzu, nämlich am
\SourceLeaf{544}darauffolgenden Dienstag und Mittwoch abends von 8 bis 10 Uhr. Ausführlichere Angaben, auch zur Beobachtungsweise, finden sich in \textsc{Poggendorffs} Annalen, Band~33. [S.\ 528 dieses Bandes.]

Das bemerkenswerteste bisher erzielte Ergebnis liefern die gleichzeitigen Beobachtungen in Kopenhagen und Mailand am 5. und 6. November dieses Jahres. Der Termin gehörte noch zur früheren Regelung, von deren Änderung die Beobachter an beiden Orten noch keine Nachricht erhalten hatten. In Kopenhagen, wo jetzt unter der Leitung von Herrn Staatsrat \textsc{Oersted} ein dem hiesigen ganz ähnliches magnetisches Observatorium eingerichtet ist, wurde eine Nadel von derselben Stärke wie die hiesige verwendet (vier Pfund schwer). In Mailand beobachteten Herr \textsc{Sartorius} und Dr.\ \textsc{Listing} an der dortigen Sternwarte mit der oben erwähnten kleineren Nadel. Sie wurden dabei von Herrn \textsc{Kreil}, einem Schüler der Sternwarte, unterstützt. Ich gestehe, dass mich trotz der vielen früheren Erfahrungen ähnlicher Art das Ausmaß der Übereinstimmung an zwei mehr als 150 Meilen voneinander entfernten Orten überrascht hat. Schon der bloße Anblick der beigefügten grafischen Darstellung spricht für sich. Ich füge ihr nur einige Erläuterungen und Bemerkungen bei.

Da mir der Wert der Skalenteile in Kopenhagen anfangs noch unbekannt war, entwarf ich die Zeichnung in einem Maßstab, in dem die Anomalien ungefähr gleich groß erscheinen. Dazu ließ ich die Seite jedes Gitterquadrats neun Skalenteilen der Kopenhagener und drei Skalenteilen der Mailänder Beobachtungen entsprechen. Ein Skalenteil in Kopenhagen beträgt übrigens $21''576$, einer in Mailand $29''341$. In Winkelmaßen waren die Kopenhagener Bewegungen also etwa $2{,}2$-mal so groß wie die Mailänder. Will man daraus auf das Verhältnis der wirkenden Kräfte schließen, muss man berücksichtigen, dass diese Erscheinungen nur als Störungen der horizontalen erdmagnetischen Kraft an beiden Orten zu betrachten sind. Dieselbe störende Kraft muss an einem Ort, an dem die horizontale Kraft kleiner ist, größere Änderungen hervorrufen als an einem anderen, an dem sie größer ist. Nach \textsc{Hansteens} schöner Karte im 7. Band der Astronomischen Nachrichten\HistoricalNote{544} schätzte ich das Verhältnis der horizontalen Kraft des Erdmagnetismus in Kopenhagen und Mailand auf
\SourceLeaf{545}1 zu $1{,}23$. Danach ließe sich das Verhältnis der störenden Kräfte, die an jenen Tagen die beträchtlichsten Anomalien in Kopenhagen und Mailand hervorgerufen haben, auf etwa $1{,}8$ zu 1 schätzen. Wie viel besser werden wir künftig über solche rätselhaften Naturkräfte urteilen können, wenn uns erst ähnliche gleichzeitige Beobachtungen von vielen weit voneinander entfernten Orten vorliegen.

Neben der überraschend großen Übereinstimmung im Verlauf der Anomalien bemerken wir allerdings auch Unterschiede. Erstaunlich scheint dabei, wie klein diese Unterschiede im Vergleich sind. Wir kennen die Ursachen der Erscheinungen freilich noch gar nicht. Gerade bei ihrem vielfältigen Wechsel erscheint es unnatürlich, anzunehmen, dass sie alle von einem einzigen Punkt aus wirkten. Einige Ursachen mögen hier, andere dort ihren Sitz gehabt haben. So mögen während der 44 Stunden auch manche Kräfte aus ganz anderen Gegenden mitgewirkt haben, die an den beiden Orten in einem ganz anderen Verhältnis standen. Dass die Kurve für Mailand im Allgemeinen viel unruhiger aussieht als die für Kopenhagen, erklärt sich übrigens von selbst daraus, dass in Mailand alle 5 Minuten, in Kopenhagen alle 10 Minuten beobachtet wurde. Bei den längeren Zwischenzeiten mussten folglich manche kleineren und schneller wechselnden Anomalien unbemerkt bleiben.

Auch wenn das Interesse an diesen Forschungen keiner Verstärkung bedarf, glaube ich doch, noch einen Umstand hervorheben zu müssen, der die Astronomen besonders angeht. Ob die bei diesen Bewegungen wirkenden Kräfte eine messbare Zeit brauchen, um sich über große Entfernungen fortzupflanzen, wissen wir noch nicht. Diese interessante Frage wird aber ohne Zweifel in
\SourceLeaf{546}Zukunft beantwortet werden. Ist die Zeit unmessbar klein, können solche Beobachtungen rasch ansteigender und abfallender Bewegungen zur Bestimmung geografischer Längen dienen. Unter günstigen Umständen können sich diese Längenbestimmungen sogar mit den genaueren messen. Aus beobachteten Bewegungen in Göttingen und Leipzig habe ich unter jener Voraussetzung schon mehrmals den Längenunterschied bis auf eine halbe Zeitminute richtig ableiten können. Zuweilen treten jedoch so schnelle Bewegungen auf, dass sich daraus noch viel genauere Zeitbestimmungen ableiten lassen. Die stärksten Bewegungen, die mir bisher begegnet sind, fanden am 7. Februar dieses Jahres statt, als die Nadel den ganzen Tag überaus unruhig war. Ich beobachtete Bewegungen von 17 Skalenteilen oder 6 Bogenminuten in einer einzigen Zeitminute. Sie hielten einige Minuten regelmäßig an, wurden dann nach und nach langsamer und gingen anschließend in die entgegengesetzte Richtung über. Solche Erscheinungen könnten, wenn man sie an zwei Orten mit guten Apparaten sorgfältig verfolgt (die selbst bei einzelnen Beobachtungen eine Genauigkeit von wenigen Bogensekunden liefern), den Längenunterschied bis auf eine Zeitsekunde genau ergeben, sofern die Kräfte in unmessbar kleiner Zeit wirken. Jedenfalls ist klar, wie wichtig es zur Klärung der Frage sein wird, dass alle Beobachter, denen die Mittel dazu zur Verfügung stehen, stets auf eine gute Zeitbestimmung achten.

Schließlich bemerke ich noch, dass die Beobachter in Mailand die dortige Inklination am 2. November mit einem \textsc{Lenoir}schen Inklinometer $=63^0\,55'\,26''$ gefunden haben.

%
\Needspace{31\baselineskip}\vspace{6mm}
\pdfbookmark[1]{Brief von Gauss an Schumacher. 1836}{de-letter546}
\begin{center}
{\large\itshape Brief von Gauss an Schumacher.\par}
\vspace{5mm}\hrule\vspace{2mm}
{\small \textsc{Schumacher}. Astronomische Nachrichten Nr.\ 310. 11. Juni 1836.\par}
\vspace{2mm}\hrule\vspace{5mm}
\end{center}
\begin{flushright}Göttingen. 23. April 1836.\end{flushright}
Heute Morgen zeigte die Magnetnadel außerordentliche Bewegungen, noch größere als am 7. Februar 1835. Das veranlasste mich, einige Beobachtungsreihen in der Sternwarte aufzunehmen, während Dr.\ \textsc{Goldschmidt} im magnetischen Observa\SourceLeaf{547}torium aufzeichnete. Der gleichförmige Verlauf bestätigte sich hier so schön, dass ich es wagte, den Unterschied der beiden Uhrstände daraus abzuleiten.

\Needspace{9\baselineskip}
\begin{center}\small
\begin{tabular}{@{}p{0.82\linewidth}r@{}}
Aus einem schnellen Anstieg ergab sich für den Vorsprung von Campa vor Shelton & $4'\,41''1$\\
Aus einem Abstieg wenige Minuten später & $4\quad42.4$\\\cline{2-2}
\multicolumn{1}{r}{Mittel} & $4'\,41''7$
\end{tabular}
\end{center}
Ein direkter Vergleich der Uhren ergab
\begin{center}\small
\begin{tabular}{@{}lll@{}}
1) durch ein Zeichen am Fenster & . . . . . . . . . . & $4'\,41''5$\\
2) durch einen Induktionsimpuls & . . . . . . . . . . & $4\quad41.5$
\end{tabular}
\end{center}
Also eine herrliche Bestätigung dessen, was ich in den Astronomischen Nachrichten Nr.\ 276 [S.\ 539 dieses Bandes] gesagt habe.

\clearpage
%
\expandafter\def\csname HistoricalNoteText550\endcsname{Gelegentlich (wenn auch äußerst selten) sind uns allerdings Ausnahmefälle begegnet, in denen sich selbst in so kurzen Zwischenzeiten unverkennbar Spuren einer Beschleunigung oder Verlangsamung der Änderung nachweisen ließen. Dieser Gegenstand soll künftig ausführlich behandelt werden,}
\expandafter\def\csname HistoricalNoteText559\endcsname{Zu dieser Einrichtung sei hier noch einiges bemerkt. Eine Marke für die erwähnte Prüfung ist als unerlässliche Voraussetzung für die Zuverlässigkeit der Beobachtungen anzusehen. Beim Bau eines neuen Gebäudes muss man sie daher gebührend berücksichtigen. Vor dem Bau unseres magnetischen Observatoriums war auch erwogen worden, ob man diese Marke besser auf einem eigenen Sockel mit gesondertem Fundament im Inneren des Saals anbringen sollte als an der Wand, die außen der Witterung ausgesetzt ist. Man entschied sich für die Wand, da man sonst entweder den Abstand des Beobachters von der Nadel hätte verringern, den Vorteil, Marke und Skala bei derselben Okularstellung deutlich zu sehen, hätte aufgeben oder den Saal noch länger hätte machen müssen. was an dem vorgesehenen Ort nicht einmal möglich gewesen wäre. Ein künstlicher Ersatz für eine Marke wurde aus mehreren Gründen verworfen. Auch die Sorge, dass sich der absolute Ort der Marke durch die Einwirkung der Witterung auf die Wand merklich ändern könnte, hielt man bei solider Bauausführung und der sehr geringen Höhe der Marke über der Grundmauer für wenig erheblich, zumal man die Winkelmessung zwischen der Marke und dem durch das Nordfenster sichtbaren Kirchturm jederzeit wiederholen kann. Eine dreijährige Erfahrung spricht jetzt für die Richtigkeit dieser Ansicht.}
%
\pdfbookmark[1]{Das bei den Beobachtungsterminen anzuwendende Verfahren.}{de-verfahren547}
\begin{center}
{\large\itshape Das bei den Beobachtungsterminen anzuwendende Verfahren.\par}
\vspace{5mm}\hrule\vspace{2mm}
{\small Resultate aus den Beobachtungen des magnetischen Vereins. 1836. II.\par}
\vspace{2mm}\hrule\vspace{5mm}
\end{center}
Die sechs jährlich festgelegten Termine fallen gegen Ende der Monate Januar, März, Mai, Juli, September und November. Sie beginnen am letzten Samstag jedes dieser Monate mittags nach Göttinger mittlerer Zeit und enden am Mittag des folgenden Tages. Die bisher an jeden Haupttermin angeschlossenen Nebentermine (am Dienstag und Mittwoch der folgenden Woche jeweils abends von 8 bis 10 Uhr) entfallen künftig.

Bei jedem Termin wird die Stellung der Magnetnadel in der Regel alle fünf Minuten bestimmt, sodass ein Termin 289 Ergebnisse liefert. In Göttingen wird die Uhr vor Beginn jedes Termins genau auf mittlere Zeit gestellt. Da es sehr wünschenswert ist, die einzelnen Bestimmungen an den verschiedenen Beobachtungsorten möglichst gleichzeitig vorzunehmen, stellen die Beobachter an den meisten anderen Orten ihre Uhren ebenfalls gewöhnlich auf Göttinger mittlere Zeit. Wo das nicht ohne Weiteres möglich ist, empfiehlt es sich, zu denjenigen vollen Minuten der Uhr zu beobachten, die den Göttinger Beobachtungszeiten am nächsten kommen. Hätte man etwa vor
\SourceLeaf{548}Beginn des Termins festgestellt, dass die für die Beobachtung verwendete Uhr der Göttinger mittleren Zeit um $13'\,48''$ vorausgeht, so wäre die Stellung der Nadel zu den Uhrzeiten $0^{\mathrm h}\,14'\,.....\,0^{\mathrm h}\,19'\,.....\,0^{\mathrm h}\,24'\,.....\,0^{\mathrm h}\,29'$ und so weiter zu bestimmen. Es empfiehlt sich in jedem Fall, \textit{volle} Minuten zu wählen, weil sich die einzelnen Handgriffe so leichter mechanisch ausführen lassen.

Mit der Stellung der Magnetnadel, die für die einzelnen Zeitpunkte bestimmt werden soll, ist hier diejenige gemeint, die der aufgehängte Magnetstab einnehmen würde, wenn er (oder genauer gesagt seine magnetische Achse) in diesem Augenblick genau im magnetischen Meridian läge. Davon ist die Stellung zu unterscheiden, die er im betreffenden Augenblick tatsächlich einnimmt. Diese Unterscheidung war unnötig, solange man nur Nadeln verwendete, mit denen keine sehr hohe Genauigkeit zu erreichen war. Man musste nur dafür sorgen, dass die Nadel um die Zeit der Beobachtung keine erkennbare Schwingung ausführte, und erhielt damit unmittelbar das Gesuchte. Bei den viel höheren Anforderungen, die man mit den jetzt eingeführten Geräten an die Genauigkeit der Bestimmungen stellen kann und muss, kommt eine solche unmittelbare Bestimmung nicht mehr in Betracht. Es liegt nicht in unserer Macht, die Nadel des Magnetometers so vollkommen zur Ruhe zu bringen, dass keine erkennbaren Schwingungsbewegungen zurückbleiben. Zumindest lässt sich das nicht mit Sicherheit ohne Zeitaufwand erreichen und nicht auf Dauer aufrechterhalten. An die Stelle der unmittelbaren Beobachtung müssen daher mittelbare Bestimmungen treten, bei denen die Nadel nicht vollkommen zur Ruhe gebracht werden muss.

Als Erstes bietet sich die Methode an, die Nadel absichtlich im schwingenden Zustand zu beobachten, zwei aufeinanderfolgende äußerste Stellungen (ein Minimum und ein Maximum) auf der Skala aufzuzeichnen und aus beiden den Mittelwert zu bilden. Dieses an sich einwandfreie Verfahren erfordert jedoch eine Abwandlung, wenn die Schwingungen beträchtlich sind, und ist bei kleinen Schwingungen nur unter einer einschränkenden Bedingung zulässig. Im ersten Fall ist die fortschreitende Abnahme des Schwingungsbogens nämlich selbst von einer Schwingung zur nächsten merklich. Die Abweichung vom wirklichen Meridian auf der Seite des Maximums ist daher bereits kleiner, als sie beim vorhergehenden Minimum auf der gegenüberliegenden \SourceLeaf{549}Seite war. Folglich fällt der Mittelwert aus diesem Minimum und dem folgenden Maximum zu klein aus. Aus demselben Grund ergibt der Mittelwert aus diesem Maximum und dem folgenden Minimum ein zu großes Ergebnis. Da aber die Abnahme des Schwingungsbogens über einige Schwingungen hinweg nahezu gleichförmig bleibt, kann man den Mittelwert aus zwei solchen Mittelwerten als hinreichend genau und als gültig für den Augenblick der zweiten Elongation ansehen. In einer Formel lässt sich das so ausdrücken. Sind $a,b,c$ die Ablesungen bei drei aufeinanderfolgenden Elongationen (gleichviel, ob die erste und die dritte Minima sind und die zweite ein Maximum oder umgekehrt), so gibt $\tfrac14(a+2b+c)$ die Stellung des magnetischen Meridians im Augenblick der Elongation $b$ an.

Bei kleinen Schwingungen ist dieses Verfahren nur zulässig, wenn sich die Deklination in kurzer Zeit nicht merklich ändert. Dann kann man schon den Mittelwert aus zwei aufeinanderfolgenden Elongationen als gültig für den in der Mitte liegenden Augenblick ansetzen. Im entgegengesetzten Fall, also wenn sich die Deklination rasch und beträchtlich ändert, kann das Verfahren ganz unbrauchbar werden.

Die Methode, die Stellung des magnetischen Meridians aus beobachteten Elongationen zu bestimmen, hat jedoch immer den Nachteil, dass die Zeitpunkte, für die das Ergebnis gilt, von den Zeitpunkten abweichen, für die man die Stellung wissen will, oder nur zufällig mit ihnen zusammenfallen. Mag das auch in den meisten Fällen wenig ins Gewicht fallen, so verdient doch offensichtlich ein anderes Verfahren den Vorzug, das diesen Nachteil vermeidet, bequeme Handhabung, Gleichförmigkeit und alle wünschenswerte Genauigkeit vereint und deshalb von allen Teilnehmern an den Terminbeobachtungen befolgt wird.

Dieses Verfahren beruht auf dem Satz, dass der Mittelwert aus zwei Stellungen der Nadel zu Zeitpunkten, die genau eine Schwingungsdauer auseinanderliegen, mit der Lage des magnetischen Meridians zur Mitte zwischen diesen Zeitpunkten übereinstimmt, in welche Teile der Schwingungsperiode die Zeitpunkte auch fallen mögen. Dieser Satz wäre mathematisch exakt, wenn zum einen keine äußeren Ursachen (wie der Luftwiderstand und dergleichen) den Schwingungsbogen\SourceLeaf{550}. nach und nach verkleinerten und zum anderen die etwaige Änderung der Lage des magnetischen Meridians während dieser kurzen Zwischenzeit als \textit{gleichförmig} betrachtet werden dürfte. Der erste Umstand hat jedoch keinen merklichen Einfluss, wenn man das Verfahren stets nur auf sehr kleine Schwingungsbewegungen anwendet. Was den zweiten betrifft, so sind die Änderungen der Deklination während einer so kurzen Zwischenzeit in der Regel schon an sich kaum merklich. Umso eher ist man berechtigt, wenigstens die Gleichförmigkeit der Änderungen während dieser kurzen Zeit gelten zu lassen\HistoricalNote{550}.

Damit ist die Aufgabe von selbst gelöst. Um die der Deklination zur Zeit $T$ entsprechende Stellung der Nadel zu erfahren, braucht man nur die tatsächlichen Stellungen zu den Zeiten $T-\tfrac12t$ und $T+\tfrac12t$ zu beobachten und daraus den Mittelwert zu bilden, nachdem man ihre Bewegungen nötigenfalls vorher durch geeignete Dämpfungsmittel sehr klein gemacht hat. Dabei bezeichnet $t$ die Schwingungsdauer. Um größere Genauigkeit und Sicherheit zu erzielen, begnügt man sich jedoch nicht damit, sondern nimmt noch einige ähnliche Bestimmungen für ein paar Zeitpunkte kurz vor $T$ und ebenso viele danach vor, stets in gleichen Abständen. Unter dieser Voraussetzung wird der Mittelwert aus allen diesen Ergebnissen, sofern die Änderung der Deklination während dieser Zeit als gleichförmig betrachtet werden darf, das für die Zeit $T$ gültige \textit{Endergebnis} sein und zuverlässiger ausfallen als die einzelne Bestimmung für $T$ selbst.

Wenn das Endergebnis zum Beispiel auf fünf Teilergebnissen beruhen soll, zeichnet man am einfachsten die tatsächliche Stellung der Nadel zu den sechs Zeiten
\[
T-\tfrac52t,\quad T-\tfrac32t,\quad T-\tfrac12t,\quad T+\tfrac12t,\quad T+\tfrac32t,\quad T+\tfrac52t
\]
auf. Sind die aufgezeichneten Zahlen $a,b,c,d,e,f$, so ist $\tfrac12(a+b)$ das für die Zeit $T-2t$ gültige Ergebnis. Ebenso sind
\[
\tfrac12(b+c),\quad\tfrac12(c+d),\quad\tfrac12(d+e),\quad\tfrac12(e+f)
\]
die Ergebnisse für die Zeiten $T-t$, $T$, $T+t$, $T+2t$. Der Mittelwert aus diesen Teilergebnissen\SourceLeaf{551}, also der fünfte Teil ihrer Summe, ist als berichtigtes Endergebnis für die Zeit $T$ anzunehmen.

\Needspace{15\baselineskip}
Als Beispiel seien hier die Einzelheiten der Beobachtung in Göttingen vom 17. August 1836 für $15^{\mathrm h}\,30'$ angeführt. Beobachter war Herr Dr.~\textsc{Wappäus}. Für $t$ wurde $20''$ angenommen.
\[
\begin{array}{rrr|r|}
15^{\mathrm h}&29'&10''&865.2\\
&&30&867.5\\
&&50&866.2\\
&30&10&868.0\\
&&30&867.3\\
&&50&868.5
\end{array}
\quad
\left.\begin{array}{r}866.35\\866.85\\867.10\\867.65\\867.90\end{array}\right\}867.16
\]
Die erste Spalte enthält hier die Beobachtungszeiten, die zweite die aufgezeichneten Skalenteile und die dritte den Mittelwert aus je zwei aufeinanderfolgenden Aufzeichnungen, also die für
\[
15^{\mathrm h}\,29'\,20'',\quad15^{\mathrm h}\,29'\,40'',\quad15^{\mathrm h}\,30'\,0'',\quad15^{\mathrm h}\,30'\,20'',\quad15^{\mathrm h}\,30'\,40''
\]
gültigen Teilergebnisse. Daneben steht das für $15^{\mathrm h}\,30'\,0''$ gültige Endergebnis. In diesem Beispiel ist die fortwährende Änderung der Deklination im Laufe der Beobachtungen offensichtlich und wird auch durch die vorhergehenden und folgenden Ergebnisse bestätigt. Die Ergebnisse lauteten
\[
\begin{array}{lrrll}
\text{für}&15^{\mathrm h}&25'\,0''&.\ .\ .\ .\ .\ .&862.82\\
&&35\quad0&.\ .\ .\ .\ .\ .&872.32
\end{array}
\]
Häufiger als so beträchtliche Änderungen ist jedoch eine während eines Beobachtungssatzes nahezu unveränderte Deklination. In solchen Fällen dienen die kleineren oder größeren Schwankungen der Teilergebnisse als Maß für die mehr oder weniger hohe Zuverlässigkeit der Beobachtungen selbst, mag sie nun vom Geschick und von der Aufmerksamkeit des Beobachters, von der Güte des Geräts selbst oder von den mehr oder weniger günstigen äußeren Umständen abhängen.

Das beschriebene Verfahren wird von den meisten Teilnehmern an den Terminbeobachtungen angewandt. Es setzt voraus, dass die Schwingungsdauer der Nadel bekannt ist. Diese hängt bekanntlich sowohl von der Stärke der
\SourceLeaf{552}Magnetisierung der Nadel als auch von der Intensität der horizontalen Komponente der erdmagnetischen Kraft ab und ist daher streng genommen zu verschiedenen Zeiten nicht ganz dieselbe. Eine Anleitung zur genauen Bestimmung der Schwingungsdauer wird später gegeben [S.\ 374 dieses Bandes]. Für den vorliegenden Zweck muss man sie aber nicht sehr genau kennen. Man kann daher die kleinen Änderungen, denen sie unterliegt, außer Acht lassen und darf den genauen Wert sogar durch die nächstgelegene volle Sekunde ersetzen. So fallen die Augenblicke, in denen der Beobachter die Stelle im Skalenbild, die unter dem senkrechten Faden des Fernrohrs erscheint, genau erfassen muss, immer auf volle Sekunden. Das ergibt sich von selbst, wenn die der wahren Schwingungsdauer am nächsten liegende ganze Zahl gerade ist. Ist sie aber ungerade, so hat man, um diesen Vorteil nicht zu verlieren. die Wahl zwischen folgenden drei Mitteln.

I. Man hält sich dennoch an die nächstgelegene gerade Zahl. Das ist umso eher zulässig, je weniger ihr Abstand vom wahren Wert eine halbe Einheit überschreitet, je größer die Schwingungsdauer überhaupt ist und je besser man die Nadel stets in nahezu ruhigem Zustand halten kann. Die Nadel im magnetischen Observatorium zu Göttingen hat zum Beispiel gegenwärtig eine Schwingungsdauer von $20''64$. Obwohl hier 21 die nächstgelegene Zahl ist, kann man sich unter den hier herrschenden Bedingungen, unter denen der Schwingungsbogen selten ein paar Skalenteile überschreitet, meist ohne Bedenken an die bequemere Zahl 20 halten. Denn wie sich leicht zeigen lässt, kann der \textit{daraus} entstehende Fehler eines Teilergebnisses den zwanzigsten Teil des Schwingungsbogens und der Fehler des Endergebnisses den hundertsten Teil nicht überschreiten. Einem Beobachter, dessen Nadel eine Schwingungsdauer von $10''64$ hätte, wäre dagegen zu empfehlen, die Zahl 11 und eine der folgenden Abwandlungen zu wählen, besonders wenn er die Nadel nicht ebenso gut zur Ruhe bringen könnte.

II. Man wählt zwar die ungerade Zahl, legt aber die Beobachtungszeitpunkte, die nach der obigen Formel auf halbe Sekunden fallen würden, entweder alle eine halbe Sekunde später oder alle eine halbe Sekunde früher. Das macht offenbar nur den Unterschied, dass sämtliche Endergebnisse nun für eine halbe Sekunde nach beziehungsweise vor der vollen Minute der Uhrzeit gelten.

\SourceLeaf{553}III. Man stützt das Endergebnis auf eine gerade Anzahl von Teilergebnissen, während das oben entwickelte Verfahren von einer ungeraden Anzahl ausgeht. Dann fallen die Beobachtungszeiten von selbst auf volle Sekunden, ob die nächstgelegene ganze Zahl, die man anstelle der wahren Schwingungsdauer annimmt, nun gerade oder ungerade ist. Soll das Endergebnis zum Beispiel von sechs Teilergebnissen abhängen, so sind die Beobachtungszeiten
\[
T-3t,\quad T-2t,\quad T-t,\quad T,\quad T+t,\quad T+2t,\quad T+3t
\]

Bei diesem Verfahren wird der Einfluss des von der Schwingungsdauer weggelassenen Bruchteils auf das Endergebnis noch vollständiger ausgeschaltet als bei dem zuvor beschriebenen Verfahren. Es ist vor allem Beobachtern zu empfehlen, die kleinere Geräte oder Nadeln mit vergleichsweise kurzer Schwingungsdauer verwenden.

Es sei noch bemerkt, dass das Auflegen eines kleinen Gewichts die Schwingungsdauer der Nadel vergrößert. Wählt man Gewicht und Auflagestelle passend, so lässt sich die Schwingungsdauer einer ganzen Zahl von Sekunden äußerst nahe bringen. Diesen Ausweg haben wohl einige Beobachter gewählt, die es nicht hinreichend in der Hand hatten. etwas größere Schwingungsbewegungen von ihrer Nadel fernzuhalten. Das bleibt jedoch ein sehr unzureichender Notbehelf. Denn auch wenn der obige Satz unter solchen Umständen als ganz exakt gilt, sind die Ergebnisse immer erheblich weniger genau. Wenn sich die Nadel augenfällig bewegt, kann man den einem bestimmten Sekundenschlag entsprechenden Skalenteil und dessen Bruchteil unmöglich ebenso genau erfassen wie bei einer so langsamen Bewegung, dass man eine Änderung in einer Sekunde kaum bemerkt. Die Vorschrift, die Nadel stets in hinreichend ruhigem Zustand zu halten, kann daher gar nicht nachdrücklich genug betont werden.

Eben deshalb ist es wichtig, zwischen zwei aufeinanderfolgenden Beobachtungssätzen stets genügend Zeit zu lassen, um die Nadel nötigenfalls zur Ruhe zu bringen. Bei der Nadel des Göttinger magnetischen Observatoriums beträgt diese Zwischenzeit mit der ersten Methode $3'\,20''$, mit der zweiten würde sie $2'\,54''$ betragen. In beiden Fällen reicht sie für Geübte zum genannten Zweck aus. Gewöhnlich nutzen die Beobachter die Zwischenzeit (da
\SourceLeaf{554}die Nadel nur äußerst selten beruhigt werden muss), um eine Reinschrift der Beobachtung anzufertigen und das Endergebnis zu berechnen. Wo die Nadel dagegen eine viel längere Schwingungsdauer hat und damit die Zwischenzeit zwischen zwei Beobachtungssätzen viel kürzer ausfällt, ist eine Abwandlung der obigen Methoden vorzuziehen, die diesen Nachteil beseitigt.

Die Abwandlung besteht darin, dass man zwischen den einzelnen Beobachtungszeitpunkten jeweils einen von mehreren gleich großen Teilen der Schwingungsdauer (die Hälfte oder ein Drittel) verstreichen lässt, statt die ganze Schwingungsdauer abzuwarten. So kann man die Aufzeichnungen für jeden Satz in kürzerer Zeit erledigen und gewinnt mehr Zeit zwischen zwei Sätzen. Zugleich vermeidet man den Nachteil des früheren Verfahrens, den größten Teil der Zeit zwischen zwei Aufzeichnungen untätig zu sein. Geübtere Beobachter wenden das abgeänderte Verfahren daher auch dort gern an, wo die Schwingungsdauer nicht besonders lang ist. An unserem Observatorium zeichnen mehrere Beobachter in Abständen von $10''$ (als Hälfte von $20''$) oder sogar von $7''$ (als Drittel von $21''$) auf. Einige Beispiele erläutern am besten, was dabei noch zu beachten ist.

\Needspace{15\baselineskip}
\begin{center}\textit{Beobachtung am} 17. \textit{August} 1836, \textit{für} $10^{\mathrm h}\,20'$ \textit{durch Herrn Prof. Ulrich.}\end{center}
\[
\begin{array}{rrr|r|}
10^{\mathrm h}&19'&30''&869.9\\
&&40&871.3\\
&&50&871.7\\
&20&0&870.8\\
&&10&871.0\\
&&20&872.4\\
&&30&872.9
\end{array}\quad
\left.\begin{array}{r}870.80\\871.05\\871.35\\871.60\\871.95\end{array}\right\}871.35
\]
Die zweite Spalte enthält die einzelnen Aufzeichnungen und die dritte die Teilergebnisse. Dabei ist $870.80$ der Mittelwert der ersten und dritten Aufzeichnung und gilt somit für $10^{\mathrm h}\,19'\,40''$ und so weiter. In diesem Beispiel aus einer Zeit rascher Deklinationsänderungen sieht man mit Vergnügen, wie sicher ein geübter Beobachter die Änderungen in 10 Sekunden erkennen kann.

\SourceLeaf{555}\Needspace{16\baselineskip}
\begin{center}\textit{Beobachtung am} 25. \textit{März} 1837, \textit{für} $0^{\mathrm h}\,5'$ \textit{durch Herrn Dr. Goldschmidt.}\end{center}
\[
\begin{array}{rrr|r|}
0^{\mathrm h}&4'&32''&847.3\\
&&39&847.2\\
&&46&847.8\\
&&53&848.7\\
&5&0&848.9\\
&&7&848.1\\
&&14&847.0\\
&&21&846.9\\
&&28&847.3
\end{array}\quad
\left.\begin{array}{r}848.00\\848.05\\847.95\\847.85\\847.90\\847.70\end{array}\right\}847.91
\]
Das erste Teilergebnis entsteht hier durch Zusammenfassen der ersten und vierten Aufzeichnung, das zweite durch Zusammenfassen der zweiten und fünften und so weiter.

In diesen Beispielen war der gewählte Bruchteil der zugrunde gelegten angenäherten Schwingungsdauer eine ganze Zahl. Wo das nicht der Fall ist, muss man die Schwingungsdauer in ungleiche Teile zerlegen. Das hat jedoch keinen Nachteil, wenn man die Aufzeichnungen nur so anordnet, dass zwischen den jeweils zu verbindenden Aufzeichnungen immer \textit{derselbe} angenäherte Wert der Schwingungsdauer liegt, und wenn man, sofern man es der Mühe wert hält, die zum Endergebnis gehörende Zeit mit ihrem Bruchteil im Protokollauszug vermerkt. Will man beispielsweise bei den Beobachtungen mit dem 25-pfündigen Stab in der Sternwarte, dessen Schwingungsdauer jetzt $43''14$ beträgt, den dafür einzusetzenden Näherungswert $43''$ in vier Teile zerlegen und das Endergebnis auf fünf Teilergebnisse stützen, so stellt man die Beobachtungen nach dem folgenden Schema an
\[
\begin{array}{rrr|}
0^{\mathrm h}&4'&17''\\
&&28\\
&&39\\
&&49\\
&5&0\\
&&11\\
&&22\\
&&32\\
&&43
\end{array}\quad
\left.\begin{array}{rrr}0^{\mathrm h}&4'&38''5\\&&49.5\\&5&0.5\\&&10.5\\&&21.5\end{array}\right\}0^{\mathrm h}\,5'\,0''1
\]
Hier enthält die erste Spalte die Aufzeichnungszeiten und die zweite die Zeiten, für die die Teilergebnisse eigentlich gelten. Dabei ist es natürlich
\SourceLeaf{556}ganz gleichgültig, dass das Endergebnis genau genommen auf $0^{\mathrm h}\,5'\,0''1$ fällt. Soll das Endergebnis auf sechs Teilergebnissen beruhen, so gilt folgendes Schema
\[
\begin{array}{rrr|}
0^{\mathrm h}&4'&12'\\
&&22\\
&&33\\
&&44\\
&&55\\
&5&5\\
&&16\\
&&27\\
&&38\\
&&48
\end{array}\quad
\left.\begin{array}{rrr}0^{\mathrm h}&4'&33''5\\&&43.5\\&&54.5\\&5&5.5\\&&16.5\\&&26.5\end{array}\right\}0^{\mathrm h}\,5'\,0''
\]

Am deutlichsten zeigt sich der Vorteil der abgeänderten Beobachtungsweise, wenn man den Verlauf der magnetischen Deklination in kürzeren Abständen als fünf Minuten verfolgen will. Beim gewöhnlichen Verlauf der Deklinationsänderungen reichen diese Abstände aus. Sie sind aber immer noch zu groß, um den stärkeren und schneller wechselnden Änderungen ganz gerecht zu werden. Da sich kürzere Abstände kaum zur allgemeinen und durchgehenden Regel für die vierundzwanzigstündigen Termine machen ließen, gab gerade diese Überlegung den Anlass zur Festsetzung der Nebentermine, bei denen jeweils zwei Stunden lang alle drei Minuten beobachtet werden sollte. An manchen Orten war es jedoch schwierig, diese Nebentermine abzuhalten, und es hat sich auch so ergeben, dass bisher nur bei wenigen davon beträchtliche Bewegungen vorkamen. Daher wurde beschlossen, die Nebentermine von jetzt an entfallen zu lassen, zumal sich derselbe wichtige Zweck auch auf andere Weise und sogar noch besser erreichen lässt. Die Abstände von fünf Minuten bleiben wie bisher die Regel. Sobald man aber eine schnelle Änderung der Deklination bemerkt, folgen die Beobachtungssätze so lange wie nötig im Abstand von $2\frac12$ Minuten aufeinander, jeweils $2\frac12$ Minuten nach dem vorigen. Nach dem oben Erläuterten genügt es, als weitere Veranschaulichung dem obigen Beispiel vom 17. August [S.\ 548] noch die unmittelbar darauf folgende Beobachtung beizufügen.
\SourceLeaf{557}
\[
\begin{array}{rrr|r|}
10^{\mathrm h}&22'&0''&875.0\\
&&10&874.8\\
&&20&876.0\\
&&30&877.1\\
&&40&876.8\\
&&50&876.1\\
&23&0&877.1
\end{array}\quad
\left.\begin{array}{r}875.50\\875.95\\876.40\\876.60\\876.90\end{array}\right\}876.27\quad\text{für }10^{\mathrm h}\,22'\,30''
\]

Alle auswärtigen Teilnehmer werden gebeten, in solchen Fällen ebenso zu verfahren. Es besteht kein Zweifel, dass dann bei allen größeren Bewegungen stets zahlreiche Beobachtungen, die einander bis in die Einzelheiten entsprechen zusammenkommen und interessante Aufschlüsse über die Verhältnisse dieser bemerkenswerten Erscheinungen geben werden.

Wer bei der Beobachtung eine Uhr verwendet, die andere Zeitabschnitte schlägt als eine Sekundenpendeluhr, wird keine besondere Anleitung brauchen. Man zählt dann anstelle der Sekunden die Schläge der Uhr und richtet die Arbeit ganz entsprechend so ein, dass alle Beobachtungen bei bestimmten Schlägen vorgenommen werden. Die Schläge eines Chronometers stets richtig zu zählen, erfordert jedoch etwas mehr Aufmerksamkeit als bei einer Pendeluhr, besonders wenn der Zeiger des Chronometers etwas exzentrisch sitzt und deshalb nicht überall auf dem Zifferblatt, wo er es sollte, genau auf die Sekundenstriche springt.

Einige allgemeine Vorsichtsmaßnahmen verdienen hier noch Erwähnung, auch wenn sie zum Teil scheinbare Kleinigkeiten betreffen. Mancher angehende Beobachter könnte sie anfangs leicht übersehen, wenn man ihn nicht vorher darauf aufmerksam macht.

Die allererste Voraussetzung ist, dass die Nadel völlig frei schwingen kann. Hindernisse für die freie Bewegung, die sofort ins Auge fallen, wird natürlich jeder Beobachter von selbst zu beseitigen wissen. Es gibt aber auch andere, die dem Auge fast entgehen und die Beobachtungen trotzdem ganz verderben können.

In der wärmeren Jahreszeit gelangt zuweilen eine Spinne in den Kasten (am leichtesten, wenn die Seitenöffnung vor dem Spiegel stets offen bleibt). Sie spinnt ein Netz oder einen einzelnen Faden zwischen dem Magnetstab oder seinem Zubehör und dem Kasten und hemmt dadurch die freie Bewegung des
\SourceLeaf{558}Magnetstabs. Man tut daher gut daran, sich kurz vor jedem Termin zu vergewissern, dass der Kasten innen sauber ist. Hat der Kasten einen verglasten Deckel, so erkennt man größere Insekten oder Netze schon von außen. Man sollte es dennoch nicht versäumen, den Deckel abzuheben und genauer nachzusehen. Selbst wenn man gar keinen Faden sieht, sollte man sich nicht darauf verlassen. Denn wie wiederholte Erfahrungen gezeigt haben, reicht schon der feinste Faden, der mit bloßem Auge unsichtbar oder nur bei ganz besonderer Beleuchtung erkennbar ist, aus, um die freie Bewegung zu hemmen und die Beobachtungen zu verderben. Um sich vor diesem gerade wegen seiner Unsichtbarkeit besonders gefährlichen Feind zu schützen, fährt man mit dem Finger, einem Stäbchen oder dergleichen auf allen Seiten am Magnetstab entlang, rechts, links, vorn, hinten, oben und unten. Dadurch wird ein etwa vorhandener Faden zerrissen. Fast ebenso sicher erreicht man dieselbe Wirkung, indem man den Stab in sehr große Schwingungen versetzt. Es verdient noch erwähnt zu werden, dass solche und ähnliche Hindernisse für die freie Bewegung stets mit einer Verkürzung der Schwingungsdauer der Nadel verbunden sind. Schon äußerst zarte Spinnenfäden bewirken eine sehr beträchtliche Verkürzung der Schwingungsdauer, wofür weiter unten ein bemerkenswertes Beispiel folgen wird.

Für die nächtlichen Beobachtungen muss man die Skala beleuchten. Bei den Terminbeobachtungen in Göttingen geschieht das mit zwei \textsc{Argand}-Lampen. Über der Flamme steigt stets erwärmte Luft auf. Steht eine der Lampen fast genau unter dem Fernrohr, beeinträchtigt diese Luftströmung vor dem Objektiv die Sicht. Die Teilstriche der Skala scheinen zu zittern oder zu wallen. Dieser Übelstand trat bei den ersten Beobachtungen in Göttingen öfter auf und ist ganz verschwunden, seit jede Lampe einen seitwärts gebogenen Schornstein aus Kupferblech hat.

Da sich die Arbeit bei den Terminbeobachtungen stets auf eine größere oder kleinere Zahl von Personen verteilen muss, wird ihre Sehweite gewöhnlich beträchtlich verschieden sein. Völlig deutliches Sehen ist aber für gute Beobachtungen eine unerlässliche Voraussetzung. Wird ein Weitsichtiger, für dessen Auge das Fernrohr auf vollkommen deutliches Sehen eingestellt war, von einem Kurzsichtigen abgelöst, so könnte dieser ohne eine Änderung am Fernrohr keine brauchbaren Beobachtungen
\SourceLeaf{559}anstellen. Eine zusätzliche Konkavlinse wäre unbequem und auch wegen des beträchtlichen Lichtverlusts nicht zu empfehlen. Es reicht nicht aus, nur das Okularrohr hineinzuschieben. Dadurch würde zwar das Skalenbild deutlich, doch das Fadenkreuz bliebe unscharf und hätte gegenüber dem Bild des Gegenstands eine Parallaxe. Bei der Bauweise der gewöhnlich für solche Beobachtungen verwendeten Fernrohre müsste man deshalb zugleich die innere Hülse, die das Fadenkreuz trägt, im Okularrohr verschieben und näher an das Okularglas heranbringen. Das erfordert aber eine geübte Hand, kostet Zeit und ist auch aus anderen Gründen im vorliegenden Fall nicht zu empfehlen. Man kann dem Bedürfnis aber sehr einfach abhelfen, indem man sich folgendes Verfahren zur Regel macht. Vor Beginn der Beobachtungen stellt man das Okularrohr im Fernrohr und das darin befindliche Fadenkreuz so ein, dass der Kurzsichtigste unter den Beobachtern Fadenkreuz und Skalenbild zugleich vollkommen deutlich sieht. Kommt ein weitsichtiger Beobachter an die Reihe, so braucht er das dem Auge nächste Glas nur so weit herauszuschrauben, dass er das Fadenkreuz vollkommen scharf sieht. Das Okularrohr und das Fadenkreuz darin lässt er unverrückt. Damit ist auch das Skalenbild von selbst völlig deutlich zu sehen. Ein Kurzsichtiger, der später an die Reihe kommt, braucht das Glas dann nur so weit wieder hineinzuschrauben, wie sein Auge es erfordert.

Zur Prüfung, ob das Fernrohr unverrückt geblieben ist, dient eine Marke in einer solchen Entfernung, dass sie bei der für ein deutliches Skalenbild erforderlichen Okularstellung ebenfalls deutlich erscheint. Im Göttinger magnetischen Observatorium besteht sie lediglich aus einem feinen senkrechten Strich an der Nordwand\HistoricalNote{559}.

\SourceLeaf{560}Vor Beginn der Beobachtungen richtet man das Fernrohr auf die Marke. Danach wiederholt man die Prüfung von Zeit zu Zeit und bringt die optische Achse des Fernrohrs, sobald sich eine Abweichung zeigt, wieder in die vorige senkrechte Ebene. Hat man zu beiden Seiten der Marke noch eine Einteilung angebracht, so erkennt man daran zugleich die Größe der erforderlichen Korrektur. Dabei ist jedoch zu bedenken, dass diese Teilungen, selbst wenn sie ebenso wie die Skalenteile Millimeter sind, genau genommen in Bogensekunden einen etwas anderen Wert haben als die Skalenteile. Fehlt diese Hilfseinteilung, so kann man sich aber damit begnügen, die gefundene Abweichung nach Augenmaß in Skalenteilen zu schätzen, so wie diese erscheinen.

Die Beobachtungen werden am senkrechten Faden des Fadenkreuzes vorgenommen. Der waagerechte Faden dient lediglich dazu, ungefähr die Mitte des senkrechten Fadens zu bezeichnen. Damit es keinen Unterschied macht, ob man die Skalenteile etwas höher oder tiefer im Gesichtsfeld erscheinen lässt, muss das Fadenkreuz so eingestellt sein, dass das Bild eines feststehenden Gegenstands am Schnittpunkt der Fäden genau auf dem senkrechten Faden bleibt, wenn man das Fernrohr etwas auf und nieder bewegt. Auch zu dieser Berichtigung dient die Marke. Lässt man die Stellung des Okularrohrs unverändert, braucht man die Berichtigung übrigens nur selten zu wiederholen.

Der von der Mitte des Objektivs herabhängende Lotfaden liegt so nahe an der Skala, dass die Bilder von beiden im Fernrohr gleich deutlich erscheinen. Daher kann man den Teilstrich, den der Faden verdeckt, sehr genau beobachten. Man bringt die Skala so an, dass dieser Punkt ihre Mitte ist oder ein dafür frei gewählter Teilstrich. Während der Beobachtungen muss man von Zeit zu Zeit prüfen, ob die Skala unverrückt geblieben ist. Findet man eine kleine Änderung, so braucht man die Skala aber nicht in ihre vorige Stellung zurückzubringen. Es genügt, den dem Lotfaden entsprechenden Teilungspunkt im Protokoll zu vermerken.

\SourceLeaf{561}Dabei ist es vielleicht sinnvoll, auf ein paar Kleinigkeiten besonders aufmerksam zu machen.

Es wird zwar vorausgesetzt, dass Magnetometer und Fernrohr so aufgestellt sind, dass der mittlere Stand der magnetischen Deklination ungefähr der Mitte der Skala entspricht. Bei beträchtlichen Schwankungen gerät diese Mitte jedoch nicht selten ganz aus dem Gesichtsfeld, sodass man die oben beschriebene Prüfung nicht vornehmen kann. Hat man in einem solchen Augenblick Anlass zu dieser Prüfung, so muss man den Beruhigungsmagneten zu einem Zweck einsetzen, der seinem üblichen Gebrauch gerade entgegengesetzt ist. Man versetzt die Magnetometernadel in Schwingungen, die bis zur gesuchten Stelle oder ein wenig darüber hinaus reichen. So kann man den Lotfaden in der Mitte des Gesichtsfeldes sehen, und zwar in einem Abschnitt der Schwingungsperiode, in dem die Bewegung langsam ist und das genaue Erfassen des entsprechenden Teilungspunkts daher nicht behindert. Tritt das während der Beobachtungen ein, muss man die Nadel sogleich wieder zur Ruhe bringen, um den folgenden Beobachtungssatz möglichst nicht zu versäumen. Daran zeigt sich, wie nützlich es ist, mit dem Gebrauch des Beruhigungsmagneten gründlich vertraut zu sein.

Im umgekehrten Fall, also immer wenn die Deklination in die Nähe der Skalenmitte fällt, ist für Ungeübte eine andere Warnung nötig. Sie dürfen den Lotfaden nicht mit dem senkrechten Faden des Fernrohrs verwechseln. An unserem Gerät sehen sich beide tatsächlich so ähnlich, dass man sie bei sehr ruhiger Nadel ohne ein paar am letztgenannten Faden befestigte Stäbchen wohl verwechseln könnte. An einem anderen Ort ist es früher tatsächlich einmal vorgekommen, dass ein Beobachter die Nadel eine halbe Stunde lang für völlig unbeweglich hielt, während er die ganze Zeit den falschen Faden beobachtet hatte. Weil es die Beobachtung stets ein wenig erschwert, wenn die Fäden sehr nahe beieinanderliegen, entfernt man in einem solchen Fall den Lotfaden am besten für eine Weile.

Was die Form der Mitteilung betrifft, so pflegen einige die Beobachtungen ganz \textit{in extenso} einzusenden, andere die Teil- und Endergebnisse und mehrere nur die Endergebnisse. Sofern man zuvor die Rechnungen durchgesehen und die mitgeteilten Zahlen mit den Originalen abgeglichen hat, kann dieser Auszug genügen. Die Beobachtungen selbst müssen jedoch aufbewahrt werden, um erforderlichenfalls
\SourceLeaf{562}darauf zurückgreifen zu. können. Für Zeiten, in denen ungewöhnlich starke Bewegungen vorkommen, bleibt die sofortige vollständige Mitteilung jedoch wünschenswert. Außer den Beobachtungszahlen sind die sonstigen damit verbundenen Umstände, der Wert der Skalenteile (oder die Messungen, auf denen die Bestimmung beruht), die Schwingungsdauer, Stand und Gang der Uhr, die Namen der Beobachter, Erläuterungen zu etwa als zweifelhaft bezeichneten Beobachtungen und dergleichen beizufügen. Dass schließlich stets eine \textit{baldige} Einsendung erwünscht sein muss, braucht nicht eigens erwähnt zu werden.

%
\pdfbookmark[1]{Auszug aus dreijährigen täglichen Beobachtungen der magnetischen Deklination in Göttingen.}{de-dreijaehrige-declination}
\begin{center}\large\textit{Auszug aus dreijährigen täglichen Beobachtungen der magnetischen Deklination in Göttingen.}\end{center}
\begin{center}\small Resultate aus den Beobachtungen des magnetischen Vereins.\quad 1836.\quad III.\end{center}

Bei dem unaufhörlichen Wechsel kleinerer und größerer Schwankungen der magnetischen Deklination, die wir unregelmäßig nennen, insofern ihr Auftreten keiner zeitlichen Regel folgt, gibt es nur einen Weg, das Regelmäßige herauszulösen. Man muss sehr viele Beobachtungen nach einem bestimmten Plan anstellen, sie lange mit beharrlicher Konsequenz fortsetzen und sie geeignet kombinieren, um Mittelwerte zu gewinnen, in denen der Einfluss der stets auf die einzelnen Beobachtungen wirkenden Abweichungen so weit wie möglich verschwindet. Während der Vormittagsstunden nimmt die Deklination in unseren Gegenden gewöhnlich zu, aber an einem Tag stark und an einem anderen wenig. Zuweilen (wenn auch selten) beobachtet man sogar zu der Stunde, in der die Deklination gewöhnlich am größten ist, eine kleinere als in den frühen Stunden desselben Tages. Die Ursache der vormittäglichen Zunahme mag an jedem Tag wirksam sein. Ihre Wirkung wird aber durch andere, regellos dazwischentretende Kräfte zuweilen verstärkt, zuweilen abgeschwächt und zuweilen ganz verdeckt. Wie viel die regelmäßige Ursache tatsächlich bewirkt und wie unterschiedlich sie in den verschiedenen Jahreszeiten wirkt, lässt sich nicht an einzelnen oder wenigen Tagen, sondern nur an Mittelwerten aus sehr vielen Tagen
\SourceLeaf{563}erkennen. Ähnlich verhält es sich mit den allmählichen Änderungen, die zumindest sehr lange in derselben Richtung fortschreiten. Wir nennen sie säkular, weil eine lange Reihe von Jahren nötig ist, damit sie sich zu vielen Grad summieren. Einzelne Beobachtungen, die nur wenige Jahre auseinanderliegen, können uns darüber noch keine sichere Auskunft geben, selbst wenn sie am gleichen Monatstag und zur gleichen Stunde angestellt werden. Konsequentes Beobachten liefert dagegen Mittelwerte, mit denen wir schon nach wenigen Jahren vorwegnehmen können, was sich sonst mit einiger Annäherung erst nach mehreren Jahrzehnten feststellen ließe.

Von diesem Gesichtspunkt aus habe ich von Anfang an die tägliche Bestimmung der absoluten Deklination, immer zu denselben Stunden, in die Beobachtungen am hiesigen magnetischen Observatorium aufgenommen. Solche Arbeiten erhalten ihren Wert erst dadurch, dass man sie lange und ohne Unterbrechung fortsetzt. Um eher darauf rechnen zu können, dass dies möglich ist, wollte ich lieber zunächst einen beschränkten Plan wählen, als auf einmal zu viel erfassen. Deshalb werden täglich nur zwei Bestimmungen vorgenommen, vormittags um 8 Uhr und nachmittags um 1 Uhr mittlerer Zeit. Diese Stunden ließen sich am leichtesten mit anderen Pflichten vereinbaren. Für sie sprach auch, dass bei regelmäßigem Verlauf der magnetischen Bewegungen die Nadel um 1 Uhr nachmittags immer nahe am Maximum der Deklination steht und um 8 Uhr vormittags während des größeren Teils des Jahres nahe am Minimum. Beobachtungen zu bestimmten Stunden \textit{wahrer} Sonnenzeit wären an sich noch etwas natürlicher gewesen. Hier, wo es hauptsächlich auf die konsequente Durchführung nach demselben Prinzip ankam, musste jedoch die viel größere Bequemlichkeit einer Einteilung nach mittlerer Zeit den Ausschlag geben.

Diese regelmäßigen Aufzeichnungen begannen am ersten Januar 1834. Die ersten zweieinhalb Monate sind jedoch vom folgenden Auszug ausgeschlossen, weil der Aufhängungsfaden in dieser Zeit öfter aufgewickelt werden musste und sich dadurch der Nullpunkt der Torsion änderte. Darauf achtete man anfangs nicht genug. Vom 17. März an wurde ein stärkerer Aufhängungsfaden (aus zweihundert Einzelfäden) verwendet, nachdem sein Torsionsnullpunkt zuvor genau berichtigt worden war. Wann immer man später an diesem Faden oder an einem anderen Umstand, der mit den
\SourceLeaf{564}Reduktionselementen zusammenhing, etwas änderte, nahm man die nötigen Berichtigungen oder Änderungen der Reduktionselemente vor. In den ersten Monaten teilten sich verschiedene hinreichend geübte Beobachter mit mir die Beobachtungen. Seit dem 1. Oktober 1834 stellt sie jedoch regelmäßig Herr Dr.~\textsc{Goldschmidt} an. Nur wenn er verhindert ist, vertreten ihn andere geübte Beobachter.

Die monatlichen Mittelwerte dieser Bestimmungen bis Januar 1835 habe ich bereits in den \textit{Göttingischen gelehrten Anzeigen} von 1834 und 1835 [S.\ 519 und S.\ 528 dieses Bandes] mitgeteilt. Hier folgen nun die Mittelwerte für drei vollständige Jahrgänge.

\Needspace{31\baselineskip}
\begin{center}\textit{Mittelwert der westlichen magnetischen Deklination in Göttingen.}\end{center}
\begin{center}\small
\begin{tabular}{rl|rrr|rrr}
&&\multicolumn{3}{c|}{8 Uhr vorm.}&\multicolumn{3}{c}{1 Uhr nachm.}\\\hline
1834&März, zweite Hälfte&$18^0$&$38'$&$16''0$&$18^0$&$46'$&$40''4$\\
&April&&36&6.9&&47&3.8\\
&Mai&&36&28.2&&47&15.4\\
&Juni&&37&40.7&&47&59.5\\
&Juli&&37&57.5&&48&19.0\\
&August&&38&48.1&&49&11.0\\
&September&&36&58.4&&46&32.3\\
&Oktober&&37&18.4&&44&47.2\\
&November&&37&38.4&&43&4.3\\
&Dezember&&37&54.8&&41&32.7\\[4pt]
1835&Januar&&37&51.5&&42&14.4\\
&Februar&&37&3.5&&42&29.4\\
&März&&34&47.5&&44&55.2\\
&April&&32&57.7&&46&31.6\\
&Mai&&32&13.4&&45&17.1\\
&Juni&&32&56.4&&44&41.3\\
&Juli&&34&8.0&&44&42.8\\
&August&&34&12.4&&46&56.8\\
&September&&33&21.2&&44&27.6\\
&Oktober&&33&23.0&&43&5.3\\
&November&&36&15.3&&43&49.5\\
&Dezember&&35&25.9&&40&19.1\\[4pt]
1836&Januar&&35&2.4&&40&34.6\\
&Februar&&33&26.7&&41&15.2\\
&März&&31&1.4&&43&16.4\\
&April&&26&32.9&&43&42.6\\
&Mai&&28&0.8&&44&37.2
\end{tabular}
\end{center}
\SourceLeaf{565}\Needspace{15\baselineskip}
\begin{center}\small
\begin{tabular}{rl|rrr|rrr}
&&\multicolumn{3}{c|}{8 Uhr vorm.}&\multicolumn{3}{c}{1 Uhr nachm.}\\\hline
1836&Juni&$18^0$&$27'$&$35''1$&$18^0$&$42'$&$52''4$\\
&Juli&&26&54.2&&42&26.0\\
&August&&25&42.4&&41&45.0\\
&September&&26&14.6&&40&59.6\\
&Oktober&&27&34.0&&40&32.8\\
&November&&29&21.0&&36&54.3\\
&Dezember&&29&13.7&&35&46.8\\[4pt]
1837&Januar&&27&35.3&&37&46.2\\
&Februar&&27&35.6&&36&28.3\\
&März&&25&44.2&&39&4.2
\end{tabular}
\end{center}

Hier mögen nun einige Kombinationen dieser Beobachtungen folgen.

Der Unterschied zwischen der Deklination am Vormittag und am Nachmittag hat in den Mittelwerten durchweg dasselbe Vorzeichen. Wie die Größe dieses Unterschieds von der Jahreszeit abhängt, zeigt die folgende Übersicht.
\begin{center}\small
\begin{tabular}{l||rr|rr|rr||rr}
&\multicolumn{2}{c|}{1834. 1835}&\multicolumn{2}{c|}{1835. 1836}&\multicolumn{2}{c||}{1836. 1837}&\multicolumn{2}{c}{Mittel}\\\hline\hline
April&$10'$&$56''9$&$13'$&$33''9$&$17'$&$9''7$&$13'$&$53''5$\\
Mai&10&47.2&13&3.7&16&36.4&13&29.1\\
Juni&10&18.8&11&44.9&15&17.3&12&27.0\\
Juli&10&21.5&10&34.8&15&31.8&12&9.4\\
August&10&22.9&12&44.4&16&2.6&13&3.3\\
September&9&33.9&11&6.4&14&45.0&11&48.4\\
Oktober&7&28.8&9&42.3&12&58.8&10&3.3\\
November&5&25.9&7&34.2&7&33.3&6&51.1\\
Dezember&3&37.9&4&53.2&6&33.1&5&1.4\\
Januar&4&22.9&5&32.2&10&10.9&6&42.0\\
Februar&5&25.9&7&48.5&8&52.7&7&22.4\\
März&10&7.7&12&15.0&13&20.0&11&54.2\\\hline\hline
Mittel&$8'$&$14''2$&$10'$&$2''8$&$12'$&$54''3$&$10'$&$23''8$
\end{tabular}
\end{center}
Man sieht, dass der Unterschied sowohl in den Mittelwerten als auch in jedem einzelnen Jahr im Dezember am kleinsten war. Das erscheint auch ganz natürlich, da die mit der Tageszeit wechselnden Änderungen notwendig einer Einwirkung der Sonne zugeschrieben werden müssen, auch wenn wir noch nicht wissen, \textit{wie} diese Einwirkung zustande kommt. Dagegen mag es zunächst auffallen, dass die ungleich größeren Unterschiede der Sommermonate nicht um die Zeit der
\SourceLeaf{566}Sonnenwende am größten waren, sondern im Juni und Juli kleiner als im April, Mai und August. Das gilt besonders, weil die Übereinstimmung aller drei einzelnen Jahre in diesem Punkt vermuten lässt, dass es kein Zufall ist. Dabei darf man jedoch nicht übersehen, dass in den der Sonnenwende nächsten Monaten das Minimum der Deklination schon auf eine frühere Stunde fällt und die gesamte Zunahme daher merklich größer wäre als die von 8 Uhr an gerechnete Bewegung.

Es fällt ferner auf, dass der Unterschied im zweiten Jahr in jedem einzelnen Monat größer war als im ersten und im dritten wiederum größer als im zweiten. Die Unterschiede sind aber viel zu groß, als dass man darin etwas sehen dürfte, was auf eine säkulare Zunahme hinausläuft. Vielmehr ist zu erwarten, dass bei einer Fortsetzung der Beobachtungen über mehrere Jahre Schwankungen in beiden Richtungen nicht ausbleiben. Auf jeden Fall lernen wir daraus, dass sich auch in der Einwirkung der Sonne auf den Erdmagnetismus ein Jahr von einem anderen abheben kann, etwa so, wie sich ein ganzer Sommer oder ein ganzer Winter durch seine Witterung erheblich von anderen unterscheidet. Eben deshalb wird man die Mittelwerte erst durch mehrjährige Beobachtungen genau bestimmen können.

Dass an einzelnen Tagen der Unterschied zwischen Vormittags- und Nachmittagsdeklination ausnahmsweise das entgegengesetzte Vorzeichen haben kann, wurde schon oben bemerkt. Wie selten solche Ausnahmen sind, zeigt sich daran, dass während der dreijährigen Beobachtungen nur vierzehn Fälle dieser Art vorkamen, im Durchschnitt also einer unter 79 Tagen. Ich führe sie hier an und gebe jeweils an, um wie viel die Deklination um 8 Uhr morgens größer war als um 1 Uhr nachmittags.
\begin{center}\small
\begin{tabular}{rlr|rr||rlr|rr}
1834&August&15&$6'$&$8''0$&1835&November&8&$3'$&$42''2$\\
&Dezember&24&3&43.0&&Dezember&8&18&35.6\\
&Dezember&25&0&38.2&1836&Januar&20&0&46.3\\
&Dezember&26&2&20.3&&Juli&20&5&8.8\\
1835&Januar&30&0&23.8&&November&9&11&9.5\\
&Februar&7&0&32.5&1837&Februar&13&4&1.0\\
&Oktober&4&0&43.1&&März&14&1&22.6
\end{tabular}
\end{center}
Dass von diesen vierzehn Ausnahmen zwölf in die Wintermonate und nur zwei in die Sommermonate fallen, ist ganz natürlich, da die geringe
\SourceLeaf{567}regelmäßige Sonnenwirkung in den Wintermonaten leichter von einer anomalen Bewegung übertroffen werden kann als die viel größere in den Sommermonaten.

Um zu prüfen, inwieweit die vorliegenden Beobachtungen die säkulare Änderung schon erkennen lassen, wurden die Monatsmittel des ersten Jahres mit den entsprechenden Mitteln des zweiten und ebenso die des zweiten mit denen des dritten verglichen. Von den 48 Vergleichen, die sich auf diese Weise ergeben (der unvollständige März 1834 ist hiervon ebenso wie von den übrigen Kombinationen ausgeschlossen), ergeben 47 eine Abnahme und nur einer eine Zunahme. Diese ist deshalb in der folgenden Übersicht mit dem Minuszeichen bezeichnet.
\Needspace{17\baselineskip}
\begin{center}\small\setlength{\tabcolsep}{3pt}
\textit{Jährliche Abnahme der Deklination.}\par\smallskip
\begin{tabular}{l||rr|rr||rr|rr||rr}
&\multicolumn{4}{c||}{Erstes Jahr}&\multicolumn{4}{c||}{Zweites Jahr}&\multicolumn{2}{c}{Mittel}\\
&\multicolumn{2}{c|}{8 Uhr vorm.}&\multicolumn{2}{c||}{1 Uhr nachm.}&\multicolumn{2}{c|}{8 Uhr vorm.}&\multicolumn{2}{c||}{1 Uhr nachm.}&&\\\hline\hline
April&$3'$&$9''2$&$0'$&$32''2$&$6'$&$24''8$&$2'$&$49''0$&$3'$&$13''8$\\
Mai&4&14.8&1&58.3&4&12.6&0&39.9&2&46.4\\
Juni&4&44.3&3&18.2&5&21.3&1&48.9&3&48.1\\
Juli&3&49.5&3&36.2&7&13.8&2&16.8&4&14.1\\
August&4&35.7&2&14.2&8&30.0&5&11.8&5&7.9\\
September&3&37.2&2&4.7&7&6.6&3&28.0&4&4.1\\
Oktober&3&55.4&1&41.9&5&49.0&2&32.5&3&29.6\\
November&1&23.1&$-0$&45.2&6&54.3&6&55.2&3&36.8\\
Dezember&2&28.9&1&13.6&6&12.2&4&32.3&3&36.7\\
Januar&2&49.1&1&39.8&7&27.1&2&48.4&3&41.1\\
Februar&3&36.8&1&14.2&5&51.1&4&46.9&3&52.2\\
März&3&46.1&1&38.8&5&17.2&4&12.2&3&43.6\\\hline\hline
Mittel&3&30.8&1&42.2&6&21.7&3&20.2&3&46.2
\end{tabular}
\end{center}
Dass der Vergleich der Vormittagsmittel hier meist eine stärkere Abnahme ergibt als der Vergleich der Nachmittagsmittel, ist nur eine andere Formulierung der obigen Beobachtung, dass die täglichen Änderungen im ersten Jahr geringer waren als im zweiten und im zweiten geringer als im dritten. Jener Unterschied ist daher lediglich als zufällig anzusehen, und bei einer längeren Fortsetzung der Beobachtungen ist auch ein Unterschied im entgegengesetzten Sinn zu erwarten. Sofern es also keinen hinreichenden Grund gibt, dem einen Ergebnis den Vorzug vor dem anderen zu geben, bleibt nur, sich an das Mittel aus
\SourceLeaf{568}beiden zu halten. Dieses Mittel beträgt für das erste Jahr $2'36''5$ und für das zweite $4'55''9$. Man könnte versucht sein, darin einen Beweis dafür zu sehen, dass sich die Abnahme der Deklination beschleunigt. Das wäre jedoch nur eine schlechte Begründung für eine an sich richtige Sache. Bekanntlich hat die Deklination, die im vorigen Jahrhundert in ganz Europa zunahm, im gegenwärtigen Jahrhundert ihr Maximum erreicht und geht seitdem wieder zurück. Der Natur der Sache nach muss dieser Übergang eine zunächst unmerkliche und nach und nach stärker werdende Abnahme erzeugen. Mangels früherer Beobachtungen lässt sich das Jahr, in dem dieser Übergang für Göttingen stattfand, zwar nicht mit Bestimmtheit angeben. Nach den von anderen Orten bekannt gewordenen Beobachtungen muss man es aber für beträchtlich weiter zurückliegend halten, als sich aus jenen beiden Zahlen ergäbe, wenn man sie als reine Wirkungen der langsamen Bewegung ansehen wollte, die wir Säkularbewegung nennen. Ebenso wenig lässt sich nach allen sonstigen Erfahrungen eine so starke Änderung wie $2'19''4$ als regelmäßige Zunahme für ein Jahr gelten lassen. Wir halten daher auch diesen Unterschied größtenteils für zufällig, sodass vorerst, bis weiter reichende Erfahrungen vorliegen, das Mittel $3'46''2$ als einjährige Abnahme der Deklination für 1834---1837 gelten muss.

Da der Unterschied zwischen der Deklination zur Vormittags- und zur Nachmittagsstunde einer so offenkundig mit der Jahreszeit wechselnden Ungleichheit unterliegt, stellt sich die Frage, ob nur eine der beiden, vorwiegend eine oder beide zugleich an einer jahreszeitlich bedingten Änderung beteiligt sind und welche Gesetze ihr zugrunde liegen. Um diese Gesetze zu ermitteln, wird eine längere Reihe von Jahren noch notwendiger sein als für den bloßen Unterschied der Deklinationen. Inzwischen wird man aber gern sehen, was die bisherigen Beobachtungen, soweit sie reichen, aussagen.

Zu diesem Zweck wurden zunächst die Mittelwerte aus je zwölf Monaten für die drei Beobachtungsjahre berechnet. Sie lauten wie folgt.
\begin{center}\small
\begin{tabular}{l|rrr|rrr}
&\multicolumn{3}{c|}{8 Uhr vorm.}&\multicolumn{3}{c}{1 Uhr nachm.}\\\hline
1834---1835&$18^0$&$37'$&$12''5$&$18^0$&$45'$&$27''0$\\
1835---1836&&33&42.0&&43&44.8\\
1836---1837&&27&20.3&&40&14.6
\end{tabular}
\end{center}

\SourceLeaf{569}Diese Mittelwerte sind als gültig für den mittleren Tag jedes Rechnungsjahres anzusehen, die ersten also für den 1. Oktober 1834 und so weiter.

Der Vergleich der einzelnen Monate jedes Jahres mit dem zugehörigen Mittelwert ergibt die folgenden Unterschiede.
\begin{center}\small
\textit{Deklination um 8 Uhr vormittags.}\par\smallskip
\begin{tabular}{l|rr|rr|rr||rr}
&\multicolumn{2}{c|}{Erstes Jahr}&\multicolumn{2}{c|}{Zweites Jahr}&\multicolumn{2}{c||}{Drittes Jahr}&\multicolumn{2}{c}{Mittel}\\\hline
April&$-1'$&$5''9$&$-0'$&$44''3$&$-0'$&$47''4$&$-0'$&$52''5$\\
Mai&$-0$&44.6&$-1$&28.6&$+0$&40.5&$-0$&30.9\\
Juni&$+0$&27.9&$-0$&45.6&$+0$&14.8&$-0$&1.0\\
Juli&$+0$&44.7&$+0$&26.0&$-0$&26.1&$+0$&14.9\\
August&$+1$&35.3&$+0$&30.4&$-1$&37.9&$+0$&9.3\\
September&$-0$&14.4&$-0$&20.8&$-1$&5.7&$-0$&33.6\\
Oktober&$+0$&5.6&$-0$&19.0&$+0$&13.7&$-0$&0.1\\
November&$+0$&25.6&$+2$&33.3&$+2$&0.7&$+1$&39.9\\
Dezember&$+0$&42.0&$+1$&43.9&$+1$&53.4&$+1$&26.4\\
Januar&$+0$&38.7&$+1$&20.4&$+0$&15.0&$+0$&44.7\\
Februar&$-0$&9.3&$-0$&15.3&$+0$&15.3&$-0$&3.1\\
März&$-2$&25.3&$-2$&40.6&$-1$&36.1&$-2$&14.0
\end{tabular}
\end{center}
\Needspace{16\baselineskip}
\begin{center}\small
\textit{Deklination um 1 Uhr nachmittags.}\par\smallskip
\begin{tabular}{l|rr|rr|rr||rr}
&\multicolumn{2}{c|}{Erstes Jahr}&\multicolumn{2}{c|}{Zweites Jahr}&\multicolumn{2}{c||}{Drittes Jahr}&\multicolumn{2}{c}{Mittel}\\\hline
April&$+1'$&$36''8$&$+2'$&$46''8$&$+3'$&$28''0$&$+2'$&$37''2$\\
Mai&$+1$&48.4&$+1$&32.3&$+4$&22.6&$+2$&34.4\\
Juni&$+2$&32.5&$+0$&56.5&$+2$&37.8&$+2$&2.3\\
Juli&$+2$&52.0&$+0$&58.0&$+2$&11.4&$+2$&0.5\\
August&$+3$&44.0&$+3$&12.0&$+1$&30.4&$+2$&48.8\\
September&$+1$&5.3&$+0$&42.8&$+0$&45.0&$+0$&51.0\\
Oktober&$-0$&39.8&$-0$&39.5&$+0$&18.2&$-0$&20.4\\
November&$-2$&22.7&$+0$&4.7&$-3$&20.3&$-1$&52.8\\
Dezember&$-3$&54.3&$-3$&25.7&$-4$&27.8&$-3$&55.9\\
Januar&$-3$&12.6&$-3$&10.2&$-2$&28.4&$-2$&57.1\\
Februar&$-2$&57.6&$-2$&29.6&$-3$&46.3&$-3$&4.5\\
März&$-0$&31.8&$-0$&28.4&$-1$&10.4&$-0$&43.5
\end{tabular}
\end{center}
Als Mittelwerte aus drei Jahren sind die Zahlen der letzten Spalte einigermaßen, wenn auch erst sehr unvollkommen, vom Einfluss der unregelmäßigen Anomalien befreit. Sie enthalten aber offenbar noch die säkulare Änderung. Um sie herauszurechnen, muss ihr Betrag zwischen der
\SourceLeaf{570}Mitte jedes Monats und dem 1. Oktober für die ersten sechs Monate mit negativem und für die letzten sechs mit positivem Vorzeichen angebracht werden. Legen wir den oben bestimmten Zwölfmonatswert $3'46''2$ zugrunde, so erhalten wir die folgenden Ergebnisse.
\begin{center}\small
\begin{tabular}{l|rr|rr||rr}
&\multicolumn{2}{c|}{8 Uhr vorm.}&\multicolumn{2}{c||}{1 Uhr nachm.}&\multicolumn{2}{c}{Mittel}\\\hline
April&$-2'$&$35''6$&$+0'$&$54''2$&$-0'$&$50''7$\\
Mai&$-1$&55.3&$+1$&10.0&$-0$&22.6\\
Juni&$-1$&6\phantom{.}6&$+0$&56.7&$-0$&4.9\\
Juli&$-0$&32.0&$+1$&13.6&$+0$&20.8\\
August&$-0$&18.8&$+2$&20.7&$+1$&0.9\\
September&$-0$&43.0&$+0$&41.6&$-0$&0.7\\
Oktober&$+0$&9.3&$-0$&11.0&$-0$&0.8\\
November&$+2$&8.0&$-1$&24.7&$+0$&21.6\\
Dezember&$+2$&13.3&$-3$&9.0&$-0$&27.8\\
Januar&$+1$&50.3&$-1$&51.5&$-0$&0.6\\
Februar&$+1$&21.3&$-1$&40.1&$-0$&9.4\\
März&$-0$&30.9&$+0$&59.6&$+0$&14.3
\end{tabular}
\end{center}
In diesen Ergebnissen zeigt sich schon so viel Regelmäßigkeit, wie man von nur dreijährigen Beobachtungen erwarten konnte. Die erste Spalte zeigt, um wie viel die Vormittagsdeklination in den einzelnen Monaten von der mittleren Vormittagsdeklination abweicht. Ebenso gibt die zweite Spalte den Unterschied zwischen der Nachmittagsdeklination jedes Monats und der mittleren Nachmittagsdeklination an. Dabei muss man bedenken, dass die letztere selbst um $10'23''8$ größer ist als die mittlere Vormittagsdeklination.

Bemerkenswert scheint nun, dass in allen zwölf Monaten die Vormittags- und die Nachmittagsdeklination \textit{auf entgegengesetzten Seiten} über ihre Mittelwerte hinausschwanken. In den fünf Wintermonaten von Oktober bis Februar ist die Vormittagsdeklination größer als ihr Mittelwert und die Nachmittagsdeklination kleiner. Beide Umstände tragen also \textit{zugleich} dazu bei, in dieser Jahreszeit den gesamten Unterschied unter seinen Mittelwert zu bringen. In den übrigen sieben Monaten tritt gerade das Gegenteil ein. Überdies sind diese entgegengesetzten Schwankungen durchschnittlich beinahe gleich groß. Daher heben sie sich in ihrem Mittelwert, den die letzte Spalte darstellt, fast auf. Anders ausgedrückt enthält das Mittel zwischen der magnetischen Deklination um 8 Uhr vormittags und um 1 Uhr nachmittags
\SourceLeaf{571}neben den unregelmäßigen Anomalien und der säkularen Abnahme keine erheblichen von der Jahreszeit abhängigen Schwankungen. Zumindest tritt kein Unterschied zwischen Sommer- und Wintermonaten mit Sicherheit hervor.

Der Mittelwert selbst, aus sämtlichen dreijährigen Beobachtungen abgeleitet, wäre für den 1. Oktober 1835
\[
=18^0\;37'\;56''9
\]
anzusetzen. Es versteht sich übrigens von selbst, dass hier nur der Mittelwert aus den für unsere Beobachtungen gewählten Stunden gemeint ist. Der Mittelwert aus \textit{allen} Stunden des Tages könnte davon etwas abweichen, wenn auch wahrscheinlich nur wenig. Alle bisherigen Untersuchungen zeigen aber zur Genüge, dass sich darüber ohne sehr langwierige Arbeiten nichts mit Sicherheit feststellen lässt.

Bisher war nur von den monatlichen Mittelwerten die Rede. Den vollständigen Abdruck der einzelnen Beobachtungen hielt man vorerst für überflüssig. Solange sie nur von einem Ort vorliegen, können sie nur insofern von Interesse sein, als sich das unregelmäßige Hin- und Herspringen an ihnen erkennen lässt. Dieses Ziel erreicht man jedoch besser als durch das bloße Betrachten der Zahlen, wenn man sie methodisch kombiniert. So führt man die Größe der Schwankungen auf ein bestimmtes Maß zurück und kann den allgemeinen Charakter verschiedener Zeiträume hinsichtlich ihrer größeren oder kleineren Schwankungen genau vergleichen. Der Kürze halber verstehe ich hier unter der Schwankung der magnetischen Deklination die Differenz zu ihrem Wert am Vortag zur selben Stunde und (in Analogie zu den sogenannten mittleren Beobachtungsfehlern) unter der mittleren Schwankung während eines beliebigen Zeitraums die Quadratwurzel aus dem Mittel der Quadrate der einzelnen Schwankungen. Dabei ist zu beachten, dass man, wenn mehrere gleiche oder als gleich betrachtete Zeiträume nachträglich zu einem einzigen vereinigt werden sollen, zur Bestimmung des Gesamtmittels nicht das arithmetische Mittel aus den einzelnen mittleren Schwankungen nehmen darf. Man muss zuerst auf deren Quadrate zurückgehen, daraus das arithmetische Mittel bilden und sich an dessen Quadratwurzel halten. Die Ergebnisse der so über die dreijährigen
\SourceLeaf{572}Beobachtungen angestellten Rechnung enthält die folgende Tabelle in Bogensekunden.
\Needspace{19\baselineskip}
\begin{center}\small
\textit{Mittlere Schwankung der magnetischen Deklination während der drei Jahre}\par
1834---1837.\par\smallskip
\begin{tabular}{l|r|r|r||r||r|r|r||r}
&\multicolumn{4}{c||}{8 Uhr vorm.}&\multicolumn{4}{c}{1 Uhr nachm.}\\\cline{2-9}
&I&II&III&Mittel&I&II&III&Mittel\\\hline
April&74&126&205&147&129&101&264&180\\
Mai&192&124&277&207&158&183&210&185\\
Juni&172&171&199&181&95&151&217&162\\
Juli&213&243&287&250&119&184&252&193\\
August&264&253&269&262&175&165&307&225\\
September&162&325&207&241&172&143&161&159\\
Oktober&116&296&216&222&182&202&242&210\\
November&79&205&308&218&170&173&126&158\\
Dezember&132&324&71&206&184&206&154&182\\
Januar&146&274&138&196&174&212&154&181\\
Februar&116&146&164&143&178&183&129&165\\
März&100&109&366&228&127&153&246&183\\\hline
Mittel&157&229&238&211&156&174&213&183
\end{tabular}
\end{center}

Von den einzelnen Beobachtungen seien hier noch die \textit{größten} Schwankungen angeführt, die im Laufe der drei Jahre bei der Vormittags- und der Nachmittagsdeklination vorkamen. Die Vormittagsdeklination war am 8. Oktober 1835 um $20'1''$ größer als am 7. Oktober und die Nachmittagsdeklination am 24. April 1836 um $13'0''$ größer als am vorhergehenden Tag. Umgekehrt ist auch öfter vorgekommen, dass die Vormittags- oder die Nachmittagsdeklination an zwei aufeinanderfolgenden Tagen genau gleich war. Bei den monatlichen mittleren Schwankungen rücken diese Extreme natürlich viel näher zusammen. Die großen Unterschiede zwischen den einzelnen Monaten bleiben in dieser Hinsicht dennoch sehr bemerkenswert. Nach der obigen Übersicht betrug die mittlere Schwankung der Vormittagsdeklination im März 1837 $6'6''$, im Dezember 1836 dagegen nur $1'11''$.

Ob im Allgemeinen zu einer Tageszeit größere Schwankungen vorherrschen als zu einer anderen, lässt sich aus den Ergebnissen für unsere beiden Stunden noch nicht mit Sicherheit entscheiden. Im ersten Jahr sind die beiden Mittelwerte
\SourceLeaf{573}nahezu gleich. In den beiden anderen Jahren überwiegen die Vormittagsschwankungen. Der Unterschied zwischen den Endergebnissen für alle drei Jahre, $3'31''$ und $3'3''$, ist aber zu klein, um ihn aufgrund so weniger Jahre für gesichert zu halten, obwohl in den Mittelwerten für die einzelnen Monate in der vierten und achten Spalte zehn Monate einen Unterschied in derselben Richtung ergeben haben.

Fasst man Vormittags- und Nachmittagsbeobachtungen zusammen, so erhält man die folgenden mittleren Schwankungen.
\begin{center}\small
\begin{tabular}{l|r|r|r||r}
&Jahr I&Jahr II&Jahr III&Mittel\\\hline
April&108&114&237&164\\
Mai&176&156&245&196\\
Juni&139&161&208&172\\
Juli&173&215&270&223\\
August&224&214&289&244\\
September&167&251&185&204\\
Oktober&152&254&229&216\\
November&133&190&235&191\\
Dezember&160&271&120&195\\
Januar&160&245&146&189\\
Februar&150&166&148&155\\
März&114&133&312&206
\end{tabular}
\end{center}
\Needspace{7\baselineskip}
\begin{center}\small
\textit{Mittelwerte.}\par\smallskip
\begin{tabular}{l|r|r|r||r}
&Jahr I&Jahr II&Jahr III&Mittel\\\hline
Juli---Dezember&170&234&228&213\\
Übrige Monate&143&167&223&181\\
Ganzes Jahr&158&204&226&198
\end{tabular}
\end{center}

Nach den Zahlen der vierten Spalte sind die Schwankungen in den Monaten Juli bis Dezember etwas größer als in den übrigen sechs Monaten. Die Mittelwerte $3'33''$ und $3'1''$ sind aber wohl zu wenig verschieden, um mit Sicherheit darauf schließen zu können, dass diese Jahreszeit größere Schwankungen stärker begünstigt. Das gilt besonders, weil der Unterschied vor allem in dem einen Jahr 1835---1836 so stark hervorgetreten ist.

Sehr deutlich ist dagegen die unterschiedliche Veränderlichkeit im Vergleich der drei einzelnen Jahre. Der Mittelwert für das dritte Jahr ist fast um die Hälfte größer als der Mittelwert für das erste. Das Gesamtmittel
\SourceLeaf{574}aus sämtlichen bisherigen Beobachtungen, $3'18''$, könnte sich daher bei längerer Fortsetzung noch erheblich ändern.

Dies sind die Ergebnisse, die sich aus den bisherigen täglichen Aufzeichnungen der magnetischen Deklination ziehen lassen. Es ist sehr zu wünschen, dass ähnliche Arbeiten an mehreren Orten ausgeführt werden. An einigen hat man seit Kurzem bereits damit begonnen. Wenn die Beobachtungen wie in Mailand nicht nach der Ortszeit, sondern genau gleichzeitig mit den hiesigen vorgenommen werden, bietet der Vergleich der einzelnen Tage noch Gelegenheit zu anderen Kombinationen, die. sobald sie eine etwas beträchtliche Zeit umfassen können, von großem Interesse sein werden. Beobachter, die es ähnlich halten, also ihre Aufzeichnungen zu Zeiten machen, die mit den hiesigen übereinstimmen, werden daher gebeten, die Ergebnisse jedes einzelnen Tages mitzuteilen. Es reicht dabei aber aus, sie nur in Skalenteilen anzugeben. Die Umrechnung in Bogenteile kann dann entfallen, sofern man zugleich die nötigen Reduktionselemente angibt.

%
\pdfbookmark[1]{Erläuterungen zu den Terminszeichnungen und den Beobachtungszahlen.}{de-erlaeuterungen-termine}
\begin{center}\large\textit{Erläuterungen zu den Terminszeichnungen und den Beobachtungszahlen.}\par
[\textit{Im Auszug.}]\end{center}
\begin{center}\small Resultate aus den Beobachtungen des magnetischen Vereins.\quad 1836.\quad V.\end{center}

Hier werden ---\quad---\quad---\quad---\quad--- die grafischen Darstellungen der Variationsbeobachtungen von sechs Terminen gegeben, insgesamt sechsundvierzig Kurven von vierzehn verschiedenen Beobachtungsorten: Berlin, Breda, Breslau, Catania, Freiberg, Göttingen, Den Haag, Leipzig, Mailand, Marburg, Messina, München, Palermo und Uppsala.
\begin{center}\small
---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---
\end{center}
Am 28. November 1835 und in der folgenden Nacht störte ein überaus heftiger Schirokko die Beobachtungen in Palermo so stark, dass sie einmal sogar für anderthalb Stunden unterbrochen werden mussten:
\SourceLeaf{575}Für viele Messreihen ließen sich nur einzelne, unzuverlässige Bestimmungen gewinnen. Daher ist zu vermuten, dass viele der sich ergebenden Schwankungen keine tatsächlich magnetischen Bewegungen waren. Wir wollten diese Kurve dennoch nicht ausschließen, da ihr letzter Teil vom Vormittag des 29. November, als sich der Sturm schon ziemlich gelegt hatte, eine ganz befriedigende Übereinstimmung mit den nördlichen Beobachtungsorten zeigt.

Bei dieser Gelegenheit sei noch bemerkt. dass nach allen sonstigen Erfahrungen selbst die heftigsten Sturmwinde keinerlei Wirkung auf die Magnetnadel haben, sofern der Beobachtungsraum und der Kasten dicht genug sind, um ihren unmittelbaren mechanischen Einfluss hinreichend abzuwehren. Im Göttinger magnetischen Observatorium wurde sehr oft beobachtet, dass sich die Nadel äußerst ruhig verhielt oder die Variation sehr gleichförmig fortschritt, während draußen der heftigste Sturm tobte. Wer jedoch nach solchen Erfahrungen gerade umgekehrt vermuten wollte, dass Stürme in der Atmosphäre die magnetischen Kräfte lähmen, würde durch den Verlauf des Januartermins 1836 widerlegt. Während dieses Termins herrschte in Göttingen und an mehreren anderen Beobachtungsorten ein sehr heftiger Sturm. Mehrere auswärtige Beobachter äußerten bei der Einsendung der Ergebnisse die Besorgnis, dass deshalb diesmal bei den ungemein starken Bewegungen wohl nur geringe Übereinstimmung zu finden sein werde. Gleichwohl stimmten bei diesem Termin, wie die Darstellung ---\quad---\quad---\quad--- zeigt, die Kurven von den verschiedenen Beobachtungsorten so vollkommen überein, dass man die Übereinstimmung bewundernswert nennen müsste, wäre sie nach so vielen Erfahrungen nicht etwas Gewohntes geworden. Nach mehreren Erfahrungen hier und anderswo haben Gewitter, selbst wenn sie nahe waren, ebenso wenig wie Stürme einen erkennbaren Einfluss auf die Magnetnadel gezeigt\expandafter\def\csname HistoricalNoteText575\endcsname{Natürlich ist hier nicht der Fall gemeint, in dem die atmosphärische Elektrizität mittels eines Zuleitungsdrahts durch einen die Nadel umgebenden Multiplikator zur Erde geführt wird.}\HistoricalNote{575}.

Ein im August 1836 eingegangenes Schreiben von Herrn von \textsc{Humboldt} enthielt die Nachricht, dass vom 10---18. August in Reykjavík auf Island der erfahrene französische Astronom Herr \textsc{Lottin} mit einem Apparat von \textsc{Gambey} ununterbrochen von Viertelstunde zu Viertelstunde die magnetische Variation beobachten werde, und den Wunsch, dass an einem oder einigen dieser Tage entsprechende Beobachtungen mit Magnetometern gemacht werden
\SourceLeaf{576}möchten. Daraufhin wurde für den 17---18. August ein außerordentlicher Termin angesetzt, und soweit es die Kürze der Zeit zuließ, wurden auswärtige Mitglieder unseres Vereins zur Teilnahme eingeladen. Dieser außerordentliche Termin wurde in Uppsala, Den Haag, Göttingen, Berlin, Leipzig und München genau auf die bei den ordentlichen Terminen eingeführte Art abgehalten. Und wenn die ---\quad---\quad---\quad---\quad--- grafisch dargestellten Beobachtungen recht interessante Bewegungen zeigen, so können wir nur bedauern, dass der ---\quad---\quad---\quad--- für die französischen Beobachtungen auf Island freigehaltene Platz leer bleiben musste, da wir über das Ergebnis dieser französischen Beobachtungen nichts erfahren konnten.

Der Septembertermin bietet eine Erfahrung, die hier etwas ausführlicher erwähnt werden soll, da sie das oben [S.\ 552 d.\ B.] Bemerkte auf lehrreiche Weise bestätigt. Im Protokoll der Marburger Beobachtungen, die diesmal in Abwesenheit von Herrn Professor \textsc{Gerling} ohne dessen persönliche Teilnahme ausgeführt worden waren, fanden sich für $12^{\mathrm h}5'$ nur ganz unregelmäßig verlaufende Zahlen, die überhaupt kein Ergebnis liefern. Für $12^{\mathrm h}10'$ erscheint auf einmal eine um $30{,}54$ Skalenteile größere Zahl als für $12^{\mathrm h}0'$. ---\quad---\quad---\quad---\quad---\quad---\quad---\quad---\quad---\quad---\quad---\quad--- Das weckte die Vermutung, dass um $12^{\mathrm h}5'$ eine Spinne die freie Bewegung der Nadel gehemmt habe, indem sie einen Faden angeknüpft hatte. Diese Vermutung wurde noch wahrscheinlicher, weil von $12^{\mathrm h}10'$ bis zum Ende die Bewegungen der Nadel zwar denen, die sich aus den Beobachtungen an anderen Orten ergaben, ganz ähnlich waren, aber verhältnismäßig viel kleiner ausfielen, als man nach den Erfahrungen bei anderen Terminen hätte erwarten müssen. Herr Professor \textsc{Gerling} wurde deshalb gebeten, nach seiner Rückkehr nach Marburg den Apparat genau zu untersuchen. Das Ergebnis sei hier noch aus einem Schreiben von Herrn Professor \textsc{Gerling} vom 12. November mitgeteilt.

\Needspace{9\baselineskip}
Die Untersuchung wurde am 5. November vorgenommen. Seit dem Septembertermin hatte bis dahin niemand das Beobachtungszimmer wieder betreten. Zuerst wurde die Stellung der Nadel bestimmt. Man fand
\begin{center}
\begin{tabular}{rrc l}
$3^{\mathrm h}$&$33'$&.\quad.\quad.\quad.\quad.\quad.&$445{,}63$ Skalenteile\\
&35&.\quad.\quad.\quad.\quad.\quad.&$445{,}73$\\
&37&.\quad.\quad.\quad.\quad.\quad.&$445{,}71$
\end{tabular}
\end{center}

\SourceLeaf{577}Darauf wurde die Nadel mithilfe des sogenannten Beruhigungsstabs in mäßige Schwingungen versetzt. Daraus ergab sich eine Schwingungsdauer von 17 Sekunden, neun Sekunden weniger als die sonst bekannte Schwingungsdauer. Als darauf der Deckel des Kastens vorsichtig abgehoben wurde, bemerkte man an seiner Unterseite eine sehr kleine lebende Spinne. Man glaubte auch, einen daran hängenden, wenn auch kaum wahrnehmbaren Faden zu sehen. Ferner fand man im Kasten eine Anzahl kleiner schwarzer, punktartiger Körper, die sich unter dem Mikroskop als tote Mücken erwiesen. Schließlich fand man in einer Ecke des Kastens ein regelrechtes, unversehrtes Gespinst, das so fein war, dass es ohne den Widerschein der Lichter kaum erkennbar gewesen wäre. Nach allen Umständen konnte man nur annehmen, dass sich die Spinne schon seit längerer Zeit im Kasten aufgehalten hatte.

Nachdem man dann noch mit dem Finger an allen Seiten des Magnetstabs entlanggefahren war, ergaben neue Beobachtungen der Schwingungsdauer wieder genau den alten Wert von 26 Sekunden. Auch fand man wieder eine erheblich niedrigere Stellung als zuvor, nämlich
\begin{center}
\begin{tabular}{rrc l}
$4^{\mathrm h}$&$43'$&.\quad.\quad.\quad.\quad.\quad.&$431{,}15$ Skalenteile\\
&45&.\quad.\quad.\quad.\quad.\quad.&$431{,}46$\\
&47&.\quad.\quad.\quad.\quad.\quad.&$431{,}12$
\end{tabular}
\end{center}
Natürlich lässt sich aus diesen Beobachtungen der Stellung nicht genau bestimmen, um wie viel das nun beseitigte Hindernis die Stellung verfälscht hatte. Denn die etwaige Änderung der Deklination während der mehr als eine Stunde dauernden Zwischenzeit blieb unbekannt.

Bei dieser Gelegenheit sei noch ein zweiter Vorfall ähnlicher Art erwähnt. Die Schwingungsdauer des Magnetstabs in Breslau, die im März 1836 beinahe 32 Sekunden betrug, war von da bis zum November ganz allmählich größer geworden und hatte in dieser Zeit insgesamt um etwa $0''4$ zugenommen. Das ist ganz in Ordnung, da alle Magnetstäbe im Laufe der Zeit etwas von ihrer Kraft verlieren, wenn auch in sehr unterschiedlichem Maß, je nach Härtegrad des Stahls und anderen Umständen. Vom November 1836 bis Januar 1837\expandafter\def\csname HistoricalNoteText577\endcsname{Vermutlich wurde die Schwingungsdauer in der \textit{Zwischenzeit} nicht bestimmt.}\HistoricalNote{577} war dagegen wieder eine
\SourceLeaf{578}Abnahme der Schwingungsdauer um $1''27$ eingetreten. Und Herr Professor von \textsc{Boguslawski}, der mir diesen auffallenden Umstand in einem Schreiben vom 5. März mitteilte, schien geneigt, ihn zum Teil einer größeren Intensität des Erdmagnetismus zuzuschreiben. Mir schien jedoch außer Zweifel, dass der Grund für dieses Phänomen in der nächsten Umgebung des Magnetstabs zu suchen war, wahrscheinlich darin, dass er sich nicht ganz frei bewegen konnte, obwohl von einem Spinnenfaden nach den Marburger Erfahrungen eher eine erheblich stärkere Wirkung zu erwarten gewesen wäre. Auch Herr von \textsc{Boguslawski} fand diese Vermutung bestätigt. Unter dem 21. März antwortete er: „Die Ursache der Änderung der Schwingungsdauer haben Sie richtig erraten. Der Kasten war zufällig etwas zur Seite geschoben worden, sodass der Rand des kleinen Lochs, durch das der Faden von oben eintritt, diesem nahe gekommen war, ihn aber keineswegs berührte. Dennoch müssen einige feine Fasern bis an den Rand gereicht haben, denn seit der Faden wieder durch die Mitte des Lochs geht, ist auch die Schwingungsdauer wieder annähernd dieselbe wie früher.“

Zu den Bewegungen selbst, die hier aus sechs Terminen dargestellt werden, seien noch einige Bemerkungen hinzugefügt.

In den drei Sommerterminen ---\quad---\quad---\quad---\quad---\quad---\quad--- sieht man durch alle großen Anomalien hindurch doch auch die regelmäßige tägliche Bewegung, insofern die Kurven in den Nachmittagsstunden ansteigen und in den folgenden Vormittagsstunden abfallen. In den drei Winterterminen dagegen ---\quad---\quad---\quad---\quad---\quad---\quad--- ist davon kaum noch etwas zu erkennen. Nach all unseren Erfahrungen ist es tatsächlich sehr gewöhnlich, dass das Regelmäßige vom Unregelmäßigen überragt wird oder ganz darin untergeht. In den Jahren 1834 und 1835 gab es jedoch auch einige Termine, an denen keine größeren Anomalien den regelmäßigen Verlauf verdunkelten, während kleine nie fehlten.

Was aber die anomalen Bewegungen so bemerkenswert macht, ist die außerordentlich große Übereinstimmung an verschiedenen, ja meist an sämtlichen Orten. Sie reicht gewöhnlich bis in die feinsten Nuancen, nur die Größenverhältnisse sind unterschiedlich. Es wäre ganz unnötig, diese Übereinstimmung im Einzelnen nachzuweisen. Der Anblick unserer sechs Termindarstellungen spricht schon hinreichend für sich.

\SourceLeaf{579}Vorerst kann es noch gar nicht unsere Aufgabe sein, diese rätselhafte Hieroglyphenschrift der Natur zu entziffern. Zunächst müssen wir uns darauf beschränken, Abschriften dessen zu sammeln, was sich darbietet, und sie immer zuverlässiger, getreuer und vielfältiger zu machen. Wenn reichlich Material vorliegt, wird es, wie wir zuversichtlich hoffen dürfen, eines Tages auch an der Entzifferung nicht fehlen. Inzwischen sei es erlaubt, einige Bemerkungen hinzuzufügen, die zu einer zutreffenderen Beurteilung beitragen können.

Zunächst darf man nicht vergessen, dass alle solche Anomalien vergleichsweise nur geringe Veränderungen oder Zusätze zur großen erdmagnetischen Kraft sind (oder, genau gesprochen, zu deren horizontaler Komponente), dass wir zwischen diesen Anomalien und jener Kraft sorgfältig unterscheiden müssen und dass uns nach dem bisherigen Stand nichts dazu zwingt, beide auf gleiche oder gleichartige Ursachen zurückzuführen. Man mag es immerhin für wahrscheinlich halten --- was wir ganz dahingestellt lassen ---, dass jene Anomalien Wirkungen elektrischer Ströme oder Ausgleichsvorgänge sein können, vielleicht weit außerhalb der Atmosphäre. Deshalb braucht man die ältere Vorstellung noch nicht aufzugeben, dass die Hauptkraft im festen Teil des Erdkörpers selbst ihren Sitz hat oder vielmehr die Gesamtwirkung aller magnetisierten Teile des Erdkörpers ist. Wäre das Erdinnere, wie einige Naturforscher meinen, noch flüssig, so böten die fortschreitende Verfestigung und die daraus folgende Verdickung der festen Erdkruste die natürlichste Erklärung für die Säkularänderungen der magnetischen Kraft.

Wir verlassen jedoch lieber den unsicheren Boden der Hypothesen und kehren zu den Tatsachen zurück. Bei Weitem die meisten Anomalien finden wir an den südlicheren Beobachtungsorten kleiner und an den nördlicheren größer. So beträgt zum Beispiel der bemerkenswerte Anstieg am 30. Januar 1836 zwischen $9^{\mathrm h}25'$ und $9^{\mathrm h}40'$, auf Bogenteile umgerechnet, in Catania 6, in Mailand 12, in München $13\frac12$, in Leipzig 16, in Marburg 20, in Göttingen 26 und in Den Haag 29 Bogenminuten. Von diesem Unterschied ist allerdings etwas abzuziehen, weil an den nördlicheren Punkten, wo die horizontale Komponente der erdmagnetischen Kraft selbst eine geringere Intensität hat als an den südlicheren, gleiche Störkräfte eine stärkere Wirkung haben müssen als an den südlicheren Punkten. Der Unterschied der Intensitäten von Den Haag bis Catania ist jedoch im Vergleich zu den beobachteten Unterschieden nur gering. Es steht also fest, dass
\SourceLeaf{580}die Stärke der damaligen Störkraft umso geringer war, je weiter nach Süden wir ihre Wirkung verfolgen. So wenig wir über das Wesen solcher Störkräfte wissen, können wir doch nicht daran zweifeln, dass jede von ihnen ihre Quelle an einem bestimmten Ort im Raum haben muss. So wie wir den Sitz der Kraft, die die erwähnten Erscheinungen hervorgebracht hat, notwendig nördlich oder nordwestlich der Beobachtungsorte annehmen müssen (ohne bei so wenigen Daten eine nähere Bestimmung zu wagen), so scheinen überhaupt die nördlichsten Gegenden das Hauptgebiet zu sein, von dem die meisten und stärksten Wirkungen ausgehen. Dies gilt, soweit man derartige Schlüsse schon auf Erfahrungen aus einem im Verhältnis zur ganzen Erdoberfläche doch nur kleinen Gebiet stützen darf.

Betrachtet man das bisher vorliegende Material genauer, so zeigen sich bei den verschiedenen aufeinanderfolgenden Bewegungen beträchtliche Unterschiede in ihren Größenverhältnissen an verschiedenen Orten, selbst wenn die Ähnlichkeit sonst ganz unverkennbar ist. So ist zum Beispiel von zwei kurz aufeinanderfolgenden Ausschlägen an einem Ort oft der erste größer, an einem anderen Ort umgekehrt. Wir müssen daher annehmen, dass am selben Tag und in derselben Stunde viele Kräfte zugleich wirksam sind, die vielleicht ganz voneinander unabhängig sind und sehr verschiedene Sitze haben. Ihre Wirkungen können sich an den verschiedenen Beobachtungsorten je nach Lage und Entfernung in sehr unterschiedlichen Verhältnissen vermengen oder ineinandergreifen, wenn die eine zu wirken beginnt, bevor die andere aufgehört hat. Die Verwicklungen aufzulösen, die so in den Erscheinungen an jedem einzelnen Ort entstehen, wird zweifellos sehr schwer sein. Gleichwohl dürfen wir zuversichtlich hoffen, dass diese Schwierigkeiten nicht immer unüberwindlich bleiben werden, wenn sich die Teilnahme an den gleichzeitigen Beobachtungen noch viel weiter verbreitet haben wird. Es wird der Triumph der Wissenschaft sein, wenn es eines Tages gelingt, das bunte Gewirr der Erscheinungen zu ordnen, die \textit{einzelnen} Kräfte auseinanderzulegen, deren zusammengesetztes Ergebnis sie sind, und für jede ihren Sitz und ihr Maß nachzuweisen.

Nicht ganz selten findet man auch an einzelnen Orten einen kleinen Ausschlag, zu dem sich an den übrigen Orten kein Gegenstück erkennen lässt. Es wäre jedoch zu gewagt, dergleichen sofort als bloß lokale magnetische
\SourceLeaf{581}Einwirkung zu erklären. Bei so vielen Zahlen kann tatsächlich gelegentlich ein Irrtum vorgekommen sein. Uns sind öfter solche Fälle begegnet, in denen ein Blick in die Originalbeobachtungen, sofern wir sie zur Hand hatten, einen Rechenfehler bei der Reduktion oder einen offensichtlichen Schreibfehler erkennen ließ. In ähnlichen Fällen, in denen wir nur den Auszug aus den Beobachtungen vorliegen hatten, hatte es zuweilen denselben Erfolg, den Einsender auf einen solchen Verdacht hinzuweisen. Da es jedoch nicht praktikabel ist, alle derartigen Fälle immer erst im Briefwechsel zu erörtern, können diejenigen Teilnehmer, die die Originalbeobachtungen selbst nicht einsenden, solche Stellen in den Kurven ihrer Beobachtungen zum Anlass nehmen, in den Originalen nachzusehen, etwa für Leipzig am 26. November 1836 um $6^{\mathrm h}15'$ Göttinger Zeit. Berichtigungen, die sich auf diese Weise ergeben, sollen dann nachträglich mitgeteilt werden. Völlige Gewissheit hat man bei solchen Stellen, die nur auf einem einzigen Satz von Beobachtungen beruhen, aber selbst dann noch nicht, wenn die Originalaufzeichnungen keinen Fehler eindeutig nachweisen. Denn auch einem nicht ganz ungeübten Beobachter kann es einmal passieren, dass er im selben Satz wiederholt falsche Zehnerstellen der Skalenwerte aufschreibt. Mit einer solchen, freilich etwas gewagten Vermutung ließe sich etwa die oben erwähnte Zahl von $11.69$ auf $6.69$ bringen und so in die übrigen Werte einfügen.

Für lokal im \textit{engsten} Sinn dürfte man einen solchen isolierten Ausschlag übrigens auch dann noch nicht halten, wenn die Tatsache selbst keinem Zweifel mehr unterliegt. Wie die Quelle jeder Anomalie irgendwo ihren Sitz haben muss, so kann der Sitz der einen oder anderen auch einmal nahe bei einem der Beobachtungsorte selbst liegen. Ist eine solche Kraft an sich nur schwach, so kann ihre Wirkung am nächsten Ort gerade wegen der Nähe augenfällig sein und an allen übrigen Orten, \textit{an denen beobachtet wird}, verschwinden (das heißt für uns nicht mehr erkennbar sein), eben weil diese schon \textit{zu} weit entfernt sind. Zumindest bisher scheint es daher gar keinen Grund zu geben, zwischen den Anomalien andere als quantitative Unterschiede anzunehmen. Zugleich folgt daraus, dass es in manchen Fällen sehr nützlich sein kann, wenn zwei oder mehrere Beobachtungsorte nur mäßig weit voneinander entfernt liegen. So wäre es zum Beispiel sehr wünschenswert gewesen, wenn in Augsburg (wo man jetzt regelmäßig an den Terminsbeobachtungen teilnimmt) bereits der Septembertermin
\SourceLeaf{582}1836 beobachtet worden wäre. Sehr wahrscheinlich hätte man dann die Bewegung um $2^{\mathrm h}10'$, die zwar an den meisten Orten durchschimmert, aber in München auffallend größer ist, mit mehr Sicherheit beurteilen können, als es jetzt möglich ist.
\begin{center}\small
---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---
\end{center}

%
\pdfbookmark[1]{Erläuterungen zu den Terminszeichnungen und den Beobachtungszahlen. 1837.}{de-erlaeuterungen-termine-1837}
\begin{center}\large\textit{Erläuterungen zu den Terminszeichnungen und den Beobachtungszahlen.}\par
[\textit{Im Auszug.}]\end{center}
\begin{center}\small Resultate aus den Beobachtungen des magnetischen Vereins.\quad 1837.\quad VIII.\end{center}

Im Jahr 1837 wurden sieben vierundzwanzigstündige Termine abgehalten, da zu den sechs gewöhnlichen noch ein außerordentlicher am 31. August hinzukam. Die in den ---\quad---\quad--- Tafeln mitgeteilten Zahlen enthalten 80 Beobachtungsreihen zu den Variationen der Deklination von 16 verschiedenen Beobachtungsorten, nämlich Altona, Augsburg, Berlin, Breda, Breslau, Kopenhagen, Dublin, Freiberg, Göttingen, Leipzig, Mailand, Marburg, München, Petersburg, Stockholm und Uppsala. Außerdem gingen bei uns noch einige andere Beobachtungsreihen ein, die zu spät eintrafen, um mit abgedruckt werden zu können.
\begin{center}\small
---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---
\end{center}
Den Anlass für einen außerordentlichen Termin am 31. August gab die Nachricht, dass Herr Professor \textsc{Parrot} an diesem Tag (wie auch an einigen vorhergehenden) die Variation der magnetischen Deklination am Nordkap beobachten würde. Die Einladung zur Teilnahme wurde daher verbreitet, soweit es die Kürze der Zeit zuließ. Dadurch gingen recht interessante Beobachtungsreihen ein, doch die Beobachtungen vom Nordkap selbst sind uns bisher nicht bekannt geworden. ---\quad---\quad---\quad---\quad---\quad---\quad---

\Needspace{23\baselineskip}
Für den Novembertermin wurde die sonst befolgte Regel geändert und der Termin auf den 13. verlegt. Dies geschah nach einem Gespräch mit Herrn von \textsc{Humboldt} über die Möglichkeit, dass an den Tagen des Monats, die in mehreren früheren Jahren durch eine außerordentliche Zahl von Sternschnuppen aufgefallen waren,
\SourceLeaf{583}vielleicht auch ungewöhnliche magnetische Bewegungen auftreten könnten. Diese Erwartung hat sich jedoch insofern nicht bestätigt, als die magnetischen Bewegungen während dieser vierundzwanzig Stunden zwar sehr beträchtlich, aber doch nicht größer waren als bei vielen früheren Terminen zu jeder anderen Jahreszeit. Dagegen wurden am vorhergehenden und am folgenden Abend an mehreren Orten sehr starke und schnell wechselnde Anomalien der magnetischen Deklination beobachtet. Zwischen ihnen und den Sternschnuppenerscheinungen darf man jedoch keinen Zusammenhang annehmen, da jene Anomalien nur die gewöhnlichen Begleiter von Nordlichtern sind und in diesen beiden Nächten tatsächlich sehr leuchtende Nordlichter auftraten\expandafter\def\csname HistoricalNoteText583\endcsname{Die magnetischen Beobachtungen vom 12. November wurden uns aus Uppsala, Leipzig, Breslau und Mailand mitgeteilt, die vom 14. November aus Uppsala, Dublin, Berlin, Breslau und Mailand. Die Ähnlichkeit der Bewegungen ist hier an einigen Stellen unverkennbar, an anderen nur schwach zu erkennen. Doch hier lässt sich erneut feststellen, was schon bei anderer Gelegenheit bemerkt wurde. Unter solchen Umständen wechseln die Bewegungen viel zu schnell, als dass Beobachtungen im Abstand von fünf Minuten oder gar in noch größeren Abständen ein getreues Bild davon geben könnten.}\HistoricalNote{583}.
\begin{center}\small
---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---\enspace---
\end{center}
Bei den Terminen im Juli, August und November wurden in Göttingen nun auch die Schwankungen der Intensität mit dem Bifilarmagnetometer vollständig beobachtet. In die Tafeln wurden jedoch nicht die unmittelbar beobachteten Skalenwerte selbst aufgenommen. sondern ihre Differenzen zum größten Wert, der bei dem jeweiligen Termin vorkam. Da bei den beiden ersten Terminen diejenige Querlage vorlag, in der zunehmenden Skalenwerten abnehmende Intensitäten entsprechen, geben die Zahlen hier an, um wie viel die jeweilige Intensität größer war als die kleinste des Termins, gemessen in Einheiten, von denen beim Julitermin 22000 auf die kleinste Intensität selbst kommen. Solange derartige Beobachtungen nur an einem einzigen Ort gemacht werden, kommt es vorerst nicht darauf an, den \textit{absoluten} Wert der Skalenteile so genau wie möglich anzugeben. Für den Augusttermin wurden daher zu diesem Zweck keine neuen Bestimmungen vorgenommen. Vor dem Novembertermin war dies dagegen geschehen. Die geänderte absolute Zahl hängt mit dem Verlust zusammen, den der Magnetismus des Stabs in den vier Monaten erlitten hatte. Zu bemerken ist nur, dass die Zahlen beim Novembertermin angeben,
\SourceLeaf{584}um wie viel die jeweilige Intensität kleiner ist als die größte, wobei diese selbst als $=18290$ angenommen wird. Bei diesem Termin hatte der Stab nämlich die entgegengesetzte Querlage, bei der Intensität und Skalenwerte zugleich zunehmen. Damit die Zahlen dieselbe Bedeutung hätten, hätte man die einzelnen unmittelbar beobachteten Skalenwerte daher mit dem Minimum statt mit dem Maximum vergleichen müssen. Das wurde versehentlich übersehen.

Auf den Tafeln ---\quad---\quad---\quad--- sind die beobachteten Intensitätsänderungen grafisch dargestellt. Zunächst in einer Kurve, unter der die Kurve für die gleichzeitigen Deklinationsänderungen in Göttingen wiederholt ist. Dadurch wird die obige Bemerkung [S.\ 365 d.\ B.] augenfällig, dass zur Zeit starker Störungen der Deklination meist auch starke Anomalien der Intensität auftreten. Zweitens ist auch der Verlauf der Änderungen beider Elemente in einer Kurve zusammengefasst. So erhält man ein anschauliches Bild der Änderungen der horizontalen Komponente der erdmagnetischen Kraft während jedes Termins. Um Verwirrung durch die vielen Kreuzungen zu vermeiden, mussten die Bewegungen beim Juli- und Augusttermin allerdings in zwei Stücken, beim Novembertermin in drei Stücken gezeichnet werden. Der Übersichtlichkeit halber ist außerdem jedes Stück zur einen Hälfte mit durchgezogenen Linien, zur anderen punktiert dargestellt. Nach dem, was bereits oben [S.\ 366 d.\ B.] bemerkt wurde, werden diese Darstellungen keiner weiteren Erläuterung bedürfen.

Zu den Ergebnissen selbst können hier nur noch einige Bemerkungen Platz finden. Die außerordentlich große Ähnlichkeit der gleichzeitigen Deklinationsbewegungen an verschiedenen Orten, meist bis in die feinsten Abstufungen, bestätigt sich hier wieder ebenso schön wie bei den Beobachtungen des vorhergehenden Jahres. Doch werden hin und wieder auch schon erhebliche Unterschiede erkennbar, besonders bei den Terminen, an denen die Beobachtungen ein noch größeres Gebiet abdecken. Dieses Gebiet scheint aber noch immer zu klein und die Zahl weit auseinanderliegender Orte zu gering, um darauf bereits Schlüsse über den Sitz der Ursachen der einzelnen Bewegungen zu stützen. Immerhin könnte eine nähere Betrachtung mancher einzelner Bewegungen, zumal bei den Terminen, an denen in Göttingen zugleich die Intensitätsänderungen beobachtet wurden,
\SourceLeaf{585}Anlass zu allerlei Bemerkungen und sogar zu allgemeinen Betrachtungen geben. Darin wollen wir unseren Lesern jedoch nicht vorgreifen. Stattdessen möchten wir daran erinnern, dass man bei allen erkennbaren Unähnlichkeiten vor allem die äußeren Umstände sorgfältig abwägen muss, ehe man sie zur Grundlage gewagter Vermutungen macht. Als Beispiel kann die kleine Erhöhung dienen, die man in den grafischen Darstellungen des Augusttermins ---\quad---\quad---\quad--- um $18^{\mathrm u}5'$ an den meisten Beobachtungsorten, am stärksten am nördlichsten, Uppsala, bemerkt. Dass sie in Dublin fehlt oder nur eine schwache Spur davon sichtbar ist, ist allerdings bemerkenswert, da kein Grund besteht, die Richtigkeit der Beobachtung selbst zu bezweifeln. Das würde uns, zumal im Zusammenhang mit der vollständigen Erscheinung in Göttingen ---\quad---, Anlass zu interessanten Betrachtungen geben, wenn es überhaupt angemessen wäre, uns hier schon darauf einzulassen. Dass diese Erhöhung aber auch in Kopenhagen fehlt, ist völlig bedeutungslos, weil in Kopenhagen bei diesem Termin nur von 10 zu 10 Minuten, also um $18^{\mathrm u}5'$ gar nicht beobachtet wurde.

Zu den labyrinthischen Formen, die uns die magnetischen Beobachtungen zeigen, wenn Deklinations- und Intensitätsbewegungen in einer Kurve ---\quad---\quad---\quad---\quad--- vereinigt werden, enthalten wir uns hier jeder Bemerkung, allein weil begründete Hoffnung besteht, dass bald viel reicheres Material zur Verfügung stehen wird. Wer sich inzwischen selbst schon an Betrachtungen darüber versuchen möchte, braucht sich wenigstens nicht durch Zweifel an der Wirklichkeit der vom Bifilarmagnetometer angezeigten Intensitätsbewegungen davon abhalten zu lassen. In der Tat sind solche Zweifel ganz unstatthaft geworden, nachdem bereits beim Märztermin des gegenwärtigen Jahres 1838 außer in Göttingen auch an \textit{drei anderen Orten} die gleichzeitigen Intensitätsbewegungen mit ähnlichen Bifilarapparaten beobachtet wurden und eine ebenso bewundernswerte Übereinstimmung zeigten, wie wir sie seit vier Jahren bei den Deklinationsbewegungen zu finden gewohnt sind. Näheres dazu wird jedoch der Bekanntmachung der Ergebnisse der Beobachtungen von 1838 vorbehalten bleiben müssen.

%
\SourceLeaf{586}\pdfbookmark[1]{Astronomische Nachrichten Nr. 417. 1841. Februar 9.}{de-nachrichten-417}
\begin{center}\small\textsc{Schumacher}.\quad Astronomische Nachrichten Nr.\ 417.\quad 1841.\quad Februar 9.\end{center}

In einer Zeitung las ich kürzlich die Nachricht, dass der amerikanische Marinekapitän \textsc{Wilkes}
\begin{center}\textit{dem magnetischen Südpol}\end{center}
ziemlich nahe gekommen sei und dass er auf $67^0\;4'$ südlicher Breite und $147^0\;30'$ Länge (zweifellos östlich von Greenwich) eine magnetische Abweichung von $12^0\;35'$ nach Osten und eine Neigung von $87^0\;30'$ gefunden habe. Nach einer rasch angestellten Rechnung würde ich den tatsächlichen Pol demnach vorläufig
\begin{center}auf $70^0\;21'$ südlicher Breite,\qquad $146^0\;17'$ Länge\end{center}
ansetzen. Dieser Ort liegt demjenigen, den meine Theorie [S.\ 163 d.\ B.] angegeben hat, viel näher, als ich selbst erwartet hatte. Der tatsächliche Pol, wie ich dort vermutet hatte, weiter nördlich als der nach der Theorie berechnete. Der Unterschied in der Breite erreicht aber nur ein Drittel dessen, worauf ich nach Durchsicht der Beobachtungen von Hobarttown gefasst war. Ebenso liegt der tatsächliche Pol weiter westlich als der nach der Theorie berechnete, und hier ist der Unterschied fast genau so groß wie der, den ich an der genannten Stelle angenommen hatte. Im Übrigen ist es unnötig zu erwähnen, dass in diesen hohen Breiten ein Unterschied von sechs Längengraden nur ebenso viel bedeutet wie zwei Breitengrade.

%
\clearpage
\SourceLeaf{587}\pdfbookmark[0]{Besprechungen fremder Schriften.}{de-anzeigen-nicht-eigner}\hypertarget{de-anzeigen-nicht-eigner}{}\zlabel{de-anzeigen-nicht-eigner}
\thispagestyle{empty}
\vspace*{35mm}
\begin{center}
{\LARGE BESPRECHUNGEN}\par\vspace{16mm}
{\large FREMDER}\par\vspace{16mm}
{\LARGE SCHRIFTEN.}
\end{center}
\clearpage
\SourceLeaf{589}\fancyhead[L]{\small BESPRECHUNGEN FREMDER SCHRIFTEN.}
\pdfbookmark[1]{Über die Daltonsche Theorie. 1830.}{de-daltonsche-theorie}
\begin{center}\small Göttingische gelehrte Anzeigen.\quad 1830. Dezember 11.\end{center}

\textit{Über die \textup{\textsc{Dalton}}sche Theorie, von \textup{J. F.\ \textsc{Benzenberg}.} Düsseldorf, \textup{1830.} Bei J. E.\ Schaub.} (192 Seiten in 8°, dazu drei Steindrucktafeln).

Die von \textsc{Dalton} aufgestellte Hypothese, dass die verschiedenen Gase, aus denen die atmosphärische Luft besteht, überhaupt keinen Druck aufeinander ausüben, sondern ebenso viele gleichsam voneinander unabhängige Atmosphären bilden, hat bisher bei wenigen Physikern Zustimmung gefunden. Unter ihnen zeichnet sich aber Herr \textsc{Benzenberg} durch den unermüdlichen, warmen Eifer, mit dem er jene Hypothese seit beinahe zwanzig Jahren verteidigt, ganz besonders aus. Insbesondere hat er in der trigonometrisch-barometrischen Messung der Höhe des Monte Gregorio durch \textsc{Daubuisson} einen wichtigen Grund \textit{für} die \textsc{Dalton}sche Hypothese gefunden. Es ist klar, dass die barometrischen Höhenmessungen, wenn die \textsc{Dalton}sche Hypothese zutrifft, anders berechnet werden müssen als nach der gewöhnlichen Theorie. Beim 5260 Fuß hohen Monte Gregorio fand Herr \textsc{Benzenberg} das Ergebnis der ersten Rechnung um 16 Fuß kleiner als das der anderen. Um nahezu denselben Betrag übertraf das Ergebnis der zweiten Rechnung das der trigonometrischen Messung. Diese Differenz würde also nach Herrn \textsc{Benzenberg}s Rechnung durch Annahme der \textsc{Dalton}schen Hypothese fast vollständig beseitigt. Herr \textsc{Benzenberg} hat diese Rechnungen zuerst 1812 in \textsc{Gilbert}s Annalen der Physik veröffentlicht und sie danach
\SourceLeaf{590}wiederholt an anderen Stellen vorgetragen. Auch zu anderen Bereichen der Physik, die mit der \textsc{Dalton}schen Auffassung in Berührung kommen, etwa der Akustik und Eudiometrie, hat sich Herr \textsc{Benzenberg} geäußert. Dabei ging es ihm weniger darum, dort Gründe \textit{für} jene Hypothese zu suchen, als vielmehr darum, die Gründe zu bekämpfen, die man daraus gegen sie ableiten kann und abgeleitet hat. In der vorliegenden Schrift ist all dies erneut zusammenhängend dargestellt.

Die Anerkennung. die diese Bemühungen bei den Physikern und Mathematikern gefunden haben, scheint zumindest bei den ausländischen nicht ausreichend gewesen zu sein. Herr \textsc{Benzenberg} erzählt im Vorwort seines Buchs, dass er bei seinem Aufenthalt in Paris im Jahr 1815 \textsc{Gilbert}s Annalen in der Bibliothek des Instituts gar nicht und das Exemplar in der großen Königlichen Bibliothek unaufgeschnitten gefunden habe. Mit \textsc{Laplace} habe er über seine Theorie der Berechnung der Barometerhöhen unter \textsc{Dalton}s Hypothese gesprochen, doch dieser große Geometer sei damals schon alt gewesen.

Den deutschen Physikern kann man jedoch nicht mit Recht vorwerfen, dass sie die Sache nicht beachtet hätten. In der neuen Ausgabe des physikalischen Wörterbuchs lesen wir im Artikel Atmosphäre, dass „Herr \textsc{Benzenberg} der bedeutendste, gründlichste und eifrigste Verteidiger der \textsc{Dalton}schen Theorie ist, dass sich mit ihr die Höhen genauer berechnen lassen als ohne sie, und dass darin ein gewichtiger Beweis für ihre Richtigkeit liege.“

Aber der Verfasser dieses Artikels scheint die Rechnungen \textsc{Benzenberg}s nicht \textit{geprüft} zu haben. Alle Zahlen sind einfach aus \textsc{Gilbert}s Annalen übernommen. Dasselbe gilt für das, was über diese Rechnungen im Artikel Höhenmessung des erwähnten Wörterbuchs gesagt wird. Vielleicht hielten die Verfasser beider Artikel eine Prüfung deshalb für weniger wichtig, weil sie den barometrischen Höhenmessungen im Allgemeinen weniger Zuverlässigkeit beimaßen als Herr \textsc{Benzenberg} und die Beweiskraft seiner Rechnungen daher ohnehin nicht anerkannten. Freilich nimmt der Verfasser des ersten Artikels damit das oben Angeführte zum Teil wieder zurück.

Es kann nicht die Absicht dieser Besprechung sein, unsere eigene Ansicht darüber darzulegen, ob die \textsc{Dalton}sche Hypothese selbst zulässig ist. Wir beschränken uns vielmehr auf das, was Herr
\SourceLeaf{591}\textsc{Benzenberg} zu ihrer Unterstützung in der vorliegenden Schrift erneut vorgetragen hat, und insbesondere auf seine Berechnung der barometrischen Höhenmessungen.

Vor allem schien es nötig, zuerst zu prüfen, ob diese Rechnung \textsc{Benzenberg}s selbst richtig ist. Zu unserer Verwunderung zeigte sich dabei, dass die Rechnung unrichtig ist und eine richtig geführte Rechnung ein ganz entgegengesetztes Ergebnis liefert.

Wir müssen dies hier etwas ausführlicher und so weit nachweisen, dass jeder selbst urteilen kann, zumal es sich hier weniger um einen Rechenfehler im eigentlichen Sinn als um einen Fehler in der Argumentation handelt.

Auf der zweiten und dritten Seite des Buchs finden wir zwei tabellarische Übersichten mit je drei Spalten, die wir einzeln durchgehen müssen. (Dieselben Tabellen stehen in \textsc{Gilbert}s Annalen der Physik, Bd.\ 42, S.\ 163 und 164.)

Die erste Spalte gibt nach \textsc{Dalton} die in 100 Teilen trockener atmosphärischer Luft enthaltenen Mengen an:
\begin{center}
\begin{tabular}{lclrl}
Stickstoff & .\quad .\quad . & zu & $78.93$ & Teilen\\
Sauerstoff & . & — & $21.00$ & —\\
Kohlendioxid & & — & $0.07$ & —
\end{tabular}
\end{center}
und zwar sämtlich nach dem Volumen. (Anstelle der zweiten Zahl steht im Buch selbst $21.90$, was ein offensichtlicher Druckfehler ist.)

Die zweite Spalte gibt die spezifischen Gewichte an
\begin{center}
\begin{tabular}{lcr}
des Stickstoffs & .\quad .\quad . & $0.9691$\\
des Sauerstoffs & .\quad . & $1.1148$\\
des Kohlendioxids & & $1.5000$
\end{tabular}
\end{center}
wobei das der gewöhnlichen atmosphärischen Luft als Einheit angenommen wird. Die erste und die dritte Zahl sind \textsc{Biot} entnommen. Die zweite hat Herr \textsc{Benzenberg}, wie er selbst sagt, so berechnet, „dass das Gemisch genau das von \textsc{Biot} angegebene Gewicht trockener atmosphärischer Luft habe, nämlich $\frac{1}{10493}$ des Gewichts des Quecksilbers bei $0^0$ Réaumur und 28 Zoll Druck.“ Man sieht, dass Herr \textsc{Benzenberg} sich selbst nicht klargemacht hat, was er hier eigentlich berechnen wollte, denn das soeben Angeführte gehört nicht zu \textit{dieser} Rechnung. Offenbar kam es nur darauf an,
\SourceLeaf{592}dem Gemisch das spezifische Gewicht 1 zu geben. Im Übrigen hat diese Unklarheit hier keinen weiteren Einfluss. Die Rechnung ist aber nicht sehr genau geführt, denn aus den angegebenen Daten folgt für das spezifische Gewicht des Sauerstoffgases nicht $1.1148$, sondern $1.11447$. Dieser Fehler. ist jedoch ganz unerheblich.

Die dritte Spalte gibt die \textit{dem Gewicht nach} in 100 Teilen trockener Luft enthaltenen Teile der einzelnen Gase an, nämlich
\begin{center}\begin{tabular}{lcrl}
Stickstoff & .\quad .\quad . & $76.49$ & Teile\\
Sauerstoff & . & $23.41$ & —\\
Kohlendioxid & & $0.10$ & —
\end{tabular}\end{center}
Diese Zahlen sind offenbar nur die Produkte der Zahlen der ersten Spalte mit den jeweils zugehörigen Zahlen der zweiten.

Die vierte Spalte gibt die Höhe an, auf der jede einzelne Atmosphäre das Barometer halten würde (unter der Voraussetzung, dass die \textsc{Dalton}sche Hypothese richtig ist), oder den Anteil am Gesamtdruck, wobei dieser für trockene Luft mit $27.76$ Zoll Quecksilberhöhe angesetzt wird. Die Zahlen von Herrn \textsc{Benzenberg} lauten
\begin{center}\begin{tabular}{llcrl}
für die & Stickstoffatmosphäre & .\quad .\quad . & $21.2326$ & Zoll\\
—\quad — & Sauerstoffatmosphäre & . & $6.4986$ & —\\
—\quad — & Kohlendioxidatmosphäre & & $0.0278$ & —
\end{tabular}\end{center}
Wir kommen gleich auf die Berechnung dieser Spalte zurück.

Die fünfte Spalte enthält die spezifischen Gewichte der Gase im Vergleich zu Quecksilber beim Gefrierpunkt und bei 28 Zoll Quecksilberdruck. Diese Zahlen, nämlich der Reihe nach $\frac{1}{10830}$, $\frac{1}{9414}$, $\frac{1}{6997}$, sind nichts anderes als die Produkte der Zahlen der zweiten Spalte mit $\frac{1}{10495}$.

\Needspace{20\baselineskip}
Die sechste Spalte trägt nur die Überschrift \textit{Beständige Zahl.} Man sieht aber, dass die sogenannte Subtangente gemeint ist, also die Höhe, die eine gedachte Atmosphäre mit gleichförmiger Dichte, und zwar mit derselben Dichte wie die wirkliche Atmosphäre am Boden, haben müsste, um denselben Druck auszuüben wie diese. Für gewöhnliche trockene Luft ist diese Zahl also das Produkt aus 10495 und 28 Zoll oder $24488\frac{1}{3}$ Fuß. Für die drei einzelnen Atmosphären nach \textsc{Dalton}s Vorstellung sind die Zahlen ebenso die Produkte aus 28 Zoll und den Nennern der Brüche in der fünften Spalte. Einfacher erhält man sie, indem man $24488.33$ Fuß durch die Zahlen der zweiten Spalte dividiert. Wir führen diese Zahlen hier an,
\SourceLeaf{593}sowohl so, wie Herr \textsc{Benzenberg} sie angibt, als auch so, wie sie aus einer genaueren Rechnung folgen
\begin{center}\begin{tabular}{lcrlrl}
& & \multicolumn{2}{c}{nach Hr.\ \textsc{Benz}.} & \multicolumn{2}{c}{nach genauerer R.}\\
Stickstoff & .\quad . & $25270$ & Fuß & $25269.15$ & Fuß\\
Sauerstoff & . & $21966$ & — & $21973.01$ & —\\
Kohlendioxid & & $16326$ & — & $16325.56$ & —
\end{tabular}\end{center}

Alle bisherigen Einwände gegen Herrn \textsc{Benzenberg} sind völlig unerheblich. Wir kommen jetzt zum wesentlichen Punkt, der Berechnung der vierten Spalte. Herr \textsc{Benzenberg} erklärt überhaupt nicht, \textit{wie} er diese Rechnung ausgeführt hat. Er sagt nur, es seien Beispiele aus der Gesellschaftsrechnung. Man erkennt aber leicht, dass er die Zahlen der vierten Spalte einfach proportional zu denen der dritten angesetzt oder sie durch Multiplikation von $27.76$ Zoll mit
\begin{center}\begin{tabular}{rl}
$0.7649$ & für Stickstoff\\
$0.2341$ & für Sauerstoff\\
$0.0010$ & für Kohlendioxid
\end{tabular}\end{center}
gewonnen hat.

Und das ist falsch.

Denn nach \textsc{Dalton}s Hypothese steht der gesamte Druck der Stickstoffatmosphäre zum gesamten Druck der Sauerstoffatmosphäre im \textit{zusammengesetzten} Verhältnis der Gewichtsanteile, die diese Gase am untersten Kubikfuß gemischter Luft haben, und der Subtangenten, die den beiden Gasen zukommen. Die Gewichtsanteile allein ergeben das Verhältnis also nicht. Die Drücke müssen demnach den \textit{Produkten} aus den Zahlen der dritten und sechsten Spalte proportional sein oder, was dasselbe ist, den Quotienten, die man erhält, wenn man die Zahlen der dritten Spalte durch die der zweiten teilt, also einfach den Zahlen der ersten Spalte.

Bei einigem Nachdenken wird das auch von selbst klar, denn die Bedeutung der Zahlen der ersten Spalte lässt sich auch so ausdrücken. Der Stickstoff, der in einem Volumen von 100 Teilen gewöhnlicher trockener Luft am Boden der Atmosphäre enthalten ist, würde für sich allein bei demselben Druck wie diese Luft nur den Raum von $76.93$ Teilen einnehmen, und ebenso
\SourceLeaf{594}verhält es sich mit den anderen Gasen. Da sich also jedes dieser drei Gase nun über den Raum von 100 Teilen verteilt und als unabhängig von den übrigen gedacht wird, stehen die Quecksilberdrücke, mit denen die Gase jeweils im Gleichgewicht stehen, in folgendem Verhältnis
\begin{center}\begin{tabular}{rl}
$78.93$ & für Stickstoff\\
$21.00$ & für Sauerstoff\\
$0.07$ & für Kohlendioxid.
\end{tabular}\end{center}

\Needspace{9\baselineskip}
Man sieht also, dass Herr \textsc{Benzenberg} in seiner vierten Spalte den Gesamtdruck von $27.76$ Zoll falsch aufgeteilt hat. Die richtigen Zahlen lauten
\begin{center}\begin{tabular}{rlll}
$21.9110$ & Zoll & für & Stickstoff\\
$5.8296$ & — & — & Sauerstoff\\
$0.0194$ & — & — & Kohlendioxid.
\end{tabular}\end{center}
Die Zahlen der vierten und sechsten Spalte sind aber die Größen, aus denen der Druck der Atmosphäre in jeder Höhe nach der \textsc{Dalton}schen Hypothese berechnet werden muss. Mit den berichtigten Werten ergeben sich daher natürlich andere Ergebnisse.

Wir haben uns die Mühe gemacht, diese Rechnung für einige Höhen auszuführen. Die folgende Tabelle enthält die Ergebnisse.
\begin{center}\begin{tabular}{r|r|r|r}
& \multicolumn{3}{c}{Barometerhöhe in Zoll}\\
\multicolumn{1}{c|}{Höhe} & \multicolumn{1}{c|}{nach gewöhnl.} & \multicolumn{2}{c}{nach \textsc{Dalton}s Hypothese}\\
\multicolumn{1}{c|}{Fuß} & \multicolumn{1}{c|}{Theorie} & \multicolumn{1}{c|}{unsere R.} & \multicolumn{1}{c}{H.\ \textsc{Benz}.\ R.}\\\hline
$5000$ & $22.6332$ & $22.6350$ & $22.6179$\\
$10000$ & $18.4532$ & $18.4589$ & $18.4314$\\
$15000$ & $15.0452$ & $15.0555$ & $15.0221$\\
$20000$ & $12.2666$ & $12.2814$ & $12.2458$
\end{tabular}\end{center}

Für die Barometerhöhe nach der gewöhnlichen Theorie haben wir hier die Zahlen unserer eigenen Rechnung angesetzt. Die Werte, die Herr \textsc{Benzenberg} für dieselben Höhen ebenfalls nach der gewöhnlichen Theorie berechnet hat (S.\ 12), weichen zum Teil etwas davon ab. Für die Richtigkeit unserer Rechnung können wir einstehen.

Die Barometerhöhe nach der \textsc{Dalton}schen Hypothese weicht also um folgende Beträge von der Barometerhöhe nach der gewöhnlichen Theorie ab.
\SourceLeaf{595}\begin{center}\begin{tabular}{rl|rl|rl}
& & \multicolumn{4}{c}{Unterschied der Barometerhöhe}\\
\multicolumn{2}{c|}{Höhe} & \multicolumn{2}{c|}{nach unserer R.} & \multicolumn{2}{c}{nach Hr.\ \textsc{Benz}.}\\\hline
$5000$ & Fuß & $+0.0018$ & Zoll & $-0.0153$ & Zoll\\
$10000$ & — & $+0.0057$ & — & $-0.0218$ & —\\
$15000$ & — & $+0.0103$ & — & $-0.0231$ & —\\
$20000$ & — & $+0.0148$ & — & $-0.0208$ & —
\end{tabular}\end{center}

Einer bestimmten Höhe entspricht also nach \textsc{Dalton}s Hypothese ein höherer Barometerstand als nach der gewöhnlichen Theorie. Herr \textsc{Benzenberg} nimmt dagegen einen niedrigeren an. Entsprechend ergibt sich aus einem bestimmten Barometerstand nach jener Hypothese eine größere Höhe, während seine Rechnung eine kleinere ergibt. Für den Monte Gregorio gibt er für diesen Unterschied $-16$ Fuß an. Richtig sind $+2$ Fuß. Bei kleineren Höhen ist der Unterschied sehr nahe proportional zum Quadrat der Höhe. Das ließ sich auch durch eine naheliegende Überlegung leicht \textit{a priori} voraussehen, die wir hier jedoch der Kürze halber nicht weiter ausführen. Die Unterschiede des Herrn \textsc{Benzenberg} sind dagegen bei kleinen Höhen nahezu proportional zu diesen selbst. Schon das genügte, um ihre Unrichtigkeit zu erkennen. Im Übrigen ist die obige numerische Rechnung nur für trockene Luft ausgeführt. Die Berücksichtigung des Wasserdampfs würde die relativen Unterschiede nur sehr wenig ändern.

Wir fügen dieser Darstellung noch einige Bemerkungen hinzu.

I.\quad Unser Ergebnis besagt, dass der Unterschied zwischen der Barometerhöhe nach \textsc{Dalton}s Hypothese und der auf gewöhnliche Weise berechneten \textit{positiv} ist und bei mäßigen Höhen annähernd proportional zu ihren Quadraten wird. Es gilt allgemein und hängt von den angenommenen Werten der spezifischen Gewichte der einzelnen Gase, aus denen die gemischte Luft besteht, nicht ab. Es wäre also vergeblich, von anderen Werten dieser spezifischen Gewichte ein günstigeres Ergebnis zu erwarten.

II.\quad Schon 1807 hat \textsc{Tralles} richtig dargestellt, wie man die Barometerhöhen nach \textsc{Dalton}s Hypothese berechnet. Schon ein flüchtiger Blick darauf genügt, um zu erkennen, dass sein Ergebnis im Wesentlichen ganz mit unserem übereinstimmt. Man muss sich daher wundern, dass der Verfasser des einen oben erwähnten Artikels des physikalischen Wörterbuchs behauptet, \textsc{Tralles} finde fast genau dieselbe Differenz wie Herr \textsc{Benzenberg}. Tatsächlich unterscheidet sie sich sowohl im Vorzeichen als auch in der Gesetzmäßigkeit. Bei mäßigen
\SourceLeaf{596}Höhen ist sie proportional zum Quadrat der Höhe. Zur Höhe selbst ist sie nicht proportional. Vielleicht ist ein Druckfehler, der allerdings leicht als solcher zu erkennen ist, an diesem Versehen schuld. Denn im Aufsatz von \textsc{Tralles} (\textsc{Gilbert}s Annalen, Bd.\ 27, S.\ 445) steht einmal $\frac{B}{b+\beta}$ anstelle von $\frac{b+\beta}{B}$. Bei der Anwendung auf ein bestimmtes Beispiel (ebenda, unterste Zeile) steht der Bruch aber wieder richtig, ebenso ist auf der folgenden Seite der Unterschied mit dem richtigen Vorzeichen angesetzt. Noch mehr muss man sich aber wundern, dass Herr \textsc{Benzenberg} es unterließ, das Ergebnis seines als gründlicher Mathematiker bekannten Vorgängers mit seinem eigenen zu vergleichen, dem es ganz entgegengesetzt ist. Man würde in der Tat vermuten, dass Herr \textsc{Benzenberg} diesen Aufsatz gar nicht gekannt hat, wenn er ihn nicht ausdrücklich erwähnte, wenn auch nur mit der abfertigenden Bemerkung auf S.\ 15. „Herr \textsc{Tralles} hat Buchstabenrechnung verwendet. Das ist unnötig. Wenn man sich vier Barometer vorstellt, kann man es mit dem Dreisatz ausführen, und man braucht überhaupt keine Gelehrsamkeit“. Diesen Grundsatz, zu dem sich Herr \textsc{Benzenberg} bei vielen Gelegenheiten laut bekannt hat — ob immer bei den richtigen, wollen wir hier nicht untersuchen —, mag man im vorliegenden Fall immerhin gelten lassen. Unsere Darstellung mag dann selbst als Bestätigung dienen, wenn es uns gelungen ist, ihr die nötige Klarheit zu geben.

III.\quad Der Versuch, den Unterschied zwischen der barometrischen und der trigonometrischen Messung des Monte Gregorio durch \textsc{Dalton}s Hypothese zu beseitigen, ist vergeblich (nach ihr wird der Unterschied sogar noch um zwei Fuß größer). Damit steht als gesicherte Tatsache fest, dass eine der beiden Messungen oder beide nicht die Genauigkeit haben, die Herr \textsc{Benzenberg} ihnen zuschreiben zu können glaubte. Unserer Meinung nach mögen alle drei hier infrage kommenden Fehlerquellen daran beteiligt sein. Erstens die Schwankungen der gemessenen Barometerhöhen selbst. Zweitens die in der Rechnung verwendete Konstante, die Herr \textsc{Benzenberg} auf \textsc{Biot}s Wägung der atmosphärischen Luft gestützt hatte und die sich wohl viel zuverlässiger bestimmen lässt, wenn man zahlreiche sowohl barometrisch als auch trigonometrisch gemessene Berghöhen zweckmäßig heranzieht. Drittens mag auch die trigonometrische Messung des Monte Gregorio selbst zu dem Unterschied beigetragen haben, da wir dem Urteil des Herrn \textsc{Benzenberg} über ihre unübertreffliche Genauigkeit nicht ganz zustimmen können. Die Bestimmung der Ent\SourceLeaf{597}fernung zwischen der Bergspitze und dem Standpunkt am Fuß des Berges beruhte nur auf einer kurzen Basis. Ihre Länge (670 Meter) scheint zwar mit großer Sorgfalt gemessen worden zu sein (man verbrachte vier Tage damit). Der ihr gegenüberliegende Winkel (nur $6^0\;14'$) wurde aber nur aus den beiden anderen erschlossen und nicht selbst gemessen. Ein solches Verfahren erfordert selbst beim Einsatz hervorragender Instrumente stets große Vorsicht. Doch \textsc{Daubuisson}s Winkelmessinstrument, ein \textsc{Lenoir}scher Repetitionskreis von acht Zoll Durchmesser, scheint sehr mittelmäßig gewesen zu sein. Denn von den zehn Wiederholungen, aus denen die Winkelmessungen an jedem der beiden Standpunkte bestehen, liefern die einzelnen Paare einmal Unterschiede für den einfachen Winkel, die über eine Minute hinausgehen. Auch sagt \textsc{Daubuisson} nichts über die Beschaffenheit der Signale, die er als Zielpunkte benutzte. Daher lässt sich nicht beurteilen, mit welcher Schärfe sie sich einschneiden ließen und ob dabei womöglich eine ungünstige Beleuchtungsphase eintreten konnte. Ein Fehler von einer halben Minute im erschlossenen dritten Winkel würde die gemessene Höhe schon um sieben Fuß ändern. — Im Übrigen können wir es dabei belassen, denn für die gegenwärtige Frage ist es ganz gleichgültig, wie man den Unterschied erklären will. Es genügt, dass \textsc{Dalton}s Hypothese gar nichts zu seiner Erklärung beitragen kann.

%
\Needspace{22\baselineskip}\vspace{6mm}
\pdfbookmark[1]{Praktische Anleitung zur Herstellung künstlicher Magnete.}{de-fischer-magnete}
\begin{center}\small Göttingische gelehrte Anzeigen.\quad 1832.\quad September 10.\end{center}

\textit{Praktische Anleitung zur vorteilhaften Herstellung und Zusammenfügung künstlicher Magnete, besonders der Hufeisen, geraden Stäbe, Kompassnadeln und anderer Nadeln, sowie die neueste Entdeckung, wie man ihnen die höchste Anziehungskraft verleiht, für Naturforscher, Ärzte, Seefahrer, Techniker und alle anderen Arten von Metallarbeitern, von \textup{\textsc{Friedrich Fischer}}, Lehrer und praktischer Techniker. Heilbronn.\ \textup{1833.} In der Class’schen Buchhandlung.} (58 S.\ in 8°.\ Mit zwei lithografierten Tafeln.)

Unter den vielfältigen Erscheinungen der magnetischen Kraft erregt besonders das Tragen beträchtlicher Lasten durch künstliche Magnete, deren Gewicht nur einen sehr kleinen Teil des Gewichts dieser Lasten ausmacht, die Bewun\SourceLeaf{598}derung der Liebhaber. Wissenschaftlich ist es dagegen nur von untergeordnetem Interesse und wird im reichhaltigsten neueren Werk über Physik kaum mit einigen Worten erwähnt. Die Gestaltung der für diesen Zweck am besten geeigneten künstlichen Magnete in Hufeisenform gilt daher weniger als Sache der Physiker. Sie liegt eher in den Händen von Personen, die damit ihren Lebensunterhalt verdienen und bisweilen angeblich neue und eigene Methoden unter dem Siegel der Verschwiegenheit zum Kauf anbieten. Ein neuerer Fall dieser Art hat den Verfasser der vorliegenden kleinen Schrift zu eigenen Versuchen veranlasst. Es gereicht ihm zur Ehre, dass er deren Ergebnisse ohne Vorbehalt und Geheimniskrämerei veröffentlicht. Der bei weitem größte Teil der Schrift ist künstlichen Magneten in Hufeisenform gewidmet. Ihre günstigsten Proportionen, die Auswahl und Behandlung des Stahls und die anzuwendenden Streichmethoden werden verständlich beschrieben. Liebhaber können sicher sein, dass sie sich durch Befolgen der Anweisungen jederzeit solche Magnete mit sehr großem Tragvermögen verschaffen können.

Der Rezensent würde sich auf diese Empfehlung der vorliegenden Schrift beschränken, wenn ihm nicht gerade die vom Verfasser verwendeten Streichmethoden Anlass zu einigen eigenen Bemerkungen gäben. Gemeint sind mit der im Titel erwähnten neuesten Entdeckung vermutlich diese Methoden, obwohl der Verfasser selbst einräumt, dass sie auch anderweitig bekannt sein mögen. Die Bemerkungen können als eine nicht unwichtige Ergänzung von \textsc{Coulomb}s Erfahrungen mit den allen Physikern wohlbekannten Methoden von \textsc{Knight}, \textsc{Duhamel}, \textsc{Michell}, \textsc{Canton} und \textsc{Aepinus} gelten.

Zur Erregung des Magnetismus in einem herzustellenden Hufeisenmagneten verwendet der Verfasser einen bereits vorhandenen Magneten derselben Form. Sein Verfahren besteht aus zwei nacheinander auszuführenden Arbeitsgängen. In beiden streichen stets beide Pole gleichzeitig. Im ersten folgt der eine Pol des Streichmagneten dem anderen auf dessen Weg. Im zweiten dagegen wird der eine Pol auf dem einen Arm und der andere auf dem anderen von der Krümmung zum Ende geführt. Die dafür erforderliche Anordnung der Pole braucht hier nicht eigens angegeben zu werden. Vor dem zweiten Arbeitsgang rät der Verfasser außerdem, den zu bestreichenden Magneten zu erwärmen und die Arbeit bis zur Abkühlung fortzusetzen.

\SourceLeaf{599}Man sieht leicht, dass der erste Arbeitsgang mit dem von \textsc{Michell} erfundenen Doppelstrich genau übereinstimmt. Der zweite entspricht dagegen im Wesentlichen \textsc{Duhamel}s Verfahren. Die getrennten geraden Stäbe (oder Bündel von Stäben), die \textsc{Duhamel} zum Streichen verwendet, bieten allerdings einige Vorteile für eine stärkere Erregung, die man bei Verwendung eines einzigen Hufeisenmagneten einbüßt (besonders weil man dann nicht in der Mitte der Krümmung beginnen kann). Da nun \textsc{Canton}s Methode bekanntlich lediglich die Methoden von \textsc{Michell} und \textsc{Duhamel} verbindet, ist das Verfahren des Verfassers im Wesentlichen das \textsc{Canton}sche mit den Änderungen, die der Einsatz eines hufeisenförmigen Streichmagneten von selbst mit sich bringt. Wirklich neu ist daher nur das vorherige Erwärmen, dessen Wirksamkeit allerdings wohl erst noch weiter bestätigt werden muss. Der Rezensent hat bei einigen eigenen Versuchen überhaupt keine besondere Wirkung davon festgestellt.

Besonders zu beachten ist hier nun, dass die Physiker dem Beispiel \textsc{Coulomb}s folgen und die Methode von \textsc{Canton} überhaupt nicht als Verbesserung gelten lassen. Nach dem Urteil jenes berühmten Physikers bestimmt stets allein die zuletzt angewandte Methode die Intensität des erregten Magnetismus. \textsc{Michell}s Streichart voranzustellen wäre daher ganz überflüssig. Andererseits geht aus den Äußerungen unseres Verfassers hervor, dass er die Verbindung seiner beiden Arbeitsgänge für wesentlich hält. Der Rezensent erkennt gerne an, dass diese Äußerungen, die von unprätentiöser Wahrheitsliebe zeugen, ihn zuerst dazu veranlasst haben, an der Allgemeingültigkeit des Grundsatzes zu zweifeln, auf dem \textsc{Coulomb}s Urteil beruht. Sehr viele Versuche mit besonderen, höchste Genauigkeit gewährenden Prüfmitteln, die an anderer Stelle beschrieben werden sollen, haben diesen Zweifel vollständig gerechtfertigt.

Bekanntlich ist die Verbesserung von \textsc{Michell}s Streichmethode, die wir \textsc{Aepinus} verdanken, am wirksamsten. Bei etwas dickeren Stahlstücken bleibt jede andere Methode, auch die \textsc{Duhamel}sche, weit hinter ihr zurück. \textsc{Coulomb}s Versuche haben dies außer Zweifel gestellt. Deshalb verwenden die Physiker zur stärkstmöglichen Magnetisierung solcher Stahlstücke ausschließlich die Methode von \textsc{Aepinus}. Bemerkenswert und nach den bisher ange\SourceLeaf{600}nommenen Voraussetzungen unerwartet ist daher das Ergebnis, das die erwähnten Versuche des Rezensenten übereinstimmend erbracht haben. Die nach der Methode von \textsc{Aepinus} so stark wie möglich magnetisierten Stahlstücke gewinnen immer noch beträchtlich an Kraft, wenn man sie \textit{nachher} wiederholt nach \textsc{Duhamel}s Verfahren streicht, obwohl dieses für sich allein nur eine beträchtlich geringere Kraft erzeugen kann als die Methode von \textsc{Aepinus}. Der Rezensent begnügt sich hier damit, diese Tatsache mitzuteilen, und unternimmt keinen Erklärungsversuch, der im Übrigen recht naheläge. Diese Erfahrungen wurden zwar unmittelbar nur bei der Magnetisierung gerader Stäbe gemacht. Es besteht aber kein Zweifel, dass die Verbindung der Methoden von \textsc{Aepinus} und \textsc{Duhamel} auch bei hufeisenförmigen Lamellen den stärkstmöglichen Magnetismus hervorrufen muss. Will man diese Verbindung bequem in unveränderter Form anwenden, sind allerdings einige besondere Vorkehrungen nötig. Wer sie nicht treffen möchte oder keine geeigneten geraden Stäbe zur Hand hat, erhält auch bei etwas dickeren Lamellen immer noch eine sehr große Stärke, wenn er nach der Anweisung des Verfassers einen hufeisenförmigen Streichmagneten verwendet. Die Stärke bleibt unter dem erreichbaren Höchstwert. Der Magnet lässt sich dabei sehr bequem handhaben.

Was der Verfasser über die Magnetisierung gerader Stäbe sagt, beschränkt sich auf die Handgriffe, die man ausführen muss, wenn man sie mit einem Hufeisenmagneten bestreichen will. Dadurch erhält man zwar eine große Stärke, doch die oben erwähnte Abfolge der Methoden von \textsc{Aepinus} und \textsc{Duhamel} ergibt eine noch größere und lässt auch an Bequemlichkeit nichts zu wünschen übrig.

Der Verfasser empfiehlt, magnetisierte gerade Stäbe zur Aufbewahrung mit den gleichnamigen Polen aufeinanderzulegen. Das ist völlig abzulehnen, wenn sie möglichst viel von ihrer Kraft behalten sollen. Am besten legt man sie paarweise in geringem Abstand so nebeneinander, dass ungleichnamige Pole einander benachbart sind, und legt Anker aus ganz weichem Eisen von geeigneter Länge daran.

%
\SourceLeaf{601}\Needspace{22\baselineskip}\vspace{6mm}
\pdfbookmark[1]{Resultate aus dem Beobachtungen des magnetischen Vereins im Jahre 1836.}{de-resultate-1836-anzeige}
\begin{center}\small Gottingische gelehrte Anzeigen.\quad 1837.\quad Juni 29.\end{center}

\textit{Resultate aus den Beobachtungen des magnetischen Vereins im Jahr \textup{1836.} Herausgegeben von \textup{\textsc{Carl Friedrich Gauss}} und \textup{\textsc{Wilhelm Weber}}. Göttingen \textup{1838.} Im Verlag der Dieterichschen Buchhandlung.} (124 Seiten in 8°, dazu 10 Steindrucktafeln.)

Der Titel dieses Werks bezeichnet nur einen Teil seines Inhalts, nämlich denjenigen, der den unmittelbaren Anlass dazu gegeben hat. Von dem Verein, der sich seit mehreren Jahren gebildet hat, um einige der interessantesten Erscheinungen des Erdmagnetismus zu bestimmten vereinbarten Terminen gleichzeitig zu beobachten, war in diesen Blättern schon mehrmals die Rede (1834.\ Aug.\ 9. und 1835.\ März 7.\ [S.\ 518, 529 d.\ B.]). Es ist daher unnötig, Bekanntes hier zu wiederholen. An diesem Verein nimmt bereits eine große Zahl von Orten innerhalb und außerhalb Deutschlands teil, und die Zahl nimmt weiter zu. Die Mitteilung der immer reichhaltiger werdenden Ergebnisse konnte nicht länger auf den privaten Austausch durch Briefwechsel beschränkt bleiben. Für die unmittelbar Beteiligten war die Veröffentlichung im Druck zu einem Bedürfnis geworden. Sie war auch nötig, damit die Ergebnisse zum Gemeingut aller werden können, die sich für die Naturwissenschaften interessieren. Zugleich bietet die Herausgabe die beste Gelegenheit, in besonderen kleineren und größeren Aufsätzen, die mit ihr verbunden werden, nach und nach verschiedene Gegenstände zur Sprache zu bringen. Dazu gehört, was mit dem unmittelbaren Gegenstand direkt zusammenhängt oder indirekt, wie die Instrumente, ihre Berichtigung und Handhabung. aber auch anderes, was in irgendeiner Weise zu einer strengeren wissenschaftlichen Begründung der Lehre vom Magnetismus und Galvanismus beitragen kann.

Die vorliegende erste Lieferung enthält die grafischen Darstellungen der Beobachtungen der magnetischen Variation von sechs Terminen auf ebenso vielen Steindrucktafeln, insgesamt 46 Kurven aus vierzehn verschiedenen Beobachtungsorten, sowie für die letzten drei Termine die Beobachtungen selbst in Zahlen. Den größeren Teil des Werks machen aber außer einer historischen Einleitung
\SourceLeaf{602}die folgenden Aufsätze aus. I. Bemerkungen zur Einrichtung magnetischer Observatorien und Beschreibung der darin aufzustellenden Instrumente. Viele Leser wird es freuen, dass dabei auch die Kosten und Preise angegeben sind. II. Das bei den Beobachtungsterminen anzuwendende Verfahren. III. Auszug aus dreijährigen Beobachtungen der magnetischen Deklination in Göttingen. IV. Beschreibung eines kleinen Apparats für Reisende zur Messung der Intensität des Erdmagnetismus nach absolutem Maß. V. Erläuterungen zu den (hier mitgelieferten) Terminszeichnungen und den Beobachtungszahlen.

Die übrigen vier Steindrucktafeln zeigen einen Lageplan des Göttinger magnetischen Observatoriums, eine perspektivische Darstellung des Beobachtungssaals und der darin aufgestellten Instrumente, seinen Grundriss und genaue Abbildungen aller einzelnen Teile des Magnetometers.

%
\Needspace{20\baselineskip}\vspace{6mm}
\pdfbookmark[1]{Die neue Einrichtung des Marburger mathematisch-physikalischen Instituts.}{de-gerling-institut-1842}
\begin{center}\small Göttingische gelehrte Anzeigen.\quad 1842.\quad April 4.\end{center}

Professor \textsc{Gerling} in Marburg, Korrespondent der königlichen Sozietät, hat Hofrat \textsc{Gauss} einen Brief mit einem Bericht über
\begin{center}\textit{die neue Einrichtung des dortigen mathematisch-physikalischen Instituts}\end{center}
geschrieben. Wir geben daraus hier umso lieber einen Auszug, als bei der Einrichtung sowohl auf die gewöhnlichen Bedürfnisse des Unterrichts als auch auf die Wissenschaft selbst Rücksicht genommen wurde und die Räumlichkeiten mehrere Besonderheiten aufweisen.

Das Institut befindet sich seit vergangenem Herbst in einem Staatsgebäude, das auf Befehl Seiner Hoheit des Kurprinzen und Mitregenten umgebaut und der Universität überlassen wurde, dem sogenannten Dörnberger Hof. Das zweite Stockwerk enthält außer dem Hörsaal vier helle Säle, ein kleineres Zimmer, das für optische Versuche verdunkelt werden kann, und noch zwei eigene Arbeitszimmer. Die Instrumente sind mit so viel Platz aufgestellt, dass jedes unmittelbar an seinem Platz benutzt werden kann, ohne den gleichzeitigen Gebrauch der anderen zu verhindern oder zu
\SourceLeaf{603}stören, und dass Studierende mit entsprechender Neigung und ausreichender Vorbereitung bequem eigene Übungen ausführen können. Das Institut besitzt übrigens bereits eine reichhaltige Ausstattung mit physikalischen Geräten, die jedes Jahr weiter vervollständigt und erweitert wird. Bei geöffneten Zwischentüren bietet diese Zimmerreihe eine freie gerade Linie von 150 Fuß Länge, ein in der Tat sehr wertvoller Vorteil für mancherlei Zwecke.

Die Dienstwohnung des Direktors befindet sich im dritten Stockwerk. Das Institut hat auch eine eigene Werkstatt und Schmiede, die im Erdgeschoss untergebracht sind.

Für Versuche, die im Freien angestellt werden müssen, gibt es sowohl in der Umgebung des Gebäudes als auch auf der Plattform eines auf Fels gegründeten und unmittelbar mit dem Gebäude verbundenen Turms hinreichend Gelegenheit. Der Turm bietet zugleich ein für manche physikalische Arbeiten überaus wertvolles Hilfsmittel, nämlich eine freie Fallhöhe von etwa 80 Fuß. Um sie zu erreichen, wurden in den Fußböden der drei Stockwerke des Turms und im Boden über dem Keller (einem ehemaligen Verlies) quadratische Öffnungen angebracht. Auf der oberen Plattform, zu der vom Hausdach aus eine Wendeltreppe führt, befindet sich außerdem ein achteckiger Pavillon von 15 Fuß Durchmesser, in dessen Fußboden eine ähnliche Öffnung ist. die je nach Umständen mit einer Falltür abgedeckt oder mit einer Galerie umgeben werden kann. Im Turm findet sich auch eine sehr feste, beinahe 20 Fuß hohe Mauer, die bei manchen Gelegenheiten wichtige Vorteile bieten kann.

Im Zusammenhang mit dieser Einrichtung wurde auch ein Bedarf gedeckt, der an einer Universität ohne Sternwarte besonders spürbar ist. Dort konnten zum Beispiel die heute für so viele physikalische Arbeiten unentbehrlichen Zeitbestimmungen bisher immer nur durch die zeitraubende Methode korrespondierender Sonnenhöhen gewonnen werden. Dazu brauchte man nur die Türen und Fenster des Pavillons passend einzurichten, um ihn für alle erforderlichen Beobachtungen mit den beweglichen astronomischen Instrumenten nutzbar zu machen, die das Institut zum Teil schon lange besaß. Ein tragbares Passageninstrument von \textsc{Ertel} hat zum Beispiel von seinem gewöhnlichen Standort aus einen völlig freien Bewegungsbereich, im Meridian von Horizont zu Horizont und im ersten Vertikal vom westlichen Horizont bis zu einer östlichen Zenitdistanz von etwa 11 Grad. Die Lage dieses Platzes
\SourceLeaf{604}wurde durch die von Professor \textsc{Gerling} ausgeführte und an die hannoversche Gradmessung angeschlossene trigonometrische Vermessung des Kurfürstentums bestimmt. Ihrer ausführlichen Veröffentlichung sehen wir mit Spannung entgegen. Die Breite beträgt $50^0\;48'\;46''9$, die Länge von Ferro $26^0\;26'\;2''3$.

Schließlich ist noch eine Einrichtung zu erwähnen, die als wesentlich für die Vollendung des ganzen Plans galt. So ausgezeichnet sich das Hauptgebäude auch für alle übrigen Zwecke eignete, hatte es doch den Nachteil, dass es sich verhältnismäßig am wenigsten für meteorologische Beobachtungen nutzen ließ, da es vom erheblich höheren Schlossberg überragt wird. Außerdem ist es für mancherlei Zwecke sehr wünschenswert, zwei ziemlich weit voneinander entfernte und doch gegenseitig erreichbare Räumlichkeiten zur Verfügung zu haben. Diesem doppelten Bedürfnis half man ab, indem ein vorhandenes altes Türmchen auf dem höchsten Punkt des Schlossbergs, in gerader Linie 1900 Fuß entfernt und etwa 100 Fuß höher gelegen, zu einem meteorologischen Turm ausgebaut wurde. So kann unter anderem abseits der Stadt und damit unter Ausschluss jeder denkbaren Gefahr ein Blitzableiter für Beobachtungen eingerichtet werden. Damit ist auch die Möglichkeit gegeben, dort demnächst zum Beispiel Versuche zur magnetischen Telegraphie anzustellen.

%
\clearpage
\SourceLeaf{605}\pdfbookmark[0]{Handschriftlicher Nachlass.}{de-handschriftlicher-nachlass}\hypertarget{de-handschriftlicher-nachlass}{}\zlabel{de-handschriftlicher-nachlass}
\thispagestyle{empty}
\vspace*{35mm}
\begin{center}
{\large HANDSCHRIFTLICHER}\par\vspace{20mm}
{\LARGE NACHLASS.}
\end{center}
\clearpage
\SourceLeaf{607}\fancyhead[L]{\small HANDSCHRIFTLICHER NACHLASS.}
\pdfbookmark[1]{Zur mathematischen Theorie der elektrodynamischen Wirkungen.}{de-electrodynamische-wirkungen}
\begin{center}
{\large ZUR MATHEMATISCHEN THEORIE}\par\vspace{3mm}
{\large DER ELEKTRODYNAMISCHEN WIRKUNGEN.}
\end{center}
\begin{center}[1.]\end{center}
Das allgemeine Grundgesetz für die \textit{Intensität in den einzelnen Teilen eines galvanischen Stromsystems} lässt sich auf folgende Auffassung zurückführen.

Man braucht nur Drähte gleicher Dicke zu betrachten, da man sich bei ungleicher Dicke mit der Anzahl der Drähte behelfen kann. Wäre etwa ein Draht in einem Teil $=2$, in einem anderen $=3$ dick, so könnte man dafür das System
\begin{center}\resizebox{.62\linewidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (1254,184);
\begin{pgfinterruptboundingbox}
\draw[line width=2bp] (30,65) -- (43,65);
\draw[line width=2bp] (396,65) -- (407,65);
\draw[line width=2bp] (422,65) -- (440,65);
\draw[line width=2bp] (477,65) -- (493,65);
\draw[line width=2bp] (498,65) -- (517,65);
\draw[line width=2bp] (30,118) -- (48,118);
\draw[line width=2bp] (61,118) -- (80,118);
\draw[line width=2bp] (88,118) -- (110,118);
\draw[line width=2bp] (134,118) -- (168,118);
\draw[line width=2bp] (174,118) -- (202,118);
\draw[line width=2bp] (218,118) -- (243,118);
\draw[line width=2bp] (257,118) -- (270,118);
\draw[line width=2bp] (280,118) -- (535,118);
\draw[line width=3bp] (566,37) -- (585,37);
\draw[line width=3bp] (630,37) -- (1217,38);
\draw[line width=3bp] (569,93) -- (1221,94);
\draw[line width=3bp] (550,150) -- (1221,151);
\draw[line width=2.1bp,dash pattern=on 9bp off 6bp] (550,39) -- (550,145);
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}\end{center}
einsetzen.

Es geht also um die Intensität an jeder Stelle eines Systems von Linien, die wie hier zu einem Netz verbunden sind.
\begin{center}\resizebox{.63\linewidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (1170,421);
\begin{pgfinterruptboundingbox}
\draw[line width=2.2bp] (262,367) -- (58,208) -- (260,60) -- (407,210) -- (262,367);
\draw[line width=2.2bp] (260,60) -- (262,367);
\draw[line width=2.2bp] (260,60) -- (1104,206) -- (407,210);
\draw[line width=2.2bp] (262,367) -- (706,339) -- (1104,206);
\draw[line width=4bp] (691,307) -- (707,369);
\draw[line width=4bp] (701,305) -- (718,365);
\node[inner sep=0pt,outer sep=0pt] at (259,390) {\scalebox{3.9}{\ensuremath{1}}};
\node[inner sep=0pt,outer sep=0pt] at (37,206) {\scalebox{3.9}{\ensuremath{2}}};
\node[inner sep=0pt,outer sep=0pt] at (258,39) {\scalebox{3.9}{\ensuremath{3}}};
\node[inner sep=0pt,outer sep=0pt] at (416,187) {\scalebox{3.9}{\ensuremath{4}}};
\node[inner sep=0pt,outer sep=0pt] at (1122,201) {\scalebox{3.9}{\ensuremath{5}}};
\node[inner sep=0pt,outer sep=0pt] at (736,355) {\scalebox{3.9}{\ensuremath{0}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}\end{center}
Statt aller dieser Stellen braucht man nur die Punkte zu betrachten, an denen mehr als 2 Linien zusammentreffen, sowie die Kraftsitze. Für jeden Punkt des Systems hat die Intensität \textit{einen} Wert, für die Kraftsitze hat sie \textit{zwei}.

\SourceLeaf{608}Das allgemeine Grundgesetz lautet nun so. Sei $A$ ein beliebiger Punkt, seien $A',\ A'',\ A'''\,.\,.$ Punkte, die jeweils mit $A$ einfach verbunden sind, und gebe es keinen Punkt $B$, für den weder $AB$ ein Teil einer der Verbindungen $AA',\ AA'',\ AA'''\,.\,.$ ist noch der umgekehrte Fall vorliegt. Dann hat man für jeden Punkt etwas einer Höhe Analoges anzunehmen, also $a$ im Punkt $A$, $a'$ im Punkt $A'$ und so weiter. Dann gilt stets
\[
0=\frac{a'-a}{AA'}+\frac{a''-a}{AA''}+\frac{a'''-a}{AA'''}+\,.\,.
\]
und die einzelnen Glieder dieser Summe geben stets die Stromintensität in den einzelnen Teilen an.

\vspace{3mm}
Die obige Aufgabe lässt sich allgemein wie folgt lösen. Seien $A^0,\ A^{n+1}$ die beiden Pole, $A',\ A'',\ A'''$ etc.\ $A^n$ die einzelnen Knotenpunkte des Systems und $\frac{1}{f^{\alpha,\beta}}$ der gesamte Widerstand auf dem einfachen Weg von $A^\alpha$ nach $A^\beta$. Der Nenner ist also $=0$ zu setzen, wenn zwischen den Punkten eine direkte Verbindung fehlt. Man bestimme aus den Gleichungen
\[
\begin{aligned}
(f^{1,0}+f^{1,2}+f^{1,3}+\,.\,.)p'-f^{1,0}p^0-f^{1,2}p''-f^{1,3}p'''-\text{etc.}&=0\\
(f^{2,0}+f^{2,1}+f^{2,3}+\,.\,.)p''-f^{2,0}p^0-f^{2,1}p'-f^{2,3}p'''-\text{etc.}&=0\\
(f^{3,0}+f^{3,1}+f^{3,2}+\,.\,.)p'''-f^{3,0}p^0-f^{3,1}p'-f^{3,2}p''-\text{etc.}&=0
\end{aligned}
\]
und so weiter,\quad in Verbindung mit den folgenden
\[
p^0\ \text{willkürlich},\quad p^{n+1}=p^0+k,\quad k\ \text{bezeichnet die erzeugende Kraft},
\]
die Größen $p',p'',p'''\,.\,.$. Dann ist die Stromstärke zwischen $A^\alpha$ und $A^\beta$
\[
=f^{\alpha,\beta}(p^\beta-p^\alpha)
\]

\vspace{3mm}
Das Grundprinzip lässt sich noch einfacher so darstellen.

An jedem Punkt herrscht ein \textit{bestimmter} Druck, sobald sein Wert an \textit{einem} Punkt willkürlich festgelegt ist. Zwei Sätze genügen dann, um alles in Gleichungen auszudrücken.

I.\quad Seien $A,\ B$ zwei Punkte, zwischen denen kein Knotenpunkt liegt, $P$ die Summe der Kräfte zwischen diesen Punkten, in Richtung von $A$ nach $B$ gerechnet, $\rho$ der Gesamtwiderstand zwischen diesen Punkten und $a,\ b$ die Druckwerte für diese Punkte. Dann ist $\frac{a-b+P}{\rho}=$ Intensität des Stroms in Richtung von $A$ nach $B$.

\SourceLeaf{609}II.\quad Die Summe der Intensitäten aller Ströme, von einem Punkt aus gerechnet (mehr als zwei an einem Knotenpunkt), ist $=0$.

\begin{center}[2.]\end{center}
Im Schema seien $a,b,c,d,e,f$ die Widerstände in den bezeichneten Abschnitten. Die Stromquelle liege in $a$. Ferner sei
\begin{center}\resizebox{.28\linewidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (588,535);
\begin{pgfinterruptboundingbox}
\draw[line width=3bp] (321,38) .. controls (448.60,38) and (553,142.40) .. (553,270) .. controls (553,397.60) and (448.60,502) .. (321,502) .. controls (193.40,502) and (89,397.60) .. (89,270) .. controls (89,142.40) and (193.40,38) .. (321,38);
\draw[line width=2.5bp] (216,64) -- (320,266);
\draw[line width=2.5bp] (325,267) -- (553,273);
\draw[line width=2.5bp] (317,275) -- (189,452);
\draw[line width=2.5bp] (72,263) -- (109,265);
\draw[line width=2.2bp] (49,345) .. controls (29,284) and (40,210) .. (62,155);
\draw[line width=2.2bp] (47,178) -- (62,155) -- (60,185);
\node[inner sep=0pt,outer sep=0pt] at (55,261) {\scalebox{3.8}{\ensuremath{\mathrm{a}}}};
\node[inner sep=0pt,outer sep=0pt] at (460,56) {\scalebox{3.8}{\ensuremath{\mathrm{b}}}};
\node[inner sep=0pt,outer sep=0pt] at (275,147) {\scalebox{3.8}{\ensuremath{\mathrm{o}}}};
\node[inner sep=0pt,outer sep=0pt] at (467,473) {\scalebox{3.8}{\ensuremath{\mathrm{d}}}};
\node[inner sep=0pt,outer sep=0pt] at (262,375) {\scalebox{3.8}{\ensuremath{\mathrm{e}}}};
\node[inner sep=0pt,outer sep=0pt] at (430,248) {\scalebox{3.8}{\ensuremath{\mathrm{f}}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}\end{center}
\[
\begin{aligned}
(b+c)(d+e)+f(b+d+c+e)&=p\\
bcde\left(\frac{1}{b}+\frac{1}{c}+\frac{1}{d}+\frac{1}{e}\right)+f(b+d)(c+e)&=q
\end{aligned}
\]
Dann ist der Gesamtwiderstand des Systems ohne den Abschnitt $a$
\[
=\frac{q}{p}
\]
und die Intensität ist
\[
\begin{aligned}
A&=\frac{(b+c)(d+e)+f(b+c+d+e)}{ap+q}=\frac{p}{ap+q}\\[4pt]
B&=\frac{cd+ce+cf+ef}{ap+q}\\[4pt]
C&=\frac{bd+be+bf+df}{ap+q}\\[4pt]
D&=\frac{be+ce+cf+ef}{ap+q}\\[4pt]
E&=\frac{bd+cd+bf+df}{ap+q}\\[4pt]
F&=\frac{be-cd}{ap+q}
\end{aligned}
\]
Aus dem Grundprinzip folgt zugleich, dass
\[
\sum rii
\]
ein Minimum sein muss, wobei $r$ den Widerstand bezeichnet, der einem Element entspricht, und $i$ die Intensität des Stroms. Noch einfacher ausgedrückt muss
\[
\sum\varepsilon vv
\]
ein Minimum annehmen, wobei $\varepsilon$ ein Element des bewegten Fluids bezeichnet und $v$ die Geschwindigkeit.

\SourceLeaf{610}Sind 0, 1, 2 etc.\ die Knotenpunkte in einem Leitungsnetz, wobei
\begin{center}\begin{tabular}{rl}
$r^{01}$ & der Widerstand\\
$i^{01}$ & die Stromstärke von 0 nach 1\\
$p^{01}$ & die bewegende Kraft von 0 nach 1 im Verbindungsstück 01\\
$q^0$ & der Druck in 0 ist\quad und so weiter, dann gilt
\end{tabular}\end{center}
\[
\begin{aligned}
\text{I.}\quad q'-q^0&=p^{01}-i^{01}r^{01}\\
\text{II.}\quad 0&=i^{01}+i^{02}+i^{03}+\text{etc.}
\end{aligned}
\]
Daraus lassen sich, wenn alle $p$ und $r$ gegeben sind, alle $q$ und $i$ bestimmen.

Sei $\Omega=\sum pi$ über alle Kombinationen. Da aus II.
\[
\sum(q'-q^0)i^{01}=0
\]
folgt, gilt
\[
\Omega=\sum iir
\]
Betrachtet man ein zweites System von Werten, in dem die $p$ unverändert bleiben und die $r$ unendlich wenig geändert sind, so gilt
\[
\begin{aligned}
\mathrm d\Omega&=\sum ii\,\mathrm dr+2\sum ir\,\mathrm di=-\sum ii\,\mathrm dr+2\sum i\,.\,\mathrm dir\\
&=-\sum ii\,\mathrm dr-2\sum i^{01}(\mathrm dq'-\mathrm dq^0)=-\sum ii\,\mathrm dr
\end{aligned}
\]
Jede Verminderung eines $r$ bei unveränderten übrigen Werten vergrößert also $\Omega$.

\begin{center}[3.]\end{center}
Die Wirkung \textit{zweier galvanischer Stromelemente} 0, 1 \textit{aufeinander} ist nach meiner Vorstellung, die übrigens erst noch weiter geprüft werden muss, die folgende.

Seien die Koordinaten der beiden Stromelemente $x,y,z$ und $x',y',z'$, Abstand $=r$. Für die Stromelemente selbst gilt $\mathrm dx=\xi$, $\mathrm dy=\eta$, $\mathrm dz=\zeta$, $\mathrm dx'=\xi'$ etc.\ Für die Wirkung, die das zweite erfährt, gilt $\delta\xi'=X'$, $\delta\eta'=Y'$ etc.\ Daraus ergibt sich
\[
\begin{aligned}
r^3X'&=\xi\{(y'-y)\eta'+(z'-z)\zeta'\}-(x'-x)(\eta\eta'+\zeta\zeta')\\
r^3Y'&=\eta\{(z'-z)\zeta'+(x'-x)\xi'\}-(y'-y)(\zeta\zeta'+\xi\xi')\\
r^3Z'&=\zeta\{(x'-x)\xi'+(y'-y)\eta'\}-(z'-z)(\xi\xi'+\eta\eta')
\end{aligned}
\]

%
\SourceLeaf{611}\begin{center}[4.]\end{center}
Von der \textit{Geometria Situs}, die \textsc{Leibnitz} erahnte und in die nur zwei Geometer (\textsc{Euler} und \textsc{Vandermonde}) einen schwachen Einblick gewinnen durften, wissen wir nach anderthalb Jahrhunderten noch immer fast nichts und haben auch kaum etwas davon gewonnen.

Eine Hauptaufgabe im \textit{Grenzgebiet} zwischen \textit{Geometria Situs} und \textit{Geometria Magnitudinis} wird darin bestehen, die Umschlingungen zweier geschlossener oder unendlicher Linien zu zählen.

Seien $x,y,z$ die Koordinaten eines unbestimmten Punkts der ersten Linie und $x',y',z'$ die eines solchen Punkts der zweiten, und sei
\[
\int\int\frac{\begin{gathered}
(x'-x)(\mathrm dy\,\mathrm dz'-\mathrm dz\,\mathrm dy')\\
+(y'-y)(\mathrm dz\,\mathrm dx'-\mathrm dx\,\mathrm dz')\\
+(z-z')(\mathrm dx\,\mathrm dy'-\mathrm dy\,\mathrm dx')
\end{gathered}}{[(x'-x)^2+(y'-y)^2+(z'-z)^2]^{\frac{3}{2}}}=V
\]
Dann ergibt dieses Integral, über beide Linien erstreckt, den Wert
\[
=4m\pi
\]
wobei $m$ die Anzahl der Umschlingungen ist.

Der Wert ist wechselseitig, das heißt, er bleibt beim Vertauschen der beiden Linien gleich.\quad 1833.\ Jan.\ 22.

\begin{center}[5.]\par\medskip\textit{Gesetz des galvanischen Stroms:}\end{center}
1.\quad Positiv ist der Strom, der an der Kontaktstelle mit dem Wasser in der Richtung Zink, Wasser, Kupfer fließt.

2.\quad Sei $RR'$ ein Stromelement, in dem der positive Strom von $R$ nach $R'$ fließt, und sei $P$ ein Punkt, in dem sich ein Element positiven nördlichen magnetischen Fluids befindet.

Das Stromelement $RR'=\mu$ übt dann auf $P$ eine Kraft von der Stärke
\[
=\frac{\mu\,.\,\sin R'RP}{(RR')^2}
\]
aus. Ihre Richtung $PQ$ steht senkrecht auf der Ebene durch $P,R,R'$ und weist nach unten, sofern $P$ rechts von $RR'$ oder $R'$ rechts von $PR$ liegt.
\par
\SourceLeaf{612}
3.\quad Der Wirkung eines geschlossenen Stroms $RR'R''R$ kann man auf folgende Weise eine magnetische Wirkung gleichsetzen. Es begrenze $RR'R''R$ eine beliebige Fläche, auf der man sich nördlichen Magnetismus in beliebiger Verteilung mit der Dichte $=\delta$ ausgebreitet denkt. An jeder Stelle der Fläche errichte man eine unendlich kleine Normale, die direkt proportional zur Intensität des Stroms und umgekehrt proportional zu $\delta$ ist. Sie sei nach oben oder nach unten gerichtet, je nachdem der Strom die Fläche beim Umlauf rechts oder links hat. Die Endpunkte dieser Normalen liegen auf einer zweiten Fläche. Auf dieser Fläche und ihren Teilen breite man genau so viel südlichen Magnetismus aus, wie sich auf der anderen Fläche und ihren entsprechenden Teilen befindet. Diese beiden magnetischen Flächen sind für jeden außerhalb von ihnen liegenden Punkt jenem galvanischen Strom äquivalent.

%
\begin{center}[6.]\par\medskip\textit{Zur mathematischen Theorie der elektrodynamischen Wirkungen.}\end{center}
1.\quad Die gegenseitige Wirkung zweier Stromelemente $\mathrm ds,\mathrm ds'$ aufeinander, wobei $i,i'$ die Intensitäten der Ströme bezeichnen, drückt \textsc{Ampère} durch die Formel
\[
ii'(\sin\theta\sin\theta'\cos\omega+k\cos\theta\cos\theta')r^n\mathrm ds\,.\,\mathrm ds'
\]
aus. Dabei setzt er voraus, dass sie entlang der verbindenden Geraden stattfindet. Positive Zeichen stehen für Anziehung, negative für Abstoßung. Hier bezeichnet $r$ den Abstand der Elemente voneinander, $\theta$ und $\theta'$ die Winkel der Elemente $\mathrm ds,\mathrm ds'$ mit $r$, wobei diese Linie in beiden Fällen in derselben Richtung genommen wird, und schließlich $\omega$ den Winkel zwischen den Ebenen durch $r$ und $\mathrm ds$ einerseits und $r$ und $\mathrm ds'$ andererseits. Aus seinen Versuchen schloss \textsc{Ampère}, dass man $n=-2$, $k=-\frac{1}{2}$ setzen muss. Die gegenseitige Anziehung wird also durch
\[
\frac{ii'(\sin\theta\sin\theta'\cos\omega-\frac{1}{2}\cos\theta\cos\theta')\mathrm ds\,.\,\mathrm ds'}{rr}
\]
gemessen. Ein negativer Wert dieses Ausdrucks bedeutet Abstoßung.

2.\quad Wir bezeichnen außerdem mit $a,a'$ die gesamten Stromlängen, mit $\rho$ die Quadratwurzel aus $r$, mit $x,y,z$ die Koordinaten eines beliebigen Punkts in $s$, mit $x',y',z'$ die Koordinaten eines beliebigen Punkts in $s'$ und mit $\varepsilon$ den
\SourceLeaf{613}Winkel, den zwei Stromelemente $\mathrm ds,\mathrm ds'$ miteinander bilden. Partielle Differentiationen nach $s$ und $s'$ unterscheiden wir durch die Zeichen $\mathrm d,\mathrm d'$, partielle Integrationen entsprechend durch die Zeichen $\int,\int'$. Wir haben
\[
\begin{gathered}
\mathrm dr=2\rho\,\mathrm d\rho=\cos\theta\,.\,\mathrm ds,\qquad \mathrm d'r=2\rho\,\mathrm d'\rho=-\cos\theta'\,.\,\mathrm ds'\\
\rho^4=(x'-x)^2+(y'-y)^2+(z'-z)^2\\
2\rho^3\mathrm d\rho=-(x'-x)\mathrm dx-(y'-y)\mathrm dy-(z'-z)\mathrm dz\\
\begin{aligned}
6\rho\rho\,\mathrm d\rho\,.\,\mathrm d'\rho+2\rho^3\mathrm d\mathrm d'\rho
&=-\mathrm dx\,.\,\mathrm d'x'-\mathrm dy\,.\,\mathrm d'y'-\mathrm dz\,.\,\mathrm d'z'\\
&=-\cos\varepsilon\,.\,\mathrm ds\,.\,\mathrm ds'\\
2\rho^3\mathrm d\mathrm d'\rho&=(-\cos\varepsilon+\tfrac{3}{2}\cos\theta\,.\,\cos\theta')\mathrm ds\,.\,\mathrm ds'\\
&=-(\sin\theta\sin\theta'\,.\,\cos\omega-\tfrac{1}{2}\cos\theta\,.\,\cos\theta')\mathrm ds\,.\,\mathrm ds'
\end{aligned}
\end{gathered}
\]
Der obige \textsc{Ampère}sche Ausdruck nimmt also folgende Form an
\[
-\frac{2ii'\mathrm d\mathrm d'\rho}{\rho}
\]

3.\quad Mit dem vorangestellten Zeichen $\delta$ bezeichnen wir die unendlich kleinen Variationen einer Größe, soweit diese von unendlich kleinen virtuellen Ortsänderungen der Punkte der Leiter $s,s'$ abhängen. Virtuelle Ortsänderungen sind alle willkürlich gedachten Ortsänderungen, die mit den Bedingungen vereinbar sind, die sich aus der Beschaffenheit der Leiter und ihren äußeren Verhältnissen ergeben.

4.\quad Die gesamte Wirkung der Ströme aufeinander ist als bekannt anzusehen, wenn man andere Kräfte angeben kann, die auf endlich oder unendlich viele einzelne Punkte der Ströme wirken und ihnen in dem Sinne äquivalent sind, dass die entgegengesetzten Kräfte ihnen das Gleichgewicht halten. Sei $W$ die Summe dieser letzteren Kräfte, jeweils mit ihren virtuellen Bewegungen multipliziert. Nach dem Prinzip der virtuellen Bewegungen muss dann
\[
W+\int\int'\delta r\,.\,\frac{2ii'\mathrm d\mathrm d'\rho}{\rho}=W+4ii'\int\int'\mathrm d\mathrm d'\rho\,.\,\delta\rho
\]
$=0$ sein oder wenigstens keinen positiven Wert annehmen können, und zwar für jedes System virtueller Bewegungen der Leiter, das mit den gegebenen Bedingungen vereinbar ist. Für sich allein halten die Stromkräfte die Leiter dagegen im Gleichgewicht, wenn $\int\int'\delta\rho\frac{\mathrm d\mathrm d'\rho}{\rho}$ für alle virtuellen Bewegungen $=0$ oder negativ ist. Die Integrationen sind hier von $s=0$ bis $s=a$ und von $s'=0$ bis $s'=a'$ auszuführen.

\SourceLeaf{614}5.\quad Um die Natur dieses Integrals zu verstehen, entwickeln wir die Variation von $\int\int'\mathrm d\rho\,.\,\mathrm d'\rho$. Wir haben
\[
\begin{aligned}
\delta\int\int'\mathrm d\rho\,.\,\mathrm d'\rho&=\int\int'\delta(\mathrm d\rho\,.\,\mathrm d'\rho)\\
&=\int\int'\delta\mathrm d\rho\,.\,\mathrm d'\rho+\int\int'\delta\mathrm d'\rho\,.\,\mathrm d\rho
\end{aligned}
\]
Nun gilt aber
\[
\mathrm d\int'\mathrm d'\rho\delta\rho=\int'\mathrm d\delta\rho\,.\,\mathrm d'\rho+\int'\delta\rho\,.\,\mathrm d\mathrm d'\rho
\]
oder, wenn man von $s=0$ bis $s=a$ integriert und die Werte von $\int'\mathrm d'\rho\,.\,\delta\rho$ für $s=0$ und $s=a$ mit $F',G'$ bezeichnet,
\[
-F'+G'=\int\int'\mathrm d\delta\rho\,.\,\mathrm d'\rho+\int\int'\delta\rho\,.\,\mathrm d\mathrm d'\rho
\]
und ebenso, wenn man die Werte von $\int\mathrm d\rho\,.\,\delta\rho$ für $s'=0$ und $s'=a'$ mit $F,G$ bezeichnet,
\[
-F+G=\int\int'\mathrm d'\delta\rho\,.\,\mathrm d\rho+\int\int'\delta\rho\,.\,\mathrm d\mathrm d'\rho
\]
Folglich
\[
\begin{aligned}
-F-F'+G+G'&=\int\int'\mathrm d\delta\rho\,.\,\mathrm d'\rho+\int\int'\mathrm d'\delta\rho\,.\,\mathrm d\rho\\
&\qquad+2\int\int'\delta\rho\,.\,\mathrm d\mathrm d'\rho\\
&=\delta\int\int'\mathrm d\rho\,.\,\mathrm d'\rho+2\int\int'\delta\rho\,.\,\mathrm d\mathrm d'\rho
\end{aligned}
\]

Das virtuelle Moment der gegenseitigen Einwirkung der Stromabschnitte $s,s'$ aufeinander ist also
\[
\begin{aligned}
V=4ii'\int\int'\mathrm d\mathrm d'\rho\,.\,\delta\rho&=-2ii'\delta\int\int'\mathrm d\rho\,.\,\mathrm d'\rho\\
&\qquad+2ii'(G+G'-F-F')
\end{aligned}
\]

6.\quad Ein Strom übt eine stromerzeugende oder elektromotorische Kraft nur aus, wenn er entsteht oder sich bewegt. Die elektromotorische Kraft eines Stromelements $i\,\mathrm ds$ wirkt in jedem Punkt mit einer Stärke, die zur Entfernung $r$ umgekehrt und zum auf diese Linie projizierten Stromelement direkt proportional ist. Sie wirkt entlang der Linie $r$ selbst, aber stets in entgegengesetzter Richtung. Daraus folgt leicht, dass sich das virtuelle Moment der elektromotorischen Kraft des Elements $i\,\mathrm ds$ auf zwei Arten ausdrücken lässt.
\[
+\frac{i\,\mathrm ds}{r}\,.\,\frac{\mathrm dr}{\mathrm ds}\,.\,\delta r
\]
oder auch
\SourceLeaf{615}\[
4i\,\mathrm d\rho\,.\,\delta\rho
\]

Im Leiterelement $\mathrm ds'$ ist die elektromotorische Kraft des Stromelements $i\,\mathrm ds$ also
\[
=4i\,\mathrm d\rho\,.\,\frac{\mathrm d\rho}{\mathrm ds'}\,.\,\mathrm ds'=4i\,\mathrm d\rho\,.\,\mathrm d'\rho
\]

Das Doppelintegral $4i\int\int'\mathrm d\rho\,.\,\mathrm d'\rho$ ist also die gesamte elektromotorische Kraft im Leiterabschnitt von $s'=0$ bis $s'=a'$, die der Stromabschnitt $is$ von $s=0$ bis $s=a$ ausübt. Wir bezeichnen sie mit $A$. Ferner ist das virtuelle Moment der elektromotorischen Kraft, die derselbe Stromabschnitt an einem gegebenen Punkt ausübt,
\[
=4i\int\mathrm d\rho\,.\,\delta\rho\qquad\text{von }s=0\text{ bis }s=a
\]
Ist dieses am Anfang des Leiterabschnitts $s'$ $=B$ und an dessen Ende $=C$, so gilt
\[
B=4iF,\qquad C=4iG
\]
Bezeichnen ebenso $B',C'$ die virtuellen Momente der elektromotorischen Kraft, die ein Stromabschnitt $i's'$ von $s'=0$ bis $s'=a'$ am Anfangs- und am Endpunkt von $s$ ausübt, so ist $B'=4i'F'$, $C'=4i'G'$.

Wir erhalten folglich
\[
V=-\tfrac{1}{2}i'\delta A-\tfrac{1}{2}i'B+\tfrac{1}{2}i'C-\tfrac{1}{2}iB'+\tfrac{1}{2}iC'
\]

%
\begin{center}[7.]\par\medskip\textit{Das Induktionsgesetz.}\par\medskip
{\small (Gefunden 1835. Januar 23. Morgens $7^{\mathrm u}$ vor dem Aufstehen.)}
\end{center}
I.\quad Die stromerzeugende Kraft, die an einem Punkt $P$ durch ein Leiterelement $\gamma$ hervorgebracht wird, dessen Abstand von $P$ $=r$ beträgt, ist während des Zeitelements $\mathrm dt$ die Differenz der beiden Werte von $\frac{\gamma}{r}$ zu den Zeitpunkten $t$ und $t+\mathrm dt$, geteilt durch $\mathrm dt$. Dabei ist $\gamma$ nach Größe und Richtung zu berücksichtigen. Der Ausdruck
\[
-\frac{\mathrm d\dfrac{\gamma}{r}}{\mathrm dt}
\]
stellt dies kurz und verständlich dar.

\SourceLeaf{616}II.\quad Die Stärke eines erzeugten Stroms ist
\[
=\frac{\int p\,\mathrm ds}{\theta}
\]
wobei $p$ die stromerzeugende Kraft in jedem Element $\mathrm ds$ des Leiters und $\theta$ der Gesamtwiderstand ist.

\begin{center}[8.]\end{center}
Seien $s,s'$ zwei geschlossene Leiter, $r$ der Abstand zweier Punkte in $s$ und $s'$, $r=\rho\rho$ und $\theta$ der Gesamtwiderstand in $s'$.

Es gelten die folgenden beiden Grundgesetze.

I.\quad Fließen in $s$ und $s'$ galvanische Ströme mit den Intensitäten $\varepsilon,\varepsilon'$, die als positiv gelten, wenn die Ströme die Leiter in der für deren Elemente $\mathrm ds,\mathrm ds'$ gewählten Richtung durchlaufen, so ist die abstoßende Kraft der Elemente
\[
=+\frac{\varepsilon\varepsilon'}{\rho}\,.\,\frac{\mathrm d\mathrm d\rho}{\mathrm ds\,.\,\mathrm ds'}\,.\,\mathrm ds\,.\,\mathrm ds'
\]
oder, wenn man mit $\mathrm d,\mathrm d'$ die partiellen Differentiationen in Bezug auf die beiden Ströme bezeichnet,
\[
=+\frac{\varepsilon\varepsilon'}{\rho}\,.\,\mathrm d\mathrm d'\rho
\]
Diese Kraft wirkt in Richtung der Geraden $r$.

\vspace{3mm}
II.\quad Entsteht während der sehr kurzen Zeit $\delta t$ der Strom in $s$, so tritt dabei an jedem Punkt eine stromerzeugende Kraft der oben erwähnten Art auf. Ihr Maß für das Element $\mathrm ds'$ ist
\[
=-\frac{\varepsilon\,\mathrm ds\,.\,\mathrm ds'}{\delta t\,.\,r}\cos u
\]
wobei $u$ die Neigung der Richtungen $\mathrm ds,\mathrm ds'$ gegeneinander bezeichnet.

Bezeichnet $z$ die Projektion von $r$ auf die Richtung von $\mathrm ds'$, so gilt $\mathrm ds\,.\,\cos u=\mathrm dz$, und die Formel lautet damit
\[
=-\frac{\varepsilon\,\mathrm dz}{\delta t\,.\,r}\,.\,\mathrm ds'
\]
Die gesamte von $is$ in $\mathrm ds'$ erregte stromerzeugende Kraft ist
\SourceLeaf{617}\[
=-\frac{\varepsilon\,.\,\mathrm ds'}{\delta t}\int\frac{\mathrm dz}{r}
\]

Da $\frac{\mathrm dz}{r}-\frac{z\,\mathrm dr}{rr}$ ein vollständiges Differential und sein Integral über den geschlossenen Leiter $s$ daher $=0$ ist, ist das obige Integral auch
\[
=-\frac{\varepsilon\,\mathrm ds'}{\delta t}\int\frac{z\,\mathrm dr}{rr}
\]
oder wegen $-\frac{z}{r}\,.\,\mathrm ds'=\mathrm d'r$
\[
=+\frac{\varepsilon}{\delta t}\int\frac{\mathrm dr\,.\,\mathrm d'r}{r}=+\frac{4\varepsilon}{\delta t}\int\mathrm d\rho\,.\,\mathrm d'\rho
\]
Die gesamte stromerzeugende Kraft ist $=\frac{4\varepsilon}{\delta t}\int\int'\mathrm d\rho\,.\,\mathrm d'\rho$. Folglich hat der Strom in $s'$ während der Zeit $\delta t$ die Intensität
\[
\frac{4\varepsilon}{\theta\delta t}\,.\,\int\int'\mathrm d\rho\,.\,\mathrm d'\rho
\]
wofür man offensichtlich auch
\[
-\frac{4\varepsilon}{\theta\delta t}\,.\,\int\int'\rho\,\mathrm d\mathrm d'\rho
\]
schreiben kann. Es gilt nämlich $\int\,.\,\int'\mathrm d\rho\,.\,\mathrm d'\rho=\int\rho\,\mathrm d\rho-\int\int'\rho\,\mathrm d\mathrm d'\rho$ und $\int\rho\,\mathrm d\rho=0$, da das Integral über die ganze Stromlinie $s$ erstreckt wird.

%
\begin{center}[9.]\par\medskip\textit{Induktion durch Bewegung.}\end{center}
I.\quad An jedem Punkt des Raums mit den Koordinaten $x,y,z$ bezeichne $V$ den Raumwinkel, den ein Strom $S'$ an diesem Punkt aufspannt.

$V=\text{Const.}$ bestimmt daher eine Fläche, deren Tangentialebene und Normale das sind, was \textsc{Ampère} Plan directeur. und Directrice nennt.

II.\quad In jedem bewegten materiellen Molekül $\mu$ mit den Geschwindigkeitskomponenten $\frac{\mathrm dx}{\mathrm dt},\frac{\mathrm dy}{\mathrm dt},\frac{\mathrm dz}{\mathrm dt}$ tritt eine elektrodynamische \textit{Kraft} auf. Ihre Komponenten seien $\xi,\eta,\zeta$. Dann gilt
\[
\begin{aligned}
\xi&=\left(\frac{\mathrm dV}{\mathrm dy}\,.\,\frac{\mathrm dz}{\mathrm dt}-\frac{\mathrm dV}{\mathrm dz}\,.\,\frac{\mathrm dy}{\mathrm dt}\right)\mu\\[4pt]
\eta&=\left(\frac{\mathrm dV}{\mathrm dz}\,.\,\frac{\mathrm dx}{\mathrm dt}-\frac{\mathrm dV}{\mathrm dx}\,.\,\frac{\mathrm dz}{\mathrm dt}\right)\mu\\[4pt]
\zeta&=\left(\frac{\mathrm dV}{\mathrm dx}\,.\,\frac{\mathrm dy}{\mathrm dt}-\frac{\mathrm dV}{\mathrm dy}\,.\,\frac{\mathrm dx}{\mathrm dt}\right)\mu
\end{aligned}
\]

\SourceLeaf{618}III.\quad Geht dagegen durch diesen Punkt ein Element $\mathrm ds$ eines stromführenden Körpers, so wirkt $S$ auf diesen Körper. Sind $\xi,\eta,\zeta$ die Kraftkomponenten und ist $i$ die Stromstärke, so gilt
\[
\begin{aligned}
\xi&=\left(\frac{\mathrm dV}{\mathrm dy}\,.\,\frac{\mathrm dz}{\mathrm ds}-\frac{\mathrm dV}{\mathrm dz}\,.\,\frac{\mathrm dy}{\mathrm ds}\right)i\,\mathrm ds\\
&\text{etc.}
\end{aligned}
\]

Außerdem gilt
\[
\begin{aligned}
V&=\int\frac{z'(x'\mathrm dy'-y'\mathrm dx')}{r'(x'x'+y'y')}=\int\frac{x'(y'\mathrm dz'-z'\mathrm dy')}{r'(y'y'+z'z')}\\
&=\int\frac{y'(z'\mathrm dx'-x'\mathrm dz')}{r'(z'z'+x'x')}
\end{aligned}
\]
wenn $x',y',z'$ sich auf den \textit{wirkenden} Strom $S'$ beziehen. Daraus folgt
\[
\frac{\mathrm dV}{\mathrm dz}=\int\frac{x'\mathrm dy'-y'\mathrm dx'}{r'^3}
\]
Das ist der Ausdruck von \textsc{Ampère}. Für das unbestimmte Integral gilt
\[
\int\left\{\frac{z(x\mathrm dy-y\mathrm dx)}{r(xx+yy)}-\frac{y(z\mathrm dx-x\mathrm dz)}{r(xx+zz)}\right\}=\text{Arc.}\,\operatorname{tg}\frac{yz}{xr}
\]
Am einfachsten lässt sich das zeigen, indem man den Ausdruck in die Form bringt
\[
\frac{-yzrr\,\mathrm dx-xyzx\,\mathrm dx+xzrr\,\mathrm dy-xyzy\,\mathrm dy+xyrr\,\mathrm dz-xyzz\,\mathrm dz}{r(xx+yy)(xx+zz)}
\]

\vspace{4mm}
Die gesamte stromerzeugende Kraft, die an jedem Punkt des Raums von der \textit{Entstehung eines Stroms} herrührt, zum Beispiel an dem Punkt, dessen Koordinaten alle $=0$ sind, wird in drei Kraftkomponenten zerlegt, nämlich
\[
\begin{aligned}
X&=\int\frac{\mathrm dx'}{r}&\quad\text{also }\frac{\mathrm dV}{\mathrm dx}&=\frac{\mathrm dZ}{\mathrm dy}-\frac{\mathrm dY}{\mathrm dz}\\[4pt]
Y&=\int\frac{\mathrm dy'}{r}&\frac{\mathrm dV}{\mathrm dy}&=\frac{\mathrm dX}{\mathrm dz}-\frac{\mathrm dZ}{\mathrm dx}\\[4pt]
Z&=\int\frac{\mathrm dz'}{r}&\frac{\mathrm dV}{\mathrm dz}&=\frac{\mathrm dY}{\mathrm dx}-\frac{\mathrm dX}{\mathrm dy}
\end{aligned}
\]

(Februar 4.) [Späterer Zusatz:] (1836 April 7.)

(Für eine ebene Kurve ist $z'$ konstant, also $Z=0$. Es sei
\[
\int r\frac{(x'-x)\mathrm dy'-(y'-y)\mathrm dx'}{(x'-x)^2+(y'-y)^2}=U
\]
\[
U=\int r\,\mathrm d'\lambda=(z'-z)\int\frac{\mathrm d'\lambda}{\sin\beta}\quad\text{wenn}\quad z'-z=r\sin\beta,\quad\frac{y'-y}{x'-x}=\operatorname{tg}\lambda
\]
\SourceLeaf{619}dann erhält man
\[
\begin{aligned}
X&=\frac{\mathrm dU}{\mathrm dy}\\[4pt]
Y&=-\frac{\mathrm dU}{\mathrm dx}
\end{aligned}
\]

Die Richtung der Kraft mit den Komponenten $X,Y,Z$ liegt also stets in der Fläche, auf der $U=\text{const.}$ gilt, und zugleich in der Ebene, auf der $z$ konstant ist. Diese Linie kehrt also in sich selbst zurück.)

Es gilt
\[
\begin{aligned}
\xi&=\frac{\mathrm dV}{\mathrm dy}\,.\,\mathrm dz-\frac{\mathrm dV}{\mathrm dz}\,.\,\mathrm dy\\[4pt]
&=\int'\frac{\begin{gathered}((z'-z)\mathrm dx'-(x'-x)\mathrm dz')\mathrm dz\\-((x'-x)\mathrm dy'-(y'-y)\mathrm dx')\mathrm dy\end{gathered}}{r^3}\\[4pt]
&=\int'\left\{\begin{gathered}\frac{\mathrm dx'[(x'-x)\mathrm dx+(y'-y)\mathrm dy+(z'-z)\mathrm dz]}{r^3}\\-\frac{(x'-x)(\mathrm dx\,\mathrm dx'+\mathrm dy\,\mathrm dy'+\mathrm dz\,\mathrm dz')}{r^3}\end{gathered}\right\}
\end{aligned}
\]
also
\[
\begin{aligned}
\xi\delta x+\eta\delta y+\zeta\delta z&=-\int'\frac{\mathrm dr}{rr}(\mathrm dx'\,.\,\delta x+\mathrm dy'\,.\,\delta y+\mathrm dz'\,.\,\delta z)\\
&\qquad+\int'\frac{\delta r}{rr}(\mathrm dx'\,.\,\mathrm dx+\mathrm dy'\,.\,\mathrm dy+\mathrm dz'\,.\,\mathrm dz)\\
&=-\int'\delta\,.\,\frac{\mathrm dx\,.\,\mathrm dx'+\mathrm dy\,.\,\mathrm dy'+\mathrm dz\,.\,\mathrm dz'}{r}\\
&\qquad+\int'\left(\mathrm dx'\,.\,\frac{\delta\mathrm dx}{r}+\mathrm dy'\,.\,\frac{\delta\mathrm dy}{r}+\mathrm dz'\,.\,\frac{\delta\mathrm dz}{r}\right)\\
&\qquad-\int'\left(\mathrm dx'\,.\,\frac{\delta x\,.\,\mathrm dr}{rr}+\mathrm dy'\,.\,\frac{\delta y\,.\,\mathrm dr}{rr}+\mathrm dz'\,.\,\frac{\delta z\,.\,\mathrm dr}{rr}\right)
\end{aligned}
\]
Die letzten beiden Teile ergeben
\[
\int'\mathrm dx'\,.\,\mathrm d\frac{\delta x}{r}+\mathrm dy'\,.\,\mathrm d\frac{\delta y}{r}+\mathrm dz'\,.\,\mathrm d\frac{\delta z}{r}
\]
Dieser Ausdruck verschwindet bei der Integration über ganz $S$. Also gilt
\[
\int\xi\delta x+\eta\delta y+\zeta\,\mathrm dz=-\delta\int\int'\frac{\mathrm dx\,.\,\mathrm dx'+\mathrm dy\,.\,\mathrm dy'+\mathrm dz\,.\,\mathrm dz'}{r}
\]

Der Beweis lässt sich so kürzer führen. Es gilt
\[
\begin{aligned}
\text{1)}\qquad\delta\int\int\rho\,\mathrm d\mathrm d'\rho&=\int\int\delta\rho\,.\,\mathrm d\mathrm d'\rho+\int\int\rho\delta\mathrm d\mathrm d'\rho\\[4pt]
\text{2)}\qquad\int\int\rho\,\mathrm d'\mathrm d\delta\rho+\int\int\mathrm d'\rho\,.\,\mathrm d\delta\rho&=\int\int\mathrm d'(\rho\,\mathrm d\delta\rho)=0\\[4pt]
\text{3)}\qquad0=\int\int\mathrm d(\delta\rho\,.\,\mathrm d'\rho)&=\int\int\mathrm d'\rho\,.\,\mathrm d\delta\rho+\int\int\mathrm d\mathrm d'\rho\,.\,\delta\rho
\end{aligned}
\]
\SourceLeaf{620}also durch Addition
\[
\delta\int\int\rho\,\mathrm d\mathrm d'\rho=2\int\int\delta\rho\,.\,\mathrm d\mathrm d'\rho=\int\int\delta r\,.\,\frac{\mathrm d\mathrm d'\rho}{\rho}
\]

Das Doppelintegral unter dem Variationszeichen lässt sich auf verschiedene Arten ausdrücken
\[
\begin{aligned}
\int\int\rho\,\mathrm d\mathrm d'\rho&=-\int\int\mathrm d\rho\,.\,\mathrm d'\rho\\
&=\int\int\frac{1}{4r}\cos\theta\,.\,\cos\theta'\,.\,\mathrm ds\,.\,\mathrm ds'\\
&=\int\int\frac{1}{4r}(\cos\theta\,.\,\cos\theta'+\sin\theta\sin\theta'\cos\omega)\mathrm ds\,.\,\mathrm ds'\\
&=\frac{1}{m}\,.\,\frac{1}{2-m}\int\int\rho^{2-m}\mathrm d\mathrm d'\rho^m\\
&=-\frac{1}{mm}\int\int\rho^{2-2m}\mathrm d\rho^m\,.\,\mathrm d'\rho^m
\end{aligned}
\]

%
\begin{center}[10.]\par\medskip\textit{Einfachste Ausdrücke für die Wirkungen galvanischer Ströme.}\end{center}
Die Fundamentalebene verläuft durch das wirkende Stromelement $AB$ und den Punkt $C$, auf den es wirkt.

Die komplexen Größen, die die Positionen $B,C$ relativ zu $A$ bezeichnen, seien $\beta,\gamma$. Ferner sei $r$ der Betrag von $\beta$. Ist schließlich auch bei $C$ bereits ein Strom mit dem Element $CD$ vorhanden, so sei $\gamma+\delta+i'\zeta$ die komplexe Größe, die die Position von $D$ relativ zu $A$ bezeichnet. Dann erhält man

I.\quad wenn in $C$ ein Strom fließt, für die Kraft, die $AB$ auf dessen materiellen Träger ausübt,
\[
\frac{\delta}{r}\quad\mathrm{Im.}\quad\frac{\beta}{\gamma}
\]

II.\quad wenn in $C$ kein Strom fließt, aber bei $C$ eine Bewegung stattfindet, die durch $\varepsilon$ in der durch $BC$ verlaufenden Ebene bezeichnet wird, für die elektromotorische Kraft,
\[
\frac{\beta}{r}\quad\mathrm R\quad\frac{\varepsilon}{\gamma}
\]
oder in übersichtlicherer Schreibweise
\SourceLeaf{621}\[
\begin{gathered}
G\quad\text{wirkendes Stromelement}\\[4pt]
\left.\begin{gathered}g\\m\end{gathered}\right\}\quad
\left.\begin{gathered}\text{vorhandenes Stromelement}\\\text{vorhandene Bewegung}\end{gathered}\right\}\quad
\begin{gathered}\text{am Punkt, auf den}\\\text{eingewirkt wird}\end{gathered}\\[4pt]
\left.\begin{gathered}\gamma\\\mu\end{gathered}\right\}\quad
\text{Kraft zur Erregung}\Bigg\}\quad
\begin{gathered}\text{eines Stroms}\\\text{einer Bewegung}\end{gathered}\\[4pt]
r\quad\text{Abstand als Betrag der komplexen Größe }l
\end{gathered}
\]
\[
\begin{aligned}
\text{1)}\qquad r\mu&=g\,.\,\mathrm{J.}\,\frac{G}{l}\\[4pt]
\text{2)}\qquad r\gamma&=G\,.\,\mathrm{R.}\,\frac{m}{l}
\end{aligned}
\]

\begin{center}[11.]\par\medskip\textit{Geradlinige Polygone.}\end{center}
Der Punkt, auf den eingewirkt wird, sei der Ursprung. Dann ist
\[
\text{I. Für}\qquad X=\int\frac{\mathrm dx}{r}
\]
der Beitrag der ersten Seite $PP'$
\[
\frac{x'-x}{r}\log\frac{\operatorname{cotg}\tfrac{1}{2}\theta'}{\operatorname{cotg}\tfrac{1}{2}\theta}
\]
wobei $\theta,\theta'$ die Winkel zwischen $PP'$ und $0P,0P'$ sind und $PP'$ in derselben Richtung genommen wird. Die Größe hinter dem Zeichen log.\ ist
\[
\begin{aligned}
&=\frac{r'+\dfrac{(x'-x)x'+(y'-y)y'+(z'-z)z'}{PP'}}{r+\dfrac{(x'-x)x+(y'-y)y+(z'-z)z}{PP'}}\\[6pt]
&=\frac{PP'\,.\,r'+r'r'-(r',PP')}{PP'\,.\,r-rr+(r,PP')}
\end{aligned}
\]

II.\quad Für $V$ ist der Beitrag des Winkels bei $P'$ der Unterschied zwischen dem Winkel der Ebenen $0PP',0P'P''$ und $180^0$. Setzt man den Flächeninhalt eines sphärischen Dreiecks mit den Seiten $a,b,c$ $=\omega$, so gilt
\[
\sin\tfrac{1}{2}\omega=\frac{6\text{ Pyramide }0PP'P''}{4rr'r'\cos\tfrac{1}{2}a\,.\,\cos\tfrac{1}{2}b\,.\,\cos\tfrac{1}{2}c}
\]
\SourceLeaf{622}
\begin{center}[12.]\end{center}
\noindent$g$\quad Stärke eines galvanischen Stroms\par
\noindent$\mu$\quad Dichte des Magnetismus auf einer vom Rheophor begrenzten Fläche\par
\noindent$\rho$\quad Abstand dieser Fläche von einer zweiten, negativ magnetisierten
\[
\text{1.}\qquad g=\mu\rho
\]

2.\quad Wirkung eines elektrischen Elements auf ein anderes. Die Position des ersten relativ zum zweiten wird durch die komplexe Größe $u$ zur Zeit $t$ bestimmt, bei einem Abstand $=r$.
\[
-\frac{u}{r^3}-\frac{\alpha}{ur}\left(\frac{\mathrm du}{\mathrm dt}\right)^2-\frac{\beta}{r}\frac{\mathrm d\mathrm du}{\mathrm dt^2}
\]

3.\quad Gegenseitige Wirkung zwischen einem elektrischen und einem magnetischen Element bei der relativen Geschwindigkeit $v$
\[
\frac{\gamma v}{rr}
\]

4.\quad In einem galvanischen Strom der Stärke $g$ bewegt sich in der Zeit $t$ durch jeden Querschnitt die positive Elektrizität $\varepsilon gt$ in die eine Richtung und die negative $-\varepsilon gt$ in die andere.

5.\quad Es geht darum, die Beziehungen zwischen $\alpha,\beta,\gamma,\varepsilon$ zu bestimmen. Die Beziehung $\gamma=2\beta\varepsilon$ folgt aus der Induktion bei der Entstehung eines Stroms während der Zeit $\theta$, wobei die Kraft, solange der Strom entsteht —
\[
\begin{gathered}
=\frac{\gamma\pi hhg}{\theta RR}=\frac{2\beta\pi hh\varepsilon g}{\theta RR}\quad\text{wird}\\[6pt]
\gamma=4\alpha\varepsilon,\qquad\frac{\gamma\pi hhgv}{R^3}=\frac{4\alpha\pi hh\varepsilon gv}{R^3}\\[6pt]
2\gamma\varepsilon=1,\qquad\alpha=\frac{1}{8\varepsilon\varepsilon}=\tfrac{1}{2}\gamma\gamma,\qquad\beta=\frac{1}{4\varepsilon\varepsilon}=\gamma\gamma
\end{gathered}
\]

%
\par\Needspace{8\baselineskip}
\begin{center}[13.]\par\medskip\textit{Grundgesetz für alle Wechselwirkungen galvanischer Ströme.}\par\smallskip(Gefunden im Juli 1835.)\end{center}
Wenn sich zwei Elektrizitätselemente relativ zueinander bewegen, ziehen sie sich anders an oder stoßen sich anders ab, als wenn sie relativ zueinander ruhen.
\SourceLeaf{623}\[
\begin{gathered}
\begin{aligned}
e,x,y,z&\qquad\text{Element und Koordinaten}\\
e',x',y',z'&
\end{aligned}\\[4pt]
(x'-x)^2+(y'-y)^2+(z'-z)^2=rr
\end{gathered}
\]
Gegenseitige Wirkung (Abstoßung)
\[
=\frac{ee'}{rr}\left\{1+k\left(\begin{gathered}
\left(\frac{\mathrm d(x'-x)}{\mathrm dt}\right)^2+\left(\frac{\mathrm d(y'-y)}{\mathrm dt}\right)^2\\
+\left(\frac{\mathrm d(z'-z)}{\mathrm dt}\right)^2-\tfrac{3}{2}\left(\frac{\mathrm dr}{\mathrm dt}\right)^2
\end{gathered}\right)\right\}
\]
wobei $\BareRoot{\frac{1}{k}}$ eine bestimmte Geschwindigkeit bezeichnet.

\begin{center}[14.]\end{center}
Auf \textit{andere} Weise lässt sich das \textit{Grundgesetz} wie folgt darstellen.

Seien $P$ und $P'$ Punkte in zwei Strömen, $x,y,z$ und $x',y',z'$ ihre Koordinaten und $r$ ihr Abstand. Die Stromelemente $\mathrm ds,\mathrm ds'$ beginnen an diesen beiden Punkten.
\[
\begin{array}{rllll}
u&\text{Winkel}&\text{zwischen}&\mathrm ds\text{ und }\mathrm ds'\\
q&\text{-}&\text{-}&\mathrm ds\text{ und }PP'\\
q'&\text{-}&\text{-}&\mathrm ds'\text{ und }P'P
\end{array}
\]

Lässt man die Faktoren weg, die von der Stärke der Ströme abhängen, so üben die Elemente $\mathrm ds,\mathrm ds'$ eine gegenseitige Anziehung aus, die sich durch
\[
\frac{\mathrm ds\,.\,\mathrm ds'\,.\,(\cos u+\tfrac{3}{2}\cos q\,.\,\cos q')}{rr}
\]
messen lässt.

Setzen wir $\mathrm dx=\mathrm dy=0$, so ist diese Kraft
\[
=\frac{\mathrm ds\,.\,\mathrm dz'}{rr}-\tfrac{3}{2}\,.\,\frac{z'-z}{r^3}\mathrm ds\,.\,\mathrm ds'\,.\,\left(\frac{\mathrm dr}{\mathrm ds'}\right)
\]
oder, in Form der Kraftkomponenten, die parallel zu den Koordinatenachsen auf $\mathrm ds$ wirken,
\[
\begin{gathered}
\mathrm ds\,.\,\left\{\frac{(x'-x)\mathrm dz'}{r^3}-\frac{3(x'-x)(z'-z)\mathrm d'r}{2r^4}\right\}\\[4pt]
\mathrm ds\,.\,\left\{\frac{(y'-y)\mathrm dz'}{r^3}-\frac{3(y'-y)(z'-z)\mathrm d'r}{2r^4}\right\}\\[4pt]
\mathrm ds\,.\,\left\{\frac{(z'-z)\mathrm dz'}{r^3}-\frac{3(z'-z)(z'-z)\mathrm d'r}{2r^4}\right\}
\end{gathered}
\]
\SourceLeaf{624}oder, wenn man die Kräfte
\[
\begin{gathered}
-\mathrm ds\,.\,\mathrm d'\frac{(x'-x)(z'-z)}{2r^3}\\[4pt]
-\mathrm ds\,.\,\mathrm d'\frac{(y'-y)(z'-z)}{2r^3}\\[4pt]
-\mathrm ds\,.\,\mathrm d'\frac{(z'-z)(z'-z)}{2r^3}
\end{gathered}
\]
hinzufügt, was zulässig ist, sofern $\mathrm ds'$ ein Element eines geschlossenen Stroms ist, ergeben sich die Komponenten
\[
\begin{gathered}
\frac{\mathrm ds}{2r^3}((x'-x)\mathrm dz'-(z'-z)\mathrm dx')\\[4pt]
\frac{\mathrm ds}{2r^3}((y'-y)\mathrm dz'-(z'-z)\mathrm dy')\\[4pt]
\frac{\mathrm ds}{2r^3}((z'-z)\mathrm dz'-(z'-z)\mathrm dz')
\end{gathered}
\]
Die letzte ist offenbar $=0$. Diesen Kräften sind aber offenbar die folgenden gleichwertig, soweit die Wirkung auf $\mathrm ds$ betroffen ist.
\[
\begin{aligned}
\text{1. In der Richtung }PP'\; .\;.\;.\;.\;.\quad&\frac{\mathrm ds\,.\,\mathrm dz'}{2rr}=\frac{\mathrm ds\,.\,\mathrm ds'}{2rr}\cos u\\[4pt]
\text{2. in der Richtung parallel zu }\mathrm ds'\; .\;.\;.\;.\;.\quad&-\frac{\mathrm ds\,.\,\mathrm ds'}{2rr}\,.\,\cos q
\end{aligned}
\]
zu denen man noch hinzufügen darf
\[
\text{3. in der Richtung }\mathrm ds\; .\;.\;.\;.\;.\;.\quad+\frac{\mathrm ds\,.\,\mathrm ds'}{2rr}\,.\,\cos q'
\]
während auf $\mathrm ds'$ dann drei genau entgegengesetzte Kräfte wirken.

Seien $x,y,z$ die Koordinaten des wirkenden Stromelements und $0,0,0$ die Koordinaten des Elements, auf das eingewirkt wird. Werden Richtung und Stärke des ersten und des zweiten Elements nach den Koordinatenachsen durch $\xi',\eta',\zeta';\ \xi,\eta,\zeta$ angegeben, so beträgt die gesamte anziehende Kraft nach \textsc{Ampère}
\[
\frac{\xi\xi'+\eta\eta'+\zeta\zeta'}{rr}-\tfrac{3}{2}\frac{(x\xi+y\eta+z\zeta)(x\xi'+y\eta'+z\zeta')}{r^4}
\]
also ist die eine Kraftkomponente
\[
\begin{aligned}
&\frac{x}{r^3}(\xi'\mathrm dx+\eta'\mathrm dy+\zeta'\mathrm dz)-\frac{3x}{2r^4}(x\xi'+y\eta'+z\zeta')\mathrm dr\\[5pt]
&=\tfrac{1}{2}\xi'\mathrm d\frac{xx}{r^3}+\tfrac{1}{2}\eta'\mathrm d\frac{xy}{r^3}+\tfrac{1}{2}\zeta'\mathrm d\frac{xz}{r^3}\\
&\qquad+\frac{\eta'}{2r^3}(x\mathrm dy-y\mathrm dx)+\frac{\zeta'}{2r^3}(x\mathrm dz-z\mathrm dx)
\end{aligned}
\]
\SourceLeaf{625}oder, da man vollständige Differentiale weglassen kann,
\[
\frac{\eta'(x\eta-y\xi)+\zeta'(x\zeta-z\xi)}{2r^3}=\frac{x(\eta\eta'+\zeta\zeta')-y\xi\eta'-z\xi\zeta'}{2r^3}
\]
Hier darf man nun noch hinzufügen oder weglassen
\[
\frac{x\xi\xi'+y\eta\xi'+z\zeta\xi'}{2r^3}
\]
wodurch die Formel in Bezug auf beide Elemente symmetrisch wird. Wählen wir das Letztere, so erhalten wir die Kraft
\[
\frac{x(-\xi\xi'+\eta\eta'+\zeta\zeta')-y(\xi\eta'+\eta\xi')-z(\xi\zeta'+\zeta\xi')}{2r^3}
\]
Dies erklärt sich durch eine Kraft, die von den \textit{relativen} Bewegungen $\alpha,\beta,\gamma$ abhängt
\[
=-\frac{x(\alpha\alpha+\beta\beta+\gamma\gamma)-2\alpha(x\alpha+y\beta+z\gamma)}{2r^3}
\]

Hier kommen wir nun mit einer einzigen Zusatzkraft aus, die in Richtung $\mathrm{eb}$ mit der Stärke $\frac{vv}{kk}ee$ wirkt, wenn $\mathrm{ea}$ die Richtung der relativen Bewegung $v$ ist.
\[
\mathrm{aeb}=180^0-\mathrm{aeE},\qquad\mathrm{eE}\text{ positiv}
\]
\begin{center}
\begin{tikzpicture}[x=.115mm,y=.115mm,line width=.65pt,>=stealth]
  \coordinate (E) at (0,0);
  \coordinate (e) at (551,0);
  \coordinate (back) at (434,-77);
  \coordinate (a) at (780,138);
  \coordinate (b) at (685,222);
  \draw (E)--(e);
  \draw[->] (back)--(e)--(a);
  \draw[dash pattern=on 3pt off 2.4pt,->] (e)--(b);
  \filldraw[fill=white] (E) circle[radius=2.1pt];
  \filldraw[fill=white] (e) circle[radius=2.1pt];
  \node[left=3pt,inner sep=0pt] at (E) {\bfseries E};
  \node[anchor=north west,yshift=-3pt,inner sep=0pt] at (e) {\bfseries e};
  \node[above=2pt,inner sep=0pt] at (a) {\bfseries a};
  \node[above=2pt,inner sep=0pt] at (b) {\bfseries b};
\end{tikzpicture}
\end{center}

Noch einfacher und ganz allgemein lässt sich das Gesetz wie folgt ausdrücken.
\begin{center}
\begin{tikzpicture}[x=.115mm,y=.115mm,line width=.65pt,>=stealth]
  \coordinate (E) at (0,0);
  \coordinate (A) at (428,139);
  \coordinate (B) at (796,17);
  \coordinate (C) at (433,-124);
  \draw (E)--(B);
  \draw[->] (E)--(A);
  \draw[dash pattern=on 3pt off 2.4pt,->] (E)--(C);
  \filldraw[fill=white] (E) circle[radius=2.1pt];
  \node[anchor=south east,xshift=-3pt,inner sep=0pt] at (E) {\bfseries E};
  \node[above=2pt,inner sep=0pt] at (A) {\bfseries A};
  \node[right=4pt,inner sep=0pt] at (B) {\bfseries B};
  \node[below=2pt,inner sep=0pt] at (C) {\bfseries C};
\end{tikzpicture}
\end{center}

Wirkt auf ein elektrisches Element $\mathrm E$ durch ein anderes in Richtung $\mathrm{EA}$ die Kraft $p$, sofern beide relativ zueinander ruhen, so kommt bei einer relativen Bewegung, deren Richtung%
\SourceLeaf{626}%
\space in Bezug auf $\mathrm E$ die Gerade $\mathrm{EB}$ ist und deren Geschwindigkeit $=v$ beträgt, zu jener Kraft noch eine zweite hinzu, mit
\[
\text{Stärke}\quad=\frac{pvv}{kk},\qquad\text{Richtung}\quad=\mathrm{EC}
\]
wobei $\mathrm{EA,EB,EC}$ in einer einzigen Ebene liegen und $\mathrm{EB}$ genau zwischen $\mathrm{EA}$ und $\mathrm{EC}$ liegt.

%
\begin{center}[15.]\par\medskip\textit{Kugelfläche.}\end{center}
Seien $x,y,z$ die Koordinaten eines Punkts auf einer Linie, die auf der Kugelfläche liegt und in sich selbst zurückkehrt. $xx+yy+zz=rr$

Das Integral
\[
\int\frac{z(x\mathrm dy-y\mathrm dx)}{r(xx+yy)}=V
\]
ist über die ganze Länge der Linie zu nehmen.

Diese Linie teilt die Kugelfläche in zwei oder mehr Teile $A,B,C$ usw.

Dann gilt
\[
V=\alpha A+\beta B+\gamma C+\,.\,.
\]
wobei die Koeffizienten $\alpha,\beta,\gamma,\,.\,.$ die folgenden beiden Bedingungen erfüllen.

1.\quad Die Koeffizienten zweier benachbarter Teile unterscheiden sich stets um eine Einheit. Der kleinere Koeffizient gehört zu dem Teil, der zur Trennlinie so liegt wie der positive Pol der $z$ zum Großkreis, der vom Pol der $x$ zum Pol der $y$ gezogen ist.

2.\quad Die Summe der Koeffizienten derjenigen Teile, in denen die beiden Pole der $z$ liegen, ist $=0$.

Das lässt sich leicht beweisen, indem man vom negativen zum positiven Pol der $z$ unendlich viele Halbkreise zieht.

Der Fall, dass einer der beiden Pole auf der Linie selbst liegt, ist durch die Natur des Integrals von selbst ausgeschlossen.

\SourceLeaf{627}
\begin{center}[16.]\par\medskip\textit{Elektromotorische Kraft durch die Entstehung eines Stroms.}\end{center}
\begin{center}
\begin{tikzpicture}[x=.105mm,y=.105mm,line width=.65pt]
  \coordinate (origin) at (0,0);
  \coordinate (P) at (0,114);
  \coordinate (A) at (239,0);
  \coordinate (B) at (1027,0);
  \draw[dash pattern=on 2.5pt off 2pt] (P)--(origin)--(A);
  \draw (A)--(B);
  \fill (P) circle[radius=2pt];
  \node[above=3pt,inner sep=0pt] at (P) {\bfseries P};
  \node[below=3pt,inner sep=0pt] at (origin) {\bfseries O};
  \node[below=3pt,inner sep=0pt] at (A) {\bfseries A};
  \node[right=4pt,inner sep=0pt] at (B) {\bfseries B};
\end{tikzpicture}
\end{center}
Elektromotorische Kraft in $P$ infolge der Entstehung des Stroms in $A\, .\, .\, .\, B$
\[
=\log\frac{x'+\BareRoot{(x'x'+yy)}}{x^0+\BareRoot{(x^0x^0+yy)}},\quad\text{wenn}\quad0A=x^0,\quad0B=x',\quad0P=y
\]

Elektromotorische Kraft in $P$ infolge der Entstehung eines Stroms durch den Kreis
\begin{center}
\begin{tikzpicture}[x=.12mm,y=.12mm,line width=.65pt]
  \coordinate (center) at (0,0);
  \coordinate (P) at (-249,-2);
  \coordinate (A) at (-213,-1);
  \coordinate (B) at (-167,132);
  \coordinate (c) at (213,2);
  \draw (center) circle[radius=25.56mm];
  \draw (P)--(A);
  \draw[dash pattern=on 3pt off 2pt] (A)--(c) (B)--(center);
  \fill (P) circle[radius=2pt];
  \node[left=4pt,inner sep=0pt] at (P) {\bfseries P};
  \node[anchor=north west,xshift=2pt,yshift=-2pt,inner sep=0pt] at (A) {\bfseries A};
  \node[anchor=south east,xshift=-2pt,inner sep=0pt] at (B) {\bfseries B};
  \node[right=3pt,inner sep=0pt] at (c) {\bfseries c};
  \node[below=2pt,inner sep=0pt] at (-233,0) {$a$};
  \node[below=2pt,inner sep=0pt] at (-62,0) {$r$};
  \node[above=1pt,inner sep=0pt] at (-67,17) {$\varphi$};
\end{tikzpicture}
\end{center}
\[
\begin{aligned}
&\text{1) durch das Stück }AB\,.\,.\text{ näherungsweise }\log\frac{2r\sin\varphi}{a}\\
&\text{2) durch das Stück }BC\text{ näherungsweise }-2-\log\operatorname{tg}\tfrac14\varphi\\
&\text{Zusammen}\quad\log\frac{8r\varphi}{a}-2=\log\frac{8r\varphi}{aee}\\
&\text{Durch den ganzen Kreis}\quad2\log\frac{8r}{aee}
\end{aligned}
\]

\begin{center}[17.]\end{center}
Durch die Drehung eines Kreises mit dem Radius $=\rho$ um eine in seiner Ebene liegende Achse entstehe ein ringförmiger Körperraum. Der Mittelpunkt des Kreises habe von der Achse den Abstand $=R$, und der Raum sei gleichmäßig mit einer Rheophorkette ausgefüllt. Die Anzahl der Windungen sei $M$. Es wird angenommen, dass $\rho$ im Verhältnis zu $R$ sehr klein ist. Gesucht ist die elektromotorische Wirkung des Rings auf einen Punkt, der entweder innerhalb des Rings oder sehr nahe an ihm liegt.
\begin{center}
\begin{tikzpicture}[x=.12mm,y=.12mm,line width=.65pt]
  \coordinate (center) at (0,0);
  \coordinate (axisMid) at (525,0);
  \coordinate (axisTop) at (525,190);
  \coordinate (axisBottom) at (525,-167);
  \draw (center) circle[radius=16.32mm];
  \draw[dash pattern=on 3pt off 2pt] (center)--(axisMid) (axisTop)--(axisBottom);
\end{tikzpicture}
\end{center}

Sei $a$ der Abstand des Punkts von der Mittellinie des Rings, so ergibt sich für die gesuchte Wirkung
\[
\begin{aligned}
2M\log\frac{8R}{aee}&=2M\left\{\log\frac{8R}{a}-2\right\}\quad\text{wenn}\quad a>\rho\\
2M\left(\log\frac{8R}{\rho}-\tfrac32-\frac{aa}{2\rho\rho}\right)&\quad\text{wenn}\quad a<\rho
\end{aligned}
\]

\SourceLeaf{628}
Der Mittelwert für alle gleichmäßig \textit{im} Ring verteilten Punkte ist
\[
2M\left\{\log\frac{8R}{\rho}-\tfrac74\right\}
\]
oder die gesamte elektromotorische Kraft, die ein Ring mit $m$ Windungen erfährt, der dieselbe Form wie der induzierende Ring hat und auf den dieser einwirkt, ist
\[
=4\pi mMR\left\{\log\frac{8R}{\rho}-\tfrac74\right\}=E
\]

Bei gegebenem Drahtvorrat für jede Kette sind $mR,MR$ und $\dfrac{m}{\rho\rho}$ gegeben. Da nun gilt
\[
E=16\pi.\ MR.\ (mR)^{\frac23}.\ \left(\frac{m}{\rho\rho}\right)^{\frac13}.\ \left(\frac{8R}{\rho}\right)^{-\frac23}\left(\log\frac{8R}{\rho}-\tfrac74\right)
\]
muss, damit $E$ \textit{ein Maximum} erreicht,
\[
\left(\frac{8R}{\rho}\right)^{-\frac23}\left(\log\frac{8R}{\rho}-\tfrac74\right)
\]
ein Maximum erreichen. Setzt man $\left(\dfrac{8R}{\rho}\right)^{\frac23}=x$, so muss
\[
\frac{\log x^{\frac32}-\tfrac74}{x}=\tfrac32\left\{\frac{\log x-\tfrac76}{x}\right\}
\]
ein Maximum erreichen.

Das geschieht, wenn $\log x=\tfrac{13}{6}$
\[
\begin{aligned}
&\text{oder}\quad\log\frac{8R}{\rho}=\tfrac{13}{4}\quad\text{wird}\\
&\text{oder}\quad\log\operatorname{Brigg}\frac{8R}{\rho}=1{,}4114580\\
&\text{oder}\quad\frac{8R}{\rho}=25{,}79\\
&\hphantom{\text{oder}\quad}R=3{,}22\rho
\end{aligned}
\]

%
\begin{center}[18.]\end{center}
Fügt man zu \textit{den Massen im Inneren eines Körperraums} auf der Oberfläche die Massen mit entgegengesetztem Vorzeichen hinzu, die ihnen für den Außenraum gleichwertig sind, so erhält man einen Körper, der positive und negative Massen trägt. Zusammen üben diese auf keinen Punkt des Außenraums eine Anziehungskraft aus.

\SourceLeaf{629}
Man kann leicht beweisen

1.\quad dass dieser Körper auch infolge der Reaktion äußerer Massen im Gleichgewicht bleibt

2.\quad dass der Körper auch auf einen Rheophor keinerlei Kraft ausübt, wenn die betreffenden Massen magnetische Fluida sind.

Schwerer ist dagegen zu beweisen

3.\quad dass dieser Körper auch trotz der Reaktion des Rheophors im Gleichgewicht bleibt.

Der letzte Punkt beruht auf den folgenden Überlegungen.

Sei $\mathrm dm$ ein Element des Körpers mit den Koordinaten $x,y,z$. Das Zeichen $\int$ bezieht sich auf alle $\mathrm dm$. Sei ferner $\mathrm ds$ ein Element eines galvanischen Stroms mit den Endpunktkoordinaten $a,b,c;\ a+\mathrm da,\ b+\mathrm db,\ c+\mathrm dc$. Also sind $a,b,c$ Funktionen von $s$. Die Stromstärke ist $=1$. Das Zeichen $S$ bezeichnet die Summation in Bezug auf $\mathrm ds$.

Sind $X,Y,Z$ die Komponenten der gesamten auf $\mathrm dm$ wirkenden beschleunigenden Kraft, so lauten die Gleichgewichtsbedingungen bekanntlich
\[
\begin{gathered}
\int X\mathrm dm,\int Y\mathrm dm,\int Z\mathrm dm,\int(zY-yZ)\mathrm dm,\\
\int(xZ-zX)\mathrm dm,\int(yX-xY)\mathrm dm\text{ alle }=0
\end{gathered}
\]

Es sei $(x-a)^2+(y-b)^2+(z-c)^2=rr$ (die positiven $x,y,z$ sind nach vorn, rechts beziehungsweise oben gerichtet).
\[
\begin{aligned}
X&=S\frac{(y-b)\mathrm dc-(z-c)\mathrm db}{r^3},\\
Y&=S\frac{(z-c)\mathrm da-(x-a)\mathrm dc}{r^3},\\
Z&=S\frac{(x-a)\mathrm db-(y-b)\mathrm da}{r^3}
\end{aligned}
\]
\[
\text{also}\qquad\int X\mathrm dm=S(\eta\mathrm dc-\zeta\mathrm db)
\]
\[
\begin{aligned}
&\int(yX-xY)\mathrm dm\\
&=SV\mathrm dc+S\{(\xi c-\zeta a)\mathrm da+(\eta c-\zeta b)\mathrm db+(a\xi+b\eta+c\zeta)\mathrm dc\}\\
&\qquad-\int z\mathrm dmS\frac{\mathrm d\frac1r}{\mathrm ds}\mathrm ds
\end{aligned}
\]
[Dabei ist $\displaystyle\int\frac{\mathrm dm}{r}=V,\quad\int\frac{x-a}{r^3}\mathrm dm=\xi$ usw. gesetzt. Alle diese Größen werden null.]

\medskip
1836 Februar 18.

Die Ableitung lässt sich auf folgende Weise viel einfacher führen.

Sind $x,y,z;\ x+\mathrm dx,\ y+\mathrm dy,\ z+\mathrm dz$ die Koordinaten zweier beliebiger, einander unendlich naher Punkte, so muss die Variation von
\[
\mathrm dx^2+\mathrm dy^2+\mathrm dz^2
\]
\SourceLeaf{630}
unabhängig von den Werten von $\mathrm dx,\mathrm dy,\mathrm dz,$ $=0$ werden. Zur Abkürzung bezeichnen wir $\delta x,\delta y,\delta z$ mit $\alpha\xi,\alpha\eta,\alpha\zeta$, wobei $\alpha$ einen konstanten, unendlich kleinen Koeffizienten bezeichnet. Also gilt
\[
\begin{aligned}
\delta(\mathrm dx^2+\mathrm dy^2+\mathrm dz^2)&=2\alpha(\mathrm dx.\mathrm d\xi+\mathrm dy.\mathrm d\eta+\mathrm dz.\mathrm d\zeta)\\
&=2\alpha\Big\{\frac{\mathrm d\xi}{\mathrm dx}.\mathrm dx^2+\frac{\mathrm d\eta}{\mathrm dy}.\mathrm dy^2+\frac{\mathrm d\zeta}{\mathrm dz}.\mathrm dz^2\\
&\quad+\left(\frac{\mathrm d\xi}{\mathrm dy}+\frac{\mathrm d\eta}{\mathrm dx}\right)\mathrm dx\mathrm dy+\left(\frac{\mathrm d\xi}{\mathrm dz}+\frac{\mathrm d\zeta}{\mathrm dx}\right)\mathrm dx\mathrm dz\\
&\quad+\left(\frac{\mathrm d\eta}{\mathrm dz}+\frac{\mathrm dz}{\mathrm dy}\right)\mathrm dy\mathrm dz\Big\}
\end{aligned}
\]
Also muss offenbar Folgendes gelten.
\[
\begin{aligned}
1.\quad0&=\frac{\mathrm d\xi}{\mathrm dx}\\
2.\quad0&=\frac{\mathrm d\eta}{\mathrm dy}\\
3.\quad0&=\frac{\mathrm d\zeta}{\mathrm dz}\\
4.\quad\frac{\mathrm d\xi}{\mathrm dy}&=-\frac{\mathrm d\eta}{\mathrm dx}=r\\
5.\quad\frac{\mathrm d\zeta}{\mathrm dx}&=-\frac{\mathrm d\xi}{\mathrm dz}=q\\
6.\quad\frac{\mathrm d\eta}{\mathrm dz}&=-\frac{\mathrm d\zeta}{\mathrm dy}=p
\end{aligned}
\]
Aus (6) (4) (5) (6), aus (6) (2) und aus (6) (3) erhält man
\[
\begin{aligned}
\frac{\mathrm dp}{\mathrm dx}&=\frac{\mathrm dd\eta}{\mathrm dx\mathrm dz}=-\frac{\mathrm dd\xi}{\mathrm dz\mathrm dy}=\frac{\mathrm dd\zeta}{\mathrm dy\mathrm dx}=-\frac{\mathrm dp}{\mathrm dx}=0\\
\frac{\mathrm dp}{\mathrm dy}&=\frac{\mathrm dd\eta}{\mathrm dy\mathrm dz}=0\\
\frac{\mathrm dp}{\mathrm dz}&=-\frac{\mathrm dd\zeta}{\mathrm dz\mathrm dy}=0
\end{aligned}
\]
Also ist $p$ konstant.

Ebenso folgt, dass $q,r$ konstant sind,

und daher gilt
\[
\begin{aligned}
\xi&=a+ry-qz\\
\eta&=b+pz-rx\\
\zeta&=c+qx-py
\end{aligned}
\]

\begin{center}[19.]\par\medskip\textit{Beweis von} \textsc{Ampères} \textit{Fundamentalsatz.}\end{center}
Über eine begrenzte Fläche (I), auf der ein beliebiger Punkt die Koordinaten $x,y,z$ hat, sei positives magnetisches Fluidum gleichmäßig so verteilt, dass die Menge des magnetischen Fluidums pro Flächeneinheit $=k$ ist.

Ein Element eines galvanischen Stroms der Stärke $i$ erstrecke sich von $0,0,0$ bis $0,0,\zeta$.

\SourceLeaf{631}
Zur Abkürzung schreibt man
\[
r=\BareRoot{(xx+yy+zz)}
\]

Einem Element $\omega$ der $x,y$-Koordinatenebene entsprechen das Element der Fläche (I) $\, .\, .\, .\,\omega\BareRoot{\left(1+\left(\dfrac{\mathrm dz}{\mathrm dx}\right)^2+\left(\dfrac{\mathrm dz}{\mathrm dy}\right)^2\right)}$ und die Menge des magnetischen Fluidums $k\omega\BareRoot{\left(1+\left(\dfrac{\mathrm dz}{\mathrm dx}\right)^2+\left(\dfrac{\mathrm dz}{\mathrm dy}\right)^2\right)}$. Dessen Wirkung auf das Stromelement $i\zeta$ zerfällt also in die drei Kraftkomponenten
\[
\begin{gathered}
ik\zeta\omega.\frac{y}{r^3}\BareRoot{\left(1+\left(\frac{\mathrm dz}{\mathrm dx}\right)^2+\left(\frac{\mathrm dz}{\mathrm dy}\right)^2\right)}\\
-ik\zeta\omega.\frac{x}{r^3}\BareRoot{\left(1+\left(\frac{\mathrm dz}{\mathrm dx}\right)^2+\left(\frac{\mathrm dz}{\mathrm dy}\right)^2\right)}\\
0
\end{gathered}
\]

Nehmen wir jetzt eine zweite Fläche (II), die parallel zu (I) in der unendlich kleinen Entfernung $\varepsilon$ unter ihr liegt. Das heißt, jedem Punkt $x,y,z$ in (I) entspricht in II der Punkt mit den Koordinaten
\[
\begin{gathered}
x+\frac{\varepsilon}{\BareRoot{\left(1+\left(\frac{\mathrm dz}{\mathrm dx}\right)^2+\left(\frac{\mathrm dz}{\mathrm dy}\right)^2\right)}}.\left(\frac{\mathrm dz}{\mathrm dx}\right)\\
y+\frac{\varepsilon}{\BareRoot{\left(1+\left(\frac{\mathrm dz}{\mathrm dx}\right)^2+\left(\frac{\mathrm dz}{\mathrm dy}\right)^2\right)}}.\left(\frac{\mathrm dz}{\mathrm dy}\right)\\
z-\frac{\varepsilon}{\BareRoot{\left(1+\left(\frac{\mathrm dz}{\mathrm dx}\right)^2+\left(\frac{\mathrm dz}{\mathrm dy}\right)^2\right)}}
\end{gathered}
\]

Über diese zweite Fläche sei negatives magnetisches Fluidum so verteilt, dass jeder Flächenteil von II genauso viel negatives Fluidum enthält wie der entsprechende Flächenteil von I positives. Für die Gesamtwirkung der Fluida, die sich auf den einander entsprechenden Elementen von I und II befinden, ergibt sich demnach
\[
\begin{aligned}
\frac{\varepsilon ik\zeta.\omega}{r^5}\left\{3xy.\left(\frac{\mathrm dz}{\mathrm dx}\right)+(3yy-rr)\left(\frac{\mathrm dz}{\mathrm dy}\right)-3yz\right\}&=X\omega\\
-\frac{\varepsilon ik\zeta.\omega}{r^5}\left\{(3xx-rr)\left(\frac{\mathrm dz}{\mathrm dx}\right)+3xy\left(\frac{\mathrm dz}{\mathrm dy}\right)-3xz\right\}&=Y\omega\\
0&=Z\omega
\end{aligned}
\]

Beginnen wir mit der Umformung von $\omega X$, das wir zunächst in folgende Form bringen
\SourceLeaf{632}
\[
\begin{aligned}
\omega X&=\frac{\varepsilon ik\zeta\omega}{r^5}\left\{3xy\left(\frac{\mathrm dz}{\mathrm dx}\right)+(2rr-3xx-3zz)\left(\frac{\mathrm dz}{\mathrm dy}\right)-3yz\right\}\\
&=\frac{\varepsilon ik\zeta\omega}{r^5}\Big\{\left(x\frac{\mathrm ddz}{\mathrm dx\mathrm dy}+\frac{\mathrm dz}{\mathrm dy}\right)rr-3\left(x+z\frac{\mathrm dz}{\mathrm dx}\right)x\frac{\mathrm dz}{\mathrm dy}\\
&\quad-\left(x\frac{\mathrm ddz}{\mathrm dx\mathrm dy}-\frac{\mathrm dz}{\mathrm dy}\right)rr+3\left(y+z\frac{\mathrm dz}{\mathrm dy}\right)\left(x\frac{\mathrm dz}{\mathrm dx}-z\right)\Big\}\\
&=\varepsilon ik\zeta\omega\left\{\frac{\mathrm d\dfrac{x\left(\frac{\mathrm dz}{\mathrm dy}\right)}{r^3}}{\mathrm dx}-\frac{\mathrm d\dfrac{x\left(\frac{\mathrm dz}{\mathrm dx}\right)-z}{r^3}}{\mathrm dy}\right\}
\end{aligned}
\]

Um nun die Gesamtwirkung parallel zur $x$-Achse zu bestimmen, nennen wir die Projektion von I auf die $x,y$-Ebene, also die Gesamtheit aller $\omega$, III. Wir haben daher das Integral $\int\omega X$ über alle $\omega$ zu bestimmen. Schreiben wir $\mathrm dx\mathrm dy$ anstelle von $\omega$, so müssen wir die doppelte Integration von $X\mathrm dx\mathrm dy$ ausführen.

Dabei hat man
\[
\varepsilon ik\zeta\mathrm dy.\left\{\frac{\mathrm d\dfrac{x\left(\frac{\mathrm dz}{\mathrm dy}\right)}{r^3}}{\mathrm dx}.\mathrm dx\right\}
\]
und
\[
\varepsilon ik\zeta\mathrm dx.\left\{\frac{\mathrm d\dfrac{x\left(\frac{\mathrm dz}{\mathrm dx}\right)-z}{r^3}}{\mathrm dy}.\mathrm dy\right\}
\]
getrennt zu betrachten. Für den ersten Ausdruck teilt man III in unendlich viele unendlich schmale Streifen parallel zur $x$-Achse ein, für den zweiten in ähnliche Streifen parallel zur $y$-Achse. Daraus folgt dann sehr leicht, dass das Ganze gleich
\[
\varepsilon ik\zeta\int\frac{x\mathrm dz-z\mathrm dx}{r^3}=\varepsilon ik\zeta\int\frac{x\dfrac{\mathrm dz}{\mathrm ds}-z\dfrac{\mathrm dx}{\mathrm ds}}{r^3}.\mathrm ds
\]
ist, wobei über den gesamten Rand von III integriert wird und man ihn in der Richtung durchläuft, in der III rechts liegt.

Auf ähnliche Weise erhält man für die Summe aller $Y\omega$
\[
\varepsilon ik\zeta\int\frac{y\mathrm dz-z\mathrm dy}{r^3}=\varepsilon ik\zeta\int\frac{y\dfrac{\mathrm dz}{\mathrm ds}-z\dfrac{\mathrm dy}{\mathrm ds}}{r^3}.\mathrm ds
\]
Damit ist in Verbindung mit [Nr. 14] das \textsc{Ampère}sche Gesetz bewiesen.

%
\SourceLeaf{633}
\begin{center}[20]\par\medskip[\textit{C. F. Gauss an W. Weber.}]\end{center}
Hochgeschätzter Freund,

Seit Anfang dieses Jahres wird meine Zeit unablässig auf so vielfältige Weise beansprucht und zersplittert. Zugleich ist mein Gesundheitszustand für längeres Arbeiten so wenig günstig gewesen, dass ich bisher gar nicht dazu gekommen bin, den kleinen Aufsatz durchzugehen, den Sie mir vor zwei Monaten freundlicherweise geschickt haben. Erst jetzt konnte ich ihn flüchtig durchsehen. Dabei habe ich jedoch erkannt, dass das Thema zu denselben Untersuchungen gehört, mit denen ich mich vor etwa 10 Jahren (ich meine besonders 1834–1836) sehr eingehend beschäftigt habe. Um ein gründliches und erschöpfendes Urteil über Ihren Aufsatz abgeben zu können, genügt es nicht, \textit{diesen} durchzulesen. Ich müsste mich vielmehr erst wieder ganz in meine eigenen Arbeiten aus jener Zeit einarbeiten. Das würde umso länger dauern, als ich bei einer versuchsweisen Durchsicht meiner Papiere bisher nur einige Bruchstücke gefunden habe, obwohl wahrscheinlich noch viel mehr vorhanden ist, wenn auch nicht in vollständig geordneter Form.

Wenn ich mir aber, nachdem mir diese Gegenstände seit mehreren Jahren fremd geworden sind, ein Urteil aus dem Gedächtnis erlauben darf, so würde ich meinen, dass \textsc{Ampère}, wenn er noch lebte, von vornherein entschieden dagegen protestieren würde, wenn Sie sein Grundgesetz durch die Formel
\[
-\frac{\alpha\alpha'}{rr}ii'\sin\theta\sin\theta'\cos\varepsilon\tag*{(I)}
\]
ausdrücken. Denn das Gesetz ist etwas ganz anderes, nämlich das, was in der Formel
\[
-\frac{\alpha\alpha'}{rr}ii'\left(\tfrac12\cos\theta\cos\theta'+\sin\theta\sin\theta'\cos\varepsilon\right)\tag*{(II)}
\]
steht. Ich glaube auch nicht, dass \textsc{Ampère} mit der zusätzlichen Anmerkung zufrieden wäre, die Sie in einem späteren Brief erwähnen. Sie stellen den Unterschied dort so dar, dass \textsc{Ampères} Formel eine \textit{allgemeinere} sei, von der Form $-\dfrac{\alpha\alpha'}{rr}(F\cos\theta\cos\theta'+G\sin\theta\sin\theta'\cos\varepsilon)$. Dabei habe \textsc{Ampère} aus Versuchen $F=\tfrac12G$ abgeleitet, während Sie glauben, mit demselben Recht den Wert $F=0$ ansetzen zu können, weil seine Versuche nicht sehr genau seien. In jedem anderen als dem vorliegenden Fall würde ich zugeben, dass ein Dritter sich zu dieser Meinungsverschiedenheit zwischen Ihnen und \textsc{Ampère} etwa so äußern könnte.

\SourceLeaf{634}
Ob man dies (wie Sie) nur als eine Abwandlung des \textsc{Ampère}schen Gesetzes ansieht oder

ob es (wie \textsc{Ampère} die Sache meines Erachtens ansehen müsste) darauf hinausläuft, seine Grundformel vollständig umzustürzen und durch eine wesentlich andere zu ersetzen,

sei im Grunde doch kaum mehr als ein müßiger Streit um Worte. Wie gesagt, in jedem anderen Fall würde ich das gern einräumen, da niemand \textit{in verbis facilior} sein kann als ich. Im vorliegenden Fall ist der Unterschied aber eine Lebensfrage. Die ganze Theorie \textsc{Ampères} von der Austauschbarkeit des Magnetismus mit galvanischen Strömen hängt vollständig von der Richtigkeit der Formel II ab und geht ganz verloren, wenn an ihrer Stelle eine andere gewählt wird.

Ich kann Ihnen nicht widersprechen, wenn Sie die Versuche von \textsc{Ampère} für nicht sehr schlüssig halten, zumal ich seine klassische Abhandlung nicht zur Hand habe und mich überhaupt nicht daran erinnere, wie er seine Versuche durchgeführt hat. Doch selbst wenn er die Unvollkommenheit seiner Versuche einräumen würde, glaube ich dennoch nicht, dass er es für zulässig hielte, eine ganz andere Formel (I) zu übernehmen, an der seine ganze Theorie zerfiele, solange diese andere Formel nicht durch \textit{ganz entscheidende} Versuche bestätigt wäre. Die Bedenken, die ich Ihrem zweiten Brief zufolge selbst geäußert habe, müssen Sie missverstanden haben. Ich bin früh zu der Überzeugung gelangt und dabei geblieben, dass die oben erwähnte Austauschbarkeit \textit{notwendig} die Formel II von \textsc{Ampère} verlangt und nur andere Formeln zulässt, die für einen geschlossenen Strom mit ihr identisch werden, \textit{wenn die Wirkung in Richtung der Geraden erfolgen soll, die die beiden Stromelemente verbindet}. Lässt man diese Bedingung fallen, kann man allerdings unzählige andere Formen wählen, die aber für einen geschlossenen Strom stets dasselbe Endergebnis liefern müssen wie \textsc{Ampères} Formel. Man könnte übrigens hinzufügen, dass es für jene Zwecke stets nur um Wirkungen in messbaren Entfernungen geht. Nichts würde uns also daran hindern, anzunehmen, dass noch andere Terme zur Formel hinzukommen könnten, die nur in unmessbar kleinen Entfernungen wirksam sind (so wie zur Gravitation die molekulare Anziehung hinzutritt). Dadurch könnte die Schwierigkeit beseitigt werden, die sich aus der Abstoßung zweier aufeinanderfolgender Elemente desselben Stroms ergibt.

\SourceLeaf{635}
Um einem Missverständnis vorzubeugen, möchte ich noch darauf hinweisen, dass man die obige Formel II auch so schreiben kann
\[
-\frac{\alpha\alpha'}{rr}ii'\left(-\tfrac12\cos\theta\cos\theta'+\sin\theta\sin\theta'\cos\varepsilon\right)
\]
und dass ich nicht weiß, ob \textsc{Ampère} (dessen Abhandlung ich, wie gesagt, nicht zur Hand habe) die erste oder die zweite Schreibweise benutzt hat. Beide bedeuten dasselbe. Die erste Form schreibt man, wenn man die Winkel $\theta$, $\theta'$ an derselben (begrenzten) geraden Linie misst, diese Linie also beim zweiten Winkel in der entgegengesetzten Richtung als Schenkel wählt. Die andere Form schreibt man, wenn man eine gerade Linie unbestimmter Länge betrachtet und sie zur Messung der Winkel $\theta$, $\theta'$ beide Male in derselben Richtung heranzieht. Ebenso kann man vor die ganze Formel statt des $-$-Zeichens ein $+$-Zeichen setzen, wenn man die Anziehung anstelle der Abstoßung als positive Wirkung betrachtet.

Vielleicht gelingt es mir, mich wieder etwas mehr in diese mir inzwischen so fremd gewordenen Dinge einzuarbeiten, bis Sie mich, wie Sie mich hoffen ließen, Ende April oder Anfang Mai mit einem Besuch erfreuen. Ohne Zweifel hätte ich meine Untersuchungen längst bekannt gemacht, wenn bei ihrem Abbruch nicht gerade das gefehlt hätte, was ich als ihren eigentlichen Schlussstein ansah
\begin{center}\textit{Nil actum reputans si quid superesset agendum}\end{center}
nämlich \textit{die Ableitung} der Zusatzkräfte (die zur gegenseitigen Wirkung ruhender Teile der Elektrizität hinzukommen, wenn diese sich gegeneinander bewegen) \textit{aus der nicht augenblicklichen}, sondern sich mit der Zeit fortpflanzenden Wirkung (ähnlich wie beim Licht). Das war mir damals nicht gelungen. Soweit ich mich erinnere, ließ ich die Untersuchung aber doch nicht ganz ohne Hoffnung liegen, dass es später vielleicht gelingen könnte, wenn auch, sofern ich mich richtig erinnere, mit der persönlichen Überzeugung, dass man sich vorher eine konstruierbare Vorstellung davon machen müsse, \textit{wie} die Fortpflanzung geschieht.
\begin{center}—\quad —\quad —\quad —\quad —\quad —\quad —\quad —\quad —\quad —\quad —\quad —\quad —\quad —\quad —\quad —\end{center}
\noindent\begin{minipage}{\linewidth}
Mit herzlichen Grüßen an Ihre Geschwister und an Herrn Prof. \textsc{Möbius}

Göttingen, 19. März 1845.\hfill stets der Ihre
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}
\end{minipage}

\par\Needspace{29\baselineskip}
\SourceLeaf{636}
\begin{center}[21.]\end{center}
\noindent Lineargröße $=$ Widerstand eines gegebenen Drahts $=r$\par
\noindent Zeitgröße $=t$\par
\noindent Geschwindigkeit $=\dfrac rt$\par
\noindent Dichte $=\dfrac1{tt}=\dfrac p{r^3}$, die Dichte des Wassers beträgt etwa $\dfrac1{15\,000\,000(1'')^2}$\par
\noindent Expansibilität der Flüssigkeit $=\dfrac{rr}{t^4}=\dfrac p{rtt}$\par
\noindent Spezifische Elastizität bei einer bestimmten Temperatur $=\dfrac{rr}{tt}$\par
\noindent Beschleunigungskraft $=\dfrac r{tt}$\par
\noindent Masse $=\dfrac{r^3}{tt}=p$\par
\noindent Druck $=\dfrac{r^4}{t^4}=\dfrac{pr}{tt}$\par
\noindent Wirkung $=$ Lebend. Kraft $=$ Drehmoment $=\dfrac{r^5}{t^4}=\dfrac{prr}{tt}$\par
\noindent Wirksamkeit $=\dfrac{r^5}{t^5}=\dfrac{prr}{t^3}$\par
\noindent Erdmagnetismus $=\BareRoot{\dfrac p{rtt}}$\par
\noindent Freier Magnetismus $=$ Stärke eines ganzen Stroms $=\BareRoot{\dfrac{pr^3}{tt}}$\par
\noindent Spezifische Intensität eines galvanischen Stroms $=\BareRoot{\dfrac{pr}{tt}}$\par
\noindent Erregungskraft von Kupfer: Zink $=\BareRoot{\dfrac{pr^3}{t^4}}$\par
\noindent Leitungsvermögen eines bestimmten Metalls $=\dfrac t{rr}$\par

%
\begin{center}KUGELFUNKTIONEN.\end{center}
\begin{center}[1.]\end{center}
Das folgende Verfahren zerlegt $P$, \textit{eine homogene Funktion} von $x,y,z$ der Ordnung $i$, in \textit{reine Kugelfunktionen}.

Man setze
\[
\frac{\mathrm d\mathrm dP}{\mathrm dx^2}+\frac{\mathrm d\mathrm dP}{\mathrm dy^2}+\frac{\mathrm d\mathrm dP}{\mathrm dz^2}=P'=fP,\quad fP'=P'',\quad fP''=fP''',\ \text{etc.}
\]
und schreibe der Kürze halber $xx+yy+zz=\rho$. Man bringt dann $P$ in die Form
\[
P=A+\rho B+\rho\rho C+\rho^3D+\text{usw.}
\]
sodass $A$, $B$, $C$, $D$ usw. reine Kugelfunktionen sind. Dazu dienen die folgenden Gleichungen
\SourceLeaf{637}
\[
\begin{aligned}
P&=A+\rho B+\rho\rho C+\rho^3D+\rho^4E+\text{usw.}\\
P'&=2(2i-1)B+4(2i-3)\rho C+6(2i-5)\rho\rho D\\
&\qquad+8(2i-7)\rho^3E+\text{usw.}\\
P''&=2.4(2i-3)(2i-5)C+4.6(2i-5)(2i-7)\rho D\\
&\qquad+6.8(2i-7)(2i-9)\rho\rho E+\text{usw.}\\
P'''&=2.4.6(2i-5)(2i-7)(2i-9)D\\
&\qquad+4.6.8(2i-7)(2i-9)(2i-11)\rho E+\text{usw.}\\
P''''&=2.4.6.8(2i-7)(2i-9)(2i-11)(2i-13)E+\text{usw.}
\end{aligned}
\]

Man kann diese Gleichungen auch anders darstellen, indem man die in $\rho\, .\, .\, .\,RR$ angegebene Ersetzung vornimmt und bei den Differentiationen nur $R$ als veränderlich betrachtet.
\[
\frac{\mathrm d\mathrm d.R^{-i}P}{\mathrm dR^2}+R^{-i}.P'=i(i+1).R^{-i-2}P
\]

\begin{center}[2.]\\\textit{Geometrische Bedeutung der Kugelfunktionen.}\end{center}
$P$ ist der unbestimmte Punkt.

$A$, $B$, $C$, $D$ usw. sind festgelegte Punkte.

Kugelfunktion erster Ordnung $\alpha\cos PA$

Zweite Ordnung
\[
\alpha\cos PA.\cos PC+\beta\cos PB.\cos PD
\]
wobei sich $A$, $B$, $C$, $D$ auf vier Flächen eines regelmäßigen Oktaeders beziehen.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,line width=.42pt,inner sep=1pt]
  \coordinate (A) at (-1.38,0);
  \coordinate (B) at (0,1.39);
  \coordinate (C) at (1.35,0);
  \coordinate (D) at (0,-1.42);
  \draw (A) .. controls (-1.06,.56) and (-.57,1.07) .. (B)
            .. controls (.52,1.12) and (1.06,.57) .. (C)
            .. controls (1.09,-.51) and (.55,-1.10) .. (D)
            .. controls (-.59,-1.11) and (-1.10,-.52) .. (A) -- cycle;
  \draw[dash pattern=on 1.4pt off .75pt] (A) -- (C) (B) -- (D);
  \node[left]  at (A) {$\mathrm A$};
  \node[above] at (B) {$\mathrm B$};
  \node[right] at (C) {$\mathrm C$};
  \node[below] at (D) {$\mathrm D$};
  \node[anchor=west]  at (.035,.72)  {\scriptsize $45^\circ$};
  \node[anchor=west]  at (.035,-.61) {\scriptsize $45^\circ$};
  \node[anchor=north] at (-.66,-.05) {\scriptsize $45^\circ$};
  \node[anchor=north] at (.65,-.05)  {\scriptsize $45^\circ$};
  \node[anchor=west]  at (.78,.89)   {\scriptsize $60^\circ$};
\end{tikzpicture}
\end{center}
Dritte Ordnung
\[
\alpha\cos PA.\cos PB.\cos PC+\beta\cos PA'.\cos PB'.\cos PC'
\]
wobei $A$, $B$, $C$ auf einem Großkreis liegen und $A'$, $B'$, $C'$ auf einem anderen. Dabei gilt $AB=BC=CA=A'B'=B'C'=C'A'=120^0$, und beide Kreise schneiden einander rechtwinklig.

Vierte Ordnung. Summe dreier Produkte aus je vier Kosinus. Die drei Großkreise schneiden einander unter rechten Winkeln.

Fünfte Ordnung. Summe dreier Produkte aus je fünf Kosinus. Die drei Großkreise schneiden einander in einem einzigen Punkt.

%
\SourceLeaf{638}
\begin{center}ZUM GEBRAUCH DES KOMPARATORS.\end{center}
\begin{center}[1.]\end{center}
Drei Mikroskope, die in annähernd gleichen Abständen aufgestellt sind, werden nacheinander über die Abschnitte eines Maßstabs gebracht, die diesen Abständen annähernd entsprechen.

Bei diesen aufeinanderfolgenden Versuchen gehen die Teilstriche des Maßstabs um die folgenden Beträge über die Sehlinien der Mikroskope hinaus
\[
\begin{array}{ccc}
a^0&b^0&c^0\\
a'&b'&c'\\
a''&b''&c''\\
a'''&b'''&c'''\\
&\text{etc.}&
\end{array}
\]
Mit $x^0,y^0,z^0;\ x',y',z';\ x''$ usw. bezeichnen wir die Fehler dieser Größen. Setzt man
\[
\begin{aligned}
a'-a''-b^0+b''+c^0-c'&=e^0\\
a''-a'''-b'+b'''+c'-c''&=e'
\end{aligned}
\]
usw., so lauten die Fehlergleichungen
\[
\begin{aligned}
x'-x''-y^0+y''+z^0-z'&=e^0\\
x''-x'''-y'+y'''+z'-z''&=e'\ \text{usw.}
\end{aligned}
\]
Danach haben die plausibelsten Werte der Fehler die Form
\[
\begin{array}{lll}
x^0=0&y^0=-h^0&z^0=h^0\\
x'=h^0&y'=-h'&z'=h'-h^0\\
x''=h'-h^0&y''=-h''+h^0&z''=h''-h'\\
x'''=h''-h'&y'''=-h'''+h'&z'''=h'''-h''\\
\text{usw.}&&
\end{array}
\]
\SourceLeaf{639}
und die Hilfsgrößen $h^0,h'$ usw. hängen von den Gleichungen ab
\[
\begin{aligned}
6h^0-2h'-h''&=e^0\\
-2h^0+6h'-2h''-h'''&=e'\\
-h^0-2h'+6h''-2h'''-h''''&=e''\\
-h'-2h''+6h'''-2h''''-h^{\mathrm V}&=e'''\\
-h''-2h'''+6h''''-2h^{\mathrm V}-h^{\mathrm {VI}}&=e''''\\
\text{etc.}&
\end{aligned}
\]

\par\Needspace{5\baselineskip}
\begin{center}[2.]\end{center}
Anordnung der Längenvergleiche, um einen Abschnitt eines geteilten Maßstabs in Teilen des gesamten Maßstabs zu bestimmen.

\textit{Beispiel.} Die Teilstriche des Maßstabs waren mit Zahlen von 0 bis 840 bezeichnet. Der Abschnitt von 0 bis 87 sollte in Teilen des gesamten Maßstabs von 0 bis 840 bestimmt werden. — Als Abkürzung soll
\[
0\ .\ 87\ .\ 174=\alpha
\]
bedeuten, dass sich beim Vergleich der Länge von 0 bis 87 mit der Länge von 87 bis 174 ergeben hat, dass die erste um $\alpha$ Mikrometerteilungen größer ist als die zweite, und so fort.
\begin{center}Anordnung:\end{center}
\[
\begin{array}{rcrcrcl}
0&.&87&.&174&=&\alpha\\
0&.&174&.&348&=&\beta\\
0&.&348&.&696&=&\gamma\\
840&.&696&.&552&=&\delta\\
840&.&552&.&264&=&\varepsilon\\
0&.&264&.&528&=&\zeta\\
840&.&528&.&216&=&\eta\\
0&.&216&.&432&=&\theta\\
840&.&432&.&24&=&\iota\\
0&.&24&.&48&=&\kappa\\
0&.&48&.&96&=&\lambda\\
0&.&96&.&192&=&\mu\\
0&.&192&.&384&=&\nu\\
0&.&384&.&768&=&\pi\\
840&.&768&.&696&=&\rho
\end{array}
\]

\SourceLeaf{640}
\textit{Berechnung.} Bezeichnet man die gesamte Länge des Maßstabs mit $840'$, die gesuchte Länge (von 0 bis 87) mit $87'$, die Länge von 87 bis 174 mit $174'-87'$ usw., so erhält man die folgenden Gleichungen:
\[
\begin{aligned}
2\ .\ 87'-\alpha&=174'\\
2\ .\ 174'-\beta&=348'\\
2\ .\ 348'-\gamma&=696'\\
2\ .\ 696'-840'+\delta&=552'\\
2\ .\ 552'-840'+\varepsilon&=264'\\
2\ .\ 264'-\zeta&=528'\\
2\ .\ 528'-840'+\eta&=216'\\
2\ .\ 216'-\theta&=432'\\
2\ .\ 432'-840'+\iota&=24'\\
2\ .\ 24'-\kappa&=48'\\
2\ .\ 48'-\lambda&=96'\\
2\ .\ 96'-\mu&=192'\\
2\ .\ 192'-\nu&=384'\\
2\ .\ 384'-\pi&=768'\\
2\ .\ 768'-840'+\rho&=696'
\end{aligned}
\]
Daraus ergibt sich
\[
\begin{aligned}
696'&=-840'+\rho-64.840'+64\iota-256.840'+256\eta-1024.840'\\
&\quad-2\pi-128\theta-512\zeta+1024\varepsilon\\
&\quad-4\nu-2048.840'\\
&\quad-8\mu+2048\delta\\
&\quad-16\lambda+4096.696'\\
&\quad-32\kappa
\end{aligned}
\]
Somit gilt, wenn $840'=L$, $696'=y$, $87'=z$,
\SourceLeaf{641}
\[
\begin{aligned}
3393L&=4095y+\rho\\
&\qquad-2\pi\\
&\qquad-4\nu\\
&\qquad-8\mu\\
&\qquad-16\lambda\\
&\qquad-32\kappa\\
&\qquad+64\iota\\
&\qquad-128\theta\\
&\qquad+256\eta\\
&\qquad-512\zeta\\
&\qquad+1024\varepsilon\\
&\qquad+2048\delta
\end{aligned}
\]
\[
z=\tfrac18y+\tfrac12\alpha+\tfrac14\beta+\tfrac18\gamma
\]
Danach erhält man den gesuchten Wert von $z=87'$ in Teilen des gesamten Maßstabs $L=840'$, wenn das Mikrometer geprüft ist und dadurch feststeht, dass der Wert seiner Teilungen gleich ist und in Teilen des Abstands zweier nach der obigen Anordnung eingestellter Teilstriche des Maßstabs (zum Beispiel in Teilen der Länge von 87 bis 96) angegeben ist.

%
\begin{center}ALLGEMEINE FORMELN FÜR DIE WIRKUNG EINES LEUCHTENDEN PUNKTS $P$ AUF EINEN PUNKT $p$.\end{center}
I. Der Punkt $P$ sei von $p$ durch eine geschlossene oder unendliche Fläche getrennt. Ihr offener Teil heiße $s$. Es sei $\mathrm ds$ ein Element von $s$ und $R,r$ seine Abstände von $P,p$. Es sei $\rho$ eine unbestimmte Normale zu $\mathrm ds$, die zu der Seite weist, auf der $p$ liegt, $\lambda$ eine Wellenlänge, $\dfrac{2\pi i}{\lambda}=\alpha$ und $w$ der Winkel zwischen $R$ und $r$. Dann wird der Schwingungszustand in $p$ durch
\[
\int\frac{\mathrm ds}{Rr}\left(\frac{\partial R}{\partial\rho}+\frac{\partial r}{\partial\rho}\right)\frac{e^{\alpha(R+r)}}{\sin w}
\]
ausgedrückt, wobei sich das Integral über alle Teile von $s$ erstreckt. Offenbar sind hier $\dfrac{\partial R}{\partial\rho},-\dfrac{\partial r}{\partial\rho}$ die Sinus der Neigungswinkel von $R$ und $r$ gegenüber $\mathrm ds$.
\SourceLeaf{642}

II. Der Flächenbereich $s$ sei durch die Linie $u$ begrenzt. Es sei $\mathrm du$ ein. Element von $u$ und $R,r$ seine Abstände von $P$ und $p$. Es sei $w$ der Winkel zwischen $R$ und $r$ und $v$ der Winkel zwischen $u$ und der Ebene durch $R,r$.

Dann ist der Schwingungszustand in $p$
\[
=\int\frac{\mathrm du.\sin v}{Rr.\sin w}e^{\alpha(R+r)}
\]
Kürzer gefasst

Es seien $x,y,z$ die Koordinaten jedes Punkts im Raum. Für die beiden Punkte gelte
\[
\begin{array}{lccc}
P\, .\, .\, .&0,&0,&0\\
p\, .\, .\, .&0,&0,&h
\end{array}
\]
Der Schwingungszustand in $p$ ist dann
\[
=\int\frac{x\mathrm dy-y\mathrm dx}{xx+yy}.e^{\alpha(R+r)}:h
\]
wobei sich das Integral über die Randlinie erstreckt. Oder kürzer, wenn $\dfrac yx=\operatorname{tg}\theta$,
\[
=\int e^{\alpha(R+r)}\mathrm d\theta:h
\]

%
\par\nopagebreak[4]\medskip\noindent\makebox[\linewidth][c]{\rule{.20\linewidth}{.35pt}}\par
%
\SourceLeaf{643}
\section*{BEMERKUNGEN.}
\addcontentsline{toc}{section}{Bemerkungen}
\par\nopagebreak[4]\smallskip\noindent\makebox[\linewidth][c]{\rule{.08\linewidth}{.35pt}}\par

Die hier unter 21 Nummern zusammengestellten, bruchstückhaft aufgezeichneten Untersuchungen stammen aus recht weit auseinanderliegenden Zeiten. Nr. 1 und 2 finden sich in einem Tagebuch zwischen den Protokollen von Beobachtungen, die im März, Juni und Juli 1833 zu den durch Magnete induzierten galvanischen Strömen angestellt wurden. Nr. 6, 12, 18 und 21 stehen auf gesonderten Blättern. Außer Nr. 18, die ein Datum trägt, lassen sie sich nicht genauer datieren. Die übrigen Nummern, mit Ausnahme des Briefes [20.], sind hier in derselben Reihenfolge wiedergegeben wie in einem Notizbuch, in dem allerdings zahlreiche Ausführungen zu ganz anderen Themen zwischen ihnen stehen. Die letzte dieser Nummern mit dem Beweis des Fundamentalsatzes von \textsc{Ampère} wurde erst nach 1843 eingetragen. Die anderen scheinen aus der Zeit von 1833 bis 1836 zu stammen.

Die verschiedenen Formen, die hier für das Gesetz der Wechselwirkungen zwischen galvanischen Stromelementen angenommen werden, folgen alle aus dem vor allem in Nr. 20 hervorgehobenen Prinzip, dass Magnetismus und galvanische Ströme austauschbar sind. Die in diesem Brief angesprochenen Untersuchungen von \textsc{Wilhelm Weber} bilden die Vorarbeiten zu einer Theorie, deren Aufstellung 1846 in der ersten Abhandlung über elektrodynamische Maßbestimmungen vollendet wurde. Nach dieser Theorie wird die gesamte Wechselwirkung zwischen zwei elektrischen Teilchen (wobei $e$, $e'$ mit den entsprechenden Vorzeichen versehen sind) im gegenseitigen Abstand $r$ durch
\[
ee'\left(\frac1{rr}-\frac1{cc}\frac1{rr}\frac{\mathrm dr^2}{\mathrm dt^2}+\frac2{cc}\frac1r\frac{\mathrm ddr}{\mathrm dt^2}\right)
\]
gemessen. Ein positiver Wert dieser Größe bedeutet Abstoßung, ein negativer Anziehung. In dem Ausdruck bezeichnet $t$ die Zeit und $c$ eine Geschwindigkeit. Bei ihren Untersuchungen (1855) zur Rückführung der Stromstärkemessungen auf mechanisches Maß fanden \textsc{Kohlrausch} und \textsc{Weber} für diese Geschwindigkeit den Wert $439450.10^6\,\dfrac{\text{Millimeter}}{\text{Sekunde}}$.

\SourceLeaf{644}

Der Lehrsatz in Nr. 4 hat eine rein geometrische Form erhalten. Wegen seiner Bedeutung für die Theorie der galvanischen Ströme glaubte ich, ihm hier seinen Platz geben zu müssen. Das Integral, das die Anzahl der Umschlingungen der geschlossenen Kurve $s$ mit dem System geschlossener Kurven $s'$ bestimmt, ergibt, wenn man für $\mathrm ds'$ die Elemente aller im Raum vorhandenen geschlossenen galvanischen Ströme einsetzt, die algebraische Summe der Stärken derjenigen Ströme, die eine von $s$ begrenzte, im Übrigen aber beliebig gewählte Fläche durchdringen. Bei dieser Deutung der $\mathrm ds'$ ist das Integral selbst jedoch gleich $\dfrac1{4\pi}\int\dfrac{\mathrm dV}{\mathrm ds}\mathrm ds$, wenn $V$ wie in Nr. 9 die Potenzialfunktion für die magnetischen Wirkungen der Ströme $s'$ bezeichnet. Der Satz entspricht also dem Satz, den \textsc{Gauss} in seiner Abhandlung über die Anziehung der Ellipsoide aufgestellt hat. Dieser bestimmt die Masse innerhalb einer geschlossenen Fläche $(\omega)$ aus den nach innen gerichteten Normalkräften ihrer Anziehung $\left(\dfrac{\mathrm dV}{\mathrm dN}\right)$ an der Fläche durch $\dfrac1{4\pi}\int\dfrac{\mathrm dV}{\mathrm dN}\mathrm d\omega$.

Den angegebenen Wert des obigen Integrals $\dfrac1{4\pi}\allowbreak\int\dfrac{\mathrm dV}{\mathrm ds}\mathrm ds$ erhält man zum Beispiel, indem man die Integralausdrücke für die Ableitungen von $V$ nach den Koordinaten in Integrale über Flächen umwandelt, die von den einzelnen Stromleitern $s'$ begrenzt werden, wobei die Flächen $\omega$ beliebig gewählt sind. Ein in Art. 38 der allgemeinen Theorie des Erdmagnetismus angedeuteter Satz gibt den Unterschied der Werte der Potenzialfunktion an entsprechenden Stellen auf beiden Seiten einer Fläche an, die auf beiden Seiten in geeigneter Weise mit entgegengesetztem magnetischem Fluidum belegt ist. Nach diesem Satz zeigt die so erhaltene Form der Ableitung von $V$ nach $s$ unmittelbar, dass das gesuchte Integral gleich der algebraischen Summe der Stärken der Ströme ist, die in den Begrenzungslinien der von der Kurve $s$ durchsetzten Flächen $\omega'$ fließen.

Integrale über eine geschlossene Kurve $s$ lassen sich mit dem folgenden Satz in Integrale über eine von $s$ begrenzte Fläche $\omega$ umwandeln. Für beliebige rechtwinklige gerad- oder krummlinige Koordinaten $\xi,\eta,\zeta$ wird das Quadrat des Längenelements allgemein durch einen Ausdruck der Form
\[
\xi'\xi'\mathrm d\xi^2+\eta'\eta'\mathrm d\eta^2+\zeta'\zeta'\mathrm d\zeta^2
\]
dargestellt. Sind an den Punkten der Fläche $\omega$ beliebige Funktionen $\lambda,\mu,\nu$ der Koordinaten $\xi,\eta,\zeta$ mitsamt ihren ersten Ableitungen stetig veränderlich, so gilt stets die Gleichung
\[
\begin{aligned}
&\int\left(\lambda\frac{\mathrm d\xi}{\mathrm ds}+\mu\frac{\mathrm d\eta}{\mathrm ds}+\nu\frac{\mathrm d\zeta}{\mathrm ds}\right)\mathrm ds\\
&=\int\left\{\left(\frac{\mathrm d\mu}{\mathrm d\zeta}-\frac{\mathrm d\nu}{\mathrm d\eta}\right)\frac{\xi'}{\eta'\zeta'}\frac{\mathrm d\xi}{\mathrm dn}+\left(\frac{\mathrm d\nu}{\mathrm d\xi}-\frac{\mathrm d\lambda}{\mathrm d\zeta}\right)\frac{\eta'}{\zeta'\xi'}\frac{\mathrm d\eta}{\mathrm dn}\right.\\
&\qquad\left.+\left(\frac{\mathrm d\lambda}{\mathrm d\eta}-\frac{\mathrm d\mu}{\mathrm d\xi}\right)\frac{\zeta'}{\xi'\eta'}\frac{\mathrm d\zeta}{\mathrm dn}\right\}\mathrm d\omega
\end{aligned}
\]
unter der Voraussetzung, dass $\xi,\eta,\zeta$ im ersten Integral die Koordinaten eines Punkts des Längenelements $\mathrm ds$, im zweiten $\xi,\eta,\zeta$ die Koordinaten eines Punkts des Flächenelements $\mathrm d\omega$ und $n$ die Normale zu diesem Flächenelement bezeichnen. Die positive Richtung der Normalen ist folgendermaßen zu wählen. Es sei $\mathrm dt$ das erste Element einer Kurve, die von einem Punkt des Elements $\mathrm ds$ ausgeht, zu diesem Element senkrecht steht und in der Fläche $\omega$ liegt. Dann müssen die positiven Richtungen von $\xi'\mathrm d\xi$, $\eta'\mathrm d\eta$, $\zeta'\mathrm d\zeta$ durch stetige Verschiebung des Koordinatensystems im Raum der Reihe nach mit den positiven Richtungen von $\mathrm dn$, $\mathrm ds$, $\mathrm dt$ zur Deckung gebracht werden können.

\SourceLeaf{645}

Die wiederholte Anwendung dieses Satzes liefert auch den Beweis des Fundamentalsatzes von \textsc{Ampère} in der allgemeinen Form, in der die Potenzialfunktion für die Wechselwirkung zwischen den auf bestimmte Weise mit magnetischem Fluidum belegten Flächen unmittelbar auf die Potenzialfunktion für die Wechselwirkung zwischen galvanischen Strömen zurückgeführt wird, deren Lage und Stärke durch diese Flächen und die Magnetisierung bestimmt sind.

Dem Beweis in Nr. 9 für die Gleichheit der Werte der verschiedenen Ausdrücke für die Potenzialfunktion $V$ kann man eine symmetrische Form geben, indem man die Funktion $R$
\[
\begin{aligned}
={}&xx\operatorname{arctang}\frac{yz}{xr}+yy\operatorname{arctang}\frac{zx}{yr}+zz\operatorname{arctang}\frac{xy}{zx}\\
&+2yzi\operatorname{arctang}\frac{xi}r+2zxi\operatorname{arctang}\frac{yi}r+2xyi\operatorname{arctang}\frac{zi}r
\end{aligned}
\]
einführt, in der $i$ für $\BareRoot{-1}$ steht, und berücksichtigt, dass die Gleichungen
\[
\begin{array}{ll}
\dfrac{\mathrm ddR}{\mathrm dx^2}=2\operatorname{arctang}\dfrac{yz}{xr},&\dfrac{\mathrm ddR}{\mathrm dy\mathrm dz}=2i\operatorname{arctang}\dfrac{xi}r\\[5pt]
\dfrac{\mathrm ddR}{\mathrm dy^2}=2\operatorname{arctang}\dfrac{zx}{yr},&\dfrac{\mathrm ddR}{\mathrm dz\mathrm dx}=2i\operatorname{arctang}\dfrac{yi}r\\[5pt]
\dfrac{\mathrm ddR}{\mathrm dz^2}=2\operatorname{arctang}\dfrac{xy}{zr}.&\dfrac{\mathrm ddR}{\mathrm dx\mathrm dy}=2i\operatorname{arctang}\dfrac{zi}r
\end{array}
\]
\[
\frac{\mathrm ddR}{\mathrm dx^2}+\frac{\mathrm ddR}{\mathrm dy^2}+\frac{\mathrm ddR}{\mathrm dz^2}=(2m+1)\pi,\qquad\frac{\mathrm d^3R}{\mathrm dx\mathrm dy\mathrm dz}=-2\frac1r
\]
gelten. Mit den Ableitungen der Funktion $R(x,y,z)$ lassen sich auch die Potenzialfunktionen für die magnetische Wirkung galvanischer Ströme in endlicher Form darstellen, deren Leiter aus geradlinigen, zu den Achsen eines rechtwinkligen Koordinatensystems parallelen Abschnitten bestehen.

Die Kenntnis der Anordnung der Längenvergleiche, mit der \textsc{Gauss} einen Abschnitt eines geteilten Maßstabs in Teilen des gesamten Maßstabs bestimmte, verdanken wir der Aufzeichnung, die sich Herr Geheimer Hofrat \textsc{Weber} im Jahr 1839 oder 1840 gemacht hat.

Die theoretischen Untersuchungen zu den Beugungserscheinungen wurden wahrscheinlich durch das Werk zu diesem Thema angeregt, das \textsc{F. M. Schwerd} 1835 herausgab. Die beiden allgemeinen Formeln für die Wirkung eines leuchtenden Punkts $P$ auf einen Punkt $p$ sind verschieden. Man betrachte Flächenintegrale, deren Elemente von der Lage der Ebene unabhängig sind, die durch einen Punkt des zugehörigen Flächenelements $\mathrm ds$ und durch die Punkte $P$ und $p$ geht. Bei den zugehörigen Kurvenintegralen sind die Elemente ebenfalls von der Lage der Ebene unabhängig, die durch einen Punkt des zugehörigen Elements der Begrenzungslinie $u$ und durch die Punkte $P$ und $p$ geht. Ihre Differenziale bezeichnen aber nur eine Änderung des Winkels $\theta$, den jene Ebene mit einer festen Ebene durch $P$ und $p$ einschließt. Die allgemeine Umwandlung dieser Flächenintegrale in die Kurvenintegrale ergibt sich aus der Gleichung
\SourceLeaf{646}
\[
\begin{aligned}
\int Q\mathrm d\theta=\int\frac{h.Q.\sin v.\mathrm du}{rR\sin w}
={}&\int\frac h{rR}.\frac1{2\sin\frac12w^2}.\frac{\mathrm dQ}{\mathrm d(R-r)}\frac{\mathrm d(R+r)}{\mathrm d\rho}.\mathrm ds\\
&-\int\frac h{rR}.\frac1{2\cos\frac12w^2}.\frac{\mathrm dQ}{\mathrm d(R+r)}.\frac{\mathrm d(R-r)}{\mathrm d\rho}\,\mathrm ds
\end{aligned}
\]
Diese Gleichung ist ein Spezialfall des in der vorangehenden Bemerkung genannten Satzes, wenn $Q$ eine nur von $R$ und $r$ abhängige Größe bezeichnet, die zusammen mit ihren partiellen Ableitungen nach $R+r$ und $R-r$ an den Punkten der Fläche $s$ stetig veränderlich ist. Außerdem ist $w$ genauer als im Text bestimmt. Es bezeichnet den Winkel zwischen $R$ und $r$, den die positiven Richtungen dieser Linien einschließen, wobei diese Richtungen mit denen des fortschreitenden Lichtstrahls übereinstimmend gewählt sind.

\begin{flushright}\textsc{Schering.}\end{flushright}

\par\nopagebreak[4]\medskip\noindent\makebox[\linewidth][c]{\rule{.20\linewidth}{.35pt}}\par
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Kupfertafel des Erstdrucks von 1835. Kopenhagen und Mailand}{de-copenhagen-milan-copperplate}\hypertarget{de-copenhagen-milan-copperplate}{}\zlabel{de-copenhagen-milan-copperplate}
\begin{center}
{\Large\bfseries Beobachtete Schwankungen der Magnetnadel in Kopenhagen und Mailand\par}
\smallskip 5. und 6. November 1834\par
\medskip
\begingroup
\def\GaussCopenhagenPlateMarkers{\node[anchor=west,font=\tiny,fill=white,inner sep=.5pt] at (1244,385) {5. Nov. vorm.};
\node[anchor=west,font=\tiny,fill=white,inner sep=.5pt] at (1659,385) {nachm.};
\node[anchor=west,font=\tiny,fill=white,inner sep=.5pt] at (2277,385) {6. Nov. vorm.};
\node[anchor=west,font=\tiny,fill=white,inner sep=.5pt] at (2894,385) {nachm.};}


\endgroup
\end{center}
\noindent Anmerkung. Auf Kopenhagen beziehen sich die obere Linie, der Skalenschlüssel links und die Uhrzeit oben. Auf Mailand beziehen sich die untere Linie und die Skalenteile rechts. Die Mailänder Uhrzeiten sind um 15 Minuten kleiner als die Zeiten in der Überschrift.
\par\medskip
\noindent Editierbare KI-Nachzeichnung der Kupfertafel in Heinrich Christian Schumachers \textit{Astronomischen Nachrichten}, Band~12, Nr.~276 (1835). Die Kurven folgen den gestochenen Linien.
\par\medskip
\noindent\href{https://www.digitale-sammlungen.de/view/bsb10049437?page=231}{Kupfertafel des Erstdrucks}\par
\noindent\href{https://www.digitale-sammlungen.de/view/bsb11040033?page=277}{Nachdruck der Tafel in Schumachers Jahrbuch für 1836}\par
\clearpage
%
\SourceLeaf{647}
\section*{INHALT.}
\addcontentsline{toc}{section}{Inhalt}
\begin{center}\bfseries GAUSS WERKE BAND V.\par MATHEMATISCHE PHYSIK.\end{center}
\par\nopagebreak[4]\smallskip\noindent\makebox[\linewidth][c]{\rule{.075\linewidth}{.35pt}}\par
\begingroup\fontsize{9}{11}\selectfont\raggedright
\par\Needspace{5\baselineskip}\medskip\noindent\textit{Abhandlungen}\par\smallskip
\noindent\hangindent=1em Theorie der Anziehung homogener ellipsoidischer Körper \unskip\hspace{1em plus 1fill}\mbox{1813 März . .\quad Seite 1}\par\smallskip
\noindent\hangindent=1em Über ein neues allgemeines Grundgesetz der Mechanik \unskip\hspace{1em plus 1fill}\mbox{1829\quad — 23}\par\smallskip
\noindent\hangindent=1em Allgemeine Grundlagen der Theorie der Gestalt von Flüssigkeiten im Gleichgewicht . . .\unskip\hspace{1em plus 1fill}\mbox{1829 Sept. . .\quad — 29}\par\smallskip
\noindent\hangindent=1em Die Intensität der magnetischen Kraft der Erde, auf absolutes Maß zurückgeführt . . .\unskip\hspace{1em plus 1fill}\mbox{1832 Dez. . .\quad — 79}\par\smallskip
\noindent\hangindent=1em Allgemeine Theorie des Erdmagnetismus . . . .\unskip\hspace{1em plus 1fill}\mbox{1838\quad 119}\par\smallskip
\noindent\hangindent=1em Allgemeine Lehrsätze über Anziehungs- und Abstoßungskräfte, die umgekehrt proportional zum Quadrat der Entfernung wirken \unskip\hspace{1em plus 1fill}\mbox{1839\quad — 195}\par\smallskip
\noindent\hangindent=1em Dioptrische Untersuchungen . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1840 Dez. . .\quad — 243}\par\smallskip
\par\Needspace{5\baselineskip}\medskip\noindent\textit{Anzeigen eigener Abhandlungen.}\par\smallskip
\noindent\hangindent=1em Theorie der Anziehung homogener ellipsoidischer Körper .\unskip\hspace{1em plus 1fill}\mbox{1813 April . .\quad — 279}\par\smallskip
\noindent\hangindent=1em Allgemeine Grundlagen der Theorie der Gestalt von Flüssigkeiten im Gleichgewicht . . . .\unskip\hspace{1em plus 1fill}\mbox{1829 Okt. . .\quad — 287}\par\smallskip
\noindent\hangindent=1em Die Intensität der magnetischen Kraft der Erde, auf absolutes Maß zurückgeführt . . .\unskip\hspace{1em plus 1fill}\mbox{1832 Dez. . .\quad — 293}\par\smallskip
\noindent\hangindent=1em Allgemeine Lehrsätze in Bezug auf das umgekehrte Verhältnis usw. \unskip\hspace{1em plus 1fill}\mbox{1840 März .\quad — 305}\par\smallskip
\noindent\hangindent=1em Dioptrische Untersuchungen . . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1841 Jan. . .\quad — 309}\par\smallskip
\par\Needspace{5\baselineskip}\medskip\noindent\textit{Verschiedene Aufsätze über Magnetismus.}\par\smallskip
\noindent\hangindent=1em Erdmagnetismus und Magnetometer . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1836\quad — 315}\par\smallskip
\noindent\hangindent=1em Einleitung für die Zeitschrift: Resultate usw. . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1836\quad — 345}\par\smallskip
\noindent\hangindent=1em Ein neues Hilfsmittel für die magnetischen Beobachtungen . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1837 Okt\quad — 352}\par\smallskip
\noindent\hangindent=1em Über ein neues Instrument, das zunächst zur unmittelbaren Beobachtung von Änderungen der Intensität der horizontalen Komponente des Erdmagnetismus bestimmt ist . . . . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1837\quad — 357}\par\smallskip
\noindent\hangindent=1em Anleitung zur Bestimmung der Schwingungsdauer einer Magnetnadel . .\unskip\hspace{1em plus 1fill}\mbox{1837\quad — 374}\par\smallskip
\noindent\hangindent=1em Über ein Mittel, die Beobachtung von Ablenkungen zu erleichtern . .\unskip\hspace{1em plus 1fill}\mbox{1839\quad — 395}\par\smallskip
\noindent\hangindent=1em Zur Bestimmung der Konstanten des Bifilarmagnetometers . . . . .\unskip\hspace{1em plus 1fill}\mbox{1840\quad — 404}\par\smallskip
\noindent\hangindent=1em Vorschriften zur Bestimmung der magnetischen Wirkung, die ein Magnetstab in der Ferne ausübt . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1840\quad — 427}\par\smallskip
\SourceLeaf{648}
\noindent\hangindent=1em Über die Anwendung des Magnetometers zur Bestimmung der absoluten Deklination . . . . . . . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1841\quad Seite 436}\par\smallskip
\noindent\hangindent=1em Beobachtungen der magnetischen Inklination in Göttingen . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1841\quad — 444}\par\smallskip
\par\Needspace{5\baselineskip}\medskip\noindent\textit{Aufsätze über verschiedene Themen der mathematischen Physik.}\par\smallskip
\noindent\hangindent=1em Fundamentalgleichungen für die Bewegung schwerer Körper auf der rotierenden Erde . . . . . . . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1803\quad — 495}\par\smallskip
\noindent\hangindent=1em Über achromatische Doppelobjektive, insbesondere im Hinblick auf die vollständigere Aufhebung der Farbzerstreuung . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1817 Dez. . .\quad — 504}\par\smallskip
\noindent\hangindent=1em Brief an \textsc{Brandes} über denselben Gegenstand . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1831\quad — 509}\par\smallskip
\noindent\hangindent=1em Berichtigung der Stellung der Schneiden einer Waage . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1837 März . .\quad — 511}\par\smallskip
\par\Needspace{5\baselineskip}\medskip\noindent\textit{Physikalische Beobachtungen.}\par\smallskip
\noindent\hangindent=1em Nordlicht am 7. Januar 1831 . . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1831 Febr. . .\quad — 517}\par\smallskip
\noindent\hangindent=1em Magnetisches Observatorium in Göttingen . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1834 Aug. . .\quad — 519}\par\smallskip
\noindent\hangindent=1em Beobachtungen der magnetischen Variation in Göttingen und Leipzig . .\unskip\hspace{1em plus 1fill}\mbox{1834 Okt. . .\quad — 523}\par\smallskip
\noindent\hangindent=1em Magnetisches Observatorium in Göttingen . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1835 März . .\quad — 528}\par\smallskip
\noindent\hangindent=1em Beobachtungen der magnetischen Variation in Kopenhagen und Mailand .\unskip\hspace{1em plus 1fill}\mbox{1835 März . .\quad — 537}\par\smallskip
\noindent\hangindent=1em Magnetisches Observatorium in Göttingen . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1836 Juni . .\quad — 540}\par\smallskip
\noindent\hangindent=1em Das bei den Beobachtungsterminen anzuwendende Verfahren . . . . .\unskip\hspace{1em plus 1fill}\mbox{1836\quad — 541}\par\smallskip
\noindent\hangindent=1em Auszug aus dreijährigen täglichen Beobachtungen der magnetischen Deklination in Göttingen . . . . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1836\quad — 556}\par\smallskip
\noindent\hangindent=1em Erläuterungen zu den Terminszeichnungen und den Beobachtungszahlen .\unskip\hspace{1em plus 1fill}\mbox{1836\quad — 568}\par\smallskip
\noindent\hangindent=1em Erläuterungen zu den Terminszeichnungen und den Beobachtungszahlen .\unskip\hspace{1em plus 1fill}\mbox{1837\quad — 576}\par\smallskip
\noindent\hangindent=1em Der magnetische Südpol der Erde . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1841\quad — 580}\par\smallskip
\par\Needspace{5\baselineskip}\medskip\noindent\textit{Anzeigen fremder Schriften.}\par\smallskip
\noindent\hangindent=1em \textsc{Benzenberg.} Über die \textsc{Dalton}sche Theorie . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1830 Dez. . .\quad — 583}\par\smallskip
\noindent\hangindent=1em \textsc{Fischer.} Künstliche Magnete . . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{1832 Sept. .\quad — 591}\par\smallskip
\noindent\hangindent=1em Ergebnisse der Beobachtungen des Magnetischen Vereins . . . . .\unskip\hspace{1em plus 1fill}\mbox{1837 Juni . .\quad — 595}\par\smallskip
\noindent\hangindent=1em \textsc{Gerling.} Einrichtung des mathematisch-physikalischen Instituts . . .\unskip\hspace{1em plus 1fill}\mbox{1842 April .\quad — 596}\par\smallskip
\par\Needspace{9\baselineskip}\medskip\noindent\textit{Nachlass.}\par\smallskip
\noindent\hangindent=1em Zur Elektrodynamik . . . . . . . . . . . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{\quad — 601}\par\smallskip
\noindent\hangindent=1em Über Kugelfunktionen . . . . . . . . . . . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{\quad — 630}\par\smallskip
\noindent\hangindent=1em Zum Gebrauch des Komparators . . . . . . . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{\quad — 632}\par\smallskip
\noindent\hangindent=1em Allgemeine Formeln für die Wirkung eines leuchtenden Punkts $P$ auf einen Punkt $p$ . .\unskip\hspace{1em plus 1fill}\mbox{\quad — 635}\par\smallskip
\noindent\hangindent=1em Bemerkungen . . . . . . . . . . . . . . . . . . . . . . . . . . . .\unskip\hspace{1em plus 1fill}\mbox{\quad — 637}\par\smallskip
\par\medskip\noindent Lithografische Tafel zur Theorie des Erdmagnetismus, Seite 176.
\endgroup

\par\nopagebreak[4]\medskip\noindent\makebox[\linewidth][c]{\rule{.15\linewidth}{.35pt}}\par\nopagebreak[4]
\bigskip
\begin{center}
GÖTTINGEN,\par
\small GEDRUCKT IN DER DIETERICHSCHEN UNIVERSITÄTS-DRUCKEREI\par
W. FR. KAESTNER.
\end{center}
\clearpage
\pdfbookmark[0]{Ausgabe und Quellen}{de-edition-notes}\hypertarget{de-edition-notes}{}\zlabel{de-edition-notes}
\begin{center}\Large\textbf{Ausgabe und Quellen}\end{center}
\begingroup\small
\smallskip
\noindent Die vollständige Abhandlung umfasst alle vierzehn Artikel, die historische Anmerkung und den Zusatz. Die Titelblätter des Bandes sind enthalten. Grundlage ist der lateinische Text in Carl Friedrich Gauss, \textit{Werke}, Band V, herausgegeben von der Königlichen Gesellschaft der Wissenschaften zu Göttingen (1867), S.~3--22, mit den historischen Titelblättern. Die Titelvignette ist dem von den \href{https://archive.org/details/Werkecarlf05gausrich/page/n8/mode/1up}{University of California Libraries} digitalisierten zweiten Abdruck (Göttingen, 1877) entnommen.
\par\medskip
\noindent \href{https://github.com/KokunoYumeto/gauss-collected-works/releases/tag/gauss-original-language-2026-10-24}{Originalsprachige Ausgabe}
\par\medskip
\noindent\textbf{Historische Fassungen und verwandte Darstellung}\par\smallskip
\noindent Zum Vergleich dienten die deutsche Fassung von 1813 in der \textit{Monatlichen Correspondenz zur Beförderung der Erd- und Himmels-Kunde}, Bd.~28, S.~37--41, und die deutsche Fassung in Albert Wangerin (Hrsg.), \textit{Ueber die Anziehung homogener Ellipsoide} (Leipzig, 1890), S.~50--74. Arthur Cayleys \textit{On Gauss’s Method for the Attraction of Ellipsoids} (1857), nachgedruckt in den \textit{Collected Mathematical Papers}, Bd.~III (1890), S.~25--28, ist eine eigenständige Darstellung.
\par\medskip
\noindent \href{https://www.digitale-sammlungen.de/de/view/bsb10538617?page=43}{1813}\quad\href{https://archive.org/details/ueberdieanziehu00wanggoog}{1890}\quad\href{https://rcin.org.pl/dlibra/publication/184416/edition/170906/on-gauss-method-for-the-attraction-of-ellipsoids-cayley-arthur-1821-1895?language=en}{Cayley}
\par\medskip
\noindent\textbf{Mechanik}\par\smallskip
\noindent Die vollständige Abhandlung von 1829 mit beiden Anmerkungen von Gauß ist eine KI-Übertragung des deutschen Originals in modernes Deutsch. Sie erschien im \textit{Journal für die reine und angewandte Mathematik}, Bd.~4 (1829), S.~232--235. Grundlage ist der Text in den \textit{Werken}, Band V, S.~25--28, mit dem Titelblatt. Die englische Übersetzung von D. H. Delphenich ist zum Vergleich als einzelnes PDF und in seinen \textit{Selected Papers on Gauss’s Principle of Least Constraint} (Neo-Classical Press, 2020) zugänglich.
\par\nobreak\medskip
\noindent \href{https://doi.org/10.1515/crll.1829.4.232}{Original von 1829}\quad\href{https://www.neo-classical-physics.info/uploads/3/4/3/6/34363841/gauss_-_princ_least_constraint.pdf}{Delphenich}\quad\href{https://www.neo-classical-physics.info/uploads/3/4/3/6/34363841/selecta_on_least_constraint.pdf#page=95}{Sammlung von 2020}
\par\medskip
\Needspace{4\baselineskip}
\noindent\textbf{Flüssigkeitsgleichgewicht}\par\smallskip
\noindent Die vollständige lateinische Abhandlung mit allen 34 Artikeln und den vier Anmerkungen von Gauß ist KI-übersetzt. Grundlage sind die \textit{Werke}, Band V, S.~31--77, mit dem Titelblatt von 1830. Rudolf Heinrich Webers deutsche Übersetzung von 1903, herausgegeben von Heinrich Weber in Ostwalds Reihe (Nr.~135), ist eine eigenständige historische Fassung.
\par\smallskip
\noindent \href{https://archive.org/details/allgemeinegrund00gausgoog}{Webers deutsche Ausgabe (1903)}
\par\endgroup
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Erdmagnetismus}{de-magnetism-source-notice}\hypertarget{de-magnetism-source-notice}{}\zlabel{de-magnetism-source-notice}
\begin{center}\Large\textbf{Erdmagnetismus}\end{center}
Die vollständige lateinische Abhandlung ist nach den \textit{Werken}, Band V (1867), S.~79--118, KI-übersetzt. Sie enthält das Titelblatt mit Vortrag von 1832 und Druck von 1841, den wiederholten Titel, die Einleitung, alle 28 Artikel und die sechs historischen Anmerkungen von Gauß.

Zum Vergleich dienten die deutsche Übersetzung von Dr.~Kiel, herausgegeben von E.~Dorn (Wilhelm Engelmann, Leipzig 1894, \textit{Ostwalds Klassiker}, Nr.~53), und Susan P.~Johnsons englischer Entwurf vom Juli 1995, der auf Kiels deutscher Fassung beruht.

\noindent\href{https://archive.org/details/dieintensittde00gausuoft}{Kiel und Dorn (1894)}\quad
\href{https://21sci-tech.com/translations/gaussMagnetic.pdf}{Johnson (1995)}

\noindent
Auf dem Titelblatt der Vorlage steht \textit{ad mensuram ACSOLUTAM revocata}. Der wiederholte Titel vor der Einleitung lautet \textit{ad mensuram ABSOLUTAM revocata}.

\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Allgemeine Theorie des Erdmagnetismus: Ausgabe und Quellen}{de-erdmagnetismus-source-notice}\hypertarget{de-erdmagnetismus-source-notice}{}\zlabel{de-erdmagnetismus-source-notice}
\begin{center}\Large\textbf{Allgemeine Theorie des Erdmagnetismus}\end{center}

KI-Übertragung des deutschen Textes aus Carl Friedrich Gauss, \textit{Werke}, Band V (Göttingen, 1867), S.~119--193, in modernes Deutsch mit KI-erstelltem Satz. Die Ausgabe enthält beide Titel, die Einleitung, alle 41 Artikel und acht historische Anmerkungen, den Nachtrag mit seinen historischen redaktionellen Passagen sowie die Vergleichs- und Hilfstafeln. Die beiden Diagramme der historischen Tafel sind als bearbeitbare Nachzeichnungen mit angenäherter Schraffur und Linienstärke wiedergegeben.

Die im Text genannte historische Karte für die Werte von \(V/R\) gehört nicht zur verfügbaren bearbeitbaren Vorlage. Die drei Abteilungen der in Artikel 30 beschriebenen Karte sind in der Ausgabe von Glassmeier und Tsurutani nach den Tafeln des Ergänzungsbandes von 1839 abgebildet.

Die englische Übersetzung von Elizabeth Juliana Sabine, revidiert von Sir John Herschel, erschien in Richard Taylors \textit{Scientific Memoirs}, Band 2 (1841), S.~184--251. Sie und die revidierte Übersetzung von K.-H.~Glassmeier und B.~T.~Tsurutani in \textit{History of Geo- and Space Sciences} 5 (2014), S.~11--62, wurden zum Vergleich herangezogen. Für die heutige deutsche Terminologie dienten die IGRF-Erläuterungen des GFZ als Vergleich.

\noindent\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Deutsche Vorlage (1867)}\quad
\href{https://en.wikisource.org/wiki/Scientific_Memoirs/2/General_Theory_of_Terrestrial_Magnetism?oldid=4352379}{Sabine und Herschel (1841)}\quad
\href{https://doi.org/10.5194/hgss-5-11-2014}{Glassmeier und Tsurutani (2014)}\quad
\href{https://isdc.gfz.de/igrf-declination-calculator/erlaeuterungen-de/}{GFZ}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Allgemeine Lehrsätze. Ausgabe und Quellen}{de-lehrsaetze-source-notice}\hypertarget{de-lehrsaetze-source-notice}{}\zlabel{de-lehrsaetze-source-notice}
\begin{center}\Large\textbf{Allgemeine Lehrsätze über Anziehungs- und Abstoßungskräfte}\end{center}

KI-Übertragung des deutschen Textes aus Carl Friedrich Gauss, \textit{Werke}, Band V (Göttingen, 1867), S.~195--242, in modernes Deutsch mit KI-erstelltem Satz. Die Ausgabe enthält das vollständige Titelblatt mit der historischen Verlagsangabe, die wiederholte Überschrift, alle 37 Artikel und die Anmerkung von Gauß zu Artikel 12. Die Abhandlung erschien ursprünglich in den \textit{Resultaten aus den Beobachtungen des magnetischen Vereins im Jahre 1839}, herausgegeben von Gauß und Weber (Leipzig, 1840).

Zum Vergleich dienten die englische Fassung in Richard Taylor (Hrsg.), \textit{Scientific Memoirs}, Band III, Teil X, Beitrag VII (1843), S.~153--196, sowie der von A.~K.~T.~Assis herausgegebene und kommentierte Anfangsauszug vom Oktober 2024. Für die heutige deutsche Terminologie wurde außerdem Alexander Mirlins \textit{Skript Elektrodynamik}, Kapitel I, \textit{Elektrostatik}, am KIT herangezogen.

\noindent\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Deutsche Vorlage (1867)}\quad
\href{https://archive.org/details/scientificmemoir03memo/page/153/mode/1up}{Englische Fassung (1843)}\quad
\href{https://www.ifi.unicamp.br/~assis/Gauss-1840.pdf}{Anfangsauszug von Assis (2024)}\quad
\href{https://www.tkm.kit.edu/downloads/ws2012_theoc/Kapitel-I-Elektrostatik.pdf}{Mirlin, Elektrostatik}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Dioptrische Untersuchungen. Ausgabe und Quellen}{de-dioptrische-source-notice}\hypertarget{de-dioptrische-source-notice}{}\zlabel{de-dioptrische-source-notice}
\begin{center}\Large\textbf{Dioptrische Untersuchungen}\end{center}

KI-Übertragung des deutschen Originals in modernes Deutsch mit KI-erstelltem Satz. Grundlage ist Carl Friedrich Gauss, \textit{Werke}, Band V (Göttingen, 1867), Blätter 249--282 der digitalen Vorlage. Die Ausgabe enthält das Titelblatt mit Impressum, den wiederholten Titel, die Einleitung und alle 22 Artikel. Die Arbeit wurde am 10.~Dezember 1840 vorgelegt. Das Titelblatt nennt den ersten Band der Abhandlungen der Göttinger Gesellschaft und das Göttinger Impressum von 1843.

Zum Vergleich dienten das Titelblatt, die Anmerkung des Übersetzers, die Einleitung und die Artikel 1--22 in Bernard Rosetts englischem Typoskript \textit{Optical Investigations} vom Juli 1941. Rosett verfasste auch den eigenständigen Anhang. Herangezogen wurde außerdem der Anfang des von W.~H.~Miller mitgeteilten englischen Auszugs in Richard Taylor (Hrsg.), \textit{Scientific Memoirs}, Bd.~III (1843), Art.~XIX, S.~490--498. Die Artikel \textit{Brechung} und \textit{Linsen} des Karlsruher Instituts für Technologie dienten als Quellen zur heutigen deutschen Fachsprache der Optik.

\noindent\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Deutsches Original (1867)}\quad
\href{https://wp.optics.arizona.edu/jsasian/wp-content/uploads/sites/33/2016/02/Gauss.pdf}{Rosett (1941)}\quad
\href{https://archive.org/details/scientificmemoir03memo/page/490/mode/1up}{Englischer Auszug (1843)}\quad
\par\smallskip\noindent\href{https://labs.physik.kit.edu/prakt-klass-physik-manuals/P1/Geometrische_Optik/doc/Hinweise-Brechung/}{KIT: Brechung}\quad
\href{https://labs.physik.kit.edu/prakt-klass-physik-manuals/P1/Geometrische_Optik/doc/Hinweise-Linsen/}{KIT: Linsen}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Anzeigen eigener Abhandlungen. Ausgabe und Quellen}{de-anzeigen-source-notice}\hypertarget{de-anzeigen-source-notice}{}\zlabel{de-anzeigen-source-notice}
\begin{center}\Large\textbf{Anzeigen eigener Abhandlungen}\end{center}

KI-Übertragung des deutschen Originals in modernes Deutsch mit KI-erstelltem Satz. Grundlage ist Carl Friedrich Gauss, \textit{Werke}, Band V (Göttingen, 1867), mit dem Abteilungstitel und der Anzeige aus den \textit{Göttingischen gelehrten Anzeigen} vom 5. April 1813, Digitalisatblätter 283--291. Die Anzeige bespricht Gauß’ Abhandlung über die Anziehung homogener Ellipsoide.

\noindent\textbf{Übersetzung des französischen Zitats von Lagrange}\par\smallskip
\noindent Ihre Lösungen kann man nur als Meisterwerke der Analysis betrachten, doch darf man sich weiterhin eine direktere und einfachere Lösung wünschen, und die stetigen Fortschritte der Analysis geben Anlass, darauf zu hoffen.

\medskip\noindent\textbf{Verwandte Darstellung}\par\smallskip
\noindent Isaac Todhunter behandelt die lateinische Abhandlung in \textit{A History of the Mathematical Theories of Attraction and the Figure of the Earth}, Bd.~II (1873), §§~1162--1175. Er nennt auch die historische deutsche Anzeige und ihren Nachdruck.

\medskip\noindent\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Deutsches Original (1867)}\quad
\href{https://www.gutenberg.org/ebooks/69832}{Todhunter (1873)}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Magnetischer Verein, 1836. Ausgabe und Quellen}{de-einleitung-1836-sources}\hypertarget{de-einleitung-1836-sources}{}\zlabel{de-einleitung-1836-sources}
\begin{center}
\Large\textbf{Einleitung zu den Beobachtungen des Magnetischen Vereins von 1836}
\end{center}

Carl Friedrich Gauss schrieb diese Einleitung für den ersten Band der \textit{Resultate aus den Beobachtungen des magnetischen Vereins}, herausgegeben von Gauss und Wilhelm Weber (Göttingen, 1837), S.~3--12. Die KI-Übertragung in modernes Deutsch mit KI-erstelltem Satz folgt der gesammelten Ausgabe in den \textit{Werken}, Band V (Göttingen, 1867), S.~345--351. Die historischen Ortsnamen und das Entfernungsmaß \textit{Meilen} folgen dieser Fassung.

\medskip\noindent\textbf{Historische englische Übersetzung}\par\smallskip
\noindent W.~Francis übersetzte die Einleitung für Richard Taylors \textit{Scientific Memoirs}, Bd.~II (London, 1841), Art.~II, S.~20--25. Professor Lloyd und Major Sabine revidierten die Übersetzung. Die historische englische Fassung steht mit Anmerkungen auch in André Koch Torres Assis (Hrsg.), \textit{Wilhelm Weber's Main Works on Electrodynamics Translated into English}, Bd.~I (Montreal, 2021), Kap.~8, S.~81--84.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Gesammelte Ausgabe (1867)}\quad
\href{https://archive.org/details/ResultateausdenBd1Gaus/page/n9/mode/2up}{Erstdruck (1837)}\par\smallskip\noindent
\href{https://archive.org/details/s1id11857360/page/n82/mode/2up}{Francis (1841)}\quad
\href{https://www.ifi.unicamp.br/~assis/Weber-in-English-Vol-1.pdf\#page=84}{Assis (2021)}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Ein neues Hilfsmittel für die magnetischen Beobachtungen. Ausgabe und Quellen}{de-anzeige-1837-10-30-sources}\hypertarget{de-anzeige-1837-10-30-sources}{}\zlabel{de-anzeige-1837-10-30-sources}
\begin{center}\Large\textbf{Ein neues Hilfsmittel für die magnetischen Beobachtungen}\end{center}

Diese Anzeige zu Carl Friedrich Gauss' Vortrag vom 19. September 1837 erschien am 30. Oktober 1837 in den \textit{Göttingischen gelehrten Anzeigen}. Die KI-Übertragung in modernes Deutsch mit KI-erstelltem Satz folgt der gesammelten Ausgabe in den \textit{Werken}, Band V (Göttingen, 1867), S.~352--356. Die Längenangaben und das Gewicht des Magneten stehen in den historischen Einheiten Meile, Fuß und Pfund.

\medskip\noindent
Gauß' eigenständige Abhandlung über dasselbe Instrument erschien in den \textit{Resultaten} für 1837, die 1838 veröffentlicht wurden. William Francis übersetzte diese Abhandlung für Richard Taylors \textit{Scientific Memoirs}, Bd.~II (1841), S.~252--267. Major Sabine und Professor Lloyd revidierten die Übersetzung. Deren Anfang wurde in André Koch Torres Assis (Hrsg.), \textit{Wilhelm Weber's Main Works on Electrodynamics Translated into English}, Bd.~I (2021), Kap.~11, zum Vergleich herangezogen.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Gesammelte Ausgabe (1867)}\quad
\href{https://www.ifi.unicamp.br/~assis/Weber-in-English-Vol-1.pdf\#page=126}{Eigenständige Abhandlung auf Englisch}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Ein neues Instrument zur Messung von Intensitätsänderungen. Ausgabe und Quellen}{de-instrument-1837-sources}\hypertarget{de-instrument-1837-sources}{}\zlabel{de-instrument-1837-sources}
\begin{center}\Large\textbf{Ein neues Instrument zur Messung von Intensitätsänderungen}\end{center}

Diese Abhandlung von Carl Friedrich Gauss erschien in den \textit{Resultaten aus den Beobachtungen des magnetischen Vereins} für 1837, herausgegeben von Gauss und Wilhelm Weber und 1838 in Göttingen veröffentlicht. Die KI-Übertragung des vollständigen Textes und aller fünf historischen Anmerkungen in modernes Deutsch mit KI-erstelltem Satz folgt der gesammelten deutschen Ausgabe in den \textit{Werken}, Band V (Göttingen, 1867), mit dem unnummerierten Anfang und S.~358--373. Die Messwerte stehen in den historischen Einheiten Meile, Fuß, Zoll und Pfund. Die Schwingungsdauer bezeichnet hier die Zeit zwischen aufeinanderfolgenden äußersten Stellungen.

\medskip\noindent
William Francis übersetzte die Abhandlung für Richard Taylors \textit{Scientific Memoirs}, Bd.~II (1841), Teil VI, Artikel VI, S.~252--266. Major Sabine und Professor Lloyd revidierten die Übersetzung. Taylors gesonderter redaktioneller Anhang reicht bis S.~267. André Koch Torres Assis gibt die Übersetzung von Francis in \textit{Wilhelm Weber's Main Works on Electrodynamics Translated into English}, Bd.~I (2021), Kap.~11, S.~123--134, mit jeweils gekennzeichneten Anmerkungen von Gauss, Taylor und Assis wieder. Zur deutschen Terminologie der Instrumente siehe Julia Bloemer und Benjamin Mirwald (Bearb.), Deutsches Museum, \textit{Messingstab mit Magnet}, Nr.~1125, Fassung vom 24. August 2016.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Gesammelte deutsche Ausgabe (1867)}\par
\noindent\href{https://archive.org/details/s1id11857360}{Übersetzung von Francis in den \textit{Scientific Memoirs} (1841)}\par
\noindent\href{https://www.ifi.unicamp.br/~assis/Weber-in-English-Vol-1.pdf\#page=126}{Ausgabe der Übersetzung von Francis durch Assis (2021)}\par
\noindent\href{https://digital.deutsches-museum.de/projekte/gruendungssammlung/detail/1125/}{Deutsches Museum, Instrumentenkatalog}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Anleitung zur Bestimmung der Schwingungsdauer einer Magnetnadel. Ausgabe und Quellen}{de-magnetic-needle-swing-sources}\hypertarget{de-magnetic-needle-swing-sources}{}\zlabel{de-magnetic-needle-swing-sources}
\begin{center}\Large\textbf{Anleitung zur Bestimmung der Schwingungsdauer einer Magnetnadel}\end{center}

Carl Friedrich Gauss’ Anleitung erschien in den \textit{Resultaten aus den Beobachtungen des magnetischen Vereins} für 1837 als Artikel IV. Diese KI-Übertragung in modernes Deutsch mit KI-erstelltem Satz folgt dem vollständigen deutschen Text in den \textit{Werken}, Bd.~V (Göttingen, 1867), mit dem unnummerierten Anfang, S.~375--394 und den fünf historischen Anmerkungen. Eine Schwingung reicht hier von einer äußersten Stellung bis zur nächsten. Die Beobachtungen und Formeln stehen in der historischen Notation und in den historischen Einheiten.

\smallskip\noindent
Zur Terminologie der Durchgangsinstrumente und der Zeitbestimmung siehe den Katalogeintrag \textit{Passageinstrument} des Deutschen Museums, herausgegeben von Julia Bloemer und Benjamin Mirwald, Nr.~701, Fassung vom 24. August 2016, sowie die Glossareinträge \textit{Auge-Ohr-Methode} und \textit{Fadenkreuz}. Zur modernen Terminologie gedämpfter Schwingungen siehe die unten verlinkten Physik-Praktikumsanleitungen des Karlsruher Instituts für Technologie.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Gesammelte deutsche Ausgabe (1867)}\par
\noindent\href{https://digital.deutsches-museum.de/projekte/gruendungssammlung/detail/701/}{Katalogeintrag zum Passageinstrument}\par
\noindent\href{https://digital.deutsches-museum.de/projekte/gruendungssammlung/glossar/}{Glossar des Deutschen Museums}\par
\noindent\href{https://labs.physik.kit.edu/prakt-klass-physik-manuals/P1/Resonanz/doc/Hinweise-Schwingung/}{KIT, Praktikum Klassische Physik, Hinweise zu Schwingungen}\par
\noindent\href{https://labs.physik.kit.edu/prakt-nebenfach-manuals/Experiments/Erzwungene_Schwingungen/}{KIT, Nebenfach-Praktikum, Erzwungene Schwingungen}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Über ein Mittel, die Beobachtung von Ablenkungen zu erleichtern. Ausgabe und Quellen}{de-deflection-1839-sources}\hypertarget{de-deflection-1839-sources}{}\zlabel{de-deflection-1839-sources}
\begin{center}\Large\textbf{Über ein Mittel, die Beobachtung von Ablenkungen zu erleichtern}\end{center}

Carl Friedrich Gauss’ Abhandlung erschien in den \textit{Resultaten aus den Beobachtungen des magnetischen Vereins} für 1839 als Artikel II. Die KI-Übertragung aller acht Artikel und der historischen Anmerkung in modernes Deutsch mit KI-erstelltem Satz folgt dem deutschen Text in den \textit{Werken}, Bd.~V (Göttingen, 1867), S.~395--403. Eine Schwingung reicht von einer äußersten Stellung bis zur nächsten. Die Schreibweise der Formeln, die Zahlentafel und die historischen Einheiten folgen der deutschen Ausgabe.

\medskip\noindent
Zur Terminologie der Instrumente siehe den Katalogeintrag \textit{Kommutator} des Deutschen Museums, herausgegeben von Julia Bloemer und Benjamin Mirwald, Nr.~1062, Fassung vom 24. August 2016.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Gesammelte deutsche Ausgabe (1867)}\par
\noindent\href{https://digital.deutsches-museum.de/projekte/gruendungssammlung/detail/1062/}{Deutsches Museum, Katalogeintrag zum Kommutator}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Zur Bestimmung der Konstanten des Bifilarmagnetometers. Ausgabe und Quellen}{de-bifilar-constants-1840-sources}\hypertarget{de-bifilar-constants-1840-sources}{}\zlabel{de-bifilar-constants-1840-sources}
\begin{center}\Large\textbf{Zur Bestimmung der Konstanten des Bifilarmagnetometers}\end{center}

Carl Friedrich Gauss’ Abhandlung erschien in den \textit{Resultaten aus den Beobachtungen des magnetischen Vereins} für 1840 als Artikel I. Die KI-Übertragung aller vierzehn Artikel und der historischen Anmerkung in modernes Deutsch mit KI-erstelltem Satz folgt dem deutschen Text in den \textit{Werken}, Bd.~V (Göttingen, 1867), S.~404--426. Die Formeln, Zahlenwerte und historischen Einheiten folgen der deutschen Ausgabe.

\medskip\noindent
Zur Terminologie der Instrumente siehe die Darstellung des Göttinger Magnetischen Vereins bei der Wiechert’schen Erdbebenwarte Göttingen und den Katalogeintrag zur Spiegelfassung für Magnetstäbe des Deutschen Museums, herausgegeben von Julia Bloemer und Benjamin Mirwald, Nr.~1117, Fassung vom 24. August 2016. Der Museumseintrag beschreibt ein Unifilarinstrument.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Gesammelte deutsche Ausgabe (1867)}\par
\noindent\href{https://www.erdbebenwarte.de/goettinger-magnetischer-verein/}{Wiechert’sche Erdbebenwarte, Göttinger Magnetischer Verein}\par
\noindent\href{https://digital.deutsches-museum.de/projekte/gruendungssammlung/detail/1117/}{Deutsches Museum, Katalogeintrag zur Spiegelfassung}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Vorschriften zur Bestimmung der magnetischen Wirkung, die ein Magnetstab in der Ferne ausübt. Ausgabe und Quellen}{de-magnetic-effect-at-distance-1840-sources}\hypertarget{de-magnetic-effect-at-distance-1840-sources}{}\zlabel{de-magnetic-effect-at-distance-1840-sources}
\begin{center}\Large\textbf{Vorschriften zur Bestimmung der magnetischen Wirkung, die ein Magnetstab in der Ferne ausübt}\end{center}

Carl Friedrich Gauss’ Abhandlung erschien in den \textit{Resultaten aus den Beobachtungen des magnetischen Vereins} für 1840 als Artikel II. Die KI-Übertragung der Einleitung und aller sieben Artikel in modernes Deutsch mit KI-erstelltem Satz folgt dem deutschen Text in den \textit{Werken}, Bd.~V (Göttingen, 1867), S.~427--435. Die Koordinaten, Vorzeichen, historischen Einheiten und beide Zahlentafeln folgen dieser Ausgabe.

\medskip\noindent
Zur Terminologie siehe die Einführung in den Erdmagnetismus des U.S. Geological Survey und die Übersicht zum Erdmagnetfeld des GFZ Helmholtz-Zentrums für Geoforschung. Für die Koordinaten gelten in dieser Abhandlung die von Gauss verwendeten Konventionen.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Gesammelte deutsche Ausgabe (1867)}\par
\noindent\href{https://doi.org/10.1007/978-3-642-49319-5_20}{Deutscher Nachdruck (1877)}\par
\noindent\href{https://www.usgs.gov/programs/geomagnetism/introduction-geomagnetism}{U.S. Geological Survey, Introduction to Geomagnetism}\par
\noindent\href{https://www.gfz.de/sektion/geomagnetismus/daten-produkte-dienste/haeufig-gestellte-fragen-zum-thema-erdmagnetismus}{GFZ, Häufig gestellte Fragen zum Thema Erdmagnetismus}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Über die Anwendung des Magnetometers zur Bestimmung der absoluten Deklination. Ausgabe und Quellen}{de-absolute-declination-1841-sources}\hypertarget{de-absolute-declination-1841-sources}{}\zlabel{de-absolute-declination-1841-sources}
\begin{center}\Large\textbf{Über die Anwendung des Magnetometers zur Bestimmung der absoluten Deklination}\end{center}

Carl Friedrich Gauss’ Abhandlung erschien in den \textit{Resultaten aus den Beobachtungen des magnetischen Vereins} für 1841 als Artikel I. Die KI-Übertragung der vollständigen Abhandlung und beider historischer Anmerkungen in modernes Deutsch mit KI-erstelltem Satz folgt dem deutschen Text in den \textit{Werken}, Bd.~V (Göttingen, 1867), S.~436--443. Der geometrische Gedankengang, die Beobachtungsdaten und die Schreibweise der Zahlen folgen dieser Ausgabe.

\medskip\noindent
Zur Terminologie des Theodoliten siehe Helmut Fuchs und Tatjana Koukal, \textit{Vermessungskunde für Forstwirte}, S.~91--92, Universität für Bodenkultur. Die Darstellung folgt Gauss’ Instrumentengeometrie und seinen Konventionen.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Gesammelte deutsche Ausgabe (1867)}\par
\noindent\href{https://doi.org/10.1007/978-3-642-49319-5_21}{Deutscher Nachdruck (1877)}\par
\noindent\href{https://boku.ac.at/fileadmin/data/H03000/H85000/H85700/skripten/857143/Vermessungskunde-FW.pdf}{Fuchs und Koukal, Vermessungskunde für Forstwirte}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Beobachtungen der magnetischen Inklination in Göttingen. Ausgabe und Quellen}{de-inclination1841-edition}\hypertarget{de-inclination1841-edition}{}\zlabel{de-inclination1841-edition}
\begin{center}\Large\textbf{Beobachtungen der magnetischen Inklination in Göttingen}\end{center}

Carl Friedrich Gauss’ Abhandlung erschien in den \textit{Resultaten aus den Beobachtungen des magnetischen Vereins} für 1841 als Artikel II. Die KI-Übertragung aller 34 Artikel und sechs historischen Anmerkungen in modernes Deutsch mit KI-erstelltem Satz folgt dem deutschen Text der \textit{Werke}, Bd.~V (Göttingen, 1867), S.~444--492. Die Beobachtungen, Tabellen und die Schreibweise der Zahlen folgen dieser Ausgabe.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Gesammelte deutsche Ausgabe (1867)}\par
\noindent\href{https://doi.org/10.1007/978-3-642-49319-5_22}{Deutscher Nachdruck (1877)}\par
\noindent\href{https://collections.whipplemuseum.cam.ac.uk/objects/12342/}{Verwandtes Robinson-Inklinometer, Whipple Museum, Inventarnummer 3781}

\medskip\noindent
Zu den von Gauss zitierten Quellen gehören Johann Caspar Horners \href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10131088_00105/full/1500,/0/default.jpg}{Artikel über das Inklinatorium}, der Bericht von Humphrey Lloyd, Edward Sabine und James Clarke Ross über \href{https://archive.org/download/reportofbritisha05unse/page/n207.jpg}{magnetische Beobachtungen in Irland} und Adolph Ermans \href{https://resolver.sub.uni-goettingen.de/purl?PPN329604732}{physikalische Beobachtungen}. Der abschließende Vergleich verweist auf \href{https://books.google.com/books?id=O_kOAAAAQAAJ&pg=PA152}{Alexandre de Humboldts Göttinger Angaben}, \href{https://doi.org/10.1017/S008045680002980X}{James D. Forbes’ Messungen} und \href{https://gdz.sub.uni-goettingen.de/id/PPN35283028X_0003_2NS}{Johann Tobias Mayers Untersuchung der Inklinationsnadel}.
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Fundamentalgleichungen für die Bewegung schwerer Körper auf der rotierenden Erde. Ausgabe und Quellen}{de-rotating-earth-edition}\hypertarget{de-rotating-earth-edition}{}\zlabel{de-rotating-earth-edition}
\begin{center}\Large\textbf{Fundamentalgleichungen für die Bewegung schwerer Körper auf der rotierenden Erde}\end{center}

Die beiden Briefe von Carl Friedrich Gauß an Johann Friedrich Benzenberg vom 2. Februar und 8. März 1803 und die vollständige Herleitung sind KI-Übertragungen des deutschen Textes der \textit{Werke}, Band V (Göttingen, 1867), S.~495--503, in modernes Deutsch. Der Satz einschließlich der bearbeitbaren Zeichnung wurde mit KI erstellt. Die Gleichungen und die angegebenen Zahlenwerte folgen der Werkausgabe.

Die Briefe und die Herleitung erschienen auch in Johann Friedrich Benzenbergs \textit{Dr. Benzenbergs Versuche über die Umdrehung der Erde} (Dortmund, bey Mallinkrodt, 1804), S.~349--353 bzw. 363--371. Das hier verlinkte Exemplar befindet sich in der ETH-Bibliothek Zürich (Rar 1913). Eine eigenständige moderne Darstellung von Fallversuchen geben S. Draszow und U. Backhaus in \textit{Dreht sich die Erde wirklich?} (Augsburg, 2003).

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Deutsche Werkausgabe (1867)}\par
\noindent\href{https://doi.org/10.3931/e-rara-14813}{Benzenbergs Buch (1804)}\par
\noindent\href{https://doi.org/10.1007/978-3-642-49319-5_23}{Deutscher Nachdruck (1877)}\par
\noindent\href{https://www.didaktik.physik.uni-due.de/backhaus/publicat/FallversucheDPG.pdf}{Draszow und Backhaus (2003)}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Über achromatische Doppelobjektive. Ausgabe und Quellen}{de-doublet-edition}\hypertarget{de-doublet-edition}{}\zlabel{de-doublet-edition}
\begin{center}\Large\textbf{Über achromatische Doppelobjektive}\end{center}

Carl Friedrich Gauß’ Abhandlung über achromatische Doppelobjektive und die Aufhebung der Farbzerstreuung ist eine KI-Übertragung des deutschen Textes der \textit{Werke}, Band V (Göttingen, 1867), S.~504--508, in modernes Deutsch. Der Satz wurde mit KI erstellt. Der vollständige Text enthält die historische Anmerkung in eckigen Klammern und beide bearbeitbaren Tabellen.

Die Abhandlung erschien im November--Dezember-Heft 1817 der von B.~von Lindenau und J.~G.~F. Bohnenberger herausgegebenen \textit{Zeitschrift für Astronomie und verwandte Wissenschaften}, Bd.~4, S.~345--351. Die Zeitschriftenfassung und die Werkausgabe sind separat verlinkt. Gauß verweist auf S.~279 und 392 von Bohnenbergers Abhandlung aus dem Jahr 1816 in Bd.~1.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Deutsche Werkausgabe (1867)}\par
\noindent\href{https://www.digitale-sammlungen.de/view/bsb10061006?page=345}{Zeitschriftenfassung (1817)}\par
\noindent\href{https://www.digitale-sammlungen.de/view/bsb10061006?page=390}{Druckfehlerverzeichnis der Zeitschrift}\par
\noindent\href{https://www.digitale-sammlungen.de/view/bsb10061003?page=287}{Bohnenberger, S.~279}\quad
\href{https://www.digitale-sammlungen.de/view/bsb10061003?page=400}{S.~392}\par
\noindent\href{https://doi.org/10.1007/978-3-642-49319-5_24}{Deutscher Nachdruck (1877)}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Brief von Gauss an Brandes. Ausgabe und Quellen}{de-brandes-edition}\hypertarget{de-brandes-edition}{}\zlabel{de-brandes-edition}
\begin{center}\Large\textbf{Brief von Gauss an Brandes}\end{center}

Der Brief von Carl Friedrich Gauß an Heinrich Wilhelm Brandes ist eine KI-Übertragung des deutschen Textes in den \textit{Werken}, Band V (Göttingen, 1867), S.~509--510, in modernes Deutsch. Der Satz wurde mit KI erstellt. Der Brief ist vollständig mit der Anmerkung der Werkausgabe in eckigen Klammern wiedergegeben.

Brandes zitiert den Brief in seinem Artikel \textit{Linsenglas} in Johann Samuel Traugott Gehlers \textit{Physikalischem Wörterbuch}, Band~6, Abteilung~1 (Leipzig, E.~B. Schwickert, 1831), S.~437--439. Das Titelblatt nennt Brandes, Gmelin, Horner, Muncke und Pfaff als Bearbeiter dieser Ausgabe. Das verlinkte Exemplar befindet sich in der ETH-Bibliothek Zürich (Rar 8737: 6/1).

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Deutsche Werkausgabe (1867)}\par
\noindent\href{https://www.e-rara.ch/zut/content/titleinfo/2538108}{Gehlers Wörterbuch (1831)}\quad
\href{https://www.e-rara.ch/i3f/v20/2538554/full/1300,/0/default.jpg}{Briefbeginn, S.~437}\par
\noindent\href{https://doi.org/10.1007/978-3-642-49319-5_25}{Deutscher Nachdruck (1877)}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Berichtigung der Schneiden einer Waage. Ausgabe und Quellen}{de-balance-edition}\hypertarget{de-balance-edition}{}\zlabel{de-balance-edition}
\begin{center}\Large\textbf{Berichtigung der Schneiden einer Waage}\end{center}

Der vollständige Bericht über Carl Friedrich Gauß’ Verfahren zur Justierung der Schneiden einer Hebelwaage ist eine KI-Übertragung des deutschen Textes in den \textit{Werken}, Band V (Göttingen, 1867), S.~511--513, in modernes Deutsch. Der Satz wurde mit KI erstellt.

Der Bericht erschien in den \textit{Göttingischen gelehrten Anzeigen}, 41.~Stück, 13. März 1837, S.~401--405. Der Nachdruck in den \textit{Astronomischen Nachrichten}, Bd.~14, Nr.~327 (1837), Sp.~241--244, nennt Gauß als Verfasser. Der Text spricht von Gauß in der dritten Person und berichtet über seinen Vortrag in der Königlichen Gesellschaft der Wissenschaften.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Deutsche Werkausgabe (1867)}\par
\noindent\href{https://api.digitale-sammlungen.de/iiif/image/v2/bsb10538714_00407/full/1150,/0/default.jpg}{Originalausgabe der Zeitschrift, S.~401}\par
\noindent\href{https://mctoon.net/wp-content/uploads/2019/12/astronomische-nachrichten-313-336.pdf\#page=141}{Nachdruck in den Astronomischen Nachrichten (1837)}\par
\noindent\href{https://doi.org/10.1007/978-3-642-49319-5_26}{Deutscher Nachdruck (1877)}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Nordlicht am 7. Januar 1831. Ausgabe und Quellen}{de-aurora-1831-edition}\hypertarget{de-aurora-1831-edition}{}\zlabel{de-aurora-1831-edition}
\begin{center}\Large\textbf{Nordlicht am 7. Januar 1831}\end{center}

Der vollständige Bericht über das Nordlicht enthält den Auszug aus Professor Gerlings Mitteilung aus Marburg und den Hinweis auf die Beobachtungen von Professor Harding in Göttingen. Grundlage der KI-Übertragung in modernes Deutsch sind Carl Friedrich Gauß’ \textit{Werke}, Band V (Göttingen, 1867), S.~517--519. Der Satz wurde mit KI erstellt. Der Bericht erschien am 28. Februar 1831 in den \textit{Göttingischen gelehrten Anzeigen}.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Deutsche Werkausgabe (1867)}\par
\noindent\href{https://doi.org/10.1007/978-3-642-49319-5_27}{Deutscher Nachdruck (1877)}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Magnetisches Observatorium in Göttingen. August 1834. Ausgabe und Quellen}{de-observatory-1834-edition}\hypertarget{de-observatory-1834-edition}{}\zlabel{de-observatory-1834-edition}
\begin{center}\Large\textbf{Magnetisches Observatorium in Göttingen}\end{center}

Der vollständige Bericht vom August 1834 über das Göttinger magnetische Observatorium mit beiden Tabellen ist eine KI-Übertragung des deutschen Textes in Carl Friedrich Gauß’ \textit{Werken}, Band V (Göttingen, 1867), S.~519--525, in modernes Deutsch. Der Satz wurde mit KI erstellt. Der Bericht beschreibt das Gebäude und die Instrumente, die verabredeten Beobachtungen der magnetischen Deklination, die Messungen der Intensität des Erdmagnetismus und Wilhelm Webers Drahtverbindung für galvanische Versuche und telegrafische Signale.

Der Bericht erschien in den \textit{Göttingischen gelehrten Anzeigen}, 128.~Stück, 9. August 1834, S.~1265--1274. Eine gekürzte Fassung erschien im \textit{Polytechnischen Journal}, Band~55 (1835), Miszellen, ab S.~393. Einen gekürzten englischen Auszug zur Telegrafie enthält der ohne Verfassernamen erschienene Beitrag \textit{Sketch of William Edward Weber}, \textit{Popular Science Monthly}, Band~40, Februar 1892.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Deutsche Werkausgabe (1867)}\par
\noindent\href{https://doi.org/10.1007/978-3-642-49319-5_28}{Deutscher Nachdruck (1877)}\par
\noindent\href{https://dingler.bbaw.de/articles/mi055069_1.html}{Gekürzte deutsche Fassung (1835)}\par
\noindent\href{https://en.wikisource.org/w/index.php?title=Popular_Science_Monthly/Volume_40/February_1892/Sketch_of_William_Edward_Weber\&oldid=8847389}{Englischer Auszug (1892)}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Beobachtungen der magnetischen Variation in Göttingen und Leipzig. Ausgabe und Quellen}{de-oct1834-edition}\hypertarget{de-oct1834-edition}{}\zlabel{de-oct1834-edition}
\begin{center}\Large\textbf{Beobachtungen der magnetischen Variation\\in Göttingen und Leipzig}\end{center}

Die vollständige Fassung der Werkausgabe von Carl Friedrich Gauß’ Bericht über die Beobachtungen am 1. und 2. Oktober 1834 ist eine KI-Übertragung aus den \textit{Werken}, Band V (Göttingen, 1867), S.~525--528, in modernes Deutsch. Der Satz wurde mit KI erstellt. Der Text enthält das Rechenbeispiel mit den sechs Ablesungen, den fünf Zwischenmitteln und dem abschließenden Mittelwert.

Die Zeitschriftenfassung erschien als Beitrag XLII in Johann Christian Poggendorffs \textit{Annalen der Physik und Chemie}, Band~33 (109), 1834, S.~426--433. Zu dieser Fassung gehören die beiden größeren Beobachtungstabellen, der Tafelverweis, die Herausgeberanmerkungen und der ausführlichere Terminplan. Maßgeblich für die Übertragung sind Text und Umfang der Werkausgabe.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Deutsche Werkausgabe (1867)}\par
\noindent\href{https://www.digitale-sammlungen.de/view/bsb10130346?page=440}{Originaler Zeitschriftenbeitrag (1834)}\par
\noindent\href{https://doi.org/10.1007/978-3-642-49319-5_29}{Deutscher Nachdruck (1877)}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Magnetische Beobachtungen. März 1835. Ausgabe und Quellen}{de-march1835-edition}\hypertarget{de-march1835-edition}{}\zlabel{de-march1835-edition}
\begin{center}\Large\textbf{Magnetische Beobachtungen\\März 1835}\end{center}

Der vollständige Bericht vom März 1835 über Carl Friedrich Gauß’ magnetische Beobachtungen liegt hier als KI-Übertragung in modernes Deutsch mit KI-erstelltem Satz vor. Grundlage ist die Fassung in den \textit{Werken}, Band V (Göttingen, 1867), S.~528--536, einschließlich der sechs Tabellenzeilen mit den Monatsmitteln und der Fußnote zur Aufhängung des Stabes. Der Bericht gibt einen Auszug aus Gauß’ Vortrag vor der Königlichen Sozietät in Göttingen wieder und spricht von ihm in der dritten Person.

Der Erstdruck erschien in den \textit{Göttingischen gelehrten Anzeigen}, Nr.~36, 7. März 1835, S.~345--357. Johann Christian Poggendorffs Zeitschrift druckte ihn als Beitrag XVI in den \textit{Annalen der Physik und Chemie}, Band~34 (110), 1835, S.~546--556, mit eigenen redaktionellen Anmerkungen und Verweisen nach.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Deutsche Werkausgabe (1867)}\par
\noindent\href{https://www.digitale-sammlungen.de/view/bsb10538708?page=351}{Erstdruck (1835)}\par
\noindent\href{https://www.digitale-sammlungen.de/view/bsb10130347?page=558}{Nachdruck in den Annalen (1835)}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Magnetnadel in Kopenhagen und Mailand. Ausgabe und Quellen}{de-copenhagen-milan-edition}\hypertarget{de-copenhagen-milan-edition}{}\zlabel{de-copenhagen-milan-edition}
\begin{center}\Large\textbf{Magnetnadel in Kopenhagen und Mailand\\5. und 6. November 1834}\end{center}

Carl Friedrich Gauß’ vollständiger Text aus den \textit{Werken}, Band V (Göttingen, 1867), S.~537--540, liegt hier als KI-Übertragung in modernes Deutsch mit KI-erstelltem Satz vor. Enthalten ist auch Gauß’ Fußnote zu Christopher Hansteens Karten der magnetischen Intensität.

Der Erstdruck erschien in Heinrich Christian Schumachers \textit{Astronomischen Nachrichten}, Band~12, Nr.~276, 21. März 1835, Sp.~185--188. Ihm ist die im Text erwähnte Kupfertafel beigegeben. Die obere Kurve zeigt Kopenhagen, die untere Mailand, jeweils mit eigener Skala.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Deutsche Werkausgabe (1867)}\par
\noindent\href{https://www.digitale-sammlungen.de/view/bsb10049437?page=103}{Erstdruck (1835)}\par
\noindent\href{https://www.digitale-sammlungen.de/view/bsb10049437?page=231}{Originale Kupfertafel (Bayerische Staatsbibliothek)}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Brief von Gauss an Schumacher. Ausgabe und Quellen}{de-schumacher1836-edition}\hypertarget{de-schumacher1836-edition}{}\zlabel{de-schumacher1836-edition}
\begin{center}\Large\textbf{Brief von Gauss an Schumacher\\23. April 1836}\end{center}

Der in den \textit{Werken}, Band V (Göttingen, 1867), S.~540--541, abgedruckte Briefauszug liegt hier als KI-Übertragung in modernes Deutsch mit KI-erstelltem Satz vor. Er enthält beide Vergleiche der Uhren Campa und Shelton.

Heinrich Christian Schumacher veröffentlichte den Auszug unter den vermischten Nachrichten in den \textit{Astronomischen Nachrichten}, Band~13, Nr.~310, 11. Juni 1836, Sp.~359. Die Übertragung folgt dem Wortlaut und der Schreibweise der Werkausgabe.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Deutsche Werkausgabe (1867)}\par
\noindent\href{https://www.digitale-sammlungen.de/view/bsb10049438?page=188}{Erstdruck (1836)}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Verfahren bei den Beobachtungsterminen. Ausgabe und Quellen}{de-verfahren-edition}\hypertarget{de-verfahren-edition}{}\zlabel{de-verfahren-edition}
\begin{center}\Large\textbf{Verfahren bei den Beobachtungsterminen}\end{center}

Carl Friedrich Gauss’ Beitrag aus den \textit{Werken}, Band V (Göttingen, 1867), S.~541--556, liegt hier als KI-Übertragung in modernes Deutsch mit KI-erstelltem Satz vor. Enthalten sind beide Anmerkungen des Verfassers, die Beobachtungsbeispiele und die Zeitpläne für die Beobachtungen.

Der Beitrag erschien zuerst als Abschnitt II der \textit{Resultate aus den Beobachtungen des magnetischen Vereins im Jahre 1836}, herausgegeben von Carl Friedrich Gauss und Wilhelm Weber (Göttingen, Dieterichsche Buchhandlung, 1837), S.~34--50. Die Übertragung folgt dem Wortlaut und der Zahlenschreibweise der Werkausgabe.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Deutsche Werkausgabe (1867)}\par
\noindent\href{https://archive.org/details/ResultateausdenBd1Gaus/page/n39/mode/2up}{Erstdruck (1837), Exemplar der Smithsonian Libraries}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Dreijährige tägliche Deklinationsbeobachtungen. Ausgabe und Quellen}{de-daily-declination-edition}\hypertarget{de-daily-declination-edition}{}\zlabel{de-daily-declination-edition}
\begin{center}\Large\textbf{Dreijährige tägliche Deklinationsbeobachtungen}\end{center}

Carl Friedrich Gauss’ Beitrag aus den \textit{Werken}, Band V (Göttingen, 1867), S.~556--568, liegt hier als KI-Übertragung in modernes Deutsch mit KI-erstelltem Satz vor. Enthalten sind die Monatsmittel, die Vergleiche der Vormittags- und Nachmittagsbeobachtungen und die Tabellen der Schwankungen.

Der Beitrag erschien zuerst als Abschnitt III der \textit{Resultate aus den Beobachtungen des magnetischen Vereins im Jahre 1836}, herausgegeben von Carl Friedrich Gauss und Wilhelm Weber (Göttingen, Dieterichsche Buchhandlung, 1837), S.~50--62. Die Übertragung folgt dem Wortlaut und der Zahlenschreibweise der Werkausgabe.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Deutsche Werkausgabe (1867)}\par
\noindent\href{https://archive.org/details/ResultateausdenBd1Gaus/page/n55/mode/2up}{Erstdruck (1837), Exemplar der Smithsonian Libraries}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Beobachtungstermine von 1836. Ausgabe und Quellen}{de-explanations1836-edition}\hypertarget{de-explanations1836-edition}{}\zlabel{de-explanations1836-edition}
\begin{center}\Large\textbf{Terminszeichnungen und Beobachtungszahlen von 1836}\end{center}

Der vollständige Auszug aus Carl Friedrich Gauss’ Erläuterungen zu den Terminszeichnungen und den Beobachtungszahlen in den \textit{Werken}, Band V (Göttingen, 1867), S.~568--576, liegt hier als KI-Übertragung in modernes Deutsch mit KI-erstelltem Satz vor. Er enthält beide Anmerkungen und die beiden Tabellen mit den Marburger Messwerten. Die Auslassungszeichen gehören zum Auszug der Werkausgabe.

Der vollständige ursprüngliche Beitrag erschien als Abschnitt V der \textit{Resultate aus den Beobachtungen des magnetischen Vereins im Jahre 1836}, herausgegeben von Carl Friedrich Gauss und Wilhelm Weber (Göttingen, Dieterichsche Buchhandlung, 1837), S.~90--103. Die Übertragung folgt dem Auszug der Werkausgabe.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Deutsche Werkausgabe (1867)}\par
\noindent\href{https://archive.org/details/ResultateausdenBd1Gaus/page/n95/mode/2up}{Erstdruck (1837), Exemplar der Smithsonian Libraries}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Beobachtungstermine von 1837. Ausgabe und Quellen}{de-explanations1837-edition}\hypertarget{de-explanations1837-edition}{}\zlabel{de-explanations1837-edition}
\begin{center}\Large\textbf{Terminszeichnungen und Beobachtungszahlen von 1837}\end{center}

Der vollständige Auszug aus Carl Friedrich Gauss’ Erläuterungen zu den Terminszeichnungen und den Beobachtungszahlen in den \textit{Werken}, Band V (Göttingen, 1867), S.~576--579, liegt hier als KI-Übertragung in modernes Deutsch mit KI-erstelltem Satz vor. Er enthält Gauss’ Anmerkung zu den Novemberbeobachtungen. Die Auslassungszeichen gehören zum Auszug der Werkausgabe.

Der vollständige ursprüngliche Beitrag erschien als Abschnitt VIII der \textit{Resultate aus den Beobachtungen des magnetischen Vereins im Jahre 1837}, herausgegeben von Carl Friedrich Gauss und Wilhelm Weber (Göttingen, Dieterichsche Buchhandlung, 1838), S.~130--137. Die Übertragung folgt dem Auszug der Werkausgabe.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Deutsche Werkausgabe (1867)}\par
\noindent\href{https://archive.org/details/ResultateausdenBd2Gaus/page/n137/mode/2up}{Erstdruck (1838), Exemplar der Smithsonian Libraries}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Der magnetische Südpol. Ausgabe und Quellen}{de-wilkes1841-edition}\hypertarget{de-wilkes1841-edition}{}\zlabel{de-wilkes1841-edition}
\begin{center}\Large\textbf{Zu Wilkes’ Beobachtungen in der Nähe des magnetischen Südpols}\end{center}

Der vollständige Auszug aus Carl Friedrich Gauss’ Brief an Heinrich Christian Schumacher in den \textit{Werken}, Band V (Göttingen, 1867), S.~580, liegt hier als KI-Übertragung in modernes Deutsch mit KI-erstelltem Satz vor. Er enthält Gauss’ vorläufige Bestimmung der Lage des Pols anhand der mitgeteilten Messungen von Wilkes.

Gauss datierte den Brief auf den 9. Februar 1841 in Göttingen. Der vollständige Brief erschien in den von Heinrich Christian Schumacher herausgegebenen \textit{Astronomischen Nachrichten}, Band~18, Nr.~417, Sp.~143--144 (Altona, 4. März 1841). Die Übertragung folgt dem Wortlaut und der Zahlenschreibweise des Auszugs der Werkausgabe.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Deutsche Werkausgabe (1867)}\par
\noindent\href{https://archive.org/details/astronomischena00berlgoog/page/n80/mode/2up}{Erstdruck des Briefs (1841)}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Über die Daltonsche Theorie. Ausgabe und Quellen}{de-dalton1830-edition}\hypertarget{de-dalton1830-edition}{}\zlabel{de-dalton1830-edition}
\begin{center}\Large\textbf{Besprechung von Benzenbergs \textit{Über die Daltonsche Theorie}}\end{center}

Carl Friedrich Gauss’ vollständige Besprechung von Johann Friedrich Benzenbergs Buch in den \textit{Werken}, Band V (Göttingen, 1867), S.~583--591, liegt hier zusammen mit dem vorangestellten Titel Besprechungen fremder Schriften als KI-Übertragung in modernes Deutsch mit KI-erstelltem Satz vor. Gauss untersucht, wie Benzenberg die Daltonsche Hypothese auf barometrische Höhenmessungen anwandte.

Die Besprechung erschien zuerst in den \textit{Göttingischen gelehrten Anzeigen}, 196. Stück, 11. Dezember 1830, S.~1945--1956. Die Übertragung folgt dem Wortlaut, der Zahlenschreibweise und den zehn Tabellen der Werkausgabe.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Deutsche Werkausgabe (1867)}\par
\noindent\href{https://gdz.sub.uni-goettingen.de/id/PPN385030444_1830_3}{Erstdruck der Besprechung (1830)}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[1]{Fischer über künstliche Magnete. Ausgabe und Quellen}{de-fischer1832-edition}
\begin{center}\Large\textbf{Besprechung von Fischers Anleitung zur Herstellung künstlicher Magnete}\end{center}

Carl Friedrich Gauss’ vollständige Besprechung von Friedrich Fischers Buch in den \textit{Werken}, Band V (Göttingen, 1867), S.~591--594, liegt hier als KI-Übertragung in modernes Deutsch mit KI-erstelltem Satz vor. Gauss beschreibt Verfahren zur Magnetisierung gerader Stäbe und von Hufeisenmagneten und berichtet über eigene Versuche.

Die Besprechung erschien zuerst in den \textit{Göttingischen gelehrten Anzeigen}, 145. Stück, 10. September 1832, S.~1441--1445. Das besprochene Buch trägt die Verlagsangabe Heilbronn, 1833.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Deutsche Werkausgabe (1867)}\par
\noindent\href{https://gdz.sub.uni-goettingen.de/id/PPN385030444_1832_2}{Erstdruck der Besprechung (1832)}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[1]{Ergebnisse des Magnetischen Vereins für 1836. Ausgabe und Quellen}{de-resultate-1836-anzeige-edition}
\begin{center}\Large\textbf{Besprechung der Ergebnisse des Magnetischen Vereins für 1836}\end{center}

Carl Friedrich Gauss’ vollständige Besprechung des ersten von Gauss und Wilhelm Weber herausgegebenen Ergebnisbands in den \textit{Werken}, Band V (Göttingen, 1867), S.~595--596, liegt hier als KI-Übertragung in modernes Deutsch mit KI-erstelltem Satz vor. Sie beschreibt die fünf Aufsätze und zehn Steindrucktafeln des Bands.

Die Besprechung erschien zuerst in den \textit{Göttingischen gelehrten Anzeigen}, 102.--103. Stück, 29. Juni 1837, S.~1021--1023. Die Zeitschrift gibt das Erscheinungsjahr des Buchs mit 1837 an. Die Werkausgabe nennt 1838, das in der Übertragung übernommen ist.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Deutsche Werkausgabe (1867)}\par
\noindent\href{https://gdz.sub.uni-goettingen.de/id/PPN385030444_1837_1}{Erstdruck der Besprechung (1837)}
\clearpage
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[1]{Das Marburger Institut. Ausgabe und Quellen}{de-gerling-institut-edition}
\begin{center}\Large\textbf{Das mathematisch-physikalische Institut in Marburg}\end{center}

Carl Friedrich Gauss’ vollständige Anzeige über die neue Einrichtung des Marburger Instituts in den \textit{Werken}, Band V (Göttingen, 1867), S.~596--598, liegt hier als KI-Übertragung in modernes Deutsch mit KI-erstelltem Satz vor. Der Anzeige liegt ein Bericht zugrunde, den Christian Ludwig Gerling an Gauss geschickt hatte.

Die Anzeige erschien zuerst in den \textit{Göttingischen gelehrten Anzeigen}, 54. Stück, 4. April 1842, S.~537--540. Die Übertragung folgt dem Wortlaut und der Koordinatenschreibweise der Werkausgabe.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Deutsche Werkausgabe (1867)}\par
\noindent\href{https://gdz.sub.uni-goettingen.de/id/PPN385030444_1842_1}{Erstdruck der Anzeige (1842)}
\clearpage
%
\clearpage
\fancyhead[L]{\small ELEKTRODYNAMIK.}
\thispagestyle{empty}
\pdfbookmark[1]{Elektrodynamik. Ausgabe und Quelle}{de-electrodynamics-edition}
\begin{center}\Large\textbf{Zur mathematischen Theorie der elektrodynamischen Wirkungen}\end{center}

Der Titel der Nachlassabteilung und die Abschnitte [1]--[21] von Carl Friedrich Gauss’ Arbeit in den \textit{Werken}, Band V (Göttingen, 1867), S.~601--630, liegen hier als KI-Übertragung in modernes Deutsch mit KI-erstelltem Satz vor. Die Abschnitte [1]--[3] behandeln die Stromintensität in einem Leitungsnetz, den Widerstand und die Intensitäten in einem bestimmten Stromkreis sowie die Wirkung zweier Stromelemente aufeinander. Die Abschnitte [4] und [5] behandeln die Umschlingungen zweier Linien und das Gesetz des galvanischen Stroms. Abschnitt [6] behandelt die Kraft zwischen Stromelementen und die elektromotorische Kraft. Die Abschnitte [7] und [8] enthalten das Induktionsgesetz und die Gesetze für zwei geschlossene Leiter. Abschnitt [9] behandelt die Induktion durch Bewegung. Die Abschnitte [10]--[12] geben Ausdrücke für die Wirkungen galvanischer Ströme an, behandeln geradlinige Polygone und setzen elektrische und magnetische Größen zueinander in Beziehung. Die Abschnitte [13] und [14] stellen das Grundgesetz für galvanische Ströme in zwei Fassungen dar. Die Abschnitte [15]--[17] behandeln die Kugelfläche, die elektromotorische Kraft bei der Entstehung eines Stroms und die Wirkung eines bewickelten Rings. Abschnitt [18] behandelt das Gleichgewicht und die Wirkung eines galvanischen Stroms auf einen Körper mit positiven und negativen Massen. Abschnitt [19] enthält Gauss’ Beweis von Ampères Fundamentalsatz. Abschnitt [20] ist Gauss’ Brief an Wilhelm Weber vom 19. März 1845. Abschnitt [21] stellt Beziehungen zwischen physikalischen Größen zusammen. Die Abbildungen sind in bearbeitbarem \LaTeX{} gezeichnet.

\medskip\noindent
\href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Deutsche Werkausgabe (1867)}

Die Notiz über Umschlingungen von 1833 liegt auch in englischer Übersetzung bei Renzo L. Ricca und Bernardo Nipoti, \textit{Gauss’ Linking Number Revisited}, Abb.~1(b), S.~1327, sowie in der Übersetzung von Martin Mathieu bei Charles Nash, \textit{Topology and Physics---a Historical Essay}, §~1, S.~3--4, Anm.~3, vor. Wortlaut und Formel folgen hier der deutschen Werkausgabe.

\medskip\noindent
\href{https://webhomes.maths.ed.ac.uk/~v1ranick/papers/ricca.pdf#page=3}{Ricca und Nipoti (2011)}\quad
\href{https://arxiv.org/abs/hep-th/9709135v3}{Übersetzung von Mathieu bei Nash (1997)}
\par\medskip\noindent Clemens Schaefer gibt die Zeitangabe im datierten Vermerk zu Abschnitt [7] ausgeschrieben wieder, in \href{https://www.nature.com/articles/128339a0}{\textit{Gauss’s Investigations on Electrodynamics}} (1931), S.~341, Anm.~2.
\par\medskip\noindent Der \href{https://archive.org/details/Werkecarlf05gausrich/page/615/mode/1up}{zweite Abdruck der \textit{Werke}, Band~V (Göttingen, 1877), S.~615}, enthält die Zeichenübersicht zu Abschnitt [10] und die logarithmischen Ausdrücke in Abschnitt [11].
\par\medskip\noindent A.~K.~T. Assis hat Abschnitt [13] ins Englische übersetzt, in \href{https://www.ifi.unicamp.br/~assis/Weber-in-English-Vol-4.pdf#page=14}{\textit{Wilhelm Weber’s Main Works on Electrodynamics Translated into English}, Band~IV (Apeiron, 2021), Kap.~3, S.~11}. James Clerk Maxwell zitiert den ersten Satz auf Englisch in \href{https://en.wikisource.org/wiki/Page:A_Treatise_on_Electricity_and_Magnetism_-_Volume_2.djvu/461}{\textit{A Treatise on Electricity and Magnetism}, Band~II (1873), §~851, S.~429}.
\par\medskip\noindent Eine englische Übersetzung von Abschnitt [15] stammt von user2554 und steht in der \href{https://hsm.stackexchange.com/questions/7503/several-questions-about-gausss-contributions-to-electromagnetism}{Fassung vom 15. August 2025 einer Frage bei History of Science and Mathematics Stack Exchange}. Die Abbildungen zu den Abschnitten [16] und [17] stehen auch im \href{https://archive.org/details/Werkecarlf05gausrich/page/621/mode/1up}{zweiten Abdruck der \textit{Werke}, Band~V (1877), S.~621}. Maxwell führt das Ergebnis von Abschnitt [17] in \href{https://en.wikisource.org/wiki/Page:A_Treatise_on_Electricity_and_Magnetism_-_Volume_2.djvu/344}{\textit{A Treatise on Electricity and Magnetism}, Band~II (1873), §~706, S.~312} an.
\par\medskip\noindent Susan P. Johnsons englische Übersetzung des Briefes in Abschnitt [20] steht in \href{https://21sci-tech.com/articles/Atomic_Science.pdf#page=22}{\textit{Text of the Gauss-Weber 1845 Correspondence}}, herausgegeben von Laurence Hecht, \textit{21st Century Science \& Technology} 9(3), Herbst 1996, S.~42--43. Hecht verfasste den begleitenden Aufsatz. Die Anmerkung der Redaktion auf S.~41 nennt Karl Krause und Alexander Hartmann als Transkribenten der drei benachbarten Briefe von Weber an Gauss.
\par\smallskip\noindent In Gauss’ Brief bedeutet \textit{in verbis facilior} „nachgiebiger in Fragen des Wortlauts“ und \textit{Nil actum reputans si quid superesset agendum} „nichts als getan ansehen, solange noch etwas zu tun blieb“.
\par\smallskip\noindent Abschnitt [21] steht auch im \href{https://archive.org/download/Werkecarlf05gausrich/page/n641}{zweiten Abdruck der \textit{Werke}, Band~V (1877), S.~630}.
\clearpage
%
\clearpage
\pdfbookmark[1]{Kugelfunktionen}{de-spherical-harmonics}
\begin{center}\textbf{Kugelfunktionen}\end{center}
\noindent Diese mit KI erstellte Fassung in modernem Deutsch beruht auf dem deutschen Original \textit{Kugelfunctionen} in Carl Friedrich Gauss, \textit{Werke}, Band~V, S.~630--631, herausgegeben von der Königlichen Gesellschaft der Wissenschaften zu Göttingen. Siehe das \href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Göttinger Digitalisat} und den zweiten Abdruck (1877), \href{https://archive.org/download/Werkecarlf05gausrich/page/n641}{S.~630} und \href{https://archive.org/download/Werkecarlf05gausrich/page/n642}{S.~631}. Die Abbildung ist in bearbeitbarem TikZ gezeichnet.
\par\smallskip\noindent Zur Terminologie siehe T. M. Dunster, \href{https://dlmf.nist.gov/14.30.iv}{NIST Digital Library of Mathematical Functions, §14.30(iv)}, Version 1.2.8 vom 15. September 2026, und Jens Wirth, \href{https://pnp.mathematik.uni-stuttgart.de/iadm/Wirth/Skripte/HarmonischeAnalysis/}{\textit{Harmonische Analysis}}, §4.4, Beispiele 4.27--4.28, Universität Stuttgart.
\clearpage
%
\clearpage
\pdfbookmark[1]{Zum Gebrauch des Komparators}{de-using-the-comparator}
\begin{center}\textbf{Zum Gebrauch des Komparators}\end{center}
\noindent Diese mit KI erstellte Fassung in modernem Deutsch beruht auf dem deutschen Original \textit{Zum Gebrauch des Comparators} in Carl Friedrich Gauss, \textit{Werke}, Band~V, S.~632--635, herausgegeben von der Königlichen Gesellschaft der Wissenschaften zu Göttingen. Siehe das \href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Göttinger Digitalisat} und den \href{https://archive.org/download/Werkecarlf05gausrich/page/n643}{zweiten Abdruck (1877)}.
\par\smallskip\noindent Zur messtechnischen Terminologie siehe John S. Beers und William B. Penzes, \href{https://nvlpubs.nist.gov/nistpubs/jres/104/3/html/j43bee.htm#c1pz3}{\textit{The NIST Length Scale Interferometer}}, \textit{Journal of Research of the National Institute of Standards and Technology} 104(3), Mai--Juni 1999, §§1.3--1.4, und die Physikalisch-Technische Bundesanstalt, \href{https://oar.ptb.de/files/download/460.2016.pdf}{\textit{Jahresbericht 2016}}, S.~18--19.
\clearpage
%
\clearpage
\pdfbookmark[1]{Wirkung eines leuchtenden Punkts}{de-luminous-point}
\begin{center}\textbf{Wirkung eines leuchtenden Punkts}\end{center}
\noindent Diese mit KI erstellte Fassung in modernem Deutsch beruht auf dem deutschen Original \textit{Allgemeine Formeln für die Wirkung eines leuchtenden Punkts \(P\) auf einen Punkt \(p\)} in Carl Friedrich Gauss, \textit{Werke}, Band~V, S.~635--636, herausgegeben von der Königlichen Gesellschaft der Wissenschaften zu Göttingen. Siehe das \href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Göttinger Digitalisat} und den zweiten Abdruck (1877), \href{https://archive.org/download/Werkecarlf05gausrich/page/n646}{S.~635} und \href{https://archive.org/download/Werkecarlf05gausrich/page/n647}{S.~636}.
\par\smallskip\noindent Zur optischen Terminologie siehe J. A. Fleming, \href{https://www.gutenberg.org/ebooks/71757}{\textit{Waves and Ripples in Water, Air, and Æther}}, zweite, überarbeitete Ausgabe, London 1912, Kap.~III, S.~105--106, sowie Marcel Indlekofer, Thomas Lauermann, Vincent Peikert und Raphael Straub, \href{https://theorie.physik.uni-konstanz.de/lsfuchs/lectures/ik30405/ik3optik1802.pdf#page=97}{\textit{Integrierter Kurs III -- Optik}}, Universität Konstanz, §1.10.2, S.~97. Das Skript beruht auf Vorlesungen von Georg Maret und Matthias Fuchs im Wintersemester 2004/2005.
\clearpage
%
\clearpage
\pdfbookmark[1]{Scherings Bemerkungen}{de-schering-remarks}
\begin{center}\textbf{Scherings Bemerkungen}\end{center}
\noindent Diese mit KI erstellte Fassung in modernem Deutsch beruht auf Ernst Scherings deutschem Original \textit{Bemerkungen} in Carl Friedrich Gauss, \textit{Werke}, Band~V, S.~637--640, herausgegeben von der Königlichen Gesellschaft der Wissenschaften zu Göttingen. Siehe das \href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Göttinger Digitalisat} und den \href{https://archive.org/download/Werkecarlf05gausrich/page/n648}{zweiten Abdruck (1877)}.
\par\smallskip\noindent Die eigenständige englische Übersetzung \href{https://neo-classical-physics.info/uploads/3/4/3/6/34363841/schering_-_remarks_on_gauss.pdf}{\textit{Remarks}} von D. H. Delphenich beruht auf der Göttinger Ausgabe von 1867, S.~637--640.
\par\smallskip\noindent Das von Schering erwähnte Werk zur Beugung ist F. M. Schwerds \href{https://doi.org/10.3931/e-rara-16523}{\textit{Die Beugungserscheinungen aus den Fundamentalgesetzen der Undulationstheorie}}, Mannheim, Schwan \& Goetz, 1835. Das digitalisierte Exemplar liegt in der ETH-Bibliothek Zürich, Rar 2268.
\clearpage
%
\clearpage
\fancyhead[L]{\small INHALT.}
\pdfbookmark[1]{Historisches Inhaltsverzeichnis und Druckvermerk}{de-historical-contents}
\begin{center}\textbf{Historisches Inhaltsverzeichnis und Druckvermerk}\end{center}
\noindent Das historische Inhaltsverzeichnis und der Druckvermerk stammen aus Carl Friedrich Gauss, \textit{Werke}, Band~V, herausgegeben von der Königlichen Gesellschaft der Wissenschaften zu Göttingen. Die deutsche Fassung wurde mit KI modernisiert, die lateinischen Titel wurden mit KI übersetzt. Die Seitenzahlen beziehen sich auf die historische Ausgabe. Siehe das \href{https://gdz.sub.uni-goettingen.de/id/PPN236006339}{Göttinger Digitalisat} und das \href{https://archive.org/download/Werkecarlf05gausrich/page/n652}{Inhaltsverzeichnis des zweiten Abdrucks (1877)}.
\par\medskip
%
\clearpage
\thispagestyle{empty}
\pdfbookmark[1]{Blätter 292--350 (übersetzt am 15. Dezember 2026)}{de-notices-292-350}
\begin{center}\Large\textbf{Selbstanzeigen und Erdmagnetismus und Magnetometer, Blätter 292--350}\end{center}
Die Blätter 292--350 des Bandes (Digitalisatblätter des Göttinger Exemplars, Werke V, 1867) wurden am 15. Dezember 2026 von Anthropic Claude Opus 5.5 mit der Einstellung effort high über die Anthropic Message Batches API von KI in heutiges Deutsch übersetzt: Gauss' handschriftliche Bemerkung zur Anzeige von 1813 (Digitalisatblatt 292); seine Anzeigen der \textit{Principia generalia theoriae figurae fluidorum in statu aequilibrii} (293--298), der \textit{Intensitas vis magneticae terrestris ad mensuram absolutam revocata} (299--310), der \textit{Allgemeinen Lehrsätze} (311--314) und der \textit{Dioptrischen Untersuchungen} (315--318); der Titel der \textit{Verschiedenen Aufsätze über Magnetismus} (319--320) und \textit{Erdmagnetismus und Magnetometer} (321--350). Die Vorlage ist unsere originalsprachliche Ausgabe vom 9. Dezember 2026 (\nolinkurl{original-language/volume-V/edition-20261209} im Repository gauss-collected-works), Zeile für Zeile übersetzt, mit ihren Formeln, Tabellen und Seitenmarken wie dort. Dies ist ein Übersetzungsentwurf: Die Transkription, der er folgt, ist noch nicht ein zweites Mal an den Digitalisaten gelesen worden, und die Übersetzung wurde maschinell geprüft (jede Zeile behält die LaTeX-Befehle, Dollarzeichen, Klammern, Fußnotenzeichen und Zahlen ihrer Vorlagenzeile). Das Originalwerk ist gemeinfrei; unsere Übersetzung und unser Satz wurden von KI erstellt, und soweit daran ein Recht von uns besteht, ist es unter CC0 1.0 der Gemeinfreiheit gewidmet. Die leeren Blätter 3, 124, 182 und 200 der Vorlage sind in dieser Ausgabe mit ihren Seitenmarken bezeichnet.
\clearpage

\clearpage
\endgroup
\end{document}